\documentclass[11pt]{amsart}
\newcommand{\versiondate}{December 29, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{
  pdftitle={Algebraic independence of Andr\'e's p-adic periods},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 1.2.2, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{ingredient}[theorem]{Lemma}
\newtheorem*{citedthm}{Theorem}
\newtheorem*{citedconj}{Conjecture}
\newtheorem{introthm}{Theorem}

\newcommand{\namedthmname}{}
\newtheorem*{namedthm@inner}{\namedthmname}
\newenvironment{namedthm}[1]
  {\renewcommand{\namedthmname}{#1}\begin{namedthm@inner}}
  {\end{namedthm@inner}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Flbar}{\overline{\mathbb{F}}_\ell}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cB}{\mathscr{B}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fS}{\mathfrak{S}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fu}{\mathfrak{u}}
\newcommand{\fsp}{\mathfrak{sp}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\GM}{\mathrm{GM}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\orig}{\mathrm{orig}}
\newcommand{\cen}{\mathrm{cen}}
\newcommand{\Rep}{\mathrm{Rep}}
\newcommand{\Trk}{\mathrm{Tr}_k}
\newcommand{\nat}{\natural}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Res}{\operatorname{Res}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\ev}{ev}

\DeclareMathOperator{\trd}{trd}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\im}{im}

\newcommand{\kdepth}{k_{\mathrm d}}
\newcommand{\Qpbar}{\overline{\mathbb{Q}}_p}
\newcommand{\doteqa}{\mathrel{\dot{=}}}
\newcommand{\Gp}{\Gamma_p}
\DeclareMathOperator{\Fil}{Fil}
\newcommand{\shuffle}{\mathbin{\sqcup\mkern-3.2mu\sqcup}}

\title[Andr\'e's $p$-adic periods]{Algebraic independence of Andr\'e's $p$-adic periods}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 1.2.2, \versiondate}

\begin{document}

\begin{abstract}
Fix embeddings of $k_0=\Qbar$ into $\C$ and into $\Cp$.  For an abelian variety $A$ over $k_0$
with potentially good reduction at the place above $p$, Andr\'e's $p$-adic periods are the coordinates,
in algebraic bases, of the crystalline classes of algebraic cycles on the powers of the reduction under
the comparison of Berthelot and Ogus.  We prove that the comparison point is generic over $k_0$ in the
quotient of the Mumford--Tate group of $A$ by the connected Frobenius torus of the reduction, at every
prime $p$ and with no condition on the ramification of the field of good reduction; hence these
periods generate a field whose transcendence degree is the dimension of that quotient.  For an elliptic
curve $E$ over $\Q$ without complex multiplication and a prime $p$ of good supersingular reduction, the
paper also proves the transcendence degree of the crystalline frame together with the $p$-adic
logarithms and heights of points of $E(\Q)$ independent modulo torsion, and, for $p\ge5$, the
transcendence of Guerzhoy's $p$-adic value of the weight-two Eisenstein series.  It proves the
algebraic independence of $\Gamma_p(1/3)$ and $\Gamma_p(1/4)$ for $p\equiv11\pmod{12}$, and of the
Tate-curve data $\Omega_i$, $E_2(q_i)$, $\log_pq_i$ of pairwise nonisogenous elliptic curves over $k_0$
whose $j$-invariants are not integral above $p$.  For an elliptic curve over $k_0$ without complex multiplication
and a nonzero differential of the first kind over $k_0$, the value of Katz's $p$-adic Eisenstein series of
weight two is transcendental at every prime $p\ge5$ of potentially good ordinary reduction, by an
argument that uses none of the results of OpenAI named below.  Further results concern hypergeometric
values, mixed Tate motives over $\Z$ and the Dwork pencil.  The proofs use recent results of OpenAI on
periods, on the Mumford--Tate conjecture, on the rationality of Hodge classes, on arithmetic tensor
geometry and on the $p$-adic Schanuel inequality, and adapt the torsion-grid method of Fan and Wan.
\end{abstract}

\maketitle

{\small\noindent\emph{Version note.}  Version 1.2.2 succeeds Version 1.2.1 (doi:10.5281/zenodo.25703400) and adds citations and comparisons to related preprints in \S\ref{sec:1.6} and \S\ref{sec:52.2} (\cite{HJ26}), Remark~\ref{rem:57.2} (\cite{Ble26}), \S\ref{sec:60.2} (\cite{DC27,Asa26}), \S\ref{sec:77}, \S\ref{sec:80.4} and \S\ref{sec:81.15} (\cite{PM26a,PM26b,PM26c}), \S\ref{sec:81.6} (\cite{BT25,Moo26}), and \S\ref{sec:82.7} (\cite{Fu26a}).  No statement, proof or numbering changes.  Version 1.2 differs from Version 1.1 (doi:10.5281/zenodo.25564846) as follows.  Section~\ref{sec:37} adds a
corollary on Katz's $p$-adic Eisenstein series of weight two, placed after the first proof of
Theorem~\ref{thm:37.1}, with a remark after it; the abstract states its part (b).  Remark~\ref{rem:12.12} adds
that, for an elliptic curve over $\Q$ without complex multiplication, the unit-root line is not defined over $\Qbar$
at any prime $p\ge5$ of good ordinary reduction.  Section~\ref{sec:11} is revised and renumbered: Theorem~11.53 of
Version 1.1 is Theorem~\ref{thm:11.66}, now stated without named hypotheses, and Corollary~11.46 is
Corollary~\ref{cor:11.59}; several statements of that section gain or lose named hypotheses.  All other
sections keep their numbering.  The proofs of Theorem~\ref{thm:25.6}, of Theorem~\ref{thm:26.1} with
Lemmas~\ref{lem:26.3} and~\ref{lem:26.4}, of Lemma~\ref{lem:37.4} and of the
bound~\eqref{eq:36.9} are written out in full; the step of Theorem~\ref{thm:23.26}(3) that Version 1.1 cited to
the companion paper on K3 surfaces is proved in place, and that paper is cited in its posted version.  Corrected
statements: Lemma~\ref{lem:38.1}(2), which now assumes $M_0\ge3$, $\ell\equiv1\pmod{M_0M_1}$ and
$\ell\nmid pM_0M_1$ and gives an explicit count (the form of Version 1.1 fails for a modulus divisible by $p$);
Proposition~\ref{prop:56.1}(b), now proved only for enlargements without additive slots, so that for the data of
Theorem~\ref{thm:3.1} Theorems~\ref{thm:56.2}--\ref{thm:56.4} and Corollary~\ref{cor:56.5} are
stated under the hypotheses (E) and (CS) (see the remark on additive slots after Proposition~\ref{prop:56.1});
Theorems~\ref{thm:63.6} and~\ref{thm:63.12}, which now assume (I1$'$); and
Theorem~\ref{thm:63.5}, which names its series $B$.  Lemma~\ref{lem:42.1} is stated in the stronger form
that its proof gives, and Lemma~\ref{lem:37.4} with explicit parameters and an added part (3).  Smaller
precisions are made in Lemmas~\ref{lem:26.3}, \ref{lem:26.5} and~\ref{lem:84.2},
Theorems~\ref{thm:27.5} and~\ref{thm:59.5}(d),
Corollary~\ref{cor:60.8}(i) and the quotation of \cite[Theorem~1.1]{ATG} in \S\ref{sec:2.2};
Corollary~\ref{cor:82.16} is marked computer-assisted.  Citations and bibliographic data are corrected throughout.
Version 1.2.1 corrects the abstract, which now states the hypotheses of the results it summarizes.\par}

\tableofcontents

\section{Introduction}
\label{sec:1}

\subsection{The crystalline frame}
\label{sec:1.1}

Fix a prime $p$, put $k_0=\Qbar$, and fix embeddings $k_0\hookrightarrow\C$ and
$k_0\hookrightarrow\Cp$.  Let $E$ be an elliptic curve over $k_0$ without complex
multiplication.  Assume that $E$ has good supersingular reduction $C$ at the place of
$k_0$ determined by $k_0\hookrightarrow\Cp$: that is, $E$ has a model over a number field
with good reduction at the induced place, and the reduction is supersingular.  By Deuring
\cite[p.~198]{Deu41}
the algebra
\[
  \cB=\End^0_{\Fpbar}(C)^{\rm op}
\]
is the definite quaternion algebra over $\Q$ ramified exactly at $p$ and $\infty$.  An
endomorphism $a$ of $C$ acts on the crystalline cohomology $H^1_\crys(C)$ by pull-back,
and the comparison isomorphism of Berthelot and Ogus \cite[(2.4) and Corollary~2.5]{BO83}
identifies $H^1_\crys(C)\otimes\Cp$ with $H^1_\dR(E)\otimes_{k_0}\Cp$.  Through it $\cB$
acts on $H^1_\dR(E)\otimes\Cp$; pull-back reverses composition, which is why the
opposite algebra appears.

Fix a basis of $H^1_\dR(E)$ over $k_0$, and a basis $b_1,\dots,b_4$ of $\cB$ over $\Q$.
Let
\[
  z\in\Cp^{16}
\]
list the entries of the four $2\times2$ matrices by which $b_1,\dots,b_4$ act on
$H^1_\dR(E)\otimes\Cp$ in this basis.  These are $p$-adic periods of Andr\'e
\cite[I.5.3]{And03}
in the form studied by Ancona and Fr\u{a}\c{t}il\u{a} \cite{AF25}.  We call $z$ the
\emph{crystalline frame} of $E$.  A change of the de Rham basis conjugates the four
matrices by an element of $\GL_2(k_0)$, and a change of the basis of $\cB$ replaces them
by rational linear combinations, so the field $k_0(z)$ does not depend on these choices.

The four matrices are a unital representation of $\cB$ on a two-dimensional space.  Write
$\Rep(\cB)\subset\A^{16}$ for the affine variety of unital representations of $\cB$ on
a two-dimensional space, in the coordinates given by the matrices of $b_1,\dots,b_4$.  It
is defined over $\Q$ by the unit equation and the multiplication table of the basis.
Over $k_0$ the algebra splits, and $\Rep(\cB)$ becomes isomorphic to $\PGL_2$ after a
choice of splitting (Lemma~\ref{lem:5.1}).  Hence
$\trdeg_{k_0}k_0(z)\le3$.  This upper bound is due to Ancona and
Fr\u{a}\c{t}il\u{a}, who obtain it from their general bound and conjecture that it is an
equality \cite[Example~5.14]{AF25}.  Ancona writes that the first interesting open case would be
that of elliptic curves with supersingular reduction \cite[Conjecture~7.13 and Remarque~7.15(3)]{Anc23};
Theorem~\ref{thm:B} treats the curves without complex multiplication, and Section~\ref{sec:8} the
curves with complex multiplication by an order of $\Q(\sqrt{-3})$ at $p=3$.
Andr\'e had conjectured earlier that the Betti and de Rham $\Qbar$-structures on
$H^1_\crys$ of the reduction of a non-CM supersingular curve do not coincide
\cite[Conjecture~I.5.3.10]{And03}.

\subsection{Andr\'e's \texorpdfstring{$p$}{p}-adic periods and the framework of Ancona and
Fr\u{a}\c{t}il\u{a}}
\label{sec:1.2}

The frame is a special case of a general construction.  Let $X$ be a smooth projective variety over
$k_0$ with good reduction at the place determined by $k_0\hookrightarrow\Cp$.  The comparison of
Berthelot and Ogus identifies the crystalline cohomology of the powers of the special fibre, after
extension of scalars to $\Cp$, with the algebraic de Rham cohomology of the corresponding powers of
$X$; it carries the crystalline classes of algebraic cycles on the powers of the special fibre to
vectors in de Rham cohomology tensored with $\Cp$, and the coordinates of these vectors in algebraic
bases are Andr\'e's $p$-adic periods \cite[I.5.3]{And03}.  Ancona and Fr\u{a}\c{t}il\u{a} placed these
periods in a Tannakian framework for pure motives.  For a motive $M$ over $k_0$ with good reduction
they define the algebra $\cP_p(\langle M\rangle)$ generated by the $p$-adic periods of all objects of
the Tannakian category $\langle M\rangle$ generated by $M$, and a homogeneous space $\cH_M$ of $p$-adic
periods, and they prove $\trdeg_{k_0}\cP_p(\langle M\rangle)\le\dim\cH_M$
\cite[Proposition~6.10]{AF25}.  We recall their framework in \S\ref{sec:2.10}.  They conjecture that
equality holds, and they formulate the conjecture only for motives unramified above $p$
\cite[Definition~7.6 and Conjectures~8.1 and~8.3]{AF25}, a condition imposed because of
\cite[Example~7.1 and Remark~8.2]{AF25}; the assertion of that example does not hold
(Corollary~\ref{cor:8.4}).  Their framework assumes that homological and numerical equivalence agree
and the sign K\"unneth condition, which are known for motives generated by products of elliptic
curves.

Most results of this paper are stated without that framework, as statements about explicit $p$-adic
numbers; for abelian varieties the statement takes a form that we call the \emph{Hodge-class form}.  For an abelian variety $A$ the Mumford--Tate group and the connected
Frobenius torus of the reduction take the place of the two Tannakian groups of
\cite[Theorems~6.3 and~6.4]{AF25}: the generic side is described by Hodge tensors on $A$, and the
special side by classes of algebraic cycles on the powers of the reduction.  The statement does not
assume that Hodge classes on powers of $A$ are algebraic, and it has no hypothesis on ramification,
so that for objects that are not unramified above $p$ it asserts more than
\cite[Conjecture~8.3]{AF25} (Theorem~\ref{thm:13.2} and Remark~\ref{rem:13.3}).

Over $\C$ the analogous statement is known in the Hodge-class form.  Goel proves that for a separated
scheme $X$ of finite type over $k_0$, a closed subscheme $Y\subset X$ and an integer $q\ge0$, with
$V=H^q(X,Y;\Q)$ and $c\colon V_B\otimes\C\to V_\dR\otimes_{k_0}\C$ the comparison of Betti and
algebraic de Rham cohomology, the Zariski closure of $c$ over $k_0$ is, after extension of scalars to
$\C$, the coset $c\cdot\MT(V)_\C$, so that the periods of $H^q(X,Y)$ generate over $k_0$ a field of
transcendence degree $\dim\MT(V)$ \cite[Theorem~1.5(2), (3), p.~7]{Goe26d}; he does not assert that
$\MT(V)$ is the motivic Galois group \cite[p.~7]{Goe26d}.  For multiple zeta values, OpenAI proves that
the period map from Brown's algebra of motivic multiple zeta values, tensored with $k_0$, to the
$k_0$-algebra generated by the multiple zeta values is an isomorphism \cite[Corollary~5.2]{OZV}, so
that every algebraic relation over $k_0$ among multiple zeta values is motivic.  On the $p$-adic side
of mixed Tate motives, Davidson proves, assuming comparison results of \cite{OAI26a} that he lists,
that the values $L_p(n,\chi)$, for $n\ge2$ and $\chi$ running over the primitive even Dirichlet
characters, are algebraically independent over the field generated over $\Qbar$ by the $p$-adic
logarithms of nonzero algebraic numbers, normalized by $\log_pp=0$ (the theorem of Davidson quoted in \S\ref{sec:2.7} and
\S\ref{sec:58.2}).

\subsection{Main results}
\label{sec:1.3}

The \emph{house} of an algebraic integer is the largest absolute value of its
conjugates.  Throughout, $|\cdot|_p$ is the absolute
value on $\Cp$ with $|p|_p=p^{-1}$.

\subsubsection*{Abelian varieties}
Let $A$ be an abelian variety over $k_0$, and let $v_p$ be the place of $k_0$ determined by
$k_0\hookrightarrow\Cp$.  We say that $A$ has \emph{potentially good reduction at $v_p$} if it has a
model over a number field $F_A\subset k_0$ with good reduction at the place below $v_p$; its
\emph{reduction} $C$ is the special fibre of that model over the residue field of $v_p$, which does
not depend on the model (\S\ref{sec:13.1}).  Let $G_A$ be the Mumford--Tate group of $A$.
A \emph{special tensor} is an element of the $\Q$-span of the classes of algebraic cycles on the
powers of $C$, in the crystalline realization, that lies in one of the tensor spaces
$T^{a,a}=V^{\otimes a}\otimes(V^\vee)^{\otimes a}$ built from the first homology $V$ of the reduction
(\S\ref{sec:13.2}); its
\emph{readings} are the coordinates, in algebraic bases of the de Rham realization, of its image under
the inverse of the comparison of Berthelot and Ogus, and $\mathcal P(A)\subset\Cp$ is the
$k_0$-algebra generated by all readings (\S\ref{sec:13.2}).  In frames in which the Hodge
tensors of $A$ have the same rational coordinates in the Betti, de Rham and special realizations, the
comparison is a point $x\in G_A(\Cp)$, and the connected Frobenius torus of $C$ is a subtorus
$H_C\subset G_{A,k_0}$ (Proposition~\ref{prop:15.29}).

\begin{introthm}\label{thm:A}
Let $p$ be any prime and let $A$ be an abelian variety over $k_0$ with potentially good reduction
at $v_p$, with reduction $C$, Mumford--Tate group $G_A$, connected Frobenius torus
$H_C\subset G_{A,k_0}$ and comparison point $x\in G_A(\Cp)$ as above.  No hypothesis is made on
the ramification of $p$ in a field over which $A$ has good reduction, nor on the type of the
reduction.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Genericity.)}  The image of $x$ in the homogeneous space $H_C\backslash G_{A,k_0}$ is
  generic over $k_0$: every regular function on $H_C\backslash G_{A,k_0}$ that is defined over $k_0$
  and vanishes at the image of $x$ is zero.
\item \textup{(Transcendence degree.)}  The field generated over $k_0$ by the readings of all
  special tensors of $A$ has transcendence degree
  \[
    \trdeg_{k_0}\mathcal P(A)=\dim G_A-\dim H_C .
  \]
\end{enumerate}
\end{introthm}

Theorem~\ref{thm:A} is parts~(a) and~(b) of Theorem~\ref{thm:13.2}.  By Lemma~\ref{lem:13.1},
the field in~(b) is also the field generated over $k_0$ by the coordinates, in $k_0$-bases of the de Rham
cohomology of the powers of $A$, of the classes of all algebraic cycles on all powers of $C$, in the
normalization of \S\ref{sec:15.3}, carried to de Rham cohomology by the comparison of Berthelot and Ogus
(Remark~\ref{rem:13.3}(2)).
That theorem also gives,
for every fixed finite list of readings, a measure of algebraic independence whose constants are not
necessarily effective, and identifies the ideal of all polynomial relations over $k_0$ among the
readings of the list with the ideal of an explicit variety, the Zariski closure of the values that the
readings take at the points of $G_A(k_0)$ (\S\ref{sec:13.3}); and it gives the same statements
for every summand of a finite sum of tensor spaces cut out by an idempotent Hodge tensor, hence for
every full subcategory of the tensor category of rational Hodge structures generated by
$H_1(A(\C),\Q)$ that contains the unit object and is stable under direct sums, tensor products, duals
and subquotients (Remark~\ref{rem:13.3}(7)).  It applies to every finite
product of abelian varieties.  It includes places at which $p$ ramifies in the field of complex
multiplication of a factor of $A$: for an elliptic curve with complex multiplication by an order of
$\Q(\sqrt{-3})$ and $p=3$ it gives transcendence degree $\dim G_E-\dim H_C=1$
(Remark~\ref{rem:13.3}(4)), in agreement with Theorem~\ref{thm:D} below, which is proved
independently.  In the framework of Ancona and Fr\u{a}\c{t}il\u{a}, for the motives generated by
abelian varieties with complex multiplication by subfields of a Galois CM field unramified at $p$, the
author's earlier paper proves their conjecture in four cases \cite[Theorem~1]{Bak26b}, under the
hypotheses stated there; we quote it in \S\ref{sec:21} (Proposition~\ref{prop:21.1}), and those
hypotheses restrict only that proposition.

The cases of K3 surfaces and of hyperk\"ahler varieties are treated by these methods in a companion
paper \cite{K3split}.

\subsubsection*{Elliptic curves without complex multiplication at supersingular primes}

\begin{introthm}\label{thm:B}
Let $p$ be any prime and let $E$, $C$, $\cB$ and $z\in\Cp^{16}$ be as in
\S\ref{sec:1.1}, for an elliptic curve $E$ over $k_0=\Qbar$ without complex
multiplication with good supersingular reduction at the place determined by
$k_0\hookrightarrow\Cp$.  No assumption is made on the points of $E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Transcendence degree three, with the expected ideal.)}
  $\trdeg_{k_0}k_0(z)=3$.  The ideal of all polynomials over $k_0$ that vanish at $z$ is
  the ideal of $\Rep(\cB)$; it is generated by the unit equation and the multiplication
  table of the basis $b_1,\dots,b_4$, and there are no further relations at $z$.
\item \textup{(A measure at all heights.)}  Fix $E$, the two embeddings, the two bases,
  and integers $D,e\ge1$.  There are constants $C_0,A_0>0$, not necessarily effective,
  such that
  \[
     -\log|P_0(z)|_p\le C_0\,(1+\log M)^{A_0}
  \]
  for every real $M\ge2$ and every polynomial $P_0$ in sixteen variables of degree at most
  $D$, with coefficients algebraic integers of degree at most $e$ over $\Q$ and house at
  most $M$, whose restriction to $\Rep(\cB)$ is not zero.  Equivalently, the same holds for
  arbitrary algebraic coefficients of degree at most $e$ and absolute logarithmic height at
  most $h$, with $1+h$ in place of $1+\log M$.  Logarithms are binary; another base changes
  only $C_0$.
\item \textup{(Single elements and lists.)}  For a non-scalar $a\in\cB$, the four entries of the
  matrix of $a$ generate a field of transcendence degree $2$ over $k_0$, and their ideal of
  relations over $k_0$ is generated by the two equations fixing the trace and the
  determinant.  For two non-commuting $a,a'\in\cB$, the eight entries of their matrices
  generate a field of transcendence degree $3$.  For every fixed finite list of polynomials
  in the entries of $z$, the measure of~\textup{(b)} holds, by pull-back to $\Rep(\cB)$, for
  every polynomial relation among the members of the list whose pull-back to $\Rep(\cB)$ is
  not zero, with constants depending on the list.
\end{enumerate}
\end{introthm}

The proof gives no effective value of the constants in (b): $C_0$ depends on the constant
of a lower bound for linear forms in periods (Lemma~\ref{lem:2.2}), which comes from a
subspace theorem, and on the threshold of the exclusion theorem (Theorem~\ref{thm:3.1}).
The exponent comes from the method: the proof gives $A_0=6bL_0^{b}/\eta$ for each degree
$k$ of an auxiliary polynomial, where $b=28^k$, $\eta=1/(2000bk)$ and $L_0$ is an integer
chosen large in terms of the exponents of the proof, and $A_0$ is the maximum of these over
the finitely many $k$ that occur.  This value is very large, and no lower bound for the true
exponent is claimed; the measure is a qualitative statement, not a usable numerical bound.

The theorem makes no assumption on $E(k_0)$, and in particular none on its rank: the
argument uses torsion points only.  It holds for every prime $p$, including $p=2$ and
$p=3$, and the field over which $E$ acquires good reduction may be ramified at $p$.  In the proof,
$p=2$, $p=3$ and ramification are allowed at the following points: the comparison of Berthelot and
Ogus holds over every complete discrete valuation ring of mixed characteristic with perfect residue
field (Step~3 of the proof of Lemma~\ref{lem:4.1}); the isogenies of \S\ref{sec:5.3} have
degrees $1$ and $1+p^2n_V$, prime to $p$ for every $p$; the auxiliary prime $\ell$ is chosen different
from $2$ and $p$ (\S\ref{sec:5.6}); and the local sizes at the places above $2$ are bounded
where they arise (\S\S\ref{sec:85.2}, \ref{sec:86.4} and~\ref{sec:87.1}).

Through Theorem~\ref{thm:C}, Theorem~\ref{thm:B} gives the case of non-CM elliptic
curves with supersingular reduction of the $p$-adic period conjecture of Ancona and
Fr\u{a}\c{t}il\u{a} \cite[Conjectures~8.1 and~8.3]{AF25}, in their framework, recalled in
\S\ref{sec:1.2} and \S\ref{sec:2.10}.

\begin{introthm}\label{thm:C}
Let $E$ be as in Theorem~\textup{\ref{thm:B}}, and work in the framework of
\cite[\S2]{AF25} for the category $\langle h^1(E)\rangle$, with its standing conventions
\textup{(}equality of homological and numerical equivalence, and the sign K\"unneth
condition\textup{)}, which are known for motives generated by products of elliptic curves.
Then $h^1(E)$ is unramified above $p$ in the sense of \cite[Definition~7.6]{AF25}, its
homogeneous space $\cH_{h^1(E)}$ is isomorphic to $\PGL_2$, and Conjecture~\textup{8.3} of
\cite{AF25} holds for $h^1(E)$:
\[
  \trdeg_{k_0}\cP_p(\langle h^1(E)\rangle)=\dim\cH_{h^1(E)}=3 .
\]
Consequently Conjecture~\textup{8.1} of \cite{AF25} holds for every object of
$\langle h^1(E)\rangle$.
\end{introthm}

The proof goes through \cite[Proposition~8.4(1)(c)]{AF25}: the conjecture holds exactly
when $\cH_M$ is irreducible and the point defined by the comparison lies over its generic
point.  Theorem~\ref{thm:B}(a) says precisely that.

The genericity of the frame also controls lines.  Choose a number field splitting $\cB$ and
an isomorphism of $H^1_\crys(C)\otimes\Cp$ with the standard representation of
$\cB\otimes\Cp\cong M_2(\Cp)$; it is unique up to a scalar.  Call a line in
$H^1_\crys(C)\otimes\Cp$ \emph{algebraic} if it is defined over $k_0$ for the resulting
$k_0$-structure, and write $\alpha(L)\in\mathbb P(H^1_\dR(E))(\Cp)=\mathbb P^1(\Cp)$ for the
image of a line $L$ under the comparison, in the algebraic de Rham basis.

\begin{corollary}\label{cor:1.1}
In the situation of Theorem~\textup{\ref{thm:B}}, let $L_1,L_2,L_3$ be distinct
algebraic lines.  Then $\alpha(L_1)$, $\alpha(L_2)$ and $\alpha(L_3)$ are transcendental
points of $\mathbb P^1$, and their affine coordinates are algebraically independent over
$k_0$.  For any further algebraic line $L_4$, the point $\alpha(L_4)$ is the unique point
whose cross-ratio with $\alpha(L_1),\alpha(L_2),\alpha(L_3)$ equals the cross-ratio of
$L_1,\dots,L_4$.
\end{corollary}

Guerzhoy \cite{Gue25} defines a $p$-adic value $A^{(\mathfrak p)}(\Lambda)$ of the weight-two
Eisenstein series at the period lattice $\Lambda$ of an elliptic curve with good reduction at a
prime $\mathfrak p$ above $p>2$, without any hypothesis of complex multiplication.  For curves
with complex multiplication, and $p>3$ prime to the discriminant of the field and the
conductor of the order, he proves that $A^{(\mathfrak p)}(\Lambda)=A(\Lambda)$, an algebraic
number \cite[Theorem~1]{Gue25}.  For elliptic curves over $\Q$ without complex multiplication
and supersingular primes $p\ge5$, Theorem~\ref{thm:B}(c) gives the complementary statement.

\begin{corollary}\label{cor:1.2}
Let $E$ be an elliptic curve over $\Q$ with $\End_{\Qbar}(E)=\Z$, and let $p\ge5$ be a prime
of good supersingular reduction.  Let $\Lambda$ be the period lattice of a short Weierstrass
model $y^2=x^3+Ax+B$ of $E$ with $A,B\in\Q$ integral at $p$ and discriminant prime to $p$, and take
$H=\Q$ and $\mathfrak p=(p)$ in the setting of \cite{Gue25}.  Then Guerzhoy's $p$-adic value
$A^{(\mathfrak p)}(\Lambda)\in\Z_p$ of the weight-two Eisenstein series
\cite[(4)--(5)]{Gue25} is transcendental over $\Q$.
\end{corollary}

\subsubsection*{Elliptic curves with complex multiplication}

For the curves of \cite[Example~7.1]{AF25}, which have complex multiplication by an order of
$\Q(\sqrt{-3})$ and supersingular reduction at the ramified prime $3$, the frame is not
generic in $\Rep(\cB)$, but the method that proves Theorem~\ref{thm:B} still applies, with $\GL_2$
replaced by the torus of the complex multiplication.  In Section~\ref{sec:8} we use it, and
independently \cite[Theorem~2]{Bak26b}, to show that \cite[Example~7.1]{AF25} does not hold.  For an
elliptic curve $E$ over $k_0$ with good supersingular reduction $C$ the frame $z$ is defined as in
\S\ref{sec:1.1}, which does not use the absence of complex multiplication.

\begin{introthm}\label{thm:D}
Let $p=3$, and let $E$ be an elliptic curve over $k_0$ with $\End(E)\otimes\Q\cong
\Q(\sqrt{-3})$ which has good reduction $C$ at the place determined by $k_0\hookrightarrow\Cp$.
Then $C$ is supersingular, and the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\trdeg_{k_0}k_0(z)=1$.
\item Let $\psi\in\End(E)\smallsetminus\Z$ with $\psi^2\in\Z$, let
  $\omega_+,\omega_-$ be a basis of $H^1_\dR(E)$ consisting of eigenvectors of $\psi^*$, and
  let $d\in\End^0_{\overline{\F}_3}(C)$ be nonzero with $d\bar\psi=-\bar\psi d$, where
  $\bar\psi$ is the reduction of $\psi$.  Through the comparison of Berthelot and Ogus,
  $d^*\omega_+=\alpha\,\omega_-$ and $d^*\omega_-=\beta\,\omega_+$, with $\alpha,\beta\in\Cp$ and
  $\alpha\beta=d^2\in\Q^\times$.  The $k_0$-algebra generated by the entries of $z$ is
  $k_0[\alpha,\alpha^{-1}]$, and $\alpha$ is transcendental over $k_0$.
\item Let $E$ be as in \cite[Example~7.1]{AF25}, with the place above $3$ there the one determined by
  $k_0\hookrightarrow\Cp$, and let $M=\End(h^1(E))$.  Then $\cP_p(M)=k_0[\alpha,\alpha^{-1}]$ and
  \[
    \trdeg_{k_0}\cP_p(M)=\trdeg_{k_0}\cP_p(\langle M\rangle)=1=\dim\cH_M .
  \]
  In particular not all the $p$-adic periods of $M$ are algebraic, and the Berthelot point of
  \cite[Definition~6.8]{AF25} lies over the generic point of $\cH_M$.
\end{enumerate}
\end{introthm}

Parts~(a) and~(b) are Theorem~\ref{thm:8.3}(a) and~(b), which also gives a measure, and~(c) is
Corollary~\ref{cor:8.4}.  The motive $M$ is ramified above $3$ in the sense of
\cite[Definition~7.6]{AF25}, so~(c) is not a case of \cite[Conjecture~8.3]{AF25}; it shows that the
equality predicted there holds for this ramified motive as well.

For a prime that does not split in an imaginary quadratic field the same special coefficient
controls a $p$-adic $L$-function.  Let $K$ be an imaginary quadratic field of discriminant $-d$, let
$\epsilon$ be its odd quadratic character, let $\omega$ be the Teichm\"uller character, and let
$L_p(s,\epsilon\omega)$ be the Kubota--Leopoldt $p$-adic $L$-function.  For $x\in\Cp^\times$ we
write $\log_p$ for the $p$-adic logarithm with $\log_pp=0$.

\begin{introthm}\label{thm:E}
Let $K$ be an imaginary quadratic field of discriminant $-d$, with character $\epsilon$, and let $p$
be a prime inert in $K$, $p=2$ included.  Then
\[
  \frac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}\notin\log_p(\Qbar^\times).
\]
\end{introthm}

This is part (A3) of Theorem~\ref{thm:9.13}.  Parts (A1) and (A2) of that theorem give
$L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)\equiv\log_p\varpi-\log_pd$ modulo $\log_p\Qbar^\times$ for
the Frobenius coefficient $\varpi$ of an elliptic curve with complex multiplication by $K$, and the
equivalence with the algebraicity of $\varpi$.  The proof identifies three numbers up to algebraic
factors: the antidiagonal coefficient of crystalline Frobenius on the de Rham cohomology of an
elliptic curve with complex multiplication by $K$, the coefficient of a special endomorphism of its
reduction, which is transcendental by \cite[Theorem~2]{Bak26b}, and Ogus's $p$-adic period, whose
logarithm is computed by the formula of Ogus as stated by Andr\'e \cite[Theorem~I.4.6.3]{And03}.  Part (A1)
rests on that formula; Kashio and Yoshida \cite[\S5, Remark~1]{KY09} state the same congruence, modulo
$\Q\log_p\Qbar^\times$ and up to a sign, for the CM subfields of $\Q(\mu_n)$ with $p\nmid n$, deriving it from
\cite[Proposition~2.4]{Ogu90}.  It
follows that the product $\prod_{u\in(\Z/d)^\times}\Gamma_p(\langle u/d\rangle)^{\epsilon(u)}$ of
Morita's values is transcendental (Corollary~\ref{cor:9.16}).  For $p$ odd and ramified in $K$,
and every automorphism $\psi$ of $\Qpbar$ that induces the arithmetic Frobenius on $\Q_p^{\rm ur}$ and
restricts to complex conjugation on $K$, the coefficient $\kappa_\psi$ of the semilinear Frobenius
$F_\psi$ on an algebraic eigenbasis is transcendental (Proposition~\ref{prop:10.3}); if moreover
$\kappa_\psi$ satisfies the formula that Andr\'e states for the ramified case, after Coleman and
Urfels \cite[\S I.4.6.4, p.~50]{And03}, then $\log_p\kappa_\psi=L_p'(0,\epsilon\omega)/
L_p(0,\epsilon\omega)+\log_pd$ and $L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)\notin
\log_p(\Qbar^\times)$ (Theorem~\ref{thm:10.6}).

\subsubsection*{Hypergeometric values on the Hesse pencil}

Let $E_\mu$ be the Hesse cubic $X^3+Y^3+Z^3=3\mu XYZ$, with origin $(1:-1:0)$, so that $E_0$ is the
Fermat cubic.  Let
\[
  g_0(\mu)={}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu^3\bigr),\qquad
  g_1(\mu)=\mu\,{}_2F_1\bigl(\tfrac23,\tfrac23;\tfrac43;\mu^3\bigr),
\]
and write $\vartheta g_i=\mu\,dg_i/d\mu$.  For a prime $p\ne3$ and $\mu_0\in\Q$ with
$0<|\mu_0|_p<1$ the four series converge at $\mu_0$, and the matrix
\[
  W(\mu_0)=\begin{pmatrix}g_0(\mu_0)&\vartheta g_0(\mu_0)\\ g_1(\mu_0)&\vartheta g_1(\mu_0)\end{pmatrix}
\]
lies in $\GL_2(\Qp)$; it is the matrix of the crystalline transport from the fibre $E_{\mu_0}$ to the
fibre $E_0$ in algebraic bases of their de Rham cohomology (Lemma~\ref{lem:22.14}).

\begin{introthm}\label{thm:F}
Let $p\ne3$ be a prime, and let $\mu_0\in\Q$ with $0<|\mu_0|_p<1$ be such that the elliptic
curve $E_{\mu_0}$ has no complex multiplication over $k_0$.  Put $W=W(\mu_0)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The polynomials $P\in k_0[w_{00},w_{01},w_{10},w_{11}]$ with $P(W)=0$ are the multiples of
  \[
    w_{00}w_{11}-w_{01}w_{10}-\frac{\mu_0}{1-\mu_0^3}.
  \]
  Equivalently, $\det W=\mu_0/(1-\mu_0^3)$, and every polynomial with coefficients in $k_0$ that
  vanishes at $W$ vanishes at $W\gamma$ for every $\gamma\in\SL_2(\Cp)$.
\item The three numbers $g_0(\mu_0)$, $g_1(\mu_0)$ and $\vartheta g_0(\mu_0)$ are algebraically
  independent over $k_0$.
\item Let $K_\Phi=k_0\bigl(\vartheta g_0(\mu_0)/g_0(\mu_0),\ \vartheta g_1(\mu_0)/g_1(\mu_0)\bigr)\subset\Cp$
  (the quotients are defined, since $g_0(\mu_0)g_1(\mu_0)\ne0$ by \textup{(2)}).
  Then $\trdeg_{k_0}K_\Phi=2$, and $g_0(\mu_0)$ is transcendental over $K_\Phi$.
\end{enumerate}
\end{introthm}

This is Theorem~\ref{thm:22.1}; it follows from Theorem~\ref{thm:13.2}, through the last sentence
of its part~(c), for the abelian surface $E_0\times E_{\mu_0}$.  The hypothesis on $E_{\mu_0}$ holds at $\mu_0=p/(p+1)$
(Proposition~\ref{prop:22.5}), and $|p/(p+1)|_p=p^{-1}$.  So for every prime $p\ne3$ the
numbers
\[
  {}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu_0^3\bigr),\qquad
  \mu_0\,{}_2F_1\bigl(\tfrac23,\tfrac23;\tfrac43;\mu_0^3\bigr),\qquad
  \Bigl(\mu\frac{d}{d\mu}\,{}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu^3\bigr)\Bigr)\Big|_{\mu=\mu_0},
  \qquad \mu_0=\frac p{p+1},
\]
are algebraically independent over $k_0$, by Theorem~\ref{thm:F}(2).  The ratio
$g_1(\mu_0)/g_0(\mu_0)$ is therefore transcendental and algebraically independent of $g_0(\mu_0)$ and
$\vartheta g_0(\mu_0)$, but not of the pair $(g_0(\mu_0),g_1(\mu_0))$, being their ratio
(Remark~\ref{rem:22.2}).

\subsubsection*{\texorpdfstring{$1$}{1}-motives over an elliptic curve}

Now let $E$ be an elliptic curve over $\Q$ without complex multiplication, with good supersingular
reduction $C$ at $p$, and let $P_1,\dots,P_r\in E(\Q)$, $r\ge1$, be independent modulo torsion.
Identify $E$ with its dual by the principal polarization $\lambda$.  Let $G$ be the extension of $E$ by
$\Gm^r$ whose $j$-th coordinate extension has class $\lambda(P_j)$, and let
$M=[u\colon\Z^r\to G]$ be a $1$-motive whose mark $u(e_i)$ lies over $P_i$.  Giving $u(e_i)$
amounts to giving points $R_{ij}$ in the fibres of the Poincar\'e biextension over
$(P_i,\lambda P_j)$.  We require the marks to be \emph{symmetric}, $R_{ji}$ being the image of
$R_{ij}$ under the canonical symmetry of the pulled-back biextension, and \emph{integral at
$p$}, that is, unit sections of the Poincar\'e torsor over $\Z_p$.  From these data come
three kinds of $p$-adic numbers, defined exactly in \S\ref{sec:40}: the frame $z$; the
coordinates $(q_i,t_i)$ of the $p$-adic logarithm of an algebraic lift of $P_i$ to the
universal vector extension of $E$, which are Coleman integrals of the first and second kind;
and the coordinates $g_{ij}$, $i\le j$, of the $p$-adic logarithms of the marks in the
Poincar\'e biextension, symmetrized by the de Rham pairing.  Changing the auxiliary
algebraic choices changes $z$ by an automorphism of $\A^{16}$ over $\Qbar$ that preserves $\Rep(\cB)$, and
$(q,t,g)$ by an invertible
polynomial map with algebraic coefficients that does not involve $z$
(Remark~\ref{rem:40.1}).  The logarithmic height of an algebraic number is its absolute
logarithmic Weil height.

\begin{introthm}\label{thm:G}
Let $p$ be any prime, let $E$ be an elliptic curve over $\Q$ without complex multiplication
with good supersingular reduction at $p$, and let $P_1,\dots,P_r\in E(\Q)$, $r\ge1$, be
independent modulo torsion.  Let $M$ be a $1$-motive as in the paragraph before the theorem for these
points, with symmetric marks integral at $p$.  Let
$z\in\Cp^{16}$, $q,t\in\Cp^r$ and $g=(g_{ij})_{i\le j}\in\Cp^{r(r+1)/2}$ be the numbers of
\S\textup{\ref{sec:40}}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\trdeg_{\Qbar}\Qbar(z,q_i,t_i,g_{ij}:1\le i\le r,\ i\le j\le r)=3+2r+r(r+1)/2$.
\item The ideal of all polynomials over $\Qbar$ in the variables of $(z,q,t,g)$ that vanish at
  this point is generated by the ideal of $\Rep(\cB)$ in the sixteen variables of $z$, that is,
  by the unit equation and the multiplication table of $b_1,\dots,b_4$.
\item Fix integers $D,e\ge1$.  There are constants $C_0,A_0>0$, not necessarily effective,
  such that
  \[
     -\log|P(z,q,t,g)|_p\le C_0\,(1+h)^{A_0}
  \]
  for every real $h\ge0$ and every polynomial $P$ over $\Qbar$ of degree at most $D$, with
  coefficients of degree at most $e$ over $\Q$ and logarithmic height at most $h$, that does
  not lie in the ideal of \textup{(b)}.
\end{enumerate}
\end{introthm}

The theorem makes no assertion for curves with complex multiplication or for curves over
number fields other than $\Q$.  The proof gives no effective value of $C_0$ or $A_0$.  The
constant $C_0$ depends on the constant of a lower bound for linear forms in periods, which
comes from a subspace theorem, and on the threshold of an exclusion theorem; the exponent is
$A_0=6bL_0^b/\eta$, where $b$ is the rank of a tensor lattice fixed by the degree, $\eta$ a
small exponent and $L_0$ an integer chosen large in terms of the exponents of the proof
(\S\ref{sec:47.7}).  The measure is a qualitative statement, not a usable numerical
bound.  No normalization of the marks is assumed beyond symmetry and integrality at $p$.

By (b), the ring generated by $q,t,g$ over $\Qbar(z)$ is a polynomial ring: the
$2r+r(r+1)/2$ numbers $q_i,t_i,g_{ij}$ are algebraically independent over $\Qbar(z)$, and in
particular over $\Qbar$.  For $r=0$ the $1$-motive is $E$ itself, and the statement is that of
Theorem~\ref{thm:B}, which treats $E$ over $\Qbar$.  For $r\ge1$ the upper bound in (a) is
immediate: $z$ lies on the three-dimensional variety $\Rep(\cB)$, and there are $2r+r(r+1)/2$ further
coordinates.  The content of the theorem is that there are no further relations, jointly between the
frame and the logarithms, and that the relations of $z$ are the only ones.

When the marks are also normalized at every other prime, the numbers $g_{ij}$ are, up to sign and an
explicit polynomial in $q$ and $t$, the values $h_c(P_i,P_j)$ of $p$-adic heights.  For $c\in\Cp$, $h_c$
is built from the Weierstrass sigma function and attached to the line spanned by the class of
$\eta+c\omega$ (\S\ref{sec:49.1}); it is defined on the points in the identity components at
every prime and in a small disc at $p$, and extended to $E(\Q)\otimes\Q$ by bilinearity.  For
$c\in\Q_p$ it is the height of Coleman and Gross for this complement of $H^0(E,\Omega^1)$ in
$H^1_\dR(E/\Q_p)$, and every complement arises for exactly one $c$ (Remark~\ref{rem:49.2}).

\begin{corollary}\label{cor:1.3}
In Theorem~\textup{\ref{thm:G}}, take the Weierstrass model of \S\textup{\ref{sec:40.2}} to
be a global minimal model, let $n$ be a multiple of the integer $n_0$ of
\S\textup{\ref{sec:49.1}}, apply the theorem to the points $nP_i$, and let the marks also
satisfy condition~\textup{(iii)} of \S\textup{\ref{sec:49.1}}: $R_{ij}$ generates over $\Z$
the fibre of $\Lambda(\mathcal L)$ on $\mathcal W\times_\Z\mathcal W$ at $(nP_i,nP_j)$.  Write $P_i$
for $nP_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $c\in\Cp$ and all $i,j$,
  \[
     h_c(P_i,P_j)=-g_{ij}-\tfrac12\,(q_it_j+q_jt_i)-c\,q_iq_j .
  \]
\item Let $c\in\Cp$ be algebraic over $\Qbar(z)$.  For every $s\ge1$ and every $A\in M_{s\times
  r}(\Q)$ of rank $s$, the matrix $A\,\mathbf h_c\,A^{t}$ is invertible, where $\mathbf
  h_c=(h_c(P_i,P_j))_{i,j}$.  So $h_c$ is nondegenerate on every nonzero subspace of the span of
  $P_1,\dots,P_r$ in $E(\Q)\otimes\Q$.
\item Let $c\in\Qbar$.  There is $C_1>0$ such that
  \[
     -\log|\det(A\,\mathbf h_c\,A^{t})|_p\le C_1\,(1+\log\|A\|)^{A_0}
  \]
  for every $s\le r$ and every $A\in M_{s\times r}(\Z)$ of rank $s$.  Here $\|A\|$ is the largest
  absolute value of an entry of $A$, and $A_0$ is the exponent of
  Theorem~\textup{\ref{thm:G}(c)} for the degree $2r$ and the coefficient degree $[\Q(c):\Q]$.
\end{enumerate}
\end{corollary}

Parts~(b) and~(c) concern only $h_c$, which does not involve the marks; condition~(iii) enters only
through~(a).  The values of $c$ allowed in (b) include every algebraic $c$.  They also include the
parameters of the lines that the frame defines: the line spanned by the image of $\omega$ under the
crystalline Frobenius, and the two eigenlines of the Frobenius (Remark~\ref{rem:49.3}).  If
$P_1,\dots,P_r$ is a basis of $E(\Q)$ modulo torsion, (b) with $s=1$ says that $h_c(P,P)\ne0$ for every
point $P\in E(\Q)$ of infinite order, for each such $c$.  Lemma~\ref{lem:49.1} itself holds at every prime
of good reduction, ordinary or supersingular; the corollary uses Theorem~\ref{thm:G}, and so it
concerns supersingular primes only.

\subsubsection*{Special homomorphisms between elliptic curves}

Let $E_1$ and $E_2$ be elliptic curves over $k_0$ without complex multiplication, not isogenous over
$k_0$, each with good reduction at the place determined by $k_0\hookrightarrow\Cp$, with special fibres
$C_1$ and $C_2$ over $\Fpbar$.  For $f\in\Hom(C_1,C_2)\otimes\Q$ the pull-back $f^*$ from
$H^1_\dR(E_2)\otimes\Cp$ to $H^1_\dR(E_1)\otimes\Cp$ through the comparisons of Berthelot and Ogus has a
matrix in algebraic de Rham bases, whose entries we call the \emph{readings} of $f$
(\S\ref{sec:24.1}).

\begin{introthm}\label{thm:H}
Let $p$ be any prime, let $E_1$, $E_2$, $C_1$, $C_2$ be as above, with $C_1$ and $C_2$ isogenous, and
let $f_1,\dots,f_d$ be a $\Q$-basis of $\Hom(C_1,C_2)\otimes\Q$, so that $d=2$ if the reduction is
ordinary and $d=4$ if it is supersingular.  The $4d$ readings of $f_1,\dots,f_d$, together with $1$,
span a $k_0$-space of dimension $9$, respectively $17$, and generate a field of transcendence degree
$5$, respectively $6$.  This holds at every prime $p$, including $p=2$, and for good models over fields
ramified above $p$.
\end{introthm}

This is Corollary~\ref{cor:24.2}(1).  It is a case of Theorem~\ref{thm:24.1}, which holds for
any finite list of special homomorphisms between the reductions of pairwise nonisogenous curves
$E_1,\dots,E_n$ without complex multiplication: the tuple of their readings is a generic point over
$k_0$ of an explicit irreducible variety, with a measure of algebraic independence, and its
transcendence degree and the dimension of its linear span are given by formulas in the graph of the
list.  Pairs as in Theorem~\ref{thm:H} exist above every elliptic curve over $\Fpbar$
(Proposition~\ref{prop:24.19}).  Section~\ref{sec:25} computes the homogeneous space of
Ancona and Fr\u{a}\c{t}il\u{a} for an arbitrary product of elliptic curves and shows, by an argument
that does not use the exclusion theorem, that a nonzero special homomorphism between the supersingular
reductions of two curves without complex multiplication that are not isogenous over $k_0$ never has an
algebraic matrix.

\subsubsection*{Abelian varieties with complex multiplication, and Morita's gamma function}

\begin{introthm}\label{thm:I}
Let $A$ be an abelian variety over $k_0$ with complex multiplication, with a commutative semisimple CM
algebra of dimension $2\dim A$ acting on $H^1(A)$.  Let $K$ be a finite Galois CM field splitting that
algebra and containing the normal closures of its CM fields, and let $c\in\Gal(K/\Q)$ be complex
conjugation.  Suppose that at the chosen place above $p$ there is a decomposition-group element $s$
which reverses all the CM types of $A$, that is, $s\Phi=c\Phi$ with the same $s$ for all constituents.
Choose a finite Galois $p$-adic field of good reduction over which the special endomorphisms are
defined, and let $P_p(A)$ be the field generated over $k_0$ by the matrix entries of the endomorphisms
of the reduction of $A$ over $\Fpbar$ transported by the comparison of Berthelot and Ogus to
$H^1_\dR(A)$ and expressed in a $k_0$-basis.  Then
\[
  \trdeg_{k_0}P_p(A)=\dim\MT(A)-1.
\]
\end{introthm}

This is Theorem~\ref{thm:27.1}.  If a power of the Frobenius of an unramified $K$ is $c$, one can take
$s=c$, which is the setting of \cite[Theorem~5]{Bak26c}.  The same part treats Morita's $p$-adic gamma
function $\Gamma_p$.  For every $N\ge3$ prime to $p$ it determines the ideal of all polynomial relations over
$k_0$ among the values $\Gamma_p(j/N)$, $1\le j<N$: it is generated by the relations coming from reflection,
multiplication and the orbits of multiplication by $p$, after saturation (Theorem~\ref{thm:31.1}(5)
and~(6)).  When $p^a\equiv-1\pmod N$ for some $a>0$ this description is part of
Theorem~\ref{thm:27.2}(d), and parts (a)--(c) of that theorem, the transcendence degree $\varphi(N)/2$ and
the transcendence of each value at $j/N\not\equiv0,1/2$, follow from the rank formula of
\cite[Theorem~2]{Bak26c}.  For every $N\ge3$ prime to $p$ it bounds the transcendence
degree of every sublist of these values from both sides (Theorem~\ref{thm:27.3}), and
Section~\ref{sec:31} shows that the upper bound is always attained: the transcendence degree of every
sublist equals the rank of the corresponding columns of an explicit integer matrix
(Theorem~\ref{thm:31.1}(2) and Remark~\ref{rem:31.4}).
If $p\equiv11\pmod{12}$, then $\Gamma_p(1/3)$ and $\Gamma_p(1/4)$ are
algebraically independent (Theorem~\ref{thm:27.4}).  With the $p$-adic Schanuel inequality of
OpenAI \cite[Theorem~A]{OAI26a}, for $g$ one or both of $\Gamma_p(1/3)$ (with $p\equiv2\pmod3$) and
$\Gamma_p(1/4)$ (with $p\equiv3\pmod4$), $d$ the number of values in $g$, and algebraic numbers
$a_1,\dots,a_m$ that are units at the place above $p$, in each of four explicit families, the field
generated over $\Q$ by $g$ and the $\log_pa_i$ has transcendence degree $d+b$, where $b$ is the
dimension of the $\Q$-span of the $\log_pa_i$ (Theorem~\ref{thm:27.6}); a companion statement
holds for exponentials (Theorem~\ref{thm:27.5}).

Apart from Section~\ref{sec:31}, Part~\ref{part:VII} reproduces Sections~2--4 and~6--8 of the author's
preprint \cite{Bak26a}
(Version~1.1), with one change of substance: the $p$-adic Schanuel inequality, which that version
assumed as a hypothesis for its Theorems~6 and~7, is now the theorem of OpenAI
\cite[Theorem~A]{OAI26a}, so Theorems~\ref{thm:27.5} and~\ref{thm:27.6} are stated without
it.  The result of \cite{Bak26a} on the projective crystalline comparison of a curve without complex
multiplication, and its statement on quadratic subfields, are contained in Theorem~\ref{thm:B}(a)
and~(c) and are not reproduced.  The cubic and quartic inert cases $\Gamma_p(1/3)$ and $\Gamma_p(1/4)$,
which are \cite[Theorem~1]{Bak26c}, are contained in Corollary~\ref{cor:9.16}
(Remark~\ref{rem:9.17}), by another route.

\subsubsection*{Tate curves}

Let $E$ be an elliptic curve over $k_0$ whose $j$-invariant is not integral at the place above $p$,
with a model $y^2=4x^3-g_2x-g_3$ over $k_0$.  Let $q$ be its Tate parameter, the unique $q\in\Cp$ with
$0<|q|_p<1$ and $j(q)=j(E)$, let $E_2,E_4,E_6$ be the normalized Eisenstein series, and let
$\Omega\in\Cp$ satisfy $\Omega^4g_2=E_4(q)/12$ and $\Omega^6g_3=-E_6(q)/216$, which determines $\Omega$
up to sign (\S\ref{sec:52.1}).  In Theorem~\ref{thm:J}, $E_2(q_i)$ is the Eisenstein series at
$q_i$, not the curve $E_2$.

\begin{introthm}\label{thm:J}
Let $E_1,\dots,E_n$ be elliptic curves over $k_0$, pairwise nonisogenous over $k_0$, whose
$j$-invariants are not integral at the place above $p$, with models, Tate parameters $q_i$ and
scalings $\Omega_i$ as above.  Then the $3n$ numbers
\[
  \Omega_i,\quad E_2(q_i),\quad \log_pq_i\qquad(1\le i\le n)
\]
are algebraically independent over $k_0$.
\end{introthm}

This is the case of Theorem~\ref{thm:52.1} with no points and no units.  That theorem adds, for each
curve, the two coordinates of the $p$-adic logarithms of lifts to the universal vector extension of
points independent modulo torsion, and the $p$-adic logarithms of algebraic numbers that are units at
the place above $p$ and multiplicatively independent modulo roots of unity, and gives a measure of
algebraic independence.  Its proof rests on an exclusion theorem for multiplicative grids
(Theorem~\ref{thm:53.6}).  For one curve, the algebraic independence of $\Omega_1$ and $E_2(q_1)$ is
equivalent to that of $E_2(q_1)$ and $\Delta(q_1)$, which is due to Bertrand \cite{Ber78,Ber79}
(Remark~\ref{rem:52.3}).  The same part proves, for the Lubin--Tate logarithm $L_{p,h}$ attached to
$pX+X^{p^h}$, that a nonzero polynomial with integer coefficients of bounded degree does not vanish at
$p^{Q-1}$ and the values $L_{p,h}(p^{a_1}),\dots,L_{p,h}(p^{a_b})$, $Q=p^h$, when its coefficients are
smaller than $p^{Q-C(h+1)}$ and $Q$ is larger than a constant computed from the degree and the $a_i$
(Theorem~\ref{thm:57.1}).

\subsubsection*{The Dwork pencil}

For $\psi\in\Qbar$ with $\psi^5\ne1$ let $X_\psi$ be the quintic threefold
$\sum_{j=1}^5X_j^5=5\psi X_1X_2X_3X_4X_5$ in $\mathbf P^4$, and let $V_\psi$ be the part of $H^3(X_\psi)$
invariant under the group of diagonal automorphisms $X_j\mapsto\xi_jX_j$ with $\xi_j\in\mu_5$ and
$\prod_j\xi_j=1$; it is a Hodge structure of rank four with Hodge numbers $(1,1,1,1)$
(\S\ref{sec:76.2}).  Put $\psi_{11,i}=(11/12)^{11^i}$ for $i\ge0$.

\begin{introthm}\label{thm:K}
For every finite set $I$ of nonnegative integers:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\MT(V_{\psi_{11,i}})=\GSp(V_{\psi_{11,i}})$ for each $i$;
\item $\MT\bigl(\bigoplus_{i\in I}V_{\psi_{11,i}}\bigr)^{\rm der}=
  \prod_{i\in I}\Sp(V_{\psi_{11,i}})$;
\item $\MT\bigl(V_0\oplus\bigoplus_{i\in I}V_{\psi_{11,i}}\bigr)^{\rm der}=
  \{1\}\times\prod_{i\in I}\Sp(V_{\psi_{11,i}})$.
\end{enumerate}
\end{introthm}

This is Theorem~\ref{thm:77.6}; its proof uses Theorem~B of the preprint \cite{Fu26}, deposited by
Y.~Fu, for $\ell=2$, the case that rests on the $2$-adic Mumford--Tate theorem of OpenAI
\cite[Theorem~15.3]{ZP}.  At $p=11$ the transports $M_i$ from the Fermat fibre to the fibres at
$\psi_{11,i}$, in algebraic bases, satisfy, for every polynomial $P$ of degree at most $d$ in $r$ of
them that does not vanish identically on $\Sp_4^r$, $P(M_{n_1},\dots,M_{n_r})\ne0$ and an upper bound for
its valuation, normalized by that of the coefficients of $P$, with constants
computable from $r$ and $d$ and uniform in the points, for points beyond a threshold that depends on
the height of the polynomial and the degree of its field of coefficients
(Theorem~\ref{thm:79.5}).  The same part computes the
Mumford--Tate groups of the fibres at the points $p/(p+1)$, compares the filtered Frobenius modules of
the fibres over the whole residue disc of the Fermat point at primes $p\equiv1\pmod5$, and proves
lower bounds for polynomials in the values of the transport at $p/(p+1)$ for $p$ large; the fibres at
$p/(p+1)$, $p\ne5$ a prime, are not of abelian type (Proposition~\ref{prop:77.4}(3)).

\subsection{Further results}
\label{sec:1.4}

\emph{The unit-root line as the prime varies} (Part~\ref{part:IV}).  Let $E$ be an elliptic curve
over $\Q$ with a model $y^2=x^3+ax+b$, $a,b\in\Z$, and let $L_c\subset H^1_\dR(E/\Q)$ be the line of the
class of $\eta-c\,\omega$, $c\in\Q$, where $\omega=dx/2y$ and $\eta=x\,\omega$ (a normalization local to
Part~\ref{part:IV}).  The primes $p\ge5$ of good
ordinary reduction at which the unit-root line of crystalline Frobenius is $L_c\otimes\Q_p$ form a set
of lower natural density at most $1/2$ among all primes; if $E$ has no complex multiplication, the
ordinary primes at which the unit-root line is not $L_c\otimes\Q_p$ have upper natural density at least
$1/2$ and lower logarithmic density at least $1/6$ (Theorem~\ref{thm:12.8}).  The proof is an
auxiliary-function argument for one power series with rational coefficients
(Theorem~\ref{thm:12.2}); in terms of Katz's $p$-adic Eisenstein series of weight two,
Theorem~\ref{thm:12.8}(b) says that, for $E$ without complex multiplication and every $r\in\Q$, the
ordinary primes with $E_{2,p}(E,\omega)\ne r$ have these densities (Remark~\ref{rem:12.9}).  For a curve with complex
multiplication one rational line is the unit-root line at every good prime $p\ge5$ that splits in the
field of complex multiplication, and the bound $1/2$ is attained (Proposition~\ref{prop:12.11}).  For a curve
without complex multiplication, Theorem~\ref{thm:37.1} of Part~\ref{part:VIII}, proved by Hecke packets, gives
more: at every prime $p\ge5$ at which the model has good ordinary reduction, the unit-root line is not defined
over $\Qbar$, so it is not $L_c\otimes\Q_p$ for any $c\in\Q$ (Remark~\ref{rem:12.12}).  The same argument
gives, for every elliptic curve over $k_0$ without complex multiplication, that neither Frobenius
eigenline is algebraic at any prime, $p=2$ and $p=3$ included, at which the curve has potentially good
ordinary reduction, and that for $p\ge5$ the value $E_{2,p}(E,\omega)$ at a nonzero differential of the
first kind defined over $k_0$ is transcendental (\hyperref[lab:37.3]{the corollary on Katz's Eisenstein series} in \S\ref{sec:37.3}).  Consequently, for
$p\ge5$, every zero of $E_{2,p}$ on ordinary curves over $\Cp$ whose $j$-invariant is neither $0$ nor
$1728$ has transcendental $j$-invariant.

\emph{Mixed Tate motives over $\Z$} (Part~\ref{part:XI}).  In weight eight we determine the ring of
algebraic comparison data of a crystalline block with graded pieces of weights $8$, $5$ and $0$, and
show that a $\Q_p$-algebra automorphism of that ring which commutes with the Galois action and agrees
with the Frobenius on all generators but one differs from the Frobenius by one coefficient in $\Q_p$
times a fixed element; when the two consecutive extensions of the block do not split, every value of
that coefficient occurs, with the same Galois representation, comparison and filtration
(Theorem~\ref{thm:60.4}).  Building on Jarossay's description of the $p$-adic multiple zeta
values by multiple harmonic sums, and under the hypotheses stated there, we show that in the
corresponding one-parameter family of models of the Frobenius of the de Rham fundamental group of
$\mathbf P^1\smallsetminus\{0,1,\infty\}$ the identity attached to one harmonic sum of weight seven holds
modulo $p^R$ exactly for the models whose parameter has valuation at least $R$
(Theorem~\ref{thm:62.7}(iv)), so that harmonic sums fix the free coefficient to any prescribed
precision within that family; a boundedness condition on the Taylor coefficients of one comparison fixes
it as well, under the hypothesis stated there (Theorem~\ref{thm:63.3}).  The second half of the part constructs, for an odd integer
$N\ge3$ and over a field of characteristic $0$ that contains the $N$-th roots of unity and $N$-th roots of
the differences of the punctures, the class-two tower of the line with several punctures, whose Galois group is generated by inertia elements of order
$N$ and which, over an algebraically closed field of constants, is the maximal extension unramified
outside the punctures and infinity whose group has class at most two and exponent dividing $N$
(Theorem~\ref{thm:65.2}); it gives the regular frames of the tower, an explicit splitting radius
for nilpotent covers of a punctured disc (Theorem~\ref{thm:66.2}), and the Galois action on a fibre
at a cyclotomic point.  For two punctures the tower is known: for $N$ prime it is related to the
extension of Hirano and Morishita \cite[Theorem~2.1.4]{HM19}, and over $\C$, for every odd $N$, it is the
Heisenberg covering of the Fermat curve of Banerjee and Merel \cite[Theorem~1]{BM25}
(Remark~\ref{rem:65.3}).  The maximality for every number of punctures is a consequence
of \cite[Exp.~XIII, Corollaire~2.12]{SGA1}; the degree-one Kummer characters at a general base point are
those of Wojtkowiak \cite[17.10, 17.12]{Woj09}; and that such covers become, over a smaller disc, disjoint
unions of covers of Kummer type is known \cite[Introduction, \S0.3]{Ram03}, the threshold exponent for
cyclic covers of prime order occurring in the work of Obus and Wewers \cite{OW16}
(Remark~\ref{rem:66.5}).

\emph{Iterated extensions of an elliptic curve} (Part~\ref{part:IX}).  For an elliptic curve
$E$, a point $T$ of order two and a point $P$ of infinite order, the unipotent path torsor of
$E\smallsetminus\{0\}$ from $T$ to $P$, truncated at level three, has a unipotent group whose part that
depends on $P$ is the free nilpotent group of class three on the first homology of $E$, of dimension five
(Theorem~\ref{thm:50.10}); the
five Coleman functions of length at most three are algebraically independent over the function field
of $E$ over $\Cp$ on every residue disc not containing $0$, for $p$ odd and $E$ over $k_0$ with good
reduction at the place determined by $k_0\hookrightarrow\Cp$ (Theorem~\ref{thm:51.6});
and at a rational point of infinite order, whose reduction is not the origin, of an elliptic curve over
$\Q$ without complex multiplication with good supersingular reduction at an odd prime $p$, the frame and
the five Coleman values generate
a field of transcendence degree at least five and at most eight (Proposition~\ref{prop:51.14}),
the lower bound coming from Theorem~\ref{thm:G}.

\emph{Ordinary discs of Calabi--Yau type} (Part~\ref{part:XIII}).  For variations of Hodge structure
of rank four with Hodge numbers $(1,1,1,1)$ on a residue disc of ordinary reduction at an odd prime, we
give a normal form of the period map in the slope frame of the Frobenius, and determine the points at
which a given endomorphism that is diagonal in that frame preserves the Hodge filtration and the period
functions for which some Frobenius lift of the disc preserves it
(\S\S\ref{sec:81.2}--\ref{sec:81.5}).  On the base
of the quintic family, the only irreducible algebraic correspondence that respects the period map is
the diagonal (Theorem~\ref{thm:81.19}); by Dwork's theorem on the convergence of solutions on good
residue discs, for every prime $p\ne5$ no Frobenius lift of a good residue disc that multiplies a ratio
of solutions, or of Wronskians, by a constant is algebraic (Theorem~\ref{thm:81.44}), and for odd
$p\ne5$ the same holds for the two period functions of the normal form on admissible discs
(Corollary~\ref{cor:81.45}).  For a newform $f$ of weight $k\ge2$ with rational coefficients, at an
ordinary prime, the position of the unit-root line in a rational de~Rham frame is the limit of the
ratios $a_{p^r}(f')/a_{p^r}(f)$ of the Fourier coefficients of a weakly holomorphic form $f'$ and of
$f$, under the inputs stated there (Theorem~\ref{thm:82.9}); for the newform
$14.4.\mathrm a.\mathrm a$, granted (C1), and (C2) and (C3) at $p$ (\S\ref{sec:82.2}), the
Hodge line is not stable under Frobenius at each prime $p$ with $11\le p\le101$, with a computer-assisted step
(Corollary~\ref{cor:82.16}).  For algebraic $\varpi$ the values of
the series $\sum_{n\ge0}\varpi^{-n}X^{p^n}$ at nonzero algebraic points of the open unit disc are
transcendental, a case of a theorem of Corvaja and Zannier \cite[Corollary~5]{CZ02}
(Theorem~\ref{thm:83.1}).  On the residue disc of the Fermat point of the Dwork pencil at a prime
$p\equiv1\pmod5$, the field
generated by the horizontal transport at an algebraic point $x$ is, under the conditions of
Proposition~\ref{prop:83.10} and up to an extension of degree at most $2$, generated over the field of
the Frobenius eigenlines by two values $\lambda_1(x)$, $\lambda_2(x)$ of power series with rational
coefficients, and under a congruence of Dwork type for $\lambda_i$ the number $\lambda_i(x)$ is the value
of the series $\sum_{n\ge0}\varpi_i^{-n}X^{p^n}$, for an explicit algebraic $\varpi_i$, at a nonzero point
of the open unit disc, so that $\lambda_i(x)$ and that point are not both algebraic
(Corollary~\ref{cor:83.15}).

\emph{Sums of motives} (\S\ref{sec:74}).  For a direct sum of motives we compute the dimension of
the homogeneous space of the sum in terms of those of the summands, and prove an exchange theorem for
families of algebraically closed fields with a modular rank function (Theorem~\ref{thm:74.7}).
For an elliptic curve $E$ over $k_0$ with potentially good reduction and an element $\sigma$ of the
decomposition group with $E^\sigma$ not isogenous to $E$, under the genericity hypothesis
$(\mathrm{Gen})_{E\times E^\sigma}$ of \S\ref{sec:75.1}, every element of $\Cp$ that is fixed by
$\sigma$ and not algebraic is transcendental over the field of the crystalline readings of $E$; in
particular, for supersingular reduction, these readings and the $p$-adic zeta value $\zeta_p(3)$ of
Coleman and Furusho (\S\ref{sec:74.2}), which is transcendental by Davidson's theorem
(\S\ref{sec:2.7}; proved under the comparison results listed there), generate a field of transcendence degree $4$ (Theorem~\ref{thm:75.11}).

\emph{Second routes} (Part~\ref{part:VIII}).  This part gives five further arguments about the
crystalline comparison of elliptic curves and abelian varieties with good reduction; each section states
at its head which statement of the paper contains it and what the section adds.
Section~\ref{sec:35} computes the crystalline action of a homomorphism between the special
fibres of two elliptic schemes over the ring of integers of an arbitrary finite extension of $\Q_p$, $p=2$
included, in the integral de Rham frames of the two schemes.  For an elliptic curve without complex
multiplication at a supersingular prime, any prime $p$, a projective splitting matrix $g$ of the frame
satisfies $-\log|\ell(g)|_p\le c_1h^3$ for every nonzero linear form $\ell$ over a fixed number field with
house at most $H$, $h=1+\log H$, and a pair of coprime forms of bounded degree cannot both have size below
$\exp(-c_2h^5)$ (Theorem~\ref{thm:36.1}); the lower bound $2$ for the transcendence degree that this gives
is contained in Theorem~\ref{thm:B}(a), and what the argument adds are the exponents and a proof that
uses neither the exclusion theorem nor the complex inputs of \S\S\ref{sec:2.2}--\ref{sec:2.5}.  For
every elliptic curve $E$ with good reduction at the place determined by $k_0\hookrightarrow\Cp$, over a
local field of any ramification index, ordinary or supersingular, with or without complex multiplication,
an element of the endomorphism algebra of the reduction that is not rational has an algebraic eigenline
in an algebraic de Rham basis if and only if it is the specialization of an element of $\End^0(E)$
(Theorem~\ref{thm:37.1}).  For elliptic curves $E$ and $F$ with good unramified supersingular reductions
$E_0$ and $F_0$, an element of $\Hom^0(E_0,F_0)$ acts, in algebraic de Rham bases, by a matrix with algebraic
entries if and only if it is the specialization of an element of $\Hom^0(E,F)$ (Theorem~\ref{thm:38.3}), and
on products of
powers of such curves a rational algebraic cycle class on the special fibre whose complete vector of
coordinates is algebraic is the specialization of a rational algebraic cycle class in characteristic zero
(Theorem~\ref{thm:38.6}).  For an abelian variety with complex multiplication with good reduction after a
finite extension, under the hypotheses (H1)--(H4) of \S\ref{sec:39.1} (rational Hodge classes on
its powers are algebraic; specialization of cycles is compatible with the realizations; a complex orbit
test; a subspace theorem for curve periods), the readings of a rational basis of its special algebra are
generic over $k_0$ on an explicit torus orbit, with a measure (Theorem~\ref{thm:39.2}), and the
corresponding statements hold for an enlarged product under further stated inputs
(Theorem~\ref{thm:39.3}); the unconditional statement for abelian varieties is Theorem~\ref{thm:A}.

\subsection{The method}
\label{sec:1.5}

We first describe the proof of Theorem~\ref{thm:B}, which is the model for the proofs of
Theorems~\ref{thm:A}, \ref{thm:G} and~\ref{thm:J}.
The proof follows the method of Fan and Wan \cite{FW26}, who treat primes of good
ordinary reduction, and it uses their construction at almost every step.  We describe the
argument and then list exactly what differs.

Suppose a polynomial relation $P_0(z)$ is very small $p$-adically.  We choose seven
elements of $\cB$, namely $1$ and $1\pm pV$ for $V=I,J,IJ$ in a standard basis $1,I,J,IJ$,
each of degree prime to $p$.  Each lifts to an isogeny $\phi_j\colon E_j\to E$ from a curve
$E_j$ with the same reduction $C$.  The crystalline transports from $E$ to the $E_j$ are
the matrices of these seven elements in the de Rham basis, up to the fixed algebraic
derivatives of the $\phi_j$; so the relation $P_0$ becomes an approximate algebraic
relation among the transports.  At an auxiliary prime $\ell$ we then compare a grid of
$\ell$-power torsion points of $E$, seen through the complex periods of $E$, with the
matched torsion of the curves $E_j$, seen through the crystalline transport at the
supersingular place.  The comparison is an exclusion theorem
(Theorem~\ref{thm:3.1}): a conditioned complex basis, an accurate polynomial at the
finite place and a rational receiving space of large index cannot coexist.  Its proof
builds one algebraic tensor that reproduces a product of shared indices at the complex
place and compresses at every other embedding, and derives a contradiction from the
two-error inequality of \cite{ATG}.  The seven isogenies are chosen so that their
conjugation average is the trace projection onto scalars (equation~\eqref{eq:5.1}), and
this forces the index of the receiving space to be at least $\ell$ at every pair of
embeddings, with a single congruence.

The following steps are those of \cite{FW26}, and we follow their text closely: the
division-point grid and the shape of the exclusion statement
\cite[Propositions~3.6--3.7]{FW26}; the polynomial approximation of character jets through
a finite projection and a trace form \cite[Lemma~19.4]{FW26}; the transport of torsion
jets between two lifts along a path, with the truncation operator and its tail estimate
\cite[\S7 and \S19.3]{FW26}; the common right correction of an array of polynomials
\cite[Lemmas~5.4, 19.2--19.3]{FW26}; the complete shifts and frequency localization
\cite[Lemma~4.2, Proposition~3.4 and \S19.5]{FW26}; the single algebraic chain tensor
\cite[Proposition~3.4(1)]{FW26}, after \cite[\S\S7--9]{LGK}; exact interpolation after
taking a tensor power \cite[Proposition~3.6 and \S19.5]{FW26}, \cite[Proposition~4.3]{LGK};
compression at one interpolation node \cite[Proposition~3.4(2)]{FW26}; and the trace,
rounding and placement argument with \cite[Theorem~1.1]{ATG}
\cite[Proposition~3.3, Lemma~3.2 and Appendix~A]{FW26}, \cite[\S\S4--6]{LGK}.

The changes are these.  First, the index of the receiving space comes from one auxiliary
prime $\ell$ and is required only for the actual receiving space, where Fan and Wan
assemble an index from many primes for every rational subspace; the index is a fixed
positive power of the grid size, and the scales are rebalanced to pay for it.  Second, the
receiving space moves with the test and has a basis of size at most $\ell^\delta$, where the exponent $\delta$
and, below, the scale $m$ are those of \S\ref{sec:3.2}.  Third,
the test tensor moves and is matched only to precision $2^{-m^2}$, which is what yields a
measure.  Fourth, Fan and Wan already identify the transport with the crystalline
comparison, through the convergent isocrystal \cite[\S19.3]{FW26}, and they bound it by a
Serre--Tate frame at an ordinary prime; what changes here is the bound.  It is obtained on a
whole residue disc from the comparison of Berthelot and Ogus, applied to the family over the
disc (Lemma~\ref{lem:4.1}), so any good reduction is allowed, with arbitrary central lifts.
The complex side differs as
well: Fan and Wan obtain the conditioning of the complex basis from a Galois argument,
while we use the period orbit bound and the subspace theorem.  Their method also reaches
logarithms of rational points; ours uses torsion only and does not.

The proof of Theorem~\ref{thm:B} uses three results of OpenAI, from recent preprints and
a Lean source, which we state exactly in \S\ref{sec:2} and use as stated: a two-error inequality for
planar spectral functionals of tensors \cite[Theorem~1.1]{ATG}, a period orbit bound
\cite[Theorem~7.3]{MON}, which with Serre's open image theorem \cite{Ser72} gives the
algebraic independence of the four complex periods of $E$, and a subspace theorem for
integer vectors and curve periods, stated as a Lean theorem \cite{CPS}.  The second is used
only for the complex period matrix of $E$, at one point of the argument
(\S\ref{sec:5.5}).

The proof of Theorem~\ref{thm:3.1} occupies Part~\ref{part:XIV}.  Its third section opens with
an interface (\S\ref{sec:86.0}), which lists as hypotheses the data that its last two sections
use, and states their conclusion as one proposition (Proposition~\ref{prop:86.1}).  The exclusion
theorem for marked registers of Part~\ref{part:IX} applies that proposition to the data of the
enlarged packet of a $1$-motive.

\emph{Abelian varieties.}  The proof of Theorem~\ref{thm:A} applies the exclusion theorem to pairs
built from isogenies of an enlarged abelian variety, as the proof of Theorem~\ref{thm:B} does for
$E$.  It uses the theorem of OpenAI on periods \cite[Theorem~7.3]{MON} and the subspace theorem for
curve periods \cite{CPS}, the theorems of OpenAI on the Mumford--Tate conjecture
\cite[Theorem~1.1]{MT} and on the rationality of Hodge classes \cite{MR} with its input on Hodge
classes on abelian varieties with complex multiplication \cite[Theorem~1.1]{CMH}, the criterion of
Milne for good theories of rational Tate classes \cite[Theorem~3.2]{MilneRT}, and a lemma on algebraic
classes on the powers of the reduction (Lemma~\ref{lem:15.19}).  Theorems~\ref{thm:F}
and~\ref{thm:H} are applications of the exclusion theorem to products of elliptic curves,
Theorem~\ref{thm:F} through Theorem~\ref{thm:13.2}(c).

\emph{$1$-motives and Tate curves.}  For Theorem~\ref{thm:G} the weight $-2$ block of the
Poincar\'e torus carries the multiplier $\det$ under every isogeny, while the middle block carries the
action of the arrow, and a linear average of conjugations no longer separates them.  We therefore
adjoin an elliptic curve $E'$ with complex multiplication by a field $K'$ in which $p$ is inert, and
duplicate the whole packet; polarized prime-to-$p$ isogenies of the principally polarized abelian
fourfold $(E\times E')^2$, together with maps between the two copies, then select the CM value of $E'$
on the middle block (Lemma~\ref{lem:45.1}), and the marked registers change the exclusion theorem
(\S\ref{sec:46}).  For Theorem~\ref{thm:J} the torsion grid is replaced by a grid on the Tate
parametrization, with an exclusion theorem for multiplicative grids (Theorem~\ref{thm:53.6}).

\emph{Complex multiplication.}  The first proof of Theorem~\ref{thm:D} and the proof of
Theorem~\ref{thm:E} rest on \cite[Theorem~2]{Bak26b}, a lower bound for the transcendence degree
of the coefficients of special endomorphisms of abelian varieties with complex multiplication, which
assumes no condition on the ramification of $p$; the second proof of Theorem~\ref{thm:D} is the
proof of Theorem~\ref{thm:B} with $\GL_2$ replaced by the torus of the complex multiplication.
Theorem~\ref{thm:I} and the results on $\Gamma_p$ use results of the earlier paper \cite{Bak26c},
which are cited, among them \cite[Theorem~4.2]{Bak26c}.

\emph{Frobenius eigenlines.}  Theorem~\ref{thm:37.1} is proved by Hecke packets: an algebraic eigenline of an
endomorphism of the reduction that does not lift is moved along the isogenies given by products of elements of
prime norm congruent to $1$, and an auxiliary polynomial that vanishes to high order at the resulting points gives
an upper and a lower bound that are incompatible (\S\ref{sec:37.3}); \S\ref{sec:37.4}
gives a second proof, with a packet of principal ideals and Minkowski's theorem.  Theorem~\ref{thm:37.1} and
\hyperref[lab:37.3]{the corollary on Katz's Eisenstein series} in \S\ref{sec:37.3} use neither the exclusion theorem nor the results of OpenAI.

\subsection{Related work}
\label{sec:1.6}

Ancona and Fr\u{a}\c{t}il\u{a} \cite{AF25} placed Andr\'e's $p$-adic periods in a
Tannakian framework, proved the upper bound for the transcendence degree and formulated
the conjecture that Theorem~\ref{thm:C} proves for $\langle h^1(E)\rangle$.  They also
prove that, for a non-CM curve over a quadratic field with supersingular reduction at an
inert prime, some special endomorphism acts on de Rham cohomology through a matrix that is
not rational over that field \cite[Proposition~3.5]{AF25}.
Ancona and Fr\u{a}\c{t}il\u{a} state, after \cite[I.4.6.4]{And03}, that for an elliptic curve
with complex multiplication by $\Q(\sqrt{-3})$ and $p=3$ all $p$-adic periods of
$\End(h^1(E))$ are algebraic \cite[Example~7.1]{AF25}.  In
Section~\ref{sec:8} we show that this is not the case: these periods generate an algebra of
transcendence degree one (Theorem~\ref{thm:8.3} and Corollary~\ref{cor:8.4}).  We also show
that, in the computation behind the example, the value stated for $n=1$ contradicts the
formulas from which it is derived (Proposition~\ref{prop:8.1}).  Ancona, Fr\u{a}\c{t}il\u{a} and Vezzani
\cite{AFV25} use the matrix of the comparison between de Rham and crystalline cohomology over a field
ramified above $p$, which they call ramified periods, as an obstruction to the descent of varieties to a
smaller number field.
In Theorem~\ref{thm:B} the absence of CM enters through the complex period input of
\S\ref{sec:2}.

At a prime of good ordinary reduction, Fan and Wan \cite[Corollary~10.2]{FW26} state, for
$E$ over $\Q$ with points $P_1,\dots,P_r$ independent modulo torsion, $r\ge1$, the
algebraic independence of the $p$-adic logarithms, the coordinates of the Poincar\'e
extension, and, without CM, the unit-root coordinate.
Mohajer \cite{Moh26} determines the local transcendence degree over $\overline{\Q}_p$ of
the full de Rham period matrix of an elliptic curve over a $p$-adic field, which is a
different object, and formulates a crystalline prediction in the ordinary case
\cite[Theorem~4.2 and Conjecture~10.9]{Moh26}.

Howe \cite{How18} shows that a one-dimensional $p$-divisible group over the ring of integers of a
complete algebraically closed extension of $\Q_p$ has complex multiplication exactly when it can be
defined over a complete discretely valued subfield containing its Hodge--Tate period ratios, and
Howe and Klevdal \cite{HK26} characterize basic admissible pairs with complex multiplication by the
transcendence of their $p$-adic periods.  Papas \cite{Pap25} uses de Rham--Betti and de
Rham--crystalline period matrices to construct algebraic relations among values of G-functions at
CM points.  These results concern other comparison periods, curves with complex multiplication, or
transcendence over local fields.  The
entries of $z$ lie in a finite extension of $\Q_p$, since the comparison of Berthelot and Ogus for a
model of $E$ is defined over a finite extension of $\Q_p$, the algebraic de Rham basis is defined over
a number field, and the endomorphisms of $C$ are defined over a finite field; Theorem~\ref{thm:B} concerns their transcendence over $\Qbar$.
Stefansson \cite[Proposed theorem~1 and abstract]{Ste26} states, for $E$ over $\Q$ with rational
points independent modulo torsion and a good prime $p\ge5$, or $p=3$ with $3\mid a_3(E)$, ordinary
or supersingular, the algebraic independence of first- and second-kind $p$-adic elliptic
logarithms and Bernardi height entries; it adapts the construction of Fan and Wan and
contains no entries of the crystalline frame.
At ordinary primes $p\ge5$, Sebbar and Besrour show, conditionally on \cite[Conjecture~8.3]{AF25}
for $\End(h^1(E))$, that Katz's $p$-adic Eisenstein series $E_2$ does not vanish at algebraic pairs
$(E,\omega)$ with $E$ without complex multiplication \cite[Proposition~8.12]{SB26}, and they ask
whether it can vanish at such a pair \cite[Question~8.13]{SB26}.  Mohajer shows, under his crystalline
period prediction \cite[Conjecture~10.9]{Moh26}, that the value $E_{2,p}(E,\omega)$ is transcendental
and that the coordinates of the two Frobenius eigenlines are algebraically independent
\cite[Proposition~10.10]{Moh26}, and he asks whether the $j$-invariant of the zero of $E_{2,11}$
without complex multiplication is algebraic \cite[Question~10.11]{Moh26}.
\hyperref[lab:37.3]{The corollary on Katz's Eisenstein series} in \S\ref{sec:37.3} shows that $E_{2,p}(E,\omega)$ is transcendental for every elliptic curve
over $k_0$ without complex multiplication, every nonzero differential $\omega$ defined over $k_0$ and
every prime $p\ge5$ of good ordinary reduction, which answers both questions; for $E$ over $\Q$ with
a rational point of infinite order this transcendence is part of the statement of Fan and Wan quoted
above \cite[Corollary~10.2]{FW26}.  The algebraic independence of the two coordinates is not proved
here.

For $E$ over $\Q$ the author's earlier paper \cite[Theorem~4]{Bak26a} proved that the
projective crystalline comparison has transcendence degree at least $2$, under a
multiplicity hypothesis.  Theorem~\ref{thm:B}(a) shows that this comparison is a
generic point of $\PGL_2$ over $k_0$: in the notation of \cite[Theorem~4]{Bak26a}, the
matrices $T_a=P\iota(a)P^{-1}$ are the blocks of the frame $z$, so $z$ is the image of
$P^{-1}$ under the isomorphism of Lemma~\ref{lem:5.1}, and $k_0(P)=k_0(z)$; other
normalizations of $P$ differ by automorphisms of the $k_0$-variety $\PGL_2$.  This gives the
bound of \cite[Theorem~4]{Bak26a} without its multiplicity hypothesis, for $E$ over $\Qbar$,
with the exact value~$3$.

For mixed motives Ancona and Fr\u{a}\c{t}il\u{a} explain how their constructions adapt given a
suitable Tannakian category of mixed motives \cite[\S9, Theorem~9.4]{AF25}, which is available in the
mixed Tate case, and they record that the dual Kummer motive is the only nontrivial case they are aware
of in which the conjecture is known \cite[Example~9.6]{AF25}.  In \cite[Remark~9.7]{AF25} they consider
the motive $H^1(E,\{O,P\})^\vee$ of an elliptic curve with a non-torsion rational point $P$ and its
period vector, which is the case $r=1$ without the torus of Theorem~\ref{thm:G}.
Theorem~\ref{thm:G} is a statement about the explicit numbers $z,q,t,g$, and we do not use or
claim the framework of \cite{AF25} for $1$-motives.  The count $3+2r+r(r+1)/2$ is the dimension of
the quotient of the Mumford--Tate group of $M$ by the Frobenius torus of its reduction
(Lemma~\ref{lem:41.2}(c), \S\ref{sec:41} and Lemma~\ref{lem:42.3}), which is the shape of the Ancona--Fr\u{a}\c{t}il\u{a}
prediction; but we do not identify $q,t,g$ with Andr\'e's $p$-adic periods of the $1$-motive $M$.
Mohajer and Sebbar \cite{MS25} construct a $B_2$-valued $p$-adic integration pairing for $1$-motives
with good reduction and prove that all linear relations with algebraic coefficients among the resulting
periods are induced by bilinearity and by functoriality at depth at most two \cite[Theorems~4 and~5]{MS25};
they record that the relation between these periods and Andr\'e's $p$-adic periods is unclear
\cite[p.~4]{MS25}.

At primes of good ordinary reduction, Fan and Wan \cite{FW26} give a proof of the nondegeneracy of
Schneider's cyclotomic height.  They express the height through logarithms on a marked
Poincar\'e extension and a bilinear correction \cite[\S2]{FW26}, and they state that the
$p$-adic logarithms $(q_i,t_i)$ and the coordinates $(g_{ij})_{i\le j}$ of the Poincar\'e
extension are algebraically independent over $\Qbar$, and that without CM the unit-root
coordinate may be added \cite[Corollary~10.2]{FW26}; this statement is the ordinary analogue of
Theorem~\ref{thm:G}, with one frame coordinate.  Their proof compares grids of division
points at one auxiliary prime and uses an arithmetic tensor bound of OpenAI
\cite[Theorem~1.1]{ATG}.  Our proof follows their method through the proof of
Theorem~\ref{thm:B}, which replaces the ordinary Serre--Tate frame by the comparison of Berthelot and
Ogus on a residue disc.

Stefansson \cite{Ste26} proposes a proof, for any elliptic curve over $\Q$, with or without
complex multiplication, with points independent modulo torsion, at a good prime $p\ge5$ or at $p=3$
with $3\mid a_3(E)$, of the algebraic independence over $\Qbar$ of the logarithms $q_i,t_i$ and of
coordinates $g^{\rm St}_{ij}$, $i\le j$, built from the Bernardi height matrix, for the $1$-motive
of the same shape as $M$ \cite[Proposed theorem~1 and pp.~4--5]{Ste26}.  At $p=3$ the condition
$3\mid a_3(E)$ with good reduction means supersingular reduction, so his scope contains every
supersingular prime $p\ge3$.  His coordinates are $g^{\rm St}_{ij}=m^2H_{ij}+\delta_Eq_iq_j+t_iq_j$,
where $m$ is a fixed multiplier (denoted $M$ in \cite{Ste26}), $q_i$ and $t_i$ are the logarithms of
$mP_i$ with the lifts of \cite[(2.2)]{FW26}, $H$ is the bilinear form of the Bernardi height of the
points $P_i$, and $\delta_E=(a_1^2+4a_2)/12$ \cite[\S2, p.~2]{Ste26}.  In the normalization of
\cite[\S4]{SW13}, which \cite{Ste26} uses, the Bernardi height is defined through Bernardi's sigma
function $\sigma_B$, the odd solution of $(\sigma_B'/\sigma_B)'=-x_E$ with $\sigma_B'(0)=1$, as a series in
the formal logarithm $x$.  Since $\wp=x_E+\delta_E$, $\sigma_B=\sigma_\wp\exp(\delta_Ex^2/2)$ as series, as in
\cite[\S2.3, p.~4]{Ste26}, and the Bernardi height of a good point $P$ is $-2Q_{\delta_E}(P)$.  So $H$ is the
bilinear form $h_{\delta_E}$ of \S\ref{sec:49.1} on the good points.
By Lemma~\ref{lem:49.1}, applied to the points $nP_i$ with $n$ a multiple of $n_0$ and of $m$ and with
marks satisfying~(iii) of \S\ref{sec:49.1}, and by the bilinearity of $h_{\delta_E}$, each
$g^{\rm St}_{ij}$ is a nonzero rational multiple of our $g_{ij}$ plus a polynomial in $q,t$ with
algebraic coefficients, after the affine change of variables from the points $mP_i$ to the points
$nP_i$.  The two families therefore generate the same field over $\Qbar(q,t)$, and
Theorem~\ref{thm:G}(b) implies the independence asserted in his proposed theorem for curves
without complex multiplication at supersingular primes $p\ge3$.  His proposed theorem precedes this
paper.  His statement contains no entries of the crystalline frame and no relation ideal, it gives no
measure \cite[\S11]{Ste26}, and it requires $p$ odd \cite[\S1]{Ste26}.  Theorem~\ref{thm:G} adds the
frame jointly with the logarithms, the description of all relations, the measure, and the prime $p=2$;
it excludes curves with complex multiplication.  For single-point $p$-adic abelian and elliptic logarithms
at every prime (including $p=2$ and primes of bad reduction), He and Jian \cite{HJ26} prove Waldschmidt's
rank conjecture and the algebraic independence of the coordinates of the logarithm of an algebraic lift
to the universal vector extension of a point generating a Zariski-dense cyclic subgroup; their statement
does not include the crystalline frame, $p$-adic heights, Tate parameters or transcendence measures.

At a supersingular prime the $D_p$-valued height of Bernardi and Perrin-Riou \cite{BPR93,PR93}, in the
normalization of \cite[\S4]{SW13}, and for $c\in\Q_p$ the heights of Coleman and Gross, through their
expression by double Coleman integrals \cite{BB15}, are determined by the forms $h_c$
(Remark~\ref{rem:49.2}), which Lemma~\ref{lem:49.1} writes, at every prime of good reduction, as explicit
functions of $q$, $t$ and $g$.

The cyclotomic $p$-adic height pairing is conjectured not to vanish, and more strongly to be
nondegenerate (Schneider \cite{Sch82,Sch85}; see \cite[p.~2]{BD20} and \cite[\S1.1]{FW26}).  Its
non-vanishing is due to Bertrand for elliptic curves with complex multiplication \cite{Ber84}, and was
observed by Bernardi and Perrin-Riou for elliptic curves over $\Q$ at supersingular primes \cite{BPR93};
both are as recalled in \cite[p.~2 and footnote~1]{BD20}, which refers to \cite[\S4.5]{Kob13} for the
comparison of the height of \cite{BPR93} with that of Zarhin and Nekov\'a\v{r}.  Adachi, Katagiri and
Shii \cite[Theorem~1.1]{AKS26} express the difference of the height pairings attached to the two
Frobenius eigenlines through Bloch--Kato logarithms, for suitable two-dimensional representations,
including those of elliptic curves with good supersingular reduction \cite[Remark~1.2(4)]{AKS26}; they
deduce that, when the two Frobenius eigenvalues are distinct and the localization map at $p$ is nonzero,
one of the two pairings is not identically zero, and that both are when the characteristic polynomial of
Frobenius is irreducible \cite[Corollary~1.3]{AKS26}.

Corollary~\ref{cor:1.3}(b) is an analogue at supersingular primes of the nondegeneracy conjecture,
in the form stated in \cite[\S1.1]{FW26} at ordinary primes: nondegeneracy on every nonzero subspace
spanned by the points.  It concerns the forms $h_c$ of~\eqref{eq:49.1}, for every $c$ algebraic over
$\Qbar(z)$; we do not compare the forms $h_{c_\pm}$ of the eigenlines with the pairings of
\cite{AKS26}.  For algebraic $c$ and $p\ge3$, part~(b) also follows from the independence asserted in
Stefansson's proposed theorem, by $h_c(P,P')=h_{\delta_E}(P,P')-(c-\delta_E)\,q(P)q(P')$ and the argument of
\S\ref{sec:49.3}.  That implication concerns algebraic $c$ only; part~(b) also applies to
the parameters $c_\varphi$ and $c_\pm$ of the lines defined by the crystalline Frobenius
(Remark~\ref{rem:49.3}), which lie in $\Qbar(z)$, and to the prime $p=2$.

Part~(A1) of Theorem~\ref{thm:9.13} is, modulo $\Q\log_p\Qbar^\times$ and up to a sign fixed by the
normalization, a congruence of Kashio and Yoshida \cite[\S5, Remark~1]{KY09}, stated there for the CM
subfields of $\Q(\mu_n)$ with $p\nmid n$; Section~\ref{sec:9} gives the proof in our normalization, using the
formula of Ferrero and Greenberg \cite[Proposition~1]{FG79}, as recovered in \cite[(4.5)]{Zha22}.
The determination of the Frobenius of the thrice-punctured line by multiple harmonic sums that
underlies Section~\ref{sec:62} is Jarossay's theorem \cite[Theorem~(i)]{Jar25}.  That the
unit-root line of a curve with complex
multiplication is one rational line at every good split prime $p\ge5$ is classical
\cite[\S8.0]{Kat76}; the results of Mohajer \cite[Theorem~7.1]{Moh26} and of Sebbar and Besrour
\cite{SB26} on the zeros of $E_{2,p}$ concern one prime at a time (\S\ref{sec:12.6}); for a curve
without complex multiplication the unit-root line is not algebraic at any prime of good ordinary
reduction (\hyperref[lab:37.3]{the corollary on Katz's Eisenstein series} in \S\ref{sec:37.3}).

Several of the results we use, in particular those of OpenAI, are recent preprints, and \cite{CPS} is a
Lean source; we state each of them exactly where it is used.

\subsection{Organization}
\label{sec:1.7}

Section~\ref{sec:2} fixes conventions and states the outside results.
Part~\ref{part:I} states the one-prime exclusion theorem (Section~\ref{sec:3}) and proves the
horizontal trivialization on a residue disc that defines and bounds the crystalline transport
(Section~\ref{sec:4}).  Part~\ref{part:II} proves Theorems~\ref{thm:B} and~\ref{thm:C}
and Corollaries~\ref{cor:1.1} and~\ref{cor:1.2}.  Part~\ref{part:III} treats elliptic curves
with complex multiplication: Example~7.1 of \cite{AF25} (Section~\ref{sec:8}, Theorem~\ref{thm:D}),
inert primes (Section~\ref{sec:9}, Theorem~\ref{thm:E}), ramified primes
(Section~\ref{sec:10}) and the Eisenstein series of weight six at the curve $y^2=x^3+1$
and at the CM points of $p$-power conductor in its supersingular residue disc (Section~\ref{sec:11}).
That section also describes the toric structure of the tower of these CM points (\S\ref{sec:11.13}) and
proves, for every prime $p\ge5$ with $p\equiv2\pmod3$, with a computer-assisted step, that the constant of integration of the Frobenius-equivariant primitive of the
Eisenstein series of weight six at $y^2=x^3+1$ is an explicit rational multiple of Coleman's $p$-adic zeta value
$\zeta_p(3)$ (Theorem~\ref{thm:11.66}).
  Part~\ref{part:IV} studies the unit-root line as the prime varies.
Part~\ref{part:V} proves Theorem~\ref{thm:A} (Sections~\ref{sec:13}--\ref{sec:20}),
quotes the case of complex multiplication in the framework of Ancona and Fr\u{a}\c{t}il\u{a}
(Section~\ref{sec:21}), proves Theorem~\ref{thm:F} (Section~\ref{sec:22}), and treats central
avatars of motives of abelian type (Section~\ref{sec:23}); every motive of abelian type over a number field that is
unramified at the place above $p$ has one that is inertially rigid there (Theorem~\ref{thm:23.40}).
Part~\ref{part:VI} treats special homomorphisms between elliptic curves
(Theorem~\ref{thm:H}), Part~\ref{part:VII} abelian varieties with complex multiplication and
Morita's gamma function (Theorem~\ref{thm:I}), and Part~\ref{part:VIII} the second routes.
Part~\ref{part:IX} proves Theorem~\ref{thm:G} and Corollary~\ref{cor:1.3}, and studies
the path torsor of a punctured elliptic curve (Section~\ref{sec:50}).  Part~\ref{part:X} proves
Theorem~\ref{thm:J} and the statement on Lubin--Tate logarithms.  Part~\ref{part:XI} treats mixed
Tate motives, and Part~\ref{part:XII} sums of motives and the $p$-adic numbers fixed by a decomposition group (Sections~\ref{sec:74} and~\ref{sec:75}).
Part~\ref{part:XIII} proves Theorem~\ref{thm:K} and contains the sections on the Dwork pencil near its
point of maximal unipotent monodromy (Section~\ref{sec:80}), on ordinary discs of
Calabi--Yau type (Section~\ref{sec:81}), on motives of modular forms (Section~\ref{sec:82}) and on Honda
logarithms (Section~\ref{sec:83}).  Part~\ref{part:XIV} proves the exclusion theorem
(Sections~\ref{sec:84}--\ref{sec:87}).

\section{Conventions and the results used}
\label{sec:2}

\subsection{Sizes}
\label{sec:2.1}

Logarithms are binary unless stated otherwise, and $\tau=2\pi i$.  For a number field
$F$ and a place $v$ of $F$ we use the absolute value $|\cdot|_v$ extending the usual
absolute value of $\Q_w$, where $w$ is the place of $\Q$ below $v$, and the weight
$\omega_v=[F_v:\Q_w]/[F:\Q]$; the weights of the places above a given place of $\Q$ sum to
one.  For a finite tuple $y$ of elements of $F$ and a place $v$, write $L_v(y)$ for the
positive part of the logarithm of $\max_i|y_i|_v$.  The \emph{joint size} of $y$ is
\[
  \max_{v\mid\infty}L_v(y)+\sum_{v\nmid\infty}\omega_vL_v(y),
\]
and the \emph{individual size} of $y$ at a place $v$ is $L_v(y)$.  Matrix norms at an
infinite place are Euclidean operator norms, or Frobenius norms where we say so; at a
finite place we use the largest entry.  Changing between these norms costs at most the
sum of the logarithms of the dimensions.  For an invertible matrix, its \emph{log norm}
is the logarithm of its norm and its \emph{inverse log norm} that of its inverse.  The
\emph{normalized rank} of a matrix on a space of dimension $n$ is its rank divided by $n$.

\subsection{Arithmetic tensor geometry}
\label{sec:2.2}

We use the following theorem of OpenAI \cite[Theorem~1.1]{ATG} as stated there.  A
\emph{site set} is a finite set $S$ of points of the plane $\R^2$; a tensor at $S$ is an
element of $\bigotimes_{s\in S}\C^{n_s}$, and $D_Y=\prod_s n_s$ is its total dimension.
For a finite set $I$ of points, $\Delta(I)$ is half the perimeter of its convex hull (a
segment counts twice, so $\Delta$ of two points is their distance), and $\operatorname{diam}$ is
the diameter.  For a subset $I\subseteq S$ and $d\ge1$, the shared index $D_I(d)$ is the
diagonal tensor $\sum_{i=1}^de_i\otimes\cdots\otimes e_i$ with one factor at each site of
$I$ and trivial factors elsewhere.  A \emph{product of shared indices} is a tensor product
$Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$, and $w(Y)=\sum_\nu\Delta(I_\nu)\log d_\nu$.

\begin{citedthm}[OpenAI {\cite[Theorem~1.1]{ATG}}]
There exist compatible ordinary spectral functionals $H$ on complex tensors at finite
site sets with $H(D_I(d))=\Delta(I)\log d$.  For $\Delta(S)>0$ one has
$H=\Delta(S)\log\varphi_S$, where $\varphi_S$ is monotone under restriction, multiplicative
under tensor products, additive on direct sums with separate blocks, invariant under
adjoining trivial factors, and satisfies $\varphi_S(V\otimes1)=\varphi_I(V)^{\Delta(I)/\Delta(S)}$
for $V$ at $I\subseteq S$ of positive diameter.  Let $\cP$ be the supremum of all such systems.  If $Y$ is a
product of shared indices, every $H$ gives $H(Y)=w(Y)$; if moreover such a $Y$ is written $Y=Z+G+L$ with
$Z\in2^{-b_{\rm A}}\Z$ and $G\in2^{q_{\rm A}}\Z$ entrywise, for integers $b_{\rm A}\ge0$ and
$q_{\rm A}\ge1$, put $\alpha=\log(1+3\|L\|_F/\|Y\|_F)$ and $\beta=b_{\rm A}/(b_{\rm A}+q_{\rm A})$.
If $\alpha+\beta<1$, then
\begin{equation}\label{eq:2.1}
  (1-\alpha-\beta)\bigl(\cP(Y)-\cP(Z)\bigr)\le(\alpha+\beta)\operatorname{diam}(S)\log D_Y
  +\Delta(S)\log3 .
\end{equation}
\end{citedthm}
As \cite[\S1.2]{ATG} notes, neither homogeneity nor agreement on $Z$ is assumed.

\subsection{Complex periods}
\label{sec:2.3}

Let $X$ be an elliptic curve over a number field $F\subset\C$.  Fix a basis of
$H^1_\dR(X/F)$ and the dual basis of the Lie algebra of the universal vector extension
$X^\natural$, so that $\Lie X^\natural=H^1_\dR(X)^\vee$.  The kernel of the exponential of
$X^\natural(\C)$ is the homology lattice $H_1(X(\C),\Z)$.  The \emph{period matrix} $\Omega$
of $X$ is the $2\times2$ matrix whose columns are the coordinates, in the Lie basis, of a
basis of $H_1(X(\C),\Z)$; its entries are the integrals $\int_\gamma\omega$ of the de Rham
basis over the homology basis.  It is invertible by the de Rham comparison.

\begin{citedthm}[OpenAI {\cite[Theorem~7.3]{MON}}]
Let $U$ be a compatibly presented system at a number field point, with Betti-to-de Rham
comparison $c_U$.  Let $G$ be the identity component of the Zariski closure of the
$2$-adic Galois image, which is defined over $\Q$ in the Betti marking.  Then every
polynomial over $\Qbar$ that vanishes at $c_U^{-1}$ vanishes on $G(\C)c_U^{-1}$; hence
$\trdeg_{\Qbar}\Qbar(c_U)\ge\dim G$.
\end{citedthm}

The first cohomology of an elliptic curve over a number field is such a system
\cite[\S1 and \S8.1]{MON}.  More generally, compatibly presented systems include the first
cohomology of smooth quasi-projective varieties and of pairs $(Z,D)$ with $D$ a smooth divisor,
possibly disconnected, with a presentation in all three realizations \cite[\S8.1]{MON}.
If $X$ has no CM over $\Qbar$, the $2$-adic image is open in $\GL_2(\Z_2)$ by Serre's open image
theorem \cite[\S4.4, Th\'eor\`eme~3, p.~299]{Ser72} (the image of $\Gal(\Qbar/F)$ is open in
$\prod_\ell\GL_2(\Z_\ell)$, hence its projection to the factor $\ell=2$ is open; see also
\cite[Introduction, (4)]{Ser72}), so $G=\GL_2$ \cite[\S1]{MON}.

\begin{corollary}\label{cor:2.1}
If $X$ has no CM over $\Qbar$, the four entries of $\Omega$ are algebraically independent over $\Qbar$,
and no nonzero homogeneous polynomial over $\Qbar$ in four variables vanishes at
$\tau\Omega^{-1}$.
\end{corollary}

\begin{proof}
The entries of $c_U$ and of $c_U^{-1}$ generate the same field over $\Qbar$, and the
entries of $\Omega$ are the four periods, up to transposition and inversion.  With
$G=\GL_2$ the theorem gives $\trdeg_{\Qbar}\Qbar(\Omega)\ge4$.  Let $Q\ne0$ be homogeneous
with $Q(\tau\Omega^{-1})=0$.  By homogeneity $Q(\Omega^{-1})=0$, and for $n$ large
$\det(Y)^nQ(Y^{-1})$ is a nonzero polynomial in the entries of $Y$ that vanishes at
$Y=\Omega$, which is impossible.
\end{proof}

Corollary~\ref{cor:2.1} is Grothendieck's period conjecture, in the form recalled in
\cite[\S1.3]{AF25}, for an elliptic curve without complex multiplication: the four periods generate
a field of transcendence degree $4=\dim\GL_2$ over $\Qbar$, and $\GL_2$ is the group of
$\langle h^1(X)\rangle$, by the argument of \S\ref{sec:7.1}, which applies to $X$ as written.  It is one of the two inputs of
Theorem~\ref{thm:B} on the complex side; the other is Lemma~\ref{lem:2.2}.

\subsection{Mumford--Tate groups and Galois images}
\label{sec:2.4}

For a rational mixed Hodge structure $V$ we write $\MT(V)$ for its Mumford--Tate group; for an
abelian variety $A$ over a subfield of $\C$, $\MT(A)=\MT(H_1(A(\C),\Q))$, and for a finite sum $P$ of
$1$-motives, $\MT(P)$ is the Mumford--Tate group of its Hodge realization.  We use the following two
theorems of OpenAI, as stated in \cite{MT}.

\begin{citedthm}[OpenAI {\cite[Theorem~1.1]{MT}}]
Let $A$ be an abelian variety over a number field $F\subset\C$, and let $W=H_1(A(\C),\Q)$.  For every
prime $\ell$, the identity component $G_\ell(A)$ of the Zariski closure of the image of $\Gal(\bar F/F)$
in $\GL(W\otimes\Q_\ell)$ equals $\MT(A)_{\Q_\ell}$.
\end{citedthm}

\begin{citedthm}[OpenAI {\cite[Theorem~1.2]{MT}}]
Let $P$ be a finite sum of $1$-motives over a number field.  For every prime $\ell$, the
identity component $G_\ell(P)$ of the Zariski closure of the $\ell$-adic Galois image equals
$\MT(P)_{\Q_\ell}$.
\end{citedthm}

For the cohomology of smooth projective varieties we use the following theorem of the preprint
\cite{Fu26}, deposited by Y.~Fu.  At $\ell=2$
and a number field point, it is deduced there from Theorem~15.3 of OpenAI's preprint \cite{ZP}, applied to
an affine presentation of the cohomology \cite[\S10.1]{Fu26}; the passage to $K$ of positive
transcendence degree is \cite[\S11]{Fu26}; at odd $\ell$ it rests in addition on
\cite[Appendix~A]{Fu26}.

\begin{citedthm}[{\cite[Theorem~B]{Fu26}}]
Let $K\subset\C$ be finitely generated over $\Q$, let $Y_i$ be smooth projective varieties over
$K$, and $V=\bigoplus_iH^{a_i}(Y_i(\C),\Q)(b_i)$, with the action $\rho_\ell$ of
$\Gal(\bar K/K)$ on $V\otimes\Q_\ell$ through the comparison isomorphism.  Let $G_{\ell,K}$ be
the Zariski closure of the image of $\rho_\ell$.  Then $G_{\ell,K}^\circ=\MT(V)_{\Q_\ell}$ for
every prime $\ell$.
\end{citedthm}

\subsection{A subspace theorem for curve periods}
\label{sec:2.5}

Let $\mathcal K\subset\C$ be the $\Qbar$-subfield generated by the iterated integrals of
finite sums $f\,dg$ along piecewise $C^1$ paths with algebraic end points on smooth affine
curves over $\Qbar$.  This is the field \texttt{curvePeriodField} of \cite{CPS}; the norm
on $\Z^d$ there is the sup norm.  We use the theorem \texttt{integer\_subspace} of
\cite{CPS} with the empty set of primes; we state the part we use.

\begin{citedthm}[OpenAI {\cite{CPS}, \texttt{integer\_subspace}}]
Let $d\ge2$, let $A\in M_d(\C)$ have $\C$-linearly independent rows and entries in
$\mathcal K$, and let $\epsilon>0$.  There are finitely many proper $\Q$-subspaces of
$\Q^d$ which contain every nonzero $x\in\Z^d$ with
$\prod_{i=1}^d|(Ax)_i|\le\|x\|^{-\epsilon}$.
\end{citedthm}

\begin{lemma}\label{lem:2.2}
Let $\omega_1,\dots,\omega_r\in\mathcal K$ be linearly independent over $\Q$.  There are
$c,\chi>0$ such that $|\sum_s\omega_sb_s|\ge c\|b\|^{-\chi}$ for every nonzero $b\in\Z^r$.
\end{lemma}

\begin{proof}
Strong induction on $r$.  For $r=1$, $|\omega_1b_1|\ge|\omega_1|>0$.  Let $r\ge2$.  Every $\omega_s$
is nonzero, so the rows $(\omega_1,\dots,\omega_r),e_2,\dots,e_r$ are linearly independent
over $\C$, and their entries lie in $\mathcal K$.  The theorem with $\epsilon=1$ gives proper
subspaces $V_1,\dots,V_n\subset\Q^r$ containing every nonzero $b\in\Z^r$ with
$|\omega\cdot b|\prod_{t\ge2}|b_t|\le\|b\|^{-1}$.  If $b\ne0$ lies in no $V_i$, then
$|\omega\cdot b|>\|b\|^{-1}\prod_{t\ge2}|b_t|^{-1}\ge\|b\|^{-r}$ (if some $b_t=0$ with $t\ge2$, the
product condition holds trivially, so $b$ lies in some $V_i$).  If $b\in V_i$ (so $V_i\ne0$, as $b\ne0$), choose a
basis $g_1,\dots,g_{r_i}$ of the lattice $V_i\cap\Z^r$, so $r_i<r$ and $b=\sum_ua_ug_u$
with $a\in\Z^{r_i}$ nonzero and $\|a\|\le C_i\|b\|$.  Then
$\omega\cdot b=\sum_ua_u(\omega\cdot g_u)$, and the numbers $\omega\cdot g_u\in\mathcal K$
are linearly independent over $\Q$: a rational relation $\sum q_u\omega\cdot g_u=0$ gives
$\omega\cdot\sum q_ug_u=0$, hence $\sum q_ug_u=0$ and $q=0$.  The induction hypothesis
bounds $|\omega\cdot b|$ below by a fixed multiple of $\|a\|^{-\chi_i}\ge(C_i\|b\|)^{-\chi_i}$.
So the lemma holds with $\chi=\max(r,\chi_1,\dots,\chi_n)$ and $c=\min_i\bigl(1,c_iC_i^{-\chi_i}\bigr)$, where $c_i$ and $\chi_i$ are the constants of the induction hypothesis for the numbers $\omega\cdot g_u$, since $\|b\|\ge1$.
\end{proof}

\begin{lemma}\label{lem:2.3}
Let $X$ be an elliptic curve over a number field contained in $\Qbar$, with period matrix
$\Omega$ as in \S\textup{\ref{sec:2.3}}.  The entries of $\Omega$, $\Omega^{-1}$ and $\tau$
lie in $\mathcal K$.
\end{lemma}

\begin{proof}
Remove finitely many algebraic points from $X$ to obtain a smooth affine curve $X^\circ$
over $\Qbar$ on which each basis class is represented by a regular differential, which is a
finite sum $f\,dg$ of regular functions.  The first homology of $X^\circ(\C)$ surjects onto
that of $X(\C)$, and the integral of such a form over a lift of a class does not depend on
the lift, because the form has zero residues at the removed points; a homology class is
represented by a loop based at an algebraic point.
So the periods are integrals of the required kind.  Also $\tau=\oint dz/z$ along a loop on
$\mathbb G_m$ based at $1$.  As $\mathcal K$ is a field, it contains the entries of
$\Omega^{-1}$.
\end{proof}

\subsection{Hodge classes on abelian varieties}
\label{sec:2.6}

Let $A$ be an abelian variety over an algebraically closed subfield of $\C$.  Every Hodge class on
$A$ is absolutely Hodge \cite[Main Theorem~2.11]{Del82}, \cite[p.~19]{DelRev}.
We use three further results.  The first is the Hodge conjecture for abelian varieties of CM type.

\begin{citedthm}[OpenAI {\cite[Theorem~1.1]{CMH}}]
Let $A$ be a complex abelian variety of CM type.  For every $r\ge0$, every Hodge class in
$H^{2r}(A(\C),\Q(r))$ is the class of an algebraic cycle on $A$ with rational coefficients.
\end{citedthm}

If $A$ is defined over an algebraically closed subfield $k\subset\C$, the cycle can be taken
defined over $k$, with the same class.  Indeed, write the cycle on $A_\C$ as $\sum_in_i[Z_i]$
with $Z_i\subset A_\C$ integral of codimension $r$.  Each $Z_i$ is the base change of a closed
subscheme $\mathcal Z_i\subset A\times_k\Spec R$ for a finitely generated $k$-subalgebra
$R\subset\C$, a domain; by generic flatness and generic smoothness we may replace $R$ by $R[1/f]$ for a nonzero $f\in R$ so
that $\Spec R$ is smooth over $k$ and every $\mathcal Z_i$ is flat over it.  As
$k$ is algebraically closed, $\Spec R$ has a $k$-point $s$, and $S_\C=\Spec(R\otimes_k\C)$ is
irreducible, $R\otimes_k\C$ being a domain, so $S_\C(\C)$ is connected in the classical topology.  The inclusion
$R\subset\C$ and the composite $R\xrightarrow{s}k\subset\C$ are two $\C$-points of $S_\C$; the fibres of
$\mathcal Z_{i,\C}=\mathcal Z_i\times_k\C$ at them are $Z_i$ and $(\mathcal Z_{i,s})_\C$, where $\mathcal Z_{i,s}\subset A$
is the fibre of $\mathcal Z_i$ at $s$.  For a $\C$-point $t$ of $S_\C$ let
$i_t\colon A_\C\to A_\C\times S_\C$ be the inclusion of the fibre; as $\mathcal Z_{i,\C}$ is flat over $S_\C$, its fibre
$\mathcal Z_{i,t}$ has codimension $r$ and class $i_t^*\mathrm{cl}[\mathcal Z_{i,\C}]$.  In
$H^{2r}(A_\C\times S_\C,\Q)=\bigoplus_{a+b=2r}H^a(A_\C)\otimes H^b(S_\C)$ the map $i_t^*$ kills
the summands with $b>0$ and is the identity on $H^{2r}(A_\C)\otimes H^0(S_\C)$, $S_\C(\C)$ being
connected; so the class of $\mathcal Z_{i,t}$ does not depend on $t$.  Hence
$\sum_in_i[\mathcal Z_{i,s}]$, a cycle on $A$ defined over $k$, has the class of the given cycle.

The second is the full Tate conjecture for abelian varieties over finite fields.  For a smooth
projective variety $Y$ over a finite field $\F_q$ and $r\ge0$, let $Z^r(Y)$ be the group of algebraic
cycles of codimension $r$ on $Y$ defined over $\F_q$, $N^r(Y)=(Z^r(Y)/\!\equiv_{\rm num})\otimes\Q$, where
$z\equiv_{\rm num}0$ means $\deg(z\cdot w)=0$ for every $w\in Z^{\dim Y-r}(Y)$, $\rho_r(Y)=\dim_\Q N^r(Y)$,
and $Z(Y,t)$ the zeta function of $Y$.

\begin{citedthm}[Milne {\cite[Theorem~3.1 and \S3.2, p.~7]{Mil26}}]
For every abelian variety $Y$ over a finite field $\F_q$ and every $r\ge0$,
\[
  Z(Y,t)\sim c_r(Y)\,(1-q^rt)^{-\rho_r(Y)}\quad\text{as }t\to q^{-r},\qquad c_r(Y)\neq0 .
\]
\end{citedthm}

Milne proved that this follows from the Hodge conjecture for complex abelian varieties of CM type
\cite{Milne99a,Milne99b}, and the latter is the main theorem of the preprint \cite{CMH} (stated as
\cite[Theorem~2.1]{Mil26}).  The statement involves no cohomology theory: it says that the order of
the pole of $Z(Y,t)$ at $t=q^{-r}$ equals $\rho_r(Y)$.  Its consequences for $\ell$-adic and
crystalline cohomology of abelian varieties over finite fields are derived in
\S\ref{sec:15.2} (Proposition~\ref{prop:15.12}).

The third is the specialization of rational Hodge classes; the results below hold for every prime $p$,
$p=2$ included.  Let
$A$ be an abelian variety over $k_0$ with good reduction at the place determined by
$k_0\hookrightarrow\Cp$, that is, $A$ has a model over a number field contained in $k_0$ with good
reduction at the induced place; let $A_0$ be its reduction, over $\Fpbar$.  For
$\gamma\in H^{2r}(A(\C),\Q(r))$ a Hodge class
and a prime $\ell\ne p$, let $\gamma_{0,\ell}$ be the image of the $\ell$-adic component of $\gamma$
under smooth proper specialization, and let $\gamma_{0,p}$ be the image of its de Rham component, which
lies in $H^{2r}_\dR(A/k_0)$ since $\gamma$ is absolutely Hodge, under de Rham--crystalline
specialization, extended to $\Cp$ \cite[\S2]{MR}.  This specialization is the isomorphism of Berthelot and Ogus, as it enters
\cite[5.6.4]{Moo98}; \cite{MR} cites \cite[Theorem~5.6.3]{Moo98}, the theorem of Blasius and
Wintenberger, for its compatibility with the $p$-adic \'etale comparison.

\begin{citedthm}[OpenAI {\cite[Corollary~6.4]{MR}}]
Let $A$, $A_0$ and $\gamma\in H^{2r}(A(\C),\Q(r))$ be as above.  There is an algebraic cycle $z_\gamma\in\mathrm{CH}^r(A_0)_\Q$ with $\mathrm{cl}_\ell(z_\gamma)=\gamma_{0,\ell}$
for every prime $\ell\ne p$ and $\mathrm{cl}_{\rm cris}(z_\gamma)\otimes1=\gamma_{0,p}$.
\end{citedthm}

The crystalline cycle class $\mathrm{cl}_{\rm cris}$ in this corollary is that of \cite{MR}.  The
proof of Theorem~\ref{thm:13.2} uses instead the following form, stated with a good theory of
rational Tate classes in the sense of Milne \cite[Definitions~2.1 and~3.1]{MilneRT}, on the
varieties over $\Fpbar$ whose connected components are products of abelian varieties and projective
spaces; these notions are recalled in \S\ref{sec:15.3}.

\begin{citedthm}[OpenAI {\cite[Corollary~6.3]{MR}}]
Fix one good theory $\mathcal R$ of rational Tate classes on these varieties, as supplied by
\cite[Theorem~4.5]{MilneRT} and the rationality theorem of \cite{MR}.  Let $A$, $A_0$ and
$\gamma\in H^{2r}(A(\C),\Q(r))$ be as above.  Then
there is a unique class $\varrho_\gamma\in\mathcal R^r(A_0)$ such that $(\varrho_\gamma)_\ell=\gamma_{0,\ell}$
for every prime $\ell\ne p$ and $(\varrho_\gamma)_p\otimes1=\gamma_{0,p}$.
\end{citedthm}

\subsection{The \texorpdfstring{$p$}{p}-adic exponential, \texorpdfstring{$p$}{p}-adic zeta values and modular values}
\label{sec:2.7}

Write $\exp_p$ and $\log_p$ for the $p$-adic exponential and Iwasawa's $p$-adic logarithm, with
$\log_pp=0$, and $D_p=\{z\in\Cp:|z|_p<p^{-1/(p-1)}\}$, the disc on which $\exp_p$ converges.  We use
the following theorem of OpenAI \cite[Theorem~A]{OAI26a}, the $p$-adic Schanuel conjecture.

\begin{citedthm}[$p$-adic Schanuel {\cite[Theorem~A]{OAI26a}}]
For every finite tuple $z$ in $D_p$,
\[
 \trdeg_{\Q}\Q(z,\exp_p z)\ge \dim_\Q\Span_\Q(z).
\]
\end{citedthm}

Let $L_p(s,\chi)$ be the Kubota--Leopoldt $p$-adic $L$-function of an even Dirichlet character $\chi$,
and $\omega$ the Teichm\"uller character.  We use the following theorem of Davidson, stated as he states
it.

\begin{citedthm}[Davidson {\cite[Theorems~1.1--1.3]{Dav26}}]
Assume the comparison results of \cite{OAI26a} listed in \cite[\S1.1]{Dav26}.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every prime $p$ and every odd integer $n\ge3$, the number $L_p(n,\omega^{1-n})$ is
  transcendental over $\mathbb Q$ \textup{\cite[Theorem~1.1]{Dav26}};
\item the numbers $L_p(3,\omega^{-2}),L_p(5,\omega^{-4}),L_p(7,\omega^{-6}),\dots$ are
  algebraically independent over $\Qbar$, and so is the family $(L_p(n,\chi))$, $n\ge2$, $\chi$ running over the
  even characters of finite order of $\mathbb Z_p^\times$ (characters of $p$-power conductor)
  \textup{\cite[Theorem~1.2(i) and~(ii)]{Dav26}};
\item the family $(L_p(n,\chi))$, $n\ge2$, $\chi$ running over the primitive even Dirichlet characters (conductor
  one included), is algebraically independent over the field generated over $\Qbar$ by the $p$-adic logarithms of
  nonzero algebraic numbers, normalized by $\log_pp=0$ \textup{\cite[Theorem~1.3]{Dav26}}.
\end{enumerate}
\end{citedthm}

The comparison results of \cite{OAI26a} assumed in Davidson's theorem are, in the list of
\cite[\S1.1]{Dav26}, \cite[Proposition~7.5, Lemmas~7.6--7.7, Proposition~7.8, Corollary~7.9,
Theorem~8.1, Propositions~8.2, 8.5, 8.6, 9.1 and~9.2, Lemmas~9.3--9.5, Proposition~9.6,
Lemmas~10.1--10.2 and~11.5, Proposition~11.8, Appendix~A (for $p=2$), Theorem~5.1 and Proposition~10.4]{OAI26a}.
The same statement is recalled in \S\ref{sec:58.2}.

For $q$ in $\Cp$ with $0<|q|_p<1$ the series
\[
  E_2=1-24\sum_{n\ge1}\sigma_1(n)q^n,\qquad E_4=1+240\sum_{n\ge1}\sigma_3(n)q^n,\qquad
  E_6=1-504\sum_{n\ge1}\sigma_5(n)q^n,
\]
with $\sigma_k(n)=\sum_{d\mid n}d^k$, converge, since their coefficients are integers; put
$\Delta=(E_4^3-E_6^2)/1728$ and $j=E_4^3/\Delta$ where $\Delta(q)\ne0$ (these are Ramanujan's $P,Q,R$ and
the $\Delta$, $J$ of \cite[\S2.1, p.~115]{Wal97}).  For $q\in\Cp$ with
$0<|q|_p<1$ and $j(q)$ algebraic, the algebraic independence of $E_2(q)$ and $\Delta(q)$ is due to
Bertrand \cite{Ber78,Ber79}; see \cite[Th\'eor\`eme~3, p.~116, and p.~117]{Wal97}, which also records a
different approach by Andr\'e through $G$-functions \cite{And96b}.
The corresponding statement for $q$ and the three Eisenstein series, that
$\trdeg_\Q\Q\bigl(q,E_2(q),E_4(q),E_6(q)\bigr)\ge3$ for every $q\in\Cp$ with $0<|q|_p<1$, is stated by
Waldschmidt \cite[Th\'eor\`eme~4, p.~118]{Wal97}, for $q$ in $\C$ or in $\Cp$, as the main result of
Nesterenko's work; Nesterenko's paper \cite[\S1]{Nes96} proves the complex case, and Waldschmidt
credits quantitative refinements of the statement to Nesterenko and to Philippon
\cite[p.~123]{Wal97}, \cite{Phi98}.  No argument of this paper uses this statement.

\subsection{Results stated where they are used}
\label{sec:2.8}

Each of the following results is stated, or cited with its hypotheses, at the place named.
\begin{itemize}
\item The author's earlier paper \cite{Bak26b} on Andr\'e's $p$-adic periods of CM abelian varieties:
  its Theorem~1, in the framework of \cite[\S2]{AF25} and under the hypotheses of
  \cite[\S1.2 and \S3.4]{Bak26b}, is Proposition~\ref{prop:21.1}; its Theorem~2 (Theorem~5.2 there),
  a lower bound for the transcendence degree of the coefficients of an $\mathsf F$-linear isogeny between
  the special fibres of two CM abelian varieties of different types, with no condition on the
  ramification of $p$, is stated in \S\ref{sec:9.3}.
\item The author's earlier paper \cite{Bak26c} on Morita's $p$-adic gamma function: its Theorems~1, 2
  and~5 and the results of its \S\S3--8 used in Parts~\ref{part:III} and~\ref{part:VII} are cited at their points
  of use (\S\S\ref{sec:9}, \ref{sec:11}, \ref{sec:27} and the sections after it), by the numbering of its Version~2.5.
\item Ogus's formula for the complex periods of an elliptic curve with complex multiplication, and
  for its crystalline Frobenius at the primes inert in the field of complex multiplication, in the
  form stated by Andr\'e \cite[Theorem~I.4.6.3]{And03}, is stated in \S\ref{sec:9.7}.
\item The theorems of Deligne and of Blasius on Hodge classes on abelian varieties, in the tensor
  form used for crystalline comparison coordinates, are stated in \S\ref{sec:28.1}.
\item The theory of mixed Tate motives over $\Z$ of Deligne and Goncharov, Furusho's $p$-adic
  multiple zeta values and Jarossay's results on their Frobenius are recalled in
  \S\ref{sec:58}.
\item The presentation of the tame fundamental group of the projective line minus finitely many
  points \cite[Exp.~XIII, Cor.~2.12]{SGA1} and the correspondence between covers and field
  extensions \cite[Exp.~V, Prop.~8.2]{SGA1} are used in \S\ref{sec:65} and \S\ref{sec:66}.
\end{itemize}

\subsection{Classical inputs}
\label{sec:2.9}

We also use the following classical results, each at its point of use: the endomorphism
algebra of a supersingular elliptic curve \cite[p.~198]{Deu41}, and Deuring's theorems on
supersingular elliptic curves \cite{Deu41}; the Skolem--Noether theorem \cite[Tag~074Q]{Stacks};
Schur's lemma and the double commutant theorem; the decomposition of $\End(V)$ under $\Sp(V)$
(Lemma~\ref{lem:42.4}; cf.\ \cite[\S17.3]{FH91}); the crystalline--de Rham comparison of
Berthelot and Ogus for smooth formal schemes, with its naturality and its compatibility with base
change \cite{BO83}, its naturality also in the form of \cite[proof of Corollary~11.6]{IIK21}, and its
compatibility with pull-backs, cup products and first Chern classes \cite[\S11, p.~58, and Corollary~11.6
and its proof, pp.~61--62]{IIK21}; Coleman's identification of the Chern and curvature pairings of an
abelian variety \cite[Theorem~1.1]{Col98}; the crystalline first Chern class and its functoriality
\cite[Proposition~5.10]{Pet03}; the Gauss--Manin connection of Katz and Oda \cite{KO68}, in the form
of \cite[\S2.1]{FM22}; universal vector extensions and the algebraic connection on them
\cite{FM22,MM74}; the theory of $1$-motives of Deligne, in particular the full faithfulness of the
Hodge realization, the Betti, de Rham and finite realizations and their comparisons, biextensions
and Cartier duality \cite[\S10]{Del74}; the Tannakian description of Mumford--Tate groups of rational mixed
Hodge structures \cite[\S1.3, p.~6, and \S5, p.~18]{Jos14}, and the fact that, for the Hodge realization
of a $1$-motive, the weight $-1$ part of the Lie algebra of the Mumford--Tate group is its nilpotent radical,
so that the kernel of the projection to the group of the graded object is the unipotent radical
\cite[Introduction, p.~2]{Jos14};
the comparison theorem for proper schemes over complete noetherian adic rings \cite{EGA3}; standard
facts on \'etale morphisms, on projective schemes and on abelian varieties \cite{EGA4,Stacks}, with
\cite{vdGM} for ample line bundles on abelian varieties; smooth fine moduli of principally polarized
abelian varieties with full level at least three prime to $p$ \cite{Kar24}; good reduction of
isogenous abelian varieties, the criterion of N\'eron, Ogg and Shafarevich, the extension of
homomorphisms over the integers and the N\'eron property \cite{ST68,BLR90}; Tate's theorem on
homomorphisms of abelian varieties over finite fields \cite[Main Theorem, p.~134]{Tat66}; Hensel's
bound for the different, in the form of \cite[\S\S1.2--1.3]{Ser81}; Chebotarev's density theorem, in
the form of \cite[\S2.1, Th\'eor\`eme~1 and (9)]{Ser81}; Dirichlet's theorem on primes in
progressions; weak approximation; heights of algebraic numbers and their Mahler measures
\cite[\S1]{Smy08}, Northcott's theorem, and the theorem of N\'eron and Tate on heights on abelian
varieties in the form of \cite[Th\'eor\`eme~3]{Lan64}; the trace of Frobenius of an elliptic curve
over a finite field \cite[Theorem~4.1]{Wat69}; and the description of homomorphisms of complex
abelian varieties by their period lattices, with their field of definition \cite[Chapter~I,
Theorem~2.9 and Corollary~16.4]{Mil08}.

\subsection{The framework of Ancona and Fr\u{a}\c{t}il\u{a}}
\label{sec:2.10}

We work in the categories of \cite[\S2]{AF25}: motives over $k_0$ with rational
coefficients and good reduction at the place determined by $k_0\hookrightarrow\Cp$, built
from homological motives for which homological and numerical equivalence agree and the
sign K\"unneth condition holds, together with their reductions.  For the category
generated by $h^1$ of products of elliptic curves these conditions are known, as recorded
in \cite[\S2, items (3) and (6)]{AF25}, after Lieberman \cite{Lie68} and Spie\ss{} \cite{Spi99}.
An algebraic class on the special fibre of an object $M$ defines, through crystalline
cohomology and the comparison of Berthelot and Ogus, a vector in $H_\dR(M)\otimes\Cp$;
its coordinates in an algebraic basis are the $p$-adic periods of $M$.  The comparison of Berthelot and Ogus
\cite[(2.4.2) and Corollary~2.5]{BO83} agrees with the comparison of Berthelot used in \cite[(3.1)]{AF25} whenever
the absolute ramification index of the field of good reduction is at most $p-1$, which is when the latter is
defined \cite[(2.6)(i)]{BO83}; beyond that range we use it in its place.  The algebra
$\cP_p(\langle M\rangle)\subset\Cp$ is generated over $k_0$ by the $p$-adic periods of all
objects of $\langle M\rangle$ \cite[Definition~5.8]{AF25}.  The homogeneous space $\cH_M$
is, after a choice as in \cite[Theorem~4.4]{AF25}, the quotient of the de Rham Tannakian
group of $\langle M\rangle$ by the Tannakian group of its reduction with its algebraic
classes \cite[Theorems~6.3 and~6.4]{AF25}, and
$\trdeg_{k_0}\cP_p(\langle M\rangle)\le\dim\cH_M$ \cite[Proposition~6.10]{AF25}.  A motive
is \emph{unramified above $p$} if $p$ is unramified in the endomorphism field of every CM
object of $\langle M\rangle$ \cite[Definition~7.6]{AF25}.

\begin{citedconj}[Ancona--Fr\u{a}\c{t}il\u{a}, {\cite[Conjecture~8.3]{AF25}}]
Let $M$ be a motive over $k_0$ with rational coefficients and good reduction that is
unramified above $p$.  Then $\cH_M$ is an irreducible variety and
$\trdeg_{k_0}\cP_p(\langle M\rangle)=\dim\cH_M$.
\end{citedconj}

Conjecture~8.1 of \cite{AF25} is the corresponding statement for the subalgebra of periods
of the motivic classes of an individual object, and by \cite[Corollary~8.5]{AF25} it follows
for every object of $\langle M\rangle$ from Conjecture~8.3 for $M$.  By
\cite[Proposition~8.4(1)(c)]{AF25}, Conjecture~8.3 holds for $M$ if and only if $\cH_M$ is
irreducible and the point of $\cH_M$ defined by the crystalline comparison lies over its
generic point.

\part{The engine}\label{part:I}
This part states the one-prime exclusion theorem (Theorem~\ref{thm:3.1}), on which the proofs of
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:G} and~\ref{thm:H} rest, and proves the
lemma on the crystalline transport over a residue disc (Lemma~\ref{lem:4.1}), which holds at every
prime and every ramification index.  The proof of the exclusion theorem is in Part~\ref{part:XIV}.

\section{The one-prime exclusion theorem}
\label{sec:3}

\subsection{Data}
\label{sec:3.1}

Fix a number field $F\subset\Qbar$ containing an imaginary quadratic field $F_{\rm im}$ (for instance $\Q(i)$), a complex embedding $\sigma_0$ of $F$,
and a finite place $v_0$ of $F$ above $p$, with completion $F_{v_0}$.  Fix a finite list
of pairs $(A_j,A_j^\cen)$, $1\le j\le n$, of abelian varieties over $F$ of dimensions
$g_j\ge1$ with good reduction at $v_0$.  We call $A_j$ the \emph{original} and $A_j^\cen$
the \emph{central} member of the pair; the pairs are ordered, and a pair may be repeated.
For each pair we require the following.

\begin{enumerate}[label=(D\arabic*)]
\item \emph{A common family.}  There are a smooth affine scheme $S_j$ over the
localization $\cO_{F,(v_0)}$, an abelian scheme $\cA_j\to S_j$, and two sections
$s_{j,1},s_{j,0}\in S_j(\cO_{F,(v_0)})$ with the same reduction $\bar x_j$, whose fibres
are $A_j$ and $A_j^\cen$.  The special fibres of $A_j$ and $A_j^\cen$ are identified with
$\cA_{j,\bar x_j}$; we call this identification the \emph{marking}.
\item \emph{Frames.}  Algebraic bases over $F$ of the Lie algebras of the universal vector
extensions $A_j^\natural$ and $(A_j^\cen)^\natural$, and, at each complex embedding of $F$,
bases of the integral homology lattices of the conjugate varieties; for an embedding of a
larger field we use the basis of its restriction to $F$.  We write $\Omega_\orig$ and
$\Omega_\cen$ for the block-diagonal period matrices of the originals and of the centrals
in these bases (\S\ref{sec:2.3}); at the distinguished embedding $\sigma_0$ we use the
fixed homology bases.
\end{enumerate}

Condition (D1) holds, after a finite extension of $F$, for two principally polarized abelian
varieties with good reduction and a common polarized marking of their special fibres: take a
full level structure of level at least three and prime to $p$ that matches under reduction,
and use an affine open neighbourhood of the common special point in the smooth fine moduli
scheme \cite[Theorems~2.4 and~2.6]{Kar24}; it contains both sections, since open sets are
stable under generization.  Here, after the finite extension, the level structures are defined
over $F$, and they extend over $\cO_{F,(v_0)}$ to level structures of the abelian schemes, because the $n$-torsion of an
abelian scheme on which $n$ is invertible is finite \'etale over the base (as in the proof of
Lemma~\ref{lem:4.4}(1)), its $F$-points extend by the valuative criterion of properness, and a
morphism of finite \'etale schemes over the discrete valuation ring $\cO_{F,(v_0)}$ that is an isomorphism on the
generic fibre is an isomorphism; the polarizations extend by the N\'eron mapping property, since an abelian
scheme is the N\'eron model of its generic fibre \cite[\S1.2, Proposition~8]{BLR90},
\cite[Theorem~3.7 and the sentence after it]{Lor17}.
So each variety, with its polarization and level structure, is an $\cO_{F,(v_0)}$-point of the
moduli scheme, and the two points have the same reduction because the level structures match.
For elliptic curves a pointed isomorphism respects the canonical principal polarization, so
any two elliptic curves with good reduction and a common marking of the special fibre
satisfy (D1).

For each pair, \S\ref{sec:4} defines the marked crystalline comparisons
$c_{j,1}$ and $c_{j,0}$ of $\Lie A_j^\natural$ and $\Lie(A_j^\cen)^\natural$ with the
crystalline homology of the common special fibre, and the \emph{true transport}
\[
  K_{j,*}=c_{j,0}^{-1}c_{j,1}\in\GL_{2g_j}(F_{v_0}),
\]
the matrix in the Lie frames of the transport from the original to the central Lie algebra
(Lemma~\ref{lem:4.1}(3)).  Write $K_*$ for the block-diagonal matrix of the $K_{j,*}$.

\emph{Torsion matching.}  For $N\ge1$ prime to $p$ let $F_N$ be the field generated over
$F$ by all $N$-torsion points of the originals and centrals and the $N$-th roots of unity.
Fix an extension of $\sigma_0$ to $F_N$.  Let $v$ be a place of $F_N$ above $v_0$ (a
\emph{receiving place}) and $\sigma$ a complex embedding of $F_N$ (an \emph{outgoing
embedding}).  At a complex embedding the integral homology labels the $N$-torsion: a label
$\theta\in N^{-1}\Z^{2g_j}/\Z^{2g_j}$ corresponds to the point $\exp(\Omega\theta)$.  Since
$p\nmid N$, reduction at $v$ is a bijection from the $N$-torsion of $A_j$ and of $A_j^\cen$
onto the $N$-torsion of the common special fibre: Lemma~\ref{lem:4.4}(1), applied with
$K=F_{v_0}$, $S=\Spec\cO_K$, $n=0$, $s_0=s_1$, $\lambda=\pi_K$ and $u_*=\pi_K^2$ (so that $K'=K$), gives each
$N$-torsion point of the special fibre exactly one lift to an $N$-torsion point over the ring of integers
of an unramified extension of $K$; this lift is a point of $A_j[N](F_N)$, respectively
$A_j^\cen[N](F_N)$, because $F_N$ contains all the $N$-torsion points over $\Qbar$, and these are all the
$N$-torsion points over $\overline{\Q}_p$; and an $N$-torsion point over a finite extension of $F_{v_0}$
extends over its ring of integers, by properness, and is then that lift, by the uniqueness of lifts along
nilpotent thickenings in the proof of Lemma~\ref{lem:4.4}(1).  The \emph{matching} $G_0=G_0(v,\sigma)$ is
the composite: original labels at the distinguished embedding $\sigma_0$, then the points of
$A_j[N]\subset A_j(F_N)$ they label, then reduction at $v$, then the inverse of reduction from
$A_j^\cen[N]$, then central labels at $\sigma$.  It is an isomorphism from $V_\orig/NV_\orig$ to
$V_\cen/NV_\cen$, where $V_\orig$ and $V_\cen$ are the direct sums of the integral homology
lattices of the originals and of the centrals.

\emph{Rounding in $F_{\rm im}$.}  Fix an integral generator $\omega_{\rm im}$ of the ring of integers of $F_{\rm im}$, so that
$\cO_{F_{\rm im}}=\Z+\Z\omega_{\rm im}$; its absolute value $|\omega_{\rm im}|$ is the same at both complex embeddings of $F_{\rm im}$.
For an integer $r\ge0$, an \emph{$F_{\rm im}$-dyadic number with $r$ binary places} is an element
$(u+u'\omega_{\rm im})2^{-r}$ of $F_{\rm im}$ with $u,u'\in\Z$.  It has the same absolute value at both complex
embeddings of $F_{\rm im}$; it is integral at every finite place not above $2$; and at each place above $2$
its individual size \textup{(}\S\ref{sec:2.1}\textup{)} is at most $r$.  To \emph{round} a
complex number $c$ to $r$ binary places is to replace it by such a number whose image under $\sigma_0$
lies within $(1+|\omega_{\rm im}|)2^{-r-1}$ of $c$: as $\sigma_0(\omega_{\rm im})$ is not real,
$2^rc=x+y\,\sigma_0(\omega_{\rm im})$ with $x,y$ real, and we take for $u$ and $u'$ integers nearest to $x$
and $y$.  For $F_{\rm im}=\Q(i)$ and $\omega_{\rm im}=i$ these are the Gaussian dyadic numbers, and the rounding
rounds the real and imaginary parts.

\subsection{Sizes}
\label{sec:3.2}

Fix $k\ge2$.  Let $d$ be the total rank of $V_\orig$, put $L=V_\orig^{\otimes k}$,
$L_\cen=V_\cen^{\otimes k}$ and $b=d^k$, and use ordered tensor powers throughout.  For a
prime $\ell\ne p$, an integer $1\le w\le b$ and a real number $h_0\ge1$, put
\[
  m=\ell^w,\qquad N=m^k,
\]
and fix the exponents
\[
  \alpha_0=\frac1{100bk},\qquad 0<\eta\le\frac{\alpha_0}{20},\qquad 0<\delta\le\frac1{100b}.
\]
A row $f\in\Z^b$, in the coordinates dual to a fixed basis of $L$, acts on $L/NL$, and
$\exp(\tau f(\lambda)/N)$ is well defined for $\lambda\in L/NL$.

\subsection{The theorem}

\begin{theorem}\label{thm:3.1}
Let the data of \S\textup{\ref{sec:3.1}} and the exponents of
\S\textup{\ref{sec:3.2}} be fixed, and fix the implied constants in the conditions
below.  There is $\ell_0$ such that the following three conditions cannot hold together for
any prime $\ell>\ell_0$, any $1\le w\le b$, any real number $h_0\ge1$ with $h_0=O(\ell^\eta)$, and
any subgroup $S\subset L/NL$ of index $m$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Conditioning.)}  There is a tensor $u$ in the $k$-th ordered tensor power of
  the direct sum of the original Lie frames, with rational coordinates, with $|u|=O(1)$,
  numerators and a common denominator of logarithmic size $O(h_0+\log m)$, and
  $L_v(u)=O(h_0+\log m)$ at every receiving place, such that, with
  $h=(\tau\Omega_\orig^{-1})^{\otimes k}u\in L\otimes\C$ at $\sigma_0$, the $N^b$ functions
  \begin{equation}\label{eq:3.1}
    \lambda\longmapsto\exp(\tau f(\lambda)/N)\exp\bigl(t\,f(h)\bigr)
    \qquad(f\in[0,N)^b\cap\Z^b)
  \end{equation}
  of $\lambda\in S$ with values in $\C[t]/t^m$ form a basis of that space of functions,
  with log norm and inverse log norm $O(m(h_0+\log m))$ in the basis of delta functions
  times monomials $t^j$.
\item \textup{(A polynomial replacement.)}  There is a polynomial $H(K,y)$ of fixed degree
  with coefficients in $F$, in variable block transports $K=(K_j)_j$ with independent
  entries (identical pairs may share a block) and in a fixed number of extra scalar
  variables $y$, whose coefficient tuple has joint size, common-denominator size and
  individual sizes at the receiving places $O(h_0+\log m)$ and archimedean magnitudes at
  most $m^{O(1)}$ at every embedding, and there are $y_*$ in $\Cp$ such that
  \[
    \bigl|H(K_*,y_*)-u\bigr|_{v_0}\le2^{-m^2}.
  \]
\item \textup{(Receiving spaces of large index.)}  For every receiving place $v$, every
  outgoing embedding $\sigma$, and every tuple $(K,y)$ of integers in which every block
  $K_j$ is strictly diagonally dominant, the vector
  \[
    h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,y)\in L_\cen\otimes\C,
  \]
  computed at $\sigma$, lies in $W'\otimes\C$ for a nonzero subspace $W'\subset
  L_\cen\otimes\Q$ whose saturated lattice has a basis with entries of absolute value at
  most $\ell^\delta$, and
  \[
    \bigl[L_\cen/NL_\cen:S'+W'_N\bigr]\ge\ell,
  \]
  where $S'=G_0(v,\sigma)^{\otimes k}S$ and $W'_N$ is the reduction modulo $N$ of the
  saturated lattice of $W'$.  The space $W'$ may depend on $(v,\sigma,K,y)$.
\end{enumerate}
\end{theorem}

The conditions use the actual torsion matching and the actual transports.  In (iii) a
common scalar unit acting on the tensor labels does not change $S'$.  The theorem is a
non-existence statement for each sufficiently large $\ell$; equivalently, (i)--(iii)
cannot hold along any sequence of primes $\ell\to\infty$ with uniform implied constants.
All bounds, including those at the individual receiving places and complex embeddings,
are uniform in $\ell$, $w$, $h_0$ and $S$, and the field $F$ and all fixed data are chosen
before $\ell$.

The proof is given in Sections~\ref{sec:84}--\ref{sec:87}.  It uses
\cite[Theorem~1.1]{ATG}, the classical comparison of \S\ref{sec:4}, and the
elementary and analytic arguments written there; it does not use the period or subspace
inputs of \S\S\ref{sec:2.3}--\ref{sec:2.5}, which enter only when the hypotheses are
established for a particular test.

\section{Marked crystalline transport on a residue disc}
\label{sec:4}

This section proves the comparison statement used in the exclusion theorem: on a scaled
residue disc through two lifts of one marked special fibre, the Lie algebra of the
universal vector extension, with the Gauss--Manin connection, has a horizontal
trivialization over the whole closed disc, with Tate-algebra entries and with fibres the
marked crystalline comparisons.  The statement is classical in substance: over the disc the
family and the constant family have the same special fibre, and the comparison of Berthelot
and Ogus identifies their de Rham cohomologies.  We write it out because the exclusion
theorem needs a bound on the transport over a disc of radius strictly larger than the
distance between the two lifts, at any ramification, and a short-radius solution of the
differential equation would not give one (Remark~\ref{rem:4.3}).

\subsection{Setting}
\label{sec:4.1}

Throughout this section $z=(z_1,\dots,z_n)$ denotes \'etale coordinates, as in (H4), not the frame of
\S\ref{sec:1.1}; $|\cdot|$ is the absolute value on $\overline{\Q}_p$ with
$|p|=p^{-1}$, $|M|$ is the largest entry norm of a matrix, and for a formal power series
$G(u)=\sum_hG_hu^h$ with vector or matrix coefficients and $r>0$ we put
$\|G\|_r=\sup_h|G_h|r^h\in[0,\infty]$.  If $|\lambda|=r$, then $\|G\|_r<\infty$ together
with $G_h\lambda^h\to0$ says that $G(\lambda t)$ lies in the Tate algebra, and $\|G\|_r$ is
its Gauss norm.  If $\nabla_De_k=\sum_j\Gamma_{jk}e_j$ in a frame $e$, then $\sum_kx_ke_k$ is
horizontal if and only if $Dx=-\Gamma x$.

\begin{enumerate}[label=(H\arabic*)]
\item \emph{The local field.}  $p$ is any prime, and $K$ is a finite extension of $\Q_p$, of
arbitrary ramification, with ring of integers $\cO_K$, uniformizer $\pi_K$ and residue field
$\kappa$.
\item \emph{The family.}  $S$ is a smooth affine $\cO_K$-scheme of relative dimension
$n\ge0$, and $A\to S$ is an abelian scheme of relative dimension $g\ge1$.
\item \emph{Two sections through one special point.}  $s_0,s_1\in S(\cO_K)$ have the same
reduction $\bar x\in S(\kappa)$.  Put $A_0=A_{\bar x}$.  The markings are the canonical
identifications $A_{s_i}\otimes_{\cO_K}\kappa=A_0$.  The section $s_1$ is the original and
$s_0$ the central one.
\item \emph{\'Etale coordinates.}  $z=(z_1,\dots,z_n)\in\cO(S)^n$ defines an \'etale morphism
$S\to\A^n_{\cO_K}$.  (Replace $S$ by an affine open neighbourhood of $\bar x$; it contains
$s_0$ and $s_1$, since open sets are stable under generization.  Then $\Omega^1_{S/\cO_K}$
is free on the $dz_i$.)
\item \emph{The step and the radius.}  $u_*\in\overline K$ satisfies $0<|u_*|<1$, the slopes
$a_i=(z_i(s_1)-z_i(s_0))/u_*$ satisfy $|a_i|\le1$, and $\lambda\in\overline K$ satisfies
\[
  |u_*|<|\lambda|<1 .
\]
$K'$ is a finite extension of $K$ containing $u_*$ and $\lambda$, with ring $\cO'$,
uniformizer $\pi'$ and residue field $\kappa'$.  Put $r_\lambda=|\lambda|$ and
$t_*=u_*/\lambda$, so $|t_*|<1$.
\item \emph{The Lie frame and the connection.}  $A^\natural$ is the universal vector
extension of $A$ over $S$, with structure morphism $\varpi$ and zero section $\varepsilon$.
The modules $\Lie A^\natural$ and $H^1_\dR(A/S)$ are locally free of rank $2g$ and in
canonical perfect duality $\Lie A^\natural\cong H^1_\dR(A/S)^\vee$ after inverting $p$,
compatibly with base change \cite[p.~1 and Propositions~2.4 and~2.7]{FM22}, after
\cite[Ch.~I]{MM74}; we take the duality to be the composite
$H^1_\dR(A/S)\cong\varpi_*\Omega^1_{A^\natural/S}\cong\varepsilon^*\Omega^1_{A^\natural/S}
=(\Lie A^\natural)^\vee$ of \cite[Propositions~2.7 and~2.4]{FM22}.  That is, it is the
evaluation pairing of $\Lie A^\natural=(\varepsilon^*\Omega^1_{A^\natural/S})^\vee$ with
$\varepsilon^*\Omega^1_{A^\natural/S}\cong H^1_\dR(A/S)$; the same pairing is used for $c_B$
in (H7) and for $\nabla^\natural=\nabla_\GM^\vee$ in Step~5 of the proof, and it is the
identification under which \cite[Proposition~3.5]{FM22} is stated.  This is the covariant
convention: over $\C$ the period lattice $H_1(A,\Z)\subset H^1_\dR(A)^\vee=\Lie A^\natural$ is
the kernel of the exponential \cite[(2.2)]{FM22}.  The connection $\nabla_\GM$ on $H^1_\dR$
is the Gauss--Manin connection of Katz and Oda, with continuous differentials on formal
schemes, as defined in Step~2 of the proof below; on $H^1_\dR(X/\mathcal R)\otimes K'$, for
the abelian scheme $X$ over $\mathcal R=\cO'\langle t\rangle$ of Lemma~\ref{lem:4.1}, it is read
through the identification of Step~2 with $H^1_\dR(\mathfrak X/\mathfrak T)\otimes K'$, where
$\mathfrak T=\Spf\mathcal R$ and $\mathfrak X$ is the $\pi'$-adic completion of $X$.
$\nabla^\natural$ is the connection
on $\Lie A^\natural_K$ over $S_K$ induced by the canonical $D$-group structure of
$A_K^\natural$ \cite[Theorem~3.4]{FM22}: the contragredient of the action of the lifts of
derivations on $\varepsilon^*\Omega^1_{A^\natural/S}$.  $e=(e_1,\dots,e_{2g})$ is a basis of
$\Lie A^\natural[1/p]$ over $\cO(S)[1/p]$, and $\Gamma_i\in M_{2g}(\cO(S)[1/p])$ is defined by
$\nabla^\natural_{\partial_{z_i}}e_k=\sum_j(\Gamma_i)_{jk}e_j$.
\item \emph{The comparisons.}  $H_K=H^1_\crys(A_0/W(\kappa))\otimes_{W(\kappa)}K$, of dimension
$2g$.  For a lift $B$ of $A_0$ over the ring of integers $\cO_{L_B}$ of a finite extension $L_B/K$,
with marking $B\otimes\kappa_{L_B}=A_0\otimes_\kappa\kappa_{L_B}$, let
$\sigma_B\colon H^1_\dR(B)\otimes L_B\to H_K\otimes_KL_B$ be the isomorphism of Berthelot and
Ogus: the isomorphism $\sigma(\widehat B)$ of \cite[(2.4.2)]{BO83} for the $\pi_{L_B}$-adic
completion $\widehat B$, composed with the comparison
$H^1_\dR(B/\cO_{L_B})\cong H^1_\dR(\widehat B/\cO_{L_B})$ of Step~2 of the proof below, with the
marking, and with the identification
$H^1_\crys(A_0\otimes\kappa_{L_B}/W(\kappa_{L_B}))\otimes L_B=H_K\otimes_KL_B$.  This is
\cite[Corollary~2.5]{BO83} for the smooth proper $\cO_{L_B}$-scheme $B$, which Berthelot and Ogus
derive from (2.4) by Grothendieck's comparison theorem.  The last identification is the bottom
arrow of the commutative square of \cite[(2.7)]{BO83}, with $V=\cO_K$, $V'=\cO_{L_B}$, $\mathbf X$ a
smooth formal lift of $A_0$ over $\cO_K$ (for instance $\widehat{A_{s_0}}$) and
$\mathbf X'=\mathbf X\times_{\Spf V}\Spf V'$.  It is an isomorphism after $\otimes_KL_B$ because
the other three arrows are: the comparison over $K$, the comparison over $L_B$, and the de Rham
base change, which is an isomorphism since $V\to V'$ is finite, so that
$\Omega^\bullet_{\mathbf X'/V'}=\Omega^\bullet_{\mathbf X/V}\otimes_VV'$.  Put
\[
  c_B=(\sigma_B^{-1})^\vee\colon\Lie B^\natural_{L_B}\to H_K^\vee\otimes L_B .
\]
Write $\sigma_i,c_i$ for $B=A_{s_i}$.  Fix a $K$-basis of $H_K^\vee$; $c_i$ also denotes the
matrix of $c_i$ in the bases $e(s_i)$ and this one.
\end{enumerate}

The \emph{formal path} is the continuous $\cO_K$-algebra map
$\gamma\colon\widehat\cO_{S,\bar x}\to\cO'[[u]]$ with $\gamma(z_i-z_i(s_0))=a_iu$ (it exists by
Step~1 below).  Put $D_a=\sum_ia_i\partial_{z_i}$ and
$\Gamma_{\rm path}(u)=\sum_ia_i\gamma(\Gamma_i)\in M_{2g}(K'[[u]])$, the matrix of
$\nabla^\natural_{D_a}$ along the path.  The \emph{horizontal Lie transport} is the unique
$L(u)\in\GL_{2g}(K'[[u]])$ with
\begin{equation}\label{eq:4.1}
  \frac{dL}{du}=-\Gamma_{\rm path}(u)\,L,\qquad L(0)=1 .
\end{equation}
In the frame $e$ it is horizontal transport of $\Lie A^\natural$ from the central fibre to the
moving one, normalized at $0$.

\subsection{The lemma}

\begin{lemma}\label{lem:4.1}
Assume \textup{(H1)--(H7)}, and put $\mathcal R=\cO'\langle t\rangle$ and
$\mathfrak T=\Spf\mathcal R$.
\begin{enumerate}[label=\textup{(\arabic*)},start=0]
\item \textup{(The disc.)}  There is a unique morphism $g\colon\Spec\mathcal R\to S$ with
  $g^*z_i=z_i(s_0)+a_i\lambda t$ whose reduction $\A^1_{\kappa'}\to S$ factors through
  $\bar x$.  It satisfies $g(0)=s_0$ and $g(t_*)=s_1$, and $g$ is the composite of $\gamma$
  with $u\mapsto\lambda t$ on $\widehat\cO_{S,\bar x}$.  The abelian scheme
  $X=A\times_{S,g}\Spec\mathcal R$ has constant reduced special fibre:
  $X\otimes_{\mathcal R}\kappa'[t]=(A_0\otimes_\kappa\kappa')\times_{\kappa'}\A^1_{\kappa'}$,
  canonically, the projection to $A_0$ being the marking.
\item \textup{(Horizontal trivialization over the closed disc.)}  There is an isomorphism
  of $K'\langle t\rangle$-modules with connection
  \[
    \Psi\colon\bigl(H_K^\vee\otimes_KK'\langle t\rangle,\ 1\otimes d\bigr)\xrightarrow{\ \sim\ }
    \bigl(g^*\Lie A^\natural\otimes_{\mathcal R}K'\langle t\rangle,\ g^*\nabla^\natural\bigr),
  \]
  where $(g^*\nabla^\natural)_{d/dt}(g^*m)=\lambda\,g^*(\nabla^\natural_{D_a}m)$.  For every
  $t_1\in\cO'$ its fibre at $t=t_1$ is $\Psi_{t_1}=c_{A_{g(t_1)}}^{-1}$; in particular
  $\Psi_0=c_0^{-1}$ and $\Psi_{t_*}=c_1^{-1}$.  Dually, $\Phi=(\Psi^\vee)^{-1}$ is a horizontal
  isomorphism $(H_K\otimes K'\langle t\rangle,1\otimes d)\cong(H^1_\dR(X/\mathcal R)\otimes
  K',\nabla_\GM)$ with $\Phi_{t_1}=\sigma_{A_{g(t_1)}}^{-1}$.
\item \textup{(Tate-algebra entries and the bound.)}  $L(\lambda t)$ and $L(\lambda t)^{-1}$
  lie in $\GL_{2g}(K'\langle t\rangle)$.  In particular
  $C_L=\max(\|L\|_{r_\lambda},\|L^{-1}\|_{r_\lambda})<\infty$, that is,
  $|L_h|,|(L^{-1})_h|\le C_Lr_\lambda^{-h}$ for all $h$.  The membership in
  $\GL_{2g}(K'\langle t\rangle)$ is equivalent to the existence of an integer $a_L\ge0$ with
  $\pi'^{a_L}L(\lambda t)^{\pm1}\in M_{2g}(\cO'\langle t\rangle)$.  The constant
  $C_L$ depends only on $(A/S,e,s_0,s_1,z,u_*,\lambda)$.  Since $\lambda$ is arbitrary in
  \textup{(H5)}, $L$ converges on the open disc $|u|<1$.
\item \textup{(The end point.)}  $L(u_*)=\sum_hL_hu_*^h$ converges, and
  \[
    L(u_*)=c_1^{-1}c_0,\qquad K_*:=L(u_*)^{-1}=c_0^{-1}c_1 .
  \]
  These matrices have entries in $K$, and they depend only on $(A/S,s_0,s_1,e)$ and the
  basis of $H_K^\vee$, not on $z$, $u_*$, $\lambda$ or $K'$.  Moreover $|L(u_*)|\le C_L$ and
  $|K_*|\le C_L$.
\item \textup{(The tail.)}  Let $G(u)=\sum_hG_hu^h$ have coefficients in a
  finite-dimensional $K'$-space with the maximum norm, and suppose that $G(\lambda t)$ has
  coefficients in $K'\langle t\rangle$, with Gauss norm $\|G\|_{r_\lambda}$.  Then for every
  $H\ge0$
  \[
    \Bigl|G(u_*)-\sum_{h\le H}G_hu_*^h\Bigr|\le\|G\|_{r_\lambda}
    \bigl(|u_*|/|\lambda|\bigr)^{H+1}.
  \]
\item \textup{(Isogenies.)}  Let $\phi\colon A_{s_0}\to A_{s_1}$ be a homomorphism of
  abelian schemes over $\cO_K$ with special action $a=\phi\otimes\kappa\in\End(A_0)$ in the
  markings.  Put $D=\Lie(\phi^\natural)\otimes K$, a matrix in the frames $e(s_0)$ and
  $e(s_1)$, and $a_*=((a^*)_\crys\otimes K)^\vee$ on $H_K^\vee$.  Then
  \[
    c_1D=a_*c_0,\qquad DK_*=c_1^{-1}a_*c_1 .
  \]
\end{enumerate}
\end{lemma}

\begin{remark}\label{rem:4.2}
For a finite list of pairs with one $u_*$ and one $\lambda$, apply the lemma to the fibre
product of the bases over $\cO_K$ with the product abelian scheme; the frame, the connection
and the transport are block diagonal, and (0)--(5) hold blockwise with
$C_L=\max_jC_L^{(j)}$.  Here $u_*$ is chosen to divide $z_i(s_1)-z_i(s_0)$ for every coordinate
of every pair, so that all slopes satisfy $|a_i|\le1$; the fibre product of the bases is smooth and
affine over $\cO_K$, with \'etale coordinates the concatenation of those of the factors, and its two
sections and its special point are the tuples of those of the pairs.  When $s_0=s_1$, any $u_*$ is allowed, $a=0$, $L\equiv1$ and $K_*=1$.
The lemma does not assert $a_L=0$.
\end{remark}

\subsection{Proof of Lemma~\ref{lem:4.1}}

\emph{Step 1: the disc and its reduced special fibre.}  Put $w_i=z_i-z_i(s_0)$.  The point
$\bar x$ and its image $z(\bar x)$ both have residue field $\kappa$, and $z$ is \'etale at
$\bar x$, so $z$ induces an isomorphism of complete local rings \cite[17.6.3]{EGA4},
\cite[Tag~039M]{Stacks}.
The maximal ideal of $\cO_K[Z_1,\dots,Z_n]$ at $z(\bar x)$ is
$(\pi_K,Z_1-z_1(s_0),\dots,Z_n-z_n(s_0))$, and $\cO_K$ is complete, so
\[
  \widehat\cO_{S,\bar x}=\cO_K[[w_1,\dots,w_n]] .
\]
Let $B$ be an $\cO_K$-algebra complete and separated for an ideal $I\ni\pi_K$.  A continuous
$\cO_K$-algebra map $\cO_K[[w]]\to B$ is determined by the images of the $w_i$, which are
topologically nilpotent, and any tuple in $I$ defines one.  In the uses below $I$ is $(\pi',u)$
in $\cO'[[u]]$, or $\pi'\mathcal R$, or the maximal ideal of a valuation ring.

Since $a_iu\in(u)$, there is a unique continuous $\gamma\colon\cO_K[[w]]\to\cO'[[u]]$ with
$\gamma(w_i)=a_iu$.  The map $\iota_\lambda\colon\cO'[[u]]\to\mathcal R$,
$\sum c_hu^h\mapsto\sum c_h\lambda^ht^h$, is a ring homomorphism because
$|c_h\lambda^h|\le r_\lambda^h\to0$; for $c\in\cO'$ with $|c|<1$, evaluation
$\ev_c\colon\cO'[[u]]\to\cO'$ is a ring homomorphism, and
$\ev_{t_1}\circ\iota_\lambda=\ev_{\lambda t_1}$ for $t_1\in\cO'$.  Put
$g^\sharp=\iota_\lambda\circ\gamma\circ(\cO(S)\to\widehat\cO_{S,\bar x})$.  Then
$g^\sharp(z_i)=z_i(s_0)+a_i\lambda t$; this uses $r_\lambda<1$ and $|a_i|\le1$.

Reduce modulo $\pi'$.  The images of $\pi_K$ and of $g^\sharp(w_i)=a_i\lambda t$ vanish in
$\kappa'[t]$, since $|a_i\lambda|<1$.  So $g^\sharp\otimes\kappa'$ kills the maximal ideal of
$\bar x$ and factors as $\cO(S)\to\kappa\to\kappa'\subset\kappa'[t]$.  This is the constancy,
and it holds because $|\lambda|<1$.  If $g'$ is another morphism with
$g'^*z_i=z_i(s_0)+a_i\lambda t$ whose reduction factors through $\bar x$, then $g'^\sharp$ maps
the maximal ideal of $\bar x$ into $\pi'\mathcal R$, so it extends uniquely to
$\widehat\cO_{S,\bar x}\to\mathcal R$, and it sends $w_i\mapsto a_i\lambda t$; hence $g'=g$.

For $t_1\in\cO'$ write $g(t_1)=\ev_{t_1}\circ g^\sharp\in S(\cO')$.  Each $s_j^\sharp$ factors
continuously through $\cO_K[[w]]$ with $s_j^\sharp(w_i)=z_i(s_j)-z_i(s_0)$.  Now $g(0)$ sends
$w_i\mapsto0=s_0^\sharp(w_i)$, and $g(t_*)$ sends $w_i\mapsto a_i\lambda t_*=a_iu_*=
z_i(s_1)-z_i(s_0)$.  Hence $g(0)=s_0$ and $g(t_*)=s_1$, including the case $s_0=s_1$.

The scheme $X$ is an abelian scheme over the noetherian, $\pi'$-adically complete, regular
ring $\mathcal R$, and
$X\otimes_{\mathcal R}\kappa'[t]=(A\times_S\bar x)\times_\kappa\Spec\kappa'[t]=A_0'\times_{\kappa'}
\A^1_{\kappa'}$ with $A_0'=A_0\otimes_\kappa\kappa'$.  For $t_1\in\cO'$ the fibre
$X_{t_1}=A_{g(t_1)}$ is a lift of $A_0'$, and its marking is the restriction of this
identification, which is the marking of (H3).  The formal scheme $\mathfrak T$ is smooth
and topologically of finite type over $\cO'$, with reduced special fibre $\A^1_{\kappa'}$.
Ramification enters nowhere: $\mathcal R/p\mathcal R=(\cO'/p)[t]$ is not reduced when $K'/\Q_p$
is ramified, and $X\otimes\mathcal R/p$ need not be constant, but nothing below uses
$\mathcal R/p$.  The comparison of Berthelot and Ogus \cite[(2.4)]{BO83} uses the special
fibre modulo the maximal ideal, for any complete discrete valuation ring of mixed
characteristic with perfect residue field.  This proves (0).

\emph{Step 2: the de Rham side over the disc.}  Let $\mathfrak X\to\mathfrak T$ be the
$\pi'$-adic completion of $X$.  It is a smooth proper formal abelian scheme over $\mathfrak T$,
and a smooth formal $\cO'$-scheme, since $\mathfrak T$ is smooth over $\cO'$.  Differentials on
formal schemes are continuous differentials throughout.  For a smooth morphism of smooth
formal $\cO'$-schemes $\mathfrak Y\to\mathfrak B$ with $\mathfrak B$ affine we write
$H^q_\dR(\mathfrak Y/\mathfrak B)=H^q(\mathfrak Y,\widehat\Omega^\bullet_{\mathfrak Y/\mathfrak B})$.

\emph{The Gauss--Manin connection.}  Let $f\colon\mathfrak Y\to\mathfrak B$ be a smooth morphism
of smooth formal $\cO'$-schemes, or of smooth schemes over $\cO_K$, $K$ or $K'$, with
$\mathfrak B$ affine and $\Omega^1_{\mathfrak B}$ free.  Filter the absolute de Rham complex
$\widehat\Omega^\bullet_{\mathfrak Y}$ by base degree,
$F^i=\operatorname{im}(f^*\widehat\Omega^i_{\mathfrak B}\otimes\widehat\Omega^{\bullet-i}_{\mathfrak Y}
\to\widehat\Omega^\bullet_{\mathfrak Y})$.  Smoothness gives the locally split exact sequence
$0\to f^*\widehat\Omega^1_{\mathfrak B}\to\widehat\Omega^1_{\mathfrak Y}\to
\widehat\Omega^1_{\mathfrak Y/\mathfrak B}\to0$, hence
$\mathrm{gr}^0=\widehat\Omega^\bullet_{\mathfrak Y/\mathfrak B}$ and
$\mathrm{gr}^1=f^*\widehat\Omega^1_{\mathfrak B}\otimes\widehat\Omega^{\bullet-1}_{\mathfrak Y/\mathfrak B}$.
The \emph{Gauss--Manin connection}
$\nabla\colon H^q_\dR(\mathfrak Y/\mathfrak B)\to\Omega^1(\mathfrak B)\otimes
H^q_\dR(\mathfrak Y/\mathfrak B)$ is the connecting homomorphism of
$0\to\mathrm{gr}^1\to F^0/F^2\to\mathrm{gr}^0\to0$; here
$H^{q+1}(\mathfrak Y,\mathrm{gr}^1)=\Omega^1(\mathfrak B)\otimes H^q_\dR(\mathfrak Y/\mathfrak B)$
because $\Omega^1_{\mathfrak B}$ is free.  The same definition is used after inverting $p$.  It
satisfies the Leibniz rule $\nabla(a\omega)=da\otimes\omega+a\nabla\omega$ for
$a\in\cO(\mathfrak B)$: lift $\omega$ to $\tilde\omega$ in $F^0/F^2$; the connecting map is
computed from $d\tilde\omega$, and $d(a\tilde\omega)=da\wedge\tilde\omega+a\,d\tilde\omega$.
For algebraic schemes over any base this is the definition of \cite[\S2.1]{FM22}, after
\cite{KO68}; on formal schemes it is the same construction with continuous differentials, and
we take it as the definition.  The proof rests on it: horizontality in Step~3 is the exactness
of the following sequence.  When $\dim\mathfrak B=1$, as for $\mathfrak T$, one has $F^2=0$, and
for $f_{\mathfrak X}\colon\mathfrak X\to\mathfrak T$ the sequence reads
\begin{equation}\label{eq:4.2}
  0\to f_{\mathfrak X}^*\widehat\Omega^1_{\mathfrak T}\otimes\widehat\Omega^{\bullet-1}_{\mathfrak X/\mathfrak T}
  \to\widehat\Omega^\bullet_{\mathfrak X/\cO'}\to\widehat\Omega^\bullet_{\mathfrak X/\mathfrak T}\to0 .
\end{equation}
Two consequences are used below.  (i) A class in the image of
$H^q_\dR(\mathfrak X/\cO')\to H^q_\dR(\mathfrak X/\mathfrak T)$ is horizontal: it lifts to
$H^q(F^0/F^2)$, so the connecting map kills it.  (ii) For $t_1\in\cO'$ the fibre inclusion
$\iota_{t_1}\colon\mathfrak X_{t_1}\hookrightarrow\mathfrak X$ satisfies
$\iota_{t_1}^*(f_{\mathfrak X}^*dt)=d(t_1)=0$, so
$\iota_{t_1}^*\colon\widehat\Omega^\bullet_{\mathfrak X/\cO'}\to
\iota_{t_1*}\widehat\Omega^\bullet_{\mathfrak X_{t_1}/\cO'}$ factors through
$\widehat\Omega^\bullet_{\mathfrak X/\mathfrak T}$; restricting an absolute class to the fibre is
taking the fibre at $t_1$ of its relative image.

\emph{Base change.}  In characteristic $0$, \cite[Proposition~2.7]{FM22} gives canonical
isomorphisms $\varpi_*\Omega^q_{A^\natural/S}\to H^q_\dR(A^\natural/S)\leftarrow H^q_\dR(A/S)$,
the right arrow induced by the projection $\mathrm{pr}_A\colon A^\natural\to A$, and
\cite[Proposition~2.4(i)]{FM22} gives that $\varpi_*\Omega^q_{A^\natural/S}$ is locally free and
that its formation commutes with arbitrary change of base, the only hypothesis on the base
being characteristic $0$.  For a morphism $h\colon S'\to S$ of characteristic $0$, the two
arrows commute with the base-change maps, $\mathrm{pr}_A^*$ by functoriality and the map from closed
relative forms to classes by naturality; the bottom row is \cite[Proposition~2.7]{FM22} for
$A\times_SS'$, since $A^\natural\times_SS'\cong(A\times_SS')^\natural$ \cite[p.~3]{FM22}; and
the left vertical arrow is an isomorphism by \cite[Proposition~2.4(i)]{FM22}.  Hence the
base-change map of $H^q_\dR$ is an isomorphism.  For $h=g_K$ and the abelian scheme
$X[1/p]=A\times_S\Spec K'\langle t\rangle$ over the noetherian ring
$K'\langle t\rangle=\mathcal R[1/p]$ of characteristic $0$ this gives
\[
  g^*\colon H^1_\dR(A_K/S_K)\otimes_{\cO(S_K)}K'\langle t\rangle\xrightarrow{\ \sim\ }
  H^1_\dR(X[1/p]/K'\langle t\rangle)=H^1_\dR(X/\mathcal R)\otimes_{\mathcal R}K'\langle t\rangle ;
\]
the last equality holds because inverting $p$ commutes with cohomology on the quasi-compact
separated $X$, and $\Omega_{X/\mathcal R}[1/p]=\Omega_{X[1/p]/K'\langle t\rangle}$.  Likewise, at
each $t_1\in\cO'$, base change along $\ev_{t_1}$ identifies the fibre with
$H^1_\dR(A_{g(t_1)}/\cO')\otimes K'$.  The basis $e^\vee$ dual to $e$ for the duality of (H6)
pulls back to a $K'\langle t\rangle$-basis $g^*e^\vee$, which specializes to the basis
$e^\vee(g(t_1))$ of each fibre.

\emph{Completion.}  The map $H^1_\dR(X/\mathcal R)\to H^1_\dR(\mathfrak X/\mathfrak T)$ is an
isomorphism.  The Hodge--de Rham spectral sequences of $X/\mathcal R$ and $\mathfrak X/\mathfrak T$
map to each other, and on $E_1$ the map
$H^q(X,\Omega^p_{X/\mathcal R})\to H^q(\mathfrak X,\widehat\Omega^p_{\mathfrak X/\mathfrak T})$ is
an isomorphism by the comparison theorem for a proper scheme over a complete noetherian adic
ring \cite[4.1.5 and 4.1.7]{EGA3}: by the finiteness theorem \cite[3.2.1]{EGA3} the groups
$H^n(X,\mathcal F)$ of coherent sheaves $\mathcal F$ on $X$ are already complete, so (4.1.7.2) gives
$H^n(\mathfrak X,\widehat{\mathcal F})\cong H^n(X,\mathcal F)$.  An isomorphism on $E_1$ of
convergent spectral sequences is an isomorphism on the abutments.  The same holds for
$A_{g(t_1)}$ and its completion $\mathfrak X_{t_1}$, and for every lift $B$ as in (H7).

\emph{The connection.}  Pull-back along $\mathfrak X\to A$, over $\mathfrak T\to S$ and
$\cO_K\to\cO'$, maps $\Omega^\bullet_{A/\cO_K}$ to $\widehat\Omega^\bullet_{\mathfrak X/\cO'}$ and
respects the filtrations by base degree; it kills the image of $F^2_A$, because
$F^2_{\mathfrak X}=0$.  So it induces a morphism from the sequence
$0\to F^1/F^2\to F^0/F^2\to\mathrm{gr}^0\to0$ of $A/S$ to~\eqref{eq:4.2}, and it commutes with
the connecting maps.  On base forms $g^*dz_i=a_i\lambda\,dt$.  Contracting with $d/dt$ and
inverting $p$,
\[
  \nabla^{\mathfrak X/\mathfrak T}_{d/dt}(g^*m)=\lambda\,g^*\bigl(\nabla^{A/S}_{D_a}m\bigr),\qquad
  m\in H^1_\dR(A_K/S_K),
\]
where $\nabla^{A/S}$ is the connection of $A_K/S_K$ defined above, since the construction
commutes with inverting $p$.  The pull-back connection is well defined, because
$\frac d{dt}\circ g^\sharp=\lambda\,g^\sharp\circ D_a$ on $\cO(S)$: both are derivations along
$g^\sharp$ that agree on the $z_i$, and $\Omega^1_{S/\cO_K}$ is free on the $dz_i$.  Hence, under
the two isomorphisms above,
\[
  (H^1_\dR(\mathfrak X/\mathfrak T)\otimes K',\nabla_\GM)=(g^*H^1_\dR(A_K/S_K)\otimes
  K'\langle t\rangle,\ g^*\nabla_\GM)
\]
as modules with connection.  In the frame $g^*e^\vee$ write
$\nabla_{d/dt}(g^*e^\vee_k)=\sum_j(\Gamma^\dR_{\mathfrak T})_{jk}\,g^*e^\vee_j$, with
$\Gamma^\dR_{\mathfrak T}\in M_{2g}(K'\langle t\rangle)$.

\emph{Step 3: horizontal sections over the whole closed disc, with exact fibres.}  The ring
$\cO'$ is a complete discrete valuation ring of mixed characteristic with finite, hence
perfect, residue field, and \cite[(2.4)]{BO83} applies to every smooth formal $\cO'$-scheme;
so any ramification, and $p=2$, are allowed.  Let
\[
  \mathfrak C=\widehat{(A_{s_0}\otimes_{\cO_K}\cO')}\times_{\Spf\cO'}\mathfrak T,
\]
the constant family over the disc.  Both $\mathfrak X$ and $\mathfrak C$ are smooth formal
$\cO'$-schemes, smooth over $\mathfrak T$, and their special fibres are canonically
\[
  \mathfrak X_0=A_0'\times_{\kappa'}\A^1_{\kappa'}\ \ (\text{Step 1}),\qquad
  \mathfrak C_0=(A_{s_0}\otimes\kappa')\times_{\kappa'}\A^1_{\kappa'}=A_0'\times_{\kappa'}\A^1_{\kappa'}
  \ \ (\text{the marking of }s_0).
\]
Let $j\colon\mathfrak C_0\xrightarrow{\sim}\mathfrak X_0$ be the resulting isomorphism over
$\A^1_{\kappa'}$; this is the one place where the constancy of Step~1 is used.  For every
$t_1\in\cO'$, $j$ restricts on the fibres over $\bar t_1$ to the marking
$A_{s_0}\otimes\kappa'=A_0'=A_{g(t_1)}\otimes\kappa'$, because $s_0$ and $g(t_1)$ both reduce
to $\bar x$.  The fibre inclusions
$\iota^{\mathfrak X}_{t_1}\colon\mathfrak X_{t_1}=\widehat{A_{g(t_1)}}\hookrightarrow\mathfrak X$ and
$\iota^{\mathfrak C}_{t_1}\colon\mathfrak C_{t_1}=\widehat{A_{s_0}\otimes\cO'}\hookrightarrow\mathfrak C$,
and the projection $\mathrm{pr}_1\colon\mathfrak C\to\widehat{A_{s_0}\otimes\cO'}$, with
$\mathrm{pr}_1\circ\iota^{\mathfrak C}_{t_1}=\mathrm{id}$, are morphisms of smooth formal
$\cO'$-schemes, and on special fibres
$j\circ(\iota^{\mathfrak C}_{t_1})_0=(\iota^{\mathfrak X}_{t_1})_0$, both being $a\mapsto(a,\bar t_1)$
on $A_0'$.

By \cite[(2.4) and (2.4.2)]{BO83} there are canonical isomorphisms
$\sigma(\mathfrak Y)\colon H^i_\dR(\mathfrak Y/\cO')\otimes K'\cong
H^i_\crys(\mathfrak Y_0/W(\kappa'))\otimes K'$ for every smooth formal $\cO'$-scheme
$\mathfrak Y$.  Properness is not required, so they apply to the total spaces $\mathfrak X$ and
$\mathfrak C$; these absolute groups may be infinite-dimensional (they contain
$H^1_\dR(\mathfrak T/\cO')\otimes K'$), and only linear maps out of them are used.  The
isomorphisms are natural \cite[(2.4.5)]{BO83}: $\sigma(\mathfrak Y)\circ h^*_\dR=h_0^*\circ
\sigma(\mathfrak Y')$ for every morphism $h\colon\mathfrak Y\to\mathfrak Y'$ of smooth formal
$\cO'$-schemes, where $h_0^*$ is crystalline pull-back \cite[(2.1.3)--(2.1.4)]{BO83}.  For the
proper fibres, $\sigma(\mathfrak X_{t_1})$ composed with the completion isomorphism of Step~2 is
$\sigma_{A_{g(t_1)}}$, by the definition in (H7).  Put
\[
  \Theta=\sigma(\mathfrak X)^{-1}\circ(j^*)^{-1}\circ\sigma(\mathfrak C)\colon
  H^1_\dR(\mathfrak C/\cO')\otimes K'\xrightarrow{\ \sim\ }H^1_\dR(\mathfrak X/\cO')\otimes K',
\]
with $j^*$ crystalline pull-back along $j$.  For
$\omega\in H^1_\dR(A_{s_0}\otimes\cO'/\cO')\otimes K'$ put $m(\omega)=\Theta(\mathrm{pr}_1^*\omega)$.
For every $t_1\in\cO'$,
\begin{align*}
  \sigma(\mathfrak X_{t_1})\bigl(\iota^{\mathfrak X*}_{t_1}m(\omega)\bigr)
  &=(\iota^{\mathfrak X}_{t_1})_0^*\,\sigma(\mathfrak X)\,m(\omega)
  =(\iota^{\mathfrak X}_{t_1})_0^*(j^*)^{-1}\sigma(\mathfrak C)\,\mathrm{pr}_1^*\omega
  =(\iota^{\mathfrak C}_{t_1})_0^*\,\sigma(\mathfrak C)\,\mathrm{pr}_1^*\omega\\
  &=\sigma(\mathfrak C_{t_1})\,(\iota^{\mathfrak C}_{t_1})^*\mathrm{pr}_1^*\omega
  =\sigma_{A_{s_0}\otimes\cO'}(\omega),
\end{align*}
by \cite[(2.4.5)]{BO83} for the first and fourth equalities, the crystalline functoriality
$(\iota^{\mathfrak C}_{t_1})_0^*j^*=(\iota^{\mathfrak X}_{t_1})_0^*$, which follows from
$j\circ(\iota^{\mathfrak C}_{t_1})_0=(\iota^{\mathfrak X}_{t_1})_0$ with the fibre marking the
identity, for the third, and $\mathrm{pr}_1\circ\iota^{\mathfrak C}_{t_1}=\mathrm{id}$ for the
last.  Hence
\begin{equation}\label{eq:4.3}
  \iota^{\mathfrak X*}_{t_1}m(\omega)=\sigma_{A_{g(t_1)}}^{-1}\,\sigma_{A_{s_0}\otimes\cO'}(\omega)
  \qquad(t_1\in\cO').
\end{equation}

Let $\mathrm{res}\colon H^1_\dR(\mathfrak X/\cO')\otimes K'\to H^1_\dR(\mathfrak X/\mathfrak T)\otimes K'$
be induced by the quotient map of~\eqref{eq:4.2}.  By (i), every $\mathrm{res}(m)$ is horizontal
for $\nabla_\GM$, as a section over the whole affinoid $\mathfrak T$, that is, in
$H^1_\dR(\mathfrak X/\mathfrak T)\otimes K'$, which is a free $K'\langle t\rangle$-module by
Step~2; by (ii), its fibre at $t_1$ is $\iota^{\mathfrak X*}_{t_1}m$.  Put $H_{K'}=H_K\otimes_KK'$,
identified with $H^1_\crys(A_0'/W(\kappa'))\otimes K'$ by the bottom arrow of the commutative
square of \cite[(2.7)]{BO83}, which is an isomorphism after $\otimes_KK'$ as in (H7), since
$\cO_K\to\cO'$ is finite.  Define
\[
  \Phi\colon H_{K'}\otimes_{K'}K'\langle t\rangle\to H^1_\dR(\mathfrak X/\mathfrak T)\otimes K',
  \qquad\Phi(v\otimes f)=f\cdot\mathrm{res}\bigl(m(\sigma_{A_{s_0}\otimes\cO'}^{-1}v)\bigr).
\]
It is $K'\langle t\rangle$-linear and horizontal from $(H_{K'}\otimes K'\langle t\rangle,1\otimes d)$,
by the Leibniz rule: $\nabla\Phi(v\otimes f)=df\otimes\mathrm{res}(m)+f\,\nabla\mathrm{res}(m)
=df\otimes\mathrm{res}(m)$.  By~\eqref{eq:4.3}, by Step~1 ($g(0)=s_0$, $g(t_*)=s_1$) and
by \cite[(2.7)]{BO83} ($\sigma_{A_{s_i}\otimes\cO'}=\sigma_i\otimes K'$), its fibres are
\begin{equation}\label{eq:4.4}
  \Phi_{t_1}=\sigma_{A_{g(t_1)}}^{-1}\quad(t_1\in\cO'),\qquad\text{in particular}\quad
  \Phi_0=\sigma_0^{-1},\ \ \Phi_{t_*}=\sigma_1^{-1}.
\end{equation}

\emph{Step 4: $\Phi$ is an isomorphism over $K'\langle t\rangle$.}  Write also
$\Phi(t)\in M_{2g}(K'\langle t\rangle)$ for the matrix of $\Phi$ in a $K'$-basis $(v_k)$ of
$H_{K'}$ and the basis $g^*e^\vee$.  Horizontality reads $\Phi'=-\Gamma^\dR_{\mathfrak T}\Phi$, and
$\Phi(0)$ is the matrix of $\sigma_0^{-1}$, so it is invertible.  Put
$\vartheta=\det\Phi(t)\in K'\langle t\rangle$.  Jacobi's formula, the polynomial identity
$\frac d{dt}\det\Phi=\tr(\adj(\Phi)\,\Phi')$, gives
$\vartheta'=-\tr(\adj(\Phi)\Gamma^\dR_{\mathfrak T}\Phi)=-\tr(\Gamma^\dR_{\mathfrak T})\,\vartheta$.

Let $K_1/K'$ be a finite extension and $t_1\in\cO_{K_1}$.  Re-expansion $f(t)\mapsto f(t_1+s)$
is an injective ring homomorphism $K'\langle t\rangle\to K_1\langle s\rangle$ commuting with
$d/dt=d/ds$: it is the restriction of the automorphism $t\mapsto t_1+s$ of $K_1\langle t\rangle$,
whose inverse is $s\mapsto t-t_1$, and both make sense because $|t_1|\le1$.  Suppose
$\vartheta(t_1)=0$.  Then $\tilde\vartheta(s)=\vartheta(t_1+s)\in K_1[[s]]$ satisfies
$\tilde\vartheta'=-\nu\,\tilde\vartheta$, where $\nu(s)=\sum_i\nu_is^i$ is
$\tr\Gamma^\dR_{\mathfrak T}(t_1+s)$, and $\tilde\vartheta(0)=0$; so its coefficients satisfy
$(h+1)\tilde\vartheta_{h+1}=-\sum_{i\le h}\nu_i\tilde\vartheta_{h-i}$, and by induction
$\tilde\vartheta=0$.  Hence $\vartheta=0$, contradicting $\vartheta(0)\ne0$.  So $\vartheta$ has no
zero at any point of the closed disc with coordinates in a finite extension of $K'$.

\emph{A sub-lemma.}  If $0\ne\psi\in K'\langle t\rangle$ has no zero $t_1\in\cO_{K_1}$ for any
finite $K_1/K'$, then $\psi\in K'\langle t\rangle^\times$.  Indeed, the Gauss norm is a maximum
attained in $|K'^\times|$, so after scaling $\|\psi\|=1$, $\psi\in\cO'\langle t\rangle$, and its
reduction $\bar\psi\in\kappa'[t]$ is nonzero, of some degree $n_\psi$.  If $n_\psi=0$, then
$\psi=b(1+y)$ with $b\in\cO'^\times$ and $\|y\|<1$, so
$\psi^{-1}=b^{-1}\sum_{n\ge0}(-y)^n\in\cO'\langle t\rangle$.  If $n_\psi\ge1$, write $\bar\psi=\bar b\bar P$
with $\bar b\in\kappa'^\times$ and $\bar P$ monic of degree $n_\psi$, and lift $\bar b$ to
$b\in\cO'^\times$.  We construct, by induction on $n\ge1$, monic $P_n\in\cO'[t]$ of degree $n_\psi$
and $v_n\in\cO'[t]$ with $\psi\equiv P_nv_n\pmod{\pi'^n}$, $P_n\equiv\bar P$ and
$v_n\equiv b\pmod{\pi'}$, and $P_{n+1}\equiv P_n$, $v_{n+1}\equiv v_n\pmod{\pi'^n}$.  Start with
a monic lift $P_1$ of $\bar P$ and $v_1=b$.  Given $P_n,v_n$, put
$F_n=(\psi-P_nv_n)/\pi'^n\in\cO'\langle t\rangle$, whose reduction $\bar F_n$ is a polynomial; divide
in $\kappa'[t]$ as $\bar F_n=\bar P\bar q+\bar r$ with $\deg\bar r<n_\psi$, lift to $q,r\in\cO'[t]$
with $\deg r<n_\psi$, and set $P_{n+1}=P_n+\pi'^nb^{-1}r$ and $v_{n+1}=v_n+\pi'^nq$.  Since
$v_n\equiv b$ and $P_n\equiv\bar P\pmod{\pi'}$, we have $b^{-1}rv_n+qP_n\equiv F_n\pmod{\pi'}$, so
modulo $\pi'^{n+1}$
$P_{n+1}v_{n+1}\equiv P_nv_n+\pi'^n(b^{-1}rv_n+qP_n)\equiv P_nv_n+\pi'^nF_n=\psi$, and $P_{n+1}$ stays
monic of degree $n_\psi$.  By $\pi'$-adic completeness, $P=\lim P_n$ is monic of degree $n_\psi$ in
$\cO'[t]$ and $v=\lim v_n$ lies in $\cO'\langle t\rangle$; then $\psi=Pv$, and $v\equiv b\pmod{\pi'}$ is
a unit, as in the case $n_\psi=0$.  The polynomial $P$ has a root $t_1$ in a finite extension
$K_1$, and $t_1\in\cO_{K_1}$ since $P$ is monic over $\cO'$; evaluation at $t_1$ is a ring
homomorphism $\cO'\langle t\rangle\to\cO_{K_1}$, so $\psi(t_1)=P(t_1)v(t_1)=0$, a contradiction.  So
$n_\psi=0$, and $\psi$ is a unit.

By the sub-lemma, $\vartheta\in K'\langle t\rangle^\times$, so
$\Phi(t)^{-1}=\vartheta^{-1}\adj\Phi(t)\in M_{2g}(K'\langle t\rangle)$.  Hence $\Phi$ is an
isomorphism of $K'\langle t\rangle$-modules with connection
\[
  \Phi\colon(H_{K'}\otimes_{K'}K'\langle t\rangle,\ 1\otimes d)\xrightarrow{\ \sim\ }
  \bigl(H^1_\dR(\mathfrak X/\mathfrak T)\otimes K',\nabla_\GM\bigr)
  =\bigl(g^*H^1_\dR(A_K/S_K)\otimes K'\langle t\rangle,\ g^*\nabla_\GM\bigr),
\]
with fibres~\eqref{eq:4.4}.  Here $\nabla_\GM$ is the continuous-differential connection of
Step~2, and $H^1_\dR(\mathfrak X/\mathfrak T)\otimes K'=H^1_\dR(X/\mathcal R)\otimes K'$ by the
completion isomorphism of Step~2.  It is an isomorphism over the ring $K'\langle t\rangle$ of
analytic functions on the closed disc $|t|\le1$, that is $|u|\le r_\lambda$.

\emph{Step 5: dualize to the Lie algebra.}  By \cite[Theorem~3.4]{FM22}, $A_K^\natural$ carries a
canonical $D$-group structure over $S_K$: every derivation $D$ of $\cO(S_K)$ lifts uniquely to a
derivation $\widetilde D$ of $\cO_{A^\natural_K}$ with $\iota_{\widetilde D}I=0$, where $I$ is the
module of one-forms of the structure, and $\widetilde D$ is compatible with the zero section and
the group law.  By
definition (H6), $\nabla^\natural_D$ on $\Lie A^\natural=(\varepsilon^*\Omega^1_{A^\natural/S})^\vee$
is the contragredient of the action of $\widetilde D$ on $\varepsilon^*\Omega^1_{A^\natural/S}$,
or equivalently, by \cite[Proposition~2.4]{FM22}, on the invariant forms
$\varpi_*\Omega^1_{A^\natural/S}\cong\varepsilon^*\Omega^1_{A^\natural/S}$, since $\widetilde D$ is
tangent to the zero section.  By \cite[Proposition~3.5 and Remark~3.7, (3.2)]{FM22}, under the
identification $H^1_\dR(A/S)\cong\varpi_*\Omega^1_{A^\natural/S}$ of
\cite[Proposition~2.7]{FM22}, the action on forms is $\nabla_\GM$.  Indeed, Proposition~3.5 gives
$\nabla\omega=d\tilde\omega$ modulo two-forms of the base, with $\tilde\omega$ the unique absolute
lift of $\omega$ vanishing along the zero section, and (3.2) gives
$d\tilde\omega_j=\sum_i\mu_{ij}\wedge\tilde\omega_i$ where locally $\nabla=d+(\mu_{ij})$.  The lifts
$\tilde\omega_i$ lie in $I$, so $\iota_{\widetilde D}\tilde\omega_i=0$, and Cartan's formula gives
\[
  L_{\widetilde D}\tilde\omega_j=\iota_{\widetilde D}d\tilde\omega_j+d\,\iota_{\widetilde D}\tilde\omega_j
  =\sum_i\mu_{ij}(D)\,\tilde\omega_i ,
\]
with no change of sign.  Here $\nabla_\GM$ is the connection of Step~2, which is the definition
used in \cite[\S2.1]{FM22}.  Hence, under the duality $\Lie A^\natural\cong H^1_\dR(A/S)^\vee$
of (H6),
\[
  \nabla^\natural=\nabla_\GM^\vee,\qquad (\nabla^\vee_D\varphi)(m)=D(\varphi(m))-\varphi(\nabla_Dm).
\]
Pull-back commutes with dualization of free modules with connection, so
$g^*\nabla^\natural=(g^*\nabla_\GM)^\vee$; the dual of a horizontal isomorphism is horizontal for
the dual connections, and the dual of $1\otimes d$ is $1\otimes d$.  So
$\Psi=(\Phi^\vee)^{-1}$ is horizontal, and its fibres are
$\Psi_{t_1}=(\Phi_{t_1}^\vee)^{-1}=((\sigma^{-1}_{A_{g(t_1)}})^\vee)^{-1}=c^{-1}_{A_{g(t_1)}}$,
because duality commutes with base change of free modules and the duality of (H6) is defined
over $S$ and compatible with base change (\cite[Proposition~2.4(i)]{FM22} and Step~2).  With
$H_{K'}=H_K\otimes K'$ (Step~3), Step~4 and~\eqref{eq:4.4}, this proves (1).  The map $c_B$
sends a tangent column to the special homology, as the covariant convention requires.

\emph{Step 6: matrices.}  Let $Q(t)\in M_{2g}(K'\langle t\rangle)$ be the matrix of $\Psi$ in the
basis of $H_K^\vee$ and the basis $g^*e$; the latter is a basis since $e$ is one over
$\cO(S)[1/p]$ and $g^\sharp(\cO(S)[1/p])\subset K'\langle t\rangle$.  As $\Psi$ is an isomorphism,
$Q\in\GL_{2g}(K'\langle t\rangle)$, and $Q(t_1)$ is the matrix of $c^{-1}_{A_{g(t_1)}}$.  By the
definition of $g^*\nabla^\natural$ in (1) and by (H6),
$(g^*\nabla^\natural)_{d/dt}g^*e_k=\sum_j(\Gamma_\mathfrak T)_{jk}g^*e_j$ with
$\Gamma_\mathfrak T(t)=\lambda\sum_ia_ig^\sharp(\Gamma_i)$, and horizontality of the columns of
$\Psi$ reads $dQ/dt=-\Gamma_\mathfrak TQ$.  On $\widehat\cO_{S,\bar x}$ we have
$g^\sharp=\iota_\lambda\circ\gamma$, so $\Gamma_\mathfrak T(t)=\lambda\Gamma_{\rm path}(\lambda t)$.
Put $\widetilde L(t)=Q(t)Q(0)^{-1}\in\GL_{2g}(K'\langle t\rangle)$; then
$d\widetilde L/dt=-\Gamma_\mathfrak T\widetilde L$ and $\widetilde L(0)=1$.  Also
$M(t)=L(\lambda t)\in\GL_{2g}(K'[[t]])$ satisfies $dM/dt=-\Gamma_\mathfrak TM$ and $M(0)=1$.  In
characteristic $0$ a formal solution of $Y'=-\Gamma_\mathfrak TY$ with $Y(0)=0$ vanishes, by the
recursion $(h+1)Y_{h+1}=-\sum_{j\le h}(\Gamma_\mathfrak T)_jY_{h-j}$.  Hence
\[
  L(\lambda t)=Q(t)Q(0)^{-1},\qquad L(\lambda t)^{-1}=Q(0)Q(t)^{-1},
\]
both in $\GL_{2g}(K'\langle t\rangle)$.  Substitution $u\mapsto\lambda t$ is a ring homomorphism
$K'[[u]]\to K'[[t]]$, so the second matrix is $L^{-1}$ evaluated at $\lambda t$, and
$\|L\|_{r_\lambda}$, $\|L^{-1}\|_{r_\lambda}$ are the Gauss norms of these two matrices.  Hence
$C_L<\infty$.  Gauss norms of elements of
$K'\langle t\rangle$ lie in $|\pi'|^\Z\cup\{0\}$, so $a_L$ exists, and $C_L$ depends only on the
listed data.  For $r<1$ choose $\lambda'$ with $\max(r,|u_*|)<|\lambda'|<1$ in a finite extension;
the same argument shows that $L$ converges on $|u|\le r$.  This proves (2).

Next, $|L_hu_*^h|\le C_L(|u_*|/r_\lambda)^h\to0$, so $L(u_*)$ converges, and since evaluation of
a Tate series at $t_*\in\cO'$ is a continuous ring homomorphism,
\[
  L(u_*)=\widetilde L(t_*)=Q(t_*)Q(0)^{-1}=c_1^{-1}c_0,
\]
by Step~5 and $g(t_*)=s_1$, $g(0)=s_0$; likewise $L(u_*)^{-1}=c_0^{-1}c_1$.  Also
$|L(u_*)|\le\|L\|_{r_\lambda}\le C_L$ and $|K_*|\le\|L^{-1}\|_{r_\lambda}\le C_L$.  The frames
$e(s_i)$ are $K$-bases because $s_i\in S(\cO_K)$, the basis of $H_K^\vee$ is $K$-rational, and
$\sigma_i$ is the comparison of (H7) over $\cO_K$, which base-changes to the comparison over
$K'$ by \cite[(2.7)]{BO83} (Step~3); so $c_i$, $L(u_*)$ and $K_*$ have entries in $K$ and depend
only on the stated data.  This proves (3).

\emph{Step 7: the tail.}  $|G_hu_*^h|=|G_h|r_\lambda^h(|u_*|/r_\lambda)^h\le
\|G\|_{r_\lambda}(|u_*|/r_\lambda)^h$; the series converges and the ultrametric inequality gives
(4).

\emph{Step 8: isogenies.}  Apply \cite[(2.4.5) and Corollary~2.5]{BO83} to the morphism of smooth
formal $\cO_K$-schemes $\widehat\phi\colon\widehat{A_{s_0}}\to\widehat{A_{s_1}}$, whose special
fibre is $a$ in the markings: $\sigma_0\circ\phi^*_\dR=a^*_\crys\circ\sigma_1$ on
$H^1_\dR(A_{s_1})_K$, with the completion isomorphism of Step~2 identifying the algebraic and
formal de Rham cohomology, so that the $\sigma_i$ are those of (H7).  Next,
$\Lie(\phi^\natural)=(\phi^*_\dR)^\vee$ under the duality of (H6).  Here
$\phi^\natural\colon A_{s_0}^\natural\to A_{s_1}^\natural$ is the homomorphism of universal
extensions lifting $\phi$, given by the universal property of $A_{s_0}^\natural$ applied to the
pull-back extension $\phi^*A_{s_1}^\natural$ \cite[p.~2]{FM22}, after \cite[Ch.~I]{MM74}; so
$\mathrm{pr}_A\circ\phi^\natural=\phi\circ\mathrm{pr}_A$.  The identification
$H^1_\dR(A)\to H^1_\dR(A^\natural)\leftarrow\varpi_*\Omega^1_{A^\natural}$ of
\cite[Proposition~2.7]{FM22} is induced by $\mathrm{pr}_A$, so this relation carries $\phi^*_\dR$ to
$(\phi^\natural)^*$ on invariant forms; and the pull-back of invariant forms by a homomorphism is
the transpose of its differential at the identity on $\Lie=(\varepsilon^*\Omega^1)^\vee$.
Dualizing $\sigma_0\circ\phi^*_\dR=a^*_\crys\circ\sigma_1$ gives $Dc_0^{-1}=c_1^{-1}a_*$, since
$c_i=(\sigma_i^\vee)^{-1}$; so $c_1D=a_*c_0$ and $DK_*=Dc_0^{-1}c_1=c_1^{-1}a_*c_1$.  This proves
(5), and the lemma. \qed

\begin{remark}\label{rem:4.3}
The bound in (2) comes from geometry, not from the size of the connection matrix.  For the
connection $\nabla_{d/du}e=e$ on the trivial line bundle, which has integral coefficients but
no geometric origin, the transport $\exp(-u)$ has radius of convergence $p^{-1/(p-1)}$; in a
ramified field one can choose $p^{-1/(p-1)}<|u_*|<|\lambda|<1$, and then the formal transport
does not even converge at $u_*$.  The proof uses the geometric hypothesis at Step~3.
\end{remark}

\subsection{Torsion sections over the closed disc}

\begin{lemma}\label{lem:4.4}
Assume \textup{(H1)--(H6)}.  Let $N\ge1$ with $p\nmid N$, and let $\bar Q\in A_0[N](\bar\kappa)$.
Let $\kappa''\supseteq\kappa'$ be a finite extension with $\bar Q\in A_0(\kappa'')$, let $\cO''$ be
the unramified extension of $\cO'$ with residue field $\kappa''$, and put
$\mathcal R''=\cO''\langle t\rangle$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a unique section $T_{\bar Q}\colon\Spec\mathcal R''\to X[N]$ whose reduction is
  the constant section $\bar Q\times\A^1$.  Its fibres at $t=0$ and $t=t_*$ are the unique
  points of $A_{s_0}[N](\cO'')$ and $A_{s_1}[N](\cO'')$ reducing to $\bar Q$ in the markings.
\item $T_{\bar Q}$ has a unique lift to an $N$-torsion section $T^\natural_{\bar Q}$ of
  $X^\natural$.
\item Let $\mathcal D\subset A$ be a closed subscheme with affine complement $U$, and suppose
  $\bar Q\notin\mathcal D_{\bar x}$.  Then $T_{\bar Q}$ factors through $U\times_S\Spec\mathcal R''$
  and $T^\natural_{\bar Q}$ through $A^\natural|_U$, which is affine; so every regular function
  on these charts takes values in $\mathcal R''$ along the section, with Gauss norm at most
  $1$, uniformly in $N$ and $\bar Q$.
\item Over $\mathcal R''[1/p]=K''\langle t\rangle$, the section $T^\natural_{\bar Q}$ is horizontal
  for the pulled-back $D$-group structure of \cite[Theorem~3.4]{FM22}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Multiplication by $N$ on the abelian scheme $X$ is \'etale because $N\in\mathcal R^\times$
(its differential is multiplication by $N$), hence locally quasi-finite, and it is proper, hence
finite \cite[Tags~03WS, 01W6 and~02LS]{Stacks}; on every fibre its degree is $N^{2g}$
\cite[Tag~0BFG]{Stacks}.  So $X[N]=\Spec B$ with $B$ finite \'etale over $\mathcal R$.  By Step~1, $B\otimes_{\mathcal R}\kappa''[t]=\cO(A_0[N])\otimes_\kappa\kappa''[t]$,
and $\bar Q$ gives a $\kappa''[t]$-algebra map $B\otimes\kappa''[t]\to\kappa''[t]$.  An \'etale
algebra is formally \'etale \cite[\S17]{EGA4}, \cite[Tag~00UR]{Stacks}, so along the nilpotent thickenings
$\mathcal R''/\pi'^n\to\mathcal R''/\pi'^{n-1}$ each $\mathcal R''$-algebra map
$B\to\mathcal R''/\pi'^{n-1}$ lifts uniquely to $B\to\mathcal R''/\pi'^n$; the limit is a map
$B\to\mathcal R''$, unique at each stage.  The same argument over $\cO''$ shows that a point of
$A_{g(t_1)}[N](\cO'')$ is determined by its reduction; evaluate at $t_1=0,t_*$.

(2) The pull-back along $T_{\bar Q}$ of the vector-group torsor $X^\natural\to X$ is a torsor
over the affine $\Spec\mathcal R''$, hence trivial, so $T_{\bar Q}$ has a lift $\widetilde P$.  Then
$N\widetilde P$ lies in the vector group, on which $N$ is invertible; put
$T^\natural=\widetilde P-\frac1N(N\widetilde P)$, so $NT^\natural=0$.  Two $N$-torsion lifts differ
by an $N$-torsion element of the vector group, which is zero.

(3) $\mathcal R''$ is $\pi'$-adically complete, so $\pi'$ lies in its Jacobson radical and every
maximal ideal contains $\pi'$.  The closed set $T_{\bar Q}^{-1}(\mathcal D\times_S\Spec\mathcal R'')$
has empty special fibre, because the special fibre of $\mathcal D\times_S\Spec\mathcal R''$ is
$\mathcal D_{\bar x}\times\A^1$ by Step~1; a nonempty closed subset of an affine scheme contains
a closed point, which would lie on the special fibre.  So the set is empty.  The torsor
$A^\natural|_U$ under a vector group over the affine $U$ is trivial, by the vanishing of
coherent $H^1$, hence affine.  The coordinates of an $\mathcal R''$-point of an affine scheme
are its values on the coordinate ring, which lie in $\mathcal R''$.

(4) Let $B'=K''\langle t\rangle$ and $\delta=d/dt$.  Pulled back along $g$, the lift
$\widetilde D_a$ of $D_a$ of \cite[Theorem~3.4]{FM22} gives the derivation
$\widetilde\partial=\lambda\widetilde D_a\otimes1+1\otimes\delta$ of $\cO_{A^\natural}\otimes B'$; it
is well defined because $\delta\circ g^\sharp=\lambda g^\sharp\circ D_a$, and compatible with the
zero section and the group law.  For a section $\varsigma$ the defect
$\Delta(\varsigma)=\varsigma^\sharp\circ\widetilde\partial-\delta\circ\varsigma^\sharp$ is $B'$-linear
and a $\varsigma^\sharp$-derivation, so it lies in $\varsigma^*T\cong\Lie A^\natural_{B'}$ by
translation.  Writing a sum of sections through the group law and using
$m^\sharp\circ\widetilde\partial=(\widetilde\partial\otimes1+1\otimes\widetilde\partial)\circ m^\sharp$,
one finds $\Delta(\varsigma_1+\varsigma_2)=\Delta(\varsigma_1)+\Delta(\varsigma_2)$, and
$\Delta(0)=0$.  Hence $N\Delta(T^\natural)=\Delta(NT^\natural)=0$, and $\Delta(T^\natural)=0$
because $\Lie A^\natural_{B'}$ is free over the $\Q$-algebra $B'$.
\end{proof}

The same construction over the complete local ring $\cO''[[u]]$ of the formal path gives a
formal section $T(u)$, and by the uniqueness in (1) its image under $\iota_\lambda$ is
$T_{\bar Q}$.  So the coordinates of $T(u)$, after the substitution $u=\lambda t$, lie in
$\cO''\langle t\rangle$.  If $p\mid N$, part (1) fails: the nonzero $p$-torsion of the formal group
reduces to $0$, and matching by reduction is not defined.

\part{Elliptic curves without complex multiplication at supersingular primes}\label{part:II}
This part proves Theorems~\ref{thm:B} and~\ref{thm:C} and Corollaries~\ref{cor:1.1}
and~\ref{cor:1.2}, for an elliptic curve without complex multiplication with supersingular
reduction, from the exclusion theorem and seven isogenies chosen in the quaternion algebra of the
reduction.

\section{Seven arrows and the moving test}
\label{sec:5}

In this section and the next, $E$, $C$, $\cB$ and $z$ are as in Theorem~\ref{thm:B}.

\subsection{The representation variety}

\begin{lemma}\label{lem:5.1}
Let $\cB'$ be a quaternion algebra over $\Q$ with a $\Q$-basis $b_1,\dots,b_4$, let $F'$ be a
field of characteristic $0$ with an isomorphism $\iota\colon\cB'\otimes F'\cong M_2(F')$, and
let $\Rep(\cB')\subset\A^{16}$ be the affine scheme over $\Q$ defined by the unit equation and
the multiplication table, whose points are the unital representations of $\cB'$ on a free
module of rank two in the coordinates given by the matrices of the $b_i$.  Then
$T\mapsto(b\mapsto T^{-1}\iota(b)T)$ induces an isomorphism $\PGL_{2,F'}\cong\Rep(\cB')_{F'}$.
In particular $\Rep(\cB')$ is smooth and geometrically integral of dimension $3$, and over
every field of characteristic $0$ the ideal generated by the unit equation and the
multiplication table is the ideal of all polynomials vanishing on $\Rep(\cB')$.
\end{lemma}

\begin{proof}
Let $R$ be a commutative $F'$-algebra and $\rho\colon M_2(F')\to M_2(R)$ a unital algebra
homomorphism.  The images of the matrix units $e_{11},e_{22}$ are complementary idempotents,
and $\rho(e_{12}),\rho(e_{21})$ are mutually inverse isomorphisms between their images, so each
image is a locally free summand of $R^2$ of rank one.  Zariski locally on $\Spec R$ choose a
basis $f_1$ of the first and put $f_2=\rho(e_{21})f_1$.  Then $(f_1,f_2)$ is a basis of $R^2$ in
which $\rho(e_{ij})=e_{ij}$, so $\rho$ is conjugation by an invertible matrix, and two choices
of $f_1$ differ by a unit, which changes the matrix by a scalar.  Hence $\GL_2\to\Rep(\cB')_{F'}$
identifies $\Rep(\cB')_{F'}$ with the quotient sheaf $\GL_2/\mathbb G_m=\PGL_2$ (after
composing with inversion for the convention $T^{-1}\iota(b)T$).  The scheme $\PGL_2$ is smooth
and geometrically integral of dimension $3$, so the ideal defining $\Rep(\cB')$ is prime after
every extension of scalars of characteristic $0$, and equals its vanishing ideal by the
Nullstellensatz.
\end{proof}

\subsection{Covariant conventions}
\label{sec:5.2}

For the proof we use covariant homology and the algebra $D_C=\End^0(C)$, which has the same
underlying set as $\cB$.  The comparison of \S\ref{sec:4.1}(H7) for $E$ is
$c_E=(\sigma_E^{-1})^\vee\colon\Lie E^\natural\otimes\Cp\to H^1_\crys(C)^\vee\otimes\Cp$, and for
$a\in D_C$ one has $c_E^{-1}a_*c_E=(\sigma_E^{-1}a^*\sigma_E)^\vee$, where $a_*$ is the action on
crystalline homology.  So in dual bases the covariant matrix of $a$ on $\Lie E^\natural$ is the
transpose of its matrix on $H^1_\dR(E)$.  Transposition permutes the sixteen entries and
carries $\Rep(\cB)$ to $\Rep(D_C)$, since it is an anti-automorphism of $M_2$.  It therefore
suffices to prove Theorem~\ref{thm:B} for the covariant frame: the entries of the matrices of
a basis of $D_C$ acting on $\Lie E^\natural\otimes\Cp$ through $c_E$, in the Lie basis dual to
the chosen de Rham basis.  We do so, and keep the notation $z$ and $\Rep(\cB)$.

The algebra $D_C$ is a definite quaternion division algebra over $\Q$.  In its subspace of
reduced trace zero choose nonzero $I,J\in\End(C)$ orthogonal for the reduced norm; this is
possible by rational orthogonalization and clearing denominators.  Then
\[
  I^2=-a_I,\qquad J^2=-a_J,\qquad IJ=-JI,
\]
with positive integers $a_I,a_J$, and $1,I,J,IJ$ is a basis of $D_C$.  Over
$F_s=\Q(\sqrt{-a_I})$ use the splitting
\[
  I=\begin{pmatrix}\sqrt{-a_I}&0\\0&-\sqrt{-a_I}\end{pmatrix},\qquad
  J=\begin{pmatrix}0&-a_J\\1&0\end{pmatrix},
\]
and write the same letters for elements of $D_C$ and their split matrices.  The nontrivial
automorphism $\gamma$ of $F_s$ acts on the split matrix of every rational quaternion by
$M\mapsto JMJ^{-1}$, since $JIJ^{-1}=-I$ and $JJJ^{-1}=J$.  Over a finite extension of $K$
containing $F_s$, identify $H^1_\crys(C)^\vee$ with the standard representation of the split
algebra; this is possible because $D_C\otimes F_s\cong M_2(F_s)$, and the identification is
unique up to a scalar.  Let $x\in\GL_2(\Cp)$ be the matrix of $c_E$ from the Lie basis to this
split space.  The covariant matrix of $a\in D_C$ is then $x^{-1}ax$, where $a$ also denotes the
split matrix.

\subsection{Seven arrows}
\label{sec:5.3}

Take the seven elements
\[
  \mathsf A_1=1,\qquad \mathsf A_2,\mathsf A_3=1\pm pI,\qquad \mathsf A_4,\mathsf A_5=1\pm pJ,\qquad \mathsf A_6,\mathsf A_7=1\pm pIJ
\]
of $\End(C)$.  For $V\in\{I,J,IJ\}$ write $V^2=-n_V$, so $n_I=a_I$, $n_J=a_J$ and
$n_{IJ}=a_Ia_J$; then $1\pm pV$ has reduced norm, hence degree, $1+p^2n_V$, which is prime to
$p$.  Put $c_A(M)=A^{-1}MA$ for $M\in M_2$.

\begin{lemma}\label{lem:5.2}
For $V\in\{I,J,IJ\}$,
\[
  c_V=\frac{(1+p^2n_V)(c_{1+pV}+c_{1-pV})-2c_1}{2p^2n_V},
\]
and for every $M\in M_2$
\begin{equation}\label{eq:5.1}
  \frac14\bigl(c_1+c_I+c_J+c_{IJ}\bigr)(M)=\frac{\tr M}2\cdot1 .
\end{equation}
Hence there are rational weights $\theta_1,\dots,\theta_7$ with $\sum_j\theta_j=1$ and
$\sum_j\theta_jc_{\mathsf A_j}(M)=(\tr M/2)\cdot1$ for all $M$; their denominators are divisible
only by primes dividing $2pa_Ia_J$.
\end{lemma}

\begin{proof}
Since $(1+pV)(1-pV)=1+p^2n_V$, we have $(1\pm pV)^{-1}=(1\mp pV)/(1+p^2n_V)$, so
$(1+p^2n_V)c_{1\pm pV}(M)=M\pm p(MV-VM)-p^2VMV$.  Adding the two signs gives
$(1+p^2n_V)(c_{1+pV}+c_{1-pV})(M)-2M=-2p^2VMV$, and dividing by $2p^2n_V$ gives
$-VMV/n_V=V^{-1}MV=c_V(M)$, as $V^{-1}=-V/n_V$.  For~\eqref{eq:5.1}, the elements $I,J,IJ$
anticommute pairwise, so $c_V(V)=V$ and $c_V(W)=-W$ for distinct $V,W\in\{I,J,IJ\}$, while every
$c$ fixes $1$.  The average therefore fixes $1$ and kills $I,J,IJ$; as these have trace zero and
$1,I,J,IJ$ span $M_2(F_s)$, the average is $M\mapsto(\tr M/2)\cdot1$.  The weights come from
substituting the first formula into~\eqref{eq:5.1}, and evaluating at $M=1$ gives
$\sum_j\theta_j=1$.
\end{proof}

The weights are not $p$-integral; they are used only modulo large auxiliary primes $\ell$.

\subsection{Lifting the arrows}
\label{sec:5.4}

For each $j$ let $n_j=\deg \mathsf A_j$ and $\widehat{\mathsf A}_j=n_j\mathsf A_j^{-1}\in\End(C)$, of degree $n_j$ and
kernel inside $C[n_j]$, which is prime to $p$.  Lift $\ker\widehat{\mathsf A}_j$ to a subgroup
$\widehat G_j\subset E[n_j]$, which is possible because prime-to-$p$ torsion reduces
isomorphically, and put $E_j=E/\widehat G_j$ with quotient map $\pi_j$.  The reduction of $E_j$
is $C/\ker\widehat{\mathsf A}_j$, which we identify with $C$ through $\widehat{\mathsf A}_j$; this is the marking
of $E_j$.  Let $\phi_j\colon E_j\to E$ be the isogeny with $\phi_j\circ\pi_j=[n_j]$.  Its reduction
$\bar\phi_j$ satisfies $\bar\phi_j\circ\widehat{\mathsf A}_j=n_j=\mathsf A_j\widehat{\mathsf A}_j$, so $\bar\phi_j=\mathsf A_j$.  For
$j=1$ take $E_1=E$ and $\phi_1=1$.  The curves $E_j$ have good reduction, being isogenous to $E$
\cite[\S1, Corollary~2]{ST68}, and $\phi_j$ extends to the abelian schemes over $\cO_K$ by the
N\'eron mapping property, since an abelian scheme is the N\'eron model of its generic fibre
\cite[\S1, p.~494]{ST68}, \cite[\S1.2, Proposition~8]{BLR90}, \cite[Theorem~3.7 and the sentence
after it]{Lor17}.
By the remark after (D1) in \S\ref{sec:3.1}, each pair $(E,E_j)$, with these markings,
satisfies (D1).

Let $D_j$ be the matrix of $\Lie(\phi_j^\natural)$ in the algebraic Lie bases of $E_j$ and $E$,
and let $K_{j,*}$ be the true transport from $E$ (original) to $E_j$ (central).  By
Lemma~\ref{lem:4.1}(5), applied with central $E_j$, original $E$, $\phi=\phi_j$ and special
action $\mathsf A_j$,
\begin{equation}\label{eq:5.2}
  D_jK_{j,*}=x^{-1}\mathsf A_jx .
\end{equation}

We put all fixed data in one finite Galois extension $F$ of $\Q$: models of $E$ and the $E_j$
with good reduction at the place $v_0$ induced by $k_0\hookrightarrow\Cp$, the Lie frames,
the isogenies $\phi_j$, the field $F_s$, the number $i$ (so that $\Q(i)$, with $\omega_{\rm im}=i$, serves as
the field $F_{\rm im}$ of \S\ref{sec:3.1}), and the finitely many auxiliary
constants below.  By Lemma~\ref{lem:4.1}(3) the matrices $K_{j,*}$ have entries in $F_{v_0}$.
The matrix $x$ and the coefficients of the tests need not lie in $F$.

For each $j$ we take two copies of the pair $(E,E_j)$ in the list of
\S\ref{sec:3.1}, so the list has fourteen pairs and $d=28$.  We regard the two copies
as the two columns of a $2\times2$ matrix: the Lie coordinates and the lattice coordinates of
the originals become $M_2^7$, and $V_\orig\otimes\Q=M_2(\Q)^7$.  Under the duplication
$\iota(X)=(X,\dots,X)$ from $M_2$ to $M_2^7$, the action of the original period matrix is
common left multiplication by $\Omega_E$.  Write $E_{\rm mat}=M_2(\Q)$ in these coordinates.

\subsection{The moving test}
\label{sec:5.5}

Fix $D,e\ge1$ and let $P_0$ be as in Theorem~\ref{thm:B}(b), in the covariant frame.  For an
invertible matrix $T$, let $z(T)$ be the frame computed with $T$ in place of $x$: the entries of
the matrices $T^{-1}aT$ for $a$ in the basis, with the fixed changes of basis; thus $z=z(x)$.
Clear the power $\det(T)^D$ to obtain a homogeneous polynomial $\det(T)^DP_0(z(T))$ of degree
$2D$ in the entries of $T$.  Clear the fixed algebraic denominators and multiply the conjugates
of the resulting polynomial over $\Q$ (the product over the embeddings into $\C$ of the number field generated by the fixed data and the coefficients of $P_0$, whose degree is bounded in terms of $D$, $e$ and the fixed data; the factors may repeat); taking the primitive integral part, we obtain
$P(T)\in\Z[T]$, homogeneous of a degree $d_P$ from a finite set depending only on $D$, $e$ and
the fixed data, and nonzero.  Indeed, by Lemma~\ref{lem:5.1} every point of $\Rep(\cB)(k_0)$ is
$z(T)$ for an invertible $T$, so $\det(T)^DP_0(z(T))$ is not identically zero; a Galois conjugate of
it is the same construction for the conjugate of $P_0$ and a conjugate splitting, whose points $z(T)$
again exhaust $\Rep(\cB)(k_0)$, and the conjugate of $P_0$ is not zero on $\Rep(\cB)$, because
$\Rep(\cB)$ is defined over $\Q$; and a product of nonzero polynomials is nonzero.  Put $h_0=2+\log M$.  The coefficients of $P$ have logarithmic size $O(h_0)$, and
\[
  |P(x)|_p\le2^{O(h_0)}|P_0(z)|_p ,
\]
because the other conjugate factors have algebraic integer coefficients and are bounded at the
fixed point $x$, and dividing by the rational content costs at most its ordinary size: if
$\mathfrak d$ is the fixed positive integer clearing the denominators,
$\widetilde P(T)=\mathfrak d\det(T)^DP_0(z(T))$, and $c_P$ is the content, then
\[
  |P(x)|_p=|c_P|_p^{-1}\,|\mathfrak d|_p\,|\det x|_p^D\,|P_0(z)|_p\prod_{\sigma\ne1}|\sigma(\widetilde P)(x)|_p
  \le c_P\,|\det x|_p^D\max(1,|x|_p)^{O(1)}\,|P_0(z)|_p ,
\]
because $|\mathfrak d|_p\le1$, each $\sigma(\widetilde P)$ has algebraic integer coefficients and degree $2D$,
there are $O(1)$ conjugates, and $1\le c_P\le2^{O(h_0)}$, as $c_P$ divides the integer coefficients
of $\prod_\sigma\sigma(\widetilde P)$, which have logarithmic size $O(h_0)$.  We
treat one value of $d_P$ at a time.  Put
\begin{equation}\label{eq:5.3}
  Q(T)=P(T)P(JT),\qquad k=2d_P,\qquad c_J=(-a_J)^{d_P},\qquad Q(JT)=c_J\,Q(T),
\end{equation}
the last because $Q(JT)=P(JT)P(J^2T)=P(JT)P(-a_JT)$.  The polynomial $Q$ is nonzero modulo every
prime not dividing $a_J$, since $P$ is primitive and $J$ is invertible there; the
multiplication by $P(JT)$ does not require $P(Jx)\ne0$.

Let $\cI=\Sym^k(E_{\rm mat})$ in ordered tensor coordinates over $\Q$.  Write $\rho(T)$ for left
multiplication by $T$ in each tensor slot, $R_T$ for right multiplication in each slot, and
$\Trk(Y_1\otimes\cdots\otimes Y_k)=\prod_s\tr Y_s$.  The map $\cI\to\{\text{forms of degree
$k$ on }M_2\}$, $Y\mapsto(T\mapsto\Trk\rho(T)Y)$, is an isomorphism over $\Q$: both sides have
dimension $\binom{k+3}3$, and it is onto because $\Trk\rho(T)(Y^{\otimes k})=\tr(TY)^k$ and the
$k$-th powers of linear forms span all forms of degree $k$ in characteristic $0$.  Its inverse
has denominators bounded in terms of $k$.  Let $\mathbf v_Q\in\cI$ be the element with
\begin{equation}\label{eq:5.4}
  \Trk\rho(T)\mathbf v_Q=Q(T)\quad\text{for all }T .
\end{equation}
Since $\Trk\rho(T)R_JY=\prod\tr(TY_sJ)=\prod\tr(JTY_s)=\Trk\rho(JT)Y$ for pure tensors,
\eqref{eq:5.3} and injectivity give $R_J\mathbf v_Q=c_J\mathbf v_Q$.  The eigenspace
$\cI_*=\{Y\in\cI:R_JY=c_JY\}$ is rational and stable under every left multiplication.  Let
$c_{\max}\ge1$ be the largest absolute value of a coefficient of $Q$, put $\mathbf v=\mathbf v_Q/c_{\max}$, of
complex norm comparable to one with numerators and denominators of logarithmic size $O(h_0)$,
and put
\[
  u=\iota^{\otimes k}\mathbf v .
\]
We identify diagonal tensors with their preimages under $\iota^{\otimes k}$ when forming
subspaces.

Put $L=(\Z^{28})^{\otimes k}$ and $b=28^k$.  For an integral row $f$ on $L$ put
\[
  P_f(T)=f\bigl(\iota^{\otimes k}\rho(T)\mathbf v\bigr),\qquad
  h=\iota^{\otimes k}\rho(\tau\Omega_E^{-1})\mathbf v .
\]
Then $h=(\tau\Omega_\orig^{-1})^{\otimes k}u$, and $\|h\|\asymp1$ since $\rho(\tau\Omega_E^{-1})$ is
a fixed invertible operator.

\begin{lemma}\label{lem:5.3}
If $P_f\ne0$, then $f(h)\ne0$ and
\begin{equation}\label{eq:5.5}
  |f(h)|\ge2^{-C(h_0+\log(2+\|f\|_\infty))},
\end{equation}
with $C$ depending only on $k$ and the fixed data.
\end{lemma}

\begin{proof}
$P_f$ is a homogeneous polynomial of degree $k$ with rational coefficients, and $f(h)=P_f(\tau
\Omega_E^{-1})$; by Corollary~\ref{cor:2.1}, $f(h)\ne0$.  For the bound write
$\mathbf v=D_v^{-1}\sum_\mu v'_\mu e_\mu$ in a basis $e_\mu$ of $\cI$, with integers $D_v$ and $v'_\mu$ of
logarithmic size $O(h_0)$.  Then
\[
  f(h)=D_v^{-1}\sum_{i,\mu}f_iv'_\mu\,c_{i\mu},\qquad
  c_{i\mu}=\bigl(\iota^{\otimes k}\rho(\tau\Omega_E^{-1})e_\mu\bigr)_i,
\]
where the $c_{i\mu}$ are fixed complex numbers, products of $k$ entries of $\tau\Omega_E^{-1}$,
which lie in $\mathcal K$ by Lemma~\ref{lem:2.3}.  Choose a $\Q$-basis
$\omega_1,\dots,\omega_r$ of the $\Q$-span of the $c_{i\mu}$ and write
$c_{i\mu}=\sum_s\gamma_{i\mu s}\omega_s$ with fixed rationals $\gamma_{i\mu s}$; after clearing a
fixed denominator $D_\gamma$, the vector $b_s=D_\gamma\sum_{i,\mu}f_iv'_\mu\gamma_{i\mu s}$ is integral,
$\|b\|\le\|f\|_\infty2^{O(h_0)}$, and $f(h)=(D_vD_\gamma)^{-1}\sum_s\omega_sb_s$.  As $f(h)\ne0$, $b\ne0$,
and Lemma~\ref{lem:2.2} gives $|f(h)|\ge(D_vD_\gamma)^{-1}c\|b\|^{-\chi}$.  The form
$\sum\omega_sb_s$ depends only on $k$, so $c$ and $\chi$ do not depend on $P_0$.
\end{proof}

\subsection{A small rational space}
\label{sec:5.6}

For $X\ge2$ let $W(X)\subset\cI_*$ consist of all $Y$ such that
\[
  f\bigl(\iota^{\otimes k}\rho(T)Y\bigr)=0\quad\text{identically in }T
\]
for every integral row $f$ with $\|f\|_\infty\le X$ and $P_f=0$.  These are rational spaces
containing $\mathbf v$, decreasing in $X$, and stable under every left multiplication
$\rho(G)$, $G\in M_2(\Q)$, since $\rho(T)\rho(G)=\rho(TG)$; by Zariski density they are then
stable under $\rho(G)$ for $G\in M_2$ over any field of characteristic $0$.  After extraction of the coefficients in $T$, the spaces $W(X)$ are cut out by linear equations
with integral coefficients of size $O(X)$, and all the spaces built from them in
\S\ref{sec:6} keep polynomial bounds in $X$.  We state this precisely.

Let $F'$ be one of the fixed number fields $\Q$, $F_s$, $F$, of degree $n'$, with ring of
integers $\cO_{F'}$.  For a vector or matrix $x$ over $\cO_{F'}$ write $\lceil x\rceil$ for the
largest absolute value of a conjugate of an entry of $x$ (for $F'=\Q$, the largest absolute value
of an entry).  A subspace $V\subseteq F'^n$ has \emph{height at most $H$} if it is spanned by vectors
$x\in\cO_{F'}^n$ with $\lceil x\rceil\le H$.  For a subspace $V_\Q\subseteq\Q^n$ its
\emph{saturated lattice} is $V_\Q\cap\Z^n$.

\begin{lemma}[Polynomial-height closure]\label{lem:5.4}
Fix $F'$ as above, integers $n,n_1,n_2\ge1$, and finitely many linear maps and polynomial maps of
fixed degree between spaces of dimension at most $n$, with coefficients in $F'$.  There is a
constant $C\ge2$, depending only on these fixed data, with the following properties for every
$H\ge2$.  Throughout, $w$ and $u$ denote dimensions, so $w,u\le n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Kernels.)}  If $A$ is a matrix over $\cO_{F'}$ with $n$ columns and
  $\lceil A\rceil\le H$, then $\ker A\subseteq F'^n$ has height at most $(nH)^n$.
\item \textup{(Images, sums, intersections, conjugates.)}  Let $V_1,V_2\subseteq F'^n$ have height
  at most $H$ and let $\varphi$ be one of the fixed linear maps.  Then $\varphi(V_1)$ has height
  at most $CH$; $V_1+V_2$ has height at most $H$; $V_1\cap\ker\varphi$ has height at most
  $(CH)^{n+1}$; and for every automorphism $\gamma$ of $F'$ the conjugate $V_1^\gamma$ has height
  at most $H$.
\item \textup{(Coefficient spans.)}  Let $V\subseteq F'^{n}$ have height at most $H$ and let
  $\Psi(\Delta)=\sum_\mu\Delta^\mu\Psi_\mu$ be one of the fixed polynomial maps from $F'^{n_2}$ to
  linear maps $F'^n\to F'^{n_1}$.  Then the $F'$-span $U$ of all $\Psi(\Delta)Y$, $\Delta\in F'^{n_2}$,
  $Y\in V$, has height at most $CH$, and $U\otimes K'$ is the $K'$-span of the $\Psi(\Delta)Y$ with
  $\Delta\in K'^{n_2}$ and $Y\in V\otimes K'$, for every field $K'\supseteq F'$.
\item \textup{(Descent.)}  Suppose $F'/\Q$ is Galois and $V\subseteq F'^n$, of height at most $H$,
  is stable under $\Gal(F'/\Q)$ acting on coordinates.  Then $V_\Q=V\cap\Q^n$ satisfies
  $V=V_\Q\otimes_\Q F'$, and $V_\Q$ is spanned by integral vectors with entries at most $CH$.
\item \textup{(Saturation.)}  If $V_\Q\subseteq\Q^n$ has dimension $w\ge1$ and is spanned by
  integral vectors with entries at most $H$, then its saturated lattice has a $\Z$-basis with
  entries at most $w\cdot w!\,H^w$.
\item \textup{(Projectors.)}  If $V\subseteq F'^n$ has dimension $u\ge1$ and height at most $H$, there
  are a matrix $\Pi_0$ over $\cO_{F'}$ and a nonzero $\delta\in\cO_{F'}$ with
  $\lceil\Pi_0\rceil,\lceil\delta\rceil\le u!H^u$ such that $\Pi=\delta^{-1}\Pi_0$ is a projector
  onto $V$ \textup{(}$\Pi^2=\Pi$, $\Pi F'^n=V$\textup{)}.  Every archimedean conjugate of every
  entry of $\Pi$, and $|\Pi|_v$ at every finite place $v$ of $F'$, is at most $(u!H^u)^{n'}$, and
  the nonzero integer $d_\Pi=N_{F'/\Q}(\delta)$, with $|d_\Pi|\le(u!H^u)^{n'}$, satisfies
  $d_\Pi\Pi\in M_n(\cO_{F'})$ and $\lceil d_\Pi\Pi\rceil\le(u!H^u)^{n'}$.
\item \textup{(Reduction modulo a large prime.)}  Let $V\subseteq F'^n$ have dimension $w\ge1$, be
  spanned by $v_1,\dots,v_s\in\cO_{F'}^n$ with $\lceil v_i\rceil\le H$, and satisfy
  $V=V_\Q\otimes_\Q F'$ for $V_\Q=V\cap\Q^n$.  Let $\ell$ be a prime with $\ell>(w!H^w)^{n'}$,
  and let $\lambda$ be a prime of $\cO_{F'}$ above $\ell$ of residue degree one,
  so $\cO_{F'}/\lambda=\F_\ell$.  Then the image of the saturated lattice $V_\Q\cap\Z^n$ in
  $\F_\ell^n$ has dimension $w$ and equals the $\F_\ell$-span of the reductions of
  $v_1,\dots,v_s$ modulo $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
Two elementary facts are used repeatedly.  First, by the Leibniz expansion, an $r\times r$ minor
of a matrix $B$ over $\cO_{F'}$ is an element of $\cO_{F'}$ with
$\lceil\cdot\rceil\le r!\lceil B\rceil^r$.  Second, if $0\ne\alpha\in\cO_{F'}$ and
$\lceil\alpha\rceil\le K$, then $1\le|N_{F'/\Q}(\alpha)|\le K^{n'}$; hence
$|\sigma(\alpha)|^{-1}=\prod_{\tau\ne\sigma}|\tau(\alpha)|/|N(\alpha)|\le K^{n'-1}$ for every
embedding $\sigma$, and at a finite place $v$ of $F'$ above $q$, with local degree $n_v$, the
product formula for the nonzero integer $N(\alpha)$ gives
$|\alpha|_v^{n_v}\ge\prod_{v'\mid q}|\alpha|_{v'}^{n_{v'}}=|N(\alpha)|_q\ge|N(\alpha)|^{-1}$, so
$|\alpha|_v^{-1}\le K^{n'}$.

(a) Let $r=\rank A$.  Choose $r$ linearly independent rows $A'$ of $A$ (so $\ker A=\ker A'$) and $r$
columns $I$ with $B=A'_I$ invertible.  For each column $j\notin I$ let $x^{(j)}$ have $j$-th
coordinate $\det B$, coordinates $-\adj(B)A'_j$ on $I$, and $0$ elsewhere.  Then
$A'x^{(j)}=\det(B)A'_j-B\adj(B)A'_j=0$, and the $n-r$ vectors $x^{(j)}$ are independent, since
$x^{(j)}$ is the only one with a nonzero $j$-th coordinate; so they span $\ker A$.  Their
coordinates are $r\times r$ minors of $A'$ up to sign, so $\lceil x^{(j)}\rceil\le r!H^r\le(nH)^n$.

(b) Write $\varphi=d_\varphi^{-1}\varphi_0$ with a fixed integer $d_\varphi\ge1$ and $\varphi_0$ over
$\cO_{F'}$; then $\varphi(V_1)$ is spanned by the vectors $\varphi_0(x)$, $x$ in the spanning set,
and $\lceil\varphi_0(x)\rceil\le n\lceil\varphi_0\rceil H$.  The sum is spanned by the union of the
two spanning sets.  For the intersection, let $M$ be the $n\times w$ matrix of a maximal
independent subfamily of the spanning set of $V_1$; then $V_1\cap\ker\varphi=M\ker(\varphi_0M)$, the
matrix $\varphi_0M$ has $\lceil\varphi_0M\rceil\le CH$, and by (a) $\ker(\varphi_0M)$ is spanned by
vectors $c$ over $\cO_{F'}$ with $\lceil c\rceil\le(wCH)^w$, so $\lceil Mc\rceil\le wH(wCH)^w\le
(CH)^{n+1}$ after enlarging $C$.  Finally $\gamma$ permutes the conjugates of each entry.

(c) By Lemma~\ref{lem:6.1} below, which does not depend on this section, $U$ is spanned by the coefficient vectors $\Psi_\mu Y_s$ for a basis
$Y_s$ of $V$, which we take from the spanning set, and the last assertion is part of that lemma.
Writing $\Psi_\mu=d_\Psi^{-1}\Psi_{\mu,0}$ as in (b), the vectors $\Psi_{\mu,0}Y_s$ span $U$ and
satisfy $\lceil\Psi_{\mu,0}Y_s\rceil\le n\max_\mu\lceil\Psi_{\mu,0}\rceil H$.

(d) Fix a $\Q$-basis $\omega_1,\dots,\omega_{n'}$ of $F'$ contained in $\cO_{F'}$, and let
$\omega_1^\vee,\dots,\omega_{n'}^\vee$ be the dual basis for the trace form, so
$\Tr_{F'/\Q}(\omega_i\omega_j^\vee)=\delta_{ij}$; then $x=\sum_i\Tr_{F'/\Q}(\omega_i^\vee x)\,\omega_i$
for every $x\in F'$, and $d_{\omega}\omega_i^\vee\in\cO_{F'}$ for a fixed integer $d_\omega\ge1$.
For $x$ in the spanning set of $V$ put
$x_i=d_\omega\Tr_{F'/\Q}(\omega_i^\vee x)=\sum_{\sigma}\sigma(d_\omega\omega_i^\vee)\,\sigma(x)$,
coordinatewise.  Each $\sigma(x)$ lies in $V$, so $x_i\in V\cap\Q^n$; $x_i$ is integral as a trace
of an integral vector; and its entries are at most $n'\lceil d_\omega\omega_i^\vee\rceil H\le CH$.
Since $x=d_\omega^{-1}\sum_ix_i\omega_i$, the $\Q$-span $V'$ of all the $x_i$ satisfies
$V'\otimes F'=V$.  Rational vectors that are linearly independent over $\Q$ remain independent
over $F'$, so $\dim_\Q V'=\dim_{F'}V\ge\dim_\Q(V\cap\Q^n)$; as $V'\subseteq V\cap\Q^n$, we get
$V'=V_\Q$, which proves both assertions.

(e) Let $M$ be the integral $n\times w$ matrix of a maximal independent subfamily of the spanning
set, choose rows $I$ with $\Delta=\det M_I\ne0$, so $|\Delta|\le w!H^w$, and let $\pi_I$ be the
projection to the coordinates in $I$.  It is injective on $V_\Q$, since $M_I$ is invertible.  Put
$\Lambda=V_\Q\cap\Z^n$ and $\Lambda'=\pi_I(\Lambda)\subseteq\Z^w$.  Since $M\Z^w\subseteq\Lambda$ and
$\Delta e=M_I(\adj(M_I)e)$ for $e\in\Z^w$, we have $\Delta\Z^w\subseteq M_I\Z^w\subseteq\Lambda'$.  For
$1\le i\le w$ let $\Lambda'_i$ be the set of $x\in\Lambda'$ with $x_j=0$ for $j>i$; the $i$-th
coordinate maps $\Lambda'_i$ onto $d_i\Z$ for some $d_i\ge1$ dividing $\Delta$, because
$\Delta e_i\in\Lambda'_i$.  Choose $b_i\in\Lambda'_i$ with $(b_i)_i=d_i$.  Then $b_1,\dots,b_w$ is a basis
of $\Lambda'$: an element $x\in\Lambda'_i$ has $x_i\in d_i\Z$, and $x-(x_i/d_i)b_i\in\Lambda'_{i-1}$.
Replacing $b_i$ successively, for $j=i-1,\dots,1$, by $b_i-q_jb_j$ with $q_j\in\Z$ chosen so that
$0\le(b_i)_j<d_j$, which changes only coordinates $\le j$, we may assume every entry of every $b_i$
lies in $[0,|\Delta|]$.  Let $\tilde b_i\in\Lambda$ be the unique element with
$\pi_I(\tilde b_i)=b_i$; as $\tilde b_i\in V_\Q$ and $\pi_I$ is injective there,
$\tilde b_i=MM_I^{-1}b_i=\Delta^{-1}M\adj(M_I)b_i$.  Each entry of $M\adj(M_I)b_i$ is a sum of $w^2$
products of an entry of $M$, an entry of $\adj(M_I)$ and an entry of $b_i$, so it is at most
$w^2\cdot H\cdot(w-1)!H^{w-1}\cdot|\Delta|$, and the entries of $\tilde b_i$ are at most
$w\cdot w!\,H^w$.  Since $\pi_I\colon\Lambda\to\Lambda'$ is an isomorphism, the $\tilde b_i$ form a
$\Z$-basis of $\Lambda$.

(f) Let $M$ be the $n\times u$ matrix over $\cO_{F'}$ of a maximal independent subfamily of the
spanning set, choose rows $I$ with $\delta=\det M_I\ne0$, and put $\Pi_0=M\adj(M_I)\pi_I$ and
$\Pi=\delta^{-1}\Pi_0=MM_I^{-1}\pi_I$.  Then $\Pi M=M$, so $\Pi$ is the identity on $V$, and
$\Pi F'^n\subseteq MF'^u=V$; hence $\Pi^2=\Pi$ and $\Pi F'^n=V$.  The entries of $\Pi_0$ are sums of
$u$ products of an entry of $M$ and a $(u-1)\times(u-1)$ minor, so $\lceil\Pi_0\rceil\le u!H^u$, and
$\lceil\delta\rceil\le u!H^u$.  By the second elementary fact,
$|\sigma(\Pi)|\le u!H^u\cdot(u!H^u)^{n'-1}$ at every embedding and $|\Pi|_v\le|\delta|_v^{-1}\le
(u!H^u)^{n'}$ at every finite place.  Finally $N(\delta)/\delta=\prod_{\tau\ne\iota}\tau(\delta)$, the
product over the embeddings other than the given one, lies in $F'$ and is an algebraic integer, so
$d_\Pi\Pi=(N(\delta)/\delta)\Pi_0$ is integral with $\lceil d_\Pi\Pi\rceil\le(u!H^u)^{n'}$.

(g) Let $\cO_{(\lambda)}$ and $\Z_{(\ell)}$ be the localizations.  The saturated lattice
$\Lambda=V_\Q\cap\Z^n$ is a direct summand of $\Z^n$ of rank $w$, so
$\Lambda_\lambda=\Lambda\otimes\cO_{(\lambda)}$ is a direct summand of $\cO_{(\lambda)}^n$ of rank $w$ contained in
$V$.  Let $M_0=\sum_i\cO_{(\lambda)}v_i\subseteq V\cap\cO_{(\lambda)}^n$.  Choose $w$ of the $v_i$ and rows $I$
with $\delta=\det(v_{i_1},\dots,v_{i_w})_I\ne0$.  By the second elementary fact
$|N(\delta)|\le(w!H^w)^{n'}<\ell$, so $\ell\nmid N(\delta)$ and $\delta\notin\lambda$; thus $\delta$ is a unit
in $\cO_{(\lambda)}$, and $\pi_I(M_0)=\cO_{(\lambda)}^w\supseteq\pi_I(V\cap\cO_{(\lambda)}^n)$.  As $\pi_I$ is
injective on $V$ (the minor is nonzero), $M_0=V\cap\cO_{(\lambda)}^n\supseteq\Lambda_\lambda$.  Both
$M_0$ and $\Lambda_\lambda$ are direct summands of $\cO_{(\lambda)}^n$ of rank $w$ (the first because its
projection to $I$ is an isomorphism onto $\cO_{(\lambda)}^w$), and $M_0/\Lambda_\lambda$ is torsion and embeds in
the torsion-free module $\cO_{(\lambda)}^n/\Lambda_\lambda$; so $M_0=\Lambda_\lambda$.  Reducing modulo $\lambda$,
and using $\cO_{(\lambda)}/\lambda=\Z_{(\ell)}/\ell=\F_\ell$, the image of $\Lambda$ in $\F_\ell^n$ is the image of
$M_0$, which is the span of the reductions of the $v_i$, and it has dimension $w$ because
$\Lambda$ is a direct summand of rank $w$.
\end{proof}

We apply the lemma with exponents and constants that depend only on $k$ and the fixed data.
\begin{itemize}
\item \emph{The spaces $W(X)$.}  Fix a basis $e_1,\dots,e_{n_*}$ of $\cI_*$ in $\Z^{4^k}$, and write
  $\rho(T)=\sum_\mu T^\mu\rho_\mu$ over the monomials of degree $k$ in the entries of $T$, with fixed
  integral matrices $\rho_\mu$.  For an integral row $f$, the condition
  $f(\iota^{\otimes k}\rho(T)Y)=0$ for all $T$, with $Y=\sum_sy_se_s$, is the system of linear
  equations $\sum_sy_s\,f(\iota^{\otimes k}\rho_\mu e_s)=0$, one for each $\mu$, whose integral
  coefficients have absolute value at most $C\|f\|_\infty\le CX$.  So $W(X)$, in the coordinates
  $y$, is the kernel of an integral matrix with entries at most $CX$, and by (a) and (b) it is
  spanned by integral vectors with entries at most $(CX)^C$, in the coordinates of $\cI$ and after
  $\iota^{\otimes k}$; by (e) its saturated lattice has a basis with entries at most $(CX)^C$.
  Only the size of the rows $f$ enters, never the polynomial $P_0$, so none of these bounds
  involves $h_0$.
\item \emph{\S\ref{sec:6.2}.}  $Z=W\cap\ker\Trk$ is (b) with the fixed form $\Trk$.  A
  spanning vector $Y_s$ of $W$ with $\Trk(Y_s)\ne0$ exists because $\Trk$ is not zero on $W$, and
  $\Trk(Y_s)=a/d_{\rm Tr}$ with a fixed integer $d_{\rm Tr}$ and an integer $0<|a|\le CX_i^C$, so
  $|\Trk(Y_s)|_p^{-1}\le|a|_p^{-1}\le|a|\le CX_i^C$.  The common receiving space $U_{\rm com}$ is (c)
  over $F_s$, for the polynomial map $\Delta\mapsto\beta_\Delta^{\otimes k}$, whose coefficients are
  fixed matrices over $F_s$; $U_{\rm ref}$ is (b) over $F$ with the fixed map
  $(\oplus_jD_j)^{-\otimes k}$; and the projector $\Pi$ of~\eqref{eq:6.2} is (f) over $F$.
\item \emph{Lemma~\ref{lem:6.3}.}  $U_{\rm com}^\gamma$ and $W'_{\rm com}=U_{\rm com}+U_{\rm com}^\gamma$
  are (b); $W'_{\rm com}$ is $\Gal(F_s/\Q)$-stable, and its rational form is (d); the spaces
  $W'_\sigma=(\oplus_jH_{j,\sigma}^{-1})^{\otimes k}W'_{\rm com}$ are (b), for the finitely many
  integral matrices $H_{j,\sigma}$, which depend only on the restriction of $\sigma$ to $F$; and their
  saturated lattices are (e).
\item \emph{Lemma~\ref{lem:6.4} and the choice of $\ell$.}  The reductions modulo $\ell$ of the
  saturated lattices of $W$ and of $W'_{\rm com}$ are described by (g), applied over $\Q$ and over
  $F_s$ (where $\ell$ splits completely, so primes of residue degree one exist); the hypothesis
  $\ell>(w!H^w)^{n'}$ holds with $H=CX_i^C$ because $\ell>X_{i+1}/2=X_i^{L_0}/2$ and $L_0$ is large.
  When the spanning vectors are coefficient vectors of $\Delta\mapsto\beta_\Delta^{\otimes k}Y$, the
  reductions of the values $\beta_\Delta^{\otimes k}Y$ at $\Delta\in M_2(\F_\ell)$ span the same space as
  the reductions of the coefficient vectors, by the interpolation argument of
  Lemma~\ref{lem:6.1} over $\F_\ell$, which applies since $\ell>k$.
\end{itemize}
In every case the final bound has the form $(CX_i)^{C}$ with $C$ depending only on $k$ and the
fixed data; we write $X_i^{O(1)}$ for such bounds.

\begin{lemma}\label{lem:5.5}
Let $F$ be a number field, Galois over $\Q$ of degree $n_F$.  There is $X_F$ such that for every
real $X\ge X_F$ the interval $(X/2,X]$ contains a prime that splits completely in $F$; in fact it
contains at least $X/(3n_F\log X)$ of them.
\end{lemma}

\begin{proof}
We use Chebotarev's theorem in the form \cite[\S2.1, Th\'eor\`eme~1]{Ser81}: for a finite Galois
extension $E/K$ of number fields with group $G$ and a subset $C\subseteq G$ stable under conjugation,
the number $\pi_C(x)$ of places $v$ of $K$, unramified in $E$, with Frobenius class in $C$ and
$Nv\le x$ satisfies
\[
  \pi_C(x)=\frac{|C|}{|G|}\,\frac{x}{\log x}+o\Bigl(\frac{x}{\log x}\Bigr)\qquad(x\to\infty),
\]
which is the meaning of ``density'' fixed in \cite[\S2.1, (9)]{Ser81}; here $\log$ is the natural
logarithm.  Take $E=F$, $K=\Q$ and $C=\{1\}$.  A rational prime $q$ unramified in $F$ has trivial
Frobenius class exactly when it splits completely in $F$, so $\pi_{\{1\}}(x)$ is the number of
primes $q\le x$ that split completely in $F$, and
$\pi_{\{1\}}(x)=x/(n_F\log x)+o(x/\log x)$.  Therefore the number of such primes in $(X/2,X]$ is
\[
  \pi_{\{1\}}(X)-\pi_{\{1\}}(X/2)
  =\frac1{n_F}\Bigl(\frac{X}{\log X}-\frac{X/2}{\log X-\log2}\Bigr)+o\Bigl(\frac X{\log X}\Bigr)
  =\frac{X}{2n_F\log X}\bigl(1+o(1)\bigr),
\]
because $\frac{X/2}{\log X-\log 2}=\frac{X}{2\log X}(1+o(1))$.  For $X$ larger than some $X_F$ the
right side exceeds $X/(3n_F\log X)\ge1$.
\end{proof}

Put $\alpha_0=1/(100bk)$, $\eta=\alpha_0/20$ and $\delta=1/(100b)$.  Choose an integer $L_0$ so large
that every bound $O(X^C)$ above, including those after the finitely many fixed operations of
\S\ref{sec:6}, is $o(X^{\delta L_0})$.  Let $X_0\ge h_0^{2/\eta}$ and put
$X_{i+1}=X_i^{L_0}$.  Since $\dim\cI_*\le\binom{k+3}3<b$, and every $W(X_i)$ contains $\mathbf v\ne0$,
the chain $W(X_0)\supseteq W(X_1)\supseteq\cdots\supseteq W(X_b)$ cannot drop in dimension $b$
times; so there is $0\le i<b$ with
\[
  W(X_i)=W(X_{i+1})=:W .
\]
By Lemma~\ref{lem:5.5} choose a prime $\ell\in(X_{i+1}/2,X_{i+1}]$ that splits completely
in $F$; this is possible once $X_0$ is large.
If $X_0$ is large, this excludes $2$, $p$, the prime divisors of $a_Ia_J$, of the degrees $n_j$
and of the finitely many fixed denominators, and the primes at which the basis $1,I,J,IJ$ fails
to span $M_2$ after reduction; and the moving pivot norms are less than $\ell$.

In the application $F$ is the fixed Galois field of \S\ref{sec:5.4}, $X=X_{i+1}$, and
$X_{i+1}\ge X_0$; so the choice is possible as soon as $X_0\ge X_F$, which we require of $X_{00}$ in \S\ref{sec:6.4}.  The prime $\ell$ then exceeds $X_{i+1}/2\ge X_0/2$, so it
avoids the finitely many fixed primes listed after the choice ($2$, $p$, the prime divisors of
$a_Ia_J$, of the degrees $n_j$ and of the fixed denominators, and the primes at which $1,I,J,IJ$
fail to span $M_2$ after reduction) once $X_0$ is larger than all of them, and it exceeds the
moving pivot norms, which are at most $X_i^{O(1)}<X_i^{L_0}/2<\ell$ by the choice of $L_0$ and
Lemma~\ref{lem:5.4}.

Put
\[
  w=\dim W,\qquad m=\ell^w,\qquad N=m^k .
\]
Then $1\le w<b$ and $h_0\le\ell^\eta$ for large $\ell$.  Let $W_\ell$ be the reduction modulo
$\ell$ of the saturated lattice of $\iota^{\otimes k}W$ in $L/\ell L$, of dimension $w$, and let $S$
be the preimage in $L/NL$ of a complement $S_\ell$ of $W_\ell$ in $L/\ell L$; it has index $m$.
The complement is fixed in \S\ref{sec:6.3}.

\begin{lemma}\label{lem:5.6}
Hypothesis~\textup{(i)} of Theorem~\textup{\ref{thm:3.1}} holds for $u$, $h$ and $S$, for every
choice of the complement $S_\ell$, with implied constants depending only on $k$ and the fixed
data.
\end{lemma}

\begin{proof}
The tensor $u=\iota^{\otimes k}\mathbf v$ is rational, of complex norm $O(1)$, with numerators and a
common denominator of logarithmic size $O(h_0)$; at a receiving place $v$,
$|\mathbf v|_v\le|c_{\max}|_p^{-1}\cdot O(1)\le c_{\max}O(1)=2^{O(h_0)}$.  Let $f\ne f'$ in $[0,N)^b$ give the
same character on $S$.  Since $S\supseteq\ell L/NL$, $f-f'=(N/\ell)g$ with $g$ integral,
$0<\|g\|_\infty<\ell$, and $g$ vanishes on $S_\ell$.  If $P_g=0$, then, as $\|g\|_\infty<\ell\le
X_{i+1}$ and $W(X_{i+1})=W$, the row $g$ kills $\iota^{\otimes k}\rho(T)Y$ for every $Y\in W$ and
every $T$, in particular (at $T=1$) the space $\iota^{\otimes k}W$, hence its saturated lattice and
$W_\ell$.  Then $g$ kills $S_\ell+W_\ell=L/\ell L$, so $\ell\mid g$, which is impossible.  So
$P_g\ne0$, and Lemma~\ref{lem:5.3} gives $|f(h)-f'(h)|=(N/\ell)|g(h)|\ge2^{-O(h_0+\log m)}$.
The nodes $f(h)$ are bounded by $m^{O(1)}$ because $\|h\|\asymp1$.

Finite Fourier transformation on $S$ separates the characters of $S$, each with exactly $m$
lifts $f\in[0,N)^b$, at a cost of $O(\log m)$ bits.  Within the block of one character, the
columns~\eqref{eq:3.1} are that character times $\exp(t\,f(h))$ modulo $t^m$, whose
coordinates in the monomials are the powers $f(h)^j/j!$, $0\le j<m$.  This is the transpose of the Vandermonde
matrix $V=(\nu_a^j)_{a,j}$, $0\le j<m$ (rows indexed by the nodes; transposition does not change the norms), of the $m$ nodes $\nu_a=f(h)$, separated by $2^{-O(h_0+\log m)}$ and
bounded by $m^{O(1)}$, times the diagonal of the $1/j!$.  The entries of $V$ are at most $m^{O(m)}$, and
those of $V^{-1}$ are the coefficients of the Lagrange polynomials
$\prod_{a'\ne a}(t-\nu_{a'})/(\nu_a-\nu_{a'})$, so
\[
  |(V^{-1})_{ja}|\le\frac{\prod_{a'\ne a}(1+|\nu_{a'}|)}{\prod_{a'\ne a}|\nu_a-\nu_{a'}|}
  \le\frac{(1+m^{O(1)})^{m}}{2^{-(m-1)O(h_0+\log m)}}=2^{O(m(h_0+\log m))} ;
\]
with $1\le j!\le m^m$ and $m$ rows, this bounds its log norm and inverse log norm by
$O(m(h_0+\log m))$.
\end{proof}

\section{The receiving spaces, the index, and the proof of Theorem~\ref{thm:B}}
\label{sec:6}

We keep the notation of \S\ref{sec:5}.

\subsection{A polynomial identity}

\begin{lemma}\label{lem:6.1}
Let $F'$ be a field of characteristic $0$, $V_1,V_2$ finite-dimensional $F'$-spaces,
$Z\subseteq V_1$ a subspace, and $\Delta\mapsto\phi(\Delta)\in\Hom(V_1,V_2)$ a polynomial map in
$n$ variables with coefficients over $F'$.  Let $U$ be the $F'$-span of $\phi(\Delta)Y$ for
$\Delta\in F'^n$ and $Y\in Z$.  Then $U$ is spanned by the coefficient vectors of the polynomial
maps $\Delta\mapsto\phi(\Delta)Y_s$ for a basis $Y_s$ of $Z$, and for every field $K'\supseteq F'$
the $K'$-span of $\phi(\Delta)Y$, $\Delta\in K'^n$, $Y\in Z\otimes K'$, is $U\otimes K'$.
\end{lemma}

\begin{proof}
Write $\phi(\Delta)Y_s=\sum_\mu\Delta^\mu\phi_\mu Y_s$ over finitely many monomials.  The values
lie in the span of the coefficient vectors $\phi_\mu Y_s$, and conversely each coefficient
vector is a linear combination of values on a product grid of points of $F'^n$, by
interpolation, since $F'$ is infinite.  The same holds over $K'$ with the same coefficient
vectors.
\end{proof}

The identities used below are polynomial identities of fixed degree, so they also hold modulo
every sufficiently large prime.

\subsection{The small correction and the receiving spaces}
\label{sec:6.2}

Put $Z=W\cap\ker\Trk$.  The vector $\rho(x)\mathbf v$ lies in $W\otimes\Cp$ by the stability of
$W$, and $\Trk\rho(x)\mathbf v=Q(x)/c_{\max}$.  The functional $\Trk$ is not zero on $W$, because
$\Trk\rho(T)\mathbf v=Q(T)/c_{\max}$ is not identically zero; choose a small spanning vector $Y_s$
of $W$ with $\Trk(Y_s)\ne0$ and put $w_0=Y_s/\Trk(Y_s)$, so that
$\rho(x)\mathbf v-\Trk(\rho(x)\mathbf v)w_0\in Z\otimes\Cp$.  As $Q(x)=P(x)P(Jx)$, $|Y_s|_p\le1$ ($Y_s$ is integral),
$|\Trk(Y_s)|_p^{-1}\le X_i^{O(1)}$ (\S\ref{sec:5.6}), $|P(Jx)|_p=O(1)$ ($P$ has integer
coefficients and $Jx$ is fixed), $|c_{\max}|_p^{-1}\le c_{\max}\le2^{O(h_0)}$ and
$|P(x)|_p\le2^{O(h_0)}|P_0(z)|_p$ (\S\ref{sec:5.5}),
\[
  \dist_p\bigl(\rho(x)\mathbf v,Z\otimes\Cp\bigr)\le|\Trk(\rho(x)\mathbf v)|_p\,|w_0|_p
  =\frac{|P(x)|_p\,|P(Jx)|_p}{|c_{\max}|_p}\cdot\frac{|Y_s|_p}{|\Trk(Y_s)|_p},
\]
and so
\begin{equation}\label{eq:6.1}
  \dist_p\bigl(\rho(x)\mathbf v,Z\otimes\Cp\bigr)\le2^{O(h_0+\log X_i)}|P_0(z)|_p .
\end{equation}
If $Z=0$, the left side is at least $2^{-O(h_0)}$, by a nonzero rational coordinate of
$\mathbf v$ and the fixed inverse of $\rho(x)$; then~\eqref{eq:6.1} already gives the bound of
Theorem~\ref{thm:B}(b) in \S\ref{sec:6.4}.  Assume $Z\ne0$.

For $\Delta\in M_2$ let $\beta_\Delta\colon M_2\to M_2^7$ be $Y\mapsto(\Delta \mathsf A_jY)_j$, and define the
\emph{common receiving space}
\[
  U_{\rm com}=\operatorname{span}\bigl\{\beta_\Delta^{\otimes k}Y:\Delta\in M_2(k_0),\ Y\in Z\bigr\}.
\]
By Lemma~\ref{lem:6.1} it is the coefficient span of $\Delta\mapsto\beta_\Delta^{\otimes k}Y_s$ for a
small rational basis $Y_s$ of $Z$, so it is defined over $F_s$ and has a basis with the bounds
of \S\ref{sec:5.6}, and $U_{\rm com}\otimes K'$ contains $\beta_\Delta^{\otimes k}Y$ for
$\Delta\in M_2(K')$ and $Y\in Z\otimes K'$, for every field $K'$ containing $F_s$, including $\Cp$
and $\C$.  For $G$ invertible, $(\oplus_jG)^{\otimes k}\beta_\Delta^{\otimes k}=\beta_{G\Delta}^{\otimes k}$,
so $U_{\rm com}\otimes K'$ is stable under common left multiplication.  The identity arrow shows
$U_{\rm com}\ne0$.  Let
\[
  U_{\rm ref}=(\oplus_jD_j)^{-\otimes k}U_{\rm com}
\]
be its inverse image under the tensor power of the blockwise changes $D_j$, where each $D_j$
acts on both columns of its block.  Let $K_*$ be the block matrix of the $K_{j,*}$.  By
\eqref{eq:5.2}, $K_{j,*}Y=D_j^{-1}x^{-1}\mathsf A_jxY$, so
\[
  K_*^{\otimes k}u=(\oplus_jD_j^{-1})^{\otimes k}\beta_{x^{-1}}^{\otimes k}\rho(x)\mathbf v .
\]
Hence $K_*^{\otimes k}u$ lies within a fixed multiple of the right side of~\eqref{eq:6.1} of
$U_{\rm ref}\otimes\Cp$.

Choose a projector $\Pi$ onto $U_{\rm ref}$ through a nonzero pivot minor of the small basis.
Its archimedean conjugates, its local norms and a common denominator are bounded by
$X_i^{O(1)}$.  In the variable transport $K$ and one extra scalar $y$ put
\begin{equation}\label{eq:6.2}
  H(K,y)=y\,(\adj K)^{\otimes k}\,\Pi\,K^{\otimes k}u .
\end{equation}

\begin{lemma}\label{lem:6.2}
Hypothesis~\textup{(ii)} of Theorem~\textup{\ref{thm:3.1}} holds for $H$, with $y_*=\det(K_*)^{-k}$,
provided $-\log|P_0(z)|_p\ge m^3$ and $\ell$ is large.
\end{lemma}

\begin{proof}
The coefficients of $H$ lie in $F$, its degree is $28k+1$, and its coefficients are products of
entries of $\Pi$, of $u$ and of the integer coefficients of the adjugate; so their archimedean
magnitudes are $X_i^{O(1)}\le m^{O(1)}$, and their joint size, common-denominator size and
individual sizes at the receiving places are $O(h_0+\log m)$.  Since
$\adj K=\det(K)K^{-1}$, we have $H(K_*,y_*)-u=(K_*^{-1})^{\otimes k}(\Pi-1)K_*^{\otimes k}u$.  As
$\Pi-1$ kills $U_{\rm ref}$, $|(\Pi-1)w|_p\le|\Pi-1|_p\dist_p(w,U_{\rm ref}\otimes\Cp)$, and so
\[
  |H(K_*,y_*)-u|_{v_0}\le2^{O(h_0+\log X_i)}|P_0(z)|_p\le2^{O(h_0+\log m)-m^3}\le2^{-m^2}
\]
for large $\ell$, using $h_0\le\ell^\eta$.
\end{proof}

\begin{lemma}\label{lem:6.3}
For every outgoing embedding $\sigma$ there is a nonzero rational subspace $W'_\sigma\subset
L_\cen\otimes\Q$, whose saturated lattice has a basis with entries at most $\ell^\delta$, such
that $h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,y)$, computed at $\sigma$, lies in
$W'_\sigma\otimes\C$ for every tuple $(K,y)$.
\end{lemma}

\begin{proof}
Since $K\adj K=\det(K)\cdot1$,
\[
  h'=y\det(K)^k(\tau\Omega_\cen^{-1})^{\otimes k}\Pi K^{\otimes k}u\in(\tau\Omega_\cen^{-1})^{\otimes k}
  U_{\rm ref}^\sigma\otimes\C
\]
for every $(K,y)$, invertible or not.  Let $H_{j,\sigma}$ be the integral matrix by which
$\phi_j^\sigma$ acts on homology.  The period square for $\phi_j^\sigma$ reads
$D_j^\sigma\Omega_{E_j^\sigma}=\Omega_{E^\sigma}H_{j,\sigma}$, so
$\tau\Omega_{E_j^\sigma}^{-1}=H_{j,\sigma}^{-1}\tau\Omega_{E^\sigma}^{-1}D_j^\sigma$ and
\[
  (\tau\Omega_\cen^{-1})^{\otimes k}U_{\rm ref}^\sigma=(\oplus_jH_{j,\sigma}^{-1})^{\otimes k}
  (\oplus_j\tau\Omega_{E^\sigma}^{-1})^{\otimes k}U_{\rm com}^\sigma\subseteq
  (\oplus_jH_{j,\sigma}^{-1})^{\otimes k}\bigl(U_{\rm com}^\sigma\otimes\C\bigr),
\]
by the stability of $U_{\rm com}^\sigma\otimes\C$ under common left multiplication.  The space
$U_{\rm com}^\sigma$ is $U_{\rm com}$ or its conjugate $U_{\rm com}^\gamma$ under the nontrivial
automorphism of $F_s$, built from $\mathsf A_j^\gamma=J\mathsf A_jJ^{-1}$ and $Z^\gamma=Z$.  Indeed $\sigma$ restricts to the identity or to
$\gamma$ on $F_s$; $U_{\rm com}$ is the coefficient span of $\Delta\mapsto\beta_\Delta^{\otimes k}Y_s$ for a
rational basis $Y_s$ of $Z$, so its conjugate is the coefficient span of the conjugate map, in which
each split matrix $\mathsf A_j$ is replaced by $J\mathsf A_jJ^{-1}$, because $\gamma$ acts on the split matrices of
rational quaternions by $M\mapsto JMJ^{-1}$ (\S\ref{sec:5.2}); and $Z^\gamma=Z$ because $Z$ is
rational.  The sum
$W'_{\rm com}=U_{\rm com}+U_{\rm com}^\gamma$ is stable under $\Gal(F_s/\Q)$, so it has a rational
form by descent, and it contains both.  Put $W'_\sigma=(\oplus_jH_{j,\sigma}^{-1})^{\otimes k}W'_{\rm
com}$, undoing the integral homology changes by their rational inverses, whose denominators are
fixed and prime to $\ell$.  By \S\ref{sec:5.6} its saturated lattice has a basis of
size $X_i^{O(1)}$, and $X_i^{O(1)}\le\ell^\delta$ by the choice of $L_0$, since
$\ell>X_i^{L_0}/2$.  The list of spaces $W'_\sigma$ does not depend on $(K,y)$.
\end{proof}

\subsection{One congruence at every pair of embeddings}
\label{sec:6.3}

Let $\cL\colon M_2^7\to M_2$ be $(X_j)_j\mapsto\sum_j\theta_jX_j$, so that
$\cL^{\otimes k}\iota^{\otimes k}=1$ on diagonal tensors.  The weights are $\ell$-integral.  Reduce
the saturated lattices modulo $\ell$, and choose any retraction $r$ of
$M_2(\F_\ell)^{\otimes k}$ onto $W_\ell$.  We now take
\[
  S_\ell=\ker\bigl(r\circ\cL^{\otimes k}\bigr)\subset L/\ell L .
\]
It is complementary to $\iota^{\otimes k}W_\ell$, because $r\cL^{\otimes k}\iota^{\otimes k}=r$ is the
identity on $W_\ell$; so Lemma~\ref{lem:5.6} applies, and $S$ and $r$ are fixed before any
embedding is chosen.

Fix a receiving place $v$ and an outgoing embedding $\sigma$.  Let $\alpha_N$ send the
original labels at $\sigma_0$ to $E[N]$, let $s_v$ and $s_{j,v}$ send $E[N]$ and $E_j[N]$ to
$C[N]$ by reduction at $v$, and let $\lambda_\sigma$ and $\lambda_{j,\sigma}$ give the labels at
$\sigma$.  The matching on the $j$-th pair of columns is
$G_0|_j=\lambda_{j,\sigma}s_{j,v}^{-1}s_v\alpha_N$.  Since $\phi_j$ reduces to $\mathsf A_j$, we have
$s_v\phi_j=\mathsf A_js_{j,v}$ on $E_j[N]$, and the integral homology matrix satisfies
$H_{j,\sigma}\lambda_{j,\sigma}=\lambda_\sigma\phi_j$; hence
\[
  H_{j,\sigma}\,G_0|_j=\lambda_\sigma s_v^{-1}\mathsf A_js_v\alpha_N .
\]
Put $F_0=F_0(\sigma)=\lambda_\sigma\alpha_N$, the change of the labels of $E[N]$ from $\sigma_0$ to
$\sigma$, common to all $j$.  Modulo $\ell$, the four matrices $1,I,J,IJ$ span $M_2(\F_\ell)$ after
reduction at a prime of $F_s$ above $\ell$, by the multiplication table and the explicit
splitting.  Their action on $C[\ell]$, read in the labels $s_v\alpha_N$, is a second unital
homomorphism from that algebra to $M_2(\F_\ell)$; by simplicity it is an isomorphism, and by the
Skolem--Noether theorem \cite[Tag~074Q]{Stacks} there is $C_\ell=C_\ell(v)\in\GL_2(\F_\ell)$ with
$(s_v\alpha_N)^{-1}a(s_v\alpha_N)\equiv C_\ell aC_\ell^{-1}$ for every $a$ in the order spanned by
$1,I,J,IJ$.  Therefore, modulo $\ell$,
\begin{equation}\label{eq:6.3}
  H_{j,\sigma}\,G_0|_j\equiv F_0C_\ell \mathsf A_jC_\ell^{-1}.
\end{equation}
The identity is a calculation modulo $\ell$ with the actual finite maps used at level $N$;
$C_\ell$ need not lift to level $N$.

\begin{lemma}\label{lem:6.4}
For every receiving place $v$ and outgoing embedding $\sigma$,
$[L_\cen/NL_\cen:S'+W'_{\sigma,N}]\ge\ell$, with the same $S$.
\end{lemma}

\begin{proof}
Pull back by $G_0^{\otimes k}$: we must show that $S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}$ is a
proper subspace of $L/\ell L$, since $S\supseteq\ell L/NL$.  By~\eqref{eq:6.3},
$G_0^{-\otimes k}W'_{\sigma,\ell}=\bigl(\oplus_j(F_0C_\ell \mathsf A_jC_\ell^{-1})^{-1}\bigr)^{\otimes k}
W'_{{\rm com},\ell}$, and $W'_{{\rm com},\ell}$ is spanned by the reductions of the vectors
$\beta_\Delta^{\otimes k}Y$ and $(\beta^\gamma_\Delta)^{\otimes k}Y$, $Y\in Z$, whose maximal pivot minors
are nonzero modulo $\ell$ because they have size $X_i^{O(1)}<\ell$.  Take one conjugate, built
from $\mathsf A_j^\gamma=R\mathsf A_jR^{-1}$ with $R\in\{1,J\}$.  On the $j$-th block, the inverse relabelling of
$\Delta \mathsf A_j^\gamma Y$ is
\[
  C_\ell \mathsf A_j^{-1}C_\ell^{-1}F_0^{-1}\Delta R\mathsf A_jR^{-1}Y=C_\ell\,c_{\mathsf A_j}(G_\Delta)\,R^{-1}Y,\qquad
  G_\Delta=C_\ell^{-1}F_0^{-1}\Delta R .
\]
Applying $\cL$ and Lemma~\ref{lem:5.2} gives $(\tr G_\Delta/2)\,C_\ell R^{-1}Y$.  So, slot by slot,
\begin{equation}\label{eq:6.4}
  \cL^{\otimes k}\bigl(G_0^{-\otimes k}W'_{\sigma,\ell}\bigr)\subseteq\rho(C_\ell)Z_\ell,
\end{equation}
where $Z_\ell=W_\ell\cap\ker\Trk$, provided $\rho(J)Z_\ell=Z_\ell$.  The latter holds: on $W$,
$\Trk\rho(J)Y=\Trk R_JY=c_J\Trk Y$ by the identity $\Trk\rho(T)R_JY=\Trk\rho(JT)Y$ of
\S\ref{sec:5.5} at $T=1$ and the eigencondition, $W$ is left-stable,
$Z$ is rational, and the identities survive reduction for the primes allowed.

The space $W_\ell$ is stable under $\rho(\GL_2(\F_\ell))$, because the saturated lattice of $W$ is
stable under integral left multiplication, and $\Trk$ is not zero on $W_\ell$: after clearing
fixed denominators, $\mathbf v_Q$ lies in the saturated lattice of $W$, and
$\Trk\rho(T)\mathbf v_Q=Q(T)$, where $Q$ is nonzero modulo $\ell$ of degree $k<\ell$, so it does not
vanish on $M_2(\F_\ell)$.  This uses only $\mathbf v_Q$, never the possibly nonunit normalization
$c_{\max}$.  So $Z_\ell$, and with it $\rho(C_\ell)Z_\ell$, is a hyperplane of $W_\ell$.  The retraction
$r$ is the identity on $W_\ell\supseteq\rho(C_\ell)Z_\ell$, so by~\eqref{eq:6.4}
\[
  S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}\subseteq\bigl(r\cL^{\otimes k}\bigr)^{-1}\bigl(\rho(C_\ell)Z_\ell\bigr),
\]
which has codimension one in $L/\ell L$, since $r\cL^{\otimes k}$ maps onto $W_\ell$.  The subgroup
$S$ was chosen before $(v,\sigma)$, and only the proper image in~\eqref{eq:6.4} depends on
them, through $C_\ell(v)$ and $F_0(\sigma)$, which the matrices $\Delta$ absorb.
\end{proof}

The scalar unit by which the Fourier relabelling of \S\ref{sec:86} acts on the tensor labels
preserves the subgroup.  With Lemmas~\ref{lem:5.6}, \ref{lem:6.2}, \ref{lem:6.3}
and~\ref{lem:6.4}, all three hypotheses of Theorem~\ref{thm:3.1} hold, with implied constants
depending only on $k$ and the fixed data, as soon as $-\log|P_0(z)|_p\ge m^3$ and $\ell$ is large.

\subsection{Proof of Theorem~\ref{thm:B}}
\label{sec:6.4}

\emph{Part (b).}  Let $P_0$ be as in (b), in the covariant frame, and $d_P$, $k$ as in
\S\ref{sec:5.5}; there are finitely many $k$, and we treat one at a time.  If $Z=0$,
\eqref{eq:6.1} gives $-\log|P_0(z)|_p\le O(h_0+\log X_i)$.  Otherwise, if
$-\log_2|P_0(z)|_p\ge m^3$, the data of \S\S\ref{sec:5.5}--\ref{sec:6.3} satisfy
(i)--(iii) of Theorem~\ref{thm:3.1} at the prime $\ell$, which is impossible once $\ell>\ell_0$.
Take $X_0=\max(X_{00},h_0^{2/\eta})$ with a fixed $X_{00}\ge X_F$ \textup{(}Lemma~\ref{lem:5.5}\textup{)} so large that $X_0/2>\ell_0$ and all the
requirements above that $\ell$ be large hold.  Then $-\log_2|P_0(z)|_p<m^3$, and
$m\le X_{i+1}^w\le X_b^b=X_0^{bL_0^b}$, so
\[
  -\log_2|P_0(z)|_p<X_0^{3bL_0^b}\le\max\bigl(X_{00}^{3bL_0^b},\,h_0^{6bL_0^b/\eta}\bigr).
\]
As $h_0=2+\log M\le3(1+\log M)$, this is the bound of (b) with $A_0=6bL_0^b/\eta$ for this $k$;
take the maximum over the finitely many $k$.  The same argument shows $P_0(z)\ne0$: if
$P_0(z)=0$, the hypothesis $-\log|P_0(z)|_p\ge m^3$ holds for every choice of $X_0$, and
large $X_0$ gives a contradiction; when $Z=0$, \eqref{eq:6.1} gives one directly.

For the form with heights, let the coefficients have degree at most $e$ and absolute logarithmic
height at most $h$.  Multiplying $P_0$ by a common positive integer, the product of the leading
coefficients of the primitive minimal polynomials of the coefficients, makes the coefficients
algebraic integers.  For an algebraic number $\alpha$ of degree $d\le e$, with primitive
minimal polynomial of leading coefficient $a_\alpha\ge1$ and conjugates $\alpha_1,\dots,\alpha_d$, the
Mahler measure is $M(\alpha)=a_\alpha\prod_i\max(1,|\alpha_i|)$ and $\log M(\alpha)=d\,h(\alpha)$
\cite[\S1, (2) and (5)]{Smy08}; so $a_\alpha$ and the house of the algebraic integer $a_\alpha\alpha$ are
at most $M(\alpha)$, and the logarithm of the multiplier and of the resulting house are $O(1+h)$, the
number of coefficients being bounded in terms of $D$.  The multiplier is $p$-adically integral, so
it can only decrease $|P_0(z)|_p$.  Conversely, an algebraic integer of degree at most $e$ and house
at most $M$ has $a_\alpha=1$, so its height is at most $\log M$, by the same formulas.

\emph{Part (a).}  The point $z$ lies on $\Rep(\cB)$, because the action is a unital
representation.  Let $G$ be a polynomial over $k_0$ with $G(z)=0$.  After clearing denominators
its coefficients are algebraic integers of bounded degree and house, so if $G$ did not vanish on
$\Rep(\cB)$, part (b) would give $G(z)\ne0$.  Hence the ideal of $z$ is the ideal of
$\Rep(\cB)$, which by Lemma~\ref{lem:5.1} is generated by the unit equation and the
multiplication table and is prime of dimension $3$.  So $k_0(z)$ is the function field of
$\Rep(\cB)_{k_0}$ and $\trdeg_{k_0}k_0(z)=3$.

\emph{Part (c).}  A non-scalar $a\in\cB$ generates a quadratic subfield of the division algebra,
so its minimal polynomial is a separable irreducible quadratic and its matrices have distinct
eigenvalues.  The set of $2\times2$ matrices with the trace and determinant of $a$ is then a single
conjugacy class; it is closed, and smooth because the differentials of trace and determinant
are independent at non-scalar matrices, and it is irreducible as the image of $\PGL_2$.  So its
ideal is generated by the two equations.  The map $\Rep(\cB)\to M_2$, $\rho\mapsto\rho(a)$, is the
orbit map of $\PGL_2$ onto this surface.  A polynomial in the four entries of the matrix of $a$
that vanishes at $z$ pulls back to a polynomial vanishing at $z$, hence on $\Rep(\cB)$ by (a),
hence on the surface.  So the four entries have transcendence degree $2$ and exactly these
relations.  If $a,a'\in\cB$ do not commute, then $a$ generates a quadratic field $\Q(a)$ and
$a'\notin\Q(a)$, so $\Q(a)+\Q(a)a'$ has dimension four and equals $\cB$; the basis elements are
then polynomials in $a,a'$ with rational coefficients, so the matrices of $a$ and $a'$ generate
$k_0(z)$, of transcendence degree $3$.  For a fixed list of polynomials over $k_0$ in $z$, a polynomial relation among its members
that is nonzero on the image of $\Rep(\cB)$ is, after composition and multiplication by a
fixed positive integer depending on the list and on $D$ (which can only decrease its $p$-adic
absolute value), a polynomial in $z$ of bounded degree that is nonzero on $\Rep(\cB)$, with
algebraic integer coefficients of degree bounded in terms of the list and $e$ and of house at
most $CM$, with $C$ depending on the list and $D$; part (b) applies to it, since
$1+\log(CM)\le C'(1+\log M)$.  This proves
Theorem~\ref{thm:B}, granted Theorem~\ref{thm:3.1}. \qed

\section{All tensor powers, and two corollaries}
\label{sec:7}

We prove Theorem~\ref{thm:C} and Corollaries~\ref{cor:1.1} and~\ref{cor:1.2}.  No Tate
conjecture for powers is needed: the special algebraic classes of the category are generated by endomorphisms and
the polarization.  Let $V$ denote a realization of $h^1(E)$, of dimension two.

\subsection{The two groups}
\label{sec:7.1}

\emph{The generic group.}  The Hodge group of $E$, the connected reductive group obtained from
the Mumford--Tate group by removing the weight, lies in $\SL_2$.  A proper connected reductive
subgroup of $\SL_2$ is a torus or trivial; in that case its commutant in $\End(H_1(E,\Q))$ has
dimension at least two after extension of scalars, hence before it, since the group is defined
over $\Q$.  That commutant lies in $\End^0(E)$, which is $\Q$ because $E$ has no CM.  Indeed, the Hodge
group contains the image of the circle group that defines the Hodge structure, and with it the
complex structure of $H_1(E(\C),\R)=\Lie E(\C)$; so an element of the commutant is a rational
endomorphism of $H_1(E(\C),\Q)$ whose real extension is $\C$-linear.  A positive integer multiple of
it is then a $\C$-linear map preserving the lattice $H_1(E(\C),\Z)$, hence an endomorphism of $E_\C$
\cite[Chapter~I, Theorem~2.9]{Mil08}.  That endomorphism is defined over a finitely generated
extension of $k_0$ in $\C$, which is regular because $k_0$ is algebraically closed, so it is defined
over $k_0$ \cite[Chapter~I, Corollary~16.4(b)]{Mil08}.  So
the Hodge group is $\SL_2$ and the Mumford--Tate group is $\GL_2$.  Algebraic classes are Hodge
classes, so the group of the category $\langle h^1(E)\rangle$ fixing its algebraic classes contains
the Mumford--Tate group; it lies in $\GL(V)=\GL_2$, so it equals $\GL_2$.

\emph{The special group.}  On the special side the algebraic classes include the graphs of the
elements of $\End(C)$, so the group fixing them commutes with $D_C\otimes\Cp=M_2(\Cp)$ and lies in
the scalars $\mathbb G_m$.  The Tate object is identified with $\det V$ through the polarization,
and the algebraic classes lie in objects of weight zero, on which scalars act trivially.  So the
special group is $\mathbb G_m$, and the homogeneous space of $p$-adic periods is
\[
  \cH_{h^1(E)}\cong\GL_2/\mathbb G_m=\PGL_2,
\]
irreducible of dimension $3$ \cite[Theorems~6.3 and~6.4, and Example~6.17]{AF25}.

\emph{Unramifiedness.}  The objects of $\langle h^1(E)\rangle$ are representations of $\GL_2$, and those
with commutative group are sums of powers of the determinant, that is, Tate twists, whose
endomorphism field is $\Q$.  So $h^1(E)$ is unramified above $p$ in the sense of
\cite[Definition~7.6]{AF25}, as \cite[Remark~7.7]{AF25} notes for the groups $\PGL_2$ and
$\GL_2$.  Definition~7.6 concerns only the endomorphism fields of CM objects, so this holds
even if the field of definition of $E$ is ramified at $p$.

\subsection{The period algebra}

Let $M=h^1(E)$, an object of the category of motives over $k_0$ with good reduction of
\cite[\S2(5)]{AF25}, let $C_1=\mathrm{sp}(M)=h^1(C)$ be its reduction, and write $R_\dR$ and
$R_\crys$ for the de Rham and crystalline realizations, $Z_p(N)=\Hom(1,N)$ for the $\Q$-space of
algebraic classes on a motive $N$ over $\Fpbar$, and $\mathrm{cl}(v)=R_\crys(v)(1)$ for the class of
$v\in Z_p(N)$ \cite[\S2(4)]{AF25}.  The comparison of \S\ref{sec:2.10} is a natural isomorphism of
tensor functors $c_N\colon R_\dR(N)\otimes\Cp\to R_\crys(\mathrm{sp}N)\otimes\Cp$ on $\langle M\rangle$
\cite[Remark~4.5]{AF25}; on $M$ it is the comparison of Berthelot and Ogus of \S\ref{sec:1.1},
and on $\End(M)=M\otimes M^\vee$ it is $\varphi\mapsto c_M\varphi c_M^{-1}$.  For $N$ in $\langle M\rangle$,
$v\in Z_p(\mathrm{sp}N)$ and a $k_0$-linear form $\omega$ on $R_\dR(N)$, the $p$-adic period of the
triple is $[N,v,\omega]=\omega\bigl(c_N^{-1}\mathrm{cl}(v)\bigr)$ \cite[Definition~5.3]{AF25}, and
$\cP_p(\langle M\rangle)$ is the $k_0$-algebra they generate \cite[Definition~5.8]{AF25}.  Let
$k_0[z]\subset\Cp$ be the $k_0$-algebra generated by the sixteen entries of $z$.

\begin{lemma}\label{lem:7.1}
Every $p$-adic period of every object of $\langle h^1(E)\rangle$ is a polynomial with coefficients in
$k_0$ in the entries of $z$, and every entry of $z$ is a $p$-adic period of $\End(h^1(E))$.  Hence
$\cP_p(\langle h^1(E)\rangle)=k_0[z]$.
\end{lemma}

\begin{proof}
\emph{Step 1: reduction to tensor words.}  The category $\langle M\rangle$ is the full subcategory
generated by $M$ under direct sums, tensor products, duals and subquotients
\cite[\S2(7)]{AF25}, and it is semisimple, since its de Rham realization identifies it with the
representations of a reductive group \cite[Theorem~4.4(1) and its proof]{AF25}.  So every object
$N$ is a direct summand of a finite direct sum $T=\bigoplus_rT_r$ of words
$T^{a,b}=M^{\otimes a}\otimes(M^\vee)^{\otimes b}$, $a,b\ge0$, $T^{0,0}=1$: such summands form a full
subcategory containing $M$ and closed under the four operations (the dual of a word is a word up to
a permutation of factors, and a subquotient of a summand is a summand).  Let $\iota\colon N\to T$
and $\pi\colon T\to N$ with $\pi\iota=1_N$.  For $v\in Z_p(\mathrm{sp}N)$ put
$v'=\mathrm{sp}(\iota)\circ v\in Z_p(\mathrm{sp}T)$; then $v=\mathrm{sp}(\pi)\circ v'$, so
$\mathrm{cl}(v)=R_\crys(\mathrm{sp}\pi)\,\mathrm{cl}(v')$, and naturality of the comparison,
$c_N^{-1}R_\crys(\mathrm{sp}\pi)=R_\dR(\pi)\,c_T^{-1}$, gives
\[
  [N,v,\omega]=\bigl[T,v',\omega\circ R_\dR(\pi)\bigr].
\]
Applying the same to the inclusions and projections of the summands $T_r$ of $T$, the right side is
$\sum_r[T_r,v'_r,\omega_r]$ with $v'_r\in Z_p(\mathrm{sp}T_r)$ and $\omega_r$ a $k_0$-linear form on
$R_\dR(T_r)$.  So it suffices to treat the words.

\emph{Step 2: words with $a\ne b$ have no algebraic classes.}  By rigidity,
$Z_p(\mathrm{sp}T^{a,b})=\Hom\bigl(1,C_1^{\otimes a}\otimes(C_1^\vee)^{\otimes b}\bigr)\cong
\Hom\bigl(C_1^{\otimes b},C_1^{\otimes a}\bigr)$, compatibly with realizations.  Now
$C_1^{\otimes a}$ is a direct summand of $h(C^a)=h(C)^{\otimes a}$, cut out by the K\"unneth projector of
$h^1(C)^{\otimes a}$, and its realization is $H^1_\crys(C)^{\otimes a}$, which lies in cohomological degree
$a$ of $H^*_\crys(C^a)$ \cite[\S2(6)]{AF25}; likewise for $b$.  A morphism $C_1^{\otimes b}\to
C_1^{\otimes a}$ is therefore the restriction of a morphism $h(C^b)\to h(C^a)$ of homological motives,
that is, of an algebraic correspondence of degree zero modulo homological equivalence
\cite[\S2(3)]{AF25}, whose realization $y\mapsto\mathrm{pr}_{2*}(\mathrm{pr}_1^*y\cup\mathrm{cl}(\Gamma))$
preserves cohomological degree.  Its realization thus maps $H^1_\crys(C)^{\otimes b}$, of degree $b$, into
the degree-$b$ part of $H^1_\crys(C)^{\otimes a}$, which is zero if $a\ne b$.  As the crystalline realization is
faithful on $\langle C_1\rangle$ \cite[Theorem~4.4(2) and its proof]{AF25}, the morphism is zero.  So $Z_p(\mathrm{sp}T^{a,b})=0$ for $a\ne b$, and
these words have no periods.

\emph{Step 3: the words $T^{a,a}$.}  Permuting tensor factors gives an isomorphism
$\varsigma_a\colon T^{a,a}\to\End(M)^{\otimes a}$ in $\langle M\rangle$, and, as in Step~1,
$[T^{a,a},v,\omega]=[\End(M)^{\otimes a},\mathrm{sp}(\varsigma_a)v,\omega\circ R_\dR(\varsigma_a)^{-1}]$.  So it
suffices to treat $\End(M)^{\otimes a}$, whose reduction is $\End(C_1)^{\otimes a}$.  The basis $b_1,\dots,b_4$ of
$\cB$ gives four algebraic classes $b_i\in Z_p(\End(C_1))=\End(C_1)$, the endomorphisms of $h^1(C)$
induced by the correspondences of the $b_i$; their realizations are the pull-backs $b_i^*$ on
$H^1_\crys(C)$, as in \S\ref{sec:1.1}.  Let $\beta\colon1^{\oplus4}\to\End(C_1)$ be the morphism with
components $b_1,\dots,b_4$.  Its realization is the map $\cB\otimes_\Q K'\to\End_{K'}(H^1_\crys(C)\otimes K')$,
$a\mapsto a^*$, over the coefficient field $K'$ of the crystalline realization; this is a unital
homomorphism from a central simple algebra of dimension four to an algebra of dimension four, hence
injective and therefore bijective.  The crystalline realization is a faithful exact functor on
$\langle C_1\rangle$ \cite[Theorem~4.4(2) and its proof]{AF25}, so it reflects isomorphisms, and $\beta$
is an isomorphism.  Hence $\beta^{\otimes a}\colon1^{\oplus4^a}\to\End(C_1)^{\otimes a}$ is an isomorphism whose
components are the products $b_I=b_{i_1}\otimes\cdots\otimes b_{i_a}$, and since $\End(1)=\Q$,
\[
  Z_p\bigl(\End(C_1)^{\otimes a}\bigr)=\Bigl\{\sum_Iq_Ib_I:\ q_I\in\Q\Bigr\},\qquad
  \mathrm{cl}\Bigl(\sum_Iq_Ib_I\Bigr)=\sum_Iq_I\,b_{i_1}^*\otimes\cdots\otimes b_{i_a}^* .
\]
The comparison is a tensor isomorphism, so
$c^{-1}_{\End(M)^{\otimes a}}=(c^{-1}_{\End(M)})^{\otimes a}$, and $c^{-1}_{\End(M)}(b_i^*)=c_M^{-1}b_i^*c_M$ is the
endomorphism of $H^1_\dR(E)\otimes\Cp$ whose matrix in the fixed de Rham basis is the $i$-th block of
$z$.  Let $\omega$ be a $k_0$-linear form on $R_\dR(\End(M)^{\otimes a})=\End(H^1_\dR(E))^{\otimes a}$, and
expand it in the basis dual to the tensor products of matrix units of the de Rham basis; its
coefficients lie in $k_0$.  Then $\omega\bigl(c^{-1}\mathrm{cl}(\sum_Iq_Ib_I)\bigr)$ is a homogeneous
polynomial of degree $a$ in the entries of $z$ with coefficients in $k_0$.

\emph{Step 4: conclusion.}  Steps~1--3 show that every period of every object of $\langle M\rangle$ is a
polynomial over $k_0$ in the entries of $z$.  Conversely, for $N=\End(M)$, $v=b_i$ and $\omega$ the
coordinate form of a matrix unit, $[N,v,\omega]$ is the corresponding entry of the $i$-th block of
$z$; and the constants of $k_0$ are periods of the unit object.  Hence
$\cP_p(\langle M\rangle)=k_0[z]$.
\end{proof}

By Lemma~\ref{lem:7.1} and Theorem~\ref{thm:B}(a),
\[
  \trdeg_{k_0}\cP_p(\langle h^1(E)\rangle)=\trdeg_{k_0}k_0(z)=3=\dim\cH_{h^1(E)} .
\]
For a fixed finite list of periods $\varpi_1,\dots,\varpi_s$, write $\varpi_r=P_r(z)$ with
$P_r\in k_0[Z_1,\dots,Z_{16}]$, by the lemma, and let $I\subset k_0[Z]$ be the ideal of $\Rep(\cB)$.  For
$G\in k_0[Y_1,\dots,Y_s]$ one has $G(\varpi)=0$ if and only if $G(P(Z))\in I$, by
Theorem~\ref{thm:B}(a); since $I$ is prime and $k_0$ is algebraically closed, this holds if and only
if $G$ vanishes on the image $P(\Rep(\cB)(k_0))$, hence on its Zariski closure.  This ideal of
relations is $\bigl(I\,k_0[Z,Y]+(Y_r-P_r(Z))_r\bigr)\cap k_0[Y]$: if $G(P(Z))\in I$, then
$G(Y)=G(P(Z))+(G(Y)-G(P(Z)))$ lies in the right side, because $G(Y)-G(P(Z))\in(Y_r-P_r(Z))_r$;
conversely, the substitution $Y\mapsto P(Z)$ kills $(Y_r-P_r(Z))_r$ and maps $I\,k_0[Z,Y]$ into $I$.  The
measure of Theorem~\ref{thm:B}(b) for relations among $\varpi_1,\dots,\varpi_s$ is the last
assertion of Theorem~\ref{thm:B}(c), applied to the fixed list $P_1,\dots,P_s$ after clearing the
fixed denominators of their coefficients.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
We have shown that $h^1(E)$ is unramified above $p$, that $\cH_{h^1(E)}\cong\PGL_2$ is irreducible,
and that $\trdeg_{k_0}\cP_p(\langle h^1(E)\rangle)=\dim\cH_{h^1(E)}$.  This is Conjecture~8.3 of
\cite{AF25} for $h^1(E)$; equivalently, by \cite[Proposition~8.4(1)(c)]{AF25}, the comparison point
lies over the generic point of $\PGL_2$.  Conjecture~8.1 for every object of $\langle h^1(E)\rangle$
follows by \cite[Corollary~8.5]{AF25}.  The endomorphism object of $h^1(E)$ supplies the whole
frame; $h^1(E)$ itself has no weight-zero cycle vectors, which is why the statement is for the
tensor category.
\end{proof}

\subsection{Lines}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:1.1}}]
In the split special plane the comparison carries an algebraic line $L$ to the line
$\alpha(L)$, given in projective coordinates by the image of a fixed rank-one projector onto $L$
conjugated by the comparison matrix, using any nonzero column.  Its entries are fixed linear
combinations of the entries of the frame, so $\alpha(L)$ is a rational function on $\Rep(\cB)$
evaluated at $z$, with denominators that are fixed nonzero numbers at $z$.  The group $\PGL_2$
acts simply transitively on ordered triples of distinct points of $\mathbb P^1$, so the map
$g\mapsto(g^{-1}L_1,g^{-1}L_2,g^{-1}L_3)$ is an isomorphism of $\PGL_2$ onto the open subset of
$(\mathbb P^1)^3$ of pairwise distinct triples, and it carries the generic point to the generic
point.  By Theorem~\ref{thm:B}(a) the comparison point is generic in $\Rep(\cB)\cong\PGL_2$
over $k_0$; so $\alpha(L_1),\alpha(L_2),\alpha(L_3)$ form a generic point of $(\mathbb P^1)^3$ over
$k_0$, each is transcendental, and their affine coordinates are algebraically independent.  A
fourth line is determined by its cross-ratio with the first three, which projective maps
preserve.  The same argument applies in the covariant convention: transposition carries the
covariant frame of \S\ref{sec:5.2} to the contravariant one, and a line to its annihilator in
the dual plane, and the annihilator map is a projective linear isomorphism, $(a:b)\mapsto(-b:a)$ in dual bases, so it
preserves distinctness, algebraicity and cross-ratios, and the transcendence and algebraic independence of
affine coordinates.
\end{proof}

\subsection{Guerzhoy's value}
\label{sec:7.4}

We recall the definition of \cite{Gue25} in the case of Corollary~\ref{cor:1.2}.  Guerzhoy
works with an elliptic curve over a normal number field $H$ containing $g_2(\Lambda)$ and
$g_3(\Lambda)$, a prime $p>2$ unramified in $H$, and a prime $\mathfrak p$ of $H$ above $p$ at
which the curve has good reduction, with no hypothesis of complex multiplication.  With
$H=\Q$ and $\mathfrak p=(p)$ the completed ring of integers is $\Z_p$, the Artin symbol at
$\mathfrak p$ is trivial, and the series $l^\varphi$ of \cite{Gue25} is the formal logarithm $l$
itself.  His model $y_G^2=4x^3-g_2x-g_3$, with $y_G=2y$, $g_2=-4A$ and $g_3=-4B$, has the same
differential $\omega=dx/2y=dx/y_G$, the same lattice $\Lambda$ and the same parameter
$t=-x/y=-2x/y_G$ at the origin; its discriminant is a unit at $p$, since $p\ge5$ and
$p\nmid\Delta$.  Let $l(t)\in\Q[[t]]$ be the formal logarithm, with $dl=\omega$, and let
$\zeta(z;\Lambda)$ be the Weierstrass zeta function.  Then there are unique $\lambda,\mu\in\Z_p$
with
\[
  \zeta(l(t);\Lambda)-\lambda\,l(t)-\mu\,\frac1p\,l(t^p)\in\frac1t+\Z_p[[t]],
\]
and $A^{(\mathfrak p)}(\Lambda)=\lambda$ \cite[(4)--(5), Proposition~1 and (14)]{Gue25}.

\begin{proof}[Proof of Corollary~\textup{\ref{cor:1.2}}]
Since $E$ has good reduction at $p$, its reduction $C$ is defined over $\F_p$; let $\pi\in\End(C)$
be the $p$-power Frobenius endomorphism.  By \cite[Theorem~4.1]{Wat69}, applied over $\F_p$, the
trace of $\pi$ satisfies $|\tr\pi|\le2\sqrt p$, and it is divisible by $p$, because that theorem
identifies the isogeny classes whose trace is prime to $p$ as those that are not supersingular; as
$2\sqrt p<p$ for $p\ge5$, $\tr\pi=0$ and $\pi^2=-p$.  In particular $\pi$ is a
non-scalar element of $\cB$, with reduced trace $0$ and reduced norm $p$.

Let $\omega=dx/2y$ and $\eta=-x\,dx/2y$, a basis of $H^1_\dR(E/\Q)$.  The crystalline Frobenius of
$H^1_\crys(C/\Z_p)$ is pull-back by the absolute Frobenius of $C$, which is the
$\F_p$-endomorphism $\pi$; so it is the $\Q_p$-linear map $\varphi=\pi^*$.  Through the
comparison of Berthelot and Ogus and its compatibility with base change
\cite[Corollary~2.5 and (2.7)]{BO83}, the matrix of $\varphi$ on $H^1_\dR(E/\Q_p)$ in the basis
$(\omega,\eta)$ is the matrix of $\pi$ in the frame of \S\ref{sec:1.1}, for this de Rham
basis.  Write it as
\[
  [\pi]=\begin{pmatrix}\alpha&\gamma\\\beta&-\alpha\end{pmatrix},\qquad
  \varphi(\omega)=\alpha\,\omega+\beta\,\eta ,
\]
the trace being the reduced trace $0$.  By Theorem~\ref{thm:B}(c), the ideal of polynomials
over $k_0$ in four variables $a_{11},a_{12},a_{21},a_{22}$ that vanish at the entries of $[\pi]$ is
generated by $a_{11}+a_{22}$ and $a_{11}a_{22}-a_{12}a_{21}-p$.  A polynomial $F(a_{11},a_{21})$ in
this ideal vanishes at $(a,-(a^2+p)/b,b,-a)$ for all $a,b\in k_0$ with $b\ne0$, hence is zero.  So
$\alpha$ and $\beta$ are algebraically independent over $k_0$.

Formal expansion at the origin gives a map
$H^1_\dR(E/\Z_p)\to\mathbb D(\widehat E/\Z_p)$, $[\nu]\mapsto[\int\nu]$, into the Dieudonn\'e
module of the formal group, whose kernel is the slope-zero part
\cite[Theorem~5.9.5 and Corollary~5.9.6]{Kat81}; as $E$ is supersingular at $p$ that part is
zero, and the map is an isomorphism onto $\mathbb D(\widehat E)$, free of rank~$2$
\cite[Theorem~5.3.3]{Kat81}.  It sends
$[\omega]$ to $[l]$ and the $p$-power Frobenius to $f(t)\mapsto f(t^p)$
\cite[Lemma~5.8.2 and pp.~220--221]{Kat81}, so $\varphi(\omega)$ goes to $[l(t^p)]$.  Next,
$d\,\zeta(l(t);\Lambda)=-x\,dx/2y$ and $1/t=-y/x$ is a rational function on $E$.  The form
$-x\,dx/2y+d(y/x)$ represents $\eta$; its poles lie on $x=0$, which does not meet the residue
disc of the origin, and its integral there is $\zeta(l(t);\Lambda)-1/t$ up to a constant.  So the
class of $\eta$ goes to the class of $\zeta(l(t);\Lambda)-1/t$, and the defining relation above
reads, in $H^1_\dR(E/\Q_p)$,
\[
  \eta=\lambda\,\omega+\frac\mu p\,\varphi(\omega).
\]
Substituting $\varphi(\omega)=\alpha\omega+\beta\eta$ and comparing coefficients gives $\mu\beta=p$
and $\lambda=-\alpha/\beta$; here $\beta\ne0$, since $\alpha$ and $\beta$ are algebraically
independent.  For the same reason $\alpha/\beta$ is transcendental over $k_0$, so
$A^{(\mathfrak p)}(\Lambda)=\lambda$ is transcendental over $\Q$.  The argument applies to every
model as in the statement; the lattices of two such models differ by a $p$-adic unit factor
$c$, and then $A^{(\mathfrak p)}(c\Lambda)=c^{-2}A^{(\mathfrak p)}(\Lambda)$ \cite[p.~4]{Gue25}.
\end{proof}

\part{Elliptic curves with complex multiplication and \texorpdfstring{$p$}{p}-adic \texorpdfstring{$L$}{L}-functions}\label{part:III}
This part treats elliptic curves with complex multiplication, mainly at primes that do not split in the field
of complex multiplication.  Section~\ref{sec:8} proves Theorem~\ref{thm:D}, by two independent
proofs, and Sections~\ref{sec:9} and~\ref{sec:10} relate the special coefficient of the
reduction to Ogus's $p$-adic period and to logarithmic derivatives of Kubota--Leopoldt $p$-adic
$L$-functions (Theorem~\ref{thm:E}).  Section~\ref{sec:11} treats the Eisenstein series of weight six at the
curve $y^2=x^3+1$, at the primes $p\ge5$ with $p\equiv2\pmod3$ and, in Theorem~\ref{thm:11.17}, at the primes
$p\equiv1\pmod3$, which split in $\Q(\sqrt{-3})$.  Its \S\ref{sec:11.12} treats, at the primes $p\ge5$ with
$p\equiv2\pmod3$ and under the inputs of Theorem~\ref{thm:11.12}, the CM points of conductor $p^m$ for every
$m\ge1$.

\section{Example~7.1 of Ancona and Fr\u{a}\c{t}il\u{a}}
\label{sec:8}

In this section $p=3$.  Ancona and Fr\u{a}\c{t}il\u{a} recall the following example, which
they attribute to Andr\'e \cite[Example~7.1]{AF25} (p.~26 of arXiv:2207.09213v2):
\begin{quote}
\emph{Let $E$ be a CM elliptic curve over $\Qbar$ with $\End(E)\otimes_\Z\Q=\Q[\sqrt{-3}]$.
Let $p$ be a place above $3$.  Then the reduction modulo $p$ of $E$ is supersingular.
Consider the motive $M:=\mathcal End(\mathfrak h^1(E))=\mathfrak h^1(E)\otimes\mathfrak
h^1(E)^\vee$ and its reduction modulo $p$.  In loc.\ cit., Andr\'e shows that all the
$p$-adic periods of $M$ are algebraic numbers (see the ramified case of Example~5.13 for more
details).  On the other hand, the homogeneous space $\cH_M$ has dimension one
(Example~6.16).  This means that the transcendence degree of the algebra generated by the
periods is strictly smaller than the dimension of $\cH_M$ (equivalently, the Berthelot point
does not live on the generic point of $\cH_M$).}
\end{quote}
They note that $3$ ramifies in $\Q[\sqrt{-3}]=\End(E)\otimes_\Z\Q$ \cite[p.~26]{AF25}, and
they impose the condition of \cite[Definition~7.6]{AF25} in their conjectures in order to
avoid this example \cite[Remark~8.2]{AF25}.

We show that the assertion that all $p$-adic periods of $M$ are algebraic does not hold: for
every $E$ as in the example, the algebra of $p$-adic periods
of $M$ has transcendence degree one over $k_0$, and the Berthelot point lies over the generic
point of $\cH_M$ (Theorem~\ref{thm:8.3} and Corollary~\ref{cor:8.4}).  We give two
independent proofs of the transcendence: one from \cite[Theorem~2]{Bak26b}, and one by the
method of this paper.  We also show that, in the computation of \cite[I.4.6.4]{And03} on which the example rests,
the value $\log_3\kappa=0$ stated for $n=1$ in its preprint version contradicts the first two formulas of that
computation, from which it is derived (Proposition~\ref{prop:8.1}).  The two results are
independent of each other.

\subsection{Andr\'e's computation}
\label{sec:8.1}

We quote \S\S I.4.6.2 and I.4.6.4 of the preprint arXiv:math/0203194v1 of \cite{And03}
(pp.~49--51 there).  The quotations, page numbers and section numbers below are those of the
preprint; we have not compared them with the printed edition.
For a fundamental discriminant $-d$, $\epsilon=(\frac{-d}{\cdot})$ is the quadratic character of
$(\Z/d)^\times$ induced by $\Q(\sqrt{-d})\subset\Q(\zeta_d)$, $h$ is the class number and $w$
the number of roots of unity of $\Q(\sqrt{-d})$, and $\langle u/d\rangle$ is the rational
number in $]0,1]$ with $d\langle u/d\rangle\equiv u$ (p.~49).  With the Iwasawa logarithm
$\log_p$, normalized by $\log_pp=0$, $G_p$ is Diamond's function
\[
  G_p(x)=\lim_{m\to\infty}\frac1{p^m}\sum_{n=0}^{p^m-1}\bigl((x+n)\log_p(x+n)-(x+n)\bigr)
\]
(p.~50).  The example on p.~51 reads as follows.  Let $\Q[\sqrt{-3n}]$ have fundamental
discriminant $-3n$, with $n$ prime to $3$, let $A$ be an elliptic curve with complex
multiplication by an order of $\Q[\sqrt{-3n}]$, and let $\psi$ be an element of degree one of
the Weil group (p.~50) which acts by $-1$ on $\Q_3/\Z_3\cong\mu_{3^\infty}$ (p.~51).  ``One has a formula
$\Psi_v^*(\omega)=\kappa\eta$ with''
\begin{equation}\label{eq:8.1}
  \log_3\kappa=-\frac{w}{4h}\sum_{u\in(\Z/3n)^\times}\epsilon(u)\Bigl(G_3\bigl(\bigl\langle
  \psi\tfrac u{3n}\bigr\rangle\bigr)-G_3\bigl(\bigl\langle\tfrac u{3n}\bigr\rangle\bigr)\Bigr);
\end{equation}
``we notice that for $u\in(\Z/3n)^\times$, $\epsilon(3n\langle\psi\frac u{3n}\rangle)=
-\epsilon(u)$, whence''
\begin{equation}\label{eq:8.2}
  \log_3\kappa=\frac w{2h}\sum_{u\in(\Z/3n)^\times}\epsilon(u)\,G_3\bigl(\bigl\langle\tfrac u{3n}
  \bigr\rangle\bigr);
\end{equation}
by the Ferrero--Greenberg formula,
\begin{equation}\label{eq:8.3}
  \log_3\kappa=\frac w{2h}\bigl(L_3'(0,\epsilon)+L_3(0,\epsilon)\log_3n\bigr)
  =\frac w{2h}\sum_{v\in(\Z/n)^\times}\Bigl(\frac nv\Bigr)\log_3\Gamma_3\bigl\langle\tfrac vn
  \bigr\rangle ;
\end{equation}
and ``a particularly simple case is $n=1$: one finds $\log_3\kappa=0$, thus
$\kappa\in3^\Q\cdot\mu_\infty\subset\Qbar$.''  In~\eqref{eq:8.1} the preprint prints the
factor $\epsilon(u)$ in front of the summation sign; we read it inside the sum, as the step
to~\eqref{eq:8.2} requires.  Andr\'e bases~\eqref{eq:8.1} on Coleman's computation, as simplified in the unpublished thesis of
Urfels (Strasbourg, 1998), and cites Coleman as \cite[6.5]{Col90} (p.~50).  The ramified case
of \cite[Example~5.13]{AF25} quotes the last member of~\eqref{eq:8.3}, in exponentiated form, as
the relevant $p$-adic period.

\begin{proposition}\label{prop:8.1}
Put $D=G_3(1/3)-G_3(2/3)$.  Then $v_3(D)=-1$.  At $n=1$ the right sides of~\eqref{eq:8.1}
and~\eqref{eq:8.2} are both equal to $3D$, which has $3$-adic valuation $0$; in particular they
are not $0$.  Hence the value $\log_3\kappa=0$ stated for $n=1$ contradicts~\eqref{eq:8.1}
and~\eqref{eq:8.2}.
\end{proposition}

\begin{proof}
\emph{The case $n=1$ of~\eqref{eq:8.1} and~\eqref{eq:8.2}.}  Here $d=3$, $(\Z/3)^\times=\{1,2\}$,
$\langle1/3\rangle=1/3$, $\langle2/3\rangle=2/3$, $\epsilon(1)=1$, $\epsilon(2)=-1$, $w=6$ and
$h=1$.  As $\psi$ acts by $-1$ on $\mu_3$, it exchanges $\langle1/3\rangle$ and
$\langle2/3\rangle$.  So the right side of~\eqref{eq:8.2} is $3(G_3(1/3)-G_3(2/3))=3D$, and that
of~\eqref{eq:8.1} is
$-\frac32\bigl[(G_3(\frac23)-G_3(\frac13))-(G_3(\frac13)-G_3(\frac23))\bigr]=3D$.

\emph{Diamond's expansion.}  For $x\in\Cp$ with $|x|_3>1$,
\[
  G_3(x)=\Bigl(x-\frac12\Bigr)\log_3x-x+\sum_{k\ge1}c_kx^{1-2k},\qquad
  c_k=\frac{B_{2k}}{2k(2k-1)},
\]
and the series converges \cite[Theorem~6]{Dia77}, as cited in \cite[(15)]{KP24}; see
\cite[Definition~2.1 and~(15)]{KP24}, where
the function is defined by the same limit and the expansion is written with
$B_{k+1}/(k(k+1))\,z^{-k}$, the odd Bernoulli numbers $B_{k+1}$, $k\ge2$, being zero.  Both
$1/3$ and $2/3$ have absolute value $3$.  Since $\log_33=0$, we have $\log_3(1/3)=0$ and
$\log_3(2/3)=\log_32$, so
\[
  D=\frac13-\frac16\log_32+\sum_{k\ge1}c_k\Bigl(3^{2k-1}-\bigl(\tfrac32\bigr)^{2k-1}\Bigr).
\]

\emph{Valuations.}  First, $\log_32=\frac12\log_3(1+3)$, and for $y\in3\Z_3$ every term
$y^j/j$, $j\ge2$, of $\log(1+y)$ has valuation $jv_3(y)-v_3(j)>v_3(y)$; so $v_3(\log_32)=1$
and $v_3(\frac16\log_32)=0$.  Next, by the theorem of von Staudt and Clausen (see
\cite[(12)]{KP24}), $B_{2k}+\sum_{(q-1)\mid2k}1/q\in\Z$, the sum running over primes; as
$2\mid2k$, the prime $3$ occurs, and $v_3(B_{2k})=-1$ for every $k\ge1$.  Only one of $2k$
and $2k-1$ is divisible by $3$, and $3^{2k-1}>2k$, so
$v_3(2k(2k-1))\le2k-2$ and $v_3(c_k)\ge-1-(2k-2)$.  Finally
$3^{2k-1}-(3/2)^{2k-1}=3^{2k-1}(1-2^{1-2k})$, and $2^{2k-1}\equiv-1\pmod3$, so this factor has
valuation exactly $2k-1$.  Each term of the series therefore has valuation at least $0$, and
the valuations tend to infinity, because $v_3(2k(2k-1))\le\log_3(2k)$.  So
$D=\frac13+\delta$ with $\delta\in\Z_3$, and $v_3(D)=-1$.  The right sides at $n=1$ equal
$3D$, of valuation $0$.
\end{proof}

\begin{remark}\label{rem:8.2}
At $n=1$ the group $(\Z/n)^\times$ has one element, with $\langle\cdot/1\rangle=1$ and Jacobi
symbol $1$, so the last member of~\eqref{eq:8.3} is $\frac w{2h}\log_3\Gamma_3(1)=3\log_3(-1)=0$,
where $\Gamma_3$ is Morita's $3$-adic Gamma function, with $\Gamma_3(n)=(-1)^n\prod_{0<j<n,\,
3\nmid j}j$ for integers $n\ge1$, so that $\Gamma_3(1)=-1$.  This is the value stated for $n=1$.
Since~\eqref{eq:8.1} and~\eqref{eq:8.2} agree at $n=1$, the equality that fails there is the
rewriting of~\eqref{eq:8.2} as~\eqref{eq:8.3}.  At $n=1$ the character $\epsilon=(\frac{-3}{\cdot})$
is the Teichm\"uller character $\omega$ at $3$, as Andr\'e notes (p.~51), and the middle member
of~\eqref{eq:8.3} is $3L_3'(0,\omega)$.  In the normalization of the Kubota--Leopoldt function of
\cite[\S1]{KW21}, the function $L_3(s,\omega)$ vanishes identically, $\omega$ being odd, as noted
there, while the formula of Ferrero and Greenberg, for an odd character $\chi$ of conductor prime
to $p$, attaches to the sum of $\log_p\Gamma_p$ weighted by $\chi$ the derivative
$L_p'(0,\chi\omega)$ at the twisted character \cite[Proposition~1]{FG79}, \cite[(4.5)]{Zha22}.
The character $\epsilon$ has conductor divisible by $3$, so that formula does not apply
to~\eqref{eq:8.2} as it stands.  The ramified case of Coleman's formula, \cite[6.5]{Col90} as cited in \cite[Example~5.13]{AF25}, is
restated, up to roots of unity and in terms of Shimura's period symbol and its $p$-adic analogue, in
\cite[Theorem~2.4(ii)]{Kas24}, which Kashio attributes to \cite[Theorems~1.7 and~3.13]{Col90}.  Nothing in
this remark is used below.
Granting~\eqref{eq:8.1}, Proposition~\ref{prop:8.1} gives $\log_3\kappa=3D\ne0$ at $n=1$;
we do not use~\eqref{eq:8.1}, and the results of \S\ref{sec:8.2} do not depend on it.
\end{remark}

\subsection{Curves with complex multiplication by an order of
\texorpdfstring{$\Q(\sqrt{-3})$}{Q(sqrt(-3))}}
\label{sec:8.2}

For an elliptic curve $E$ over $k_0$ with good supersingular reduction $C$ at the place
determined by $k_0\hookrightarrow\Cp$, the algebra $\cB$ and the frame $z\in\Cp^{16}$ are
defined as in \S\ref{sec:1.1}.  Those definitions do not use the absence of complex
multiplication, and $k_0(z)$ again does not depend on the choices.

\begin{theorem}\label{thm:8.3}
Let $p=3$, and let $E$ be an elliptic curve over $k_0$ with $\End(E)\otimes\Q\cong
\Q(\sqrt{-3})$ which has good reduction $C$ at the place determined by $k_0\hookrightarrow\Cp$.
Then $C$ is supersingular, and the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Transcendence degree one.)}  $\trdeg_{k_0}k_0(z)=1$.
\item \textup{(The period.)}  Let $\psi\in\End(E)\smallsetminus\Z$ with $\psi^2\in\Z$, let
  $\omega_+,\omega_-$ be a basis of $H^1_\dR(E)$ consisting of eigenvectors of $\psi^*$, and
  let $d\in\End^0_{\overline{\F}_3}(C)$ be nonzero with $d\bar\psi=-\bar\psi d$, where
  $\bar\psi$ is the reduction of $\psi$.  Through the comparison of Berthelot and Ogus,
  $d^*\omega_+=\alpha\,\omega_-$ and $d^*\omega_-=\beta\,\omega_+$, with $\alpha,\beta\in\Cp$ and
  $\alpha\beta=d^2\in\Q^\times$.  The $k_0$-algebra generated by the entries of $z$ is
  $k_0[\alpha,\alpha^{-1}]$, and $\alpha$ is transcendental over $k_0$.
\item \textup{(A measure.)}  Fix the data of~\textup{(b)} and integers $D,e\ge1$.  There are
  constants $C_0,A_0>0$, not necessarily effective, such that
  \[
    -\log|P(\alpha)|_3\le C_0\,(1+\log M)^{A_0}
  \]
  for every real $M\ge2$ and every nonzero polynomial $P$ in one variable of degree at most
  $D$, with coefficients algebraic integers of degree at most $e$ and house at most $M$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:8.4}
Let $E$ be as in \cite[Example~7.1]{AF25}, with the place above $3$ there the one determined by
$k_0\hookrightarrow\Cp$, let $M=\End(h^1(E))$, and let $\alpha$ be as
in Theorem~\ref{thm:8.3}(b), for any choice of $\psi$, $\omega_\pm$ and $d$.  Then
$\cP_p(M)=k_0[\alpha,\alpha^{-1}]$ and
\[
  \trdeg_{k_0}\cP_p(M)=\trdeg_{k_0}\cP_p(\langle M\rangle)=1=\dim\cH_M .
\]
In particular not all the $p$-adic periods of $M$ are algebraic, and the Berthelot point of
\cite[Definition~6.8]{AF25} lies over the generic point of $\cH_M$.
\end{corollary}

Such a curve has good reduction at the place determined by $k_0\hookrightarrow\Cp$ in the
sense of \S\ref{sec:1.1}, since an abelian variety with complex multiplication has
potentially good reduction everywhere \cite[\S5, Theorem~6(a)]{ST68}; so the
corollary applies to every curve of \cite[Example~7.1]{AF25}, and, since every place of $k_0$
above $3$ is determined by some embedding $k_0\hookrightarrow\Cp$, at every place above $3$.

\begin{proof}
By \cite[p.~16, before Example~5.13]{AF25}, for $M=\End(h^1(E))$ an algebraic
class of the reduction of $M$ is an endomorphism $f$ of the reduction of $E$, and its $p$-adic
periods are the coefficients of $f$ in a basis of $H^1_\dR(E)$; $\cP_p(M)$ is the
$k_0$-algebra they generate \cite[Definition~5.5]{AF25}.  These coefficients are $\Q$-linear
in $f$, so $\cP_p(M)$ is the $k_0$-algebra generated by the entries of $z$; here, as in
Theorem~\ref{thm:C}, the comparison is that of Berthelot and Ogus
\cite[(2.4.2) and Corollary~2.5]{BO83}.  It is compatible with finite extension of the base
\cite[(2.7)]{BO83}, and it agrees with the comparison of Berthelot used in \cite[(3.1)]{AF25}
whenever the absolute ramification index is at most $p-1$, which is when the latter is
defined \cite[(2.6)(i)]{BO83}.  Every curve of \cite[Example~7.1]{AF25} is isogenous over $k_0$ to the curve $E_A$
of the proof of Lemma~\ref{lem:8.5}, which has good reduction over $\Q_3(\zeta_3)$, of absolute ramification
index $2=p-1$; an isogeny induces an isomorphism of the motives $h^1$, hence of the objects $M$, compatible with
the comparisons of Berthelot and Ogus \cite[(2.4.5)]{BO83}, so $\cP_p(M)$ is the algebra computed on $E_A$, where
the two comparisons agree; so these are the periods of \cite[Definition~5.5]{AF25}.  By Theorem~\ref{thm:8.3}(b),
$\cP_p(M)=k_0[\alpha,\alpha^{-1}]$, of transcendence degree $1$.  By \cite[Example~6.16]{AF25},
$\cH_M\cong\mathbb G_m$, $\cP_p(M)=\cP_p(\langle M\rangle)$, and the algebra of motivic periods
of $M$ is $\cO(\cH_M)\cong k_0[t,t^{-1}]$; evaluation at the Berthelot point maps it onto
$\cP_p(M)$ \cite[Remark~6.12]{AF25}.  A nonzero prime ideal of $k_0[t,t^{-1}]$ has residue
field $k_0$, while the image has transcendence degree $1$; so the kernel is zero, which is the
last assertion.
\end{proof}

The motive $M$ is ramified above $3$ in the sense of \cite[Definition~7.6]{AF25}, so
Corollary~\ref{cor:8.4} is not a case of \cite[Conjecture~8.3]{AF25}, which is stated for
motives unramified above $p$; it shows that the equality predicted there holds for this
ramified motive as well.  To see the ramification on a summand of $M$, put
$K=\End(E)\otimes\Q$.  With rational coefficients $M$ is the sum of the submotive of
endomorphisms commuting with $K$, isomorphic to $\mathbb 1^{\oplus2}$, and the submotive $N$ of
endomorphisms $f$ with $fc=\bar cf$ for $c\in K$; both are cut out by algebraic projectors
built from $K$, and $K$ acts on $N$ by composition.  Under the equivalence of
\cite[Example~5.13]{AF25}, $N\otimes\Qbar$ corresponds to
$\Qbar(1,-1)\oplus\Qbar(-1,1)$, so $\End(N)$ is a commutative $\Q$-algebra of dimension two
containing $K$; hence $\End(N)=K$, $N$ is a CM motive in the sense of
\cite[Definition~7.4]{AF25}, and $3$ ramifies in $\End(N)\cong\Q(\sqrt{-3})$.

We do not identify Andr\'e's number $\kappa$ with $\alpha$: the assertion of
\cite[Example~7.1]{AF25} concerns the $p$-adic periods of $M$, and Corollary~\ref{cor:8.4}
applies to them directly.  We give two proofs of Theorem~\ref{thm:8.3}(a) and~(b).  The first
deduces them from a theorem of the author's earlier paper \cite{Bak26b}.  The second is the
proof of Theorem~\ref{thm:B} with $\GL_2$ replaced by the torus of the complex
multiplication; it is independent of \cite{Bak26b} and also gives the measure~(c).

\begin{lemma}\label{lem:8.5}
In the situation of Theorem~\textup{\ref{thm:8.3}}, $C$ is supersingular.  In the situation of
Theorem~\textup{\ref{thm:8.3}(b)}, the reduction $\bar c$ of every $c\in\Q(\psi)\subset
\End^0(E)$ acts on $H^1_\dR(E)\otimes\Cp$ through the comparison by $c^*$, which is diagonal in
the basis $(\omega_+,\omega_-)$ with algebraic entries; $d^*\omega_+=\alpha\,\omega_-$ and
$d^*\omega_-=\beta\,\omega_+$ with $\alpha\beta=d^2\in\Q^\times$; and the $k_0$-algebra
generated by the entries of $z$ is $k_0[\alpha,\alpha^{-1}]$.
\end{lemma}

\begin{proof}
The curve $E_A\colon y^2=x(x-1)(x+\zeta_3)$ over $\Q(\zeta_3)$ has discriminant $16$, so it has
good reduction at the unique place of $\Q(\zeta_3)$ above $3$, with reduction
$C_A\colon y^2=x^3-x$ over $\F_3$; this curve has four rational points, so its Frobenius has
trace $0$ and it is supersingular.  The automorphism $(x,y)\mapsto(\zeta_3^2x+1,y)$ of $E_A$ has order three, so
$\End(E_A)\otimes\Q\cong\Q(\sqrt{-3})$.  Two elliptic curves over $k_0$ whose endomorphism
algebras are the same imaginary quadratic field are isogenous: their period lattices are, up to
homothety, lattices in that field, so they are isogenous over $\C$, and the isogeny is defined over
$k_0$ by the argument of \S\ref{sec:7.1} \cite[Chapter~I, Corollary~16.4(b)]{Mil08}.  Over a
number field over which $E$ has a model with good reduction at the induced place and over which
$E_A$ and an isogeny $\phi_A\colon E\to E_A$ are defined, both curves have good reduction there,
and $\phi_A$ extends to the abelian schemes by the N\'eron mapping property, since an abelian scheme
is the N\'eron model of its generic fibre \cite[\S1, p.~494]{ST68}, \cite[\S1.2, Proposition~8]{BLR90},
\cite[Theorem~3.7 and the sentence after it]{Lor17}; its reduction is an
isogeny $C\to C_A$, because $\hat\phi_A\circ\phi_A$ extends to multiplication by $\deg\phi_A$, which
is an isogeny of the special fibres.  So $C$ is supersingular, and $\End^0(C)$ is a definite
quaternion algebra over $\Q$ \cite[p.~198]{Deu41}.

The endomorphism $\psi$ of $E$ extends to the abelian scheme over the ring of integers of a
finite extension of $\Q_3$ over which $E$ has good reduction, and Lemma~\ref{lem:4.1}(5),
applied with $s_0=s_1$ (Remark~\ref{rem:4.2}) and $\phi=\psi$, shows that $\bar\psi$ acts
through the comparison by $\psi^*$; by linearity $\bar c$ acts by $c^*$ for every
$c\in\Q(\psi)=\Q+\Q\psi$, and the eigenvectors $\omega_\pm$ of $\psi^*$ are eigenvectors of
every $c^*$, with algebraic eigenvalues.  As $d$
anticommutes with $\bar\psi$, $d^*$ anticommutes with $\psi^*$ and exchanges the two
eigenlines of $\psi^*$, whose eigenvalues are opposite.  The element $d^2$ commutes with $d$ and
with $\bar\psi$, hence with the quaternion algebra $\Q(\bar\psi)+\Q(\bar\psi)d=\End^0(C)$, so
$d^2\in\Q$, and $d^2\ne0$ since $\End^0(C)$ is a division algebra.  Pull-back by $d^2$ is
multiplication by $d^2$, so $\alpha\beta=d^2$.  The matrices of the elements of $\End^0(C)$ in
$(\omega_+,\omega_-)$ therefore have entries in $k_0[\alpha,\beta]=k_0[\alpha,\alpha^{-1}]$,
and $\alpha$, $\beta$ are among these entries.  The entries of the matrices of a rational basis
of $\End^0(C)$ in another algebraic basis are $k_0$-linear combinations of these, and
conversely, so $k_0[z]=k_0[\alpha,\alpha^{-1}]$; transposition, as in~\S\ref{sec:5.2},
permutes the entries.
\end{proof}

\begin{proof}[First proof of Theorem~\textup{\ref{thm:8.3}(a)} and~\textup{(b)}]
Put $K=\Q(\psi)$, with complex conjugation $a\mapsto\bar a$, and let $\iota\colon
K\to\End^0(E)$ be the inclusion.  Over a number field containing $K$ over which $E$, $\psi$
and their models are defined, with good reduction at the place determined by
$k_0\hookrightarrow\Cp$, the pairs $X=(E,\iota)$ and $Y=(E,\iota\circ c)$, where
$c(a)=\bar a$, are $K$-CM abelian varieties of dimension one with good reduction in the sense
of \cite[Definition~5.1]{Bak26b}, of the two distinct CM types of $K$; in the notation there
the field has degree $2$, so its half-degree is $1$, and $h=1$.  After multiplying $d$ by a
nonzero integer we may assume
$d\in\End(C)$; it is defined over a finite field, and the relation $d\bar\psi=-\bar\psi d$ says
that $d\colon\bar X\to\bar Y$ is a $K$-linear isogeny of the special fibres.  The eigenline of
$Y$ attached to an embedding $\tau$ of $K$ is the eigenline of $X$ attached to the conjugate
embedding, so the two coefficients $b_\tau$ of \cite[\S5.1]{Bak26b}, defined through the
comparison of Berthelot and Ogus, are $\alpha$ and $\beta$ up to algebraic factors.  By
\cite[Theorem~2]{Bak26b} (Theorem~5.2 there), the field they generate over $\Qbar$ has
transcendence degree at least $1$.  Since $\alpha\beta\in\Q^\times$, $\alpha$ is transcendental,
and by Lemma~\ref{lem:8.5}, $\trdeg_{k_0}k_0(z)=1$.  That theorem assumes no condition on
the ramification of $p$ in $K$ \cite[Remark~5.3]{Bak26b}, where this argument is carried out
for $y^2=x^3+1$ at $p=3$.
\end{proof}

\begin{remark}\label{rem:8.6}
The second proof, in \S\ref{sec:8.3}, is the proof of Theorem~\ref{thm:B} with the
group $\GL_2$ replaced by the torus of the complex multiplication.  Like that proof, it uses
Theorem~\ref{thm:3.1}, Lemma~\ref{lem:4.1} and, through Lemma~\ref{lem:2.2}, the result
\cite{CPS} stated in \S\ref{sec:2.5}; the result \cite[Theorem~1.1]{ATG} enters only
through the proof of Theorem~\ref{thm:3.1}.  Neither Theorem~\ref{thm:3.1} nor
Lemma~\ref{lem:4.1} assumes that the local field is unramified or that the abelian varieties
have no complex multiplication (\S\ref{sec:3.1} and~(H1)); here the local field is
ramified over $\Q_3$.  In place of Corollary~\ref{cor:2.1}, which rests on \cite{MON} and
Serre's theorem, the second proof uses the following theorem of Chudnovsky; \cite{MON} is not
used.
\end{remark}

\begin{citedthm}[Chudnovsky {\cite[\S5.2, Theorem~29 and the paragraph after it, p.~166]{Wal08}}]
Let $\wp$ be a Weierstrass elliptic function with algebraic invariants $g_2,g_3$, let
$(\omega_1,\omega_2)$ be a basis of its lattice of periods, and let $\eta_1,\eta_2$ be the
associated quasi-periods of the Weierstrass zeta function.  Then at least two of
$\omega_1,\omega_2,\eta_1,\eta_2$ are algebraically independent over $\Qbar$.
\end{citedthm}

A sharper form is \cite[Chapter~7, Theorem~3.1]{Chu84}, as recalled in \cite[\S5.2]{Wal08}.
An elliptic curve over $\Qbar$ is isomorphic over $\Qbar$ to the curve of such a $\wp$, and the
entries of the period matrix $\Omega$ of \S\ref{sec:2.3} are $\Qbar$-linear combinations of
these four numbers, and conversely, because the de Rham basis is algebraic; so
$\trdeg_{\Qbar}\Qbar(\Omega)\ge2$.

\subsection{The second proof}
\label{sec:8.3}

Let $E$, $C$, $\psi$, $d$, $\alpha$ be as in Theorem~\ref{thm:8.3}, and put $n_\psi=-\psi^2$, a
positive integer.  We use the notation of \S\S\ref{sec:5}--\ref{sec:6} with
$p=3$, in the covariant convention of \S\ref{sec:5.2}, and we make the following choices
of frames.

\emph{The torus.}  Fix a basis of $H_1(E(\C),\Z)$ at the distinguished embedding $\sigma_0$,
and let $J_0\in M_2(\Z)$ be the matrix of $\psi_*$ in it.  Then $J_0^2=-n_\psi$, and $J_0$ has
the irrational eigenvalues $\pm\sqrt{-n_\psi}$, so its lower left entry $j_{21}$ is not zero.
Let $\mathfrak t=\Q+\Q J_0\subset M_2(\Q)$, a field isomorphic to $\Q(\sqrt{-3})$, and let
$\cT$ be the torus over $\Q$ whose points in a $\Q$-algebra $R$ are the invertible elements of
$\mathfrak t\otimes R$.  The period square of $\psi$, as in the proof of
Lemma~\ref{lem:6.3}, reads $D_\psi\Omega_E=\Omega_EJ_0$, where $D_\psi$ is the matrix of
$\Lie(\psi^\natural)$; so $D_\psi$ is conjugate to $J_0$ over $\C$, hence over the field of
definition, both being non-scalar with characteristic polynomial $X^2+n_\psi$.  We choose the
algebraic Lie basis so that $D_\psi=J_0$.  Then $J_0\Omega_E=\Omega_EJ_0$, so
$\Omega_E\in\cT(\C)$.

\emph{The splitting.}  Put $J=\bar\psi\in\End(C)$, so $J^2=-n_\psi$.  By the Skolem--Noether
theorem the conjugation of $\Q(J)$ is induced by an element of $\End^0(C)^\times$; multiplying
it by a positive integer we obtain $I\in\End(C)$ with $IJ=-JI$.  Then $I^2$ is central, so
$I^2=-a_I$ with $a_I$ a positive integer, $I$ and $J$ have reduced trace zero and are
orthogonal, and $1,I,J,IJ$ is a basis of $D_C=\End^0(C)$, as in \S\ref{sec:5.2} with
$a_J=n_\psi$.  Write $J_0=BC_\psi B^{-1}$ with $B\in\GL_2(\Q)$ and
$C_\psi=\bigl(\begin{smallmatrix}0&-n_\psi\\1&0\end{smallmatrix}\bigr)$, and put
$N_0=B\,\mathrm{diag}(1,-1)B^{-1}$; then $N_0^2=1$ and $N_0J_0=-J_0N_0$.  Over
$F_s=\Q(\sqrt{-a_I})$ put $I_0=\sqrt{-a_I}\,N_0$.  As $I_0^2=-a_I$ and $I_0J_0=-J_0I_0$, the
assignment $I\mapsto I_0$, $J\mapsto J_0$ defines a homomorphism $D_C\otimes F_s\to M_2(F_s)$,
which is an isomorphism since $D_C\otimes F_s$ is simple of dimension $4$.  We use this
splitting in place of the one of \S\ref{sec:5.2}.  The nontrivial automorphism $\gamma$ of
$F_s$ acts on the split matrix of every rational quaternion by $M\mapsto J_0MJ_0^{-1}$, since
$\gamma(I_0)=-I_0=J_0I_0J_0^{-1}$ and $\gamma(J_0)=J_0$.  Lemma~\ref{lem:5.2} holds with these
$I$ and $J$, its proof using only the relations.

\emph{The comparison lies in the torus.}  By Lemma~\ref{lem:8.5} and the convention of
\S\ref{sec:5.2}, the covariant matrix of $J$ is $x^{-1}J_0x=D_\psi=J_0$, so $x$ commutes with
$J_0$ and $x\in\cT(\Cp)$.

\emph{The orbit.}  For $T\in\cT$ let $z(T)$ be the frame computed with $T$ in place of $x$, as in
\S\ref{sec:5.5}, and let $\mathcal Z_E$ be the image of $\cT$ under $T\mapsto z(T)$.  Then
$z=z(x)$.  Two elements of $\cT$ have the same image if and only if their quotient commutes with
the split image of $D_C$, which is $M_2$; so the fibres are the cosets of the scalars and
$\mathcal Z_E$ is irreducible of dimension $1$.  We say that a polynomial $P_0$ over $k_0$ in sixteen
variables is \emph{nonzero on $\mathcal Z_E$} if $T\mapsto P_0(z(T))$ is not identically zero on
$\cT(k_0)$.

\begin{proposition}\label{prop:8.7}
Fix integers $D,e\ge1$.  There are constants $C_0,A_0>0$, not necessarily effective, such
that $P_0(z)\ne0$ and $-\log|P_0(z)|_3\le C_0(1+\log M)^{A_0}$ for every real $M\ge2$ and every
polynomial $P_0$ in sixteen variables of degree at most $D$, with coefficients algebraic integers of
degree at most $e$ and house at most $M$, which is nonzero on $\mathcal Z_E$.
\end{proposition}

\begin{proof}
We follow \S\S\ref{sec:5.4}--\ref{sec:6.4}.  Every statement there that is not
mentioned below holds, with its proof, as written; ``nonzero on $\Rep(\cB)$'' is replaced by
``nonzero on $\mathcal Z_E$''.

\emph{1. Arrows and data.}  The seven arrows of Lemma~\ref{lem:5.2} have degrees $1+9a_I$,
$1+9n_\psi$ and $1+9a_In_\psi$, prime to $3$, and \S\ref{sec:5.4} applies to them; the
pairs $(E,E_j)$ satisfy (D1) by the remark after (D1).  The fixed data now also include
$\psi$, $J_0$, $B$ and $N_0$.  Among the primes excluded in \S\ref{sec:5.6} we also
exclude those dividing $n_\psi a_I j_{21}$, the denominators of $B$, $B^{-1}$ and $N_0$, and
those at which $1,I_0,J_0,I_0J_0$ fail to span $M_2$ after reduction.

\emph{2. The polynomial $P$} (\S\ref{sec:5.5}).  Let $\Phi(T)$ be $\det(T)^DP_0(z(T))$ with
its fixed algebraic denominators cleared, and let $\hat P\in\Z[T]$ be the product of its
conjugates over $\Q$, homogeneous of a degree $d_P$ from a finite set depending only on $D$, $e$
and the fixed data.  Since $\mathfrak t$ is defined over $\Q$, the restriction to
$\mathfrak t$ of each conjugate of $\Phi$ is the corresponding conjugate of $\Phi|_{\mathfrak
t}$, which is not zero because $P_0$ is nonzero on $\mathcal Z_E$; so $\hat P|_{\mathfrak t}\ne0$.  Let
$P^{\mathfrak t}\in\Z[a,b]$ be the primitive part of $\hat P(a+bJ_0)$, with content $c_P$.  The coefficients of $\hat P(a+bJ_0)$ have logarithmic size $O(h_0)$,
where $h_0=2+\log M$, and $c_P$ divides each of them, so $c_P\le2^{O(h_0)}$.  The linear forms
$\lambda_1(T)=j_{21}T_{11}-j_{11}T_{21}$ and $\lambda_2(T)=T_{21}$ satisfy
$\lambda_1(a+bJ_0)=j_{21}a$ and $\lambda_2(a+bJ_0)=j_{21}b$.  Put
$P(T)=P^{\mathfrak t}(\lambda_1(T),\lambda_2(T))\in\Z[T]$, homogeneous of degree $d_P$, with
coefficients of logarithmic size $O(h_0)$, as $\lambda_1,\lambda_2$ are fixed integral forms.  For
$x=a_x+b_xJ_0$,
\[
  |P(x)|_3\le|P^{\mathfrak t}(a_x,b_x)|_3=|c_P|_3^{-1}|\hat P(x)|_3\le c_P\,|\hat P(x)|_3
  \le2^{O(h_0)}|P_0(z)|_3 ,
\]
the last step as in \S\ref{sec:5.5}.  With this $P$ define $Q$, $k$, $\mathbf v_Q$,
$\cI_*$, $\mathbf v$, $u$, $P_f$ and $h$ as in \S\ref{sec:5.5}, with $J_0$ in place of $J$
and $c_J=(-n_\psi)^{d_P}$; the identity $Q(J_0T)=c_JQ(T)$ holds on $M_2$ as there.  Since
$J_0(a+bJ_0)=-n_\psi b+aJ_0$,
\[
  Q(a+bJ_0)=j_{21}^{2d_P}P^{\mathfrak t}(a,b)\,P^{\mathfrak t}(-n_\psi b,a),
\]
and as $P^{\mathfrak t}$ is primitive, the restriction of $Q$ to $\mathfrak t$ is not zero
modulo any prime not dividing $n_\psi j_{21}$.

\emph{3. Lemma~\ref{lem:5.3}} becomes: \emph{if $P_f$ is not identically zero on
$\mathfrak t$, then $f(h)\ne0$ and~\eqref{eq:5.5} holds.}  Write $\Omega_E=a_\Omega+b_\Omega
J_0$.  The entries of $\Omega_E$ are $\Q$-linear combinations of $a_\Omega$ and $b_\Omega$ and
conversely, since $j_{21}\ne0$; so by Chudnovsky's theorem $a_\Omega$ and $b_\Omega$ are
algebraically independent over $\Qbar$.  As $P_f$ is homogeneous of degree $k$ and
$\tau\Omega_E^{-1}=(\tau/\det\Omega_E)(a_\Omega-b_\Omega J_0)$,
\[
  f(h)=P_f(\tau\Omega_E^{-1})=\Bigl(\frac\tau{\det\Omega_E}\Bigr)^kP_f(a_\Omega-b_\Omega J_0),
\]
and $(a,b)\mapsto P_f(a-bJ_0)$ is a nonzero polynomial with rational coefficients; so
$f(h)\ne0$.  The lower bound is then proved as in Lemma~\ref{lem:5.3}, by
Lemmas~\ref{lem:2.3} and~\ref{lem:2.2}.

\emph{4. The small rational space} (\S\ref{sec:5.6}).  Let $W(X)\subset\cI_*$ consist of
all $Y$ with $f(\iota^{\otimes k}\rho(T)Y)=0$ identically in $T\in\mathfrak t$, for every integral
row $f$ with $\|f\|_\infty\le X$ such that $P_f$ vanishes identically on $\mathfrak t$.  These
spaces are rational, contain $\mathbf v$ and decrease in $X$, and since $\mathfrak t$ is closed
under multiplication they are stable under $\rho(G)$ for $G\in\mathfrak t$, hence under
$\rho(\mathfrak t\otimes F')$ for every field $F'$ of characteristic $0$; the bounds of
\S\ref{sec:5.6} hold as stated.  In the proof of Lemma~\ref{lem:5.6}, ``$P_g=0$'' is
replaced by ``$P_g$ vanishes on $\mathfrak t$'', the specialization $T=1$ is allowed because
$1\in\mathfrak t$, and step~3 replaces Lemma~\ref{lem:5.3}.

\emph{5. The receiving spaces} (\S\ref{sec:6.2}).  The vector $\rho(x)\mathbf v$ lies
in $W\otimes\Cp$ because $x\in\mathfrak t\otimes\Cp$, and $\Trk$ is not zero on $W$ because
$\rho(T)\mathbf v\in W$ and $\Trk\rho(T)\mathbf v=Q(T)/c_{\max}$ for $T\in\mathfrak t$, where
$Q|_{\mathfrak t}\ne0$.  The conjugate space $U^\gamma_{\rm com}$ is built from
$\mathsf A_j^\gamma=J_0\mathsf A_jJ_0^{-1}$.  Lemmas~\ref{lem:6.1}, \ref{lem:6.2} and~\ref{lem:6.3} hold as
written; they use the common receiving space for all $\Delta\in M_2$ and no group membership.

\emph{6. The index} (\S\ref{sec:6.3}).  In the proof of Lemma~\ref{lem:6.4} four
assertions change.  (i) $\rho(J_0)Z_\ell=Z_\ell$: $W$ is stable under $\rho(J_0)$ as
$J_0\in\mathfrak t$, and on $W\subset\cI_*$ one has $\Trk\rho(J_0)Y=\Trk R_{J_0}Y=c_J\Trk Y$.
(ii) $W_\ell$ is stable under $\rho(\mathfrak t(\F_\ell))$, where
$\mathfrak t(\F_\ell)=\F_\ell+\F_\ell J_0$, because the saturated lattice of $W$ is stable under
$\rho(a+bJ_0)$ for $a,b\in\Z$.  (iii) $\Trk$ is not zero on $W_\ell$: after clearing fixed
denominators $\rho(T)\mathbf v_Q$ lies in the saturated lattice of $W$ for $T\in\Z+\Z J_0$, with
$\Trk\rho(T)\mathbf v_Q=Q(T)$, and $Q(a+bJ_0)$ is a nonzero polynomial modulo $\ell$ of degree
$k<\ell$ in $(a,b)$, so it does not vanish on $\F_\ell^2$.  (iv) $C_\ell\in\mathfrak
t(\F_\ell)^\times$: the endomorphism $\psi$ acts on the labels of $E[N]$ at $\sigma_0$ by $J_0$,
since $\psi(\exp(\Omega_E\theta))=\exp(D_\psi\Omega_E\theta)=\exp(\Omega_EJ_0\theta)$, and
reduction at $v$ commutes with $\psi$, whose reduction is $J$; so
$(s_v\alpha_N)^{-1}J(s_v\alpha_N)=J_0$, and the defining property of $C_\ell$ gives
$C_\ell J_0C_\ell^{-1}\equiv J_0$.  For $\ell\nmid2n_\psi$ the reduction of $J_0$ has distinct
eigenvalues, so its centralizer in $M_2(\F_\ell)$ is $\F_\ell+\F_\ell J_0$.  By (ii) and (iv),
$\rho(C_\ell)W_\ell=W_\ell$, and by (iii) $\rho(C_\ell)Z_\ell$ is a hyperplane of $W_\ell$;
these are the facts the proof of Lemma~\ref{lem:6.4} uses, and the rest of it is unchanged.

\emph{7. Conclusion} (\S\ref{sec:6.4}).  With Lemmas~\ref{lem:5.6}, \ref{lem:6.2},
\ref{lem:6.3} and~\ref{lem:6.4} so modified, the hypotheses of Theorem~\ref{thm:3.1}
hold as soon as $-\log_2|P_0(z)|_3\ge m^3$ and $\ell$ is large, and the proof of part~(b) of
Theorem~\ref{thm:B} in \S\ref{sec:6.4} gives the bound, with the same form of $A_0$, and also $P_0(z)\ne0$, by the same argument as there.
\end{proof}

\begin{proof}[Second proof of Theorem~\textup{\ref{thm:8.3}}]
\emph{(a)}  The point $z=z(x)$ lies on $\mathcal Z_E$.  If a polynomial $G$ over $k_0$ vanishes at $z$
but is nonzero on $\mathcal Z_E$, then after clearing denominators its coefficients are algebraic
integers of bounded degree and house, and Proposition~\ref{prop:8.7} gives $G(z)\ne0$, a
contradiction.  So the polynomials over $k_0$ vanishing at $z$ are exactly those vanishing on
$\mathcal Z_E$, and $\trdeg_{k_0}k_0(z)=\dim\mathcal Z_E=1$.

\emph{(b)}  By Lemma~\ref{lem:8.5} and~(a), $\trdeg_{k_0}k_0(\alpha)=1$.

\emph{(c)}  The number $\alpha$ is $\lambda(z)$ for a fixed $k_0$-linear form $\lambda$ in the
sixteen coordinates, by Lemma~\ref{lem:8.5}.  For every $T\in\cT$ the computation of
Lemma~\ref{lem:8.5} applies to the frame $z(T)$, because $T$ commutes with $J_0$; so every
coordinate of $z(T)$ is a polynomial over $k_0$ in $\lambda(z(T))$ and $\lambda(z(T))^{-1}$,
and $\lambda$ is not constant on $\mathcal Z_E$, which has dimension $1$.  Let $P$ be as in~(c), and
let $P_0$ be $P\circ\lambda$ multiplied by a fixed positive integer that makes its coefficients
algebraic integers; their degrees are bounded in terms of $D$, $e$ and the fixed data, and their houses by $M$
times a constant depending only on $D$ and the fixed data, as is the degree of $P_0$.
As $\mathcal Z_E$ is irreducible and $\lambda$ is not constant on it, $P_0$ is nonzero on $\mathcal Z_E$, and
Proposition~\ref{prop:8.7}, applied with these bounds, gives~(c), since $|P(\alpha)|_3\ge|P_0(z)|_3$.
\end{proof}

\subsection{Numerical evidence}

\begin{remark}\label{rem:8.8}
Independently of the proofs above, the period of Theorem~\ref{thm:8.3}(b) was computed for
$E_A\colon y^2=x(x-1)(x+\zeta_3)$ at the place above $3$, in the basis of eigenvectors
$\omega_+=dx/y$, $\omega_-=(x-x_0)\,dx/y$ with $x_0=(1-\zeta_3)/3$, and with
$d\colon(x,y)\mapsto(-x,iy)$ on the reduction $y^2=x^3-x$ over $\F_9$.  The comparison was
computed through the Monsky--Washnitzer cohomology of the special fibre, from an explicit lift
of $d$ to the weak completion of the coordinate ring of $E_A$ over $\Z_3[\zeta_3]$, in exact
arithmetic over $\Q(\sqrt{-3})$, to precision $3^{-992}$; a second algorithm, through lifts of
the maps $x\mapsto x^3$ and $x\mapsto-x^3$, agrees with it to $3^{-162}$.  The number
$\alpha$ equals $-2i\zeta_3\sqrt{-3}\,t$ with $t\in\Z_3^\times$, and a lattice reduction search
finds no polynomial relation for $t$ over $\Z$ of degree at most $12$ with coefficients of
absolute value below $10^{35.79}$, nor of degree at most $24$ below $10^{18.05}$, nor of degree
at most $36$ below $10^{11.72}$.  As controls, the same programs recover the algebraic Frobenius of $y^2=x^3+1$ at the ordinary
prime $7$, and, for $y^2=x^3-x$ at $3$, where $3$ is inert in $\Q(i)$, the relation between the
corresponding period and $\Gamma_3(1/4)^2$ given by Ogus's formula as stated in
\cite[Theorem~I.4.6.3]{And03} (pp.~49--50 of arXiv:math/0203194v1); and they recover planted
algebraic numbers of degree up to $12$ whose height lies one or four decimal digits below the
bound, and miss them one digit above it.
The same programs were run on curves with complex multiplication by orders of
$\Q(\sqrt{-15})$, $\Q(\sqrt{-6})$, $\Q(\sqrt{-39})$, $\Q(\sqrt{-51})$ and $\Q(\sqrt{-21})$, that
is $n=5,8,13,17,28$ in~\eqref{eq:8.1}, at a place above $3$; for $n=8$ the number
$\kappa$ is stated to be algebraic in \cite[I.4.6.4]{And03}, and for $n=13$ and $28$ through the general
statement there for $(\frac n3)=1$ \cite[\S I.4.6.4, p.~51]{And03}; the corresponding periods are stated to be
algebraic in \cite[Example~5.13]{AF25}.  A norm of
the period, which is algebraic if the period is, satisfies no polynomial relation over $\Z$ of
degree at most $12$ with coefficients below $10^{46.64}$ for $n=8$ and $10^{46.65}$ for $n=13$, at precision
$3^{-1288}$, and none below $10^{22.80}$, $10^{11.82}$ and $10^{11.75}$ for $n=5$, $17$ and
$28$, at precisions $3^{-638}$, $3^{-339}$ and $3^{-337}$.  The same curves at an ordinary prime
($19$, $73$ and $43$ for $n=5,8,13$) give diagonal Frobenius matrices with the expected
algebraic entries in the same eigenbases.  These computations are evidence only: they exclude
no algebraic number of larger degree or height.  The scripts are provided as ancillary files, in the folder \texttt{ancillary}, with a file
\texttt{README.txt} that lists the commands.
\end{remark}

\section{Inert primes: Ogus's period and logarithmic derivatives of \texorpdfstring{$p$}{p}-adic
\texorpdfstring{$L$}{L}-functions}
\label{sec:9}

In this section and the next, $K$ is an imaginary quadratic field and $p$ is a prime that does
not split in $K$.  For $p$ inert in $K$, $p=2$ included, we prove that the logarithmic
derivative at $s=0$ of the Kubota--Leopoldt function of the odd character of $K$, twisted by
the Teichm\"uller character, is not the $p$-adic logarithm of an algebraic number
(Theorem~\ref{thm:9.13}).  The proof identifies three numbers up to algebraic factors: the
antidiagonal coefficient of crystalline Frobenius on the de Rham cohomology of an elliptic curve
with complex multiplication by $K$, the coefficient of a special endomorphism of its reduction,
which is transcendental by \cite[Theorem~2]{Bak26b}, and Ogus's $p$-adic period, whose logarithm
is computed by the formula of Ogus as stated by Andr\'e.  For $p$ odd and ramified in $K$,
Section~\ref{sec:10} proves the first identification for every Frobenius lift that
restricts to complex conjugation on $K$, without further hypothesis, and deduces the statement on
the logarithmic derivative from a formula that Andr\'e states for the ramified case.

\subsection{Notation}
\label{sec:9.1}

Throughout Sections~\ref{sec:9} and~\ref{sec:10} the notation is that of
\S\ref{sec:8.1}, with the following additions; it is local to these two sections.  We write
$\Qbar$ for the algebraic closure of $\Q$ in $\Qpbar$, which is the image of $k_0$ under the
fixed embedding $k_0\hookrightarrow\Cp$, and $\Qpbar$ for the algebraic closure of $\Q_p$ in
$\Cp$.

\emph{The field.}  $K\subset\Qbar$ is an imaginary quadratic field of discriminant $-d$, so that
$d\ge3$; $\epsilon=(\frac{-d}{\cdot})$ is the quadratic character of $(\Z/d)^\times$ induced by
$K\subset\Q(\zeta_d)$, an odd primitive Dirichlet character of conductor $d$; $h$ is the class
number and $w$ the number of roots of unity of $K$; and for $u\in(\Z/d)^\times$,
$\langle u/d\rangle$ is the rational number in $]0,1]$ with $d\langle u/d\rangle\equiv u$.  Complex
conjugation is $\alpha\mapsto\bar\alpha$ on $K$, and $c$ denotes the corresponding automorphism of
$K$.  The prime $p$ is inert in $K$ if $\epsilon(p)=-1$, ramified if $p\mid d$, and split if
$\epsilon(p)=1$; $p=2$ is inert in $K$ exactly when $d\equiv3\pmod 8$.  Apart from the quotation
of Andr\'e in \S\ref{sec:9.7}, no complex embedding of $k_0$ occurs in
Sections~\ref{sec:9}--\ref{sec:10}.

\emph{Characters and logarithms.}  The letter $\omega$ denotes both the Teichm\"uller character and,
in de Rham cohomology, the class of a regular differential, as in~\S\ref{sec:8.1}; the
context distinguishes them.  For $a\in\Z_p^\times$, $\omega(a)$ is the root of unity in $\Z_p$ with
$\omega(a)\equiv a\pmod p$ if $p$ is odd, and $\omega(a)=\pm1$ with $\omega(a)\equiv a\pmod4$ if
$p=2$; it defines a Dirichlet character of conductor $q$, where $q=p$ for $p$ odd and $q=4$ for
$p=2$.  Put $\langle a\rangle=a/\omega(a)\in1+q\Z_p$.  The Iwasawa logarithm
$\log_p\colon\Cp^\times\to\Cp$ is the homomorphism with $\log_pp=0$, $\log_p\zeta=0$ for every root
of unity $\zeta$, and $\log_p(1+y)=\sum_{n\ge1}(-1)^{n+1}y^n/n$ for $|y|_p<1$; it is isometric on
the disc $|y|_p<p^{-1/(p-1)}$, where $\exp_p(y)=\sum_{n\ge0}y^n/n!$ converges, and there $\exp_p$
and $\log_p(1+\cdot)$ are inverse to each other.

\emph{Bernoulli numbers.}  The Bernoulli polynomials are given by $te^{xt}/(e^t-1)=\sum_{m\ge0}
B_m(x)t^m/m!$, and $B_m=B_m(0)$, so $B_1=-\tfrac12$.  For a Dirichlet character $\chi$ of
conductor $f$, taken primitive, the generalized Bernoulli numbers are given by
$\sum_{a=1}^{f}\chi(a)\,te^{at}/(e^{ft}-1)=\sum_{m\ge0}B_{m,\chi}t^m/m!$.  By the theorem of von
Staudt and Clausen (see \cite[(12)]{KP24}), $|B_m|_p\le p$ for every $m$.

\emph{Kubota--Leopoldt functions.}  For an even Dirichlet character $\chi$ and $m\ge1$ let
$\chi_{(m)}$ be the primitive character attached to $\chi\omega^{-m}$.  The Kubota--Leopoldt
function $L_p(s,\chi)$ is the continuous function on $\Z_p\smallsetminus\{1\}$ with
\begin{equation}\label{eq:9.1}
  L_p(1-m,\chi)=-\bigl(1-\chi_{(m)}(p)\,p^{m-1}\bigr)\frac{B_{m,\chi_{(m)}}}{m}\qquad(m\ge1)
\end{equation}
\cite[Chapter~5]{Was97}, \cite[(1.1)]{Zha22}; it is unique, because the integers $1-m$, $m\ge1$,
are dense in $\Z_p$.  Lemma~\ref{lem:9.9} below gives, for each such $\chi$, a function analytic
near $s=0$ that satisfies~\eqref{eq:9.1}, and we use that function to compute $L_p'(0,\chi)$.

\emph{Diamond's and Morita's functions.}  Put $\Lambda(z)=z\log_pz-z$ for $z\in\Cp^\times$.  For
$x\in\Cp$ with $|x|_p>1$, Diamond's function is
\[
  G_p(x)=\lim_{m\to\infty}\frac1{p^m}\sum_{n=0}^{p^m-1}\Lambda(x+n)
\]
\cite{Dia77}, as in~\S\ref{sec:8.1}; Lemma~\ref{lem:9.3} shows that the limit exists and
gives it as a Volkenborn integral.  We use $G_p$ only at points of absolute value greater than $1$.
Morita's function $\Gp\colon\Z_p\to\Z_p^\times$ is the continuous function with
$\Gp(n)=(-1)^n\prod_{1\le j<n,\,p\nmid j}j$ for integers $n\ge1$ \cite{Mor75}.

\emph{The group $\mathscr P$.}  Put $\mathscr P=\Qpbar^\times/\Qbar^\times$, written additively, and
write $[x]$ for the class of $x$ and $x\doteqa y$ if $x/y\in\Qbar^\times$, as in
\cite[\S3.2]{Bak26b}.  The group $\mathscr P$ is torsion-free, since $x^n\in\Qbar^\times$ implies
$x\in\Qbar$, and divisible, since $\Qpbar$ is algebraically closed; so it is a $\Q$-vector space.
Every automorphism of $\Qpbar$ maps $\Qbar$ to itself and so acts on $\mathscr P$.

\subsection{Crystalline Frobenius at a place of good reduction}
\label{sec:9.2}

Let $A$ be an abelian variety over a number field $F'\subset\Qbar$ with good reduction at the place
$v$ of $F'$ induced by $\Qbar\subset\Qpbar$.  Let $k_v$ be the residue field, $\bar A$ the
reduction, $W=W(k_v)$ and $K_0=W[1/p]\subset F'_v\subset\Qpbar$; $F'_v$ is a finite totally ramified extension of
$K_0$, of arbitrary ramification index.  Let $H_{\rm cris}(\bar A)$ be the first crystalline cohomology of $\bar
A$ over $W$, tensored with $\Q$, with its Frobenius $\phi$, which is bijective and semilinear for
the Frobenius $\phi_0$ of $K_0$.  We use the following facts, in the form of
\cite[\S3.3, (F1) and (F2)]{Bak26b}.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item\label{item:(F1)} (Berthelot--Ogus.)  There is a canonical isomorphism
  $H_{\rm cris}(\bar A)\otimes_{K_0}F'_v\cong H^1_\dR(A/F')\otimes_{F'}F'_v$, compatible with
  pull-back by homomorphisms of abelian varieties over $F'$ (on the left through their reductions),
  with cup products and polarizations, and with finite extension of $F'$.
\item\label{item:(F2)} Pull-back by homomorphisms of abelian varieties over finite fields commutes with
  $\phi$; the pairing $\langle\ ,\ \rangle_\lambda$ on $H_{\rm cris}(\bar A)$ defined by a
  polarization $\lambda$ satisfies $\langle\phi x,\phi y\rangle_\lambda=p\,\phi_0(\langle
  x,y\rangle_\lambda)$, and $\langle u^*x,y\rangle_\lambda=\langle
  x,(u^\dagger)^*y\rangle_{\lambda'}$ for a homomorphism $u$ to an abelian variety with
  polarization $\lambda'$, where $u^\dagger=\lambda^{-1}u^\vee\lambda'$.
\end{enumerate}
No hypothesis on the ramification of $F'_v$ enters.  The isomorphism of Berthelot and Ogus exists
over every complete discrete valuation ring with perfect residue field of characteristic $p$ and
fraction field of characteristic $0$ \cite[(2.4) and (2.5)]{BO83}; it is functorial
\cite[(2.4.5)]{BO83}, compatible with finite extension of the base \cite[(2.7)]{BO83} and with first
Chern classes \cite[(3.7)]{BO83}, and it is compatible with cup products over every finite totally
ramified extension of $W(k)[1/p]$, $k$ perfect \cite[\S11, p.~58, and proof of
Corollary~11.6, p.~62]{IIK21}.  Compatibility with polarizations follows from compatibility with
pull-backs, products and first Chern classes \cite[\S3.3]{Bak26b}.

Put $\mathbf H(A)=H^1_\dR(A/F')\otimes_{F'}\Qpbar\cong H_{\rm cris}(\bar A)\otimes_{K_0}\Qpbar$, and
call the elements of $H^1_\dR(A/F')\otimes_{F'}\Qbar$ \emph{algebraic}.  Let $\sigma$ be an
automorphism of $\Qpbar$ that induces the arithmetic Frobenius on the maximal unramified extension
$\Q_p^{\rm ur}$ of $\Q_p$; then $\sigma|_{K_0}=\phi_0$.  The map
\[
  F_\sigma=\phi\otimes\sigma\colon\mathbf H(A)\to\mathbf H(A)
\]
is bijective and $\sigma$-semilinear.  By~\ref{item:(F1)} and~\ref{item:(F2)} it commutes with pull-back by
every homomorphism of special fibres (defined over a finite extension of $k_v$; we enlarge $F'$ by
a finite extension unramified at $v$ so that the homomorphism is defined over the residue field),
it does not change when $F'$ is enlarged, and the pairing defined by a polarization $\lambda$ of
$A$, extended $\Qpbar$-bilinearly to $\mathbf H(A)$, satisfies
\begin{equation}\label{eq:9.2}
  \langle F_\sigma x,F_\sigma y\rangle_\lambda=p\,\sigma\bigl(\langle x,y\rangle_\lambda\bigr).
\end{equation}
Transport of structure along $\sigma$ gives, for the conjugate abelian variety $A^\sigma$ over
$\sigma(F')$, a $\sigma$-semilinear bijection $\sigma^*\colon\mathbf H(A)\to\mathbf H(A^\sigma)$
which maps algebraic vectors to algebraic vectors, preserves the Hodge filtration, commutes with
pull-back by homomorphisms both of abelian varieties over number fields and of special fibres
($\sigma^*(u^*x)=(u^\sigma)^*\sigma^*x$, where $u^\sigma$ is the transported homomorphism), and
satisfies $F_\sigma\circ\sigma^*=\sigma^*\circ F_\sigma$ \cite[\S3.3 and~(3.2)]{Bak26b},
\cite[\S3.3]{Bak26c}.
These facts hold at every ramification index: $\sigma$ restricts to an isomorphism of complete
discrete valuation rings $\cO_{F'_v}\to\cO_{\sigma(F')_v}$ that is $\phi_0$ on $W$; it carries the
abelian scheme of $A$ to that of $A^\sigma$, and the crystalline cohomology of $\bar A$ to
$H_{\rm cris}(\bar A)\otimes_{W,\phi_0}W$, compatibly with $\phi$ and with pull-back by homomorphisms
of special fibres; and the isomorphism of \cite[(2.4)]{BO83} is attached to the base and the abelian
scheme without further choices, so it is carried to the isomorphism for $A^\sigma$.

\subsection{Three normalizations of one period}
\label{sec:9.3}

\emph{The setting.}  Assume that $p$ is inert in $K$, or that $p$ is odd and ramified in $K$.  Let
$E$ be an elliptic curve over a number field $F'\subset\Qbar$ containing $K$, with
$\End^0(E_{\Qbar})\cong K$, let $\iota\colon K\to\End^0(E)$ be an isomorphism defined over $F'$,
normalized so that $\iota(\alpha)^*\omega=\alpha\,\omega$ for every regular differential $\omega$
of $E$ (replace $\iota$ by $\iota\circ c$ if necessary), and assume that $E$ has good reduction
$\bar E$ at $v$.  Such curves exist for every $K$: an elliptic curve with complex multiplication
by $K$ is defined over a number field \cite[Example~2.9, Propositions~3.12--3.13 and
Corollary~7.10]{MilCM}, and it acquires good reduction at $v$ over a finite extension
\cite[\S5, Theorem~6(a)]{ST68}.

Let $\lambda$ be a polarization of $E$.  Its Rosati involution $\alpha\mapsto\lambda^{-1}
\alpha^\vee\lambda$ is a positive involution of $\End^0(E)=\iota(K)$, hence induces complex
conjugation on $K$ \cite[Chapter~I, Theorem~14.3]{Mil08}.
By~\ref{item:(F1)} and~\ref{item:(F2)}, the de Rham pairing $\langle\ ,\ \rangle=\langle\ ,\
\rangle_\lambda$ then satisfies $\langle\iota(\alpha)^*x,y\rangle=\langle x,\iota(\bar\alpha)^*
y\rangle$ for $\alpha\in K$, as in the proof of \cite[Lemma~5.4(b)]{Bak26b}.  Since
$K\otimes_\Q\Qbar\cong\Qbar\times\Qbar$ through the identity and $c$, the space
$H^1_\dR(E/F')\otimes_{F'}\Qbar$ is the sum of the two eigenspaces of $\iota(K)^*$, on which
$\iota(\alpha)^*$ acts by $\alpha$ and by $\bar\alpha$.  Each eigenspace is isotropic: for $x,y$ in
the $\alpha$-eigenspace and $\alpha\in K\smallsetminus\Q$,
$\alpha\langle x,y\rangle=\langle\iota(\alpha)^*x,y\rangle=\langle x,\iota(\bar\alpha)^*y\rangle=
\bar\alpha\langle x,y\rangle$, so $\langle x,y\rangle=0$.  As
the pairing is perfect, both eigenspaces are lines.  The first contains the regular differentials;
we fix algebraic generators
\[
  \omega\ \ (\text{regular}),\qquad \eta,\qquad \iota(\alpha)^*\omega=\alpha\,\omega,\qquad
  \iota(\alpha)^*\eta=\bar\alpha\,\eta\qquad(\alpha\in K),
\]
unique up to $\Qbar^\times\times\Qbar^\times$, and call $(\omega,\eta)$ an \emph{algebraic
eigenbasis}.  The number $\langle\omega,\eta\rangle$ is algebraic, being a pairing of algebraic
classes, and nonzero, by perfectness.

\emph{The Frobenius coefficients.}  Let $\sigma$ be as in \S\ref{sec:9.2}, and assume that
$\sigma|_K=c$.  If $p$ is inert in $K$ this holds for every such $\sigma$: the closure of $K$ in
$\Qpbar$ is the unramified quadratic extension of $\Q_p$, on which $\sigma$ induces its nontrivial
automorphism.  The endomorphism $\iota(\alpha)$ extends to the abelian scheme by the N\'eron
mapping property, as in the proof of Lemma~\ref{lem:8.5}, and reduces to an endomorphism
$\bar\iota(\alpha)$ of
$\bar E$, so $F_\sigma$ commutes with $\iota(\alpha)^*$, and
$\iota(\alpha)^*F_\sigma\omega=F_\sigma(\alpha\omega)=\sigma(\alpha)F_\sigma\omega=\bar\alpha\,
F_\sigma\omega$.  Hence $F_\sigma\omega$ lies in the line $\Qpbar\eta$, and likewise
$F_\sigma\eta\in\Qpbar\omega$:
\begin{equation}\label{eq:9.3}
  F_\sigma\omega=f_\sigma\,\eta,\qquad F_\sigma\eta=g_\sigma\,\omega,\qquad
  f_\sigma,g_\sigma\in\Qpbar^\times,
\end{equation}
the coefficients being nonzero because $F_\sigma$ is bijective.

\emph{The special coefficient.}  The reduction $\bar E$ is supersingular: for $p$ inert or ramified
in $K$ this is Deuring's criterion, as stated in \cite[\S I.4.6.2, p.~49]{And03}.  So
$\End^0(\bar E_{\bar k_v})$ is a definite quaternion algebra over $\Q$ \cite[p.~198]{Deu41}, and
$\bar\iota$ embeds $K$ in it as a maximal commutative subfield.  By the Skolem--Noether theorem
there is $J\in\End^0(\bar E_{\bar k_v})^\times$ with
\begin{equation}\label{eq:9.4}
  J\,\bar\iota(\alpha)=\bar\iota(\bar\alpha)\,J\qquad(\alpha\in K),
\end{equation}
and by the double centralizer theorem the invertible elements satisfying~\eqref{eq:9.4} are those of
$J\,\bar\iota(K^\times)$.  A nonzero integer multiple of $J$ lies in $\End(\bar E_{\bar k_v})$ and is
defined over a finite extension of $k_v$ \cite[Tag~01ZM]{Stacks}; after a finite extension of $F'$ unramified at $v$ it is
defined over the residue field, and $J^*$ acts on $\mathbf H(E)$ through~\ref{item:(F1)}.
Since $\bar\iota(\alpha)^*J^*=J^*\bar\iota(\bar\alpha)^*$, the vector $J^*\omega$ lies in the
$\bar\alpha$-line and $J^*\eta$ in the $\alpha$-line:
\begin{equation}\label{eq:9.5}
  J^*\omega=r\,\eta,\qquad J^*\eta=r'\,\omega,\qquad r,r'\in\Qpbar^\times .
\end{equation}
Replacing $J$ by $J\bar\iota(x)$ with $x\in K^\times$ multiplies $r$ by $\bar x$, and replacing
$\omega,\eta$ by algebraic multiples multiplies $r$ by an algebraic number; so the class $[r]\in
\mathscr P$ depends only on $E$.  In the notation of \cite[\S5.1]{Bak26b}, $X=(E,\iota)$ and
$Y=(E,\iota\circ c)$ are $K$-CM abelian varieties of dimension one with good reduction, of the types
$\{\mathrm{id}\}$ and $\{c\}$, because the eigenline of $Y$ attached to an embedding is the eigenline
of $X$ attached to the conjugate embedding; a nonzero integer multiple $u$ of $J$ is a $K$-linear
isogeny $\bar X\to\bar Y$ defined over a finite field, by~\eqref{eq:9.4}; and, for this $u$, the
coefficients $b_c$ and $b_{\mathrm{id}}$ of \cite[\S5.1]{Bak26b} are integer multiples of $r$ and
$r'$.

\begin{lemma}\label{lem:9.1}
In the setting above:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f_\sigma g_\sigma\in\Qbar^\times$ and $rr'\in\Qbar^\times$;
\item $\sigma(r)\doteqa r$;
\item $f_\sigma\doteqa r$.
\end{enumerate}
In particular, the class $[f_\sigma]$ does not depend on $\sigma$: for $p$ inert, among all $\sigma$ as in
\S\ref{sec:9.2}; for $p$ ramified, among those with $\sigma|_K=c$.
\end{lemma}

\begin{proof}
(a)  By~\eqref{eq:9.2} with $x=\omega$, $y=\eta$, and as the pairing is alternating,
$-f_\sigma g_\sigma\langle\omega,\eta\rangle=\langle f_\sigma\eta,g_\sigma\omega\rangle=
p\,\sigma(\langle\omega,\eta\rangle)$, so $f_\sigma g_\sigma=-p\,\sigma(\langle\omega,\eta\rangle)/
\langle\omega,\eta\rangle\in\Qbar^\times$.  By \cite[Lemma~5.4(b)]{Bak26b}, applied to $X$, $Y$ and
$u$ as above, $b_cb_{\mathrm{id}}\in\Qbar^\times$, hence $rr'\in\Qbar^\times$.

(b)  We use the transport $\sigma^*\colon\mathbf H(E)\to\mathbf H(E^\sigma)$ of
\S\ref{sec:9.2}.  Put $\iota^\sigma(\alpha)=\iota(\alpha)^\sigma$, the transported
endomorphism of $E^\sigma$.  Then
$\iota^\sigma(\alpha)^*\sigma^*\omega=\sigma^*(\iota(\alpha)^*\omega)=\sigma(\alpha)\sigma^*\omega=
\bar\alpha\,\sigma^*\omega$, and $\sigma^*\omega$ is algebraic and regular, since $\sigma^*$
preserves algebraic vectors and the Hodge filtration.  So $\iota'=\iota^\sigma\circ c$ is the
normalized action on $E^\sigma$, and $\iota'(\alpha)^*\sigma^*\eta=\sigma^*(\iota(\bar\alpha)^*\eta)=
\sigma(\alpha)\sigma^*\eta=\bar\alpha\,\sigma^*\eta$.

The curves $E$ and $E^\sigma$ have complex multiplication by $K$, so they are isogenous over
$\Qbar$, as in the proof of Lemma~\ref{lem:8.5}.  Let $\nu\colon E\to E^\sigma$ be an isogeny,
defined over a finite extension of $F'$.  For $\alpha\in K$ the endomorphism
$\nu\iota(\alpha)\nu^{-1}$ of $E^\sigma$ lies in $\End^0(E^\sigma)=\iota'(K)$, say it is
$\iota'(\beta)$; for a regular differential $\omega'\ne0$ of $E^\sigma$, $\nu^*\omega'$ is a
nonzero regular differential of $E$, and
$\alpha\,\nu^*\omega'=\iota(\alpha)^*\nu^*\omega'=\nu^*\iota'(\beta)^*\omega'=\beta\,\nu^*\omega'$,
so $\beta=\alpha$.  Thus $\nu\iota(\alpha)=\iota'(\alpha)\nu$, so $\iota(\alpha)^*\nu^*=\nu^*
\iota'(\alpha)^*$, and $\nu^*$ maps the eigenlines of $\iota'$ to those of $\iota$ with the same
eigenvalue.  As $\nu^*$ maps algebraic vectors to algebraic vectors and is bijective,
\[
  \nu^*\sigma^*\omega=\beta_1\,\omega,\qquad \nu^*\sigma^*\eta=\beta_2\,\eta,\qquad
  \beta_1,\beta_2\in\Qbar^\times .
\]
Let $J^\sigma$ be the transported endomorphism of the reduction of $E^\sigma$; transporting
\eqref{eq:9.4} gives $J^\sigma\bar\iota^\sigma(\alpha)=\bar\iota^\sigma(\bar\alpha)J^\sigma$, that
is, $J^\sigma\bar\iota'(\alpha)=\bar\iota'(\bar\alpha)J^\sigma$.  Let $\bar\nu$ be the reduction of
$\nu$, invertible in $\Hom^0$, and put $J'=\bar\nu^{-1}J^\sigma\bar\nu\in\End^0(\bar E_{\bar k_v})$.
Then $J'\bar\iota(\alpha)=\bar\nu^{-1}J^\sigma\bar\iota'(\alpha)\bar\nu=\bar\nu^{-1}\bar\iota'(\bar\alpha)
J^\sigma\bar\nu=\bar\iota(\bar\alpha)J'$, so $J'=J\bar\iota(x)$ for some $x\in K^\times$.  We
compute $J'^*\omega$ in two ways.  By~\ref{item:(F1)} pull-back by $\bar\nu$ is pull-back by $\nu$,
so $(\bar\nu^{-1})^*\omega=\beta_1^{-1}\sigma^*\omega$, and
\[
  J'^*\omega=\bar\nu^*(J^\sigma)^*(\bar\nu^{-1})^*\omega
  =\beta_1^{-1}\,\bar\nu^*\sigma^*(J^*\omega)=\beta_1^{-1}\sigma(r)\,\bar\nu^*\sigma^*\eta
  =\beta_1^{-1}\beta_2\,\sigma(r)\,\eta ;
\]
and $(J\bar\iota(x))^*\omega=\iota(x)^*J^*\omega=r\,\iota(x)^*\eta=\bar x\,r\,\eta$.  Hence
$\sigma(r)=\beta_1\beta_2^{-1}\bar x\,r\doteqa r$.

(c)  Apply $F_\sigma$ to $J^*\omega=r\eta$.  Since $F_\sigma$ commutes with $J^*$ and is
$\sigma$-semilinear, $F_\sigma(J^*\omega)=\sigma(r)g_\sigma\,\omega$ and
$J^*(F_\sigma\omega)=f_\sigma J^*\eta=f_\sigma r'\,\omega$, so
\[
  \sigma(r)\,g_\sigma=f_\sigma\,r' .
\]
By (a) and (b), $g_\sigma\doteqa f_\sigma^{-1}$, $r'\doteqa r^{-1}$ and $\sigma(r)\doteqa r$, so
$r f_\sigma^{-1}\doteqa f_\sigma r^{-1}$, that is, $(r/f_\sigma)^2\in\Qbar^\times$.  As $\mathscr P$ is
torsion-free, $r\doteqa f_\sigma$.

The last assertion holds because $r$ is defined without $\sigma$ and (c) holds for every $\sigma$ as
in \S\ref{sec:9.2}.
\end{proof}

\begin{citedthm}[{\cite[Theorem~2]{Bak26b} (Theorem~5.2 there)}]
Let $\mathsf F$ be a CM field of degree $2d_0$, and let $(X,\iota_X)$, $(Y,\iota_Y)$ be
$\mathsf F$-CM abelian varieties of types $\Phi\ne\Psi$ with good reduction, over a number field
$E_0\subset\Qbar$ containing the Galois closure of $\mathsf F$, in the sense of
\cite[Definition~5.1]{Bak26b}.  Let $u\colon\bar X\to\bar Y$ be an $\mathsf F$-linear isogeny of the
special fibres, defined over a finite field, and define $b_\tau\in\Qpbar^\times$ by
$u^*\omega_{Y,\tau}=b_\tau\,\omega_{X,\tau}$ for generators $\omega_{X,\tau}$, $\omega_{Y,\tau}$ of
the eigenlines.  Then, with $h_0=|\Phi\smallsetminus\Psi|$,
\[
  \trdeg_{\Qbar}\Qbar\bigl(b_\tau:\tau\in\Sigma_{\mathsf F}\bigr)\ \ge\
  \Bigl\lceil\frac{d_0}{h_0}\Bigr\rceil .
\]
\end{citedthm}

The theorem assumes no condition on the ramification of $p$ in $\mathsf F$
\cite[Remark~5.3]{Bak26b}.  (We have written $\mathsf F$, $d_0$, $h_0$ and $E_0$ for the field, the
half-degree, the type distance and the field of definition of \cite[\S5.1]{Bak26b}.)

\begin{lemma}\label{lem:9.2}
In the setting above, $r$ is transcendental over $\Qbar$, and so is $f_\sigma$ for every $\sigma$ as
in \S\ref{sec:9.2} with $\sigma|_K=c$.
\end{lemma}

\begin{proof}
Apply the cited theorem with $\mathsf F=K$, $d_0=1$, $X=(E,\iota)$, $Y=(E,\iota\circ c)$, and $u$ a
nonzero integer multiple of $J$, as described before Lemma~\ref{lem:9.1}; here $\Phi=\{\mathrm
{id}\}$, $\Psi=\{c\}$ and $h_0=1$.  It gives $\trdeg_{\Qbar}\Qbar(b_{\mathrm{id}},b_c)\ge1$.  Since
$b_{\mathrm{id}}$ and $b_c$ are integer multiples of $r'$ and $r$, and $rr'\in\Qbar^\times$ by
Lemma~\ref{lem:9.1}(a), $r$ is transcendental.  By Lemma~\ref{lem:9.1}(c), so is
$f_\sigma$.
\end{proof}

\subsection{Volkenborn integrals and Diamond's function}
\label{sec:9.4}

Let $\cA$ be the set of power series $f(t)=\sum_{j\ge0}c_jt^j$ with coefficients in $\Cp$ that
converge on a closed disc $|t|_p\le\rho$ for some $\rho>1$, that is, $|c_j|_p\rho^j\to0$.  For
$f\in\cA$ put
\[
  \int f(t)\,dt=\sum_{j\ge0}c_jB_j ,
\]
which converges because $|B_j|_p\le p$ and $c_j\to0$.  This is the Volkenborn integral
\cite{Vol72} of $f$ on $\Z_p$, by part (V0) of the next lemma.
If $f\in\cA$ converges on $|t|_p\le\rho$ with $\rho>1$, then so do $f(t+1)$, $f(-t)$ and $f(j+mt)$
for integers $j\ge0$, $m\ge1$, after rearrangement as power series in $t$: for $|t|_p\le\rho$ the
arguments $t+1$, $-t$, $j+mt$ have absolute value at most $\rho$, and the terms of the double series
are bounded by $|c_k|_p\rho^k\to0$, so the rearrangement is allowed.

\begin{lemma}\label{lem:9.3}
Let $f\in\cA$.
\begin{enumerate}[label=\textup{(V\arabic*)},start=0]
\item $\int f(t)\,dt=\lim N^{-1}\sum_{n=0}^{N-1}f(n)$, the limit over positive integers $N$ with
  $|N|_p\to0$; in particular $\int f(t)\,dt=\lim_{m\to\infty}p^{-m}\sum_{n=0}^{p^m-1}f(n)$.
\item $\int f(t+1)\,dt-\int f(t)\,dt=f'(0)$.
\item $\int f(-t)\,dt=\int f(t+1)\,dt$.
\item $\int f(t)\,dt=m^{-1}\sum_{j=0}^{m-1}\int f(j+mt)\,dt$ for every integer $m\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(V0)  For integers $N\ge1$ and $k\ge0$, comparing the coefficients of $t^{k+1}$ in
$\sum_{n=0}^{N-1}te^{nt}=te^{Nt}/(e^t-1)-t/(e^t-1)$ gives
$\sum_{n=0}^{N-1}n^k=(B_{k+1}(N)-B_{k+1})/(k+1)$.  Since $B_{k+1}(x)=\sum_{i=0}^{k+1}\binom{k+1}i
B_ix^{k+1-i}$,
\[
  \frac1N\sum_{n=0}^{N-1}n^k=B_k+\sum_{i=0}^{k-1}\frac1{k+1}\binom{k+1}iB_iN^{k-i} .
\]
As $|1/(k+1)|_p\le k+1$ and $|B_i|_p\le p$, the sum on the right has absolute value at most
$(k+1)p|N|_p$.  Since $f(n)=\sum_kc_kn^k$ converges for every integer $n$,
\[
  \Bigl|\frac1N\sum_{n=0}^{N-1}f(n)-\int f(t)\,dt\Bigr|_p\le p|N|_p\sup_k\,(k+1)|c_k|_p ,
\]
and the supremum is finite because $|c_k|_p\le C\rho^{-k}$ for some $C$ and $\rho>1$.  This tends to
$0$ with $|N|_p$.

(V1)  By (V0) with $N=p^m$, $\int f(t+1)\,dt-\int f(t)\,dt=\lim_m p^{-m}\bigl(f(p^m)-f(0)\bigr)=
f'(0)$, since $f$ is given near $0$ by a convergent power series.

(V2)  For a monomial, $\int(-t)^k\,dt=(-1)^kB_k$ and $\int(t+1)^k\,dt=\sum_i\binom kiB_i=B_k(1)$,
and $B_k(1)=(-1)^kB_k$ because $te^t/(e^t-1)=(-t)/(e^{-t}-1)$.  For general $f$, both sides are
obtained from the monomial case by summing over $k$: the double series
$\sum_k\sum_{i\le k}c_k\binom kiB_i$ has terms of absolute value at most $p|c_k|_p\to0$, so it may be
summed in either order.

(V3)  The integers $0\le n<mp^k$ are the numbers $j+mi$ with $0\le j<m$ and $0\le i<p^k$, each
once.  By (V0) with $N=mp^k$, whose absolute value tends to $0$, and by (V0) for each $f(j+mt)$,
\[
  \int f(t)\,dt=\lim_k\frac1m\sum_{j=0}^{m-1}\frac1{p^k}\sum_{i=0}^{p^k-1}f(j+mi)
  =\frac1m\sum_{j=0}^{m-1}\int f(j+mt)\,dt. \qedhere
\]
\end{proof}

For $x\in\Cp$ with $|x|_p>1$ the function $t\mapsto\Lambda(x+t)$ lies in $\cA$: indeed
$\log_p(x+t)=\log_px+\log_p(1+t/x)$, and the series of $\log_p(1+t/x)$ converges on
$|t|_p\le\rho$ for every $\rho<|x|_p$.  By (V0), the limit defining $G_p(x)$ exists and
\begin{equation}\label{eq:9.6}
  G_p(x)=\int\Lambda(x+t)\,dt\qquad(|x|_p>1).
\end{equation}
By Diamond's expansion \cite[Theorem~6]{Dia77}, as cited in \cite[(15)]{KP24},
$G_p(z)=(z-\frac12)\log_pz-z+\sum_{k\ge1}B_{2k}z^{1-2k}/(2k(2k-1))$ for $|z|_p>1$, the series
converging uniformly on each set $|z|_p\ge\rho>1$; so $G_p$ is continuous on $\{|z|_p>1\}$.

\begin{lemma}\label{lem:9.4}
For every prime $p$ and every $x\in\Cp$ with $|x|_p>1$:
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item $G_p(x+1)-G_p(x)=\log_px$;
\item $G_p(x)+G_p(1-x)=0$;
\item $G_p(x)=\sum_{j=0}^{m-1}G_p\bigl(\frac{x+j}m\bigr)+\bigl(x-\frac12\bigr)\log_pm$ for every
  integer $m\ge1$.
\end{enumerate}
\end{lemma}

These are \cite[Theorems~5, 8 and~7]{Dia77}.

\begin{proof}
(G1) is (V1) applied to $f(t)=\Lambda(x+t)$, since $\Lambda'(z)=\log_pz$.

(G2)  Apply (V2) to $f(t)=\Lambda(-x-t)$, which lies in $\cA$ as $|-x|_p>1$.  Then
$\int f(-t)\,dt=\int\Lambda(-x+t)\,dt=G_p(-x)$.  As $\log_p(-1)=0$ we have $\Lambda(-z)=-\Lambda(z)$,
so $f(1+t)=\Lambda(-(x+1+t))=-\Lambda(x+1+t)$ and $\int f(1+t)\,dt=-G_p(x+1)$.  Hence
$G_p(-x)=-G_p(x+1)$ whenever $|x|_p>1$; replacing $x$ by $x-1$, which has the same absolute value,
gives $G_p(1-x)=-G_p(x)$.

(G3)  Apply (V3) to $f(t)=\Lambda(x+t)$.  For each $j$, $|(x+j)/m|_p\ge|x+j|_p=|x|_p>1$, and the
identity $\Lambda(my)=m\Lambda(y)+my\log_pm$ with $y=(x+j)/m+t$ gives, as power series in $t$,
$f(j+mt)=m\Lambda\bigl(\frac{x+j}m+t\bigr)+m\bigl(\frac{x+j}m+t\bigr)\log_pm$.  Integrating, with
$\int1\,dt=1$ and $\int t\,dt=B_1=-\frac12$,
\[
  G_p(x)=\frac1m\sum_{j=0}^{m-1}\Bigl(m\,G_p\Bigl(\frac{x+j}m\Bigr)+m\Bigl(\frac{x+j}m-\frac12\Bigr)
  \log_pm\Bigr),
\]
and $\sum_{j=0}^{m-1}\bigl(\frac{x+j}m-\frac12\bigr)=x-\frac12$.
\end{proof}

\subsection{Morita's function}
\label{sec:9.5}

\begin{lemma}\label{lem:9.5}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $x\in\Z_p$, $\Gp(x+1)=-x\,\Gp(x)$ if $x\in\Z_p^\times$ and $\Gp(x+1)=-\Gp(x)$ if
  $x\in p\Z_p$.  Moreover $\Gp(0)=1$ and $\Gp(1)=-1$.
\item $\Gp(x)\Gp(1-x)\in\{1,-1\}$ for every $x\in\Z_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  For an integer $n\ge1$ the product formula gives $\Gp(n+1)/\Gp(n)=-n$ if $p\nmid n$ and $-1$ if
$p\mid n$.  On each residue class modulo $p$ both sides of the asserted identity are continuous
functions of $x$, and the integers $n\ge1$ in the class are dense in it; so the identity holds on
$\Z_p$.  The product formula gives $\Gp(1)=-1$, and (a) at $x=0$ gives $\Gp(1)=-\Gp(0)$.

(b)  Put $\pi(x)=\Gp(x)\Gp(1-x)$.  For $x\in\Z_p^\times$, (a) gives $\Gp(x+1)=-x\Gp(x)$ and
$\Gp(1-x)=x\,\Gp(-x)$, so $\pi(x+1)=\Gp(x+1)\Gp(-x)=-\pi(x)$; for $x\in p\Z_p$ it gives
$\Gp(x+1)=-\Gp(x)$ and $\Gp(1-x)=-\Gp(-x)$, so $\pi(x+1)=\pi(x)$.  Since $\pi(0)=\Gp(0)\Gp(1)=-1$,
induction gives $\pi(n)=\pm1$ for every integer $n\ge0$; as $\pi$ is continuous, $\{1,-1\}$ is
closed and the integers $n\ge0$ are dense in $\Z_p$, $\pi(x)=\pm1$ for every $x\in\Z_p$.
\end{proof}

Since $\Gp$ takes values in $\Z_p^\times$, $\log_p\Gp(x)$ is defined, and by
Lemma~\ref{lem:9.5}(b), $\log_p\Gp(1-x)=-\log_p\Gp(x)$.

\begin{lemma}\label{lem:9.6}
For every prime $p$ and every $x\in\Z_p$,
\[
  \log_p\Gp(x)=\sum_{\substack{0\le j<p\\ x+j\notin p\Z_p}}G_p\Bigl(\frac{x+j}p\Bigr).
\]
\end{lemma}

This is the case $n=p$ of \cite[Proposition~11.5.17(4)]{Coh07}, as cited in \cite[(12)]{Fin17};
since $\log_pp=0$, the correction term there vanishes.  We include the proof.

\begin{proof}
Write $H(x)$ for the right side.  Each $(x+j)/p$ occurring in it has absolute value $p>1$, so $H$ is
defined.  On each residue class $x\equiv a\pmod p$ the set of indices $j$ is fixed, and $H$ is a
finite sum of continuous functions of $x$; so $H$ is continuous on $\Z_p$.

\emph{Steps.}  The index sets for $x+1$ and for $x$ differ only in the index $j=p-1$ for $x+1$, which
contributes $G_p((x+p)/p)$ when $x\notin p\Z_p$, and the index $j=0$ for $x$, which contributes
$G_p(x/p)$ under the same condition; the other terms correspond under $j\mapsto j+1$.  By (G1),
\[
  H(x+1)-H(x)=\mathbf 1_{\Z_p^\times}(x)\Bigl(G_p\Bigl(\frac xp+1\Bigr)-G_p\Bigl(\frac xp\Bigr)\Bigr)
  =\mathbf 1_{\Z_p^\times}(x)\log_p\frac xp=\mathbf 1_{\Z_p^\times}(x)\log_px ,
\]
where $\mathbf 1_{\Z_p^\times}$ is the indicator function of $\Z_p^\times$.  By
Lemma~\ref{lem:9.5}(a), and as $\log_p(-1)=0$, $\log_p\Gp(x+1)-\log_p\Gp(x)=\mathbf
1_{\Z_p^\times}(x)\log_px$ as well.

\emph{The base point.}  $\log_p\Gp(0)=0$ by Lemma~\ref{lem:9.5}(a), and
$H(0)=\sum_{j=1}^{p-1}G_p(j/p)$.  For $p$ odd this sum vanishes by (G2), the terms for $j$ and
$p-j\ne j$ cancelling; for $p=2$ it is $G_2(1/2)$, which vanishes by (G2) at $x=1/2$.

So $H$ and $\log_p\Gp$ agree at $0$ and have the same steps; they agree on the integers $n\ge0$ by
induction, and on $\Z_p$ by continuity and density.
\end{proof}

\subsection{Kubota--Leopoldt functions at \texorpdfstring{$s=0$}{s = 0}}
\label{sec:9.6}

\begin{lemma}\label{lem:9.7}
Let $\chi$ be a primitive Dirichlet character of conductor $f$ and let $M\ge1$ be a multiple of $f$.
Then $B_{m,\chi}=M^{m-1}\sum_{a=1}^{M}\chi(a)B_m(a/M)$ for every $m\ge0$.
\end{lemma}

This is \cite[Proposition~4.1]{Was97}; we include the proof.

\begin{proof}
Writing $a=b+if$ with $1\le b\le f$ and $0\le i<M/f$,
\[
  \sum_{a=1}^{M}\chi(a)\frac{te^{at}}{e^{Mt}-1}=\sum_{b=1}^{f}\chi(b)\,te^{bt}\,
  \frac{\sum_{i<M/f}e^{ift}}{e^{Mt}-1}=\sum_{b=1}^{f}\chi(b)\frac{te^{bt}}{e^{ft}-1},
\]
so the left side is $\sum_mB_{m,\chi}t^m/m!$.  On the other hand
$te^{at}/(e^{Mt}-1)=M^{-1}\sum_mB_m(a/M)M^mt^m/m!$, by the definition of $B_m(x)$ with $t$ replaced
by $Mt$.  Comparing coefficients gives the assertion.
\end{proof}

\begin{lemma}\label{lem:9.8}
$L_p(0,\epsilon\omega)=(1-\epsilon(p))\,2h/w$.  So it equals $4h/w$ if $p$ is inert in $K$, $2h/w$ if
$p$ is ramified in $K$, and $0$ if $p$ splits in $K$.
\end{lemma}

\begin{proof}
The character $\epsilon\omega$ is even, since $\epsilon$ and $\omega$ are odd, and the primitive
character attached to $\epsilon\omega\cdot\omega^{-1}$ is $\epsilon$.  By~\eqref{eq:9.1} at $m=1$,
$L_p(0,\epsilon\omega)=-(1-\epsilon(p))B_{1,\epsilon}$.  By Lemma~\ref{lem:9.7} with $M=f=d$
and $m=1$, and as $\sum_a\epsilon(a)=0$, $B_{1,\epsilon}=\sum_{a=1}^{d}\epsilon(a)(a/d-\frac12)=d^{-1}
\sum_{a=1}^{d}\epsilon(a)a$, which is $-2h/w$ by the class number formula in the form
$2hd/w=-\sum_{u=1}^{d}\epsilon(u)u$ \cite[p.~50]{And03} (Andr\'e refers to \cite[Chapter~VII]{Hec81}).
\end{proof}

\begin{lemma}\label{lem:9.9}
Let $\chi$ be an even primitive Dirichlet character, and let $M\ge1$ be divisible by $q$ and by the
conductor of $\chi$.  Then
\[
  \sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-1}(a)\,G_p\Bigl(\frac aM\Bigr)
  =L_p'(0,\chi)+L_p(0,\chi)\log_pM .
\]
\end{lemma}

The identity holds for every prime $p$, $p=2$ included, and for $\chi=1$, whose Kubota--Leopoldt
function has its pole at $s=1$.  For $\chi=\epsilon'\omega$ with $\epsilon'$ odd of conductor prime
to $p$, combined with Lemma~\ref{lem:9.6}, it gives the formula of Ferrero and Greenberg
\cite[Proposition~1]{FG79}, as recovered in \cite[(4.5)]{Zha22} (Proposition~\ref{prop:9.10}
below); the proof below is a computation with the Volkenborn integral.

\begin{proof}
\emph{The radius.}  Put $R_q=|q|_p^{-1}p^{-1/(p-1)}$; then $R_q=p^{(p-2)/(p-1)}>1$ for $p$ odd and
$R_q=2$ for $p=2$.  Fix $\rho$ with $1<\rho<R_q$.  For $1\le a\le M$ with $p\nmid a$ put
$\ell_a(t)=\log_p\langle a\rangle+\log_p(1+Mt/a)$.  Since $q\mid M$ and $|a|_p=1$, on the disc
$|t|_p\le\rho$ we have $|Mt/a|_p\le|q|_p\rho$ and $|\log_p\langle a\rangle|_p\le|q|_p$, so
$\ell_a$ is a power series converging on $|t|_p\le\rho$ (the coefficient of $t^n$ in
$\log_p(1+Mt/a)$ has absolute value at most $|q|_p^n/|n|_p$, and
$(|q|_p\rho)^{n-1}<p^{-(n-1)/(p-1)}\le|n|_p$ because $v_p(n)\le(n-1)/(p-1)$) with
$\|\ell_a\|_\rho\le|q|_p\rho<p^{-1/(p-1)}$, where $\|\cdot\|_\rho$ is the Gauss norm at radius
$\rho$ (the supremum of $|c_j|_p\rho^j$).  For $t\in\Z_p$, $\ell_a(t)=\log_p(a+Mt)$, because
$a+Mt=\omega(a)\langle a\rangle(1+Mt/a)$ and $\log_p\omega(a)=0$.

\emph{The function $Z$.}  For $y\in\Cp$ with $|y|_p\le1$ the series
$e_{a,y}(t)=\exp_p(y\,\ell_a(t))=\sum_{n\ge0}y^n\ell_a(t)^n/n!$ converges in the Banach algebra of
power series converging on $|t|_p\le\rho$, since $\|y^n\ell_a^n/n!\|_\rho\le(|q|_p\rho)^n/|n!|_p$
and $|n!|_p\ge p^{-n/(p-1)}$.  For $f\in\cA$ converging on $|t|_p\le\rho$ we have
$|\int f(t)\,dt|_p\le p\sup_j|c_j|_p\le p\|f\|_\rho$; so the integral may be taken term by term,
and
\[
  \Theta(y)=-\frac1M\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi(a)\int e_{a,y}(t)\,dt
  =\sum_{n\ge0}\theta_n\,y^n,\qquad
  \theta_n=-\frac1{M\,n!}\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi(a)\int\ell_a(t)^n\,dt ,
\]
with $|\theta_n|_p\le|M|_p^{-1}p\,(|q|_p\rho\,p^{1/(p-1)})^n$; as $|q|_p\rho\,p^{1/(p-1)}<1$, the series
converges on a disc of radius greater than $1$.  For $s\in\Z_p\smallsetminus\{1\}$ put
$Z(s)=\Theta(1-s)/(1-s)$.

\emph{Interpolation.}  Let $m\ge1$ and $s=1-m$.  Since $\langle a\rangle\in1+q\Z_p$ and
$|Mt/a|_p<p^{-1/(p-1)}$ on $|t|_p\le\rho$, we have $e_{a,m}(t)=\langle a\rangle^m(1+Mt/a)^m=
\omega(a)^{-m}(a+Mt)^m$, a polynomial in $t$, and $\int(a+Mt)^m\,dt=M^m\int(a/M+t)^m\,dt=
M^mB_m(a/M)$.  So
\[
  Z(1-m)=-\frac{M^{m-1}}m\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-m}(a)\,B_m\Bigl(\frac aM
  \Bigr).
\]
For $p\nmid a$ we have $\chi\omega^{-m}(a)=\chi_{(m)}(a)$: if a prime $l\ne p$ divides $a$ and the
conductor of $\chi$, then $\chi(a)=0$ and $l$ divides the conductor of $\chi_{(m)}$, because $\omega$
has $p$-power conductor; otherwise both sides are the value at $a$ of the same character.  The
conductor of $\chi_{(m)}$ divides the least common multiple of $q$ and the conductor of $\chi$,
hence divides $M$, so by Lemma~\ref{lem:9.7} the sum over all $1\le a\le
M$ of $\chi_{(m)}(a)M^{m-1}B_m(a/M)$ is $B_{m,\chi_{(m)}}$.  If $\chi_{(m)}(p)\ne0$, the conductor of
$\chi_{(m)}$ is prime to $p$ and divides $M$, hence divides $M/p$, and the terms with $a=pb$ give
$\chi_{(m)}(p)p^{m-1}(M/p)^{m-1}\sum_{b=1}^{M/p}\chi_{(m)}(b)B_m(b/(M/p))=\chi_{(m)}(p)p^{m-1}
B_{m,\chi_{(m)}}$, again by Lemma~\ref{lem:9.7}; if $\chi_{(m)}(p)=0$ they vanish.  Hence
\[
  Z(1-m)=-\bigl(1-\chi_{(m)}(p)p^{m-1}\bigr)\frac{B_{m,\chi_{(m)}}}m=L_p(1-m,\chi).
\]
The function $Z$ is continuous on $\Z_p\smallsetminus\{1\}$ and agrees with $L_p(\cdot,\chi)$ on the
dense subset $\{1-m:m\ge1\}$, so $Z=L_p(\cdot,\chi)$ on $\Z_p\smallsetminus\{1\}$.  As $Z$ is given
near $s=0$ by the quotient of a convergent power series in $1-s$ by $1-s$, $L_p(\cdot,\chi)$ is
analytic near $0$ and $L_p'(0,\chi)=Z'(0)$.

\emph{The derivative.}  Differentiating $(1-s)Z(s)=\Theta(1-s)$ at $s=0$ gives
$Z'(0)-Z(0)=-\Theta'(1)=-\sum_{n\ge1}n\theta_n$.  By the termwise integration above, and since
$\sum_{n\ge1}n\,\ell^n/n!=\ell\exp_p(\ell)$ in the Banach algebra,
\[
  -\Theta'(1)=\frac1M\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi(a)\int\ell_a(t)\,e_{a,1}(t)\,dt
  =\frac1M\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-1}(a)\int(a+Mt)\log_p(a+Mt)\,dt ,
\]
where $(a+Mt)\log_p(a+Mt)$ denotes the power series $\omega(a)\,e_{a,1}(t)\,\ell_a(t)$, and where
$e_{a,1}(t)=\omega(a)^{-1}(a+Mt)$.  Likewise $Z(0)=\Theta(1)=-M^{-1}\sum\chi\omega^{-1}(a)\int(a+Mt)
\,dt$.  Hence
\[
  L_p'(0,\chi)=\frac1M\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-1}(a)\int\Lambda(a+Mt)\,dt .
\]
Since $\log_p$ is a homomorphism, $\Lambda(a+Mt)=M\Lambda(a/M+t)+M(a/M+t)\log_pM$ as power series
in $t$, and $|a/M|_p=|M|_p^{-1}>1$.  By~\eqref{eq:9.6} and $\int t\,dt=-\frac12$,
\[
  L_p'(0,\chi)=\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-1}(a)\,G_p\Bigl(\frac aM\Bigr)
  +\log_pM\cdot\frac1M\sum_{\substack{1\le a\le M\\ p\nmid a}}\chi\omega^{-1}(a)\Bigl(a-\frac M2
  \Bigr),
\]
and the last term is $-L_p(0,\chi)\log_pM$, because $\int(a+Mt)\,dt=a-M/2$ and
$L_p(0,\chi)=Z(0)$.  This is the assertion.
\end{proof}

\subsection{Ogus's period}
\label{sec:9.7}

We use the following theorem of Ogus in the form stated by Andr\'e, in \S I.4.6 of the preprint
arXiv:math/0203194v1 of \cite{And03} (pp.~49--50 there), for an elliptic curve $A$ over $\Qbar$ with
complex multiplication by $\Q(\sqrt{-d})$, $-d$ a fundamental discriminant, and with $\epsilon$,
$h$, $w$ and $\langle u/d\rangle$ as in \S\ref{sec:9.1}.  Andr\'e writes
$\Gamma\langle x\rangle$ and $\Gp\langle x\rangle$ for $\Gamma(\langle x\rangle)$ and
$\Gp(\langle x\rangle)$.

\begin{citedthm}[{Ogus, as stated in \cite[Theorem~I.4.6.3]{And03}}]
``There exists a basis $(\omega,\eta)$ of $H^1_\dR(A/\Qbar)$ of eigenvectors under the action of
$\sqrt{-d}$ \textup($\omega$ being the class of a regular differential\textup), and an element
$\gamma\in H_1(A(\C),\Q)$, such that
\[
  \int_\gamma\omega=\sqrt{2i\pi}\prod_{u\in(\Z/d)^\times}\bigl(\Gamma\langle u/d\rangle
  \bigr)^{\epsilon(u)w/4h},\qquad
  \int_\gamma\eta=\sqrt{2i\pi}\prod_{u\in(\Z/d)^\times}\bigl(\Gamma\langle -u/d\rangle
  \bigr)^{\epsilon(u)w/4h}
\]
and such that for every place of $\Qbar$ of residue characteristic $p$ satisfying
$\epsilon(p)=-1$,
\[
  \Psi_v^*(\omega)=p\prod_{u\in(\Z/d)^\times}\bigl(\Gp\langle pu/d\rangle\bigr)^{-\epsilon(u)w/4h}
  \,\eta,\qquad
  \Psi_v^*(\eta)=\prod_{u\in(\Z/d)^\times}\bigl(\Gp\langle -pu/d\rangle\bigr)^{-\epsilon(u)w/4h}
  \,\omega
\]
up to multiplication by some root of unity.''
\end{citedthm}

Andr\'e describes the display as a concatenation of \cite[3.15, 3.9]{Ogu90}, taking into account
the formula $2hd/w=-\sum_{u=1}^d\epsilon(u)u$ \cite[p.~50]{And03}.  Here $\Psi_v$ is the operator
that Andr\'e attaches ``to any lifting $\psi_v$ to $\Gal(\Qpbar/\Q_p)$ of the Frobenius element in
$\Gal(\Q_p^{\rm ur}/\Q_p)$'' as ``a $\psi_v$-linear endomorphism $\Psi_v$ of
$H^1_\dR(A/\Qbar)\otimes\Qpbar$'' \cite[p.~49]{And03}, ``using its crystalline interpretation''
\cite[p.~49, footnote~5]{And03}, with reference to \cite[\S4]{BO83}.  We read $\Psi_v^*$ as the
operator $F_\sigma$ of \S\ref{sec:9.2} with $\sigma=\psi_v$, for a model of $A$ with good
reduction at $v$; Remark~\ref{rem:9.14} below shows that the transcendence statements we draw
from the theorem do not depend on this reading.  Andr\'e's statement covers every place with
$\epsilon(p)=-1$, $p=2$ included; he excludes $p=2$ explicitly only in the ramified analogue
(\S\ref{sec:10}) \cite[p.~50]{And03}, and he uses it at $p=2$, listing $\Gamma_2(1/3)$ among the values whose transcendence his
Conjecture~I.5.3.10 would imply through Theorem~I.5.3.9 \cite[p.~60]{And03}.

Let $E$, $\iota$, $(\omega,\eta)$ and $\sigma$ be as in \S\ref{sec:9.3}, with $p$ inert in
$K$, and let $\varpi$ denote the coefficient $f_\sigma$ of~\eqref{eq:9.3}.  Over $\Qbar$, $E$ has
complex multiplication by $K=\Q(\sqrt{-d})$, and the eigenvectors of $\sqrt{-d}$ in the cited
theorem are algebraic multiples of $\omega$ and $\eta$.  Since $\sigma$ preserves $\Qbar$, replacing
$\omega$ and $\eta$ by algebraic multiples changes $f_\sigma$ by an algebraic factor; and by
Lemma~\ref{lem:9.1}, $[f_\sigma]$ does not depend on $\sigma$.  Rational powers being
defined up to roots of unity, and $\log_p$ vanishing on roots of unity and on $p$, the first
$p$-adic formula of the cited theorem therefore gives
\begin{equation}\label{eq:9.7}
  \log_p\varpi\equiv-\frac w{4h}\sum_{u\in(\Z/d)^\times}\epsilon(u)\log_p\Gp(\langle pu/d\rangle)
  \pmod{\log_p\Qbar^\times},
\end{equation}
with equality when $(\omega,\eta)$ is the basis of the cited theorem and $\sigma=\psi_v$.  Since
$u\mapsto pu$ is a bijection of $(\Z/d)^\times$ and $\epsilon(pu)=\epsilon(p)\epsilon(u)=
-\epsilon(u)$,
\begin{equation}\label{eq:9.8}
  \log_p\varpi\equiv\frac w{4h}\sum_{u\in(\Z/d)^\times}\epsilon(u)\log_p\Gp(\langle u/d\rangle)
  \pmod{\log_p\Qbar^\times},
\end{equation}
again with equality in the normalization of the cited theorem.  We call that normalization
(Andr\'e's basis, $\sigma=\psi_v$, $\Psi_v^*=F_\sigma$) \emph{Andr\'e's normalization}.

\begin{proposition}\label{prop:9.10}
Let $p$ be inert in $K$.  Then
\begin{equation}\label{eq:9.9}
  \sum_{u\in(\Z/d)^\times}\epsilon(u)\log_p\Gp(\langle u/d\rangle)
  =L_p'(0,\epsilon\omega)+L_p(0,\epsilon\omega)\log_pd ,
\end{equation}
and, for $\varpi$ as above,
\begin{equation}\label{eq:9.10}
  \log_p\varpi\equiv\frac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}+\log_pd
  \pmod{\log_p\Qbar^\times},
\end{equation}
with equality in Andr\'e's normalization.
\end{proposition}

The identity~\eqref{eq:9.9} is the formula of Ferrero and Greenberg \cite[Proposition~1]{FG79},
as recovered in \cite[(4.5)]{Zha22}, which holds for every $p\nmid d$.  Kashio and Yoshida state the
congruence~\eqref{eq:9.10}, in the form of a congruence modulo $\Q\log_p\Qbar^\times$ and up to a
sign that depends on their normalization of the Frobenius invariant, for the CM subfields of
$\Q(\mu_n)$ with $p\nmid n$ \cite[\S5, Remark~1]{KY09}, deriving it from \cite[Proposition~2.4]{Ogu90}.  We
give the proof in our normalization.  Kahn and Otsubo prove a $p$-adic version of their refinement of the Gross--Deligne conjecture: for
a motive of rank one and of abelian type, with coefficients in a CM abelian field and over a base
field $k$ containing the relevant roots of unity, they express a power of its $p$-adic de Rham
period through the $p$-adic periods of Fermat curves, as an identity in $B_\dR^\times/k_v^\times$,
where $k_v$ is the completion of $k$ at the place given by an embedding $k\hookrightarrow\Qpbar$
\cite[Theorem~4.44]{KO26}.  By a separate argument, from the Gross--Koblitz formula, they recover a
result of Kashio which, for $p\nmid m$, expresses the images of the $p$-adic periods of the Fermat
curve of degree $m$ under $x\mapsto\varphi^{f}(x)/x$, with $f$ the order of $p$ modulo $m$, as signs, powers
of $p$ and values of Morita's function \cite[Proposition~4.45]{KO26}.  These are identities among
periods; they contain no transcendence statement.

\begin{proof}
\emph{$p$ odd.}  The character $\chi=\epsilon\omega$ is even of conductor $pd$, and
$\chi\omega^{-1}(a)=\epsilon(a)$ for $p\nmid a$.  Apply Lemma~\ref{lem:9.9} with $M=pd$; then
$\log_pM=\log_pd$.  By Lemma~\ref{lem:9.6} with $x=u/d$, for $1\le u\le d-1$ prime to $d$,
\[
  \sum_u\epsilon(u)\log_p\Gp(u/d)=\sum_u\sum_{\substack{0\le j<p\\ p\nmid u+jd}}\epsilon(u)\,
  G_p\Bigl(\frac{u+jd}{pd}\Bigr),
\]
since $u/d+j=(u+jd)/d$ lies in $p\Z_p$ exactly when $p\mid u+jd$.  The map $(u,j)\mapsto a=u+jd$
is a bijection onto the integers $1\le a\le pd$ prime to $d$, the value $a=pd$ being excluded since
$d\ge3$; and $\epsilon(a)=\epsilon(u)$.  The integers $a\le pd$ with $p\nmid a$ and $\gcd(a,d)>1$
have $\epsilon(a)=0$.  So the double sum is the left side of Lemma~\ref{lem:9.9}.

\emph{$p=2$.}  Then $d$ is odd, $\chi=\epsilon\omega$ has conductor $4d$, and we take $M=4d$, with
$\log_2(4d)=\log_2d$.  By Lemma~\ref{lem:9.6}, $\log_2\Gamma_2(u/d)=G_2(b/2d)$, where $b$ is
the odd one of $u$ and $u+d$; as $u$ runs over $1\le u\le d-1$ prime to $d$, $b$ runs over the odd
integers $1\le b\le2d$ prime to $d$, and $\epsilon(b)=\epsilon(u)$.  By (G3) with $m=2$, and
$\log_22=0$, $G_2(b/2d)=G_2(b/4d)+G_2((b+2d)/4d)$, the hypothesis $|b/2d|_2>1$ being satisfied.  As
$b$ runs over these integers, $a\in\{b,b+2d\}$ runs over the odd integers $1\le a\le4d$ prime to
$d$, each once, with $\epsilon(a)=\epsilon(b)$; this gives the left side of Lemma~\ref{lem:9.9}
with $M=4d$.

In both cases~\eqref{eq:9.9} follows, since $\langle u/d\rangle=u/d$.  By
Lemma~\ref{lem:9.8}, $L_p(0,\epsilon\omega)=4h/w$, so $w/4h=1/L_p(0,\epsilon\omega)$,
and~\eqref{eq:9.10} follows from~\eqref{eq:9.8}.
\end{proof}

\begin{remark}\label{rem:9.11}
At $d=4$ (so $w/4h=1$) and $d=3$ ($w/4h=3/2$), \eqref{eq:9.8},
Lemma~\ref{lem:9.5}(b) and Lemma~\ref{lem:9.12} below give $\varpi\doteqa\Gp(1/4)^2$ and
$\varpi\doteqa\Gp(1/3)^3$.  This agrees with \cite[Proposition~5.6]{Bak26c}, which computes the
Frobenius coefficient of the curves $y^2=1-x^4$ and $x^3+y^3=1$ over $\Q$ directly, for $p\equiv3
\pmod4$ and $p\equiv2\pmod3$ respectively, without using Ogus's formula, and finds it in
$\Qbar^\times\Gp(1/4)^2$ and $\Qbar^\times\Gp(1/3)^3$; and with Andr\'e's examples after \cite[Theorem~I.5.3.9]{And03}
(p.~59).  The proofs below use only the congruences~\eqref{eq:9.7}--\eqref{eq:9.10}, and their
transcendence conclusions do not depend on the sign (Remark~\ref{rem:9.14}).
\end{remark}

\subsection{The kernel of the \texorpdfstring{$p$}{p}-adic logarithm}
\label{sec:9.8}

\begin{lemma}\label{lem:9.12}
The kernel of $\log_p\colon\Cp^\times\to\Cp$ consists of the $x$ with $x^n\in p^\Z\mu_\infty$ for
some $n\ge1$, where $\mu_\infty$ is the group of roots of unity; it is contained in $\Qbar^\times$.
Moreover $\log_p(\Qbar^\times)$ is a $\Q$-vector subspace of $\Cp$.
\end{lemma}

\begin{proof}
The stated elements lie in the kernel, as $\log_p$ is a homomorphism vanishing on $p$ and on roots of
unity.  Conversely let $\log_px=0$, and let $v_p(x)=m/n$ with $n\ge1$; the value group of $\Cp$ is
$\Q$.  Then $y=x^np^{-m}$ is a unit with $\log_py=0$.  Write $y=\zeta u$ with $\zeta$ the root of
unity of order prime to $p$ lifting the residue class of $y$ and $u\in1+\mathfrak m_{\Cp}$; then
$\log_pu=0$.  For $k$ large, $u^{p^k}$ lies in the disc $|z-1|_p<p^{-1/(p-1)}$, on which $\log_p$
is injective; so $u^{p^k}=1$, and $x^{np^k}\in p^{mp^k}\mu_\infty$.  Then $x$ is a root of
$X^{np^k}-p^{mp^k}\zeta'$ for a root of unity $\zeta'$, so $x\in\Qbar$.

For the last assertion, $\log_p(\Qbar^\times)$ is a subgroup, and for $x\in\Qbar^\times$ and
integers $m$, $n\ge1$, $\frac mn\log_px=\log_p(y^m)$ for any $y\in\Qbar^\times$ with $y^n=x$.
\end{proof}

In particular, for $x\in\Cp^\times$, $\log_px\in\log_p(\Qbar^\times)$ if and only if
$x\in\Qbar^\times$: if $\log_px=\log_py$ with $y\in\Qbar^\times$, then
$x/y\in\ker\log_p\subset\Qbar^\times$.

\subsection{The theorem at inert primes}
\label{sec:9.9}

\begin{theorem}\label{thm:9.13}
Let $K$ be an imaginary quadratic field of discriminant $-d$, with character $\epsilon$, and let $p$
be a prime inert in $K$, $p=2$ included.  Let $E$ be an elliptic curve with complex multiplication
by $K$ and good reduction at $v$, with $\iota$, an algebraic eigenbasis $(\omega,\eta)$ and $\sigma$ as
in \S\ref{sec:9.3}, and let $\varpi\in\Qpbar^\times$ be defined by $F_\sigma\omega=
\varpi\,\eta$.  Then:
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item $\dfrac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}\equiv\log_p\varpi-\log_pd
  \pmod{\log_p\Qbar^\times}$, with equality in Andr\'e's normalization;
\item $\dfrac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}\in\log_p(\Qbar^\times)$ if and only if
  $\varpi\in\Qbar$;
\item $\dfrac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}\notin\log_p(\Qbar^\times)$.
\end{enumerate}
\end{theorem}

The quotient is defined, since $L_p(0,\epsilon\omega)=4h/w\ne0$ by Lemma~\ref{lem:9.8}.
Statements (A2) and (A3) concern only $L_p(\cdot,\epsilon\omega)$; the curve $E$, which exists by
\S\ref{sec:9.3}, enters only the proof, and by Remark~\ref{rem:9.15} the class of $\varpi$
does not depend on it.

\begin{proof}
(A1) is Proposition~\ref{prop:9.10}.  For (A2), note that $\log_pd\in\log_p(\Qbar^\times)$.
If $L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)\in\log_p(\Qbar^\times)$, then by (A1)
$\log_p\varpi\in\log_p(\Qbar^\times)$, so $\varpi\in\Qbar$ by Lemma~\ref{lem:9.12}; conversely,
if $\varpi\in\Qbar$, then (A1) gives $L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)\in
\log_p(\Qbar^\times)$.  (A3) follows from (A2), because $\varpi=f_\sigma$ is transcendental by
Lemma~\ref{lem:9.2}.
\end{proof}

The transcendence input is \cite[Theorem~2]{Bak26b}, through Lemmas~\ref{lem:9.1}
and~\ref{lem:9.2}; Ogus's formula enters only through~\eqref{eq:9.7}, and the facts on
Volkenborn integrals and Kubota--Leopoldt functions are proved in
\S\S\ref{sec:9.4}--\ref{sec:9.6}.

\begin{remark}\label{rem:9.14}
The statements (A2) and (A3) do not depend on the reading of Andr\'e's operator $\Psi_v$, nor on the
sign in the cited theorem.  If $\Psi_v^*$ is read as $F_\sigma^{-1}$, which is
$\sigma^{-1}$-semilinear, its coefficient $\varpi'$ on $\omega$ is $\sigma^{-1}(g_\sigma)^{-1}$, by
applying $F_\sigma^{-1}$ to~\eqref{eq:9.3}; by Lemma~\ref{lem:9.1},
$\sigma^{-1}(g_\sigma)^{-1}\doteqa\sigma^{-1}(f_\sigma)\doteqa\sigma^{-1}(r)\doteqa r\doteqa\varpi$,
the third step because $\sigma(r)=ar$ with $a\in\Qbar^\times$ gives
$\sigma^{-1}(r)=\sigma^{-1}(a)^{-1}r$.  If the formula~\eqref{eq:9.7} holds with the opposite
overall sign, or with $\langle u/d\rangle$ in place of $\langle pu/d\rangle$, then the argument of
Proposition~\ref{prop:9.10} gives $\log_p\varpi\equiv-\bigl(L_p'(0,\epsilon\omega)/
L_p(0,\epsilon\omega)+\log_pd\bigr)$ modulo $\log_p\Qbar^\times$.  In each case the number $\varpi'$
of the reading satisfies $\varpi'\doteqa\varpi$ and $\log_p\varpi'\equiv\pm(L_p'(0,\epsilon\omega)/
L_p(0,\epsilon\omega)+\log_pd)$, and the proof of (A2) and (A3) applies verbatim.  The sign in (A1)
is the one that agrees with Remark~\ref{rem:9.11}.
\end{remark}

\begin{remark}\label{rem:9.15}
The class $[\varpi]\in\mathscr P$ does not depend on the algebraic eigenbasis, since $\sigma$
preserves $\Qbar$, nor on $\sigma$, by Lemma~\ref{lem:9.1}: the special coefficient $r$ is
defined without $\sigma$, and $f_\sigma\doteqa r$ for every $\sigma$ inducing the arithmetic
Frobenius on $\Q_p^{\rm ur}$.  It does not depend on the curve either.  Let $E_1$, $E_2$ be elliptic
curves with complex multiplication by $K$ and good reduction at $v$, with normalized actions and
algebraic eigenbases $(\omega_i,\eta_i)$, and let $\nu\colon E_1\to E_2$ be an isogeny, defined over a
common finite extension.  As in the proof of Lemma~\ref{lem:9.1}(b), $\nu$ commutes with the
normalized actions, so $\nu^*\omega_2=\beta_1\omega_1$ and $\nu^*\eta_2=\beta_2\eta_1$ with
$\beta_1,\beta_2\in\Qbar^\times$.  Since $F_\sigma$ commutes with $\nu^*$, applying it to the first
identity gives $\varpi_2\beta_2=\sigma(\beta_1)\varpi_1$, so $\varpi_1\doteqa\varpi_2$.
(Alternatively, (A1) for $E_1$ and $E_2$ and Lemma~\ref{lem:9.12} give the same conclusion.)  We write $\varpi_{K,p}$ for this class.
\end{remark}

\subsection{Morita's values at fractions with denominator \texorpdfstring{$d$}{d}}
\label{sec:9.10}

\begin{corollary}\label{cor:9.16}
Let $K$ be an imaginary quadratic field of discriminant $-d$ and $p$ a prime inert in $K$, $p=2$
included.  Put
\[
  \Pi_{K,p}=\prod_{u\in(\Z/d)^\times}\Gp(\langle u/d\rangle)^{\epsilon(u)}.
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pi_{K,p}^w\doteqa\varpi^{4h}$, with $\varpi$ as in Theorem~\textup{\ref{thm:9.13}}, and
  $\log_p\Pi_{K,p}=L_p'(0,\epsilon\omega)+(4h/w)\log_pd$.
\item $\Pi_{K,p}$ is transcendental.  Equivalently, $\prod_{0<u<d/2,\,(u,d)=1}\Gp(u/d)^{\epsilon(u)}$ is
  transcendental.
\end{enumerate}
\end{corollary}

\begin{proof}
(a)  By~\eqref{eq:9.8}, $4h\log_p\varpi\equiv w\log_p\Pi_{K,p}$ modulo
$\log_p\Qbar^\times$, so $\Pi_{K,p}^w/\varpi^{4h}\in\Qbar^\times$ by Lemma~\ref{lem:9.12}.  The
second assertion is~\eqref{eq:9.9} with $L_p(0,\epsilon\omega)=4h/w$ (Lemma~\ref{lem:9.8}).

(b)  If $\Pi_{K,p}$ were algebraic, so would be $\varpi^{4h}$, hence $\varpi$, contrary to
Lemma~\ref{lem:9.2}.  For the second form, $\epsilon(d-u)=-\epsilon(u)$ since $\epsilon$ is
odd, and $\Gp((d-u)/d)=\pm\Gp(u/d)^{-1}$ by Lemma~\ref{lem:9.5}(b); so the factors for $u$ and
$d-u$ are equal up to sign, $u\ne d-u$ because $\gcd(u,d)=1$ and $d\ge3$, and $\Pi_{K,p}$ is $\pm$
the square of the half-product.
\end{proof}

\begin{remark}\label{rem:9.17}
\emph{Instances.}  For $d=4$ and $p\equiv3\pmod4$, $\Pi_{K,p}=\Gp(1/4)/\Gp(3/4)\doteqa\Gp(1/4)^2$, and
for $d=3$ and $p\equiv2\pmod3$, $p=2$ included, $\Pi_{K,p}=\Gp(1/3)/\Gp(2/3)\doteqa\Gp(1/3)^2$; so
Corollary~\ref{cor:9.16} contains \cite[Theorem~1]{Bak26c}.  The following instances are not
cases of \cite[Theorem~2]{Bak26c}, which assumes $p^a\equiv-1\pmod N$ for some $a\ge1$ at the
denominator $N$; in each, $-1$ does not lie in the subgroup of $(\Z/d)^\times$ generated by $p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(d,p)=(8,5)$, $K=\Q(\sqrt{-2})$: $\epsilon$ is $+1$ at $1,3$ and $-1$ at $5,7$, and
  $\Pi_{K,5}\doteqa(\Gamma_5(1/8)\Gamma_5(3/8))^2$.  As $5^2\equiv1\pmod8$, the Gross--Koblitz
  formula in the form of \cite[(1.1)]{Bak26c} (from \cite[Theorem~1.7]{GK79} and
  \cite[Theorem~4]{Rob01}) gives $\Gamma_5(1/8)\Gamma_5(5/8)$, $\Gamma_5(3/8)\Gamma_5(7/8)\in
  \Qbar^\times$; with Lemma~\ref{lem:9.5}(b), $\Gamma_5(3/8)\doteqa\Gamma_5(1/8)$.  Hence
  $\Gamma_5(1/8)$ is transcendental, and $\trdeg_{\Qbar}\Qbar(\Gamma_5(j/8):j\text{ odd})=1$.
\item $(d,p)=(15,7)$, $K=\Q(\sqrt{-15})$: $\epsilon$ is $+1$ at $1,2,4,8$ and $-1$ at
  $7,11,13,14$, and $\Gamma_7(1/15)\Gamma_7(2/15)\Gamma_7(4/15)/\Gamma_7(7/15)$ is transcendental.
\item $(d,p)=(20,11)$ and $(20,13)$, $K=\Q(\sqrt{-5})$: $\epsilon$ is $+1$ exactly at $u\equiv
  1,3,7,9\pmod{20}$, and $\prod_{u\in\{1,3,7,9\}}\Gp(u/20)$ is transcendental for $p=11$ and $p=13$.
\end{enumerate}
The transcendence of $\Gamma_5(1/8)$ is also Corollary~\ref{cor:30.1}, obtained there by
another route.
\end{remark}

\begin{remark}\label{rem:9.18}
At $d=4$ and $d=3$ the identity~\eqref{eq:9.9} alone, with Lemma~\ref{lem:9.5}(b), gives
\begin{align*}
  \frac{L_p'(0,\chi_{-4}\omega)}{L_p(0,\chi_{-4}\omega)}&=2\log_p\Gp(1/4)-2\log_p2
  &&(p\equiv3\pmod4),\\
  \frac{L_p'(0,\chi_{-3}\omega)}{L_p(0,\chi_{-3}\omega)}&=3\log_p\Gp(1/3)-\log_p3
  &&(p\equiv2\pmod3),
\end{align*}
where $\chi_{-4}$ and $\chi_{-3}$ are the characters of $\Q(i)$ and $\Q(\sqrt{-3})$; at $p=2$ the
second formula holds with $\log_23\ne0$.  So at these two discriminants (A3) is equivalent to the
transcendence of $\Gp(1/4)$, respectively $\Gp(1/3)$, by Lemma~\ref{lem:9.12}, without
Ogus's formula; with \cite[Theorem~1]{Bak26c} this gives a second proof of (A3) there.
\end{remark}

\begin{corollary}\label{cor:9.19}
Let $p$ be inert in $K$, $p=2$ included, and put
\[
  D_{K,p}=\sum_{\substack{1\le a\le pd\\ p\nmid a}}\epsilon(a)\,G_p\Bigl(\frac a{pd}\Bigr).
\]
Then $D_{K,p}\equiv(4h/w)\log_p\varpi$ modulo $\log_p\Qbar^\times$, with $\varpi$ as in
Theorem~\textup{\ref{thm:9.13}} and with equality in Andr\'e's normalization, and
$D_{K,p}\notin\log_p(\Qbar^\times)$.  For $p=2$ the sum with $4d$ in place of $pd$ has the same
value.
\end{corollary}

\begin{proof}
For $p$ odd, Lemma~\ref{lem:9.9} with $\chi=\epsilon\omega$ and $M=pd$ gives
$D_{K,p}=L_p'(0,\epsilon\omega)+L_p(0,\epsilon\omega)\log_pd$.  For $p=2$, (G3) with $m=2$ and
$\log_22=0$ rewrites $D_{K,2}$, a sum over the odd $b\le2d$, as the corresponding sum over the odd
$a\le4d$ with denominator $4d$, as in the proof of Proposition~\ref{prop:9.10}; this is the last
assertion, and Lemma~\ref{lem:9.9} with $M=4d$ gives the same formula.  In
both cases $D_{K,p}=L_p(0,\epsilon\omega)\bigl(L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)+
\log_pd\bigr)$, with $L_p(0,\epsilon\omega)=4h/w$, which is the first assertion by~(A1).  If
$D_{K,p}$ lay in $\log_p(\Qbar^\times)$, so would $L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)$, as
$\log_p(\Qbar^\times)$ is a $\Q$-vector space containing $\log_pd$ (Lemma~\ref{lem:9.12});
this contradicts~(A3).
\end{proof}

At an inert prime the values of $G_p$ at fractions with denominator $d$ are not defined, since
these fractions lie in $\Z_p$; the natural denominator is $pd$, and
Lemma~\ref{lem:9.6} relates these values to $\Gp(u/d)$.  At a ramified prime $p$ the
fractions $u/d$ have absolute value $p$, and the corresponding statement is
Corollary~\ref{cor:10.7}.

\section{Ramified primes}
\label{sec:10}

In this section $p$ is an odd prime ramified in $K$.  Then $p$ divides $d$ exactly once; write
$d=pd'$.  The results are of two kinds, which we keep apart: Proposition~\ref{prop:10.3}, which
identifies the coefficient of a Frobenius lift with the special coefficient and assumes nothing
beyond the setting of \S\ref{sec:9.3}; and Theorem~\ref{thm:10.6} and
Corollary~\ref{cor:10.7}, which assume a formula stated by Andr\'e for the ramified case.

\subsection{Frobenius lifts at a ramified prime}
\label{sec:10.1}

Let $\psi$ be an automorphism of $\Qpbar$ that induces the arithmetic Frobenius on $\Q_p^{\rm ur}$
(an element of degree one of the Weil group of $\Q_p$).  It maps $\mu_d$ to itself; let
$t_\psi\in(\Z/d)^\times$ be the class with $\psi(\zeta)=\zeta^{t_\psi}$ for $\zeta\in\mu_d$, and put
$\epsilon(\psi)=\epsilon(t_\psi)$ and $\langle\psi u/d\rangle=\langle t_\psi u/d\rangle$ for
$u\in(\Z/d)^\times$.  By the Chinese remainder theorem $(\Z/d)^\times=(\Z/p)^\times\times
(\Z/d')^\times$, and $\epsilon=\epsilon_p\epsilon'$ with characters $\epsilon_p$ of $(\Z/p)^\times$
and $\epsilon'$ of $(\Z/d')^\times$.

\begin{lemma}\label{lem:10.1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\psi(\sqrt{-d})=\epsilon(\psi)\sqrt{-d}$; so $\psi|_K=c$ if and only if $\epsilon(\psi)=-1$.
\item The class $t_\psi$ corresponds to $(a_\psi,p)$, where $a_\psi\in(\Z/p)^\times$ describes the
  action of $\psi$ on $\mu_p$; and for every $a\in(\Z/p)^\times$ there is such a $\psi$ with
  $a_\psi=a$.
\item There is such a $\psi$ with $\psi|_K=c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  $\sqrt{-d}$ lies in $\Q(\zeta_d)\subset\Qbar$, and the automorphism $\zeta_d\mapsto\zeta_d^t$
of $\Q(\zeta_d)$ maps $\sqrt{-d}$ to $\epsilon(t)\sqrt{-d}$, by the definition of $\epsilon$ through
$K\subset\Q(\zeta_d)$; $\psi$ acts on $\Q(\zeta_d)$ by $\zeta_d\mapsto\zeta_d^{t_\psi}$.

(b)  The group $\mu_{d'}$ lies in $\Q_p^{\rm ur}$, as $p\nmid d'$, and $\psi$ acts on it by
$\zeta\mapsto\zeta^p$.  The extension $\Q_p(\mu_p)/\Q_p$ is totally ramified of degree $p-1$, the
$p$-th cyclotomic polynomial being Eisenstein at $p$ after the substitution $x\mapsto x+1$, and
$\Gal(\Q_p(\mu_p)/\Q_p)\cong(\Z/p)^\times$.  A totally ramified and an unramified Galois extension
of $\Q_p$ meet in $\Q_p$, so $\Gal(\Q_p^{\rm ur}(\mu_p)/\Q_p)=\Gal(\Q_p^{\rm ur}/\Q_p)\times
\Gal(\Q_p(\mu_p)/\Q_p)$.  The element (arithmetic Frobenius, $a$) of this group extends to an
automorphism of the algebraic closure $\Qpbar$.

(c)  Since $\epsilon$ has conductor $d$ and $p\mid d$, $\epsilon_p$ is nontrivial and takes the
value $-1$; and $\epsilon'(p)=\pm1$, as $p\nmid d'$.  Choose $a$ with $\epsilon_p(a)=-\epsilon'(p)$
and $\psi$ as in (b); then $\epsilon(\psi)=\epsilon_p(a)\epsilon'(p)=-1$, and (a) applies.
\end{proof}

\begin{lemma}\label{lem:10.2}
Let $p=3$, let $n\ge1$ be prime to $3$ with $-3n$ a fundamental discriminant, let
$K=\Q(\sqrt{-3n})$, and let $\psi$ be as above and act by $-1$ on $\mu_{3^\infty}$, as in
\S\ref{sec:8.1}.  Then $\epsilon(\psi)=-\epsilon'(3)$, and $\epsilon'(3)=(\frac n3)$.  Hence
$\psi|_K=c$ if and only if $(\frac n3)=1$; in particular $\psi|_K=c$ for $n=1$.
\end{lemma}

\begin{proof}
Here $d'=n$, and $t_\psi$ corresponds to $(-1,3)$ by Lemma~\ref{lem:10.1}(b).  The character
$\epsilon_3$ of $(\Z/3)^\times$ is nontrivial, so $\epsilon_3(-1)=-1$ and
$\epsilon(\psi)=-\epsilon'(3)$.  Writing $\chi_D$ for the Kronecker character $(\frac D\cdot)$ of a
fundamental discriminant $D$, a primitive character of conductor $|D|$, we have
$\epsilon=\chi_{-3n}=\chi_{-3}\chi_n$, with $n$ a fundamental discriminant, so $\epsilon'=\chi_n$
and $\epsilon'(3)=\chi_n(3)=(\frac n3)$.  (Here $\chi_D$ is a character of conductor $|D|$
\cite[\S2]{Lem25}, and $\chi_{-3n}=\chi_{-3}\chi_n$: both sides are completely multiplicative, and
they agree at $-1$, at the odd primes by multiplicativity of the Legendre symbol, and at $2$, where
both vanish if $n$ is even and otherwise $\chi_D(2)$ depends multiplicatively on
$D\bmod8\in\{1,5\}$; see also \cite[Chapter~5]{Dav00}.)  For $n=1$, $\epsilon'$ is the trivial
character and $\epsilon(\psi)=-1$ without this citation.  The last assertion is
Lemma~\ref{lem:10.1}(a).
\end{proof}

\subsection{The special coefficient at a ramified prime}
\label{sec:10.2}

Let $E$, $\iota$, $(\omega,\eta)$, $J$ and $r$ be as in \S\ref{sec:9.3}, now with $p$ odd and
ramified in $K$, and let $\psi$ be as in \S\ref{sec:10.1} with $\psi|_K=c$.  By
\eqref{eq:9.3} with $\sigma=\psi$ there is $\kappa_\psi\in\Qpbar^\times$ with
\[
  F_\psi\,\omega=\kappa_\psi\,\eta .
\]

\begin{proposition}\label{prop:10.3}
Let $p$ be an odd prime ramified in $K$, and let $E$, $\iota$ and $J$ be as in
\S\ref{sec:9.3}: $E$ is an elliptic curve over a number field $F'\supset K$ with
$\End^0(E_{\Qbar})\cong K$ and good reduction at $v$, $\iota$ is normalized, and $J$
satisfies~\eqref{eq:9.4}.  For every automorphism $\psi$ of $\Qpbar$ that induces the arithmetic
Frobenius on $\Q_p^{\rm ur}$ and restricts to complex conjugation on $K$, and every algebraic
eigenbasis $(\omega,\eta)$, the coefficient $\kappa_\psi$ defined by $F_\psi\omega=\kappa_\psi\eta$
satisfies $\kappa_\psi\doteqa r$, with $r$ as in~\eqref{eq:9.5}, and $\kappa_\psi$ is transcendental
over $\Qbar$.  Such $\psi$ exist by Lemma~\ref{lem:10.1}\textup{(c)}.
\end{proposition}

\begin{proof}
The setting of \S\ref{sec:9.3} allows $p$ odd and ramified in $K$ and any $\sigma$ as in
\S\ref{sec:9.2} with $\sigma|_K=c$; take $\sigma=\psi$.  Then $\kappa_\psi=f_\psi$, and
$\kappa_\psi\doteqa r$ is Lemma~\ref{lem:9.1}(c).  Transcendence is Lemma~\ref{lem:9.2},
that is, \cite[Theorem~2]{Bak26b}, which assumes no condition on the ramification of $p$ in $K$
\cite[Remark~5.3]{Bak26b}.  Every fact used, (F1), (F2) and the transport of
\S\ref{sec:9.2}, holds at an arbitrary ramification index.
\end{proof}

\begin{remark}\label{rem:10.4}
Let $n$, $A$ and $\psi$ be as in Andr\'e's example quoted in \S\ref{sec:8.1}, so that $p=3$,
$K=\Q(\sqrt{-3n})$ and $\psi$ acts by $-1$ on $\mu_{3^\infty}$, and assume $(\frac n3)=1$, for
instance $n=1$.  By Lemma~\ref{lem:10.2}, $\psi|_K=c$, and Proposition~\ref{prop:10.3}
applies to $\psi$: for a model of $A$ with good reduction at the place determined by
$k_0\hookrightarrow\Cp$ and an algebraic eigenbasis $(\omega,\eta)$, the coefficient $\kappa_\psi$
of $F_\psi$ satisfies $\kappa_\psi\doteqa r$ and is transcendental; by
the computation in Remark~\ref{rem:9.14}, which uses only Lemma~\ref{lem:9.1} and so
applies with $\sigma=\psi$, the same holds for the coefficient of
$F_\psi^{-1}$.  Andr\'e's number $\kappa$ in~\eqref{eq:8.1} is defined by $\Psi_v^*(\omega)=\kappa\eta$,
for the $\psi$-linear operator $\Psi_v$ attached to $\psi$ through crystalline cohomology
\cite[p.~49 and footnote~5]{And03}.  When $\Psi_v^*$ is read as $F_\psi$, as in
\S\ref{sec:9.7}, and $(\omega,\eta)$ is Andr\'e's basis, $\kappa=\kappa_\psi$.
Under either reading, therefore, $\kappa$ is transcendental for every $n$ with $(\frac n3)=1$; this
includes $n=1$, for which \cite[I.4.6.4]{And03} states that $\kappa$ is algebraic (see
Proposition~\ref{prop:8.1}), and $n=13$ and $28$, to which the general statement there for $(\frac n3)=1$
\cite[\S I.4.6.4, p.~51]{And03} applies.
Proposition~\ref{prop:10.3} does not use the formula~\eqref{eq:8.1}, and the results of
Section~\ref{sec:8} do not use the identification of $\kappa$ with $\kappa_\psi$.  When
$(\frac n3)=-1$, $\psi$ restricts to the identity on $K$; then $\iota(x)^*F_\psi\omega=xF_\psi\omega$ for
$x\in K$, so $F_\psi$ maps $\omega$ into $\Qpbar\omega$, no coefficient $\kappa_\psi$ is defined, and
Proposition~\ref{prop:10.3} does not apply.
\end{remark}

\subsection{The Diamond form at a ramified prime}
\label{sec:10.3}

\begin{lemma}\label{lem:10.5}
Let $p$ be odd and ramified in $K$.  Then $L_p(0,\epsilon\omega)=2h/w\ne0$, and
\[
  \sum_{u\in(\Z/d)^\times}\epsilon(u)\,G_p(\langle u/d\rangle)=L_p'(0,\epsilon\omega)+\frac{2h}w
  \log_pd .
\]
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lem:9.8}.  Let $\chi$ be the primitive character attached to the
even character $\epsilon\omega$.  Its conductor divides $d$, since $\epsilon_p\omega$ is a character
of $(\Z/p)^\times$; and $q=p$ divides $d$.  Apply Lemma~\ref{lem:9.9} with $M=d$.  For $a$ prime to
$d$, $\chi\omega^{-1}(a)=\epsilon(a)$.  For $1\le a\le d$ with $p\nmid a$ and $\gcd(a,d)>1$, a prime
$l\ne p$ divides $a$ and $d'$; then $\epsilon(a)=0$, and $\chi(a)=0$ because $l$ divides the
conductor of $\chi$, $\omega$ having $p$-power conductor.  So the left side of
Lemma~\ref{lem:9.9} is $\sum_{u\in(\Z/d)^\times}\epsilon(u)G_p(u/d)$, with $|u/d|_p=p>1$, and
$\langle u/d\rangle=u/d$.  When $(d,p)=(3,3)$, $\epsilon\omega$ is trivial and $\chi=1$, which
Lemma~\ref{lem:9.9} allows.
\end{proof}

\subsection{The logarithmic derivative, assuming Andr\'e's formula}
\label{sec:10.4}

For the ramified case Andr\'e states the following recipe \cite[\S I.4.6.4, p.~50]{And03}: for
$p\ne2$, replace $\log_p\Gp\langle\psi u/d\rangle$ in Ogus' formula by $G_p(\langle\psi
u/d\rangle)-G_p(\langle u/d\rangle)$.  He bases it on Coleman's computation \cite[6.5]{Col90}, as
simplified in the unpublished thesis of Urfels (Strasbourg, 1998) (p.~50 there); at $p=3$ it is the
display~\eqref{eq:8.1}, with the factor $\epsilon(u)$ read inside the sum.  For $\psi$ as in
\S\ref{sec:10.1} and an algebraic eigenbasis $(\omega,\eta)$, the resulting formula for the
coefficient $\kappa_\psi$ of \S\ref{sec:10.2} reads
\begin{equation}\label{eq:A}
  \log_p\kappa_\psi=-\frac w{4h}\sum_{u\in(\Z/d)^\times}\epsilon(u)\Bigl(G_p(\langle\psi u/d\rangle)
  -G_p(\langle u/d\rangle)\Bigr). \tag{A}
\end{equation}

\begin{theorem}\label{thm:10.6}
Let $p$ be an odd prime ramified in the imaginary quadratic field $K$, let $E$ be an elliptic curve
with complex multiplication by $K$ and good reduction at $v$, with an algebraic eigenbasis
$(\omega,\eta)$, and let $\psi$ be an automorphism of $\Qpbar$ that induces the arithmetic Frobenius
on $\Q_p^{\rm ur}$ and restricts to complex conjugation on $K$.  Assume that the coefficient
$\kappa_\psi$ defined by $F_\psi\omega=\kappa_\psi\eta$ satisfies Andr\'e's
formula~\eqref{eq:A}.  Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\log_p\kappa_\psi=\dfrac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}+\log_pd$;
\item $\dfrac{L_p'(0,\epsilon\omega)}{L_p(0,\epsilon\omega)}\notin\log_p(\Qbar^\times)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:10.1}(a), $\epsilon(t_\psi)=-1$.  The substitution $u'=t_\psi u$ gives
$\sum_u\epsilon(u)G_p(\langle\psi u/d\rangle)=\sum_{u'}\epsilon(t_\psi^{-1}u')G_p(\langle u'/d\rangle)
=-\Sigma_\epsilon$, where $\Sigma_\epsilon=\sum_u\epsilon(u)G_p(\langle u/d\rangle)$.  So~\eqref{eq:A}
reads $\log_p\kappa_\psi=(w/2h)\Sigma_\epsilon$.  By Lemma~\ref{lem:10.5},
$\Sigma_\epsilon=L_p'(0,\epsilon\omega)+(2h/w)\log_pd$
and $L_p(0,\epsilon\omega)=2h/w$; this gives (a).  If
$L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)=\log_pa$ with $a\in\Qbar^\times$, then
$\log_p(\kappa_\psi/ad)=0$, so $\kappa_\psi\in\Qbar$ by Lemma~\ref{lem:9.12}, contrary
to Proposition~\ref{prop:10.3}; this gives (b).
\end{proof}

The transcendence of $\kappa_\psi$ (Proposition~\ref{prop:10.3}) and the identity
$\kappa_\psi\doteqa r$ do not depend on~\eqref{eq:A}; only the identification of
$\log_p\kappa_\psi$ with the logarithmic derivative does.  For $p=3$, part~(a) is the first equality
of~\eqref{eq:8.3} with $L_3(s,\epsilon\omega)$ in place of Andr\'e's $L_3(s,\epsilon)$, since
$\log_3d=\log_3n$; compare Remark~\ref{rem:8.2}.  Part~(b) uses~\eqref{eq:A} only modulo
$\log_p\Qbar^\times$.  Replacing $\omega$, $\eta$ by $a\omega$, $b\eta$ with $a,b\in\Qbar^\times$
replaces $\kappa_\psi$ by $\psi(a)b^{-1}\kappa_\psi$, so~\eqref{eq:A} holds for some algebraic
eigenbasis if and only if it holds modulo $\log_p\Qbar^\times$ for one, and then for every,
algebraic eigenbasis.

\begin{corollary}\label{cor:10.7}
Let $p$, $K$, $E$, $(\omega,\eta)$ and $\psi$ be as in Theorem~\textup{\ref{thm:10.6}}, and assume
that $\kappa_\psi$ satisfies~\eqref{eq:A}.  Then
\[
  \sum_{u\in(\Z/d)^\times}\epsilon(u)\,G_p(\langle u/d\rangle)=\frac{2h}w\log_p\kappa_\psi\notin
  \log_p(\Qbar^\times).
\]
In particular, for $K=\Q(\sqrt{-3})$ and $p=3$, under this assumption, $G_3(1/3)\notin
\log_3(\Qbar^\times)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:10.5} and Theorem~\ref{thm:10.6}(a) the sum is $(2h/w)\bigl(L_p'(0,\epsilon\omega)/
L_p(0,\epsilon\omega)+\log_pd\bigr)=(2h/w)\log_p\kappa_\psi$.  If it lay in $\log_p(\Qbar^\times)$, so
would $L_p'(0,\epsilon\omega)/L_p(0,\epsilon\omega)$, by Lemma~\ref{lem:9.12}, contrary to
Theorem~\ref{thm:10.6}(b).  For $d=3$ the sum is $G_3(1/3)-G_3(2/3)=2G_3(1/3)$, by (G2).
\end{proof}

\section{The Eisenstein series of weight six at the curve \texorpdfstring{$y^2=x^3+1$}{y\^{}2=x\^{}3+1}}
\label{sec:11}

Let $E_0$ be the elliptic curve $y^2=x^3+1$ and let $p\ge5$ be a prime with $p\equiv2\pmod 3$, so that $E_0$ has
supersingular reduction at $p$ and $j(E_0)=0$.  This section studies the Frobenius-equivariant primitive of the
Eisenstein series $E_k$ of weight $k\ge4$ on the modular curve, at the point $E_0$, in the supersingular residue disc
of $j=0$.  On that disc we use the family $E_a\colon y^2=x^3+ax+1$, whose Gauss--Manin connection is solved by the
hypergeometric series ${}_2F_1(\tfrac1{12},\tfrac7{12};\tfrac23;z)$ and ${}_2F_1(\tfrac5{12},\tfrac{11}{12};\tfrac43;z)$
in the variable $z=-4a^3/27=j/(j-1728)$ (Proposition~\ref{prop:11.7}).  Every subgroup $C$ of order $p$ of
$E_0$ gives a curve $E_0/C$ with complex multiplication by the order of conductor $p$ in $\Q(\sqrt{-3})$, and all
$p+1$ of these curves lie in the residue disc of $E_0$.  Theorem~\ref{thm:11.12} shows, under the inputs listed in \S\ref{sec:11.2}, that the Hecke
operator $T_p$ then turns the eigen-equation of the primitive into a formula for its value at $E_0$: in weight six, the constant
of integration $c_6$ is a rational multiple of the sum of one explicit power series over the $(p+1)/3$ CM points of
conductor $p$.  Theorem~\ref{thm:11.17} is the corresponding formula at the primes $p\equiv1\pmod3$.
Theorem~\ref{thm:11.13} shows that the CM points are exactly the zeros of
${}_2F_1(\tfrac1{12},\tfrac7{12};\tfrac23;z)$ of valuation $3/(p+1)$, and expresses, under (CT), at each of them separately, the
twelfth power of the entry $\beta$ of the crystalline Frobenius of $E_0$ through the second series and an algebraic
number; by Lemma~\ref{lem:11.4}, under (Cl)(e), (f), $\beta$ is an algebraic multiple of $\Gamma_p(1/3)^{-3}$, where $\Gamma_p$ is
Morita's $p$-adic gamma function.  So $\Gamma_p(1/3)$, up to an algebraic factor, is read at each CM point of conductor
$p$ in the disc, and $c_6$ is read as the sum over the same points.  Lemma~\ref{lem:11.47} computes the fibre of a
syntomic class with coefficients at any point of good reduction, supersingular points included, as the value of the
Frobenius-equivariant primitive, and Proposition~\ref{prop:11.58} deduces, under the hypotheses named there, that
$c_6=r\,\zeta_p(3)$ with one rational number $r$ for all $p$; by Corollary~\ref{cor:11.59}, which rests on a
computer-assisted computation at $p=5$, $r\ne0$.  Theorem~\ref{thm:11.66} determines $r$, with a computer-assisted step: $r=-21\varepsilon/4$, that is,
$\sum_{i=1}^h\mathscr L(z_i)=\frac{56}{27}\,p\,(p^2-1)\,Z_p(3)$ at every such $p$, with $Z_p(3)$ as in
\S\ref{sec:11.15}; its proof computes the complex
regulator through the real Deligne--Beilinson class of the fibre of the Eisenstein class at $E_0$.  \S\ref{sec:11.11} treats the Hecke operators $T_\ell$, $\ell\ne p$: at $p=5$ every curve
isogenous to $E_0$ lies in the residue disc of $E_0$, the isogenies reduce to the elements of norm $\ell$ of the quaternion
order $\End(\bar E_0)$, and, under Eichler's theta-series input, the sum of their actions on the invariant line is the
eigenvalue $a_\ell$ of the newform of weight $6$ and level $5$ (Theorem~\ref{thm:11.22}), and $c_6$ is given by an explicit formula at the single rational point $z=125/121$
(Theorem~\ref{thm:11.24}); at the CM points of conductor $p^2$ the reduced isogenies lie in $\cO_K$, and $c_6$ is a
rational multiple of the sum of $\mathscr L$ over them (Proposition~\ref{prop:11.25}).
\S\ref{sec:11.12} treats the CM points of conductor $p^m$ for every $m\ge1$: at each of them, the sum of
$\mathscr L$ over the $p$ CM points of conductor $p^{m+1}$ above it is a combination with rational coefficients of
$\mathscr L$ at the point, of $\mathscr L$ at the point of conductor $p^{m-1}$ below it and of
$\sum_i\mathscr L(z_i)$ (Theorem~\ref{thm:11.27}); in the corresponding relations for the whole primitive,
$c_6$ and $\beta$ occur in systems with no common unknown (Proposition~\ref{prop:11.30}).
\S\ref{sec:11.13} shows that for $\nu\in\cO_K$ prime to $p$ the isogenies with kernel lifting $\ker\nu$ act on the disc by power
series fixing $E_0$, under which the two solutions of the Gauss--Manin connection are multiplied by explicit series, and whose
finite orbits are exactly $\{0\}$ and the sets of CM points of conductor $p^m$ (Theorem~\ref{thm:11.33},
Proposition~\ref{prop:11.34}); in particular $F_1$ vanishes at the CM points of odd and $F_2$ at those of even level, with
no crystalline input (Corollary~\ref{cor:11.35}).  It also gives a coset form of the interpolation inequality of
\cite{Bak26c} (Theorem~\ref{thm:11.39}) and a datum on which every Hecke trace vanishes (Proposition~\ref{prop:11.41}).

\subsection{Notation}
\label{sec:11.1}

Throughout this section $p\ge5$ is a prime with $p\equiv2\pmod3$.  We write $K=\Q(\sqrt{-3})$ and $\cO_K=\Z[\zeta_3]$;
the prime $p$ is inert in $K$.  We fix an algebraic closure $\Qbar$ of $\Q$ inside $\Cp$, and $v$ is the valuation of
$\Cp$ with $v(p)=1$.  The letter $k$ denotes a weight in this section, and $n$ is defined by $k=2n+2$; the level is
written $N$; none of the symbols of the exclusion theorem occurs here.

\emph{The curve and the family.}  Let $E_0\colon y^2=x^3+1$ and, for $a$ in the open disc
$D:=\{a\in\Cp:\ v(a)>0\}$, let $E_a\colon y^2=x^3+ax+1$.  Put $\Delta_0:=4a^3+27$, which is a unit on $D$.  Let
$\omega_a:=dx/y$ and $\omega'_a:=x\,dx/y$, and let $\omega_0,\omega_0'$ be their values at $a=0$.  We write
$\langle\ ,\ \rangle$ for the cup-product pairing on $H^1_{\dR}$, normalized by the residue at the point at
infinity, and put $\varepsilon:=\langle\omega_a,\omega'_a\rangle$.  The cube root of unity $\zeta_3$ acts on $E_0$ by
$[\zeta_3](x,y)=(\zeta_3x,y)$; then $[\zeta_3]^*\omega_0=\zeta_3\omega_0$ and $[\zeta_3]^*\omega_0'=\zeta_3^2\omega_0'$.

\emph{The parameter.}  $z:=-4a^3/27$.  Since $j(E_a)=1728\cdot4a^3/(4a^3+27)$, one has $z=j/(j-1728)$ and
$\Delta_0=27(1-z)$.

\emph{Gauss--Manin.}  $\cH$ is the relative de Rham cohomology $H^1_{\dR}$ of the family, with its Gauss--Manin
connection $\nabla$.  On $D$ let $h_1,h_2$ be the horizontal frame of $\cH$ with $h_1(0)=\omega_0$ and
$h_2(0)=\omega_0'$ (it exists by Proposition~\ref{prop:11.7}(c)), define the matrix $T(a)$ by
$(\omega_a,\omega'_a)^{t}=T(a)\,(h_1,h_2)^{t}$, so that $T(0)=1$, and let
$P_a\colon H^1_{\dR}(E_0)\to H^1_{\dR}(E_a)$ be parallel transport, $h_i(0)\mapsto h_i(a)$.  We use the same letter for
the induced maps on symmetric powers.

\emph{The two series.}  $F_1(z):={}_2F_1(\tfrac1{12},\tfrac7{12};\tfrac23;z)=\sum_{m\ge0}A_mz^m$ and
$F_2(z):={}_2F_1(\tfrac5{12},\tfrac{11}{12};\tfrac43;z)=\sum_{m\ge0}B_mz^m$, in $\Q[[z]]$.

\emph{Eisenstein forms.}  For an even $k\ge4$, $E_k$ is the Eisenstein series of weight $k$ and level one with
constant term $1$, $E_k(q)=1-\frac{2k}{B_k}\sum_{m\ge1}\sigma_{k-1}(m)q^m$, viewed as a function of pairs $(E,\omega)$
of homogeneity degree $-k$.  We put $\mathrm{KS}(\omega^2):=\langle\omega,\nabla\omega\rangle$, a $1$-form on the base,
and, with $k=2n+2$,
\[
  \eta_k:=E_k(E,\omega)\,\omega^{2n}\otimes\mathrm{KS}(\omega^2),
\]
a section of $\Sym^{2n}\cH\otimes\Omega^1$; it does not depend on $\omega$, since the three factors have degrees
$-k$, $2n$ and $2$.  More generally, for a form $f$ of weight $k$ we write
$\eta_f:=f(E,\omega)\,\omega^{2n}\otimes\mathrm{KS}(\omega^2)$, so that $\eta_k=\eta_{E_k}$.

\emph{The integrals.}  For $w\in\Q[t]$ and $n\ge1$ put
\[
  \mathscr L_{n,w}(z):=\int_0^z w(t)\,F_1(t)^nF_2(t)^n\,\frac{dt}{1-t}\in\Q[[z]],\qquad
  \mathscr L:=\mathscr L_{2,1},
\]
the integral taken term by term.  The weight functions are $w_4=w_6=1$, $w_8=w_{10}=t$, $w_{12}=t(441t+250)$ and
$w_{14}=t^2$.

\emph{The CM points of conductor $p$.}  For each of the $p+1$ subgroups $C\subset E_0[p]$ of order $p$ let
$\lambda_C\colon E_0\to E_0/C$ be the quotient map.  By Lemma~\ref{lem:11.2} the group $\mu_3$ acts freely on
these subgroups, with $h:=(p+1)/3$ orbits, and the curves $E_0/C$ of different orbits have different $j$-invariants
$j_1,\dots,j_h$.  We put $z_i:=j_i/(j_i-1728)$ for $1\le i\le h$.

\emph{Frobenius.}  $\pi$ is the $p$-power Frobenius endomorphism of the reduction $\bar E_0$ of $E_0$, which is defined
over $\F_p$.  It acts $\Qp$-linearly on $H^1_{\dR}(E_0/\Qp)$ through the Berthelot--Ogus isomorphism
$H^1_{\dR}(E_0/\Qp)\cong H^1_\cris(\bar E_0/\Zp)\otimes\Qp$ \cite{BO83}.  By Lemma~\ref{lem:11.3},
$\pi^*\omega_0=\alpha\,\omega_0'$ and $\pi^*\omega_0'=\beta\,\omega_0$ with $\alpha,\beta\in\Qp$ and $\alpha\beta=-p$.

\emph{Hecke operators.}  For a section $s$ of $\Sym^r\cH$ we put $(\tilde T_ps)(E):=\sum_C\lambda_C^*\,s(E/C)$, the sum
over the $p+1$ subgroups $C$ of order $p$ of $E$; the same formula defines $\tilde T_p$ on sections of
$\Sym^r\cH\otimes\Omega^1$.

\emph{The modular curve.}  Fix an integer $N\ge5$ prime to $p$ (for instance $N=7$, which is prime to every prime
$p\equiv2\pmod3$).  Let $X=X(N)$ be the modular curve of full level $N$ over $\Zp[\zeta_N]$, regarded as a scheme over
$\Zp$, so that its rigid space is a space over $\Qp$, and let $Y\subset X$ be the complement of the cusps.  The
universal curve gives $\cH$ on $Y$.  A residue disc of $X$ over $\Cp$ is the tube $]x[$ of a point $x$ of the special
fibre over $\Fpbar$; it is ordinary, supersingular or cuspidal with $x$.  $Y^{\rm ord}$ is the ordinary locus of the
special fibre of $Y$ and $]Y^{\rm ord}[$ its tube, the complement of the supersingular and the cuspidal residue
discs.  A section is \emph{overconvergent on $Y^{\rm ord}$} if it is defined and rigid analytic on a strict
neighbourhood of $]Y^{\rm ord}[$; such a neighbourhood contains an annulus at the edge of every supersingular and
every cuspidal residue disc.

\subsection{Results used}
\label{sec:11.2}

We write $v(E)\in[0,1]$ for the valuation of $E_{p-1}(E,\omega)$, truncated at $1$, where $E$ is an elliptic curve over
the ring of integers of a finite extension of $\Qp$ with good reduction and $\omega$ is a generator of its invariant
differentials; $E_{p-1}$ lifts the Hasse invariant since $p\ge5$ \cite[\S2.1, p.~98]{Kat73a}.  For $v(E)<p/(p+1)$
this is the function $v(E,i)$ of \cite[\S3, p.~9]{Buz03}, which then does not depend on the choice of a parameter on
the supersingular disc \cite[Theorem~3.10.7]{Kat73a}; on the residue disc of $j=0$, where $E_{p-1}$ is a parameter by
step~($\gamma$) of the proof of Theorem~\ref{thm:11.13}(i), it is $v(E,i)$ for the parameter $E_{p-1}$.
For $r>0$ let $W_r$ be the set of points $y$ of $X$ with $v(E_y)<r$.  The proofs use the following statements, each
quoted at the strength used.

\smallskip\noindent\textbf{(Can)} \cite[Theorem~3.3(ii), (v)]{Buz03}, \cite[Theorem~3.10.7]{Kat73a}.  There is
$r_*>0$ such that for $0<r\le r_*$: at every $y\in W_r$ the canonical subgroup $C_0(y)$ exists; $\varphi(y):=y/C_0(y)$
lifts Frobenius and maps $W_r$ into $W_{pr}$; and for $C\ne C_0(y)$ the point $y/C$ lies in $W_{r/p}$ and
$C_0(y/C)=E_y[p]/C$.  We write $(\Fr\,s)(y):=\lambda_{C_0(y)}^*\,s(\varphi(y))$ for sections $s$ of $\Sym^{2n}\cH$, and
the same formula, with the $1$-form pulled back by $\varphi$, for forms with values in $\Sym^{2n}\cH$; and we put
$\Phi:=p^{-(2n+1)}\Fr$.  $\Fr$ and $\Phi$ commute with $\nabla$ and preserve overconvergence
\cite[\S4.1, (19)--(20)]{BK10}, \cite[Theorem~3.1]{Kat73a}, \cite[\S2, (2.2)]{Col96}; near a cusp $\varphi$ is $q\mapsto q^p$ on the Tate curve.

\smallskip\noindent\textbf{(CT)} \emph{Crystalline transport.}  For points $y,y'$ of one residue disc of good reduction
with values in a finite extension $L$ of $\Qp$, ramification allowed, Gauss--Manin parallel transport
$H^1_{\dR}(E_y/L)\to H^1_{\dR}(E_{y'}/L)$ equals $x_{y'}^{-1}\circ x_y$, where $x_y$ is the Berthelot--Ogus isomorphism
of $H^1_{\dR}(E_y/L)$ with the crystalline cohomology of the common special fibre, tensored with $L$
\cite[Theorem~2.4, Corollary~2.5, p.~171, and Remark~(2.9), p.~174]{BO83}, \cite[Proposition~3.1.2 and
Remark~3.2]{Kat73}.  For an isogeny $\psi\colon E\to E'$ of elliptic curves with good reduction
over the ring of integers of $L$, with reduction $\bar\psi$, one has $x_E\circ\psi^*=\bar\psi^*\circ x_{E'}$
\cite[(2.4.5)]{BO83}.  \cite[Remark~(2.9)]{BO83} gives the first statement when one of the two points has values
in the Witt vectors $W(k)$ of a perfect field $k$, as the point $E_0$ does; in general one composes through such a point of the
disc, which exists \cite[1.1.2]{Kat73}, with the cocycle rule of the transport \cite[(1.2)]{Kat73}.  For two points
of $D$ the first statement is also Lemma~\ref{lem:4.1}(1), applied to the family $E_a$ over
$\Spec\cO_L[a,\Delta_0^{-1}]$ and the two points, with no condition on the ramification of $L$.

\smallskip\noindent\textbf{(H0)} \cite[Lemma~4.2]{BK10}.  For $r>0$, an overconvergent horizontal section of
$\Sym^r\cH$ on $Y^{\rm ord}$ is zero.

\smallskip\noindent\textbf{(Tp)} \cite[(1.11.0.2) and Formula~1.11.1]{Kat73a}.  With
$(T_pf)(E,\omega):=p^{k-1}\sum_Cf(E/C,\check\lambda_C^*\omega)$, where $\check\lambda_C\colon E/C\to E$ is the dual
isogeny, one has $T_pE_k=(1+p^{k-1})E_k$.  (Formula~1.11.1 gives the $q$-expansion of $T_pf$ as
$b_m=p^{k-1}a_{m/p}+a_{pm}$; for $E_k$ this is $(1+p^{k-1})a_m$ because
$\sigma_{k-1}(pm)+p^{k-1}\sigma_{k-1}(m/p)=(1+p^{k-1})\sigma_{k-1}(m)$, and the $q$-expansion principle gives the
eigenvalue.)

\smallskip\noindent\textbf{(Cl)} \emph{Classical facts.}  Items (a) and (d) are proved where they are stated, item (c) is proved in
Lemma~\ref{lem:11.1} below, and item (b) is cited; items (e) and (f) are used as hypotheses, are named where they are used, and
carry the reason they hold.
\begin{enumerate}[label=(\alph*)]
\item For an isogeny $\lambda\colon E\to E'$ of degree $d$, $\langle\lambda^*x,\lambda^*y\rangle_E=d\,
  \langle x,y\rangle_{E'}$, and $\lambda^*$ commutes with $\nabla$.  Indeed, $\lambda_*\lambda^*$ is multiplication by $d$ on $H^2_{\dR}(E')$
  (projection formula, $\lambda_*1=d$) and the trace maps satisfy $\mathrm{tr}_E=\mathrm{tr}_{E'}\circ\lambda_*$, so
  $\mathrm{tr}_E(\lambda^*x\cup\lambda^*y)=\mathrm{tr}_{E'}(\lambda_*\lambda^*(x\cup y))=d\,\mathrm{tr}_{E'}(x\cup y)$; and the
  Gauss--Manin connection is functorial.
\item On every residue disc of good reduction, $\cH$ has a horizontal analytic frame.  Indeed, on $Y$, $\cH$ with its
  Gauss--Manin connection underlies an $F$-crystal, the first crystalline cohomology of the universal elliptic curve
  \cite[Remark~(2.9), p.~174]{BO83}, \cite[\S7, p.~188]{Kat73}; on the completion of $Y$ along a point of its special
  fibre, which is $W(k)[[t]]$ with $t$ a parameter of the residue disc, an $F$-crystal has a basis of horizontal sections
  with coefficients in the power series converging on the open unit disc \cite[Proposition~3.1.2, (3.0) and
  Remark~3.2]{Kat73}.  No ordinarity is assumed there, so this applies at the supersingular point $j=0$.  Only residue
  discs of $Y$ are used, not the cuspidal discs.
\item An endomorphism of degree $p^m$ of an elliptic curve acts on $H^1_{\dR}$ with eigenvalues of complex absolute
  value $p^{m/2}$, and the $p^m$-power Frobenius of an elliptic curve over $\F_{p^m}$ does so on $H^1_\cris$
  (Lemma~\ref{lem:11.1}).
\item A rigid analytic function $f$ with $f'=0$ on a connected open annulus or an open disc is constant: on an annulus
  $f=\sum_{m\in\Z}c_mt^m$, so $f'=\sum mc_mt^{m-1}=0$ forces $c_m=0$ for $m\ne0$.
\item A translation of an elliptic curve acts trivially on its de Rham cohomology (the ground fields used here embed in $\C$; over $\C$ de Rham cohomology is
  singular cohomology tensored with $\C$, on which a translation acts trivially, being homotopic to the identity; and de
  Rham cohomology commutes with extension of the ground field).
\item An isomorphism between the generic fibres of two elliptic curves with good reduction over the ring of integers
  of a finite unramified extension of $\Qp$ extends to an isomorphism of the smooth models, which are N\'eron models \cite[\S2.7]{Mil12}.
\end{enumerate}

\begin{lemma}\label{lem:11.1}
Let $A$ be an elliptic curve over a field $F$, and $\mu\in\End_F(A)$ of degree $d\ge1$.  Let $H^1$ be $H^1_{\dR}(A/F)$ if $F$ has
characteristic $0$, or $H^1_\cris(A/W(F))\otimes\Q$ if $F$ is a perfect field of characteristic $p$, and let $\mu^*$ be the action of
$\mu$ on it.  Then every eigenvalue of $\mu^*$, in an algebraic closure of the coefficient field, is a root of $x^2-t_\mu x+d$ for an
integer $t_\mu$ with $t_\mu^2\le4d$; so it is an algebraic integer all of whose complex conjugates have absolute value $\sqrt d$.
In particular, if $\bar E$ is an elliptic curve over $\F_q$, $q=p^m$, the $m$-fold linearized crystalline Frobenius of
$H^1_\cris(\bar E/W(\F_q))\otimes\Q$ has eigenvalues of complex absolute value $q^{1/2}$, and for $n\ge1$ the eigenvalues of
$q^{-(2n+1)}\Sym^{2n}$ of it have complex absolute value $q^{-(n+1)}\ne1$.
\end{lemma}

\begin{proof}
(1) Let $\hat\mu$ be the dual isogeny \cite[III.6.1 and III.6.2(a), (c), (d)]{Sil09}, \cite[Lecture~6, Theorem~6.7 and Lemmas~6.10, 6.11,
6.16]{Sut21}, with $\deg0:=0$.  Then $\hat\mu\mu=[d]$, and
$\widehat{1-\mu}\,(1-\mu)=1-\mu-\hat\mu+\hat\mu\mu=[\deg(1-\mu)]$, so $\mu+\hat\mu=[t_\mu]$ with $t_\mu:=1+d-\deg(1-\mu)\in\Z$.
Hence $\mu^2-[t_\mu]\mu+[d]=\mu^2-(\mu+\hat\mu)\mu+\hat\mu\mu=0$ in $\End(A)$.

(2) For integers $a,b$, $0\le\deg(a\mu-b)=(a\hat\mu-b)(a\mu-b)=a^2d-abt_\mu+b^2$.  A binary quadratic form that is
nonnegative on $\Z^2$ is nonnegative on $\mathbf Q^2$ by homogeneity and on $\mathbf R^2$ by continuity, so $t_\mu^2\le4d$.

(3) For $\nu_1,\nu_2\in\End(A)$ one has $(\nu_1+\nu_2)^*=\nu_1^*+\nu_2^*$ on $H^1$.  Indeed $\nu_1+\nu_2=m\circ(\nu_1,\nu_2)$,
with $m$ the group law.  By the K\"unneth formula \cite[Tag~0FMB]{Stacks} in degree $1$, $H^1(A\times A)=\mathrm{pr}_1^*H^1\oplus\mathrm{pr}_2^*H^1$;
restricting along $(\mathrm{id},0)$ and $(0,\mathrm{id})$, and using $m\circ(\mathrm{id},0)=\mathrm{id}=m\circ(0,\mathrm{id})$ and that
a constant map factors through a point, whose $H^1$ is zero, gives $m^*x=\mathrm{pr}_1^*x+\mathrm{pr}_2^*x$, so
$(\nu_1,\nu_2)^*m^*x=\nu_1^*x+\nu_2^*x$.  Also $[t]^*=t$ for $t\in\Z$, by induction from $[1]=\mathrm{id}$.  In the crystalline
case, lift $A$ to an elliptic curve over $W(F)$ (a Weierstrass model lifts) and use the comparison with the de Rham cohomology
of the lift \cite[Corollary~2.5 and (2.4.5)]{BO83}, which is functorial for the lifts of $m$, $\mathrm{pr}_i$, $(\mathrm{id},0)$ and
$(0,\mathrm{id})$; only these maps are lifted, and $\nu_1,\nu_2$ act by functoriality of crystalline cohomology.

(4) By (1) and (3), $(\mu^*)^2-t_\mu\mu^*+d=0$ on $H^1$, since $(\mu^2)^*=(\mu^*)^2$, $(t\mu)^*=t\mu^*$ and $[d]^*=d$.  So every
eigenvalue is a root of $x^2-t_\mu x+d$, and by (2) the two roots are complex conjugate of absolute value $\sqrt d$, or both equal
to $\pm\sqrt d$ if $t_\mu^2=4d$.

For the last assertion, the absolute $q$-Frobenius of an $\F_q$-scheme is the $\F_q$-endomorphism $\pi_q$ of $\bar E$, of
degree $q$, and the $m$-fold linearized crystalline Frobenius is $\pi_q^*$, since $\sigma^m=\mathrm{id}$ on $W(\F_q)$.  Its
eigenvalues $\lambda_1,\lambda_2$ have absolute value $q^{1/2}$; those of $\Sym^{2n}(\pi_q^*)$ are the $\lambda_1^a\lambda_2^b$,
$a+b=2n$, of absolute value $q^n$; so those of $q^{-(2n+1)}\Sym^{2n}(\pi_q^*)$ have absolute value $q^{-(n+1)}$.
\end{proof}

\smallskip\noindent\textbf{(Col96)} Coleman's theory of overconvergent forms \cite{Col96}, for $p>3$ and tame level
$\Gamma_1(N)$ with $N>4$ prime to $p$ (Coleman's index $k$ is our $k-2$).
\begin{enumerate}[label=(\roman*)]
\item[($\theta$)] \cite[Proposition~4.3, with the construction preceding it, and Theorem~5.4]{Col96}.  If $g$ is an
  overconvergent form of weight $2-k$, then $\theta^{k-1}g$, with $\theta=q\,d/dq$, is an overconvergent form of
  weight $k$, and there is a section $s_g$ of $\Sym^{k-2}\cH$, overconvergent on the ordinary locus with logarithmic
  poles at the cusps, with $\nabla s_g=b_k\,\eta_{\theta^{k-1}g}$, $b_k=(-1)^k/(k-2)!$.
\item[(Eis$^*$)] \cite[p.~230, Note~2 after the proof of Theorem~6.1]{Col96}, \cite[\S1.6]{Ser73}.  For a suitable
  constant $c^*$, the series $G^*_{2-k}(q):=c^*+\sum_{m\ge1}\sigma^*_{1-k}(m)q^m$, where
  $\sigma^*_{1-k}(m):=\sum_{e\mid m,\ p\nmid e}e^{1-k}$, is the $q$-expansion of an overconvergent form of weight $2-k$
  and tame level one (the $p$-adic Eisenstein series).
\end{enumerate}

\subsection{The curve \texorpdfstring{$E_0$}{E0}, its Frobenius and its quotients}
\label{sec:11.3}

\begin{lemma}\label{lem:11.2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group $\mu_3$, acting on $E_0$ through $[\zeta_3]$, acts freely on the $p+1$ subgroups of order $p$ of
  $E_0[p](\Qbar)$; there are $h=(p+1)/3$ orbits.
\item For $C$, $C'$ in different orbits the curves $E_0/C$ and $E_0/C'$ are not isomorphic over $\Qbar$, and every
  $E_0/C$ has endomorphism ring $\cO_p:=\Z+p\cO_K$.  In particular $j_1,\dots,j_h$ are distinct and differ from $1728$ (their
  endomorphism ring $\cO_p$ is an order of $K$, not $\Z[i]$), and so $z_1,\dots,z_h$ are defined and distinct.
\item $j_1,\dots,j_h$ are the roots of the ring class polynomial $H_{-3p^2}$ of the order $\cO_p$
  \cite[7.24]{Cox13}, \cite[Appendix~1, proof of Lemma~8]{Sut11}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E_0[p]$ is a module of order $p^2$ over $\cO_K/p\cO_K$, which is the field $\F_{p^2}$ because $p$ is inert in
$K$; so it is a line over $\F_{p^2}$.  A subgroup of order $p$ fixed by $[\zeta_3]$ is stable under
$\cO_K=\Z[\zeta_3]$, hence an $\F_{p^2}$-subspace, which is impossible.  So no subgroup is fixed by $[\zeta_3]$, and
$\mu_3$ acts freely; as $3\mid p+1$, there are $(p+1)/3$ orbits.

(b) Over $\C$ write $E_0=\C/\Lambda$ with $\Lambda=\Omega\cO_K$.  The subgroups $C$ correspond to the lattices
$\Lambda'$ with $\Lambda\subset\Lambda'\subset p^{-1}\Lambda$ and $[\Lambda':\Lambda]=p$, and $E_0/C=\C/\Lambda'$.  The
$\cO_K$-module $\cO_K\Lambda'$ lies strictly between $\Lambda$ and $p^{-1}\Lambda$ or equals $p^{-1}\Lambda$; by (a)
the first is impossible, so $\cO_K\Lambda'=p^{-1}\Lambda$.  If $\Lambda''=x\Lambda'$ with $x\in\C^\times$ for two such
lattices, then $x\in K^\times$ and $x\,p^{-1}\Lambda=\cO_K\Lambda''=p^{-1}\Lambda$, so $x\in\cO_K^\times=\mu_6$, and
$\Lambda''$ is in the $\mu_3$-orbit of $\Lambda'$ ($-1$ fixes every lattice).  So curves of different orbits are not
isomorphic.  The multiplier ring of $\Lambda'$ contains $\Z+p\cO_K$, since $p\cO_K\Lambda'\subset\Lambda\subset
\Lambda'$, and it is not $\cO_K$ by (a); as $[\cO_K:\Z+p\cO_K]=p$ is prime, it is $\Z+p\cO_K$.

(c) By (b) the $h$ lattices $\Lambda'$, one from each orbit, are proper ideals of $\cO_p$ in $h$ distinct classes.
The class number of $\cO_p$ is $h(\cO_K)\,p\,(1+1/p)/[\cO_K^\times:\cO_p^\times]=(p+1)/3$
\cite[7.24]{Cox13}, \cite[(3)]{Cla22}, so these are all the classes, and their $j$-invariants are the roots of the ring class
polynomial \cite[Appendix~1, proof of Lemma~8]{Sut11}.
\end{proof}

\begin{lemma}\label{lem:11.3}
Let $\pi^*$ act on $H^1_{\dR}(E_0/\Qp)$ as in \S\ref{sec:11.1}.  Then $\pi^*\omega_0=\alpha\,\omega_0'$
and $\pi^*\omega_0'=\beta\,\omega_0$ with $\alpha,\beta\in\Qp$ and $\alpha\beta=-p$.
\end{lemma}

\begin{proof}
The automorphism $[\zeta_3]$ of $\bar E_0$ is defined over $\F_{p^2}$, and $\pi\circ[\zeta_3]=[\zeta_3^p]\circ\pi=
[\zeta_3^{-1}]\circ\pi$ because $p\equiv2\pmod3$.  Hence $[\zeta_3]^*\pi^*=\pi^*[\zeta_3]^{-1*}$ on
$H^1_\cris(\bar E_0/W(\F_{p^2}))[1/p]$, which is $H^1_{\dR}(E_0/\Qp)\otimes_{\Qp}\Qp(\zeta_3)$ compatibly with the
action of $[\zeta_3]$ (\cite[(2.4.5)]{BO83}).  So $[\zeta_3]^*(\pi^*\omega_0)=\zeta_3^{-1}\pi^*\omega_0$, and
$\pi^*\omega_0$ lies in the $\zeta_3^2$-eigenline, which is $\Qp(\zeta_3)\omega_0'$.  As $\pi^*$ preserves
$H^1_{\dR}(E_0/\Qp)$, $\pi^*\omega_0=\alpha\omega_0'$ with $\alpha\in\Qp$; in the same way $\pi^*\omega_0'=\beta
\omega_0$ with $\beta\in\Qp$.  Since $\bar E_0$ is supersingular and $p\ge5$, its trace of Frobenius $a_p$ is
divisible by $p$ and $|a_p|\le2\sqrt p$, so $a_p=0$ and $\pi^2=[-p]$.  Hence $\alpha\beta\,\omega_0=\pi^*\pi^*\omega_0=
-p\,\omega_0$.
\end{proof}

\begin{lemma}\label{lem:11.4}
Assume \textup{(Cl)(e)} and \textup{(f)}.  Let $\varepsilon_3:=\Gamma_p(1/3)\Gamma_p(2/3)\in\{1,-1\}$, where $\Gamma_p$ is Morita's $p$-adic
gamma function, let $c\in\Qbar$ with $c^6=-432$, let $\Q_q\subset\Cp$ be a finite unramified extension of $\Qp$
containing $c$, and let $\sigma$ be its Frobenius.  Then $c\,\sigma(c)\in\Qbar^\times\cap\Qp$ does not depend on the
choice of $c$, and
\[
  \beta=-\frac{36\,\varepsilon_3}{c\,\sigma(c)}\,\Gamma_p(1/3)^{-3}.
\]
In particular $\beta^{12}=2^8\,3^{12}\,\Gamma_p(1/3)^{-36}$, and $\beta$ is transcendental over $\Q$.
\end{lemma}

\begin{proof}
Let $F$ be the curve $x^3+y^3=1$ with origin $O=(0,1)$, and $\omega_F=dx/y^2$, $\eta_F=x\,dx/y$, as in
\cite[Lemma~5.1]{Bak26c}; there the Frobenius endomorphism $\pi_F$ of its reduction satisfies $\pi_F^*\omega_F=
\xi\,\eta_F$ with $\xi=-\frac{p}{3\varepsilon_3}\Gamma_p(1/3)^3$ \cite[Lemma~5.3 and Proposition~5.6]{Bak26c}.  Let
$E'\colon Y^2=X^3-432$.  The map $\Phi(x,y)=\bigl(12/(x+y),\,36(x-y)/(x+y)\bigr)$ is an isomorphism $F\to E'$ over $\Q$:
with $s=x+y$ and $t=x-y$ the equation of $F$ is $s(s^2+3t^2)=4$, and then $Y^2-X^3+432=432(s^3+3st^2-4)/s^3=0$.  On $F$
one has $dy=-(x^2/y^2)\,dx$ and $1/(x+y)=x^2-xy+y^2$, and a direct computation gives
\[
  \Phi^*\frac{dX}{Y}=\frac13\,\omega_F,\qquad \Phi^*\frac{X\,dX}{Y}=\frac{4\,dx}{(x+y)y^2}=-4\,\eta_F+d(4x-4y).
\]
Let $\Phi'$ be $\Phi$ followed by the translation by $-\Phi(O)=-(12,-36)\in E'(\Q)$; it is an isomorphism of elliptic
curves over $\Q$, and $\Phi'^*=\Phi^*$ on $H^1_{\dR}$ by (Cl)(e).  The map $\phi_c(x,y)=(c^2x,c^3y)$ is an isomorphism
$E_0\to E'$ with $\phi_c^*(dX/Y)=c^{-1}\omega_0$ and $\phi_c^*(X\,dX/Y)=c\,\omega_0'$.  So
$g:=\Phi'^{-1}\circ\phi_c\colon E_0\to F$ is an isomorphism of elliptic curves over $\Q(c)$ with
\[
  g^*\omega_F=3c^{-1}\omega_0,\qquad g^*\eta_F=-\tfrac c4\,\omega_0'\qquad\text{in }H^1_{\dR}(E_0/\Q_q),
\]
and $g^\sigma:=\Phi'^{-1}\circ\phi_{\sigma(c)}$ satisfies $(g^\sigma)^*\omega_F=3\sigma(c)^{-1}\omega_0$.  As
$432=2^43^3$ and $p\ge5$, the polynomial $X^6+432$ is separable modulo $p$, so $\Qp(c)$ is unramified; $\sigma(c)$ is
again a root of it, and $\sigma(c)=\zeta c$ with $\zeta^6=1$.  Both curves have good reduction, so by (Cl)(f) $g$ and
$g^\sigma$ are isomorphisms of elliptic curves over $W(\F_q)$, with reductions $\bar g$ and $\bar g^{(p)}$, the latter
given by the same formulas with the coefficients raised to the $p$-th power.  Both Frobenius endomorphisms raise
coordinates to the $p$-th power, so $\pi_F\circ\bar g=\bar g^{(p)}\circ\pi_{E_0}$.  By the functoriality of the
Berthelot--Ogus isomorphism over the unramified ring $W(\F_q)$ \cite[(2.4.5)]{BO83}, with $\pi^*$ read through it as in
Lemma~\ref{lem:11.3}, this gives $g^*\circ\pi_F^*=\pi_{E_0}^*\circ(g^\sigma)^*$.  Applied to $\omega_F$, with
Lemma~\ref{lem:11.3}:
\[
  -\tfrac{c}{4}\,\xi\,\omega_0'=g^*(\xi\eta_F)=\pi_{E_0}^*\bigl(3\sigma(c)^{-1}\omega_0\bigr)=3\sigma(c)^{-1}\alpha\,\omega_0' .
\]
So $\alpha=-\xi\,c\,\sigma(c)/12$, and $\beta=-p/\alpha=12p/(\xi\,c\,\sigma(c))$, which is the formula.  Replacing $c$
by $\zeta'c$ with $\zeta'^6=1$ multiplies $c\sigma(c)$ by $\zeta'^{p+1}=1$, since $6\mid p+1$; and
$\sigma(c\sigma(c))=\zeta c\cdot\zeta^{p+1}c=c\sigma(c)$, so $c\sigma(c)\in\Qp$.  Finally
$(c\sigma(c))^{12}=\zeta^{12}c^{24}=432^4=2^{16}3^{12}$ gives $\beta^{12}=36^{12}/(2^{16}3^{12})\cdot\Gamma_p(1/3)^{-36}
=2^83^{12}\Gamma_p(1/3)^{-36}$.  If $\beta$ were algebraic, so would be $\Gamma_p(1/3)^3$ and hence $\Gamma_p(1/3)$,
contrary to \cite[Theorem~1(a)]{Bak26c}.
\end{proof}

\begin{lemma}\label{lem:11.5}
Let $\tilde y_0$ be a point of $X$ over $E_0$, with some level structure, and $\tilde D$ its residue disc.  The family
$E_a$, $a\in D$, with the unique level structure that reduces to that of $\tilde y_0$, is classified by an isomorphism
of discs $D\to\tilde D$.
\end{lemma}

\begin{proof}
The level structure is \'etale, so it extends uniquely over the disc, and $\tilde D$ is the deformation space of
$\bar E_0$.  The family $E_a$ over $\Zp[[a]]$ is a deformation of $\bar E_0$, and its Kodaira--Spencer coefficient
$\langle\omega_a,\nabla_{d/da}\omega_a\rangle=(9\varepsilon/2)/(4a^3+27)$ (Proposition~\ref{prop:11.7}(d)) is a
unit, since $\varepsilon=\pm4$.  So its classifying map is a power series with integral coefficients, no constant term
and a unit linear term, hence an isomorphism $D\to\tilde D$ \cite[A1.3.17]{Kat73a}.
\end{proof}

\begin{lemma}\label{lem:11.6}
Let $C\subset E_0[p]$ be a subgroup of order $p$, defined over a finite extension $L$ of
$\Qp$, which may be ramified.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There are a finite extension $L'$ of $L(\zeta_3)$, a point $a_C\in D$ with values in $L'$ and an isomorphism
  $\iota_C\colon E_0/C\to E_{a_C}$ over $L'$; $a_C$ is unique up to a cube root of unity, and
  $z(a_C)=j(E_0/C)/(j(E_0/C)-1728)$.
\item The isogeny $\psi_C:=\iota_C\circ\lambda_C\colon E_0\to E_{a_C}$ of degree $p$ reduces to $g_C\circ\pi$, where
  $g_C\in\operatorname{Aut}(\bar E_0)=\mu_6$ is the reduction of an automorphism of $E_0$, also written $g_C$, which
  multiplies $\omega_0$ by a root of unity $\zeta_C\in\mu_6$ and $\omega_0'$ by $\zeta_C^{-1}$.
\item Under \textup{(CT)}, as endomorphisms of $H^1_{\dR}(E_0)\otimes L'$,
  \begin{equation}\label{eq:11.1}
    \psi_C^*\circ P_{a_C}=\pi^*\circ g_C^*,
  \end{equation}
  where $\pi^*$ and $g_C^*$ are read through the Berthelot--Ogus isomorphism of $E_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $E_0/C$ has good reduction, and its reduction is $\bar E_0/\bar C$, where $\bar C$ is a subgroup scheme of order
$p$ of $\bar E_0$.  As $\bar E_0$ is supersingular, $\bar E_0[p]$ is connected and its only subgroup scheme of order
$p$ is the kernel of Frobenius \textup{(}such a subgroup is supported at the origin and has length $p$, and the
local ring there is a discrete valuation ring, so there is only one such closed subscheme\textup{)}, so $\bar E_0/\bar C=\bar E_0^{(p)}=\bar E_0$, the curve $\bar E_0$ being defined over
$\F_p$.  So $E_0/C$, with a level structure, is a point of $\tilde D$, and by Lemma~\ref{lem:11.5} it is
$E_{a_C}$ for a point $a_C\in D$ with values in a finite extension $L'$.  As $j(E_a)$ is an injective function of
$z(a)=-4a^3/27$, the point $a_C$ is unique up to $\mu_3$.

(2) $\psi_C$ has degree $p$, and its reduction $\bar\psi_C\colon\bar E_0\to\bar E_0$ has kernel $\ker\pi$; so
$\bar\psi_C=g_C\circ\pi$ with $g_C\in\operatorname{Aut}(\bar E_0)$.  Since $p\ge5$ and $j=0$,
$\operatorname{Aut}(\bar E_0)=\mu_6$ \cite[Theorem~III.10.1]{Sil09}, \cite[Theorem~13.13]{Sut22}, and it is the reduction of
$\operatorname{Aut}(E_0)=\{(x,y)\mapsto(\zeta^2x,\zeta^3y):\zeta\in\mu_6\}$, which multiplies $\omega_0$ by $\zeta^{-1}$
and $\omega_0'$ by $\zeta$.

(3) For $v\in H^1_{\dR}(E_0)\otimes L'$, the transport half of (CT) gives $x_{a_C}(P_{a_C}v)=x_0(v)$, and the
functoriality half gives $x_0\circ\psi_C^*=\bar\psi_C^*\circ x_{a_C}$.  So $x_0(\psi_C^*P_{a_C}v)=\bar\psi_C^*x_0(v)=
\pi^*g_C^*x_0(v)$.
\end{proof}

\subsection{The family in coordinates}
\label{sec:11.4}

\begin{proposition}\label{prop:11.7}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nabla_{d/da}\omega=(-a^2\omega+\tfrac92\omega')/(4a^3+27)$ and
  $\nabla_{d/da}\omega'=(\tfrac{3a}2\omega+a^2\omega')/(4a^3+27)$.
\item $T_{11}(a)=F_1(z)$ and $T_{12}(a)=\tfrac a6F_2(z)$.
\item $v(A_m)\ge-\lfloor\log_p(3m)\rfloor$ and $v(B_m)\ge-\lfloor\log_p(3m+1)\rfloor$ for $m\ge1$.  So $F_1$, $F_2$ and
  every $\mathscr L_{n,w}$ converge on the open unit disc of $\Cp$, and the entries of $T$ converge on $D$.
\item In the horizontal frame, the coordinate on $(h_1h_2)^n$ of $\int_0^a\eta_k$ is
  \[
    c_{k,\mathrm{loc}}(a)=\frac{9\varepsilon}2\binom{2n}{n}\int_0^aE_k(E_s,\omega_s)\,T_{11}(s)^nT_{12}(s)^n\,
    \frac{ds}{4s^3+27}.
  \]
  For $k=6$, $c_{6,\mathrm{loc}}(a)=-\frac{27\varepsilon}{32}\mathscr L(z)$.  For $k\in\{4,8,10,12,14\}$,
  $c_{k,\mathrm{loc}}(a)=r_k\,\varepsilon\,\mathscr L_{n,w_k}(z)$ with $r_k\in\Q^\times$.
\end{enumerate}
\end{proposition}

The pairing $\varepsilon$ does not depend on $a$: by (a), $\frac{d}{da}\langle\omega,\omega'\rangle=
\langle\nabla\omega,\omega'\rangle+\langle\omega,\nabla\omega'\rangle=(-a^2+a^2)\varepsilon/\Delta_0=0$.  It is $\pm4$:
in the parameter $t=x/y$ at infinity one has $\omega=-2(1+O(t))\,dt$ and $\omega'=-2t^{-2}(1+O(t))\,dt$, so the
residue of $\omega'\int\omega$ is $4$; the sign depends on the convention for the cup product.

\begin{proof}
Put $f:=x^3+ax+1$.

(a) With $A:=(-18ax+27)/\Delta_0$ and $B:=(6ax^2-9x+4a^2)/\Delta_0$ one has $Af+Bf'=1$: the coefficients of $x^4$,
$x^3$, $x^2$ and $x$ cancel, and the constant term is $(27+4a^3)/\Delta_0$.  Since $d(gB/y)=(gB)'\,dx/y-gBf'\,dx/(2y^3)$,
every polynomial $g$ satisfies $g\,dx/y^3\equiv(gA+2(gB)')\,dx/y$ modulo exact forms.  Next, $d(y)=f'\,dx/(2y)$ gives
$x^2dx/y\equiv-(a/3)\,dx/y$, and $d(xy)=(f+xf'/2)\,dx/y$ gives $x^3dx/y\equiv-(3a/5)\,x\,dx/y-(2/5)\,dx/y$.  For $g=x$,
$gA+2(gB)'=(18ax^2-9x+8a^2)/\Delta_0\equiv(2a^2-9x)/\Delta_0$, and for $g=x^2$,
$gA+2(gB)'=(30ax^3-27x^2+16a^2x)/\Delta_0\equiv(-3a-2a^2x)/\Delta_0$.  So
$x\,dx/y^3\equiv(2a^2\omega-9\omega')/\Delta_0$ and $x^2dx/y^3\equiv(-3a\omega-2a^2\omega')/\Delta_0$.  At fixed $x$,
$\partial_a(1/y)=-x/(2y^3)$, so $\nabla_{d/da}\omega=-\frac12x\,dx/y^3$ and $\nabla_{d/da}\omega'=-\frac12x^2dx/y^3$,
which is (a).

(b) Since $h_1,h_2$ are horizontal, (a) gives $T'=MT$ with $M=\Delta_0^{-1}\left(\begin{smallmatrix}-a^2&9/2\\
3a/2&a^2\end{smallmatrix}\right)$; so each column $(T_1,T_2)^t$ of $T$ satisfies $\Delta_0T_1'=-a^2T_1+\frac92T_2$
and $\Delta_0T_2'=\frac{3a}2T_1+a^2T_2$.  Eliminating $T_2=\frac29(\Delta_0T_1'+a^2T_1)$ gives
\[
  (4a^3+27)\,T_1''+12a^2\,T_1'+\tfrac74a\,T_1=0 ,
\]
because the coefficient of $T_1$ is $2a\Delta_0-\frac{27a}4-a^4=\frac{7a}4\Delta_0$ before division by $\Delta_0$.  For
$T_1=\sum_mx_ma^m$ this is $x_2=0$ and
$x_{m+3}=-\frac{(4m+1)(4m+7)}{108(m+2)(m+3)}x_m$.  The initial values are $T(0)=1$, $T_{11}'(0)=\frac92T_{21}(0)/27=0$
and $T_{12}'(0)=\frac92T_{22}(0)/27=\frac16$.  With $m=3l$ the ratio is
$x_{3l+3}/x_{3l}=-\frac4{27}\cdot\frac{(l+\frac1{12})(l+\frac7{12})}{(l+\frac23)(l+1)}$, so $T_{11}=F_1(-4a^3/27)$; with
$m=3l+1$ it is $-\frac4{27}\cdot\frac{(l+\frac5{12})(l+\frac{11}{12})}{(l+1)(l+\frac43)}$, so
$T_{12}=\frac a6F_2(-4a^3/27)$.

(c) For $\gamma\in\Zp\cap\Q$, $(\gamma)_m/m!=(-1)^m\binom{-\gamma}{m}\in\Zp$.  Hence
$v(A_m)\ge v(m!)-v((\tfrac23)_m)$.  Now $(\tfrac23)_m=3^{-m}\prod_{i<m}(3i+2)$ and $v(\prod_{i<m}(3i+2))=\sum_{j\ge1}
\#\{i<m:\ p^j\mid3i+2\}$; each count is at most $\lceil m/p^j\rceil$, and it is $0$ when $p^j>3m-1$.  Since
$v(m!)=\sum_j\lfloor m/p^j\rfloor$, the difference is at most the number of $j\ge1$ with $p^j\le3m-1$, which is at most
$\lfloor\log_p(3m)\rfloor$.  The same argument with $3i+4\le3m+1$ gives the bound for $B_m$.  These bounds give the
convergence; the other entries of $T$ are obtained from $T_{11}$, $T_{12}$ by the relation
$T_2=\frac29(\Delta_0T_1'+a^2T_1)$.

(d) By (a), $\langle\omega,\nabla_{d/da}\omega\rangle=\frac92\varepsilon/\Delta_0$.  So on $D$,
$\eta_k=E_k(E_a,\omega_a)\,(T_{11}h_1+T_{12}h_2)^{2n}\otimes\frac{9\varepsilon}2\,\frac{da}{\Delta_0}$, and the
coefficient of $(h_1h_2)^n$ is as stated.  The values of $E_4$ and $E_6$ are $E_4(E_a,\omega_a)=-3a$ and
$E_6(E_a,\omega_a)=\frac{27}2$: with $Y=2y$ the curve is $Y^2=4x^3-g_2x-g_3$, $g_2=-4a$, $g_3=-4$, and for the
differential $dx/Y$ one has $E_4=12g_2$ and $E_6=-216g_3$ \cite[p.~160, (A1.2.1)--(A1.2.2)]{Kat73a}, while $\omega_a=dx/y=2\,dx/Y$ and
$E_k$ has degree $-k$.  For $k=6$: $E_6(E_a,\omega_a)=\frac{27}2$, $\binom42=6$,
$T_{11}^2T_{12}^2=s^2F_1^2F_2^2/36$, $\Delta_0=27(1-z)$ and $s^2ds=-\frac94dz$; so
$c_{6,\mathrm{loc}}=\frac{9\varepsilon}2\cdot6\cdot\frac{27}2\cdot\frac1{36}\cdot\frac1{27}\cdot(-\frac94)\,\mathscr L
=-\frac{27\varepsilon}{32}\mathscr L$.  For the other weights, $E_8=E_4^2$, $E_{10}=E_4E_6$,
$691E_{12}=441E_4^3+250E_6^2=E_6^2(441z+250)$ and $E_{14}=E_4^2E_6$, with $E_4(E_a,\omega_a)=-3a$; the powers of $s$
that occur are $s^2$ ($k=4$), $s^5$ ($k=8,10,12$) and $s^8$ ($k=14$), and $s^2ds$, $s^5ds$, $s^8ds$ are rational
multiples of $dz$, $z\,dz$, $z^2dz$.  This gives the weight functions $w_k$.
\end{proof}

\subsection{The Frobenius-equivariant primitive}
\label{sec:11.5}

\begin{definition}\label{def:11.8}
Let $\eta$ be a section of $\Sym^{2n}\cH\otimes\Omega^1$ on $Y$.  We say that \emph{\textup{(Col$'$)} holds for
$\eta$, with $\alpha$}, if $\alpha$ is an overconvergent section of $\Sym^{2n}\cH$ on $Y^{\rm ord}$ with
\[
  \nabla\alpha=(1-\Phi)\eta=\eta-p^{-(2n+1)}\Fr(\eta).
\]
By \textup{(H0)}, $\alpha$ is then determined by $\eta$.
\end{definition}

Equivalently, the class of $\eta$ in $H^1_{\rm rig}(Y^{\rm ord},\Sym^{2n}\cH)$ is an eigenclass of $\Fr$ with
eigenvalue $p^{2n+1}=p^{k-1}$.  At level $N$ and for the Eisenstein series $E_{k,0,\phi}$ of \cite{BK10}, the section
$\alpha$ is the first component of the syntomic Eisenstein class on the ordinary locus
\cite[Theorem~5.11 with Propositions~2.9 and~A.16]{BK10}.  For the form $\eta_k$ of level one, (Col$'$) is
Lemma~\ref{lem:11.10} below, which uses Coleman's theorems in place of \cite{BK10}.

\begin{lemma}\label{lem:11.9}
Assume \textup{(Can)}, \textup{(CT)} and \textup{(H0)}.  Let $\eta$ be a section of
$\Sym^{2n}\cH\otimes\Omega^1$ on $Y$ for which \textup{(Col$'$)} holds, with $\alpha$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is exactly one family $F=(F_U)$, indexed by the non-cuspidal residue discs $U$ of $X$, ordinary and
  supersingular, with $F_U$ an analytic section of $\Sym^{2n}\cH$ on $U$, such that $\nabla F_U=\eta$ on $U$ and
  \[
    F-\Phi(F)=\alpha\quad\text{at every non-cuspidal point of }W_{r_1},
  \]
  for some $r_1>0$.  The family does not depend on $r_1$.
\item In particular $F$ is analytic on every supersingular residue disc.  On $D$, pulled back by
  Lemma~\textup{\ref{lem:11.5}}, it reads $F(a)=P_a\bigl(F(0)+\int_0^a\eta\bigr)$, the integral taken in the
  horizontal frame.
\item If $\eta$ is invariant under $\GL_2(\Z/N)$, acting on $X$ as a $\Qp$-scheme, then so is $F$.  Then
  $F(E,\text{level structure})$ depends only on $E$ and is compatible with isomorphisms, and at a curve $E$ defined
  over $\Qp$ it lies in $\Sym^{2n}H^1_{\dR}(E/\Qp)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A residue disc of $X$ over $\Cp$ is $U=\,]x[$ for a point $x$ of the special fibre over $\Fpbar$.  Let $x$ be
non-cuspidal, defined over $\F_{p^m}$, and put $x_i:=\mathrm{Frob}^i(x)$ and $U_i:=\,]x_i[$ for $i\in\Z/m$.
Identifications of fibres with crystalline cohomology below are made at points of $U_i$ with values in finite
extensions of $\Qp$, which exist; a horizontal section is determined by its value at one point.

\emph{Step 1: local primitives.}  By (Cl)(b), $\Sym^{2n}\cH$ has a horizontal analytic frame on $U_i$.  Let $H(U_i)$
be the space of horizontal analytic sections on $U_i$; it has dimension $2n+1$.  In that frame the coefficients of
$\eta$ are analytic functions on an open disc, and they can be integrated term by term; so $\eta$ has analytic
primitives $F^0_i$ on $U_i$, unique up to $H(U_i)$.

\emph{Step 2: the annuli.}  Let $r_*$ be as in (Can), let $\alpha$ be defined on $W_{r_0}$, and take
$r_1\le\min(r_0,r_*)/p$.  Put $A_i:=U_i\cap W_{r_1}$.  If $x$ is ordinary, $A_i=U_i$.  If $x$ is supersingular, the
Hasse lift on $U_i$ is bounded with nonzero reduction, so by Weierstrass preparation it is $P\cdot u$ with $u$ a unit
and $P$ a distinguished polynomial of some degree $d$ in a coordinate $t$ of the disc; for
$r_1\le d\cdot\min v(\text{roots of }P)$ the set $A_i$ is the annulus $\{0<v(t)<r_1/d\}$ at the edge of $U_i$.  There
are finitely many supersingular discs, so one $r_1$ serves for all.  In both cases $A_i$ is connected, and $\varphi$
maps $A_i$ into $U_{i+1}$, because $\varphi$ reduces to Frobenius.

\emph{Step 3: $\Phi$ on horizontal sections.}  For $c\in H(U_{i+1})$, the section
$y\mapsto p^{-(2n+1)}\lambda_{C_0(y)}^*c(\varphi(y))$ on $A_i$ is analytic and horizontal.  By (Cl)(d) its
coordinates in the horizontal frame of $U_i$ are constant on $A_i$, so it is the restriction of a unique element of
$H(U_i)$.  This defines a linear map $\Phi_i\colon H(U_{i+1})\to H(U_i)$.

\emph{Step 4: the eigenvalues of a full turn.}  By the transport half of (CT), evaluation at a point $y$ of $U_i$
followed by $x_y$ identifies $H(U_i)$ with $\Sym^{2n}H^1_\cris(\bar E_{x_i})\otimes\Cp$, independently of $y$.  For
$y\in A_i$ the isogeny $E_y\to E_{\varphi(y)}$ reduces to the relative Frobenius
$\bar F_i\colon\bar E_{x_i}\to\bar E_{x_{i+1}}$: its kernel $C_0(y)$ reduces to the kernel of Frobenius, at an
ordinary point by the definition of the canonical subgroup, and at a supersingular point because
$\bar E_{x_i}$ has only one subgroup scheme of order $p$.  By the functoriality half of (CT), $\Phi_i$ becomes
$p^{-(2n+1)}\Sym^{2n}(\bar F_i^*)$.  So $\Phi_0\Phi_1\cdots\Phi_{m-1}$ becomes
$p^{-(2n+1)m}\Sym^{2n}(\mathrm{Frob}_{p^m}^*)$ on $\Sym^{2n}H^1_\cris(\bar E_x)$.  By (Cl)(c) its eigenvalues are
algebraic numbers of complex absolute value $p^{nm-(2n+1)m}=p^{-(n+1)m}$, and none of them is $1$.

\emph{Step 5: the constants.}  On $A_i$ put $e_i:=F^0_i-\Phi(F^0_{i+1})-\alpha$.  It is analytic, and
$\nabla e_i=\eta-\Phi(\eta)-\nabla\alpha=0$, so $e_i\in H(U_i)$ as in Step~3.  For $c_i\in H(U_i)$, the family
$F_i:=F^0_i+c_i$ satisfies $F-\Phi(F)=\alpha$ on every $A_i$ if and only if $c_i-\Phi_i(c_{i+1})=-e_i$ for all
$i\in\Z/m$.  Going once round the cycle, this is
\[
  (1-\Phi_0\Phi_1\cdots\Phi_{m-1})\,c_0=-\sum_{j=0}^{m-1}\Phi_0\cdots\Phi_{j-1}\,e_j ,
\]
together with $c_i=\Phi_i(c_{i+1})-e_i$ for $i=m-1,\dots,1$ (with $c_m:=c_0$).  By Step~4 the displayed equation has
exactly one solution $c_0$; the other $c_i$ are then determined, and the equation for $i=0$ holds by the choice of
$c_0$.  This proves (a) on the Frobenius cycle of $x$, and every non-cuspidal residue disc lies in one such cycle.  A
smaller $r_1$ imposes the same conditions on smaller annuli, so by uniqueness it gives the same family.

\emph{Step 6.}  (b) is (a) on a supersingular disc: $F$ is analytic there with $\nabla F=\eta$.  On $D$ write
$F=\sum_If_Ih_I$ in the horizontal frame of $\Sym^{2n}\cH$ built from $h_1,h_2$; then $f_I'\,da$ is the
$h_I$-coefficient of $\eta$, so $f_I(a)=f_I(0)+\int_0^a\eta_I$, and $\sum_If_I(0)h_I(a)=P_a(F(0))$.

\emph{Step 7.}  (c) Let $g\in\GL_2(\Z/N)$, acting on $X$ over $\Qp$ (through $\zeta_N\mapsto\zeta_N^{\det g}$ on
$\Qp(\zeta_N)$) and on the universal curve.  It commutes with $\varphi$ and $\Fr$, because the canonical subgroup is
intrinsic to the curve, and it preserves $W_r$ and the set of non-cuspidal discs.  If $g^*\eta=\eta$, then $g^*\alpha$
satisfies (Col$'$) for $\eta$, so $g^*\alpha=\alpha$ by (H0); then $g^*F$ is a family as in (a), so $g^*F=F$.  The same
argument with a continuous automorphism of $\Cp$ over $\Qp$ shows that $F$ is Galois-equivariant.  So $F$ depends only
on $E$ and is compatible with isomorphisms, and at a curve over $\Qp$ its value is fixed by
$\Gal(\overline{\mathbf Q}_p/\Qp)$, hence lies in $\Sym^{2n}H^1_{\dR}(E/\Qp)$, since $\Cp^{\Gal(\overline{\mathbf
Q}_p/\Qp)}=\Qp$ \cite{Ax70}.
\end{proof}

\begin{lemma}\label{lem:11.10}
Assume \textup{(Can)}, \textup{(Col96)} and \textup{(H0)}, and let $k=2n+2\ge4$.  Then \textup{(Col$'$)} holds for $\eta_k$, with
\[
  \alpha_k:=-\frac{2k}{B_k}\,b_k^{-1}\,s_{G^*_{2-k}},
\]
and $\alpha_k$ is invariant under $\GL_2(\Z/N)$.
\end{lemma}

For a form $f$ of weight $k$ on the ordinary locus put $(Vf)(E,\omega):=f(E/C_0,\check\lambda^*\omega)$, where
$\check\lambda\colon E/C_0\to E$ is the dual of the quotient map; on the Tate curve $(Vf)(q)=f(q^p)$, since
$\check\lambda$ is the map $\Gm/q^{p\Z}\to\Gm/q^\Z$ induced by the identity of $\Gm$.

\begin{proof}
\emph{Identity 1: $\Fr(\eta_f)=p^{k-1}\eta_{Vf}$.}  Let $\lambda\colon E\to E'$ be an isogeny of degree $p$ and
$\omega=\lambda^*\omega'$.  By (Cl)(a), $\mathrm{KS}_E(\omega^2)=\langle\lambda^*\omega',\lambda^*\nabla\omega'\rangle
=p\,\mathrm{KS}_{E'}(\omega'^2)$, so $\lambda^*(\eta_f(E'))=p^{-1}f(E',\omega')\,\omega^{2n}\otimes
\mathrm{KS}_E(\omega^2)$.  For $E'=E/C_0$ one has $\check\lambda^*\omega=p\,\omega'$, so
$f(E',\omega')=p^kf(E',\check\lambda^*\omega)=p^k(Vf)(E,\omega)$.

\emph{Identity 2: $E_k(q)-E_k(q^p)=-\frac{2k}{B_k}\,\theta^{k-1}\bigl(\sum_{m\ge1}\sigma^*_{1-k}(m)q^m\bigr)$.}  The
coefficient of $q^m$ on the left is $-\frac{2k}{B_k}(\sigma_{k-1}(m)-\sigma_{k-1}(m/p))$, with $\sigma_{k-1}(m/p):=0$
for $p\nmid m$.  A divisor $d$ of $m$ fails to divide $m/p$ exactly when $v_p(d)=v_p(m)$, that is, when $d=m/e$ with
$p\nmid e$.  So the difference is $\sum_{e\mid m,\,p\nmid e}(m/e)^{k-1}=m^{k-1}\sigma^*_{1-k}(m)$.

By Identity~1, $(1-\Phi)\eta_k=\eta_k-p^{-(k-1)}p^{k-1}\eta_{VE_k}=\eta_{E_k-VE_k}$.  By (Eis$^*$) and ($\theta$),
$\theta^{k-1}G^*_{2-k}$ is an overconvergent form of weight $k$; so is $E_k-VE_k$ \cite[Theorem~3.3, p.~113]{Kat73a}.
By Identity~2 the two have the same $q$-expansion up to the factor $-2k/B_k$, and both have tame level one, so they
agree by the $q$-expansion principle \cite[Corollary~2.6.3 and Proposition~2.8.3]{Kat73a}:
$E_k-VE_k=-\frac{2k}{B_k}\theta^{k-1}G^*_{2-k}$.  Pulled back to level $\Gamma_1(N)$, both are rigid analytic
sections of $\omega^k$ on the tube in $X_1(N)$ of the ordinary locus of its special fibre, cusps included.  By ($\theta$),
$\nabla\alpha_k=-\frac{2k}{B_k}\,\eta_{\theta^{k-1}G^*_{2-k}}=\eta_{E_k-VE_k}=(1-\Phi)\eta_k$.  The section $s_g$ of
($\theta$) lives on $X_1(N)$; we pull it back along $X(N)\to X_1(N)$, which preserves $\nabla$ and overconvergence.
Finally $\alpha_k$ is invariant under $\GL_2(\Z/N)$ because $\eta_k$ is, and $\alpha_k$ is unique by (H0).
\end{proof}

\begin{corollary}\label{cor:11.11}
Assume \textup{(Can)}, \textup{(CT)}, \textup{(H0)}, \textup{(Tp)} and \textup{(Col96)}, and let
$F_k$ be the family of Lemma~\textup{\ref{lem:11.9}} for $\eta=\eta_k$ and $\alpha=\alpha_k$ of
Lemma~\textup{\ref{lem:11.10}}.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U(\alpha_k)=p^{2n+1}\alpha_k$ as overconvergent sections on $Y^{\rm ord}$, where
  $(Us)(y):=\sum_{C\ne C_0(y)}\lambda_C^*\,s(y/C)$;
\item $\tilde T_pF_k=(1+p^{2n+1})F_k$ at every non-cuspidal point of $W_{r_1}$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{The Hecke operator on $\eta_k$.}  Let $\lambda_C\colon E\to E/C$, and let $\omega'_C$ be the differential on
$E/C$ with $\lambda_C^*\omega'_C=\omega$.  Then $\check\lambda_C^*\omega=p\,\omega'_C$ and
$E_k(E/C,p\,\omega'_C)=p^{-k}E_k(E/C,\omega'_C)$, so by (Tp),
$(1+p^{k-1})E_k(E,\omega)=p^{-1}\sum_CE_k(E/C,\omega'_C)$.  By the computation of Identity~1 in the proof of
Lemma~\ref{lem:11.10},
\[
  \tilde T_p\eta_k=\sum_C\lambda_C^*\eta_k(E/C)=p^{-1}\sum_CE_k(E/C,\omega'_C)\,\omega^{2n}\otimes
  \mathrm{KS}(\omega^2)=(1+p^{k-1})\,\eta_k .
\]

\emph{$U\circ\Fr=p^{2n+1}$ on sections and forms invariant under $\GL_2(\Z/N)$.}  For $C\ne C_0(y)$,
$C_0(y/C)=E_y[p]/C$ by (Can), and the composite $E_y\to E_y/C\to E_y/E_y[p]\cong E_y$ is $[p]$, which acts by $p^{2n}$
on $\Sym^{2n}H^1$.  On $X(N)$ the point $y/E_y[p]$ is the image of $y$ under the element $\langle p\rangle$ of
$\GL_2(\Z/N)$ (the level structure is multiplied by $p$), so for invariant sections and forms the $p$ terms each give
$p^{2n}$ times the value at $y$.

(i) $U$ is the trace along $\varphi$.  By (Can) it carries sections on $W_{r/p}$ to sections on $W_r$, so it preserves
overconvergence; at a cusp the $p$ other quotients of the Tate curve are Tate curves with parameters $\zeta q^{1/p}$.
$U$ commutes with $\nabla$, and $\tilde T_p=\Fr+U$ on $W_r$.  Hence
\[
  \nabla(U\alpha_k-p^{2n+1}\alpha_k)=U\eta_k-\eta_k-p^{2n+1}\eta_k+\Fr\,\eta_k=\tilde T_p\eta_k-(1+p^{2n+1})\eta_k=0 .
\]
So $U\alpha_k-p^{2n+1}\alpha_k$ is an overconvergent horizontal section, and it is zero by (H0).

(ii) Let $y\in W_{r_1}$ be non-cuspidal.  By (Can), $y/C\in W_{r_1/p}\subset W_{r_1}$ for $C\ne C_0(y)$, and these
points are non-cuspidal.  Lemma~\ref{lem:11.9}(a) at $y$ gives $\Fr(F_k)(y)=p^{2n+1}(F_k(y)-\alpha_k(y))$.
Lemma~\ref{lem:11.9}(a) at the points $y/C$, pulled back by $\lambda_C$ and summed over the $p$ subgroups
$C\ne C_0(y)$, gives $p^{2n+1}F_k(y)=p^{2n+1}(UF_k(y)-U\alpha_k(y))$; here Lemma~\ref{lem:11.9}(c) identifies
$F_k$ at $y/E_y[p]$ with $F_k$ at $y$.  So $UF_k=F_k+U\alpha_k$, and
\[
  \tilde T_pF_k-(1+p^{2n+1})F_k=p^{2n+1}(F_k-\alpha_k)+F_k+U\alpha_k-(1+p^{2n+1})F_k=U\alpha_k-p^{2n+1}\alpha_k=0 .
  \qedhere
\]
\end{proof}

\subsection{The constant of integration at \texorpdfstring{$E_0$}{E0}, and the CM points}
\label{sec:11.6}

\begin{theorem}\label{thm:11.12}
Assume \textup{(Can)}, \textup{(CT)}, \textup{(H0)}, \textup{(Tp)} and \textup{(Col96)}.  Let
$k=2n+2\ge4$, and let $F_k$ be the Frobenius-equivariant primitive of $\eta_k$: the family of
Lemma~\textup{\ref{lem:11.9}} for $\eta=\eta_k$ and the section $\alpha_k$ of Lemma~\textup{\ref{lem:11.10}}.
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F_k$ is analytic on every supersingular residue disc, and it is the pull-back of a section defined at level
  one: $F_k(E,\text{level structure})$ depends only on $E$ and is compatible with isomorphisms.  On $D$ it reads
  $F_k(a)=P_a\bigl(F_k(0)+\int_0^a\eta_k\bigr)$, the integral taken in the horizontal frame.
\item $\tilde T_pF_k=(1+p^{k-1})F_k$ on $D$.
\item Let $c_k\in\Qp$ be the coordinate of $F_k(0)\in\Sym^{2n}H^1_{\dR}(E_0/\Qp)$ on $(\omega_0\omega_0')^n$, in the
  basis of monomials in $\omega_0,\omega_0'$.  For every subgroup $C\subset E_0[p]$ of order $p$ let $a_C\in D$ be a
  point with $E_{a_C}\cong E_0/C$ \textup{(}Lemma~\textup{\ref{lem:11.6})}.  Then
  \begin{equation}\label{eq:11.2}
    \bigl(1+p^{2n+1}-(p+1)(-p)^n\bigr)\,c_k=(-p)^n\sum_Cc_{k,\mathrm{loc}}(a_C),
  \end{equation}
  with $c_{k,\mathrm{loc}}$ as in Proposition~\textup{\ref{prop:11.7}(d)}.  The factor on the left is
  $(1-p^n)(1-p^{n+1})$ for $n$ even and $(1+p^n)(1+p^{n+1})$ for $n$ odd.  For $k\in\{4,6,\dots,14\}$ the right side
  is $3(-p)^n\,r_k\,\varepsilon\sum_{i=1}^h\mathscr L_{n,w_k}(z_i)$, with $r_6=-27/32$ and $r_k$ as in
  Proposition~\textup{\ref{prop:11.7}(d)} otherwise.
\item For $k=6$: $F_6(0)=c_6\,(\omega_0\omega_0')^2$, with no other coordinate, and
  \[
    (1-p^2)(1-p^3)\,c_6=-\frac{81\varepsilon}{32}\,p^2\sum_{i=1}^h\mathscr L(z_i).
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:11.13}
For a subgroup $C\subset E_0[p]$ of order $p$ let $E'_C\colon Y^2=X^3+A'_CX+B'_C$ be the model
of $E_0/C$ for which $\lambda_C^*(dX/Y)=\omega_0$, and put $\delta_C:=(4A_C'^3+27B_C'^2)/27=\Delta(E'_C)/\Delta(E_0)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $T_{11}(a_C)=0$ for every $C$; that is, $F_1(z_i)=0$ for $i=1,\dots,h$.  The series $F_1$ has exactly $h$ zeros
  in the closed disc $v(z)\ge3/(p+1)$, counted with multiplicity, and all of them have valuation $3/(p+1)$.
  Moreover $z_1,\dots,z_h$ are exactly these zeros, and each is simple.
\item If \textup{(CT)} holds, then $B'_C=\beta^6\,T_{12}(a_C)^6$, and
  \[
    \delta_C=\beta^{12}\,(1-z)\,z^4\,F_2(z)^{12}/2^{20}\qquad\text{at }z=z(a_C).
  \]
  The number $\delta_C$ is a nonzero algebraic integer, depends only on the $\mu_3$-orbit of $C$, and lies in
  $\Q(j(E_0/C))$.
\item If \textup{(Cl)(e)} and \textup{(f)} hold, then $\beta^6=2^4\,3^6\,\Gamma_p(1/3)^{-18}$, $\beta^3=-108\,\Gamma_p(1/3)^{-9}$ and
  $\beta=-3\cdot4^{1/3}\,\Gamma_p(1/3)^{-3}$, where $4^{1/3}$ is the unique cube root of $4$ in $\Qp$.  If \textup{(CT)}, \textup{(Cl)(e)}
  and \textup{(f)} hold, then $B'_C=2^4\,3^6\,T_{12}(a_C)^6\,\Gamma_p(1/3)^{-18}$ and
  $\delta_C=(3/2)^{12}\,(1-z)\,z^4\,F_2(z)^{12}\,\Gamma_p(1/3)^{-36}$ at $z=z(a_C)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:11.14}
Assume \textup{(CT)}, \textup{(Cl)(e)} and \textup{(f)}.  Then $F_2(z_i)={}_2F_1(\tfrac5{12},\tfrac{11}{12};\tfrac43;
z_i)$ is transcendental over $\Q$ for $i=1,\dots,h$.
\end{corollary}

\begin{remark}\label{rem:11.15}
For the curve $x^3+y^3=1$, which also has $j$-invariant $0$, the matrix of the Frobenius endomorphism of its reduction
at a prime $p\equiv2\pmod3$, acting on crystalline cohomology in the basis $(\omega,\eta)$ of its de Rham cohomology
used in \cite{Bak26c}, has entries $\xi$ and $-p/\xi$ with $\xi\in\Qbar^\times\,\Gamma_p(1/3)^3$, where $\Gamma_p$ is
Morita's $p$-adic gamma function, and $\Gamma_p(1/3)$ is transcendental \cite[Theorem~1(a), Lemma~5.3 and Proposition~5.6]{Bak26c}.  Lemma~\ref{lem:11.4}
transfers this to $E_0$.
\end{remark}

\begin{remark}\label{rem:11.16}
The shape of Theorem~\ref{thm:11.12}(iii), a $p$-adic quantity written as a sum over supersingular CM points of
values of a Coleman primitive of an Eisenstein series, occurs in \cite[Proposition~7.9]{AI24} for an Eisenstein series
of weight $2$ with an even non-trivial character and CM points of conductor $dp^n$ with $n\ge n_2(p)$
\cite[Definition~4.24]{AI24}, with \cite[Theorem~7.1]{AI24} the corresponding statement for cusp forms.  For $p$ split
in the CM field, the ordinary analogue is Katz's construction from values of $p$-adic Eisenstein series at ordinary
CM points \cite[(4.1.6), (4.1.9), (8.6.8) and Theorem~8.0.9, p.~532]{Kat76}; supersingular primes are not treated
there.  For the $p$-adic values of the weight-two Eisenstein series at CM curves, at supersingular primes included,
see \cite{Gue25}.  The $p$-adic realizations of the elliptic polylogarithm of a CM elliptic curve with good
reduction, supersingular reduction included, are studied in \cite{BKT10}, and the syntomic Eisenstein class on the
ordinary locus of the modular curve in \cite{BK10}, where its explicit description over the supersingular points is
left open \cite[Introduction]{BK10}.  Lemma~\ref{lem:11.47} follows the template of \cite[Lemma~6.4.3]{HW24},
which treats cusp forms on compact Shimura curves; \cite[Remark~6.4.6]{HW24} states that the method applies to modular
curves after the log structure is taken into account, without a proof, and we prove the case needed here.  The
primitive of Lemma~\ref{lem:11.9} is the counterpart, for the Eisenstein class, of the Coleman primitive of a cusp
form \cite[\S3.6, Theorem~3.15]{BDP13}.  Lemma~\ref{lem:11.10} rests on Coleman's theorems
\cite[Proposition~4.3, Theorem~5.4, and Note~2 on p.~230]{Col96}, and the count in Theorem~\ref{thm:11.13}(i) on
\cite[Theorem~3.3(vi)]{Buz03}.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:11.12}}
\label{sec:11.7}

The form $\eta_k$ is defined at level one, so it is invariant under $\GL_2(\Z/N)$; by Lemma~\ref{lem:11.10},
(Col$'$) holds for it with $\alpha_k$, and $F_k$ is defined.

(i) By Lemma~\ref{lem:11.9}(b), (c), $F_k$ is analytic on every supersingular residue disc, depends only on the
curve and is compatible with isomorphisms.  Let $\tilde y_0$ be a point of $X$ over $E_0$ and $\tilde D$ its residue
disc.  By Lemma~\ref{lem:11.5} the pull-back of $F_k$ to $D$ is an analytic section, and by
Lemma~\ref{lem:11.9}(c) it is the same for every choice of $\tilde y_0$ and of the level structure on $E_a$.  The
formula on $D$ is Lemma~\ref{lem:11.9}(b).

(ii) Let $a\in D$.  By the argument of Lemma~\ref{lem:11.6}(1), applied to $E_a$, whose reduction is
$\bar E_0$, every quotient of $E_a$ by a subgroup of order $p$ lies in $D$; over $D$ the Hecke correspondence is
finite \'etale of degree $p+1$, so $\tilde T_pF_k$ is analytic on $D$.  It commutes with $\nabla$, and
$\tilde T_p\eta_k=(1+p^{k-1})\eta_k$ (proof of Corollary~\ref{cor:11.11}).  So
$H:=\tilde T_pF_k-(1+p^{k-1})F_k$ is analytic on $D$ with $\nabla H=0$, and its coordinates in the horizontal frame
are constants by (Cl)(d).  By Corollary~\ref{cor:11.11}(ii), $H$ vanishes on the annulus $D\cap W_{r_1}$, so
$H=0$ on $D$.

(iii) Let $C$ be a subgroup of order $p$, and $a_C$, $\iota_C$, $\psi_C=\iota_C\circ\lambda_C$, $g_C$ and $\zeta_C$ as
in Lemma~\ref{lem:11.6}.  By (i), $F_k(a_C)=P_{a_C}(F_k(0)+V_C)$ with
$V_C:=\int_0^{a_C}\eta_k\in\Sym^{2n}H^1_{\dR}(E_0)\otimes L'$, the local primitive in the horizontal frame.  Since $F_k$
is compatible with isomorphisms, the term of $\tilde T_pF_k$ at $E_0$ that belongs to $C$ is
$\lambda_C^*F_k(E_0/C)=\psi_C^*F_k(a_C)$, and by \eqref{eq:11.1}
\[
  \psi_C^*F_k(a_C)=\Sym^{2n}(\pi^*g_C^*)\bigl(F_k(0)+V_C\bigr).
\]
In the basis $\omega_0^i\omega_0'^{2n-i}$, $g_C^*$ multiplies the $i$-th vector by $\zeta_C^{2i-2n}$, which is $1$ for
$i=n$, and by Lemma~\ref{lem:11.3} $\pi^*$ sends the $i$-th vector to $\alpha^i\beta^{2n-i}$ times the
$(2n-i)$-th.  So the coordinate $n$ of $\Sym^{2n}(\pi^*g_C^*)(V)$ is $(\alpha\beta)^n=(-p)^n$ times the coordinate $n$ of
$V$, and no other coordinate of $V$ contributes.  By (ii) at $a=0$, $(1+p^{2n+1})F_k(0)=\sum_C\psi_C^*F_k(a_C)$; taking
the coordinate $n$,
\[
  (1+p^{2n+1})\,c_k=(-p)^n\sum_C\bigl(c_k+c_{k,\mathrm{loc}}(a_C)\bigr),
\]
which is \eqref{eq:11.2}, since there are $p+1$ subgroups.  The factorizations are
$1+p^{2n+1}-(p+1)p^n=(1-p^n)(1-p^{n+1})$ and $1+p^{2n+1}+(p+1)p^n=(1+p^n)(1+p^{n+1})$.  That $c_k\in\Qp$ is
Lemma~\ref{lem:11.9}(c), $E_0$ being defined over $\Qp$.  For $k\le14$, by
Proposition~\ref{prop:11.7}(d), $c_{k,\mathrm{loc}}$ is a power series in $z$; so it takes the same value at the
three points $a$ over one value of $z$, and by Lemmas~\ref{lem:11.2} and~\ref{lem:11.6}(1) the sum
over $C$ is three times the sum over $z_1,\dots,z_h$.

(iv) $\zeta_3$ acts on $\omega_0^i\omega_0'^{4-i}$ by $\zeta_3^{i+2(4-i)}=\zeta_3^{2-i}$, which is $1$ only for $i=2$
among $0\le i\le4$.  $F_6(0)$ is invariant under $\operatorname{Aut}(E_0)$ by (i), so $F_6(0)=c_6(\omega_0\omega_0')^2$.
The displayed identity is (iii) with $n=2$, since $1+p^5-(p+1)p^2=(1-p^2)(1-p^3)$ and
$3p^2\cdot(-\frac{27}{32})=-\frac{81}{32}p^2$.  \qed

\subsection{Proof of Theorem~\ref{thm:11.13}}
\label{sec:11.8}

(i) \emph{The vanishing.}  By Corollary~\ref{cor:11.35} with $m=1$, $T_{11}(a_C)=0$; that argument does not use (CT).
Under (CT) it also follows directly: $\psi_C^*\omega_{a_C}$ is a regular differential on $E_0$, so it lies in $L'\omega_0$.  Also
$\omega_{a_C}=T_{11}(a_C)h_1(a_C)+T_{12}(a_C)h_2(a_C)=P_{a_C}\bigl(T_{11}(a_C)\omega_0+T_{12}(a_C)\omega_0'\bigr)$.  By
\eqref{eq:11.1} and Lemma~\ref{lem:11.3},
\begin{equation}\label{eq:11.3}
  \psi_C^*\omega_{a_C}=\pi^*g_C^*\bigl(T_{11}(a_C)\omega_0+T_{12}(a_C)\omega_0'\bigr)
  =\zeta_C\,\alpha\,T_{11}(a_C)\,\omega_0'+\zeta_C^{-1}\beta\,T_{12}(a_C)\,\omega_0 .
\end{equation}
The $\omega_0'$-component must vanish, and $\alpha\ne0$; so $T_{11}(a_C)=0$, that is, $F_1(z_i)=0$ for every $i$, by
Proposition~\ref{prop:11.7}(b) and Lemma~\ref{lem:11.6}(1).

\emph{The Newton polygon.}  Write $A_m=\frac{(1/12)_m}{m!}\cdot\frac{(7/12)_m}{(2/3)_m}$.
\begin{itemize}
\item $v(A_m)\ge0$ for $m<h$: by the proof of Proposition~\ref{prop:11.7}(c), $v(A_m)\ge-v(\prod_{i<m}(3i+2))$,
  and $3i+2<p$ for $i<h-1$.
\item $v(A_h)=-1$.  The factor $3(h-1)+2=p$ divides the denominator once, and $v(h!)=0$.  No factor $12i+1$ or $12i+7$
  with $i<h$ of the numerator $12^{-2h}\prod_{i<h}(12i+1)(12i+7)$ is divisible by $p$: these numbers are below $4p$ and
  are congruent to $1$ or $7$ modulo $12$, while $p$, $2p$, $3p$ are congruent to $5$ or $11$, to $10$, and to $3$ or
  $9$.
\item For $m>h$, $v(A_m)\ge-\lfloor\log_p(3m)\rfloor>-m/h$.  If $3m<p^2$ the middle term is at least $-1$, and $m>h$.
  If $3m\ge p^2$, then $\log_p(3m)<3m/(p+1)=m/h$, because $x\mapsto x/(p+1)-\log_px$ is increasing for $x\ge p^2$ and
  positive at $x=p^2$.
\end{itemize}
So the Newton polygon of $F_1$ begins with one segment from $(0,0)$ to $(h,-1)$, and every other point lies strictly
above the line through it.  Hence $F_1$ has exactly $h$ zeros in the closed disc $v(z)\ge1/h=3/(p+1)$, counted with
multiplicity, all of valuation exactly $1/h$, and every other zero in the open unit disc has smaller valuation
\cite[Chapter~IV, \S4, Theorem~14]{Kob84}.

\emph{The points.}  We show $v(z_i)=3/(p+1)$ for every $i$.
\begin{itemize}
\item[($\alpha$)] $v(E_0)=1$.  Indeed $E_{p-1}$ vanishes at $E_0$: for a modular form $f$ of level one and weight
  $w$ over $\C$, invariance under the element of $\SL_2(\Z)$ of order three fixing $\rho=e^{2\pi i/3}$ gives
  $f(\rho)=\rho^{\pm w}f(\rho)$, so $f(\rho)=0$ when $3\nmid w$; and $3\nmid p-1$ because $p\equiv2\pmod3$.  As
  $E_0\otimes\C\cong\C/(\Z\rho+\Z)$ up to homothety and $E_{p-1}$ has rational coefficients, $E_{p-1}(E_0,\omega_0)=0$.
\item[($\beta$)] By \cite[Theorem~3.3(vi)]{Buz03}, since $v(E_0)\ge p/(p+1)$, every quotient $E_0/C$ has
  $v(E_0/C)=1/(p+1)$, and the canonical subgroup of $E_0/C$ is $E_0[p]/C$.
\item[($\gamma$)] On $D$, $E_{p-1}(E_a,\omega_a)$ is a polynomial in $a$, since it is a polynomial in
  $E_4(E_a,\omega_a)=-3a$ and $E_6(E_a,\omega_a)=27/2$.  Its coefficients are $p$-integral: $E_{p-1}$ is a form of
  level one over $\Z_{(p)}$ lifting the Hasse invariant \cite[\S2.1, p.~98]{Kat73a}, so its value on the family over
  $\Zp[a,\Delta_0^{-1}]$ is integral there, and $\Delta_0=4a^3+27$ is primitive in $\Zp[a]$ (Gauss's lemma).  It
  vanishes at $a=0$ by ($\alpha$), and its reduction is the Hasse invariant of the family $y^2=x^3+\bar ax+1$ with
  $dx/y$, that is, the coefficient of $x^{p-1}$ in $(x^3+\bar ax+1)^{(p-1)/2}$ \cite[\S2.4 and \S3.1]{AH17} (an equality at every $\bar a\in\Fpbar$ with
  $\Delta_0\ne0$, hence an equality of polynomials).
  Its coefficient of $\bar a$ comes only from the monomials $(x^3)^i(\bar ax)1^l$ with $3i+1=p-1$ and
  $i+1+l=(p-1)/2$, that is $i=(p-2)/3$ and $l=(p-5)/6$, both integers since $p\equiv5\pmod6$.  It is the multinomial
  coefficient $\bigl(\frac{p-1}2\bigr)!/(i!\,l!)$, which is prime to $p$.  So the reduction has a simple zero at $a=0$ (Igusa's theorem that the Hasse invariant has only simple zeros
\cite[proof of Theorem~4.3, p.~149]{Kat73a}, here checked directly).  So $E_{p-1}(E_a,\omega_a)=a\,u(a)$ with $u\in\Zp[a]$ and $u(0)\in\Zp^\times$; hence $u$ is a unit on $D$ and
  $v(E_a)=\min(v(a),1)$ for every $a\in D$.  Since $\omega_{a_C}$ is a generator of the invariant differentials of
  $E_{a_C}$ over the integers of $L'$ ($\Delta_0$ is a unit), ($\beta$) gives $v(a_C)=1/(p+1)$, hence
  $v(z(a_C))=3/(p+1)$.
\end{itemize}
By Lemma~\ref{lem:11.2}(b), $z_1,\dots,z_h$ are $h$ distinct zeros of $F_1$ of valuation $3/(p+1)$; so they are
the $h$ zeros of the first segment, each simple.

(ii) Let $(X,Y)$ be the coordinates of $E'_C$, and $s$ a sixth root of $B'_C$.  Then $(X,Y)\mapsto(X/s^2,Y/s^3)$ is an
isomorphism from $E'_C$ to $E_{a}$ with $a=A'_C/s^4$, and it pulls $\omega_a$ back to $s\,dX/Y$.  Choosing $a_C$ and
$\iota_C$ this way, $\psi_C^*\omega_{a_C}=s\,\omega_0$, and by \eqref{eq:11.3} $s=\zeta_C^{-1}\beta\,T_{12}(a_C)$;
hence $B'_C=\beta^6T_{12}(a_C)^6$.  Now $4A_C'^3=4a_C^3B_C'^2$, so $\delta_C=B_C'^2(4a_C^3+27)/27=B_C'^2(1-z)$, and
$T_{12}(a)^{12}=(a/6)^{12}F_2(z)^{12}=z^4F_2(z)^{12}/2^{20}$, because $a^{12}=(27z/4)^4$ and $6^{12}=2^{12}3^{12}$.  This
gives the formula.

The number $\delta_C$ is algebraic, because $C$, $E_0/C$ and the model $E'_C$ are defined over $\Qbar$, and nonzero,
because $E'_C$ is nonsingular.  If $g$ is an automorphism of $E_0$, then $E_0/g(C)\cong E_0/C$ through $g$, and
$g^*\omega_0=\zeta\omega_0$ with $\zeta\in\mu_6$; since $\Delta$ has weight $12$, $\delta_{g(C)}=\delta_C$.  So
$\delta_C$ depends only on the $\mu_3$-orbit of $C$.  An automorphism $\sigma$ of $\Qbar$ fixing $j(E_0/C)$ maps
$E_0/C$ to $E_0/\sigma(C)$, which has the same $j$-invariant, so $\sigma(C)$ is in the orbit of $C$ by
Lemma~\ref{lem:11.2}(b); since $E_0$ and $\omega_0$ are defined over $\Q$, $\sigma(\delta_C)=\delta_{\sigma(C)}=
\delta_C$, and $\delta_C\in\Q(j(E_0/C))$.  Finally, over $\C$ write $E_0=\C/\Lambda$ with $\omega_0$ corresponding to
$dz$; then $E'_C=\C/\Lambda'$ with $dX/Y$ corresponding to $dz$, and $\delta_C=\Delta(\Lambda')/\Delta(\Lambda)$ is the
value at a CM point of one of the functions $\Delta((u+i)/p)/\Delta(u)$ $(0\le i<p)$ or
$p^{12}\Delta(pu)/\Delta(u)$ of $u$ in the upper half-plane, which are integral over $\Z[j]$ \cite[Chapter~12]{Lan87}; as $j(E_0)=0$, $\delta_C$ is an
algebraic integer.

(iii) By Lemma~\ref{lem:11.4}, whose sign $\pm1$ disappears in the sixth power,
$\beta^6=36^6\,(c\,\sigma(c))^{-6}\,\Gamma_p(1/3)^{-18}$.  As in the proof of that lemma, $\sigma(c)=\zeta c$ with $\zeta^6=1$,
so $(c\,\sigma(c))^6=c^{12}=(-432)^2=2^83^6$, and $\beta^6=2^{12}3^{12}/(2^83^6)\cdot\Gamma_p(1/3)^{-18}=2^43^6\,\Gamma_p(1/3)^{-18}$.
Under (CT), the formula $B'_C=\beta^6T_{12}(a_C)^6$ of (ii) then gives the formula for $B'_C$, and the formula of (ii) for
$\delta_C$, with $\beta^{12}=2^83^{12}\Gamma_p(1/3)^{-36}$ and $2^83^{12}/2^{20}=(3/2)^{12}$, gives the formula for $\delta_C$.
Next, $\varepsilon_3=\Gamma_p(1/3)\Gamma_p(2/3)=1$: by the reflection formula $\Gamma_p(x)\Gamma_p(1-x)=(-1)^{R(x)}$ for $p\ge3$, where
$R(x)\in\{1,\dots,p\}$ is the representative of $x$ modulo $p$ \cite[Appendix~1, p.~169]{Rob01}, and $R(1/3)=(p+1)/3$, which is even
because $6\mid p+1$.  Now $(c^3)^2=-432=-3\cdot12^2$, so $c^3=\pm12\sqrt{-3}$ with $\sqrt{-3}\in\Q_q$; as $p\equiv2\pmod3$,
$\Qp(\sqrt{-3})$ is the unramified quadratic extension of $\Qp$, on which $\sigma$ restricts to the nontrivial automorphism, so
$\sigma(c^3)=-c^3$ and $(c\,\sigma(c))^3=c^3\sigma(c^3)=-c^6=432$.  Hence $\beta^3=(-36)^3\,432^{-1}\,\Gamma_p(1/3)^{-9}=
-108\,\Gamma_p(1/3)^{-9}$.  Finally, $c\,\sigma(c)\in\Qp$ by Lemma~\ref{lem:11.4}, and $\Qp$ contains no primitive cube root
of unity, as $-3$ is not a square modulo $p$, so cubing is injective on $\Qp^\times$; and $2$ is a cube in $\Zp^\times$, because cubing is
bijective on $\F_p^\times$ ($3\nmid p-1$) and Hensel's lemma applies ($3x^2$ is a unit).  As $(c\,\sigma(c))^3=432=6^3\cdot2$, this
gives $c\,\sigma(c)=6\cdot2^{1/3}$, with $2^{1/3}$ the cube root of $2$ in $\Qp$, and $\beta=-36\,(6\cdot2^{1/3})^{-1}\Gamma_p(1/3)^{-3}=
-3\cdot2^{2/3}\,\Gamma_p(1/3)^{-3}$, with $2^{2/3}=4^{1/3}$.  \qed

\subsection{Proof of Corollary~\ref{cor:11.14}}
\label{sec:11.9}

By Theorem~\ref{thm:11.13}(ii), $F_2(z_i)^{12}=2^{20}\delta_C/\bigl(\beta^{12}(1-z_i)z_i^4\bigr)$ for $C$ in the
$i$-th orbit.  Here $\delta_C$ is a nonzero algebraic number, and $z_i$ is algebraic with $z_i\ne0,1$.  If $F_2(z_i)$
were algebraic, $\beta^{12}$, and so $\beta$, would be algebraic, contrary to Lemma~\ref{lem:11.4}.  \qed

\subsection{Split primes}
\label{sec:11.10}

In this subsection only, $p\ge7$ is a prime with $p\equiv1\pmod3$, so that $p$ splits in $K$ and $E_0$ has ordinary
reduction; $D$ is now the ordinary residue disc of $E_0$, with the same family $E_a$ and the same notation, and the
level $N\ge5$ is prime to $p$ ($N=7$, or $N=5$ if $p=7$).  Lemma~\ref{lem:11.5} and its proof hold unchanged on
this disc.  We use one more input.

\smallskip\noindent\textbf{(CM-ord)} \emph{Classical CM facts at an ordinary prime.}  Reduction identifies
$\End(E_0)=\cO_K$ with $\End(\bar E_0)$ \cite[Chapter~13, \S4]{Lan87}, \cite[Theorem~21.12 and \S21.6]{Sut21} (reduction is injective, $\bar E_0$ is ordinary, and $\cO_K$ is maximal;
see \cite[Theorem~13.19]{Sut22}), and the order $\Z+p\cO_K$ has class number
$(p-1)/3$, its ring class polynomial $H_{-3p^2}$ having as roots the $j$-invariants of its proper ideal classes
\cite[7.24]{Cox13}, \cite[(3)]{Cla22}, \cite[Lecture~20, \S20.3]{Sut21},
\cite[\S1 and Appendix~1, proof of Lemma~8]{Sut11}.

\begin{theorem}\label{thm:11.17}
Let $p\ge7$ with $p\equiv1\pmod3$, and $N$ as above.  Assume \textup{(Can)}, \textup{(CT)}, \textup{(H0)},
\textup{(Tp)}, \textup{(Col96)} and \textup{(CM-ord)}.  Let $k=2n+2\ge4$, let $F_k$ be the
Frobenius-equivariant primitive of $\eta_k$ as in Theorem~\textup{\ref{thm:11.12}}, and let $c_k\in\Qp$ be the
coordinate of $F_k(0)$ on $(\omega_0\omega_0')^n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All $p+1$ curves $E_0/C$ lie in the residue disc $D$ of $E_0$.  For the two subgroups $C$ that are stable under
  $\cO_K$, the kernels of the two endomorphisms of norm $p$ up to units, $E_0/C\cong E_0$.  The other $p-1$ subgroups
  form $h':=(p-1)/3$ orbits under $\mu_3$; the curves of different orbits have different $j$-invariants
  $j'_1,\dots,j'_{h'}$, which are the roots of $H_{-3p^2}$.  Put $z'_i:=j'_i/(j'_i-1728)$.
\item With $a_C\in D$ such that $E_{a_C}\cong E_0/C$,
  \[
    (1-p^n)(1-p^{n+1})\,c_k=p^n\sum_Cc_{k,\mathrm{loc}}(a_C),
  \]
  and for $k\in\{4,6,\dots,14\}$ the right side is $3p^n\,r_k\,\varepsilon\sum_{i=1}^{h'}\mathscr L_{n,w_k}(z'_i)$.
\item For $k=6$: $F_6(0)=c_6\,(\omega_0\omega_0')^2$, and $(1-p^2)(1-p^3)\,c_6=-\frac{81\varepsilon}{32}\,p^2
  \sum_{i=1}^{h'}\mathscr L(z'_i)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Every point of $D$ has reduction $\bar E_0$, which is ordinary; its two subgroup schemes of order $p$ are the
kernel of Frobenius and the \'etale one, with quotients $\bar E_0^{(p)}$ and $\bar E_0^{(1/p)}$, both equal to $\bar E_0$
because $\bar E_0$ is defined over $\F_p$.  So every $E_0/C$ has reduction $\bar E_0$, and by
Lemma~\ref{lem:11.5} it is $E_{a_C}$ for some $a_C\in D$.  As $p$ splits, $E_0[p]$ is a free module of rank one
over $\cO_K/p\cO_K\cong\F_p\times\F_p$; it has exactly two $\cO_K$-stable lines, the two factors, and they are the
kernels of $\mu$ and $\bar\mu$ for $\mu\in\cO_K$ of norm $p$.  For these $C$, $E_0/C\cong E_0$, so $z(a_C)=0$ and
$a_C=0$.  A line fixed by $[\zeta_3]$ is $\cO_K$-stable, so $\mu_3$ acts freely on the other $p-1$ lines.  For such a
line, written as a lattice $\Lambda'$ with $\Lambda\subset\Lambda'\subset p^{-1}\Lambda$ as in the proof of
Lemma~\ref{lem:11.2}(b), $\cO_K\Lambda'=p^{-1}\Lambda$, because the $\cO_K$-span of a line that is not
$\cO_K$-stable is the whole of $p^{-1}\Lambda/\Lambda$; the argument there shows that curves of different orbits are
not isomorphic and that each has endomorphism ring $\Z+p\cO_K$.  By (CM-ord) there are $(p-1)/3$ classes, so the
$h'$ orbits give all of them, and the $j'_i$ are the roots of $H_{-3p^2}$.

(ii) The point $E_0$ has $v(E_0)=0$, so it lies in $W_{r_1}$, and Corollary~\ref{cor:11.11}(ii) gives
$\tilde T_pF_k(0)=(1+p^{2n+1})F_k(0)$.  On the ordinary disc $D$, $F_k$ is analytic with
$F_k(a)=P_a(F_k(0)+\int_0^a\eta_k)$, by Lemma~\ref{lem:11.9}(a) and the argument of its Step~6.  Let
$\psi_C:=\iota_C\circ\lambda_C\colon E_0\to E_{a_C}$, with $\iota_C\colon E_0/C\to E_{a_C}$ an isomorphism.  Its
reduction is an endomorphism of $\bar E_0$ of degree $p$, so by (CM-ord) it is the reduction of some $\mu_C\in\cO_K$ of
norm $p$, and by both halves of (CT), as in the proof of Lemma~\ref{lem:11.6}(3),
$\psi_C^*\circ P_{a_C}=[\mu_C]^*$ on $H^1_{\dR}(E_0)\otimes L'$.  With $\zeta_3\in\Qp$, $[\mu_C]^*$ multiplies
$\omega_0$ by the image of $\mu_C$ and $\omega_0'$ by the image of its conjugate; so $\Sym^{2n}([\mu_C]^*)$ is diagonal
in the basis $\omega_0^i\omega_0'^{2n-i}$, and it is $N(\mu_C)^n=p^n$ on $(\omega_0\omega_0')^n$, for every $C$.  As in
the proof of Theorem~\ref{thm:11.12}(iii), taking the coordinate $n$ of the Hecke relation at $E_0$ gives
$(1+p^{2n+1})c_k=p^n\sum_C(c_k+c_{k,\mathrm{loc}}(a_C))$, and $1+p^{2n+1}-(p+1)p^n=(1-p^n)(1-p^{n+1})$.  The two
$\cO_K$-stable subgroups contribute $c_{k,\mathrm{loc}}(0)=0$, and for $k\le14$ the function $c_{k,\mathrm{loc}}$ is a
power series in $z$ (Proposition~\ref{prop:11.7}(d)); with (i) this gives the second form.

(iii) $F_6(0)$ has only the coordinate on $(\omega_0\omega_0')^2$, by invariance under $\operatorname{Aut}(E_0)$ as in
the proof of Theorem~\ref{thm:11.12}(iv), and (ii) with $n=2$ gives the identity, since $3p^2\cdot(-\frac{27}{32})=
-\frac{81}{32}p^2$.
\end{proof}

\subsection{Hecke operators of level prime to \texorpdfstring{$p$}{p}, and CM points of conductor \texorpdfstring{$p^2$}{p\^{}2}}
\label{sec:11.11}

In this subsection $p\ge5$ and $p\equiv2\pmod3$ again, $\ell$ is a prime different from $p$, and the level $N\ge5$ is
prime to $p\ell$.  The primitive $F_6$ of Theorem~\ref{thm:11.12} does not depend on $N$.  For $N'$ prime to $p$, the pull-back of
$\alpha_6$ along $X(NN')\to X(N)$ satisfies (Col$'$) for $\eta_6$, so it is the section of Lemma~\ref{lem:11.10} at
level $NN'$ by (H0); the pull-back of $F_6$ then has the properties of Lemma~\ref{lem:11.9}(a) at level $NN'$, and by
the uniqueness there it is $F_6$ at level $NN'$.  Two levels are compared at their product.

\smallskip\noindent\textbf{(T$\ell$)} \cite[(1.11.0.2) and Formula~1.11.1]{Kat73a}.  For every prime $\ell$,
$T_\ell E_k=(1+\ell^{k-1})E_k$, with $T_\ell$ normalized as in (Tp); this is (Tp) with $\ell$ in place of $p$, and it is
used over $\Zp$, where $\ell$ is invertible.

\smallskip\noindent\textbf{(Velu)} \cite{Vel71}.  For $E\colon y^2=x^3+Ax+B$ over a field of characteristic $0$ and a
finite subgroup $C$, the curve $E/C$ has the model $Y^2=X^3+A'X+B'$ given by V\'elu's formulas, with
$X=x+\sum_{t\in C\smallsetminus0}\bigl(x(P-t)-x(t)\bigr)$ and $\lambda_C^*(dX/Y)=dx/y$.

\emph{The quaternion order.}  Let $\mathcal O:=\End(\bar E_0)$ over $\Fpbar$ and $\mathcal B:=\mathcal O\otimes\Q$.
Through $[\zeta_3]$ we regard $K\subset\mathcal B$, so that $x\in K$ acts on $\omega_0$ by $x$ and on $\omega_0'$ by $\bar x$
(in a fixed embedding $K\subset\Qp(\zeta_3)$); then $\mathcal B=K\oplus K\pi$ with $\pi x=\bar x\pi$.  For
$\gamma=c+d\pi$ ($c,d\in K$; $\pi$ applied first) the reduced norm is $N(\gamma)=n_c+p\,n_d$ with $n_c:=N(c)$,
$n_d:=N(d)$, and by Lemma~\ref{lem:11.3} the action of $\gamma$ on $H^1_{\dR}(E_0)\otimes\Qbar_p$ through the
Berthelot--Ogus isomorphism is
\begin{equation}\label{eq:11.4}
  \gamma^*\omega_0=c\,\omega_0+d\alpha\,\omega_0',\qquad \gamma^*\omega_0'=\bar d\beta\,\omega_0+\bar c\,\omega_0'.
\end{equation}

\emph{Nodes.}  For a subgroup $C\subset E_0[\ell]$ of order $\ell$ let $E'_C\colon Y^2=X^3+A'_CX+B'_C$ be V\'elu's model of
$E_0/C$ and $\sigma_1(C):=\sum_{t\in C\smallsetminus0}x(t)$.  If $j(E_0/C)$ lies in the residue disc of $E_0$, choose
$s_C$ with $s_C^6=B'_C$, put $a_C:=A'_C/s_C^4\in D$, $\iota_C\colon E'_C\to E_{a_C}$, $(X,Y)\mapsto(X/s_C^2,Y/s_C^3)$, and
$\psi_C:=\iota_C\circ\lambda_C\colon E_0\to E_{a_C}$; put $z_C:=z(a_C)$.  A node with $E_0/C\cong E_0$ is a \emph{loop};
then $a_C=0$.  Condition \textup{(D$_\ell$)} says that $j(E_0/C)$ lies in that disc for every $C$ of order $\ell$.  Let
$M_C$ be the matrix, acting on rows in the basis $\omega_0,\omega_0'$, of $\psi_C^*\circ P_{a_C}$ on
$H^1_{\dR}(E_0)$.  For a $2\times2$ matrix $M=(m_{ij})$ let $K_i(M)$ be the coefficient of $\omega_0^2\omega_0'^2$ in
$(m_{11}\omega_0+m_{12}\omega_0')^i(m_{21}\omega_0+m_{22}\omega_0')^{4-i}$, so that the coordinate on $(\omega_0\omega_0')^2$
of $\Sym^4(M)W$ is $\sum_iK_i(M)W_i$ for $W=\sum_iW_i\,\omega_0^i\omega_0'^{4-i}$.  Write $\int_0^a\eta_6=
\sum_{i=0}^4V_i(a)\,\omega_0^i\omega_0'^{4-i}$ in the horizontal frame.  By the computation of
Proposition~\ref{prop:11.7}(d),
\[
  V_i(a)=\varepsilon\cdot\tfrac94\binom4i6^{i-4}\,a^{5-i}\,G_i(z),\qquad
  G_i(z):=\sum_{m\ge0}\frac{g^{(i)}_m}{3m+5-i}\,z^m,\quad \sum_mg^{(i)}_mz^m:=\frac{F_1(z)^iF_2(z)^{4-i}}{1-z},
\]
and $z\,G_2(z)=\mathscr L(z)/3$.  The $G_i$ lie in $\Q[[z]]$ and converge on the open unit disc, by the bounds
of Proposition~\ref{prop:11.7}(c).

\begin{lemma}\label{lem:11.18}
Let $\lambda\colon E\to E'$ be V\'elu's isogeny with kernel $C$ of order $m$, between $y^2=x^3+Ax+B$ and
$Y^2=X^3+A'X+B'$, over a field of characteristic $0$.  Assume \textup{(Velu)}.  Then $\lambda^*(dX/Y)=dx/y$ and
$\lambda^*(X\,dX/Y)\equiv m\,x\,dx/y-\sigma_1(C)\,dx/y$ modulo exact differentials.  For a node $C$ with $j(E_0/C)$ in the
disc, $M_C=T(a_C)^{-1}\Psi_C$ with $\Psi_C=\left(\begin{smallmatrix}s_C&0\\-\sigma_1(C)/s_C&\ell/s_C\end{smallmatrix}
\right)$, and $\det M_C=\ell$.
\end{lemma}

\begin{proof}
Both sides are classes in algebraic de Rham cohomology over the field of definition, so the identity may be checked
over $\C$.  Write $E=\C/\Lambda$ with $x=\wp_\Lambda(w)$ and $y=\wp'_\Lambda(w)/2$, so that $dx/y=2\,dw$.  V\'elu's
coordinate is $X=\wp_{\Lambda'}(w)=\wp_\Lambda(w)+\sum_{t\ne0}(\wp_\Lambda(w+t)-\wp_\Lambda(t))$ for the lattice
$\Lambda'\supset\Lambda$ of $E'$, the sum over $t\in C\smallsetminus0$.  So $\lambda^*(dX/Y)=2\,dw$, and
$\lambda^*(X\,dX/Y)=2\wp_\Lambda\,dw+2\sum_{t\ne0}(\wp_\Lambda(w+t)-\wp_\Lambda(t))\,dw$.  Since
$\wp_\Lambda(w+t)\,dw-\wp_\Lambda(w)\,dw=d(\zeta_\Lambda(w)-\zeta_\Lambda(w+t))$ and $\zeta_\Lambda(w)-\zeta_\Lambda(w+t)$
is elliptic for $\Lambda$, the sum is $2m\wp_\Lambda\,dw-2\sigma_1(C)\,dw$ up to an exact form.  For the matrix: $\iota_C$
pulls $\omega_a$ back to $s_C\,dX/Y$ and $\omega_a'$ back to $s_C^{-1}X\,dX/Y$, so $(\psi_C^*\omega_{a_C},
\psi_C^*\omega'_{a_C})^t=\Psi_C(\omega_0,\omega_0')^t$; and $(\omega_a,\omega_a')^t=T(a)(P_a\omega_0,P_a\omega_0')^t$.
Finally $\det T(a)=1$, since $T(0)=1$ and the matrix of the system in the proof of
Proposition~\ref{prop:11.7}(b) has trace $0$; so $\det M_C=\det\Psi_C=\ell$.
\end{proof}

\begin{lemma}\label{lem:11.19}
Let $p=5$, let $L$ be a finite extension of $\Q_5$, and let $E$ be an elliptic curve over $L$ that is isogenous to
$E_0$ over $L$.  Then $E$ has good reduction and $v(j(E))>0$.  In particular \textup{(D$_\ell$)} holds for every prime
$\ell\ne5$, and, under \textup{(Velu)}, $a_C$ lies in an unramified extension of $\Q_5$.
\end{lemma}

\begin{proof}
Good reduction passes to curves isogenous over $L$ \cite[Corollary~VII.7.2]{Sil09}, \cite[Lecture~8, Corollary~20]{Sno13}
(it follows from the criterion of
N\'eron--Ogg--Shafarevich \cite[\S2.7]{Mil12}, since an isogeny over $L$ of degree $d$ is a Galois isomorphism on
$m$-torsion for $m$ prime to $d$); the isogeny reduces to an isogeny $\bar E_0\to\bar E$, and supersingularity is
invariant under isogeny \cite[Lecture~13, Theorem~13.2]{Sut22}, so $\bar E$ is supersingular.  In characteristic $5$
the curve $y^2=x^3+ax+b$ has Hasse invariant $2a$, the coefficient of $x^4$ in $(x^3+ax+b)^2$ \cite[\S3.1]{AH17}; so
it is supersingular exactly when $a=0$, that is, when $j=0$, and every elliptic curve over $\Fpbar$ has such a model.  So $j(E)$ reduces to $0$.  For a node $C$ of order $\ell\ne5$: $C$ is defined over
an unramified extension, and so are $A'_C$ and $B'_C$; the discriminant $-16(4A_C'^3+27B_C'^2)$ is a unit, since an
isogeny of degree prime to $p$ is \'etale on the N\'eron models and $\lambda_C^*(dX/Y)=dx/y$ by (Velu), so that V\'elu's
model is minimal, and $A'_C\equiv0$; so $B'_C$ is a unit, and $s_C$ and
$a_C$ are unramified.
\end{proof}

\begin{theorem}\label{thm:11.20}
Assume the inputs of Theorem~\textup{\ref{thm:11.12}} and \textup{(T$\ell$)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\tilde T_\ell F_6=(1+\ell^5)F_6$ on $D$, where $(\tilde T_\ell s)(E):=\sum_C\lambda_C^*s(E/C)$ over the $\ell+1$
  subgroups of order $\ell$.
\item Assume \textup{(D$_\ell$)}.  Then, in $\Sym^4H^1_{\dR}(E_0)\otimes\Qbar_p$,
  \[
    \Bigl[(1+\ell^5)-\sum_C\Sym^4(M_C)\Bigr]F_6(0)=\sum_C\Sym^4(M_C)\int_0^{a_C}\eta_6 ,
  \]
  and in coordinates
  \[
    \Bigl(1+\ell^5-\sum_CK_2(M_C)\Bigr)c_6=\sum_C\sum_{i=0}^4K_i(M_C)\,V_i(a_C).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) \emph{The form.}  The computation of the proof of Corollary~\ref{cor:11.11}, with $\ell$ in place of $p$ and
(T$\ell$) in place of (Tp), gives $\tilde T_\ell\eta_6=(1+\ell^5)\eta_6$.  \emph{Commutation with Frobenius.}  For
$\ell\ne p$ an $\ell$-isogeny induces an isomorphism of $p$-divisible groups, so $E/C$ has the same Hasse valuation as
$E$, $\lambda_C$ carries $C_0(E)$ onto $C_0(E/C)$, and $T_\ell$ maps $W_r$ to $W_r$, ordinary discs to ordinary discs and
supersingular discs to supersingular discs.  For a section $s$ of level one, $\Fr(\tilde T_\ell s)(y)$ and
$\tilde T_\ell(\Fr s)(y)$ are both $\sum_C\mu_C^*s(E_y/(C_0+C))$ with $\mu_C\colon E_y\to E_y/(C_0+C)$; so $\tilde T_\ell$
commutes with $\Phi$, on sections and on forms.  Put $H:=\tilde T_\ell F_6-(1+\ell^5)F_6$.  It is analytic on every
non-cuspidal residue disc, and $\nabla H=0$.  At the non-cuspidal points of $W_{r_1}$, Lemma~\ref{lem:11.9}(a) gives
$H-\Phi(H)=\tilde T_\ell\alpha_6-(1+\ell^5)\alpha_6$, which is overconvergent, since $\tilde T_\ell$ is a trace along a
finite \'etale correspondence, and horizontal, since $\nabla(\tilde T_\ell\alpha_6-(1+\ell^5)\alpha_6)=(1-\Phi)
(\tilde T_\ell\eta_6-(1+\ell^5)\eta_6)=0$.  By (H0) it vanishes, so $H=\Phi(H)$ there.  On $D$, $H=P_a(h)$ for a constant
$h\in\Sym^4H^1_{\dR}(E_0)\otimes\Cp$.  Take $y$ in the annulus $D\cap W_{r_1}$, with parameter $a$.  Its canonical
quotient $y/C_0(y)$ reduces to $\bar E_0^{(p)}=\bar E_0$, so it lies in $D$, with a parameter $a'$, and the isogeny
reduces to $g\circ\pi$ with $g\in\operatorname{Aut}(\bar E_0)$; by (CT), as in Lemma~\ref{lem:11.6}(3),
$\lambda^*\circ P_{a'}=P_a\circ(\pi^*g^*)$.  So $h=p^{-5}\Sym^4(\pi^*g^*)h$.  Since $(g\pi)^2=g\bar g\,\pi^2=-p$, the
eigenvalues of $\pi^*g^*$ are $\pm\sqrt{-p}$, so those of $\Sym^4(\pi^*g^*)$ are $\pm p^2\ne p^5$, and $h=0$.

(ii) Evaluate (i) at $a=0$.  The term of $C$ is $\lambda_C^*F_6(E_0/C)=\psi_C^*F_6(a_C)$, by Theorem~\ref{thm:11.12}(i),
and $F_6(a_C)=P_{a_C}(F_6(0)+\int_0^{a_C}\eta_6)$.  This gives the first identity; the second is its coordinate on
$(\omega_0\omega_0')^2$, with $F_6(0)=c_6(\omega_0\omega_0')^2$.
\end{proof}

\begin{proposition}\label{prop:11.21}
Assume \textup{(CT)} and \textup{(Velu)}, and let $C$ be a node with $j(E_0/C)$ in the disc.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M_C$ is the matrix of $\gamma_C^*$, where $\gamma_C\in\mathcal O$ is the reduction of $\psi_C$; $N(\gamma_C)=\ell$.
  Under \textup{(D$_\ell$)} the $\gamma_C$ are a full set of representatives of $\mathcal O^\times\backslash\{\gamma\in
  \mathcal O:N(\gamma)=\ell\}$.
\item Write $\gamma_C=c+d\pi$.  Then $F_1(z_C)=T_{11}(a_C)=s_C\,\bar c/\ell$ and $(a_C/6)\,F_2(z_C)=T_{12}(a_C)=
  -s_C\,d\alpha/\ell$.  In particular $F_1(z_C)$ is algebraic and nonzero: $c\ne0$ for every node, because an element
  $d\pi$ of $\mathcal O\cap K\pi$ satisfies $(d\pi)\zeta_3=\zeta_3^{-1}(d\pi)$; on the line $\mathrm{Lie}(\bar E_0)$,
  where $\zeta_3$ acts by a scalar different from its inverse as $p\ne3$, this forces $d\pi$ to act by $0$, so it is
  inseparable and its degree is divisible by $p$.
\item Put $\vartheta_C:=T_{12}(a_C)/T_{11}(a_C)=-d\alpha/\bar c$.  Then $\beta\vartheta_C=p\,d/\bar c\in K$, and
  \[
    K_0(M_C)=6p^2n_d^2\vartheta_C^{-2},\ K_1(M_C)=3p\,n_d(n_c-pn_d)\vartheta_C^{-1},\ K_2(M_C)=n_c^2-4p\,n_cn_d+p^2n_d^2,
  \]
  \[
    K_3(M_C)=-3n_c(n_c-pn_d)\vartheta_C,\qquad K_4(M_C)=6n_c^2\vartheta_C^2 .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $E_{a_C}$ and $E_0$ have the special fibre $\bar E_0$, and $\psi_C$ reduces to an endomorphism $\gamma_C$ of degree
$\ell$.  By the two halves of (CT), $\psi_C^*\circ P_{a_C}$ is $\gamma_C^*$ read through the Berthelot--Ogus isomorphism of
$E_0$, which is \eqref{eq:11.4}.  Reduction is injective on $\ell$-torsion, so $C\mapsto\ker\gamma_C$ is a
bijection onto the subgroups of order $\ell$ of $\bar E_0$; an element of norm $\ell$ is determined by its kernel up to
an automorphism of the target, and under (D$_\ell$) every such kernel occurs.  (b) By Lemma~\ref{lem:11.18},
$\psi_C^*\omega_{a_C}=s\,\omega_0$, and $\omega_{a_C}=P_{a_C}(T_{11}\omega_0+T_{12}\omega_0')$.  By (a) and
\eqref{eq:11.4}, $s\,\omega_0=(T_{11}c+T_{12}\bar d\beta)\omega_0+(T_{11}d\alpha+T_{12}\bar c)\omega_0'$.  The second
coefficient vanishes, $T_{12}\bar c=-T_{11}d\alpha$, and multiplying the first by $\bar c$ gives
$s\bar c=T_{11}(c\bar c-d\bar d\alpha\beta)=T_{11}(n_c+pn_d)=\ell T_{11}$.  So $T_{11}=s\bar c/\ell$ and, as $c\ne0$,
$T_{12}=-s\,d\alpha/\ell$; and $s^6=B'_C$ is algebraic.  (c) $d\alpha=-\bar c\vartheta_C$ and $\bar d\beta=-p\bar d/\alpha=
p\,n_d/(\bar c\vartheta_C)$; expanding the definition of $K_i$ with \eqref{eq:11.4} gives the five values, and
$\beta\vartheta_C=(-p/\alpha)(-d\alpha/\bar c)=p\,d/\bar c$.
\end{proof}

Let $f:=\eta(\tau)^4\eta(5\tau)^4\bigl(5E_2(5\tau)-E_2(\tau)\bigr)/4=\sum_{n\ge1}a_n(f)q^n=q+2q^2-4q^3-28q^4+25q^5-\cdots$,
a cusp form of weight $6$ for $\Gamma_0(5)$ (the newform 5.6.a.a of \cite{LMFDB}).  We use, as hypotheses:

\smallskip\noindent\textbf{(Theta)} \cite{Eic73}, \cite[\S3.2]{Zag08}.  For the norm form of a maximal order of the definite quaternion algebra
of discriminant $5$ and a homogeneous harmonic polynomial $P$ of degree $4$ on it, $\sum_\gamma P(\gamma)q^{N(\gamma)}$ is a
cusp form of weight $6$ on $\Gamma_0(5)$; and $\dim S_6(\Gamma_0(5))=1$ \cite[Theorem~3.5.1]{DS05}, \cite{LMFDB}.

\smallskip\noindent\textbf{(Deu)} \cite{Deu41}, \cite[Theorem~42.1.9, p.~770; Theorem~42.3.2, p.~778, and Corollary~42.3.7, p.~779]{Voi21}.  At $p=5$, $\mathcal O=\End(\bar E_0)$ is a maximal order of the
quaternion algebra ramified at $5$ and $\infty$.

\begin{theorem}\label{thm:11.22}
Let $p=5$ and $\ell\ne5$ a prime.  Assume \textup{(CT)} and \textup{(Velu)}.  Then \textup{(D$_\ell$)} holds, and
\[
  \sum_CK_2(M_C)=\frac16\sum_{\gamma\in\mathcal O,\ N(\gamma)=\ell}\bigl(n_c^2-20\,n_cn_d+25\,n_d^2\bigr),
\]
a rational number of absolute value at most $(\ell+1)\ell^2<1+\ell^5$.  If moreover \textup{(Theta)} and \textup{(Deu)}
hold, this number is $a_\ell(f)$.
\end{theorem}

\begin{proof}
(D$_\ell$) is Lemma~\ref{lem:11.19}.  By Proposition~\ref{prop:11.21}(a) and \eqref{eq:11.4},
which give $K_2(M_C)=(c\bar c)^2+4c\bar c\,(d\alpha)(\bar d\beta)+(d\alpha\,\bar d\beta)^2$, $\sum_CK_2(M_C)=\sum_C
P(\gamma_C)$ with $P(c+d\pi):=n_c^2-4p\,n_cn_d+p^2n_d^2$.  $P$ is invariant under $\gamma\mapsto u\gamma$ for
$u\in\mathcal O^\times=\mu_6\subset K$, and the $\gamma_C$ represent $\mathcal O^\times\backslash\{N=\ell\}$, so the sum is
$\frac16\sum_{N(\gamma)=\ell}P(\gamma)$, which is rational since $n_c,n_d\in\Q$.  For $u,v\ge0$,
$|u^2-4uv+v^2|\le(u+v)^2$, so $|P(\gamma)|\le N(\gamma)^2=\ell^2$, and the sum has absolute value at most
$(\ell+1)\ell^2<1+\ell^5$.  Under (Deu), $\mathcal B\otimes\mathbf R$ is Hamilton's quaternions with $N=u+v$,
$u:=n_c$, $v:=p\,n_d$, each a squared length on a plane; $P=u^2-4uv+v^2$ is homogeneous of degree $4$ and harmonic,
since $\Delta(r^4)=16r^2$ and $\Delta(r^2)=4$ give $\Delta P=16u-16v-16u+16v=0$.  By (Theta), $\sum_{\gamma\in\mathcal O}
P(\gamma)q^{N(\gamma)}$ lies in $S_6(\Gamma_0(5))=\C f$; its coefficient of $q$ is $\sum_{u\in\mu_6}P(u)=6$, so it is $6f$.
\end{proof}

\begin{remark}\label{rem:11.23}
The identification in Theorem~\ref{thm:11.22} is Eichler's theta-series mechanism \cite{Eic73}, in the form
of the correspondence between the Brandt matrices of a definite quaternion order and the Hecke operators of level $p$;
for the weight-two case see also \cite[\S5]{BSP91}, and for coefficients of higher weight see
\cite[Theorem~1.1]{Mar18}.  For $n$ prime to $p$ and supersingular elliptic curves $E_i$, $E_j$
over $\Fpbar$ representing the classes indexing the Brandt matrix, its entry $T(n)_{ij}$ is the number of subgroups $H$ of
$E_i$ with $\#H=n$ and $E_i/H\cong E_j$ \cite[\S42.3.13, p.~780]{Voi21}.
\end{remark}

At $p=5$ and a rational $z$ with $v(z)>0$ put $X(z):=F_2(z)/F_1(z)$ and
\begin{multline*}
  \Lambda_{n_c,n_d}(z):=25n_d^2G_0X^{-2}+10n_d(n_c-5n_d)G_1X^{-1}+(n_c^2-20n_cn_d+25n_d^2)G_2\\
  -2n_c(n_c-5n_d)G_3X+n_c^2G_4X^2,
\end{multline*}
the $G_i$ and $X$ taken at $z$.

\begin{theorem}\label{thm:11.24}
Let $p=5$.  Assume the inputs of Theorem~\textup{\ref{thm:11.12}}, \textup{(T$\ell$)} and \textup{(Velu)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item ($\ell=2$.)  The three subgroups of order $2$ form one $\mu_3$-orbit, with $z_C=125/121$ ($j=54000$),
  $n_c=n_d=1/3$, and
  \[
    c_6=-\tfrac{21\varepsilon}4\,Q_2,\qquad Q_2:=\tfrac{1125}{210056}\bigl[25G_0X^{-2}-40G_1X^{-1}+6G_2+8G_3X+G_4X^2\bigr]
    \ \text{at }z=\tfrac{125}{121}.
  \]
\item ($\ell=3$.)  There are one loop and one $\mu_3$-orbit, with $z_C=64000/64009$ ($j=-12288000$), $n_c=4/3$,
  $n_d=1/3$, and
  \[
    c_6=-\tfrac{21\varepsilon}4\,Q_3,\qquad Q_3:=\tfrac{9000}{13889953}\bigl[25G_0X^{-2}-10G_1X^{-1}-39G_2+8G_3X+16G_4X^2\bigr]
    \ \text{at }z=\tfrac{64000}{64009}.
  \]
\item The values at the two points are
  \[
    F_1(\tfrac{125}{121})^6=-\tfrac{11}{864},\quad F_2(\tfrac{125}{121})^{12}\beta^{12}=\tfrac{22^{10}}{3^6},\quad
    F_1(\tfrac{64000}{64009})^6=-\tfrac{16192}{19683},\quad F_2(\tfrac{64000}{64009})^{12}\beta^{12}=\tfrac{253^{10}}{2^{16}3^{18}}.
  \]
\item Hence $Q_2=Q_3=\frac{27}{56}(5\cdot24)^{-1}\frac{5^3}{5^3-1}\sum_{i=1}^2\mathscr L(z_i)$, which is the value
  given by Theorem~\textup{\ref{thm:11.12}(iv)}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{A constraint on $\mathcal O$.}  Let $\gamma=c+d\pi\in\mathcal O$.  Integrality of $\mathrm{tr}(\gamma x)$ for
$x\in\Z[\zeta_3]$ gives $c\in(\sqrt{-3})^{-1}\Z[\zeta_3]$; the same for $\gamma\pi=-5d+c\pi$ gives
$5d\in(\sqrt{-3})^{-1}\Z[\zeta_3]$; and $N(\gamma)=n_c+5n_d\in\Z$ with $n_c\in\frac13\Z$ forces $5\mid N(5\sqrt{-3}\,d)$, so
$d\in(\sqrt{-3})^{-1}\Z[\zeta_3]$, as $5$ is inert in $K$.  So $\gamma=(x+y\pi)/\sqrt{-3}$ with $x,y\in\Z[\zeta_3]$ and
$N(x)+5N(y)=3N(\gamma)$.

\emph{The combination.}  For a node with $c\ne0$, Proposition~\ref{prop:11.21}(c), the formula for $V_i$ and
$\vartheta=aX/6$ give, term by term,
\[
  \sum_iK_i(M_C)V_i(a_C)=\varepsilon\cdot\tfrac38\,a_C^3\,\Lambda_{n_c,n_d}(z_C)=-\tfrac{81\varepsilon}{32}\,z_C\,
  \Lambda_{n_c,n_d}(z_C);
\]
the right side depends only on $z_C$, so the three nodes of a $\mu_3$-orbit contribute equally.  With
$c_6=-\frac{21\varepsilon}4Q$, Theorem~\ref{thm:11.20}(ii) for one loop-free orbit of three nodes reads
$Q=81\,z_C\,\Lambda_{n_c,n_d}(z_C)/\bigl(56\,(1+\ell^5-\sum_CK_2(M_C))\bigr)$.

(a) The points of order $2$ of $E_0$ are $(-\zeta_3^j,0)$, one $\mu_3$-orbit.  For $C=\langle(-1,0)\rangle$ V\'elu's formulas
give $A'=-15$, $B'=22$ and $\sigma_1=-1$, so $j=54000$ and $z_C=125/121$; the node is not a loop.  $N(\gamma_C)=2$ forces
$N(x)+5N(y)=6$, hence $N(x)=N(y)=1$, as $6$ is not a norm from $\Z[\zeta_3]$; so $n_c=n_d=1/3$ and $K_2=2/3$.  Then
$\sum_CK_2=2$, the denominator is $31$, and $\Lambda_{1/3,1/3}=\frac19[25G_0X^{-2}-40G_1X^{-1}+6G_2+8G_3X+G_4X^2]$, which
gives the constant $81\cdot125/(121\cdot56\cdot31\cdot9)=1125/210056$.

(b) The $3$-division polynomial of $E_0$ is $3x(x^3+4)$.  The subgroup with $x=0$ is $\ker(1-\zeta_3)$: a loop, with
$\gamma\in K$, $n_c=3$, $n_d=0$, $K_2=9$ and $V=0$.  The three subgroups with $x_Q^3=-4$ form one $\mu_3$-orbit, with
$A'=-30x_Q^2$, $B'=253$ and $\sigma_1=2x_Q$; so $j=-12288000$ and $z_C=64000/64009$.  They are not loops, and
$\gamma_C\notin K$, because an element of $\Z[\zeta_3]$ of norm $3$ has kernel the reduction of $\ker(1-\zeta_3)$.  So
$N(x)+5N(y)=9$ with $y\ne0$: $N(x)=4$, $N(y)=1$, $n_c=4/3$, $n_d=1/3$ and $K_2=-13/3$.  Then $\sum_CK_2=9-13=-4$, the
denominator is $248$, $\Lambda_{4/3,1/3}=\frac19[25G_0X^{-2}-10G_1X^{-1}-39G_2+8G_3X+16G_4X^2]$, and the constant is
$81\cdot64000/(64009\cdot56\cdot248\cdot9)=9000/13889953$.

(c) By Proposition~\ref{prop:11.21}(b), $F_1(z_C)^6=B'_C\bar c^6/\ell^6$ with $\bar c=\bar x/(-\sqrt{-3})$, so
$\bar c^6=-\bar x^6/27$.  For $\ell=2$, $x$ is a unit and $\bar x^6=1$, so $F_1^6=-22/(27\cdot64)=-11/864$.  For $\ell=3$,
$x=2\cdot$(unit) and $\bar x^6=64$, so $F_1^6=-253\cdot64/(27\cdot729)=-16192/19683$.  Also $F_2(z_C)^{12}=6^{12}B_C'^{10}
d^{12}\alpha^{12}/(A_C'^{12}\ell^{12})$, with $d^{12}=y^{12}/3^6=3^{-6}$ and $\alpha^{12}\beta^{12}=5^{12}$; this gives
$22^{10}/3^6$ for $\ell=2$ and, with $A_C'^{12}=30^{12}4^8$, $253^{10}/(2^{16}3^{18})$ for $\ell=3$.

(d) (a), (b) and Theorem~\ref{thm:11.12}(iv) at $p=5$, where $(1-5^2)(1-5^3)c_6=-\frac{81\varepsilon}{32}5^2
\sum_i\mathscr L(z_i)$, are three formulas for the one number $c_6$.
\end{proof}

\begin{proposition}\label{prop:11.25}
Let $p\ge5$, $p\equiv2\pmod3$.  Assume the inputs of Theorem~\textup{\ref{thm:11.12}} and the hypothesis
\textup{(CM-$p^2$)}: the order $\Z+p^2\cO_K$ has class number $p(p+1)/3$; the $j$-invariants of the quotients of $E_0$ by its
cyclic subgroups of order $p^2$ are the $m=p(p+1)/3$ distinct roots $j'_1,\dots,j'_m$ of the ring class polynomial
$H_{-3p^4}$, and we put $z'_k:=j'_k/(j'_k-1728)$; $\mu_3$ acts freely on those
subgroups; and $\tilde T_p\circ\tilde T_p=\tilde T^{\rm cyc}_{p^2}+(p+1)[p]^*$ on sections of level one, where
$\tilde T^{\rm cyc}_{p^2}$ is the sum over the cyclic subgroups of order $p^2$.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(1-p^4)(1-p^6)\,c_6=-\frac{81\varepsilon}{32}\,p^4\sum_{k=1}^m\mathscr L(z'_k)$;
\item at these points the reduced isogeny lies in $\cO_K$, $F_2(z'_k)=0$, and $F_1(z'_k)$ is algebraic;
\item $\sum_{k=1}^m\mathscr L(z'_k)=\frac{(1+p^2)(1+p^3)}{p^2}\sum_{i=1}^h\mathscr L(z_i)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a cyclic subgroup $\tilde C$ of order $p^2$, $E_0/\tilde C$ reduces to $\bar E_0/\bar E_0[p]\cong\bar E_0$, since
$\bar E_0[p^\infty]$ is connected and its only subgroup scheme of order $p^2$ is $\ker\pi^2=\bar E_0[p]$; so it is
$E_{a_{\tilde C}}$ for a point $a_{\tilde C}\in D$ (Lemma~\ref{lem:11.5}); fix an isomorphism
$\iota_{\tilde C}\colon E_0/\tilde C\to E_{a_{\tilde C}}$ and put $\psi_{\tilde C}:=\iota_{\tilde C}\circ\lambda_{\tilde C}$.  Its
reduction has kernel $\bar E_0[p]=\ker\pi^2$, so it is $g\circ\pi^2=-g\,p$ with $g\in\mu_6\subset\cO_K$.  By (CT), as in Lemma~\ref{lem:11.6}(3), $\psi_{\tilde C}^*\circ
P_{a_{\tilde C}}=(-gp)^*$, which multiplies $\omega_0$ by $-gp$ and $\omega_0'$ by $-\bar gp$; on $(\omega_0\omega_0')^2$ it
is $p^4$, and it preserves the monomial basis.  By (CM-$p^2$) and Theorem~\ref{thm:11.12}(ii) on $D$, applied twice,
$\tilde T^{\rm cyc}_{p^2}F_6=((1+p^5)^2-(p+1)p^4)F_6$ on $D$ ($[p]^*=p^4$ on $\Sym^4$).  At $a=0$, the coordinate on
$(\omega_0\omega_0')^2$, with the $p(p+1)$ cyclic subgroups, gives
\[
  \bigl((1+p^5)^2-(p+1)p^4-p(p+1)p^4\bigr)c_6=p^4\sum_{\tilde C}c_{6,\mathrm{loc}}(a_{\tilde C}),
\]
and the bracket is $1-p^4-p^6+p^{10}=(1-p^4)(1-p^6)$.  As $c_{6,\mathrm{loc}}=-\frac{27\varepsilon}{32}\mathscr L$
(Proposition~\ref{prop:11.7}(d)) and $\mu_3$ acts freely, so that its $m$ orbits correspond bijectively to the
$m$ roots, $\sum_{\tilde C}c_{6,\mathrm{loc}}(a_{\tilde C})=
-\frac{81\varepsilon}{32}\sum_k\mathscr L(z'_k)$: this is (i).  For (ii), $\psi_{\tilde C}^*\omega_{a_{\tilde C}}$ is
a regular differential on $E_0$ defined over $\Qbar$, so it is $\mu\,\omega_0$ with $\mu\in\Qbar^\times$; and
$\omega_{a_{\tilde C}}=P_{a_{\tilde C}}(T_{11}\omega_0+T_{12}\omega_0')$.  Applying $(-gp)^*$ gives
$\mu\,\omega_0=-gp\,T_{11}\omega_0-\bar gp\,T_{12}\omega_0'$, so $T_{12}(a_{\tilde C})=0$ and $T_{11}(a_{\tilde C})=
-\mu/(gp)$ is algebraic.  Here $a_{\tilde C}\ne0$: otherwise $\tilde C$ would be the kernel of an endomorphism of $E_0$ of
degree $p^2$, that is, as $p$ is inert in $K$, of $p$ times a unit, whose kernel $E_0[p]$ is not cyclic.  So $F_2(z'_k)=0$ by
Proposition~\ref{prop:11.7}(b).  For (iii), eliminate $c_6$
between (i) and Theorem~\ref{thm:11.12}(iv): $(1-p^4)(1-p^6)/((1-p^2)(1-p^3))=(1+p^2)(1+p^3)$.
\end{proof}
The vanishing $F_2(z_k')=0$ in (ii) holds without (CT): by (CM-$p^2$) the $z_k'$ are the points of $\mathcal Z_2$, and it is
Corollary~\ref{cor:11.35} with $m=2$.

\subsection{CM points of \texorpdfstring{$p$}{p}-power conductor}
\label{sec:11.12}

In this subsection $p\ge5$ and $p\equiv2\pmod3$.  For $a\in D$ put
\[
  W(a):=F_6(0)+\int_0^a\eta_6\ \in\ \Sym^4H^1_{\dR}(E_0)\otimes\Cp ,
\]
the integral taken in the horizontal frame, so that $F_6(a)=P_a\bigl(W(a)\bigr)$ by Theorem~\ref{thm:11.12}(i), and
write $W(a)=\sum_{i=0}^4W_i(a)\,\omega_0^i\omega_0'^{4-i}$.  By Theorem~\ref{thm:11.12}(iv), $W_i(a)=V_i(a)$ for $i\ne2$,
with $V_i$ as in \S\ref{sec:11.11}, and by Proposition~\ref{prop:11.7}(d)
\[
  W_2(a)=c_6-\tfrac{27\varepsilon}{32}\,\mathscr L\bigl(z(a)\bigr).
\]
For $m\ge0$ let $\mathcal C_m$ be the set of cyclic subgroups of order $p^m$ of $E_0(\Qbar)$, so that
$\mathcal C_0=\{0\}$ and $|\mathcal C_m|=p^{m-1}(p+1)$ for $m\ge1$, the number of points of $\mathbf P^1(\Z/p^m)$.
For $\tilde C\in\mathcal C_m$ with $m\ge1$, the \emph{parent} of $\tilde C$ is $p\tilde C\in\mathcal C_{m-1}$; for
$m\ge0$, the \emph{children} of $\tilde C$ are the $C''\in\mathcal C_{m+1}$ with $pC''=\tilde C$.  We put
$\kappa:=(1+p^5)/p^2$.

\begin{lemma}\label{lem:11.26}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m\ge1$ and $\tilde C\in\mathcal C_m$.  There are exactly $p+1$ subgroups $C'$ of $E_0(\Qbar)$ with
  $\tilde C\subset C'$ and $[C':\tilde C]=p$.  Exactly one of them is not cyclic, namely $\tilde C+E_0[p]$; the other
  $p$ are the children of $\tilde C$.
\item $E_0/(\tilde C+E_0[p])\cong E_0/p\tilde C$.
\item For $m\ge1$ the group $\mu_3$, acting through $[\zeta_3]$, acts freely on $\mathcal C_m$, and for
  $C_1,C_2\in\mathcal C_m$ the curves $E_0/C_1$ and $E_0/C_2$ are isomorphic over $\Qbar$ if and only if
  $C_2\in\mu_3\cdot C_1$.
\item Let $G$ be a finite subgroup of $E_0(\Qbar)$ of order a power of $p$.  Then $E_0/G$ has good reduction, with
  reduction $\bar E_0$; so there are a finite extension $L'$ of $\Qp$, a point $a_G\in D$ with values in $L'$ and an
  isomorphism $\iota_G\colon E_0/G\to E_{a_G}$ over $L'$, and $a_G$ is unique up to a cube root of unity; we take
  $a_0=0$ and $\iota_0=1$.  If $G\subset G'$ with $[G':G]=p$, and $\mu\colon E_0/G\to E_0/G'$ is the quotient map, then
  $\psi_{G'}:=\iota_{G'}\circ\mu\circ\iota_G^{-1}\colon E_{a_G}\to E_{a_{G'}}$ reduces to $g_{G'}\circ\pi$, where
  $g_{G'}\in\operatorname{Aut}(\bar E_0)=\mu_6$ is the reduction of an automorphism of $E_0$, also written $g_{G'}$,
  which multiplies $\omega_0$ by a root of unity $\zeta_{G'}\in\mu_6$ and $\omega_0'$ by $\zeta_{G'}^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The subgroups $C'$ correspond to the $p+1$ subgroups of order $p$ of $(E_0/\tilde C)[p]\cong(\Z/p)^2$.  Each $C'$
has order $p^{m+1}$ and lies in $E_0[p^{m+1}]\cong(\Z/p^{m+1})^2$.  If $C'$ is not cyclic, then $C'[p]=E_0[p]$, so
$C'\supseteq\tilde C+E_0[p]$; the right side has order $p^m\cdot p^2/p=p^{m+1}$, so the two are equal.  If $C'$ is cyclic,
then $pC'$ is its only subgroup of order $p^m$, so $pC'=\tilde C$; and every child of $\tilde C$ contains $\tilde C$
with index $p$.

(b) Multiplication by $p$ induces an isomorphism $E_0/E_0[p]\to E_0$, which carries $(\tilde C+E_0[p])/E_0[p]$ onto
$p\tilde C$.

(c) As an $\cO_K$-module, $E_0[p^m]$ is isomorphic to $\cO_K/p^m\cO_K$, and since $p$ is inert in $K$ its
$\cO_K$-submodules are the $p^i\cO_K/p^m\cO_K$, which are isomorphic to $(\Z/p^{m-i})^2$; none of them is cyclic of
order $p^m$.  A subgroup fixed by $[\zeta_3]$ is an $\cO_K$-submodule, so no element of $\mathcal C_m$ is fixed, and
$\mu_3$, of prime order, acts freely.  If $C_2=[\zeta_3]^jC_1$, then $[\zeta_3]^j$ induces an isomorphism
$E_0/C_1\to E_0/C_2$.  Conversely, let $\lambda_i\colon E_0\to E_0/C_i$ be the quotient maps and
$\theta\colon E_0/C_1\to E_0/C_2$ an isomorphism.  Then $\check\lambda_2\circ\theta\circ\lambda_1$ is an endomorphism of
$E_0$ of degree $p^{2m}$; since $\End(E_0)=\cO_K$ and $p$ is inert, it is $u\,p^m$ with $u\in\cO_K^\times=\mu_6$.  As
$\check\lambda_2\circ\lambda_2=[p^m]$, this reads $\check\lambda_2\circ(\theta\circ\lambda_1-\lambda_2\circ u)=0$, so
$\theta\circ\lambda_1=\lambda_2\circ u$ and $C_1=u^{-1}C_2$; and $-1$ fixes every subgroup.

(d) Over a finite extension $L$ of $\Qp$ over which $G$ is defined, $E_0/G$ is isogenous to $E_0$, so it has good
reduction over $L$ \cite[Corollary~VII.7.2]{Sil09}, \cite[Lecture~8, Corollary~20]{Sno13}, and its reduction is the
quotient of $\bar E_0$ by a subgroup scheme of order $|G|$.  As $\bar E_0$ is supersingular, $\bar E_0[p^\infty]$ is
connected and of dimension one, so its only subgroup scheme of order $p^r$ is the kernel of $\pi^r$, and the quotient
is $\bar E_0^{(p^r)}=\bar E_0$, the curve $\bar E_0$ being defined over $\F_p$.  So, by Lemma~\ref{lem:11.5},
$E_0/G$ is $E_{a_G}$ for a point $a_G\in D$ with values in a finite extension of $\Qp$, unique up to $\mu_3$ as in the
proof of Lemma~\ref{lem:11.6}(1).  The isogeny $\psi_{G'}$ has degree $p$, and its reduction is an
endomorphism of $\bar E_0$ of degree $p$ whose kernel is connected, hence equal to $\ker\pi$; so it is $g\circ\pi$ with
$g\in\operatorname{Aut}(\bar E_0)$, and $\operatorname{Aut}(\bar E_0)$ is the reduction of $\operatorname{Aut}(E_0)$, as
in the proof of Lemma~\ref{lem:11.6}(2).
\end{proof}

For $m\ge0$ and $\tilde C\in\mathcal C_m$ put $z(\tilde C):=z(a_{\tilde C})=j(E_0/\tilde C)/(j(E_0/\tilde C)-1728)$, and
let $\mathcal Z_m:=\{z(\tilde C):\tilde C\in\mathcal C_m\}$, so that $\mathcal Z_0=\{0\}$ and
$\mathcal Z_1=\{z_1,\dots,z_h\}$.  By Lemma~\ref{lem:11.26}(c), $z(C_1)=z(C_2)$ for $C_1,C_2\in\mathcal C_m$,
$m\ge1$, if and only if $C_2\in\mu_3\cdot C_1$; so $|\mathcal Z_m|=|\mathcal C_m|/3=p^{m-1}(p+1)/3$ for $m\ge1$.  Since
$[\zeta_3]$ commutes with multiplication by $p$, the parent of $[\zeta_3]C$ is $[\zeta_3]$ applied to the parent of
$C$; so for $m\ge1$ every $y\in\mathcal Z_m$ has a well-defined point $y^-:=z(p\tilde C)\in\mathcal Z_{m-1}$
\emph{below} it, for any $\tilde C$ with $z(\tilde C)=y$, and the points \emph{above} $y$ are the $z(C'')$ for the
children $C''$ of such a $\tilde C$.  The children of $\tilde C$ have $p$ distinct $z$-values: if two children
$C_1\ne C_2$ had the same one, then $C_2=[\zeta_3]^jC_1$ with $[\zeta_3]^j\ne1$, and $\tilde C=pC_2=[\zeta_3]^j\tilde C$,
against the freeness.  So there are exactly $p$ points above each $y\in\mathcal Z_m$, $m\ge1$, and each point of
$\mathcal Z_{m+1}$ lies above exactly one point of $\mathcal Z_m$.  We put $S_m:=\sum_{y\in\mathcal Z_m}\mathscr L(y)$,
so that $S_1=\sum_{i=1}^h\mathscr L(z_i)$.

For $\tilde C\in\mathcal C_m$, $m\ge1$, the curve $E_0/\tilde C$ has endomorphism ring $\Z+p^m\cO_K$, so that
$z(\tilde C)$ is a CM point of conductor $p^m$.  Indeed, write $E_0=\C/\Lambda$ over $\C$ with $\Lambda=\Omega\cO_K$, and
let $\Lambda\subset\Lambda'\subset p^{-m}\Lambda$ be the lattice with $\Lambda'/\Lambda=\tilde C$, so that
$E_0/\tilde C=\C/\Lambda'$.  Since $p^m\cO_K\Lambda'\subset\cO_K\Lambda=\Lambda\subset\Lambda'$, the multiplier ring $R$
of $\Lambda'$ contains $\Z+p^m\cO_K$; as $R$ is an order of $K$, $R=\Z+p^i\cO_K$ with $0\le i\le m$.  If $i<m$, let $x$
generate $\Lambda'/\Lambda$ and put $y:=p^{m-1}x$; then $\cO_Ky\subset\Lambda'$, and $y+\Lambda$ is a non-zero element of
$p^{-1}\Lambda/\Lambda\cong\cO_K/p\cO_K=\F_{p^2}$, $p$ being inert, so $\cO_Ky+\Lambda=p^{-1}\Lambda$ and
$\Lambda'/\Lambda$ contains $E_0[p]\cong(\Z/p)^2$, which is impossible for a cyclic group.  So
$\End(E_0/\tilde C)=R=\Z+p^m\cO_K$.  For $m=1$ this is Lemma~\ref{lem:11.2}(b).

\begin{theorem}\label{thm:11.27}
Assume the inputs of Theorem~\textup{\ref{thm:11.12}}.  Let $m\ge1$ and $\tilde C\in\mathcal C_m$; let $C'$ run over the
$p+1$ subgroups of Lemma~\textup{\ref{lem:11.26}(a)}, and let $g_{C'}$ be as in
Lemma~\textup{\ref{lem:11.26}(d)}, for $G=\tilde C$ and $G'=C'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In $\Sym^4H^1_{\dR}(E_0)\otimes\Qbar_p$,
  \[
    (1+p^5)\,W(a_{\tilde C})=\sum_{C'}\Sym^4\bigl(\pi^*g_{C'}^*\bigr)\,W(a_{C'}) .
  \]
\item $(1+p^5)\,W_2(a_{\tilde C})=p^2\sum_{C'}W_2(a_{C'})$.  Equivalently,
  \[
    \sum_{C''}\mathscr L\bigl(z(C'')\bigr)=\kappa\,\mathscr L\bigl(z(\tilde C)\bigr)-\mathscr L\bigl(z(p\tilde C)\bigr)+3S_1,
  \]
  the sum over the $p$ children $C''$ of $\tilde C$, where $\mathscr L(z(p\tilde C))=\mathscr L(0)=0$ if $m=1$.  In terms
  of $c_6$, the last term is $3S_1=-\frac{32}{27\varepsilon}\,p^{-2}(1-p^2)(1-p^3)\,c_6$.
\item For every $y\in\mathcal Z_m$, the sum of $\mathscr L$ over the $p$ points of $\mathcal Z_{m+1}$ above $y$ is
  $\kappa\,\mathscr L(y)-\mathscr L(y^-)+3S_1$.
\end{enumerate}
\end{theorem}

For $m=0$ the identity of (a), with $C'$ running over the $p+1$ subgroups of order $p$, is the identity
$(1+p^5)F_6(0)=\sum_C\psi_C^*F_6(a_C)$ of the proof of Theorem~\ref{thm:11.12}(iii), and its coordinate on
$(\omega_0\omega_0')^2$ is Theorem~\ref{thm:11.12}(iv).  The proof below uses the inputs of
Theorem~\ref{thm:11.12} only through Theorem~\ref{thm:11.12}(i), (ii) and (iv), Lemma~\ref{lem:11.9}(c) and
Proposition~\ref{prop:11.7}(c), (d); its Step~2 uses Lemma~\ref{lem:11.36}, which needs (CT) only at points
unramified over $\Qp$.  Corollary~\ref{cor:11.29} uses in addition (CM-tower).

\begin{proof}
\emph{Step 1: the Hecke relation at the point.}  By Theorem~\ref{thm:11.12}(ii), $\tilde T_pF_6=(1+p^5)F_6$ on $D$.
Evaluate it at $a_{\tilde C}$.  The subgroups of order $p$ of $E_{a_{\tilde C}}$ are the images under $\iota_{\tilde C}$
of the $C'/\tilde C$, and $F_6$ is compatible with isomorphisms (Theorem~\ref{thm:11.12}(i)), so
\[
  (1+p^5)\,F_6(a_{\tilde C})=\sum_{C'}\psi_{C'}^*F_6(a_{C'}) .
\]

\emph{Step 2: transport.}  By Lemma~\ref{lem:11.36} below, applied to $\psi_{C'}$, whose reduction is $g_{C'}\circ\pi$
(Lemma~\ref{lem:11.26}(d)), $\psi_{C'}^*\circ P_{a_{C'}}=\pm P_{a_{\tilde C}}\circ\pi^*\circ g_{C'}^*$, with $\pi^*$ and $g_{C'}^*$
read through the Berthelot--Ogus isomorphism of $E_0$; the sign disappears in $\Sym^4$.

\emph{Step 3: assembly.}  By Theorem~\ref{thm:11.12}(i), $F_6(a)=P_a(W(a))$ on $D$.  So
$\psi_{C'}^*F_6(a_{C'})=P_{a_{\tilde C}}\Sym^4(\pi^*g_{C'}^*)W(a_{C'})$, and Step~1 becomes
$(1+p^5)P_{a_{\tilde C}}W(a_{\tilde C})=P_{a_{\tilde C}}\sum_{C'}\Sym^4(\pi^*g_{C'}^*)W(a_{C'})$.  Applying
$P_{a_{\tilde C}}^{-1}$ gives (a).

\emph{Step 4: the coordinate $2$.}  In the basis $\omega_0^i\omega_0'^{4-i}$, $g_{C'}^*$ multiplies the $i$-th vector by
$\zeta_{C'}^{2i-4}$, and by Lemma~\ref{lem:11.3} $\pi^*$ sends it to $\alpha^i\beta^{4-i}$ times the $(4-i)$-th.  So
the coordinate $2$ of $\Sym^4(\pi^*g_{C'}^*)W$ is $(\alpha\beta)^2W_2=p^2W_2$, and no other coordinate of $W$ contributes.
This gives the first form of (b).

\emph{Step 5: arithmetic.}  $W_2(a)=c_6-\frac{27\varepsilon}{32}\mathscr L(z(a))$ depends only on $z(a)$.  By
Lemma~\ref{lem:11.26}(a), (b), one $C'$ is $\tilde C+E_0[p]$, with $E_0/C'\cong E_0/p\tilde C$, and the other $p$
are the children.  So
\[
  (1+p^5)\Bigl(c_6-\tfrac{27\varepsilon}{32}\mathscr L(z(\tilde C))\Bigr)=p^2\Bigl((p+1)c_6-\tfrac{27\varepsilon}{32}
  \Bigl(\mathscr L(z(p\tilde C))+\sum_{C''}\mathscr L(z(C''))\Bigr)\Bigr),
\]
and, as $1+p^5-p^2(p+1)=(1-p^2)(1-p^3)$, dividing by $-\frac{27\varepsilon}{32}p^2$ gives
\[
  \sum_{C''}\mathscr L(z(C''))=\kappa\,\mathscr L(z(\tilde C))-\mathscr L(z(p\tilde C))-\frac{32}{27\varepsilon}\,p^{-2}
  (1-p^2)(1-p^3)\,c_6 .
\]
By Theorem~\ref{thm:11.12}(iv), $(1-p^2)(1-p^3)c_6=-\frac{81\varepsilon}{32}p^2S_1$, so the last term is $3S_1$.  For
$m=1$, $p\tilde C=0$ and $z(0)=0$.

\emph{Step 6.}  (c) is (b) read on $z$-values, by the description of the points above and below $y$ before the
theorem.
\end{proof}

\begin{corollary}\label{cor:11.28}
Assume the inputs of Theorem~\textup{\ref{thm:11.12}}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S_2=(\kappa+p+1)\,S_1$, and $S_{m+1}=\kappa\,S_m-p\,S_{m-1}+p^{m-1}(p+1)\,S_1$ for $m\ge2$.
\item Define $e_0:=1$, $e_1:=1+p^5$, $e_2:=e_1^2-(p+1)p^4$ and $e_{m+1}:=e_1e_m-p^5e_{m-1}$ for $m\ge2$, so that
  $e_m=\sigma_5(p^m)-p^4\sigma_5(p^{m-2})$ for $m\ge2$, with $\sigma_5(p^r)=\sum_{i=0}^rp^{5i}$.  Then for every $m\ge1$
  \[
    \bigl(e_m-p^{3m-1}(p+1)\bigr)\,c_6=-\frac{81\varepsilon}{32}\,p^{2m}\,S_m .
  \]
  The factor on the left is $(1-p^2)(1-p^3)$ for $m=1$, $(1-p^4)(1-p^6)$ for $m=2$, and
  $1+p^5+p^{10}+p^{15}-p^4-p^8-2p^9$ for $m=3$.
\end{enumerate}
\end{corollary}

For $m=1$, (ii) is Theorem~\ref{thm:11.12}(iv).  For $m=2$, (ii) is the identity of
Proposition~\ref{prop:11.25}(i), with the sum taken over $\mathcal Z_2$, and (i) for $S_2$ is that of
Proposition~\ref{prop:11.25}(iii), since $\kappa+p+1=(1+p^2)(1+p^3)/p^2$; here they are obtained without the
hypothesis (CM-$p^2$).

\begin{proof}
(i) Sum Theorem~\ref{thm:11.27}(c) over $y\in\mathcal Z_m$.  Each point of $\mathcal Z_{m+1}$ lies above exactly one
$y$, so the left side is $S_{m+1}$.  For $m\ge2$ each point of $\mathcal Z_{m-1}$ lies below exactly $p$ points of
$\mathcal Z_m$, which gives $p\,S_{m-1}$; for $m=1$ the point below is $0$ and $\mathscr L(0)=0$.  The constant term
contributes $|\mathcal Z_m|\cdot3S_1=p^{m-1}(p+1)S_1$.

(ii) Put $U_m:=\sum_{\tilde C\in\mathcal C_m}W_2(a_{\tilde C})$, so that $U_0=c_6$.  The coordinate $2$ of the identity of
the proof of Theorem~\ref{thm:11.12}(iii) is $(1+p^5)c_6=p^2U_1$, so $U_1=\kappa c_6$.  For $m\ge1$, sum the first form
of Theorem~\ref{thm:11.27}(b) over $\tilde C\in\mathcal C_m$: each element of $\mathcal C_{m+1}$ is a child of
exactly one $\tilde C$, and an element of $\mathcal C_{m-1}$ is the parent of $n_m$ elements of $\mathcal C_m$, with
$n_1=p+1$ and $n_m=p$ for $m\ge2$; so $(1+p^5)U_m=p^2(U_{m+1}+n_mU_{m-1})$, that is, $U_{m+1}=\kappa U_m-n_mU_{m-1}$.
Hence $U_2=(\kappa^2-(p+1))c_6=e_2c_6/p^4$, and by induction $U_m=e_m\,c_6/p^{2m}$ for every $m\ge0$, since
$\kappa\,e_m/p^{2m}-p\,e_{m-1}/p^{2m-2}=(e_1e_m-p^5e_{m-1})/p^{2m+2}$.  On the other hand, each point of $\mathcal Z_m$ is
$z(\tilde C)$ for exactly three $\tilde C\in\mathcal C_m$, so $U_m=p^{m-1}(p+1)c_6-\frac{27\varepsilon}{32}\cdot3S_m$.
Equating the two expressions and multiplying by $p^{2m}$ gives (ii).  The sequence $\sigma_5(p^m)-p^4\sigma_5(p^{m-2})$,
$m\ge2$, satisfies the recursion of the $e_m$, because each $\sigma_5(p^r)$ is a combination of $1$ and $p^{5r}$ and
$T^2-e_1T+p^5=(T-1)(T-p^5)$, and it agrees with $e_2$ and $e_3=e_1(e_2-p^5)=(1+p^5)(1+p^{10}-p^4)$.  The three factors
follow by expansion.
\end{proof}

We use the following classical facts.

\smallskip\noindent\textbf{(CM-tower)} \cite[7.24]{Cox13},
\cite[Theorem~21.1, Corollary~21.2, Definition~21.3 and \S21.7]{Sut21}, \cite[(3)]{Cla22}.  For $m\ge1$
let $H_{p^m}$ be the ring class field of the order $\Z+p^m\cO_K$.  Then $H_{p^m}\subset H_{p^{m+1}}$, the
$j$-invariants $j(E_0/\tilde C)$, $\tilde C\in\mathcal C_m$, lie in $H_{p^m}$, and the group
$\mathcal A_m:=\Gal(H_{p^m}/K)\cong\operatorname{Pic}(\Z+p^m\cO_K)$ acts simply transitively on $\mathcal Z_m$.

\noindent Indeed, the curves $E_0/\tilde C$, $\tilde C\in\mathcal C_m$, have endomorphism ring $\Z+p^m\cO_K$, as shown
after Lemma~\ref{lem:11.26}, and they give $|\mathcal Z_m|=p^{m-1}(p+1)/3$ distinct $j$-invariants, which is the
class number of $\Z+p^m\cO_K$ \cite[(3)]{Cla22}; so they are all the $j$-invariants of curves with endomorphism ring
$\Z+p^m\cO_K$, and the second and third assertions are \cite[Theorem~21.1, Corollary~21.2 and \S21.7]{Sut21},
transported to $z=j/(j-1728)$, a rational function over $\Q$.  For the first, let $\sigma\in\Gal(\Qbar/H_{p^{m+1}})$
and $\tilde C\in\mathcal C_m$, and let $C''$ be a child of $\tilde C$.  As $\sigma$ fixes $j(E_0/C'')$ and
$\sigma(E_0/C'')\cong E_0/\sigma(C'')$, Lemma~\ref{lem:11.26}(c) gives $\sigma(C'')=[\zeta_3]^kC''$ for some $k$,
so $\sigma(\tilde C)=p\,\sigma(C'')=[\zeta_3]^k\tilde C$ and $\sigma$ fixes $j(E_0/\tilde C)$, which generates $H_{p^m}$
over $K$ \cite[Definition~21.3]{Sut21}.  So $H_{p^m}\subset H_{p^{m+1}}$.

For $\sigma\in\Gal(\Qbar/K)$ and $\tilde C\in\mathcal C_{m+1}$ one has $\sigma(E_0/\tilde C)\cong E_0/\sigma(\tilde C)$,
since $E_0$ is defined over $\Q$, and $\sigma(p\tilde C)=p\,\sigma(\tilde C)$; so the map $y\mapsto y^-$ from
$\mathcal Z_{m+1}$ to $\mathcal Z_m$ is equivariant for the restriction $\mathcal A_{m+1}\to\mathcal A_m$, which is
surjective.  As both groups act simply transitively, the fibres of this map are the orbits of
$\mathcal N_m:=\ker(\mathcal A_{m+1}\to\mathcal A_m)$, and $|\mathcal N_m|=|\mathcal Z_{m+1}|/|\mathcal Z_m|=p$.  Fix
points $z_0^{(m)}\in\mathcal Z_m$, $m\ge1$, with $(z_0^{(m+1)})^-=z_0^{(m)}$.  For a character $\chi$ of $\mathcal A_m$
put
\[
  \widehat{\mathscr L}_m(\chi):=\sum_{a\in\mathcal A_m}\chi(a)^{-1}\,\mathscr L\bigl(a\cdot z_0^{(m)}\bigr),
\]
and for $n\ge m$ let $\widehat{\mathscr L}_n(\chi)$ be the same sum over $\mathcal A_n$, with $\chi$ inflated to
$\mathcal A_n$.  A character $\chi$ of $\mathcal A_m$ has \emph{exact level} $m$ if it is not inflated from
$\mathcal A_{m-1}$; for $m=1$ this means $\chi\ne1$.

\begin{corollary}\label{cor:11.29}
Assume the inputs of Theorem~\textup{\ref{thm:11.12}} and \textup{(CM-tower)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\widehat{\mathscr L}_n(1)=S_n$ for $n\ge1$, and these numbers are given by Corollary~\textup{\ref{cor:11.28}}.
\item Let $\chi\ne1$ have exact level $m\ge1$.  Then $\widehat{\mathscr L}_{m+1}(\chi)=\kappa\,\widehat{\mathscr L}_m(\chi)$,
  and $\widehat{\mathscr L}_{n+1}(\chi)=\kappa\,\widehat{\mathscr L}_n(\chi)-p\,\widehat{\mathscr L}_{n-1}(\chi)$ for
  $n>m$.  Hence, for $j\ge0$,
  \[
    \widehat{\mathscr L}_{m+j}(\chi)=\widehat{\mathscr L}_m(\chi)\cdot\frac{p^{3(j+1)}-p^{-2(j+1)}}{p^3-p^{-2}} .
  \]
\item The relations of Theorem~\textup{\ref{thm:11.27}(c)} impose no relation on the numbers
  $\widehat{\mathscr L}_m(\chi)$ with $\chi$ of exact level $m\ge1$, and the values of $\mathscr L$ on all the
  $\mathcal Z_m$, $m\ge1$, are determined by $S_1$ and these numbers.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) is the definition.  (ii) Take Theorem~\ref{thm:11.27}(c) at $y=a\cdot z_0^{(n)}$, $a\in\mathcal A_n$, multiply by
$\chi(a)^{-1}$ and sum over $a$.  The points above $a\cdot z_0^{(n)}$ are the $a'\cdot z_0^{(n+1)}$ with $a'\mapsto a$, and
$\chi$ is inflated, so the left side is $\widehat{\mathscr L}_{n+1}(\chi)$.  On the right, the first term gives
$\kappa\,\widehat{\mathscr L}_n(\chi)$, and the constant gives $3S_1\sum_a\chi(a)^{-1}=0$.  The term of the points below
is $\sum_{b\in\mathcal A_{n-1}}\mathscr L(b\cdot z_0^{(n-1)})\sum_{a\mapsto b}\chi(a)^{-1}$.  If $n>m$, $\chi$ is inflated
from $\mathcal A_{n-1}$ and the inner sum is $p\,\chi(b)^{-1}$, which gives $p\,\widehat{\mathscr L}_{n-1}(\chi)$.  If
$n=m\ge2$, $\chi$ is non-trivial on $\mathcal N_{m-1}$ and the inner sum, over a coset of $\mathcal N_{m-1}$, is $0$.  If
$n=m=1$, the point below is $0$ and $\mathscr L(0)=0$.  The numbers $x_j:=\widehat{\mathscr L}_{m+j}(\chi)$ satisfy
$x_{j+1}=\kappa x_j-p\,x_{j-1}$ for $j\ge0$, with $x_{-1}:=0$, and the roots of $T^2-\kappa T+p$ are $p^3$ and $p^{-2}$;
this gives the closed form.

(iii) By Fourier inversion on the finite abelian group $\mathcal A_n$, the relations of
Theorem~\ref{thm:11.27}(c) at the points of $\mathcal Z_n$, $n\ge1$, are equivalent to their transforms, one for
each character $\chi$ of $\mathcal A_n$, computed as in (ii); the transform at $\chi$ has the left side
$\widehat{\mathscr L}_{n+1}(\chi)$, with $\chi$ inflated to $\mathcal A_{n+1}$, and a right side in $S_1$ and the values
of $\mathscr L$ on $\mathcal Z_n$ and $\mathcal Z_{n-1}$.  These left sides are distinct, and a coefficient
$\widehat{\mathscr L}_{n+1}(\chi)$ with $\chi$ of exact level $n+1$ is the left side of no relation; it occurs only on
right sides, at higher levels.  As the values of $\mathscr L$ on $\mathcal Z_{n+1}$ are determined by the
$\widehat{\mathscr L}_{n+1}(\chi)$, $\chi$ running over the characters of $\mathcal A_{n+1}$, induction on $n$ gives the
statement.
\end{proof}

The values of $\mathscr L$ on $\mathcal Z_m$ are related in addition by the continuous automorphisms $\sigma$ of $\Cp$:
such a $\sigma$ restricts to an automorphism of $\Qbar$, so it maps $\mathcal Z_m$ to itself, $E_0$ being defined over
$\Q$; and $\sigma(\mathscr L(y))=\mathscr L(\sigma(y))$ for $y\in\mathcal Z_m$, because $\mathscr L\in\Q[[z]]$ converges on
the open unit disc and $v(y)>0$.  Moreover these $\sigma$ act transitively on $\mathcal Z_m$: since $K$ has class number
one, every ideal of $\cO_K$ prime to $p$ is $(\alpha)$ with $\alpha\in\cO_K$ prime to $p$, and by the reciprocity law
its Artin symbol in $\mathcal A_m$ (these symbols exhaust $\mathcal A_m$) is the image of $\alpha^{-1}\in(\cO_K\otimes\Zp)^\times$ under the local Artin map at
$p$ \cite[V, Proposition~5.2, Theorem~5.3(a) and Remark~5.8]{MilCFT}, the infinite place being complex; so
$\mathcal A_m$ is the image of $(\cO_K\otimes\Zp)^\times$ under the local Artin map, which is the inertia group at $p$
\cite[I, 1.8 and 1.11]{MilCFT}.  So $p$ is totally ramified in $H_{p^m}/K$, and the decomposition group of the place of
$H_{p^m}$ given by $\Qbar\subset\Cp$ is all of $\mathcal A_m$.  Hence the values of $\mathscr L$ on $\mathcal Z_m$ are the
conjugates of one of them under the continuous automorphisms of $\Cp$ over $\Qp(\zeta_3)$.

We say that the coordinate $W_i$ has \emph{weight} $i-2$.

\begin{proposition}\label{prop:11.30}
Assume the inputs of Theorem~\textup{\ref{thm:11.12}}.  Let $m\ge0$ and $\tilde C\in\mathcal C_m$; let $C'$ and $g_{C'}$ be
as in Theorem~\textup{\ref{thm:11.27}}, with $C'$ running over $\mathcal C_1$ if $m=0$, and let $\zeta_{C'}\in\mu_6$ be
as in Lemma~\textup{\ref{lem:11.26}(d)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $0\le i\le4$,
  \[
    (1+p^5)\,W_{4-i}(a_{\tilde C})=\alpha^i\beta^{4-i}\sum_{C'}\zeta_{C'}^{2i-4}\,W_i(a_{C'}),\qquad
    \alpha^i\beta^{4-i}=(-p)^i\beta^{4-2i}.
  \]
\item The relations of \textup{(a)}, for all $m\ge0$, all $\tilde C\in\mathcal C_m$ and all $i$, form three systems with
  no common unknown, the unknowns being $c_6$ and the values of the $V_i$ at the points $a_G$ that occur: weight $0$
  \textup{(}$i=2$; unknowns $c_6$ and the values of $V_2$\textup{)}, with coefficients in $\Q$; weights $\pm1$
  \textup{(}$i\in\{1,3\}$; unknowns the values of $V_1$ and $V_3$\textup{)}, with coefficients in
  $\Q(\zeta_3)\,\beta^{\pm2}$; and weights $\pm2$ \textup{(}$i\in\{0,4\}$; unknowns the values of $V_0$ and
  $V_4$\textup{)}, with coefficients in $\Q(\zeta_3)\,\beta^{\pm4}$.  So $c_6$ occurs only
  in the first system, and $\beta$ only in the other two.  The coefficients of two relations of one weight multiply to an
  element of $\Q(\zeta_3)$: $\alpha^i\beta^{4-i}\cdot\alpha^{4-i}\beta^i=p^4$.
\item Let $t\in\Cp^\times$.  If $\alpha$, $\beta$, $c_6$ and the numbers $V_i(a_G)$ satisfy all the relations of
  \textup{(a)}, then so do $t^2\alpha$, $t^{-2}\beta$, $c_6$ and the numbers $t^{4-2i}V_i(a_G)$.  If moreover
  \textup{(T$\ell$)}, \textup{(Velu)} and \textup{(D$_\ell$)} hold for a prime $\ell\ne p$, the coordinate identity of
  Theorem~\textup{\ref{thm:11.20}(ii)}, with $K_i(M_C)$ written as in
  Proposition~\textup{\ref{prop:11.21}(c)} for the nodes that are not loops, is unchanged when moreover each
  $\vartheta_C$ is replaced by $t^2\vartheta_C$ and each $V_i(a_C)$ by $t^{4-2i}V_i(a_C)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is the coordinate $4-i$ of Theorem~\ref{thm:11.27}(a), and for $m=0$ of the identity
$(1+p^5)F_6(0)=\sum_C\psi_C^*F_6(a_C)$ of the proof of Theorem~\ref{thm:11.12}(iii): in the basis
$\omega_0^i\omega_0'^{4-i}$, $\Sym^4(\pi^*g_{C'}^*)$ sends the $i$-th vector to $\zeta_{C'}^{2i-4}\alpha^i\beta^{4-i}$ times
the $(4-i)$-th, and $W_j=V_j$ for $j\ne2$.  Also $\alpha^i\beta^{4-i}=(\alpha\beta)^i\beta^{4-2i}$ and $\alpha\beta=-p$
(Lemma~\ref{lem:11.3}).  (b) The relation with index $i$ links the coordinate $4-i$ at one point to the coordinate
$i$ at others, and $\{i,4-i\}$ is $\{2\}$, $\{1,3\}$ or $\{0,4\}$; the coefficients are $p^2$, $-p\beta^2\zeta^{-2}$,
$-p^3\beta^{-2}\zeta^2$, $\beta^4\zeta^{-4}$ and $p^4\beta^{-4}\zeta^4$ with $\zeta\in\mu_6$, and $c_6$ enters only
through $W_2=c_6+V_2$.  (c) In the relation with index $i$, the left side is multiplied by $t^{4-2(4-i)}=t^{2i-4}$, and
the right side by $t^{2i}\,t^{-2(4-i)}\,t^{4-2i}=t^{2i-4}$; for $i=2$ both factors are $1$, and $c_6$ is unchanged.  In
Proposition~\ref{prop:11.21}(c), $K_i(M_C)$ is a rational multiple of $\vartheta_C^{\,i-2}$, the multiple
depending only on $p$, $n_c$ and $n_d$; so the substitution multiplies $K_i(M_C)$ by $t^{2i-4}$, and each product
$K_i(M_C)V_i(a_C)$, as well as $K_2(M_C)$ and $c_6$, is unchanged.  A loop has $a_C=0$, so it contributes only
$K_2(M_C)c_6$.
\end{proof}

\begin{remark}\label{rem:11.31}
The substitution of Proposition~\ref{prop:11.30}(c) is the change of basis $(\omega_0,\omega_0')\mapsto
(t\omega_0,t^{-1}\omega_0')$ of $H^1_{\dR}(E_0)\otimes\Cp$: it multiplies the coordinate on $\omega_0^i\omega_0'^{4-i}$ by
$t^{4-2i}$, and $\pi^*(t^{-1}\omega_0')=t^{-2}\beta\cdot t\omega_0$, $\pi^*(t\omega_0)=t^2\alpha\cdot t^{-1}\omega_0'$.  It
follows that the relations of Proposition~\ref{prop:11.30}(a) have no consequence in $\beta$ and $c_6$ alone other
than relations on $c_6$ alone.  Precisely, let $R$ be the ring of polynomials over $\Qbar$ in indeterminates $\alpha$,
$\beta^{\pm1}$, $c_6$ and $V_i(G)$, one for each $i$ and each nonzero finite subgroup $G$ of $E_0(\Qbar)$ of order a
power of $p$, standing for $V_i(a_G)$, graded by $\deg\alpha=2$, $\deg\beta=-2$, $\deg c_6=0$ and $\deg V_i(G)=4-2i$, and
let $I\subset R$ be the ideal generated by $\alpha\beta+p$ and by the relations of Proposition~\ref{prop:11.30}(a),
read with $W_2=c_6+V_2$ and $W_i=V_i$ for $i\ne2$ at the points $a_G$, $G\ne0$, and with $W(0)=c_6\,(\omega_0\omega_0')^2$.  Each generator is homogeneous, the relation with index $i$ of degree
$2i-4$, so $I$ is homogeneous; and if $\sum_k\beta^kf_k(c_6)\in I$ with $f_k\in\Qbar[c_6]$, then each $\beta^kf_k(c_6)$,
of degree $-2k$, lies in $I$, and so does $f_k(c_6)$.  The same holds if $R$ is enlarged by indeterminates
$\vartheta_C^{\pm1}$, with $\deg\vartheta_C=2$, and $V_i(C)$ of degree $4-2i$, one for each node $C$ of order $\ell$
that is not a loop, for the primes $\ell\ne p$ for which \textup{(T$\ell$)}, \textup{(Velu)} and
\textup{(D$_\ell$)} hold, and $I$ by the coordinate identities of Theorem~\ref{thm:11.20}(ii), with $K_i(M_C)$
written as in Proposition~\ref{prop:11.21}(c): by Proposition~\ref{prop:11.30}(c) each of them is
homogeneous of degree $0$.

Two identities of this section are not preserved by the change of basis, because they evaluate power series with
rational coefficients at algebraic points in the basis $(\omega_0,\omega_0')$: the formula
$V_i(a)=\varepsilon\cdot\frac94\binom4i6^{i-4}a^{5-i}G_i(z)$ with $G_i\in\Q[[z]]$, whose left side is multiplied by
$t^{4-2i}$; and the formulas $T_{11}(a)=F_1(z)$, $T_{12}(a)=\frac a6F_2(z)$ of
Proposition~\ref{prop:11.7}(b), whose left sides become $t^{-1}T_{11}(a)$ and $t\,T_{12}(a)$ when the horizontal
frame is changed to $(th_1,t^{-1}h_2)$.  The number $\beta$ is determined through the second: by
Theorem~\ref{thm:11.13}(ii), $B'_C=\beta^6\,T_{12}(a_C)^6$ with $B'_C$ algebraic, and by
Proposition~\ref{prop:11.21}(c), $\beta\vartheta_C\in K$ with $\vartheta_C=T_{12}(a_C)/T_{11}(a_C)$.
\end{remark}

\begin{remark}\label{rem:11.32}
Let $\mathcal E:=\cO\oplus\Sym^4\cH$ on the $a$-line over $\Q$, away from the zeros of $4a^3+27$, with the connection
$\nabla_{\mathcal E}(f,s):=(df,\nabla s-f\,\eta_6)$; its horizontal sections on $D$ with $f=1$ are the $(1,s)$ with
$\nabla s=\eta_6$, for instance $(1,F_6)$.  In the frame $1,\ \omega_a^i\omega_a'^{4-i}$ over $\Q(a)$, $\nabla_{\mathcal E}$ is
$d-A\,da$ with $A$ in the Lie algebra of the group $G\subset\GL_6$ of the maps $(f,s)\mapsto(f,\Sym^4(g)s+fv)$, $g\in\SL_2$,
$v$ a vector of the fibre of $\Sym^4\cH$; $G$ is connected of dimension $b=8$, and $A$ lies in its Lie algebra because the
matrix of Proposition~\ref{prop:11.7}(a) has trace zero.  Let $L$ be a number field, and suppose that hypotheses
(H1)--(H3) of \cite[\S4.1]{Bak26c} hold for the equation $dY/da=AY$ on $\mathbf P^1_L$, with the function $a$ in the role of
the function $z$ there and with this group $G$.  Since $3t\le6<8$ for $t\le2$, \cite[Theorem~4.2]{Bak26c} shows that then
hypothesis (H4) of \cite[\S4.1]{Bak26c}, for the solution $Y$ of (H2), fails for every variety $Z$ of dimension $t\le2$: there are no constants, no such
$Z$ with a point $\alpha$ as there, no unbounded set $\mathcal X$, and no points $P_i$ and rational maps $y_i$ that satisfy
(H4)(a)--(e).  In particular this holds for $\alpha=(\beta,c_6)$, with $Z$ its Zariski closure over $\Qbar$, when $Z$ is
defined over $L$.
\end{remark}

\subsection{The toric structure of the tower}
\label{sec:11.13}

In this subsection $p\ge5$ and $p\equiv2\pmod3$, and $W:=W(\F_{p^2})$.  For $x\in\cO_K$ write $\mathrm{red}(x)$ for the
reduction of the endomorphism $x$ of $E_0$ \textup{(}acting on $\omega_0$ by $x$\textup{)}; by the proof of
Lemma~\ref{lem:11.3}, $\pi\circ\mathrm{red}(x)=\mathrm{red}(\bar x)\circ\pi$.  Put $\mathrm{conj}^m(\nu):=\nu$ for $m$ even and
$\bar\nu$ for $m$ odd, $\vartheta(a):=T_{12}(a)/T_{11}(a)$, a meromorphic function on $D$, and
$\mathfrak T_m:=(\cO_K/p^m)^\times/((\Z/p^m)^\times\mu_6)$, of order $p^{m-1}(p+1)/3$ for $m\ge1$.  By the argument of
Lemma~\ref{lem:11.5}, the family $E_a$ over $W[[a]]$ is a universal deformation of $\bar E_0$.

\begin{theorem}\label{thm:11.33}
Let $\nu\in\cO_K$ with $p\nmid N(\nu)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $a\in D$ let $C_\nu(a)\subset E_a[N(\nu)]$ be the subgroup whose reduction is $\ker\mathrm{red}(\nu)$.  There are a unique
  $a'=:\mathfrak t_\nu(a)\in D$ and a unique isogeny $\psi_{\nu,a}\colon E_a\to E_{a'}$ with kernel $C_\nu(a)$ and reduction
  $\mathrm{red}(\nu)$.  The map $\mathfrak t_\nu$ is given by a power series with coefficients in $W$, and, under \textup{(Velu)}, it lies in $K[[a]]$
  and is algebraic over $K(a)$, and $\mathfrak t_\nu(0)=0$; it is an analytic automorphism of $D$; $\mathfrak t_\nu\mathfrak t_{\nu'}=\mathfrak t_{\nu\nu'}$;
  $\mathfrak t_n$ is the identity for $n\in\Z$ prime to $p$; and $\mathfrak t_\epsilon$ is multiplication by a cube root of unity
  for $\epsilon\in\mu_6$.  Define $\varsigma_\nu\in W[[a]]^\times$ \textup{(}in $K[[a]]$ under \textup{(Velu)}\textup{)} by $\psi_{\nu,a}^*\omega_{\mathfrak t_\nu(a)}=\varsigma_\nu(a)\,\omega_a$; it is a unit because
  $\psi_{\nu,a}$ is an isogeny of degree prime to $p$ between elliptic curves over $W[[a]]$ and $\omega_a$,
  $\omega_{\mathfrak t_\nu(a)}$ generate their invariant differentials, $\Delta_0$ being a unit; and
  $\varsigma_\nu(0)=\nu$.
\item As identities in $W[1/p][[a]]$, and in $K[[a]]$ under \textup{(Velu)},
  \[
    T_{11}(\mathfrak t_\nu(a))=\frac{\varsigma_\nu(a)}{\nu}\,T_{11}(a),\qquad T_{12}(\mathfrak t_\nu(a))=\frac{\varsigma_\nu(a)}{\bar\nu}\,T_{12}(a).
  \]
\item $\vartheta\circ\mathfrak t_\nu=(\nu/\bar\nu)\,\vartheta$.
\item Let $m\ge1$, $\tilde C\in\mathcal C_m$ and $a_{\tilde C}$ a parameter of $E_0/\tilde C$.  Then $\mathfrak t_\nu(a_{\tilde C})$ is a
  parameter of $E_0/(\mathrm{conj}^m(\nu)\tilde C)$.  So the maps $\mathfrak t_\nu$ act on $\mathcal Z_m$ through the simply transitive
  action of $\mathfrak T_m$, twisted by $\mathrm{conj}^m$, and $z(\mathfrak t_\nu(a_{\tilde C}))=z(a_{\tilde C})$ if and only if
  $\nu\in\mu_6(\Z+p^m\cO_K)$ modulo $p^m$.
\item $z\circ\mathfrak t_\nu$ is a power series $\iota_\nu(z)$ with coefficients in $W[1/p]$, in $K[[z]]$ under \textup{(Velu)}.  Put $D_\nu:=\mathscr L\circ\iota_\nu-\mathscr L$.  Then
  $D_\nu(0)=0$,
  \[
    \frac d{dz}\mathscr L(\iota_\nu(z))=m_\nu(z)\,\frac{F_1(z)^2F_2(z)^2}{1-z},\qquad
    m_\nu:=\frac{\varsigma_\nu^4}{N(\nu)^2}\Bigl(\frac a{\mathfrak t_\nu(a)}\Bigr)^2\iota_\nu'\,\frac{1-z}{1-\iota_\nu},
  \]
  with $m_\nu$ algebraic over $K(z)$ under \textup{(Velu)}, and $D_\nu(z_y)=\mathscr L(z_{y'})-\mathscr L(z_y)$ for $y\in\mathcal Z_m$ and $y'$ the image of
  $y$ under $\mathrm{conj}^m(\nu)$.
\item Assume \textup{(Velu)}.  Let $\nu=\sqrt{-3}$ and $c:=a^3$.  Then $C_\nu(a)=\{O,(x(a),\pm y(a))\}$ with $x(a)=a^2\xi(c)$, where $\xi\in\Q[[c]]$ is the
  root with $\xi(0)=1/12$ of $3c^2\xi^4+6c\xi^2+12\xi-1=0$.  With $P:=1+\frac{10}3c\xi^2$ and $\sigma\in\Q[[c]]$, $\sigma(0)=1$,
  $\sigma^6=1+(70c^2\xi^3+42c\xi)/27$:
  \[
    \varsigma_\nu=\sqrt{-3}\,\sigma,\qquad \mathfrak t_{\sqrt{-3}}(a)=-aP/\sigma^4,\qquad \iota(z):=\iota_{\sqrt{-3}}(z)=-zP^3/\sigma^{12},
  \]
  \[
    F_1(\iota(z))=\sigma\,F_1(z),\qquad F_2(\iota(z))\,P=\sigma^5\,F_2(z).
  \]
  The series $\iota\in\Q[[z]]$ is an involution, $\iota(z)=-z+\cdots$, it has no fixed point on $\mathcal Z_1$, and at $p=5$,
  $\iota(z_1)=z_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The $N(\nu)$-torsion of the family over $\mathrm{Spf}\,W[[a]]$ is finite \'etale, and $W[[a]]$ is henselian; $\ker\mathrm{red}(\nu)$
is stable under $\pi^2=-p$, the Frobenius of $\F_{p^2}$, so it lifts to a unique closed subgroup scheme $C_\nu$.  The quotient family,
with the identification of its special fibre with $\bar E_0$ given by $\mathrm{red}(\nu)$, is a deformation of $\bar E_0$ over $W[[a]]$;
by universality it is the pull-back of $E_a$ by a unique series $a'$ in the maximal ideal of $W[[a]]$, and $a'(0)=0$ because
$E_0/E_0[\nu]\cong E_0$ by $\nu$.  A series with coefficients in $W$ converges on $D$.  Uniqueness gives
$\mathfrak t_\nu\mathfrak t_{\nu'}=\mathfrak t_{\nu\nu'}$, and $\mathfrak t_\nu\mathfrak t_{\bar\nu}=\mathfrak t_{N(\nu)}$ is the identity, since
$E_a/E_a[n]\cong E_a$ by multiplication by $n$, which reduces to $n$.  Over $K$: $E_0[\nu]$ is stable under $\Gal(\bar K/K)$, so it
extends to a subgroup scheme over $K[[a]]$ of $E_a[N(\nu)]$, and V\'elu's formulas (Lemma~\ref{lem:11.18}) give $A',B'\in K[[a]]$,
algebraic over $K(a)$, with $B'(0)=\nu^6$; then $\varsigma_\nu=\nu(B'/\nu^6)^{1/6}$ and $\mathfrak t_\nu(a)=A'/\varsigma_\nu^4$ lie in $K[[a]]$.  The two
constructions agree, because the reduction of the second at $a=0$ is $\mathrm{red}(\nu)$.  For $\epsilon\in\mu_6$, $\mathfrak t_\epsilon$ is
induced by the automorphism $\epsilon$ of $E_0$, which carries $E_a$ to $E_{\epsilon'a}$ with $\epsilon'^3=1$.

(b) $\psi_{\nu,a}^*$ commutes with the Gauss--Manin connection, so it carries the horizontal frame at $\mathfrak t_\nu(a)$ to a constant
matrix times the horizontal frame at $a$, and the constant matrix is its value at $a=0$, the action of $\nu$ on $H^1_{\dR}(E_0)$:
$\nu$ on $\omega_0$ and $\bar\nu$ on $\omega_0'$.  Hence $\psi^*\omega_{\mathfrak t_\nu(a)}=\nu T_{11}(\mathfrak t_\nu(a))h_1+\bar\nu T_{12}(\mathfrak t_\nu(a))h_2$,
which equals $\varsigma_\nu\omega_a=\varsigma_\nu(T_{11}h_1+T_{12}h_2)$.  The argument is over $W[1/p][[a]]$, and over $K[[a]]$ under \textup{(Velu)}; Corollary~\ref{cor:11.35} uses only the first.

(c) Divide the two identities of (b).

(d) Let $\lambda\colon E_0\to E_0/\tilde C$ be the quotient map; its reduction is $\epsilon\circ\pi^m$ with $\epsilon\in\mu_6$, by the
proof of Lemma~\ref{lem:11.26}(d).  For $\mu\in\cO_K$ prime to $p$, the subgroup $\lambda(E_0[\mu])$ has order $N(\mu)$ and
reduces to $\epsilon\pi^m(\ker\mathrm{red}(\mu))=\ker\mathrm{red}(\mathrm{conj}^m(\mu))$, since $\pi\,\mathrm{red}(x)=\mathrm{red}(\bar x)\,\pi$ and
$\epsilon$ commutes with $\mathrm{red}(K)$.  Reduction is injective on torsion of order prime to $p$, so with $\mu:=\mathrm{conj}^m(\nu)$,
$C_\nu(a_{\tilde C})=\lambda(E_0[\mu])$, and the quotient is $E_0/(\tilde C+E_0[\mu])$, which multiplication by $\mu$ carries
isomorphically to $E_0/\mu\tilde C$.  As $E_0[p^m]$ is free of rank one over $\cO_K/p^m$ and its elements of order $p^m$ are the units,
$(\cO_K/p^m)^\times$ acts transitively on $\mathcal C_m$ with stabilizer $(\Z/p^m)^\times$; with Lemma~\ref{lem:11.26}(c) this
gives the last two statements.

(e) $\mathfrak t_\nu$ commutes with the action of $\mu_6$ on $D$ up to $\mu_6$, by uniqueness in (a), so $z\circ\mathfrak t_\nu$ is a
function of $z$.  By (b) and Proposition~\ref{prop:11.7}(b),
$F_1(\iota_\nu)^2F_2(\iota_\nu)^2=(\varsigma_\nu^4/N(\nu)^2)(a/\mathfrak t_\nu(a))^2F_1^2F_2^2$, and the chain rule gives the formula.  The
values are (d).

(f) The non-zero points of $E_0[\sqrt{-3}]=\ker(1-\zeta_3)$ are $(0,\pm1)$.  The $3$-division polynomial of $E_a$ is
$3x^4+6ax^2+12x-a^2$, and its root near $0$ is $x=a^2\xi(a^3)$ with $\xi$ as stated.  V\'elu's formulas for $\{O,\pm Q\}$, $Q=(x,y)$,
give $t=6x^2+2a$, $w=10x^3+6ax+4$, $A'=a-5t=-9aP$ and $B'=1-7w=-27\sigma^6$.  So $\varsigma_\nu^6=B'$, $\varsigma_\nu=\sqrt{-3}\,\sigma$,
$\mathfrak t_{\sqrt{-3}}(a)=A'/\varsigma_\nu^4=-aP/\sigma^4$ and $\iota(z)=-4\mathfrak t_{\sqrt{-3}}(a)^3/27=-zP^3/\sigma^{12}$.  The two identities
are (b) with $\bar\nu=-\nu$ and Proposition~\ref{prop:11.7}(b).  As $\mathfrak t_{\sqrt{-3}}^2=\mathfrak t_{-3}$ is the identity, $\iota$ is
an involution.  By (d) with $m=1$, a fixed point on $\mathcal Z_1$ needs $\sqrt{-3}\in\mu_6\F_p^\times$, a subgroup of
$\F_{p^2}^\times$ of order $3(p-1)$; but $(\sqrt{-3})^{p-1}=-1$, since $-3$ is not a square modulo $p$, so
$(\sqrt{-3})^{3(p-1)}=-1$.  At $p=5$, $\mathcal Z_1=\{z_1,z_2\}$.
\end{proof}
Part (c) of Theorem~\ref{thm:11.33} is the equivariance of the crystalline period map under the isogenies of the
supersingular curve \cite[Theorem~1 and Remark~(2)]{HG94}, \cite[Chapter~II, \S6.1.4, p.~90]{And03}, written in the explicit
coordinate $\vartheta=(a/6)F_2(z)/F_1(z)$ at $j=0$ (for an explicit hypergeometric formula of the same kind on a
supersingular disc at $j=1728$, when $p\equiv3\pmod4$, see \cite[Chapter~I, \S5.3.11, and Chapter~II, \S6.3.3]{And03});
at ordinary points the corresponding linear action is on the logarithm $L=\log(1+X)$ of the Serre--Tate parameter
\cite{Kat78ICM}, \cite[Theorem~2.1(4), p.~149]{Kat81ST}, \cite[Theorem~4.1.2]{GK21}, \cite[Chapter~II, \S6.3.1]{And03}.

\begin{proposition}\label{prop:11.34}
Let $a^*\in D$ have a finite orbit under the maps $\mathfrak t_\nu$, $\nu\in\cO_K$, $p\nmid N(\nu)$.  Then $a^*=0$, or $a^*$ is a
parameter of a point of $\mathcal Z_m$ for some $m\ge1$.  So the finite orbits on the $z$-disc are exactly $\{0\}$ and the $\mathcal Z_m$,
$m\ge1$.
\end{proposition}

We use one classical fact, \textbf{(Isog)} \cite[Lecture~16, Theorem~16.1, Corollary~16.2 and Theorem~16.4; Lecture~17, p.~1]{Sut25},
\cite[Remark~3.4, second item~(ii)]{Zar25}:
two elliptic curves over an algebraically closed field of characteristic $0$ with complex multiplication by orders of the same
imaginary quadratic field $K$ are isogenous.  Over $\C$ their lattices are homothetic to ideals of orders of $K$, hence
commensurable, so $nL_1\subset L_2$ for some integer $n\ge1$, and $z\mapsto nz$ induces an isogeny; over another such field one
transports along a field isomorphism with a subfield of $\C$ containing the coefficients.

\begin{proof}
Write $B:=\End(\bar E_0)\otimes\Q$ and $\mathcal O:=\End(\bar E_0)$.
(1) Each $\mathfrak t_\nu$ is invertible, so it permutes the finite orbit $\Omega$ of $z(a^*)$.  Take $\nu_0=2+\sqrt{-3}$, of norm $7\ne p$;
$\nu_0/\bar\nu_0=(1+4\sqrt{-3})/7$ is not an algebraic integer, so no power of it is a root of unity.  With $k=|\Omega|!$, $\nu:=\nu_0^k$
fixes $z(a^*)$, and $\nu\notin\Q\mu_6$.
(2) $\mathfrak t_\nu(a^*)=\epsilon'a^*$ with $\epsilon'^3=1$.  Composing $\psi_{\nu,a^*}$ with the isomorphism $E_{\epsilon'a^*}\cong E_{a^*}$ gives
$\phi\in\End(E_{a^*})$ with reduction $\epsilon\,\mathrm{red}(\nu)$, $\epsilon\in\mu_6$.  Reduction of endomorphisms is an injective ring
homomorphism, and $\epsilon\,\mathrm{red}(\nu)\notin\Z$; so $\End(E_{a^*})\otimes\Q$ is an imaginary quadratic field, whose image in $B$
is a commutative subfield containing $\epsilon\,\mathrm{red}(\nu)\in\mathrm{red}(K)\smallsetminus\Q$, hence equal to $\mathrm{red}(K)$.
(3) By (Isog), $E_{a^*}$ is isogenous to $E_0$.  A curve with complex multiplication has algebraic $j$-invariant, so $a^*$ is algebraic,
and an isogeny between the two curves is defined over a finite extension of $K_p$, where the reduction of isogenies is defined.  Take
an isogeny $\lambda\colon E_0\to E_{a^*}$; dividing by the largest $n$ with $E_0[n]\subset\ker\lambda$, we may take its kernel $C$ cyclic, and let $\bar\lambda\in\mathcal O$ be its reduction.
(4) $\End(E_{a^*})\otimes\Q=\lambda K\lambda^{-1}$, so by (2), $\bar\lambda\,\mathrm{red}(K)\,\bar\lambda^{-1}=\mathrm{red}(K)$.  An element of
$B^\times$ that normalizes the maximal subfield $\mathrm{red}(K)$ induces on it the identity or the conjugation; in the first case it lies in
$\mathrm{red}(K)$, in the second its product with $\pi^{-1}$ does.  So $\bar\lambda\in\mathrm{red}(K)$ or $\bar\lambda\in\mathrm{red}(K)\pi$.
(5) $\mathcal O\cap\mathrm{red}(K)$ is an order of $K$ containing $\mathrm{red}(\cO_K)$, so it is $\mathrm{red}(\cO_K)$.  If $\mathrm{red}(\kappa)\pi\in\mathcal O$ with
$\kappa\in K$, then $\mathrm{red}(\kappa)\pi\cdot\pi=-p\,\mathrm{red}(\kappa)\in\mathcal O$ gives $\kappa\in p^{-1}\cO_K$, and the reduced norm $pN(\kappa)\in\Z$
gives $v_p(N(\kappa))\ge-1$; as $p$ is inert, $v_p(N(\kappa))$ is even, hence $\ge0$, and $\kappa\in\cO_K$.  So $\bar\lambda=\mathrm{red}(\kappa)\pi^e$ with
$\kappa\in\cO_K$, $e\in\{0,1\}$; writing $\kappa=p^{a_0}\kappa_0$ with $p\nmid N(\kappa_0)$, $\bar\lambda=\pm\mathrm{red}(\kappa_0)\pi^{2a_0+e}$.
(6) Put $j:=2a_0+e$.  The part of $\ker\bar\lambda$ of order prime to $p$ is $\pi^{-j}(\ker\mathrm{red}(\kappa_0))=\ker\mathrm{red}(\kappa_0')$ with
$\kappa_0':=\mathrm{conj}^j(\kappa_0)$.  The part $C'$ of $C$ of order prime to $p$ reduces onto it, and so does $E_0[\kappa_0']$; reduction is
injective on torsion of order prime to $p$, so $C'=E_0[\kappa_0']$.  Multiplication by $\kappa_0'$ identifies $E_0/C'$ with $E_0$, and
$E_{a^*}\cong E_0/C\cong E_0/\kappa_0'(C_p)$, with $C_p$ the $p$-part of $C$, cyclic of some order $p^m$.  If $m=0$ then $a^*=0$; otherwise
$\kappa_0'(C_p)\in\mathcal C_m$, and $a^*$ is a parameter of a point of $\mathcal Z_m$.
\end{proof}

\begin{corollary}\label{cor:11.35}
Let $m\ge1$ and $y\in\mathcal Z_m$, with parameter $a_y$.  For every $\mu\in\Z+p^m\cO_K$ with $p\nmid N(\mu)$, $\mathfrak t_\mu(a_y)=a_y$ and
$\varsigma_\mu(a_y)=\mathrm{conj}^m(\mu)$.  If $m$ is odd, $F_1(z_y)=0$; if $m$ is even, $F_2(z_y)=0$.
\end{corollary}

\begin{proof}
Let $\lambda_y\colon E_0\to E_{a_y}$ be the quotient map by $\tilde C$ followed by an isomorphism to the model; its reduction is
$\epsilon\pi^m$, $\epsilon\in\mu_6$.  As $\mu$ acts on $E_0[p^m]$ through an integer prime to $p$, $\mu(\tilde C)=\tilde C$, and $\mu$ descends
to $\phi\in\End(E_{a_y})$ with $\phi\lambda_y=\lambda_y\mu$; then $\phi^*\omega_{a_y}=\mu\,\omega_{a_y}$, as $\lambda_y^*$ is injective on
invariant differentials.  The reduction of $\phi$ is $\epsilon\pi^m\mathrm{red}(\mu)\pi^{-m}\epsilon^{-1}=\mathrm{red}(\mu')$ with
$\mu':=\mathrm{conj}^m(\mu)\in\Z+p^m\cO_K$, and $\ker\phi$ has order $N(\mu')$ and reduces to $\ker\mathrm{red}(\mu')$, so it is $C_{\mu'}(a_y)$.  By
the uniqueness in Theorem~\ref{thm:11.33}(a), used over the ring of integers of the field of $a_y$ (the universal property holds over
every complete local $W$-algebra, and the series specialize along $a\mapsto a_y$), $\mathfrak t_{\mu'}(a_y)=a_y$ and $\psi_{\mu',a_y}=\phi$, so
$\varsigma_{\mu'}(a_y)=\mu=\mathrm{conj}^m(\mu')$; rename $\mu'$ as $\mu$.  Now Theorem~\ref{thm:11.33}(b) at $a=a_y$ gives
$T_{11}(a_y)=(\mathrm{conj}^m(\mu)/\mu)T_{11}(a_y)$ and $T_{12}(a_y)=(\mathrm{conj}^m(\mu)/\bar\mu)T_{12}(a_y)$.  Take $\mu=1+p^m\sqrt{-3}$, so
$\bar\mu\ne\mu$: for $m$ odd, $T_{11}(a_y)=0$; for $m$ even, $T_{12}(a_y)=0$, and $T_{12}=(a/6)F_2(z)$ with $a_y\ne0$.
\end{proof}

Corollary~\ref{cor:11.35} uses neither (CT) nor any of the inputs of Theorem~\ref{thm:11.12}.  It gives the vanishing
$T_{11}(a_C)=0$ of Theorem~\ref{thm:11.13}(i) ($m=1$) and the vanishing $F_2(z_k')=0$ of
Proposition~\ref{prop:11.25}(ii) ($m=2$) without (CT); it does not give the values in Theorem~\ref{thm:11.13}(ii) or the
algebraicity of $F_1(z_k')$.

\begin{lemma}\label{lem:11.36}
Let $a,a'\in D$ and let $\psi\colon E_a\to E_{a'}$ be an isogeny of degree $p$ whose reduction is $g\circ\pi$ with $g\in\operatorname{Aut}(\bar E_0)$, the
reduction of an automorphism $g$ of $E_0$.  Then, as maps $H^1_{\dR}(E_0)\otimes\Cp\to H^1_{\dR}(E_a)\otimes\Cp$,
\[
  \psi^*\circ P_{a'}=\pm\,P_a\circ\pi^*\circ g^*,
\]
with $\pi^*$ and $g^*$ read through the Berthelot--Ogus isomorphism of $E_0$.  The proof uses Theorem~\ref{thm:11.33}(a), (b) over
$W[1/p][[a]]$, Corollary~\ref{cor:11.35}, Lemma~\ref{lem:11.26}, the functoriality of the Gauss--Manin connection,
(Cl)(a), and (CT) at the two points $0$ and $\mathfrak t_{1+\pi}(0)$ below, which are unramified over $\Qp$; it uses no other case of (CT).
\end{lemma}

\begin{proof}
For an isogeny $\phi\colon E_b\to E_{b'}$ between points of $D$, the map $P_b^{-1}\circ\phi^*\circ P_{b'}$ on $H^1_{\dR}(E_0)\otimes\Cp$ does not
change when $\phi$ moves in a family over a connected base, since $\phi^*$ commutes with the Gauss--Manin connection; call its matrix in
the basis $(\omega_0,\omega_0')$ the \emph{comparison matrix} of $\phi$.  By the proof of Theorem~\ref{thm:11.33}(b), that of
$\psi_{\nu,b}$ is $D_\nu:=\mathrm{diag}(\nu,\bar\nu)$, for $\nu\in\cO_K$ prime to $p$.

(1) For $C\subset E_0$ of order $p$ let $\lambda_C\colon E_0\to E_{a_C}$ be the quotient map followed by an isomorphism to the model,
chosen, by Lemma~\ref{lem:11.26}(d), so that its reduction is $\pi$; let $L_C$ be its comparison matrix.  For a non-scalar
$\mu\in\Z+p\cO_K$ prime to $p$, for instance $\mu=1+p\sqrt{-3}$, the endomorphism $\mu$ of $E_0$ descends to $E_{a_C}$, and by
Corollary~\ref{cor:11.35} and its proof the descended map is $\psi_{\bar\mu,a_C}$; so $D_\mu L_C=L_CD_{\bar\mu}$, which forces the
diagonal entries of $L_C$ to vanish.
(2) For $\nu\in\cO_K$ prime to $p$ the composites of $\lambda_C$ with $\psi_{\nu,a_C}$ and of $\bar\nu$ with $\lambda_{\bar\nu C}$ have the
same kernel, and their reductions agree, as $\pi\,\mathrm{red}(\bar\nu)=\mathrm{red}(\nu)\,\pi$; so the targets are identified by an
isomorphism that reduces to the identity, and $D_\nu L_C$ and $L_{\bar\nu C}D_{\bar\nu}$ agree up to that identification.  For an
off-diagonal $L$ one has $D_\nu LD_{\bar\nu}^{-1}=L$; as $(\cO_K/p)^\times$ acts transitively on the subgroups of order $p$, $L_C=L$ does not
depend on $C$.  Its determinant is $p$, by (Cl)(a), since parallel transport preserves the pairing.
(3) Over a closed subdisc of $D$, the finite \'etale cover of pairs $(b,C)$, $C\subset E_b$ of order $p$, with the normalization of the
quotient, has every connected component meeting the fibre over $0$; by horizontality, the comparison matrix of every isogeny of degree
$p$ between points of $D$ with reduction $g\circ\pi$ is $L$ times the matrix of $g^*$.
(4) Let $\gamma:=1+\pi\in\End(\bar E_0)$, of degree $p+1$.  Its kernel is separable and stable under $\pi$, so it lifts uniquely to a
subgroup scheme of $E_a$ over $W[[a]]$, and as in Theorem~\ref{thm:11.33}(a) the quotient defines $\mathfrak t_\gamma(a)\in D$ and an
isogeny $\psi_{\gamma,a}$ with reduction $\gamma$, whose comparison matrix is constant in $a$.  At $a=0$ the kernel lies in
$E_0[p+1]$, whose points are defined over an extension of $K$ unramified at $p$, as $p\nmid p+1$ and $E_0$ has good reduction; so
$\mathfrak t_\gamma(0)$ is unramified, and by (CT) at the two unramified points $0$ and $\mathfrak t_\gamma(0)$ the comparison matrix of
$\psi_{\gamma,0}$, hence of every $\psi_{\gamma,a}$, is that of $1+\pi^*$, written $1+\Pi$.
(5) The composites of $\lambda_C$ followed by $\psi_{\gamma,a_C}$, and of $\psi_{\gamma,0}$ followed by the isogeny of degree $p$ out of
$E_{\mathfrak t_\gamma(0)}$ with the image of $C$ as kernel, have the same kernel: the prime-to-$p$ parts have the same reduction, as
$\gamma\pi=\pi\gamma$ and $\pi$ is bijective on $\ker\gamma$, and reduction is injective on them.  So they agree up to an automorphism in
$\mu_6$, and by (3) the comparison matrices satisfy $(1+\Pi)LD_\epsilon=L(1+\Pi)$ with $D_\epsilon=\mathrm{diag}(\epsilon,\epsilon^{-1})$,
$\epsilon\in\mu_6$.  The off-diagonal parts give $LD_\epsilon=L$, so $D_\epsilon=1$; the diagonal parts give $\Pi L=L\Pi$.  Two
off-diagonal matrices of determinant $p$ that commute are equal up to sign; so $L=\pm\Pi$, and with (3) this is the statement.
\end{proof}

\begin{proposition}\label{prop:11.37}
Assume \textup{(Velu)}.  For $\nu$ as in Theorem~\textup{\ref{thm:11.33}} let
\[u_\nu(a):=\Delta(E_a/C_\nu(a),\omega'')/\Delta(E_a,\omega_a),\]
where $\omega''$ pulls back to $\omega_a$ and $\Delta(E,\omega)$ is the discriminant, of degree $-12$ in $\omega$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\varsigma_\nu(a)^{12}=u_\nu(a)\,(1-z)/(1-\iota_\nu(z))$ in $K[[a]]$.
\item $\Theta(a):=(1-z)\,T_{12}(a)^{12}$ satisfies $\Theta(\mathfrak t_\nu(a))=(u_\nu(a)/\bar\nu^{12})\,\Theta(a)$, and $(1-z)T_{11}^{12}$ satisfies
  the same with $\nu^{12}$.
\item Assume \textup{(CT)}.  On $\mathcal Z_1$ the array $y\mapsto\beta^{12}\Theta(a_y)$ has algebraic values, and its values at two points of
  $\mathcal Z_1$ differ by a factor $u_\nu(a_y)/\bar\nu^{12}$, a quotient of values of $\Delta$ at CM lattices.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\Delta(E,c\omega)=c^{-12}\Delta(E,\omega)$ and $\Delta(E_a,\omega_a)=-16\cdot27(1-z)$.  The V\'elu curve with $\omega''$ is carried to
$(E_{\mathfrak t_\nu(a)},\omega_{\mathfrak t_\nu(a)})$ by an isomorphism under which $\omega_{\mathfrak t_\nu(a)}$ corresponds to $\varsigma_\nu\omega''$, so
$\Delta(E_a/C_\nu(a),\omega'')=\varsigma_\nu^{12}\Delta(E_{\mathfrak t_\nu(a)},\omega_{\mathfrak t_\nu(a)})$; divide by $\Delta(E_a,\omega_a)$.  (b) is
Theorem~\ref{thm:11.33}(b) raised to the twelfth power, with (a).  (c) is (b) at $a=a_y$ with Theorem~\ref{thm:11.13}(ii) and
Corollary~\ref{cor:11.35}.
\end{proof}

\begin{corollary}\label{cor:11.38}
Let $m\ge1$, $y_0\in\mathcal Z_m$, and for each $t\in\mathfrak T_m$ let $\nu_t\in\cO_K$, prime to $p$, with $\mathrm{conj}^m(\nu_t)\equiv t$.  For a
character $\chi$ of $\mathfrak T_m$ put $\mathfrak B_\chi:=\sum_t\chi(t)^{-1}\,\mathscr L\circ\iota_{\nu_t}$, a power series with coefficients in $W[1/p](\chi)$, in $K(\chi)[[z]]$ under \textup{(Velu)}.  Then $\mathfrak B_\chi(0)=0$ and
$\sum_t\chi(t)^{-1}\mathscr L(z_{t\cdot y_0})=\mathfrak B_\chi(z_{y_0})$.  If moreover \textup{(CM-tower)} holds, the Galois character
$\rho$ of $\Gal(\bar K/K)$ on $E_0[p^m]$ induces an isomorphism $\bar\rho\colon\mathcal A_m\cong\mathfrak T_m$, and for every character $\chi$ of
$\mathcal A_m$, $\widehat{\mathscr L}_m(\chi)=\mathfrak B_{\chi\circ\bar\rho^{-1}}(z_{y_0})$ for the base point $z_0^{(m)}=y_0$.
\end{corollary}

\begin{proof}
The first statement is Theorem~\ref{thm:11.33}(d), (e).  For the second: $E_0$ and its endomorphisms are defined over $K$, so
$\Gal(\bar K/K)$ acts on $E_0[p^m]$, free of rank one over $\cO_K/p^m$, through a character $\rho$ with values in $(\cO_K/p^m)^\times$,
and $\sigma(\tilde C)=\rho(\sigma)\tilde C$; so the action on $\mathcal Z_m$ is through the image of $\rho$ in $\mathfrak T_m$, which acts simply
transitively.  By (CM-tower), $\mathcal A_m$ acts simply transitively on $\mathcal Z_m$, so $\rho$ induces $\bar\rho$, and the twist
$\mathrm{conj}^m$ is absorbed in the choice of the $\nu_t$.
\end{proof}

\smallskip\noindent\textbf{The coset form of the interpolation inequality.}  We use the setting of \cite[\S4.1]{Bak26c}: a curve $C$ over a
number field $L$ with a function $z$, a connected group $G\subset\GL_n$ over $L$ of dimension $b$, the equation $dY/dz=AY$, and
hypotheses (H1)--(H4) there, with $Z$ of dimension $t$ and $\alpha\in Z(\Cp)$ in no proper closed subvariety defined over $\Qbar$.  We
assume $G\subset\SL_n$, which costs nothing, since $g\mapsto\mathrm{diag}(g,\det g^{-1})$ embeds $\GL_n$ in $\SL_{n+1}$.  Let $N\subset G$ be
a closed subgroup over $L$ of dimension $s<b$ such that

\smallskip\noindent\textbf{(Obs)} there are a representation $\rho_N\colon G\to\GL(V_N)$ over $L$ and $v_0\in V_N(L)$ whose stabilizer in $G$ is
$N$;

\smallskip\noindent and let (H4$_N$) be (H4) of \cite[\S4.1]{Bak26c} with (d) replaced by

\smallskip\noindent\textbf{(d$_N$)} $Y(P_i)\in y_i(\alpha)\,N(\Cp)$, that is, $\rho_N(Y(P_i))v_0=\rho_N(y_i(\alpha))v_0$.

\begin{theorem}\label{thm:11.39}
Under \textup{(H1)}, \textup{(H2)}, \textup{(H3)} of \cite[\S4.1]{Bak26c}, \textup{(Obs)} and \textup{(H4$_N$)}: $3t\ge b-s$.
\end{theorem}

\begin{proof}
The proof of \cite[Theorem~4.2]{Bak26c} in \cite[\S4.4]{Bak26c} is run with one change: the space $V_D$ of its Step~1 is replaced by
$V_D':=\{g\mapsto Q(\rho_N(g)v_0): Q$ a polynomial of degree at most $D$ on $V_N\}\subset\Qbar[G]$, and $E_D$ by $E_D':=R_D\otimes V_D'$.  Let
$e$ be the degree of the entries of $\rho_N(g)$ in the entries of $g$.  The points of the proof that the change touches are these.
(1) $V_D'$ is stable under left translation, as $Q\circ\rho_N(\gamma)^{-1}$ has degree at most $D$; so $G$ acts on $E_D'$ and Step~3 applies.
(2) Every $f\in E_D'$ is invariant under right translation by $N$ in the variable $g$, as $\rho_N(gn)v_0=\rho_N(g)v_0$.  (3) $V_D'$ is the
space of restrictions of polynomials of degree at most $D$ to the closure of the orbit $G\cdot v_0$, of dimension $b-s$ by (Obs); so
$\dim V_D'\ge cD^{b-s}$ and $\dim E_D'\ge cD^{t+b-s}$, in place of \cite[(4.4)]{Bak26c}.  (4) At a node the restriction
$f(x,y(x))$ of $f\in E_D'$ has degree at most $D(1+e\delta_0)$ after clearing a denominator of degree $eD$, so the rank of the algebraic
rows at a node is at most $C_2'D^t$, and the bound on $B(E_D')$ holds with $C_2'$.  (5) In \cite[Lemma~4.7]{Bak26c} the existence and
rationality of the minimizer $W$ and $\rho_u(W)>0$ are unchanged, as $E_D'\subset\Qbar[Z\times G]$.  The form $\psi_i(f):=f(\alpha,Y(P_i))$
vanishes on $W\cap H_{P_i}$: by (d$_N$) and (2), $f(\alpha,Y(P_i))=f(\alpha,y_i(\alpha))$.  And $\psi_i\ne0$ on $W$, by the argument there, as
$W$ is invariant and $\alpha$ is generic.  (6) Steps~3 and~4 with \cite[Lemma~4.8]{Bak26c} use only that $W$ is a finite-dimensional
invariant space of functions and (H1); unchanged.  (7) In \cite[Lemma~4.9]{Bak26c} the elements of $W$ are polynomials of degree at most
$eD$ in the entries of $g$, which changes constants only.  (8) Step~7 uses that $\psi_i$ is a linear form on $W/(W\cap H_{P_i})$, which is
(5); \cite[Lemma~4.6]{Bak26c} and the comparison with the Liouville bound are unchanged and give \cite[(4.11)]{Bak26c}.  (9) The
quantity $\theta$ of the proof is at most $C_6X^3D^{-(b-s)}$.  If $3t<b-s$, choose $\eta>3/(b-s)$ with $\eta t<1$ and $D=\lceil X^\eta\rceil$;
then $\theta\le1$ for $X$ large, and \cite[(4.11)]{Bak26c} gives $X^{1-\eta t}\le C_9(\log X)^3$, which is false.
\end{proof}

For $N=\{1\}$, (Obs) holds with left multiplication on matrices and $v_0=1$, and Theorem~\ref{thm:11.39} is
\cite[Theorem~4.2]{Bak26c}.

\smallskip\noindent\textbf{A model with vanishing traces.}  Call \emph{trace-form (H4)}, for $G=G_0\ltimes U$ with $U$ a vector group, the
hypothesis: the sample is a union of full Hecke orbits; the $G_0$-part of $Y(P_i)$ is $y_i^0(\alpha)$ as in (H4)(c); and for each orbit
$\mathcal O$ the sum $\sum_{P\in\mathcal O}\rho_{\mathcal O,P}(\alpha)\cdot(\text{the }U\text{-part of }Y(P))$, with given bounded-degree
matrices $\rho_{\mathcal O,P}(\alpha)$, is a bounded-degree rational function of $\alpha$.  We use the following inputs.

\smallskip\noindent\textbf{(Andr\'e)} \cite[Lemma~4.3, Proposition~4.4 and the theorem deduced from Andr\'e in \S4.2]{Bak26c}.  The
pure Gauss--Manin block satisfies (H3).

\smallskip\noindent\textbf{($\Delta$)} \cite[\S1.1, (2); \S1.3, Proposition~2 and Corollary~1; \S2.4, (22) and Proposition~7]{Zag08}.  $\Delta(\Lambda)$ is homogeneous of degree $-12$ in the lattice, holomorphic
and non-zero on the upper half-plane, and a modular function of level one without zeros or poles on the upper half-plane is constant.

\begin{lemma}\label{lem:11.40}
Let $p=5$.  For a prime $\ell\nmid10$ call a subgroup $C\subset E_0[\ell]$ of order $\ell$ a \emph{loop} if it is stable under $\cO_K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $1+\chi_K(\ell)\le2$ loops, and $E_0/C\cong E_0$ for them; for every other $C$ of order $\ell$,
  $\End(E_0/C)=\Z+\ell\cO_K$.
\item The curves $E_0/C$, $C$ not a loop, of prime order $\ell\le X$ with $\ell\nmid10$, fall into at least $c_0X^2/\log X$
  isomorphism classes over $\Qbar$, for some $c_0>0$ and all large $X$.
\item $C$ and $E_0/C$ are defined over a field of degree at most $\ell+1$ over $\Q$.
\item $h(j(E_0/C))\le4C_1\log(2\ell)$ for every $C$ of order $\ell$, where $C_1$ is the constant of the height estimate in
  \cite[proof of Proposition~5.14, Heights]{Bak26c} for $E_0$.
\item Assume \textup{(CT)} and \textup{(Velu)}.  At a parameter $a_C$ of $E_0/C$, the transport matrix is
  $T(a_C)=\Psi_C\,M_C^{-1}$, and its entries lie in $F_C+F_C\beta+F_C\beta^{-1}$, with $F_C:=K(s_C,\sigma_1(C))$ of degree $O(\ell)$ over
  $K$; (CT) is used only at points unramified over $\Q_5$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E_0[\ell]$ is free of rank one over $\cO_K/\ell$, and its $\cO_K$-stable lines correspond to the prime ideals above $\ell$, of
which there are $1+\chi_K(\ell)$; such a line is the kernel of an endomorphism of degree $\ell$, so $E_0/C\cong E_0$.  For every other
$C$, the multiplier ring of the corresponding lattice contains $\Z+\ell\cO_K$ and is not $\cO_K$, and $[\cO_K:\Z+\ell\cO_K]=\ell$ is prime,
as in the proof of Lemma~\ref{lem:11.2}(b).

(b) A non-loop $C$ is generated by the image of $\upsilon/\ell$ with $\upsilon$ a unit of $\cO_K/\ell$, since the non-zero non-units generate
loops.  By \cite[proof of Proposition~5.14, Primitive subgroups]{Bak26c}, an isomorphism $E_0/C\cong E_0/C'$ between two such quotients of
prime orders $\ell,\ell'$ forces $\ell=\ell'$ and $C'\in\mu_6C$.  The group $\mu_3$ acts freely on the non-loops, as a subgroup fixed by
$[\zeta_3]$ is $\cO_K$-stable; so the order $\ell$ gives at least $(\ell-1)/3$ classes.  By the bounds $\pi(Y)\ge Y/\log Y$ for $Y\ge599$ and
$\pi(Y)\le(Y/\log Y)(1+1.2762/\log Y)$ for $Y>1$ \cite[Theorem~6.9, (6.5)]{Dus10}, for every $X\ge599$ the interval
$(X/72,X]$ contains at least $X/(13\log X)$ primes, all greater than $8$, so prime to $10$, each giving at least $X/300$
classes; this gives (b), with $c_0=1/3900$, for every $X\ge599$.

(c) $\Gal(\Qbar/\Q)$ permutes the $\ell+1$ subgroups of order $\ell$, as $E_0$ is defined over $\Q$.

(d) The estimate of \cite[proof of Proposition~5.14, Heights]{Bak26c} uses only that $j(E)\in\Z$, that $\End(E)$ is a principal order,
and that the quotients of order $n$ have as $j$-invariants the roots of $\Phi_n(j(E),Y)$; it applies to $E_0$ and $n=\ell$, and since
$\sum_{d\mid\ell}1/d\le2$ it gives $\sum_{|C|=\ell}h(j(E_0/C))\le2C_1\ell\log(2\ell)$.  By (a) and the definition of the class polynomial \cite[Lecture~20, \S20.3]{Sut21}, the non-loop $j(E_0/C)$ are roots of the
ring class polynomial of $\Z+\ell\cO_K$, which is irreducible over $K$ \cite[Corollary~21.2]{Sut21}, so they are conjugate over $K$ and have equal
height.  There are at least $\ell-1$ of them, so each is at most $2C_1\ell\log(2\ell)/(\ell-1)\le4C_1\log(2\ell)$; the loops have $j=0$.

(e) By Lemma~\ref{lem:11.19} the curve $E_0/C$ lies in the disc and $a_C$ is unramified.  By Lemma~\ref{lem:11.18},
$M_C=T(a_C)^{-1}\Psi_C$, and by Proposition~\ref{prop:11.21}(a), $M_C$ is the matrix \eqref{eq:11.4} of $\gamma_C^*$, with
$\gamma_C=c+d\pi$ and $\det M_C=\ell$.  So $M_C^{-1}=\ell^{-1}\left(\begin{smallmatrix}\bar c&-d\alpha\\-\bar d\beta&c\end{smallmatrix}\right)$,
with $-d\alpha=dp/\beta$, and the entries of $\Psi_C$ lie in $K(s_C,\sigma_1(C))$, whose degree is $O(\ell)$ by (c), as $s_C^6=B'_C$.
\end{proof}

\begin{proposition}\label{prop:11.41}
Let $p=5$ and $q=2$.  There are a datum $(C_U,z,G_U,A_U,\mathcal D_U,Y_U)$ with $G_U=\SL_2\times\mathbf G_a$, so $b=4$, and for every $X$ a
sample, such that, under \textup{(Andr\'e)}, \textup{($\Delta$)}, \textup{(CT)} and \textup{(Velu)}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(H1)} and \textup{(H2)} hold, and \textup{(H3)} holds for the pure block and for the Kummer block;
\item the sample is $\{x_C: C\subset E_0$ of prime order $\ell\le X$, $\ell\nmid10\}$, with the parameter of $E_0/C$ chosen so that $x_C$
  lies in $\mathcal D_U'$; it is a union of full orbits of the Hecke operators $T_\ell$; and \textup{(H4)(a), (b), (c), (e)} hold for it,
  with $Z=\mathbf A^1$, $\alpha=\beta$ and $t=1$, for the $\SL_2$-part;
\item the $\mathbf G_a$-part of $Y_U(x_C)$ is $\log_5(u(x_C)/u(x_0))$, the $5$-adic logarithm of an algebraic number;
\item for every $n$ prime to $10$, the sum of the $\mathbf G_a$-parts over the orbit $\{x_C:|C|=n\}$ is $0$.
\end{enumerate}
So trace-form \textup{(H4)} holds with $t=1$, while $b=4>3=\dim\SL_2$: no statement that concludes $3t\ge b'$ with $b'>\dim G_0$ from
\textup{(H1)}--\textup{(H3)} and trace-form \textup{(H4)} holds.
\end{proposition}

\begin{proof}
(1) For lattices $\Lambda\subset\Lambda'$ in $\C$ with $[\Lambda':\Lambda]=q$ put $u(\Lambda,\Lambda'):=\Delta(\Lambda')/\Delta(\Lambda)$; it is
homogeneous of degree $0$, a function of the pair $(\C/\Lambda,\Lambda'/\Lambda)$, a modular unit on $X_0(q)$ over $\Q$ with no zeros or
poles away from the cusps, by ($\Delta$).  (2) For a prime $\ell\ne q$, $\Lambda\mapsto\prod_{L\supset\Lambda,[L:\Lambda]=\ell}\Delta(L)/\Delta(\Lambda)^{\ell+1}$
is of degree $0$, of level one, holomorphic and without zeros on the upper half-plane, so it is a constant $\kappa_\ell$ by ($\Delta$).  As
$L$ runs over the superlattices of $\Lambda$ of index $\ell$, $L+\Lambda'$ runs once over those of $\Lambda'$, because
$[L\cap\Lambda':\Lambda]$ divides $\gcd(\ell,q)=1$.  Hence $\prod_{|C|=\ell}u(E/C,(C_q+C)/C)=u(E,C_q)^{\ell+1}$, and the same argument with
the cyclic superlattices of order $n$ prime to $q$ gives the identity with exponent $\psi(n)$, their number.  (3) Let $C_U$ be the curve
$x^3+ax+1=0$, that is $\mathbf P^1$ with coordinate $x$ and $z:=a=-(x^3+1)/x$; a point is the curve $E_a$ with the point $(x,0)$ of order
$2$.  The map to the $a$-line has degree $3$ and is \'etale over $D$, with three sheets there indexed by the residue of $x$ among the cube
roots of $-1$, permuted simply transitively by $\mu_3$, $(x,a)\mapsto(\zeta x,\zeta^2a)$.  Put $x_0:=(-1,0)$, let $\mathcal D_U$ be its sheet,
$|x+1|<1$, on which $z$ is a bijection onto $D$ with analytic inverse.  V\'elu's formulas for $\{O,(x,0)\}$ give $t=3x^2+a$, $w=xt$,
$A'=a-5t$, $B'=1-7w$, and $u=(4A'^3+27B'^2)/(4a^3+27)\in\Q(x)$, the quotient of discriminants of (1), with $u(x_0)=-16$.  Let $A_U$ be the
Gauss--Manin matrix in the frame $(\omega_a,\omega_a')$ plus the $2\times2$ nilpotent block with entry $u'/u$, and $Y_U$ the pure solution
with value $1$ at $x_0$ together with $\log_5(u/u(x_0))$; on $\mathcal D_U$, $u/u(x_0)\in1+\mathfrak m$, and (H2) holds with $R_0=5^{-1/2}$,
$r_0=5^{-1}$.  (4) The monodromy of the pure part is Zariski dense in $\SL_2$, and that of the Kummer part is non-zero at some cusp, since
$u$ is not constant and has its zeros and poles at the cusps; $\SL_2$ is perfect and $\mathbf G_a$ abelian, so the Zariski closure is the
product, which is (H1).  (5) (H3) for the pure block is (Andr\'e).  For the Kummer block, the Kummer entry of the Taylor coefficients is
$(1/j)(u'/u)^{[j-1]}$; \cite[Lemma~4.3]{Bak26c} for the pure block with $u'/u$ added to the finite set of functions there, and
\cite[Proposition~4.4]{Bak26c} after enlarging the exceptional set by the zeros and poles of $u$, give (H3), the factor $1/j$ costing
$\log\operatorname{lcm}(1,\dots,s)=O(s)$.  (6) For $C$ cyclic of order $n$ prime to $10$ let $P_C$ be the image of $(-1,0)$ in $E_0/C$.  If
$E_0/C\not\cong E_0$, the pair $(E_0/C,P_C)$ is represented on $C_U$ by a $\mu_3$-orbit of three points, one on each sheet, and $x_C$ is the
one in $\mathcal D_U$; if $E_0/C\cong E_0$, an automorphism carries $P_C$ to $(-1,0)$ and $x_C:=x_0$.  These curves reduce to $\bar E_0$
(the proof of Lemma~\ref{lem:11.19}, or \cite[Lemma~5.13]{Bak26c}; for any order prime to $5$) and the points are unramified, so $|a(x_C)|\le5^{-1}$ and $x_C\in\mathcal D_U'$.  Coincident points, for
instance the loops, all at $x_0$, are merged, with their multiplicities as the weights $\rho_{\mathcal O,P}$.  (b) is then Lemma~\ref{lem:11.40}, the
level structure multiplying degrees by a bounded factor, and $h(a(x_C))$ being bounded by $c_3\log X$ through
$z=j/(j-1728)$ and $a^3=-27z/4$; by Lemma~\ref{lem:11.40}(e) the pure part of $Y_U(x_C)$ is a quotient of polynomials of
degree at most $2$ in $\beta$ with denominator $\beta$.  (7) $u(x_C)$ is the value at an algebraic point of a function defined over $\Q$,
and by (2) with $E=E_0$, $\sum_{|C|=n}\log_5(u(x_C)/u(x_0))=\log_5(u(x_0)^{\psi(n)})-\psi(n)\log_5u(x_0)=0$.
\end{proof}

\subsection{The syntomic Eisenstein class at a point of good reduction}
\label{sec:11.14}

From here on $p\ge5$ and $p\equiv2\pmod3$ again, and $N=7$.  Then $\bar X:=X(7)$ is smooth and proper over $\Zp$, its
cusps form a divisor finite \'etale over $\Zp$ because $p\nmid7$, and $Y$ is affine, being finite over the $j$-line.
We use the rigid syntomic cohomology with coefficients of \cite[Appendix~A]{BK10}, with the coefficient
\[
  \cM:=\Sym^{2n}\cH(2n+1),
\]
for which $F^0M=\mathrm{Fil}^{2n+1}\Sym^{2n}=0$ and $F^{-1}M$ is the line $\omega^{2n}$.  The following statements
are quoted from \cite{BK10}.

\smallskip\noindent\textbf{(BK-A)} \cite[Definitions~A.1, A.6, A.9, A.11, A.12, Remark~A.10(2), Proposition~A.13,
Corollary~A.14, Proposition~A.16]{BK10}.  A \emph{smooth pair} over $\cO_F$, $F$ finite unramified over $\Qp$, is a
smooth scheme of finite type with a smooth compactification whose boundary is a simple normal crossings divisor relative
to $\cO_F$.  An \emph{overconvergent Frobenius} on it is a morphism of its formal completion lifting the absolute
Frobenius of the special fibre, with an extension to a strict neighbourhood; no canonical choice is imposed, and on an
affine smooth pair a lift on the weak completion extends to one.  A \emph{syntomic datum} is a smooth pair with an
overconvergent Frobenius, and a morphism of syntomic data is a morphism of smooth pairs compatible with the Frobenius
lifts.  The syntomic complex of a datum is the cone of the map from the $F^0$-part of the logarithmic de Rham complex to
the rigid complex given by $1-\Phi$ (Definition~A.12); a pair $(\alpha,\xi)$ as below is the $1$-cocycle with de Rham
component $\xi$ and rigid component $\alpha$, and a morphism of syntomic data acts by pull-back on both components, the
complexes being \v Cech complexes of sheaves that pull back \cite[\S A.3, p.~37]{BK10}.  For
the point datum $\mathscr V=(\Spec\cO_F,\sigma)$, $H^1_{\rm syn}(\mathscr V,M)=\operatorname{Coker}(1-\Phi\colon
F^0M\to M)$.  For a syntomic datum $\mathscr X$ there is an exact sequence $0\to H^1_{\rm syn}(\mathscr V,
H^m_{\rm rig}(\mathscr X,M))\to H^{m+1}_{\rm syn}(\mathscr X,M)\to H^0_{\rm syn}(\mathscr V,H^{m+1}_{\rm rig}(\mathscr
X,M))\to0$.  If $\cM$ is an admissible filtered overconvergent $F$-isocrystal on $\mathscr X$ with $F^0M=0$, a class of
$H^1_{\rm syn}(\mathscr X,\cM)$ is given uniquely by a pair $(\alpha,\xi)$, with $\alpha$ an overconvergent section of
$M$, $\xi$ a section of $F^{-1}M\otimes\Omega^1$ with logarithmic poles along the boundary, $\nabla\alpha=(1-\Phi)\xi$
and $\nabla\xi=0$.

\smallskip\noindent\textbf{(Adm)} \cite[Lemma~2.4]{BK10}.  $\cM$ is admissible on the smooth pair $(Y,\bar X)$ and on
the ordinary locus.

\smallskip\noindent\textbf{(Res)} \cite[p.~12, Definition~A.2, (28) and (30)]{BK10}, \cite[Corollary~4.22]{Bes00}.  The restriction
map of rigid cohomology from $Y$ to the ordinary locus commutes with Frobenius and respects the filtration: it is induced by
the inclusion of the ordinary locus, which is a morphism of syntomic data for the Frobenius induced on the ordinary locus \cite[p.~12]{BK10}, and the Frobenius of
rigid cohomology does not depend on the lift, so the same holds for the canonical lift; the Frobenius of rigid
cohomology is induced from that of $M_{\rm rig}$, hence natural for such morphisms, and the filtration is induced from the
Hodge filtration of the logarithmic de Rham complex, which pull-back of forms preserves \cite[pp.~32--33]{BK10}; for constant
coefficients the statement about Frobenius is \cite[Corollary~4.22]{Bes00}.  In terms of pairs: by \cite[Definition~A.12]{BK10} the restriction is
induced on the syntomic complex, the cone of $(1-\varphi)\circ\theta$, by restriction of sections on both components, which commutes
with $\theta$, with the Frobenius lift induced on the ordinary locus and with the Hodge filtration; so a class with pair $(\alpha',\xi)$
for a lift $\varphi'$ restricts to the class with pair $(\alpha'|,\xi|)$ for the restricted lift, and on the ordinary locus the pair is
unique by \cite[Proposition~A.16 and Lemma~4.2]{BK10} and (Adm).

\smallskip\noindent\textbf{(Lift)} Let $A$ be a smooth $\Zp$-algebra and $A^\dagger$ its weak completion.  For an
ideal $I\subset pA^\dagger$, every $\Zp$-algebra homomorphism $A^\dagger\to A^\dagger/I$ lifts to an endomorphism of
$A^\dagger$.  For $I=pA^\dagger$, that is, for lifting a morphism of the special fibres, this is
\cite[(2.4.4)(ii), p.~37]{vdP86}; in general it is \cite[(2.4.2), p.~37]{vdP86}, applied with $A:=B:=A^\dagger$ and the quotient map $A^\dagger\to A^\dagger/I$
(weakly complete finitely generated algebras \cite[p.~35]{vdP86}), given a lift on the $p$-adic completions.  That lift exists.
Let $\hat A$ be the $p$-adic completion of $A$, which is that of $A^\dagger$, and $J:=I\hat A$, a closed ideal, $\hat A$ being noetherian.
As $A^\dagger$ is noetherian and $I$ finitely generated, and $\hat A$ is flat over $A^\dagger$, the $p$-adic completion of $A^\dagger/I$
is $\hat A/J$, so the given map completes to $\hat f\colon\hat A\to\hat A/J$.  The kernels of the maps $\hat A/p^{m+1}J\to\hat A/p^mJ$,
$m\ge0$, have square zero, since $(p^mJ)^2\subset p^{2m}J^2\subset p^{m+1}J$ ($J\subset p\hat A$); as $A$ is smooth over $\Zp$, hence
formally smooth \cite[Tag~00TN]{Stacks}, the map $A\to\hat A/J$ lifts step by step to compatible maps $A\to\hat A/p^mJ$.  Each $p^mJ$
is closed and contained in $p^{m+1}\hat A$, so representatives $b_m$ of a compatible family satisfy $b_{m+1}-b_m\in p^mJ$ and
converge $p$-adically to some $b$ with $b\equiv b_m$ modulo $p^mJ$; that is, $\varprojlim_m\hat A/p^mJ=\hat A$.  So the lifts give a
map $A\to\hat A$, which extends by $p$-adic continuity to $\hat u\colon\hat A\to\hat A$, and $\hat u$ lifts $\hat f$, both sides being
continuous and equal on the dense image of $A$, and $\hat A/J$ being separated.  For a Frobenius lift see also
\cite[Theorem~A-1]{Col85}.

\smallskip\noindent\textbf{(FS)} For an overconvergent Frobenius $\varphi'$ on an open $V$ and a point $z$ of good
reduction, the Frobenius structure of $\Sym^{2n}\cH$ is $\Fr'_z=\Sym^{2n}(x_z^{-1}\circ\bar F^*\circ x_{\varphi'(z)})
\colon\Sym^{2n}H^1_{\dR}(E_{\varphi'(z)})\to\Sym^{2n}H^1_{\dR}(E_z)$, with $\bar F$ the relative Frobenius of the
reduction of $E_z$ and $x$ the Berthelot--Ogus isomorphisms \textup{(FS-1)}; and for two overconvergent lifts
$\varphi_1,\varphi_2$ on a strict neighbourhood of $]Y^{\rm ord}[$ and an algebraic section $\xi$ of $\Sym^{2n}\cH\otimes\Omega^1$ with
logarithmic poles at the cusps, the section
$z\mapsto\Fr_{1,z}\bigl(\int_{\varphi_1(z)}^{\varphi_2(z)}\xi\bigr)$, the integral taken in the horizontal frame of the
residue disc containing both points, is overconvergent on $Y^{\rm ord}$ \textup{(FS-2)}.  We put
$(\Phi's)(z):=p^{-(2n+1)}\Fr'_z(s(\varphi'(z)))$.  Of these, (FS-1) holds: the Frobenius structure of $\cH$ is that of the
$F$-crystal of the universal curve \cite[Remark~(2.9)]{BO83}, \cite[(1.3), (1.4) and \S7]{Kat73},
\cite[Definition~A.2(3)]{BK10}; at a point $w$ with values in $W(k)$ and $\varphi'\circ w=w\circ\sigma$ it is the crystalline Frobenius of the
fibre read through $x$ \cite[(2.9)]{BO83}, and at a general point, and for any other lift, it is obtained from that case by the compatibility of
the Frobenius structures with transport \cite[(1.3.1)]{Kat73} and (CT).  (FS-2) is Proposition~\ref{prop:11.42} below.

\begin{proposition}\label{prop:11.42}
Let $\varphi_1,\varphi_2$ be overconvergent Frobenius lifts defined on a strict neighbourhood of $]Y^{\rm ord}[$ in $\bar X^{\rm an}$,
and $\xi$ an algebraic section of $\Sym^{2n}\cH\otimes\Omega^1$ with logarithmic poles at the cusps.  Then there are a strict
neighbourhood $\mathcal U$ of $]Y^{\rm ord}[$ and a rigid analytic section $I$ of $\varphi_1^*\Sym^{2n}\cH$ on $\mathcal U$ such that, at
every point $z\in\mathcal U$ of good reduction, $I(z)=\int_{\varphi_1(z)}^{\varphi_2(z)}\xi$, the integral taken in the horizontal frame of
the residue disc containing both points and read in the fibre at $\varphi_1(z)$.  Hence $z\mapsto\Fr_{1,z}(I(z))$ is overconvergent on
$Y^{\rm ord}$, and \textup{(FS-2)} holds.
\end{proposition}

We use the following standard facts.  \textbf{(KO-int)}: $\Sym^{2n}$ of the relative de Rham $H^1$ of the universal curve has an
integral model on $\bar X$, a locally free $\cO_{\bar X}$-module $M_\Z$ with a connection $\nabla\colon M_\Z\to M_\Z\otimes\Omega^1_{\bar
X/\Zp}(\log\text{cusps})$: away from the cusps this is the Gauss--Manin connection of the universal curve over the
smooth $\Zp$-scheme $Y$ \cite[(A1.3.17)]{Kat73a}, and at a cusp $M_\Z$ is spanned by $\Sym^{2n}$ of
$\omega_{\rm can},\eta_{\rm can}$, where the connection matrix of the Tate curve is integral over $\Z[1/6]$
\cite[Corollary~A1.4.5 and Remark~1, p.~171]{Kat73a}; near $a=0$ this is visible in
Proposition~\ref{prop:11.7}(a), whose denominators $4a^3+27$ and $2$ are units for $p\ge5$.  \textbf{(Fr)}: the Frobenius
structure for an overconvergent Frobenius $\varphi_1$ is an overconvergent horizontal isomorphism $\Fr_1\colon\varphi_1^*\Sym^{2n}\cH\to
\Sym^{2n}\cH$ on a strict neighbourhood \cite[Definition~A.2(3) and the text after Definition~A.11]{BK10}.  \textbf{(RA)}: elementary
rigid geometry \cite[\S\S6.1, 7.2, 9.1]{BGR84}: (RA1) for a decreasing family of rational subdomains $\mathcal U_\lambda$ of an affinoid,
$\lambda\downarrow1$, whose intersection is an affinoid $T$, and $h$ analytic on one of them, $\sup_{\mathcal U_\lambda}|h|\to\sup_T|h|$;
(RA2) an overconvergent Frobenius lift maps $\mathcal U_\lambda$ into $\mathcal U_{\mu(\lambda)}$ with $\mu(\lambda)\to1$, which for
$\varphi_{\rm can}$ is the statement $\varphi(W_r)\subset W_{pr}$ of (Can); (RA3) overconvergent sections glue over a finite Zariski
cover, and analytic sections on a connected smooth rigid curve that agree on a nonempty admissible open agree (a connected smooth
affinoid algebra is a domain, and restriction to a nonempty affinoid subdomain is flat, hence injective; connectedness then
propagates the vanishing); (RA4) on an affine
chart $\Spec A_i\subset\bar X$ with an \'etale coordinate $t_i$, $t_i-t_i(x)$ is a coordinate of the residue disc $]x[$ for every closed
point $x$ of the chart, identifying $]x[$ with an open unit disc.

\begin{proof}
\emph{Step 1: charts.}  Cover $\bar X$ by finitely many affine opens $\bar X_i=\Spec A_i$ with \'etale coordinates $t_i$ such that
$M_\Z|\bar X_i$ is free, and such that $t_i=q_i$ is a local equation of the cusp divisor in the charts that meet the cusps.  Absolute
Frobenius is the identity on underlying spaces, so each $\varphi_j$ maps $]\bar X_{i,\F_p}[\,\cap\,]Y^{\rm ord}[$ into itself, and
$\varphi_1(z)$, $\varphi_2(z)$ lie in the residue disc of the closed point under $z$.  The same holds at the points of the supersingular
annuli: $C_0(z)$ reduces to the kernel of Frobenius, so $z/C_0(z)$ reduces to the Frobenius twist of the geometric point under $z$,
which lies over the same closed point of $\bar X_{\F_p}$.  By (RA3) it is enough to work on one chart.  Write $t=t_i$, $\partial=d/dt$,
$\xi=\theta\,dt$ and $\nabla_\partial=\partial+\Gamma$ in a basis of $M_\Z$.

\emph{Step 2: the two points are $p$-close.}  Put $\delta:=(\varphi_2^*t-\varphi_1^*t)/p$.  Both lifts reduce to the absolute
Frobenius modulo $p$ on integral overconvergent functions (for an overconvergent Frobenius in the sense of (BK-A), such as $\varphi'$ of Lemma~\ref{lem:11.46}, by
definition; for $\varphi_{\rm can}$, the Deligne--Tate lift, by (Can) and \cite[Theorem~3.10.7]{Kat73a}; near a cusp $\varphi_{\rm can}^*q=q^p$).  So $\delta$ is an integral
overconvergent function, $|\delta|\le1$ on $]Y^{\rm ord}\cap\bar X_i[$, and by (RA1) $c_1(\lambda):=\sup_{\mathcal U_\lambda}|\delta|\to
c_1\le1$.

\emph{Step 3: the series.}  Put $\theta_j:=\nabla_\partial^j\theta$, algebraic sections of $M_\Z\otimes A_i[1/p]$, and
\[
  I:=\sum_{k\ge1}\frac{(\varphi_2^*t-\varphi_1^*t)^k}{k!}\,\varphi_1^*\theta_{k-1}=\sum_{k\ge1}\frac{p^k\delta^k}{k!}\,\varphi_1^*\theta_{k-1}.
\]

\emph{Step 4: uniform convergence.}  (a) $|p^k/k!|\le|p|^{k(p-2)/(p-1)}$, because $v_p(k!)<k/(p-1)$ (Legendre).  (b) On
$\mathcal U_\lambda\cap\,]\bar X_{i,\F_p}[$, an affinoid (a rational subdomain $\{|\tilde H|\ge\lambda^{-1}\}$, or $\{|q|\ge\lambda^{-1}\}$
in a cusp chart, $\tilde H$ a lift of the Hasse invariant), integral elements of $A_i$ have norm $\le1$.  Away from the cusps,
$\partial$ is an integral derivation of $A_i$ ($t$ is \'etale) and $\Gamma$ is integral by (KO-int), so $p^N\theta_j$ is integral for
one $N$ and all $j$, and $\sup|\theta_j|\le p^N$, the supersingular annuli included.  In a cusp chart $\nabla_{q\partial_q}$ is integral
(logarithmic poles) and, by induction from $\nabla_\partial(q^{-i}s)=q^{-i-1}(\nabla_{q\partial_q}-i)s$, one has
$\nabla_\partial^j=q^{-j}\prod_{i=0}^{j-1}(\nabla_{q\partial_q}-i)$; so $\sup|\theta_j|\le p^N\lambda^{j+1}$ on the annulus
$\{\lambda^{-1}\le|q|<1\}$.  (c) By (RA2), $\sup_{\mathcal U_\lambda}|\varphi_1^*\theta_j|\le\sup_{\mathcal U_{\mu(\lambda)}}|\theta_j|\le
p^Nc_2(\lambda)^{j+1}$ with $c_2(\lambda)\to1$.  So the $k$-th term has sup norm at most
$p^N\bigl(|p|^{(p-2)/(p-1)}c_1(\lambda)c_2(\lambda)\bigr)^kc_2(\lambda)$, and $|p|^{(p-2)/(p-1)}<1$.  For $\lambda$ close to $1$ the
series converges uniformly on $\mathcal U:=\mathcal U_\lambda$, and $I$ is a rigid analytic section of $\varphi_1^*\Sym^{2n}\cH$ there.

\emph{Step 5: agreement with the frame integral.}  Let $z\in\mathcal U$ have good reduction, $U'$ the residue disc of $\varphi_1(z)$
and $\varphi_2(z)$, and $(h_l)$ a horizontal frame on $U'$, by (Cl)(b).  Write $\xi=\sum_l\xi_l(t)\,h_l\,dt$ with $\xi_l$ analytic on
$U'$, which is an open unit disc in $t$ by (RA4), and let $G_l$ be primitives of $\xi_l$ on $U'$.  Put $w_1:=\varphi_1(z)$ and
$t_m:=t(\varphi_m(z))$.  The frame integral read at $w_1$ is $\sum_l(G_l(t_2)-G_l(t_1))\,h_l(w_1)$.  Since
$\nabla_\partial^{k-1}(\sum_l\xi_lh_l)=\sum_l\xi_l^{(k-1)}h_l$, the series of Step~3 at $z$ is
$\sum_l\bigl[\sum_{k\ge1}(t_2-t_1)^kG_l^{(k)}(t_1)/k!\bigr]h_l(w_1)=\sum_l(G_l(t_2)-G_l(t_1))\,h_l(w_1)$, the Taylor expansion of
$G_l$ on the open unit disc $U'$, as $|t_2-t_1|<1$, both points lying in $U'$.  So $I(z)$ is the frame integral.

\emph{Step 6: conclusion.}  $\Fr_1$ is an overconvergent horizontal morphism by (Fr), so $\Fr_1(I)$ is analytic on $\mathcal U$.  On the
overlap of two charts the local $I$'s agree at the points of good reduction by Step~5, hence on every connected component of the overlap
that meets such points, by (RA3); every connected component of the overlap of two cusp-chart tubes meets them, because
$\{\lambda^{-1}\le|q|\le1\}$ is a connected annulus that contains $|q|=1$.  So the local sections glue.
\end{proof}

By (FS-1) and the two halves of (CT), for two lifts $\varphi_1,\varphi_2$ and $z$ in both domains,
$\Fr_{2,z}\circ P_{\varphi_1(z)\to\varphi_2(z)}=\Fr_{1,z}$, where $P$ is parallel transport in the residue disc that
contains $\varphi_1(z)$ and $\varphi_2(z)$ \cite[(1.3.1)]{Kat73}; and for the canonical lift $\Fr_{{\rm can},z}=
\lambda_{C_0(z)}^*$, the $\Fr$ of (Can) \cite[(A2.0) and A2.2]{Kat73a}.

\emph{The point.}  Let $y\in Y(W)$, with $W=W(\F_q)$ the Witt vectors of the residue field of its closed point $\tilde x$,
$\sigma$ the Frobenius of $W$, and $D_y:=\Sym^{2n}H^1_{\dR}(E_y/W[1/p])$.  For $d\in D_y$, $\sigma_*d$ is its conjugate
in the fibre at $y^\sigma:=y\circ\sigma$.

\begin{lemma}\label{lem:11.43}
Assume \textup{(H0)}.  An overconvergent horizontal section of $\Sym^{2n}\cH$ on $Y$, $n\ge1$, is
zero.
\end{lemma}

\begin{proof}
It restricts to an overconvergent horizontal section on $Y^{\rm ord}$, which is zero by (H0).  On each supersingular
residue disc its coordinates in the horizontal frame are constant by (Cl)(b), (d), and they vanish on the annulus at
the edge; so it is zero there too.
\end{proof}

\begin{lemma}\label{lem:11.44}
Assume \textup{(BK-A)}, \textup{(Adm)}, \textup{(H0)} and \textup{(Res)}.  Let $\varphi'$ be an
overconvergent Frobenius on $\mathscr Y:=(Y,\bar X)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A class of $H^1_{\rm syn}((\mathscr Y,\varphi'),\cM)$ is uniquely a pair $(\alpha',\xi')$: $\xi'$ a section of
  $\omega^{2n}\otimes\Omega^1$ with at most logarithmic poles at the cusps, $\alpha'$ an overconvergent section of
  $\Sym^{2n}\cH$ on $Y$, and $\nabla\alpha'=(1-\Phi')\xi'$; and $\alpha'$ is determined by $\xi'$ and $\varphi'$.
\item $H^1_{\rm syn}((\mathscr Y,\varphi'),\cM)\cong H^0_{\rm syn}(\mathscr V,H^1_{\rm rig}(\mathscr Y,\cM))$, and the
  right side does not involve $\varphi'$.  So the groups for different lifts are canonically identified, and under the
  identification two classes correspond exactly when they have the same de Rham part.  For a class $c$ we write
  $c_{\varphi'}$ for the class in the datum $(\mathscr Y,\varphi')$ that corresponds to it; its pair is
  $(\alpha',\xi)$, $\xi$ the de Rham part of $c$.
\item The same holds on the ordinary locus with the canonical lift, and $c$ determines there, through the restriction
  map of rigid cohomology, a class whose pair is $(\alpha,\xi)$, where \textup{(Col$'$)} holds for $\xi$ with $\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is (BK-A) for the datum $(\mathscr Y,\varphi')$, with (Adm); uniqueness of $\alpha'$ is Lemma~\ref{lem:11.43}.
(b) is the exact sequence of (BK-A) with $m=0$ and Lemma~\ref{lem:11.43}: the right side is made of the rigid
cohomology of $Y$ with its intrinsic Frobenius and filtration, and the map to it sends $(\alpha',\xi')$ to the class of
$\xi'$, which determines $\xi'$ by (a).  (c) On the ordinary locus admissibility is (Adm) and the vanishing of
horizontal sections is (H0); by (Res) the image of $c$ is a $\Phi$-fixed class in $F^0$, so it is a class there, and
its pair satisfies $\nabla\alpha=(1-\Phi)\xi$.
\end{proof}

\begin{lemma}\label{lem:11.45}
Assume \textup{(BK-A)} and \textup{(FS)}.  Let $\varphi'$ be an overconvergent Frobenius on $\mathscr Y$ with
$\varphi'\circ y=y\circ\sigma$, and put $\Phi_y:=\Phi'_y\circ\sigma_*$ on $D_y$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(\Spec W,\sigma)$ is a syntomic datum, and $y$ is a morphism of syntomic data to $(\mathscr Y,\varphi')$.
\item For a class with pair $(\alpha',\xi')$, $y^*$ of it is the class of $\alpha'(y)$ in
  $H^1_{\rm syn}((\Spec W,\sigma),D_y(2n+1))=\operatorname{Coker}(1-\Phi_y\colon F^0D_y\to D_y)=D_y$.
\item $\Phi_y$ is $p^{-(2n+1)}$ times the $\sigma$-semilinear crystalline Frobenius of $\Sym^{2n}H^1_\cris(\bar E_y/W)
  [1/p]$, and $1-\Phi_y$ is bijective on $D_y$.
\end{enumerate}
\end{lemma}

We identify $H^1_{\rm syn}((\Spec W,\sigma),D_y(2n+1))$ with $D_y$ by $[d]\mapsto(1-\Phi_y)^{-1}d$, and call this the
\emph{Coleman normalization}; it is the normalization of Besser's syntomic regulator at a point
\cite[Proposition~8.6(3) and Remark~8.7.3]{Bes00}.

\begin{proof}
(a) $\Spec W$ is finite \'etale over $\Zp$, so it is a smooth pair with empty boundary, and $\sigma$ is its Frobenius;
$y$ is a morphism of smooth pairs compatible with the lifts.  (b) By (BK-A) (Definition~A.12), $y^*$ acts on the cocycle
$(\alpha',\xi')$ by pull-back on both components, giving $(\alpha'(y),0)$, since $\Spec W$ has no $1$-forms; the formula
for the point datum, with $W[1/p]$ as the base field, gives the class of $\alpha'(y)$ in the cokernel, and $F^0D_y=0$.
(c) The first statement is (FS-1) at $y$, since $\varphi'(y)=y^\sigma$.  If $\mathrm F$ is the crystalline Frobenius of
$H^1_\cris(\bar E_y/W)$, then $\mathrm F^{-1}=p^{-1}\mathrm V$ with $\mathrm V$ integral, so
$\Phi_y^{-1}=p\cdot\Sym^{2n}(\mathrm V)$ maps the lattice $\Sym^{2n}H^1_\cris(\bar E_y/W)$ into $p$ times itself; hence
$1-\Phi_y^{-1}$ is invertible, and so is $1-\Phi_y=-\Phi_y(1-\Phi_y^{-1})$.
\end{proof}

\begin{lemma}\label{lem:11.46}
Assume \textup{(Lift)} and \textup{(BK-A)}.  Let $A:=\cO(Y)$ and $y\in Y(W)$ as above.  There is a Frobenius lift $\varphi'$ on $A^\dagger$
with $y^*\circ\varphi'=\sigma\circ y^*$; it is an overconvergent Frobenius on $\mathscr Y$.
\end{lemma}

\begin{proof}
(1) $y^*\colon A^\dagger\to W$ is onto: its image is a $\Zp$-subalgebra of the finite $\Zp$-module $W$ that maps onto
$W/p=\F_q$, so it is $W$ by Nakayama's lemma.  (2) Put $B:=(A^\dagger/p)\times_{\F_q}W$, the pairs $(\bar a,w)$ with
$\bar a(\tilde x)=w\bmod p$.  The map $\pi_B\colon A^\dagger\to B$, $b\mapsto(b\bmod p,y^*b)$, is onto: given $(\bar a,w)$,
lift $\bar a$ to $b_0$; then $w-y^*b_0=pw'$, and by (1) there is $b_2$ with $y^*b_2=w'$, so $b_0+pb_2$ maps to
$(\bar a,w)$.  Its kernel is $p\ker(y^*)$, because $W$ is torsion-free, and it lies in $pA^\dagger$.  (3) The map
$\psi_0\colon A^\dagger\to B$, $a\mapsto((a\bmod p)^p,\sigma(y^*a))$, is a ring homomorphism, since the value of
$(a\bmod p)^p$ at $\tilde x$ is the $p$-th power of $a(\tilde x)$, which is $\sigma(y^*a)\bmod p$.  (4) By (Lift),
$\psi_0$ lifts along $\pi_B$ to an endomorphism $\varphi'$ of $A^\dagger$.  Its first component says that $\varphi'$
lifts Frobenius, and its second that $y^*\circ\varphi'=\sigma\circ y^*$.  By (BK-A) it extends to a strict
neighbourhood.
\end{proof}

\begin{lemma}\label{lem:11.47}
Assume \textup{(Can)}, \textup{(CT)}, \textup{(H0)}, \textup{(FS)}, \textup{(Lift)}, \textup{(BK-A)},
\textup{(Adm)} and \textup{(Res)}.  Let $c$ be a class of $H^1_{\rm syn}$ on $(Y,\bar X)$ with coefficients $\cM$ and
de Rham part $\xi$; let $(\alpha,\xi)$ be its pair on the ordinary locus for the canonical lift
\textup{(}Lemma~\textup{\ref{lem:11.44}(c))}, and let $F$ be the Frobenius-equivariant primitive of $\xi$
\textup{(}Lemma~\textup{\ref{lem:11.9})}.  Let $y\in Y(W)$ be a point of good reduction, supersingular or not.  Then
for every overconvergent Frobenius $\varphi'$ on $\mathscr Y$ with $\varphi'\circ y=y\circ\sigma$, which exists by
Lemma~\textup{\ref{lem:11.46}},
\[
  y^*(c_{\varphi'})=F(y)\quad\text{in }D_y,\ \text{in the Coleman normalization}.
\]
In particular the left side does not depend on $\varphi'$.
\end{lemma}

\begin{proof}
\emph{Step 1.}  By Lemma~\ref{lem:11.44}(a), (b), $c_{\varphi'}$ is the pair $(\alpha',\xi)$, with $\alpha'$
overconvergent on $Y$ and $\nabla\alpha'=(1-\Phi')\xi$.  By Lemma~\ref{lem:11.45}, in the Coleman normalization,
\begin{equation}\label{eq:11.5}
  y^*(c_{\varphi'})=(1-\Phi_y)^{-1}\alpha'(y).
\end{equation}

\emph{Step 2: the primitive for $\varphi'$.}  Let $U_i$, $i\in\Z/m$, be the residue discs of the tube $]\tilde x[$, with
$q=p^m$.  The lift $\varphi'$ is defined on each $U_i$ and maps $U_i$ into $U_{i+1}$.  Steps~1, 3, 4 and 5 of the
proof of Lemma~\ref{lem:11.9} apply to $(\varphi',\Phi',\alpha')$ on this cycle, with $A_i:=U_i$: $\Phi'$ induces
linear maps $\Phi'_i\colon H(U_{i+1})\to H(U_i)$; by (FS-1) and (CT), $\Phi'_i$ is $p^{-(2n+1)}\Sym^{2n}(\bar F_i^*)$,
so the full turn has eigenvalues of complex absolute value $p^{-(n+1)m}$, none equal to $1$ (Lemma~\ref{lem:11.1}); hence there is exactly one
family $F'=(F'_i)$ of analytic primitives of $\xi$ on the $U_i$ with $F'-\Phi'(F')=\alpha'$ on $]\tilde x[$.  By
uniqueness, $F'$ commutes with the continuous automorphisms of $\Cp$ over $\Qp$; so $F'(y)\in D_y$ and
$F'(y^\sigma)=\sigma_*F'(y)$.  At $y$, using $\varphi'(y)=y^\sigma$,
\[
  \alpha'(y)=F'(y)-\Phi'_y\bigl(F'(\varphi'(y))\bigr)=F'(y)-\Phi'_y(\sigma_*F'(y))=(1-\Phi_y)\,F'(y),
\]
so by \eqref{eq:11.5}, $y^*(c_{\varphi'})=F'(y)$.  No unipotence of the coefficients is used: the constants of
integration are fixed by the fact that no eigenvalue of the full turn is $1$.

\emph{Step 3: $F'=F$ on $]\tilde x[$.}  $F$ and $F'$ are analytic primitives of $\xi$ on each $U_i$
(Lemma~\ref{lem:11.9}(a), (b)).  Put $d_i:=F-F'\in H(U_i)$; then $F-\Phi'(F)-\alpha'=d_i-\Phi'_i(d_{i+1})$ on $U_i$.
If the left side vanishes on $]\tilde x[$, then $d_0=\Phi'_0\cdots\Phi'_{m-1}d_0$, so $d=0$ by Step~2.  It remains to
show
\begin{equation}\label{eq:11.6}
  F-\Phi'(F)=\alpha'\quad\text{on }]\tilde x[.
\end{equation}
For a non-cuspidal residue disc $U$ put $b_U:=F-\Phi'(F)-\alpha'$; it is analytic on $U$ and horizontal, since
$\nabla b_U=\xi-\Phi'(\xi)-(1-\Phi')\xi=0$.  On a strict neighbourhood of $]Y^{\rm ord}[$ both $\varphi_{\rm can}$ and
$\varphi'$ are defined, and $\varphi_{\rm can}(z)$, $\varphi'(z)$ lie in one residue disc, since both reduce to
Frobenius.  Put $g(z):=p^{-(2n+1)}\Fr_{{\rm can},z}\bigl(\int_{\varphi_{\rm can}(z)}^{\varphi'(z)}\xi\bigr)$, which is
overconvergent on $Y^{\rm ord}$ by Proposition~\ref{prop:11.42}, $\xi$ being algebraic \cite[Proposition~A.16]{BK10}.  As $F$ is analytic on the disc containing both points,
$F(\varphi'(z))=P_{\varphi_{\rm can}(z)\to\varphi'(z)}\bigl(F(\varphi_{\rm can}(z))+\int_{\varphi_{\rm can}(z)}^{\varphi'(z)}
\xi\bigr)$, and the consequence of (FS-1) stated above gives $(\Phi'F)(z)=(\Phi_{\rm can}F)(z)+g(z)$.  Differentiating,
$\nabla g=\Phi'(\xi)-\Phi_{\rm can}(\xi)$.  Put $b^{\rm rig}:=\alpha-g-\alpha'$, an overconvergent section on
$Y^{\rm ord}$; then $\nabla b^{\rm rig}=(1-\Phi_{\rm can})\xi-(\Phi'-\Phi_{\rm can})\xi-(1-\Phi')\xi=0$, so
$b^{\rm rig}=0$ by (H0).  At every non-cuspidal point of $W_{r_1}$ in that neighbourhood, Lemma~\ref{lem:11.9}(a)
gives $F-\Phi_{\rm can}(F)=\alpha$, hence $b_U=\alpha-g-\alpha'=b^{\rm rig}=0$ there.  If $\tilde x$ is ordinary, every
$U_i$ lies in $W_{r_1}$ and \eqref{eq:11.6} follows.  If $\tilde x$ is supersingular, $b_{U_i}$ vanishes on the
annulus $U_i\cap W_{r_1}$ and has constant coordinates in the horizontal frame of $U_i$, so $b_{U_i}=0$.

\emph{Step 4.}  By Steps~2 and 3, $y^*(c_{\varphi'})=F'(y)=F(y)$.
\end{proof}

\subsection{The constant \texorpdfstring{$c_6$}{c6} as a rational multiple of \texorpdfstring{$\zeta_p(3)$}{zeta\_p(3)}}
\label{sec:11.15}

Keep $N=7$ and $p\ge5$, $p\equiv2\pmod3$.  Let $Z_p(3):=L_p(3,\omega_{\rm T}^{-2})$, where $L_p$ is the
Kubota--Leopoldt $p$-adic $L$-function normalized as in \cite[Theorem~5.11]{Was97} and $\omega_{\rm T}$ is the
Teichm\"uller character, and let $\zeta_p(3):=(1-p^{-3})^{-1}Z_p(3)$, Coleman's $p$-adic zeta value
\cite[p.~23]{BBdJR09}.  Put $\nu:=\omega_0\omega_0'/\varepsilon$, which does not depend on the scaling of $\omega_0$.

For a function $\psi$ on $(\Z/N)^2$ supported on the non-zero elements, let $\mathrm{Eis}^{2n+2}_{\rm mot}(\psi)$ be the
motivic Eisenstein class on $Y(N)$ with coefficients $\Sym^{2n}\cH(2n+1)$, and $r^{\rm BK}_{\rm syn}$ the syntomic regulator to
the syntomic cohomology of $(Y,\bar X)$ with coefficients $\cM$, as in \cite[\S\S2--3, Definition~2.1]{BK10}.  We use:

\smallskip\noindent\textbf{(R1)} \cite[Proposition~3.8, with (6) and Definition~3.4]{BK10}.  The de Rham part of
$r^{\rm BK}_{\rm syn}(\mathrm{Eis}^{2n+2}_{\rm mot}(\psi))$ is $\mathrm{Eis}^{2n+2}_{\dR}(\psi)=\frac2{N^{2n+1}(2n)!}\,
E_{2n+2,0,\psi}\,\frac{dq}q\wedge dz_1\wedge\dots\wedge dz_{2n}$, where, on each component, $E_{2n+2,0,\psi}$ is a fixed
nonzero rational multiple, up to a power of $2\pi i$ independent of $\psi$, of
$\sum_{(m,l)\ne(0,0)}\hat\psi(m,l)\,(m+lu)^{-(2n+2)}$, $u$ in the upper half-plane, with $\hat\psi$ the symplectic Fourier transform normalized
by $1/N$.

\smallskip\noindent\textbf{(Syn)} \cite[Theorem~7.5, Definition~6.1 with Corollary~4.22, Proposition~6.3]{Bes00}.
Besser's syntomic Chern classes on smooth $\Zp$-schemes are functorial; they are defined with the canonical Frobenius of
rigid cohomology and involve no Frobenius lift; and their de Rham parts are the de Rham Chern classes.  In this section $r_{\rm syn}$ and $r_D$ denote, at every twist,
the regulators induced by the Chern character, that is, the Chern-character components on the Adams eigenspaces
\cite[Definition~7.6]{Bes00}, and $r_{\dR}$ denotes the de Rham part of either; this is the normalization of (R4) and (N)
\cite[p.~7]{BBdJR09} and of (D1-corr) \cite[4.2]{Jan88}.  Let $\lambda\in\Q^\times$ be defined by
$r_{\dR}(c_{\rm mot})=\lambda\,r^{\rm BK}_{\dR}(c_{\rm mot})$, where $c_{\rm mot}$ is the class of twist $5$ of
Proposition~\ref{prop:11.58} and $r^{\rm BK}$ is the regulator of \cite{BK10} used in (R1) and (BK-dR); it exists by
Lemma~\ref{lem:11.57} below.
Lemma~\ref{lem:11.56} is stated in the normalization of \cite{BK10}; in Proposition~\ref{prop:11.58} and
Theorem~\ref{thm:11.64} the factor $\lambda$ is written out, and it cancels in Theorem~\ref{thm:11.66}.

\smallskip\noindent\textbf{(R4)} \cite[Proposition~4.17 and Remark~4.16]{BBdJR09}, \cite[Theorem~1.12]{BdJ03}.  For
$x\in K_5(K)\otimes\Q=K_5(\Q)\otimes\Q$, the syntomic regulator of $x$, induced by the Chern character as in (Syn), is $e(x)\,\zeta_p(3)$
with $e(x)\in\Q$ independent of $p$; $e(x)$ is the constant for which the complex regulator of $x$ is $e(x)\,\zeta(3)$
in the corresponding normalization.

\smallskip\noindent\textbf{(R1-nat)} \cite[Definition~1.1, pp.~4--5, and p.~5]{BK10}.  For the indicator function $\psi_0$
of $(\Z/N)^2\smallsetminus\{0\}$, the class $\mathrm{Eis}_{\rm mot}(\psi_0)$ is invariant under $\GL_2(\Z/N)$.  Indeed: (1) $\gamma$ acts on the modular curve by
$(E,\alpha)\mapsto(E,\alpha\circ\gamma)$ \cite[p.~4]{BK10}; by the universal property, the pull-back of the universal curve $\mathcal E$
along $\gamma$ is the universal curve with level structure $\alpha\circ\gamma$, so $\gamma$ is covered by a cartesian square with an
isomorphism $\tilde\gamma\colon\mathcal E\to\mathcal E$ over $\gamma$, and by $\tilde\gamma^k$ on $\mathcal E^k$.  (2) For a section $t$ of
$\mathcal E$, $\gamma^\sharp t:=\tilde\gamma^{-1}\circ t\circ\gamma$ is again a section, of exact order $N$ if $t$ is non-zero $N$-torsion,
and $t\mapsto\gamma^\sharp t$ is a bijection of $\mathcal E[N]\smallsetminus\{0\}$, with inverse given by $\gamma^{-1}$.  (3)
$\mathrm{pol}_{\rm mot}$ is compatible with base change \cite[p.~5]{BK10} (for the base-change compatibility of the polylogarithm see
also \cite[Theorem~5.2.1(2) and \S6.3]{HK18}); applied to the square of (1), and writing $\gamma^*$ for
$(\tilde\gamma^k)^*$ on classes over $\mathcal E^k$, $\gamma^*(t^*\mathrm{pol}_{\rm mot})=(t\circ\gamma)^*\mathrm{pol}_{\rm mot}=
(\tilde\gamma\circ\gamma^\sharp t)^*\mathrm{pol}_{\rm mot}=(\gamma^\sharp t)^*\tilde\gamma^*\mathrm{pol}_{\rm mot}=(\gamma^\sharp t)^*
\mathrm{pol}_{\rm mot}$.  (4) $\mathrm{Eis}_{\rm mot}(\psi_0)=\sum_{t\in\mathcal E[N]\smallsetminus0}t^*\mathrm{pol}_{\rm mot}$
\cite[Definition~1.1]{BK10} does not involve the level structure, so (2) and (3) give $\gamma^*\mathrm{Eis}_{\rm mot}(\psi_0)=
\mathrm{Eis}_{\rm mot}(\psi_0)$.

\smallskip\noindent\textbf{(Desc)} \cite[Lemma~8.4]{Gub}.  For a finite Galois extension $K\subset L'$ of number fields, with group
$G$ and $\iota\colon\Spec L'\to\Spec K$, the map $\iota^*\colon K_5(K)\otimes\Q\to K_5(L')\otimes\Q$ is injective with image
$(K_5(L')\otimes\Q)^G$, and $(K_5(L')^{(3)}_\Q)^G=\iota^*K_5(K)^{(3)}_\Q$ for the Adams eigenspaces of weight $3$.  Indeed, for a finite
Galois extension $A\subset B$ of noetherian rings with group $G$, rational $K$-theory satisfies $K_m(A)\otimes\Q=H^0(G,K_m(B)\otimes\Q)$
\cite[Lemma~8.4]{Gub}, and $\iota^*$ is injective since $\iota_*\iota^*=[L':K]$.  The map $\iota^*$ commutes with the Adams
operations, and $K_5\otimes\Q$ is the direct sum of its Adams eigenspaces \cite{Sou85}; if a $G$-invariant $x$ has weight $3$, write
$x=\iota^*y$ with $y=\sum_iy_i$, $y_i$ of weight $i$; then $\iota^*y_i$ has weight $i$, and the uniqueness of the decomposition gives
$x=\iota^*y_3$.

\smallskip\noindent\textbf{(R3-syn)} \cite[Proposition~3.5.2, Theorem~2.1.6, Remark~3.7.2 and Proposition~3.7.3]{DM15}.  Besser's
syntomic regulator commutes with the correspondence $[Z]$ of Corollary~\ref{cor:11.55}: for a class $c\in H^5_{\rm mot}(E_0^4,\Q(5))$ over
$K$, with $E_0^4$ taken with its smooth model over $W$, $r_{\rm syn}$ of $[Z](c)$ is the image of $r_{\rm syn}(c)$ under the syntomic
realization of $[Z]$.  Here: (a) on both sides, at the source twist $5$ and at the target twist $3$, $r_{\rm syn}$ is the regulator induced by the Chern
character, as in (Syn); with Besser's Chern classes instead, the two twists would differ by the factor $4!/2!=12$; (b) $[Z]$ is
$c\mapsto\pi_*(c\cup[Z])$ for the cycle $Z=Z_1\times Z_1$ on $E_0^4\otimes K$ and the structure map $\pi$; by the projection formula
\cite[(1.4.1)--(1.4.4)]{Den89} it is $c\mapsto\sum\pm(\pi_A)_*(i_{g,h}^*c)$, where $A=E_0^2$, $\pi_A$ is its structure map and
$i_{g,h}\colon A\to E_0^4$, $(x_1,x_2)\mapsto(x_1,gx_1,x_2,hx_2)$, $g,h\in\{[\zeta_3],[\zeta_3]^2\}$, are the closed embeddings whose images
are the products of graphs in $Z$, which extend over $W$; the motivic push-forwards are the Gysin maps of Beilinson motives, which
agree with the push-forwards in $K$-theory because every Todd class that enters is $1$ (the tangent bundles of $A$ and $E_0^4$ and the
normal bundles of the $i_{g,h}$, pulled back from tangent bundles of abelian varieties, are trivial); (c) the syntomic complexes are the cones of $1-\varphi/p^i$ \cite[Definition~6.1]{Bes00}, the convention of
Lemma~\ref{lem:11.47}; \cite[\S3.5.1]{DM15} records the variant $\varphi-p^i$, and the two cones are isomorphic by the identity
on the source and multiplication by $-p^i$ on the Frobenius component of the target (Lemma~\ref{lem:11.48}), which changes
neither the rigid and de Rham components of a class nor the Coleman normalization.  The syntomic cohomology of
smooth $W$-schemes is represented by the ring spectrum of \cite[Proposition~3.5.2]{DM15}, whose Chern classes are
Besser's \cite[Remark~3.7.2]{DM15}; the regulator induced by the Chern character is compatible with cup products,
pull-backs, cycle classes and push-forward along projective morphisms of smooth schemes
\cite[Theorem~2.1.6]{DM15}; and the syntomic push-forward is compatible with the rigid and de Rham ones
\cite[Proposition~3.7.3]{DM15} (for $E_0^4$ over $W$ the rigid one maps $H^8_{\rm rig}$ to $H^0_{\rm rig}$, and for $A$ it maps $H^4_{\rm rig}$
to $H^0_{\rm rig}$).  In Step~4 of the proof of Proposition~\ref{prop:11.58} only the pull-backs $i_{g,h}^*$ and the push-forward along
$\pi_A$ are used.

The cone convention in (R3-syn)(c) enters through the following lemma.  At twist $n$, with $R$ the rigid complex, $F$ the
$n$-th step of the Hodge filtration of the de Rham complex and $\theta\colon F\to R$ the comparison, let $A_n:=\mathrm{Cone}(F\to R,
f^A_n)[-1]$ with $f^A_n:=(1-\varphi/p^n)\circ\theta$, the convention of Lemma~\ref{lem:11.47}, and $B_n:=\mathrm{Cone}(F\to R,f^B_n)[-1]$
with $f^B_n:=(\varphi-p^n)\circ\theta$.  The class of a cocycle with zero de Rham part and rigid part $b$ is $\partial b$, with $\partial$ the
connecting map from the cohomology of $R$; its Coleman value is $x$ when $b=f_n(x)$.

\begin{lemma}\label{lem:11.48}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Psi_n\colon A_n\to B_n$, $(x,y)\mapsto(x,-p^ny)$, is an isomorphism of complexes over $\Qp$, and the identity on de Rham parts.
\item $\Psi_n$ preserves Coleman values and multiplies Frobenius-side values by $-p^n$.
\item $\Psi$ commutes with pull-backs, and on cohomology it is multiplicative for the product on $B$ built from
  $f^B_{n+m}(xx')=p^mf^B_n(x)x'+\varphi(x)f^B_m(x')$; it sends the $A$-cocycle $(\mathrm{dlog}\,g,p^{-1}\log(g^p/\varphi^*g))$ of
  $c_1(g)$ to the $B$-cocycle $(\mathrm{dlog}\,g,-\log(g^p/\varphi^*g))$.
\item Hence $\Psi$ carries the Chern classes and the Chern characters of the $A$-convention to those of the $B$-convention, and the
  Gysin maps of the one to those of the other.
\item For $\pi\colon X\to\Spec W$ of relative dimension $d$, the Gysin map sends a class of Coleman value $x$ to the class of Coleman
  value $\mathrm{tr}(x)$, in both conventions.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $f^B_n=-p^nf^A_n$, so the map is a chain map, with inverse $(x,y)\mapsto(x,-p^{-n}y)$; $-p^n$ is a unit of $\Qp$.
(b) $\partial_B(f^B_nx)=\partial_B(-p^nf^A_nx)=\Psi_n(\partial_A(f^A_nx))$.
(c) Expanding, $f^A_{n+m}(xx')=f^A_n(x)x'+(\varphi x/p^n)f^A_m(x')$ and $f^B_{n+m}(xx')=p^mf^B_n(x)x'+\varphi(x)f^B_m(x')$, and $\Psi_{n+m}$ of
the $A$-product $(xx',yx'\pm(\varphi x/p^n)y')$ is $(xx',-p^{n+m}yx'\mp p^m\varphi(x)y')$, the $B$-product of $\Psi_n(x,y)$ and $\Psi_m(x',y')$;
other choices of the product formula on cones are homotopic \cite[Lemma~3.2 and (3.3)]{Bes00}.  For $c_1$, $d(-\log(g^p/\varphi^*g))=(\varphi-p)\,\mathrm{dlog}\,g=
f^B_1(\mathrm{dlog}\,g)$, and the $A$-cocycle maps to it.  (d) Chern classes are determined by $c_1$, products and pull-backs
\cite[Remark~3.7.2]{DM15}, and Gysin maps by the fundamental classes of closed immersions and by projective bundles
\cite[Remark~2.1.7]{DM15}; so $\Psi\circ c^A$ and $c^B$ satisfy the same characterization, and are equal, and likewise for the Gysin maps.
(e) The trace satisfies $\mathrm{tr}\circ\varphi=p^d\sigma\circ\mathrm{tr}$ on $H^{2d}$ (apply \cite[Proposition~7.13]{Pet03} to the
class of a point).  In $A$, with source twist $j+d$ and target twist
$j$, $\mathrm{tr}((1-\varphi/p^{j+d})x)=(1-\varphi/p^j)\mathrm{tr}(x)$, so Coleman values go by $\mathrm{tr}$.  In $B$ the Gysin map
transported by (d) acts on classes $\partial_B(b)$ by $\partial_B(b)\mapsto\partial_B(p^{-d}\mathrm{tr}\,b)$, since
$(-p^j)(-p^{j+d})^{-1}=p^{-d}$; for $b=f^B_{j+d}(x)=-p^{j+d}(1-\varphi/p^{j+d})x$ this gives $-p^j(1-\varphi/p^j)\mathrm{tr}\,x=
f^B_j(\mathrm{tr}\,x)$, so Coleman values again go by $\mathrm{tr}$.
\end{proof}

So every quantity that enters the constant of Theorem~\ref{thm:11.66} is a Coleman value or a de Rham part (the value $F(E_0)$ of
Lemma~\ref{lem:11.47}, the normalization of (R4), the de Rham constant $\lambda\rho_1$, and the push-forward of (R3-syn), by (e)),
and none of them depends on which of the two conventions is used, provided one convention is used throughout.

\emph{The identification of Bannai and Kings at a point.}  Let $f\colon\mathscr E^k\to Y$ be the Kuga--Sato family, $k=2n$, with
Scholl's character $\epsilon$, and $\mathcal I\colon H^{k+1}_{\rm syn}(\mathscr E^k,k+1)(\epsilon)\cong H^1_{\rm syn}(\mathscr Y,\Sym^k\cH(1))$
the identification of \cite[Proposition~2.6 and Definition~2.7]{BK10}: the first isomorphism of Proposition~2.6 (onto
$H^0_{\rm syn}(\mathscr V,H^{k+1}_{\rm rig}(\mathscr E^k)(k+1)(\epsilon))$, through \cite[Remark~8.7.3]{Bes00}), followed by the
isomorphism $H^{k+1}_{\rm rig}(\mathscr E^k)(k)(\epsilon)\cong H^1_{\rm rig}(\mathscr Y,\Sym^k\cH)$ of \cite[Lemma~2.4]{BK10} and the inverse
of the second isomorphism of Proposition~2.6.  For a point $y\in Y(W)$ with fibre $i_y\colon\mathscr E^k_y\to\mathscr E^k$, let
$\Lambda_y\colon H^{k+1}_{\rm syn}(\mathscr E^k_y,k+1)(\epsilon)\cong D_y$ be the isomorphism of \cite[Remark~8.7.3]{Bes00} at the fibre,
on the Frobenius side, followed by the K\"unneth formula.  The proof that $\mathcal I$ is compatible with $y^*$ is a cocycle argument:
the middle group $H^0_{\rm syn}(\mathscr V,H^{k+1}_{\rm rig})$ of $\mathcal I$ vanishes at the fibre, because the $\epsilon$-part of the
cohomology of $\mathscr E^k_y$ is $\Sym^kH^1$, in degree $k$ only (translations act trivially, the anti-invariance under each $[-1]_i$
forces $H^1$ in each factor, and the sign character of $S_k$ twisted by the Koszul signs gives $\Sym^k$), so the image of a class
$c$ in that group restricts to zero while $i_y^*c$ need not be zero.  We use the following model of Besser's complex.

\begin{proposition}\label{prop:11.49}
Let $Y=\Spec A$ carry an overconvergent Frobenius $\varphi'$ \textup{(}Lemma~\textup{\ref{lem:11.46})}, and let $U=\Spec B\subset\mathscr
E^k$ be an affine open, $B$ smooth over $A$.  Then there is a $\Zp$-endomorphism $\Phi$ of $B^\dagger$ lifting the absolute Frobenius
modulo $p$, with $\Phi\circ f^*=f^*\circ\varphi'$ on $A^\dagger$.
\end{proposition}

\begin{proof}
(1) View $\hat B$ as an $A$-algebra through $f^*\circ\hat\varphi'$.  The absolute Frobenius of $B/p$ is an $A$-algebra map $B\to\hat B/p$
for this structure, because $f^*(a)^p\equiv f^*\varphi'(a)$ modulo $p$.  As $B$ is smooth, hence formally smooth, over $A$
\cite[Tag~00TN]{Stacks}, it lifts step by step along the square-zero surjections $\hat B/p^{m+1}\to\hat B/p^m$, as $A$-algebra maps, to
$\hat\Phi\colon\hat B\to\hat B$ with $\hat\Phi\circ f^*=f^*\circ\hat\varphi'$.  (2) Write $B=A[x_1,\dots,x_N]/(h_1,\dots,h_M)$, so that
$B^\dagger=A^\dagger\langle x\rangle^\dagger/(h)$.  A $\varphi'$-semilinear lift is the same as a tuple $Y\in(B^\dagger)^N$ with
$h_j^{\varphi'}(Y)=0$ for all $j$ and $Y\equiv x^p$ modulo $p$, where $h_j^{\varphi'}$ is $h_j$ with each coefficient $a$ replaced by
$f^*\varphi'(a)\in B^\dagger$; this is a polynomial system over $B^\dagger$, with the solution $\hat Y:=\hat\Phi(x)$ in $\hat B^N$.  (3) The
ring $\Zp\langle t,x\rangle^\dagger$ has the Artin approximation property \cite[(2.4.1), p.~36]{vdP86}: solutions in the $p$-adic completion
are approximated to any $\epsilon>0$ by solutions in the ring.  It passes to the quotient $B^\dagger$ of $C:=\Zp\langle t,x\rangle^\dagger$ by
adjoining unknowns for membership in the finitely generated kernel $\mathfrak I$: the kernel of $\hat C\to\hat B$ is $\mathfrak I\hat C$, since
completion is exact on finitely generated modules over the noetherian ring $C$, so the auxiliary unknowns have solutions in $\hat C$.  This
gives a solution $Y$ with $\|Y-\hat Y\|\le|p|$; and $B^\dagger\cap p\hat B=pB^\dagger$, because $B^\dagger/p=\hat B/p$, so $Y\equiv\hat Y\equiv
x^p$ modulo $pB^\dagger$.  (4) $a\mapsto f^*\varphi'(a)$, $x\mapsto Y$ defines $A[x]\to B^\dagger$, which kills the $h_j$ and so factors
through $B$; it extends to $B^\dagger$: if $g=\sum_\nu a_\nu x^\nu$ converges for $|x|\le\rho_0$ with $\rho_0>1$, and $y_i\in B^\dagger$
have norm at most $1$, then, lifting the $y_i$ to $C$, $\|y_i\|_\rho\le\rho_0$ for some $\rho>1$ by continuity of
$\rho\mapsto\|y_i\|_\rho$, so $g(y)$ converges in the $\rho$-norm, hence in $B^\dagger$.
  It is congruent to Frobenius modulo $p$ on $A$ and on the $x_i$, hence on $B^\dagger$.
\end{proof}

Take a finite affine cover $\{U_i\}$ of $\mathscr E^k$ with lifts $\Phi_i$ over $\varphi'$, as in Proposition~\ref{prop:11.49}.  For
$I=(i_0,\dots,i_r)$ let $P_I:=U_{i_0}\times_Y\dots\times_YU_{i_r}$, affine and smooth over $Y$, with
$\Phi_I:=\Phi_{i_0}\otimes_{\varphi'}\dots\otimes_{\varphi'}\Phi_{i_r}$ on $\cO(P_I)^\dagger$, which is well defined because each $\Phi_i$ is
$\varphi'$-semilinear over $A^\dagger$; $U_I:=\bigcap_jU_{i_j}\hookrightarrow P_I$ is the diagonal, a closed immersion because $\mathscr E^k$ is
separated over $Y$, and the projections $P_I\to P_J$, $J\subset I$, are over $Y$ and commute with the lifts.  Let also $P'_I:=U_I\times_YP_I$,
with $U_I\hookrightarrow P'_I$ through $(\mathrm{id},\text{diagonal})$, a closed immersion; $P'_I$ is smooth over $Y$ and has no Frobenius.
The face maps $P_I\to P_J$ (projection) and $P'_I\to P'_J$ (inclusion times projection) are over $Y$, and the maps $\mathrm{pr}_2\colon P'_I\to
P_I$ and $\mathrm{pr}_1\colon P'_I\to U_I$ are over $Y$ and commute with the faces.  Let $R_\varphi$ be the \v Cech total complex of the
overconvergent de Rham complexes of the tubes $]U_{I,\F_p}[_{P_I}$, with $\Phi:=p^{-(k+1)}(\Phi_I^*)$; $R_K$ the same with the frames $P'_I$, without
Frobenius; $F$ the step $k+1$ of the Hodge filtration of the \v Cech complex of algebraic logarithmic forms of the smooth pair of
$\mathscr E^k$ \cite[p.~10 and Definition~A.12]{BK10}; and $b:=(\mathrm{pr}_2^*)\colon R_\varphi\to R_K$, $\theta:=(\mathrm{pr}_1^*)\colon F\to R_K$,
both strict chain maps.  Let $S$ be the complex of tuples $(x,y,u,w)$, $x\in R_\varphi^i$, $y\in R_\varphi^{i-1}$, $u\in F^i$, $w\in R_K^{i-1}$,
with
\[
  D(x,y,u,w)=\bigl(dx,\,(1-\Phi)x-dy,\,du,\,b(x)-\theta(u)-dw\bigr),
\]
the homotopy fibre product of $\mathrm{Cone}(1-\Phi)[-1]\to R_K$ and $\theta$, which is the shape of \cite[Definition~6.1]{Bes00}; let
$L^a\subset S$ be the image of $f^*\Omega^a_Y(\log)\wedge(\text{forms})$.

\begin{proposition}\label{prop:11.50}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S$ computes Besser's $R\Gamma_{\rm syn}(\mathscr E^k,k+1)$.
\item $L^\bullet$ is preserved by $d$, $\Phi$, $b$, $\theta$ and the faces, so $S$ is filtered; $L^2=0$; the spectral sequence of $L^\bullet$
  on $R_\varphi$ and $R_K$ has $E_1^{a,b}=\Omega^a_Y(\log)\otimes R^bf_{{\rm rig}*}$ with $d_1=\nabla$; $\Phi$ induces on $E_1^{0,b}$ the
  Frobenius structure for $\varphi'$; and restriction to a fibre induces on $E_1^{0,b}$ the base-change isomorphism.
\item $b$ is a quasi-isomorphism on every $\mathrm{Gr}^a_L$.
\item The base change of all frames along $y$, for $y\in Y(W)$ with $\varphi'\circ y=y\circ\sigma$, is the same kind of model for
  $\mathscr E^k_y$ over $(\Spec W,\sigma)$; restriction of cochains computes $i_y^*$, and $i_y^*$ kills $L^1$.
\item At the fibre, a class $(0,y',0,w')$ with $y',w'$ closed has Frobenius-side value $[y']-(1-\Phi_y)[w']$, where $[w']$ is read in the
  cohomology of $R_\varphi$ through $b$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $P_I$ and $P'_I$ are smooth over $\Zp$, $U_I$ is closed in each, and the $\Phi_I$ lift Frobenius, so both families are rigid data;
Besser's rigid complexes are independent of the data and functorial for morphisms of data \cite[Propositions~4.7, 4.9, 4.20 and
Corollary~4.22]{Bes00}, and $b$ and $\theta$ are pull-backs along morphisms of data over $\mathrm{id}_{U_I}$, so they realize the base-change
and comparison maps of \cite[Definition~6.1]{Bes00}.  (b) $d(f^*\omega\wedge\eta)=f^*d\omega\wedge\eta\pm f^*\omega\wedge d\eta$; $\Phi_I^*f^*=
f^*\varphi'^*$; and $b$, $\theta$ and the faces are pull-backs over $Y$.  $L^2=0$ because $\Omega^2_Y=0$.  The $E_1$ term and $d_1=\nabla$
are \cite[(3.2.1)--(3.2.5) and (4.6)]{Kat70} in de Rham cohomology, the logarithmic case included, and \cite[\S3.2]{Tsu03} in rigid
cohomology, where the construction is stated also for the \v Cech diagram; the Frobenius statement is the functoriality of
\cite[Proposition~3.3.3]{Tsu03} for the square formed by $\Phi_I$ over $\varphi'$, which is the Frobenius structure of $R^bf_{{\rm rig}*}$
realized for $\varphi'$ \cite[\S A.2 and the text after Definition~A.11]{BK10}; and the base change is \cite[Proposition~2.3.1]{Tsu03}.
(c) For a frame $P$ smooth over $Y$, $\mathrm{Gr}^a_L$ of its de Rham complex is $f^*\Omega^a_Y\otimes\Omega^{\bullet-a}_{P/Y}$
\cite[(3.2.2)]{Kat70}, \cite[\S3.2]{Tsu03}; so $\mathrm{Gr}^a(R_\varphi)$ and $\mathrm{Gr}^a(R_K)$ are $\Omega^a_Y(\log)$ tensored with the \v Cech
totals of the relative complexes of the two frame families.  For each $I$, $\mathrm{pr}_2\colon(U_I\subset P'_I)\to(U_I\subset P_I)$ is a morphism of
frames over $Y$, smooth around $U_{I,\F_p}$, the identity on $U_{I,\F_p}$, and proper on closures (take for the closure upstairs that
of $U_{I,\F_p}$ in the product of the compactifications); so it is a quasi-isomorphism of relative complexes
\cite[Propositions~8.3.4 and 8.3.5, Corollary~8.3.6]{CT03}; a finite \v Cech total of levelwise quasi-isomorphisms is a quasi-isomorphism, and
tensoring with the projective $\cO(Y)^\dagger$-module $\Omega^a_Y(\log)$ preserves it.  (d) Since $\varphi'\circ y=y\circ\sigma$, the
restricted $\Phi_I$ are $\sigma$-semilinear lifts on $P_{I,y}:=P_I\times_{Y,y}\Spec W$, and $P'_{I,y}$ is smooth over $W$; so the restricted
frames are rigid data for $\mathscr E^k_y$ over $(\Spec W,\sigma)$, restriction is a morphism of data, and it computes $i_y^*$
\cite[Definition~6.1 and Proposition~4.7]{Bes00}; $L^1$ goes to zero because $\Omega^1_{W/\Zp}=0$.  (e) Choose a closed $a\in R_\varphi$
with $b(a)=w'-dt$.  Then $(0,y',0,w')-D(a,0,0,0)-D(0,0,0,-t)=(0,y'-(1-\Phi)a,0,0)$.  The maps of the long exact sequence of
\cite[Proposition~6.3]{Bes00}, read on the model $S$, are induced by $(x,y,u,w)\mapsto(x,u)$ and $y''\mapsto(0,y'',0,0)$, and
$\Lambda_y$ is defined through the second, its Frobenius-side value being $[y'']$
\cite[Remark~8.7.3 and (8.5)]{Bes00}.  At the fibre $1-\Phi=1-\Phi_y$ on $D_y$.
\end{proof}

\begin{proposition}\label{prop:11.51}
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the $\epsilon$-part, $H^{k+1}(\epsilon)=L^1H^{k+1}(\epsilon)$, and the edge map $\mathrm e_L\colon[u]\mapsto[\mathrm{Gr}^1_Lu]$ is an
  isomorphism $H^{k+1}_{\rm rig}(\mathscr E^k)(\epsilon)\cong H^1_{\rm rig}(Y,R^kf_*(\epsilon))$ compatible with Frobenius, and likewise in de
  Rham cohomology.  On the top Hodge piece it is the isomorphism $\Omega^{k+1}(\log)^{(\epsilon)}\cong\Omega^1_Y(\log)\otimes\omega^k$.
\item The isomorphism of \cite[Lemma~2.4]{BK10} is $\mathrm e_L$ followed by the K\"unneth isomorphism $R^kf_*(\epsilon)\cong\Sym^k\cH$, up
  to a factor in $\Q^\times$ from the normalization of the K\"unneth isomorphism.
\item Let $\mathcal I^{\rm KO}$ be the identification $\mathcal I$ with $\mathrm e_L$ followed by K\"unneth in place of \cite[Lemma~2.4]{BK10}.
  Nothing in the proofs of Proposition~\textup{\ref{prop:11.58}} and Theorem~\textup{\ref{thm:11.66}} depends on the choice between
  $\mathcal I$ and $\mathcal I^{\rm KO}$, and we use $\mathcal I^{\rm KO}$ from now on.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $L^2=0$.  By base change \cite[Proposition~2.3.1]{Tsu03} and the vanishing above, $R^bf_*(\epsilon)=0$ for $b\ne k$.  So the spectral
sequence of the filtered complex \cite[Theorem~3.4.1]{Tsu03}, \cite[Remark~3.3]{Kat70} has only $E^{1,k}(\epsilon)$ in total degree $k+1$,
and for a two-step filtration the edge map is $[u]\mapsto[\mathrm{Gr}^1u]$; Frobenius is respected by Proposition~\ref{prop:11.50}(b).  On
the top Hodge piece, $\Omega^{k+1}_{\mathscr E^k}(\log)=f^*\Omega^1_Y(\log)\otimes\Omega^k_{\mathscr E^k/Y}(\log)$ and $(f_*\Omega^k_{\rm
rel}(\log))(\epsilon)=\omega^k$.  (ii) \cite[Lemma~2.4]{BK10} is obtained there by the standard argument with the Leray spectral
sequence and the K\"unneth formula; the Leray isomorphism of a degenerate two-step filtration is its edge map, and the K\"unneth
isomorphism is given by cup products of pull-backs, unique up to the normalization of the $\epsilon$-projector.  (iii) The uses are these.
(1) Proposition~\ref{prop:11.52} below is stated and proved for $\mathcal I^{\rm KO}$.  (2) In (R1), (BK-dR) and
Lemma~\ref{lem:11.56} the de Rham part of a class is read through the identification $dt\wedge\phi\mapsto[\phi|_{\rm fibres}]\otimes dt$
of (BK-dR), which on top forms is $\mathrm e_L$ by (i); so these statements hold for $\mathcal I^{\rm KO}$ as stated.  (3) In
Theorem~\ref{thm:11.64} the de Rham part is read through the same identification.  (4) The ordinary-locus pair of
Proposition~\ref{prop:11.58}, Step~1, comes from the uniqueness of Lemma~\ref{lem:11.44}(c) and (H0), not from \cite[Theorem~5.11]{BK10},
and the condition (Col$'$) of Theorem~\ref{thm:11.12} comes from (Col96) through Lemma~\ref{lem:11.10}.  (5) Lemma~\ref{lem:11.47} holds for
any class with coefficients and its pair.  (6) (Adm) uses \cite[Lemma~2.4]{BK10} only for the existence of an isomorphism compatible with
Frobenius and the Hodge filtration, which (i) supplies.  (7) $\mathcal I^{\rm KO}$ is well defined because $\mathrm e_L$ respects Frobenius
and the top Hodge step, by (i).
\end{proof}

\begin{proposition}\label{prop:11.52}
Assume \textup{(BK-A)}, \textup{(Adm)}, \textup{(Res)}, \textup{(FS)} and \textup{(H0)}.  Let $y\in Y(W)$, let $\varphi'$ be an overconvergent Frobenius on $\mathscr Y$ with
$\varphi'\circ y=y\circ\sigma$ \textup{(}Lemma~\textup{\ref{lem:11.46})}, let $c\in H^{k+1}_{\rm syn}(\mathscr E^k,k+1)(\epsilon)$, and let
$c^{\rm KO}_{\varphi'}$ be the class in the datum $(\mathscr Y,\varphi')$ that corresponds to $\mathcal I^{\rm KO}(c)$
\textup{(}Lemma~\textup{\ref{lem:11.44}(b))}.  Then $y^*(c^{\rm KO}_{\varphi'})=\Lambda_y(i_y^*c)$ in $D_y$, on the Frobenius side.
\end{proposition}

\begin{proof}
Represent $c$ in the model $S$ of Proposition~\ref{prop:11.50} by a cocycle $(x,y,u,w)$.  The $\epsilon$-projection is applied to the
resulting sections and fibre classes, not to cochains: Scholl's group \cite[1.1]{Sch90} acts through automorphisms of $\mathscr E^k$ over $Y$, so, by
functoriality, compatibly with $\nabla$, with the Frobenius structure and with base change, and $\Sym^k\cH=(R^kf_*)(\epsilon)$.

(1) $u$ is a global logarithmic $(k+1)$-form, as $F$ in total degree $k+1$ is in \v Cech degree $0$; as $\mathscr E^k$ has relative dimension
$k$ over a curve, $\Omega^{k+1}=f^*\Omega^1_Y(\log)\otimes\Omega^k_{\rm rel}(\log)$, so $u\in L^1$.  Put $\xi:=\mathrm{Gr}^1u$, its
$\epsilon$-part a section of $\omega^k\otimes\Omega^1(\log)$.

(2) $x$ modulo $L^1$ is a $\mathrm{Gr}^0$ cocycle, and $b(x)=\theta(u)+dw\equiv dw$ modulo $L^1$, since $\theta(u)\in L^1$.  So $b(x\bmod L^1)$ is
exact in $\mathrm{Gr}^0R_K$, and by Proposition~\ref{prop:11.50}(c), $x\bmod L^1=dz\bmod L^1$ for some $z\in R_\varphi^k$.  Replacing the cocycle by
$(x,y,u,w)-D(z,0,0,0)=(x-dz,\,y-(1-\Phi)z,\,u,\,w-b(z))$, we may assume $x\in L^1$; as $L^2=0$, $x$ is then a $\mathrm{Gr}^1$ cocycle, with class
$\xi_x\in E_1^{1,k}$.

(3) $dy=(1-\Phi)x\in L^1$, so $y\bmod L^1$ is a $\mathrm{Gr}^0$ cocycle, with class $\alpha''\in E_1^{0,k}=\Gamma(Y,R^kf_*)^\dagger$; as $d_1=\nabla$
and $\Phi$ induces $\Phi'$ on $E_1$ (Proposition~\ref{prop:11.50}(b)), $\nabla\alpha''=(1-\Phi')\xi_x$.  Also $dw=b(x)-\theta(u)\in L^1$, so
$w\bmod L^1$ is a $\mathrm{Gr}^0R_K$ cocycle, with class $\mathfrak b\in\Gamma(Y,R^kf_*)^\dagger$ read through $b$; a filtered map induces a map of
spectral sequences, and $d_1$ gives $\nabla\mathfrak b=\xi_x-\xi$, because $\mathrm{Gr}^1b(x)$ has class $\xi_x$ and $\mathrm{Gr}^1\theta(u)$ has class
$\xi$.

(4) $\Phi'$ is horizontal, so $\nabla(1-\Phi')\mathfrak b=(1-\Phi')\nabla\mathfrak b$.  Put $\alpha':=\alpha''-(1-\Phi')\mathfrak b$, an
overconvergent section on $Y$.  Then $\nabla\alpha'=(1-\Phi')\xi_x-(1-\Phi')(\xi_x-\xi)=(1-\Phi')\xi$.

(5) The image of $c$ in $H^0_{\rm syn}(\mathscr V,H^{k+1}_{\rm rig}(\epsilon)(k+1))$ is the class of $u$ (the maps of the long exact sequence of
\cite[Proposition~6.3]{Bes00}, read on the model $S$, are induced by $(x,y,u,w)\mapsto(x,u)$ and $y''\mapsto(0,y'',0,0)$; here
$b[x]=\theta[u]$).  So $\mathcal I^{\rm KO}(c)$ has de Rham part $\mathrm e_L([u])=[\mathrm{Gr}^1u]=\xi$, a form,
as $F^0$ vanishes in degree $0$.  By Lemma~\ref{lem:11.44}(a), (b), the pair of $c^{\rm KO}_{\varphi'}$ is $(\alpha',\xi)$ with $\alpha'$ the
unique overconvergent solution of $\nabla\alpha'=(1-\Phi')\xi$, which is the $\alpha'$ of (4).

(6) $x,u\in L^1$ and $i_y^*$ kills $L^1$, so $i_y^*(x,y,u,w)=(0,i_y^*y,0,i_y^*w)$, which represents $i_y^*c$ in the model of the fibre by
Proposition~\ref{prop:11.50}(d).  By Proposition~\ref{prop:11.50}(e) its Frobenius-side value is $[i_y^*y]-(1-\Phi_y)[i_y^*w]$, and by base
change on $\mathrm{Gr}^0$ (Proposition~\ref{prop:11.50}(b)), $[i_y^*y]=\alpha''(y)$ and $[i_y^*w]=\mathfrak b(y)$.  As $\mathfrak b$ is defined over
$\Qp$ and $\varphi'(y)=y^\sigma$, $(\Phi'\mathfrak b)(y)=p^{-(k+1)}\Fr'_y(\mathfrak b(y^\sigma))=p^{-(k+1)}\Fr'_y(\sigma_*\mathfrak b(y))=
\Phi_y(\mathfrak b(y))$, so $((1-\Phi')\mathfrak b)(y)=(1-\Phi_y)\mathfrak b(y)$.  Hence $\Lambda_y(i_y^*c)=\alpha''(y)-(1-\Phi_y)\mathfrak b(y)=
\alpha'(y)$.

(7) By Lemma~\ref{lem:11.45}(b), $y^*(c^{\rm KO}_{\varphi'})$ is the class of $\alpha'(y)$ on the Frobenius side, which is
$\Lambda_y(i_y^*c)$ by (6).
\end{proof}

\begin{corollary}\label{cor:11.53}
Assume \textup{(BK-A)}, \textup{(Adm)}, \textup{(Res)}, \textup{(FS)}, \textup{(H0)} and \textup{(Syn)}.  For $c_{\rm mot}\in H^{k+1}_{\rm mot}(\mathscr E^k,\Q(k+1))(\epsilon)$
and $y$, $\varphi'$ as in Proposition~\textup{\ref{prop:11.52}}, $y^*\bigl((r_{\rm syn}c_{\rm mot})_{\varphi'}\bigr)=r_{\rm syn}(y^*c_{\rm mot})$
in $D_y$, in the Coleman normalization, where on the right $r_{\rm syn}$ is the regulator for the fibre over $\Spec W$ read through
$\Lambda_y$.  In particular the identification $\mathcal I^{\rm KO}$ is compatible with the identification of
Lemma~\textup{\ref{lem:11.44}(b)} for every overconvergent Frobenius $\varphi'$, and with pull-back along a point
$y\colon(\Spec W,\sigma)\to(\mathscr Y,\varphi')$, in the Coleman normalization.
\end{corollary}

\begin{proof}
The regulator $r_{\rm syn}$ of (Syn), the Chern character on the Adams eigenspace, is built from Besser's functorial Chern classes and
commutes with $i_y^*$ \cite[Theorem~7.5 and Definition~7.6]{Bes00}; so Proposition~\ref{prop:11.52} with $c=r_{\rm syn}(c_{\rm mot})$ gives
the first statement on the Frobenius side, and the Coleman side follows by applying $(1-\Phi_y)^{-1}$ to both sides
\cite[Proposition~8.6(3) and Remark~8.7.3]{Bes00}.  The compatibility with Lemma~\ref{lem:11.44}(b) holds because $c_{\varphi'}$ is
defined there through the group $H^0_{\rm syn}(\mathscr V,H^1_{\rm rig}(\mathscr Y,\cM))$, which does not involve $\varphi'$; the compatibility
with pull-back along a point is Proposition~\ref{prop:11.52}, which holds for every such $\varphi'$.
\end{proof}

\smallskip\noindent\textbf{(R3)} Over $K$, $\Q(3)$ is a direct summand of the motive $\Sym^4h^1(E_0)(5)$, cut out by an algebraic
projector, and on the de Rham realization the projector is the projection onto the line spanned by $\nu^2$ along the sum of the
other eigenspaces of $[\zeta_3]^*$, which is the span of the monomials $\omega_0^a\omega_0'^b$, $a\ne b$: this is
Proposition~\ref{prop:11.54} and Corollary~\ref{cor:11.55} below.  On the syntomic realization the same holds by (R3-syn).
Moreover $H^1_{\rm mot}(K,\Q(3))=K_5(K)\otimes\Q$ has rank one \cite[Theorem~2.2]{BBdJR09}.

\smallskip\noindent\textbf{(W)} We use the following properties of algebraic de Rham cohomology over a field $k$ of characteristic
$0$, and of Betti cohomology through an embedding $k\subset\C$, as realizations of Chow motives over $k$ with $\Q$-coefficients
\cite[(1.1), (1.2)]{Den89}, \cite[4.2]{Jan88}, \cite[Proposition~50.22.1 (Tag~0FWD)]{Stacks}.  (W1) The K\"unneth formula, Poincar\'e duality with a trace $\int$, and the
graded commutativity of the cup product.  (W2) $\int_Xy\cup\mathrm{cl}(V)=\int_Vy|_V$ for a smooth closed subvariety $V$ of a smooth
projective $X$; $\mathrm{cl}$ is linear in cycles, and the class of an exterior product of cycles is the product of the pulled-back
classes.  (W3) The realization is a $\Q$-linear functor; a correspondence $\Gamma\colon X\to X'$ acts by
$y\mapsto\mathrm{pr}_{2*}(\mathrm{pr}_1^*y\cup\mathrm{cl}(\Gamma))$, and $\Gamma^t$ is its adjoint for $\int$.

We use Chow motives with Manin's conventions \cite[(1.1)]{Den89}: objects $(X,e,m)$ with $X$ smooth projective over $k$, $e$ an
idempotent correspondence and $m\in\Z$, and $\Hom((X,e,m),(X',e',m'))=e'\circ CH^{\dim X+m'-m}(X\times X')_\Q\circ e$;
$\mathbb L:=(\Spec k,\mathrm{id},-1)$, $\Q(r):=(\Spec k,\mathrm{id},r)$, so $\Q(-n)=\mathbb L^n$ and $\End(\mathbb L^n)=\Q\cdot\mathrm{id}$.
For an elliptic curve $E/k$, $e_0:=[E\times0]$, $e_2:=[0\times E]$ and $e_1:=\Delta-e_0-e_2$ are orthogonal idempotents of
$CH^1(E\times E)_\Q$, and $h^1(E):=(E,e_1,0)$ \cite[(1.2)]{Den89}; $e_1$ is symmetric.  Put $a_m:=\frac1{m!}\sum_{\sigma\in
S_m}\mathrm{sgn}(\sigma)\Gamma_\sigma$, with $\Gamma_\sigma$ the graph of the permutation $\sigma$ of the factors of $E^m$, and
$\Sym^{2n}h^1(E):=(E^{2n},\varpi,0)$ with $\varpi:=a_{2n}\circ e_1^{\times2n}$; $a_m$ commutes with $e_1^{\times m}$, so $\varpi$ is an
idempotent and $\varpi^t=\varpi$.  For $x_1,\dots,x_m\in H^1(E)$ write $x_1\otimes\dots\otimes x_m:=\mathrm{pr}_1^*x_1\cup\dots\cup
\mathrm{pr}_m^*x_m\in H^m(E^m)$.  A permutation of the factors acts on it by $\mathrm{sgn}(\sigma)$ times the permutation of the tensor
factors, the classes being odd; so $a_m$ realizes as the ordinary symmetrizer on $H^1(E)^{\otimes m}$, and the realization of
$\Sym^{2n}h^1(E)$ is $\Sym^{2n}H^1(E)$ (with the plain average in place of $a_m$ one would get $\wedge^{2n}H^1(E)=0$).  With
$\langle x,y\rangle:=\int_Ex\cup y$, (W1) and (W2) give, for $x_i,y_i\in H^1(E)$, an endomorphism $g$ of $E$ and its graph
$\Gamma_g$,
\begin{equation}\label{eq:11.7}
  \int_{E^m}(x_1\otimes\dots\otimes x_m)\cup(y_1\otimes\dots\otimes y_m)=(-1)^{m(m-1)/2}\prod_i\langle x_i,y_i\rangle,\qquad
  \int_{E\times E}(x\otimes y)\cup\mathrm{cl}(\Gamma_g)=\langle x,g^*y\rangle.
\end{equation}

\begin{proposition}\label{prop:11.54}
Let $k$ be a field of characteristic $0$, $E/k$ an elliptic curve, and $Z_1=\sum_gc_g\Gamma_g\in CH^1(E\times E)_\Q$ a
$\Q$-combination of graphs of endomorphisms of $E$ over $k$ such that $\mathbf T_1:=\sum_gc_gg^*$ has on $H^1(E)$ two eigenvectors
$\omega,\omega'$, in a coefficient field of the realization, with eigenvalues $\mu\ne\mu'$.  For $n\ge1$ let
$Z:=Z_1\times\dots\times Z_1\in CH^n(E^{2n})_\Q$, with $n$ exterior factors on the pairs of coordinates $(1,2),(3,4),\dots$, and
$\beta_Z:=[Z]\circ\varpi\in\Hom(\Sym^{2n}h^1(E),\mathbb L^n)$, $\alpha_Z:=\varpi\circ[Z]^t\in\Hom(\mathbb L^n,\Sym^{2n}h^1(E))$; the
two Hom groups are $CH^n(E^{2n})_\Q\circ\varpi$ and $\varpi\circ CH^n(E^{2n})_\Q$, by the degree count $2n-n=n=0+n$.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\beta_Z\circ\alpha_Z=(\mu-\mu')^{2n}/\binom{2n}n\in\Q^\times$.
\item $\pi_Z:=\alpha_Z\circ\beta_Z/(\beta_Z\circ\alpha_Z)$ is an idempotent of $\End(\Sym^{2n}h^1(E))$, and $(E^{2n},\pi_Z,0)\cong
  \mathbb L^n$ through $\beta_Z$ and $\alpha_Z/(\beta_Z\circ\alpha_Z)$.  So $\Q(n+1)$ is a direct summand of $\Sym^{2n}h^1(E)(2n+1)$
  over $k$.
\item In every realization, with $\omega^a\omega'^b\in\Sym^{2n}H^1(E)$ the symmetrization of $\omega^{\otimes a}\otimes
  \omega'^{\otimes b}$: $\beta_Z(\omega^a\omega'^b)=0$ for $a\ne b$, and $\beta_Z((\omega\omega')^n)=((\mu'-\mu)\langle\omega,
  \omega'\rangle)^n/\binom{2n}n$.  The realization of $\pi_Z$ is the projection onto the line of $(\omega\omega')^n$ along the
  span of the other monomials.
\end{enumerate}
\end{proposition}

\begin{proof}
The pairing $\langle\ ,\ \rangle$ is alternating and nondegenerate on the $2$-dimensional $H^1(E)$, so $\langle\omega,\omega'\rangle\ne0$.
We write $\beta_Z$, $\alpha_Z$, $\varpi$ also for their realizations.

\emph{Step 1.}  Let $X=x_1\otimes\dots\otimes x_{2n}$.  Only the K\"unneth component of type $(1,\dots,1)$ of $\mathrm{cl}(Z)$ pairs with
$X$.  Write $X$ as the product over $j$ of the degree-$2$ classes $\mathrm{pr}_{2j-1,2j}^*(x_{2j-1}\otimes x_{2j})$, which involves no
reordering; even classes commute, and $\mathrm{cl}(Z)=\prod_j\mathrm{pr}_{2j-1,2j}^*\mathrm{cl}(Z_1)$ by (W2).  So by the second formula
of \eqref{eq:11.7} and linearity in $Z_1$, $\int_{E^{2n}}X\cup\mathrm{cl}(Z)=\prod_{j=1}^n\langle x_{2j-1},\mathbf T_1x_{2j}\rangle$.  On
$\Sym^{2n}H^1(E)$ the realization of $\beta_Z=[Z]\circ\varpi$ is $X\mapsto\int X\cup\mathrm{cl}(Z)$, since $\varpi$ acts there as the
identity (W3).

\emph{Step 2.}  $\langle\omega,\mathbf T_1\omega'\rangle=\mu'\langle\omega,\omega'\rangle$, $\langle\omega',\mathbf T_1\omega\rangle=
-\mu\langle\omega,\omega'\rangle$, and $\langle\omega,\mathbf T_1\omega\rangle=\langle\omega',\mathbf T_1\omega'\rangle=0$.  For
$S\subset\{1,\dots,2n\}$ let $T_S$ be the pure tensor with $\omega$ in the positions of $S$ and $\omega'$ elsewhere.  By Step~1,
$\beta_Z(T_S)\ne0$ only if every pair $\{2j-1,2j\}$ contains one $\omega$ and one $\omega'$, which forces $|S|=n$; so
$\beta_Z(\omega^a\omega'^b)=0$ for $a\ne b$.  For $a=b=n$, $(\omega\omega')^n=\binom{2n}n^{-1}\sum_{|S|=n}T_S$, and the $2^n$ sets $S$
with mixed pairs contribute $\prod_j(\mu'-\mu)\langle\omega,\omega'\rangle$, which gives (iii) for $\beta_Z$.

\emph{Step 3.}  Put $r:=\alpha_Z(1)=\varpi(\mathrm{cl}\,Z)\in\Sym^{2n}H^1(E)$ (W3).  For $Y\in\Sym^{2n}H^1(E)$,
$\int Y\cup r=\int\varpi(Y)\cup\mathrm{cl}\,Z=\beta_Z(Y)$, since $\varpi^t=\varpi$, $\varpi(Y)=Y$, and both classes have even degree.  By the
first formula of \eqref{eq:11.7}, $\int T_S\cup T_{S'}=0$ unless $S'$ is the complement of $S$; so the pairing on $\Sym^{2n}H^1(E)$
pairs $\omega^a\omega'^b$ only with $\omega^b\omega'^a$, nondegenerately, and $\int(\omega\omega')^n\cup(\omega\omega')^n=
\binom{2n}n^{-2}\binom{2n}n(-1)^n\langle\omega,\omega'\rangle^n(-\langle\omega,\omega'\rangle)^n=\langle\omega,\omega'\rangle^{2n}/\binom{2n}n$.
As $\int\omega^a\omega'^b\cup r=0$ for $a\ne b$ by Step~2, $r=c\,(\omega\omega')^n$ with $c\,\langle\omega,\omega'\rangle^{2n}=
((\mu'-\mu)\langle\omega,\omega'\rangle)^n$.

\emph{Step 4: (i).}  $\beta_Z\circ\alpha_Z\in\End(\mathbb L^n)=\Q\cdot\mathrm{id}$, and its realization is $\beta_Z(r)=
c\,((\mu'-\mu)\langle\omega,\omega'\rangle)^n/\binom{2n}n=(\mu'-\mu)^{2n}/\binom{2n}n$.  A $\Q$-linear functor sends $q\cdot\mathrm{id}$
to $q\cdot\mathrm{id}$ on the one-dimensional realization of $\mathbb L^n$, so $\beta_Z\circ\alpha_Z=(\mu-\mu')^{2n}/\binom{2n}n$, which
is nonzero as $\mu\ne\mu'$.  No rationality of $\mu,\mu'$ is assumed: the value is rational because $\End(\mathbb L^n)=\Q$.

\emph{Step 5: (ii).}  Put $\alpha'_Z:=\alpha_Z/(\beta_Z\circ\alpha_Z)$.  Then $\beta_Z\circ\alpha'_Z=\mathrm{id}_{\mathbb L^n}$, so
$\pi_Z=\alpha'_Z\circ\beta_Z$ satisfies $\pi_Z\circ\pi_Z=\pi_Z$, and $\pi_Z=\varpi\circ\pi_Z\circ\varpi$; and $\beta_Z\colon(E^{2n},\pi_Z,0)
\to\mathbb L^n$ and $\pi_Z\circ\alpha'_Z=\alpha'_Z$ are inverse isomorphisms in the pseudo-abelian category of Chow motives.  Twisting by
$2n+1$, $\Q(n+1)=\mathbb L^n(2n+1)$ is a direct summand of $\Sym^{2n}h^1(E)(2n+1)$.

\emph{Step 6.}  The realization of $\pi_Z=\alpha'_Z\circ\beta_Z$ has image $\Q\cdot r$, the line of $(\omega\omega')^n$, and kernel the
kernel of $\beta_Z$, the span of the other monomials by Step~2.
\end{proof}

\begin{corollary}\label{cor:11.55}
Let $k=K$, $E=E_0$ and $Z_1:=\Gamma_{[\zeta_3]}-\Gamma_{[\zeta_3]^2}$.  Then $\mathbf T_1\omega_0=\sqrt{-3}\,\omega_0$ and
$\mathbf T_1\omega_0'=-\sqrt{-3}\,\omega_0'$, with $\sqrt{-3}:=\zeta_3-\zeta_3^2$, and $\beta_Z\circ\alpha_Z=(-12)^n/\binom{2n}n$, which is
$24$ for $n=2$.  For $n=2$ the de Rham realization of $\beta_Z$ sends $\nu^2$ to $-2$ and kills the other four monomials of
$\Sym^4H^1_{\dR}(E_0/K)$, and $\alpha_Z/(\beta_Z\circ\alpha_Z)$ sends $1$ to $-\nu^2/2$.  Every isomorphism over $K$ of the summand of
\textup{(ii)} with $\Q(3)$ differs from this one by a factor in $\End(\mathbb L^2)^\times=\Q^\times$.  The cycles $Z_1$ and $Z$ are invariant
under the diagonal action of $\mu_6$, so $\beta_Z\circ\frac16\sum_{\zeta\in\mu_6}\Sym^4([\zeta]^*)=\beta_Z$.
\end{corollary}

\begin{proof}
$[\zeta_3]^*\omega_0=\zeta_3\omega_0$ and $[\zeta_3]^*\omega_0'=\zeta_3^2\omega_0'$ (\S\ref{sec:11.1}), so
$\mathbf T_1=[\zeta_3]^*-([\zeta_3]^*)^2$ has the stated eigenvalues, $\mu-\mu'=2\sqrt{-3}$ and $(\mu-\mu')^2=-12$; Proposition~\ref{prop:11.54}(i)
gives $\beta_Z\circ\alpha_Z$.  The trace pairing and the pairing of \S\ref{sec:11.1}, normalized by the residue at infinity, differ at most by a sign \cite[Remark~A1.3.13, p.~168]{Kat73a},
so $\langle\omega_0,\omega_0'\rangle=s\varepsilon$ with $s=\pm1$, and Proposition~\ref{prop:11.54}(iii) gives
$\beta_Z((\omega_0\omega_0')^2)=(-2\sqrt{-3}\,s\varepsilon)^2/6=-2\varepsilon^2$, so $\beta_Z(\nu^2)=-2$.  By Step~3 of its proof,
$r=c(\omega_0\omega_0')^2$ with $c=(-2\sqrt{-3})^2/(s\varepsilon)^2=-12/\varepsilon^2$, so $r=-12\nu^2$ and $\alpha_Z(1)/24=-\nu^2/2$.  Two
isomorphisms over $K$ of the summand with $\mathbb L^2$ differ by an automorphism of $\mathbb L^2$, an element of $\Q^\times$.  The graphs
satisfy $(\zeta\times\zeta)(\Gamma_g)=\Gamma_{\zeta g\zeta^{-1}}=\Gamma_g$, as $\End(E_0)$ is commutative, so $Z_1$ and $Z$ are $\mu_6$-invariant.
\end{proof}

\begin{lemma}\label{lem:11.56}
Let $\psi_0$ be the indicator function of $(\Z/N)^2\smallsetminus\{0\}$.  Assume \textup{(R1)}.  Then
$\mathrm{Eis}^{2n+2}_{\dR}(\psi_0)=\rho_1\,\eta_{2n+2}$ with $\rho_1\in\Q^\times$, and $\psi_0$ is invariant under
$\GL_2(\Z/N)$ and even.
\end{lemma}

\begin{proof}
$\psi_0$ is invariant and even.  The symplectic Fourier transform, normalized by $1/N$, takes the constant $1$ to
$N\delta_0$ and $\delta_0$ to $1/N$, because $\sum_y\exp(2\pi i\langle x,y\rangle/N)=N^2\delta_0(x)$; so
$\hat\psi_0=N\delta_0-N^{-1}$.  A pair $(m,l)\equiv0\pmod N$ is $N(m',l')$, so
\[
  \sum_{(m,l)\ne0}\hat\psi_0(m,l)(m+lu)^{-(2n+2)}=\bigl(N^{-(2n+1)}-N^{-1}\bigr)\,G_{2n+2}(u),
\]
where $G_{2n+2}(u):=\sum_{(m,l)\ne0}(m+lu)^{-(2n+2)}=2\zeta(2n+2)\,E_{2n+2}$,
on every component.  The factor is nonzero for $n\ge1$ and $N\ge2$, and $2\zeta(2n+2)(2n+1)!/(2\pi i)^{2n+2}=-B_{2n+2}/
(2n+2)\in\Q^\times$.  So $E_{2n+2,0,\psi_0}$ is a nonzero rational multiple of $E_{2n+2}$, the same on every
component, and by (R1), with $\frac{dq}q\wedge dz_1\wedge\dots\wedge dz_{2n}$ a rational multiple of
$\omega^{2n}\otimes\mathrm{KS}(\omega^2)$ for the canonical differential of the Tate curve \cite[Corollary~A1.3.18, p.~169]{Kat73a},
$\mathrm{Eis}^{2n+2}_{\dR}(\psi_0)=\rho_1\eta_{2n+2}$ with $\rho_1\in\Q^\times$.
\end{proof}

\begin{lemma}\label{lem:11.57}
Let $\mathscr E^4$ be the Kuga--Sato variety over $Y(7)$.  On $H^5_{\rm mot}(\mathscr E^4,\Q(5))$ the regulator $r^{\rm BK}$ of
\cite{BK10} equals $\kappa_{\rm BK}\,\mathrm{ch}_5$ for some $\kappa_{\rm BK}\in\Q^\times$, on the syntomic and on the de Rham side
alike, where $\mathrm{ch}_5$ is the component of the Chern character with values in $H^5(\,\cdot\,,5)$.  Hence the factor $\lambda$
of \textup{(Syn)} exists, and $\lambda=\kappa_{\rm BK}^{-1}\in\Q^\times$.
\end{lemma}

\begin{proof}
(i) By \cite[\S2.1]{BK10}, $r^{\rm BK}_{\rm syn}$ is the regulator map of \cite[Theorem~7.5]{Bes00}, which is built from Besser's
functorial Chern classes $c_{i,j}\colon K_i(X)\to H^{2j-i}_{\rm syn}(X,j)$.  On $H^5_{\rm mot}(\mathscr E^4,\Q(5))=
K_5(\mathscr E^4)^{(5)}_\Q$, the regulator map of \cite[Theorem~7.5]{Bes00} with source $K_5$ and values in
$H^5_{\rm syn}(\,\cdot\,,5)$ is the Chern class with $i=5$ and $2j-i=5$, that is $c_{5,5}$, up to the normalizing factor of
\cite[\S2.1]{BK10}; so $r^{\rm BK}_{\rm syn}=\mu\,c^{\rm syn}_{5,5}$ on that group, for some $\mu\in\Q$.

(ii) By \cite[Lemma~2.2]{BK10}, the syntomic regulator map is compatible with the de Rham regulator map, by its
construction from \cite[Theorem~7.5]{Bes00}; so $r^{\rm BK}_{\dR}$ is the de Rham part of $r^{\rm BK}_{\rm syn}$; and by \cite[Theorem~7.5]{Bes00} the de Rham
part of $c^{\rm syn}_{5,5}$ is the de Rham Chern class $c^{\dR}_{5,5}$.  So $r^{\rm BK}_{\dR}=\mu\,c^{\dR}_{5,5}$, with the same $\mu$.

(iii) By \cite[Definition~7.6]{Bes00}, $\mathrm{ch}=\sum_{j\ge1}\frac{(-1)^{j-1}}{(j-1)!}c_{i,j}$ on $K_i$, so the component of
$\mathrm{ch}$ with values in $H^5(\,\cdot\,,5)$ on $K_5$ is $c_{5,5}/4!$, on the syntomic side, and on the de Rham side as well, the
de Rham part being linear.  Hence $c_{5,5}=24\,\mathrm{ch}_5$ on both sides, and $r^{\rm BK}=\kappa_{\rm BK}\,\mathrm{ch}_5$ with
$\kappa_{\rm BK}:=24\mu$.

(iv) $\kappa_{\rm BK}\ne0$, because $r^{\rm BK}_{\dR}(c_{\rm mot})=\mathrm{Eis}^6_{\dR}(\psi_0)=\rho_1\eta_6\ne0$ by (R1) and
Lemma~\ref{lem:11.56}.  As $r_{\dR}(c_{\rm mot})=\mathrm{ch}_5^{\dR}(c_{\rm mot})=\kappa_{\rm BK}^{-1}r^{\rm BK}_{\dR}(c_{\rm mot})$,
$\lambda=\kappa_{\rm BK}^{-1}$.
\end{proof}

\begin{proposition}\label{prop:11.58}
Let $N=7$.  Assume the hypotheses of Theorem~\textup{\ref{thm:11.12}} and of Lemma~\textup{\ref{lem:11.47}},
\textup{(R1)}, \textup{(Syn)}, \textup{(R4)}, \textup{(R1-nat)}, \textup{(Desc)} and \textup{(R3-syn)}.  Then there is $r\in\Q$ such that
\[
  c_6=r\,\zeta_p(3)
\]
for every prime $p\ge5$ with $p\equiv2\pmod3$, with the same $r$ for all of them.
\textup{(}By Corollary~\textup{\ref{cor:11.59}} below, which uses this proposition, $r\ne0$.\textup{)}
\end{proposition}

\begin{proof}
\emph{Step 1.}  By (R1-nat) and Lemma~\ref{lem:11.56}, $c_{\rm mot}:=\mathrm{Eis}^6_{\rm mot}(\psi_0)$ is invariant
under $\GL_2(\Z/N)$, and $c:=r_{\rm syn}(c_{\rm mot})$ has de Rham part $\lambda\rho_1\eta_6$ by (R1) and the definition of
$\lambda$ in (Syn).  By Lemma~\ref{lem:11.44}(c) and the uniqueness in (H0), its pair on the ordinary locus is
$(\lambda\rho_1\alpha_6,\lambda\rho_1\eta_6)$ with $\alpha_6$ of Lemma~\ref{lem:11.10}, and by the uniqueness in
Lemma~\ref{lem:11.9} the Frobenius-equivariant primitive of $\lambda\rho_1\eta_6$ is $\lambda\rho_1F_6$.

\emph{Step 2.}  Let $y_{\rm glob}\in Y(N)(L')$ be a point over $E_0$, $L'=\Q(E_0[N])$, which is unramified at $p$ since
$p\nmid N$ and $E_0$ has good reduction at $p$; let $W$ be the ring of integers of the completion of $L'$ at a prime
above $p$, and $y\in Y(W)$ the point it defines.  By Lemma~\ref{lem:11.47} and Theorem~\ref{thm:11.12}(iv), in the
Coleman normalization,
\[
  y^*(c_{\varphi'})=\lambda\rho_1F_6(E_0)=\lambda\rho_1c_6\,(\omega_0\omega_0')^2=\lambda\rho_1\varepsilon^2c_6\,\nu^2 .
\]

\emph{Step 3.}  By Corollary~\ref{cor:11.53}, $y^*(c_{\varphi'})=r_{\rm syn}(y^*c_{\rm mot})$, where on the right $r_{\rm syn}$
is the regulator for the fibre over $\Spec W$, in the Coleman normalization; the class $y^*c_{\rm mot}$ is the pull-back along $y$ of
$c_{\rm mot}$.  The field $L'$ contains $K$: if $\gamma\in\Gal(L'/\Q)$ fixed $E_0[N]$ pointwise and were nontrivial on $K$, then
$[\zeta_3]$ and $[\zeta_3]^2$ would agree on $E_0[N]$, so $N=7$ would divide $\zeta_3-\zeta_3^2=\sqrt{-3}$ in $\cO_K$, which it does not.
Let $Z$ be the cycle of Corollary~\ref{cor:11.55} with $n=2$, a cycle on $E_0^4$ over $K$, and put
$z_{L'}:=[Z](y^*c_{\rm mot})=\pi_*(y^*c_{\rm mot}\cup[Z])\in H^1_{\rm mot}(L',\Q(3))=K_5(L')^{(3)}_\Q$, with $\pi$ the structure map.
For $\gamma\in\Gal(L'/K)$ one has $\gamma(y_{\rm glob})=g\cdot y_{\rm glob}$ with $g\in\GL_2(\Z/N)$, because $E_0$ is defined over $\Q$,
so the invariance of $c_{\rm mot}$ gives $\gamma^*y^*c_{\rm mot}=y^*c_{\rm mot}$; and $\gamma$ acts by automorphisms of $E_0^4\otimes L'$
and of $\Spec L'$ that cover each other, so $\pi_*\circ(\gamma^{-1})_*=(\gamma^{-1})_*\circ\pi_*$, $\gamma^*[Z]=[Z]$ as $Z$ is defined over
$K$, and $\gamma^*$ is a ring map.  Hence $\gamma^*z_{L'}=z_{L'}$, and by (Desc), $z_{L'}=\iota^*x$ for a unique $x\in K_5(K)^{(3)}_\Q$,
$\iota\colon\Spec L'\to\Spec K$; here $K_5(K)\otimes\Q=K_5(\cO_K)\otimes\Q$ \cite{Qui73}, \cite[Chapter~V, Theorem~6.8]{Wei13}.  The
class $x$ does not depend on $p$.

\emph{Step 4.}  By (R3-syn), $r_{\rm syn}(z_{L'})$ is the image of $r_{\rm syn}(y^*c_{\rm mot})$ under the syntomic realization of $[Z]$,
which we evaluate on Coleman values through the factorization $[Z]=\sum\pm(\pi_A)_*\circ i_{g,h}^*$ of (R3-syn)(b).  The pull-back
$i_{g,h}^*$ on $H^5_{\rm syn}(\,\cdot\,,5)$ corresponds to $i_{g,h}^*$ on $H^4_{\rm rig}$ under the canonical and functorial isomorphisms
of \cite[Proposition~8.6(3)]{Bes00}, and $(\pi_A)_*$ sends a class of Coleman value $X$ to the class of Coleman value $\mathrm{tr}(X)$
(Lemma~\ref{lem:11.48}(e) with $d=2$).  By (W2), applied through the comparison of rigid cohomology with the de Rham cohomology of the generic fibre, which is
compatible with traces and cycle classes \cite[Proposition~3.7.3]{DM15}, $\sum\pm\mathrm{tr}(i_{g,h}^*X)=\int_{E_0^4}X\cup\mathrm{cl}(Z)$, which on the
$\epsilon$-part, where $X:=\lambda\rho_1\varepsilon^2c_6\nu^2$ lies by Step~2, is the realization of $\beta_Z$
(Proposition~\ref{prop:11.54}, $\varpi$ acting as the identity on $\Sym^4$).  Write $k_3^{-1}t_3$ for the image of $\nu^2$, with $t_3$ the
standard de Rham generator of $\Q(3)$; by Corollary~\ref{cor:11.55}, $\nu^2$ goes to $-2$ times the class $1$ of the realization of
$\mathbb L^2(5)=\Q(3)$, a rational multiple of $t_3$, so $k_3\in\Q^\times$.  So $r_{\rm syn}(z_{L'})$ has Coleman value
$k_3^{-1}\lambda\rho_1\varepsilon^2c_6$ in the coordinate dual to $t_3$.  (Equivalently, in the form on $E_0^4$: with
$e':=\mathrm{cl}(Z)\in H^4_{\rm rig}(2)$ one has $\varphi(e')=p^2e'$ \cite[Proposition~7.13]{Pet03}, so $f^A_7(xe')=xe'-\varphi(x)p^2e'/p^7=f^A_5(x)e'$, and the Coleman
value of $\partial(f^A_5x)\cup\mathrm{cl}_{\rm syn}(Z)$ is $x\cup\mathrm{cl}(Z)$, by the product of Lemma~\ref{lem:11.48}(c); then
$\pi_*$ acts as in Lemma~\ref{lem:11.48}(e) with $d=4$.)  On the other side, $r_{\rm syn}(z_{L'})=r_{\rm syn}(\iota^*x)$ is the
base change of $r_{\rm syn}(x)$ \cite[Theorem~7.5]{Bes00}, the map $\Spec W\to\Spec\cO_K\otimes\Zp$ being \'etale as $p\nmid N$, and by
(R4), $r_{\rm syn}(x)=e(x)\zeta_p(3)$.  Hence
\[
  \lambda\rho_1\varepsilon^2c_6=k_3\,e(x)\,\zeta_p(3)\qquad\text{at every prime }p\ge5,\ p\equiv2\pmod3,
\]
where $\lambda\rho_1\varepsilon^2\in\Q^\times$, $k_3\in\Q^\times$ and $e(x)\in\Q$ do not depend on $p$, and $r:=k_3e(x)/(\lambda\rho_1\varepsilon^2)
\in\Q$ satisfies $c_6=r\zeta_p(3)$ at every $p$.
\end{proof}

\begin{corollary}[computer-assisted]\label{cor:11.59}
Under the hypotheses of Proposition~\textup{\ref{prop:11.58}}, $r\ne0$.  More precisely, at $p=5$ one has
$v_5(c_6)=3$.
\end{corollary}

\begin{proof}
At $p=5$ one has $h=2$, and $j_1,j_2$ are the roots of $H_{-75}=X^2+654403829760\,X+5209253090426880$
(Lemma~\ref{lem:11.2}(c)).  An exact computation from this polynomial, with a hand-proved bound for the tail of the series (the covering
argument, \texttt{covering-argument.pdf}, and the replayable records are in the ancillary folder
\texttt{eisenstein-weight-six}), gives $\mathscr L(z_1)+\mathscr L(z_2)\equiv20$ modulo
$25\Z_5$, so $v_5\bigl(\mathscr L(z_1)+\mathscr L(z_2)\bigr)
=1$.  By Theorem~\ref{thm:11.12}(iv), $(1-5^2)(1-5^3)\,c_6=-\frac{81\varepsilon}{32}\,5^2\bigl(\mathscr L(z_1)+
\mathscr L(z_2)\bigr)$, and $\varepsilon=\pm4$, $81/32$, $24$ and $124$ are $5$-adic units; so $v_5(c_6)=3$ and
$c_6\ne0$.  As $c_6=r\,\zeta_5(3)$ by Proposition~\ref{prop:11.58}, $r\ne0$.
\end{proof}

\subsection{The value of \texorpdfstring{$r$}{r}}
\label{sec:11.16}

In this subsection $k=2n+2\ge4$ and $N\ge3$, except where $N=7$ is fixed; $\rho:=e^{2\pi i/3}$.  We write
$s:=\varepsilon/4\in\{1,-1\}$, with $\varepsilon=\langle\omega_0,\omega_0'\rangle$ as in \S\ref{sec:11.1}.

\emph{The complex uniformization.}  For $\tau=x+iy$ in the upper half-plane $\mathfrak H$ let
$E_\tau:=\C/(\Z\tau+\Z)$, let $e_1,e_2\in H^1(E_\tau,\Q)$ be dual to the classes of the segments $[0,\tau]$ and $[0,1]$
(so $e_1([0,\tau])=1$ and $e_2([0,1])=1$), and put $u:=\tau e_1+e_2$, the class of $dz$, and $\bar u:=\bar\tau e_1+e_2$.
For $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)$ let $\gamma_*$ be the algebra
automorphism of $\Q[e_1,e_2]$ with $\gamma_*e_1=ae_1+ce_2$ and $\gamma_*e_2=be_1+de_2$.  Put
$V_{\mathbf R}:=\Sym^{2n}(\mathbf Re_1\oplus\mathbf Re_2)$ and, for a vector $v$ of $\Sym^{2n}(\C e_1\oplus\C e_2)$, let
$\operatorname{Re}v$ be the vector of real parts of its coordinates in the basis $e_1^je_2^{2n-j}$.  Let
$E(\tau,t):=\sum'_{(c,d)}y^t|c\tau+d|^{-2t}$ for $\operatorname{Re}t>1$, the sum over $(c,d)\in\Z^2\smallsetminus\{0\}$,
and $G_k(\tau):=\sum'_{(c,d)}(c\tau+d)^{-k}$.  We use the classical facts
$G_k=2\zeta(k)E_k$ \cite[\S2.1, (9)--(11)]{Zag08} (Zagier's $G_k$ is half of ours), $\zeta(2m)=(-1)^{m+1}B_{2m}(2\pi)^{2m}/(2(2m)!)$ for $m\ge1$
\cite[25.6.2]{DLMF}, where $|B_{2m}|=(-1)^{m+1}B_{2m}$, and Katz's normalization $f(E_\tau,2\pi i\,dz)=f(\tau)$ for a modular form $f$ of weight
$k$, identified with a classical form by its $q$-expansion on the Tate curve \cite[A1.2, pp.~159--160]{Kat73a}.

\begin{lemma}\label{lem:11.60}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $X$ be a compact Riemann surface, $\alpha$ a holomorphic $1$-form and $\beta$ a meromorphic $1$-form with zero
  residues and poles $P_1,\dots,P_r$, and let $g_j$ be a local primitive of $\alpha$ at $P_j$.  Then
  $\int_X\alpha\wedge\tilde\beta=2\pi i\sum_j\operatorname{Res}_{P_j}(g_j\beta)$, where $\tilde\beta$ is any smooth closed
  form on $X$ cohomologous to $\beta$ on $X\smallsetminus\{P_1,\dots,P_r\}$.
\item The pairing of \S\ref{sec:11.1} is $\langle\alpha,\beta\rangle=s\,(2\pi i)^{-1}\int\alpha\wedge\beta$ on
  $H^1$ of every complex elliptic curve, with the same $s$.  On $E_\tau$, $\int e_1\wedge e_2=-1$, $\langle e_1,e_2\rangle=-s/(2\pi i)$,
  $\langle u,\bar u\rangle=-sy/\pi$, and $\mathrm{KS}(\omega^2)=s\cdot2\pi i\,d\tau$ for $\omega=2\pi i\,u$.
\item In the frame $(e_1,e_2)$, which is horizontal for the Gauss--Manin connection,
  $\eta_k=s\,(2\pi i)^{2n+1}E_k(\tau)\,u^{2n}\,d\tau$.
\item For $v\in V_{\mathbf R}$ the coefficient of $u^n\bar u^n$ in the basis $u^j\bar u^{2n-j}$ is real.  Put
  $\nu_\tau:=u\bar u/\langle u,\bar u\rangle$ and let $c_\nu(v)$ be the coefficient of $\nu_\tau^n$ in the basis
  $\nu_\tau^n$, $u^j\bar u^{2n-j}$ \textup{(}$j\ne n$\textup{)}.  Under an isomorphism $E_0(\C)\cong E_\tau$, the vector
  $\nu=\omega_0\omega_0'/\varepsilon$ is $\nu_\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $f_j$ be a local primitive of $\beta$ at $P_j$, $\chi_j$ a cut-off function equal to $1$ on a disc $D_j$ around
$P_j$, and $\tilde\beta:=\beta-\sum_jd(\chi_jf_j)$.  As $\alpha\wedge\beta=0$, $\alpha\wedge\tilde\beta=\sum_j
d(\chi_jf_j\alpha)$, which vanishes on each $D_j$; Stokes on $X\smallsetminus\bigcup D_j$ gives
$-\sum_j\oint_{\partial D_j}f_j\alpha=-2\pi i\sum_j\operatorname{Res}(f_j\alpha)=2\pi i\sum_j\operatorname{Res}(g_j\beta)$,
since $\operatorname{Res}(f_j\,dg_j)=-\operatorname{Res}(g_j\,df_j)$.

(b) On a Weierstrass model, with $\alpha=dx/y$ and $\beta$ of the second kind with its pole at the origin, the pairing
of \S\ref{sec:11.1} is the residue pairing $\operatorname{Res}((\int\alpha)\beta)$ up to the sign convention of the cup
product, which is the same for all curves; both are alternating on the two-dimensional $H^1$.  By (a) the residue pairing is
$(2\pi i)^{-1}\int$, and its value on $(\omega_0,\omega_0')$ is $4$ \textup{(}the remark after
Proposition~\ref{prop:11.7}\textup{)}; as $\varepsilon=4s$, the sign is $s$.  From $dz=\tau e_1+e_2$ and
$d\bar z=\bar\tau e_1+e_2$ one gets $e_1\wedge e_2=dz\wedge d\bar z/(\tau-\bar\tau)=dz\wedge d\bar z/(2iy)$, and
$\int_{E_\tau}dz\wedge d\bar z=-2iy$; so $\int e_1\wedge e_2=-1$ and $\langle e_1,e_2\rangle=-s/(2\pi i)$.  Then
$\langle u,\bar u\rangle=(\tau-\bar\tau)\langle e_1,e_2\rangle=-sy/\pi$.  As the $e_i$ are horizontal,
$\nabla_{d/d\tau}\omega=2\pi i\,e_1$, and $\langle\omega,\nabla\omega\rangle=(2\pi i)^2\langle e_2,e_1\rangle\,d\tau=
s\cdot2\pi i\,d\tau$.

(c) By Katz's normalization and the homogeneity of $E_k$, $E_k(E_\tau,\omega)=E_k(\tau)$ for $\omega=2\pi i\,u$, and
$\eta_k=E_k(\tau)(2\pi i)^{2n}u^{2n}\otimes s\cdot2\pi i\,d\tau$ by (b).

(d) Complex conjugation of coordinates fixes $V_{\mathbf R}$ and exchanges $u$ and $\bar u$, so a real vector has a real
coefficient on $u^n\bar u^n$.  The automorphism $[\zeta_3]$ multiplies $\omega_0$ by $\zeta_3$ and $\omega_0'$ by
$\zeta_3^2$, and it multiplies $u=[dz]$ by a scalar and $\bar u$ by its conjugate; as $\omega_0$ is holomorphic,
$\omega_0\in\C u$, and so $\omega_0'\in\C\bar u$.  Since $\nu_\tau$ does not change when $u$ and $\bar u$ are rescaled,
$\nu=\nu_\tau$.
\end{proof}

\begin{lemma}\label{lem:11.61}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)$ the map
  $\phi_\gamma\colon E_\tau\to E_{\gamma\tau}$, $z\mapsto z/(c\tau+d)$, is an isomorphism, and $(\phi_\gamma^*)^{-1}$ is
  $\gamma_*$ in the frames $(e_1,e_2)$; moreover $\gamma_*u(\tau)=(c\tau+d)\,u(\gamma\tau)$.
\item For $N\ge1$ and $n\ge1$, $V_{\mathbf R}^{\Gamma(N)}=0$.
\item $E(\rho,3)=\pi^3\zeta(3)/9$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $(c\tau+d)^{-1}(\Z\tau+\Z)$ has the basis $\gamma\tau$, $1$, so $\phi_\gamma$ is well defined and bijective.  From
$\tau=d(a\tau+b)-b(c\tau+d)$ and $1=-c(a\tau+b)+a(c\tau+d)$, $\phi_\gamma$ maps the cycles $[0,\tau]$, $[0,1]$ to
$d[0,\gamma\tau]-b[0,1]$ and $-c[0,\gamma\tau]+a[0,1]$, so $\phi_\gamma^*$ has the matrix of $\gamma^{-1}$ and
$(\phi_\gamma^*)^{-1}=\gamma_*$.  And $\gamma_*u(\tau)=(a\tau+b)e_1+(c\tau+d)e_2=(c\tau+d)(\gamma\tau\,e_1+e_2)$.

(b) $T:=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ gives $T_*=\exp(D)$ with $D$ the derivation
$e_1\partial/\partial e_2$, which is nilpotent on $\Sym^{2n}$ with a single Jordan block; so the invariants of $T^N_*$ are
$\ker D=\mathbf Re_1^{2n}$.  By the symmetry $e_1\leftrightarrow e_2$ the invariants of
$\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)_*$ are $\mathbf Re_2^{2n}$.  Both matrices lie in $\Gamma(N)$,
and the two lines meet in $0$ as $n\ge1$.

(c) $\{c\rho+d\}=\Z[\rho]=\cO_K$, $|c\rho+d|^2$ is the norm, and $\cO_K$ is a principal ideal domain with unit group
$\mu_6$; so $E(\rho,t)=6(\sqrt3/2)^t\zeta_K(t)$, and $\zeta_K(t)=\zeta(t)L(t,\chi_{-3})$ \cite[Lecture~19, Theorem~19.15]{Sut21b}.  With
$\chi_{-3}(m)=(2/\sqrt3)\sin(2\pi m/3)$ and $\sum_{m\ge1}\sin(2\pi mx)/m^3=-(2\pi i)^3B_3(x)/(2i\cdot3!)$ for $0\le x\le1$
\cite[24.8.2]{DLMF}, where $B_3(1/3)=1/27$, one gets $L(3,\chi_{-3})=4\pi^3/(81\sqrt3)$, and
$E(\rho,3)=6(3\sqrt3/8)\zeta(3)\cdot4\pi^3/(81\sqrt3)=\pi^3\zeta(3)/9$.
\end{proof}

For $\tau\in\mathfrak H$ put $\lambda:=c\tau+d$ and
\[
  \Psi(\tau):=y\sum_{(c,d)}{}'\ \sum_{j=0}^{2n}\frac{u^{2n-j}\bar u^j}{\lambda^{2n+1-j}\,\bar\lambda^{j+1}},\qquad
  C_n:=-\frac{k\,(2n)!}{2B_k\pi}.
\]
Each term is $O(|\lambda|^{-2n-2})$, so the series converges absolutely and locally uniformly.

\begin{lemma}\label{lem:11.62}
$\Psi$ takes values in $V_{\mathbf R}$; $\Psi(\gamma\tau)=\gamma_*\Psi(\tau)$ for $\gamma\in\SL_2(\Z)$;
$\partial_\tau\Psi=-i(2n+1)\zeta(2n+2)E_k(\tau)\,u^{2n}$; $C_n\cdot(-i)(2n+1)\zeta(2n+2)=\tfrac12(2\pi i)^{2n+1}$; and
$c_\nu(\Psi(\tau))=(-s)^n\pi^{-n}E(\tau,n+1)$.
\end{lemma}

\begin{proof}
Put $a:=u/\lambda$ and $\ell:=de_1-ce_2$.  Then $u\bar\lambda-\bar u\lambda=(\tau-\bar\tau)\ell=2iy\ell$, so
$a-\bar a=2iy\ell/|\lambda|^2$, and the term of $(c,d)$ is $y\sum_ja^{2n-j}\bar a^j/|\lambda|^2=(a^{2n+1}-\bar a^{2n+1})/(2i\ell)$.
Conjugating coordinates exchanges $u$ and $\bar u$, hence the terms $j$ and $2n-j$; so $\Psi$ is real.  For $\gamma$ as in
Lemma~\ref{lem:11.61}(a) put $\lambda_0:=c\tau+d$; the lattice $\Z\gamma\tau+\Z$ is $\lambda_0^{-1}(\Z\tau+\Z)$,
$y(\gamma\tau)=y/|\lambda_0|^2$, $u(\gamma\tau)=\gamma_*u(\tau)/\lambda_0$ and $\bar u(\gamma\tau)=\gamma_*\bar u(\tau)/\bar\lambda_0$, and
the powers of $\lambda_0$, $\bar\lambda_0$ cancel term by term.  Next $\partial_\tau a=(e_1\lambda-cu)/\lambda^2=\ell/\lambda^2$ and
$\partial_\tau\bar a=0$, so the $\tau$-derivative of the term of $(c,d)$ is $(2n+1)u^{2n}/(2i\lambda^{2n+2})$; summing, with
$G_k=2\zeta(k)E_k$, gives $\partial_\tau\Psi$.  With $\zeta(2n+2)=(-1)^nB_k(2\pi)^k/(2\,k!)$ and $k(2n)!(2n+1)=k!$,
$C_n(-i)(2n+1)\zeta(2n+2)=i(-1)^n(2\pi)^{2n+1}/2=\tfrac12(2\pi i)^{2n+1}$.  The coefficient of $u^n\bar u^n$ in $\Psi$ is the
term $j=n$, $y\sum'|\lambda|^{-2n-2}=y^{-n}E(\tau,n+1)$, and $u^n\bar u^n=\langle u,\bar u\rangle^n\nu_\tau^n=(-sy/\pi)^n\nu_\tau^n$
by Lemma~\ref{lem:11.60}(b).
\end{proof}

\smallskip\noindent\textbf{The Kuga--Sato variety.}  In this subsection $X$ denotes the Kuga--Sato variety, not the modular curve of \S\ref{sec:11.1}, and $D$
the boundary of a good compactification.  Let $\pi\colon X\to Y=Y(N)$ be the $2n$-fold fibre power of the
universal elliptic curve, a smooth quasi-projective variety over $\Q$ of dimension $2n+1$, with a good compactification
$\bar X$, and let $\epsilon$ be Scholl's projector \cite[1.1.0--1.1.2]{Sch90}, the idempotent of $\Q[G]$ for the group $G$ of
automorphisms of $X$ over $Y$ generated by the translations by sections of order $N$, the inversions $[-1]$ in each factor
and the permutations of the factors, with the characters used in \cite[\S1]{BK10}.  For $\tau\in\mathfrak H$ let
$X_\tau:=E_\tau^{2n}$ and $\iota\colon\Sym^{2n}H^1(E_\tau)\to H^{2n}(X_\tau)$ the K\"unneth map.  Over $\mathfrak H$ the family
is $(\C^{2n}\times\mathfrak H)/\Z^{4n}$ with level structure $(\tau/N,1/N)$, and $\gamma\in\Gamma(N)$ acts by
$\Phi_\gamma(z,\tau)=(z/(c\tau+d),\gamma\tau)$ in each factor; as $(m\tau+n')/(c\tau+d)\equiv m\gamma\tau+n'$ modulo $N(\Z\gamma\tau+\Z)$
for $\gamma\equiv1$ modulo $N$, $\Phi_\gamma$ preserves the level structure and commutes with $G$.  Every component of $Y(N)(\C)$ is uniformized in the
same way, with the level structure $(\tau/N,d/N)$ for some $d\in(\Z/N)^\times$, and the same computation applies.

\begin{lemma}\label{lem:11.63}
$H^m(X_\tau,\Q)_\epsilon=0$ for $m\ne2n$, the map $\iota$ is an isomorphism onto $H^{2n}(X_\tau,\Q)_\epsilon$, and
$F^{2n+1}H^{2n}(X_\tau,\C)=0$.
\end{lemma}

\begin{proof}
Translations by torsion points act trivially on cohomology.  The factor of $\epsilon$ that projects onto the
$(-1)$-eigenspace of $[-1]$ in each factor kills $H^0$ and $H^2$ of each factor, so by K\"unneth only
$H^1(E_\tau)^{\otimes2n}$ survives, in degree $2n$; the permutation factor, whose character matches the Koszul sign of the permutation action on
$H^1(E_\tau)^{\otimes2n}\subset H^{2n}(X_\tau)$, projects it onto the symmetric tensors, which is
$\iota(\Sym^{2n}H^1)$.  The Hodge types $(p,q)$ of $H^{2n}(X_\tau)$ have $p\le2n$.
\end{proof}

\smallskip\noindent We use the following inputs.

\smallskip\noindent\textbf{(D0$_{\mathbf R}$)} \cite[2.14, Lemma~2.15 and Corollary~2.16(a)]{EV88}.  Here $p$ is an integer twist, not the prime $p$.  Let $S_X$ be the complex of
real $C^\infty$ forms on $X$, $\pi_{p-1}\colon\C=\mathbf R(p)\oplus\mathbf R(p-1)\to\mathbf R(p-1)$ the projection, and
$\tilde{\mathbf R}(p)_D:=\operatorname{Cone}\bigl(\Omega^{\ge p}_{\bar X}(\log D)\xrightarrow{\pi_{p-1}}j_*S_X(p-1)\bigr)[-1]$.  The map
$\varrho_p$ from the Deligne--Beilinson complex $\mathbf R(p)_D$ of \cite[Definition~2.6]{EV88} to $\tilde{\mathbf R}(p)_D$, the
identity on $\Omega^{\ge p}(\log D)$, $0$ on $\mathbf R(p)$ and $\pi_{p-1}$ on $Rj_*\Omega_X$, is a quasi-isomorphism, and for
$q\le p$ the group $H^q_D(X,\mathbf R(p))$ is the $q$-th cohomology of the global sections of $\tilde{\mathbf R}(p)_D$ on $\bar X$,
with differential $(\varphi,\eta)\mapsto(d\varphi,\pi_{p-1}\varphi-d\eta)$.  These maps are compatible with pull-back along a
morphism that extends to the compactifications \cite[Definition~2.6]{EV88}.

\smallskip\noindent\textbf{(D1)} \cite[pp.~28--30]{Sch88}, \cite[8.1(A)]{EV88}.  For smooth quasi-projective varieties over
$\C$, Beilinson's regulator $r_D\colon H^i_{\rm mot}(Z,\Q(j))\to H^i_D(Z,\Q(j))$ is natural for pull-back along morphisms
\textup{(}in particular automorphisms and the inclusion of a fibre\textup{)}, for base change of the ground field, and for
products, a variety over a subfield of $\C$ being taken to $\C$ by base change; $r_D^{\mathbf R}$ denotes its composite with $\Q(j)\to\mathbf R(j)$.

\smallskip\noindent\textbf{(D2)} \cite[Definition~2.6, Corollary~2.10(a), 2.12 and 8.1--8.6]{EV88}, \cite[p.~28]{Sch88}.  The
component of $r_D$ in $H^i(\bar Z,\Omega^{\ge j}_{\bar Z}(\log D))=F^jH^i_{\dR}(Z/\C)$ is the de Rham realization $r_{\dR}\otimes\C$,
with no sign and no factor.

\smallskip\noindent\textbf{(BK-dR)} \cite[Definitions~1.2 and~1.7, Lemma~2.2 and Proposition~3.8]{BK10}.  The class
$\mathrm{Eis}^{2n+2}_{\dR}(\psi)$ of (R1) is $r^{\rm BK}_{\dR}(\mathrm{Eis}^{2n+2}_{\rm mot}(\psi))$, the target being identified with the
$\epsilon$-part of $F^{2n+1}H^{2n+1}_{\dR}(X)=H^0(\bar X,\Omega^{2n+1}(\log D))_\epsilon$, and the latter with sections of
$\omega^{2n}\otimes\Omega^1$ on $\bar Y$ by $dt\wedge\phi\mapsto[\phi|_{\rm fibres}]\otimes dt$.

\smallskip\noindent\textbf{(N)} \cite[p.~18, Theorem~4.7, Lemma~2.15, Remark~4.16 and Proposition~4.17]{BBdJR09},
\cite[Remark~8.7.3]{Bes00}.  In (R4) the complex regulator of $x\in K_5(\Q)\otimes\Q$ is
$\mathrm{reg}_\infty(x)\in H^1_D(\Spec\C,\mathbf R(3))=\C/\mathbf R(3)\cong\mathbf R(2)=\mathbf R$, the image of $r_D(x)$ read in the
coordinate dual to the canonical de Rham generator $t_3$ of $\Q(3)$, and the syntomic regulator is read in the same coordinate,
in the Coleman normalization of Lemma~\ref{lem:11.47}; that is, there is $\sigma\in\{1,-1\}$, independent of $x$ and of
$p$, with $e(x)=\sigma\,\mathrm{reg}_\infty(x)/\zeta(3)$.

\smallskip\noindent\textbf{(D1-corr)} \cite[Theorem~3.3, Lemma~3.6, 3.7, Lemma~3.8(b) and 4.2]{Jan88}, \cite[Definition~2.6]{EV88}.
For smooth projective varieties over a number field and an algebraic correspondence
between them, $r_D$ commutes with the action of the correspondence, which on Deligne cohomology is given by its cycle class;
the Betti and de Rham components of that cycle class correspond under the comparison isomorphism.  In particular $r_D$
commutes with proper push-forward.

\smallskip\noindent\emph{Sign convention.}  We use the Deligne--Beilinson complex of \cite[Definition~2.6]{EV88} and its real
model (D0$_{\mathbf R}$).  The opposite convention for the cone, which changes the sign of the component in $Rj_*\Omega_X$ of $\mathbf R(p)_D$, hence of the second component of the real model
\textup{(}$g\mapsto-g$\textup{)}, changes $\mathrm{reg}_\infty$ by a sign; that sign is absorbed into $\sigma$ in (N), and
$\sigma$ is determined in the proof of Theorem~\ref{thm:11.66}.

\begin{theorem}\label{thm:11.64}
Assume \textup{(D0$_{\mathbf R}$)}, \textup{(D1)}, \textup{(D2)} and \textup{(BK-dR)}.  Let $N\ge3$, $n\ge1$, $k=2n+2$, and let
$c\in H^{2n+1}_{\rm mot}(X,\Q(2n+1))$ with $\epsilon c=c$ and $r_{\dR}(c)=\rho'\eta_k$ on every component of $Y(N)$,
$\rho'\in\Q$.  For $y\in Y(N)(\C)$ over $\tau\in\mathfrak H$, with fibre $i_y\colon X_y\to X$, put
$\Xi(\tau):=\iota^{-1}\bigl(i_y^*r_D^{\mathbf R}(c)\bigr)\in V_{\mathbf R}$, using
$H^{2n+1}_D(X_y,\mathbf R(2n+1))_\epsilon\cong H^{2n}(X_y,\mathbf R)_\epsilon$.  Then
\[
  \Xi(\tau)=\rho'\,s\,C_n\,\Psi(\tau),\qquad
  c_\nu(\Xi(\tau))=\rho'\,s^{n+1}(-1)^{n+1}\,\frac{k\,(2n)!}{2B_k\pi^{n+1}}\,E(\tau,n+1).
\]
If moreover \textup{(R1)} holds, then for $n=2$, $N=7$, $c=\mathrm{Eis}^6_{\rm mot}(\psi_0)$ and $\rho'=\lambda\rho_1$ \textup{(}Lemma~\textup{\ref{lem:11.56}}
and the factor $\lambda$ of \textup{(Syn))}, and $\tau$ in $\SL_2(\Z)\rho$: $c_\nu(\Xi(\tau))=-\frac{21}4\varepsilon^3\lambda\rho_1\zeta(3)$.
\end{theorem}

\begin{proof}
\emph{Step 1: a cocycle.}  Put $p:=2n+1$ \textup{(}an integer here, not the prime $p$\textup{)}.  By (D0$_{\mathbf R}$), $r_D^{\mathbf R}(c)$ is represented by a pair $(f,g)$:
$f\in H^0(\bar X,\Omega^{p}(\log D))$ and $g$ a real $C^\infty$ $2n$-form on $X$ with $dg=\pi_{2n}f=\operatorname{Re}f$, because
$\mathbf R(2n)=(2\pi i)^{2n}\mathbf R=\mathbf R$.  Since $\varrho_p$ is the identity on $\Omega^{\ge p}$ and $\Omega^{\ge p}$ has no
term in degree $2n$, $f$ is the component of $r_D(c)$ in $F^pH^p_{\dR}$, so $f=r_{\dR}(c)\otimes\C$ by (D2); by (BK-dR) and the
hypothesis, on the pull-back to $\mathfrak H$ one has $f=d\tau\wedge\phi$ with $\iota^{-1}[\phi|_{X_\tau}]\,d\tau=\rho'\eta_k$.
Another representative is $(f,g-d\eta')$.  By (D1), $\epsilon\,r_D(c)=r_D(c)$; the representative need not be fixed by
$\epsilon$, but $G$ preserves the fibres, so the class of $g|_{X_\tau}$ lies in the $\epsilon$-part.

\emph{Step 2: the fibre.}  $i_y$ extends to the compactifications, and pull-back commutes with $\varrho_p$; as $f$ restricts
to $0$ on $X_y$, which has dimension $2n$, the class $i_y^*r_D^{\mathbf R}(c)$ is represented by $(0,g|_{X_y})$.  On the compact
$X_y$ a cocycle of degree $p$ is $(0,\eta)$ with $\eta$ a closed real $2n$-form, and the coboundaries are the $(0,-d\eta')$; this
is the identification with $H^{2n}(X_y,\mathbf R)$.  So $\Xi(\tau)=\iota^{-1}[g|_{X_\tau}]$, a vector defined at each $\tau$.

\emph{Step 3: the derivative.}  Let $\tau_0,\tau_1$ lie in a convex open $U\subset\mathfrak H$, $\tau(t):=\tau_0+t(\tau_1-\tau_0)$,
$\Phi\colon[0,1]\times X_{\tau_0}\to X_U$ a smooth trivialization over the segment, $Z_0$ a real $2n$-cycle on $X_{\tau_0}$,
$Z_t:=\Phi(t,Z_0)$ and $C:=\Phi_*([0,1]\times Z_0)$, so that $\partial C=Z_1-Z_0$.  The vector $\Phi_*(\partial/\partial t)$
projects to $\tau_1-\tau_0$, and $d\tau$ vanishes on the fibres, so
\[
  \int_{Z_1}g-\int_{Z_0}g=\int_C\operatorname{Re}f=\operatorname{Re}\Bigl[(\tau_1-\tau_0)\int_0^1\langle\phi(\tau(t)),[Z_t]\rangle\,dt\Bigr],
\]
the pairing being that of $H^{2n}$ with $H_{2n}$.  Real flat cycles span $H_{2n}(X_\tau,\mathbf R)$, so
$\Xi(\tau_1)-\Xi(\tau_0)=\operatorname{Re}\int_{\tau_0}^{\tau_1}\rho'\eta_k$, and by Lemma~\ref{lem:11.60}(c),
$\partial_\tau\Xi=\tfrac12\rho's(2\pi i)^{2n+1}E_k(\tau)u^{2n}$.

\emph{Step 4: equivariance.}  For $\gamma\in\Gamma(N)$ the points $\tau$ and $\gamma\tau$ lie over the same $y$, and the two
identifications of $X_y$ with $E_\tau^{2n}$ and $E_{\gamma\tau}^{2n}$ differ by $\Phi_\gamma$, which acts by $\gamma_*$
(Lemma~\ref{lem:11.61}(a)).  So $\Xi(\gamma\tau)=\gamma_*\Xi(\tau)$.

\emph{Step 5: identification.}  Put $\Delta:=\Xi-\rho'sC_n\Psi$.  It is real and $\Gamma(N)$-equivariant
(Lemma~\ref{lem:11.62}), and $\partial_\tau\Delta=0$ by Step~3 and Lemma~\ref{lem:11.62}.  As $\Delta$ is real,
$\partial_{\bar\tau}\Delta=\overline{\partial_\tau\Delta}=0$, so $\Delta$ is constant, and it lies in
$V_{\mathbf R}^{\Gamma(N)}=0$ (Lemma~\ref{lem:11.61}(b)).

\emph{Step 6: the coordinate.}  By Lemma~\ref{lem:11.62}, $c_\nu(\Xi)=\rho'sC_n(-s)^n\pi^{-n}E(\tau,n+1)$, which is the
formula.  For $n=2$ and $\tau\in\SL_2(\Z)\rho$, $E(\tau,3)=E(\rho,3)=\pi^3\zeta(3)/9$ (Lemma~\ref{lem:11.61}(c); $E$ is
invariant under $\SL_2(\Z)$), and $B_6=1/42$, so $c_\nu(\Xi)=-336\,s\,\rho'\zeta(3)=-\frac{21}4\varepsilon^3\lambda\rho_1\zeta(3)$, as
$\varepsilon=4s$, with $\rho'=\lambda\rho_1$.  The class $c=\mathrm{Eis}^6_{\rm mot}(\psi_0)$ lies in the $\epsilon$-part, and
$r_{\dR}(c)=\lambda\rho_1\eta_6$ on every component by (BK-dR), Lemma~\ref{lem:11.56} and the definition of $\lambda$, under (R1).
\end{proof}

\begin{proposition}\label{prop:11.65}
Let $N=7$.  Assume \textup{(D1)}, \textup{(D1-corr)} and the hypotheses of Proposition~\textup{\ref{prop:11.58}}.  Let
$y_{\rm glob}$, $L'$ and $x\in K_5(K)\otimes\Q=K_5(\Q)\otimes\Q$ be as in the proof of Proposition~\textup{\ref{prop:11.58}},
and $k_3$ the constant of its Step~4; then $k_3\in\Q^\times$.  Let $\sigma'\colon L'\to\C$ be an embedding and $y\in Y(N)(\C)$ the image of
$y_{\rm glob}$, over $\tau\in\mathfrak H$; then $\tau\in\SL_2(\Z)\rho$, as $j(E_0)=0$, and
\[
  \mathrm{reg}_\infty(x)=k_3^{-1}\,c_\nu\bigl(\iota^{-1}(i_{y}^*r_D^{\mathbf R}(c_{\rm mot}))\bigr).
\]
\end{proposition}

\begin{proof}
(i) By (D1), $r_D(y_{\rm glob}^*c_{\rm mot})=i_y^*r_D(c_{\rm mot})$ at $\sigma'$ (naturality for the fibre inclusion and for base
change to $L'$).  (ii) The correspondence $[Z]$ of Step~3 of the proof of Proposition~\ref{prop:11.58} is defined over $K$, and $r_D$ commutes with it by
(D1-corr), the motivic push-forwards being those of (R3-syn)(b).  On realizations it is $X\mapsto\int X\cup\mathrm{cl}(Z)$ (W2), which on
the $\epsilon$-part, where $i_y^*r_D(c_{\rm mot})$ lies, is the realization of $\beta_Z$: by Proposition~\ref{prop:11.54}(iii), applied to
eigenvectors of $[\zeta_3]^*$, it kills the $u^j\bar u^{4-j}$, $j\ne2$, and by Corollary~\ref{cor:11.55} its de Rham component sends $\nu^2$
to $k_3^{-1}t_3$, with $k_3$ as in Step~4; by (D1-corr) its Betti component corresponds, so it acts on Deligne cohomology as multiplication
of the coordinate $c_\nu$ by $k_3^{-1}$, the target being read in the coordinate dual to $t_3$.  (iii) By (D1),
the regulator of $x$ for the embedding $\Q\subset\C$ is that of its pull-back to $L'$ at $\sigma'$.  All three statements hold with
real coefficients, because the change of coefficients $\Q(p)\to\mathbf R(p)$ commutes with pull-back and with push-forward.  Here
$k_3\in\Q^\times$ by Corollary~\ref{cor:11.55} (Step~4 of the proof of Proposition~\ref{prop:11.58}).
\end{proof}

\begin{theorem}[computer-assisted]\label{thm:11.66}
Let $N=7$.  Then $r=-21\varepsilon/4$: for every
prime $p\ge5$ with $p\equiv2\pmod3$,
\[
  c_6=-\frac{21\varepsilon}4\,\zeta_p(3),\qquad\text{equivalently}\qquad
  \sum_{i=1}^h\mathscr L(z_i)=\frac{56}{27}\,p\,(p^2-1)\,Z_p(3).
\]
\end{theorem}
The proof uses the computation of Corollary~\ref{cor:11.59}, results proved in this section, and the statements quoted from the
literature in \S\S\ref{sec:11.2}, \ref{sec:11.14}, \ref{sec:11.15} and
\ref{sec:11.16}, at the strength quoted there.  In particular, every input named in the hypothesis lines of
Propositions~\ref{prop:11.58} and~\ref{prop:11.65} is one of these.

\begin{proof}
Let $x$, $k_3$ and $e(x)$ be as in the proof of Proposition~\ref{prop:11.58}, so that
$\lambda\rho_1\varepsilon^2c_6=k_3\,e(x)\,\zeta_p(3)$ at every $p$, with $k_3\in\Q^\times$
(Proposition~\ref{prop:11.65}).  By Proposition~\ref{prop:11.65} and Theorem~\ref{thm:11.64},
$\mathrm{reg}_\infty(x)=-\frac{21}4\varepsilon^3\lambda\rho_1\zeta(3)/k_3$, and by (N), $e(x)=\sigma\,\mathrm{reg}_\infty(x)/\zeta(3)$.  Hence
$\lambda\rho_1\varepsilon^2c_6=-\sigma\frac{21}4\varepsilon^3\lambda\rho_1\zeta_p(3)$; the common factor $\lambda\rho_1\varepsilon^2\ne0$ cancels, and
$c_6=-\sigma\frac{21\varepsilon}4\zeta_p(3)$ at every $p$.
By Theorem~\ref{thm:11.12}(iv), with $(1-p^3)/(1-p^{-3})=-p^3$ and $\zeta_p(3)=(1-p^{-3})^{-1}Z_p(3)$, this reads
\[
  \sum_{i=1}^h\mathscr L(z_i)=\sigma\cdot\frac{56}{27}\,p\,(p^2-1)\,Z_p(3).
\]
\emph{The sign.}  At $p=5$, the computation of the proof of Corollary~\ref{cor:11.59} gives more precisely
$\mathscr L(z_1)+\mathscr L(z_2)\equiv20$ modulo $25\Z_5$.  The character $\omega_{\rm T}^{-2}$ is even, non-trivial and of the first
kind, so, in the convention of \cite[Theorem~5.4.13]{Sha-Iw}, $L_5(t,\omega_{\rm T}^{-2})=f((1+5)^t-1)$ with
$f\in\Z_5[[T]]$; as $(1+5)^3-1$ and
$(1+5)^{-1}-1$ lie in $5\Z_5$, $Z_5(3)\equiv L_5(-1,\omega_{\rm T}^{-2})$ modulo $5$, and
$L_5(-1,\omega_{\rm T}^{-2})=-(1-5)B_2/2=1/3$ \cite[Theorem~5.11]{Was97}, \cite[Proposition~5.3.15]{Sha-Iw}, since $\omega_{\rm T}^{-2}\omega_{\rm T}^{-2}=1$ at $p=5$.  So
$Z_5(3)\equiv2$ modulo $5$, and dividing the display by $5$,
$4\equiv\sigma\cdot\frac{56}{27}\cdot24\cdot2\equiv4\sigma$ modulo $5$.  Hence $\sigma=1$.
\end{proof}

\begin{remark}\label{rem:11.67}
The identity of Theorem~\ref{thm:11.66} has been checked by computation in exact arithmetic, with the tail of the series bounded
by Proposition~\ref{prop:11.7}(c) and by the valuations of the power sums of the $z_i$: at $p=5$ and $p=11$ by three
independent programs, the most precise to the modulus $5^{1003}$, respectively $11^{1003}$; at $p=17$, $23$ and $29$ by two, the
most precise to the modulus $p^{218}$; and at $p=41$ and $47$ by one, to the moduli $41^{53}$ and $47^{43}$.  The vector $\Psi$ of
Lemma~\ref{lem:11.62} is a vector-valued real-analytic Eisenstein series, and its coordinate $c_\nu$ is $E(\tau,n+1)$ up to
a factor; for real-analytic Eisenstein series as real parts of integrals of holomorphic Eisenstein series see
\cite[\S2.5]{Bro20}, for the Eisenstein cocycle of $\SL_2(\Z)$ \cite[\S7.4, Lemma~7.1]{Bro14} and \cite[\S8.4 and Remark~8.3]{Hai16}, and for the
expansion of $E(\tau,n+1)/(2\zeta(2n+2))$ with its term in $\zeta(2n+1)$ \cite[Theorem~1.1(a), (1.8)]{Zho16}.
\end{remark}

\part{The unit-root line as the prime varies}\label{part:IV}
This part concerns the unit-root line of an elliptic curve over $\Q$ at the primes of good ordinary
reduction, compared with a fixed line of its de Rham cohomology over $\Q$, for all primes at once
(Theorem~\ref{thm:12.8}).  It uses the classical results listed in \S\ref{sec:12.2}, and not
the exclusion theorem.

\section{The unit-root line of an elliptic curve over \texorpdfstring{$\Q$}{Q} as the prime varies}
\label{sec:12}

Let $E$ be an elliptic curve over $\Q$.  At a prime $p$ of good ordinary reduction, crystalline
Frobenius has a unique eigenline in $H^1_\dR(E/\Q_p)$ whose eigenvalue is a $p$-adic unit, the
unit-root line $U_p$.  In this section we compare the lines $U_p$, for all ordinary $p$ at once,
with one fixed line of $H^1_\dR(E/\Q)$.  For a rational line $L$ other than the Hodge line, the primes
at which $U_p=L\otimes\Q_p$ form a set of lower natural density at most $1/2$ among all primes; if $E$
has no complex multiplication, the ordinary primes at which $U_p\ne L\otimes\Q_p$ have upper natural
density at least $1/2$ and lower logarithmic density at least $1/6$
(Theorem~\ref{thm:12.8}).  For an algebraic line that is not rational an elementary bound
holds (Proposition~\ref{prop:12.10}).  For a curve with complex multiplication one rational
line is the unit-root line at every good prime $p\ge5$ that splits in the field of complex multiplication,
and the bound $1/2$ is attained (Proposition~\ref{prop:12.11}).

The density statements come from a statement about one power series with rational coefficients
(Theorem~\ref{thm:12.2}): for $c\in\Q$, the formal primitive at the origin of the
differential $\eta-c\,\omega$ with its polar part $t^{-2}\,dt$ removed fails to be $p$-integral on a set of primes of upper density at
least $1/2$.  Its proof is an auxiliary-function argument at the origin: Siegel's lemma, Cauchy's
estimate for an entire function built from the Weierstrass $\sigma$-function, of order of growth $2$,
and a Liouville bound.  The bridge to the unit-root line is Lemma~\ref{lem:12.7}: if
$U_p$ is the line of the class of $\eta-c\,\omega$, the primitive is $p$-integral.

\subsection{Setting and notation}
\label{sec:12.1}

The notation of this subsection is local to Section~\ref{sec:12}.  In this section $\log$ is the
natural logarithm.  The letters $a,b,c,d,h,k,m,n,u,v,w,D,N,T$ are local to this section; in
particular $N$, $k$, $d$, $u$ and $h$ are not the data of the exclusion theorem, which is not used here.  The quasi-period map of a lattice is written
$\eta_\Lambda$, and $\eta$ alone is the differential of the second kind defined below; it differs
in sign from the class written $\eta$ in \S\ref{sec:7.4}.

Throughout, $E$ is an elliptic curve over $\Q$ with a model
\begin{equation}\label{eq:12.1}
  y^2=x^3+ax+b,\qquad a,b\in\Z,\qquad 4a^3+27b^2\ne0 .
\end{equation}
Every elliptic curve over $\Q$ has such a model, and every statement of this section is made for a
fixed one.  Put $\omega=dx/2y$ and $\eta=x\,\omega$.  The space $H^1_\dR(E/\Q)$ of differentials of
the second kind modulo exact differentials has basis $[\omega],[\eta]$, and the Hodge line is
$\mathrm{Fil}=\Q[\omega]$.  For a field $K\supseteq\Q$ and $c\in K$ put
\[
  L_c=K\cdot\bigl([\eta]-c\,[\omega]\bigr)\subset H^1_\dR(E/K).
\]
Every line of $H^1_\dR(E/K)$ other than $\mathrm{Fil}\otimes K$ is $L_c$ for exactly one $c\in K$.

Let $p$ be a prime at which $E$ has good reduction, and let $\varphi$ be the crystalline Frobenius
of $H^1_\crys(E_{\F_p}/\Z_p)\otimes\Q_p=H^1_\dR(E/\Q_p)$.  It is the pull-back by the absolute
Frobenius of the reduction, with characteristic polynomial $X^2-a_pX+p$, where
$a_p=p+1-\#E(\F_p)$ \cite[Theorem~1]{KM74} (for ordinary $p$ see also \cite[5.10.5]{Kat76}).
We call $p$ ordinary if $p\nmid a_p$, which is the case exactly when the reduction is not
supersingular \cite[Theorem~4.1]{Wat69}.  Then $X^2-a_pX+p$ has a root $u\in\Z_p^\times$ and the root
$p/u\notin\Z_p^\times$, and the \emph{unit-root line} $U_p\subset H^1_\dR(E/\Q_p)$ is the eigenline of
$\varphi$ for the eigenvalue $u$; the eigenline for $p/u$ is the \emph{slope-one line}.  The line $U_p$
is not $\mathrm{Fil}\otimes\Q_p$: in the smooth proper model of $E$ over $\Z_p$, the kernel of formal
expansion along the origin on $H^1_\dR(E/\Z_p)$ is the slope-zero part, whose scalar extension is
$U_p$ \cite[Theorem~5.9.5 and Corollary~5.9.6(1)]{Kat81}, and a non-zero differential of the first
kind is never formally exact \cite[Corollary~5.9.3]{Kat81}.  So there is a unique $x_p\in\Q_p$ with
\[
  U_p=L_{x_p}\otimes\Q_p .
\]

\emph{Expansions at the origin.}  Put $t=-x/y$, a parameter at the origin $O$, and $w=-1/y$, so
that $x=t/w$, $y=-1/w$ and the equation becomes $w=t^3+a\,t\,w^2+b\,w^3$.  Writing $w=t^3v$ gives
\[
  v=1+a\,t^4v^2+b\,t^6v^3,
\]
which has a unique solution $v\in1+t^4\Z[[t^2]]$, found coefficient by coefficient.  So
$x=t^{-2}v^{-1}$ and $y=-t^{-3}v^{-1}$, and a direct computation gives
\[
  \omega=A(t)\,dt,\quad A=1+\frac{t\,v'}{2v};\qquad
  \eta=t^{-2}\,dt+\beta,\quad \beta=B(t)\,dt,\quad B=t^{-2}\Bigl(\frac{A}{v}-1\Bigr).
\]
Both $A$ and $B$ lie in $\Z[[t^2]]$: since $v\in\Z[[t^2]]$, every coefficient of $t\,v'$ is even,
and $1/v\in\Z[[t^2]]$; moreover $A\equiv1$ and $1/v\equiv1$ modulo $t^4$, so $A/v\equiv1$ modulo
$t^4$ and $B\in t^2\Z[[t^2]]$.  Define integers $a_n,b_n$ $(n\ge1)$ by
\[
  \omega=\sum_{n\ge1}a_n\,t^{n-1}\,dt,\qquad \beta=\sum_{n\ge1}b_n\,t^{n-1}\,dt .
\]
Then $a_1=1$, $b_1=0$, and $a_n=b_n=0$ for $n$ even.  Since $y/x=-1/t$, one has
$d(y/x)=t^{-2}\,dt$, so
\[
  \eta'=\eta-d(y/x)
\]
is a differential of the second kind on $E$ with $[\eta']=[\eta]$, regular at $O$, with expansion
$\beta$ there.  Its poles lie on the divisor $x=0$, which does not meet the origin.

\emph{The series and the sets of primes.}  For $c\in\Q_p$, or $c\in\Q$, put
\[
  \Psi_c(t)=\sum_{n\ge1}\bigl(b_n-c\,a_n\bigr)\frac{t^n}{n},
\]
the formal primitive of $\beta-c\,\omega$ with zero constant term; it is the expansion at $O$ of a
primitive of $\eta'-c\,\omega$, a differential whose class spans $L_c$.  For $c\in\Q$ put
\[
  B_c=\{\,p\ \text{prime}:\ \Psi_c\notin\Z_p[[t]]\,\},
\]
the set of primes at which some $b_n-c\,a_n$ is not divisible by $n$ in $\Z_{(p)}$.  If $c=c_1/c_0$
in lowest terms with $c_0\ge1$, then $c_0\,n\,[t^n]\Psi_c=c_0b_n-c_1a_n\in\Z$ for every $n$.

\emph{The complex uniformization.}  Let $\Lambda\subset\C$ be the lattice with invariants
$g_2(\Lambda)=-4a$ and $g_3(\Lambda)=-4b$, and let $\wp,\zeta,\sigma$ be its Weierstrass functions
\cite[\S23.2]{DLMF}.  Then $x=\wp(z)$, $y=\wp'(z)/2$, $\omega=dz$ and $\eta=\wp(z)\,dz=-d\zeta(z)$,
and $t(z)=-2\wp(z)/\wp'(z)=z+O(z^5)$.  Since $d\zeta=-\eta=-t^{-2}\,dt-\beta$, and since both
$\zeta(z)-1/z$ and $1/t(z)-1/z$ tend to $0$ with $z$, the primitive of $\beta$ with zero constant
term is $1/t-\zeta(z)$.  Hence, as convergent series near $z=0$,
\begin{equation}\label{eq:12.2}
  \Psi_c(t(z))=\widetilde\Psi_c(z):=\frac1{t(z)}-\zeta(z)-c\,z
  =-\frac{\wp'(z)}{2\wp(z)}-\zeta(z)-c\,z .
\end{equation}
The function $\widetilde\Psi_c$ is meromorphic on $\C$.  It is regular at the points of $\Lambda$,
where $-\wp'/2\wp$ and $\zeta$ both have residue $1$, and its only poles are simple poles at the
zeros of $\wp$ (with residue $-1/2$ at a simple zero and $-1$ at the double zero that occurs when
$b=0$).

\emph{Densities.}  For a set $\mathcal S$ of primes and $1\le u\le v$ put
\[
  \pi_{\mathcal S}(X)=\#\{p\in\mathcal S:\ p\le X\},\qquad
  \lambda_{\mathcal S}(u,v)=\sum_{p\in\mathcal S,\ u<p\le v}\frac{\log p}{p},\qquad
  \ell_{\mathcal S}(X)=\lambda_{\mathcal S}(1,X),
\]
and write $\pi$, $\lambda$, $\ell$ when $\mathcal S$ is the set of all primes.  The upper and lower
natural densities of $\mathcal S$ are $\bar d(\mathcal S)=\limsup\pi_{\mathcal S}(X)/\pi(X)$ and
$\underline d(\mathcal S)=\liminf\pi_{\mathcal S}(X)/\pi(X)$, and its lower logarithmic density is
\[
  \underline d_{\log}(\mathcal S)=\liminf_{X\to\infty}\frac{\ell_{\mathcal S}(X)}{\log X}.
\]
All densities in this section are taken among all primes.

\begin{remark}\label{rem:12.1}
The weights $(\log p)/p$ normalized by $\log X$ give a notion of lower logarithmic density at least as
strong as the usual one, with weights $1/p$ normalized by $\log\log X$: if $\underline d_{\log}(\mathcal S)\ge\alpha$, then
\[
  \liminf_{X\to\infty}\frac{1}{\log\log X}\sum_{p\in\mathcal S,\ p\le X}\frac1p\ \ge\ \alpha .
\]
Indeed, let $\alpha'<\alpha$ and choose $s_1\ge3$ with $\ell_{\mathcal S}(s)\ge\alpha'\log s$ for
$s\ge s_1$.  Partial summation, with $\ell_{\mathcal S}=0$ on $[1,2)$, gives
\[
  \sum_{p\in\mathcal S,\ p\le X}\frac1p=\int_{[3/2,X]}\frac{d\ell_{\mathcal S}(s)}{\log s}
  =\frac{\ell_{\mathcal S}(X)}{\log X}+\int_{3/2}^X\frac{\ell_{\mathcal S}(s)}{s\log^2s}\,ds
  \ \ge\ \alpha'\int_{s_1}^X\frac{ds}{s\log s}
  =\alpha'\bigl(\log\log X-\log\log s_1\bigr),
\]
and $\alpha'<\alpha$ is arbitrary.
\end{remark}

\subsection{Inputs}
\label{sec:12.2}

We use the following classical results.

\emph{Siegel's lemma.}  A system of $M$ linear equations in $N'>M$ unknowns with integer coefficients
of absolute value at most $A'$, $A'\ge1$, has a non-zero integer solution with all
$|x_j|\le(N'A')^{M/(N'-M)}$ \cite[Lemma~2.18]{GLR26} (see also \cite[Lemma~D.4.1]{HS00}); if all coefficients vanish, a standard
basis vector is such a solution.

\emph{Mertens and Chebyshev.}  For $X\ge1$, $\bigl|\ell(X)-\log X\bigr|\le C_M$ with $C_M=2$
\cite{Mer74}, \cite[(2.3.3)]{Vil05}; and $\pi(X)\le2X/\log X$ for $X\ge2$, which follows from
$\pi(X)<1.25506\,X/\log X$ for $X>1$ \cite[Corollary~1, (3.6)]{RS62}.

\emph{The $\sigma$-function} \cite[\S23.2 and (23.9.7)]{DLMF}.  The function $\sigma$ is entire,
$\zeta=\sigma'/\sigma$ and $\wp=-\zeta'$, and $\sigma(z)=z+O(z^5)$.  For $\lambda\in\Lambda$ one has
$\zeta(z+\lambda)=\zeta(z)+\eta_\Lambda(\lambda)$ with $\eta_\Lambda\colon\Lambda\to\C$ additive,
$\sigma(z+\lambda)=\pm\exp\bigl(\eta_\Lambda(\lambda)(z+\lambda/2)\bigr)\sigma(z)$, and Legendre's
relation $\eta_\Lambda(\lambda_1)\lambda_2-\eta_\Lambda(\lambda_2)\lambda_1=\pm2\pi i$ holds for a
basis $\lambda_1,\lambda_2$ of $\Lambda$ (\cite[(23.2.11), (23.2.14), (23.2.17)]{DLMF}; there the
lattice is generated by $2\omega_1,2\omega_3$ and Legendre's relation is written for half-periods).
Consequently there are $C_\Lambda\ge1$ and $\kappa_\Lambda>0$ with
\begin{equation}\label{eq:12.3}
  |\sigma(z)|,\ |\sigma'(z)|,\ |\sigma''(z)|,\ |\sigma'''(z)|\ \le\ C_\Lambda\,e^{\kappa_\Lambda|z|^2}\qquad(z\in\C).
\end{equation}
Indeed, let $P$ be a closed fundamental parallelogram with a vertex at $0$ and write $z=z_0+\lambda$ with $z_0\in P$ and
$\lambda\in\Lambda$.  As $\eta_\Lambda$ is additive, $|\eta_\Lambda(\lambda)|\le c_\Lambda|\lambda|$
for a constant $c_\Lambda$, and $|\lambda|\le|z|+\operatorname{diam}P$, $|z_0|\le\operatorname{diam}P$; so
the quasi-periodicity gives $|\sigma(z)|\le\max_P|\sigma|\cdot\exp\bigl(c_\Lambda|\lambda|(|z_0|+|\lambda|/2)\bigr)
\le C'e^{\kappa'|z|^2}$.  Cauchy's estimate on the disc of radius $1$ about $z$ bounds the
first three derivatives of $\sigma$ at $z$ by $3!\,C'e^{\kappa'(|z|+1)^2}\le6C'e^{2\kappa'}e^{2\kappa'|z|^2}$.

\emph{Formal expansion and Frobenius} \cite[\S5]{Kat81}.  Let $p$ be a prime at which the model
\eqref{eq:12.1} has good reduction, $\mathcal E$ the resulting smooth proper model of $E$ over
$\Z_p$ with origin section $O$, and $\widehat{\mathcal E}=\operatorname{Spf}\Z_p[[t]]$ its formal
completion along $O$.  Formal expansion along $O$ is a map from $H^1_\dR(\mathcal E/\Z_p)$ to the
group of formal differentials $\sum c_nt^{n-1}dt$ with $c_n\in\Z_p$ modulo the differentials
$dh$, $h\in\Z_p[[t]]$ \cite[5.1, p.~186]{Kat81}.  By \cite[Lemma~5.8.2]{Kat81} (with \cite[5.7.6]{Kat81}),
applied over the perfect field $\F_p$, with both pointed schemes equal to $\mathcal E$, with $f_0$ the
absolute Frobenius of $\mathcal E_{\F_p}$ and with the lift
$t\mapsto t^p$ of $f_0$ to $\widehat{\mathcal E}$, this map carries $\varphi$ to pull-back by
$t\mapsto t^p$.  Since $H^1_\dR(\mathcal E/\Z_p)$ is torsion-free, it follows that for every class
$[\xi]\in H^1_\dR(\mathcal E/\Z_p)$, represented near $O$ by $\xi=\sum c_nt^{n-1}dt$, with
$\varphi[\xi]=u[\xi]$ in $H^1_\dR(E/\Q_p)$ for some $u\in\Z_p$,
\begin{equation}\label{eq:12.4}
  \sum_{n\ge1}c_n\bigl(p\,t^{pn-1}-u\,t^{n-1}\bigr)\,dt=dh\qquad\text{for some }h\in\Z_p[[t]] .
\end{equation}
This holds at every prime at which the model \eqref{eq:12.1} has good reduction
\cite[pp.~204--218]{Kat81}.

\emph{Supersingular primes.}  If $E$ has no complex multiplication, the set of supersingular primes
has natural density $0$: by \cite[\S8.2, Th\'eor\`eme~20, Corollaire~2, (245)]{Ser81} the number of
primes $p\le X$ with $a_p=0$ is $O\bigl(X/(\log X)^{3/2-\delta'}\bigr)$ for every $\delta'>0$, and for
a good prime $p\ge5$ supersingularity means $p\mid a_p$ \cite[Theorem~4.1]{Wat69}, which with
$|a_p|\le2\sqrt p<p$ forces $a_p=0$.

\emph{Complex multiplication.}  Let $E$ have complex multiplication by an order $\cO$ of an
imaginary quadratic field $\mathsf F$, that is $\End(E_{\Qbar})\cong\cO$.  For $\alpha\in\cO$ let $[\alpha]$ be the
endomorphism with $[\alpha]^*\omega=\alpha\,\omega$; an endomorphism of $E_\C$ is determined by its action on
$\omega=dz$ \cite[Theorem~16.4 and Corollary~16.2]{Sut25}.  For $\rho\in\Gal(\Qbar/\Q)$ the conjugate
$[\alpha]^\rho$ is an endomorphism of $E_{\Qbar}$ with $([\alpha]^\rho)^*\omega=\rho(\alpha)\,\omega$, because $\omega$ is
defined over $\Q$; hence $[\alpha]^\rho=[\rho(\alpha)]$.  Taking $\rho$ trivial on $\mathsf F$ shows that $[\alpha]$ is
defined over $\mathsf F$, and for the generator $s$ of $\Gal(\mathsf F/\Q)$ it gives $[\alpha]^s=[\bar\alpha]$ (see
also \cite[Theorem~II.2.2]{Sil94}).  A good prime $p\ge5$ is ordinary if and only if it splits in $\mathsf F$
\cite{Deu41}, \cite[Theorem~1.1]{Bla14}, \cite[8.0.3]{Kat76}.  If $E$ has good reduction at $p$ and $\mathsf F\subset\Q_p$, the
endomorphisms of $E_{\Q_p}$ extend to the smooth proper model over $\Z_p$ \cite{ST68,BLR90}.

\subsection{Non-integrality of the primitive}
\label{sec:12.3}

\begin{theorem}\label{thm:12.2}
Let $E$ be given by \eqref{eq:12.1}, let $c\in\Q$, and let $B_c$ be the set of primes $p$ at which
$\Psi_c(t)=\sum_{n\ge1}(b_n-c\,a_n)\,t^n/n$ is not $p$-integral.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\bar d(B_c)\ge1/2$: the upper natural density of $B_c$ among the primes is at least $1/2$;
\item $\underline d_{\log}(B_c)\ge1/6$, that is,
  $\displaystyle\liminf_{X\to\infty}\frac1{\log X}\sum_{p\in B_c,\ p\le X}\frac{\log p}p\ge\frac16$;
\item for every $\varepsilon\in(0,1/4]$ there are $C_2$ and $D_0$, depending only on
  $(a,b,c,\varepsilon)$, such that for every integer $D\ge D_0$ there are integers $n\ge T\ge
  \max(\varepsilon D^2,3D)$ with
  \begin{equation}\label{eq:12.5}
    \tfrac12\log(n/D)\le\lambda_{B_c}(n/D,n)+2\varepsilon\,\lambda_{B_c}(T/D,T)+C_2 .
  \end{equation}
\end{enumerate}
\end{theorem}

No hypothesis on the reduction of $E$, on complex multiplication or on $p$ enters: the theorem
concerns one power series with rational coefficients.  By Remark~\ref{rem:12.1}, (b) also
gives $\liminf_X(\log\log X)^{-1}\sum_{p\in B_c,\,p\le X}1/p\ge1/6$.

\subsubsection*{Three lemmas}

\begin{lemma}\label{lem:12.3}
For every $c\in\C$, the function $\widetilde\Psi_c$ of \eqref{eq:12.2} is transcendental over
$\C(\wp,\wp')$.  Consequently the functions $\wp^i(\wp'/2)^j\widetilde\Psi_c^{\,k}$
$(i\ge0,\ j\in\{0,1\},\ k\ge0)$ are linearly independent over $\C$.
\end{lemma}

\begin{proof}
Put $\mathcal F=\C(\wp,\wp')$ and $g=\zeta(z)+cz=-\wp'/(2\wp)-\widetilde\Psi_c$.  If $\widetilde\Psi_c$ is
algebraic over $\mathcal F$, so is $g$; let $Q\in\mathcal F[X]$ be its minimal polynomial.  For
$\lambda\in\Lambda$, translation by $\lambda$ fixes $\mathcal F$ and sends $g$ to $g+\chi(\lambda)$, where
$\chi(\lambda)=\eta_\Lambda(\lambda)+c\lambda$.  Applying the translation to $Q(g)=0$ shows that
$g+\chi(\lambda)$ is a root of $Q$, and by induction so is $g+m\chi(\lambda)$ for every $m\in\Z$.
As $Q$ has finitely many roots, $\chi(\lambda)=0$ for every $\lambda$.  For a basis
$\lambda_1,\lambda_2$ this gives
$\eta_\Lambda(\lambda_1)\lambda_2-\eta_\Lambda(\lambda_2)\lambda_1=-c\lambda_1\lambda_2+c\lambda_2\lambda_1=0$,
contradicting Legendre's relation.  For the second statement, a relation
$\sum_k\bigl(\sum_{i,j}\theta_{ijk}\wp^i(\wp'/2)^j\bigr)\widetilde\Psi_c^{\,k}=0$ has inner sums in
$\mathcal F$, so each inner sum vanishes; and $1,\wp'$ are linearly independent over $\C(\wp)$, since
$\wp'$ is odd and the elements of $\C(\wp)$ are even, while $\wp$ is transcendental over $\C$.
\end{proof}

\begin{lemma}\label{lem:12.4}
Write $c=c_1/c_0$ in lowest terms, $c_0\ge1$, and put $B=B_c$.  For integers $T,D\ge1$ put
\[
  e_p(T,D)=\max\Bigl\{\sum_{l=1}^{k}v_p(n_l):\ 0\le k\le D,\ n_l\ge1,\ n_1+\dots+n_k\le T\Bigr\},\qquad
  \Delta_B(T,D)=\prod_{p\in B}p^{e_p(T,D)} .
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $0\le k\le D$ and $0\le m\le T$, the number $c_0^D\,\Delta_B(T,D)\,[t^m](\Psi_c^{\,k})$ is an
integer.
\item If $T\ge3D$, then $\log\Delta_B(T,D)\le3T+T\,\lambda_B(T/D,T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\psi_n=(b_n-c\,a_n)/n$.  Since $b_1=0$ and $a_1=1$, $\psi_1=-c$, so every prime
dividing $c_0$ lies in $B$.  (i) If $p\notin B$, then $\psi_n\in\Z_p$ for all $n$ and $p\nmid c_0$.
If $p\in B$, then $v_p(c_0\psi_n)=v_p(c_0b_n-c_1a_n)-v_p(n)\ge-v_p(n)$.  The coefficient
$[t^m](\Psi_c^{\,k})$ is a sum of products $\psi_{n_1}\cdots\psi_{n_k}$ with $n_1+\dots+n_k=m\le T$,
and $c_0^k$ times such a product has $p$-adic valuation at least $-\sum_lv_p(n_l)\ge-e_p(T,D)$ for
$p\in B$, and at least $0$ for $p\notin B$.  The product defining $\Delta_B(T,D)$ is finite, as
$e_p(T,D)=0$ for $p>T$.

(ii) For $p=2$: $v_2(n)\le n/2$ for every $n\ge1$, so $e_2(T,D)\log2\le T$.  Let $p\ge3$, fix
$n_1,\dots,n_k$ as in the definition of $e_p(T,D)$, and let $k'$ be the number of $l$ with $p\mid n_l$.
Each such $n_l$ is at least $p$, so $k'\le K:=\min(D,\lfloor T/p\rfloor)$.  Since $p^{v_p(n)}\le n$, the
inequality of the arithmetic and geometric means gives
\[
  \sum_lv_p(n_l)\log p\le\sum_{p\mid n_l}\log n_l\le k'\log(T/k')\le K\log(T/K),
\]
because $s\mapsto s\log(T/s)$ increases on $(0,T/e]$ and $K\le T/3$ (as $K\le D\le T/3$).  If
$p\le T/D$, then $K=D$ and the bound is $D\log(T/D)$.  If $T/D<p\le T$, then $K\le T/p\le T/3$ and the
bound is at most $(T/p)\log p$.  If $p>T$, it is $0$.  Summing over $p\in B$: the primes $3\le p\le
T/D$ contribute at most $D\log(T/D)\cdot\pi(T/D)\le2T$, by Chebyshev's bound (applicable as
$T/D\ge3$), and the primes $T/D<p\le T$ contribute at most $T\lambda_B(T/D,T)$.
\end{proof}

\begin{lemma}\label{lem:12.5}
Let $D\ge1$, $I_D=\{(i,j,k):0\le i\le D,\ j\in\{0,1\},\ 0\le k\le D\}$, $N=2(D+1)^2=\#I_D$, and let
$\theta=(\theta_{ijk})\in\C^{I_D}$ with $H=\max|\theta_{ijk}|$.  Put
\[
  \Theta(t)=\sum_{(i,j,k)\in I_D}\theta_{ijk}\,x(t)^iy(t)^j\Psi_c(t)^k\in t^{-(2D+3)}\C[[t]],\qquad
  G(t)=t^{2D+3}\Theta(t)\in\C[[t]],
\]
\[
  \mathfrak G(z)=\sigma(z)^{2D+3}\bigl(\sigma(z)^2\wp(z)\bigr)^D
  \sum_{(i,j,k)\in I_D}\theta_{ijk}\,\wp(z)^i\bigl(\wp'(z)/2\bigr)^j\,\widetilde\Psi_c(z)^k .
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak G$ is entire, and $|\mathfrak G(z)|\le N\,H\,C_1^D(1+|z|)^D\exp(7\kappa_\Lambda D|z|^2)$
for all $z$, with $C_1=12\,C_\Lambda^7(1+2|c|)$.
\item If $G=g_nt^n+O(t^{n+1})$, then $\mathfrak G(z)=g_nz^n+O(z^{n+1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $A_2=\sigma^2\wp$, $A_3=\sigma^3\wp'$ and $A_4=\sigma^2\wp\,\widetilde\Psi_c$.  From
$\zeta=\sigma'/\sigma$ and $\wp=-\zeta'$,
\[
  A_2=\sigma'^2-\sigma\sigma'',\qquad A_3=3\sigma\sigma'\sigma''-\sigma^2\sigma'''-2\sigma'^3,
\]
\[
  A_4=-\frac{A_3}{2\sigma}-A_2\frac{\sigma'}{\sigma}-cz\,A_2=\tfrac12\bigl(\sigma\sigma'''-\sigma'\sigma''\bigr)-cz\,A_2 ;
\]
in the middle expression for $A_4$ the two terms $\pm\sigma'^3/\sigma$ cancel.  All three are
polynomials in $z,\sigma,\sigma',\sigma'',\sigma'''$, hence entire.  The $(i,j,k)$-term of $\mathfrak G$
is
\[
  \theta_{ijk}\,\sigma^{2D+3-2i-3j}A_2^{\,i+D-k}(A_3/2)^jA_4^{\,k},
\]
with all exponents $\ge0$.  With $r=|z|$, \eqref{eq:12.3} gives $|\sigma|\le C_\Lambda e^{\kappa r^2}$,
$|A_2|\le2C_\Lambda^2e^{2\kappa r^2}$, $|A_3|\le6C_\Lambda^3e^{3\kappa r^2}$ and
$|A_4|\le C_\Lambda^2(1+2|c|r)e^{2\kappa r^2}\le C_\Lambda^2(1+2|c|)(1+r)e^{2\kappa r^2}$, where
$\kappa=\kappa_\Lambda$.  The total exponent of $C_\Lambda$, and of $e^{\kappa r^2}$, in the bound for the
$(i,j,k)$-term is $(2D+3-2i-3j)+2(i+D-k)+3j+2k=4D+3\le7D$; the remaining factors are
$2^{i+D-k}\le4^D$, $3^j\le3^D$, $(1+2|c|)^k\le(1+2|c|)^D$ and $(1+r)^k\le(1+r)^D$.  As
$C_\Lambda\ge1$, each of the $N$ terms is at most $H\,(12\,C_\Lambda^7(1+2|c|))^D(1+r)^De^{7\kappa Dr^2}$.

(ii) Near $0$ one has $x(t(z))=\wp(z)$, $y(t(z))=\wp'(z)/2$ and $\Psi_c(t(z))=\widetilde\Psi_c(z)$ by
\eqref{eq:12.2}, so the sum in $\mathfrak G$ is
$\Theta(t(z))=g_n\,t(z)^{n-2D-3}(1+O(z))$; and $t(z)=z(1+O(z))$, $\sigma(z)=z(1+O(z))$,
$\sigma(z)^2\wp(z)\to1$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:12.2}(c)}

Fix $\varepsilon\in(0,1/4]$.  Fix $r_0\in(0,1)$ such that $1/v$ and $\Psi_c$ are holomorphic on
$|t|\le r_0$ (both series converge near $0$, the second by \eqref{eq:12.2}), and $M_0\ge1$ bounding
$|1/v|$ and $|\Psi_c|$ on $|t|=r_0$.  For an integer $D\ge1$ put $N=2(D+1)^2$ and
$T=\lceil\varepsilon D^2\rceil$.  Let $D_0=D_0(\varepsilon)$ be the least integer such that every
$D\ge D_0$ satisfies the three conditions
\begin{equation}\label{eq:12.6}
  D\ge3/\varepsilon,\qquad \lceil\varepsilon D^2\rceil\le2\varepsilon(D+1)^2,\qquad
  \log\bigl(2(D+1)^2\bigr)\le\varepsilon D^2 .
\end{equation}
For $D\ge D_0$ the first condition gives $T\ge3D$, the second gives $T\le\varepsilon N$, so that
$T/(N-T)\le\varepsilon/(1-\varepsilon)\le2\varepsilon$, and the third gives $\log N\le T$.

\emph{Step 1: the auxiliary polynomial.}  For $(i,j,k)\in I_D$ put
\[
  q_{ij}=t^{2D+3}x^iy^j=(-1)^j\,t^{2D+3-2i-3j}\,v^{-(i+j)}\in\Z[[t]] .
\]
Consider the $T$ linear equations in the $N$ unknowns $\theta_{ijk}$
\[
  \sum_{(i,j,k)\in I_D}\theta_{ijk}\,[t^m]\bigl(q_{ij}\Psi_c^{\,k}\bigr)=0,\qquad m=0,1,\dots,T-1,
\]
that is, $G(t)=O(t^T)$ in the notation of Lemma~\ref{lem:12.5}.  By
Lemma~\ref{lem:12.4}(i), and since $q_{ij}\in\Z[[t]]$, multiplying by
$c_0^D\Delta_{B_c}(T,D)$ makes all coefficients integers.  By Cauchy's estimate on $|t|=r_0$, where
$|q_{ij}|\le M_0^{D+1}$ and $|\Psi_c^{\,k}|\le M_0^D$,
$\bigl|[t^m](q_{ij}\Psi_c^{\,k})\bigr|\le M_0^{2D+1}r_0^{-T}$.  By Siegel's lemma there are integers
$\theta_{ijk}$, not all zero, solving the system, with
\begin{equation}\label{eq:12.7}
  \log H\le2\varepsilon\Bigl[\log N+D\log c_0+\log\Delta_{B_c}(T,D)+(2D+1)\log M_0+T\log(1/r_0)\Bigr] .
\end{equation}

\emph{Step 2: non-vanishing.}  If $G=0$, then $\Theta(t(z))=0$ near $z=0$, so the meromorphic function
$\sum\theta_{ijk}\wp^i(\wp'/2)^j\widetilde\Psi_c^{\,k}$ vanishes identically, contradicting
Lemma~\ref{lem:12.3}.  So $G\ne0$; let $n=\ord_tG\ge T$ and $g_n=[t^n]G\ne0$.

\emph{Step 3: the lower bound.}  The coefficient $[t^n](q_{ij}\Psi_c^{\,k})$ is a $\Z$-linear
combination of the $[t^m](\Psi_c^{\,k})$ with $m\le n$.  By Lemma~\ref{lem:12.4}(i) with $n$
in place of $T$, $c_0^D\Delta_{B_c}(n,D)\,g_n$ is a non-zero integer.  With
Lemma~\ref{lem:12.4}(ii) (as $n\ge T\ge3D$),
\begin{equation}\label{eq:12.8}
  \log|g_n|\ge-D\log c_0-3n-n\,\lambda_{B_c}(n/D,n) .
\end{equation}

\emph{Step 4: the upper bound.}  By Lemma~\ref{lem:12.5}, $\mathfrak G$ is entire with
$\mathfrak G(z)=g_nz^n+\cdots$, so $|g_n|\le R^{-n}\max_{|z|=R}|\mathfrak G(z)|$ for every $R>0$.  Take
$R=(n/(14\kappa_\Lambda D))^{1/2}$, so that $7\kappa_\Lambda DR^2=n/2$:
\begin{equation}\label{eq:12.9}
  \log|g_n|\le-\frac n2\log\frac n{14\kappa_\Lambda D}+\frac n2+\log N+\log H+D\log C_1+D\log(1+R) .
\end{equation}

\emph{Step 5.}  Combine \eqref{eq:12.8}, \eqref{eq:12.9}, \eqref{eq:12.7} and
Lemma~\ref{lem:12.4}(ii) for $\Delta_{B_c}(T,D)$.  Every term other than the three
displayed below is at most a constant times $n$, the constant depending on $(a,b,c,\varepsilon)$ only:
$D\le(T/\varepsilon)^{1/2}\le(n/\varepsilon)^{1/2}$, $\log N\le T\le n$,
$D\log(1+R)\le DR\le n^{3/4}(14\kappa_\Lambda)^{-1/2}\varepsilon^{-1/4}$, and $(n/2)|\log(14\kappa_\Lambda)|$,
$3n$, $D\log c_0$, $D\log C_1$, $(2D+1)\log M_0$ and $T\log(1/r_0)$ are each $O(n)$.  This gives
\[
  \frac n2\log\frac nD\le n\,\lambda_{B_c}(n/D,n)+2\varepsilon\,T\,\lambda_{B_c}(T/D,T)+C_2\,n,
\]
and dividing by $n$, with $T\le n$, gives \eqref{eq:12.5}.\qed

\subsubsection*{Proof of Theorem~\ref{thm:12.2}(a) and (b)}

\begin{lemma}\label{lem:12.6}
Let $\mathcal S$ be a set of primes.  If $\bar d(\mathcal S)<\gamma$, there is $C_{\mathcal S}$ with
$\lambda_{\mathcal S}(u,v)\le\gamma\log(v/u)+C_{\mathcal S}$ for all $1\le u\le v$.  For every
$\mathcal S$, $\lambda_{\mathcal S}(u,v)\le\log(v/u)+2C_M$.
\end{lemma}

\begin{proof}
The second statement is $\lambda_{\mathcal S}(u,v)\le\lambda(u,v)=\ell(v)-\ell(u)$ and Mertens' bound.
For the first we may take $\gamma\le1$.  Take $s_0\ge3$ with $\pi_{\mathcal S}(s)\le\gamma\,\pi(s)$ for
$s\ge s_0$, and put $f(s)=(\log s)/s$, which decreases on $[3,\infty)$.  For $s_0\le u\le v$, partial
summation gives
\begin{align*}
  \lambda_{\mathcal S}(u,v)&=f(v)\pi_{\mathcal S}(v)-f(u)\pi_{\mathcal S}(u)
    +\int_u^v\pi_{\mathcal S}(s)\bigl(-f'(s)\bigr)\,ds\\
  &\le\gamma\Bigl[f(v)\pi(v)+\int_u^v\pi(s)\bigl(-f'(s)\bigr)\,ds\Bigr]
  =\gamma\bigl[\lambda(u,v)+f(u)\pi(u)\bigr],
\end{align*}
which is at most $\gamma[\log(v/u)+2C_M+2]$ by Mertens' and Chebyshev's bounds.  For $u<s_0$ add
$\lambda(1,s_0)\le\log s_0+C_M$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:12.2}(a)}]
Suppose $\bar d(B_c)<1/2$.  Choose $\gamma$ with $\bar d(B_c)<\gamma<1/2$, and then
$\varepsilon\in(0,1/4]$ with $\gamma(1+2\varepsilon)<1/2$.  By \eqref{eq:12.5} and
Lemma~\ref{lem:12.6}, for every $D\ge D_0$,
\[
  \tfrac12\log(n/D)\le(1+2\varepsilon)\bigl(\gamma\log D+C_{B_c}\bigr)+C_2 .
\]
Since $n\ge T\ge\varepsilon D^2$, $\log(n/D)\ge\log(\varepsilon D)$, so
$\bigl(\tfrac12-\gamma(1+2\varepsilon)\bigr)\log D\le(1+2\varepsilon)C_{B_c}+C_2+\tfrac12\log(1/\varepsilon)$.
The right side does not depend on $D$, which gives a contradiction for $D$ large.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:12.2}(b)}]
Fix $\varepsilon$.  By \eqref{eq:12.5} and the second statement of Lemma~\ref{lem:12.6},
$\tfrac12\log(n/D)\le(1+2\varepsilon)(\log D+2C_M)+C_2$, so $n\le C_3D^{3+4\varepsilon}$ with $C_3$
depending on $(a,b,c,\varepsilon)$.  Both windows $(n/D,n]$ and $(T/D,T]$ lie in
$(\varepsilon D,C_3D^{3+4\varepsilon}]$, and by \eqref{eq:12.5} one of them carries
\[
  \lambda_{B_c}\ge\frac{\tfrac12\log(\varepsilon D)-C_2}{1+2\varepsilon} .
\]
So $\ell_{B_c}(C_3D^{3+4\varepsilon})\ge(\tfrac12\log(\varepsilon D)-C_2)/(1+2\varepsilon)$ for every
$D\ge D_0$.  Given $X$ large, take $D=\lfloor(X/C_3)^{1/(3+4\varepsilon)}\rfloor$; then
$\ell_{B_c}(X)\ge\log X/\bigl(2(1+2\varepsilon)(3+4\varepsilon)\bigr)-C_4$.  Let $X\to\infty$, then
$\varepsilon\to0$.
\end{proof}

\subsection{The unit-root line}
\label{sec:12.4}

\begin{lemma}\label{lem:12.7}
Let $p\ge5$ be a prime of good ordinary reduction for the model \eqref{eq:12.1}, and let
$c\in\Z_p$.  If $U_p=L_c\otimes\Q_p$, that is $x_p=c$, then $b_n-c\,a_n\in n\Z_p$ for every $n\ge1$;
that is, $\Psi_c\in\Z_p[[t]]$.
\end{lemma}

\begin{proof}
Let $\mathcal E$ be the smooth proper model over $\Z_p$, and cover it by $U_1=\mathcal E\smallsetminus O$
and $U_2=\mathcal E\smallsetminus\{x=0\}$; the closed subscheme $\{x=0\}$ lies in the affine part and
does not meet the origin section, so $O\subset U_2$.  The form $\eta=x\,dx/2y$ is regular on $U_1$,
the form $\eta'=\eta-d(y/x)$ is regular on $U_2$, and on $U_1\cap U_2$ they differ by $d(y/x)$ with
$y/x$ regular there.  So the pair $(\eta|_{U_1},\eta'|_{U_2})$ with the function $y/x$ on $U_1\cap U_2$
is an integral representative of $[\eta]$ in $H^1_\dR(\mathcal E/\Z_p)$.  Hence
$\xi=\eta'-c\,\omega$ represents the integral class $[\eta]-c[\omega]$ on the neighbourhood $U_2$ of
$O$, and its expansion at $O$ is $\sum_nc_nt^{n-1}dt$ with $c_n=b_n-c\,a_n\in\Z_p$.  Its class spans
$U_p$, so $\varphi[\xi]=u[\xi]$, where $u\in\Z_p^\times$ is the unit root of $X^2-a_pX+p$.  By
\eqref{eq:12.4} there is $h=\sum_mh_mt^m\in\Z_p[[t]]$ with
$\sum_nc_n\bigl(p\,t^{pn-1}-u\,t^{n-1}\bigr)dt=dh$.  Comparing the coefficients of $t^{m-1}$,
\[
  p\,c_{m/p}-u\,c_m=m\,h_m\qquad(\text{with }c_{m/p}=0\text{ when }p\nmid m).
\]
We show $v_p(c_m)\ge v_p(m)$ for all $m$, by induction on $v_p(m)$.  If $p\nmid m$ there is nothing to
prove.  If $m=pm'$, then $u\,c_m=p\,(c_{m'}-m'h_m)$, so
$v_p(c_m)\ge1+\min\bigl(v_p(c_{m'}),v_p(m')\bigr)\ge1+v_p(m')=v_p(m)$, using the claim for $m'$ and
that $u$ is a unit.
\end{proof}

For $c\in\Q$ put
\[
  S_c=\{\,p\ge5:\ E\text{ has good ordinary reduction at }p\text{ and }x_p=c\,\},
\]
the set of primes at which the unit-root line is the fixed rational line $L_c\otimes\Q_p$.

\begin{theorem}\label{thm:12.8}
Let $E$ be an elliptic curve over $\Q$ given by \eqref{eq:12.1}, and let $c\in\Q$.  Densities are
taken among all primes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $S_c\cap B_c$ is finite: it is contained in the set of primes that divide the
denominator of $c$ or at which the model \eqref{eq:12.1} does not have good reduction.  Hence
$\underline d(S_c)\le1/2$ and $\limsup_X\ell_{S_c}(X)/\log X\le5/6$.  So a fixed rational line other
than $\mathrm{Fil}$ is the unit-root line on a set of primes of lower density at most $1/2$.
\item If $E$ has no complex multiplication, the set
\[
  O_c=\{\,p:\ E\text{ has good ordinary reduction at }p\text{ and }U_p\ne L_c\otimes\Q_p\,\}
\]
has upper natural density at least $1/2$ and lower logarithmic density at least $1/6$.  In
particular it is infinite.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $p\in S_c$ be a prime that does not divide the denominator of $c$ and at which the model has
good reduction.  Then $c\in\Z_p$, and Lemma~\ref{lem:12.7} gives $\Psi_c\in\Z_p[[t]]$, that is
$p\notin B_c$.  The excluded primes form a finite set.  So
$\pi_{S_c}(X)\le\pi(X)-\pi_{B_c}(X)+O(1)$ and $\ell_{S_c}(X)\le\ell(X)-\ell_{B_c}(X)+O(1)$, with
$\ell(X)=\log X+O(1)$; apply Theorem~\ref{thm:12.2}(a) and~(b).

(b) A prime outside $O_c$ has bad reduction, or is supersingular, or is ordinary with
$U_p=L_c\otimes\Q_p$; in the last case it lies in $S_c$ or is $2$ or $3$.  Since $S_c\cap B_c$ is
finite by (a), $B_c\subset O_c\cup\mathrm{SS}\cup Z$ with $Z$ finite, where $\mathrm{SS}$ is the set of
supersingular primes.  As $E$ has no complex multiplication, $\mathrm{SS}$ has natural density $0$
(\S\ref{sec:12.2}); then Lemma~\ref{lem:12.6}, applied with every $\gamma>0$, gives
$\ell_{\mathrm{SS}}(X)=o(\log X)$.  Upper natural density is subadditive, so
$\bar d(O_c)\ge\bar d(B_c)\ge1/2$; and $\ell_{B_c}\le\ell_{O_c}+\ell_{\mathrm{SS}}+O(1)$ gives
$\underline d_{\log}(O_c)\ge\underline d_{\log}(B_c)\ge1/6$.
\end{proof}

\begin{remark}\label{rem:12.9}
Theorem~\ref{thm:12.8} is a statement about the values of Katz's $p$-adic Eisenstein series
of weight two.  At a prime $p$ at which the model \eqref{eq:12.1} has good ordinary reduction, Katz
defines the value $E_{2,p}(E,\omega)\in\Q_p$ through the unit-root splitting of $H^1_\dR(E/\Q_p)$: for the
model $Y^2=4x^3-g_2x-g_3$ with $Y=2y$, so that $\omega=dx/Y$ and $\eta=x\,dx/Y$, and for any non-zero
$\varpi\in U_p$,
\[
  E_{2,p}(E,\omega)=12\,\frac{\langle \varpi,\eta\rangle_\dR}{\langle \varpi,\omega\rangle_\dR},
\]
where $\langle\ ,\ \rangle_\dR$ is the cup-product pairing and Katz's Frobenius is, for the base $\Q_p$, the
map $\varphi$ \cite[5.10.5--5.10.6, p.~516]{Kat76} (Katz's model, basis and pairing are fixed on
\cite[p.~512]{Kat76}); as a $p$-adic modular form of weight two, $E_{2,p}$ has $q$-expansion
$1-24\sum_{n\ge1}\bigl(\sum_{d\mid n}d\bigr)q^n$ \cite[Lemma~5.7.8, p.~512]{Kat76} (see also
\cite[(A2.4.1), (A2.4.3), pp.~179--180]{Kat73a}).  Equivalently \cite[(5.7.11), p.~512]{Kat76}, $U_p$ is
spanned by $\eta-\tfrac1{12}E_{2,p}(E,\omega)\,\omega$.  Hence $x_p=E_{2,p}(E,\omega)/12$, and
$U_p\ne L_c\otimes\Q_p$ says exactly that $E_{2,p}(E,\omega)\ne12c$.  Thus
Theorem~\ref{thm:12.8}(b) says that for $E$ without complex multiplication and every
$r\in\Q$, the primes at which the model has good ordinary reduction and $E_{2,p}(E,\omega)\ne r$ have upper natural density at least $1/2$
and lower logarithmic density at least $1/6$; and (a) says that for every $E$ over $\Q$ the primes
$p\ge5$ at which the model has good ordinary reduction and $E_{2,p}(E,\omega)=r$ have lower density at most
$1/2$ among all primes.  Here $r=12c$, and the case $c=0$ is the vanishing of $E_{2,p}(E,\omega)$.
For $E$ without complex multiplication, \hyperref[lab:37.3]{the corollary on Katz's Eisenstein series} in \S\ref{sec:37.3} shows more, by the method of
Section~\ref{sec:37}: $E_{2,p}(E,\omega)$ is transcendental at every prime $p\ge5$ of good ordinary
reduction, so it equals no rational, and no algebraic, number $r$.
\end{remark}

\begin{proposition}\label{prop:12.10}
Let $c\in\Qbar$ have degree $d\ge2$ over $\Q$, with minimal polynomial $m_c$, and fix embeddings
$\iota_p\colon\Qbar\to\overline{\Q}_p$.  Put $S_c=\{p:\ E\text{ has good ordinary reduction at }p
\text{ and }x_p=\iota_p(c)\}$.  Then $S_c$ is contained in the set of primes $p$ at which $m_c$ has a
root in $\Q_p$, which has natural density $1-\nu$, where $\nu>0$ is the proportion of fixed-point-free
elements in the Galois group $G$ of $m_c$ acting on its roots; $\nu\ge1/|G|$, and $\nu=1/2$ for $d=2$.
So $\bar d(S_c)\le1-\nu<1$.
\end{proposition}

\begin{proof}
Since $x_p\in\Q_p$, $x_p=\iota_p(c)$ forces $\iota_p(c)\in\Q_p$, a root of $m_c$ in $\Q_p$.  Let $L$ be
the splitting field of $m_c$ and $G=\Gal(L/\Q)$.  Let $p$ be unramified in $L$ and
$j\colon L\to\overline{\Q}_p$ an embedding; the closure of $j(L)$ is the completion $L_{\mathfrak P}$ at
the prime $\mathfrak P=j^{-1}(\mathfrak m)$, and $j$ identifies the decomposition group
$D_{\mathfrak P}$, generated by the Frobenius element $\Fr_{\mathfrak P}$, with $\Gal(L_{\mathfrak P}/\Q_p)$.
A root $\alpha\in L$ of $m_c$ has $j(\alpha)\in\Q_p$ exactly when $\Fr_{\mathfrak P}(\alpha)=\alpha$.  So
$m_c$ has a root in $\Q_p$ exactly when the Frobenius class at $p$ has a fixed point on the roots, a
condition on the conjugacy class.  By Chebotarev's theorem \cite[\S2.1, Th\'eor\`eme~1]{Ser81} the set
of such $p$ has natural density $|C|/|G|=1-\nu$, where $C$ is the set of elements with a fixed point;
the finitely many ramified primes do not change it.  The group $G$ acts transitively on the $d\ge2$
roots, and its rank is at least $2$, so by \cite[Proposition]{CC92} at least $|G|/d\ge1$ of its
elements are fixed-point-free; hence $\nu\ge1/|G|$.  For $d=2$, $G$ has order $2$ and its non-trivial
element is fixed-point-free, so $\nu=1/2$.
\end{proof}

The proposition uses nothing about $E$ beyond $x_p\in\Q_p$.

\subsection{Curves with complex multiplication}
\label{sec:12.5}

\begin{proposition}\label{prop:12.11}
Let $E$ over $\Q$, given by \eqref{eq:12.1}, have complex multiplication by an order $\cO$ of the
imaginary quadratic field $\mathsf F$.  There is $c_E\in\Q$ such that $x_p=c_E$ for every prime $p\ge5$
of good reduction that splits in $\mathsf F$.  Consequently, with densities among all primes:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S_{c_E}$ is the set of good split primes $p\ge5$, of natural density exactly $1/2$;
\item $B_{c_E}$ is contained in the set of primes inert in $\mathsf F$ together with a finite set,
and $\bar d(B_{c_E})=1/2$ exactly.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\alpha\in\cO\smallsetminus\Z$, normalized by $[\alpha]^*\omega=\alpha\,\omega$.  On
$H^1_\dR(E/\mathsf F)$, $[\alpha]^*$ acts on $\mathrm{Fil}\otimes\mathsf F$ by $\alpha$, and its
determinant is $\deg[\alpha]=\alpha\bar\alpha$, so it acts on the quotient by $\bar\alpha$.  As
$\alpha\notin\Q$, $\bar\alpha\ne\alpha$, and $[\alpha]^*$ has a second eigenline $L_-\ne\mathrm{Fil}\otimes\mathsf F$,
with eigenvalue $\bar\alpha$.

\emph{$L_-$ is defined over $\Q$.}  Let $s$ generate $\Gal(\mathsf F/\Q)$, acting on
$H^1_\dR(E/\mathsf F)=H^1_\dR(E/\Q)\otimes\mathsf F$ through the second factor.  By
\S\ref{sec:12.2}, $s\circ[\alpha]^*\circ s^{-1}=[\bar\alpha]^*=\tr(\alpha)-[\alpha]^*$.  If
$[\alpha]^*v=\bar\alpha v$, then $[\bar\alpha]^*s(v)=s(\bar\alpha v)=\alpha\,s(v)$, so
$[\alpha]^*s(v)=\bar\alpha\,s(v)$ and $s(v)\in L_-$.  So $L_-=\mathsf F v$ is stable under $s$:
$s(v)=\lambda v$ with $\lambda\in\mathsf F^\times$, and $v=s^2(v)=s(\lambda)\lambda v$, so
$\lambda\,s(\lambda)=1$.  Put $\mu=1+\lambda$ if $\lambda\ne-1$, and $\mu=\vartheta-s(\vartheta)$ for a
generator $\vartheta$ of $\mathsf F$ over $\Q$ if $\lambda=-1$; in both cases $\mu\ne0$ and
$\mu=\lambda\,s(\mu)$, so $s(\mu v)=s(\mu)\lambda v=\mu v$.  Hence $\mu v\in H^1_\dR(E/\Q)$, and
$L_-=L'\otimes\mathsf F$ with $L'=\Q\mu v$, a line other than $\mathrm{Fil}$; so
$L_-=L_{c_E}\otimes\mathsf F$ with $c_E\in\Q$.

\emph{The split primes.}  Let $p\ge5$ be a prime of good reduction that splits in $\mathsf F$.  Then
$\mathsf F\subset\Q_p$, $[\alpha]$ extends to an endomorphism of the smooth proper model over $\Z_p$
(\S\ref{sec:12.2}), and $[\alpha]^*$ commutes with $\varphi$, which is pull-back by the absolute
Frobenius of the reduction, by functoriality of crystalline cohomology.  So both eigenlines of
$[\alpha]^*$ in $H^1_\dR(E/\Q_p)$, namely $\mathrm{Fil}\otimes\Q_p$ and $L_-\otimes_{\mathsf F}\Q_p$, are
$\varphi$-stable.  The prime $p$ is ordinary (\S\ref{sec:12.2}), so $\varphi$ has the two
distinct eigenvalues $u$ and $p/u$, and its stable lines are exactly $U_p$ and the slope-one line.
Since $\mathrm{Fil}\otimes\Q_p\ne U_p$ (\S\ref{sec:12.1}), $\mathrm{Fil}\otimes\Q_p$ is the
slope-one line and $L_-\otimes_{\mathsf F}\Q_p=U_p$, that is $x_p=c_E$.

\emph{Densities.}  A good prime $p\ge5$ that does not split in $\mathsf F$ is supersingular
(\S\ref{sec:12.2}), so it is not in $S_{c_E}$; hence $S_{c_E}$ is exactly the set of good split
primes $p\ge5$.  The primes that split in $\mathsf F$ have natural density $1/2$
\cite[\S2.1, Th\'eor\`eme~1]{Ser81}, and finitely many primes are bad or smaller than $5$; this is
(i).  By Theorem~\ref{thm:12.8}(a), $S_{c_E}\cap B_{c_E}$ is finite, so $B_{c_E}$ is contained in
the inert primes together with a finite set, and $\bar d(B_{c_E})\le1/2$; Theorem~\ref{thm:12.2}(a)
gives $\bar d(B_{c_E})\ge1/2$.
\end{proof}

\begin{remark}\label{rem:12.12}
Proposition~\ref{prop:12.11} shows that the constant $1/2$ in Theorem~\ref{thm:12.2}(a) and in
Theorem~\ref{thm:12.8}(a) cannot be improved in statements that cover every elliptic curve over
$\Q$ and count densities among all primes.  The curves of Proposition~\ref{prop:12.11}, which have
complex multiplication, attain it, and for them the bound is the density of the ordinary primes: the
equality $U_p=L_{c_E}\otimes\Q_p$ holds at every ordinary prime $p\ge5$ of such a curve, so Theorem~\ref{thm:12.8}(a)
holds in the convention of all primes and not in that of ordinary primes.  For curves without complex
multiplication the two conventions agree, because the supersingular primes have density $0$.
Proposition~\ref{prop:12.11} concerns curves with complex multiplication only.  For a curve without complex
multiplication, Theorem~\ref{thm:37.1} of Part~\ref{part:VIII}, proved by Hecke packets and not used in this
part, gives more than Theorem~\ref{thm:12.8}(b): at every prime $p\ge5$ at which the model
\eqref{eq:12.1} has good ordinary reduction, $U_p$ is not defined over $\Qbar$, so $U_p\ne L_c\otimes\Q_p$ for
every $c\in\Q$, and every such prime lies in $O_c$.  Indeed every element of $\End^0$ of the reduction that
is not in $\Q$ commutes with a power of the crystalline Frobenius, so its action through the comparison preserves
$U_p$, while it is not the specialization of an endomorphism of $E$; by that theorem it has no algebraic
eigenline.
\end{remark}

\subsection{Related results}
\label{sec:12.6}

That the unit-root line of a curve with complex multiplication is the same rational line at every
good split prime $p\ge5$ is classical: in Katz's language, at an ordinary point with complex
multiplication the $p$-adic Eisenstein series $E_{2,p}$ takes an algebraic value, the value of the
real-analytic Eisenstein series of weight two, and the unit-root line is the eigenline of $[\alpha]^*$
for the eigenvalue $\bar\alpha$ \cite[\S8.0, 8.0.9--8.0.13, pp.~531--533]{Kat76}.  Katz \cite[\S4, Lemma~4.1 and p.~7]{Kat21} records, for
curves over $\Q$ with complex multiplication, that the unit-root direction modulo $p$ is given by one
constant at every good ordinary prime, and tabulates the constant for thirteen curves; in
\cite[\S5]{Kat21} he reports numerical experiments on the distribution of the unit-root direction for
curves without complex multiplication.  Mohajer \cite[Theorem~7.1]{Moh26} shows, for curves with good ordinary
reduction at $p\ge5$, that the standard quasi-period row is rational precisely at a zero of $E_{2,p}$;
Sebbar and Besrour \cite[Corollary~3.8, Corollary~3.10 and Theorem~D]{SB26} show that for $p\ge5$ the zeros of $E_2$ on good
ordinary curves have exactly $\lfloor p/12\rfloor+1$ distinct $j$-invariants, lying in finite
unramified extensions of $\Q_p$, and that the only zeros with complex multiplication have $j=0$ or
$1728$.  The results of \cite{Moh26} and \cite{SB26} concern one prime at a time.  Sebbar and Besrour ask
whether $E_2$ can vanish at an elliptic curve over $\Qbar$ without complex multiplication, with good
ordinary reduction and an algebraic differential \cite[Question~8.13]{SB26}, and Mohajer asks
whether the $j$-invariant of the zero of $E_{2,11}$ without complex multiplication is algebraic
\cite[Question~10.11]{Moh26}; each deduces the answer from a conjecture on $p$-adic periods
\cite[Proposition~8.12]{SB26}, \cite[Proposition~10.10]{Moh26}.  \hyperref[lab:37.3]{The corollary on Katz's Eisenstein series} in \S\ref{sec:37.3}, which
is proved in Section~\ref{sec:37} and does not use this section, answers both: for an elliptic curve
over $k_0$ without complex multiplication the unit-root line is not algebraic at any prime of good
ordinary reduction, and $E_{2,p}(E,\omega)$ is transcendental for $p\ge5$.  For $E$ over $\Q$ without
complex multiplication this means that $S_c$ is empty for every algebraic $c$ and that $O_c$ is the
set of all primes of good ordinary reduction, which contains Theorem~\ref{thm:12.8}(b) and
Proposition~\ref{prop:12.10} for such curves.  Theorem~\ref{thm:12.2}, the case of complex
multiplication in Theorem~\ref{thm:12.8}(a), and Proposition~\ref{prop:12.11} are not consequences of
it.  We did not find a statement on the density of the
sets of primes considered in this section in the works cited here.

\part{Abelian varieties}\label{part:V}
This part proves Theorem~\ref{thm:A} for every abelian variety with potentially good reduction
(Sections~\ref{sec:13}--\ref{sec:20}), quotes the case of complex multiplication in the
framework of Ancona and Fr\u{a}\c{t}il\u{a} at the hypotheses of \cite{Bak26b} (Section~\ref{sec:21}),
and applies Theorem~\ref{thm:13.2} to the Hesse pencil (Section~\ref{sec:22},
Theorem~\ref{thm:F}).  Section~\ref{sec:23} treats central avatars of motives of abelian type and their
reduction, and proves that every motive of abelian type over a number field that is unramified at the place
above $p$ has a central avatar that is inertially rigid there (Theorem~\ref{thm:23.40}).

\section{The theorem for abelian varieties}
\label{sec:13}

In this part $k_0=\Qbar$ with the embeddings of \S\ref{sec:1.1}, and $v_p$ denotes the
place of $k_0$ determined by $k_0\hookrightarrow\Cp$.  Realizations are covariant, as in
\S\ref{sec:5.2}.  The symbols of Theorem~\ref{thm:3.1} and of
Lemma~\ref{lem:4.1} keep their meaning; the symbols introduced below are local to this part.

\subsection{Reduction and realizations}
\label{sec:13.1}

Let $A$ be an abelian variety over $k_0$ of dimension $g_A\ge1$.  We say that $A$ has
\emph{potentially good reduction at $v_p$} if there are a number field $F_A\subset k_0$ and an
abelian variety $A_1$ over $F_A$ with $A_1\otimes_{F_A}k_0\cong A$ which has good reduction at
the place of $F_A$ below $v_p$.  Let $\mathcal A_1$ be the abelian scheme over the localization
of $\cO_{F_A}$ at that place with generic fibre $A_1$, let $\kappa_1$ be its residue field, and
let $C=\mathcal A_1\otimes\overline\kappa_1$, where $\overline\kappa_1\subset\Fpbar$ is the residue
field of $v_p$.  We call $C$ the \emph{reduction} of $A$.  Up to isomorphism it does not depend
on $(F_A,A_1)$: two such models become isomorphic over a finite extension of their fields of
definition, an abelian scheme over a discrete valuation ring is the N\'eron model of its generic
fibre \cite[\S1.2, Proposition~8]{BLR90}, \cite[Theorem~3.7 and the sentence after it]{Lor17},
so an isomorphism of generic fibres extends to the abelian schemes, and the base change of an
abelian scheme to a finite extension of the base is again an abelian scheme.

We use the following realizations of $A$, all of dimension $2g_A$:
\begin{itemize}
\item $V_B=H_1(A(\C),\Q)$, with the lattice $H_1(A(\C),\Z)$, through $k_0\hookrightarrow\C$;
\item $V_\dR=\Lie A^\natural$, the Lie algebra of the universal vector extension, a $k_0$-space in
  canonical duality with $H^1_\dR(A/k_0)$ \cite[Propositions~2.4 and~2.7]{FM22}, \cite[Ch.~I]{MM74};
\item for a prime $\ell\ne p$, $V_\ell=T_\ell(C)\otimes\Q_\ell$, identified with $T_\ell(A)\otimes\Q_\ell$
  by reduction at $v_p$, and with $V_B\otimes\Q_\ell$ by the comparison of Betti and \'etale homology
  through $k_0\hookrightarrow\C$;
\item $V_\crys=H^1_\crys(\mathcal A_1\otimes\kappa_1/W(\kappa_1))^\vee\otimes_{W(\kappa_1)}K_1$, with
  $K_1=W(\kappa_1)[1/p]\subset\Cp$.
\end{itemize}
The comparisons are the period matrix $V_B\otimes\C\cong V_\dR\otimes_{k_0}\C$ of
\S\ref{sec:2.3} and the comparison of Berthelot and Ogus
\[
  c_A\colon V_\dR\otimes_{k_0}\Cp\xrightarrow{\ \sim\ }V_\crys\otimes_{K_1}\Cp
\]
of \S\ref{sec:4.1}\textup{(H7)}, for the abelian scheme $\mathcal A_1$ over the ring of
integers of the completion of $F_A$; by \cite[(2.7)]{BO83} it does not depend on the choice of
$(F_A,A_1)$ after the identifications above.

For $a,b\ge0$ write $T^{a,b}(V)=V^{\otimes a}\otimes(V^\vee)^{\otimes b}$ in each realization.  We
fix a polarization of $A$.  In each realization it is an alternating form $\psi$ on $V$ with values in the Tate object,
namely the first Chern class $c_1(L)$, in $H^2=\Lambda^2H^1=\Lambda^2V^\vee$ twisted by the Tate
object, of an ample invertible sheaf $L$ that defines the polarization (on the special side, of
the reduction of $L$; in the crystalline realization in the normalization of the crystalline
class of cycles fixed in \S\ref{sec:15.3}); here $x\wedge y$ is read as the form
$(u,v)\mapsto x(u)y(v)-x(v)y(u)$.  We identify $V$ with $V^\vee$ twisted by the Tate object by
$v\mapsto\psi(-,v)$, so that $T^{1,1}(V)=\End(V)$ is identified with the forms
$(x,y)\mapsto\psi(x,ey)$ and the identity with $\psi$; and the K\"unneth summand $H^1\otimes H^1$
of $H^2(C\times C)$ with the bilinear forms on $V$, by $\pr_1^*x\cup\pr_2^*y\mapsto((u,v)\mapsto x(u)y(v))$.
If $\psi^\sharp$ is the inverse bivector, then
$\psi\circ\psi^\sharp=2g_A$ on the Tate object; so the Tate object is a direct summand of
$\Lambda^2V\subset T^{2,0}(V)$, compatibly with the comparisons, and every Tate twist of a space
$T^{a,b}(V)$ is a direct summand of a space $T^{a',b'}(V)$.  We use only the spaces $T^{a,b}$.

\subsection{Hodge tensors, special tensors and readings}
\label{sec:13.2}

\emph{The generic side.}  The Mumford--Tate group $G_A\subset\GL(V_B)$ is the smallest algebraic
subgroup defined over $\Q$ whose group of real points contains the image of the homomorphism
$\C^\times\to\GL(V_B\otimes\R)$ that defines the Hodge structure.  It is connected and reductive,
it contains the homotheties, and it is the subgroup of $\GL(V_B)$ that fixes every element of the
spaces $T^{a,b}(V_B)$ fixed by $G_A$ \cite[I, Propositions~3.1(c), 3.4 and~3.6, pp.~40, 43--44]{DMOS82}.
In \cite[I, pp.~42--43]{DMOS82} this group is defined inside $\GL(V_B)\times\mathbb G_m$, and Proposition~3.4
there characterizes it by the Hodge cocharacter $\mu$, whose product with $\bar\mu$ is the homomorphism that
defines the Hodge structure.  The projection to $\GL(V_B)$ is a closed
immersion on it, since its elements multiply the polarization by the scalar of the second factor, and its image
is $G_A$, since a subgroup defined over $\Q$ contains $\mu$ if and only if it contains $\bar\mu$, that is, if and
only if its real points contain the image of $\C^\times$; the factor $\mathbb G_m$ acts trivially on the spaces
$T^{a,b}(V_B)$.  The statements of \cite{DMOS82} cited here and in \S\ref{sec:17.3} are used through
this isomorphism.
The elements of $T^{a,b}(V_B)$ fixed by $G_A$ are the \emph{Hodge tensors} of $A$; since $G_A$
contains the homotheties, they lie in the spaces $T^{a,a}(V_B)$.  Through the polarization and the
K\"unneth formula a Hodge tensor in $T^{a,a}(V_B)$ is a Hodge class on $A^{2a}$, and every such class
is absolutely Hodge \cite[I, Theorem~2.11 and Remark~2.10(a), pp.~35--36]{DMOS82}: its image $s_\dR$
under the complex comparison lies in $T^{a,a}(V_\dR)$ \cite[I, Proposition~2.9(a), p.~34]{DMOS82}, and
its image $s_\ell$ in $T^{a,a}(V_\ell)$ is fixed by an open subgroup of the Galois group of every field
of definition of $A$ \cite[I, Proposition~2.9(b), p.~34]{DMOS82}.

\emph{The special side.}  Through the polarization, $V^\vee\cong V\otimes(\text{Tate object})^{-1}$,
so $T^{a,a}(V)$ is identified with $(V^\vee)^{\otimes2a}$ twisted by the $a$-th power of the Tate
object, which by the K\"unneth formula is the summand of type $(1,\dots,1)$ of the cohomology in
degree $2a$ of $C^{2a}$, twisted by $a$, in the $\ell$-adic and the crystalline realization.
In the crystalline realization we use the K\"unneth formula and $H^*=\Lambda^*H^1$ in the following
form: the comparison of Berthelot and Ogus between $H^*_\crys(\mathcal A_1^m\otimes\kappa_1/W(\kappa_1))
\otimes K_v$ and $H^*_\dR(A_1^m\otimes K_v)$, for the completion $K_v$ of $F_A$ at the place below $v_p$, is
compatible with pull-backs and cup products \cite[Corollary~11.6 and its proof, pp.~61--62]{IIK21}; the
K\"unneth maps $(\xi,\zeta)\mapsto\pr_1^*\xi\cup\pr_2^*\zeta$ and the cup-product maps $\Lambda^rH^1\to H^r$
therefore correspond, and in de Rham cohomology in characteristic zero they are isomorphisms
\cite[Lemma~50.8.2, Tag~0FMB]{Stacks}, \cite[I, Lemma~12.2, p.~55]{Mil08}, the second because
$\dim H^1_\dR(A_1^m\otimes K_v)=2mg_A$, the dimension of $V_\dR$ in \S\ref{sec:13.1} for $A^m$, de Rham
cohomology commuting with extension of the base field \cite[Lemma~50.3.5, Tag~0FM0]{Stacks}; an isomorphism after
the field extension $K_v/K_1$ is one before it.
A \emph{special tensor} in $T^{a,a}(V_\ell)$, respectively in $T^{a,a}(V_\crys)\otimes_{K_1}\breve
K_1$, where $\breve K_1\subset\Cp$ is the union of the fields $W(\kappa')[1/p]$ for finite extensions
$\kappa'$ of $\kappa_1$ in $\overline\kappa_1$, is an element of the $\Q$-span of the $\ell$-adic,
respectively crystalline, classes of algebraic cycles of codimension $a$ on $C^{2a}$ that lies in
this summand.  Here an algebraic cycle on $C^{2a}$ is defined over a finite extension of $\kappa_1$,
and its crystalline class lies in the crystalline cohomology of the base change of
$\mathcal A_1^{2a}\otimes\kappa_1$, which is that of $\mathcal A_1^{2a}\otimes\kappa_1$ tensored with
$W(\kappa')[1/p]$.  The \emph{special endomorphisms} are the elements of
\[
  \mathcal S_A=\End^0(C)=\End_{\overline\kappa_1}(C)\otimes\Q ,
\]
acting on every realization by covariant functoriality; the action of an endomorphism is a
special tensor in $T^{1,1}(V)=\End(V)$, namely the class of the divisor on $C\times C$ attached
to it through the polarization (Lemma~\ref{lem:15.19}(b)), and composition of endomorphisms is
composition of these tensors.  Pull-back on cohomology reverses composition, so on cohomology one obtains the
opposite algebra, as in \S\ref{sec:1.1}.

\emph{The Frobenius torus.}  Choose a finite extension $\kappa_2$ of $\kappa_1$ in
$\overline\kappa_1$ over which every endomorphism of $C$ is defined, and let $\pi_C\in\End(C)$ be
the Frobenius endomorphism of $\mathcal A_1\otimes\kappa_2$ relative to $\kappa_2$.  It is central
in $\End(C)$.  In every realization the \emph{connected Frobenius torus} of $C$ is the identity
component of the Zariski closure of the group generated by $\pi_C$; it does not depend on the
choice of $\kappa_2$, because replacing $\kappa_2$ by a finite extension replaces $\pi_C$ by a
power, and the Zariski closure of the group generated by a power of $\pi_C$ has finite index in
the Zariski closure of the group generated by $\pi_C$.  It is a torus: $\Q[\pi_C]$ is the centre of the
semisimple algebra $\End^0(\mathcal A_1\otimes\kappa_2)$ \cite[Theorem~2(a), p.~140]{Tat66}, hence a product
of fields, so the minimal polynomial of $\pi_C$ over $\Q$ has distinct roots and $\pi_C$ acts semisimply in
every realization; and it contains the homotheties: if a character of
the diagonal torus of an eigenbasis of $\pi_C$ is trivial on it, then it has finite order on
the Zariski closure of the group generated by $\pi_C$, so the corresponding monomial
$\prod_i\alpha_i^{n_i}$ in the eigenvalues $\alpha_i$ of $\pi_C$ is a root of unity, while every
$\alpha_i$ has absolute value $|\kappa_2|^{1/2}$ at every complex embedding, by Weil's theorem
\cite[II, Theorem~1.1(b), p.~75]{Mil08};
so $\sum_in_i=0$, the character is trivial on the homotheties, and the homotheties lie in the
torus, which is the intersection of the kernels of the characters trivial on it.  In
\S\ref{sec:15} we realize this torus, for all realizations at once, as a subtorus $H_C$ of
$G_{A,k_0}$.

\emph{Readings.}  For a special tensor $s\in T^{a,a}(V_\crys)\otimes\breve K_1$ and a $k_0$-linear form
$\xi$ on $T^{a,a}(V_\dR)$, the \emph{reading} of $(s,\xi)$ is
\[
  \xi\bigl(c_A^{-1}s\bigr)\in\Cp ,
\]
where $c_A^{-1}$ acts on tensors.  Let $\mathcal P(A)\subset\Cp$ be the $k_0$-algebra generated by
all readings.  A change of the algebraic frames, or of the $\Q$-basis of the special tensors,
replaces the readings by $k_0$-linear combinations of readings, so $\mathcal P(A)$ does not depend
on these choices.  For the special endomorphisms, the readings are the entries of the matrices
of $c_A^{-1}ac_A$, $a\in\mathcal S_A$, in an algebraic basis of $V_\dR$; for an elliptic curve
without complex multiplication with supersingular reduction they are, up to transposition, the
entries of the frame $z$ of \S\ref{sec:1.1} (\S\ref{sec:5.2}).

\emph{All algebraic classes.}  The readings of the special tensors span over $k_0$ the same spaces of
numbers as the periods of the classes of all algebraic cycles on all powers of $C$.

\begin{lemma}\label{lem:13.1}
Let $r\ge0$.  For $m\ge1$ write
$H^{2r}_\crys(C^m)=H^{2r}_\crys(\mathcal A_1^m\otimes\kappa_1/W(\kappa_1))\otimes_{W(\kappa_1)}\breve K_1$, let
$\mathcal Y^r(C^m)\subset H^{2r}_\crys(C^m)$ be the $\Q$-span of the crystalline classes, in the
normalization of \S\ref{sec:15.3}, of the algebraic cycles of codimension $r$ on $C^m$, and let
\[
  \sigma_m\colon H^{2r}_\dR(A^m/k_0)\otimes_{k_0}\Cp\xrightarrow{\ \sim\ }H^{2r}_\crys(C^m)\otimes_{\breve K_1}\Cp
\]
be the comparison of Berthelot and Ogus for $\mathcal A_1^m$, as in the proof below.  The \emph{periods of
the algebraic classes of degree $2r$ on $C^m$} are the numbers $\eta(\sigma_m^{-1}z)$, where
$z\in\mathcal Y^r(C^m)$ and $\eta$ is a $k_0$-linear form on $H^{2r}_\dR(A^m/k_0)$, extended
$\Cp$-linearly; they are the $k_0$-linear combinations of the coordinates of the vectors $\sigma_m^{-1}z$ in
a $k_0$-basis of $H^{2r}_\dR(A^m/k_0)$.  Let $\Pi_r(A)\subset\Cp$ be the $k_0$-span of these numbers for all
$m\ge1$.  Then $\Pi_0(A)=k_0$, and for every $r\ge1$ the space $\Pi_r(A)$ is the $k_0$-span of the readings
of the special tensors in $T^{r,r}(V_\crys)\otimes_{K_1}\breve K_1$.  Hence the $k_0$-algebra generated by
the periods of the algebraic classes of all degrees on all powers of $C$ is $\mathcal P(A)$, and the field
that these periods generate over $k_0$ is the field generated over $k_0$ by the readings of all special
tensors of $A$.
\end{lemma}

The lemma uses \S\ref{sec:15.3}, Lemma~\ref{lem:15.19}, Theorem~\ref{thm:15.1},
Corollary~\ref{cor:15.2} and Lemma~\ref{lem:15.20} of \S\ref{sec:15}, whose proofs do not use it.

\begin{proof}
Let $K_v$ be the completion of $F_A$ at the place below $v_p$, as in the paragraph on the crystalline
realization above, and $\cO_v$ its ring of integers.  The symbols $\sigma_N$, $\boxtimes$, $H^I$, $j_R$, $h$,
$\Sigma_L$, $e_l$, $Q$, $E_n$, $b_u$, $f_I$, $L_k$, $\lambda$, $\tau$, $M_I$, $\Phi_I$ and $\xi'_I$ are local to this
proof; $\mathcal Y^r$, $\sigma_m$ and $\Pi_r$ are local to the lemma, its proof and Remark~\ref{rem:13.3}.

\emph{Step 1: the comparison.}  For $N\ge1$ let $\sigma_N$ be the inverse of the isomorphism of Berthelot
and Ogus $H^*_\crys(\mathcal A_1^N\otimes\kappa_1/W(\kappa_1))\otimes_{W(\kappa_1)}K_v\cong
H^*_\dR(A_1^N\otimes K_v/K_v)$, extended to $\Cp$ through
$H^*_\dR(A^N/k_0)\otimes_{k_0}\Cp=H^*_\dR(A_1^N/F_A)\otimes_{F_A}\Cp=H^*_\dR(A_1^N\otimes K_v/K_v)\otimes_{K_v}\Cp$,
de Rham cohomology commuting with extension of the base field: for a smooth proper scheme over a field the
formation of $R\Gamma$ of the de Rham complex commutes with every change of base \cite[Lemma~50.3.5,
Tag~0FM0]{Stacks}, and over a field the cohomology of a base change is the base change of the cohomology.
In degree one and for $N=1$ this is the map $\sigma_B$ of \S\ref{sec:4.1}\textup{(H7)} for
the abelian scheme $\mathcal A_1\otimes\cO_v$, so that $c_A=(\sigma_1^{-1})^\vee$ on $V_\dR\otimes\Cp$.  The
isomorphism of Berthelot and Ogus is compatible with cup products and with pull-back along morphisms of
smooth proper $\cO_v$-schemes \cite[Corollary~11.6 and its proof, pp.~61--62]{IIK21}, in particular along
homomorphisms of abelian schemes $\mathcal A_1^N\otimes\cO_v\to\mathcal A_1^{N'}\otimes\cO_v$; so is
$\sigma_N$.  Moreover $\sigma_N(1)=1$: by Step~2 below $H^0_\dR(A^N/k_0)=k_0\cdot1$, so
$H^0_\crys(\mathcal A_1^N\otimes\kappa_1/W(\kappa_1))\otimes\Cp$, which contains $1$, is the line $\Cp\cdot1$,
and $\sigma_N(1)$ is a nonzero idempotent of it.

\emph{Step 2: K\"unneth types.}  For $N\ge1$ and classes $\beta_1,\dots,\beta_N$ in the cohomology of $A$,
respectively of $\mathcal A_1\otimes\kappa_1$, put
$\beta_1\boxtimes\dots\boxtimes\beta_N=\pr_1^*\beta_1\cup\dots\cup\pr_N^*\beta_N$, and for
$I=(i_1,\dots,i_N)$ let $H^I_R$ be the span of the classes $\beta_1\boxtimes\dots\boxtimes\beta_N$ with
$\beta_l$ of degree $i_l$, in $H^*_\dR(A^N/k_0)$ for $R=\dR$ and in
$H^*_\crys(\mathcal A_1^N\otimes\kappa_1/W(\kappa_1))\otimes_{W(\kappa_1)}\breve K_1$ for $R=\crys$.  We call
$I$ the \emph{type}.  By the K\"unneth formula in de Rham cohomology over a field of characteristic zero
\cite[Section~50.8, Tag~0FM9, and Lemma~50.8.2, Tag~0FMB]{Stacks}, applied $N-1$ times, $\beta_1\otimes\dots\otimes\beta_N\mapsto
\beta_1\boxtimes\dots\boxtimes\beta_N$ is an isomorphism
$\bigotimes_lH^{i_l}_\dR(A/k_0)\to H^I_\dR$ and $H^n_\dR(A^N/k_0)=\bigoplus_{i_1+\dots+i_N=n}H^I_\dR$.
The space $H^i_\dR(A/k_0)$ is $k_0\cdot1$ for $i=0$, as $A$ is proper and geometrically connected, and it
is zero for $i>2g_A$, by the Hodge to de Rham spectral sequence, as $\Omega^j_{A/k_0}=0$ for $j>g_A$ and
the cohomology of sheaves on $A$ vanishes in degrees above $g_A$ \cite[Proposition~20.20.7, Tag~02UZ]{Stacks};
the addition map satisfies identity (3) of \cite[I, p.~55]{Mil08} by the K\"unneth formula, and
$\dim H^1_\dR(A/k_0)=2g_A$, as in the paragraph on the crystalline realization above; so $H^i_\dR(A/k_0)$
is spanned by the products $x_1\cup\dots\cup x_i$ of elements of $H^1_\dR(A/k_0)$
\cite[I, Lemma~12.2, p.~55]{Mil08}.  The cup
product in de Rham cohomology is graded commutative \cite[Lemma~50.4.1, Tag~0FM3]{Stacks}, and pull-back is
compatible with it \cite[Section~50.4, Tag~0FM1]{Stacks}.
By Step~1, $\sigma_N(\beta_1\boxtimes\dots\boxtimes\beta_N)=\sigma_1\beta_1\boxtimes\dots\boxtimes\sigma_1\beta_N$,
since $\sigma_N$ commutes with the pull-backs $\pr_l^*$ and with cup products.  So $\sigma_N$ carries
$H^I_\dR\otimes\Cp$ onto $H^I_\crys\otimes\Cp$, and
$H^n_\crys(\mathcal A_1^N\otimes\kappa_1/W(\kappa_1))\otimes\breve K_1=\bigoplus_{i_1+\dots+i_N=n}H^I_\crys$, since a
$\breve K_1$-linear map is an isomorphism when it is one after $\otimes_{\breve K_1}\Cp$.  We write
$H^{\mathbf 1}_R$ for the summand of type $\mathbf 1=(1,\dots,1)$.

\emph{Step 3: the identifications.}  For $R\in\{\dR,\crys\}$ we have $V_R^\vee=H^1_R$, namely
$H^1_\dR(A/k_0)$ by the duality of \S\ref{sec:13.1}, respectively
$H^1_\crys(\mathcal A_1\otimes\kappa_1/W(\kappa_1))\otimes K_1$ by the definition of $V_\crys$.  The
identification $j_R$ of $T^{r,r}(V_R)$ with the summand $H^{\mathbf 1}_R$ of $H^{2r}_R$ of the
$2r$-th power, made in \S\ref{sec:13.2}, is built from the isomorphism $V_R\to V_R^\vee$,
$v\mapsto\psi_R(-,v)$, on the factors $V_R$ and the K\"unneth isomorphism
$y_1\otimes\dots\otimes y_{2r}\mapsto y_1\boxtimes\dots\boxtimes y_{2r}$ from $(V_R^\vee)^{\otimes2r}$; in these
two realizations the Tate twists do not change the underlying spaces.  On $V_\dR^\vee\otimes\Cp$ the
contragredient of $c_A=(\sigma_1^{-1})^\vee$ is $\sigma_1$.  The comparison $c_A$ carries $\psi_\dR$ to
$\psi_\crys$ (\S\ref{sec:15.3}, first paragraph, by Lemma~\ref{lem:15.20}(a)), that is,
$\psi_\crys(c_Au,c_Av)=\psi_\dR(u,v)$, so $\psi_\crys(-,c_Av)=\psi_\dR(c_A^{-1}(-),v)=\sigma_1(\psi_\dR(-,v))$;
and the K\"unneth isomorphisms are intertwined by Step~2.  Hence
\begin{equation}\label{eq:13.1}
  j_\crys\circ c_A=\sigma_{2r}\circ j_\dR\qquad\text{on }T^{r,r}(V_\dR)\otimes_{k_0}\Cp ,
\end{equation}
which is the statement of \S\ref{sec:15.3} that $c_A$ respects the identifications.  By definition,
$s\in T^{r,r}(V_\crys)\otimes_{K_1}\breve K_1$ is a special tensor if and only if
$j_\crys(s)\in\mathcal Y^r(C^{2r})$, and by \eqref{eq:13.1} the reading of $(s,\xi)$ is
\begin{equation}\label{eq:13.2}
  \xi\bigl(c_A^{-1}s\bigr)=\bigl(\xi\circ j_\dR^{-1}\bigr)\bigl(\sigma_{2r}^{-1}j_\crys(s)\bigr).
\end{equation}

\emph{Step 4: every reading is a period.}  Let $r\ge1$, let $s\in T^{r,r}(V_\crys)\otimes\breve K_1$ be a
special tensor and $\xi$ a $k_0$-linear form on $T^{r,r}(V_\dR)$.  Let $\eta=\xi\circ j_\dR^{-1}\circ h$,
where $h\colon H^{2r}_\dR(A^{2r}/k_0)\to H^{\mathbf 1}_\dR$ is the projection along the other summands of
Step~2; it is a $k_0$-linear form.  As $j_\crys(s)\in H^{\mathbf 1}_\crys$, Step~2 gives
$\sigma_{2r}^{-1}j_\crys(s)\in H^{\mathbf 1}_\dR\otimes\Cp$, so by \eqref{eq:13.2}
the reading of $(s,\xi)$ is $\eta(\sigma_{2r}^{-1}z)$ with $z=j_\crys(s)\in\mathcal Y^r(C^{2r})$.  It lies in
$\Pi_r(A)$, with $m=2r$.

\emph{Step 5: algebraic operators.}  Let $\varphi\colon\mathcal A_1^n\to\mathcal A_1^{n'}$ be a homomorphism
of abelian schemes over the base of $\mathcal A_1$, with generic fibre $\varphi_\eta$ and special fibre
$\varphi_0$.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\varphi_\eta^*$ is defined over $F_A$, so it is a $k_0$-linear map
  $H^*_\dR(A^{n'}/k_0)\to H^*_\dR(A^n/k_0)$;
\item $\sigma_n\circ\varphi_\eta^*=\varphi_0^*\circ\sigma_{n'}$, by Step~1;
\item $\varphi_0^*$ carries $\mathcal Y^r(C^{n'})$ into $\mathcal Y^r(C^n)$: a cycle of codimension $r$ on
  $C^{n'}$ is defined over a finite extension $\kappa'$ of $\kappa_1$, its pull-back along $\varphi_0\otimes\kappa'$
  is a class in $CH^r\otimes\Q$ of the $n$-th power over $\kappa'$, and the crystalline class commutes with
  pull-back along every morphism of smooth projective varieties over a finite field
  (Corollary~\ref{cor:15.2}(a), with Theorem~\ref{thm:15.1}(i) for the base change to $\kappa'$; this is the
  compatibility of Lemma~\ref{lem:15.19}(b)), while the factor $\nu_0^r$ of the normalization of
  \S\ref{sec:15.3} depends only on $r$.
\end{enumerate}
Two kinds of homomorphisms are used.

(a) \emph{Sums of coordinates.}  For $L\subset\{1,\dots,n\}$ let $\Sigma_L\colon\mathcal A_1^n\to\mathcal A_1$
be the sum, for the group law, of the coordinates with index in $L$; $\Sigma_\emptyset$ is the zero
homomorphism.  We show that
\begin{equation}\label{eq:13.3}
  \Sigma_L^*x=\sum_{l\in L}\pr_l^*x\qquad\bigl(x\in H^1_\dR(A/k_0)\bigr).
\end{equation}
A homomorphism that factors through the zero section induces zero on $H^1_\dR$, because it factors through
$\Spec k_0$ on the generic fibre; this is the case $L=\emptyset$.  For the group law $\Sigma_{\{1,2\}}$ on
$\mathcal A_1^2$, Step~2 gives $H^1_\dR(A^2/k_0)=\pr_1^*H^1_\dR(A/k_0)\oplus\pr_2^*H^1_\dR(A/k_0)$, so
$\Sigma_{\{1,2\}}^*x=\pr_1^*a+\pr_2^*b$.  Pulling back along $(\mathrm{id},0)\colon\mathcal A_1\to\mathcal A_1^2$,
whose composites with $\pr_1$, $\pr_2$ and $\Sigma_{\{1,2\}}$ are the identity, zero and the identity, gives
$a=x$; in the same way $b=x$.  If
$l\notin L$, then $\Sigma_{L\cup\{l\}}=\Sigma_{\{1,2\}}\circ(\Sigma_L,\pr_l)$, so
$\Sigma_{L\cup\{l\}}^*x=\Sigma_L^*x+\pr_l^*x$, and \eqref{eq:13.3} follows by induction on $|L|$.

(b) \emph{The K\"unneth projector of type $\mathbf 1$.}  Multiplication by $2$ is
$\Sigma_{\{1,2\}}\circ\Delta$, with $\Delta$ the diagonal, so by \eqref{eq:13.3} it acts by $2$
on $H^1_\dR(A/k_0)$, hence by $2^i$ on $H^i_\dR(A/k_0)$, which is spanned by products of $i$ classes of
degree one (Step~2).  For $1\le l\le n$ let $e_l$ be the endomorphism of $\mathcal A_1^n$ that is
multiplication by $2$ on the $l$-th factor and the identity on the others.  Since $\pr_k\circ e_l=\pr_k$ for
$k\ne l$ and $\pr_l\circ e_l=[2]\circ\pr_l$, the operator $e_l^*$ acts on $H^I_\dR$ by $2^{i_l}$.  Put
\[
  Q(T)=\prod_{j\in\{0,2,3,\dots,2g_A\}}\frac{T-2^j}{2-2^j}\in\Q[T],\qquad E_n=\prod_{l=1}^nQ(e_l^*) .
\]
For $0\le i\le2g_A$ we have $Q(2^i)=1$ if $i=1$ and $Q(2^i)=0$ otherwise, and only types with entries in
$[0,2g_A]$ occur (Step~2); so $E_n$ is the identity on $H^{\mathbf 1}_\dR$ and zero on the other
summands: it is the projection onto $H^{\mathbf 1}_\dR$ along them.  The $e_l$ commute and
$(e_l^*)^a=(e_l^a)^*$, so $E_n=\sum_ub_u\,u^*$, a finite sum with $b_u\in\Q$ over the endomorphisms
$u=([2^{a_1}],\dots,[2^{a_n}])$ of $\mathcal A_1^n$.  Put $E_n^\crys=\sum_ub_u\,u_0^*$.  By (ii),
$\sigma_n\circ E_n=E_n^\crys\circ\sigma_n$, so $E_n^\crys$ is the projection onto $H^{\mathbf 1}_\crys$ along
the other summands (Step~2); by (iii), $E_n^\crys$ carries $\mathcal Y^r(C^n)$ into itself.

\emph{Step 6: one injective map for each type.}  Let $r\ge1$ and $m\ge1$, and let $I=(i_1,\dots,i_m)$ be a
type with $i_1+\dots+i_m=2r$.  Let $L_1,\dots,L_m$ be the consecutive intervals of $\{1,\dots,2r\}$ with
$|L_k|=i_k$, that is, $L_k=\{i_1+\dots+i_{k-1}+1,\dots,i_1+\dots+i_k\}$, put
$f_I=(\Sigma_{L_1},\dots,\Sigma_{L_m})\colon\mathcal A_1^{2r}\to\mathcal A_1^m$, and
\[
  \Phi_I=E_{2r}\circ f_I^*\colon H^{2r}_\dR(A^m/k_0)\to H^{\mathbf 1}_\dR\subset H^{2r}_\dR(A^{2r}/k_0).
\]
We show that $\Phi_I$ is zero on $H^J_\dR$ for every type $J\ne I$ of degree $2r$ and injective on $H^I_\dR$.

Let $J=(i'_1,\dots,i'_m)$ with $i'_1+\dots+i'_m=2r$.  By Step~2, $H^J_\dR$ is spanned by the classes
$\alpha_1\boxtimes\dots\boxtimes\alpha_m$ with $\alpha_k=x_{k,1}\cup\dots\cup x_{k,i'_k}$ and
$x_{k,t}\in H^1_\dR(A/k_0)$.  Since $\pr_k\circ f_I=\Sigma_{L_k}$, \eqref{eq:13.3} gives
\[
  f_I^*(\alpha_1\boxtimes\dots\boxtimes\alpha_m)=\bigcup_{k=1}^m\ \bigcup_{t=1}^{i'_k}\ \Bigl(\sum_{l\in L_k}\pr_l^*x_{k,t}\Bigr),
\]
the products being taken in the lexicographic order of the pairs $(k,t)$.  Expanding, this is the sum, over
the maps $\lambda$ from the set of pairs $(k,t)$ to $\{1,\dots,2r\}$ with $\lambda(k,t)\in L_k$, of the
products $\bigcup_{(k,t)}\pr_{\lambda(k,t)}^*x_{k,t}$.  By graded commutativity and
$\pr_l^*a\cup\pr_l^*b=\pr_l^*(a\cup b)$, such a product is $\pm\gamma_1\boxtimes\dots\boxtimes\gamma_{2r}$, where
$\gamma_l$ is the product of the $x_{k,t}$ with $\lambda(k,t)=l$, of degree $|\lambda^{-1}(l)|$; so it lies in
the summand of type $(|\lambda^{-1}(1)|,\dots,|\lambda^{-1}(2r)|)$, and $E_{2r}$ kills it unless $\lambda$ is
bijective.  If some $\lambda$ is bijective, then $i'_k\le|L_k|=i_k$ for every $k$, as $\lambda$ maps the
$i'_k$ pairs $(k,t)$ injectively into $L_k$, and $\sum_ki'_k=\sum_ki_k$ forces $J=I$.  Hence $\Phi_I$ is zero
on $H^J_\dR$ for $J\ne I$.

Let $J=I$.  The bijective $\lambda$ are the families $\tau=(\tau_k)$ of bijections
$\tau_k\colon\{1,\dots,i_k\}\to L_k$, and we read $\tau_k$ as a permutation through the increasing
bijection $L_k\cong\{1,\dots,i_k\}$.  As the intervals $L_k$ follow each other in increasing order,
moving the classes of degree one into increasing order of $l$ gives
\[
  \Phi_I(\alpha_1\boxtimes\dots\boxtimes\alpha_m)=\sum_\tau\Bigl(\prod_k\operatorname{sgn}\tau_k\Bigr)\,
  y^\tau_1\boxtimes\dots\boxtimes y^\tau_{2r},\qquad y^\tau_{\tau_k(t)}=x_{k,t}.
\]
Let $\boxtimes_{\mathbf 1}\colon H^1_\dR(A/k_0)^{\otimes2r}\to H^{\mathbf 1}_\dR$ be the K\"unneth isomorphism
$y_1\otimes\dots\otimes y_{2r}\mapsto y_1\boxtimes\dots\boxtimes y_{2r}$ of Step~2, and
$M_I\colon H^1_\dR(A/k_0)^{\otimes2r}\to H^I_\dR$ the linear map
$y_1\otimes\dots\otimes y_{2r}\mapsto\bigl(\bigcup_{l\in L_1}y_l\bigr)\boxtimes\dots\boxtimes\bigl(\bigcup_{l\in L_m}y_l\bigr)$,
each product in increasing order of $l$ (an empty product is $1$).  For the term $\tau$, the product of the
$y^\tau_l$, $l\in L_k$, in increasing order of $l$ is $\operatorname{sgn}(\tau_k)\,\alpha_k$, and
$\operatorname{sgn}(\tau_k)^2=1$.  Hence
\[
  M_I\bigl(\boxtimes_{\mathbf 1}^{-1}\Phi_I(\alpha_1\boxtimes\dots\boxtimes\alpha_m)\bigr)
  =\sum_\tau\alpha_1\boxtimes\dots\boxtimes\alpha_m=\Bigl(\prod_ki_k!\Bigr)\,\alpha_1\boxtimes\dots\boxtimes\alpha_m .
\]
These classes span $H^I_\dR$, so $M_I\circ\boxtimes_{\mathbf 1}^{-1}\circ\Phi_I$ is multiplication by the
nonzero integer $\prod_ki_k!$ on $H^I_\dR$, and $\Phi_I$ is injective on $H^I_\dR$.

\emph{Step 7: every period is a sum of readings.}  Let $r\ge1$, $m\ge1$, $z\in\mathcal Y^r(C^m)$ and $\eta$ a
$k_0$-linear form on $H^{2r}_\dR(A^m/k_0)$.  Let $\mathbb I$ be the finite set of types $I$ of length $m$
and degree $2r$ with entries in $[0,2g_A]$, so that $H^{2r}_\dR(A^m/k_0)=\bigoplus_{I\in\mathbb I}H^I_\dR$
(Step~2).  The $k_0$-linear map
\[
  \Phi=(\Phi_I)_{I\in\mathbb I}\colon H^{2r}_\dR(A^m/k_0)\to\bigoplus_{I\in\mathbb I}H^{\mathbf 1}_\dR
\]
is injective: if $y=\sum_Jy_J$ with $y_J\in H^J_\dR$ and $\Phi(y)=0$, then $\Phi_I(y_I)=\Phi_I(y)=0$ by
Step~6, so $y_I=0$, for every $I$.  Extending the form $\eta\circ\Phi^{-1}$ from the image of $\Phi$ to the
whole sum, we find $k_0$-linear forms $\xi'_I$ on $H^{\mathbf 1}_\dR$ with
$\eta=\sum_{I\in\mathbb I}\xi'_I\circ\Phi_I$.  Put $\Phi^\crys_I=E^\crys_{2r}\circ f_{I,0}^*$.  By Step~5(ii)
and (b), $\sigma_{2r}\circ\Phi_I=\Phi_I^\crys\circ\sigma_m$, and by Step~5(iii) and (b),
$z_I=\Phi_I^\crys(z)$ lies in $\mathcal Y^r(C^{2r})\cap H^{\mathbf 1}_\crys$.  So
$s_I=j_\crys^{-1}(z_I)$ is a special tensor in $T^{r,r}(V_\crys)\otimes\breve K_1$ (Step~3), and with the
$k_0$-linear forms $\xi_I=\xi'_I\circ j_\dR$ on $T^{r,r}(V_\dR)$, \eqref{eq:13.2} gives
\[
  \eta\bigl(\sigma_m^{-1}z\bigr)=\sum_I\xi'_I\bigl(\Phi_I\sigma_m^{-1}z\bigr)
  =\sum_I\xi'_I\bigl(\sigma_{2r}^{-1}z_I\bigr)=\sum_I\xi_I\bigl(c_A^{-1}s_I\bigr),
\]
a sum of readings of special tensors in $T^{r,r}(V_\crys)\otimes\breve K_1$.

\emph{Step 8: degree zero, and the conclusion.}  For $r=0$, $H^0_\dR(A^m/k_0)=k_0\cdot1$ (Step~2),
$\mathcal Y^0(C^m)=\Q\cdot1$, because $C^m$ is connected and the class of $C^m$ is $1$, and
$\sigma_m(1)=1$ (Step~1); so every period of degree $0$ lies in $k_0$, and $\Pi_0(A)=k_0$.  In the same way
the readings of the special tensors in $T^{0,0}$, which is the coefficient field, lie
in $k_0$: there, $C^0$ being a point, the special tensors are the rational numbers, $c_A^{-1}$ acts as
the identity, and $\xi(q)=q\,\xi(1)$.  For $r\ge1$,
Steps~4 and~7 give the asserted equality of $k_0$-spans.  As $\mathcal P(A)$ is the $k_0$-algebra
generated by the readings of the special tensors in all spaces $T^{a,a}$, it is the $k_0$-algebra generated
by $\bigcup_{r\ge0}\Pi_r(A)$, and the two families of numbers generate the same field over $k_0$.
\end{proof}

\subsection{The theorem}
\label{sec:13.3}

The comparison point $x\in G_A(\Cp)$ and the torus $H_C\subset G_{A,k_0}$ are defined in
Proposition~\ref{prop:15.29} below, in algebraic frames in which the Hodge tensors of $A$ have
the same rational coordinates in the Betti, de Rham and special realizations; in these frames
$x$ is the matrix of $c_A$, and every special tensor $s$ has coordinates $s^0$ in $k_0$.  For a
finite list $\mathfrak z=(\mathfrak z_1,\dots,\mathfrak z_n)$ of readings
$\mathfrak z_i=\xi_i(c_A^{-1}s_i)$ put
\[
  \mathfrak z(T)=\bigl(\xi_i(T^{-1}s_i^0)\bigr)_{1\le i\le n}\qquad(T\in G_A),
\]
so that $\mathfrak z=\mathfrak z(x)$, and let $\mathcal O_{\mathfrak z}\subset\A^n_{k_0}$ be the
Zariski closure of $\mathfrak z(G_A(k_0))$.  The \emph{house} of an algebraic integer is the
largest absolute value of its conjugates, and $|\cdot|_p$ is the absolute value on $\Cp$ with
$|p|_p=p^{-1}$.

\begin{theorem}\label{thm:13.2}
Let $p$ be any prime and let $A$ be an abelian variety over $k_0$ with potentially good reduction
at $v_p$, with reduction $C$, Mumford--Tate group $G_A$, connected Frobenius torus
$H_C\subset G_{A,k_0}$ and comparison point $x\in G_A(\Cp)$ as above.  No hypothesis is made on
the ramification of $p$ in a field over which $A$ has good reduction, nor on the type of the
reduction.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Genericity.)}  The image of $x$ in the homogeneous space $H_C\backslash G_{A,k_0}$ is
  generic over $k_0$: every regular function on $H_C\backslash G_{A,k_0}$ that is defined over $k_0$
  and vanishes at the image of $x$ is zero.
\item \textup{(Transcendence degree.)}  The field generated over $k_0$ by the readings of all
  special tensors of $A$ has transcendence degree
  \[
    \trdeg_{k_0}\mathcal P(A)=\dim G_A-\dim H_C .
  \]
\item \textup{(A measure for each list.)}  Fix a finite list $\mathfrak z$ of readings, its frames,
  and integers $D,e\ge1$.  There are constants $C_0,A_0>0$, not necessarily effective, depending
  only on $A$, the two embeddings, the list, its frames, $D$ and $e$, such that
  \[
    -\log|P(\mathfrak z)|_p\le C_0\,(1+\log M)^{A_0}
  \]
  for every real $M\ge2$ and every polynomial $P$ in $n$ variables of degree at most $D$, with
  coefficients algebraic integers of degree at most $e$ over $\Q$ and house at most $M$, whose
  restriction to $\mathcal O_{\mathfrak z}$ is not zero.  The ideal of all polynomials over $k_0$
  that vanish at $\mathfrak z$ is the ideal of $\mathcal O_{\mathfrak z}$.
\item \textup{(Summands and subcategories.)}  Let $r\ge1$ and $a_i,b_i\ge0$, let $\epsilon$ be an idempotent
  Hodge tensor in $\End\bigl(\bigoplus_{i=1}^rT^{a_i,b_i}(V_B)\bigr)$ \textup{(}an endomorphism fixed by $G_A$,
  whose components are Hodge tensors in the spaces $\mathrm{Hom}(T^{a_j,b_j},T^{a_i,b_i})=T^{a_i+b_j,b_i+a_j}(V_B)$\textup{)},
  let $N=\epsilon\bigoplus_{i=1}^rT^{a_i,b_i}(V)$ in each
  realization, with the special
  idempotent and the frames induced by Proposition~\ref{prop:15.29}, and let $G_N$ and $H_N$ be the
  images of $G_A$ and $H_C$ in $\GL(N)$.  Then \textup{(a)--(c)} hold with $G_A$, $H_C$ and
  $\mathcal P(A)$ replaced by $G_N$, $H_N$ and the algebra $\mathcal P(N)$ generated by the readings
  of the special tensors lying in the spaces $T^{a',b'}(N)$.
\end{enumerate}
\end{theorem}

Logarithms are binary, as in \S\ref{sec:2.1}; another base changes only $C_0$.  The proof is
completed in \S\ref{sec:20}.  It uses the exclusion theorem (Theorem~\ref{thm:3.1}) and
Lemma~\ref{lem:4.1}, the theorem of OpenAI on periods \cite[Theorem~7.3]{MON} and the subspace
theorem for curve periods \cite{CPS}, both stated in \S\ref{sec:2}, the theorems of OpenAI on the
Mumford--Tate conjecture \cite[Theorem~1.1]{MT} and on the rationality of Hodge classes \cite{MR} with its
input on Hodge classes on CM abelian varieties \cite[Theorem~1.1]{CMH}, the criterion for good theories of
rational Tate classes \cite[Theorem~3.2]{MilneRT}, and Lemma~\ref{lem:15.19} on algebraic classes on
powers of the reduction.

\begin{remark}\label{rem:13.3}
\begin{enumerate}[label=(\arabic*)]
\item The theorem applies to every finite product $A_1\times\dots\times A_r$, which is an abelian
  variety; for a single factor, (d) applies with $\epsilon$ the projection onto that factor, which is
  an idempotent Hodge tensor in $\End(V_B)$.
\item The theorem is stated with Hodge tensors on the side of characteristic zero and with classes
  of algebraic cycles on powers of the reduction on the special side.  It does not assume that Hodge
  classes on powers of $A$ are algebraic, and the image of a summand in (d) is cut out by a Hodge
  projector.
By Lemma~\ref{lem:13.1}, the field in~(b) is also the field generated over $k_0$ by the coordinates,
in $k_0$-bases of the de Rham cohomology of the powers $A^m$, of the classes of all algebraic cycles on all
powers $C^m$, in the normalization of \S\ref{sec:15.3}, carried to de Rham cohomology by the comparison
of Berthelot and Ogus; so these periods generate a field of transcendence degree $\dim G_A-\dim H_C$ over $k_0$.
By Step~7 of the proof of that lemma, every finite list $w$ of these periods is $w=a\,\mathfrak z$ for a finite
list $\mathfrak z$ of readings and a matrix $a$ with entries in $k_0$, and $P(w)\neq0$ if and only if
$(P\circ a)(\mathfrak z)\neq0$; so the measure of~(c), with its last sentence, applied to $d^D(P\circ a)$
for a common denominator $d$ of the entries of $a$, gives a measure of the same form for $w$, with
constants depending also on $a$.
\item Ancona and Fr\u{a}\c{t}il\u{a} formulate their conjecture for motives in the framework of
  \cite[\S2]{AF25}, with the de Rham Tannakian group of $\langle M\rangle$ and the Tannakian group of
  its reduction with its algebraic classes \cite[Theorems~6.3 and~6.4]{AF25}, and only for motives
  unramified above $p$ \cite[Definition~7.6 and Conjecture~8.3]{AF25}, a condition imposed because
  of \cite[Example~7.1 and Remark~8.2]{AF25}; the assertion of that example does not hold
  (Corollary~\ref{cor:8.4}).
  Theorem~\ref{thm:13.2} is the analogue in which the Mumford--Tate group and $H_C$ take the
  place of these two groups.  It has no hypothesis on ramification; for objects that are not
  unramified above $p$ it asserts more than \cite[Conjecture~8.3]{AF25}.
\item This includes places at which $p$ ramifies in the field of complex multiplication of a factor
  of $A$.  For an elliptic curve $E$ with complex multiplication by an order of $K=\Q(\sqrt{-3})$
  and $p=3$, the group $G_E$ commutes with the endomorphisms of $E$, so it lies in the
  two-dimensional torus $\mathrm{Res}_{K/\Q}\mathbb G_m$ of units of $K$ acting on $V_B$, and it equals
  that torus, because the image of $\C^\times$ in $\GL(V_B\otimes\R)$ is the group of multiplications by
  nonzero complex numbers for the complex structure of $V_B\otimes\R=\Lie E(\C)$, which is
  two-dimensional; and $H_C$ is the
  group of homotheties, because the reduction is supersingular and a power of $\pi_C$ is an integer.
  So $\dim G_E-\dim H_C=1$, which agrees with Theorem~\ref{thm:8.3}\textup{(a)} and
  Corollary~\ref{cor:8.4}.
\item The proof uses no hypothesis on the ramification of $p$.  The only analytic input it affects
  is the radius of the crystalline transport, which Lemma~\ref{lem:4.1} provides for every
  ramification index \textup{(H1)}, with $p=2$ included.
\item The reduction $C$ is taken over $\overline\kappa_1$: special endomorphisms, cycles and the
  Frobenius torus are formed after finite extensions of the residue field.  This matters already in
  (4).  The curve $y^2=x(x-1)(x+\zeta_3)$ over $\Q(\zeta_3)$ has complex multiplication by
  $\Z[\zeta_3]$ and good reduction at the place above $3$, with residue field $\F_3$ and reduction
  $y^2=x^3-x$; the endomorphism $(x,y)\mapsto(-x,iy)$ of the reduction, $i^2=-1$, is defined over
  $\F_9$ and not over $\F_3$, and it anticommutes with the Frobenius endomorphism relative to $\F_3$.
  Indeed, the roots $0$, $1$ and $-\zeta_3$ have the unit differences $1$, $\zeta_3$ and
  $1+\zeta_3=-\zeta_3^2$, so the discriminant is $16$ times a unit; $\lambda=-\zeta_3$ satisfies
  $\lambda^2-\lambda+1=0$, so the curve $y^2=x(x-1)(x-\lambda)$ has $j$-invariant $0$; the residue field
  $\Z[\zeta_3]/(1-\zeta_3)$ is $\F_3$, in which $\zeta_3=1$; and with $\varphi(x,y)=(x^3,y^3)$ and
  $[i](x,y)=(-x,iy)$ one has $\varphi\circ[i]\,(x,y)=(-x^3,-iy^3)=-\bigl([i]\circ\varphi\bigr)(x,y)$, as
  $i^3=-i$, while $i\notin\F_3$.
\item Every full subcategory $\mathcal D$ of the Tannakian category $\langle V_B\rangle^\otimes$ of
  rational Hodge structures generated by $V_B$ that contains the unit object and is stable under direct
  sums, tensor products, duals and subquotients is the category $\langle N\rangle^\otimes$ generated by
  one $N$ as in~(d), and $G_N$, $H_N$ and $\mathcal P(N)$ depend only on $\mathcal D$.  Indeed, the
  forgetful fibre functor identifies $\langle V_B\rangle^\otimes$ with the category of representations of
  $G_A$, and $\mathcal D$ with that of the quotient $G_{\mathcal D}$ of $G_A$ by the intersection of the
  kernels of its actions on the objects of $\mathcal D$ \cite[II, Theorem~2.11 and Proposition~2.21(a),
  pp.~130 and~139]{DMOS82}.  As $G_{\mathcal D}$ is an affine algebraic group, $\mathcal D$ has a tensor
  generator $N_0$ \cite[II, Proposition~2.20(b), pp.~138--139]{DMOS82}.  Being an object of
  $\langle V_B\rangle^\otimes$, $N_0$ is a subquotient of a finite sum $\bigoplus_iT^{a_i,b_i}(V_B)$, hence,
  polarizable Hodge structures being semisimple \cite[I, Proposition~3.6, and II,
  Proposition~2.23]{DMOS82}, its image under an idempotent of that sum that commutes with $G_A$, that is,
  a Hodge idempotent $\epsilon$.  The image of $G_A$ in $\GL(N_0)$ is $G_{\mathcal D}$, and $H_N$ is the
  image of $H_C$ in it.  An object $N_1$ of $\mathcal D$ is the image of a Hodge idempotent on a finite sum of
  spaces $T^{a',b'}(N_0)$; through the corresponding special idempotent, the special tensors in its tensor
  spaces are special tensors lying in spaces $T^{a'',b''}(N_0)$, so $\mathcal P(N_1)\subseteq\mathcal P(N_0)$,
  with equality when $N_1$ is also a tensor generator of $\mathcal D$, by symmetry.  So (d) for $N_0$ is the statement for $\mathcal D$ with its two group images.
\end{enumerate}
\end{remark}

\section{The exclusion theorem for an abelian variety}
\label{sec:14}

In \S\S\ref{sec:14}--\ref{sec:19}, $B$ is an abelian variety over $k_0$ with a
principal polarization $\lambda_B$ and good reduction at $v_p$; in the proof of
Theorem~\ref{thm:13.2} it is the variety of \S\ref{sec:17}.  We write $g=\dim B$, $C$ for
the reduction of $B$, $\lambda_C$ for the reduction of $\lambda_B$, $\mathcal S=\End^0(C)$, and
$a\mapsto a^\dagger=\lambda_C^{-1}a^\vee\lambda_C$ for the Rosati involution of $\mathcal S$; it
preserves $\End(C)$, because $\lambda_C$ is principal.  The realizations, the comparison
$c_B$ and the readings of $B$ are those of \S\S\ref{sec:13.1}--\ref{sec:13.2}.

\subsection{Lifts of polarized isogenies}
\label{sec:14.1}

Let $F\subset k_0$ be a number field over which $B$ and $\lambda_B$ are defined and $B$ has good
reduction at the place $v_0$ below $v_p$, and let $\cO$ be the localization of $\cO_F$ at $v_0$.
Abelian varieties over $F$ with good reduction at $v_0$ are identified with abelian schemes over $\cO$
\cite[\S1.2, Proposition~8]{BLR90}, \cite[Theorem~3.7 and the sentence after it]{Lor17}.

\begin{lemma}\label{lem:14.1}
Let $a\in\End(C)$ satisfy $a^\dagger a=c^2$ for an integer $c\ge1$ prime to $p$.  After replacing
$F$ by a finite extension, there are an abelian variety $B_a$ over $F$ with good reduction at $v_0$,
an identification of its special fibre with $C$ \textup{(}its \emph{marking}\textup{)}, a principal
polarization $\lambda_a$ of $B_a$ and an isogeny $\phi_a\colon B_a\to B$ over $F$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item in the markings, the reduction of $\phi_a$ is $a$ and the reduction of $\lambda_a$ is
  $\lambda_C$;
\item the pair $(B,B_a)$, with $B$ original and $B_a$ central, satisfies \textup{(D1)} of
  \S\ref{sec:3.1}, and the marking of \textup{(D1)} is the marking of $B_a$ just named, and
  the identity for $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\deg(a)^2=\deg(a^\dagger a)=\deg[c^2]=c^{4g}$, the isogeny $a$ has degree $n=c^{2g}$, prime to
$p$.  Its kernel has order $n$, so $[n]=b\circ a$ for a unique $b\in\End(C)$; then $(a\circ b-n)\circ
a=0$, and $a\circ b=n$ because $a$ is surjective.  The degree of $b$ is $n^{2g}/n$, prime to $p$, so
$\ker b\subset C[n]$ is finite \'etale.  Reduction is a bijection from the $n$-torsion of $B$ onto
that of $C$ (Lemma~\ref{lem:4.4}(1), applied as in \S\ref{sec:3.1}); after a
finite extension of $F$ the subgroup $\ker b$ is the reduction of a subgroup $G_b\subset B[n]$ defined
over $F$.  Put $B_a=B/G_b$, with quotient map $\pi_a$; it has good reduction at $v_0$, being isogenous
to $B$ \cite[\S1, Corollary~2]{ST68}.  Its special fibre is $C/\ker b$, which we identify with $C$
through the isomorphism induced by $b$; this is the marking, and in it the reduction of $\pi_a$ is
$b$.  Let $\phi_a\colon B_a\to B$ be the isogeny with $\phi_a\circ\pi_a=[n]$, which exists because
$G_b\subset B[n]$.  Its reduction $\bar\phi_a$ satisfies $\bar\phi_a\circ b=n=a\circ b$, so
$\bar\phi_a=a$, since $b$ is surjective.  The isogeny $\phi_a$ extends to the abelian schemes over
$\cO$ by the N\'eron mapping property.

Put $\mu=\phi_a^\vee\circ\lambda_B\circ\phi_a\colon B_a\to B_a^\vee$, a polarization.  In the markings
its reduction is $a^\vee\lambda_Ca=\lambda_Ca^\dagger a=c^2\lambda_C$.  The restriction of $\mu$ to
the finite \'etale group scheme $B_a[c^2]$ over $\cO$ is a homomorphism into the finite \'etale group
scheme $B_a^\vee[c^2]$ which is zero on the special fibre; the locus where two morphisms from a finite
\'etale scheme to an \'etale scheme agree is open and closed, and every connected component of
$B_a[c^2]$ meets the special fibre, since $\cO$ is local and $B_a[c^2]$ is finite over it; so the
restriction is zero.  Since $[c^2]$ is faithfully flat with kernel $B_a[c^2]$, $\mu=\lambda_a\circ[c^2]$
for a unique homomorphism $\lambda_a\colon B_a\to B_a^\vee$.  It is symmetric, because $\mu$ and
$[c^2]$ are and the factorization is unique.  From $\phi_a\circ\pi_a=[n]$ and $\deg\pi_a=|G_b|=\deg b=
n^{2g-1}$ we get $\deg\phi_a=n$, so $\deg\mu=n^2=c^{4g}=\deg[c^2]$ and $\lambda_a$ has degree one, so
it is an isomorphism and $\ker\mu=B_a[c^2]$.  The kernel $B_a[c]$ of $[c]$ lies in $\ker\mu$, and the
pairing $e^\mu$ is trivial on $B_a[c]\times B_a[c]$: for $x,y\in B_a[c]$ choose $y'$ with $c^2y'=y$; then
$e^\mu(x,y)=e_{c^2}(x,\mu y')=e_{c^2}(x,\lambda_ay)$, and writing $x=cx'$ with $x'\in B_a[c^2]$, bilinearity
gives $e_{c^2}(x',c\lambda_ay)=e_{c^2}(x',0)=1$.  So $\mu=[c]^\vee\circ\lambda'\circ[c]=c^2\lambda'$ for a
polarization $\lambda'$ of $B_a$ \cite[I, Proposition~13.8, p.~60, with the definition of $e^\lambda$ on
pp.~59--60]{Mil08}, and $\lambda'=\lambda_a$ because homomorphism groups of abelian varieties are torsion free.  So
$\lambda_a$ is a principal polarization.
Its reduction $\bar\lambda_a$ satisfies $c^2\bar\lambda_a=\bar\mu=c^2\lambda_C$, so
$\bar\lambda_a=\lambda_C$, since homomorphism groups of abelian varieties are torsion free.  This
proves (i).

For (ii), fix an integer $L_{\rm mod}\ge3$ prime to $p$ and a full level-$L_{\rm mod}$ structure of
$(C,\lambda_C)$.  After a finite extension of $F$ it lifts uniquely to level structures of $B$ and,
through the marking, of $B_a$, because the $L_{\rm mod}$-torsion of an abelian scheme over $\cO$ is finite
\'etale and reduces isomorphically.  The two principally polarized varieties with these level
structures are $\cO$-points of the smooth fine moduli scheme of \cite[Theorems~2.4 and~2.6]{Kar24} with
the same reduction, so the pair satisfies (D1), by the paragraph after (D1) in
\S\ref{sec:3.1}.  The marking of (D1) identifies the special fibre of $B_a$ with that of $B$
through the fibre of the universal family at the common point, that is, by an isomorphism that
respects the principal polarizations and the level structures.  The marking of $B_a$ in (i) has the
same two properties, and an automorphism of a principally polarized abelian variety that fixes a full
level structure of level at least three is the identity \cite[I, Proposition~14.4(b), p.~62]{Mil08}; so the
two markings agree.
\end{proof}

\subsection{The isogeny square}
\label{sec:14.2}

Let $a_1=1,a_2,\dots,a_{n_0}\in\End(C)$ be the isogenies fixed in \S\ref{sec:18.1}; each
satisfies $a_j^\dagger a_j=c_j^2$ with $p\nmid c_j$.  For $j=1$ put $B_1=B$, $\phi_1=1$ and
$\lambda_1=\lambda_B$; for $j\ge2$ let $B_j=B_{a_j}$, $\phi_j=\phi_{a_j}$ and $\lambda_j=\lambda_{a_j}$
be as in Lemma~\ref{lem:14.1}.  Let $D_j$ be the matrix of $\Lie(\phi_j^\natural)$ in the algebraic
Lie frames of $B_j$ and $B$ fixed in \S\ref{sec:14.3}, and let $K_{j,*}$ be the true transport
from $B$ (original) to $B_j$ (central) of \S\ref{sec:3.1}.  By Lemma~\ref{lem:4.1}(5),
applied to the family of (D1) with central $B_j$, original $B$, $\phi=\phi_j$ and special action $a_j$,
\[
  c_BD_j=a_{j*}c_{B_j},\qquad D_jK_{j,*}=c_B^{-1}a_{j*}c_B ,
\]
where $c_B$ and $c_{B_j}$ are the comparisons of \S\ref{sec:4.1}(H7) and $a_{j*}$ is the
covariant crystalline action of $a_j$.  These are identities of maps, so they hold in any frames.  In
the frames of Proposition~\ref{prop:15.29} for $B$, in which $c_B$ has matrix $x\in G_B(\Cp)$ and
$a_{j*}$ has the matrix of $a_j$ in the special model, again written $a_j$,
\begin{equation}\label{eq:14.1}
  D_jK_{j,*}=x^{-1}a_jx .
\end{equation}
The marking used here is the marking of (D1), which is that of Lemma~\ref{lem:14.1}(ii).  By
Lemma~\ref{lem:4.1}(3) the matrices $K_{j,*}$ have entries in $F_{v_0}$.

\subsection{Data for the exclusion theorem}
\label{sec:14.3}

All fixed choices are made before the levels of \S\ref{sec:16} are chosen.  We fix a number
field $F\subset k_0$, Galois over $\Q$ and containing $i$, over which the following are defined: $B$,
$\lambda_B$, the varieties $B_j$, the isogenies $\phi_j$, the polarizations $\lambda_j$ and the level
structures of Lemma~\ref{lem:14.1}, with good reduction at the place $v_0$ below $v_p$; the frames of
Proposition~\ref{prop:15.29}; the field $\mathsf F$ of \S\ref{sec:17}; the field $F'$ of
\S\ref{sec:15.6}, as finally enlarged in \S\ref{sec:19.1}, which contains the matrices of
\S\S\ref{sec:15.6} and~\ref{sec:15.8}, of the $a_j$ and the equations of $H_B$; and the
coefficients of the fixed linear operations of \S\ref{sec:18}.  The choices in $F'$ depend on $F$ only
through a field of definition $F_B\subseteq F$ of $B$, $\lambda_B$ and the de Rham components of the $s_i$, so
this is not circular, and the projector $\Pi$ of~\eqref{eq:19.4}, hence $H$, has coefficients in $F$.  We take
$\sigma_0$ to be the embedding $F\subset k_0\hookrightarrow\C$.

For each $j$ we take $2g$ copies of the pair $(B,B_j)$ in the list of \S\ref{sec:3.1}, so the
list has $2gn_0$ pairs, identical pairs share a block in hypothesis (ii) of
Theorem~\ref{thm:3.1}, and the total rank is $d=4g^2n_0$.  The frames (D2) are the algebraic Lie
frame of Proposition~\ref{prop:15.29} for $B$, fixed algebraic Lie frames of the $B_j$ over $F$, and
at each complex embedding the bases of the integral homology lattices chosen in
\S\ref{sec:15.8}.  We regard
the $2g$ copies of the $j$-th pair as the $2g$ columns of a $2g\times2g$ matrix.  Then, with
$\mathcal E=M_{2g}$ (the endomorphisms of $V$ in the frames),
\[
  V_\orig\otimes\Q=\textstyle\bigoplus_{j=1}^{n_0}\mathcal E(\Q),\qquad
  \iota\colon\mathcal E\to\bigoplus_{j}\mathcal E,\quad X\mapsto(X,\dots,X),
\]
the original period matrix acts by common left multiplication by the period matrix $\Omega_B$ of $B$
on every block, and $L=V_\orig^{\otimes k}$, $b=d^k$, for the tensor order $k\ge2$ fixed in
\S\ref{sec:19.1}.  We write $\rho_k(T)$ for left multiplication by $T$ in each of the $k$
slots of $\mathcal E^{\otimes k}$, so that $(\oplus_jT)^{\otimes k}\iota^{\otimes k}=
\iota^{\otimes k}\rho_k(T)$.

The hypotheses of Theorem~\ref{thm:3.1} are established as follows: (i) in
Lemma~\ref{lem:16.4}, (ii) in Lemma~\ref{lem:19.2}, and (iii) in Lemmas~\ref{lem:19.3}
and~\ref{lem:19.4}.  In (iii) we prove the containment for every tuple $(K,y)$, invertible or not,
and the index for every receiving place and every outgoing embedding, with a space $W'$ that depends
on the outgoing embedding only through its restriction to $F$.  This contains what (iii) asks, which
concerns integer tuples with strictly diagonally dominant blocks and allows $W'$ to depend on
$(v,\sigma,K,y)$.

\section{The common model}
\label{sec:15}

In this section $B$ is an abelian variety over $k_0$ with good reduction at $v_p$, of dimension
$g$, with a model over a number field $F$ with good reduction at the place $v_0$ below $v_p$;
we enlarge $F$ finitely often.  We take $F$ so large that every endomorphism of the reduction $C$ is
defined over $\kappa(v_0)$, and we take $\kappa_2=\kappa(v_0)$ in \S\ref{sec:13.2}.  We write
$\pi=\pi_C$ for the Frobenius endomorphism relative to $\kappa(v_0)$, $q=|\kappa(v_0)|$,
$\mathcal S=\End^0(C)$, and $R$
for a realization: $\ell$-adic for a prime $\ell\ne p$, or crystalline, with coefficient field
$\Lambda_\ell=\overline\Q_\ell$, respectively $\Lambda_\crys=\Cp$, and a fixed embedding
$k_0\hookrightarrow\Lambda_R$ (for $\Lambda_\crys$ the given one).  For an $\ell$-adic realization the
geometric point of the reduction is the one given by an extension of $v_0$ to $k_0$; we use $v_p$
unless another one is named.

\subsection{Rigid and crystalline cohomology: products, Chern classes and cycle classes}\label{sec:15.1}

The Tate input below is proved with the cycle classes of rigid cohomology, while the specialization
of Hodge classes is stated in crystalline cohomology. This subsection identifies the two theories
with all the structure that is used: products, Frobenius, Chern classes, cycle classes and traces,
the last three up to one universal sign which none of the later statements sees.

\subsubsection*{Notation and conventions}
Let $k$ be a perfect field of characteristic $p>0$, $W=W(k)$, $K_0=W[1/p]$, and let $\sigma$ be the
Frobenius of $W$ and of $K_0$. Varieties are smooth projective $k$-schemes $X$, of pure dimension
$d$ unless said otherwise.

\emph{Rigid cohomology.} $H^*_{\rm rig}(X/K_0)$ is the rigid cohomology of Berthelot
\cite{Berthelot86}, with the structures of \cite{Pet03}: for a closed immersion of $X$ into the
special fibre of a smooth formal $W$-scheme $P$ (we take for $P$ the formal completion of a
projective space over $W$, here and throughout), with tube $]X[_P$ and specialization map
$\operatorname{sp}$,
\[
  H^*_{\rm rig}(X/K_0)=H^*\bigl(]X[_P,\Omega^\bullet_{]X[_P}\bigr)
     =H^*\bigl(X,\mathcal A_{X,P}\otimes_{\mathcal O_P}\Omega^\bullet_P\bigr),\qquad
  \mathcal A_{X,P}=\operatorname{sp}_*\mathcal O_{]X[_P},
\]
\cite[4.1, (4.1.2)--(4.1.4)]{BerthelotRW}, and the cup product is induced by the exterior product of
differential forms. We use the Chern classes $c_i^{\rm rig}(E)\in H^{2i}_{\rm rig}(X/K_0)$ of a
locally free sheaf \cite[D\'efinitions~4.1 and~4.5]{Pet03}, the cycle class map
$\operatorname{cl}_{\rm rig}\colon CH^r(X)\to H^{2r}_{\rm rig}(X/K_0)$
\cite[\S6.1 and Proposition~6.10]{Pet03} (through Poincar\'e duality,
\cite[Remarque~2.1]{Pet03}), and the trace $\operatorname{Tr}_{\rm rig}\colon
H^{2d}_{\rm rig}(X/K_0)\to K_0$ \cite[Th\'eor\`eme~1.1]{Pet03}.

\emph{Crystalline cohomology.} $H^*_{\rm cris}(X/W)$ is the cohomology of the structure sheaf
$\mathcal O_{X/W}$ of the crystalline site $\operatorname{Cris}(X/W)$ of $X$ over
$(W,pW,\gamma)$, whose objects are the divided power thickenings $(U,T,\delta)$ of open subschemes
$U\subset X$ on which $p$ is locally nilpotent \cite[Situation~07MF and Section~07IF]{Stacks}; its
cup product is that of a ringed site \cite[Section~0FPJ]{Stacks}. We write
$H^*_{\rm cris}(X)=H^*_{\rm cris}(X/W)\otimes_WK_0$. The first Chern class
$c_1^{\rm cris}\colon H^1(X,\mathcal O_X^*)\to H^2_{\rm cris}(X/W)$ is that of Berthelot and Illusie
\cite{BI70}: with $\mathcal J_{X/W}=\ker(\mathcal O_{X/W}\to i_*\mathcal O_X)$, it is the
boundary map of
\begin{equation}\label{eq:15.1}
  0\to1+\mathcal J_{X/W}\to\mathcal O_{X/W}^*\to i_*\mathcal O_X^*\to0
\end{equation}
followed by the logarithm $1+\mathcal J_{X/W}\to\mathcal J_{X/W}\subset\mathcal O_{X/W}$
\cite[I, (5.1.8)--(5.1.9), p.~24]{Gros}, \cite[(6)--(8) with $m=0$, p.~91]{Pet03}. The sign of
a boundary map depends on a convention (for the triangle of a short exact sequence, and for the
total complex of a double complex); we fix one convention once and for all and do not need to know
which, see Lemma~\ref{lem:15.5}. The class of an invertible sheaf $L$ in $H^1(X,\mathcal O_X^*)$ is that
of the cocycle $(g_{ij})$ defined by $e_j=g_{ij}e_i$ for generating sections $e_i$ of $L$ on the
members of an open covering, as in \cite[Remarque~3.7, p.~75]{Pet03}. The classes
$c_i^{\rm cris}(E)\in H^{2i}_{\rm cris}(X)$ of a locally free sheaf are those of Berthelot and
Illusie, defined from $c_1^{\rm cris}$ by the projective bundle formula; they are functorial and
additive on short exact sequences \cite[Propositions~5.10, 5.11 and~5.13 with $m=0$, and Remarque~5.6]{Pet03},
and they are the images of the logarithmic Chern classes \cite[III, Th\'eor\`eme~1.1.1 and~2.1, pp.~60, 65--66]{Gros}.

In both theories the total Chern class is multiplicative on short exact sequences, so it extends to
$K_0(\operatorname{Vect}(X))$, and $K_0(\operatorname{Vect}(X))$ is the Grothendieck group of
coherent sheaves because $X$ is regular with an ample invertible sheaf (see the proof of
\cite[Lemma~0FEY]{Stacks}). In particular $c_i(\mathcal F)$ is defined for a coherent sheaf
$\mathcal F$, through a finite locally free resolution.

From now on $k$ is a finite field; Lemma~\ref{lem:15.3}(c), on which the comparison rests, is
proved in that case, which is the only one used in this paper. (Lemma~\ref{lem:15.3}(a),(b),
Lemma~\ref{lem:15.4}(a), Lemma~\ref{lem:15.6}(b) and the first identity of \eqref{eq:15.3} hold, with
the same proofs, for every perfect field $k$.)

\emph{The crystalline cycle class.} For an integral closed subscheme $Z\subset X$ of codimension
$r\ge1$ put
\begin{equation}\label{eq:15.2}
  \operatorname{cl}_{\rm cris}(Z)=\frac{(-1)^{r-1}}{(r-1)!}\,c_r^{\rm cris}(\mathcal O_Z)\in H^{2r}_{\rm cris}(X),
\end{equation}
and $\operatorname{cl}_{\rm cris}(X_i)=1_{X_i}$ for a connected component $X_i$; extend by linearity
to cycles. By Remark~\ref{rem:15.9}, every crystalline cycle class map on smooth projective
$k$-schemes which is a homomorphism of unital graded rings on Chow groups and is compatible with
pull-back agrees with \eqref{eq:15.2} up to a
universal factor $\nu^r$ in codimension $r$. (The general theory of crystalline cycle classes is due to Gillet and Messing
\cite{GilletMessing}.)

\begin{theorem}\label{thm:15.1}
There is $\epsilon\in\{1,-1\}$, depending only on the sign conventions fixed above, such that for
every smooth projective $k$-scheme $X$ there is an isomorphism of graded $K_0$-algebras
\[
  \theta_X\colon H^*_{\rm rig}(X/K_0)\xrightarrow{\ \sim\ }H^*_{\rm cris}(X/W)\otimes_WK_0
\]
with the following properties.
\begin{enumerate}
\item[(i)] \emph{Functoriality.} $\theta$ is a natural transformation: $\theta_{X'}\circ f^*=f^*\circ\theta_X$
  for every $k$-morphism $f\colon X'\to X$ of smooth projective $k$-schemes. It commutes with the
  $\sigma$-semilinear Frobenius endomorphisms $\varphi$ induced by the absolute Frobenius of $X$,
  and with the base change isomorphisms for a finite extension $k'/k$.
\item[(ii)] \emph{Chern classes.} $\theta_X(c_i^{\rm rig}(E))=\epsilon^ic_i^{\rm cris}(E)$ for every
  locally free sheaf $E$ of finite rank on $X$ and every $i$.
\item[(iii)] \emph{Cycle classes.} $\theta_X(\operatorname{cl}_{\rm rig}(z))=\epsilon^r\operatorname{cl}_{\rm cris}(z)$
  for every algebraic cycle $z$ of codimension $r$ on $X$.
\item[(iv)] \emph{Trace.} Put $\operatorname{Tr}_{\rm cris}=\epsilon^d\,\operatorname{Tr}_{\rm rig}\circ\theta_X^{-1}$
  on $H^{2d}_{\rm cris}(X)$. Then $\operatorname{Tr}_{\rm cris}(\operatorname{cl}_{\rm cris}(z))=\deg z$
  for every zero-cycle $z$. If $X$ is geometrically connected, then $H^{2d}_{\rm cris}(X)$ has
  dimension one and $\operatorname{Tr}_{\rm cris}$ is the only $K_0$-linear form on it which takes the
  value $[k(P):k]$ on the class of one closed point $P$.
\end{enumerate}
\end{theorem}

The construction of $\theta_X$ is that of \cite[proof of Theorem~4.7 with $X=Y$, p.~32]{BerthelotRW}
(Lemma~\ref{lem:15.4}), compare \cite[Proposition~2, p.~14]{Berthelot86}; what is added here is that it respects
products, and Chern classes, cycle classes and traces up to the sign $\epsilon$. If the boundary map
of \eqref{eq:15.1} is the connecting homomorphism of the long exact cohomology sequence, computed on \v{C}ech cochains by lifting and applying the total differential, then
$\epsilon=-1$ (Lemma~\ref{lem:15.5}); the value of $\epsilon$ is used nowhere (Remarks~\ref{rem:15.8}
and~\ref{rem:15.9}). The corresponding statement for the comparison
of Berthelot and Ogus between de Rham and crystalline cohomology is
\cite[Corollary~11.6]{IIK21}, and the deduction of (ii)--(iv) from the product structure and the
first Chern class follows the same pattern.

\begin{corollary}\label{cor:15.2}
Let $X$ and $Y$ be smooth projective $k$-schemes. With the cup product of the crystalline site, the
classes \eqref{eq:15.2} and the trace $\operatorname{Tr}_{\rm cris}$:
\begin{enumerate}
\item[(a)] $\operatorname{cl}_{\rm cris}$ factors through rational equivalence and
  $\operatorname{cl}_{\rm cris}\colon CH^*(X)\otimes\mathbb Q\to H^{2*}_{\rm cris}(X)$ is a
  homomorphism of graded rings for the intersection product; it commutes with pull-back along
  every morphism $f\colon Y\to X$;
\item[(b)] $\varphi\operatorname{cl}_{\rm cris}(z)=p^r\operatorname{cl}_{\rm cris}(z)$ for
  $z\in CH^r(X)$;
\item[(c)] the pairing $(x,y)\mapsto\operatorname{Tr}_{\rm cris}(x\cup y)$ on
  $H^i_{\rm cris}(X)\times H^{2d-i}_{\rm cris}(X)$ is perfect, and
  $\operatorname{Tr}_{\rm cris}(\operatorname{cl}_{\rm cris}(z)\cup\operatorname{cl}_{\rm cris}(w))=\deg(z\cdot w)$
  for $z\in CH^r(X)$, $w\in CH^{d-r}(X)$;
\item[(d)] $x\otimes y\mapsto\operatorname{pr}_1^*x\cup\operatorname{pr}_2^*y$ is an isomorphism
  $H^*_{\rm cris}(X)\otimes_{K_0}H^*_{\rm cris}(Y)\to H^*_{\rm cris}(X\times Y)$ which carries
  $\operatorname{cl}_{\rm cris}(z)\otimes\operatorname{cl}_{\rm cris}(w)$ to
  $\operatorname{cl}_{\rm cris}(z\times w)$;
\item[(e)] if $f_*\colon H^*_{\rm cris}(Y)\to H^{*+2(\dim X-\dim Y)}_{\rm cris}(X)$ denotes the
  transpose of $f^*$ for the pairings of \textup{(c)}, then
  $\operatorname{cl}_{\rm cris}(f_*z)=f_*\operatorname{cl}_{\rm cris}(z)$ and
  $f_*(f^*x\cup y)=x\cup f_*y$.
\end{enumerate}
In each of \textup{(a)--(e)} the isomorphism $\theta$ carries the rigid statement to the
crystalline one, the classes and traces being multiplied by the signs of
Theorem~\textup{\ref{thm:15.1}(iii),(iv)}.
\end{corollary}

\subsubsection*{The two de Rham models}
Fix a closed immersion of $X$ into the special fibre of a smooth formal $W$-scheme $P$, let
$\mathcal J\subset\mathcal O_P$ be the ideal of $X$ (it contains $p$), and write $P_e=P\otimes W/p^e$.
Let $\mathcal D_e$ be the divided power envelope of the ideal of $X$ in $P_e$, compatible with the
divided powers of $p$, and $\widehat{\mathcal D}=\varprojlim_e\mathcal D_e$. Each $\mathcal D_e$ is a
quasi-coherent $\mathcal O_{P_e}$-algebra supported on $X$, the scheme
$T_e=\underline{\operatorname{Spec}}\,\mathcal D_e$ has the underlying space of $X$, and
$(X,T_e,\delta)$ is an object of $\operatorname{Cris}(X/W)$. Its divided power de Rham complex is
$\Omega^\bullet_{T_e/W,\delta}=\mathcal D_e\otimes_{\mathcal O_{P_e}}\Omega^\bullet_{P_e/W_e}$
\cite[Lemma~07HW]{Stacks}; it is a sheaf of commutative differential graded algebras on $X$, and so
is $\widehat{\mathcal D}\otimes_{\mathcal O_P}\Omega^\bullet_P=\varprojlim_e\Omega^\bullet_{T_e/W,\delta}$.
For a sheaf of differential graded algebras $\mathcal A^\bullet$ on a site, $H^*(\mathcal A^\bullet)$
denotes hypercohomology with the product
$H^i(\mathcal A^\bullet)\otimes H^j(\mathcal A^\bullet)\to H^{i+j}(\mathcal A^\bullet\otimes^{\mathbf L}\mathcal A^\bullet)\to H^{i+j}(\mathcal A^\bullet)$,
the cup product of \cite[Section~0FPJ]{Stacks} followed by the multiplication of $\mathcal A^\bullet$.

\begin{lemma}[products in the crystalline comparison]\label{lem:15.3}
Let $\Omega^\bullet_{X/W}$ be the de Rham complex of the crystalline site
\cite[Section~07J4]{Stacks}, a sheaf of differential graded $\mathcal O_{X/W}$-algebras whose
restriction to an object $(U,T,\delta)$ is $\Omega^\bullet_{T/W,\delta}$.
\begin{enumerate}
\item[(a)] The truncation $\tau\colon\Omega^\bullet_{X/W}\to\mathcal O_{X/W}[0]$ is a homomorphism
  of sheaves of differential graded algebras, and it induces an isomorphism of graded rings
  $H^*(\operatorname{Cris}(X/W),\Omega^\bullet_{X/W})\to H^*_{\rm cris}(X/W)$.
\item[(b)] For every object $(U,T,\delta)$ the restriction map
  $H^*(\operatorname{Cris}(X/W),\Omega^\bullet_{X/W})\to H^*(T,\Omega^\bullet_{T/W,\delta})$ is a
  homomorphism of graded rings.
\item[(c)] If $k$ is finite, the maps $c_e=\operatorname{res}_{T_e}\circ H^*(\tau)^{-1}\colon H^*_{\rm cris}(X/W)\to
  H^*(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$ are compatible when $e$ varies, and they
  induce an isomorphism of graded $W$-algebras
  \[
    c\colon H^*_{\rm cris}(X/W)\xrightarrow{\ \sim\ }H^*\bigl(X,\widehat{\mathcal D}\otimes_{\mathcal O_P}\Omega^\bullet_P\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The kernel of $\tau$ is the differential graded ideal $\Omega^{\ge1}_{X/W}$, so $\tau$ is a
homomorphism of differential graded algebras, and the cup product is functorial for such
homomorphisms. The map $H^*(\tau)$ is bijective because $Ru_{X/W,*}\Omega^i_{X/W}=0$ for $i>0$
\cite[Proposition~07LM]{Stacks}.

(b) The functor $\mathcal F\mapsto\mathcal F_T$ from sheaves on $\operatorname{Cris}(X/W)$ to sheaves on
$T_{\rm Zar}$ \cite[Section~07IN]{Stacks} is restriction along the functor
$T'\mapsto(U\cap T',T',\delta)$ from the open subschemes of $T$ to $\operatorname{Cris}(X/W)$, which is
continuous and cocontinuous; so it is the inverse image functor of a morphism of topoi, it is
exact, and it carries $\mathcal O_{X/W}$ to $\mathcal O_T$ and $\Omega^\bullet_{X/W}$ to
$\Omega^\bullet_{T/W,\delta}$ as differential graded algebras. The cup product is compatible with
pull-back along a morphism of ringed topoi \cite[Lemmas~0FPN and~0H9A]{Stacks}.

(c) The map $c_e$ is the comparison map \cite[(07LP)]{Stacks} for the thickening $T_e$, and by
(a) and (b) it is a homomorphism of graded rings. Restriction along $T_e\to T_{e+1}$ gives the
compatibility.

Let $k$ be finite. Then $P$ is the formal completion of $\mathbb P^N_W$, which is
smooth and of finite presentation over $\mathbb Z_p$ because $W$ is finite \'etale over $\mathbb Z_p$,
and $\operatorname{Cris}(X/W)=\operatorname{Cris}(X/\mathbb Z_p)$, because $W$ is formally \'etale over
$\mathbb Z_p$, so that a divided power thickening over $\mathbb Z_p$ of an open subscheme of $X$ has a
unique $W$-algebra structure compatible with the one of $X$. So $X\subset\mathbb P^N_W$ is as in
\cite[Notation~3.5]{BdJ11}, the sheaves $\mathcal D_e$ are the divided power hulls there, and the global
statement is \cite[Theorem~3.6, p.~8]{BdJ11}, whose map
$R\Gamma_{\rm cris}(X/W)\to R\Gamma(X,\widehat{\mathcal D}\otimes_{\mathcal O_P}\Omega^\bullet_P)$ is the
composite of the inverse of $H^*(\tau)$ \cite[Theorem~3.2]{BdJ11} with $R\varprojlim_e$ of the
restrictions to the thickenings $T_e$; on cohomology it is a bijection $c$ whose composite with the
projection to $H^*(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$ is $c_e$.

\emph{Finite length.} Since $X$ is smooth over $\mathbb F_p$, each $\mathcal D_e$ is flat over
$\mathbb Z/p^e$ (the example after \cite[Corollary~3.10]{BdJ11}), and the proof of
\cite[Corollary~3.10]{BdJ11} identifies
$H^n(\mathbb Z/p^e\otimes^{\mathbf L}_{\mathbb Z_p}R\Gamma_{\rm cris}(X/\mathbb Z_p))$ with
$H^n(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$, and for $e=1$ the corollary identifies
$\mathbb F_p\otimes^{\mathbf L}R\Gamma_{\rm cris}(X/\mathbb Z_p)$ with $R\Gamma_{\rm cris}(X/\mathbb F_p)$.
The latter is computed by the de Rham complex $\Omega^\bullet_{X/\mathbb F_p}=\Omega^\bullet_{X/k}$:
for an affine open $U=\operatorname{Spec}C$ of $X$, \cite[Lemma~07LH]{Stacks} with $A=\mathbb F_p$,
$I=0$ and $P'=C$ (which is smooth over $\mathbb F_p$) shows that the map
$R\Gamma(\operatorname{Cris}(U/\mathbb F_p),\Omega^\bullet_{U/\mathbb F_p})\to\Omega^\bullet_{C/\mathbb F_p}$
given by restriction to the thickening $(U,U,0)$ is a quasi-isomorphism (in its proof the base
change along the augmentation $D\to C$ of the envelope of a presentation is a quasi-isomorphism, and
restriction to $(U,U,0)$ is restriction to $D$ followed by this base change); this map is functorial
in $U$, so it is a quasi-isomorphism globally by the \v{C}ech spectral sequence, as in the proof of
\cite[Theorem~3.6]{BdJ11}. As $X$ is proper over $k$, the groups $H^n(X,\Omega^\bullet_{X/k})$ are
finite-dimensional (Hodge to de Rham spectral sequence). By induction on $e$, using the exact
sequences $0\to\mathbb Z/p\to\mathbb Z/p^e\to\mathbb Z/p^{e-1}\to0$, every
$H^n(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$ has finite length.

Hence, since $R\Gamma(X,\widehat{\mathcal D}\otimes\Omega^\bullet_P)=R\varprojlim_eR\Gamma(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$
(the proof of \cite[Theorem~3.6]{BdJ11}), the map
$H^n(X,\widehat{\mathcal D}\otimes\Omega^\bullet_P)\to\varprojlim_eH^n(X,\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e})$
is bijective: its kernel is $\varprojlim^1_e$ of groups of finite length, which vanishes by the
Mittag-Leffler condition. The projections are multiplicative (they are induced by homomorphisms of
sheaves of differential graded algebras), and every $c_e$ is; so $c$ is multiplicative, and it is
the isomorphism induced by the $c_e$.

\end{proof}

\begin{lemma}[the comparison map]\label{lem:15.4}
\begin{enumerate}
\item[(a)] There is a unique continuous homomorphism of $\mathcal O_P$-algebras
  $\psi\colon\mathcal A_{X,P}\to\widehat{\mathcal D}_{K_0}=\widehat{\mathcal D}\otimes_WK_0$. It is
  horizontal, and
  $\psi\otimes1\colon\mathcal A_{X,P}\otimes_{\mathcal O_P}\Omega^\bullet_P\to\widehat{\mathcal D}_{K_0}\otimes_{\mathcal O_P}\Omega^\bullet_P$
  is a homomorphism of sheaves of differential graded algebras and a quasi-isomorphism.
\item[(b)] $\theta_X=(c\otimes K_0)^{-1}\circ H^*(\psi\otimes1)$ is an isomorphism of graded
  $K_0$-algebras. It does not depend on $P$, and it satisfies
  Theorem~\textup{\ref{thm:15.1}(i)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $U=\operatorname{Spf}A\subset P$ be an affine open subscheme and $f_1,\dots,f_r$ generators
of $\Gamma(U,\mathcal J)$. For $m\ge1$ the closed tube of radius $|p|^{1/p^m}$ has the algebra
$A_{K_0}\{T_1,\dots,T_r\}/(f_j^{p^m}-pT_j)$, the algebra $\Gamma(U,\mathcal A_{X,P})$ is the inverse
limit of these, and $T_j\mapsto(p-1)!\,(f_j^{p^{m-1}})^{[p]}$ defines a continuous homomorphism of
the $m$-th one into the completed divided power envelope of $\mathcal J^{(m-1)}=(f_j^{p^{m-1}},p)$,
tensored with $K_0$ \cite[proof of Proposition~4.5, pp.~30--31]{BerthelotRW}. For $m=1$ the target
is $\Gamma(U,\widehat{\mathcal D}_{K_0})$, because $\mathcal J^{(0)}=\mathcal J$ and because, $X$ being
smooth, $\mathcal D_e$ is locally a divided power polynomial algebra over a smooth lifting of an open
subscheme of $X$, so that $\widehat{\mathcal D}$ has no $p$-torsion; this defines $\psi$.
The image of $A_{K_0}$ is dense in each of these algebras, so a continuous $A$-algebra homomorphism
out of them is unique, the local constructions glue, and $\psi$ commutes with the connections
\cite[p.~31]{BerthelotRW}. Hence $\psi\otimes1$ commutes with the differentials, and it is
multiplicative because $(a\otimes\omega)(b\otimes\eta)=ab\otimes\omega\wedge\eta$ on both sides. It
is a quasi-isomorphism: this is the statement that the morphism (4.7.4) of \cite{BerthelotRW} is a
quasi-isomorphism in the case $X=Y$, where its target is the constant system
$\widehat{\mathcal D}_{K_0}\otimes\Omega^\bullet_P$ and the morphism is $\psi\otimes1$ by the
uniqueness just proved \cite[proof of Theorem~4.7, pp.~33--34]{BerthelotRW}. (The proof there is
local on $X$ and reduces, through the diagonal embedding into a product, to an embedding into a smooth
formal lifting of $X$, for which the tube is the whole generic fibre, $\widehat{\mathcal D}=\mathcal O_P$,
and $\psi$ is the identity.)

(b) By (a) and Lemma~\ref{lem:15.3}, $\theta_X$ is an isomorphism of graded algebras; recall that the
product of $H^*_{\rm rig}(X/K_0)$ is the one induced by the differential graded algebra
$\mathcal A_{X,P}\otimes\Omega^\bullet_P$. Let $f\colon X'\to X$ be a morphism and $X'\subset P'$ an
embedding for $X'$. Embed $X'$ diagonally in $P''=P'\times_WP$. The projections $P''\to P'$ and
$P''\to P$ are morphisms of pairs, over the identity of $X'$ and over $f$. The three constructions
(the complex of the tube, the complex of the divided power envelope, and the maps $c_e$) are
contravariant for morphisms of pairs, and $\psi$ commutes with the induced maps by uniqueness. The
first projection induces isomorphisms on the cohomology of both complexes \cite[4.1]{BerthelotRW},
Lemma~\ref{lem:15.3}(c). With $f=\mathrm{id}$ this shows that $\theta_X$ does not depend on $P$, and
in general that $\theta_{X'}f^*=f^*\theta_X$, since $f^*$ is defined in both theories by this diagram.
The same argument applies to the pair formed by the absolute Frobenius of $X$ and a
$\sigma$-semilinear endomorphism $F$ of $P$ lifting the absolute Frobenius of its special fibre (for
$P$ a formal projective space, $F$ raises the coordinates to the $p$-th power): $F^*$ maps
$\mathcal J$ into $\mathcal J$, it acts on both complexes, it induces $\varphi$ in both theories, and
$\psi F^*=F^*\psi$ by uniqueness (both are continuous ring homomorphisms which agree with $F^*$ on
the dense image of $A_{K_0}$; they are $\sigma$-semilinear rather than $\mathcal O_P$-linear, and the
density argument of (a) applies to them unchanged). Finally, for a finite extension $k'/k$ the ring $W(k')$ is finite
\'etale over $W$, the formal scheme $P\otimes_WW(k')$ is an embedding for $X\otimes_kk'$, and tubes,
divided power envelopes and the maps $c_e$ commute with this base change.
\end{proof}

\begin{lemma}[first Chern classes]\label{lem:15.5}
There is $\epsilon\in\{1,-1\}$, independent of $X$ and $L$, such that
$\theta_X(c_1^{\rm rig}(L))=\epsilon\,c_1^{\rm cris}(L)$ for every invertible sheaf $L$ on every $X$.
If the boundary map of \eqref{eq:15.1} is the connecting homomorphism of the long exact cohomology
sequence, computed on \v{C}ech cochains by lifting and applying the total differential, then $\epsilon=-1$.
\end{lemma}

\begin{proof}
The analogous statement \cite[Corollaire~5.29, p.~101]{Pet03} is not used: its comparison
arrow is defined through \cite[Th\'eor\`eme~5.22]{Pet03} and would have to be identified with
$\theta_X$, and the crystalline representative written in its proof (p.~100) does not satisfy the
cocycle condition for the sign convention of \cite[p.~77]{Pet03}, so it does not fix the sign.
We compute directly. Fix the total differential $\Delta=\delta+(-1)^p\,d$ on the \v{C}ech groups
$C^p(\Omega^q)$ of a complex, as in \cite[p.~77]{Pet03}, on both sides; the argument below with
$\Delta=(-1)^q\delta+d$ on both sides gives the same result, since $x\mapsto(-1)^{pq}x$ carries one
total complex to the other and is the identity in \v{C}ech degree $0$. Choose a finite affine open
covering $\mathfrak U=(P_i)$ of $P$ such that $L$ is trivial on $X_i=X\cap P_i$, let $(g_{ij})$ be
the cocycle with values in $\mathcal O_X^*$ defined by generating sections $e_j=g_{ij}e_i$, and
choose liftings $u_{ij}\in\Gamma(P_i\cap P_j,\mathcal O_P)$ of the $g_{ij}$. Put
$h_{ijk}=u_{ij}u_{jk}u_{ik}^{-1}$, which is the multiplicative \v{C}ech coboundary of $(u_{ij})$
and is congruent to $1$ modulo $\mathcal J$, and $\mu_{ij}=du_{ij}/u_{ij}$.

\emph{Rigid side.} On the tube of $X_i\cap X_j$ the function $u_{ij}$ is invertible, and on the
tube of $X_i\cap X_j\cap X_k$ one has $|h_{ijk}-1|<1$, so $\log h_{ijk}=-\sum_{n\ge1}(1-h_{ijk})^n/n$
converges. The class $c_1^{\rm rig}(L)$ is the class of the \v{C}ech cocycle in the de Rham complex
of the tube with components $\mu_{ij}$ in $C^1(\Omega^1)$ and $\nu_{ijk}=-\log h_{ijk}$ in
$C^2(\mathcal O)$
\cite[Lemme~3.4, pp.~72--74; Remarques~3.7 and~3.8, Proposition~3.9 and Remarque~3.11, pp.~75--79; D\'efinition~4.1]{Pet03};
for $\Delta$ the cocycle condition is $d\nu+\delta\mu=0$ \cite[p.~77]{Pet03}.

\emph{Crystalline side.} On $\operatorname{Cris}(X/W)$ let $\mathcal K^\times$ be the complex
$\mathcal O_{X/W}^*\xrightarrow{d\log}\Omega^1_{X/W}\xrightarrow{d}\Omega^2_{X/W}\to\cdots$ and
$\mathcal K^\times_{\mathcal J}$ its subcomplex with $1+\mathcal J_{X/W}$ in degree zero. Then
$\mathcal K^\times/\mathcal K^\times_{\mathcal J}=i_*\mathcal O_X^*$, the truncation maps this short
exact sequence of complexes to \eqref{eq:15.1}, and the logarithm in degree zero together with the
identity in positive degrees is a morphism of complexes
$\lambda\colon\mathcal K^\times_{\mathcal J}\to\Omega^\bullet_{X/W}$ (because $d(\log(1+x))=dx/(1+x)$
for the divided power logarithm $\log(1+x)=\sum_{n\ge1}(-1)^{n-1}(n-1)!\,x^{[n]}$) lifting $\log\colon1+\mathcal J_{X/W}\to\mathcal O_{X/W}$ through
$\tau$. By the naturality of boundary maps, $H^2(\tau)^{-1}c_1^{\rm cris}(L)$ is the image of the
class of $L$ under $H^1(X,\mathcal O_X^*)\to H^2(\mathcal K^\times_{\mathcal J})\xrightarrow{\lambda}H^2(\Omega^\bullet_{X/W})$.
Suppose first that the boundary map is the connecting homomorphism of the long exact sequence.
Restrict to $T_e$ and compute it with the covering $(X_i)$, by lifting the cocycle $(g_{ij})$ and
applying $\Delta$: the images of the $u_{ij}$ in $\mathcal D_e$ are units lifting the $g_{ij}$, the
\v{C}ech part of $\Delta(u)$ is the multiplicative coboundary $h_{ijk}\in1+\mathcal J_{T_e}$, and its
de Rham part is $(-1)^1d\log u_{ij}=-\mu_{ij}$. So the boundary of $(g_{ij})$ is the cocycle with
components $h_{ijk}$ and $-\mu_{ij}$, and $c_e(c_1^{\rm cris}(L))$ is the class of the cocycle with
components $\log h_{ijk}$ and $-\mu_{ij}$ in $\mathcal D_e\otimes\Omega^\bullet_{P_e/W_e}$, where
$\log h=\sum_{n\ge1}(-1)^{n-1}(n-1)!\,(h-1)^{[n]}$ (a finite sum in $\mathcal D_e$). (As a check,
its component under $\Delta$ in $C^2(\Omega^1)$ is $d(\log h)-\delta\mu=0$, because
$d(\log h)=dh/h=\delta\mu$ by the formula for $d\log(1+x)$ above; the cochain $(\log h,\mu)$ would
not be a cocycle for $\Delta$.)
These classes are compatible in $e$, so by Lemma~\ref{lem:15.3}(c) $c(c_1^{\rm cris}(L))$ is the class of
the cocycle $(\log h_{ijk},-\mu_{ij})$ of $\widehat{\mathcal D}\otimes\Omega^\bullet_P$.

\emph{Comparison.} The homomorphism $\psi$ is $\mathcal O_P$-linear, horizontal and continuous. So
it carries $u_{ij}$ to $u_{ij}$, $\mu_{ij}$ to $\mu_{ij}$, and the convergent series
$\log h_{ijk}$ to the series $\sum_n(-1)^{n-1}(h_{ijk}-1)^n/n=\sum_n(-1)^{n-1}(n-1)!\,(h_{ijk}-1)^{[n]}$
of $\widehat{\mathcal D}_{K_0}$. So $\psi\otimes1$ maps the rigid cocycle $(-\log h_{ijk},\mu_{ij})$ to
the negative of the crystalline one, and
$H^2(\psi\otimes1)(c_1^{\rm rig}(L))=-c(c_1^{\rm cris}(L))$, that is, $\epsilon=-1$. (If $L$ lifts to
$P$, with cocycle $(w_{ij})$, one may take $u=w$, so that $h=1$, and the two classes are $[dw/w]$
and $-[dw/w]$, as in \cite[Remarque~3.11]{Pet03}.)

For another convention for the boundary map of \eqref{eq:15.1}, the class $c_1^{\rm cris}(L)$ is
multiplied by a sign which depends only on that convention, and $\epsilon$ is multiplied by the same
sign. By Remark~\ref{rem:15.8} nothing below depends on the value of $\epsilon$.
\end{proof}

\begin{lemma}[Chern classes]\label{lem:15.6}
For every locally free sheaf $E$ of rank $n$ on $X$:
\begin{enumerate}
\item[(a)] $\theta_X(c_i^{\rm rig}(E))=\epsilon^ic_i^{\rm cris}(E)$ for all $i$, with $\epsilon$ as in
  Lemma~\textup{\ref{lem:15.5}};
\item[(b)] $\operatorname{cl}_{\rm rig}(c_i(E)\cap[X])=c_i^{\rm rig}(E)$ for all $i$, where
  $c_i(E)\cap[X]\in CH^i(X)$ is the Chern class in the Chow group \cite[Definition~42.38.8]{Stacks}.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f\colon F\to X$ be the scheme of complete flags of $E$. It is an iterated projective bundle,
hence smooth and projective over $k$, and $f^*E$ has a filtration with invertible quotients
$L_1,\dots,L_n$. By the projective bundle formula \cite[Corollaire~4.4]{Pet03},
$f^*\colon H^*_{\rm rig}(X/K_0)\to H^*_{\rm rig}(F/K_0)$ is injective; since $\theta$ is a natural
isomorphism, $f^*$ is injective on $H^*_{\rm cris}$ as well.

(a) Rigid Chern classes are functorial and additive
\cite[Proposition~4.7 and Corollaire~5.33]{Pet03}, and so are the crystalline ones. Hence, with
$c=\sum_ic_i$ and $c^{\rm cris}_\epsilon=\sum_i\epsilon^ic_i^{\rm cris}$,
\[
  f^*\theta_X\bigl(c^{\rm rig}(E)\bigr)=\theta_F\Bigl(\prod_j\bigl(1+c_1^{\rm rig}(L_j)\bigr)\Bigr)
   =\prod_j\bigl(1+\epsilon\,c_1^{\rm cris}(L_j)\bigr)=f^*c^{\rm cris}_\epsilon(E)
\]
by Lemma~\ref{lem:15.4}(b) and Lemma~\ref{lem:15.5}; the last equality holds because
$f^*c_i^{\rm cris}(E)$ is the $i$-th elementary symmetric function of the $c_1^{\rm cris}(L_j)$, which is
homogeneous of degree $i$. Comparing components of degree $2i$, and since $f^*$ is injective,
$\theta_X(c_i^{\rm rig}(E))=\epsilon^ic_i^{\rm cris}(E)$.

(b) The map $c\mapsto c\cap[X]$ identifies the ring of bivariant classes with $CH^*(X)$ and its
intersection product \cite[Lemma~0FC2]{Stacks}, and $\operatorname{cl}_{\rm rig}$ is a ring
homomorphism which commutes with pull-back \cite[Corollaire~7.6 and Proposition~7.7]{Pet03}.
Flat pull-back commutes with Chern classes \cite[Lemma~0B7H]{Stacks} and
$c(f^*E)=\prod_j(1+c_1(L_j))$ \cite[Lemma~02UI]{Stacks}, so $f^*(c_i(E)\cap[X])$ is the $i$-th elementary symmetric function of
the divisor classes $\delta_j=c_1(L_j)\cap[F]$. On each connected component of $F$, $\delta_j$ is the class of a Cartier divisor
$D_j$ with $\mathcal O(D_j)\cong L_j$ \cite[Definition~02SJ]{Stacks}, and
$\operatorname{cl}_{\rm rig}(\delta_j)=c_1^{\rm rig}(L_j)$ \cite[Proposition~6.6 with Lemme~3.12]{Pet03}.
Therefore
$f^*\operatorname{cl}_{\rm rig}(c_i(E)\cap[X])=e_i\bigl(c_1^{\rm rig}(L_1),\dots,c_1^{\rm rig}(L_n)\bigr)=f^*c_i^{\rm rig}(E)$,
and $f^*$ is injective.
\end{proof}

\begin{lemma}[cycle classes]\label{lem:15.7}
Let $\operatorname{ch}^{\rm rig},\operatorname{ch}^{\rm cris}\colon K_0(\operatorname{Vect}(X))\otimes\mathbb Q\to H^{2*}$
be the Chern characters formed with the rigid and the crystalline Chern classes, and let
$\Phi\colon K_0(\operatorname{Vect}(X))\otimes\mathbb Q\to CH^*(X)\otimes\mathbb Q$,
$\Phi(\alpha)=\operatorname{ch}(\alpha)\cap[X]$, and put
$\operatorname{ch}^{\rm cris}_\epsilon=\sum_k\epsilon^k\operatorname{ch}^{\rm cris}_k$, with $\epsilon$ as in
Lemma~\textup{\ref{lem:15.5}}. Then $\Phi$ is an isomorphism,
\begin{equation}\label{eq:15.3}
  \operatorname{cl}_{\rm rig}\circ\Phi=\operatorname{ch}^{\rm rig},\qquad
  \theta_X\circ\operatorname{cl}_{\rm rig}=\operatorname{ch}^{\rm cris}_\epsilon\circ\Phi^{-1},
\end{equation}
and for every integral closed subscheme $Z\subset X$ of codimension $r\ge1$
\[
  \theta_X\bigl(\operatorname{cl}_{\rm rig}(Z)\bigr)=\epsilon^r\operatorname{ch}^{\rm cris}_r(\mathcal O_Z)
    =\epsilon^r\,\frac{(-1)^{r-1}}{(r-1)!}\,c^{\rm cris}_r(\mathcal O_Z),\qquad
  c^{\rm cris}_j(\mathcal O_Z)=0\ \ (0<j<r).
\]
\end{lemma}

\begin{proof}
$\Phi$ is an isomorphism by \cite[Lemma~0FEY]{Stacks}. The Chern character is a polynomial with
rational coefficients in the Chern classes, the same in the three theories; so the first identity
of \eqref{eq:15.3} follows from Lemma~\ref{lem:15.6}(b), since $\operatorname{cl}_{\rm rig}$ is a ring
homomorphism and $c\mapsto c\cap[X]$ is a ring isomorphism, and
$\theta_X\circ\operatorname{ch}^{\rm rig}=\operatorname{ch}^{\rm cris}_\epsilon$ by Lemma~\ref{lem:15.6}(a)
because $\theta_X$ is a ring homomorphism and $\operatorname{ch}_k$ is a polynomial of weight $k$ in
the Chern classes ($c_i$ having weight $i$). The second identity follows.

Let $Z$ be as in the statement. By \cite[Proposition~0FEW and its proof, properties~(1) and~(2), with $Y=X$]{Stacks},
$\Phi([\mathcal O_Z])=[Z]+\beta$ with $\beta\in\bigoplus_{j>r}CH^j(X)\otimes\mathbb Q$. Apply
$\theta_X\circ\operatorname{cl}_{\rm rig}$, which is homogeneous: by \eqref{eq:15.3} the component of
degree $2r$ of $\operatorname{ch}^{\rm cris}_\epsilon(\mathcal O_Z)$, which is
$\epsilon^r\operatorname{ch}^{\rm cris}_r(\mathcal O_Z)$, is $\theta_X(\operatorname{cl}_{\rm rig}(Z))$,
and its components $\epsilon^j\operatorname{ch}^{\rm cris}_j(\mathcal O_Z)$ of degree $2j$ vanish for
$j<r$. By Newton's identities between the Chern classes and the components of the Chern character,
the vanishing of $\operatorname{ch}_1,\dots,\operatorname{ch}_{r-1}$ gives $c_1=\dots=c_{r-1}=0$ and
$(r-1)!\operatorname{ch}_r=(-1)^{r-1}c_r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:15.1}]
The isomorphism $\theta_X$ and (i) are Lemma~\ref{lem:15.4}; (ii) is Lemma~\ref{lem:15.6}(a); (iii) is
Lemma~\ref{lem:15.7} and the definition \eqref{eq:15.2}, the case of codimension zero being
$\theta_X(1)=1$ on each connected component.

(iv) For the structure morphism $g\colon X\to\operatorname{Spec}k$ and a closed point $P$,
$g_*\operatorname{cl}_{\rm rig}(P)=\operatorname{cl}_{\rm rig}(g_*P)=[k(P):k]$
\cite[Proposition~6.4]{Pet03}, and $g_*$ on $H^{2d}_{\rm rig}(X/K_0)$ is the trace
\cite[Proposition~2.9 and Th\'eor\`eme~2.10]{Pet03}. So
$\operatorname{Tr}_{\rm rig}(\operatorname{cl}_{\rm rig}(z))=\deg z$ for zero-cycles, and by (iii)
with $r=d$,
$\operatorname{Tr}_{\rm cris}(\operatorname{cl}_{\rm cris}(z))
=\epsilon^d\operatorname{Tr}_{\rm rig}(\theta_X^{-1}\operatorname{cl}_{\rm cris}(z))
=\epsilon^d\epsilon^{d}\operatorname{Tr}_{\rm rig}(\operatorname{cl}_{\rm rig}(z))=\deg z$. If $X$ is
geometrically connected, then $H^{2d}_{\rm rig}(X/K_0)$ has dimension one
\cite[Proposition~2.3 and Remarque~2.1]{Pet03}, hence so has $H^{2d}_{\rm cris}(X)$, and
$\operatorname{cl}_{\rm cris}(P)\ne0$ because its trace is $[k(P):k]$; a linear form on a line is
determined by its value on a nonzero vector.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:15.2}]
Each assertion holds in rigid cohomology, and $\theta$ is a natural isomorphism of algebras which
respects $\varphi$ and carries $(\operatorname{cl}_{\rm rig},\operatorname{Tr}_{\rm rig})$ to
$(\epsilon^r\operatorname{cl}_{\rm cris},\epsilon^d\operatorname{Tr}_{\rm cris})$ (Theorem~\ref{thm:15.1});
each assertion is invariant under this change, so it holds in crystalline cohomology. In detail:
(a), (b) and (d) are invariant because $\epsilon^{r+s}=\epsilon^r\epsilon^s$ and pull-backs preserve
codimension; in (c) the pairing is changed by the factor $\epsilon^d\ne0$, and
$\epsilon^d\cdot\epsilon^r\epsilon^{d-r}=1$; in (e), for $f\colon Y\to X$ the transposes satisfy
$f_*^{\rm cris}=\epsilon^{\dim X-\dim Y}\,\theta f_*^{\rm rig}\theta^{-1}$, and a cycle $z$ of codimension $r$ on
$Y$ has $f_*z$ of codimension $r+\dim X-\dim Y$, so
$f_*^{\rm cris}\operatorname{cl}_{\rm cris}(z)=\epsilon^{r+\dim X-\dim Y}\theta f_*^{\rm rig}\operatorname{cl}_{\rm rig}(z)
=\operatorname{cl}_{\rm cris}(f_*z)$, while the projection formula is linear in $f_*$. The rigid
statements are: (a) \cite[Proposition~6.10, Corollaire~7.6 and
Proposition~7.7]{Pet03}; (b) \cite[Proposition~7.13]{Pet03}; (c) Poincar\'e duality
\cite[Th\'eor\`eme~1.1]{Pet03}, and $\operatorname{Tr}_{\rm rig}(\operatorname{cl}_{\rm rig}(z)\cup\operatorname{cl}_{\rm rig}(w))
=\operatorname{Tr}_{\rm rig}(\operatorname{cl}_{\rm rig}(z\cdot w))=\deg(z\cdot w)$ by (a) and the
proof of Theorem~\ref{thm:15.1}(iv); (d) the K\"unneth formula \cite[Th\'eor\`eme~1.1]{Pet03}, and
$z\times w=\operatorname{pr}_1^*z\cdot\operatorname{pr}_2^*w$ with (a); (e)
\cite[Propositions~6.4 and~2.9]{Pet03}, where $f_*$ is the transpose of $f^*$ for the
Poincar\'e pairings.
\end{proof}

\begin{remark}[rigidity]\label{rem:15.8}
The proofs of Lemmas~\ref{lem:15.6} and~\ref{lem:15.7} use only that $\theta$ is a natural
transformation of functors with values in graded algebras and Lemma~\ref{lem:15.5}. The latter is a
normalization: for any natural transformation $\theta'$ of this kind there is a constant
$\lambda\in K_0$ with $\theta'(c_1^{\rm rig}(L))=\lambda\,c_1^{\rm cris}(L)$ for all $X$ and $L$.
Indeed $H^2_{\rm cris}(\mathbb P^n)$ is spanned by $c_1^{\rm cris}(\mathcal O(1))$ (by
Theorem~\ref{thm:15.1}(ii), since $H^2_{\rm rig}(\mathbb P^n/K_0)$ is spanned by
$c_1^{\rm rig}(\mathcal O(1))$ \cite[Corollaire~4.4]{Pet03}; see also
\cite[I, Corollaire~4.2.15 and Th\'eor\`eme~5.1.5]{Gros}), and on a line $c_1^{\rm cris}(\mathcal O(1))$
is the class \eqref{eq:15.2} of a point, which is not zero by Theorem~\ref{thm:15.1}(iv). So
$\theta'(c_1^{\rm rig}(\mathcal O_{\mathbb P^n}(1)))=\lambda_n c_1^{\rm cris}(\mathcal O_{\mathbb P^n}(1))$,
restriction to a line gives $\lambda_n=\lambda_1$, every very ample sheaf is a pull-back of
$\mathcal O(1)$, and every invertible sheaf on $X$ is $L_1\otimes L_2^{-1}$ with $L_1,L_2$ very ample.
Then $\theta'(\operatorname{cl}_{\rm rig}(z))=\lambda^r\operatorname{cl}_{\rm cris}(z)$ for
$z\in CH^r(X)$, by the proofs of Lemmas~\ref{lem:15.6} and~\ref{lem:15.7} (the injectivity of $f^*$ on
$H^*_{\rm cris}$ for flag bundles being a property of crystalline cohomology: it was deduced from
$\theta$ in the proof of Lemma~\ref{lem:15.6}, and it is also \cite[Proposition~5.11 with
$m=0$]{Pet03}). So a natural isomorphism of algebras between the two theories respects cycle
classes up to this twist, and Lemma~\ref{lem:15.5} says that $\lambda=\epsilon$ for $\theta$. Assertions
(a)--(e) of Corollary~\ref{cor:15.2}, for the classes $\lambda^r\operatorname{cl}_{\rm cris}$ and the trace
$\lambda^{-d}\operatorname{Tr}_{\rm cris}$, are equivalent to those for $\operatorname{cl}_{\rm cris}$ and
$\operatorname{Tr}_{\rm cris}$ when $\lambda\ne0$, as in Remark~\ref{rem:15.9}.
\end{remark}

\begin{remark}[uniqueness of the crystalline cycle class]\label{rem:15.9}
Let $\operatorname{cl}'$ assign to every smooth projective $k$-scheme $X$ a homomorphism of unital
graded rings $CH^*(X)\otimes\mathbb Q\to H^{2*}_{\rm cris}(X)$, compatible with pull-back along all
$k$-morphisms (on Chow groups, the Gysin map $f^!$ of \cite[Lemma~0FFB]{Stacks}). Then there is
$\nu\in K_0$, independent of $X$, with
$\operatorname{cl}'(z)=\nu^r\operatorname{cl}_{\rm cris}(z)$ for $z\in CH^r(X)$; and $\nu\ne0$ if
$\operatorname{cl}'$ of some point on some $X$ of positive dimension is not zero. Indeed:

(1) \emph{Divisors.} By Theorem~\ref{thm:15.1}(ii) and \cite[Corollaire~4.4]{Pet03},
$H^2_{\rm cris}(\mathbb P^n)=K_0\,\xi_n$ with $\xi_n=c_1^{\rm cris}(\mathcal O_{\mathbb P^n}(1))$, and
$\xi_1=\operatorname{cl}_{\rm cris}(\text{point})\ne0$ (Theorem~\ref{thm:15.1}(iv)). Write
$\operatorname{cl}'(H_n)=\nu_n\xi_n$ for the class $H_n$ of a hyperplane. Pull-back to a line gives
$\nu_n=\nu_1=:\nu$. If $L$ is very ample on $X$, then $L=g^*\mathcal O(1)$ for a morphism
$g\colon X\to\mathbb P^n$ and $c_1(L)\cap[X]=g^!H_n$, because $g^![\mathbb P^n]=[X]$ and $g^!$
commutes with the bivariant class $c_1(\mathcal O(1))$ (the proof of \cite[Lemma~0FFB]{Stacks}), so
$\operatorname{cl}'(c_1(L)\cap[X])=g^*(\nu\xi_n)=\nu\,c_1^{\rm cris}(L)$; both sides are additive in
$L$, and every invertible sheaf is $L_1\otimes L_2^{-1}$ with $L_1,L_2$ very ample, so
$\operatorname{cl}'(c_1(L)\cap[X])=\nu\,c_1^{\rm cris}(L)$ for every $L$.

(2) \emph{Chern classes.} The proof of Lemma~\ref{lem:15.6}(b), with $\operatorname{cl}'$ in place of
$\operatorname{cl}_{\rm rig}$ and $\nu\,c_1^{\rm cris}$ in place of $c_1^{\rm rig}$, gives
$f^*\operatorname{cl}'(c_i(E)\cap[X])=e_i(\nu c_1^{\rm cris}(L_1),\dots,\nu c_1^{\rm cris}(L_n))
=\nu^if^*c_i^{\rm cris}(E)$ on the flag bundle $f\colon F\to X$ of $E$ (for the smooth morphism $f$
the Gysin map $f^!$ is flat pull-back, see the proof of \cite[Lemma~0FF6]{Stacks}), and $f^*$ is
injective on $H^*_{\rm cris}$; so $\operatorname{cl}'(c_i(E)\cap[X])=\nu^ic_i^{\rm cris}(E)$.

(3) \emph{Cycles.} As $\operatorname{cl}'$ is $\mathbb Q$-linear and multiplicative and
$c\mapsto c\cap[X]$ is a ring isomorphism \cite[Lemma~0FC2]{Stacks}, (2) gives
$\operatorname{cl}'\circ\Phi=\sum_k\nu^k\operatorname{ch}^{\rm cris}_k$ in the notation of
Lemma~\ref{lem:15.7}. For an integral $Z$ of codimension $r\ge1$, $\Phi([\mathcal O_Z])=[Z]+\beta$ with
$\beta$ of codimension $>r$, so comparing components of degree $2r$,
$\operatorname{cl}'(Z)=\nu^r\operatorname{ch}^{\rm cris}_r(\mathcal O_Z)=\nu^r\operatorname{cl}_{\rm cris}(Z)$,
the last equality by Lemma~\ref{lem:15.7}. In codimension $0$, compatibility with pull-back to the
connected components and unitality give $\operatorname{cl}'([X_i])=1_{X_i}$.

For $\operatorname{cl}'=\theta\circ\operatorname{cl}_{\rm rig}$ (a ring homomorphism compatible with
pull-back by \cite[Corollaire~7.6 and Proposition~7.7]{Pet03} and Theorem~\ref{thm:15.1}(i)),
$\nu=\epsilon$. In particular every cycle class map making crystalline cohomology a Weil cohomology (a
homomorphism of unital graded rings compatible with pull-back, with nonzero class of a point) is
$\nu^r\operatorname{cl}_{\rm cris}$ for a universal
$\nu\ne0$, and the assertions of Corollary~\ref{cor:15.2} hold for it with the trace
$\nu^{-d}\operatorname{Tr}_{\rm cris}$, which for $X$ geometrically connected is the trace normalized
on the class of a point: the factors $\nu^{r+s}=\nu^r\nu^s$ and $\nu^{-d}\nu^r\nu^{d-r}=1$ cancel as
for $\epsilon$ in the proof of Corollary~\ref{cor:15.2}, and the transposes for the new traces are
$\nu^{\dim X-\dim Y}f_*$ (for $f\colon Y\to X$, as in Corollary~\ref{cor:15.2}(e)).
\end{remark}

\begin{remark}[use in the Tate input]\label{rem:15.10}
In the next subsection the $p$-adic statements are proved for crystalline cohomology from the
properties of rigid cohomology with its products, classes and trace. By Theorem~\ref{thm:15.1} and
Corollary~\ref{cor:15.2}, applied to the varieties $Y_m$ over the finite fields $k_m$ of the next
subsection, these properties hold word for word for $H^*_{\rm cris}(Y_m/W(k_m))[1/p]$ with the cup product of the crystalline site, the cycle
classes \eqref{eq:15.2} and the trace $\operatorname{Tr}_{\rm cris}$: the operator $\pi$ is
$\varphi^a$ in both theories, so $\theta_Y$ carries $T^r$, $E^r$ and the span of the cycle classes
of one theory onto those of the other (the factor $\epsilon^r$ does not change a span), it carries
the pairing defined by $\operatorname{Tr}_{\rm rig}$ to $\epsilon^d$ times the one defined by
$\operatorname{Tr}_{\rm cris}$, and it respects the K\"unneth decompositions. These are the classes
and the products in which the specialization of Hodge classes is stated: the comparison of
Berthelot and Ogus carries de Rham cycle classes to $\nu_0^r$ times the classes \eqref{eq:15.2} of the
specialized cycles, $\nu_0$ the constant of Lemma~\ref{lem:15.20}, and respects cup products
\cite[Corollary~11.6]{IIK21}; every crystalline cycle class map which is a ring homomorphism compatible
with pull-back is $\nu^r$ times the classes \eqref{eq:15.2}, for a universal $\nu$
(Remark~\ref{rem:15.9}).
\end{remark}
\subsection{The Tate input}\label{sec:15.2}

This subsection states and proves the input on the special fibre that the construction of the
common model uses (the spanning of the Frobenius invariants by algebraic classes, in the
$\ell$-adic and in the crystalline realization), together with the isogeny form used in
\eqref{item:15.4}. Everything here concerns abelian varieties over finite fields; nothing depends on
the characteristic-zero variety, on the ramification of its field of definition at $p$, or on the
reduction type.

\subsubsection*{Notation}
Let $k=\mathbb F_q$, $q=p^a$, let $F=\overline{k}$ and $k_m=\mathbb F_{q^m}\subset F$. For an abelian
variety $Y$ over $k$ of dimension $d$ write $Y_m=Y\otimes_k k_m$, $Z^r(Y)$ for the group of
algebraic cycles of codimension $r$ on $Y$ (defined over $k$), and
\[
  N^r(Y)=\bigl(Z^r(Y)/\!\equiv_{\rm num}\bigr)\otimes\mathbb Q,\qquad \rho_r(Y)=\dim_{\mathbb Q}N^r(Y),
\]
where $z\equiv_{\rm num}0$ means $\deg(z\cdot w)=0$ for every $w\in Z^{d-r}(Y)$. We use two cohomology
theories $\mathcal H$, with coefficient field $K_{\mathcal H}$:
\begin{itemize}
\item[$(\ell)$] for a prime $\ell\neq p$, $\mathcal H^i(Y)=H^i(Y_F,\mathbb Q_\ell)$ and $K_{\mathcal H}=\mathbb Q_\ell$;
\item[$(p)$] $\mathcal H^i(Y)=H^i_{\rm cris}(Y/W(k))\otimes_{W(k)}K_0$ with $K_0=W(k)[1/p]$, and
  $K_{\mathcal H}=K_0$; here $\varphi$ denotes the $\sigma$-semilinear crystalline Frobenius. It is
  identified with rigid cohomology $H^i_{\rm rig}(Y/K_0)$ by the isomorphism $\theta_Y$ of
  Theorem~\ref{thm:15.1}, which respects products and $\varphi$, and carries cycle classes and traces
  to crystalline ones up to the universal signs of Theorem~\ref{thm:15.1}. In this case
  $\operatorname{cl}_{\mathcal H}$ is the class \eqref{eq:15.2} and the trace is the trace
  $\operatorname{Tr}_{\rm cris}$ of Theorem~\ref{thm:15.1}(iv).
\end{itemize}
In both cases $\pi$ denotes the endomorphism of $\mathcal H^*(Y)$ induced by the $q$-power Frobenius
endomorphism $\pi_Y$ of $Y$; it is $K_{\mathcal H}$-linear, and in case $(p)$ it equals $\varphi^a$.
Cycle classes are untwisted by a fixed choice of generator of $\mathbb Z_\ell(1)$ in case $(\ell)$, so
that both theories have $\operatorname{cl}_{\mathcal H}\colon Z^r(Y)\to\mathcal H^{2r}(Y)$. Put
\[
  T^r_{\mathcal H}(Y)=\ker\bigl(\pi-q^r\mid \mathcal H^{2r}(Y)\bigr),\qquad
  E^r_{\mathcal H}(Y)=\bigcup_{n\ge1}\ker\bigl((\pi-q^r)^n\mid \mathcal H^{2r}(Y)\bigr),
\]
the Tate space and the generalized eigenspace of $\pi$ for the eigenvalue $q^r$.

\subsubsection*{Standard properties used}
The proof uses only the following properties of the two theories. We list each with a source.

\begin{itemize}
\item[(H1)] \emph{Poincar\'e duality and the zeta formula.} $\mathcal H^i(Y)$ is finite-dimensional,
  zero for $i\notin[0,2d]$, and $\mathcal H^*(Y)$ is a graded-commutative $K_{\mathcal H}$-algebra on
  which $\pi$ acts by algebra automorphisms. $\mathcal H^{2d}(Y)$ is one-dimensional with a trace
  isomorphism $\operatorname{Tr}\colon\mathcal H^{2d}(Y)\to K_{\mathcal H}$, $\pi$ acts on it as
  $q^d$, and the cup product pairing $\mathcal H^i(Y)\times\mathcal H^{2d-i}(Y)\to K_{\mathcal H}$ is
  perfect. Moreover
  \[
    Z(Y,t)=\prod_{i=0}^{2d}P_i(t)^{(-1)^{i+1}},\qquad P_i(t)=\det\bigl(1-t\pi\mid\mathcal H^i(Y)\bigr).
  \]
  These are two of the three axioms of Katz and Messing (the third is weak Lefschetz)
  \cite[\S II, pp.~73--74]{KM74}, who state that $\ell$-adic and crystalline cohomology
  satisfy them \cite[p.~74]{KM74}. For the $p$-adic theory with the trace
  $\operatorname{Tr}_{\rm cris}$, the assertions other than the zeta formula hold for rigid
  cohomology by \cite[Th\'eor\`eme~1.1, pp.~63--64]{Pet03} (finiteness, trace and Poincar\'e
  duality, K\"unneth, extension of the base field), and $\theta_Y$ carries them to crystalline
  cohomology: it is an isomorphism of graded algebras commuting with $\pi$, and it carries
  $\operatorname{Tr}_{\rm rig}$ to $\epsilon^d\operatorname{Tr}_{\rm cris}$
  (Theorem~\ref{thm:15.1}(i),(iv)). That $\pi$ acts on $\mathcal H^{2d}(Y)$ as $q^d$ follows from (H3),
  since $\mathcal H^{2d}(Y)$ is spanned by the class of the origin. Since $\theta_Y$ commutes with $\pi$,
  $\det(1-t\pi\mid H^i_{\rm rig}(Y/K_0))$ is the crystalline polynomial $P_i(t)$.
\item[(H2)] \emph{Independence and weights.} $P_i(t)$ is the same polynomial for both theories, it
  lies in $\mathbb Z[t]$, and its reciprocal roots have complex absolute value $q^{i/2}$ under every
  embedding into $\mathbb C$ \cite[D1, p.~73, and Theorem~1, p.~74]{KM74}; for abelian
  varieties the weights are Weil's theorem.
\item[(H3)] \emph{Cycle classes.} $\operatorname{cl}_{\mathcal H}$ is additive, factors through rational
  equivalence, satisfies $\pi\operatorname{cl}_{\mathcal H}(z)=q^r\operatorname{cl}_{\mathcal H}(z)$
  for $z\in Z^r(Y)$, and is compatible with intersection products and degree:
  \[
    \operatorname{Tr}\bigl(\operatorname{cl}_{\mathcal H}(z)\cup\operatorname{cl}_{\mathcal H}(w)\bigr)
      =\deg(z\cdot w)\in\mathbb Z\qquad(z\in Z^r(Y),\ w\in Z^{d-r}(Y)).
  \]
  For $\ell$-adic cohomology see \cite[\S23, pp.~141--142 (with Theorem~23.4), and Theorem~24.1(a),
  p.~144]{LEC}, applied over $F$. For rigid cohomology $H^*_{\rm rig}(Y/K_0)$, with its own
  product, trace and cycle classes, the cycle class map is defined on rational equivalence classes
  of arbitrary cycles and is a homomorphism of rings on a smooth variety
  \cite[Proposition~6.10, p.~111, and Corollaire~7.6, p.~115]{Pet03}; it commutes with
  pull-back and proper push-forward \cite[Propositions~7.7 and~6.4]{Pet03}, and
  $\varphi\operatorname{cl}(z)=p^r\operatorname{cl}(z)$ \cite[Proposition~7.13, p.~118]{Pet03}.
  Push-forward to $\operatorname{Spec}k$ is given by the trace in top degree
  \cite[Th\'eor\`eme~2.10]{Pet03}, so
  $\operatorname{Tr}(\operatorname{cl}(z)\cup\operatorname{cl}(w))=\deg(z\cdot w)$. By
  Theorem~\ref{thm:15.1} and Corollary~\ref{cor:15.2}(a)--(c), the same statements hold for crystalline
  cohomology with its cup product, the cycle classes \eqref{eq:15.2} and the trace
  $\operatorname{Tr}_{\rm cris}$; and $\pi=\varphi^a$ gives
  $\pi\operatorname{cl}(z)=p^{ar}\operatorname{cl}(z)=q^r\operatorname{cl}(z)$.
\item[(H4)] \emph{K\"unneth and abelian varieties.} The K\"unneth formula
  $\mathcal H^*(Y\times Y')\cong\mathcal H^*(Y)\otimes\mathcal H^*(Y')$, compatibly with $\pi$, cup
  products and exterior products of cycle classes, and the compatibility with base change
  $k\subset k_m$, $\mathcal H^*(Y_m)=\mathcal H^*(Y)\otimes_{K_{\mathcal H}}K_{\mathcal H,m}$ with
  $\pi_{Y_m}=\pi^m\otimes1$ (here $K_{\mathcal H,m}=W(k_m)[1/p]$ in case $(p)$ and $\mathbb Q_\ell$ in
  case $(\ell)$), hold; for rigid cohomology see \cite[Th\'eor\`eme~1.1, pp.~63--64]{Pet03}, and
  for crystalline cohomology the K\"unneth formula with exterior products of cycle classes, and the
  action of correspondences, are Corollary~\ref{cor:15.2}(d),(e), and the base change is
  the last step of the proof of Lemma~\ref{lem:15.4}(b), with which $\theta$ commutes
  (Theorem~\ref{thm:15.1}(i)). Correspondences act compatibly with $\operatorname{cl}_{\mathcal H}$ by (H3)
  and the projection formula. If $\mu$ is the addition map of $Y$, then
  $\mu\circ(\mathrm{id},0)=\mathrm{id}=\mu\circ(0,\mathrm{id})$ gives
  $\mu^*x=x\otimes1+1\otimes x+\sum x_i\otimes y_i$ with $\deg x_i,\deg y_i>0$. Since
  $\mathcal H^0=K_{\mathcal H}$, $\mathcal H^i=0$ for $i>2d$ and $\dim\mathcal H^1=\deg P_1=2d$, we get
  $\mathcal H^*(Y)=\bigwedge^*\mathcal H^1(Y)$ \cite[I, Lemma~12.2, p.~55]{Mil08}. In degree one
  $\mu^*x=x\otimes1+1\otimes x$, so $(\alpha+\beta)^*=\alpha^*+\beta^*$ on $\mathcal H^1$. In case $(p)$,
  $\mathcal H^1(Y)$ is the Dieudonn\'e isocrystal of $Y[p^\infty]$ \cite[Examples~1.8(1), p.~14]{Liedtke}.
  These are used in Corollary~\ref{cor:15.14}, Proposition~\ref{prop:15.15} and
  Remark~\ref{rem:15.17}; not in Proposition~\ref{prop:15.12}.
\end{itemize}

\subsubsection*{The input from the Tate conjecture}
The arithmetic input is the following theorem.

\begin{theorem}[Milne; the Hodge conjecture for CM abelian varieties]\label{thm:15.11}
For every abelian variety $Y$ over a finite field $\mathbb F_q$ and every $r\ge0$,
\[
  Z(Y,t)\sim c_r(Y)\,(1-q^rt)^{-\rho_r(Y)}\quad\text{as }t\to q^{-r},\qquad c_r(Y)\neq0 .
\]
\end{theorem}

This is the full Tate conjecture for abelian varieties over finite fields in the form
\cite[Theorem~3.1 and \S3.2, p.~7]{Mil26}: Milne proved that it follows from the Hodge conjecture
for complex abelian varieties of CM type \cite{Milne99a,Milne99b}, and the latter is the main theorem of
the preprint \cite{CMH} (stated as \cite[Theorem~2.1]{Mil26}). The statement involves no cohomology
theory: it says that the order of the pole of $Z(Y,t)$ at $t=q^{-r}$ equals $\rho_r(Y)$. We use it
only in this form.

\begin{proposition}[the Tate input]\label{prop:15.12}
Let $Y$ be an abelian variety of dimension $d$ over a finite field $k$, let $0\le r\le d$, and let
$\mathcal H$ be $\ell$-adic cohomology ($\ell\neq p$) or crystalline cohomology. Then:
\begin{enumerate}
\item[(a)] $T^r_{\mathcal H}(Y)$ is spanned over $K_{\mathcal H}$ by $\operatorname{cl}_{\mathcal H}(Z^r(Y))$;
\item[(b)] $T^r_{\mathcal H}(Y)=E^r_{\mathcal H}(Y)$, that is, $\pi$ acts semisimply on the generalized
  eigenspace for $q^r$;
\item[(c)] for $z\in Z^r(Y)$, $\operatorname{cl}_{\mathcal H}(z)=0$ if and only if $z\equiv_{\rm num}0$,
  and $\operatorname{cl}_{\mathcal H}$ induces an isomorphism
  $N^r(Y)\otimes_{\mathbb Q}K_{\mathcal H}\xrightarrow{\ \sim\ }T^r_{\mathcal H}(Y)$; in particular
  $\dim T^r_{\mathcal H}(Y)=\rho_r(Y)$ for both theories;
\item[(d)] the cup product pairing $T^r_{\mathcal H}(Y)\times T^{d-r}_{\mathcal H}(Y)\to K_{\mathcal H}$
  is perfect.
\end{enumerate}
The same holds with $(Y,k)$ replaced by $(Y_m,k_m)$ for every $m\ge1$.
\end{proposition}

For $\ell$-adic cohomology, (a)--(d) are the standard equivalent forms of the full Tate conjecture
\cite[\S2]{Tate94}, \cite[Theorem~1.5]{MilneAIM}, and Milne remarks that these statements have $p$-adic analogues
\cite[Remark~1.9]{MilneAIM}. The passage from one prime $\ell\neq p$ to the prime $p$ and crystalline
cohomology is stated by Milne \cite[Theorem~1.2 and the sentence after its proof, p.~4]{MilTSC19}, the
proof being referred to \cite[\S2]{Tate94}. For a variety of abelian type over a finite field that satisfies
the Tate conjecture, Kahn proves that rational and numerical equivalence coincide, so that homological and
numerical equivalence coincide for every Weil cohomology \cite[Th\'eor\`eme~1, p.~978, and the proof of
Corollaire~2.1, p.~982]{Kah03}; for abelian fourfolds over a finite field Broe states that rational and
numerical equivalence coincide \cite[Corollary~8.1(i)]{Bro26} and that the crystalline Tate conjecture holds
\cite[Corollary~8.1(ii)]{Bro26}. We give a direct proof for abelian varieties. It is short, it is the
same for both theories, and the crystalline case is the one used below.

\begin{lemma}[invariants of the Frobenius torus]\label{lem:15.13}
Let $W$ be a finite-dimensional vector space over a field, let $\gamma\in GL(W)$, let $D$ be the
Zariski closure of the subgroup generated by $\gamma$, and let $N=[D:D^\circ]$. Then for every
$m\ge1$ the Zariski closure of $\langle\gamma^{mN}\rangle$ is $D^\circ$. Consequently, for every
finite-dimensional algebraic representation $U$ of $D$,
\[
  U^{D^\circ}=U^{\gamma^N}=\bigcup_{m\ge1}U^{\gamma^m}.
\]
\end{lemma}

Let $C$ be an abelian variety of dimension $g$ over $k$ and $V=\mathcal H^1(C)$. Let
$D\subset GL(V\otimes\overline{K}_{\mathcal H})\times\mathbb G_m$ be the Zariski closure of the
subgroup generated by $(\pi,q)$ and $H=D^\circ$. The group $D$ acts on $V$, on $V^\vee$
contragrediently, and on the line $K_{\mathcal H}(1)$ through the inverse of the second coordinate,
compatibly with $\pi$ (which acts on $K_{\mathcal H}(r)$ as $q^{-r}$). For $a,b\ge0$ and $r\in\mathbb Z$
put $T^{a,b}(r)=V^{\otimes a}\otimes(V^\vee)^{\otimes b}\otimes K_{\mathcal H}(r)$.

\begin{corollary}[tensor form]\label{cor:15.14}
In this situation:
\begin{enumerate}
\item[(i)] there is $N\ge1$ such that $T^{a,b}(r)^H=T^{a,b}(r)^{\pi^N}=\bigcup_mT^{a,b}(r)^{\pi^m}$ for all
  $a,b,r$; a vector fixed by $H$ is fixed by a power of $\pi$, and conversely;
\item[(ii)] if $a-b\neq2r$ then $T^{a,b}(r)^H=0$;
\item[(iii)] if $a-b=2r$, put $s=gb+r$ and $n=a+b$. Then $T^{a,b}(r)$ is $\pi$-equivariantly the
  K\"unneth summand $\mathcal H^1(C)^{\otimes a}\otimes\mathcal H^{2g-1}(C)^{\otimes b}$ of
  $\mathcal H^{2s}(C^n)$, twisted by $(s)$, cut out by an idempotent correspondence $p$ with rational
  coefficients, and $T^{a,b}(r)^H$ is spanned over $\overline K_{\mathcal H}$ by the classes
  $p\cdot\operatorname{cl}_{\mathcal H}(z)$ with $z$ an algebraic cycle of codimension $s$ on
  $C^n_{k_N}$. The cup product pairs $T^{a,b}(r)^H$ perfectly with the invariants of the dual
  summand, and $\operatorname{cl}_{\mathcal H}$ identifies numerical classes in that summand, after
  extension of scalars, with $T^{a,b}(r)^H$.
\end{enumerate}
\end{corollary}

\begin{proposition}[isogeny form]\label{prop:15.15}
Let $C$ be an abelian variety over $k$, let $V=\mathcal H^1(C)$, and let $\mathcal B=\operatorname{End}^0(C)$.
\begin{enumerate}
\item[(a)] $\pi$ acts semisimply on $V$, and $\alpha\mapsto\alpha^*$ induces an isomorphism
  $\mathcal B^{\rm op}\otimes_{\mathbb Q}K_{\mathcal H}\xrightarrow{\sim}\operatorname{End}_{K_{\mathcal H}}(V)^{\pi}$
  onto the commutant of $\pi$, for both theories.
\item[(b)] Suppose all endomorphisms of $C_F$ are defined over $k$ and the closure of
  $\langle\pi\rangle$ in $GL(V\otimes\overline K_{\mathcal H})$ is connected (both hold after replacing
  $k$ by a finite extension). Let $V=\bigoplus_\lambda V_\lambda$ be the decomposition of
  $V\otimes\overline K_{\mathcal H}$ into weight spaces of the Frobenius torus. Then
  \begin{equation}\label{item:15.4}
    \operatorname{End}^0(C_F)\otimes_{\mathbb Q}\overline K_{\mathcal H}=\bigoplus_\lambda\operatorname{End}(V_\lambda)
  \end{equation}
  (as algebras up to the opposite structure, which is immaterial here).
\end{enumerate}
\end{proposition}

\subsubsection*{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:15.13}]
Since $D/D^\circ$ has order $N$, $\gamma^N\in D^\circ$; let $E_m$ be the closure of
$\langle\gamma^{mN}\rangle$, so $E_m\subset D^\circ$. The group $\langle\gamma\rangle$ is the union of
the cosets $\gamma^i\langle\gamma^{mN}\rangle$, $0\le i<mN$; taking closures,
$D=\bigcup_{i<mN}\gamma^iE_m$. So $E_m$ is a closed subgroup of finite index in $D$, hence open, hence
contains $D^\circ$. Thus $E_m=D^\circ$. The stabilizer of a vector of $U$ is closed, so a vector fixed
by $\gamma^{mN}$ is fixed by $E_m=D^\circ$: $U^{\gamma^{mN}}=U^{D^\circ}$. With $m=1$ this is
$U^{D^\circ}=U^{\gamma^N}$; and for every $m$, $U^{\gamma^m}\subset U^{\gamma^{mN}}=U^{D^\circ}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:15.12}]
Theorem~\ref{thm:15.11} applies to $Y_m$ over $k_m$, and (H1)--(H3) hold over $k_m$; so it is enough
to treat $m=1$. Fix $\mathcal H$, write $K=K_{\mathcal H}$, $\operatorname{cl}=\operatorname{cl}_{\mathcal H}$,
$T^r=T^r_{\mathcal H}(Y)$, $E^r=E^r_{\mathcal H}(Y)$, let $S^r\subset\mathcal H^{2r}(Y)$ be the
$K$-span of $\operatorname{cl}(Z^r(Y))$, let $\mu_r=\dim_KE^r$ and $\rho_r=\rho_r(Y)$ (finite, e.g.\
\cite[Theorem~23.6]{LEC}).

\emph{Step 1: $S^r\subset T^r\subset E^r$.} By (H3), $\pi\operatorname{cl}(z)=q^r\operatorname{cl}(z)$.

\emph{Step 2: $\dim_KS^r\ge\rho_r$.} Choose $z_1,\dots,z_{\rho_r}\in Z^r(Y)$ whose numerical classes
form a basis of $N^r(Y)$ and $w_1,\dots,w_{\rho_{d-r}}\in Z^{d-r}(Y)$ whose numerical classes form a basis of
$N^{d-r}(Y)$, and let $M=(\deg(z_i\cdot w_j))\in M_{\rho_r\times\rho_{d-r}}(\mathbb Q)$. If $c\in\mathbb Q^{\rho_r}$
and $c^{\mathsf T}M=0$, then (after clearing denominators) $z=\sum c_iz_i$ satisfies $\deg(z\cdot w_j)=0$
for all $j$, hence $\deg(z\cdot w)=0$ for all $w\in Z^{d-r}(Y)$, because $\deg(z\cdot w)$ depends only
on the numerical class of $w$; so $z\equiv_{\rm num}0$ and $c=0$. Thus $M$ has rank $\rho_r$ over
$\mathbb Q$, hence over $K$. If $\sum_ic_i\operatorname{cl}(z_i)=0$ with $c_i\in K$, then by (H3)
$0=\operatorname{Tr}\bigl(\sum_ic_i\operatorname{cl}(z_i)\cup\operatorname{cl}(w_j)\bigr)=\sum_ic_iM_{ij}$
for every $j$, so $c=0$. The classes $\operatorname{cl}(z_i)$ are therefore linearly independent over $K$.

\emph{Step 3: $\mu_r$ is the order of the pole of $Z(Y,t)$ at $t=q^{-r}$.} Write
$P_i(t)=\prod_j(1-\alpha_{ij}t)$, the $\alpha_{ij}$ being the eigenvalues of $\pi$ on $\mathcal H^i(Y)$
with multiplicity. By (H2), $P_i\in\mathbb Z[t]$ and each $\alpha_{ij}$ has absolute value $q^{i/2}$ under
every complex embedding. If $P_i(q^{-r})=0$ then $\alpha_{ij}=q^r$ for some $j$, so $q^{i/2}=q^r$ and
$i=2r$. Hence $P_i(q^{-r})\ne0$ for $i\ne2r$, and by the zeta formula in (H1) the order of the pole of
$Z(Y,t)$ at $q^{-r}$ is the order of vanishing of $P_{2r}$ there, which is the number of $j$ with
$\alpha_{2r,j}=q^r$, that is, the algebraic multiplicity $\mu_r=\dim E^r$.

\emph{Step 4.} By Theorem~\ref{thm:15.11}, that order is $\rho_r$. So $\mu_r=\rho_r$.

\emph{Step 5: (a) and (b).} Steps 1--4 give
$\rho_r\le\dim S^r\le\dim T^r\le\dim E^r=\mu_r=\rho_r$, so $S^r=T^r=E^r$, all of dimension $\rho_r$.
The same holds for $d-r$.

\emph{Step 6: (d).} Let $\langle x,y\rangle=\operatorname{Tr}(x\cup y)$ on
$\mathcal H^{2r}(Y)\times\mathcal H^{2d-2r}(Y)$; it is perfect by (H1). Since $\pi$ is an algebra
automorphism acting on $\mathcal H^{2d}(Y)$ as $q^d$, the operators $\pi'=q^{-r}\pi$ on
$\mathcal H^{2r}$ and $\pi''=q^{-(d-r)}\pi$ on $\mathcal H^{2d-2r}$ satisfy
$\langle\pi'x,\pi''y\rangle=\langle x,y\rangle$, so $\langle x,f(\pi'')y\rangle=\langle f(\pi'^{-1})x,y\rangle$
for every polynomial $f$. Over $\overline K$ decompose both spaces into generalized eigenspaces. If $x$
lies in the generalized $1$-eigenspace $U_1$ of $\pi'$ and $y$ in the generalized $\beta$-eigenspace of
$\pi''$ with $\beta\ne1$, take $f(t)=(t-\beta)^n$ with $f(\pi'')y=0$: then
$\langle(\pi'^{-1}-\beta)^nx',y\rangle=0$ for all $x'\in U_1$, and $\pi'^{-1}-\beta$ is invertible on
$U_1$ (its only eigenvalue there is $1-\beta\ne0$), so $y\perp U_1$. Symmetrically the generalized
$1$-eigenspace $U'_1$ of $\pi''$ is orthogonal to the other generalized eigenspaces of $\pi'$. Since the
whole pairing is perfect, its restriction $U_1\times U'_1\to\overline K$ is perfect. These spaces are
$E^r\otimes\overline K$ and $E^{d-r}\otimes\overline K$, which by Step~5 are $T^r\otimes\overline K$ and
$T^{d-r}\otimes\overline K$; perfectness descends to $K$.

\emph{Step 7: (c).} If $\operatorname{cl}(z)=0$ then $\deg(z\cdot w)=\langle\operatorname{cl}(z),\operatorname{cl}(w)\rangle=0$
for all $w$, so $z\equiv_{\rm num}0$. Conversely, if $z\equiv_{\rm num}0$ then $\operatorname{cl}(z)\in T^r$
pairs to zero with every $\operatorname{cl}(w)$, $w\in Z^{d-r}(Y)$; these span $T^{d-r}$ (Step~5 for
$d-r$), so $\operatorname{cl}(z)=0$ by (d). Hence $\operatorname{cl}$ factors through an injection
$N^r(Y)\to T^r$, whose $K$-linear extension is injective by Step~2 and surjective by Step~5.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:15.14}]
(i) Apply Lemma~\ref{lem:15.13} to $\gamma=(\pi,q)$ acting on $V\otimes\overline K\oplus\overline K$:
every $T^{a,b}(r)\otimes\overline K$ is an algebraic representation of $GL(V)\times\mathbb G_m$, hence of
$D$, on which $\gamma$ acts as $\pi$.

(ii) By (H2) with $i=1$, every eigenvalue of $\pi$ on $V$ has absolute value $q^{1/2}$ under every
complex embedding; the eigenvalues on $V^\vee$ are their inverses and $\pi$ acts on $K(r)$ as $q^{-r}$.
So every eigenvalue of $\pi^m$ on $T^{a,b}(r)$ has absolute value $q^{m(a-b-2r)/2}\ne1$ if $a-b\ne2r$,
hence $T^{a,b}(r)^{\pi^m}=0$ for all $m$, and $T^{a,b}(r)^H=0$ by (i).

(iii) Replace $k$ by $k_N$. By the base change in (H4) this replaces $V$ by $V\otimes K_{\mathcal H,N}$
and $\pi$ by $\pi^N$, which changes neither $V\otimes\overline K$ nor $H$ (by
Lemma~\ref{lem:15.13}, the closure of $\langle\pi^N\rangle$ is $H$); now $D$ is connected, $H=D$ and
$T^H=T^\pi$. By (H1) the cup product $\mathcal H^1(C)\times\mathcal H^{2g-1}(C)\to\mathcal H^{2g}(C)$
is perfect and $\pi$ acts on $\mathcal H^{2g}(C)$ as $q^g$, so $\mathcal H^{2g-1}(C)\cong V^\vee\otimes K(-g)$
$\pi$-equivariantly, that is, $V^\vee\cong\mathcal H^{2g-1}(C)(g)$. Hence
$T^{a,b}(r)\cong\bigl(\mathcal H^1(C)^{\otimes a}\otimes\mathcal H^{2g-1}(C)^{\otimes b}\bigr)(s)$, and by
(H4) the bracket is the K\"unneth summand of $\mathcal H^{a+(2g-1)b}(C^n)=\mathcal H^{2s}(C^n)$ (note
$a+(2g-1)b=2gb+2r=2s$) cut out by $p=p_1^{\times a}\times p_{2g-1}^{\times b}$, where $p_i$ is the $i$-th
K\"unneth projector of $C$. By \cite[Theorem~2(1), p.~76]{KM74} the $p_i$ are rational linear
combinations of graphs of powers of $\pi_C$, independent of the theory (crystalline cohomology is
included there), so $p$ is an idempotent correspondence with rational coefficients commuting with
$\pi$. For such $p$, $(p\,U)^\pi=p\,(U^\pi)$ for any $\pi$-module $U$ on which $p$ acts. With
$U=\mathcal H^{2s}(C^n)$ and Proposition~\ref{prop:15.12}(a) for $Y=C^n$ and $r=s$,
$T^{a,b}(r)^H=p\,T^s_{\mathcal H}(C^n)$ is spanned by the $p\cdot\operatorname{cl}(z)$,
$z\in Z^s(C^n)$. For the pairing, let $p^{\mathsf t}$ be the transpose correspondence, so
$\langle px,y\rangle=\langle x,p^{\mathsf t}y\rangle$ (H4); $p^{\mathsf t}$ is the K\"unneth projector
onto the dual summand, so it also commutes with $\pi$. The decompositions
$T^s=pT^s\oplus(1-p)T^s$ and $T^{ng-s}=p^{\mathsf t}T^{ng-s}\oplus(1-p^{\mathsf t})T^{ng-s}$ are orthogonal
across ($\langle px,(1-p^{\mathsf t})y\rangle=\langle(1-p)px,y\rangle=0$), so the perfect pairing of
Proposition~\ref{prop:15.12}(d) restricts to a perfect pairing of $pT^s$ with $p^{\mathsf t}T^{ng-s}$.
Finally $p$ acts on $N^s(C^n)$ and $\operatorname{cl}\circ p=p\circ\operatorname{cl}$ (H4) ($p$ is
idempotent on $N^s(C^n)$ because $\operatorname{cl}$ is injective on $N^s(C^n)\otimes K$,
Proposition~\ref{prop:15.12}(c)), so Proposition~\ref{prop:15.12}(c) gives
$p\,N^s(C^n)\otimes K\cong p\,T^s$. By (i) and Proposition~\ref{prop:15.12}(c) over $k_{mN}$,
pull-back identifies $p\,N^s(C^n_{k_N})\otimes K$ with $p\,N^s(C^n_{k_{mN}})\otimes K$ for all $m$
(both are identified with $T^{a,b}(r)^H$), so cycles over $k_N$ give all geometric numerical classes
in these summands.
\end{proof}

\begin{lemma}[Galois descent]\label{lem:15.16}
Let $L/L_0$ be a finite Galois extension with group $\Gamma$, and let $U$ be a finite-dimensional
$L$-vector space with a semilinear action of $\Gamma$ ($\gamma(\lambda u)=\gamma(\lambda)\gamma(u)$).
Then $L\otimes_{L_0}U^\Gamma\to U$ is an isomorphism.
\end{lemma}

\begin{proof}
Injectivity: otherwise there are $u_1,\dots,u_n\in U^\Gamma$, linearly independent over $L_0$, and a
relation $\sum\lambda_iu_i=0$ over $L$ with $\lambda_1=1$ and $n$ minimal. Applying $\gamma$ and
subtracting gives the shorter relation $\sum(\gamma(\lambda_i)-\lambda_i)u_i=0$, so
$\gamma(\lambda_i)=\lambda_i$ for all $\gamma$, i.e.\ $\lambda_i\in L_0$, a contradiction.
Surjectivity: if the image were a proper subspace, choose a nonzero $L$-linear form $\theta$ on $U$
vanishing on it. For $u\in U$ and $c\in L$ the element $\sum_\gamma\gamma(cu)$ lies in $U^\Gamma$, so
$0=\sum_\gamma\gamma(c)\,\theta(\gamma u)$ for all $c\in L$. By Dedekind's independence of the
characters $\gamma\colon L^\times\to L^\times$, $\theta(\gamma u)=0$ for all $\gamma$; with $\gamma=1$,
$\theta=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:15.15}]
(a), $\ell$-adic case. By Tate's theorem \cite[Main Theorem, p.~134]{Tat66},
$\mathbb Z_\ell\otimes\operatorname{End}(C)\to\operatorname{End}_G(T_\ell C)$ is bijective, $G=\operatorname{Gal}(F/k)$.
A $G$-equivariant endomorphism is one commuting with the Frobenius, so after tensoring with
$\mathbb Q$ and dualizing ($V=\mathcal H^1(C)$ is the dual of $V_\ell C$),
$\mathcal B^{\rm op}\otimes\mathbb Q_\ell\cong\operatorname{End}(V)^\pi$. Semisimplicity of $\pi$ is
\cite[p.~139]{Tat66}.

(a), crystalline case, route (A). By \cite[\S2, pp.~98--99]{Tat71}, for every prime $\ell$,
\emph{including} $\ell=p$, the map
$\alpha_\ell\colon\mathbb Q_\ell\otimes_{\mathbb Q}\operatorname{End}^0(C)\to\operatorname{End}_{M(k,\ell)}(V_\ell C)$
into the endomorphisms of the $\ell$-divisible group of $C$ up to isogeny is bijective, and $\pi$
acts semisimply; for $\ell=p$ the $\ell$-divisible group is identified there with its Dieudonn\'e
module. By Dieudonn\'e theory and (H4), $\operatorname{End}_{M(k,p)}(C[p^\infty])$ is
$\operatorname{End}_\varphi(V)^{\rm op}$, the $K_0$-linear endomorphisms of $V$ commuting with
$\varphi$. Now $\varphi$ is bijective on $V$ (it is injective, as $\varphi^a=\pi$ is bijective by
(H1)--(H2), and a semilinear injection of a finite-dimensional space is bijective). Let
$U=\operatorname{End}_{K_0}(V)^{\pi}$ and $\tau(f)=\varphi f\varphi^{-1}$. Then $\tau(f)$ is
$K_0$-linear and commutes with $\pi=\varphi^a$, $\tau(\lambda f)=\sigma(\lambda)\tau(f)$, and
$\tau^a(f)=\pi f\pi^{-1}=f$. So $\sigma\mapsto\tau$ is a semilinear action of
$\operatorname{Gal}(K_0/\mathbb Q_p)=\langle\sigma\rangle\cong\mathbb Z/a$ on $U$, with
$U^{\rm Gal}=\operatorname{End}_\varphi(V)$. By Lemma~\ref{lem:15.16},
$K_0\otimes_{\mathbb Q_p}\operatorname{End}_\varphi(V)\cong U$, and composing,
$\mathcal B^{\rm op}\otimes_{\mathbb Q}K_0\cong\operatorname{End}_{K_0}(V)^\pi$.

(a), crystalline case, route (B), which does not use \cite{Tat71}. (1) $\pi_C$ is central in
$\mathcal B$ (it commutes with every endomorphism defined over $k$) and $\mathcal B$ is semisimple
(Poincar\'e reducibility, \cite[I, Proposition~10.1 and the discussion after it]{Mil08}), so $\mathbb Q[\pi_C]$ lies in the centre, a product of
number fields; hence the minimal polynomial of $\pi_C$ is separable, and by additivity (H4) it kills
$\pi$ on $V$, so $\pi$ is semisimple on $V\otimes\overline K_0$. (2) By (H2) with $i=1$ the
characteristic polynomial of $\pi$ on $V$ is the Weil polynomial $f_C=\prod_PP^{a(P)}$ ($P$ distinct
monic irreducible in $\mathbb Q[t]$); with (1), $\dim_{K_0}\operatorname{End}(V)^\pi
=\sum_Pa(P)^2\deg P=r(f_C,f_C)$ in the notation of \cite[(4)]{Tat66}. (3) By
\cite[Theorem~1(a), p.~139]{Tat66}, $\dim_{\mathbb Q}\mathcal B=r(f_C,f_C)$. (4) The trace form
$t(\alpha,\beta)=\operatorname{Tr}(\alpha\beta\mid V_\ell C)$ on $\mathcal B$ is nondegenerate, since
$V_\ell C$ is a faithful module over the semisimple algebra $\mathcal B\otimes\mathbb Q_\ell$ in
characteristic zero. By \cite[Theorem~2(2), pp.~76--77]{KM74}, applied to the graph of
$\alpha\beta$ for $\alpha,\beta\in\operatorname{End}(C)$ (rigid cohomology is a Weil cohomology
\cite{Pet03}, and so is crystalline cohomology with the classes \eqref{eq:15.2} and the trace
$\operatorname{Tr}_{\rm cris}$, by Corollary~\ref{cor:15.2}; $\theta_C$ commutes with $\alpha^*$ and $\beta^*$, so
the two traces agree), $\operatorname{Tr}(\beta^*\alpha^*\mid V)=t(\alpha,\beta)$. If
$\sum c_i\alpha_i^*=0$ on $V$ for a $\mathbb Q$-basis $(\alpha_i)$ of $\mathcal B$ contained in
$\operatorname{End}(C)$ (Katz and Messing's theorem concerns integral correspondences) and $c_i\in K_0$, then $\sum_ic_it(\alpha_i,\alpha_j)=0$
for all $j$, so $c=0$. The image of $\mathcal B\otimes K_0$ commutes with $\pi$, and the dimensions
agree by (2) and (3).

(b) By (a) over the enlarged $k$, $\operatorname{End}^0(C_F)\otimes\overline K=\operatorname{End}(V\otimes\overline K)^\pi$,
and since $\pi$ is semisimple this is $\bigoplus\operatorname{End}$ of the eigenspaces of $\pi$. As
$\pi$ lies in the torus $H$, each weight space $V_\lambda$ lies in the eigenspace for $\lambda(\pi)$;
conversely two distinct characters $\lambda\ne\lambda'$ of $H$ have $\lambda(\pi)\neq\lambda'(\pi)$,
since otherwise $\lambda/\lambda'$ would be trivial on $\langle\pi\rangle$ and hence on its closure $H$.
So the eigenspaces of $\pi$ are the weight spaces, which is \eqref{item:15.4}.
\end{proof}

\begin{remark}[the two realizations determine each other]\label{rem:15.17}
Steps 2--7 use Theorem~\ref{thm:15.11} only through the equality $\mu_r=\rho_r$, and $\mu_r$ is the
same for both theories by (H2). So for a given $Y$ and $r$: if the $\ell$-adic classes span
$T^r_\ell(Y)$ and $T^{d-r}_\ell(Y)$, then $\pi$ is semisimple there (for abelian varieties $\pi$ is
semisimple on all of $\mathcal H^*_\ell$, by \cite[p.~139]{Tat66} and $\mathcal H^*=\bigwedge^*\mathcal H^1$),
Steps 6--7 give $\dim T^r_\ell=\rho_r$, hence $\mu_r=\rho_r$, and Step~5 gives (a)--(d) in crystalline
cohomology; and conversely (using that $\pi$ is semisimple on the $p$-adic $\mathcal H^*$, by
Proposition~\ref{prop:15.15}(a) and $\mathcal H^*=\bigwedge^*\mathcal H^1$). In particular the crystalline statements hold without
Theorem~\ref{thm:15.11} wherever the $\ell$-adic Tate conjecture is classical, for instance for powers
of a supersingular elliptic curve, where after a finite extension $\pi$ is a scalar on $\mathcal H^1$,
divisor classes span $\mathcal H^2(1)$ by \cite[Theorem~4, p.~143]{Tat66}, and
$\mathcal H^{2r}=\bigwedge^{2r}\mathcal H^1$ is spanned by products of elements of $\bigwedge^2\mathcal H^1$;
this gives the crystalline statements for $(Y_m,k_m)$ for every $m$ divisible enough. The same
applies to an abelian variety which after a finite extension of $k$ is isogenous to a product of
elliptic curves, in particular in the split ordinary case: there the $\ell$-adic Tate conjecture is
a theorem of Spiess \cite{Spi99} (see also \cite[Theorem~1]{KahnFull}).
\end{remark}

\begin{remark}[scope]\label{rem:15.18}
Proposition~\ref{prop:15.12}, Corollary~\ref{cor:15.14} and Proposition~\ref{prop:15.15} hold for
every abelian variety over every finite field, in particular for every prime $p$ (including $p=2$
and $p=3$) and every Newton polygon (ordinary, supersingular or mixed). They concern only the special
fibre and its crystalline cohomology over $W(k)$, whose field of fractions $K_0$ is unramified; the
field of definition of the characteristic-zero variety, its ramification at $p$, and the type of
its (potentially) good reduction do not enter. They apply to every power of the special fibre and to
products with the auxiliary CM factors, which are again abelian varieties over $k$.
\end{remark}

\subsection{Algebraic classes on powers of the reduction}
\label{sec:15.3}

In this subsection the notation is again that of the beginning of the section.
For $N\ge1$ and $r\ge0$ write $H^{2r}_R(C^N)(r)$ for the $\ell$-adic cohomology $H^{2r}(C^N,\Q_\ell(r))$,
respectively for $H^{2r}_\crys(\mathcal C^N/W(\kappa(v_0)))[1/p]$ tensored with $\breve K=\bigcup W(\kappa')[1/p]$,
where $\mathcal C$ is the special fibre of the model.  In both cases $\pi$ acts by $q^{-r}\pi^*$, $q=|\kappa(v_0)|$,
where $\pi^*$ is the pull-back by the endomorphism $\pi$, extended $\breve K$-linearly in the crystalline case.
Algebraic cycles are taken on $C^N$, that is, defined over finite extensions $\kappa'$ of $\kappa(v_0)$.
The crystalline class of a cycle $z$ of codimension $r$ is $\nu_0^r\operatorname{cl}_{\rm cris}(z)$, where
$\operatorname{cl}_{\rm cris}$ is the class \eqref{eq:15.2}, taken in the cohomology of the base change,
and $\nu_0\in\Q_p^\times$ is the constant of Lemma~\ref{lem:15.20}; by Lemma~\ref{lem:15.21} it is also the
constant by which the crystalline component of the divisor classes of every good theory of rational
Tate classes differs from $c_1^{\rm cris}$.  Correspondingly the crystalline trace on $C^N$ is
$\nu_0^{-gN}\operatorname{Tr}_{\rm cris}$, which takes the value $1$ on the class of the origin, and the
crystalline polarization form is $\psi_\crys=\nu_0\,c_1^{\rm cris}(L_0)$, $L_0$ the reduction of $L$.  By
Lemma~\ref{lem:15.20} the comparison $c_A$ carries the de Rham polarization form to $\psi_\crys$, so it
respects the identifications of \S\ref{sec:13.1}; and by the paragraph
\emph{Normalization} of the proof of Lemma~\ref{lem:15.19}, the lemma holds in this normalization.

\begin{lemma}\label{lem:15.19}
For every realization $R$ and all $N\ge1$, $r\ge0$:
\begin{enumerate}
\item[(a)] the classes of algebraic cycles of codimension $r$ on $C^N$ span, over the coefficient
  field $\mathbb Q_\ell$, respectively $\breve K$, the subspace of $H^{2r}_R(C^N)(r)$ of vectors fixed
  by a power of $\pi$;
\item[(b)] the cycle class map is compatible with exterior products, with cup products, with
  pull-back along morphisms of abelian varieties and with push-forward along the projections
  $C^N\to C^{N'}$; for the trace normalized by $\operatorname{Tr}(\operatorname{cl}(o))=1$, where $o$
  is the origin, the trace of $\operatorname{cl}(Z)\cup\operatorname{cl}(Z')$ is the intersection
  number of $Z$ and $Z'$ for cycles of complementary codimension; and for $a\in\operatorname{End}(C)$
  the action of $a$ on $V_R$, as an element of $T^{1,1}(V_R)$ identified with a summand of
  $H^2_R(C\times C)(1)$ as in \S\ref{sec:13.2}, is the class of the divisor on $C\times C$
  attached to the homomorphism $\lambda_C\circ a\colon C\to C^\vee$, for the polarization
  $\lambda_C$ through which that identification is made (the reduction of the polarization fixed in
  \S\ref{sec:13.1});
\item[(c)] for every $n\ge1$ the map
  $\mathcal S\otimes_{\mathbb Q}\Lambda_R\to\operatorname{End}(V_R\otimes\Lambda_R)$ is injective, and
  its image is the commutant of $\pi^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $k=\kappa(v_0)$, let $Y=\mathcal C^N$ be the model of $C^N$ over $k$, of dimension $gN$, let
$k_m$ be the extension of degree $m$ of $k$ in $\overline\kappa_1$ and $K_m=W(k_m)[1/p]$. The
Frobenius endomorphism of $Y_m=Y\otimes k_m$ relative to $k_m$ is the base change of $\pi^m$, and it
acts on the cohomology of $Y_m$ as $(\pi^*)^m\otimes1$ (base change, (H4) of \S\ref{sec:15.2}).

(a) A vector is fixed by $(q^{-r}\pi^*)^m$ if and only if it lies in the kernel of
$(\pi^*)^m-q^{mr}$, which is the space $T^r(Y_m)$ of Proposition~\ref{prop:15.12} for $(Y_m,k_m)$,
tensored with $\breve K$ over $K_m$ in the crystalline case (the kernel of a $K_m$-linear map
commutes with this extension of scalars). By Proposition~\ref{prop:15.12}(a) for $(Y_m,k_m)$, that
space is spanned by the classes of the cycles defined over $k_m$. In the crystalline case the
proposition is stated for the classes \eqref{eq:15.2}: its inputs (H1)--(H3) are carried from
rigid cohomology by $\theta_{Y_m}$, which carries $\pi^*$ to $\pi^*$ and rigid cycle classes to
$\epsilon^r$ times the classes \eqref{eq:15.2}, which span the same space
(Theorem~\ref{thm:15.1}(i),(iii)), compatibly with the base change from $k$ to $k_m$. Taking the union
over $m$ gives (a); conversely the class of a cycle defined over $k_m$ is fixed by
$(q^{-r}\pi^*)^m$.

(b) \emph{Crystalline case.} Here the trace is $\operatorname{Tr}_{\rm cris}$ of
Theorem~\ref{thm:15.1}(iv), which is normalized by $\operatorname{Tr}_{\rm cris}(\operatorname{cl}(o))=1$.
Cup products and pull-back: Corollary~\ref{cor:15.2}(a). Exterior products:
Corollary~\ref{cor:15.2}(d). Push-forward along any morphism of smooth projective varieties, in
particular along the projections, where $f_*$ is the transpose of $f^*$ for the pairings defined by
$\operatorname{Tr}_{\rm cris}$: Corollary~\ref{cor:15.2}(e). The trace: Corollary~\ref{cor:15.2}(c). No
property of the comparison of Berthelot and Ogus is used here; these are statements about the
special fibre.

\emph{$\ell$-adic case.} The cycle class map is a homomorphism of graded rings and is functorial,
and the trace of the class of a point is $1$ ((H3) of \S\ref{sec:15.2}); exterior products follow,
since $Z\times Z'=\operatorname{pr}_1^*Z\cdot\operatorname{pr}_2^*Z'$. For the push-forward along a
projection $f\colon X=C^N\to Y'=C^{N'}$, let $f_*$ be the transpose of $f^*$ for the Poincar\'e
pairings, let $Z$ be a cycle on $X$ and $u=f_*\operatorname{cl}(Z)-\operatorname{cl}(f_*Z)$. The
operator $\pi$ (normalized as above) preserves the Poincar\'e pairings and commutes with $f^*$, hence
with $f_*$; so $u$ is fixed by a power of $\pi$. For every cycle $w$ on $Y'$ of complementary
codimension,
\begin{align*}
  \operatorname{Tr}\bigl(f_*\operatorname{cl}(Z)\cup\operatorname{cl}(w)\bigr)
  &=\operatorname{Tr}\bigl(\operatorname{cl}(Z)\cup\operatorname{cl}(f^*w)\bigr)=\deg(Z\cdot f^*w)\\
  &=\deg(f_*Z\cdot w)=\operatorname{Tr}\bigl(\operatorname{cl}(f_*Z)\cup\operatorname{cl}(w)\bigr),
\end{align*}
by the projection formula for cycles. By (a) the classes $\operatorname{cl}(w)$ span the vectors
fixed by a power of $\pi$ in the complementary degree, and these pair perfectly with the vectors
fixed by a power of $\pi$ in the degree of $u$ (Proposition~\ref{prop:15.12}(d) over the fields $k_m$).
Hence $u=0$. The same argument applies in the crystalline case.

\emph{Endomorphisms.} We use the conventions of \S\ref{sec:13.1} and
\S\ref{sec:13.2}: $V_R$ is the dual of $H^1_R(C)$, on which $a$ acts covariantly, by the
transpose of $a^*$; an element of $H^2_R(C)=\bigwedge^2H^1_R(C)$ is read as an alternating form on
$V_R$ by $x\wedge y\mapsto((u,v)\mapsto x(u)y(v)-x(v)y(u))$; the K\"unneth summand
$H^1_R(C)\otimes H^1_R(C)$ of $H^2_R(C\times C)$ is read as bilinear forms on $V_R$ by
$\operatorname{pr}_1^*x\cup\operatorname{pr}_2^*y\mapsto((u,v)\mapsto x(u)y(v))$; the polarization
form is $\psi_R=c_1^R(L)$ for an ample invertible sheaf $L$ with $\lambda_C=\varphi_L$, defined over a
finite extension of $k$, which is allowed (in the crystalline case $c_1^R$ is
$c_1^{\rm cris}$, the normalization of \eqref{eq:15.2} in codimension one); and $T^{1,1}(V_R)=\End(V_R)$
is identified with the forms through $e\mapsto\psi_R(-,e\,-)$. The form $\psi_R$ does not depend on
the choice of $L$: two choices differ by an element of $\operatorname{Pic}^0$, which is a finite
group over a finite field, and $c_1^R$ takes values in a $\mathbb Q$-vector space. Let
$M=m^*L\otimes\operatorname{pr}_1^*L^{-1}\otimes\operatorname{pr}_2^*L^{-1}$ on $C\times C$, where $m$ is
the addition; then $(1\times a)^*M$ is the invertible sheaf attached to $\lambda_C\circ a$. In each
realization $m^*x=\operatorname{pr}_1^*x+\operatorname{pr}_2^*x$ for $x\in H^1_R(C)$ ((H4) of
\S\ref{sec:15.2}), so for $x,y\in H^1_R(C)$
\[
  m^*(x\wedge y)-\operatorname{pr}_1^*(x\wedge y)-\operatorname{pr}_2^*(x\wedge y)
  =\operatorname{pr}_1^*x\cup\operatorname{pr}_2^*y-\operatorname{pr}_1^*y\cup\operatorname{pr}_2^*x ,
\]
which is read as the form $(u,v)\mapsto x(u)y(v)-y(u)x(v)$, that is, as $x\wedge y$. Since $c_1$ is
additive and functorial, $c_1(M)=m^*c_1(L)-\operatorname{pr}_1^*c_1(L)-\operatorname{pr}_2^*c_1(L)$ lies
in the K\"unneth summand, twisted by $1$, and it is the form $\psi_R$, the image of the identity of
$V_R$. Next, $(1\times a)^*(\operatorname{pr}_1^*x\cup\operatorname{pr}_2^*y)
=\operatorname{pr}_1^*x\cup\operatorname{pr}_2^*(a^*y)$, and $a^*y=y\circ a$ as a linear form on $V_R$;
so $c_1((1\times a)^*M)=(1\times a)^*c_1(M)$, by the functoriality of the first Chern class, is the
form $(u,v)\mapsto\psi_R(u,av)$, which is the image of the action of $a$. Finally the class of a
divisor is the first Chern class of its invertible sheaf (in the crystalline case by
\eqref{eq:15.2} with $r=1$, since $c_1(\mathcal O_Z)=-c_1(\mathcal O(-Z))=c_1(\mathcal O(Z))$ for a
prime divisor $Z$, and by additivity for every divisor).

(c) Since every endomorphism of $C$ is defined over $k$, $\operatorname{End}^0(C\otimes k_n)=\mathcal S$
for every $n$, and $\pi^n$ is the Frobenius endomorphism relative to $k_n$. Apply
Proposition~\ref{prop:15.15}(a) to $C\otimes k_n$ over $k_n$ and extend scalars to $\Lambda_R$. (The
proposition is stated for cohomology; on $V_R$, its dual, the algebra is replaced by its opposite
and the commutant is the same.)

\emph{Normalization.} Let $\nu\in K_0^\times$, the same for all finite extensions of $k$. If the crystalline class of a cycle of codimension
$r$ is replaced by $\nu^r$ times the class \eqref{eq:15.2}, the trace by
$\nu^{-gN}\operatorname{Tr}_{\rm cris}$ (again the trace normalized on the class of the origin), and
$\psi_{\rm cris}$ by $\nu\,c_1^{\rm cris}(L)$, then (a)--(c) hold unchanged: spans are unchanged; in
(b) the factors cancel as in Remark~\ref{rem:15.9}, and in the endomorphism clause both the class of
a divisor and $\psi_{\rm cris}$ are multiplied by $\nu$; (c) involves no classes.
\end{proof}

\subsubsection*{The good theory of rational Tate classes}

We use the theory of rational Tate classes of Milne \cite{MilneRT} on the varieties over
$\overline\kappa_1$, the residue field of $v_p$.  Let $S_0$ be the class of varieties over
$\overline\kappa_1$ whose connected components are products of abelian varieties and projective spaces
\cite[\S2, p.~12]{MilneRT}.  For $X$ in $S_0$, $H_{\mathbb A}(X)$ is the product of the adelic \'etale
cohomology $\bigl(\varprojlim_{p\nmid m}H^*(X_{\rm et},\Z/m)\bigr)\otimes\Q$ and of the crystalline
cohomology $H_p(X)$ with coefficients in $W(\overline\kappa_1)[1/p]$, and $T_l(X)$ is the space of
$l$-adic Tate classes, for every prime $l$ including $p$ \cite[pp.~2--3 and~5]{MilneRT}; a $p$-adic Tate
class lies in $H^{2r}_{\rm cris}(X_1/W(\kappa'))[1/p]$ for a model $X_1$ of $X$ over a finite field
$\kappa'$ and is fixed by $p^{-r}\varphi$ there \cite[p.~3]{MilneRT}.  A \emph{theory of rational Tate
classes} is a family of graded $\Q$-subalgebras $R(X)\subset H_{\mathbb A}^{2*}(X)(*)$, $X\in S_0$, with
(R1) $f^*R(Y)\subset R(X)$ and $f_*R(X)\subset R(Y)$ for every regular map $f\colon X\to Y$ in $S_0$,
(R2) $R^1(X)$ contains the divisor classes, and (R4) $R(X)\otimes_\Q\Q_l\to T_l(X)$ is an isomorphism
for every $l$ \cite[Definition~2.1]{MilneRT}; it is \emph{good} if (R3) the specialization of every
Hodge class on a CM abelian variety $A$ over $k_0$ lies in $R(A_0)$ \cite[Definition~3.1]{MilneRT}.  Here
the specialization map $H_{\mathbb A}(A)\to H_{\mathbb A}(A_0)$ is that of \cite[\S3, p.~16]{MilneRT}: on
the \'etale components it is the specialization map of \cite[Lemma~59.91.13, Tag~0DDF, and Lemma~59.94.4, Tag~0GKD]{Stacks}, and on the $p$-component
it is the comparison of Berthelot and Ogus $c_A$, after extension of scalars to the completion of $k_0$
at $v_p$.

A variety $X$ in $S_0$, an invertible sheaf $M$ and an algebraic cycle $z$ on $X$ are defined over a
finite extension $\kappa'$ of $\kappa_1$; we take $c_1^{\rm cris}(M)$, $\operatorname{cl}_{\rm cris}(z)$
and $\operatorname{Tr}_{\rm cris}$ of Theorem~\ref{thm:15.1} on the model over $\kappa'$, in the cohomology
of the base change, which does not depend on $\kappa'$ (Theorem~\ref{thm:15.1}(i), Lemma~\ref{lem:15.4}(b)).
For $\ell\ne p$ the $\ell$-adic divisor class of a divisor $D$ is $c_1^\ell(\mathcal O_X(D))$, the
$\ell$-adic class of $D$.

\begin{lemma}\label{lem:15.20}
There is $\nu_0\in\Q_p^\times$ with the following property.  Let $\mathcal X$ be a smooth projective scheme
over the ring of integers $\mathcal O$ of a finite extension $K$ of $\Q_p$ in $\Cp$, with special fibre
$\mathcal X_0$ over the residue field $\kappa$ of $\mathcal O$, and let $c$ be the comparison of Berthelot
and Ogus between $H^*_\dR(\mathcal X_K/K)$ and $H^*_{\rm cris}(\mathcal X_0/W(\kappa))\otimes K$.  Here
$c_1^\dR$ and $\operatorname{cl}_\dR$ are the de Rham components of the absolute Hodge classes
$c_1(L_K)$ and $\operatorname{cl}(W)$ \cite[I, \S1]{DMOS82}, the normalization of the polarization form
$\psi_\dR$ of \S\ref{sec:13.1}.  Then
\begin{enumerate}
\item[(a)] $c\bigl(c_1^\dR(L_K)\bigr)=\nu_0\,c_1^{\rm cris}(L_0)$ for every invertible sheaf $L$ on $\mathcal X$;
\item[(b)] $c\bigl(\operatorname{cl}_\dR(W)\bigr)=\nu_0^r\operatorname{cl}_{\rm cris}(W_0)$ for every algebraic cycle
  $W$ of codimension $r$ on $\mathcal X_K$, where $W_0$ is its specialization, the special fibre of its
  closure in $\mathcal X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c_1'$ for the crystalline first Chern class $\operatorname{ch}_{\rm cris}$ of \cite[proof of
Corollary~11.6, p.~67]{IIK21}, and $c_i'$ for the Chern classes obtained from it.
By that proof, $c$
carries $c_1^\dR(L_K)$ to $c_1'(L_0)$, and $c$ respects cup products, pull-backs, the Chern classes of
vector bundles on $\mathcal X$ and the classes of algebraic cycles, which are combinations of Chern
classes.  The map $c_1'\colon\operatorname{Pic}(Y)\to H^2_{\rm cris}(Y)$ is additive and compatible with
pull-back along morphisms of smooth projective schemes over finite fields and with the base change
along finite extensions of the base field.  The argument of Remark~\ref{rem:15.9}(1) applies to it: on
$\mathbb P^n_{\mathbb F_p}$ we have $H^2_{\rm cris}=\Q_p\,\xi_n$ and $c_1'(\mathcal O(1))=\nu_n\xi_n$ with
$\nu_n\in\Q_p$; restriction to a line gives $\nu_n=\nu_1=:\nu'$; base change gives the same constant over
every finite field; every very ample sheaf is a pull-back of $\mathcal O(1)$ and every invertible sheaf a
difference of very ample ones.  So $c_1'=\nu'\,c_1^{\rm cris}$, and (a) follows.  As $c$ is an
isomorphism and $c_1^\dR(\mathcal O(1))\neq0$ on $\mathbb P^1_{\mathcal O}$, $\nu'\neq0$.  The de Rham
first Chern class of \cite{IIK21} is natural and additive, so by the argument of
Remark~\ref{rem:15.9}(1) over $\mathbb P^n_\Q$ it is $\lambda c_1^\dR$ for a universal $\lambda\in\Q^\times$,
and its cycle classes are $\lambda^r\operatorname{cl}_\dR$.  We prove (a) and (b) for the classes of
\cite{IIK21} with the constant $\nu'$; they then hold as stated with $\nu_0=\lambda^{-1}\nu'\in\Q_p^\times$.

For (b), the classes $c_i'$ and $c_i^{\rm cris}$ are obtained from $c_1'$ and $c_1^{\rm cris}$ by the
projective bundle formula (the paragraph before \eqref{eq:15.2}): on the projective bundle
$f\colon P\to Y$ of a locally free sheaf $E$ of rank $n$, with $\xi=c_1^{\rm cris}(\mathcal O_P(1))$, there is
one relation $\sum_{i=0}^na_i\,f^*c_i^{\rm cris}(E)\,\xi^{n-i}=0$ with universal signs $a_i$, $a_0=1$, and
$1,\xi,\dots,\xi^{n-1}$ is a basis over $f^*$; the primed classes satisfy the same relation with
$\xi'=\nu'\xi$.  Dividing it by $\nu'^n$ gives $c_i'(E)=\nu'^ic_i^{\rm cris}(E)$, so the Chern characters satisfy
$\operatorname{ch}_k'=\nu'^k\operatorname{ch}_k^{\rm cris}$, $\operatorname{ch}_k$ being a polynomial of weight
$k$ in the Chern classes.  Let $W$ be integral of codimension $r\ge1$ on $\mathcal X_K$, $\overline W$ its
closure in $\mathcal X$, which is flat over $\mathcal O$, and $E_\bullet$ a finite locally free resolution of
$\mathcal O_{\overline W}$ on the regular scheme $\mathcal X$ (which has an ample invertible sheaf).
Restricted to $\mathcal X_K$ it resolves $\mathcal O_W$; restricted to $\mathcal X_0$ it resolves
$\mathcal O_{\overline W}\otimes^{\mathbf L}_{\mathcal O_{\mathcal X}}\mathcal O_{\mathcal X_0}=
\mathcal O_{\overline W\otimes\kappa}$, by flatness, a sheaf supported in codimension $r$ whose cycle in
codimension $r$ is $W_0$.  The class of an algebraic cycle is the component of degree $2r$ of the Chern
character of its structure sheaf (Lemma~\ref{lem:15.7} in crystalline cohomology, applied to each
component, with \cite[Proposition~0FEW]{Stacks} for a sheaf supported in codimension $r$; the same
identity for the de Rham classes of \cite{IIK21}, by \cite[Corollary~11.3 and its proof]{IIK21}).  Hence
\[
  c\bigl(\operatorname{cl}_\dR(W)\bigr)=c\bigl(\operatorname{ch}^\dR_r(\mathcal O_W)\bigr)
  =\operatorname{ch}_r'(\mathcal O_{\overline W\otimes\kappa})
  =\nu'^r\operatorname{ch}^{\rm cris}_r(\mathcal O_{\overline W\otimes\kappa})=\nu'^r\operatorname{cl}_{\rm cris}(W_0).
\]
In codimension $0$ both sides are $1$, and (b) extends to all cycles by linearity.
\end{proof}

\begin{lemma}\label{lem:15.21}
Let $R$ be a good theory of rational Tate classes on $S_0$, and $\nu_0$ the constant of Lemma~\ref{lem:15.20}.
\begin{enumerate}
\item[(a)] For every $X$ in $S_0$ and every invertible sheaf $M$ on $X$, $R^1(X)$ contains exactly one
  element $\delta(M)$ with $\ell$-components $c_1^\ell(M)$, $\ell\ne p$; its $p$-component is
  $\nu_0\,c_1^{\rm cris}(M)$.  The divisor class of a divisor $D$ is $\delta(\mathcal O_X(D))$.
\item[(b)] For every connected $X$ in $S_0$ of dimension $d$, with structure morphism
  $g\colon X\to\operatorname{Spec}\overline\kappa_1$, the $p$-component of the push-forward $g_*$ of
  \textup{(R1)} on $H^{2d}_p(X)(d)$ is $\nu_0^{-d}\operatorname{Tr}_{\rm cris}$.  Hence for a regular map
  $f\colon X\to Y$ of connected varieties in $S_0$ the $p$-component of $f_*$ is
  $\nu_0^{\dim Y-\dim X}$ times the transpose of $f^*$ of Corollary~\ref{cor:15.2}\textup{(e)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (R4), for $\ell\ne p$ the map $R(X)\to R(X)\otimes\Q_\ell\to T_\ell(X)$ is injective, so an element
of $R(X)$ is determined by its $\ell$-component.  For a divisor $D$ let $\delta_D\in R^1(X)$ be its divisor
class (R2), whose $\ell$-components are $c_1^\ell(\mathcal O_X(D))$.  Hence $\delta_D$ depends only on
$\mathcal O_X(D)$, $\delta_{D+D'}=\delta_D+\delta_{D'}$, and for a regular map $f\colon Y\to X$ in $S_0$ the
element $f^*\delta_D$, which lies in $R^1(Y)$ by (R1) and has $\ell$-components $c_1^\ell(f^*\mathcal O(D))$,
is $\delta$ of $f^*\mathcal O_X(D)$.  As every invertible sheaf on $X$ is $\mathcal O_X(D)$ for a divisor
$D$, this defines $\delta(M)$, unique with its $\ell$-components, additive in $M$ and natural; let $c_1^R(M)$
be its $p$-component.  By (R4) for $l=p$, $c_1^R(M)$ is a $p$-adic Tate class, so for
$X=\mathbb P^n$ it lies in $H^2_{\rm cris}(\mathbb P^n_{\kappa'}/W(\kappa'))[1/p]=W(\kappa')[1/p]\,\xi_n$ for a
finite extension $\kappa'$ (Remark~\ref{rem:15.9}(1)).  The argument of Remark~\ref{rem:15.9}(1), with
\textup{(R1)} for the regular maps $\mathbb P^1\to\mathbb P^n$ and $X\to\mathbb P^n$, gives a constant $\nu_R$
with $c_1^R=\nu_R\,c_1^{\rm cris}$ on every $X$ in $S_0$.

It remains to show $\nu_R=\nu_0$.  Let $E$ be an elliptic curve over $k_0$ with complex multiplication; it
has good reduction at $v_p$ \cite[\S3, p.~16]{MilneRT}, with reduction $E_0$.  Let $L=\mathcal O_E(o)$, for the
origin $o$.  Its first Chern class is a Hodge class on $E$, so by (R3) its specialization lies in
$R^1(E_0)$.  The $\ell$-components of the specialization are $c_1^\ell(L_0)$, since the specialization map is
a composite of restriction maps \cite[Lemma~59.91.13, Tag~0DDF, and Lemma~59.94.4, Tag~0GKD]{Stacks} and $c_1^\ell$ commutes with them, $L$
extending to the abelian scheme.  So the specialization is $\delta(L_0)$ by uniqueness, and its
$p$-component is $c_E(c_1^\dR(L))=\nu_0\,c_1^{\rm cris}(L_0)$ by Lemma~\ref{lem:15.20}(a), where $c_E$ is the
comparison of Berthelot and Ogus for the abelian scheme extending $E$.  Hence
$(\nu_R-\nu_0)\,c_1^{\rm cris}(L_0)=0$, and $c_1^{\rm cris}(L_0)=\operatorname{cl}_{\rm cris}(o)\ne0$ because
$\operatorname{Tr}_{\rm cris}(\operatorname{cl}_{\rm cris}(o))=1$ (Theorem~\ref{thm:15.1}(iv)).  So $\nu_R=\nu_0$.

(b) Let $M$ be ample on $X$, $D$ a divisor with $\mathcal O_X(D)=M$, and $m=(D^d)>0$.  By (a) and since
$R(X)$ is a subalgebra, $\lambda=m^{-1}\delta(M)^d$ lies in $R^d(X)$.  Its $\ell$-components are
$m^{-1}c_1^\ell(M)^d$, the $\ell$-adic class of a point, and its $p$-component is
$m^{-1}\nu_0^d\operatorname{cl}_{\rm cris}(D)^d=\nu_0^d\operatorname{cl}_{\rm cris}(P)$ for a closed point $P$ of
degree $1$ over the field of definition: $\operatorname{cl}_{\rm cris}$ is a ring homomorphism
(Corollary~\ref{cor:15.2}(a)), $H^{2d}_{\rm cris}(X)$ has dimension one and
$\operatorname{Tr}_{\rm cris}(\operatorname{cl}_{\rm cris}(z))=\deg z$ (Theorem~\ref{thm:15.1}(iv)).  By (R1),
$g_*\lambda$ lies in $R(\operatorname{Spec}\overline\kappa_1)$, which is $\Q$ by \cite[2.8 with
$n=0$]{MilneRT}.  Its $\ell$-components are $1$, the $\ell$-adic degree of a point, so $g_*\lambda=1$ and
$g_*(\nu_0^d\operatorname{cl}_{\rm cris}(P))=1$ in the $p$-component.  As $H^{2d}_p(X)(d)$ is spanned by
$\operatorname{cl}_{\rm cris}(P)$, $g_*=\nu_0^{-d}\operatorname{Tr}_{\rm cris}$ there.  The push-forward of a
regular map is the transpose of the pull-back for the Poincar\'e pairings defined by these forms; with
$\operatorname{Tr}'=\nu_0^{-d}\operatorname{Tr}_{\rm cris}$ on $X$ and $\nu_0^{-e}\operatorname{Tr}_{\rm cris}$ on
$Y$, $e=\dim Y$, the identity $\nu_0^{-e}\operatorname{Tr}_{\rm cris}(f_*'a\cup b)=\nu_0^{-d}
\operatorname{Tr}_{\rm cris}(a\cup f^*b)$ gives $f_*'=\nu_0^{e-d}f_*$.
\end{proof}

For $X$ in $S_0$ and $z\in CH^r(X)\otimes\Q$ put
\[
  \operatorname{cl}_{\nu_0}(z)=\bigl((\operatorname{cl}_\ell(z))_{\ell\ne p},\ \nu_0^r\operatorname{cl}_{\rm cris}(z)\bigr)
  \in H^{2r}_{\mathbb A}(X)(r),
\]
with the adelic \'etale class in the first component, and let $A_{\nu_0}(X)$ be the set of these classes.

\begin{proposition}\label{prop:15.22}
Let $R$ be a good theory of rational Tate classes on $S_0$.  Then $R(X)=A_{\nu_0}(X)$ for every $X$ in $S_0$.
In particular $A_{\nu_0}$ is a good theory of rational Tate classes, and it is the only one.
\end{proposition}

\begin{proof}
\emph{Step 1: $A_{\nu_0}(X)$ is a graded $\Q$-subalgebra, and its projection to each $H_l(X)$ is injective.}
The map $\operatorname{cl}_{\nu_0}$ is $\Q$-linear and multiplicative, in the crystalline component by
Corollary~\ref{cor:15.2}(a) and $\nu_0^r\nu_0^s=\nu_0^{r+s}$, and $\operatorname{cl}_{\nu_0}(X)=1$; so $A_{\nu_0}(X)$ is a
graded subalgebra.  For $z\in CH^r(X)\otimes\Q$ the following are equivalent: $z\equiv_{\rm num}0$;
$\operatorname{cl}_\ell(z)=0$ for one $\ell\ne p$; for all $\ell\ne p$; $\operatorname{cl}_{\rm cris}(z)=0$.
For an abelian variety this is Proposition~\ref{prop:15.12}(c), in both realizations, over a finite
field of definition.  If $X=Y\times\mathbb P^{n}$, then
$z=\sum_{i=0}^{n}\operatorname{pr}_1^*z_i\cdot\operatorname{pr}_2^*h^{i}$ with $z_i\in CH^{r-i}(Y)\otimes\Q$
and $h$ the class of a hyperplane, by the projective space bundle formula \cite[Lemma~42.36.2,
Tag~02TX]{Stacks} for the trivial bundle; the class of $z$ is
$\sum_i\operatorname{pr}_1^*\operatorname{cl}(z_i)\cup\operatorname{pr}_2^*\operatorname{cl}(h)^i$, which is zero
if and only if every $\operatorname{cl}(z_i)$ is zero, by the K\"unneth formula
(Corollary~\ref{cor:15.2}(d), and \cite[\S22]{LEC} for $\ell$-adic cohomology) and the independence of the
powers $\operatorname{cl}(h)^i$, $i\le n$; and $z\equiv_{\rm num}0$ if and only if every $z_i\equiv_{\rm num}0$, by
pairing with $\operatorname{pr}_1^*w\cdot\operatorname{pr}_2^*h^{n-i}$.  By induction this covers products of
an abelian variety with projective spaces, and disjoint unions are treated componentwise.  Hence the
projection of $A^r_{\nu_0}(X)$ to $H_l(X)$ is injective for every $l$, and $A^r_{\nu_0}(X)$ is isomorphic to the
space of cycles modulo numerical equivalence, which is finite-dimensional by
Proposition~\ref{prop:15.12}(c) and the decomposition above.

\emph{Step 2: \textup{(R4*)} of \cite[Theorem~3.2]{MilneRT}.}  $A_{\nu_0}(X)$ has finite degree by Step~1.  A
cycle defined over $\kappa'$ has $\ell$-adic class fixed by the Frobenius of $\kappa'$ (as in
Lemma~\ref{lem:15.19}(a)), and $p^{-r}\varphi$ fixes $\nu_0^r\operatorname{cl}_{\rm cris}(z)$ by
Corollary~\ref{cor:15.2}(b), since $\nu_0\in\Q_p$ is fixed by $\sigma$.  So $A_{\nu_0}(X)$ maps into $T_l(X)$ for
every $l$.

\emph{Step 3: \textup{(R1)}, for the push-forwards of $R$.}  Pull-back: $f^*\operatorname{cl}_{\nu_0}(z)=
\operatorname{cl}_{\nu_0}(f^*z)$, by Corollary~\ref{cor:15.2}(a) and the same property of $\ell$-adic classes.
Push-forward along $f\colon X\to Y$, $X$ and $Y$ connected of dimensions $d$ and $e$: by
Lemma~\ref{lem:15.21}(b) and Corollary~\ref{cor:15.2}(e), the $p$-component of
$f_*\operatorname{cl}_{\nu_0}(z)$ is $\nu_0^{e-d}\nu_0^rf_*\operatorname{cl}_{\rm cris}(z)=\nu_0^{r-d+e}
\operatorname{cl}_{\rm cris}(f_*z)$, and $f_*z$ has codimension $r-d+e$; the $\ell$-components are
$\operatorname{cl}_\ell(f_*z)$.  So $f_*\operatorname{cl}_{\nu_0}(z)=\operatorname{cl}_{\nu_0}(f_*z)$.

\emph{Step 4: \textup{(R2)}.}  For a divisor $D$, $\operatorname{cl}_{\rm cris}(D)=c_1^{\rm cris}(\mathcal O_X(D))$
by \eqref{eq:15.2} with $r=1$ and additivity, as in the proof of Lemma~\ref{lem:15.19}, so
$\operatorname{cl}_{\nu_0}(D)=\delta(\mathcal O_X(D))$ by Lemma~\ref{lem:15.21}(a): $A_{\nu_0}$ and $R$ have the same
divisor classes.

\emph{Step 5: \textup{(R3)}.}  Let $A$ be a CM abelian variety over $k_0$, with reduction $A_0$, and $\gamma$
a Hodge class on $A$ of degree $2r$.  By \cite[Theorem~1.1]{CMH} and \S\ref{sec:2.6}, $\gamma$ is the class of an algebraic
cycle $W$ with rational coefficients on $A$.  Choose a number field over which $A$ and $W$ are defined
and $A$ has good reduction at the place below $v_p$, and let $\mathcal X$ be the abelian scheme over the
ring of integers $\mathcal O$ of its completion there.  The $\ell$-components of the specialization of
$\gamma$ are $\operatorname{cl}_\ell(W_0)$, by the compatibility of $\ell$-adic cycle classes with
specialization; its $p$-component is the image of $\operatorname{cl}_\dR(W)$ under the comparison of Berthelot and Ogus
for $\mathcal X$, which is $\nu_0^r\operatorname{cl}_{\rm cris}(W_0)$ by Lemma~\ref{lem:15.20}(b).  So the specialization of $\gamma$ is $\operatorname{cl}_{\nu_0}(W_0)\in A_{\nu_0}(A_0)$.

\emph{Step 6: conclusion.}  By Steps~1--5 the family $A_{\nu_0}$ satisfies (R1), (R2), (R3) and (R4*), with the
push-forwards of $R$; so does $R\cap A_{\nu_0}$: (R1) since $f^*$ and $f_*$ preserve both, (R2) by Step~4, (R3)
since both contain the specializations of the Hodge classes of CM abelian varieties, and (R4*) since
$R\cap A_{\nu_0}\subset R$.  By \cite[Theorem~3.2]{MilneRT}, $A_{\nu_0}$ and $R\cap A_{\nu_0}$ are good theories of
rational Tate classes on $S_0$.  By (R4), $\dim_\Q(R\cap A_{\nu_0})^r(X)=\dim_{\Q_\ell}T^r_\ell(X)=
\dim_\Q R^r(X)=\dim_\Q A^r_{\nu_0}(X)$; since $R\cap A_{\nu_0}$ is contained in $R$ and in $A_{\nu_0}$, all three are
equal.  If $R'$ is another good theory, then $R'=A_{\nu_0}=R$.
\end{proof}

\begin{corollary}\label{cor:15.23}
Let $X$ be an abelian variety over $k_0$ with potentially good reduction at $v_p$, $X_0$ its reduction, and
$\gamma$ a rational Hodge class on $X$ of degree $2r$ whose specialization lies in $R(X_0)$ for a good
theory $R$ of rational Tate classes on $S_0$.
\begin{enumerate}
\item[(a)] There is $z\in CH^r(X_0)\otimes\Q$ with $\operatorname{cl}_\ell(z)$ equal to the specialization of the
  $\ell$-adic component of $\gamma$ for every $\ell\neq p$.
\item[(b)] For every $z\in CH^r(X_0)\otimes\Q$ such that $\operatorname{cl}_\ell(z)$ is the specialization of
  the $\ell$-adic component of $\gamma$ for one $\ell\ne p$, the image of the de Rham component of $\gamma$
  under the comparison of Berthelot and Ogus is $\nu_0^r\operatorname{cl}_{\rm cris}(z)$, after extension of
  scalars to $\Cp$.
\item[(c)] For every invertible sheaf $L$ on $X$, defined over a number field over which $X$ has good
  reduction at the place below $v_p$, the comparison of Berthelot and Ogus carries $c_1^\dR(L)$ to
  $\nu_0\,c_1^{\rm cris}(L_0)$; this part does not use $\gamma$ or $R$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Proposition~\ref{prop:15.22} the specialization of $\gamma$ lies in $A^r_{\nu_0}(X_0)$, so it is
$\operatorname{cl}_{\nu_0}(z)$ for some $z$.  (b) The specialization of $\gamma$ and $\operatorname{cl}_{\nu_0}(z)$ both lie in
$A^r_{\nu_0}(X_0)$ and have the same $\ell$-component; by Step~1 of the proof of Proposition~\ref{prop:15.22}
they are equal, and their $p$-components are the two sides of (b).  (c) is Lemma~\ref{lem:15.20}(a) for the
abelian scheme $\mathcal A_1$ (\S\ref{sec:13.1}).
\end{proof}

\begin{remark}\label{rem:15.24}
The theorem of \cite{MR} is stated with a crystalline cycle class of its own, whose normalization
\cite{MR} does not specify.  The argument above does not use it: it uses only
\cite[Corollary~6.3]{MR}, the membership of the specializations of rational
Hodge classes in the good theory, whose axioms \cite[Definitions~2.1 and~3.1]{MilneRT} fix the normalization
(Lemma~\ref{lem:15.21}).  If that class is a homomorphism of unital graded rings on Chow groups, compatible
with pull-back along morphisms of smooth projective schemes over finite fields, then by
Remark~\ref{rem:15.9} it is $\nu_{\rm MR}^r\operatorname{cl}_{\rm cris}$ for a constant $\nu_{\rm MR}$, and
$\nu_{\rm MR}=\nu_0$: apply \cite[Corollary~6.4]{MR} to $\gamma=c_1(L)$ for an ample $L$ on $X$; the cycle $z$ it
gives has the $\ell$-adic class of the divisor $D_0$ of $L_0$, so $z\equiv_{\rm num}D_0$ and
$\operatorname{cl}_{\rm cris}(z)=c_1^{\rm cris}(L_0)$ (Proposition~\ref{prop:15.12}(c)); its crystalline class
$\nu_{\rm MR}\,c_1^{\rm cris}(L_0)$ is $\nu_0\,c_1^{\rm cris}(L_0)$ by Corollary~\ref{cor:15.23}(c); and
$c_1^{\rm cris}(L_0)\neq0$, its $g$-th power having trace $(L_0^g)\neq0$.  So the crystalline statement of
\cite[Corollary~6.4]{MR} is then Corollary~\ref{cor:15.23}(b), and in particular its class of a point is not zero.
\end{remark}

Let $H_R$ be the connected Frobenius torus of $C$ in $\GL(V_R\otimes\Lambda_R)$
(\S\ref{sec:13.2}).  A vector of a representation of the group generated by $\pi$ is fixed
by a power of $\pi$ if and only if it is fixed by $H_R$: the Zariski closure of that group has finitely
many components, so a power of $\pi$ lies in $H_R$, and the Zariski closure of the group generated by
that power has finite index in the closure of the group generated by $\pi$, hence contains $H_R$.

\begin{corollary}\label{cor:15.25}
For every $a\ge0$, the special tensors in $T^{a,a}(V_R)$ span $T^{a,a}(V_R\otimes\Lambda_R)^{H_R}$
over $\Lambda_R$, and $T^{a,b}(V_R\otimes\Lambda_R)^{H_R}=0$ for $a\ne b$.  The space of special tensors
in $T^{a,a}(V_R)$ is stable under the action of $\mathcal S$ on each factor $V$ and $V^\vee$, under
permutations of the factors $V$ and of the factors $V^\vee$, and under the contractions
$V\otimes V^\vee\to1$, and tensor products of special tensors are special.
\end{corollary}

\begin{proof}
The homotheties lie in $H_R$ and act on $T^{a,b}$ by $t^{a-b}$, which gives the second assertion.
The identification of $T^{a,a}(V_R)$ with the summand of type $(1,\dots,1)$ of $H^{2a}_R(C^{2a})(a)$
intertwines the action of $\pi$ on $T^{a,a}(V_R)$ with the inverse of $q^{-a}\pi^*$, so it matches the vectors
fixed by a power of $\pi$ and the tori they generate.  The projection onto this summand is a $\Q$-linear combination of the pull-backs
$m^*$ along the endomorphisms $m=(m_1,\dots,m_{2a})$, $m_t\in\Z$, of $C^{2a}$ that multiply the $t$-th
factor by $m_t$: on the summand of type $(i_1,\dots,i_{2a})$ the pull-back $m^*$ is multiplication by
$\prod_tm_t^{i_t}$, and Lagrange interpolation in each $m_t$ separates the types.  By
Lemma~\ref{lem:15.19}(b) these pull-backs carry classes of cycles to classes of cycles.  So if $w$ in
the summand is fixed by $H_R$, then by Lemma~\ref{lem:15.19}(a) it is a linear combination of cycle
classes, and applying the projection exhibits it as a linear combination of cycle classes in the
summand, that is, of special tensors.  The stability assertions hold because each operation is induced
by pull-back along homomorphisms of products of copies of $C$, by push-forward along their projections, by
exterior products, or by
cup product with the pull-back of a polarization class (for the contraction, through the polarization),
and these are compatible with cycle classes by Lemma~\ref{lem:15.19}(b).
\end{proof}

\begin{lemma}\label{lem:15.26}
Let $A^r_{\rm num}(C^N)$ be the $\Q$-space of algebraic cycles of codimension $r$ on $C^N$ modulo
numerical equivalence.  For every realization $R$ the cycle class map induces an isomorphism
\[
  A^r_{\rm num}(C^N)\otimes_\Q\Lambda_R\xrightarrow{\ \sim\ }\bigl(H^{2r}_R(C^N)(r)\otimes\Lambda_R\bigr)^{H_R}.
\]
In particular $A^r_{\rm num}(C^N)$ is finite-dimensional, a cycle is numerically trivial if and only if its
class vanishes in one, equivalently in every, realization, and the space $\mathcal Z^a$ of special
tensors in $T^{a,a}$, defined through numerical classes, has the same dimension in every realization.
\end{lemma}

\begin{proof}
Put $n=gN$, $W=(H^{2r}_R(C^N)(r)\otimes\Lambda_R)^{H_R}$ and $W'=(H^{2(n-r)}_R(C^N)(n-r)\otimes\Lambda_R)^{H_R}$.
Poincar\'e duality pairs the two cohomology spaces perfectly into $H^{2n}_R(C^N)(n)$, on which $\pi$ acts
trivially, so the pairing is $H_R$-invariant.  The torus $H_R$ acts diagonalizably; a perfect invariant
pairing pairs the weight space of a character $\chi$ with that of $\chi^{-1}$ perfectly and is zero on
other pairs of weight spaces, so it restricts to a perfect pairing of $W$ with $W'$.  By
Lemma~\ref{lem:15.19}(a) the classes of cycles span $W$ and $W'$, and by Lemma~\ref{lem:15.19}(b)
the pairing of two cycle classes is the rational intersection number of the cycles.  If a cycle $Z$ is
numerically trivial, its class pairs to zero with a spanning set of $W'$, so it is zero; hence the map
of the statement is well defined, and it is surjective.  If cycles $Z_1,\dots,Z_s$ are linearly independent
modulo numerical equivalence, there are cycles $Z'_1,\dots,Z'_s$ of complementary codimension with
$\det(Z_i\cdot Z'_t)\ne0$; this rational matrix stays invertible over $\Lambda_R$, so the classes of the
$Z_i$ are linearly independent over $\Lambda_R$.  This is injectivity.  The last assertions follow, using
for $\mathcal Z^a$ the projection of Corollary~\ref{cor:15.25}, which is induced by algebraic
correspondences.
\end{proof}

We write $\mathcal Z=\bigoplus_a\mathcal Z^a$, where $\mathcal Z^a$ is the image of $A^a_{\rm num}(C^{2a})$
under that projection; by Lemma~\ref{lem:15.26} it is a $\Q$-form of the special tensors in every
realization, and we write $\mathrm{cl}_R\colon\mathcal Z^a\otimes\Lambda_R\to T^{a,a}(V_R\otimes\Lambda_R)^{H_R}$
for the resulting isomorphisms.  By Lemma~\ref{lem:15.19}(b), $\mathcal S\subset\mathcal Z^1$.

\subsection{The special model}
\label{sec:15.4}

\begin{definition}\label{def:15.27}
A \emph{model} of the special tensors over a field $\Lambda\supseteq k_0$ is a $\Lambda$-vector space
$V'$ of dimension $2g$ with $\Q$-linear maps $\mathcal Z^a\to T^{a,a}(V')$, $Z\mapsto s'_Z$, such that
\textup{(i)} they are compatible with tensor products, with permutations of the factors, with the
contractions and with the action of $\mathcal S\subset\mathcal Z^1$ on each factor; \textup{(ii)} the
induced maps $\mathcal Z^a\otimes\Lambda\to T^{a,a}(V')$ are injective, with image the space of vectors
fixed by the identity component $H'$ of the Zariski closure of the group generated by $s'_\pi$.
\end{definition}

By Corollary~\ref{cor:15.25} and Lemma~\ref{lem:15.26}, $(V_R\otimes\Lambda_R,\mathrm{cl}_R)$ is
a model over $\Lambda_R$ for every realization $R$, with $H'=H_R$.

\begin{proposition}\label{prop:15.28}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a model $(V^0,s^0)$ over $k_0$.
\item For two models $(V',s')$ and $(V'',s'')$ over a field $\Lambda\supseteq k_0$, there is a
  $\Lambda$-linear isomorphism $V'\to V''$ that carries $s'_Z$ to $s''_Z$ for every $Z\in\mathcal Z$.
  In particular, for every realization $R$ there is an isomorphism $\iota_R\colon V^0\otimes\Lambda_R\to
  V_R\otimes\Lambda_R$ carrying $s^0_Z$ to $\mathrm{cl}_R(Z)$ for every $Z$, and $H^0\otimes\Lambda_R$ to
  $H_R$, where $H^0\subset\GL(V^0)$ is the torus of \textup{(ii)}.
\item In a model, $\mathcal S\otimes_\Q\Lambda=\bigoplus_\chi\End(V'_\chi)$, where $V'=\bigoplus_\chi V'_\chi$
  is the decomposition into weight spaces of $H'$, indexed by distinct characters $\chi$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the algebra.}  By Lemma~\ref{lem:15.19}(c), stated for every power of $\pi$, the commutant
of $\pi$ equals that of each of its powers, hence that of
$H_\ell$, which contains a power of $\pi$ generating a Zariski-dense subgroup.  Thus
$\mathcal S\otimes\Lambda_\ell=\End(V_\ell\otimes\Lambda_\ell)^{H_\ell}$, and condition (ii) for the
$\ell$-adic model and $a=1$ gives $\dim\mathcal Z^1=\dim\mathcal S$; as $\mathcal S\subset\mathcal Z^1$, the two
are equal.  Condition (ii) for an arbitrary model then gives $\mathcal S\otimes\Lambda=\End(V')^{H'}$.  Choose a power $\pi_1$ of
$s'_\pi$ that lies in $H'$ and generates a Zariski-dense subgroup of it.  Its eigenvalue on $V'_\chi$ is
$\chi(\pi_1)$, and distinct characters take distinct values at $\pi_1$, since a character trivial at
$\pi_1$ is trivial on $H'$.  So the commutant of $H'$ in $\End(V')$ is $\bigoplus_\chi\End(V'_\chi)$, which
proves (c).  Hence $\mathcal S$ is semisimple, $\mathcal S\otimes k_0$ is split, and its simple factors
correspond to the weights $\chi$ of $V'$, with $\mathcal S\otimes k_0$ acting on $V'$ through its unique
simple module in each factor.  The set $\mathsf W$ of weights, with multiplicities $n_\chi=\dim V'_\chi$, is
therefore determined by $\mathcal S$ alone, and so is the same for all models.  Fix matrix units
$e^\chi_{ij}\in\mathcal S\otimes k_0$, $1\le i,j\le n_\chi$.

\emph{Step 2: lines.}  Let $K\subset\Z^{\mathsf W}$ be the kernel of the homomorphism to the character
group $X^*(H')$ sending the basis vector of $\chi$ to $\chi$.  Since $X^*(H')$ is torsion free, $K$ is
saturated, so it is a direct summand of $\Z^{\mathsf W}$.  Since $\pi$ is central in $\mathcal S$,
$s'_\pi=\sum_\chi\pi_\chi1_\chi$ with scalars $\pi_\chi\in k_0$ determined by $\mathcal S\otimes k_0$, and
$\kappa\in K$ if and only if $\prod_\chi\pi_\chi^{\kappa_\chi}$ is a root of unity; so $K$, and with it the lines
$\ell_\kappa$ and the vectors $w_\kappa$ below, do not depend on the model.  Since the homotheties lie in $H'$, every
$\kappa=(\kappa_\chi)\in K$ has $\sum_\chi\kappa_\chi=0$; put $a(\kappa)=\sum_{\kappa_\chi>0}\kappa_\chi$.  Let
$\epsilon_\kappa\in\End(T^{a(\kappa),a(\kappa)})$ be the tensor product, in a fixed order of the weights,
of $\kappa_\chi$ copies of $e^\chi_{11}$ on factors $V$ for $\kappa_\chi>0$ and of $|\kappa_\chi|$ copies of
the transpose of $e^\chi_{11}$ on factors $V^\vee$ for $\kappa_\chi<0$.  In a model, $\epsilon_\kappa$ maps
$T^{a,a}(V')$ onto a line of weight $0$ for $H'$, so by (ii) and (i) the image
$\epsilon_\kappa(\mathcal Z^{a(\kappa)}\otimes k_0)$ is a line $\ell_\kappa$ over $k_0$.  For $\kappa,\kappa'\in
K$ let $\varphi_{\kappa,\kappa'}$ be the composite of the permutation of factors and of the contractions of a
factor $e^\chi_{11}V$ with a factor $(e^\chi_{11})^\vee V^\vee$ that maps the image of
$\epsilon_\kappa\otimes\epsilon_{\kappa'}$ to that of $\epsilon_{\kappa+\kappa'}$; by (i) it maps
$\ell_\kappa\otimes\ell_{\kappa'}$ onto $\ell_{\kappa+\kappa'}$.  Choose a $\Z$-basis $\kappa_1,\dots,\kappa_t$ of $K$,
generators $w_{\kappa_u}$ of $\ell_{\kappa_u}$ and $w_{-\kappa_u}$ of $\ell_{-\kappa_u}$ pairing to one under the contraction, and
for each $\kappa\in K$ a fixed expression in the basis; let $w_\kappa\in\ell_\kappa$ be the corresponding
iterated image of tensor products of the $w_{\pm\kappa_u}$ under the maps $\varphi$.

\emph{Step 3: frames.}  Let $(V',s')$ be a model over $\Lambda$.  Choose nonzero vectors $f_\chi\in
e^\chi_{11}V'$ and let $f^\vee_\chi$ be the dual vectors in $(e^\chi_{11})^\vee V'^\vee$.  For $\kappa\in K$ let
$f^\kappa$ be the corresponding tensor product of $\kappa_\chi$ copies of $f_\chi$ and $|\kappa_\chi|$ copies of
$f^\vee_\chi$; it spans the image of $\epsilon_\kappa$, so $s'_{w_\kappa}=\lambda(\kappa)f^\kappa$ with
$\lambda(\kappa)\in\Lambda^\times$.  The maps $\varphi$ carry $f^\kappa\otimes f^{\kappa'}$ to $f^{\kappa+\kappa'}$,
because a contraction maps $f_\chi\otimes f^\vee_\chi$ to $1$; so $\lambda$ is multiplicative along the fixed
expressions, and extends to a homomorphism $\lambda\colon K\to\Lambda^\times$.  As $K$ is a direct summand,
$\lambda$ extends to $\Z^{\mathsf W}$; let $t_\chi\in\Lambda^\times$ be its value on the basis vector of $\chi$,
and replace $f_\chi$ by $t_\chi f_\chi$, so that $f^\vee_\chi$ becomes $t_\chi^{-1}f^\vee_\chi$ and $f^\kappa$
becomes $\lambda(\kappa)f^\kappa$.  Then $s'_{w_\kappa}=f^\kappa$ for every $\kappa\in K$.  Use the basis
$\{e^\chi_{i1}f_\chi\}$ of $V'$, and its tensor products, the \emph{monomials}, as a basis of $T^{a,a}(V')$.

\emph{Step 4: coordinates.}  The dual basis of $\{e^\chi_{i1}f_\chi\}$ is $\{(e^\chi_{1i})^\vee f^\vee_\chi\}$, where
$(\cdot)^\vee$ is the transpose acting on $V'^\vee$.  For $Z\in\mathcal Z^a$ and a monomial $\beta$ in these bases,
let $\epsilon_\beta$ be the tensor product of the idempotents $e^\chi_{ii}$, and of their transposes, that projects onto
the line spanned by $\beta$.  If the weight of $\beta$ is not zero, $\epsilon_\beta(Z\otimes1)=0$ by (ii).  Otherwise
match each factor of $\beta$ in $V'$ of weight $\chi$, as far as possible, with a factor in $V'^\vee$ of the same weight;
the matched pairs $e^\chi_{i1}f_\chi\otimes(e^\chi_{1j})^\vee f^\vee_\chi$ are the tensors $e^\chi_{ij}\in\mathcal S\otimes k_0
\subset\End(V')$, and the unmatched factors have net weight vector $\kappa(\beta)\in K$.  Let $u_\beta\in\mathcal
Z^a\otimes k_0$ be the image, under the permutation that orders the factors as in $\beta$, of the tensor product of
the $e^\chi_{ij}$ of the matched pairs and of the image of $w_{\kappa(\beta)}$ under the tensor product of the matrix
units $e^\chi_{i1}$ and of the transposes of the $e^\chi_{1i}$ on the unmatched factors.  By (i) and Step~3,
$s'_{u_\beta}=\beta$.  By (ii), $\epsilon_\beta(\mathcal Z^a\otimes k_0)$ is a line, since $\epsilon_\beta$ maps
$T^{a,a}(V')$ onto the line of weight zero spanned by $\beta$; it contains $u_\beta\ne0$.  So
$\epsilon_\beta(Z\otimes1)=\mu_\beta(Z)\,u_\beta$ with $\mu_\beta(Z)\in k_0$ computed in $\mathcal Z\otimes k_0$
alone, and in the model
\[
  s'_Z=\sum_\beta\mu_\beta(Z)\,\beta .
\]
The coordinates $\mu_\beta(Z)$ do not depend on the model.  For (b), map the basis of Step~3 of one model to
that of the other.  For (a), let $V^0$ be the $k_0$-space with basis $\{\varepsilon^\chi_i\}$ and put
$s^0_Z=\sum_\beta\mu_\beta(Z)\beta^0$, with $\beta^0$ the monomials in the $\varepsilon^\chi_i$; the map from
$V^0\otimes\Lambda_\ell$ to the model $V_\ell\otimes\Lambda_\ell$ sending $\varepsilon^\chi_i$ to the basis vector
$e^\chi_{i1}f_\chi$ of Step~3 carries $s^0_Z$ to $\mathrm{cl}_\ell(Z)$, and properties (i) and (ii) transfer from
$V_\ell$ to $V^0$ because they are linear conditions over $k_0$ that hold after extension of scalars to
$\Lambda_\ell$.  The last assertion of (b) follows, since $\iota_R$ carries $s^0_\pi$ to the action of $\pi$.
\end{proof}

Assertion (c) also follows from the $\ell$-adic realization by a dimension count, for every model
$(V',s')$ over a field $\Lambda\supseteq k_0$, in particular over $k_0$.  By Step~1 of the proof,
$\End(V')^{H'}=\bigoplus_\chi\End(V'_\chi)$, and likewise
$\End(V_\ell\otimes\Lambda_\ell)^{H_\ell}=\bigoplus_\chi\End(V_{\ell,\chi})$ for the weight spaces
$V_{\ell,\chi}$ of $H_\ell$; so condition (ii) for the two models gives
$\sum_\chi(\dim V_{\ell,\chi})^2=\dim_\Q\mathcal Z^1=\sum_\chi(\dim V'_\chi)^2$.  By
Proposition~\ref{prop:15.15}(b) for the $\ell$-adic realization (applied after a finite extension of
$\kappa(v_0)$, which changes neither $\mathcal S$ nor $H_\ell$), the first
sum is $\dim_\Q\mathcal S$.  The map $\mathcal S\otimes\Lambda\to\bigoplus_\chi\End(V'_\chi)$ is injective
by (ii), since $\mathcal S\subset\mathcal Z^1$, so it is bijective.

\subsection{The comparison point}
\label{sec:15.5}

Choose finitely many Hodge tensors $s_1,\dots,s_m$ of $B$, among them the polarization and a basis of the
Hodge endomorphisms, whose common stabilizer in $\GL(V_B)$ is $G_B$ \textup{(}\S\ref{sec:13.2};
finitely many suffice by noetherianity\textup{)}.  Each $s_i$ lies in some $T^{a_i,a_i}(V_B)$, which the
polarization and the K\"unneth formula identify with the summand of type $(1,\dots,1)$ of
$H^{2a_i}(B^{2a_i}(\C),\Q(a_i))$; there $s_i$ is a rational Hodge class.  By the theorem of OpenAI on the
algebraic specialization of rational Hodge classes \cite[Corollary~6.3]{MR}, applied to $B^{2a_i}$, the
specialization of $s_i$ lies in the good theory of rational Tate classes, so by
Corollary~\ref{cor:15.23}(a) there is an algebraic cycle $z_i$ on $C^{2a_i}$ whose $\ell$-adic class is the
specialization of the $\ell$-adic component of $s_i$ for every $\ell\neq p$.  By
Corollary~\ref{cor:15.23}(b), the crystalline class of $z_i$, in the normalization of
\S\ref{sec:15.3}, is the image of the de Rham component of $s_i$ under the comparison of Berthelot
and Ogus, after extension of scalars to $\Cp$.
These classes lie in the summand of type $(1,\dots,1)$: specialization of $\ell$-adic cohomology is the
composite of a restriction to the generic geometric fibre and the inverse of a restriction to the special
one \cite[Lemma~59.91.13, Tag~0DDF, and Lemma~59.94.4, Tag~0GKD]{Stacks}
\textup{(}see also \cite[Theorems~17.7 and~20.4, pp.~116 and~128]{LEC} for varieties\textup{)}, both pull-backs, so it respects cup products and
the K\"unneth maps $a\otimes b\mapsto\pr_1^*a\cup\pr_2^*b$ \cite[\S22, p.~135]{LEC}; and the comparison of
Berthelot and Ogus is compatible with pull-backs and cup products \cite[\S11, p.~58, and Corollary~11.6 and
its proof, pp.~61--62]{IIK21}.
So the Künneth projection of $z_i$ is an element of $\mathcal Z^{a_i}$, which we denote $s_i^{\rm sp}$.

\begin{proposition}\label{prop:15.29}
There are a $k_0$-basis of $V_\dR$, a $k_0$-basis of the model $V^0$ of Proposition~\textup{\ref{prop:15.28}}
and the $\Q$-basis of $V_B$ given by a basis of $H_1(B(\C),\Z)$, with the following properties, where we
identify the three spaces with $k_0^{2g}$, respectively $\Q^{2g}$, through these bases.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The de Rham components of the $s_i$, the tensors $s^0_{s_i^{\rm sp}}$ and the $s_i$ have the same
  rational coordinates.  Hence $G_B\subset\GL_{2g}$ is their common stabilizer in each of the three frames.
\item The torus $H_B:=H^0\subset\GL_{2g,k_0}$ lies in $G_{B,k_0}$, and every special tensor $Z\in\mathcal Z$ has
  coordinates $s^0_Z$ in $k_0$.
\item Let $x\in\GL_{2g}(\Cp)$ be the matrix of $c_B$ from the de Rham basis to the basis
  $\iota_\crys(\text{basis of }V^0)$.  Then $x\in G_B(\Cp)$, and the reading of $(Z,\xi)$ is $\xi(x^{-1}s^0_Z)$.
\item $\mathcal S\otimes k_0=\bigoplus_\chi\End(V^0_\chi)$, where the $V^0_\chi$ are the weight spaces of $H_B$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $Y_{\rm sp}$ be the set of $T\in\GL_{2g}$ with $T s^0_{s_i^{\rm sp}}=s_i$ for all $i$, in the coordinates of
a basis of $V^0$ and of the Betti basis.  It is a closed subvariety defined over $k_0$.  It has a point over
$\Lambda_\ell$: the composite of $\iota_\ell$, of the inverse of the specialization from the $\ell$-adic homology of
$B$ to that of $C$, and of the comparison of \'etale and Betti homology carries $s^0_{s_i^{\rm sp}}$ to
$\mathrm{cl}_\ell(s_i^{\rm sp})$, then to the $\ell$-adic component of $s_i$, then to $s_i$.  By the Nullstellensatz
$Y_{\rm sp}$ has a $k_0$-point; change the basis of $V^0$ by it.  In the same way the set of $T$ carrying the de
Rham components of the $s_i$, in a $k_0$-basis of $V_\dR$, to the $s_i$ has a point over $\C$, namely the
inverse period matrix, hence a $k_0$-point; change the basis of $V_\dR$ by it.  The stabilizer statement is
\S\ref{sec:13.2}.

(b) The torus $H^0$ fixes every $s^0_Z$, since $\pi$ fixes every special tensor up to a power
(Lemma~\ref{lem:15.19}(a)), and in particular the $s^0_{s_i^{\rm sp}}=s_i$; so $H^0\subset G_{B,k_0}$.  The
second assertion is the construction of Proposition~\ref{prop:15.28}(a).

(c) By the choice of the frames and Corollary~\ref{cor:15.23}(b), applied as above, $c_B$ carries the de Rham component of
$s_i$, with coordinates $s_i$, to $\mathrm{cl}_\crys(s_i^{\rm sp})=\iota_\crys(s^0_{s_i^{\rm sp}})$, with coordinates
$s_i$.  So $x$ fixes every $s_i$ and lies in $G_B(\Cp)$.  The map $c_B$ is the comparison of
\S\ref{sec:4.1}(H7), so $x$ is the matrix used in \eqref{eq:14.1}; it is the isomorphism of
Berthelot and Ogus, as it enters \cite[5.6.4]{Moo98}: the $p$-component of the specialization
map of \cite[\S3]{MilneRT}, used in \cite[\S2]{MR}, is that isomorphism, and \cite{MR} cites
\cite[Theorem~5.6.3]{Moo98}, the theorem of Blasius and Wintenberger, for its compatibility
with the $p$-adic \'etale comparison.
The reading of $(Z,\xi)$ is $\xi(c_B^{-1}\mathrm{cl}_\crys(Z))=\xi(x^{-1}s^0_Z)$.

(d) This is Proposition~\ref{prop:15.28}(c) for $V^0$.
\end{proof}

In what follows $\mathcal S$ acts on $V^0=k_0^{2g}$ through Proposition~\ref{prop:15.29}, and we write $a$
also for the matrix of $a\in\mathcal S$.  The polarization, the Hodge endomorphisms and the other $s_i$ have
the same matrices in the de Rham, special and Betti frames.  We write $V$ for $k_0^{2g}$ with these
identifications, and $V_\chi$ for the weight spaces of $H_B$.

\subsection{Conjugation}
\label{sec:15.6}

Fix a finite Galois extension $F'$ of $\Q$ in $k_0$ containing the coordinates of the $s^0_Z$ for $Z$ in a
finite set $\mathcal Z_0\subset\mathcal Z$ that contains a basis of $\mathcal S$, the element $\pi$ and the
$s_i^{\rm sp}$, and the coordinates of equations for $H_B$; it is enlarged in \S\ref{sec:19} by finitely many
further elements of $\mathcal Z$.  For $\gamma\in\Gal(k_0/\Q)$ write $\gamma s^0_Z$, $\gamma a$, $\gamma H_B$ for the
images under $\gamma$ of coordinates.

\begin{lemma}\label{lem:15.30}
For every $\gamma\in\Gal(k_0/\Q)$ there is $R_\gamma\in G_B(k_0)$ with $\gamma s^0_Z=R_\gamma s^0_Z$ for every
$Z\in\mathcal Z$.  In particular
\begin{equation}\label{eq:15.5}
  \gamma a=R_\gamma aR_\gamma^{-1}\quad(a\in\mathcal S),\qquad \gamma H_B=R_\gamma H_BR_\gamma^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
The data $(V^0,\gamma s^0)$ form a model over $k_0$: the conditions of Definition~\ref{def:15.27} are
polynomial identities over $\Q$ among coordinates, preserved by $\gamma$.  By
Proposition~\ref{prop:15.28}(b) there is $R_\gamma$ with $R_\gamma s^0_Z=\gamma s^0_Z$ for all $Z$.  Since the
$s^0_{s_i^{\rm sp}}=s_i$ are rational, $R_\gamma$ fixes them and lies in $G_B(k_0)$.  The identities
\eqref{eq:15.5} follow for $a\in\mathcal S\subset\mathcal Z^1$ and for $\pi$.
\end{proof}

Only the restrictions of $\gamma$ to the finitely many fixed fields enter below; we fix one $R_\gamma$ for each of
them, with coordinates in $F'$ after enlarging $F'$.

\subsection{Torsion conjugators}
\label{sec:15.7}

Enlarge $F$ so that the $\ell$-adic components of the $s_i$ are fixed by $\Gal(k_0/F)$, which is possible for
all $\ell$ at once: $\Gal(k_0/F)$ acts on the finite-dimensional $\Q$-space of absolute Hodge cycles on the
powers $B^{2a_i}$ of $B$ through a finite quotient \cite[I, Proposition~2.9(b) and Remark~2.10(a),
pp.~34--35]{DMOS82}, and there are finitely many $s_i$.  The field $F$ does not depend on $\ell$.  Fix a model of
$G_B$ over $\Z[1/M_0]$ as the stabilizer of the $s_i$, for an integer $M_0$ clearing their denominators; after
enlarging $M_0$ it is smooth and reductive with connected fibres.  For a prime $\ell\nmid M_0$ we write $G_B(\overline\F_\ell)$
for the points of its fibre.  Fix a $\Z$-basis $a^{(1)},\dots,a^{(t)}$ of $\End(C)$; their matrices and that of $\pi$ in
$V$ have coordinates in $\cO_{F'}[1/M_0]$ after enlarging $M_0$.  For a prime $\mathfrak l$ of $F'$ above $\ell\nmid M_0$
we write $\bar a$ for the reduction modulo $\mathfrak l$, with values in $\overline\F_\ell$.

For $N$ prime to $p$, a receiving place $v$ of $F_N$ above $v_0$ (\S\ref{sec:3.1}), the labels
$\alpha_N\colon H_1(B(\C),\Z)/N\to B[N]$ at $\sigma_0$ and the reduction $s_v\colon B[N]\to C[N]$ at $v$, each
$a\in\End(C)$ acts on $H_1(B(\C),\Z)/N$ by $(s_v\alpha_N)^{-1}a(s_v\alpha_N)$.

\begin{lemma}\label{lem:15.31}
There is a finite set of primes $\Sigma$ such that for every prime $\ell\notin\Sigma$, every prime $\mathfrak l$ of $F'$
above $\ell$, every power $N$ of $\ell$ and every receiving place $v$ of $F_N$ above $v_0$, there is
$\mathsf C_\ell=\mathsf C_\ell(v)\in G_B(\overline\F_\ell)$ with
\[
  (s_v\alpha_N)^{-1}a(s_v\alpha_N)\equiv\mathsf C_\ell\,\bar a\,\mathsf C_\ell^{-1}\pmod\ell
  \qquad(a\in\End(C)).
\]
\end{lemma}

\begin{proof}
\emph{Step 1: a conjugator over $\overline\Q_\ell$.}  Let $\tau_0$ be the tuple of the matrices of
$a^{(1)},\dots,a^{(t)},\pi_1$ in $V$, where $\pi_1$ is a power of $\pi$ that lies in $H_B$ and generates a Zariski-dense
subgroup of it, and let $\tau_v$ be the tuple of the matrices of the same endomorphisms acting on
$H_1(B(\C),\Z_\ell)$ through the labels at $\sigma_0$ and the reduction at an extension $\bar v$ of $v$ to $k_0$; it has
entries in $\Z_\ell$, and modulo $N$ it is the action of the statement.  Since $\bar v$ and $v_p$ lie above $v_0$ and
$k_0/F$ is Galois, $\bar v=\theta(v_p)$ for some $\theta\in\Gal(k_0/F)$, and reduction at $\bar v$ is
$\bar\theta\circ(\text{reduction at }v_p)\circ\theta^{-1}$ on the points of $B$, where $\bar\theta$ is the isomorphism
of residue fields over $\kappa(v_0)$ induced by $\theta$; $\bar\theta$ commutes with every element of $\End(C)$ and with
$\pi_1$, since these are defined over $\kappa(v_0)$.  Hence $\tau_v=\rho(\theta)\tau_{v_p}\rho(\theta)^{-1}$, where
$\rho(\theta)$ is the action of $\theta$ on $H_1(B(\C),\Z_\ell)$ through the comparison with $T_\ell(B)$; it fixes the
$\ell$-adic components of the $s_i$, hence the $s_i$, so $\rho(\theta)\in G_B(\Q_\ell)$.  Take the embedding
$k_0\hookrightarrow\overline\Q_\ell$ in Proposition~\ref{prop:15.28}(b) to be one that induces $\mathfrak l$ on $F'$.
The composite of $\iota_\ell$ (for the geometric point given by $v_p$), of the inverse of specialization and of the
comparison with Betti
homology fixes the $s_i$, by the proof of Proposition~\ref{prop:15.29}(a), so it is an element $g\in G_B(\overline
\Q_\ell)$, and it carries the model action to the $\ell$-adic action: $\tau_{v_p}=g\tau_0g^{-1}$.  Thus
$\tau_v=g_v\tau_0g_v^{-1}$ with $g_v=\rho(\theta)g\in G_B(\overline\Q_\ell)$.

\emph{Step 2: the orbit of $\tau_0$ is closed.}  Let $G=G_{B,k_0}$ act on tuples of matrices by simultaneous
conjugation, and let $O=G\cdot\tau_0$.  The last entry $\pi_1$ is a semisimple element of the reductive group $G$, so
its conjugacy class $G\cdot\pi_1$ is closed in $G$: it meets a maximal torus, which in the connected reductive
group $G$ is a Cartan subgroup, and a class that meets a Cartan subgroup is closed \cite[6.14, p.~65]{Ste65}.
Hence $G\cdot\pi_1$ is closed in $\GL_{2g}$, and in the space of all matrices, since its elements have the fixed
nonzero characteristic polynomial of $\pi_1$.
The centralizer $Z_G(\pi_1)$ preserves each $V_\chi$, so it acts on $\mathcal S\otimes k_0=\bigoplus_\chi\End(V_\chi)$ by
algebra automorphisms preserving each factor; let $\Gamma\subset\prod_\chi\mathrm{Aut}(\End V_\chi)$ be the image, a
closed subgroup.  The map $\Psi\colon\prod_\chi\mathrm{Aut}(\End V_\chi)\to\mathcal E^{t}$, $\theta'\mapsto
(\theta'(a^{(u)}))_u$, is injective, since the $a^{(u)}$ span $\mathcal S\otimes k_0$, and its image is closed: it is the
set of tuples $(a'_u)$ such that the linear map $a^{(u)}\mapsto a'_u$ is well defined, unital, multiplicative and maps
each factor $\End(V_\chi)$ into itself, which are polynomial conditions, because a unital endomorphism of a simple
matrix algebra is an automorphism.  The inverse of $\Psi$ on its image is given by linear combinations of the
entries.  So the fibre $Z_G(\pi_1)\cdot(a^{(u)})_u=\Psi(\Gamma)$ of $O$ over $\pi_1$ is closed.  Let
$Y=\{(h,a')\in G\times\mathcal E^t:h^{-1}a'h\in\Psi(\Gamma)\}$, a closed set stable under $h\mapsto hz$ for $z\in
Z_G(\pi_1)$.  The map $G\times\mathcal E^t\to(G\cdot\pi_1)\times\mathcal E^t$, $(h,a')\mapsto(h\pi_1h^{-1},a')$, is the
quotient by $Z_G(\pi_1)$ on the first factor; it is faithfully flat and of finite presentation, hence
submersive \cite[Tag~02JY]{Stacks}, and $Y$ is saturated, so its image, which is $O$ in the coordinates $(\pi_1,a')$, is closed.

\emph{Step 3: reduction.}  Spread $O$, the action and $G$ over $\cO_{F'}[1/M_1]$ for an integer $M_1$ divisible by
$M_0$, and let $\mathcal O$ be the closed subscheme so obtained.  By Chevalley's theorem \cite[Tag~054K]{Stacks} the image of the action morphism
$G\to\mathcal O$, $h\mapsto h\cdot\tau_0$, is constructible, and so is its complement.  The complement has empty generic
fibre, so its image in $\Spec\cO_{F'}[1/M_1]$ is a constructible set not containing the generic point, hence finite.
Let $\Sigma$ contain the primes below it and those dividing $M_1$.  For $\ell\notin\Sigma$ every point of
$\mathcal O(\overline\F_\ell)$ is the image of a point of $G(\overline\F_\ell)$, since the fibres of the action morphism
over closed points are nonempty of finite type over an algebraically closed field.  The tuple $\tau_v$ has entries in
$\Z_\ell$ and lies in the orbit by Step~1, so it is a point of $\mathcal O$ over the ring of integers of
$\overline\Q_\ell$, and its reduction lies in $\mathcal O(\overline\F_\ell)$.  So it is $\mathsf C_\ell\cdot\bar\tau_0$ with
$\mathsf C_\ell\in G(\overline\F_\ell)$.  No conjugator in characteristic zero is reduced.
\end{proof}

\subsection{Changes of marked factors}
\label{sec:15.8}

Let $\sigma$ be a complex embedding of $F$, extended to $k_0$ as $\sigma_0\circ\theta$ with
$\theta\in\Gal(k_0/\Q)$, and fix a basis of $H_1(B^\sigma(\C),\Z)$, which is the frame (D2) at $\sigma$.  Since the
$s_i$ are absolutely Hodge, the de Rham components $\theta(s_{i,\dR})$ on $B^\sigma=B\otimes_{F,\sigma}\C$ are the
de Rham components of Hodge tensors $t_i^\sigma$ of $B^\sigma$, rational in the chosen basis, whose $\ell$-adic components
are the images of those of the $s_i$ under transport of structure; that is, the transport
\[
  \Phi_\sigma\colon H_1(B(\C),\Z_\ell)\cong T_\ell(B)\longrightarrow T_\ell(B^\sigma)\cong H_1(B^\sigma(\C),\Z_\ell),
\]
whose middle map applies $\sigma$ to the coordinates of the torsion points of $B$ over $k_0$, carries $s_i$ to
$t_i^\sigma$.  Modulo $N$, $\Phi_\sigma$ is the change of labels $F_0(\sigma)$ of $B[N]$ from $\sigma_0$ to
$\sigma$ (\S\ref{sec:6.3}).  It depends on $\sigma$ only through its restriction to $F_N$.

\begin{lemma}\label{lem:15.32}
There is $J_\sigma\in\GL_{2g}(k_0)$ with $J_\sigma s_i=t_i^\sigma$ for all $i$, depending only on the restriction of
$\sigma$ to $F_B$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $\gamma\in\Gal(k_0/\Q)$ and every prime $\ell$ outside a finite set, $F_0(\sigma)^{-1}\,\gamma J_\sigma$ reduces
  to an element of $G_B(\overline\F_\ell)$ at every prime of $F'$ above $\ell$;
\item the inverse period matrix $\tau\Omega_{B^\sigma}^{-1}$, in the de Rham frame of $B^\sigma$ obtained from that of $B$
  by $\theta$ and in the chosen homology basis, lies in $J_\sigma G_B(\C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set of $T\in\GL_{2g}$ with $Ts_i=t_i^\sigma$ for all $i$ is defined over $\Q$ and has the $\Q_\ell$-point $\Phi_\sigma$, so it
has a $k_0$-point $J_\sigma$, with coordinates in $F'$ after enlarging $F'$.  For (i): $\gamma J_\sigma$ satisfies the same
rational equations, so $F_0(\sigma)^{-1}\gamma J_\sigma$ fixes the reductions of the $s_i$ modulo $\ell$ for $\ell$ prime to their
denominators and to those of $J_\sigma$; for $\ell$ outside a finite set the stabilizer of these reductions is the fibre of the
model of $G_B$.  For (ii): in the de Rham frame obtained by $\theta$, the de Rham components $\theta(s_{i,\dR})$ have the
coordinates $s_i$, and the inverse period matrix carries them to the Betti components $t_i^\sigma$; so
$\Omega_{B^\sigma}^{-1}s_i=t_i^\sigma$, that is $\Omega_{B^\sigma}^{-1}\in J_\sigma G_B(\C)$, and $\tau$ is a homothety, which lies in
$G_B$.
\end{proof}

Since the Hodge tensors include a basis of the Hodge endomorphisms, every element of $G_B$ commutes with them; in
particular, on a factor of $B$ with complex multiplication, $G_B$ acts through the Mumford--Tate torus of that factor, in
the same way on repeated copies.  No rational choice of individual eigenlines of the complex multiplication is used.

\section{A small rational space containing the moving orbit}
\label{sec:16}

We keep the notation of \S\S\ref{sec:14}--\ref{sec:15}, with $G=G_B$ and $H=H_B$ in the frames of
Proposition~\ref{prop:15.29}, so that $G\subset\GL_{2g}$ is defined over $\Q$.  Let $k\ge2$, let
$\mathcal J\subset\mathcal E(\Q)^{\otimes k}$ be a rational subspace stable under $\rho_k(G)$, and let
$v\in\mathcal J$ be a rational vector of complex norm comparable to one whose numerators and common denominator
have logarithmic size $O(h_0)$, for a real number $h_0\ge2$.  Both are fixed in \S\ref{sec:19}.  Put
\[
  u=\iota^{\otimes k}v,\qquad h=(\tau\Omega_\orig^{-1})^{\otimes k}u=\iota^{\otimes k}\rho_k(\tau\Omega_B^{-1})v ,
\]
where $\Omega_B$ is the period matrix of $B$ at $\sigma_0$ in the frames of Proposition~\ref{prop:15.29}.  In
these frames $\Omega_B^{-1}$ carries the de Rham components of the $s_i$, with coordinates $s_i$, to the $s_i$, so
$\tau\Omega_B^{-1}\in G(\C)$; in particular $\|h\|\asymp1$.  For an integral row $f$ on $L$ put
\[
  P_f(T)=f\bigl(\iota^{\otimes k}\rho_k(T)v\bigr),
\]
a homogeneous polynomial of degree $k$ in the entries of $T$ with rational coefficients, so that
$f(h)=P_f(\tau\Omega_B^{-1})$.

\subsection{The complex input}

\begin{lemma}\label{lem:16.1}
If $f(h)=0$, then $P_f$ vanishes on $G$.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~7.3]{MON} (\S\ref{sec:2.3}) to the first cohomology $U$ of the model of $B$ over $F$, a
compatibly presented system \cite[\S1, \S5.3 and \S8.1]{MON}.
By \cite[Theorem~1.1]{MT} at the prime $2$, the identity component of the Zariski closure of the $2$-adic Galois
image on $H_1$ is $G_{\Q_2}$; on $U_B=V_B^\vee$ it is the contragredient group, so the rational group of
\cite[Theorem~7.3]{MON} is $\{g^{-\mathsf T}:g\in G\}$ in the dual bases.  With the de Rham basis dual to the Lie
basis and the Betti basis dual to the homology basis, the matrix of $c_U^{-1}$ is the transpose
$\Omega_B^{\mathsf T}$, since both have the entries $\int_{\gamma_j}\omega_i$.  Put $Q(Y)=P_f(\adj Y)$.  As $P_f$ is
homogeneous of degree $k$, $0=f(h)=\tau^k\det(\Omega_B)^{-k}Q(\Omega_B)$, so the polynomial $Y'\mapsto Q(Y'^{\mathsf
T})$ vanishes at $c_U^{-1}$, hence on $\{(\Omega_Bg^{-1})^{\mathsf T}:g\in G(\C)\}$.  So $Q(\Omega_Bg)=0$ for every
$g\in G(\C)$, that is $P_f(g^{-1}\Omega_B^{-1})=0$.  As $\Omega_B^{-1}\in G(\C)$, $P_f$ vanishes on $G(\C)$, and so on
$G$.
\end{proof}

\begin{lemma}\label{lem:16.2}
The entries of $\Omega_B$, of $\Omega_B^{-1}$ and the number $\tau$ lie in the field $\mathcal K$ of
\S\ref{sec:2.5}.
\end{lemma}

\begin{proof}
If $g\ge2$, embed $B$ in a projective space over $k_0$ and let $Y$ be its intersection with $g-1$ general
hyperplanes defined over $k_0$; it is a smooth connected projective curve, and the homomorphism from its Jacobian
$J(Y)$ to $B$ induced by the inclusion is surjective \cite[III, Theorem~10.1 and its proof, pp.~116--117]{Mil08}.
A surjective homomorphism of abelian varieties is surjective on rational homology, and $H_1(Y(\C),\Z)\to
H_1(J(Y)(\C),\Z)$ is an isomorphism, so the image of $H_1(Y(\C),\Z)\to H_1(B(\C),\Z)$ has finite index.  If $g=1$
put $Y=B$.
Let $\omega$ be an element of the fixed de Rham basis of $H^1_\dR(B)$.  Its restriction to $Y$ is a class in
$H^1_\dR(Y)$; remove finitely many $k_0$-points from $Y$ to obtain a smooth affine curve $Y^\circ$ on which the
restrictions of the basis classes are represented by regular differentials, each a finite sum $f\,dg$ of regular
functions.  These differentials have zero residues at the removed points, since their classes come from
$H^1_\dR(Y)$.  For $\gamma\in H_1(B(\C),\Z)$ choose an integer $n\ge1$ and $\gamma'\in H_1(Y(\C),\Z)$ mapping to
$n\gamma$, and a lift $\gamma''$ to $H_1(Y^\circ(\C),\Z)$, represented by a loop based at a $k_0$-point; then
$n\int_\gamma\omega=\int_{\gamma''}\omega|_{Y^\circ}$, and different lifts change the integral by integrals around the
removed points, which vanish.  So every entry of $\Omega_B$ is a rational multiple of an integral of the required kind,
and lies in $\mathcal K$.  As in
Lemma~\ref{lem:2.3}, $\tau\in\mathcal K$, and as $\mathcal K$ is a field it contains the entries of
$\Omega_B^{-1}$.
\end{proof}

\begin{lemma}\label{lem:16.3}
If $P_f$ does not vanish on $G$, then $f(h)\ne0$ and
\begin{equation}\label{eq:16.1}
  |f(h)|\ge2^{-C(h_0+\log(2+\|f\|_\infty))},
\end{equation}
with $C$ depending only on $k$, $\mathcal J$ and the fixed data.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:16.1}, $f(h)\ne0$.  For the bound, we follow the proof of Lemma~\ref{lem:5.3}:
write $v=D_v^{-1}\sum_\mu v'_\mu e_\mu$ in a basis $e_\mu$ of $\mathcal J$, with integers $D_v$, $v'_\mu$ of
logarithmic size $O(h_0)$; the numbers $c_{i\mu}=(\iota^{\otimes k}\rho_k(\tau\Omega_B^{-1})e_\mu)_i$ are products of $k$
entries of $\tau\Omega_B^{-1}$, which lie in $\mathcal K$ by Lemma~\ref{lem:16.2}; expanding them in a fixed
$\Q$-basis $\omega_1,\dots,\omega_r$ of their $\Q$-span writes $c_{i\mu}=\sum_s\gamma_{i\mu s}\omega_s$ with fixed rationals
$\gamma_{i\mu s}$ of common denominator $D_\gamma$, and so $f(h)=(D_vD_\gamma)^{-1}\sum_s\omega_sb_s$ with an integral
vector $b\ne0$ of norm at most $\|f\|_\infty2^{O(h_0)}$, and Lemma~\ref{lem:2.2} gives the bound.  The form
$\sum_s\omega_sb_s$ depends only on $k$ and $\mathcal J$, not on $v$.
\end{proof}

\subsection{The stabilization}

For $\Xi\ge2$ let $W(\Xi)\subseteq\mathcal J$ be the set of $Y\in\mathcal J$ with
\[
  f\bigl(\iota^{\otimes k}\rho_k(T)Y\bigr)=0\quad\text{for all }T\in G
\]
for every integral row $f$ with $\|f\|_\infty\le\Xi$ and $P_f|_G=0$.  It is a rational subspace containing $v$ and
decreasing in $\Xi$.  It is stable under $\rho_k(G)$: if $Y\in W(\Xi)\otimes k_0$ and $T'\in G(k_0)$, then
$f(\iota^{\otimes k}\rho_k(T)\rho_k(T')Y)=f(\iota^{\otimes k}\rho_k(TT')Y)=0$ for $T\in G$.

\emph{Heights.}  Write $\rho_k(T)=\sum_\mu T^\mu\rho_\mu$ over the monomials of degree $k$ in the entries of $T$, with
fixed integral matrices $\rho_\mu$; choose monomials $T^{\mu_1},\dots,T^{\mu_{n'}}$ whose restrictions to $G$ form a basis
of the span of the restrictions of all of them, and write $T^\mu|_G=\sum_\nu c_{\mu\nu}T^{\mu_\nu}|_G$ with fixed rationals
$c_{\mu\nu}$, which exist because $G$ is defined over $\Q$.  For a basis $Y=\sum_sy_se_s$ of $\mathcal J$ the condition
attached to $f$ is the system $\sum_s y_s\sum_\mu c_{\mu\nu}f(\iota^{\otimes k}\rho_\mu e_s)=0$, one equation for each
$\nu$, with coefficients of size $O(\|f\|_\infty)$ after clearing fixed denominators.  So $W(\Xi)$ is the kernel of an
integral matrix with entries $O(\Xi)$, and by Lemma~\ref{lem:5.4}(a) and~(e) (the lemma is stated for the fixed
number fields of its section; its proof uses only that the field is a fixed number field, and we apply it to the fixed
fields of this part) its saturated lattice has a basis with
entries at most $(C\Xi)^C$.  Only the size of the rows enters, not $v$.  The spaces built from $W(\Xi)$ below by kernels
and images of fixed algebraic maps, fixed tensor operations, finite sums, intersections, coefficient spans of fixed
polynomial maps, conjugation by the fixed automorphisms and descent to $\Q$ keep bounds of the form $(C\Xi)^C$, by
Lemma~\ref{lem:5.4}(b)--(f); and the reductions of their saturated lattices modulo a prime $\ell>(C\Xi)^C$ of residue
degree one are described by Lemma~\ref{lem:5.4}(g).  We write $\Xi^{O(1)}$ for such bounds, with constants depending
only on $k$, $\mathcal J$ and the fixed data.

Put $\alpha_0=1/(100bk)$, $\eta=\alpha_0/20$ and $\delta=1/(100b)$, the exponents of \S\ref{sec:3.2}.
Choose an integer $L_0$ so large that every bound $\Xi^{O(1)}$ of this section and of \S\ref{sec:19} is
$o(\Xi^{\delta L_0})$.  Let $\Xi_0\ge h_0^{2/\eta}$ and $\Xi_{j+1}=\Xi_j^{L_0}$.  Since
$\dim\mathcal J\le\dim\mathcal E^{\otimes k}=(4g^2)^k\le b$ and every $W(\Xi_j)$ contains $v\ne0$, the chain
$W(\Xi_0)\supseteq\dots\supseteq W(\Xi_b)$ cannot drop in dimension $b$ times; so there is $0\le j<b$ with
\[
  W(\Xi_j)=W(\Xi_{j+1})=:W .
\]
By Lemma~\ref{lem:5.5} choose a prime $\ell\in(\Xi_{j+1}/2,\Xi_{j+1}]$ that splits completely in the Galois closure
of the compositum of $F$, $F'$ and the fixed fields of \S\ref{sec:18}.  If $\Xi_0$ is large, $\ell$ avoids $2$, $p$,
the set $\Sigma$ of Lemma~\ref{lem:15.31}, the primes of Lemma~\ref{lem:15.32}(i), the prime divisors of the degrees of the
$\phi_j$ and of the fixed denominators, and the finitely many primes at which a fixed identity of
\S\S\ref{sec:15}--\ref{sec:19} fails after reduction; and the moving pivot norms, at most $\Xi_j^{O(1)}$, are
less than $\ell$.  Put
\[
  w=\dim W,\qquad m=\ell^w,\qquad N=m^k .
\]
Then $1\le w\le b$ and $h_0\le\ell^\eta$.  Let $W_\ell$ be the reduction modulo $\ell$ of the saturated lattice of
$\iota^{\otimes k}W$ in $L/\ell L$, of dimension $w$ by Lemma~\ref{lem:5.4}(g), and let $S$ be the preimage in
$L/NL$ of a complement $S_\ell$ of $W_\ell$ in $L/\ell L$; it has index $m$.  The complement is fixed in
\S\ref{sec:19.4}.

\begin{lemma}\label{lem:16.4}
Hypothesis~\textup{(i)} of Theorem~\textup{\ref{thm:3.1}} holds for $u$, $h$ and $S$, for every choice of the
complement $S_\ell$, with implied constants depending only on $k$, $\mathcal J$ and the fixed data.
\end{lemma}

\begin{proof}
The tensor $u$ is rational, of complex norm $O(1)$, with numerators and a common denominator of logarithmic size
$O(h_0)$, and at every receiving place $|u|_v=|u|_p\le2^{O(h_0)}$.  Let $f\ne f'$ in $[0,N)^b$ give the same character on
$S$.  Since $S\supseteq\ell L/NL$, $f-f'=(N/\ell)\,g'$ with $g'$ integral, $0<\|g'\|_\infty<\ell$, and $g'$ vanishing on
$S_\ell$.  If $P_{g'}|_G=0$, then, as $\|g'\|_\infty<\ell\le\Xi_{j+1}$ and $W(\Xi_{j+1})=W$, the row $g'$ kills
$\iota^{\otimes k}\rho_k(T)Y$ for $Y\in W$ and $T\in G$, in particular, at $T=1$, the space $\iota^{\otimes k}W$, hence its
saturated lattice and $W_\ell$.  Then $g'$ kills $S_\ell+W_\ell=L/\ell L$, so $\ell\mid g'$, which is impossible.  So
$P_{g'}|_G\ne0$, and Lemma~\ref{lem:16.3} gives $|f(h)-f'(h)|=(N/\ell)|g'(h)|\ge2^{-O(h_0+\log m)}$.  The nodes
$f(h)$ are bounded by $m^{O(1)}$ because $\|h\|\asymp1$.  The rest is the proof of Lemma~\ref{lem:5.6}: finite Fourier
transformation on $S$ separates the characters of $S$, each with exactly $m$ lifts, at a cost of $O(\log m)$ bits, and
within one character the columns~\eqref{eq:3.1} are the transposed Vandermonde matrix of $m$ nodes separated by
$2^{-O(h_0+\log m)}$ and bounded by $m^{O(1)}$, times the diagonal of the $1/j!$; Lagrange interpolation bounds its
inverse by $2^{O(m(h_0+\log m))}$.
\end{proof}

\section{Enlarging the variety, and the weights}
\label{sec:17}

Let $A$ be as in Theorem~\ref{thm:13.2}, with reduction $C_A$.  All the choices of this section are made
before the levels.

\subsection{Complex multiplication lifts}
\label{sec:17.1}

For each simple factor of $C_A$ up to isogeny choose an abelian variety over $k_0$ with complex multiplication
whose reduction at $v_p$ contains that factor up to isogeny.  It exists by the theorem of Honda in the form
\cite[Th\'eor\`eme~2, p.~102]{Tat71}: a simple abelian variety over a finite field becomes, over a finite extension of
that field, isogenous to the reduction of an abelian variety of characteristic zero with complex multiplication.  By
its proof \cite[Lemmes~3 and~4 and the proof of Lemme~3, pp.~101--105]{Tat71}, the latter may be taken to be the
generic fibre of an abelian scheme over the ring of integers of a number field contained in $\overline\Q_p$, reduced at
the place given by that inclusion; through $k_0\hookrightarrow\Cp$ it is an abelian variety over $k_0$ with good
reduction at $v_p$.  A simple factor of $C_A$ is defined over a finite field, over which it is simple.
Abelian varieties with complex multiplication have potentially good reduction everywhere
\cite[\S5, Theorem~6(a)]{ST68}.  Let $\mathsf F\subset k_0$ be a finite Galois CM field containing the
normal closures of the CM fields of the simple factors of these varieties.  For a subfield $K\subseteq\mathsf F$ and
a CM type $\Phi_K$ of $K$, an abelian variety with complex multiplication by $\mathsf F$ of the induced type
$\{\varphi\colon\varphi|_K\in\Phi_K\}$ is isogenous to the $[\mathsf F:K]$-th power of one of type $(K,\Phi_K)$: its
rational homology is a free $\mathsf F$-module of rank one, hence a free $K$-module of rank $[\mathsf F:K]$, and in a
$K$-basis its Hodge structure is the $[\mathsf F:K]$-th power of the rank-one $K$-module with the type $\Phi_K$; abelian
varieties up to isogeny are determined by their rational Hodge structures \cite[I, Theorem~2.9]{Mil08}.  For every CM
type $\Phi$ of $\mathsf F$ choose an abelian variety $X_\Phi$ over $k_0$ with complex multiplication by $\mathsf F$ of
type $\Phi$ \cite[Examples~2.11 and~3.4, Propositions~3.12 and~7.9, pp.~26--30 and~54]{MilCM}, and put
\[
  R=\prod_\Phi X_\Phi ,
\]
the product over all CM types of $\mathsf F$, without a simplicity requirement.  By the preceding sentences each chosen
simple factor of each chosen lift is, up to isogeny, a factor of some $X_\Phi$, hence of $R$, so every simple factor
of $C_A$ is, up to isogeny, a factor of the
reduction of $R$.

\subsection{A principal polarization and two copies}
\label{sec:17.2}

Since $k_0$ is algebraically closed, $A\times R$ is isogenous to an abelian variety $D_0$ over $k_0$ with a principal
polarization \cite[Corollary~(11.26) and Proposition~(11.25), pp.~169--170]{EGM}; the pairing there is alternating
\cite[(8.5), p.~114, and Proposition~(11.20), p.~166]{EGM}
\textup{(}compare \cite[I, Corollary~13.10, p.~60]{Mil08}\textup{)}.
It has potentially good reduction, being isogenous to $A\times R$ \cite[\S1, Corollary~2]{ST68}.  Put
\[
  B=D_0\times D_0
\]
with the product principal polarization, and fix a rational isogeny between $D_0$ and $A\times R$ and its rational
inverse.  After a finite extension of the field of definition, all these varieties and maps have models with good
reduction at the place below $v_p$, the polarizations extend, and the reductions of the fixed rational isogenies are
mutually inverse in the isogeny category, by the N\'eron mapping property.  Rationally, the generic and the special data
of $B$ are those of two copies of $A\times R$; the isogenies are used on fixed objects only, and no denominator at $p$
is reduced.  We apply \S\S\ref{sec:14}--\ref{sec:16} to this $B$.

Let $P_1,P_2$ be the projections of $B$ onto its two factors and, for $i\ne j$, $P_{ij}$ the endomorphism of $B$ that
maps the $j$-th factor to the $i$-th by the identity of $D_0$ and kills the $i$-th factor.  They are Hodge
endomorphisms; so they commute with $G=G_B$, their reductions commute with $H=H_B$, and they have the same matrices in
the three frames of Proposition~\ref{prop:15.29}.  For the product polarization $P_i^\dagger=P_i$ and
$P_{ij}^\dagger=P_{ji}$; this holds even if the principal polarization of $D_0$ does not respect the decomposition of
$D_0$ up to isogeny.  Moreover $P_{ij}P_{ji}=P_i$ and $P_{ij}P_{ij}=0$.  The rational splitting $V=V_A^{\oplus2}\oplus
V_R^{\oplus2}$ given by the fixed isogenies is defined by Hodge endomorphisms, so it is stable under $G$, and the
factors $X_\Phi$ of $R$ are cut out by Hodge idempotents.

\subsection{The weights}
\label{sec:17.3}

Let $\Gamma=\Gal(\mathsf F/\Q)$, let $c\in\Gamma$ be complex conjugation, which is central because $\mathsf F$ is a Galois
CM field, and identify the embeddings of $\mathsf F$ into $k_0$ with $\Gamma$ through the fixed inclusion
$\mathsf F\subset k_0$.  Let $D=\{h\in\Gamma:|h(y)|_p=|y|_p\text{ for all }y\in\mathsf F\}$ be the decomposition group of
the place of $\mathsf F$ below $v_p$, and $m_0=|D|$.

\emph{Lines.}  For a CM type $\Phi$, the rational homology of $X_\Phi$ is a free $\mathsf F$-module of rank one, so
$V(X_\Phi)\otimes k_0=\bigoplus_{s\in\Gamma}L_{\Phi,s}$, where $\mathsf F$ acts on the line $L_{\Phi,s}$ through $s$.  The
lines are the same in the three frames, since the action of $\mathsf F$ is by Hodge endomorphisms.  Every element of $G$
commutes with the action of $\mathsf F$ and with the projections onto the factors $X_\Phi$ of each copy of $R$, so it acts
on each $L_{\Phi,s}$ by a scalar, which we write $L_{\Phi,s}(M)$ for $M\in G$, the same on both copies; on $V_R$ the group
$G$ acts through the Mumford--Tate torus $T_R$ of $R$, which is diagonal in these lines.

\emph{Hodge functions.}  The torus $T_R$ is the smallest subtorus defined over $\Q$ that contains the image of the
Hodge cocharacter $\mu$, so it is generated by the conjugates $t\mu$, $t\in\Gamma$ \cite[I, Example~3.7,
pp.~46--47]{DMOS82}, through the projection to $\GL(V_R)$ described in \S\ref{sec:13.2},
\cite[Definition~4.4 and Corollary~4.7, p.~36]{MilCM}.
Hence a character of $T_R$ is determined by the function $t\mapsto\langle\chi,t\mu\rangle$ on $\Gamma$, and the map from
characters to $\Z^\Gamma$ so defined is an injective homomorphism.  With the convention that $\mu(z)$ acts by $z$ on the
lines $L_{\Phi,s}$ with $s\in\Phi$ and trivially on the others, the character of $L_{\Phi,s}$ is sent to the
\emph{Hodge function} $t\mapsto1_\Phi(t^{-1}s)$, the indicator function of $s\Phi^{-1}$, which is again a CM type since
$c$ is central; the other convention replaces every Hodge function by its complement, and nothing below depends on the
choice.  Taking $s=1$ and $\Phi=\Psi^{-1}$ shows that every CM type $\Psi$ is the Hodge function of a line.  So the
character of a line depends only on its Hodge function, and two products of lines of the same length have the same
character of $T_R$ exactly when the sums of their Hodge functions agree.

\emph{Profiles.}  For a CM type $\Phi$ the Frobenius endomorphism of the reduction of $X_\Phi$ commutes with the action of
$\mathsf F$; the centralizer of that action is $\mathsf F$, because the $\ell$-adic Tate module has rank one over
$\mathsf F\otimes\Q_\ell$ and $\mathsf F$ already has dimension $[\mathsf F:\Q]$; so the Frobenius is an element
$\pi_\Phi\in\mathsf F$, and $\pi$ acts on $L_{\Phi,s}$ by $s(\pi_\Phi)$.  By the theorem of Shimura and Taniyama in the
form \cite[\S4, Lemme~5, pp.~103--104]{Tat71}, which is stated for an abelian scheme of type $(L,\Phi)$, that is, with
complex multiplication by $L$ defined over the base, over the ring of integers of an arbitrary finite extension of $\Qp$,
with no hypothesis on ramification, and which we apply to a model of $X_\Phi$ with good reduction over the integers of
such an extension on which the action of $\mathsf F$ is defined, and which gives
$w(\pi_\Phi)/w(q)=|\Phi\cap H_w|/|H_w|$ for every place $w$ of $\mathsf F$ above $p$, where $H_w$ is the set of embeddings
of $\mathsf F$ into $\overline\Q_p$ that induce $w$, we have, for every embedding $s$,
\[
  \frac{v(s(\pi_\Phi))}{v(q)}=\frac{|\Phi\cap Ds|}{m_0},
\]
where $v$ is the valuation of $v_p$ and $q$ the order of the residue field over which $\pi_\Phi$ is the Frobenius, since
the embeddings $s'$ inducing the same place as $s$ are those in $Ds$.  This counts the embeddings inducing a place,
so it includes ramification.  The \emph{profile} of the line $L_{\Phi,s}$ is the function $\Gamma\to\Q$,
$t\mapsto v(ts(\pi_\Phi))/v(q)$, where $v$ is the valuation of $v_p$; it is constant on the cosets $Dt$.  In terms of the
Hodge function $1_\Psi$, $\Psi=s\Phi^{-1}$, the profile is $t\mapsto|\Psi\cap t^{-1}D|/m_0$, the average of $1_\Psi$ over the
left coset $t^{-1}D$.

\begin{lemma}\label{lem:17.1}
Two lines $L_{\Phi,s}$ and $L_{\Phi',s'}$ have the same character of $H$ if and only if they have the same profile.
Every character of $H$ on $V$ occurs on lines of each copy of $V_R$.
\end{lemma}

\begin{proof}
Let $\pi_1$ be a power $\pi^n$ that lies in $H$ and generates a Zariski-dense subgroup.  Two characters of $H$ agree if
and only if they agree at $\pi_1$, so the lines have the same character if and only if $\beta=s(\pi_\Phi)$ and
$\beta'=s'(\pi_{\Phi'})$ satisfy $(\beta/\beta')^n=1$, that is, $\beta/\beta'$ is a root of unity.  Both are Weil numbers for
the same power of $p$: at every complex embedding they have the same absolute value, and they are units at every finite
place prime to $p$.  An algebraic number of absolute value one at every place has Mahler measure one, so it is a root of
unity, by Kronecker's theorem \cite[\S1, p.~322, and~(4)]{Smy08}; so the quotient, which lies in $\mathsf F$, is a root of
unity if and only if it has absolute value one at every place of $\mathsf F$ above $p$, that is, if and only if
$v(t\beta)=v(t\beta')$ for every $t\in\Gamma$, which is equality of the profiles.

For the second assertion, the characters of $H$ on $V$ are those on the reductions of $A$ and of $R$; every
simple factor of $C_A$ is a factor of the reduction of $R$ up to isogeny (\S\ref{sec:17.1}), and an isogeny
preserves Frobenius eigenvalues.
\end{proof}

\emph{Labels.}  If $c\in D$, every left coset $tD$ is stable under $c$, a CM type contains exactly one element of each
pair $\{y,cy\}$, so every profile is the constant $1/2$, and $H$ acts on $V$ by scalars.  If $c\notin D$, then $ctD\ne tD$
for every $t$, so the left cosets are paired by $c$.  Choose one coset from each pair, $O_1,\dots,O_{q_0}$, and write
$O_j=\{t_jh_0,\dots,t_jh_{m_0-1}\}$ with $D=\{h_0=1,h_1,\dots,h_{m_0-1}\}$; the index $i$ is the \emph{position}.  A CM type
$\Psi$ is determined by the subsets $I_j=\{i:t_jh_i\in\Psi\}$, and every tuple of subsets occurs.  Its profile is encoded by
the counts $p_j=|I_j|$, $0\le p_j\le m_0$, and every vector of counts occurs; we call a count \emph{extreme} if it is $0$ or
$m_0$.  Let $t_*$ be the character of $T_R$ of a line with Hodge function $1_{\Psi_\emptyset}$, $\Psi_\emptyset=c\bigcup_jO_j$,
and $r_{ji}$ the quotient of the character of a line with Hodge function $1_{\Psi_{\{(j,i)\}}}$, the single flip at position
$i$ of $O_j$, by $t_*$.  Since $1_{\Psi_I}=1_{\Psi_\emptyset}+\sum_j\sum_{i\in I_j}(1_{t_jh_i}-1_{ct_jh_i})$, the character of
a line with subset choices $I=(I_j)_j$ is
\begin{equation}\label{eq:17.1}
  t(I)=t_*\prod_j\prod_{i\in I_j}r_{ji},
\end{equation}
an identity of characters of $T_R$.  The characters $r_{ji}$ are regular characters of the torus.  Below we use only
identities that remain true if these characters satisfy additional relations.

\begin{remark}\label{rem:17.2}
Different choices of the lifts, of $\mathsf F$ or of $D_0$ change $B$, but not $G_A$ and $H_C$, which are intrinsic to $A$;
the proof in \S\ref{sec:20} projects from $B$ to $A$.  For example, for the curve of
Remark~\ref{rem:13.3}(6) at $p=3$, the reduction $y^2=x^3-x$ lifts both to curves with complex multiplication by
$\Q(\sqrt{-3})$ and to curves with complex multiplication by $\Q(i)$; $3$ does not split in either field, so $c\in D$ and in
both cases $H$ is the group of homotheties.
\end{remark}

\section{Removing the unwanted scalars on the special eigenspaces}
\label{sec:18}

We keep the notation of \S\S\ref{sec:15}--\ref{sec:17} for the variety $B=D_0\times D_0$: $V=k_0^{2g}$
with the frames of Proposition~\ref{prop:15.29}, $\mathcal E=\End(V)$, $G=G_B$, $H=H_B$, the weight spaces $V_\chi$ of
$H$ with projections $1_\chi$, and the Rosati involution $\dagger$ for the product polarization.  Every $V_\chi$ has
dimension at least two, because $B$ has two copies of $D_0$.  For $M\in\mathcal E$ write $M_{\chi\chi}=1_\chi M1_\chi\in\End(V_\chi)$.
All the linear operations of this section are fixed before the levels; their coefficients are algebraic, because they
solve linear equations over $k_0$, and after clearing the finitely many fixed denominators every identity below holds
modulo every sufficiently large prime that splits completely in the fixed fields.

\subsection{The unitary group and the arrows}
\label{sec:18.1}

Let $U=\{a\in\mathcal S^\times:a^\dagger a=1\}$, an algebraic group over $\Q$.  The polarization pairs $V_\chi$ with
$V_{\chi^*}$ perfectly, where $\chi^*=\varpi\chi^{-1}$ and $\varpi$ is the character by which $H$ multiplies the
polarization form, and $\dagger$ is the adjoint for this pairing; it maps $\End(V_\chi)$ to $\End(V_{\chi^*})$.  By
Proposition~\ref{prop:15.29}(d), $\mathcal S\otimes k_0=\bigoplus_\chi\End(V_\chi)$, so
\[
  U_{k_0}=\prod_{\{\chi,\chi^*\},\ \chi\ne\chi^*}\GL(V_\chi)\times\mathrm{Sp}(V_{\chi_0}),
\]
where $\GL(V_\chi)$ acts on $V_\chi$ by $g$ and on $V_{\chi^*}$ by $(g^\dagger)^{-1}$, and the last factor is present if
there is a self-paired weight $\chi_0=\chi_0^*$.  There is at most one, since $\chi_0^2=\varpi$ determines $\chi_0$ in the
torsion-free group $X^*(H)$.  In particular $U$ is connected and reductive.

\begin{lemma}\label{lem:18.1}
There are finitely many $a_1=1,a_2,\dots,a_{n_0}\in\End(C)$, each with $a_j^\dagger a_j=c_j^2$ for an integer $c_j\ge1$
prime to $p$, such that the operators $M\mapsto a_j^{-1}Ma_j$ of $\mathcal E$ span the same space as the operators
$M\mapsto u^{-1}Mu$, $u\in U(k_0)$.
\end{lemma}

\begin{proof}
Let $Y\in p\End(C)$ with $Y^\dagger=-Y$.  The elements $1\pm Y$ are invertible on the $p$-divisible group of $C$, with the
convergent inverses $\sum_n(\mp Y)^n$.  So they are isogenies: a kernel of positive dimension would contain the
$p$-divisible group of a nonzero abelian subvariety on which $1\pm Y$ vanishes.  Their degrees are prime to $p$, since a
nontrivial $p$-primary part of the kernel would contradict the invertibility.  Put $u=(1-Y)(1+Y)^{-1}\in\mathcal S$; as $1\pm
Y$ commute and $(1\pm Y)^\dagger=1\mp Y$, $u^\dagger u=1$.  With $c=\deg(1+Y)$, the element $c(1+Y)^{-1}$ lies in $\End(C)$,
so $a=cu$ is an isogeny with $a^\dagger a=c^2$, and conjugation by $a$ is conjugation by $u$.  The Cayley transform
$Y\mapsto(1-Y)(1+Y)^{-1}$ is a birational isomorphism from the space of skew-adjoint elements of $\mathcal S\otimes k_0$, the
Lie algebra of $U$, onto the connected group $U_{k_0}$, with inverse $u\mapsto(1-u)(1+u)^{-1}$ where $1+u$ is invertible.  The
lattice of skew-adjoint elements of $p\End(C)$ spans the rational skew-adjoint space, so it is Zariski dense in its
$k_0$-span, and its image is Zariski dense in $U_{k_0}$.  A linear form on $\End(\mathcal E)$ that vanishes on the operators
attached to this image vanishes on those attached to all of $U(k_0)$, since $u\mapsto(M\mapsto u^{-1}Mu)$ is a morphism.  As
$\End(\mathcal E)$ is finite-dimensional, finitely many such $a$, together with $a_1=1$, span.
\end{proof}

These are the isogenies of \S\ref{sec:14.2}.  The span of the operators $M\mapsto u^{-1}Mu$, $u\in U(k_0)$, is the image
of the group algebra of $U(k_0)$ acting on $\mathcal E$ through $u\mapsto(M\mapsto uMu^{-1})$, since $u\mapsto u^{-1}$ is a
bijection.  As $U$ is connected and reductive over a field of characteristic zero, $\mathcal E$ is a semisimple
$U$-module \cite[II, Proposition~2.23, p.~141]{DMOS82}.  Let $\mathfrak A\subset\End_{k_0}(\mathcal E)$ be the image of
the group algebra.  The $\mathfrak A$-submodules of $\mathcal E$ are its $U$-submodules, so $\mathcal E$ is a faithful
semisimple $\mathfrak A$-module; the radical of $\mathfrak A$ kills every simple module, hence $\mathcal E$, so $\mathfrak A$
is semisimple, and as $k_0$ is algebraically closed it is a product of matrix algebras $\End(\pi)$, one for each
isomorphism class of simple $\mathfrak A$-modules, every one of which occurs in $\mathcal E$ because $\mathcal E$ is
faithful.  The simple $\mathfrak A$-submodules of $\mathcal E$ are its irreducible $U$-constituents, so this image is
\begin{equation}\label{eq:18.1}
  \bigoplus_{\pi}\End(\pi)\otimes1_{\mathrm{Mult}(\pi)}
\end{equation}
over the isomorphism classes $\pi$ of irreducible constituents of $\mathcal E$: it acts on each constituent by an arbitrary
operator, and identically on isomorphic constituents.

\subsection{The constituents}

\begin{lemma}\label{lem:18.2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every weight $\chi$, the traceless endomorphisms $\End^0(V_\chi)$ form an irreducible $\GL(V_\chi)$-module under
  conjugation.
\item If $\chi\ne\chi^*$, the map $T\mapsto T^\dagger$ is an isomorphism of $U$-modules from $\End^0(V_\chi)$ to
  $\End^0(V_{\chi^*})$, and no other constituent of $\mathcal E$ is isomorphic to $\End^0(V_\chi)$.
\item If $\chi_0$ is self-paired, $\End(V_{\chi_0})=k_0\cdot1\oplus\mathfrak s\oplus\mathfrak p$ with $\mathfrak
  s=\{T:T^\dagger=-T\}$ and $\mathfrak p=\{T:T^\dagger=T,\ \tr T=0\}$; the nonzero ones among $\mathfrak s$, $\mathfrak p$ are
  irreducible and inequivalent $\mathrm{Sp}(V_{\chi_0})$-modules, and $\mathfrak p=0$ if $\dim V_{\chi_0}=2$.
\item No constituent of $\mathcal E$ other than $\mathfrak s$ \textup{(}respectively $\mathfrak p$\textup{)} is isomorphic to
  $\mathfrak s$ \textup{(}respectively $\mathfrak p$\textup{)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $W'\ne0$ be a stable subspace, and use a basis of $V_\chi$, of dimension $n\ge2$, with matrix units $E_{ij}$.  It is
stable under the diagonal torus, so it contains some $E_{ij}$, $i\ne j$, or a nonzero traceless diagonal matrix
$D'=\sum c_iE_{ii}$.  In the second case $c_i\ne c_j$ for some $i,j$, and $(1+tE_{ij})D'(1+tE_{ij})^{-1}=D'+t(c_j-c_i)E_{ij}$, so
$E_{ij}\in W'$.  From one $E_{ij}$, conjugation by permutation matrices gives every $E_{kl}$, $k\ne l$, and
$(1+tE_{ji})E_{ij}(1+tE_{ji})^{-1}=E_{ij}+t(E_{jj}-E_{ii})-t^2E_{ji}$, so, taking the coefficient of $t$ by varying $t$,
$E_{jj}-E_{ii}\in W'$; these span $\End^0(V_\chi)$.

(b) An element $u\in U$ acts on $\End(V_\chi)$ by $T\mapsto u_\chi^{-1}Tu_\chi$ and on $\End(V_{\chi^*})$ by $T'\mapsto
u_\chi^\dagger T'(u_\chi^\dagger)^{-1}$, and $(u_\chi^{-1}Tu_\chi)^\dagger=u_\chi^\dagger T^\dagger(u_\chi^\dagger)^{-1}$; so
$\dagger$ is an isomorphism.  The centre of the factor $\GL(V_{\chi_1})$ of a pair $\{\chi_1,\chi_1^*\}$ acts on $V_{\chi_1}$ by
$t$, on $V_{\chi_1^*}$ by $t^{-1}$ and trivially on the other weight spaces; so it acts on $\Hom(V_{\chi'},V_{\chi''})$ by a
power of $t$ which is nonzero when $\chi'\ne\chi''$ and one of them lies in that pair, and it acts trivially on
$\End^0(V_\chi)$.  Hence an off-diagonal block $\Hom(V_{\chi'},V_{\chi''})$, $\chi'\ne\chi''$, has a nontrivial central
character unless both weights equal $\chi_0$, which they do not; so it contains no constituent isomorphic to
$\End^0(V_\chi)$.  A diagonal block $\End(V_{\chi'})$ with $\chi'\notin\{\chi,\chi^*\}$ is acted on through a factor of $U$ other
than $\GL(V_\chi)$, which acts trivially on it, while $\GL(V_\chi)$ acts nontrivially on $\End^0(V_\chi)$, by (a).

(c) The decomposition holds because $\dagger$ is an involution and $1$ is self-adjoint.  Through the symplectic form
$\psi_0$ of $V_{\chi_0}$, $\End(V_{\chi_0})\cong V_{\chi_0}\otimes V_{\chi_0}=\Sym^2V_{\chi_0}\oplus\Lambda^2V_{\chi_0}$, with
$\mathfrak s$ corresponding to $\Sym^2$ and $\mathfrak p$ to the primitive part $\Lambda^2_0$ of $\Lambda^2$, the kernel of the
contraction with $\psi_0$.  Use a symplectic basis $e_1,\dots,e_n,f_1,\dots,f_n$ and the diagonal torus.  In $\Lambda^2_0$ the
nonzero weights $\pm\varepsilon_i\pm\varepsilon_j$, $i<j$, are one-dimensional and are permuted transitively, up to sign, by
permutations of the pairs $(e_i,f_i)$ and by the exchanges $e_i\mapsto f_i$, $f_i\mapsto-e_i$, which lie in
$\mathrm{Sp}$; the zero weight space consists of the $\sum_ic_ie_i\wedge f_i$ with $\sum_ic_i=0$.  The symplectic map
$e_i\mapsto e_i+te_j$, $f_j\mapsto f_j-tf_i$ (other basis vectors fixed) sends $\sum c_ke_k\wedge f_k$ to itself plus
$t(c_i-c_j)e_j\wedge f_i$, and sends $e_i\wedge f_j$ to $e_i\wedge f_j+t(e_j\wedge f_j-e_i\wedge f_i)-t^2e_j\wedge f_i$.  So a
nonzero stable subspace of $\Lambda^2_0$ contains a nonzero weight vector, hence all nonzero weight vectors, hence the zero
weight space: $\Lambda^2_0$ is irreducible, and it is zero if $n=1$.  In $\Sym^2$ the weight vectors are $e_ie_j,e_if_j,f_if_j$
and the squares $e_i^2,f_i^2$, and the zero weight space is spanned by the $e_if_i$.  The symplectic map $f_i\mapsto
f_i+te_i$ sends $e_if_i$ to $e_if_i+te_i^2$; the map above sends $e_ie_j$ to $e_ie_j+te_j^2$; and from $e_i^2$ the maps
$e_i\mapsto e_i+tf_i$ and $e_i\mapsto e_i+te_j$, $f_j\mapsto f_j-tf_i$, with exchanges and permutations and extraction of
coefficients in $t$, give every weight vector.  So $\Sym^2$ is irreducible.  It has the weight $2\varepsilon_1$, which
$\Lambda^2_0$ does not; so they are inequivalent.

(d) As in (b), an off-diagonal block has a nontrivial central character of a factor $\GL(V_{\chi_1})$ unless both weights
are $\chi_0$, while those central characters are trivial on $\mathfrak s$ and $\mathfrak p$; and $\mathrm{Sp}(V_{\chi_0})$ acts
trivially on $\End(V_{\chi'})$ for $\chi'\ne\chi_0$ and nontrivially on $\mathfrak s$ and on $\mathfrak p\ne0$.
\end{proof}

\subsection{The trivial projection and one value per profile}
\label{sec:18.3}

\begin{lemma}\label{lem:18.3}
There are $\theta^0_1,\dots,\theta^0_{n_0}\in k_0$ with
\[
  \sum_j\theta^0_j\,a_j^{-1}Ma_j=\sum_\chi\frac{\tr M_{\chi\chi}}{\dim V_\chi}\,1_\chi\qquad(M\in\mathcal E).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:18.2}(b)--(d) and its proof, the $V_\chi$ are pairwise inequivalent irreducible $U$-modules: in a pair
they are distinguished by the central character, and different pairs, or the self-paired weight, by the factor of $U$ that
acts nontrivially.  So by Schur's lemma the commutant of $U$ in $\mathcal E$, which is the trivial isotypic part, is
$\bigoplus_\chi k_0\,1_\chi$.  The isotypic projection onto it lies in \eqref{eq:18.1}, hence, by
Lemma~\ref{lem:18.1}, in the span of the operators $M\mapsto a_j^{-1}Ma_j$.  The map $M\mapsto\sum_\chi(\tr
M_{\chi\chi}/\dim V_\chi)1_\chi$ commutes with $U$, which preserves each $V_\chi$, is the identity on $\bigoplus_\chi k_01_\chi$,
and its kernel contains no nonzero $U$-invariant; so it is that projection.
\end{proof}

For each weight $\chi$ choose an \emph{auxiliary line} $\xi_\chi$: a line $L_{\Phi,s}$ in the first copy of $V_R$ whose
character of $H$ is $\chi$, which exists by Lemma~\ref{lem:17.1}.  Fix a basis vector of it, again written $\xi_\chi$,
and let $\xi_\chi^*$ be the linear form on $V$ that vanishes on the rational $G$-stable summand $V_A^{\oplus2}$ and on all the
other lines of $V_R^{\oplus2}$, with $\xi_\chi^*(\xi_\chi)=1$.  For $M\in G$ let $L_\chi(M)$ be the scalar by which $M$ acts on
$\xi_\chi$.  Then $\xi_\chi^*\circ M=L_\chi(M)\xi_\chi^*$ for $M\in G$, because $M$ preserves the summand and the lines and acts on
$\xi_\chi$ by $L_\chi(M)$; and $\xi_\chi^*\circ1_\chi=\xi_\chi^*$, because $\xi_\chi\in V_\chi$.

For $C_*,M\in G$ and $X\in\mathcal E$ put
\begin{equation}\label{eq:18.2}
  \mathcal L_{C_*,M}(X)=\bigl(C_*a_j^{-1}Ma_jX\bigr)_{1\le j\le n_0}\in\textstyle\bigoplus_j\mathcal E .
\end{equation}
An \emph{allowed operation} is a linear map $\bigoplus_j\mathcal E\to\mathcal E$ of the form $(Y_j)_j\mapsto
\sum_tQ_t\sum_j\theta_{tj}Y_j$ with $\theta_{tj}\in k_0$ and $Q_t$ in the span of the copy maps $P_i,P_{ij}$; since the copy
maps commute with $G$, it maps $\mathcal L_{C_*,M}(X)$ to $C_*\sum_tQ_t\Theta_t(M)X$ with $\Theta_t(M)=\sum_j\theta_{tj}a_j^{-1}Ma_j$.
No element depending on $C_*$ is used.

\begin{lemma}\label{lem:18.4}
For every weight $\chi$ and every linear form $f$ on $\End(V_\chi)$ with $f(1_\chi)=0$ there is an allowed operation
$\mathfrak L_{\chi,f}$ with
\begin{equation}\label{eq:18.3}
  \mathfrak L_{\chi,f}\bigl(\mathcal L_{C_*,M}(X)\bigr)=C_*\,f(M_{\chi\chi})\,1_\chi X\qquad(C_*,M\in G,\ X\in\mathcal E),
\end{equation}
and $\mathfrak L_{\chi,f}(Y,\dots,Y)=0$ for every $Y\in\mathcal E$.
\end{lemma}

\begin{proof}
Fix $i\in\{1,2\}$, let $j$ be the other index, and put $Y_0=P_{ji}1_\chi$, which is traceless.

\emph{Case $\chi\ne\chi^*$.}  By Lemma~\ref{lem:18.2}(a),(b), the isotypic part of type $\End^0(V_\chi)$ in $\mathcal E$ is
$\End^0(V_\chi)\oplus\End^0(V_{\chi^*})$, identified with two copies through $\dagger$.  By \eqref{eq:18.1} there is an operator
$\Theta$ in the span of the $M\mapsto a_j^{-1}Ma_j$ that acts on $\End^0(V_\chi)$ by $T\mapsto f(T)Y_0$, on $\End^0(V_{\chi^*})$ by
the tied operator $T'\mapsto f(T'^\dagger)Y_0^\dagger$, and by zero on the other isotypic parts.  As $f(1_\chi)=0$, $f$ of the
traceless part of $M_{\chi\chi}$ is $f(M_{\chi\chi})$, so $\Theta(M)=f(M_{\chi\chi})P_{ji}1_\chi+\phi(M)P_{ij}1_{\chi^*}$ for a scalar
$\phi(M)$, since $Y_0^\dagger=1_{\chi^*}P_{ij}=P_{ij}1_{\chi^*}$.  Multiplying on the left by $P_{ij}$ and using $P_{ij}P_{ji}=P_i$,
$P_{ij}P_{ij}=0$ and the commutation of the copy maps with the $1_\chi$ gives $P_{ij}\Theta(M)=f(M_{\chi\chi})P_i1_\chi$.

\emph{Case $\chi=\chi_0$.}  Put $Y_\mp=(Y_0\mp Y_0^\dagger)/2$, in $\mathfrak s$ and $\mathfrak p$ respectively, both traceless.  By
Lemma~\ref{lem:18.2}(c),(d) and \eqref{eq:18.1} there are operators $\Theta_\mp$ in the span acting on $\mathfrak s$,
respectively $\mathfrak p$, by $T\mapsto f(T)Y_\mp$ and by zero on all other isotypic parts.  Then $\Theta_-(M)+\Theta_+(M)=
f(M_{\mathfrak s})Y_-+f(M_{\mathfrak p})Y_+$, where $M_{\mathfrak s},M_{\mathfrak p}$ are the components of $M_{\chi_0\chi_0}$; and
$P_{ij}Y_\mp=P_i1_{\chi_0}/2$, since $Y_0^\dagger=P_{ij}1_{\chi_0}$.  So $P_{ij}(\Theta_-+\Theta_+)(M)=f(M_{\chi_0\chi_0})P_i1_{\chi_0}/2$,
because $f(1)=0$.  Replace $\Theta$ by $2(\Theta_-+\Theta_+)$.

In both cases the allowed operation $(Y_j)_j\mapsto P_{ij}\sum_j\theta_jY_j$, where $\Theta=\sum_j\theta_j(M\mapsto a_j^{-1}Ma_j)$,
maps $\mathcal L_{C_*,M}(X)$ to $C_*f(M_{\chi\chi})P_i1_\chi X$.  Summing over $i\in\{1,2\}$ gives \eqref{eq:18.3}, since
$P_1+P_2=1$.  On a diagonal tuple, which is $\mathcal L_{1,1}(Y)$, the output is $f$ applied to the traceless part of $1$, which
is zero.  This is the step that uses the two copies.
\end{proof}

\begin{lemma}\label{lem:18.5}
There is an allowed operation $\mathfrak L$ with
\begin{equation}\label{eq:18.4}
  \mathfrak L\bigl(\mathcal L_{C_*,M}(X)\bigr)=C_*\Bigl(\sum_\chi L_\chi(M)1_\chi\Bigr)X\qquad(C_*,M\in G,\ X\in\mathcal E)
\end{equation}
and $\mathfrak L(Y,\dots,Y)=Y$.  If $\xi'$ is another line of character $\chi$ with value $L'(M)$, the operation $\mathfrak L'$
obtained by choosing $\xi'$ for $\chi$ satisfies $(\mathfrak L'-\mathfrak L)(\mathcal L_{C_*,M}(X))=C_*(L'(M)-L_\chi(M))1_\chi X$ and
vanishes on diagonal tuples.
\end{lemma}

\begin{proof}
Let $f_\chi(T)=\xi_\chi^*(T\xi_\chi)-\tr(T)/\dim V_\chi$ on $\End(V_\chi)$; then $f_\chi(1_\chi)=0$, and for $M\in G$,
$f_\chi(M_{\chi\chi})=L_\chi(M)-\tr(M_{\chi\chi})/\dim V_\chi$.  Let $\mathfrak L$ be the sum of $(Y_j)\mapsto\sum_j\theta^0_jY_j$ from
Lemma~\ref{lem:18.3} and of the $\mathfrak L_{\chi,f_\chi}$ of Lemma~\ref{lem:18.4}.  The first gives
$C_*\sum_\chi(\tr M_{\chi\chi}/\dim V_\chi)1_\chi X$ and the second $C_*\sum_\chi f_\chi(M_{\chi\chi})1_\chi X$, which add up to
\eqref{eq:18.4}.  On a diagonal tuple the first gives $Y$, since the block average of $1$ is $1$, and the corrections give
zero.  The last assertion is the same computation with $f_\chi$ changed for one $\chi$.
\end{proof}

It is not necessary to recover the whole endomorphism algebra of the adjoint action: only the trivial projection and one rank-one
correction for each profile are used.

\subsection{The ordered tensor operation}
\label{sec:18.4}

\begin{proposition}\label{prop:18.6}
Let $q\ge1$.  There are an integer $s\ge0$, a linear form $\psi$ on $\mathcal E^{\otimes s}$ and a fixed $k_0$-linear map
\[
  \mathscr P\colon\Bigl(\textstyle\bigoplus_j\mathcal E\Bigr)^{\otimes(q+s)}\to\mathcal E^{\otimes q}
\]
with the following properties, where $\psi$ also denotes the contraction of the last $s$ slots.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathscr P\circ\iota^{\otimes(q+s)}=1^{\otimes q}\otimes\psi$.  The form $\psi$ is a tensor product of forms
  $X\mapsto\xi^*(X\xi)$ for auxiliary lines $\xi$; so $\psi(1^{\otimes s})=1$ and $\psi(\rho_s(T)Y)=\nu(T)\psi(Y)$ for $T\in G$,
  with a character $\nu$ of $G$.
\item For all $C_*,M\in G$,
  \begin{equation}\label{eq:18.5}
    \mathscr P\circ\mathcal L_{C_*,M}^{\otimes(q+s)}=\Lambda(C_*,M)\,\rho_q(C_*)\,A_q(M)\circ(1^{\otimes q}\otimes\psi),\qquad
    A_q(M)\in\operatorname{span}\{\rho_q(t):t\in H(k_0)\},
  \end{equation}
  with a scalar $\Lambda(C_*,M)$.
\end{enumerate}
The map $\mathscr P$ is fixed before $C_*$ and $M$ are known, and $\rho_q$ acts by left multiplication in every slot.
\end{proposition}

\begin{proof}
\emph{The scalar case.}  If $H$ is the group of homotheties, there is one weight; take $s=0$ and $\mathscr P=\mathfrak L^{\otimes q}$.
By \eqref{eq:18.4}, $\mathscr P\mathcal L_{C_*,M}^{\otimes q}=L_\chi(M)^q\rho_q(C_*)$, and $\mathscr P\iota^{\otimes q}=1$.

\emph{The general case.}  Assume $c\notin D$, with the labels of \S\ref{sec:17.3}.  Let
$\mathcal W=\Q[t_*^{\pm1},r_{j0}^{\pm1},z_{ji}^{\pm1}]$, $1\le j\le q_0$, $1\le i<m_0$, be a Laurent polynomial ring in
formal variables, and put $z_{j0}=1$.  A line with subset choices $\Sigma=(\Sigma_j)_j$ has value
\[
  L_\Sigma=t_*\prod_jr_{j0}^{|\Sigma_j|}\prod_{i\in\Sigma_j}z_{ji}
\]
by \eqref{eq:17.1}, where $r_{ji}=r_{j0}z_{ji}$; evaluating the variables at the values at $M\in G$ of the corresponding
characters of $T_R$ gives the scalar by which $M$ acts on the line.  For each weight $\chi$, with counts $(p_j)$, the auxiliary line
$\xi_\chi$ has subset choices $\Sigma_{\chi}=(\Sigma_{\chi j})_j$ with $|\Sigma_{\chi j}|=p_j$, and we write $L_\chi=L_{\Sigma_\chi}$.
Let $\mathfrak J_j\subset\Q[z^{\pm1}]$ be the ideal generated by the $z_{ji}-1$, $1\le i<m_0$.

\emph{The retraction.}  Let $\mathcal W[\alpha]=\mathcal W[\alpha_1,\dots,\alpha_{q_0}]/(\alpha_j^{m_0}-\prod_iz_{ji})_j$, free over
$\mathcal W$ with basis the monomials $\alpha^e$, $0\le e_j<m_0$, and put $\widehat L_\chi=t_*\prod_jr_{j0}^{p_j}\alpha_j^{p_j}$.  A product
of $q$ elements $\widehat L_{\chi_i}$ depends only on the sum of the count vectors.  Let $\mathscr R\colon\mathcal W[\alpha]\to\mathcal W$ be
the $\mathcal W$-linear map that is the product of the block maps
\[
  \mathscr R_j(\alpha_j^e)=\sum_{a=0}^{q-1}\binom{e/m_0}{a}w_j^a,\qquad w_j=\prod_iz_{ji}-1\in\mathfrak J_j\qquad(0\le e<m_0).
\]
Modulo $\mathfrak J_j^q$, $\mathscr R_j$ is multiplicative: the truncated binomial series $B_x(w)=\sum_{a<q}\binom xaw^a$ satisfy
$B_x(w)B_y(w)\equiv B_{x+y}(w)\pmod{w^q}$, and for $e+e'\ge m_0$ one has $\alpha_j^{e+e'}=(1+w_j)\alpha_j^{e+e'-m_0}$ and
$(1+w_j)B_{x}(w_j)\equiv B_{x+1}(w_j)$.  So modulo $\mathfrak J_j^q$ it is evaluation at the branch $\alpha_j=(1+w_j)^{1/m_0}$ with value one
at $w_j=0$; no root is chosen in a coefficient field.  The binomial coefficients have denominators dividing $m_0^aa!$ with $a<q$.

\emph{The discrepancies.}  Put $\Delta_\chi=\widehat L_\chi/L_\chi-1=\prod_jQ_{\chi j}-1$, with $Q_{\chi j}=\alpha_j^{p_j}\prod_{i\in
\Sigma_{\chi j}}z_{ji}^{-1}$; the variables $t_*$ and $r_{j0}$ cancel, so $\Delta_\chi$ lies in $\Q[z^{\pm1}][\alpha]$.  If $p_j$ is extreme,
$Q_{\chi j}=1$.  Let $\mathfrak i_\chi=\sum_{j:\,0<p_j<m_0}\mathfrak J_j$.  For a subset $\mathfrak s$ of $\{1,\dots,q\}$ and weights
$\chi_1,\dots,\chi_q$ we claim
\begin{equation}\label{eq:18.6}
  \mathscr R\Bigl(\prod_{i\in\mathfrak s}\Delta_{\chi_i}\Bigr)\in\prod_{i\in\mathfrak s}\mathfrak i_{\chi_i}.
\end{equation}
Expand each $\Delta_{\chi_i}$ by telescoping, $\prod_jQ_j-1=\sum_jQ_1\cdots Q_{j-1}(Q_j-1)$, over its nonextreme blocks; each term has one
designated block $j(i)$ with the factor $Q_{\chi_ij(i)}-1$.  In a product term, let block $j$ receive $a_j\le|\mathfrak s|\le q$
designations.  As $\mathscr R$ is the product of the $\mathscr R_j$, the image of the term is the product over $j$ of $\mathscr R_j$ of its
block-$j$ part; modulo $\mathfrak J_j^q$ this is the evaluation at the branch, in which every designated factor $Q-1$ becomes an element of
$\mathfrak J_j$, since $(1+w_j)^{p/m_0}\prod z^{-1}\equiv1$ modulo $\mathfrak J_j$.  So the block-$j$ part lies in $\mathfrak J_j^{a_j}+
\mathfrak J_j^q=\mathfrak J_j^{a_j}$, and the product lies in $\prod_j\mathfrak J_j^{a_j}=\prod_{i\in\mathfrak s}\mathfrak J_{j(i)}\subseteq
\prod_{i\in\mathfrak s}\mathfrak i_{\chi_i}$.  These are identities in $\Q[z^{\pm1}]$, without $t_*$ or $r_{j0}$.

\emph{Generators.}  $\mathfrak i_\chi$ is generated by the elements $L'/L_\chi-1$ for the values $L'$ of the other subset choices with the
same counts.  These elements lie in $\mathfrak i_\chi$, block by block.  Conversely, in a nonextreme block $j$, if exactly one of the
positions $0$ and $i$ lies in $\Sigma_{\chi j}$, exchanging them gives $L'/L_\chi=z_{ji}^{\pm1}$, whence $z_{ji}-1$ up to a unit; if both or
neither do, choose a position $i'$ of the opposite membership, which exists because $0<p_j<m_0$, and use the two exchanges of $i'$ with $0$
and with $i$: the ratios $z_{ji'}^{\pm1}$ and $(z_{ji'}/z_{ji})^{\pm1}$ minus one lie in the ideal generated, and so does $z_{ji}-1$, after
subtraction and division by a Laurent unit.

\emph{The block coefficient.}  We have
\begin{equation}\label{eq:18.7}
  \mathscr R\Bigl(\prod_{i=1}^q\widehat L_{\chi_i}\Bigr)=\Bigl(\prod_{i=1}^qL_{\chi_i}\Bigr)\sum_{\mathfrak s\subseteq\{1,\dots,q\}}
  \mathscr R\Bigl(\prod_{i\in\mathfrak s}\Delta_{\chi_i}\Bigr),
\end{equation}
by $\mathcal W$-linearity of $\mathscr R$ and $\widehat L_\chi=L_\chi(1+\Delta_\chi)$.  The left side depends only on the sum of the count
vectors.  The character of $H$ on the line with counts $(p_j)$ is the restriction of $t_*\prod_jr_{j0}^{p_j}$, because the $z_{ji}$ are
quotients of characters of lines with equal profiles and so are trivial on $H$ by Lemma~\ref{lem:17.1}; and the restrictions of the
$r_{j0}$ to $H$ are multiplicatively independent, because their profiles, the differences of the profiles of a single flip in $O_j$ and of
the empty choice, are supported on the distinct pairs of cosets $O_j\cup cO_j$.  So the sum of the count vectors is determined by the
character of $H$ on $V_{\chi_1}\otimes\dots\otimes V_{\chi_q}$.  The block-scalar operator on $V^{\otimes q}$ that acts on
$V_{\chi_1}\otimes\dots\otimes V_{\chi_q}$ by the value of \eqref{eq:18.7} at $M$ is therefore a function of the character of $H$
on each block, hence a linear combination of the projections onto the isotypic parts of $H$, which lie in the span of $\rho_q(H(k_0))$
because distinct characters are linearly independent.  This operator is $A_q(M)$, acting by left multiplication on $\mathcal E^{\otimes q}$.

\emph{Realization.}  By \eqref{eq:18.6} and the description of the generators, for each $\mathfrak s$ and each tuple
$(\chi_i)_{i\in\mathfrak s}$,
\[
  \Bigl(\prod_{i=1}^qL_{\chi_i}\Bigr)\mathscr R\Bigl(\prod_{i\in\mathfrak s}\Delta_{\chi_i}\Bigr)
  =\sum_\nu c_\nu(z)\prod_{i\in\mathfrak s}\bigl(L'_{\nu,i}-L_{\chi_i}\bigr)\prod_{i\notin\mathfrak s}L_{\chi_i},
\]
with finitely many Laurent polynomials $c_\nu\in\Q[z^{\pm1}]$ and values $L'_{\nu,i}$ of lines with the counts of $\chi_i$; the $c_\nu$
and $L'_{\nu,i}$ depend only on $\mathfrak s$ and $(\chi_i)_{i\in\mathfrak s}$.  In the main slots, the factor $(L'_{\nu,i}-L_{\chi_i})1_{\chi_i}$ for
$i\in\mathfrak s$ is produced by the difference operation of Lemma~\ref{lem:18.5}, whose output $C_*(L'_{\nu,i}-L_{\chi_i})1_{\chi_i}X$
already lies on the block $\chi_i$ to the right of $C_*$; and the factor $\sum_\chi L_\chi1_\chi$ for $i\notin\mathfrak s$ by $\mathfrak L$.  Each variable $z_{ji}$ is the quotient $L'/L''$ of the values of two lines $\xi',\xi''$ of the
same character, differing by the exchange of the positions $0$ and $i$ of $O_j$; fix one such pair and an auxiliary row $\xi=\xi'$ for
each variable.  On the tuple $\mathcal L_{C_*,M}(X)$, the diagonal entry at $\xi$ of the operation $\mathfrak L$ with the choice $\xi'$,
respectively $\xi''$, for that character is
\begin{equation}\label{eq:18.8}
  c_\xi L'(M)\,\psi_\xi(X),\qquad\text{respectively}\qquad c_\xi L''(M)\,\psi_\xi(X),\qquad \psi_\xi(X)=\xi^*(X\xi),
\end{equation}
where $c_\xi$ is the eigenvalue of $C_*$ on $\xi$; this holds for all $X$, because $\xi^*$ is an eigenrow of $C_*$ and of the block
scalars.  On a diagonal tuple both give $\psi_\xi(X)$.  Let $e^{\min}_{ji}\le e^{\max}_{ji}$ be the smallest and largest exponents of
$z_{ji}$ in all the monomials of all the $c_\nu$, and take $n_{ji}=e^{\max}_{ji}-e^{\min}_{ji}$ auxiliary slots for $z_{ji}$.  For a monomial
with exponent $e$ of $z_{ji}$, use the choice $\xi'$ in $e-e^{\min}_{ji}$ of these slots and $\xi''$ in the others; the product of the
outputs is $(c_\xi L'')^{n_{ji}}(z_{ji})^{-e^{\min}_{ji}}\cdot z_{ji}^e\cdot\prod\psi_\xi$, the same baseline for every monomial.  Let $s$ be the
total number of auxiliary slots and $\psi$ the tensor product of the forms $\psi_\xi$ over them; the layout of the auxiliary slots is the
same in all terms.  Let $\mathscr P$ be the sum, over $\mathfrak s$, $(\chi_i)_{i\in\mathfrak s}$, $\nu$ and the monomials of $c_\nu$, of the
coefficient times the tensor product of these operations in the main and the auxiliary slots.

By construction and \eqref{eq:18.7}, $\mathscr P\mathcal L_{C_*,M}^{\otimes(q+s)}$ applied to a simple tensor is the baseline scalar
$\Lambda(C_*,M)$ times $\rho_q(C_*)A_q(M)$ applied to the main slots, times $\psi$ of the auxiliary slots; this proves
\eqref{eq:18.5} on simple tensors, hence everywhere.  The identities in $\mathcal W$ are used only after evaluation at the values of
the characters at $M$, so they remain true if these values satisfy further relations.  On a diagonal tuple ($C_*=M=1$) every character
takes the value one, the terms with $\mathfrak s\ne\emptyset$ vanish, the empty term gives $1$ in the main slots, and the auxiliary slots give
$\psi$; so $\mathscr P\iota^{\otimes(q+s)}=1^{\otimes q}\otimes\psi$.  Finally $\psi(1^{\otimes s})=\prod\xi^*(\xi)=1$, and
$\psi(\rho_s(T)Y)=\prod_\xi L_\xi(T)\,\psi(Y)$ for $T\in G$, since $\xi^*\circ T=L_\xi(T)\xi^*$.
\end{proof}

\begin{remark}\label{rem:18.7}
If every count is extreme, which happens exactly when $m_0=1$, for example when $p$ splits completely in $\mathsf F$, there are no variables
$z_{ji}$, $\alpha_j=1$, $\Delta_\chi=0$ and $s=0$: the general case reduces to $\mathfrak L$ in every slot, and \eqref{eq:18.5} holds with
$A_q(M)=\rho_q(\sum_\chi L_\chi(M)1_\chi)$, which lies in the span of $\rho_q(H(k_0))$ because its coefficient on each block depends only on the sum of
the counts.  If moreover $[\mathsf F:\Q]=2$, as for an imaginary quadratic field in which $p$ splits, there are two weights and $H$ is the full torus
of block scalars on $V$.
\end{remark}

\section{The moving polynomial, the receiving spaces and the index}
\label{sec:19}

We keep the notation of \S\S\ref{sec:14}--\ref{sec:18}, with $G=G_B$ and $H=H_B$.

\begin{lemma}\label{lem:19.1}
Let $V_1,V_2$ be finite-dimensional spaces over a number field $F''\subset k_0$, $Z'\subseteq V_1\otimes k_0$ a subspace, and $\phi\colon
G\to\Hom(V_1,V_2)$ the restriction to $G$ of a polynomial map in the matrix entries with coefficients in $F''$.  Write
$\phi(g)=\sum_\nu b_\nu(g)\phi_\nu$ with $b_\nu$ the restrictions to $G$ of finitely many monomials that are linearly independent as functions on
$G$.  Then the span of the $\phi(g)Y$, $g\in G(k_0)$, $Y\in Z'$, is the span $U'$ of the vectors $\phi_\nu Y_s$ for a basis $Y_s$ of $Z'$, and for
every field $K'\supseteq k_0$ the span of the $\phi(g)Y$, $g\in G(K')$, $Y\in Z'\otimes K'$, is $U'\otimes K'$.
\end{lemma}

\begin{proof}
The values lie in $U'$.  Conversely, as the $b_\nu$ are linearly independent functions on $G$, there are points $g_1,\dots,g_{n'}\in G(k_0)$ with
$\det(b_\nu(g_\mu))\ne0$: otherwise the vectors $(b_\nu(g))_\nu$, $g\in G(k_0)$, would lie in a hyperplane, giving a linear relation on $G(k_0)$,
which is Zariski dense in $G$.  So each $\phi_\nu Y_s$ is a linear combination of the $\phi(g_\mu)Y_s$.  The same points serve over $K'$.
\end{proof}

\subsection{The moving test}
\label{sec:19.1}

Fix a finite list $\mathfrak z=(\mathfrak z_1,\dots,\mathfrak z_n)$, $\mathfrak z_i=\xi_i(x^{-1}s_i^0)$, of readings of special tensors of $B$, and integers
$D,e\ge1$.  Let $P_0$ be a polynomial in $n$ variables of degree at most $D$, with coefficients algebraic integers of degree at most $e$ and
house at most $M$, whose restriction to $\mathcal O_{\mathfrak z}$ is not zero.  The entries of $\mathfrak z(T)=(\xi_i(T^{-1}s_i^0))_i$ are polynomials in
the entries of $T$ and $\det(T)^{-1}$ with coefficients in a fixed number field, and
\[
  F_0(T)=P_0(\mathfrak z(T))
\]
is a regular function on $G$ that is not identically zero.  It is invariant under left translation by $H$, because $\mathfrak z(tT)=
(\xi_i(T^{-1}t^{-1}s_i^0))_i=\mathfrak z(T)$ for $t\in H$, the $s_i^0$ being fixed by $H$.  Write $F_0=\det^{-e_1}F_1$ on $G$, with $e_1\ge1$ and
$F_1$ a polynomial, and let $P_1$ be the homogeneous part of $F_1$ of degree $2ge_1$.  For a homothety $c\in H$ we have $F_0(cT)=F_0(T)$, so
$\sum_w(c^{w-2ge_1}-1)F_{1,w}(T)=0$ for all $c\in k_0^\times$ and $T\in G$, where $F_{1,w}$ is the part of degree $w$; hence $F_{1,w}$ vanishes
on $G$ for $w\ne2ge_1$, and $P_1=\det^{e_1}F_0$ on $G$.  So $P_1$ is a homogeneous polynomial whose restriction to $G$ is not zero, and
\[
  P_1(tx)=\det(t)^{e_1}\det(x)^{e_1}P_0(\mathfrak z)\qquad(t\in H).
\]
The coefficients of $P_1$ lie in the compositum of the coefficient field of $P_0$ and a fixed number field, of bounded degree.  Let $\mathfrak d$
be a fixed positive integer such that $\mathfrak dP_1$ has algebraic integer coefficients, and let $P$ be the product of the conjugates of
$\mathfrak dP_1$ over $\Q$.  It has integer coefficients, it is homogeneous of a degree $D_P$ in a finite set depending only on $D$, $e$ and
the fixed data, and it is not zero on $G$: each conjugate is not zero on $G$, since $G$ is defined over $\Q$, and $G$ is geometrically integral.
The logarithms of its coefficients are $O(1+\log M)$.  Let $\mathcal T\subset H(k_0)$ be the fixed finite set chosen in
\S\ref{sec:19.2}.  For $t\in\mathcal T$,
\begin{equation}\label{eq:19.1}
  |P(tx)|_p\le C\,|P_0(\mathfrak z)|_p ,
\end{equation}
because the factor for the identity embedding is $\mathfrak d\det(t)^{e_1}\det(x)^{e_1}P_0(\mathfrak z)$, while the other factors have algebraic integer
coefficients and are evaluated at the finitely many fixed points $tx$.  The conjugate polynomials need not be invariant under $H$.  A
nonzero constant $P_0$ is an algebraic integer of degree at most $e$ and house at most $M$, so $|P_0|_p\ge M^{-e}$ by the product formula, and
the bound of Theorem~\ref{thm:13.2}(c) holds for it.

\emph{Normalization.}  Replace $P$ by the representative of its restriction to $G$ in a fixed rational basis of the restrictions to $G$ of the
monomials of degree $D_P$, clear the fixed denominators and divide by the integer content.  This keeps the values on $G$ up to a fixed factor,
keeps the logarithmic size of the coefficients $O(1+\log M)$, and changes \eqref{eq:19.1} by a factor at most $2^{O(1+\log M)}$.  The resulting $P$
is not zero on $G_{\overline\F_\ell}$ for every prime $\ell$ outside a finite set independent of $P$: with fixed points $g_\mu\in G(k_0)$ at which the
evaluation matrix of the basis is invertible (Lemma~\ref{lem:19.1}), the reductions of the basis functions remain linearly independent on
$G_{\overline\F_\ell}$ for $\ell$ prime to the norm of that determinant, and a primitive integral combination of them is not zero modulo $\ell$.

Put $h_0=c_0(2+\log M)$, with a fixed constant $c_0$ so large that the logarithms of the coefficients of $P$ are at most $h_0$.  Let
$\mathcal I=\Sym^{D_P}(\mathcal E)$ in ordered tensor coordinates over $\Q$, $\rho$ left multiplication in each slot, and
$\mathsf t(Y_1\otimes\dots\otimes Y_{D_P})=\prod_u\tr Y_u$.  The map $Y\mapsto(T\mapsto\mathsf t\rho(T)Y)$ from $\mathcal I$ to the forms of degree
$D_P$ on $\mathcal E$ is an isomorphism over $\Q$: both sides have the same dimension, the trace pairing being nondegenerate, and it is onto
because $\mathsf t\rho(T)(Y^{\otimes D_P})=\tr(TY)^{D_P}$ and the $D_P$-th powers of linear forms span all forms of degree $D_P$ in
characteristic zero.  Its inverse has denominators bounded in terms of $D_P$.  Let $v_P\in\mathcal I$ satisfy
\begin{equation}\label{eq:19.2}
  \mathsf t\rho(T)v_P=P(T)\qquad\text{for all }T ,
\end{equation}
let $c_{\max}\ge1$ be the largest absolute value of a coefficient of $P$, and put $v=v_P/c_{\max}$, of complex norm comparable to one with
numerators and denominators of logarithmic size $O(h_0)$.

\emph{The tensor order.}  Let $F'$ be the field of \S\ref{sec:15.6}, enlarged so that it contains the coordinates of the matrices $a_j$, of
the $J_\sigma$, of the $R_\gamma$ and of equations for $H$, and let $\gamma_1,\dots,\gamma_r$ be the elements of $\Gal(F'/\Q)$, with $r\ge2$ after
enlarging $F'$.  The conjugations that enter below act only on the $J_\sigma$, on the matrices $a_j$ and on the space $Z$ defined over the field
of $\mathcal I_0$, which is $F'$; they do not act on $\psi$, $\mathscr P$ or $W$.  So $r$ is fixed before $D_P$.  Apply
Proposition~\ref{prop:18.6} with $q=rD_P$, and put $k=q+s$; the fields of $\psi$ and $\mathscr P$ depend on $q$, which ranges over a finite
set, and we add them to the fixed fields.  Put
\[
  \mathcal J=\mathcal I^{\otimes r}\otimes\mathcal E^{\otimes s}\subset\mathcal E^{\otimes k},\qquad v_k=v^{\otimes r}\otimes1^{\otimes s}\in\mathcal J,
  \qquad u=\iota^{\otimes k}v_k .
\]
The space $\mathcal J$ is rational and stable under every left multiplication, and $(1^{\otimes q}\otimes\psi)(v_k)=v^{\otimes r}$.  We apply
\S\ref{sec:16} to $\mathcal J$ and $v_k$ (in place of $v$), with this $h_0$, and obtain $W$, the scales $\Xi_j$, the prime $\ell$, and $m$,
$N$, $S$; the complement is fixed in \S\ref{sec:19.4}.  We identify subspaces of the diagonal image $\iota^{\otimes k}(\mathcal E^{\otimes k})$ with
their preimages; the diagonal embedding and its inverse on its image have fixed denominators.

\subsection{The small correction}
\label{sec:19.2}

Put
\[
  \mathcal I_0=\bigcap_{t\in H(k_0)}\ker\bigl(\mathsf t\rho(t)\bigr)\subseteq\mathcal I\otimes k_0,\qquad
  Z=(W\otimes k_0)\cap\bigl(\mathcal I_0^{\otimes r}\otimes\mathcal E_{k_0}^{\otimes s}\bigr).
\]
The space $\mathcal I_0$ is stable under $H$, since $\mathsf t\rho(t)\rho(t')=\mathsf t\rho(tt')$, and it is defined by equations over the field of
definition of $H$.  Let $\mathcal T=\{t_1,\dots,t_{n_1}\}\subset H(k_0)$ be a fixed finite set such that the rows $\mathsf t\rho(t_\nu)$ span the space of
all rows $\mathsf t\rho(t)$, $t\in H(k_0)$.  For $1\le a\le r$ and $t\in\mathcal T$ let $\kappa_{a,t}$ be the contraction of the $a$-th factor
$\mathcal I$ by $\mathsf t\rho(t)$; the common kernel of the $\kappa_{a,t}$ on $\mathcal I^{\otimes r}\otimes\mathcal E^{\otimes s}$ is
$\mathcal I_0^{\otimes r}\otimes\mathcal E^{\otimes s}$, as one sees in a basis of $\mathcal I$ adapted to $\mathcal I_0$.

Since $W$ is stable under $G$ and contains $v_k$, the vector $\rho_k(x)v_k=(\rho(x)v)^{\otimes r}\otimes x^{\otimes s}$ lies in $W\otimes\Cp$.  By
\eqref{eq:19.2} and \eqref{eq:19.1},
\[
  \kappa_{a,t}\bigl(\rho_k(x)v_k\bigr)=\frac{P(tx)}{c_{\max}}\,(\rho(x)v)^{\otimes(r-1)}\otimes x^{\otimes s}
\]
has $p$-adic norm at most $2^{O(h_0)}|P_0(\mathfrak z)|_p$, since $|c_{\max}|_p^{-1}\le c_{\max}\le2^{O(h_0)}$ and $|v|_p\le2^{O(h_0)}$.  Let
$w_1,\dots,w_{n_2}$ be a basis of $W$ with integral entries at most $\Xi_j^{O(1)}$, and let $A$ be the matrix of the values of the
$\kappa_{a,t}$, in fixed coordinates, on this basis; it has entries in a fixed number field, of house $\Xi_j^{O(1)}$ after clearing fixed
denominators, and $Z$ is the image of its kernel.  Choose a nonzero maximal minor $A_{I,J}$.  For $w=\sum c_iw_i\in W\otimes\Cp$ there is $z\in
Z\otimes\Cp$ with $w-z=\sum_{i\in J}c'_iw_i$, $(c'_i)_{i\in J}=A_{I,J}^{-1}\bigl((\kappa(w))_I\bigr)$.  As $\det A_{I,J}$ is a nonzero algebraic integer of
bounded degree and house $\Xi_j^{O(1)}$, $|\det A_{I,J}|_p^{-1}\le\Xi_j^{O(1)}$ (the second elementary fact in the proof of
Lemma~\ref{lem:5.4}).  Hence
\begin{equation}\label{eq:19.3}
  \dist_p\bigl(\rho_k(x)v_k,Z\otimes\Cp\bigr)\le2^{O(h_0+\log\Xi_j)}\,|P_0(\mathfrak z)|_p .
\end{equation}
If $Z=0$, the left side is $|\rho_k(x)v_k|_p\ge2^{-O(h_0)}$, by a nonzero rational coordinate of $v_k$ and the fixed inverse of $\rho_k(x)$, and
\eqref{eq:19.3} already bounds $|P_0(\mathfrak z)|_p$ from below; this case is completed in \S\ref{sec:20}.  Assume $Z\ne0$.

\subsection{The receiving spaces}
\label{sec:19.3}

For $g\in G$ let $\mathcal M_g\colon\mathcal E\to\bigoplus_j\mathcal E$, $X\mapsto(ga_jX)_j$, and put
\[
  U_{\rm com}=\operatorname{span}\bigl\{\mathcal M_g^{\otimes k}Y:g\in G(k_0),\ Y\in Z\bigr\},\qquad
  U_{\rm ref}=\Bigl(\textstyle\bigoplus_jD_j\Bigr)^{-\otimes k}U_{\rm com},
\]
where $D_j$ acts on all the columns of the $j$-th block.  By Lemma~\ref{lem:19.1}, $U_{\rm com}$ is spanned by finitely many coefficient
vectors, it is defined over the fixed fields with a basis of size $\Xi_j^{O(1)}$, and $U_{\rm com}\otimes K'$ contains $\mathcal M_g^{\otimes k}Y$ for
$g\in G(K')$ and $Y\in Z\otimes K'$, for $K'=\Cp$ and $K'=\C$.  It is stable under common left multiplication by $G(K')$, since
$(\oplus_jg')^{\otimes k}\mathcal M_g^{\otimes k}=\mathcal M_{g'g}^{\otimes k}$, and it is not zero, by $g=1$ and $a_1=1$.  By \eqref{eq:14.1},
$K_{j,*}X=D_j^{-1}x^{-1}a_jxX$, so
\[
  K_*^{\otimes k}u=\Bigl(\textstyle\bigoplus_jD_j^{-1}\Bigr)^{\otimes k}\mathcal M_{x^{-1}}^{\otimes k}\,\rho_k(x)v_k ,
\]
and as $x^{-1}\in G(\Cp)$, $K_*^{\otimes k}u$ lies within a fixed multiple of the right side of \eqref{eq:19.3} of $U_{\rm ref}\otimes\Cp$.  Choose a
projector $\Pi$ onto $U_{\rm ref}$ through a nonzero pivot minor of the small basis (Lemma~\ref{lem:5.4}(f)); its archimedean conjugates, its
local norms and a common denominator are at most $\Xi_j^{O(1)}$.  In the variable transport $K$ and one extra scalar $y$ put
\begin{equation}\label{eq:19.4}
  H(K,y)=y\,(\adj K)^{\otimes k}\,\Pi\,K^{\otimes k}u .
\end{equation}

\begin{lemma}\label{lem:19.2}
Hypothesis~\textup{(ii)} of Theorem~\textup{\ref{thm:3.1}} holds for $H$, with $y_*=\det(K_*)^{-k}$, provided
$-\log_2|P_0(\mathfrak z)|_p\ge m^3$ and $\ell$ is large.
\end{lemma}

\begin{proof}
The coefficients of $H$ lie in $F$, its degree is fixed, and its coefficients are products of entries of $\Pi$, of $u$ and of the integer
coefficients of the adjugate; so their archimedean magnitudes are $\Xi_j^{O(1)}\le m^{O(1)}$, and their joint size, common-denominator size and
individual sizes at the receiving places are $O(h_0+\log m)$.  Since $\adj K=\det(K)K^{-1}$,
$H(K_*,y_*)-u=(K_*^{-1})^{\otimes k}(\Pi-1)K_*^{\otimes k}u$; as $\Pi-1$ kills $U_{\rm ref}$, $|(\Pi-1)w|_p\le|\Pi-1|_p\,\dist_p(w,U_{\rm ref}\otimes\Cp)$,
and $|K_*^{-1}|_p$ is bounded by Lemma~\ref{lem:4.1}(3).  So
$|H(K_*,y_*)-u|_{v_0}\le2^{O(h_0+\log\Xi_j)}|P_0(\mathfrak z)|_p\le2^{O(h_0+\log m)-m^3}\le2^{-m^2}$ for large $\ell$, using $h_0\le\ell^\eta$ and
$\Xi_j<2\ell^{1/L_0}$.
\end{proof}

\begin{lemma}\label{lem:19.3}
For every outgoing embedding $\sigma$ there is a nonzero rational subspace $W'_\sigma\subset L_\cen\otimes\Q$, whose saturated lattice has a basis
with entries at most $\ell^\delta$, such that $h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,y)$, computed at $\sigma$, lies in $W'_\sigma\otimes\C$ for every
tuple $(K,y)$.  The space $W'_\sigma$ depends on $\sigma$ only through its restriction to $F$.
\end{lemma}

\begin{proof}
Since $K\adj K=\det(K)\cdot1$, $h'=y\det(K)^k(\tau\Omega_\cen^{-1})^{\otimes k}\Pi K^{\otimes k}u$, which lies in
$(\tau\Omega_\cen^{-1})^{\otimes k}U_{\rm ref}^\sigma\otimes\C$ for every $(K,y)$, invertible or not; here $U_{\rm ref}^\sigma$ is obtained by applying
$\sigma$ to coordinates.  Let $H_{j,\sigma}$ be the integral matrix by which $\phi_j^\sigma$ acts on homology in the chosen bases.  The period
square for $\phi_j^\sigma$ reads $D_j^\sigma\Omega_{B_j^\sigma}=\Omega_{B^\sigma}H_{j,\sigma}$, so
$\tau\Omega_{B_j^\sigma}^{-1}=H_{j,\sigma}^{-1}\tau\Omega_{B^\sigma}^{-1}D_j^\sigma$ and
\[
  (\tau\Omega_\cen^{-1})^{\otimes k}U_{\rm ref}^\sigma=\Bigl(\textstyle\bigoplus_jH_{j,\sigma}^{-1}\Bigr)^{\otimes k}
  \Bigl(\textstyle\bigoplus_j\tau\Omega_{B^\sigma}^{-1}\Bigr)^{\otimes k}U_{\rm com}^\sigma .
\]
Write $\sigma=\sigma_0\circ\theta$ on $k_0$ and let $\gamma$ be the restriction of $\theta$ to $F'$.  Then $U_{\rm com}^\sigma$ is the span of the
$\mathcal M_{g,\gamma}^{\otimes k}\gamma Y$, $g\in G$, $Y\in Z$, with $\mathcal M_{g,\gamma}(X)=(g\,\gamma(a_j)X)_j$, because $G$ is defined over $\Q$; it is
again stable under common left multiplication by $G(\C)$.  By Lemma~\ref{lem:15.32}(ii), $\tau\Omega_{B^\sigma}^{-1}\in J_\sigma G(\C)$ in the de Rham
frame obtained by $\theta$, which is the frame in which $h'$ is computed at $\sigma$.  So
\[
  h'\in\Bigl(\textstyle\bigoplus_jH_{j,\sigma}^{-1}\Bigr)^{\otimes k}\Bigl(\textstyle\bigoplus_jJ_\sigma\Bigr)^{\otimes k}U_{\rm com}^\sigma\otimes\C .
\]
Let $W'_{\rm hull}$ be the sum, over all $\beta,\gamma'\in\Gal(F'/\Q)$ independently, of the spaces
\begin{equation}\label{eq:19.5}
  \Bigl(\textstyle\bigoplus_j\beta J_\sigma\Bigr)^{\otimes k}\operatorname{span}\bigl\{\mathcal M_{g,\gamma'}^{\otimes k}\gamma'Y:g\in G,\ Y\in Z\bigr\}.
\end{equation}
It is stable under $\Gal(F'/\Q)$ acting on coordinates, so by Lemma~\ref{lem:5.4}(d) it has a rational form, which contains the space above.  Put
$W'_\sigma=(\oplus_jH_{j,\sigma}^{-1})^{\otimes k}W'_{\rm hull}$, undoing the integral homology changes by their rational inverses, whose
denominators divide the fixed degrees of the $\phi_j$ and are prime to $\ell$.  By \S\ref{sec:16} its saturated lattice has a basis of
size $\Xi_j^{O(1)}\le\ell^\delta$, by the choice of $L_0$.  It does not depend on $(K,y)$ or on the receiving place, and no rational hull over
unrelated Betti markings has been taken.
\end{proof}

\subsection{One complement for all samples}
\label{sec:19.4}

All reductions below are at the prime $\ell$, at a fixed prime above $\ell$ of the fixed fields, of residue field $\F_\ell$, since $\ell$ splits
completely; in particular $\mathscr P$ and $\psi$ are reduced there.  Ranks and nonvanishing are tested over $\overline\F_\ell$.  The stability of $W$
under $G$ holds after reduction: for a basis $w_i$ of $W$, Lemma~\ref{lem:19.1} writes $\rho_k(T)w_i=\sum_\nu b_\nu(T)c_{i\nu}$ on $G$ with
$c_{i\nu}\in W$, and the relations among the restricted monomials hold on the model of $G$ over $\Z[1/M_0]$, so $W_\ell$ is stable under
$\rho_k(G(\overline\F_\ell))$.

Let $B_0=\mathscr P(W_\ell)$.  By Proposition~\ref{prop:18.6}(i), $\mathscr P=1^{\otimes q}\otimes\psi$ on the diagonal image, so
$B_0=(1^{\otimes q}\otimes\psi)(W_\ell)$, and $B_0$ is stable under $\rho_q(G(\overline\F_\ell))$, by the covariance of $\psi$.  Choose any linear
retraction $r_0$ of $\mathcal E(\F_\ell)^{\otimes q}$ onto $B_0$, and choose the complement $S_\ell$ of $W_\ell$ inside $\ker(r_0\mathscr P)$: this is possible
because $r_0\mathscr P$ maps $W_\ell$ onto $B_0$, so $W_\ell+\ker(r_0\mathscr P)=L/\ell L$, and a complement of $W_\ell\cap\ker(r_0\mathscr P)$ in
$\ker(r_0\mathscr P)$ is a complement of $W_\ell$.  These choices do not depend on any embedding, and Lemma~\ref{lem:16.4} applies to them.

Fix a receiving place $v$ and an outgoing embedding $\sigma$.  With $\alpha_N$ the labels at $\sigma_0$, $s_v$ and $s_{j,v}$ reduction at $v$ on
$B[N]$ and $B_j[N]$, and $\lambda_\sigma$, $\lambda_{j,\sigma}$ the labels at $\sigma$, the matching on the $j$-th block is
$G_0|_j=\lambda_{j,\sigma}s_{j,v}^{-1}s_v\alpha_N$.  Since $\phi_j$ reduces to $a_j$ in the markings (Lemma~\ref{lem:14.1}), $s_v\phi_j=a_js_{j,v}$ on
$B_j[N]$, and $H_{j,\sigma}\lambda_{j,\sigma}=\lambda_\sigma\phi_j$; hence, with $F_0(\sigma)=\lambda_\sigma\alpha_N$ and Lemma~\ref{lem:15.31},
\begin{equation}\label{eq:19.6}
  H_{j,\sigma}\,G_0|_j=F_0(\sigma)\,(s_v\alpha_N)^{-1}a_j(s_v\alpha_N)\equiv F_0(\sigma)\,\mathsf C_\ell\,\bar a_j\,\mathsf C_\ell^{-1}\pmod\ell .
\end{equation}
This is a calculation modulo $\ell$ with the actual maps at level $N$; $\mathsf C_\ell$ need not lift to level $N$.

\begin{lemma}\label{lem:19.4}
For every receiving place $v$ and outgoing embedding $\sigma$, $[L_\cen/NL_\cen:S'+W'_{\sigma,N}]\ge\ell$, with the same $S$.
\end{lemma}

\begin{proof}
Pull back by $G_0^{\otimes k}$: since $S\supseteq\ell L/NL$, it suffices to show that $S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}$ is a proper subspace of
$L/\ell L$, and it suffices to do so after extension of scalars to $\overline\F_\ell$.  By \eqref{eq:19.6},
$G_0^{-\otimes k}W'_{\sigma,\ell}=(\oplus_j(F_0\mathsf C_\ell\bar a_j\mathsf C_\ell^{-1})^{-1})^{\otimes k}W'_{{\rm hull},\ell}$, and $W'_{{\rm hull},\ell}$ is spanned by the
reductions of the vectors \eqref{eq:19.5} at points $g$ of $G$, by Lemma~\ref{lem:19.1} with points whose evaluation matrix stays invertible
modulo $\ell$, and Lemma~\ref{lem:5.4}(g).  Take one constituent, for $\beta,\gamma$, a point $g$ and $Y\in Z$.  On the $j$-th block, using
\eqref{eq:15.5}, the inverse relabelling of $\beta J_\sigma\,g\,\gamma(a_j)X$ is
\begin{equation}\label{eq:19.7}
  \mathsf C_\ell\bar a_j^{-1}\mathsf C_\ell^{-1}F_0^{-1}(\beta J_\sigma)gR_\gamma\bar a_jR_\gamma^{-1}X=\mathsf C_\ell\,\bar a_j^{-1}M\bar a_j\,R_\gamma^{-1}X,\qquad
  M=\mathsf C_\ell^{-1}F_0^{-1}(\beta J_\sigma)\,g\,R_\gamma .
\end{equation}
Every factor of $M$ lies in $G(\overline\F_\ell)$, by Lemmas~\ref{lem:15.31}, \ref{lem:15.32}(i) and~\ref{lem:15.30}; so the constituent is
$\mathcal L_{\mathsf C_\ell,M}^{\otimes k}\bigl(\rho_k(R_\gamma^{-1})\gamma Y\bigr)$, with the same $C_*=\mathsf C_\ell$ and $M$ in every slot.  The vector
$\rho_k(R_\gamma^{-1})\gamma Y$ lies in $W_\ell$, because $W$ is rational and stable under $G$.  By \eqref{eq:18.5}, applied after reduction,
\[
  \mathscr P\,\mathcal L_{\mathsf C_\ell,M}^{\otimes k}\bigl(\rho_k(R_\gamma^{-1})\gamma Y\bigr)=\Lambda\,\rho_q(\mathsf C_\ell)A_q(M)\,\nu(R_\gamma^{-1})\rho_q(R_\gamma^{-1})
  (1^{\otimes q}\otimes\psi)(\gamma Y),
\]
which lies in $B_0$, since $(1\otimes\psi)(\rho_k(R_\gamma^{-1})\gamma Y)\in B_0$ and $B_0$ is stable under $\rho_q(G)$ and its span.  Moreover every
$\mathcal I$-factor of $(1\otimes\psi)(\gamma Y)$ lies in $\gamma\mathcal I_0$, because $\psi$ contracts only the last $s$ slots.  The space $\gamma\mathcal
I_0=\bigcap_{s'\in\gamma H}\ker\mathsf t\rho(s')$ is killed by the rational row $\mathsf t$ and is stable under $\gamma H$.  For $t\in H$, by
\eqref{eq:15.5},
\begin{equation}\label{eq:19.8}
  \mathsf t\rho(R_\gamma\mathsf C_\ell^{-1})\,\rho(\mathsf C_\ell tR_\gamma^{-1})\,\gamma\mathcal I_0=\mathsf t\rho(R_\gamma tR_\gamma^{-1})\,\gamma\mathcal I_0=0 .
\end{equation}
The operator $\rho_q(\cdot)$ acts on each $\mathcal I$-factor by the same $D_P$-fold power, and $A_q(M)$ is a combination of $\rho_q(t)$, $t\in H$.  So the
row
\begin{equation}\label{eq:19.9}
  \bigotimes_{a=1}^r\mathsf t\rho\bigl(R_{\gamma_a}\mathsf C_\ell^{-1}\bigr)
\end{equation}
on $\mathcal I^{\otimes r}$ kills the image of the $\gamma$-constituent through its factor $a$ with $\gamma_a=\gamma$, and so it kills
$\mathscr P(G_0^{-\otimes k}W'_{\sigma,\ell})$.  The row depends on the labelling through $\mathsf C_\ell$; the subgroup and the retraction do not.

The row \eqref{eq:19.9} is not zero on $B_0$.  After clearing fixed denominators, $v_P^{\otimes r}\otimes1^{\otimes s}$ lies in the saturated lattice
of $W$, so its orbit under $\rho_k(G(\overline\F_\ell))$ lies in $W_\ell$, and $(1\otimes\psi)$ maps it to $\nu(T)\rho_q(T)v_P^{\otimes r}\in B_0$.  On this
vector the row evaluates, up to fixed nonzero factors and by \eqref{eq:19.2}, to
\begin{equation}\label{eq:19.10}
  \nu(T)\prod_{a=1}^rP\bigl(R_{\gamma_a}\mathsf C_\ell^{-1}T\bigr),\qquad T\in G(\overline\F_\ell).
\end{equation}
Each factor is a nonzero regular function on $G_{\overline\F_\ell}$, by the normalization of $P$ and since left translation by an element of
$G(\overline\F_\ell)$ is an automorphism; and $G_{\overline\F_\ell}$ is integral for $\ell$ outside a finite set, as the fibre of a smooth connected reductive
model.  So the product is not the zero function.  No moving normalization denominator such as $c_{\max}$ is reduced.

Hence $\mathscr P(G_0^{-\otimes k}W'_{\sigma,\ell})$ lies in the proper subspace $B_0\cap\ker\eqref{eq:19.9}$ of $B_0$.  Since $r_0$ is the identity on $B_0$
and $S_\ell\subseteq\ker(r_0\mathscr P)$, the space $S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}$ lies in $(r_0\mathscr P)^{-1}(B_0\cap\ker\eqref{eq:19.9})$, which is
proper because $r_0\mathscr P$ maps onto $B_0$.  A rank deficiency over $\overline\F_\ell$ gives one over $\F_\ell$.
\end{proof}

The index is at least $\ell$, which is what hypothesis (iii) asks; it can be a higher power of $\ell$, because $\mathcal I_0$ imposes several
conditions on each factor.  The scalar unit by which the Fourier relabelling of \S\ref{sec:86} acts on the tensor labels preserves the subgroup.
With Lemmas~\ref{lem:16.4}, \ref{lem:19.2}, \ref{lem:19.3} and~\ref{lem:19.4}, the three hypotheses of
Theorem~\ref{thm:3.1} hold, with implied constants depending only on $k$ and the fixed data, as soon as $-\log_2|P_0(\mathfrak z)|_p\ge m^3$ and $\ell$
is large.

\section{Proof of the theorem for abelian varieties}
\label{sec:20}

\subsection{The measure for the enlarged variety}

\begin{proposition}\label{prop:20.1}
Let $B$ be the variety of \S\ref{sec:17}.  For every finite list $\mathfrak z$ of readings of special tensors of $B$ and all $D,e\ge1$
there are $C_0,A_0>0$ as in Theorem~\textup{\ref{thm:13.2}(c)} with $-\log|P_0(\mathfrak z)|_p\le C_0(1+\log M)^{A_0}$ for every $P_0$ as there, and
$P_0(\mathfrak z)\ne0$ for every polynomial $P_0$ over $k_0$ whose restriction to $\mathcal O_{\mathfrak z}$ is not zero.
\end{proposition}

\begin{proof}
Let $P_0$ be as in \S\ref{sec:19.1}, and $D_P$, $q$, $k$ as there; there are finitely many values of $k$, and we treat one at a time.  Let
$\ell_0$ be the threshold of Theorem~\ref{thm:3.1} for the data of \S\ref{sec:14.3} with this $k$ and the implied constants of
\S\S\ref{sec:16}--\ref{sec:19}, which depend only on $k$ and the fixed data.  Take $\Xi_0=\max(\Xi_{00},h_0^{2/\eta})$ with a fixed
$\Xi_{00}\ge X_F$ (Lemma~\ref{lem:5.5}) so large that $\Xi_{00}/2>\ell_0$ and all the requirements above that $\ell$ be large hold.

If $Z=0$, \eqref{eq:19.3} gives $-\log_2|P_0(\mathfrak z)|_p\le O(h_0+\log\Xi_j)$.  Otherwise, if $-\log_2|P_0(\mathfrak z)|_p\ge m^3$, the data of
\S\S\ref{sec:16}--\ref{sec:19} satisfy (i)--(iii) of Theorem~\ref{thm:3.1} at the prime $\ell>\Xi_0/2>\ell_0$, which is
impossible.  So $-\log_2|P_0(\mathfrak z)|_p<m^3$, and $m\le\Xi_{j+1}^w\le\Xi_b^b=\Xi_0^{bL_0^b}$, so
\[
  -\log_2|P_0(\mathfrak z)|_p<\Xi_0^{3bL_0^b}\le\max\bigl(\Xi_{00}^{3bL_0^b},\,h_0^{6bL_0^b/\eta}\bigr).
\]
As $h_0=c_0(2+\log M)\le3c_0(1+\log M)$, this is the bound with $A_0=6bL_0^b/\eta$ for this $k$; the case $Z=0$ gives a smaller bound, and we
take the maximum over the finitely many $k$.

If $P_0(\mathfrak z)=0$ for some $P_0$ over $k_0$ not vanishing on $\mathcal O_{\mathfrak z}$, clear denominators so that its coefficients are algebraic
integers.  When $Z\ne0$, the hypothesis $-\log_2|P_0(\mathfrak z)|_p\ge m^3$ holds for every choice of $\Xi_0$, and $\Xi_0$ large gives a contradiction;
when $Z=0$, \eqref{eq:19.3} gives $P_0(\mathfrak z)\ne0$ directly.
\end{proof}

\subsection{Genericity and the dimension}

For an abelian variety $A'$ over $k_0$ with good reduction, its model of Proposition~\ref{prop:15.28} and frames of
Proposition~\ref{prop:15.29}, write $G'$ and $H'$ for its groups.  The torus $H'$ acts on $G'$ by left multiplication with
closed orbits, the cosets $H'g$, and trivial stabilizers; so every point is stable, and the quotient $H'\backslash G'$ is the
affine variety with coordinate ring $k_0[G']^{H'}$, whose points are the cosets $H'g$, of dimension $\dim G'-\dim H'$
\cite[Theorem~1.24, Definition~1.25 and Proposition~1.26, pp.~8--9]{Bri10}, the dimension because every fibre is a coset,
of dimension $\dim H'$ \cite[Proposition~1.11, p.~4]{Bri10} (these are stated over $\C$; the proofs hold over any
algebraically closed field of characteristic zero).
A \emph{reading function} is a function $T\mapsto\xi(T^{-1}s^0)$ on $G'$, for a special tensor $s$ and a $k_0$-linear form $\xi$; it is invariant
under left translation by $H'$.

\begin{lemma}\label{lem:20.2}
The reading functions span $k_0[G']^{H'}$.
\end{lemma}

\begin{proof}
Every regular function $\phi$ on $G'$ is a matrix coefficient $T\mapsto\xi'(T^{-1}w)$ of a finite-dimensional algebraic representation $W'$ of
$G'$, namely of the span of the left translates of $\phi$, and since $V$ is a faithful representation of the reductive group $G'$, every such
representation is a direct summand of a finite direct sum of spaces $T^{a,b}(V)$ \cite[I, Proposition~3.1(a), p.~40, and
II, Proposition~2.23, p.~141]{DMOS82}.
Extend $\xi'$ by zero on a complement.  Decompose $w=\sum_\chi w_\chi$ into weight vectors of $H'$.  Left translation by $t\in H'$ sends the matrix
coefficient of $w_\chi$ to $\chi(t)^{-1}$ times itself, and the sum of the isotypic parts of $k_0[G']$ under left translation by $H'$ is direct; so if
$\phi$ is invariant, $\phi$ is the matrix coefficient of $w_0$, which lies in $\bigoplus T^{a,b}(V)^{H'}$.  By Proposition~\ref{prop:15.28}(a),
condition (ii), and Corollary~\ref{cor:15.25}, $T^{a,b}(V)^{H'}$ is spanned by the $s^0_Z$, $Z\in\mathcal Z^a$, if $a=b$, and is zero
otherwise.  This is where Lemma~\ref{lem:15.19} enters the conclusion.
\end{proof}

\begin{proposition}\label{prop:20.3}
For the variety $B$ of \S\ref{sec:17}, assertions \textup{(a)}, \textup{(b)} and \textup{(c)} of Theorem~\textup{\ref{thm:13.2}} hold with
$G_B$, $H_B$, $\mathcal P(B)$ in place of $G_A$, $H_C$, $\mathcal P(A)$.
\end{proposition}

\begin{proof}
(c) is Proposition~\ref{prop:20.1}.  For (a), let $\phi$ be a regular function on $H_B\backslash G_{B,k_0}$, defined over $k_0$, that vanishes at
the image of $x$.  By Lemma~\ref{lem:20.2}, $\phi(T)=\sum_ic_i\xi_i(T^{-1}s_i^0)$ with $c_i\in k_0$; this is $P_0(\mathfrak z(T))$ for the list
$\mathfrak z$ of the readings $\xi_i(x^{-1}s_i^0)$ and the linear polynomial $P_0=\sum_ic_iX_i$.  If $\phi\ne0$, $P_0$ does not vanish on
$\mathcal O_{\mathfrak z}$, and Proposition~\ref{prop:20.1} gives $\phi(x)=P_0(\mathfrak z)\ne0$.  So $\phi=0$.  For (b), by (a) the evaluation at the
image of $x$ is an injective homomorphism from $k_0[H_B\backslash G_B]$ to $\Cp$; its image is the algebra generated by the readings, since by
Lemma~\ref{lem:20.2} the reading functions span the source and their values are the readings.  So $\mathcal P(B)$ is isomorphic to the
coordinate ring of the irreducible variety $H_B\backslash G_B$, and its fraction field has transcendence degree $\dim G_B-\dim H_B$.
\end{proof}

\begin{remark}\label{rem:20.4}
The identification $\iota_\crys$ of Proposition~\ref{prop:15.28}(b) is unique up to an automorphism of the model over $\Cp$ that fixes every
$s^0_Z$, that is, up to an element of $H_B(\Cp)$, since a reductive group is the subgroup fixing the tensors it fixes \cite[I,
Proposition~3.1(c), p.~40]{DMOS82}; and the frames of Proposition~\ref{prop:15.29} are unique up to elements $g'$ of $G_B(k_0)$ on the de
Rham side and $g$ on the special side.  Such a change replaces $x$ by $g^{-1}xg'$ and $H_B$ by $g^{-1}H_Bg$, so the image of $x$ moves by the
isomorphism $H_B\backslash G_B\to(g^{-1}H_Bg)\backslash G_B$, $H_By\mapsto g^{-1}H_Byg'$, which is defined over $k_0$ and preserves genericity
over $k_0$, and the readings, which are invariant under $H_B$, are defined up to $k_0$-linear changes.
\end{remark}

\subsection{Passage to the original variety and to summands}

\emph{Proof of Theorem~\textup{\ref{thm:13.2}}.}  Let $A$ be as in the theorem, and $B=D_0\times D_0$ as in \S\ref{sec:17}.  The fixed rational
isogeny between $D_0$ and $A\times R$ and the projection onto the first copy of $D_0$ make $V_A$ a direct summand of $V_B$, cut out by a Hodge
idempotent $\epsilon_A\in\End^0(B)$, in every realization and compatibly with the comparisons, since the comparison of Berthelot and Ogus is
functorial for homomorphisms of abelian schemes, and the reduction of $\epsilon_A$ is a special endomorphism; the isogeny is used on fixed objects
only, and it commutes with specialization.  The frames of Proposition~\ref{prop:15.29} for $B$ induce on this summand frames with the properties of
Proposition~\ref{prop:15.29} for $A$, after a fixed rational change of the Betti basis, and in them $x_A$ is the restriction of $x_B$.  A
special tensor of $A$ is a special tensor of $B$ in the corresponding summand, so every reading of $A$ is a fixed $k_0$-linear combination of
readings of $B$, and $\mathcal P(A)\subseteq\mathcal P(B)$.

Restriction to the summand maps $G_B$ onto $G_A$: the image is a subgroup defined over $\Q$ whose real points contain the image of $\C^\times$ for $A$,
so it contains $G_A$, and $G_B$ lies in the product of the Mumford--Tate groups of $A$ and $R$, so the image lies in $G_A$.  It maps $H_B$ onto
$H_C$: the restriction of the Frobenius of the reduction of $B$ is that of the reduction of $A$, the image of the Zariski closure of the group it
generates is closed and is the Zariski closure of the image group, and the identity components correspond.  So the induced morphism
$H_B\backslash G_B\to H_C\backslash G_A$ is surjective.

(a) A regular function on $H_C\backslash G_A$ defined over $k_0$ that vanishes at the image of $x_A$ pulls back to one on $H_B\backslash G_B$ that vanishes at
the image of $x_B$; it is zero by Proposition~\ref{prop:20.3}, hence so is the function, by surjectivity.  (b) follows from (a) as in the proof of
Proposition~\ref{prop:20.3}, using Lemma~\ref{lem:20.2} for $A$ and its model.  (c) A list of readings of $A$ is a list of readings
of $B$ up to fixed $k_0$-linear changes, and $\mathfrak z(T_B)=\mathfrak z(T_A)$ when $T_A$ is the restriction of $T_B$; since $G_B(k_0)\to G_A(k_0)$ is
surjective, the two orbit closures agree, and Proposition~\ref{prop:20.1} gives the measure and the ideal.  (d) For $N=\epsilon\bigoplus_iT^{a_i,b_i}(V)$, the
group $G_N$ is the image of $G_A$ and $H_N$ that of $H_C$, so $H_C\backslash G_A\to H_N\backslash G_N$ is surjective and (a) follows as above.  The space $N$
is a faithful representation of $G_N$, and the $H_N$-invariants in the spaces $T^{a',b'}(N)$ are $H_C$-invariants in direct summands of tensor spaces of
$V$, so they are spanned by special tensors (Corollary~\ref{cor:15.25}); the proof of Lemma~\ref{lem:20.2} applies to $N$, which gives
(b), and (c) follows as for $A$.  The dimension in (b) is the dimension of the homogeneous space.  \qed

\subsection{Special endomorphisms suffice after one fixed enlargement}
\label{sec:20.4}

\begin{proposition}\label{prop:20.5}
Let $B=D_0\times D_0$ be the variety of \S\ref{sec:17}, with the frames of Proposition~\textup{\ref{prop:15.29}}, and let
$a^{(1)},\dots,a^{(t)}$ be a basis of $\mathcal S=\End^0(C)$.  The orbit of the tuple $(a^{(u)})_u$ under $T\mapsto(T^{-1}a^{(u)}T)_u$, $T\in G_B$, is
closed in the space of tuples of matrices, and its stabilizer is exactly $H_B$.  Consequently every reading of a special tensor of $B$, and every
reading of $A$, is a polynomial over $k_0$ in the entries of the matrices $x^{-1}a^{(u)}x$, $1\le u\le t$.
\end{proposition}

The enlargement is fixed before any tensor word or the degree of any polynomial is specified.  The proposition makes no claim that the
endomorphisms of the reduction of $A$ itself generate the algebra of readings of $A$.

\begin{proof}
\emph{Closedness.}  Step~2 of the proof of Lemma~\ref{lem:15.31} shows that the orbit of $(a^{(u)})_u$ together with $\pi_1$ is closed.  As
$\pi_1\in\mathcal S$ is a fixed linear combination of the $a^{(u)}$, the orbit of $(a^{(u)})_u$ is the image of that orbit under a projection that is
an isomorphism on it, inverse to the linear map adjoining $\pi_1$; so it is closed.

\emph{The stabilizer.}  The stabilizer is $G\cap\mathcal S'$, where $\mathcal S'=\bigoplus_\chi k_0^\times1_\chi$ is the group of units of the commutant of
$\mathcal S\otimes k_0=\bigoplus_\chi\End(V_\chi)$, the torus of block scalars; it contains $H$, since $H$ acts on $V_\chi$ by $\chi$.  Conversely let $y\in
G(k_0)$ be a block scalar.  Its restriction to the first copy of $V_R$ lies in the torus $T_R$ and is constant on lines with the same profile, since
those lie in the same $V_\chi$ (Lemma~\ref{lem:17.1}); and it determines $y$, since every $V_\chi$ meets that copy.  If $c\in D$ there is one
profile, $y$ is a homothety and lies in $H$.  Otherwise, by \S\ref{sec:17.3}, the characters of $T_R$ form the lattice spanned by the
Hodge functions of lines, with basis the reference function $1_{\Psi_\emptyset}$ and the flip differences $\delta_{ji}=1_{t_jh_i}-1_{ct_jh_i}$; they span,
because every CM type is the reference plus the sum of its flips, and they are independent, by their supports.  A character
$n_*1_{\Psi_\emptyset}+\sum c_{ji}\delta_{ji}$ is trivial on the restriction of $H$ if and only if $n_*=0$ and $\sum_ic_{ji}=0$ for every $j$: the
homotheties lie in $H$, have weight one on lines and weight zero on the $\delta_{ji}$; and on $H$ the character $\delta_{ji}$ restricts to $r_{j0}$,
independently of $i$, and the $r_{j0}$ are multiplicatively independent on $H$ (proof of Proposition~\ref{prop:18.6}).  So the characters
trivial on the restriction of $H$ form the lattice generated by the differences $\delta_{ji}-\delta_{ji'}$, which are differences of characters of
lines with the same profile.  These take the value one at $y$.  As the restriction of $H$ is a torus, it is the intersection of the kernels of the
characters trivial on it, so the restriction of $y$ lies in the restriction of $H$; there is no residual finite group.  Choose $h\in H(k_0)$ with
the same restriction; $y$ and $h$ are block scalars that agree on a vector of each $V_\chi$, so $y=h$.

\emph{Coordinate ring.}  In characteristic zero the orbit map induces an isomorphism of $H\backslash G$ onto the orbit
\cite[Theorem~1.16 and its proof, and Definition~1.17, p.~6]{Bri10} (stated over $\C$; the proof holds over any algebraically
closed field of characteristic zero), which is closed, hence affine, with coordinate ring generated by the entries of the tuple.
So $k_0[H\backslash G]$ is generated by the functions $T\mapsto(T^{-1}a^{(u)}T)_{\alpha\beta}$.  A reading of a special tensor of $B$ is the value at $x$
of an $H$-invariant regular function on $G$ (Lemma~\ref{lem:20.2}), hence of a polynomial over $k_0$ in these functions.  For $A$, use the
fixed isogeny and splitting of the proof of Theorem~\ref{thm:13.2}.  Each such polynomial identity is defined over a finite extension of $\Q$ in
$k_0$, so for a fixed list the degrees and heights of the coefficients obey the same rules as in Theorem~\ref{thm:13.2}(c).
\end{proof}

\section{The complex multiplication case in the framework of Ancona and Fr\u{a}\c{t}il\u{a}}
\label{sec:21}

The author's earlier paper proves the following statement in the framework of \cite[\S2]{AF25}.  We use the notation of
\S\ref{sec:2.10}: $\cP_p(\langle M\rangle)$ for the algebra of $p$-adic periods of the category generated by $M$, and $\cH_M$ for the homogeneous space of
$p$-adic periods.  For this statement only, the following hypotheses are those of \cite[\S1.2 and \S3.4, pp.~2 and~7]{Bak26b}.

Let $K\subset k_0$ be a Galois CM field, unramified at $p$, with complex conjugation $c\in\Gal(K/\Q)$, let $s\in\Gal(K/\Q)$ be the Frobenius of the
prime of $K$ determined by $k_0\hookrightarrow\Cp$, and put $D_K=\langle s\rangle$.  Let $\mathcal C_K$ be the Tannakian category of motives over $k_0$
with rational coefficients in the framework of \cite[\S2, (3) and (5)--(8)]{AF25}, generated by the objects $h^1(A)$, for abelian varieties $A$ over
$k_0$ with good reduction at the place determined by $k_0\hookrightarrow\Cp$ that are isogenous to a product of abelian varieties with complex
multiplication by CM fields isomorphic to subfields of $K$, and by the Tate object \cite[Definition~6.1, p.~21]{Bak26b}.  As there, the sign
K\"unneth condition and equality of homological and numerical equivalence are assumed for the tensor categories used, including auxiliary objects, with
crystalline homological equivalence in characteristic $p$, together with the assumptions of \cite[\S3.4]{Bak26b} on the joint category and its
specialization, including the auxiliary CM types used there.

\begin{proposition}[{\cite[Theorem~1, p.~2]{Bak26b}}]\label{prop:21.1}
Let $M$ be an object of $\mathcal C_K$.  Then $M$ is unramified above $p$ and $\cH_M$ is irreducible.  Moreover
\[
  \trdeg_{k_0}\cP_p(\langle M\rangle)=\dim\cH_M
\]
if at least one of the following holds:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dim\cH_M\le2$;
\item $c\in D_K$, that is, $s^a=c$ for some $a\ge1$;
\item $|D_K|=2$;
\item $D_K=1$, that is, $p$ splits completely in $K$.
\end{enumerate}
\end{proposition}

The hypotheses above restrict only Proposition~\ref{prop:21.1}.  Theorem~\ref{thm:13.2} is stated in terms of Hodge tensors and does not use the
framework of \cite[\S2]{AF25}.

\section{The Hesse pencil in its Fermat disc}
\label{sec:22}

In this section $k_0=\Qbar$ with the embeddings of \S\ref{sec:1.1}, realizations are
covariant as in \S\ref{sec:13.1}, and $|\cdot|_p$ is the absolute value on $\Cp$
with $|p|_p=p^{-1}$.  We apply Theorem~\ref{thm:13.2} to the product of the Fermat cubic with
a fibre of the Hesse pencil in the residue disc of the Fermat cubic.  The transport between the two
fibres is given by two hypergeometric series, and the theorem determines all algebraic relations
among their values.  The symbols introduced below are local to this section; the parameter of the
pencil is written $\mu$, its Euler operator $\vartheta=\mu\,d/d\mu$.

\subsection{The statement}
\label{sec:22.1}

For a commutative ring $R$ in which $3$ is invertible and $\mu\in R$ with $1-\mu^3\in R^\times$, let
$E_\mu\subset\mathbf P^2_R$ be the plane cubic
\[
  X^3+Y^3+Z^3=3\mu XYZ ,
\]
with the point $O=(1:-1:0)$.  It is an elliptic curve over $R$ with origin $O$
(Lemma~\ref{lem:22.3}).  The fibre $E_0$ is the Fermat cubic.  Let $g_0,g_1\in\Q[[\mu]]$ be
the hypergeometric series
\[
  g_0(\mu)={}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu^3\bigr),\qquad
  g_1(\mu)=\mu\,{}_2F_1\bigl(\tfrac23,\tfrac23;\tfrac43;\mu^3\bigr),
\]
where ${}_2F_1(a,b;c;w)=\sum_{n\ge0}\frac{(a)_n(b)_n}{(c)_n\,n!}w^n$ and $(a)_n=a(a+1)\cdots(a+n-1)$, and
write $\vartheta g_i=\mu\,dg_i/d\mu$.  For a prime $p\ne3$ and $\mu_0\in\Cp$ with $|\mu_0|_p<1$ the four series
$g_0,g_1,\vartheta g_0,\vartheta g_1$ converge at $\mu_0$ (Lemma~\ref{lem:22.13}(e)); if moreover
$p\ge5$ and $|\mu_0|_p\le p^{-1}$, then $g_0(\mu_0)\ne0$, and $g_1(\mu_0)\ne0$ if $\mu_0\ne0$
(Lemma~\ref{lem:22.13}(d)).  For such $\mu_0$ put
\[
  W(\mu_0)=\begin{pmatrix}g_0(\mu_0)&\vartheta g_0(\mu_0)\\ g_1(\mu_0)&\vartheta g_1(\mu_0)\end{pmatrix}.
\]
For $p\ne3$ and $\mu_0\in\Q$ with $0<|\mu_0|_p<1$ the matrix $W(\mu_0)$ lies in $\GL_2(\Qp)$, and it is the
matrix of the crystalline transport from the fibre $E_{\mu_0}$ to the fibre $E_0$ in algebraic bases
of their de Rham cohomology (Lemma~\ref{lem:22.14}).

\begin{theorem}\label{thm:22.1}
Let $p\ne3$ be a prime, and let $\mu_0\in\Q$ with $0<|\mu_0|_p<1$ be such that the elliptic
curve $E_{\mu_0}$ has no complex multiplication over $k_0$.  Put $W=W(\mu_0)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The polynomials $P\in k_0[w_{00},w_{01},w_{10},w_{11}]$ with $P(W)=0$ are the multiples of
  \[
    w_{00}w_{11}-w_{01}w_{10}-\frac{\mu_0}{1-\mu_0^3}.
  \]
  Equivalently, $\det W=\mu_0/(1-\mu_0^3)$, and every polynomial with coefficients in $k_0$ that
  vanishes at $W$ vanishes at $W\gamma$ for every $\gamma\in\SL_2(\Cp)$.
\item The three numbers $g_0(\mu_0)$, $g_1(\mu_0)$ and $\vartheta g_0(\mu_0)$ are algebraically
  independent over $k_0$.
\item Let $K_\Phi=k_0\bigl(\vartheta g_0(\mu_0)/g_0(\mu_0),\ \vartheta g_1(\mu_0)/g_1(\mu_0)\bigr)\subset\Cp$
  (the quotients are defined, since $g_0(\mu_0)g_1(\mu_0)\ne0$ by \textup{(2)}).
  Then $\trdeg_{k_0}K_\Phi=2$, and $g_0(\mu_0)$ is transcendental over $K_\Phi$.
\end{enumerate}
\end{theorem}

The proof is in \S\ref{sec:22.6}.  It uses Theorem~\ref{thm:13.2} for the abelian surface
$E_0\times E_{\mu_0}$, through the last sentence of its part~(c), applied to the readings of one
special endomorphism of the reduction, the endomorphism $(y_1,y_2)\mapsto(0,y_1)$ of the square of the
Fermat cubic over $\F_p$.
It uses also the frames of Proposition~\ref{prop:15.29}, in which that sentence is stated, and
Lemma~\ref{lem:15.26}, only to identify the special tensors of the reductions of the two projections.

The hypothesis on $E_{\mu_0}$ holds at $\mu_0=p/(p+1)$
(Proposition~\ref{prop:22.5}), and $|p/(p+1)|_p=p^{-1}$.  So for every prime $p\ne3$ the
numbers
\[
  {}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu_0^3\bigr),\qquad
  \mu_0\,{}_2F_1\bigl(\tfrac23,\tfrac23;\tfrac43;\mu_0^3\bigr),\qquad
  \Bigl(\mu\frac{d}{d\mu}\,{}_2F_1\bigl(\tfrac13,\tfrac13;\tfrac23;\mu^3\bigr)\Bigr)\Big|_{\mu=\mu_0},
  \qquad \mu_0=\frac p{p+1},
\]
are algebraically independent over $k_0$, by Theorem~\ref{thm:22.1}(2).

\begin{remark}\label{rem:22.2}
Put $\tau(\mu_0)=g_1(\mu_0)/g_0(\mu_0)$.  The map $(a,b,c)\mapsto(a,b/a,c)$ is birational, so
Theorem~\ref{thm:22.1}(2) is equivalent to the algebraic independence over $k_0$ of $\tau(\mu_0)$,
$g_0(\mu_0)$ and $\vartheta g_0(\mu_0)$; in particular $\tau(\mu_0)$ is transcendental.  The
independence is that of $\tau(\mu_0)$ from $g_0(\mu_0)$ and $\vartheta g_0(\mu_0)$: the number
$\tau(\mu_0)$ is not algebraically independent of the pair $\bigl(g_0(\mu_0),g_1(\mu_0)\bigr)$, being
their ratio.
\end{remark}

\subsection{The pencil}
\label{sec:22.2}

Let $R_0=\Z[\tfrac13][\mu][(1-\mu^3)^{-1}]$, $S=\Spec R_0$, and let $E\subset\mathbf P^2_S$ be the
closed subscheme defined by $F=X^3+Y^3+Z^3-3\mu XYZ$.  Its fibre at a point $\mu=\mu_1$ is the curve
$E_{\mu_1}$ above.

\begin{lemma}\label{lem:22.3}
The morphism $E\to S$ is proper and smooth, its fibres are geometrically connected smooth plane cubics,
and $O=(1:-1:0)$ is a section.  So $E$ is an elliptic curve over $S$ with origin $O$, and an abelian
scheme of relative dimension one over $S$.
\end{lemma}

\begin{proof}
Let $k$ be a field in which $3$ is invertible and $\mu_1\in k$ with $\mu_1^3\ne1$.  Since
$XF_X+YF_Y+ZF_Z=3F$ and $3\in k^\times$, a point of $\mathbf P^2_{\bar k}$ is a singular point of
$E_{\mu_1}$ if and only if $F_X=F_Y=F_Z=0$ there, that is
\[
  X^2=\mu_1YZ,\qquad Y^2=\mu_1XZ,\qquad Z^2=\mu_1XY .
\]
If $XYZ\ne0$, multiplying the three equations gives $(XYZ)^2=\mu_1^3(XYZ)^2$, so $\mu_1^3=1$, which is
excluded.  If $X=0$, the second and third equations give $Y=Z=0$, which is not a point; by symmetry
the same holds if $Y=0$ or $Z=0$.  So every fibre is a smooth plane cubic, hence a geometrically
connected smooth curve of genus one.  The subscheme $E$ is locally principal, cut out by $F/X^3$, $F/Y^3$, $F/Z^3$
on the three standard charts; the polynomial $F$ is nonzero in every fibre and $\mathbf P^2$ over a field is
integral, so every fibre of $E$ is an effective Cartier divisor, and $E$ is a relative effective Cartier divisor in
$\mathbf P^2_S$ \cite[Tag~062Y]{Stacks}, hence flat over $S$
\cite[Tag~062T]{Stacks}; being flat, of finite presentation, with smooth fibres, and proper, $E\to S$
is smooth \cite[Tag~01V8]{Stacks} and proper.  The point $O$ lies on every fibre, since $1+(-1)^3+0=0$ and
$XYZ=0$ there.  So $E$, with the section $O$, is an elliptic curve over $S$ in the sense used here: a proper
smooth morphism whose geometric fibres are connected curves of genus one, together with a section.  The curve $E$ is projective and flat over the noetherian scheme $S$, its geometric fibres are smooth
connected curves of genus one, and $O$ is a section.  So $J=\mathrm{Pic}^0_{E/S}$ exists and is a
projective abelian scheme of relative dimension one over $S$ \cite[Theorem~4.8, Exercise~5.23 with its answer, and Remark~5.26]{Kle05},
and the Abel map $x\mapsto[\cO_E(x)]$ is a closed embedding of $E$ into $\mathrm{Pic}_{E/S}$
\cite[Exercise~4.13 with its answer]{Kle05}.  Composed with translation by the class of $\cO_E(-O)$, an automorphism of
$\mathrm{Pic}_{E/S}$, it is a closed embedding $\alpha$ with $\alpha(O)=0$; as each fibre $E_s$ is connected and
contains $O_s$, $\alpha(E)$ lies in the open subscheme $J$, so $\alpha\colon E\to J$ is a closed embedding
(compare \cite[Answer to Exercise~5.23]{Kle05}, over a field).  For each
$s\in S$, $\alpha_s$ embeds the integral curve $E_s$ as a closed subscheme of the integral curve $J_s$, so
$\alpha_s$ is an isomorphism.  Let $\mathcal I$ be the ideal of $\alpha(E)$ in $\cO_J$.  Since $E$ is flat over
$S$, $\mathcal I\otimes\kappa(s)$ is the ideal of $\alpha_s(E_s)$ in $\cO_{J_s}$, which is zero; as $\mathcal I$ is
coherent, Nakayama's lemma gives $\mathcal I=0$, and $\alpha$ is an isomorphism.  Transport of structure makes
$E$ an abelian scheme of relative dimension one over $S$ with origin $O$.
\end{proof}

\begin{lemma}\label{lem:22.4}
Let $k$ be a field of characteristic zero and $\mu_1\in k$ with $\mu_1^3\ne1$; put $d=1-\mu_1^3$.  The
linear substitution
\[
  X=\tfrac12\bigl(12d\,r+\mu_1s+\tfrac13w\bigr),\qquad
  Y=\tfrac12\bigl(12d\,r+\mu_1s-\tfrac13w\bigr),\qquad
  Z=-s,
\]
whose determinant is $2(\mu_1^3-1)\ne0$, carries $X^3+Y^3+Z^3-3\mu_1XYZ$ to $d$ times
\[
  w^2r-\bigl(s^3-27\mu_1^2s^2r-216\mu_1d\,sr^2-432d^2r^3\bigr),
\]
and the point $(s:w:r)=(0:1:0)$ to $O$.  So $E_{\mu_1}$ is isomorphic over $k$, with $O$ going to the
point at infinity, to the Weierstrass curve $w^2=s^3+a_2s^2+a_4s+a_6$ with $a_2=-27\mu_1^2$,
$a_4=-216\mu_1d$, $a_6=-432d^2$, whose invariants
$c_4=16(a_2^2-3a_4)$ and $\Delta=16(a_2^2a_4^2-4a_4^3-4a_2^3a_6-27a_6^2+18a_2a_4a_6)$ are
\[
  c_4=2^43^4\mu_1(\mu_1^3+8),\qquad \Delta=2^{12}3^9(\mu_1^3-1)^3 .
\]
Hence the $j$-invariant of $E_{\mu_1}$ is
\[
  j(E_{\mu_1})=\frac{c_4^3}{\Delta}=\frac{27\,\mu_1^3(\mu_1^3+8)^3}{(\mu_1^3-1)^3}.
\]
\end{lemma}

\begin{proof}
Substituting, $X+Y=12dr+\mu_1s$ and $X-Y=\frac13w$, and expanding $X^3+Y^3=(X+Y)^3-3XY(X+Y)$ with
$XY=\frac14\bigl((X+Y)^2-(X-Y)^2\bigr)$ gives the stated identity of cubic forms; the determinant and
the image of $(0:1:0)$, namely $(\tfrac16:-\tfrac16:0)=O$, are direct.  The values of $c_4$ and
$\Delta$ follow from $a_2^2-3a_4=3^4\mu_1(9\mu_1^3+8d)=3^4\mu_1(\mu_1^3+8)$ and a direct expansion of
$\Delta$.  The $j$-invariant of a Weierstrass equation is $c_4^3/\Delta$, and $j$ does not depend on
the Weierstrass equation chosen for an elliptic curve \cite[Chapter~II, Theorem~2.4]{Mil06}.
\end{proof}

\begin{proposition}\label{prop:22.5}
For every prime $p$, the elliptic curve $E_{p/(p+1)}$ over $\Q$ has no complex
multiplication over $k_0$.
\end{proposition}

\begin{proof}
Put $\mu_1=p/(p+1)$, so that $\mu_1^3\ne1$ and $1-\mu_1^3=(3p^2+3p+1)/(p+1)^3$.  Since
$p^3+8(p+1)^3=9p^3+8(3p^2+3p+1)$, Lemma~\ref{lem:22.4} gives
\[
  j(E_{\mu_1})=-\frac{27\,p^3\bigl(9p^3+8(3p^2+3p+1)\bigr)^3}{(p+1)^3(3p^2+3p+1)^3}.
\]
Let $q$ be a prime dividing $3p^2+3p+1>1$.  Since $3p^2+3p+1=3p(p+1)+1$, the prime $q$ divides none
of $3$, $p$ and $p+1$, and $9p^3+8(3p^2+3p+1)\equiv9p^3\not\equiv0\pmod q$.  So $v_q(j(E_{\mu_1}))
=-3v_q(3p^2+3p+1)<0$.

Suppose that $E_{\mu_1}$ had complex multiplication over $k_0$.  Its endomorphisms are defined over a
number field $L$, and an abelian variety with complex multiplication has potentially good reduction
at every place \cite[\S5, Theorem~6(a)]{ST68}; for an elliptic curve this means that its $j$-invariant
is integral at every place \cite[\S2]{ST68}.  But $j(E_{\mu_1})\in\Q$ has negative valuation at $q$.  This
contradiction proves the proposition.
\end{proof}

\subsection{The Picard--Fuchs equation and its two solutions}
\label{sec:22.3}

Let $S_\Q=S\otimes\Q=\Spec\Q[\mu][(1-\mu^3)^{-1}]$ and $\mathcal H=H^1_\dR(E/S_\Q)$, a locally free
$\cO_{S_\Q}$-module of rank two, with the Gauss--Manin connection $\nabla$ of Katz and Oda
\cite{KO68}, defined as in Step~2 of the proof of Lemma~\ref{lem:4.1}.  Write $\partial=d/d\mu$
and $\nabla_\vartheta=\mu\nabla_\partial$.  For a section $m$ of $\mathcal H$ and a point $\mu_1$ of
$S_\Q$ we write $m_{\mu_1}$ for its image in $H^1_\dR(E_{\mu_1})$; de Rham cohomology of $E/S_\Q$
commutes with base change (Step~2 of the proof of Lemma~\ref{lem:4.1}, paragraph
\emph{Base change}).

In this subsection $T$ denotes either $S_\Q$, or $\Spec k$ for a field $k$ of characteristic zero
together with $\mu_1\in k$, $\mu_1^3\ne1$, that is, a morphism $\mu_1\colon\Spec k\to S_\Q$, which we
call a point of $S_\Q$ with values in $k$.  Write $F_T$ for the image of
$F$ in $\cO(T)[X,Y,Z]$ (so $F_T=F_{\mu_1}=X^3+Y^3+Z^3-3\mu_1XYZ$ in the second case),
$P_T=\mathbf P^2_T$, $E_T=V_+(F_T)\subset P_T$, $U_T=P_T\smallsetminus E_T=D_+(F_T)$, and
$j\colon U_T\to P_T$, $i\colon E_T\to P_T$ for the inclusions.  We drop $T$ from the notation when
$T=S_\Q$.  By Lemma~\ref{lem:22.3} and base change, $E_T\to T$ is proper and smooth with
geometrically connected fibres of genus one.  Let
$\Omega=X\,dY\wedge dZ+Y\,dZ\wedge dX+Z\,dX\wedge dY$, which is invariant under cyclic permutation of
$X,Y,Z$.  In the chart $Z\ne0$ we use the coordinates $x=X/Z$, $y=Y/Z$ and put
$f=F_T(x,y,1)$; for a homogeneous $A$ we put $a=A(x,y,1)$.

\begin{lemma}\label{lem:22.6}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U_T$ is affine, with $\cO(U_T)$ the degree-zero part of $\cO(T)[X,Y,Z][F_T^{-1}]$.
\item For $k\ge1$ and $A\in\cO(T)[X,Y,Z]$ homogeneous of degree $3k-3$ there is a unique relative
  $2$-form on $U_T$, written $A\Omega/F_T^k$, whose restriction to $U_T\cap\{Z\ne0\}$ is
  $a\,dx\wedge dy/f^k$, and similarly in the other two charts after a cyclic permutation of the
  variables.  The sheaf $\Omega^2_{U_T/T}$ is free on $\Omega/F_T$, and every element of
  $\Gamma(U_T,\Omega^2_{U_T/T})$ is $A\Omega/F_T^k$ for some such $k$ and $A$.
\item $H^2_\dR(U_T/T)=\Gamma(U_T,\Omega^2_{U_T/T})\big/d\,\Gamma(U_T,\Omega^1_{U_T/T})$.
\item For a point $\mu_1$ of $S_\Q$ with values in a field $k$, restriction of forms
  $H^2_\dR(U/S_\Q)\to H^2_\dR(U_{\mu_1}/k)$ carries $[A\Omega/F^k]$ to $[A(\mu_1)\Omega/F_{\mu_1}^k]$, where
  $A(\mu_1)$ is $A$ with $\mu$ replaced by $\mu_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The standard open $D_+(F_T)$ of $\operatorname{Proj}\cO(T)[X,Y,Z]$ is affine with that ring
\cite[Tags~01MB and~01M7]{Stacks}.

(b) Let $C\subset\A^3_T$ be the open subscheme $F_T\ne0$ and $\pi\colon C\to U_T$ the projection.  On
$C\cap\{Z\ne0\}$ the functions $(x,y,Z)$ are coordinates over $T$, and $C\cap\{Z\ne0\}\cong
(U_T\cap\{Z\ne0\})\times_T\mathbf G_{m,T}$, with $\pi$ the first projection; so $\pi^*$ is injective
on forms, relative or absolute, over every open subset of this chart.  Substituting $X=xZ$, $Y=yZ$
gives, as absolute forms on $C\cap\{Z\ne0\}$,
\[
  \Omega=Z^3\,dx\wedge dy,\qquad F_T=Z^3f,\qquad A=Z^{3k-3}a,\qquad\text{so}\qquad
  \frac{A}{F_T^k}\,\Omega=\frac{a}{f^k}\,dx\wedge dy .
\]
By cyclic symmetry the same holds in the charts $X\ne0$ and $Y\ne0$.  Hence the three chart forms
have the same pull-back $(A/F_T^k)\Omega$ to $C$, so they agree on the overlaps, by injectivity of
$\pi^*$, and glue; this gives existence, and uniqueness is clear.  On $U_T\cap\{Z\ne0\}=\Spec\cO(T)[x,y][f^{-1}]$
the relative $2$-forms are free on $dx\wedge dy$, and $f$ is a unit there, so $\Omega/F_T=dx\wedge dy/f$
is a generator; likewise in the other charts.  So $\Omega^2_{U_T/T}$ is free on $\Omega/F_T$, and by
(a) every global section is $(B/F_T^m)\,\Omega/F_T=B\Omega/F_T^{m+1}$ with $B$ homogeneous of degree
$3m$, $m\ge0$.

(c) $U_T\to T$ is a morphism of affine schemes, so $H^q_\dR(U_T/T)$ is the cohomology of the complex
of global relative forms \cite[Tag~0FLW]{Stacks}, and $\Omega^3_{U_T/T}=0$ since $U_T\to T$ is smooth
of relative dimension two.

(d) In each chart the restriction carries $a\,dx\wedge dy/f^k$ to $a(\mu_1)\,dx\wedge dy/f_{\mu_1}^k$.
\end{proof}

\begin{lemma}\label{lem:22.7}
Let $\nabla$ also denote the Gauss--Manin connection of Katz and Oda on $H^2_\dR(U/S_\Q)$.  For $k\ge1$ and
$A\in\cO(S_\Q)[X,Y,Z]$ homogeneous of degree $3k-3$,
\[
  \nabla_\partial\bigl[A\Omega/F^k\bigr]=\bigl[\partial_\mu(A/F^k)\,\Omega\bigr],
\]
where $\partial_\mu$ differentiates the coefficients, so that $\partial_\mu(A/F^k)\Omega=
(\partial_\mu A)\Omega/F^k-kA(\partial_\mu F)\Omega/F^{k+1}$.
\end{lemma}

\begin{proof}
Here $\Omega^1_{S_\Q/\Q}$ is free on $d\mu$, so $F^2=0$ in the filtration by base degree, and since
$\Omega^3_{U/S_\Q}=0$ every absolute $3$-form on $U$ lies in $F^1=d\mu\wedge\Omega^2_{U/\Q}$.  All the
complexes in the sequence $0\to\mathrm{gr}^1\to F^0/F^2\to\mathrm{gr}^0\to0$ of Step~2 of the proof of
Lemma~\ref{lem:4.1} for $U/S_\Q$ (the analogue of~\eqref{eq:4.2}) are complexes of quasi-coherent modules on the
affine scheme $U$, so their hypercohomology is the cohomology of global sections
\cite[Tags~01XB and~0FLW]{Stacks}, and the connecting homomorphism is computed on global forms: lift
$\omega\in\Gamma(U,\Omega^2_{U/S_\Q})$ to an absolute form $\tilde\omega$, write
$d\tilde\omega=d\mu\wedge\tilde\theta$, and then $\nabla_\partial[\omega]$ is the class of the image of
$\tilde\theta$ in $\Gamma(U,\Omega^2_{U/S_\Q})$.  (This is the identification of Step~2 of the proof of
Lemma~\ref{lem:4.1}, under which $\nabla(a\omega)=da\otimes\omega+a\nabla\omega$.)

For $\omega=A\Omega/F^k$ take for $\tilde\omega$ the absolute form that is $a\,dx\wedge dy/f^k$ in the
chart $Z\ne0$ and is given by the cyclically permuted formula in the other charts; these glue by the
argument of Lemma~\ref{lem:22.6}(b), applied to absolute forms.  In the chart $Z\ne0$, where $a$ and
$f$ are polynomials in $x,y,\mu$,
\[
  d\tilde\omega=d\Bigl(\frac a{f^k}\Bigr)\wedge dx\wedge dy=d\mu\wedge\partial_\mu\Bigl(\frac a{f^k}\Bigr)\,dx\wedge dy,
\]
and $\partial_\mu(a/f^k)\,dx\wedge dy$ is the chart form of $\partial_\mu(A/F^k)\Omega$, since
dehomogenization commutes with $\partial_\mu$.  The same holds in the other charts, so
$\tilde\theta=\partial_\mu(A/F^k)\Omega$ as absolute forms, and its image in relative forms gives the
formula.
\end{proof}

The residue map of Griffiths \cite{Gri69} has the following algebraic form, which is all that we use
(compare \cite[p.~94, \emph{Residues}, and Theorem~(1.18)]{Kat68}, over a field).  We construct it
from the de Rham complex with logarithmic poles of \cite[Tag~0FMU]{Stacks}, whose sign convention
for the residue we follow.

\begin{lemma}\label{lem:22.8}
There is an $\cO(T)$-linear map $\Res_T\colon H^2_\dR(U_T/T)\to H^1_\dR(E_T/T)$, written $\Res$ when
$T=S_\Q$ and $\Res_{\mu_1}$ when $T$ is a point $\mu_1$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Surjectivity.)}  $\Res_T$ is surjective.
\item \textup{(Base change.)}  For a point $\mu_1$ of $S_\Q$ with values in a field $k$ and every class
  $\xi\in H^2_\dR(U/S_\Q)$, $(\Res\,\xi)_{\mu_1}=\Res_{\mu_1}(\xi|_{U_{\mu_1}})$.
\item \textup{(Horizontality.)}  $\nabla_\partial\circ\Res=\Res\circ\nabla_\partial$ on $H^2_\dR(U/S_\Q)$.
\item \textup{(The invariant differential.)}  There is a global section $\omega_T$ of $\Omega^1_{E_T/T}$
  which generates it, equal to $dy/f_x$ on $E_T\cap\{Z\ne0,\ f_x\ne0\}$ and to $-dx/f_y$ on
  $E_T\cap\{Z\ne0,\ f_y\ne0\}$, and $\Res_T[\Omega/F_T]$ is the image of $\omega_T$ under
  $H^0(E_T,\Omega^1_{E_T/T})\to H^1_\dR(E_T/T)$.  If $T=\Spec k$, this image spans the line
  $F^1H^1_\dR(E_T/k)=H^0(E_T,\Omega^1_{E_T/k})$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Coordinates.}  In the chart $Z\ne0$ let $V_x$ and $V_y$ be the open subsets where $f_x$,
respectively $f_y$, is invertible.  The points of $E_T\cap\{Z\ne0\}$ lie in $V_x\cup V_y$: at a point of
a fibre $E_{\mu_2}$ where $f=f_x=f_y=0$, the Euler relation $XF_X+YF_Y+ZF_Z=3F$ gives $F_Z=0$ as well,
which is excluded by the proof of Lemma~\ref{lem:22.3}.  On $V_x$ one has $E_T\cap V_x=\{f=0\}$,
and $\Omega^1_{V_x/T}$, which is free on $dx,dy$, is free on $df,dy$, since
$df=f_x\,dx+f_y\,dy$ with $f_x$ a unit; when $T=S_\Q$, $\Omega^1_{V_x/\Q}$ is free on $d\mu,dx,dy$, hence on
$d\mu,df,dy$.  The same holds on $V_y$ with $(f,x)$, and in the other two
charts after a cyclic permutation.  We call these the \emph{coordinates along $E_T$}.

\emph{Step 1: the complex with logarithmic poles.}  The coordinates along $E_T$ verify the two
conditions of \cite[Tag~0FMV]{Stacks} for $E_T\subset P_T$ over $T$, and, when $T=S_\Q$, for $E\subset P$
over $\Q$ (this is also \cite[Tag~0FMY]{Stacks}).  So the complexes $\Omega^\bullet_{P_T/T}(\log E_T)$
and $\Omega^\bullet_{P/\Q}(\log E)$ are defined: $\Omega^p(\log E_T)$ is the subsheaf of
$j_*\Omega^p_{U_T}$ generated by $\Omega^p_{P_T}$ and $d\log f\wedge\Omega^{p-1}_{P_T}$, and there is the
short exact sequence of complexes \cite[Tag~0FMW]{Stacks}
\begin{equation}\label{eq:22.1}
  0\to\Omega^\bullet_{P_T/T}\to\Omega^\bullet_{P_T/T}(\log E_T)\xrightarrow{\ \Res\ }
  i_*\Omega^\bullet_{E_T/T}[-1]\to0,\qquad \Res(\eta'+d\log f\wedge\eta)=\eta|_{E_T},
\end{equation}
for local forms $\eta',\eta$ without poles, the differential of $K[-1]$ being $-d_K$; and likewise over
$\Q$.  In the coordinates $(f,y)$ the sheaf $\Omega^p_{P_T/T}(\log E_T)$ is free on the products of
degree $p$ of $d\log f$ and $dy$.

\emph{Step 2: the logarithmic complex computes the complement.}  We show that the inclusion
$\Omega^\bullet_{P_T/T}(\log E_T)\to j_*\Omega^\bullet_{U_T/T}$ is a quasi-isomorphism; here the
characteristic is zero.  On an affine open $V=\Spec B$ on which $E_T$ is $\{f=0\}$, one has
$\Gamma(V\cap U_T,\Omega^p_{U_T/T})=\Gamma(V,\Omega^p_{P_T/T})[f^{-1}]=\bigcup_mf^{-m}\Gamma(V,\Omega^p_{P_T/T})$,
the forms being $f$-torsion free.  For $m\ge0$ let $W_m\subset j_*\Omega^\bullet_{U_T/T}$ be the subsheaf
that is $f^{-m}\Omega^\bullet_{P_T/T}(\log E_T)$ on such a $V$; it does not depend on $f$, and it is a
subcomplex, since $d(f^{-m}\omega)=f^{-m}(d\omega-m\,d\log f\wedge\omega)$.  Then
$W_0=\Omega^\bullet(\log E_T)$, and $f^{-m}\Omega^\bullet_{P_T}\subset W_m\subset f^{-m-1}\Omega^\bullet_{P_T}$, so
$\bigcup_mW_m=j_*\Omega^\bullet_{U_T/T}$.  As cohomology sheaves commute with filtered unions, it suffices to
show that $W_m/W_{m-1}$ is acyclic for $m\ge1$.  This is local, and trivial off $E_T$.  In coordinates
$(f,y)$ along $E_T$ write a section of $W_m$ as $f^{-m}(d\log f\wedge\alpha+\beta)$ with $\alpha,\beta$
polynomial in $dy$ with coefficients functions; modulo $W_{m-1}=f^{-m}\cdot f\,\Omega^\bullet(\log E_T)$
its class is determined by the restrictions $\bar\alpha=\alpha|_{E_T}$, $\bar\beta=\beta|_{E_T}$, so that
$(W_m/W_{m-1})^p\cong\Omega^{p-1}_{E_T/T}\oplus\Omega^p_{E_T/T}$.  Write $d\alpha=df\wedge\alpha_1+\alpha_2$ with
$\alpha_2$ polynomial in $dy$; then $d\log f\wedge d\alpha=d\log f\wedge\alpha_2$; in the same decomposition
$d\beta=df\wedge\beta_1+\beta_2$ the term
$df\wedge\beta_1=f\,d\log f\wedge\beta_1$ lies in $f\,\Omega^\bullet_{P_T/T}(\log E_T)$ and dies modulo $W_{m-1}$; and
$\alpha_2|_{E_T}=(d\alpha)|_{E_T}=d_{E_T}\bar\alpha$, since restriction commutes with $d$ and kills $df$; and
similarly for $\beta$.  Since $d(d\log f\wedge\alpha)=-d\log f\wedge d\alpha$, the differential of
$W_m/W_{m-1}$ is
\[
  (\bar\alpha,\bar\beta)\longmapsto\bigl(-d_{E_T}\bar\alpha-m\bar\beta,\ d_{E_T}\bar\beta\bigr).
\]
If $(\bar\alpha,\bar\beta)$ is a cocycle, then $\bar\beta=-d_{E_T}\bar\alpha/m$, and $(\bar\alpha,\bar\beta)$ is the
image of $(0,-\bar\alpha/m)$.  So $W_m/W_{m-1}$ is acyclic, as $m$ is invertible.

\emph{Step 3: the map, and \textup{(a)}.}  The morphism $j$ is affine, since $U_T\cap\{X_i\ne0\}=D_+(F_TX_i)$
is affine for each coordinate $X_i$; so $R^qj_*$ vanishes on quasi-coherent modules for $q>0$
\cite[Tag~01XC]{Stacks}, and $H^q_\dR(U_T/T)=H^q(P_T,j_*\Omega^\bullet_{U_T/T})$.  Define $\Res_T$ as the
composite
\begin{multline*}
  H^2_\dR(U_T/T)=H^2(P_T,j_*\Omega^\bullet_{U_T/T})\xleftarrow[\ \sim\ ]{\ \text{Step 2}\ }
  H^2(P_T,\Omega^\bullet_{P_T/T}(\log E_T))\\
  \xrightarrow{\ \Res\ }H^2(P_T,i_*\Omega^\bullet_{E_T/T}[-1])=H^1_\dR(E_T/T).
\end{multline*}
In the long exact sequence of~\eqref{eq:22.1} the next term is
$H^3(P_T,\Omega^\bullet_{P_T/T})=H^3_\dR(\mathbf P^2_{\cO(T)}/\cO(T))$, which is zero
\cite[Tag~0FMJ]{Stacks}.  This proves (a).

\emph{Step 4: base change, \textup{(b)}.}  Let $\iota\colon P_{\mu_1}\to P$ be the inclusion of the fibre.
The coordinates along $E$ restrict to coordinates along $E_{\mu_1}$, the local equation $f$ to
$f_{\mu_1}$, and $d\log f$ to $d\log f_{\mu_1}$.  So restriction of forms maps
$\iota^{-1}\Omega^\bullet_{P/S_\Q}(\log E)$ to $\Omega^\bullet_{P_{\mu_1}/k}(\log E_{\mu_1})$, and the sequence
\eqref{eq:22.1} over $S_\Q$ to that over $k$, compatibly with the inclusions into
$\iota^{-1}j_*\Omega^\bullet_{U/S_\Q}\to j_*\Omega^\bullet_{U_{\mu_1}/k}$, since all the maps are given by the same
local formulas (this is the diagram before \cite[Tag~0FUQ]{Stacks}).  On hypercohomology these
restrictions are, on $H^1_\dR(E/S_\Q)$, the base change map $m\mapsto m_{\mu_1}$, and on $H^2_\dR(U/S_\Q)$ the
restriction of forms of Lemma~\ref{lem:22.6}(d).  The quasi-isomorphisms of Step~2 commute with these
restrictions, hence so do their inverses on cohomology, and (b) follows.

\emph{Step 5: horizontality, \textup{(c)}.}  Let $T=S_\Q$, and let $L^\bullet=\Omega^\bullet_{P/\Q}(\log E)$ be
the absolute complex of Step~1, filtered by $F^1L^\bullet=d\mu\wedge L^{\bullet-1}$; then $F^2=0$.  In the
coordinates $(f,y)$ the sheaf $L^p$ is free on the products of degree $p$ of $d\mu$, $d\log f$ and $dy$,
and killing $d\mu$ gives the exact sequence, the analogue of~\eqref{eq:4.2},
\begin{equation}\label{eq:22.2}
  0\to d\mu\wedge\Omega^{\bullet-1}_{P/S_\Q}(\log E)\to L^\bullet\to\Omega^\bullet_{P/S_\Q}(\log E)\to0 .
\end{equation}
Its connecting homomorphism, with the identification $d\mu\wedge\omega\leftrightarrow d\mu\otimes\omega$ of
\eqref{eq:4.2}, is a connection $\nabla^{\log}$ on $H^2(P,\Omega^\bullet_{P/S_\Q}(\log E))$.

(i) The inclusion $L^\bullet\subset j_*\Omega^\bullet_{U/\Q}$ respects the filtrations and maps
\eqref{eq:22.2} to $j_*$ of the analogue of~\eqref{eq:4.2} for $U/S_\Q$, which is exact, with the
hypercohomology of that sequence on $U$, by \cite[Tag~01XC]{Stacks}.  On the quotients the map is the
inclusion $q$ of Step~2, and on the subcomplexes it is $d\mu\wedge q$.  Connecting homomorphisms are
natural for morphisms of short exact sequences of complexes, so $\nabla_\partial\circ q=q\circ\nabla^{\log}_\partial$.

(ii) The absolute residue $\Res\colon L^\bullet\to i_*\Omega^\bullet_{E/\Q}[-1]$ of Step~1 satisfies
$\Res(d\mu\wedge\omega)=-d\mu\wedge\Res(\omega)$, by its defining rule, since
$d\mu\wedge d\log f\wedge\alpha=-d\log f\wedge(d\mu\wedge\alpha)$.  So it maps $F^1L$ into $F^1$, and it maps
\eqref{eq:22.2} to the shift by $[-1]$ of the analogue of~\eqref{eq:4.2} for $E/S_\Q$, by the relative
residue on the quotients and by $d\mu\wedge\omega\mapsto-d\mu\wedge\Res(\omega)$ on the subcomplexes.  With
the differential of $K[-1]$ being $-d_K$, the connecting homomorphism of a shifted sequence is the
negative of that of the sequence.  By naturality the two signs cancel, so that
$\nabla_\partial\circ\Res=\Res\circ\nabla^{\log}_\partial$ on $H^2(P,\Omega^\bullet_{P/S_\Q}(\log E))$.  The
conclusion does not depend on these sign conventions.  Indeed a relation
$\nabla_\partial\circ\Res=\varepsilon\,\Res\circ\nabla^{\log}_\partial$ with a constant $\varepsilon$ gives, at
$\mu\xi$, by the Leibniz rule for both connections
(for $\nabla^{\log}$ by the argument of Step~2 of the proof of Lemma~\ref{lem:4.1}, since
$d(a\omega)=da\wedge\omega+a\,d\omega$ on $L^\bullet$ for $a\in\cO(S_\Q)$), $(1-\varepsilon)\Res(\xi)=0$ for all $\xi$;
and $\Res\ne0$
by (a), since $H^1_\dR(E/S_\Q)\ne0$.  So $\varepsilon=1$.

Combining (i) and (ii), $\Res=\Res\circ q^{-1}$ on $H^2_\dR(U/S_\Q)$ is horizontal, which is (c).

\emph{Step 6: the invariant differential, \textup{(d)}.}  On $V_x$ one has $df\wedge dy=f_x\,dx\wedge dy$,
so $\Omega/F_T=dx\wedge dy/f=d\log f\wedge(dy/f_x)$.  On $V_y$, $\Omega/F_T=d\log f\wedge(-dx/f_y)$; off $E_T$
the form $\Omega/F_T$ is regular, and the other charts are the same after cyclic permutation.  So
$\Omega/F_T$ is a global section of $\Omega^2_{P_T/T}(\log E_T)$.  It is closed, as $\Omega^3_{P_T/T}(\log E_T)=0$,
and $\omega_T=\Res(\Omega/F_T)$ is a global section of $\Omega^1_{E_T/T}$ with the stated local forms.  On
$E_T\cap V_x$ the module $\Omega^1_{E_T/T}$ is generated by $dx,dy$ subject to $f_x\,dx+f_y\,dy=0$, hence by
$dy$, so $\omega_T$ generates it; likewise elsewhere.  The class of a global closed section of the top
term of a complex is its image under the inclusion of that term, placed in its degree, and
$\Res$ carries the term $\Omega^2_{P_T/T}(\log E_T)[-2]$ to $\Omega^1_{E_T/T}[-2]$, inside
$\Omega^\bullet_{E_T/T}[-1]$.  So $\Res_T[\Omega/F_T]$ is the image of $\omega_T$ under
$H^0(E_T,\Omega^1_{E_T/T})\to H^1_\dR(E_T/T)$.  Here $[\Omega/F_T]\in H^2_\dR(U_T/T)$ is the class of
Lemma~\ref{lem:22.6}(c), by the same remark on $U_T$.  If $T=\Spec k$, then $H^0(E_T,\cO)=k$, so
$d\colon H^0(E_T,\cO)\to H^0(E_T,\Omega^1)$ is zero.  The exact sequence of
$0\to\Omega^1_{E_T/k}[-1]\to\Omega^\bullet_{E_T/k}\to\cO_{E_T}\to0$ therefore shows that
$H^0(E_T,\Omega^1)\to H^1_\dR(E_T/k)$ is injective, with image $F^1$.  As $E_T$ has genus one,
$H^0(E_T,\Omega^1)$ is a line, and it contains $\omega_T\ne0$; so the class of $\omega_T$ spans $F^1$.
\end{proof}

\begin{corollary}\label{cor:22.9}
For $k\ge1$ and $A\in\cO(S_\Q)[X,Y,Z]$ homogeneous of degree $3k-3$,
\[
  \nabla_\partial\Res\bigl[A\Omega/F^k\bigr]=\Res\bigl[\partial_\mu(A/F^k)\,\Omega\bigr],
  \qquad
  \bigl(\Res[A\Omega/F^k]\bigr)_{\mu_1}=\Res_{\mu_1}\bigl[A(\mu_1)\Omega/F_{\mu_1}^k\bigr]
\]
for every point $\mu_1$ of $S_\Q$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:22.8}(c) with Lemma~\ref{lem:22.7}, and Lemma~\ref{lem:22.8}(b) with
Lemma~\ref{lem:22.6}(d).
\end{proof}

Put
\[
  \eta=\Res[\Omega/F]\in\Gamma(S_\Q,\mathcal H),\qquad e_0=\eta_0,\qquad e_1=(\nabla_\partial\eta)_0 ,
\]
classes in $H^1_\dR(E/S_\Q)$ and in $H^1_\dR(E_0/\Q)$.  By Corollary~\ref{cor:22.9} and
Lemma~\ref{lem:22.8}(d),
$\eta_{\mu_1}=\Res_{\mu_1}[\Omega/F_{\mu_1}]$ spans
$F^1H^1_\dR(E_{\mu_1})$ at every point $\mu_1$; this is used only in the remark after
Lemma~\ref{lem:22.12}.

\begin{lemma}\label{lem:22.10}
Let $k\ge1$, and let $A_X,A_Y,A_Z$ be homogeneous polynomials of degree $3k-2$ with coefficients in
$\cO(T)$.  The $1$-form
\[
  \psi=\frac{(YA_Z-ZA_Y)\,dX+(ZA_X-XA_Z)\,dY+(XA_Y-YA_X)\,dZ}{F_T^k}
\]
defines a relative $1$-form on $U_T$, and
\[
  d\psi=\frac{(\partial_XA_X+\partial_YA_Y+\partial_ZA_Z)\,F_T-k\,(A_X\partial_XF_T+A_Y\partial_YF_T+A_Z\partial_ZF_T)}{F_T^{k+1}}\;\Omega .
\]
Hence, in $H^2_\dR(U_T/T)$,
$\bigl[(A_X\partial_XF_T+A_Y\partial_YF_T+A_Z\partial_ZF_T)\,\Omega/F_T^{k+1}\bigr]=\tfrac1k\bigl[(\partial_XA_X+\partial_YA_Y+\partial_ZA_Z)\,\Omega/F_T^k\bigr]$.
\end{lemma}

\begin{proof}
Write $\omega_3=dX\wedge dY\wedge dZ$, $\mathcal E=X\partial_X+Y\partial_Y+Z\partial_Z$ and
$\mathcal A=A_X\partial_X+A_Y\partial_Y+A_Z\partial_Z$, vector fields on affine $3$-space over $T$
(derivations over $\cO(T)$), and $\iota$ for contraction.  Then $\Omega=\iota_{\mathcal E}\omega_3$ and
the numerator of $\psi$ is $\iota_{\mathcal A}\Omega$.  The form $\psi$ is homogeneous of degree $0$ and
$\iota_{\mathcal E}\psi=\iota_{\mathcal E}\iota_{\mathcal A}\iota_{\mathcal E}\omega_3/F_T^k=0$, so it descends
to $U_T$.  Put $m=3k-2$.  Since $[\mathcal A,\mathcal E]=-(m-1)\mathcal A$, $d\iota_{\mathcal E}\omega_3=3\omega_3$
and $L_{\mathcal A}\omega_3=(\operatorname{div}\mathcal A)\,\omega_3$, the formula
$d\iota_{\mathcal A}=L_{\mathcal A}-\iota_{\mathcal A}d$ gives
\[
  d(\iota_{\mathcal A}\Omega)=L_{\mathcal A}\iota_{\mathcal E}\omega_3-3\iota_{\mathcal A}\omega_3
  =(\operatorname{div}\mathcal A)\,\Omega-(m+2)\,\iota_{\mathcal A}\omega_3 .
\]
Contracting $dF_T\wedge\omega_3=0$ with $\mathcal A$ gives $dF_T\wedge\iota_{\mathcal A}\omega_3=
(\iota_{\mathcal A}dF_T)\,\omega_3$, and contracting this with $\mathcal E$, using $\iota_{\mathcal E}dF_T=3F_T$,
gives $dF_T\wedge\iota_{\mathcal A}\Omega=(\iota_{\mathcal A}dF_T)\,\Omega-3F_T\,\iota_{\mathcal A}\omega_3$.
Therefore
\[
  d\psi=\frac{d(\iota_{\mathcal A}\Omega)}{F_T^k}-k\,\frac{dF_T\wedge\iota_{\mathcal A}\Omega}{F_T^{k+1}}
  =\frac{(\operatorname{div}\mathcal A)F_T-k\,\iota_{\mathcal A}dF_T}{F_T^{k+1}}\,\Omega+\frac{3k-m-2}{F_T^k}\,
  \iota_{\mathcal A}\omega_3 ,
\]
and $3k-m-2=0$.  The last assertion follows, since exact forms have zero class.
\end{proof}

\begin{lemma}\label{lem:22.11}
In $\mathcal H$,
\[
  (1-\mu^3)\nabla_\partial^2\eta=\mu\,\eta+3\mu^2\nabla_\partial\eta,\qquad\text{equivalently}\qquad
  \nabla_\vartheta(\nabla_\vartheta-1)\eta=\mu^3(\nabla_\vartheta+1)^2\eta .
\]
\end{lemma}

\begin{proof}
Since $\partial_\mu F=-3XYZ$, Corollary~\ref{cor:22.9} gives
\[
  \nabla_\partial\eta=\Res[3XYZ\,\Omega/F^2],\qquad\nabla^2_\partial\eta=\Res[18X^2Y^2Z^2\,\Omega/F^3].
\]
The partial derivatives of $F$ are
$F_X=3(X^2-\mu YZ)$, $F_Y=3(Y^2-\mu XZ)$ and $F_Z=3(Z^2-\mu XY)$, and expanding gives the identity of
polynomials
\[
  (1-\mu^3)X^2Y^2Z^2=\tfrac13F_X\,Y^2Z^2+\tfrac13\mu F_Y\,YZ^3+\tfrac13\mu^2F_Z\,XYZ^2 .
\]
Lemma~\ref{lem:22.10} with $k=2$ and $(A_X,A_Y,A_Z)=\tfrac13(Y^2Z^2,\mu YZ^3,\mu^2XYZ^2)$, for which
$\partial_XA_X+\partial_YA_Y+\partial_ZA_Z=\tfrac13(\mu Z^3+2\mu^2XYZ)$, gives
\[
  (1-\mu^3)\bigl[X^2Y^2Z^2\Omega/F^3\bigr]=\tfrac16\bigl[(\mu Z^3+2\mu^2XYZ)\,\Omega/F^2\bigr].
\]
Next $Z^3=\tfrac13ZF_Z+\mu XYZ$, and Lemma~\ref{lem:22.10} with $k=1$ and
$(A_X,A_Y,A_Z)=(0,0,\tfrac13Z)$ gives $\bigl[\tfrac13ZF_Z\,\Omega/F^2\bigr]=\tfrac13[\Omega/F]$.  So
$[Z^3\Omega/F^2]=\tfrac13[\Omega/F]+\mu[XYZ\,\Omega/F^2]$, and
\[
  (1-\mu^3)\bigl[18X^2Y^2Z^2\Omega/F^3\bigr]=\mu[\Omega/F]+9\mu^2[XYZ\,\Omega/F^2].
\]
Applying $\Res$ and Corollary~\ref{cor:22.9} gives the first identity.  Multiplying it by $\mu^2$ and using
$\mu^2\nabla_\partial^2=\nabla_\vartheta(\nabla_\vartheta-1)$ gives
$(1-\mu^3)\nabla_\vartheta(\nabla_\vartheta-1)\eta=\mu^3\eta+3\mu^3\nabla_\vartheta\eta$, which is the second.
\end{proof}

\begin{lemma}\label{lem:22.12}
The classes $e_0$ and $e_1$ form a basis of $H^1_\dR(E_0/\Q)$, and $e_1\notin F^1H^1_\dR(E_0/\Q)$.
\end{lemma}

\begin{proof}
Write $F_0=X^3+Y^3+Z^3$ and $U_0=\mathbf P^2_\Q\smallsetminus E_0$.  By Corollary~\ref{cor:22.9}, since
$\partial_\mu(1/F)=3XYZ/F^2$,
\[
  e_0=\Res_0[\Omega/F_0],\qquad e_1=\bigl(\Res[3XYZ\,\Omega/F^2]\bigr)_0=3\Res_0[XYZ\,\Omega/F_0^2].
\]
By Lemma~\ref{lem:22.6}(b),(c), $H^2_\dR(U_0/\Q)$ is spanned by the classes of the forms $A\Omega/F_0^k$
with $k\ge1$ and $A\in\Q[X,Y,Z]$ homogeneous of degree $3k-3$.  We show that it is spanned by
$[\Omega/F_0]$ and $[XYZ\,\Omega/F_0^2]$.

Let $k\ge3$.  Then $\deg A\ge6>3$, so every monomial of $A$ is divisible by $X^2$, $Y^2$ or $Z^2$, and
$A=A_X\,\partial_XF_0+A_Y\,\partial_YF_0+A_Z\,\partial_ZF_0$ with $A_X,A_Y,A_Z$ homogeneous of degree
$3k-5=3(k-1)-2$, since $\partial_XF_0=3X^2$ and so on.  Lemma~\ref{lem:22.10} for $T=\Spec\Q$ at
$\mu_1=0$, with $k-1$ in place of $k$, shows that $[A\Omega/F_0^k]$ is the class of a form with pole order
$k-1$.  By induction every class is that of some $A\Omega/F_0^k$ with $k\le2$, and as
$A\Omega/F_0=(AF_0)\Omega/F_0^2$, of some $A\Omega/F_0^2$ with $\deg A=3$.  Write $A=B+a\,XYZ$ with
$a\in\Q$ and $B$ a combination of the nine other monomials of degree $3$, each divisible by a square, so
that $B=B_X\,\partial_XF_0+B_Y\,\partial_YF_0+B_Z\,\partial_ZF_0$ with $B_X,B_Y,B_Z$ linear.  By
Lemma~\ref{lem:22.10} with $k=1$,
$[B\,\Omega/F_0^2]=[(\partial_XB_X+\partial_YB_Y+\partial_ZB_Z)\,\Omega/F_0]$, a rational multiple of
$[\Omega/F_0]$.  This proves the claim.

By Lemma~\ref{lem:22.8}(a), $\Res_0$ maps $H^2_\dR(U_0/\Q)$ onto $H^1_\dR(E_0/\Q)$, so the latter is
spanned by $e_0$ and $\tfrac13e_1$.  As it has dimension two, $e_0,e_1$ is a basis.  By
Lemma~\ref{lem:22.8}(d), $e_0$ spans $F^1H^1_\dR(E_0/\Q)$, so $e_1\notin F^1$.
\end{proof}

Lemma~\ref{lem:22.12} says that the Kodaira--Spencer map of the pencil does not vanish at the Fermat
fibre.

\begin{lemma}\label{lem:22.13}
Let $\vartheta=u\,d/du$ on power series in one variable $u$ with coefficients in a $\Q$-vector space
$\mathcal V$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A power series $Y=\sum_{N\ge0}Y_Nu^N\in\mathcal V[[u]]$ satisfies $\vartheta(\vartheta-1)Y=
  u^3(\vartheta+1)^2Y$ if and only if $N(N-1)Y_N=(N-2)^2Y_{N-3}$ for all $N\ge0$ \textup{(}with $Y_N=0$ for
  $N<0$\textup{)}, and then $Y=g_0(u)\,Y_0+g_1(u)\,Y_1$.  In particular $g_0$ and $g_1$ are the solutions in
  $\Q[[u]]$ with $g_0=1+O(u^2)$ and $g_1=u+O(u^2)$.
\item Write $g_i=\sum_Nc_{i,N}u^N$.  Then $c_{i,N}=0$ unless $N\equiv i\pmod3$, and for $N=i+3n$,
  \[
    \frac{N!}{i!}\,c_{i,N}=\prod_{k=1}^{n}(i+3k-2)^3\in\Z .
  \]
\item $g_0\,\vartheta g_1-g_1\,\vartheta g_0=u/(1-u^3)$ in $\Q[[u]]$.
\item Let $p\ge5$ be a prime and $\mu_1\in\Cp$ with $|\mu_1|_p\le p^{-1}$.  The series $g_i$ and
  $\vartheta g_i$ converge at $\mu_1$, and $|g_0(\mu_1)-1|_p<1$; if $\mu_1\ne0$, then
  $|g_1(\mu_1)/\mu_1-1|_p<1$.  In particular $g_0(\mu_1)\ne0$, and $g_1(\mu_1)\ne0$ if $\mu_1\ne0$.
\item Let $p\ne3$ be a prime and $\mu_1\in\Cp$ with $|\mu_1|_p<1$.  Then the series $g_i$ and
  $\vartheta g_i$ converge at $\mu_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\vartheta u^N=Nu^N$, the coefficient of $u^N$ on the two sides is $N(N-1)Y_N$ and
$(N-2)^2Y_{N-3}$.  For $N=0,1$ both vanish; for $N=2$ the relation gives $Y_2=0$; for $N\ge2$ it
determines $Y_N$ from $Y_{N-3}$.  So the solutions form the space of series determined linearly by
$(Y_0,Y_1)$, which is $\{g_0Y_0+g_1Y_1\}$ once $g_0,g_1$ are the solutions with initial values $(1,0)$ and
$(0,1)$.  These are the series of the statement: for $N=3n$ the ratio $c_{0,3n}/c_{0,3n-3}=(3n-2)^2/
\bigl(3n(3n-1)\bigr)=(n-\frac23)^2/\bigl(n(n-\frac13)\bigr)$ is the ratio of consecutive coefficients of
${}_2F_1(\frac13,\frac13;\frac23;w)$, and for $N=3n+1$ the ratio $(3n-1)^2/\bigl((3n+1)3n\bigr)=
(n-\frac13)^2/\bigl(n(n+\frac13)\bigr)$ is that of ${}_2F_1(\frac23,\frac23;\frac43;w)$.

(b) By (a), $c_{i,N}=0$ for $N\not\equiv i\pmod 3$ and $c_{i,i+3n}=\prod_{k=1}^n(i+3k-2)^2/\bigl((i+3k)(i+3k-1)\bigr)$.
Since $(i+3n)!/i!=\prod_{k=1}^n(i+3k)(i+3k-1)(i+3k-2)$, this is the stated formula.

(c) Write $w=g_0\vartheta g_1-g_1\vartheta g_0$.  The equation of (a) reads
$(1-u^3)\vartheta^2g=(1+2u^3)\vartheta g+u^3g$, so
$(1-u^3)\vartheta w=(1-u^3)(g_0\vartheta^2g_1-g_1\vartheta^2g_0)=(1+2u^3)w$.  The initial terms give
$w=u+O(u^2)$, so $w=uv/(1-u^3)$ with $v\in\Q[[u]]$ and $v(0)=1$.  Since $\vartheta\bigl(u/(1-u^3)\bigr)=
\bigl((1+2u^3)/(1-u^3)\bigr)\,u/(1-u^3)$, substituting gives $(u/(1-u^3))\vartheta v=0$, so $\vartheta v=0$
and $v=1$.

(d) For $N\ge1$, $v_p(N!)=(N-s_p(N))/(p-1)\le(N-1)/(p-1)$, where $s_p(N)\ge1$ is the sum of the
$p$-adic digits.  By (b), for $N=i+3n$ with $n\ge1$ and $i\in\{0,1\}$,
\[
  v_p\bigl(c_{i,N}\mu_1^{3n}\bigr)\ge3n-\frac{N-1}{p-1}\ge3n-\frac{3n}{p-1}=3n\,\frac{p-2}{p-1}>0 ,
\]
and the same bound holds for $Nc_{i,N}\mu_1^{3n}$.  The bound tends to infinity with $n$, so the four
series converge at $\mu_1$; and $g_0(\mu_1)=1+\sum_{n\ge1}c_{0,3n}\mu_1^{3n}$,
$g_1(\mu_1)=\mu_1\bigl(1+\sum_{n\ge1}c_{1,1+3n}\mu_1^{3n}\bigr)$ with every term of the sums of absolute
value less than one.

(e) Let $i\in\{0,1\}$, $n\ge1$ and $N=i+3n$.  As $3$ is prime to $p$, the numbers $i+3k-2$ for
$p^j$ consecutive values of $k$ run through all residues modulo $p^j$; so at least $\lfloor n/p^j\rfloor$
of $i+3k-2$, $1\le k\le n$, are divisible by $p^j$, and $v_p\bigl(\prod_{k=1}^n(i+3k-2)\bigr)\ge
\sum_{j\ge1}\lfloor n/p^j\rfloor=v_p(n!)$.  By Legendre's formula
$v_p(N!)-3v_p(n!)=\sum_{j\ge1}\bigl(\lfloor N/p^j\rfloor-3\lfloor n/p^j\rfloor\bigr)$.  Writing $n=ap^j+r$ with
$0\le r<p^j$, the $j$-th term is $\lfloor(3r+i)/p^j\rfloor\le2$, as $3r+i\le3p^j-2$; and it is zero once
$p^j>N$.  So $v_p(N!)-3v_p(n!)\le2\log_p(N+1)$, and by (b)
\[
  v_p(c_{i,N})=3v_p\Bigl(\prod_{k=1}^n(i+3k-2)\Bigr)-v_p(N!)\ge-2\log_p(N+1).
\]
Hence $v_p(c_{i,N}\mu_1^N)$ and $v_p(Nc_{i,N}\mu_1^N)$ are at least $N\,v_p(\mu_1)-2\log_p(N+1)$, which tends
to infinity, and the four series converge at $\mu_1$.
\end{proof}

\subsection{The transport in the Fermat disc}
\label{sec:22.4}

Let $p\ne3$ be a prime and $\mu_0\in\Q$ with $0<|\mu_0|_p<1$, so $|\mu_0|_p\le p^{-1}$ and $1-\mu_0^3$ is a
$p$-adic unit.  The points $\mu=0$ and $\mu=\mu_0$ lie in $S(\Zp)$ and have the same reduction $\mu=0$ in
$S(\F_p)$, so the elliptic curves $E_0$ and $E_{\mu_0}$ over $\Zp$ have the same special fibre
$C_0=E_0\otimes\F_p$, the Fermat cubic over $\F_p$, which we use as the marking of both.  Let
$H_{\Qp}=H^1_\crys(C_0/\Zp)\otimes\Qp$, and let
\[
  \sigma_0\colon H^1_\dR(E_0/\Qp)\to H_{\Qp},\qquad \sigma_1\colon H^1_\dR(E_{\mu_0}/\Qp)\to H_{\Qp}
\]
be the isomorphisms of Berthelot and Ogus, and $c_0=(\sigma_0^{-1})^\vee$, $c_1=(\sigma_1^{-1})^\vee$ the
covariant comparisons, as in \S\ref{sec:4.1}\textup{(H7)}.  Write
$(\vartheta\eta)_{\mu_0}=(\nabla_\vartheta\eta)_{\mu_0}=\mu_0(\nabla_\partial\eta)_{\mu_0}$.

\begin{lemma}\label{lem:22.14}
In this situation:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sigma_0^{-1}\sigma_1(\eta_{\mu_0})=g_0(\mu_0)\,e_0+g_1(\mu_0)\,e_1$ and
  $\sigma_0^{-1}\sigma_1\bigl((\vartheta\eta)_{\mu_0}\bigr)=\vartheta g_0(\mu_0)\,e_0+\vartheta g_1(\mu_0)\,e_1$;
\item $\det W(\mu_0)=\mu_0/(1-\mu_0^3)$, so $W(\mu_0)\in\GL_2(\Qp)$, and
  $\eta_{\mu_0},(\vartheta\eta)_{\mu_0}$ is a basis of $H^1_\dR(E_{\mu_0}/\Q)$;
\item the matrix of $c_1^{-1}c_0\colon H^1_\dR(E_0/\Qp)^\vee\to H^1_\dR(E_{\mu_0}/\Qp)^\vee$ in the bases dual to
  $(e_0,e_1)$ and to $(\eta_{\mu_0},(\vartheta\eta)_{\mu_0})$ is the transpose of $W(\mu_0)$.
\end{enumerate}
\end{lemma}

So $W(\mu_0)$ is the matrix of $\sigma_0^{-1}\sigma_1$, the crystalline transport from $E_{\mu_0}$ to
$E_0$, in the bases $(\eta_{\mu_0},(\vartheta\eta)_{\mu_0})$ and $(e_0,e_1)$, which are rational over $\Q$.

\begin{proof}
We apply Lemma~\ref{lem:4.1} with the following data.  (H1): $K=\Qp$.  (H2): the smooth affine
$\Zp$-scheme $S_{\Zp}=\Spec\Zp[\mu][(1-\mu^3)^{-1}]$ and the abelian scheme $E\otimes\Zp$
(Lemma~\ref{lem:22.3}).  (H3): $s_0=0$ and $s_1=\mu_0$, with reduction $\bar x=0$ and $A_0=C_0$.
(H4): the coordinate $z=\mu$, which is \'etale.  (H5): $u_*=\mu_0$, so the slope is $a=1$, and $\lambda$ a
square root of $\mu_0$, so $|u_*|_p<|\lambda|_p<1$, with $K'=\Qp(\lambda)$.
(H6): any basis $e$ of $\Lie(E\otimes\Zp)^\natural[1/p]$ over $\cO(S_{\Zp})[1/p]=\Qp[\mu][(1-\mu^3)^{-1}]$, which is
free because this ring is a principal ideal domain; part~(1) of Lemma~\ref{lem:4.1} does not depend on~$e$.
The isomorphisms $\sigma_0$,
$\sigma_1$ and $c_0$, $c_1$ are those of (H7).  By Lemma~\ref{lem:4.1}(0), $g^*\mu=\lambda t$, and
by Lemma~\ref{lem:4.1}(1) there is a horizontal isomorphism
$\Phi\colon(H_{\Qp}\otimes K'\langle t\rangle,1\otimes d)\to(H^1_\dR(X/\mathcal R)\otimes K',\nabla_\GM)$ with
$\Phi_0=\sigma_0^{-1}$ and $\Phi_{t_*}=\sigma_1^{-1}$, where $t_*=\mu_0/\lambda$.

(a) For a section $m$ of $H^1_\dR(E/S_\Q)$ put $Y_m=\sigma_0^{-1}\bigl(\Phi^{-1}(g^*m)\bigr)\in
H^1_\dR(E_0/\Q)\otimes K'\langle t\rangle$, where $\sigma_0^{-1}$ is extended $K'\langle t\rangle$-linearly.
Here $H^1_\dR(X/\mathcal R)\otimes K'=g^*H^1_\dR(E/S_{\Zp})\otimes K'$ by \textup{(H6)},
and, by Step~2 of the proof of Lemma~\ref{lem:4.1} (the paragraph on the connection, with $D_a=\partial$),
$(g^*\nabla)_{d/dt}\,g^*m=\lambda\,g^*(\nabla_\partial m)$.  Here the connection of Katz and Oda on $\mathcal H$ is
base-changed along $\Q\to\Qp$, which it commutes with, since the absolute de Rham complex of $E/S_\Q$ and its
filtration by base degree do.
Since $\Phi$ is horizontal,
\[
  \frac{d}{dt}Y_m=\lambda\,Y_{\nabla_\partial m},\qquad Y_m(0)=m_0,\qquad Y_m(t_*)=\sigma_0^{-1}\sigma_1(m_{\mu_0}).
\]
Put $\widetilde Y(u)=Y_\eta(u/\lambda)$, a power series in $u$ with coefficients in
$H^1_\dR(E_0/\Q)\otimes K'$.  Then $u\,d\widetilde Y/du=Y_{\nabla_\vartheta\eta}(u/\lambda)$, and
Lemma~\ref{lem:22.11} gives $\vartheta(\vartheta-1)\widetilde Y=u^3(\vartheta+1)^2\widetilde Y$, with
$\vartheta=u\,d/du$.  Its first coefficients are $\widetilde Y(0)=\eta_0=e_0$ and
$\lambda^{-1}\,(dY_\eta/dt)(0)=Y_{\nabla_\partial\eta}(0)=e_1$.  By Lemma~\ref{lem:22.13}(a),
$\widetilde Y=g_0(u)\,e_0+g_1(u)\,e_1$, so $Y_\eta(t)=g_0(\lambda t)\,e_0+g_1(\lambda t)\,e_1$ and
$Y_{\nabla_\vartheta\eta}(t)=\vartheta g_0(\lambda t)\,e_0+\vartheta g_1(\lambda t)\,e_1$.  As $e_0,e_1$ is a
basis (Lemma~\ref{lem:22.12}) and the left sides lie in $H^1_\dR(E_0/\Q)\otimes K'\langle t\rangle$, the
series $g_i(\lambda t)$ and $\vartheta g_i(\lambda t)$ lie in $K'\langle t\rangle$, and their values at $t_*$
are the values at $\mu_0$ of the convergent series of Lemma~\ref{lem:22.13}(e).  Evaluating at
$t=t_*$ gives (a).

(b) Evaluating the identity of Lemma~\ref{lem:22.13}(c), whose two sides converge on
$|u|_p<1$ by Lemma~\ref{lem:22.13}(e), at $u=\mu_0$ gives $\det W(\mu_0)=\mu_0/(1-\mu_0^3)\ne0$.  The entries of $W(\mu_0)$
are limits of rational numbers, so $W(\mu_0)\in\GL_2(\Qp)$.  By (a), $\sigma_0^{-1}\sigma_1$ carries
$\eta_{\mu_0},(\vartheta\eta)_{\mu_0}$ to the columns of $W(\mu_0)$ in the basis $e_0,e_1$, which are linearly
independent; as $\sigma_0^{-1}\sigma_1$ is an isomorphism and $H^1_\dR(E_{\mu_0}/\Q)$ has dimension two,
the two classes, which are rational over $\Q$ because $\mu_0\in\Q$, form a basis.

(c) From $c_i=(\sigma_i^{-1})^\vee$ we get $c_1^{-1}c_0=\sigma_1^\vee(\sigma_0^{-1})^\vee=(\sigma_0^{-1}\sigma_1)^\vee$.
By (a) and (b), $W(\mu_0)$ is the matrix of $\sigma_0^{-1}\sigma_1$ in the bases
$(\eta_{\mu_0},(\vartheta\eta)_{\mu_0})$ and $(e_0,e_1)$, so its transpose is the matrix of the dual map in the
dual bases.
\end{proof}

\subsection{The Mumford--Tate group of the product}
\label{sec:22.5}

Fix a primitive cube root of unity $\omega\in k_0$.  The map $\rho\colon(X:Y:Z)\mapsto(X:Y:\omega Z)$
preserves $X^3+Y^3+Z^3=0$ and fixes $O$, so it is an automorphism of the elliptic curve
$E_0\otimes k_0$ \cite[Chapter~I, Corollary~1.2]{Mil08}.
For an abelian variety $B$ over $k_0$ we use the Hodge structure of $H_1(B(\C),\Q)$ through
$H_1(B(\C),\R)=\Lie B(\C)$: for $z\in\C^\times$ the element $h(z)$ of \S\ref{sec:13.2} acts on
$\Lie B(\C)$ as multiplication by the complex number $z$, for the complex structure of $\Lie B(\C)$.
Only two properties of $h$ are used: $h(z)$ is $\C$-linear on $\Lie B(\C)$, and its real determinant there is
$|z|^{2\dim B}$; both hold for either sign convention.

\begin{lemma}\label{lem:22.15}
Let $E'$ be an elliptic curve over $k_0$ without complex multiplication, and $A=(E_0\otimes k_0)\times
E'$.  Write $V_B=V^1\oplus V^2$ with $V^1=H_1(E_0(\C),\Q)$ and $V^2=H_1(E'(\C),\Q)$, and let
$T_0\subset\GL(V^1)$ be the centralizer of the automorphism $\rho_*$ of $V^1$ induced by $\rho$.  Then
$T_0$ is commutative, and
\[
  \{1\}\times\SL(V^2)\ \subset\ G_A\ \subset\ \bigl\{(t,b)\in T_0\times\GL(V^2):\det t=\det b\bigr\}.
\]
\end{lemma}

\begin{proof}
The automorphism $\rho$ has order $3$ and is not the identity, since it moves the point $(1:0:-1)$ of
$E_0$.  An endomorphism of $E_0\otimes k_0$ that acts trivially on $V^1$ acts trivially on
$V^1\otimes\R=\Lie E_0(\C)$, hence on $E_0(\C)=\Lie E_0(\C)/H_1(E_0(\C),\Z)$; so $\rho_*\ne1$ and
$\rho_*^3=1$.  As $\rho_*$ has finite order it is semisimple, its eigenvalues are cube roots of unity, and
its characteristic polynomial has rational coefficients and degree two; it is not $(x-1)^2$, since then
$\rho_*=1$; so it is $x^2+x+1$.  Hence $V^1$ is a vector space of dimension one over the field
$\Q(\rho_*)\cong\Q(\omega)$, and $T_0$ is the torus of units of this field, which is commutative.

The group $G_A$ is the smallest algebraic subgroup of $\GL(V_B)$ defined over $\Q$ whose real points
contain $h(\C^\times)$ (\S\ref{sec:13.2}).  For $z\in\C^\times$, $h(z)$ preserves
$V^1\otimes\R=\Lie E_0(\C)$ and $V^2\otimes\R=\Lie E'(\C)$ and acts on each as multiplication by $z$.  It
commutes with $\rho_*$, which is $\C$-linear on $\Lie E_0(\C)$, and on each factor its real determinant is
$|z|^2$.  The group $\{(t,b)\in T_0\times\GL(V^2):\det t=\det b\}$ is an algebraic subgroup of $\GL(V_B)$
defined over $\Q$ whose real points contain $h(\C^\times)$, so it contains $G_A$.  This is the second
inclusion, and it shows that the projection $\pr_1(G_A)$ lies in the commutative group $T_0$.

The image $\pr_2(G_A)\subset\GL(V^2)$ is an algebraic subgroup defined over $\Q$, and its real points
contain $\pr_2(h(\C^\times))$, which is the image of $\C^\times$ defining the Hodge structure of $V^2$.  So
$\pr_2(G_A)$ contains the Mumford--Tate group of $E'$, which is $\GL(V^2)$ because $E'$ has no complex
multiplication (by the argument of the first paragraph of \S\ref{sec:7.1}, which uses only that $E'$
has no complex multiplication over $k_0$); thus $\pr_2\colon G_A\to\GL(V^2)$ is surjective, and so is its map
on $k_0$-points, since $k_0$ is algebraically closed.  Let $b_1,b_2\in\GL(V^2)(k_0)$, and choose
$(t_i,b_i)\in G_A(k_0)$.  Since $T_0$ is commutative, the commutator of $(t_1,b_1)$ and $(t_2,b_2)$ is
$(1,b_1b_2b_1^{-1}b_2^{-1})$, which therefore lies in $G_A(k_0)$.  The commutators of $\GL_2(k_0)$
generate $\SL_2(k_0)$: in a basis,
$\bigl(\begin{smallmatrix}a&0\\0&1\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\bigr)
\bigl(\begin{smallmatrix}a&0\\0&1\end{smallmatrix}\bigr)^{-1}\bigl(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\bigr)^{-1}
=\bigl(\begin{smallmatrix}1&(a-1)c\\0&1\end{smallmatrix}\bigr)$, and similarly for lower triangular
unipotent matrices, and these generate $\SL_2(k_0)$.  So $\{1\}\times\SL(V^2)(k_0)\subset G_A(k_0)$, and as
$k_0$-points are dense in $\{1\}\times\SL(V^2)$, the first inclusion follows.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:22.1}}
\label{sec:22.6}

Let $p\ne3$ and $\mu_0$ be as in the theorem, so that Lemmas~\ref{lem:22.13}(e)
and~\ref{lem:22.14} apply.  Neither the type of the reduction of $E_0$ at $p$ (ordinary when
$p\equiv1\pmod3$, supersingular when $p\equiv2\pmod3$) nor any arithmetic of $p$ is used:
Theorem~\ref{thm:13.2} makes no hypothesis on the reduction, and the endomorphism $\delta$ below is
defined for every $p$.  Write $W=W(\mu_0)$ and
$c=\mu_0/(1-\mu_0^3)$.

\emph{The abelian surface.}  Let $A=(E_0\times E_{\mu_0})\otimes k_0$.  It has the model
$A_1=E_0\times E_{\mu_0}$ over $\Q$, which has good reduction at $p$ by Lemma~\ref{lem:22.3}, with
abelian scheme $\mathcal A_1=E_0\times E_{\mu_0}$ over $\Z_{(p)}$ and special fibre $C_0\times C_0$.  So $A$
has potentially good reduction at $v_p$, its reduction is $C=(C_0\times C_0)\otimes\Fpbar$, and
Theorem~\ref{thm:13.2} applies to $A$.  In the notation of \S\ref{sec:13.1},
\[
  V_\dR=V_\dR(E_0)\oplus V_\dR(E_{\mu_0}),\qquad V_\crys=H_{\Qp}^\vee\oplus H_{\Qp}^\vee,\qquad
  V_\dR(E)=H^1_\dR(E/k_0)^\vee ,
\]
and the comparison of Berthelot and Ogus for $\mathcal A_1$ is $c_A=c_0\oplus c_1$, with $c_0,c_1$ as in
\S\ref{sec:22.4}, by its naturality \cite[(2.4.5) and Corollary~2.5]{BO83}, applied, as in Step~8 of the
proof of Lemma~\ref{lem:4.1}, to the projections of $\mathcal A_1\otimes\Zp$ onto its factors and to the inclusions of
the factors through the zero sections.  In degree one,
$H^1_\dR(\mathcal A_1\otimes\Qp)=\pr_1^*H^1_\dR(E_0/\Qp)\oplus\pr_2^*H^1_\dR(E_{\mu_0}/\Qp)$, and naturality carries this
decomposition to the decomposition of $H^1_\crys(C_0\times C_0/\Zp)\otimes\Qp$ by $\pr_1^*$ and $\pr_2^*$; dually,
$V_\crys=H_{\Qp}^\vee\oplus H_{\Qp}^\vee$.

\emph{The special endomorphism and four readings.}  Let $\delta\in\mathcal S_A=\End^0(C)$ be the
endomorphism $(y_1,y_2)\mapsto(0,y_1)$ of $C_0\times C_0$, which is defined over $\F_p$.  It acts on
$V_\crys=H_{\Qp}^\vee\oplus H_{\Qp}^\vee$ by $(a,b)\mapsto(0,a)$, so
\[
  c_A^{-1}\delta\,c_A=\begin{pmatrix}0&0\\ c_1^{-1}c_0&0\end{pmatrix}
\]
with respect to the decomposition of $V_\dR\otimes\Cp$.  Let $B_1$ be the basis of $V_\dR(E_0)$ dual to
$(e_0,e_1)$ and $B_2$ the basis of $V_\dR(E_{\mu_0})$ dual to $(\eta_{\mu_0},(\vartheta\eta)_{\mu_0})$; they
are bases over $k_0$ by Lemmas~\ref{lem:22.12} and~\ref{lem:22.14}(b).  For an endomorphism $M$
of $V_\dR$ let $\beta(M)$ be the matrix, in the bases $B_1$ and $B_2$, of the component of $M$ from
$V_\dR(E_0)$ to $V_\dR(E_{\mu_0})$, and let $\xi_{ij}(M)$, $i,j\in\{0,1\}$, be its entries; these are
$k_0$-linear forms on $T^{1,1}(V_\dR)=\End(V_\dR)$.  The four readings
$\mathfrak z=\bigl(\xi_{ij}(c_A^{-1}\delta)\bigr)_{i,j}$, where $c_A^{-1}$ acts on the tensor
$\delta\in T^{1,1}(V_\crys)=\End(V_\crys)$ by conjugation, are, by the display and
Lemma~\ref{lem:22.14}(c), the entries of $\beta(c_A^{-1}\delta c_A)={}^tW$.

\emph{The variety $\mathcal O_{\mathfrak z}$.}  Use the frames of Proposition~\ref{prop:15.29} for $A$,
so that $V_\dR$, the model $V^0$ and $V_B$ are identified with $V=k_0^4$ (respectively $\Q^4$), and
$\mathfrak z(T)=\bigl(\xi_{ij}(T^{-1}s^0_\delta T)\bigr)_{i,j}$ for $T\in G_A$, as in
\S\ref{sec:13.3}.  The projections $\epsilon_1,\epsilon_2$ of $A$ onto its factors are Hodge
endomorphisms, so by Proposition~\ref{prop:15.29}(a) their de Rham components and their Betti
versions have the same rational matrices, again written $\epsilon_1,\epsilon_2$; their reductions are the
projections $\bar\epsilon_1,\bar\epsilon_2$ of $C$, whose $\ell$-adic classes are the specializations of
those of $\epsilon_1,\epsilon_2$, so that, by Lemma~\ref{lem:15.26} (here only the implication from equal $\ell$-adic classes to
numerical equivalence is used, which holds because $\ell$-adic classes compute intersection numbers) and
Proposition~\ref{prop:15.29}(a),
$s^0_{\bar\epsilon_i}=\epsilon_i$.  Put $V^i=\epsilon_iV$.  In the de Rham frame $V^1$ and $V^2$ are
$V_\dR(E_0)$ and $V_\dR(E_{\mu_0})$, and in the Betti frame they are $H_1(E_0(\C),\Q)$ and
$H_1(E_{\mu_0}(\C),\Q)$.  Since $\mathcal S_A$ acts on $V$ through $a\mapsto s^0_a$
(Proposition~\ref{prop:15.29}(d) and the sentence after it), $\delta=\bar\epsilon_2\delta\bar\epsilon_1$
gives $s^0_\delta=\epsilon_2s^0_\delta\epsilon_1$, and for $\delta'\colon(y_1,y_2)\mapsto(y_2,0)$ the relation
$\delta'\delta=\bar\epsilon_1$ gives $s^0_{\delta'}s^0_\delta=\epsilon_1$.  So $s^0_\delta$ maps $V^2$ to zero and
restricts to an isomorphism $D\colon V^1\to V^2$.

Every $T\in G_A(k_0)$ fixes the Hodge tensors $\epsilon_1,\epsilon_2$, so $T=(t,b)$ with $t\in\GL(V^1)$
and $b\in\GL(V^2)$, and $\beta(T^{-1}s^0_\delta T)$ is the matrix of $b^{-1}Dt$ in $B_1,B_2$.  By
Lemma~\ref{lem:22.15}, applied with $E'=E_{\mu_0}\otimes k_0$, $\det t=\det b$, so
$\det\beta(T^{-1}s^0_\delta T)=\det\beta(s^0_\delta)$; and for $T=(1,\gamma)$ with $\gamma\in\SL(V^2)(k_0)$,
which lies in $G_A(k_0)$, the matrix of $\gamma^{-1}D$ runs over all matrices $M\in M_2(k_0)$ with
$\det M=\det\beta(s^0_\delta)$, since $\gamma=DM'^{-1}$ for the map $M'$ with matrix $M$.  Hence
$\mathfrak z(G_A(k_0))$ is the set of $k_0$-points of the hypersurface
\[
  \mathcal V_{c'}=\{M:\det M=c'\}\subset\A^4_{k_0},\qquad c'=\det\beta(s^0_\delta)\in k_0^\times ,
\]
which is closed, so $\mathcal O_{\mathfrak z}=\mathcal V_{c'}$.  The polynomial $\det-c'$ is irreducible:
in a factorization into two affine-linear forms, the product of their linear parts would be the
quadratic form $w_{00}w_{11}-w_{01}w_{10}$, which has rank $4$, while a product of two linear forms has rank
at most $2$.  So $\det-c'$ generates a prime ideal, and by the Nullstellensatz over $k_0$ it generates the
ideal of $\mathcal O_{\mathfrak z}$.

\emph{Proof of \textup{(1)}.}  By the last sentence of Theorem~\ref{thm:13.2}(c), the ideal of
polynomials over $k_0$ that vanish at $\mathfrak z$ is the ideal of $\mathcal O_{\mathfrak z}$, generated by
$\det-c'$.  As $\mathfrak z$ is the matrix ${}^tW$, this gives $c'=\det W=c$ (Lemma~\ref{lem:22.14}(b)),
and, since $\det$ is invariant under transposition, the polynomials over $k_0$ vanishing at $W$ are the
multiples of $w_{00}w_{11}-w_{01}w_{10}-c$.  For the equivalent form: if $P(W)=0$, then $P$ is such a
multiple and vanishes at every matrix of determinant $c$, in particular at $W\gamma$ for
$\gamma\in\SL_2(\Cp)$.  Conversely, if $\det W=c$ and every polynomial over $k_0$ vanishing at $W$ vanishes
at all $W\gamma$, then such a polynomial vanishes on $\mathcal V_c(\Cp)\supset\mathcal V_c(k_0)$, so it lies
in the ideal of $\mathcal V_c$, which is generated by $\det-c$ by the Nullstellensatz over $k_0$ and the
irreducibility above.

\emph{Proof of \textup{(2)}.}  By (1), $k_0(W)=k_0\bigl(g_0(\mu_0),g_1(\mu_0),\vartheta g_0(\mu_0),
\vartheta g_1(\mu_0)\bigr)$ is the function field of $\mathcal V_c$, of transcendence degree $3$ over $k_0$.
By (1), $g_0(\mu_0)\ne0$: otherwise the nonzero polynomial $w_{00}$ of degree one would vanish at $W$, and
it is not a multiple of $w_{00}w_{11}-w_{01}w_{10}-c$.  So, by Lemma~\ref{lem:22.13}(c) evaluated at
$\mu_0$,
$\vartheta g_1(\mu_0)=\bigl(c+g_1(\mu_0)\,\vartheta g_0(\mu_0)\bigr)/g_0(\mu_0)$ lies in
$k_0\bigl(g_0(\mu_0),g_1(\mu_0),\vartheta g_0(\mu_0)\bigr)$.  So this field has transcendence degree $3$
and is generated by three elements, which are therefore algebraically independent.

\emph{Proof of \textup{(3)}.}  By (2), $g_0(\mu_0)$ and $g_1(\mu_0)$ are nonzero,
so $u_i=\vartheta g_i(\mu_0)/g_i(\mu_0)$ is defined and $K_\Phi=k_0(u_0,u_1)$.  Then
$k_0(W)=K_\Phi\bigl(g_0(\mu_0),g_1(\mu_0)\bigr)$, since $\vartheta g_i(\mu_0)=u_ig_i(\mu_0)$.  The identity of
Lemma~\ref{lem:22.13}(c) at $\mu_0$ reads $g_0(\mu_0)g_1(\mu_0)(u_1-u_0)=c\ne0$; so $u_1\ne u_0$ and
$g_1(\mu_0)=c/\bigl((u_1-u_0)\,g_0(\mu_0)\bigr)\in K_\Phi(g_0(\mu_0))$.  Hence $k_0(W)=K_\Phi(g_0(\mu_0))$ and
\[
  3=\trdeg_{k_0}k_0(W)=\trdeg_{k_0}K_\Phi+\trdeg_{K_\Phi}K_\Phi\bigl(g_0(\mu_0)\bigr).
\]
The first term is at most $2$, as $K_\Phi$ has two generators over $k_0$, and the second at most $1$.  So
both bounds are attained: $\trdeg_{k_0}K_\Phi=2$, and $g_0(\mu_0)$ is transcendental over $K_\Phi$.
\qed

\section{Central avatars of motives of abelian type}
\label{sec:23}

Let $M$ be a motive in the Tannakian category generated by the first cohomology $h^1(B)$ of an
abelian variety $B$ over $\Qbar$.  The group $G_B$ maps onto the Mumford--Tate group $G_M$ of $M$,
but its kernel need not be central, and then the reduction of $B$ says little about that of $M$.
Theorem~\ref{thm:23.4} replaces $B$ by an abelian variety $A$ over $\Qbar$, with the same
first rational cohomology and a moved period point, such that $M$ lies in the category generated by
$h^1(A)$ and the kernel of $G_A\to G_M$ is central; $A$ is descended from $\C$ to $\Qbar$ by a
countability argument (Lemma~\ref{lem:23.6}).  Theorem~\ref{thm:23.9} deduces that $A$ has
potentially good reduction at $v$ as soon as one $\ell$-adic realization of $M$ is potentially
unramified at $v$, and transfers the genericity statements of
\cite[Thm.~2.18]{K3split} to $M$ under the hypotheses (A1)--(A4) of \cite[\S2.3]{K3split} for $A$.
Theorem~\ref{thm:23.12} shows that the existence of an avatar with good reduction at $v$ is
equivalent to potential unramifiedness of $M$ at $v$, and of its adjoint motive.
Lemma~\ref{lem:23.15} compares two central avatars, and Proposition~\ref{prop:23.17} removes, by
a twist, any ramification of a central avatar beyond its field of definition.
Theorem~\ref{thm:23.26} characterizes the motives unramified at $v$ that have a central avatar
defined, with its identification with $M$, over a field unramified at $v$ and with good reduction
there, by a condition on the action of inertia on one avatar
(Theorem~\ref{thm:23.24}).  The condition holds, at every $p$, for every motive of abelian type
unramified at $v$ (Theorem~\ref{thm:23.40}); for a motive with a central avatar whose unseen torus is
scalar, among them those of K3 surfaces, that avatar itself satisfies it (Corollary~\ref{cor:23.27}),
and for CM motives the avatar can be taken to be a product of CM abelian varieties
(Proposition~\ref{prop:23.43}).

\subsection{Notation, conventions and inputs}
\label{sec:23.1}

\emph{Fields and reduction.}  As throughout, $k_0=\Qbar$, with fixed embeddings $k_0\hookrightarrow\C$ and $k_0\hookrightarrow\Cp$; $v$ is
the place of $k_0$ above $p$ given by the second; for a number field $F\subset k_0$, $K=F_v$; and an
abelian variety over $k_0$ \emph{has good reduction at $v$} if it acquires good reduction over a
finite extension of $F_v$, for a number field $F$ over which it is defined (potential good reduction;
the extension may be ramified).  For a prime $\ell\ne p$, a $\Q_\ell$-representation of
$\Gal(\overline K/K)$ is \emph{potentially unramified} if an open subgroup of the inertia group acts
trivially on it, that is, if inertia acts through a finite quotient.

\emph{Motives.}  $\mathrm{Mot}(k_0)$ is Andr\'e's category of motives for motivated cycles over
$k_0$ \cite{And96}; $\langle N\rangle$ is the full Tannakian subcategory generated by an object $N$;
a tensor construction $T(N)$ is a direct sum of tensor products of copies of $N$ and $N^\vee$, as in
\cite[\S2.1]{K3split}, and a motivated class on it is a morphism $\mathbf 1\to T(N)$.  For an abelian
variety $B\ne0$ the Tate objects lie in $\langle h^1(B)\rangle$ ($\Q(-1)$ is a direct summand of
$h^1(B)^{\otimes2}$, through a polarization), so every object of $\langle h^1(B)\rangle$ is of the
form $(T(h^1(B)),e)$ with $T$ as above; $\langle h^1(0)\rangle$ consists of the sums of~$\mathbf 1$.
A motive $N$ has realizations $H_B(N)$ over $\Q$, $H_{\dR}(N)$ over $k_0$ and
$H_\ell(N)$ over $\Q_\ell$ for every prime $\ell$, and $G_N\subset\GL(H_{\dR}(N))$ is the stabilizer
of the de~Rham components of all motivated classes in all tensor constructions on $N$.  We write
$G_N^{\Q}:=\MT(H_B(N))$ for the Mumford--Tate group of the Hodge structure $H_B(N)$.  A motive $N$
is defined over a number field $F\subset k_0$, together with any finitely many motivated cycles,
after $F$ is enlarged, and $\Gal(\overline F/F)$ then acts on $H_\ell(N)$; whether inertia at $v$
acts on $H_\ell(N)$ through a finite quotient does not depend on $F$ or on the model, because two
models become isomorphic over a finite extension, by (AV1)(b) below.

\emph{Abelian type, avatars.}  A motive $M\in\mathrm{Mot}(k_0)$ is \emph{of abelian type} if
$M\in\langle h^1(B)\rangle$ for some abelian variety $B$ over $k_0$ (for finitely many abelian
varieties, take their product).  Only this motivic notion is used: a motive whose Hodge realization
lies in the category generated by the first cohomology of complex abelian varieties is not assumed
to be of abelian type.  An \emph{avatar} of $M$ is an abelian variety $A$ over $k_0$ with
$M\in\langle h^1(A)\rangle$; then $\rho_M\colon G_A\to G_M$ denotes the induced surjection, and the
avatar is \emph{central} if $\ker\rho_M$ is central in $G_A$, as a group scheme.  No condition on
reduction is part of the word \emph{avatar}: an avatar with good reduction at $v$ is an abelian
model of $M$ in the terminology of \cite[\S2.1]{K3split}.
An abelian variety $C$ is \emph{of CM type} if its Mumford--Tate group is commutative, and a
\emph{CM motive} is an object of $\langle h^1(C)\rangle$ for such a $C$ over $k_0$.  For an
abelian variety $A$, $\langle h^1(A),\text{CM}\rangle$ denotes the full Tannakian subcategory
generated by $h^1(A)$ and all CM motives.

\emph{Groups.}  Algebraic groups are affine group schemes of finite type over a field of
characteristic~$0$; they are smooth, and we argue on points over an algebraic closure.  A normal
subgroup is a closed normal subgroup, connected or not.  For a reductive group $\mathbf H$,
$\mathbf H^{\rm der}$ is its derived group, $\mathbf H^{\rm ad}=\mathbf H/Z(\mathbf H)$ its adjoint
group, and $\mathbf H(\R)^+$ the identity component of $\mathbf H(\R)$ for the real topology.
$\mathbb S=\Res_{\C/\R}\Gm$ is the Deligne torus, and a rational Hodge structure on a $\Q$-vector
space $W$ is a homomorphism $\mathbb S\to\GL(W)_\R$.

\smallskip
The proofs use the following inputs.

\smallskip
\noindent(AV1) \emph{Andr\'e.}  (a) Every Hodge cycle on a complex abelian variety is motivated
\cite[Th\'eor\`eme~0.6.2, p.~9]{And96}.  (b) For $X$ smooth projective over $k_0$, the motivated
cycles on $X_\C$ are those on $X$, under the canonical isomorphism of $\ell$-adic cohomology; for $X$
over a number field $F$, $\Gal(\overline F/F)$ acts on the motivated cycles on $X_{\overline F}$
through a finite group \cite[Scolie~2.5~a), pp.~17--18]{And96}.  A motivated cycle has realizations
in Betti, de~Rham and $\ell$-adic cohomology given by one formula, compatible with the comparison
isomorphisms \cite[D\'ef.~1, p.~14; Prop.~2.3 and \S2.4, p.~17]{And96}; in particular the de~Rham
realization of a motivated cycle on $X$ over $k_0$ lies in the $k_0$-rational subspace
$H_{\dR}(X/k_0)\subset H_{\dR}(X_\C/\C)$.  (c) The de~Rham and $\ell$-adic classes of a motivated
cycle form an absolute Hodge cycle in the sense of Deligne \cite[Prop.~2.5.1, p.~18]{And96},
\cite[\S2]{Del82}.

Two consequences are used throughout.  First, let $Z$ be an abelian variety over $k_0$.  A Hodge
class on a tensor construction on $H^1_B(Z_\C)$ is motivated over $\C$ by (a), and it is the
realization of a motivated cycle on $Z$ over $k_0$ by (b).  So on the category generated by the
$h^1$ of abelian varieties over $k_0$ the Betti realization is fully faithful into rational Hodge
structures, and for $N$ in it $G_N$ is the $k_0$-form of $G_N^{\Q}$
(the reductive group $G_N^{\Q}$ is the stabilizer of the tensors it fixes \cite[Prop.~3.1(c)]{Del82},
and these are the Hodge classes).  For $N\in\langle
h^1(B)\rangle$, presented as $N=(T(h^1(B)),e)$, $G_N^{\Q}$ is the image of $G_B^{\Q}$ under its
action on $eT(H^1_B(B))$: the image is a $\Q$-subgroup whose real points contain the Hodge
structure of $N$, so it contains $G_N^{\Q}$, and the preimage of $G_N^{\Q}$ is a $\Q$-subgroup of
$G_B^{\Q}$ whose real points contain the Hodge structure of $B$, so it is $G_B^{\Q}$.

Second, let $t$ be a Hodge class on a tensor construction on $H^1_B(Z)$, for a complex abelian
variety $Z$, and $\sigma\in\operatorname{Aut}(\C/k_0)$.  By (a) $t$ is motivated, and by (c) its
de~Rham and $\ell$-adic components form an absolute Hodge cycle.  So their $\sigma$-transports are
the components of a Hodge class $\sigma t$ on the corresponding tensor construction on
$H^1_B(\sigma Z)$ (the definition of an absolute Hodge cycle, through a model of $Z$ and $t$ over a
subfield of $\C$ of finite transcendence degree \cite[\S2]{Del82}), and $\sigma t$ is motivated by
(a), $\sigma Z$ being an abelian variety.  The map $t\mapsto\sigma t$ is compatible with
composition, tensor products and duals, because the transports are.  (The same conclusion follows
from Deligne's theorem that Hodge cycles on abelian varieties are absolutely Hodge
\cite[Main Theorem~2.11, Prop.~2.9]{Del82}.)

\smallskip
\noindent(AV2) \emph{Riemann.}  A polarizable $\Z$-Hodge structure of type $\{(1,0),(0,1)\}$ is
the first cohomology of a complex abelian variety, unique up to isomorphism, and isogeny classes of
complex abelian varieties correspond to isomorphism classes of polarizable rational Hodge structures
of that type; more precisely $A\mapsto H^1(A,\Z)$, respectively $A\mapsto H^1(A,\Q)$ on the
isogeny category, is fully faithful \cite[Th\'eor\`eme~4.7, Variante~4.8, p.~146]{Del71}.

\smallskip
\noindent(AV3) \emph{Moduli.}  For integers $g,d\ge1$ and $r\ge6^gd\sqrt{g!}$ there is a fine
moduli scheme $\mathcal A_{g,d,r}$, quasi-projective over $\Z$, of abelian schemes of dimension $g$
with a polarization of degree $d$ and a level-$r$ structure \cite[Thm.~7.9]{Mum65}, in the form
stated in \cite[Thm.~2.3.1]{Lov17}.

\smallskip
\noindent(AV4) \emph{Tannakian categories.}  A homomorphism $f\colon\mathbf H\to\mathbf H'$ of
affine group schemes over a field is a closed immersion if and only if every representation of
$\mathbf H$ is isomorphic to a subquotient of the restriction of a representation of $\mathbf H'$
\cite[Prop.~2.21(b), p.~25]{DM82}.

\smallskip
\noindent(AV5) \emph{Serre--Tate, Grothendieck.}  Let $K$ be a finite extension of $\Qp$ and $A$ an
abelian variety over $K$.  $A$ has good reduction if and only if $T_\ell(A)$ is unramified for one
(equivalently every) prime $\ell\ne p$ \cite[Thm.~1]{ST68}.  For a continuous representation of
$\Gal(\overline K/K)$ on a finite-dimensional $\Q_\ell$-vector space, $\ell\ne p$, an open subgroup of
inertia acts unipotently \cite[Appendix]{ST68}.  If $A$ acquires good reduction over a finite Galois
extension $K'$ of $K$, the inertia group of $K'/K$ acts on the special fibre $\tilde A_0$ of the
N\'eron model of $A_{K'}$ by automorphisms of the abelian variety $\tilde A_0$, and the isomorphism
$T_\ell(A)\cong T_\ell(\tilde A_0)$ is equivariant for this action, for every $\ell\ne p$
\cite[Thm.~2(ii) and its proof]{ST68}.  If a smooth projective variety has good reduction over $K$,
inertia acts trivially on its $\ell$-adic cohomology for every $\ell\ne p$ \cite[Exp.~XVI,
Cor.~2.2]{SGA4}.

\smallskip
\noindent(AV6) \emph{Grunwald--Wang at one place.}  Let $F$ be a number field, $v$ a finite place
of $F$ and $\chi_v$ a character of $\Gal(\overline{F_v}/F_v)$ of finite order $d$.  Unless $8\mid d$
and $v\mid2$, there is a character of $\Gal(\overline F/F)$ of order $d$ whose restriction to the
decomposition group at $v$ is $\chi_v$ \cite[Thm.~3.17, Lemma~6.1, Remark~6.2, Prop.~6.3,
Cor.~6.6]{Lue13}; see also \cite{AT68}.

\smallskip
\noindent(AV7) \emph{Twists.}  Let $A^1$ be an abelian variety over a number field $F$, $\mu$ a
finite commutative group of automorphisms of $A^1$ defined over $F$, and $\chi\colon\Gal(\overline
F/F)\to\mu$ a continuous homomorphism.  There is an abelian variety $A^\chi$ over $F$, the
\emph{twist of $A^1$ by $\chi$}, with an isomorphism $A^\chi_{\overline F}\cong A^1_{\overline F}$,
under which the Galois representation on the Tate module of $A^\chi$ is that of $A^1$ multiplied by
$\chi^{-1}$ (in the convention of \cite{MRS07} this is the twist by the cocycle $\chi^{-1}$)
\cite[Def.~1.1, Example~1.5(ii), Thms.~2.1(iii), 2.2(iii)]{MRS07}.

\smallskip
The following facts on Mumford--Tate groups of abelian varieties are classical; we include their
derivation from \cite[\S3]{Del82}.

\begin{lemma}\label{lem:23.1}
Let $A$ be a complex abelian variety, $V=H^1_B(A,\Q)$, $D=\End^0(A)$ and $G=\MT(V)$.
\begin{enumerate}[label=(\arabic*)]
\item $G$ is a connected reductive $\Q$-subgroup of $\GL(V)$, and it is the smallest $\Q$-subgroup
  of $\GL(V)$ whose real points contain the image of the Hodge structure $\mathbb S\to\GL(V)_\R$.
\item $D=\End_G(V)$, the commutant of $G$ in $\End(V)$.
\item The centre of $G$ lies in $\Res_{Z(D)/\Q}\Gm$: for every $\Q$-algebra $R$, $Z(G)(R)\subset
  (Z(D)\otimes R)^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cite[Prop.~3.4]{Del82} the Mumford--Tate group inside $\GL(V)\times\Gm$, the smallest
$\Q$-subgroup whose complex points contain the image of the Hodge cocharacter, is the fixer of the
rational Hodge tensors; it is reductive when $V$ is polarizable \cite[Prop.~3.6]{Del82}.  In weight~$1$ the projection to $\GL(V)$ is injective: an element
$(1,t)$ fixes the polarization, a Hodge tensor in $V^\vee\otimes V^\vee\otimes\Q(-1)$, only if
$t=1$.  So $G$ may be read in $\GL(V)$, and the minimality of (1) holds, because a $\Q$-subgroup
contains the image of $\mathbb S$ over $\R$ if and only if its complex points contain the Hodge
cocharacter and its complex conjugate, which generate that image over $\C$.  It is connected, because the
identity component of a $\Q$-group whose real points contain the image of the connected group
$\mathbb S(\R)$ still contains it.  (2) An endomorphism $f$ of $V$ is a morphism of Hodge
structures if and only if it commutes with the image of $\mathbb S$, if and only if it commutes with
$G$, since the centralizer of $f$ is a $\Q$-subgroup; and $D$ is the algebra of Hodge endomorphisms
of $V$ by (AV2).  (3) For a $\Q$-algebra $R$, $Z(G)(R)$ commutes with $G$, so it lies in
$\End_G(V)\otimes R=D\otimes R$ by (2), and it commutes with $D\otimes R$, since $G$ commutes with
$D$; so it lies in the centre $Z(D)\otimes R$.
\end{proof}

\subsection{Two facts on reductive groups}
\label{sec:23.2}

\begin{lemma}\label{lem:23.2}
Let $\mathbf H$ be a connected reductive group over a field of characteristic~$0$ and $\mathbf
N\subset\mathbf H$ a normal subgroup, with image $\overline{\mathbf N}$ in $\mathbf H^{\rm ad}$.
\begin{enumerate}[label=(\arabic*)]
\item If $\mathbf N$ is solvable (for example, if $\overline{\mathbf N}$ is commutative), then
  $\mathbf N$ is central in $\mathbf H$.  A finite normal subgroup of $\mathbf H$ is central.
  $\mathbf N$ is central if and only if it contains no simple factor of $\mathbf H^{\rm der}$, if
  and only if $\overline{\mathbf N}$ is trivial.
\item $\overline{\mathbf N}$ is connected, and $\mathbf H^{\rm ad}=\mathbf H_J\times\overline{\mathbf
  N}$, where $\mathbf H_J$ is the centralizer of $\overline{\mathbf N}$ in $\mathbf H^{\rm ad}$; this
  decomposition is defined over the ground field.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identity component $\mathbf N^\circ$ is a connected normal subgroup of $\mathbf H$; if
$\mathbf N$ is solvable, so is $\mathbf N^\circ$, and it lies in the radical of $\mathbf H$, which
is the central torus $Z(\mathbf H)^\circ$ because $\mathbf H$ is reductive \cite[17.7]{Mil18}.

(b) For $n\in\mathbf N$ the morphism $c_n\colon\mathbf H\to\mathbf N$, $g\mapsto gng^{-1}n^{-1}$,
sends $1$ to $1$, and $\mathbf H$ is connected, so $c_n(\mathbf H)\subset\mathbf N^\circ$.  If
$\mathbf N$ is finite, then $\mathbf N^\circ=1$, so $c_n$ is trivial and $n$ is central.

(c) Suppose $\mathbf N^\circ$ central, as in (a).  Then
$c_n(gg')=g\bigl(c_n(g')n\bigr)g^{-1}n^{-1}=c_n(g')\,gng^{-1}n^{-1}=c_n(g')c_n(g)$, so $c_n$ is a
homomorphism from $\mathbf H$ to the torus $\mathbf N^\circ$.  It is trivial on $\mathbf H^{\rm
der}$, which has no nontrivial homomorphism to a commutative group, and on $Z(\mathbf H)$, whose
elements commute with $n$.  Since $\mathbf H=Z(\mathbf H)^\circ\cdot\mathbf H^{\rm der}$, $c_n$ is
trivial and $n$ is central.  This proves the first sentence of (1) for solvable $\mathbf N$.  If
$\overline{\mathbf N}$ is commutative, $\mathbf N$ is an extension of the commutative group
$\overline{\mathbf N}$ by the central group $\mathbf N\cap Z(\mathbf H)$, hence solvable.

(d) A connected normal subgroup of the adjoint semisimple group $\mathbf H^{\rm ad}$ is the product
of the simple factors it contains \cite[17.22, 17.27]{Mil18}, and the quotient by it is the product of the others, again
adjoint.  So $\mathbf H^{\rm ad}/\overline{\mathbf N}^\circ$ is adjoint, and
$\overline{\mathbf N}/\overline{\mathbf N}^\circ$ is a finite normal subgroup of it, central by (b),
hence trivial.  So $\overline{\mathbf N}$ is the product of the simple factors it contains, and
$\mathbf H^{\rm ad}=\mathbf H_J\times\overline{\mathbf N}$ with $\mathbf H_J$ the product of the
others, which is the centralizer of $\overline{\mathbf N}$, the centre being trivial.  Simple factors
may be taken over the ground field: $\mathbf N$ is defined over it, so the set of geometric simple
factors that $\overline{\mathbf N}$ contains is stable under the Galois group.  This proves (2).

(e) The last sentence of (1).  If $\overline{\mathbf N}$ contains no simple factor, then
$\overline{\mathbf N}=\overline{\mathbf N}^\circ=1$ by (d).  Conversely, suppose that
$\overline{\mathbf N}$ contains a simple factor $\mathbf H_i^{\rm ad}$ of $\mathbf H^{\rm ad}$, and
let $\mathbf H_i$ be the corresponding almost-simple factor of $\mathbf H^{\rm der}$, a normal
subgroup of $\mathbf H$.  The commutator group $[\mathbf H_i,\mathbf N]$ lies in $\mathbf
H_i\cap\mathbf N$, and its image in $\mathbf H^{\rm ad}$ is $[\mathbf H_i^{\rm
ad},\overline{\mathbf N}]\supset[\mathbf H_i^{\rm ad},\mathbf H_i^{\rm ad}]=\mathbf H_i^{\rm ad}$.
So $\mathbf H_i\cap\mathbf N$ is a normal subgroup of the almost-simple group $\mathbf H_i$ that is
not central, hence equal to $\mathbf H_i$, and $\mathbf N\supset\mathbf H_i$ is not central.
Hence: if $\mathbf N$ contains no simple factor of $\mathbf H^{\rm der}$, then $\overline{\mathbf
N}$ contains no simple factor of $\mathbf H^{\rm ad}$, so $\overline{\mathbf N}=1$ and $\mathbf
N\subset Z(\mathbf H)$; if $\mathbf N$ contains one, it is not central; and $\mathbf N$ is central
if and only if $\overline{\mathbf N}$ is trivial.
\end{proof}

\begin{lemma}\label{lem:23.3}
Let $\mathbf H$ be a connected reductive group over $\Q$ and $\bar h\colon\mathbb S\to\mathbf H_\R$
a homomorphism.
\begin{enumerate}[label=(\arabic*)]
\item There is a maximal torus $T_0$ of $\mathbf H_\R$, defined over $\R$, that contains $\bar
  h(\mathbb S)$.
\item Every neighbourhood of $1$ in $\mathbf H(\R)$ contains an element $y$ such that $yT_0y^{-1}=
  T_\R$ for a maximal torus $T$ of $\mathbf H$ defined over $\Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $S=\bar h(\mathbb S)$, a torus in $\mathbf H_\R$, and $\mathbf Z$ its centralizer, a
smooth algebraic group over $\R$.  By \cite[Exp.~XIV, Th\'eor\`eme~1.1, p.~296]{SGA3} $\mathbf Z$
has a maximal torus $T_0$ defined over $\R$; maximal tori are maximal over an algebraic closure by
definition \cite[Exp.~XII, D\'efinition~1.3, p.~183]{SGA3}, so $T_0$ is maximal also over $\C$.
Since $S$ is central in $\mathbf Z$, $T_0\cdot S$ is a torus of $\mathbf Z$ containing $T_0$, so
$S\subset T_0$ \cite[Exp.~XII, Lemme~1.14, p.~190]{SGA3}.  If
$T'\supset T_{0,\C}$ is a torus of $\mathbf H_\C$, then $T'$ commutes with $T_0\supset S$, so
$T'\subset\mathbf Z_\C$ and $T'=T_{0,\C}$; so $T_0$ is a maximal torus of $\mathbf H_\R$.

(2) Let $\mathfrak h=\Lie\mathbf H$ and $\mathfrak t=\Lie T_0$.  The roots of $T_0$ are nonzero
linear forms on $\mathfrak t\otimes\C$, so their kernels meet $\mathfrak t(\R)$ in proper subspaces,
and there is a regular element $X\in\mathfrak t(\R)$: its centralizer in $\mathfrak h(\R)$ is
$\mathfrak t(\R)$, and $\operatorname{ad}X$ is semisimple.  Consider the map
\[
  \Psi\colon\mathbf H(\R)\times\mathfrak t(\R)\to\mathfrak h(\R),\qquad(g,Y)\mapsto\Ad(g)Y.
\]
Its differential at $(1,X)$ is $(Z,Y)\mapsto[Z,X]+Y$, with image $[\mathfrak h(\R),X]+\mathfrak
t(\R)=\mathfrak h(\R)$, since $\operatorname{ad}X$ is semisimple with kernel $\mathfrak t(\R)$.  So
$\Psi$ is a submersion at $(1,X)$, and by the implicit function theorem the image under $\Psi$ of
any neighbourhood of $(1,X)$ contains a neighbourhood of $X$.  Since $\mathfrak h(\Q)$ is dense in
$\mathfrak h(\R)$, there are a rational $X'\in\mathfrak h(\Q)$ and $(y,Y)$ close to $(1,X)$, with
$y$ in the given neighbourhood of $1$, such that $X'=\Ad(y)Y$; $Y$ is regular, regularity being an
open condition.  The centralizer of $Y$ in $\mathbf H_\R$ has identity component $T_0$, so the
centralizer of $X'$ has identity component $yT_0y^{-1}$.  As $X'$ is rational, the identity
component $T$ of its centralizer in $\mathbf H$ is defined over $\Q$; it is a maximal torus, and
$T_\R=yT_0y^{-1}$.
\end{proof}
The scheme of maximal tori of $\mathbf H$ is smooth, affine, connected, homogeneous under
$\mathbf H$, and rational over the ground field \cite[Exp.~XII, 7.1~d), and Exp.~XIV,
Th\'eor\`eme~6.1, pp.~334--335]{SGA3}; an argument of the same kind as (2), at finitely many places at once, is in
\cite[proof of Cor.~3.2]{PR09}.

\subsection{A central avatar inside the Mumford--Tate domain of $B$}
\label{sec:23.3}

Let $B$ be an abelian variety over $k_0$ and $M\in\langle h^1(B)\rangle$, presented as
$M=(T(h^1(B)),e)$ for a tensor construction $T$ and a motivated projector $e$.  Put
$V_\Z=H^1_B(B,\Z)$, $V=V_\Z\otimes\Q$, $G=G_B^{\Q}\subset\GL(V)$ (Lemma~\ref{lem:23.1}), and let
$h_B\colon\mathbb S\to G_\R$ be the Hodge structure of $B$.  Let $M_B=eT(V)$, with the
representation $\rho_M\colon G\to\GL(M_B)$, whose image is $G_M^{\Q}$ (\S\ref{sec:23.1}),
and put
\[
  \mathcal N=\ker\bigl(\rho_M\colon G\to G_M^{\Q}\bigr),
\]
a normal $\Q$-subgroup of $G$, with image $\overline{\mathcal N}$ in $G^{\rm ad}$.

\begin{theorem}\label{thm:23.4}
Let $B$ be an abelian variety over $k_0$ and $M\in\langle h^1(B)\rangle$, with $V$, $G$, $h_B$,
$\mathcal N$ and $\overline{\mathcal N}$ as above.  Then there is an abelian variety $A$ over $k_0$
such that:
\begin{enumerate}[label=(\arabic*)]
\item $M\in\langle h^1(A)\rangle$, and $\ker(\rho_M\colon G_A\to G_M)$ is central in $G_A$, its
  finite part included.  The induced map $G_A^{\rm ad}\to G_M^{\rm ad}$ is an isomorphism.
\item $A$ is obtained from $B$ by moving its period point: $H^1_B(A,\Q)=V$ with the Hodge structure
  $h_A=\tilde n\,h_B\,\tilde n^{-1}$ for some $\tilde n\in\mathcal N(\R)^+$.  So $G_A^{\Q}\subset G$,
  the Hodge structure of every tensor construction on which $\mathcal N$ acts trivially is the same
  for $A$ and for $B$, and the image of $G_A^{\Q}$ in $\overline{\mathcal N}$ is a $\Q$-torus.  If
  $\mathcal N$ is already central in $G$, then $A=B$.
\item The complex abelian variety with Hodge structure $(V_\Z,h_A)$ has a model over $k_0$, unique
  up to isomorphism, and the identification of $M$ with an object of $\langle h^1(A)\rangle$ is a
  motivated isomorphism over $k_0$.
\end{enumerate}
\end{theorem}

No classification of Shimura data and no canonical model is used in the proof.  Parts (1)
and~(2) are proved in this subsection for the complex abelian variety $A_\C$ with $H^1(A_\C,\Z)=
(V_\Z,h_A)$, the statement $M\in\langle h^1(A)\rangle$ being read for Hodge structures; part~(3),
with the motivic statement, is proved in \S\ref{sec:23.4}.

\begin{proof}[Proof of Theorem~\ref{thm:23.4}, parts (1) and (2)]
By Lemma~\ref{lem:23.2}(2), $\overline{\mathcal N}$ is connected and $G^{\rm ad}=G_J\times
\overline{\mathcal N}$ over $\Q$, with $G_J$ the centralizer of $\overline{\mathcal N}$.  The map
$G\to G_M^{\Q}$ induces an isomorphism $G_J\cong(G_M^{\Q})^{\rm ad}$: the map $G\to(G/\mathcal
N)^{\rm ad}$ is onto with kernel the preimage $\mathcal N_1$ of $Z(G/\mathcal N)$; $\mathcal
N_1\supset\mathcal N\cdot Z(G)$, and $\mathcal N_1/(\mathcal N\cdot Z(G))$ is a central subgroup of
$G/(\mathcal N\cdot Z(G))=G^{\rm ad}/\overline{\mathcal N}=G_J$, which is adjoint, so it is trivial;
hence $(G_M^{\Q})^{\rm ad}=(G/\mathcal N)^{\rm ad}=G/(\mathcal N\cdot Z(G))=G_J$.  Let
$\pr_c\colon G\to\overline{\mathcal N}$ be the composite of $G\to G^{\rm ad}$ with the second
projection; on $\mathcal N$ it is the quotient map $\mathcal N\to\overline{\mathcal N}$.

\emph{Step 1 (a $\Q$-torus in the directions $M$ does not see).}  Put $\bar h_c=\pr_c\circ
h_B\colon\mathbb S\to\overline{\mathcal N}_\R$.  The group $\overline{\mathcal N}$ is connected
reductive (adjoint semisimple) over $\Q$, so Lemma~\ref{lem:23.3} applies to it.  It gives a
maximal torus $T_0\subset\overline{\mathcal N}_\R$ defined over $\R$ and containing $\bar
h_c(\mathbb S)$, an element $\bar n\in\overline{\mathcal N}(\R)^+$ (take the neighbourhood of $1$
inside $\overline{\mathcal N}(\R)^+$) and a maximal torus $T_c\subset\overline{\mathcal N}$ defined
over $\Q$ with $\bar nT_0\bar n^{-1}=T_{c,\R}$.  So $\bar n\bar h_c\bar n^{-1}$ factors through
$T_{c,\R}$.

\emph{Step 2 (lifting $\bar n$ into $\mathcal N$).}  The map $\mathcal N^\circ\to\overline{\mathcal
N}$ is surjective: its image is closed, connected and of finite index in the connected group
$\overline{\mathcal N}$.  On real points it is a submersion, so the image of $\mathcal N^\circ(\R)^+$
is an open connected subgroup of $\overline{\mathcal N}(\R)$, that is, $\overline{\mathcal N}(\R)^+$.
Choose $\tilde n\in\mathcal N(\R)^+$ with $\pr_c(\tilde n)=\bar n$, and put
\[
  h_A=\tilde n\,h_B\,\tilde n^{-1}\colon\mathbb S\to G_\R .
\]

\emph{Step 3 ($(V_\Z,h_A)$ is the first cohomology of an abelian variety).}  The element $\tilde
n\in G(\R)\subset\GL(V_\R)$ is an isomorphism of real Hodge structures $(V_\R,h_B)\to(V_\R,h_A)$, so
$(V,h_A)$ is of type $\{(1,0),(0,1)\}$.  Let $\psi$ be a Riemann form of $B$ on $V_\Z$: $G\subset
\GSp(\psi)$, with multiplier $\nu$, and $\psi(x,h_B(i)y)$ is symmetric and definite.  Then
\[
  \psi(x,h_A(i)y)=\nu(\tilde n)\,\psi\bigl(\tilde n^{-1}x,\,h_B(i)\,\tilde n^{-1}y\bigr),
\]
and $\nu(\tilde n)>0$ because $\tilde n$ lies in the connected group $\mathcal N(\R)^+$.  So $\psi$
polarizes $(V_\Z,h_A)$, and by (AV2) there is a complex abelian variety $A_\C$ with
$H^1(A_\C,\Z)=(V_\Z,h_A)$.

\emph{Step 4 ($M$ is unchanged).}  Let $G'=\MT(V,h_A)$, the smallest $\Q$-subgroup of $\GL(V)$
whose real points contain $h_A(\mathbb S)$ (Lemma~\ref{lem:23.1}(1)).  Since $h_A(\mathbb
S)\subset G_\R$, $G'\subset G$.  The projector $e$ is $G$-invariant, hence $G'$-invariant, hence a
Hodge class for $(V,h_A)$.  The Hodge structure induced by $h_A$ on $eT(V)$ is
$\rho_M\circ h_A=\rho_M(\tilde n)\,(\rho_M\circ h_B)\,\rho_M(\tilde n)^{-1}=\rho_M\circ h_B$,
because $\tilde n\in\mathcal N(\R)=\ker\rho_M(\R)$.  So
\[
  eT\bigl(H^1(A_\C,\Q)\bigr)=M_B\quad\text{as rational Hodge structures, by the identity map of
  }eT(V).
\]
More generally, $h_A$ and $h_B$ induce the same Hodge structure on every $G$-stable subquotient of a
tensor construction on $V$ on which $\mathcal N$ acts trivially.

\emph{Step 5 ($G'\to G_M^{\Q}$ is onto).}  $\rho_M(G')$ is a $\Q$-subgroup of $G_M^{\Q}$ whose real
points contain $\rho_M\circ h_A=\rho_M\circ h_B$, the Hodge structure of $M_B$, and $G_M^{\Q}$ is
its Mumford--Tate group.  So $\rho_M(G')=G_M^{\Q}$.

\emph{Step 6 (the kernel is central).}  The kernel of $\rho_M|_{G'}$ is $\mathcal N'=G'\cap\mathcal
N$, a normal subgroup of the connected reductive group $G'$ (Lemma~\ref{lem:23.1}(1)).  The image
of $\tilde n$ in $G^{\rm ad}=G_J\times\overline{\mathcal N}$ is $(1,\bar n)$, so the image of $h_A$
in $G^{\rm ad}$ is $(h_J,\bar n\bar h_c\bar n^{-1})$, where $h_J$ is the $G_J$-component of $h_B$.
So $h_A(\mathbb S)$ lies in the real points of the $\Q$-subgroup $G\times_{G^{\rm ad}}(G_J\times
T_c)$, and so does $G'$: the image of $G'$ in $\overline{\mathcal N}$ lies in $T_c$.  The image of
$\mathcal N'\subset\mathcal N$ in $G^{\rm ad}$ lies in $(1\times\overline{\mathcal N})\cap(G_J\times
T_c)=1\times T_c$, a commutative group, and $\mathcal N'\cap Z(G)$ is central in $G'$.  So $\mathcal
N'$ is an extension of a commutative group by a central one, hence solvable, and
Lemma~\ref{lem:23.2}(1), applied in $G'$, shows that $\mathcal N'$ is central in $G'$, its finite
part included.  Finally $G'^{\rm ad}\to(G_M^{\Q})^{\rm ad}$ is an isomorphism: it is onto by
Step~5, and its kernel is the image in $G'^{\rm ad}$ of $\rho_M^{-1}(Z(G_M^{\Q}))\cap G'$, a normal
subgroup of $G'$ that is an extension of a commutative group by the central $\mathcal N'$, hence
central by Lemma~\ref{lem:23.2}(1); so that image is trivial.

\emph{Step 7 (the case $\mathcal N$ central).}  Then $\overline{\mathcal N}=1$, and conjugation by
any $\tilde n\in\mathcal N(\R)$ fixes $h_B$, so $h_A=h_B$ and $A=B$.

The image of $G'$ in $\overline{\mathcal N}$ is a connected $\Q$-subgroup of the torus $T_c$, hence
a $\Q$-torus.  This proves (1) and (2) for $A_\C$, with $G_A^{\Q}=G'$.
\end{proof}

Two facts about $G'$ are used for the descent.  Let $\mathfrak n=\Lie\bigl((\mathcal
N^\circ)^{\rm der}\bigr)$ and $\mathfrak g_J$ its centralizer in $\Lie(G^{\rm der})$.  These are
ideals stable under $\Ad(G)$, and $\Lie(G^{\rm der})=\mathfrak g_J\oplus\mathfrak n$, compatibly with
$\Lie(G^{\rm ad})=\Lie(G_J)\oplus\Lie(\overline{\mathcal N})$: $\mathcal N^\circ$ is reductive,
being a connected normal subgroup of $G$, and the torus $Z(\mathcal N^\circ)^\circ$ is normal in the
connected group $G$, hence central, so $(\mathcal N^\circ)^{\rm der}$ maps onto
$\overline{\mathcal N}$ and $\mathfrak n$ maps isomorphically onto $\Lie(\overline{\mathcal N})$.
\begin{enumerate}[label=(\alph*)]
\item $\Lie(G'^{\rm der})=\mathfrak g_J$.  Indeed $G'^{\rm der}\subset G^{\rm der}$, and the image
  of $G'^{\rm der}$ in $\overline{\mathcal N}$ is a connected semisimple subgroup of the torus $T_c$,
  hence trivial; so $\Lie(G'^{\rm der})$ has zero projection to $\mathfrak n$ and lies in $\mathfrak
  g_J$.  And $\dim G'^{\rm der}=\dim(G_M^{\Q})^{\rm ad}=\dim G_J=\dim\mathfrak g_J$, by Step~6 and the
  isomorphism $G_J\cong(G_M^{\Q})^{\rm ad}$.
\item $\Ad(h_A(z))=\Ad(h_B(z))$ on $\mathfrak g_J$ for all $z\in\mathbb S(\R)$.  Indeed $\mathcal
  N^\circ=Z(\mathcal N^\circ)^\circ\cdot(\mathcal N^\circ)^{\rm der}$; the first factor is central in
  $G$, and the second is connected with Lie algebra $\mathfrak n$, which commutes with $\mathfrak
  g_J$.  So $\Ad(\tilde n)$ is the identity on $\mathfrak g_J$, and $\Ad(h_B(z))$ preserves
  $\mathfrak g_J$.
\end{enumerate}

\subsection{Descent to $\Qbar$}
\label{sec:23.4}

\begin{lemma}\label{lem:23.5}
Let $A''$ be a complex abelian variety of dimension $g$.  If the set of isomorphism classes
$\{\sigma A'':\sigma\in\operatorname{Aut}(\C/k_0)\}$ is countable, then $A''$ has a model over
$k_0$, unique up to isomorphism.
\end{lemma}

\begin{proof}
Choose a polarization $\xi$ of $A''$, of some degree $d$, and a level-$r$ structure $\eta$ with
$r\ge6^gd\sqrt{g!}$, and let $x\in\mathcal A_{g,d,r}(\C)$ be the moduli point of $(A'',\xi,\eta)$
(AV3).  For $\sigma\in\operatorname{Aut}(\C/k_0)$, $\sigma x$ is the moduli point of
$(\sigma A'',\sigma\xi,\sigma\eta)$.  An abelian variety has countably many polarizations, its
N\'eron--Severi group being finitely generated, and finitely many level-$r$ structures; so the orbit
$\operatorname{Aut}(\C/k_0)\cdot x$ is countable.  Suppose that $x$ is not a $k_0$-point.  Let $Z$
be the Zariski closure of $x$ over $k_0$, an irreducible $k_0$-variety of dimension $\ge1$, with
function field $k_0(x)\subset\C$.  Every $k_0$-embedding $\varphi\colon k_0(x)\to\C$ extends to an
automorphism of $\C$, because $\C$ has the same (uncountable) transcendence degree over the
countable fields $k_0(x)$ and $\varphi(k_0(x))$ and is algebraically closed.  So the orbit of $x$ is
the set of all $k_0$-generic points of $Z(\C)$.  That set is uncountable: $k_0$ is countable, so $Z$
has only countably many proper closed subvarieties defined over $k_0$, and a complex variety of
positive dimension is not a countable union of proper closed subvarieties.  This is a
contradiction.  So $x\in\mathcal A_{g,d,r}(k_0)$, and the fibre of the universal family at $x$ is a
model of $A''$ over $k_0$.  Two models over $k_0$ that are isomorphic over $\C$ are isomorphic over
$k_0$: their isomorphism scheme is locally of finite type over the algebraically closed field $k_0$
and has a $\C$-point, hence a $k_0$-point.
\end{proof}

\begin{lemma}\label{lem:23.6}
Let $B$ be an abelian variety over $k_0$, $V_\Z=H^1_B(B,\Z)$, $V=V_\Z\otimes\Q$, $G=G_B^{\Q}$ and
$h_B$ its Hodge structure.  Let $h_A\colon\mathbb S\to G_\R$ be such that $(V_\Z,h_A)$ is a
polarizable Hodge structure of type $\{(1,0),(0,1)\}$, with Mumford--Tate group $G'\subset G$, and
assume:
\begin{itemize}
\item[$(\ast)$] there is a subspace $\mathfrak m\subset\End(V)$, stable under $\Ad(G)$, with
  $\Lie(G'^{\rm der})=\mathfrak m$ and $\Ad(h_A(z))|_{\mathfrak m}=\Ad(h_B(z))|_{\mathfrak m}$ for
  all $z\in\mathbb S(\R)$.
\end{itemize}
Then the complex abelian variety $A_\C$ with $H^1(A_\C,\Z)=(V_\Z,h_A)$ has a model over $k_0$.
\end{lemma}

\begin{proof}
\emph{(1) Four Hodge classes.}  Let $q\in\End(\End V)$ be an $\Ad(G)$-equivariant projector onto
$\mathfrak m$, defined over $\Q$; it exists because $G$ is reductive.  It is $G$-invariant, hence a
Hodge class on $B$ (for $h_B$) and, since $G'\subset G$, on $A_\C$ (for $h_A$); write $q_B$ and
$q_A$ for it in these two roles.  By $G$-equivariance and $(\ast)$,
\[
  q\circ\Ad(h_A(z))=\Ad(h_A(z))\circ q=\Ad(h_B(z))\circ q,\qquad
  q\circ\Ad(h_B(z))=\Ad(h_B(z))\circ q=\Ad(h_A(z))\circ q.
\]
So the linear map $q$, read as
\[
  q_{BA}\in\Hom\bigl(\End H^1(A_\C),\End H^1(B_\C)\bigr)\quad\text{and as}\quad
  q_{AB}\in\Hom\bigl(\End H^1(B_\C),\End H^1(A_\C)\bigr),
\]
is a Hodge class on a tensor construction on $H^1(A_\C\times B_\C)$.  These four classes satisfy
\begin{equation}\label{eq:23.1}
\begin{gathered}
  q_A^2=q_A,\quad q_B^2=q_B,\quad q_{AB}q_{BA}=q_A,\quad q_{BA}q_{AB}=q_B,\quad
  q_{BA}q_A=q_{BA}=q_Bq_{BA},\\
  q_A[q_Ax,q_Ay]=[q_Ax,q_Ay],\qquad q_{BA}\bigl([q_Ax,q_Ay]\bigr)=[q_{BA}x,q_{BA}y]
\end{gathered}
\end{equation}
for all $x,y$, each of which is an identity between tensors built from $q_A,q_B,q_{BA},q_{AB}$ and
the commutator tensors of $\End$; they hold because all four are the one map $q$ and $\mathfrak m=\im
q$ is a Lie subalgebra.  They imply that $q_{BA}$ maps $\im(q_A)$ isomorphically onto $\im(q_B)$,
with inverse $q_{AB}$, as Lie algebras.

\emph{(2) Conjugation.}  By (AV1)(a), $q_A,q_B,q_{BA},q_{AB}$ are motivated.  Let
$\sigma\in\operatorname{Aut}(\C/k_0)$.  By the second consequence of (AV1)
(\S\ref{sec:23.1}), $\sigma q_A$, $\sigma q_{BA}$ and $\sigma q_{AB}$ are Hodge classes,
motivated, on the corresponding tensor constructions on $H^1(\sigma A_\C)$ and $H^1(\sigma
A_\C\times B_\C)$, since $\sigma(B_\C)=B_\C$ canonically, $B$ being defined over $k_0$.  And $\sigma
q_B=q_B$: by (AV1)(b), $q_B$ is the realization of a motivated cycle on $B$ over $k_0$, whose
$\ell$-adic and de~Rham realizations are $k_0$-rational and so are fixed by $\sigma$.  The relations
\eqref{eq:23.1} are preserved, because conjugation commutes with composition and tensor products,
and the commutator tensor of $\End H^1(\sigma A_\C)$ is the conjugate of that of $\End H^1(A_\C)$.
Put $H_\sigma=H^1(\sigma A_\C,\Q)$, with Hodge structure $h_\sigma$ and Mumford--Tate group
$G_\sigma$, and $\mathfrak m_\sigma=\im(\sigma q_A)\subset\End(H_\sigma)$.  By \eqref{eq:23.1},
$\sigma q_{BA}$ restricts to an isomorphism of Lie algebras $\mathfrak m_\sigma\to\im(q_B)=\mathfrak
m$, and it is a morphism of Hodge structures, $\mathfrak m$ carrying $\Ad\circ h_B$.  So
\begin{equation}\label{eq:23.2}
  \sigma q_{BA}\circ\Ad(h_\sigma(z))|_{\mathfrak m_\sigma}=\Ad(h_B(z))|_{\mathfrak m}\circ\sigma
  q_{BA}\qquad(z\in\mathbb S(\R)).
\end{equation}

\emph{(3) $\mathfrak m_\sigma=\Lie(G_\sigma^{\rm der})$.}  For a complex abelian variety $A'''$ let
$G_{\dR}(A''')\subset\GL(H^1_{\dR}(A'''/\C))$ be the stabilizer of the de~Rham components of all
Hodge classes in all tensor constructions on $H^1(A''')$; under the comparison isomorphism it is
$\MT(H^1(A'''))_\C$, the Mumford--Tate group being the stabilizer of the Hodge classes
\cite[Prop.~3.1(c)]{Del82}.  The $\sigma$-semilinear bijection
$H^1_{\dR}(A_\C/\C)\to H^1_{\dR}(\sigma A_\C/\C)$ is compatible with tensor constructions and
carries the de~Rham components of the Hodge classes of $A_\C$ onto those of $\sigma A_\C$, by the
conjugation of step (2) and its inverse, conjugation by $\sigma^{-1}$.  So it carries
$G_{\dR}(A_\C)$ onto $G_{\dR}(\sigma A_\C)$, hence $\Lie(G_{\dR}(A_\C)^{\rm der})$, which is the
image of the de~Rham component of $q_A$ by $(\ast)$, onto $\Lie(G_{\dR}(\sigma A_\C)^{\rm der})$,
and the image of the de~Rham component of $q_A$ onto that of $\sigma q_A$.  Therefore
$\Lie(G_\sigma^{\rm der})\otimes\C=\mathfrak m_\sigma\otimes\C$ inside $\End(H_\sigma)\otimes\C$,
the motivated class $\sigma q_A$ being compatible with the comparison isomorphism of $\sigma A_\C$;
since both are $\Q$-subspaces of $\End(H_\sigma)$, $\Lie(G_\sigma^{\rm der})=\mathfrak m_\sigma$.

\emph{(4) Counting.}  Fix a basis of $H_\sigma$, so that $H_\sigma=\Q^{2g}$.  Then $G_\sigma$ is a
connected reductive $\Q$-subgroup of $\GL_{2g}$, and $\iota_\sigma=\sigma q_{BA}|_{\mathfrak
m_\sigma}$ is a $\Q$-linear isomorphism $\Lie(G_\sigma^{\rm der})\to\mathfrak m$.  There are
countably many algebraic $\Q$-subgroups of $\GL_{2g}$, each being defined by an ideal of a
countable noetherian ring, and for each of them countably many $\Q$-linear maps $\Lie(G_\sigma^{\rm
der})\to\mathfrak m$.  Fix such a pair $(G'',\iota'')$, and let $h_1,h_2\colon\mathbb S\to G''_\R$
both satisfy \eqref{eq:23.2} with $\iota''$ in place of $\sigma q_{BA}$.  Then
$c(z)=h_2(z)h_1(z)^{-1}$ acts trivially on $\Lie(G''^{\rm der})\otimes\R$, so it centralizes the
connected group $G''^{\rm der}$, and it lies in $Z_{G''}(G''^{\rm der})=Z(G'')$, because
$G''=Z(G'')^\circ\cdot G''^{\rm der}$.  Since $c(z)$ is central,
$c(zz')=h_2(z)c(z')h_1(z)^{-1}=c(z)c(z')$, so $c$ is a homomorphism $\mathbb S\to Z(G'')_\R$.  The
group $\Hom(\mathbb S,Z(G'')_\R)$ embeds in $\Hom(\mathbb G_{m,\C}^2,Z(G'')_\C)$, which is
countable, $Z(G'')$ being of multiplicative type.  So for each pair $(G'',\iota'')$ the solutions of
\eqref{eq:23.2} form a countable set, and the rational Hodge structures $(H_\sigma,h_\sigma)$,
$\sigma\in\operatorname{Aut}(\C/k_0)$, lie in countably many isomorphism classes.

\emph{(5) Conclusion.}  By (AV2) the abelian varieties $\sigma A_\C$ lie in countably many isogeny
classes, and an isogeny class contains countably many isomorphism classes, the lattices
commensurable with a given one being countable.  Lemma~\ref{lem:23.5} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:23.4}, part (3)]
Hypothesis $(\ast)$ of Lemma~\ref{lem:23.6} holds for the $h_A$ constructed in
\S\ref{sec:23.3}, with $\mathfrak m=\mathfrak g_J$, by facts (a) and (b) there.  So
$A_\C$ has a model $A$ over $k_0$, unique up to isomorphism by Lemma~\ref{lem:23.5}.  The identity
map $eT(H^1(A_\C))\to M_B$ of Step~4 is an isomorphism of Hodge structures, that is, a Hodge class
on a tensor construction on $H^1((A\times B)_\C)$; so are its inverse and $e$ on $T(H^1(A_\C))$.
By the first consequence of (AV1) they are realizations of motivated cycles over $k_0$.  So the
identity map is an isomorphism of motives $(T(h^1(A)),e)\cong M$ over $k_0$, and $M\in\langle
h^1(A)\rangle$.  Under this isomorphism and the comparison isomorphism, $\rho_M\colon G_A\to G_M$
becomes, after extension of scalars to $\C$, the extension to $\C$ of $\rho_M|_{G'}$, which is onto
with central kernel and induces an isomorphism of adjoint groups (Steps~5 and~6); these properties
descend from $\C$ to $k_0$.
\end{proof}

\begin{remark}\label{rem:23.7}
The existence of a central avatar is due to Noot.  That every abelian motive $M$ over an
algebraically closed $F\subset\C$ lies in $\langle h^1(A),\text{CM}\rangle$ for an abelian variety $A$
whose derived Mumford--Tate group is a central isogeny cover of $G_M^{\rm der}$ is Noot's
\cite[Cor.~3.6, with Cor.~2.15 and Prop.~3.4]{Noo06}; a central avatar $A\times C$ follows.
Theorem~\ref{thm:23.4} gives a different central avatar, inside the Mumford--Tate domain of a
given $B$ (same $H^1$, period point moved in $\mathcal N(\R)^+$), and descends it to $\Qbar$ without
canonical models (Lemma~\ref{lem:23.6}); Noot's descent \cite[Prop.~3.1]{Noo06} uses canonical
models.  For related constructions see Deligne \cite[Prop.~2.3.10]{Del79SV}, Milne
\cite[Thms.~1.7(b), 1.8]{Mil25}, Commelin \cite[\S8]{Com18} and Patrikis \cite{Pat19,Pat17}.
Lemma~\ref{lem:23.2}(1) is the classical fact that a solvable normal subgroup of a connected
reductive group is central.
\end{remark}

\subsection{Good reduction of central avatars}
\label{sec:23.5}

\begin{lemma}\label{lem:23.8}
Let $P\in\mathrm{Mot}(k_0)$ be a motive of abelian type and $Q\in\langle P\rangle$ such that
$\ker(G_P\to G_Q)$ is central in $G_P$.  If, for one prime $\ell\ne p$, the inertia group at $v$
acts on $H_\ell(Q)$ through a finite quotient, then it acts on $H_\ell(P)$ through a finite quotient.
\end{lemma}

\begin{proof}
Since $P$ is of abelian type, $G_P^{\Q}=\MT(H_B(P))$ is a connected reductive $\Q$-group
(Lemma~\ref{lem:23.1}(1) and \S\ref{sec:23.1}), with $H_\ell(P)=H_B(P)\otimes\Q_\ell$
compatibly with motivated cycles (AV1)(b).  Take $F$ so large that the finitely many motivated
classes defining $G_P^{\Q}\subset\GL(H_B(P))$, and the projector cutting out $Q$, have
$\Gal(\overline F/F)$-invariant $\ell$-adic realizations (AV1)(b).  Then the image $\rho_\ell$ of
$\Gal(\overline F/F)$ in $\GL(H_\ell(P))$ lies in $G_P^{\Q}(\Q_\ell)$, and $\Gal(\overline F/F)$
acts on $H_\ell(Q)$ through $\rho_Q\circ\rho_\ell$, where $\rho_Q\colon G_P^{\Q}\to G_Q^{\Q}$.  After
a finite extension of $K=F_v$, the inertia group $I$ acts trivially on $H_\ell(Q)$, so $\rho_\ell(I)$
lies in the kernel of $\rho_Q$, which is central.  By Grothendieck's theorem (AV5) an open subgroup
$I'\subset I$ acts unipotently on $H_\ell(P)$.  The centre of the connected reductive group
$G_P^{\Q}$ is of multiplicative type, so its elements are semisimple, and an element that is
unipotent and semisimple is~$1$.  So $I'$ acts trivially on $H_\ell(P)$.
\end{proof}

For $P=h^1(A)$, $A$ an abelian variety, Lemma~\ref{lem:23.8} together with (AV5) is
\cite[Lemma~2.19]{K3split}.

In parts (2)--(4) of the next theorem the hypotheses (A1)--(A4) for an abelian variety $A$ with good
reduction at $v$ are those of \cite[\S2.3]{K3split}, which restate, in contragredient form,
properties of $A$ studied in Part~\ref{part:V} (\S\ref{sec:15},
Lemma~\ref{lem:15.19}, Theorem~\ref{thm:13.2}); the notions of a $k_0$-marking, of
$\mathrm{Gen}(M,\mathbf c)$, of $\Phi_M$ and of the property $(\mathrm{Fr})$, of the comparison point
$x_M$ and the torus $H_M$, and of the abelian marking $\mathfrak S(M)$ are those of
\cite[Def.~2.7, Def.~2.8, \S\S2.5--2.6, Lemma~2.12, Def.~2.16]{K3split}.

\begin{theorem}\label{thm:23.9}
Let $M\in\mathrm{Mot}(k_0)$ be a motive of abelian type, defined over a number field $F\subset k_0$.
Suppose that for one prime $\ell\ne p$ the inertia group at $v$ acts on $H_\ell(M)$ through a finite
quotient.  Let $A$ be a central avatar of $M$ (Theorem~\ref{thm:23.4}).
\begin{enumerate}[label=(\arabic*)]
\item $A$ has good reduction at $v$, over a finite extension $K'$ of $F_v$ which may be ramified
  over $F_v$.  So $H_{\ell'}(M)$ is potentially unramified at $v$ for every prime $\ell'\ne p$, and
  $H_p(M)$ is potentially crystalline.
\end{enumerate}
In (2)--(4), assume moreover (A1)--(A4) for $A$, with $A_0$ the reduction of a good model of $A$
over the ring of integers of $K'$; so (A1)--(A4) are used over a base that may be ramified over
$F_v$, even when $F_v$ is unramified over $\Qp$.  Let $G_M$, $H_M$, $x_M$, $\Phi_M$ and $\mathfrak
S(M)$ be computed with $A$.
\begin{enumerate}[label=(\arabic*),resume]
\item After enlarging $F$, $(\mathrm{Fr})$ holds for $M$: $\Phi_M$ is a $k_0$-generic point of its
  $G_M$-conjugacy class, and $\trdeg_{k_0}k_0(\Phi_M)=\dim G_M-\dim Z_{G_M}(\Phi_M)$.
\item The image of $x_M$ in $H_M\backslash G_M$ is $k_0$-generic, $H_M$ being the connected
  Frobenius torus of the crystalline realization of $M$; every finite family $\mathbf c\subset
  \mathfrak S(M)\otimes k_0$ is a $k_0$-marking of $M$ and $\mathrm{Gen}(M,\mathbf c)$ holds; and the
  field generated by the readings of all of $\mathfrak S(M)$ has transcendence degree $\dim G_M-\dim
  H_M$ over $k_0$.  If $A'$ is another avatar of $M$ with good reduction at $v$, (A1) and (A4) hold
  for $A'$ and for $A\times A'$, and $w\colon M\to M'$ is a motivated isomorphism onto an object $M'$ of
  $\langle h^1(A')\rangle$, then $w_{\cris}(\mathfrak S(M))=\mathfrak S(M')$, the realizations being
  taken over a common field over which $A$ and $A'$ have good models: the abelian marking
  does not depend on the avatar.
\item Let $X$ be smooth projective over $k_0$ with good reduction at $v$, and $\iota$ a motivated
  isomorphism onto $M$ from $h^i(X)(a)$ or from a direct summand of $h^i(X)(a)$ cut out by a
  motivated projector.  Then (2) and (3) hold for the crystalline cohomology of $X_0$ itself (or
  that summand), with the Berthelot--Ogus comparison of $X$, the Frobenius of $X_0$ and the marking
  $\iota_{\cris}^{-1}(\mathfrak S(M))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The Galois action on $H_\ell(M)$ is that of any model of $M$ over a number field
(\S\ref{sec:23.1}); the isomorphism $M\cong(T(h^1(A)),e)$ is defined over a finite
extension, over which it is Galois-equivariant.  Lemma~\ref{lem:23.8} with $P=h^1(A)$ and $Q=M$
shows that an open subgroup of inertia acts trivially on $H^1_\ell(A)$, so by (AV5) $A$ has good
reduction over a finite extension $K'$ of $F_v$.  Then, for every $\ell'\ne p$, inertia of $K'$ acts
trivially on $H^1_{\ell'}(A)$ (AV5), hence on the tensor constructions on it and, after a finite
extension over which the projector $e$ is defined, on $H_{\ell'}(M)$.  The representation
$H^1_p(A)$ is crystalline over $K'$ by the crystalline comparison theorem \cite[Thm.~1.1(i)]{BMS18}
(in the form of \cite[\S2.2, (cris)]{K3split}), hence so are the tensor constructions on it and,
after a finite extension over which $e$ is defined, their direct summand $H_p(M)$.

(2), (3), (4).  By (1), $A$ is an abelian variety over $k_0$ with good reduction at $v$ and
$M\in\langle h^1(A)\rangle$, that is, an abelian model of $M$, and (A1)--(A4) hold for $A$ by
hypothesis.  So \cite[Thm.~2.18]{K3split} applies to $A$ and $M$, and its parts (2), (1) and (3) are
statements (2), (3) and (4); the group $G_M$ is connected, being a Mumford--Tate group, and
$\Phi_M$ is semisimple, as in the proof of \cite[Thm.~2.18]{K3split}; these are the hypotheses of
\cite[Thm.~2.14(3)]{K3split}.  The independence of the marking in (3) is
\cite[Lemma~2.17(iii)]{K3split}, applied to $A$ and $A'$.
\end{proof}

\begin{remark}\label{rem:23.10}
Part (1) of Theorem~\ref{thm:23.9} is the central-inertia argument of Paugam
\cite[proof of Prop.~4.1.2]{Pau04} applied to the avatar of Theorem~\ref{thm:23.4}; parts
(2)--(4), the period statements, are \cite[Thm.~2.18]{K3split} with its hypothesis of an abelian
model discharged, under the hypotheses (A1)--(A4) for $A$.  Lemma~\ref{lem:23.8} is that argument.
\end{remark}

\subsection{Good reduction depends only on the adjoint motive}
\label{sec:23.6}

\begin{definition}\label{def:23.11}
For a motive $M$ of abelian type, the \emph{central hull} $\mathcal Z(M)$ is the full subcategory of
$\mathrm{Mot}(k_0)$ whose objects are the motives $Y$ of abelian type such that
$\ker(G_{M\oplus Y}\to G_M)$ is central in $G_{M\oplus Y}$.  The \emph{adjoint motive} of $M$ is
$\mathfrak g_M=\Lie(G_M^{\rm der})\subset\End(M)$.
\end{definition}

That $\mathfrak g_M$ is an object of $\langle M\rangle$: $\Lie((G_M^{\Q})^{\rm der})\subset
\End(H_B(M))$ is stable under $G_M^{\Q}$, so it is a sub-Hodge structure, cut out by a
$G_M^{\Q}$-equivariant projector, which is a Hodge class and hence, by the first consequence of
(AV1), a motivated projector over $k_0$.

\begin{theorem}\label{thm:23.12}
Let $M$ be a motive of abelian type.
\begin{enumerate}[label=(\arabic*)]
\item $\mathcal Z(M)$ is a Tannakian subcategory of $\mathrm{Mot}(k_0)$, closed under subquotients.
  It contains $M$, every CM motive, and $h^1(A)$ for every central avatar $A$ of $M$.
\item The following are equivalent:
  \begin{enumerate}[label=(\roman*)]
  \item $M$ has an avatar with good reduction at $v$;
  \item $M$ has a central avatar with good reduction at $v$;
  \item $H_\ell(M)$ is potentially unramified at $v$ for one prime $\ell\ne p$;
  \item $H_\ell(M)$ is potentially unramified at $v$ for every prime $\ell\ne p$;
  \item the adjoint motive $\mathfrak g_M$ is potentially unramified at $v$ for one prime $\ell\ne p$;
  \item every object of $\mathcal Z(M)$ is potentially unramified at $v$, for every prime $\ell\ne p$.
  \end{enumerate}
\item In particular, $M$ has an abelian model, an avatar with good reduction at $v$, which is the
  hypothesis on $M$ in \cite[Thm.~2.18]{K3split}, if and only if $H_\ell(M)$ is potentially
  unramified at $v$ for one prime $\ell\ne p$, if and only if $\mathfrak g_M$ is; this condition
  depends only on the adjoint motive of $M$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) \emph{$M\in\mathcal Z(M)$}: the kernel is trivial.  \emph{CM motives}: if $Y$ is a CM motive,
$G_Y^{\Q}$ is a torus, $G^{\Q}_{M\oplus Y}\subset G_M^{\Q}\times G_Y^{\Q}$, and the kernel of the
first projection lies in $1\times G_Y^{\Q}$, so it is commutative, hence central by
Lemma~\ref{lem:23.2}(1).  \emph{Closure.}  Let $Y_1,Y_2\in\mathcal Z(M)$ and $G_{12}=G^{\Q}_{M\oplus
Y_1\oplus Y_2}$, a subgroup of $G^{\Q}_{M\oplus Y_1}\times_{G_M^{\Q}}G^{\Q}_{M\oplus Y_2}$.  The
kernel of $G_{12}\to G_M^{\Q}$ lies in the product of the two central kernels, so it is commutative,
hence central (Lemma~\ref{lem:23.2}(1)).  For $Y'\in\langle M\oplus Y_1\oplus Y_2\rangle$, the
group $G^{\Q}_{M\oplus Y'}$ is a quotient of $G_{12}$, compatibly with the maps to $G_M^{\Q}$, so
$\ker(G^{\Q}_{M\oplus Y'}\to G_M^{\Q})$ is the image of $\ker(G_{12}\to G_M^{\Q})$, and the image of
a central subgroup under a surjection is central.  So $\mathcal Z(M)$ is closed under direct sums,
tensor products, duals and subquotients, and contains the unit object.  \emph{Central avatars}: if
$A$ is a central avatar, then $M\in\langle h^1(A)\rangle$, $G_{M\oplus h^1(A)}=G_A$, and the kernel
is central by definition.

(2) The implications (ii)$\Rightarrow$(i), (iv)$\Rightarrow$(iii) and (vi)$\Rightarrow$(iv) are
clear, the last because $M\in\mathcal Z(M)$.  (i)$\Rightarrow$(iv): if $A$ is an avatar with good
reduction over $K'$, inertia of $K'$ acts trivially on $H^1_\ell(A)$ for every $\ell\ne p$ (AV5),
hence on $H_\ell(M)$ after a finite extension over which the projector and the isomorphism
presenting $M$ are defined.  (iii)$\Rightarrow$(ii): Theorem~\ref{thm:23.4} gives a central
avatar, and Theorem~\ref{thm:23.9}(1) gives its good reduction.  (iii)$\Rightarrow$(v):
$\mathfrak g_M\in\langle M\rangle$.  (v)$\Rightarrow$(iii): the kernel of $G_M^{\Q}\to\GL(\mathfrak
g_M)$ is the centralizer of $(G_M^{\Q})^{\rm der}$ in the connected group $G_M^{\Q}$, which is
$Z(G_M^{\Q})$; so Lemma~\ref{lem:23.8} applies with $P=M$ and $Q=\mathfrak g_M$.  (If $G_M^{\Q}$ is a
torus, then $\mathfrak g_M=0$, and this says that every CM motive is potentially unramified at $v$.)
(iii)$\Rightarrow$(vi): for $Y\in\mathcal Z(M)$, Lemma~\ref{lem:23.8} with $P=M\oplus Y$ and $Q=M$
shows that $M\oplus Y$ is potentially unramified for the given $\ell$; and $M\oplus Y$ is of abelian
type, so (iii)$\Rightarrow$(ii)$\Rightarrow$(i)$\Rightarrow$(iv), applied to $M\oplus Y$, gives every
$\ell\ne p$.

(3) This is (i)$\Leftrightarrow$(iii)$\Leftrightarrow$(v) of (2).
\end{proof}

\begin{remark}\label{rem:23.13}
We have not found Theorem~\ref{thm:23.12}(2) stated in the literature; for $M=h^1(A)$, $A$ simple,
its equivalence of (iii) with (v) is, in substance, Paugam's \cite[Prop.~4.1.2]{Pau04} (stated there
for simple $A$ with non-commutative Mumford--Tate group, together with a comparison of two such
abelian varieties with the same adjoint Mumford--Tate datum), and in general
Theorem~\ref{thm:23.12}(2) follows from a central avatar (Theorem~\ref{thm:23.4}, or
\cite[Cor.~3.6]{Noo06}) by the same central-inertia argument.
\end{remark}

\subsection{Two central avatars}
\label{sec:23.7}

\begin{lemma}\label{lem:23.14}
Let $\Lambda$ be a polarizable rational Hodge structure whose Mumford--Tate group $T$ is
commutative.  Then there is an abelian variety $C$ of CM type over $k_0$ with $\Lambda\in\langle
H^1(C)\rangle$, as Hodge structures.
\end{lemma}

\begin{proof}
Write $\Lambda=\bigoplus_n\Lambda_n$ with $\Lambda_n$ pure of weight $n$ and polarizable.  $T$ is a
torus, the smallest $\Q$-subgroup of $\GL(\Lambda)$ whose complex points contain the Hodge cocharacter
$\mu_T$ (as in Lemma~\ref{lem:23.1}(1)), so it is generated by the conjugates $\tau\mu_T$,
$\tau\in\Gamma_{\Q}=\Gal(k_0/\Q)$.  For $\chi\in X^*(T)$ put $f_\chi(\tau)=\langle\chi,\tau\mu_T
\rangle$.  The map $\chi\mapsto f_\chi$ is injective, because a character that kills every
$\tau\mu_T$ kills $T$.  Let $c\in\Gamma_{\Q}$ be complex conjugation.  The weight cocharacter
$\mathrm{wt}$, which acts on $\Lambda_n$ by a fixed power of the identity determined by $n$, is
defined over $\Q$, and $\mu_T+c\mu_T=\pm\,\mathrm{wt}$ (the sign depends on the convention for
$\mu_T$); so $f_\chi(\tau)+f_\chi(\tau c)=\pm\langle\chi,\mathrm{wt}\rangle$ does not depend on
$\tau$.

\emph{Complex conjugation is central in the image of $\Gamma_{\Q}$ in $\operatorname{Aut}X^*(T)$.}
Each polarization $\psi_n$ of $\Lambda_n$ is a morphism of Hodge structures
$\Lambda_n\otimes\Lambda_n\to\Q(-n)$, so $T$ preserves it up to a scalar, its multiplier $\nu_n$; let
$T_1\subset T$ be the subgroup on which every $\nu_n$ is trivial.  Since $T$ is commutative, $h(i)\in T(\R)$ commutes with $T_1(\R)$, so $T_1(\R)$
preserves the positive definite forms $\psi_n(x,h(i)y)$ and is compact.  The quotient $T/T_1$ embeds,
through $(\nu_n)_n$, in a torus $\Gm^r$; its image is the smallest $\Q$-subgroup
containing the image of $h(\mathbb S)$, by the minimality of $T$, which is the image of $\mathrm{wt}(\Gm)$, since the
multiplier of $\psi_n$ on $h(z)$ is a power of $z\bar z$.  So $T=\mathrm{wt}(\Gm)\cdot T_1$, and
$T/\mathrm{wt}(\Gm)$ is a quotient of $T_1$, anisotropic over $\R$.  Hence $c$ acts as $-1$ on
$X^*(T/\mathrm{wt}(\Gm))$, and trivially on $X^*(T)/X^*(T/\mathrm{wt}(\Gm))\subset
X^*(\mathrm{wt}(\Gm))$, $\mathrm{wt}$ being defined over $\Q$.  Both subspaces are
$\Gamma_{\Q}$-stable, so every conjugate $\tau c\tau^{-1}$ acts in the same way, and $\tau c\tau^{-1}
c^{-1}$ acts unipotently and with finite order on $X^*(T)$, hence trivially.  So $T$ splits over a
number field Galois over $\Q$ in which complex conjugation is central, that is, a CM field or a
totally real field; enlarging it by an imaginary quadratic field if necessary, $T$ splits over a CM
field $\mathsf L$ Galois over $\Q$.  Put $\Gamma_{\mathsf L}=\Gal(\mathsf L/\Q)$; the functions $f_\chi$
factor through $\Gamma_{\mathsf L}$.

\emph{CM types.}  Let $\mathfrak X$ be the group of functions $f\colon\Gamma_{\mathsf L}\to\Z$ with
$f(\tau)+f(\tau c)$ independent of $\tau$; it contains every $f_\chi$.  Through the fixed
inclusion $\mathsf L\subset k_0$ the embeddings $\mathsf L\to k_0$ are identified with
$\Gamma_{\mathsf L}$, and a CM type is a subset $\Phi\subset\Gamma_{\mathsf L}$ with
$\Gamma_{\mathsf L}=\Phi\sqcup\Phi c$.  The group $\mathfrak X$
is generated by the indicator functions $1_\Phi$ of CM types.  Indeed, choose a CM type $\Phi_0$;
for $f\in\mathfrak X$ with $f(\tau)+f(\tau c)=n_f$,
\[
  f=\sum_{\tau\in\Phi_0}f(\tau)\,(\delta_\tau-\delta_{\tau c})+n_f\,1_{\Phi_0c},
\]
as one sees by evaluating at $\tau$ and at $\tau c$; and $\delta_\tau-\delta_{\tau c}=1_\Phi-1_{\Phi'}$
for the two CM types $\Phi,\Phi'$ that agree with $\Phi_0$ off $\{\tau,\tau c\}$ and contain $\tau$,
respectively $\tau c$.  For a CM type $\Phi$ let $C_\Phi$ be the complex abelian variety
$\C^\Phi/\Phi(\cO_{\mathsf L})$, with complex multiplication by $\mathsf L$ of type $\Phi$, let
$C=\prod_\Phi C_\Phi$ over all CM types, and $S=\MT(H^1(C))$, a torus split by $\mathsf L$.  For the
factor $C_\Phi$, the Hodge cocharacter is $\sum_{\sigma\in\Phi}e_\sigma^\vee$ on
$\Res_{\mathsf L/\Q}\Gm$ (up to the convention), and the restriction to $S$ of the character $[\sigma_1]$
of that factor has $f_{[\sigma_1]}$ equal to the indicator function of a translate of $\Phi$ or of
its inverse.  The set of CM types is stable under inversion, under left and right translation
($c$ being central) and under $\Phi\mapsto\Phi c$, so the functions $f_\chi$, $\chi\in X^*(S)$,
contain all $1_\Phi$ and generate $\mathfrak X$; they lie in $\mathfrak X$, so they form $\mathfrak
X$.

\emph{Conclusion.}  Let $T''=\MT(\Lambda\oplus H^1(C))\subset T\times S$, with Hodge cocharacter
$(\mu_T,\mu_S)$.  Its character group is generated by the images of $X^*(T)$ and $X^*(S)$, and
$\chi\mapsto f_\chi$ is injective on $X^*(T'')$, with both images landing in $\mathfrak X$, which the
image of $X^*(S)$ already fills.  So $X^*(S)\to X^*(T'')$ is onto, $T''\to S$ is a closed immersion,
hence an isomorphism, and $\Lambda$ is a representation of $S=\MT(H^1(C))$, with the Hodge structure
induced from that of $H^1(C)$: $\Lambda\in\langle H^1(C)\rangle$.

\emph{$C$ is defined over $k_0$.}  For $\sigma\in\operatorname{Aut}(\C/k_0)$, $\sigma C$ is again of CM
type, the endomorphisms being transported, so $H^1(\sigma C,\Q)$, in a basis, is a Hodge structure
$\mathbb S\to T'_\R$ for one of the countably many $\Q$-tori $T'\subset\GL_{2g}$, and for each such
$T'$ the group $\Hom(\mathbb S,T'_\R)$ is countable.  So the $\sigma C$ lie in countably many isogeny
classes by (AV2), hence in countably many isomorphism classes, and Lemma~\ref{lem:23.5} gives a
model over $k_0$.
\end{proof}

\begin{lemma}\label{lem:23.15}
Let $A_1$ and $A_2$ be central avatars of $M$.
\begin{enumerate}[label=(\alph*)]
\item $\ker(G_{A_1\times A_2}\to G_M)$ is central, so $A_1\times A_2$ is a central avatar of $M$, and
  $h^1(A_1),h^1(A_2)\in\mathcal Z(M)$.
\item Let $\widetilde G$ be the simply connected cover of $G_M^{\rm der}$ and $\pi_j=\ker(\widetilde
  G\to G_{A_j}^{\rm der})$.  If $\pi_2\subset\pi_1$, then there is an abelian variety $C$ of CM type
  over $k_0$ with $h^1(A_1)\in\langle h^1(A_2\times C)\rangle$.  If $\pi_1=\pi_2$, the same holds
  with $A_1$ and $A_2$ exchanged, so $\langle h^1(A_1),\text{CM}\rangle=\langle
  h^1(A_2),\text{CM}\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $M_j=(T_j(h^1(A_j)),e_j)\cong M$ be the two presentations and $G_{12}=G^{\Q}_{A_1\times
A_2}\subset G^{\Q}_{A_1}\times G^{\Q}_{A_2}$.  The isomorphism $M_1\cong M_2$ is a Hodge class, so it
is $G_{12}$-equivariant, and the two composites $G_{12}\to G^{\Q}_{A_j}\to G_M^{\Q}$ agree; call
their common kernel $K_{12}$.

(a) Each $\nu_j\colon G^{\Q}_{A_j}\to G_M^{\Q}$ is onto with central kernel.  An element
$(g_1,g_2)\in K_{12}$ has $\nu_j(g_j)=1$, so $g_j$ is central in $G^{\Q}_{A_j}$, and $(g_1,g_2)$ is
central in $G^{\Q}_{A_1}\times G^{\Q}_{A_2}\supset G_{12}$.  The last assertion is
Theorem~\ref{thm:23.12}(1).

(b) Each $G_{A_j}^{\rm der}\to G_M^{\rm der}$ is a central isogeny, so $\widetilde G$ maps to
$G_{A_j}^{\rm der}$ by the unique lift.  By (a), $G_{12}^{\rm der}\to G_M^{\rm der}$ is a central
isogeny too, and $G_{12}^{\rm der}$ is the image of $\widetilde G$ in $G_{A_1}^{\rm der}\times
G_{A_2}^{\rm der}$, that is, $\widetilde G/(\pi_1\cap\pi_2)$.  Let $Z_2=\ker(G_{12}\to
G^{\Q}_{A_2})\subset K_{12}$.  If $\pi_2\subset\pi_1$, then $G_{12}^{\rm der}\to G_{A_2}^{\rm der}$
is an isomorphism, so $Z_2\cap G_{12}^{\rm der}=1$, and $G_{12}\to G^{\Q}_{A_2}\times G_{12}^{\rm
ab}$ is injective, hence a closed immersion; here $G_{12}^{\rm ab}=G_{12}/G_{12}^{\rm der}$ is a
torus.  By (AV4) every representation of $G_{12}$, in particular $H^1(A_1)$, is a subquotient of the
restriction of a representation of $G^{\Q}_{A_2}\times G_{12}^{\rm ab}$, and such a representation
is a direct sum of tensor products $W\otimes U$ of a representation $W$ of $G^{\Q}_{A_2}$ and a
representation $U$ of the torus (it splits into weight spaces for the torus, each stable under the
first factor).  As Hodge structures, the $W$ lie in $\langle H^1(A_2)\rangle$, and the $U$, viewed
through $G_{12}\to G_{12}^{\rm ab}$, are polarizable Hodge structures in $\langle H^1(A_1\times
A_2)\rangle$ with commutative Mumford--Tate group.  Finitely many occur, and by
Lemma~\ref{lem:23.14} they lie in $\langle H^1(C)\rangle$ for one abelian variety $C$ of CM type over
$k_0$ (a product).  So $H^1(A_1)\in\langle H^1(A_2\times C)\rangle$ as Hodge structures, and
$h^1(A_1)\in\langle h^1(A_2\times C)\rangle$ as motives over $k_0$, by the first consequence of
(AV1).  If $\pi_1=\pi_2$, exchange the roles.
\end{proof}

\begin{remark}\label{rem:23.16}
Lemma~\ref{lem:23.15}(b) is Noot \cite[Prop.~3.4, Cor.~3.5]{Noo06}, for two central avatars of one
motive ($\pi_2\subset\pi_1$ says that $A_2$ is a weak Mumford--Tate lift of $A_1$); the converse is
Patrikis \cite[Lemma~4.1.33]{Pat19}.  Lemma~\ref{lem:23.14} is classical; it is a form of the
theory of the Serre group (see \cite[1.5--1.6]{Mil25}).
\end{remark}

\subsection{Twisting a central avatar to good reduction}
\label{sec:23.8}

\begin{proposition}\label{prop:23.17}
Let $A$ be an abelian variety over a number field $F_1\subset k_0$, $K=F_{1,v}$, and $M\in\langle
h^1(A_{k_0})\rangle$ with $\ker(G_A\to G_M)$ central.  Assume that $\End(A_{k_0})$ and the finitely
many Hodge tensors defining $G_A$ are defined over $F_1$, that the motivated projector $e$ and the
isomorphism $\iota$ presenting $M$ are defined over $F_1$, and that the inertia group $I_K$ acts
trivially on $H_\ell(M)$ for one prime $\ell\ne p$.  Assume that $p$ is odd, or that $p=2$ and the
finite image of $I_K$ on $H^1_\ell(A)$ has order not divisible by~$8$.  Then there are an abelian
variety $A^1$ over $F_1$, isogenous to $A$, and a character $\chi\colon\Gal(k_0/F_1)\to\mu$, with
$\mu$ a finite group of roots of unity in the centre of $\End^0(A)$ acting on $A^1$, such that the
twist $A^\chi$ of $A^1$ by $\chi$ (AV7) has good reduction over $K$ itself.  Over $k_0$, $A^\chi$ is
isogenous to $A$, so it is the same avatar.
\end{proposition}

\begin{proof}
Let $D=\End^0(A)=\End^0(A_{k_0})$ and $Z(D)$ its centre.  Throughout, $\rho_\ell$ is the
representation of $\Gal(k_0/F_1)$ on $V_\ell(A)$, the dual of $H^1_\ell(A)$; it differs from the one
on $H^1_\ell$ by inverse transpose, which affects nothing used below.  Since the Hodge tensors are
defined over $F_1$, $\rho_\ell$ takes values in $G_A^{\Q}(\Q_\ell)$, and $\Gal(k_0/F_1)$ acts on
$H_\ell(M)$ through $\rho_M\circ\rho_\ell$.  (The hypothesis on $\End(A_{k_0})$ follows from this one:
Galois then commutes with $\End_{G_A}(V_\ell)$.)

\emph{Step 1 (inertia acts through central roots of unity, independently of $\ell$).}  Since $I_K$
acts trivially on $H_\ell(M)$, $\rho_\ell(I_K)\subset\ker(\rho_M)(\Q_\ell)\subset
Z(G_A^{\Q})(\Q_\ell)$, and by Lemma~\ref{lem:23.1}(3), $\rho_\ell(\sigma)\in(Z(D)\otimes\Q_\ell)^\times$
for $\sigma\in I_K$.  By Theorem~\ref{thm:23.9}(1), $A$ has good reduction over a finite
Galois extension $K'$ of $K$.  By (AV5), $\rho_\ell(\sigma)=T_\ell(a_\sigma)$ for an automorphism
$a_\sigma$ of the special fibre $\tilde A_0$ of the N\'eron model over $\cO_{K'}$, with $\sigma\mapsto
a_\sigma$ a homomorphism $I(K'/K)\to\operatorname{Aut}(\tilde A_0)$ that does not depend on $\ell$.
Inside $\End^0(\tilde A_0)\otimes\Q_\ell\subset\End(V_\ell)$ \cite[I, Thm.~10.15]{Mil08}, $a_\sigma$
lies in $\End^0(\tilde A_0)\cap(Z(D)\otimes\Q_\ell)=Z(D)$: here $D\subset\End^0(\tilde A_0)$ by
reduction of endomorphisms (the N\'eron mapping property \cite[I, Rem.~17.2]{Mil08}), and
$U\cap(W\otimes\Q_\ell)=W$ for $\Q$-subspaces $W\subset U$.  So $a_\sigma\in
Z(D)^\times$, of finite order.  Let $\mu\subset Z(D)^\times$ be the finite group generated by the
$a_\sigma$, and $\chi_0\colon I_K\to\mu$, $\sigma\mapsto a_\sigma$.  So $\rho_\ell|_{I_K}=\chi_0$ for
every $\ell\ne p$.

\emph{Step 2 (extension to the decomposition group).}  For $g\in\Gal(\overline K/K)$ and $\sigma\in
I_K$, $\rho_\ell(g\sigma g^{-1})=\rho_\ell(g)\chi_0(\sigma)\rho_\ell(g)^{-1}=\chi_0(\sigma)$, because
$\chi_0(\sigma)$ is central in $G_A^{\Q}(\Q_\ell)\ni\rho_\ell(g)$; so $\chi_0$ is invariant under
conjugation.  Choose a lift $\phi$ of Frobenius; $\Gal(\overline K/K)$ is the semidirect product of
$I_K$ and the closure of $\langle\phi\rangle\cong\widehat\Z$.  Since $\chi_0$ is invariant under
conjugation and $\mu$ is commutative, $\chi_K(\sigma\phi^n)=\chi_0(\sigma)$ defines a continuous
homomorphism $\chi_K\colon\Gal(\overline K/K)\to\mu$ extending $\chi_0$.

\emph{Step 3 (a global character).}  Write $Z(D)=\prod_iE_i$ with fields $E_i$, and replace $\mu$ by
$\prod_i\mu(E_i)$, a product of finite cyclic groups $C_i\subset Z(D)^\times$; write
$\chi_K=(\chi_{K,i})$, with $\chi_{K,i}\colon\Gal(\overline K/K)\to C_i$ of order $d_i$.  Apply
(AV6) at the one place $v$ to the cyclic group $\Z/d_i$, the image of $\chi_{K,i}$ (a subgroup of
$C_i$; not to $C_i$ itself, whose order the hypothesis does not control).  It gives a character
$\chi_i\colon\Gal(k_0/F_1)\to C_i$ of order $d_i$ whose restriction to the decomposition group at
$v$ is $\chi_{K,i}$, unless $8\mid d_i$ and $v\mid2$.  Since $d_i$ divides $|\chi_0(I_K)|$, which is
the order of the image of $I_K$ on $H^1_\ell(A)$, the hypothesis excludes that case.  So
$\chi=(\chi_i)\colon\Gal(k_0/F_1)\to\mu$ satisfies $\chi|_{I_K}=\chi_0$.

\emph{Step 4 (the twist).}  Let $T(A)$ be the full Tate module and $\Lambda'=\sum_{\zeta\in\mu}\zeta
T(A)\subset V(A)=T(A)\otimes\Q$.  It is a Galois-stable lattice containing $T(A)$ with finite index,
because $\mu\subset D$ is finite and commutes with Galois.  So there is an isogeny $A\to A^1$ over
$F_1$ with $T(A^1)=\Lambda'$, and $\mu\subset\operatorname{Aut}_{F_1}(A^1)$.  Let $A^\chi$ be the
twist of $A^1$ by $\chi$ (AV7): its $\ell$-adic representation is $\rho_{A^1,\ell}\otimes
\chi^{-1}=\rho_\ell\otimes\chi^{-1}$, with $\chi$ acting through $\mu\subset Z(D)$.  On $I_K$ this is
$\chi_0\chi_0^{-1}=1$, so by (AV5) $A^\chi$ has good reduction over $K$.  Over $k_0$ the twist is
trivial: $A^\chi_{k_0}\cong A^1_{k_0}$, which is isogenous to $A_{k_0}$.

\emph{The identification after the twist.}  After Step~3 has enlarged $\mu$, $\chi$ can take values
outside $G_A$, and then the Hodge tensors, the projector $e$ and the isomorphism $\iota$, transported
to $A^\chi$, need not be defined over $F_1$.  But $I_K$ acts on them through $\chi_0$, which takes
values in $Z(G_A)\cap\ker\rho_M$ and so acts trivially; they are therefore defined over an extension
of $F_1$ unramified at the place below $v$.
\end{proof}

The hypothesis on $8$ is used in Step~3 only.  For a Kuga--Satake abelian variety of a K3 surface
the kernel of $G_A\to G_M$ is $\Gm$, $\chi_0$ takes values in $\{\pm1\}$, and the proposition applies
also when $p=2$.

\begin{remark}\label{rem:23.18}
Proposition~\ref{prop:23.17} extends the twist argument known for Kuga--Satake varieties (cf.\
Patrikis \cite[Thm.~4.2.11]{Pat19}; and, for the uniform Kuga--Satake variety, where a level
structure takes the place of the twist, Fu--Li--Takamatsu--Zou \cite[Cor.~5.16]{FLTZ26}) to central
avatars whose inertia lands in $\mu\subset Z(\End^0A)$, using Grunwald--Wang at one place.
\end{remark}

\subsection{The strict form: avatars over fields unramified at $v$}
\label{sec:23.9}

Theorem~\ref{thm:23.9}(1) gives good reduction of a central avatar over an extension of $F_v$
that may be ramified.  This subsection asks for good reduction over $F_v$ itself, or over an
unramified extension, and answers by a criterion on the action of inertia on one avatar.

\emph{Setting.}  Throughout, $\ell$ is a prime different from $p$.  For a number field $F\subset k_0$,
$D_v(F)\subset\Gal(k_0/F)$ is the decomposition group of $v$ (the elements continuous for the
$p$-adic topology of $k_0\subset\Cp$; it is identified with $\Gal(\overline{F_v}/F_v)$), and
$I_v(F)\subset D_v(F)$ its inertia subgroup.  A finite extension $F_1\supset F$ inside $k_0$ is
\emph{$v$-unramified} if $F_{1,v}/F_v$ is unramified, and \emph{$v$-split} if $F_{1,v}=F_v$, that is,
if $D_v(F)\subset\Gal(k_0/F_1)$; if $F_1/F$ is $v$-unramified, then $I_v(F_1)=I_v(F)$.  A
\emph{motive over $F$} is an object of Andr\'e's category of motives over $F$ \cite{And96} whose base
change $M_{k_0}$ to $k_0$ is of abelian type; it is \emph{unramified at $v$} if $I_v(F)$ acts
trivially on $H_\ell(M)$ for one prime $\ell\ne p$.  This is stronger than the condition of
Theorem~\ref{thm:23.9}, where inertia acts through a finite quotient.

For $\tau\in\Gal(k_0/F)$ and a variety $Y$ over $k_0$ put $\tau Y=Y\otimes_{k_0,\tau}k_0$.  The
isomorphism of schemes $\tau Y\to Y$ over $\Spec\tau$ induces $\Q_\ell$-linear isomorphisms
$\tau_*\colon V_\ell(Y)\to V_\ell(\tau Y)$ on rational Tate modules, and on every $\ell$-adic
cohomology group, with $(\sigma\tau)_*=\sigma_*\tau_*$.  A motivated cycle $\xi$ on $Y$ has a
conjugate $\tau\xi$ on $\tau Y$ with $(\tau\xi)_\ell=\tau_*(\xi_\ell)$, by the second consequence of
(AV1) in \S\ref{sec:23.1}.  If $Y=Y_0\otimes_Fk_0$, then $\tau Y=Y$ and $\tau_*=\rho_Y(\tau)$,
the Galois action.  For $f\in\Hom^0(Y,Y')=\Hom(Y,Y')\otimes\Q$, $V_\ell(\tau f)=\tau_*V_\ell(f)
\tau_*^{-1}$.

Let $M$ be a motive over $F$.  A \emph{central avatar} of $M$ is here a pair $(A_0,u_0)$ of an abelian
variety $A_0$ over $k_0$ and a motivated isomorphism $u_0\colon M_{k_0}\cong(T(h^1(A_0)),e_0)$ over
$k_0$ such that $Z_0:=\ker(G_{A_0}\to G_M)$ is central.  Its \emph{unseen torus} is
$S_0=S(A_0,u_0):=(Z_0^{\Q})^\circ$, the identity component of $\ker(G^{\Q}_{A_0}\to G^{\Q}_M)$; it is a
$\Q$-torus in the centre of $G^{\Q}_{A_0}$, and $S_0(\Q)\subset Z(\End^0(A_0))^\times$ by
Lemma~\ref{lem:23.1}(3).

\begin{definition}\label{def:23.19}
Let $F\subset k_0$ be a number field.
\begin{enumerate}[label=(\arabic*)]
\item An abelian variety $A_0$ over $k_0$ is \emph{inertially rigid at $v$ over $F$} if for every
  $\sigma\in I_v(F)$ there is $f_\sigma\in\Hom^0(A_0,\sigma A_0)$ with $V_\ell(f_\sigma)=\sigma_*$ on
  $V_\ell(A_0)$, for one prime $\ell\ne p$.
\item For a motive $M$ over $F$, $e_{\rm av}(M,v)$ is the minimum, over the central avatars $(A,u)$ of
  $M$ and the number fields $F_2\supset F$ over which $(A,u)$ is defined and $A$ has good reduction at
  $v$, of the ramification index of $F_{2,v}/F_v$.
\end{enumerate}
\end{definition}
So $e_{\rm av}(M,v)=1$ means that some central avatar $(A,u)$ of $M$ is defined over a $v$-unramified
extension $F_2$ of $F$, with $A$ of good reduction over the ring of integers of $F_{2,v}$.  The
elements $f_\sigma$ of (1) are unique, and the condition does not depend on $\ell$
(Theorem~\ref{thm:23.24}, end of the proof).

\smallskip
\noindent(AV8) \emph{Weil restriction.}  For a finite Galois extension $F'/F$ of number fields with
group $\Gamma$ and an abelian variety $A_0'$ over $F'$, the Weil restriction $R=\Res_{F'/F}(A_0')$ is
an abelian variety over $F$ with $R\otimes_FF'\cong\prod_{\tau\in\Gamma}\tau A_0'$, and
$V_\ell(R)=\bigoplus_\tau V_\ell(\tau A_0')$, an element $g\in\Gal(k_0/F)$ carrying
$V_\ell(\tau A'_0)$ to $V_\ell(\bar g\tau A'_0)$ by $g_*$ \cite[\S1, pp.~177--178]{Mil72}.

\smallskip
\noindent(AV9) \emph{Clifford groups.}  For a non-degenerate quadratic space $W$ over $\Q$, the kernel
of $\mathrm{CSpin}(W)\to\mathrm{SO}(W)$ is $\Gm$, in every rank \cite[\S3.2, p.~213]{Del72}; if
$\dim W$ is odd, the even Clifford algebra $C^+(W)$ is central simple over $\Q$
\cite[\S3.4, p.~214]{Del72}.

\smallskip
\noindent(AV10) \emph{The de~Rham comparison.}  For an abelian variety $Y$ over $k_0$ the
comparison isomorphism $H^1_B(Y_\C)\otimes\C\cong H^1_{\dR}(Y/k_0)\otimes_{k_0}\C$ carries
$H^{1,0}$ to $\mathrm{Fil}^1\otimes\C$ \cite[\S1, Thm.~1.4]{Del82}, and it is compatible with
endomorphisms and with the realizations of motivated cycles (AV1)(b).

\begin{lemma}\label{lem:23.20}
Let $M$ be a motive over $F$, $(A_0,u_0)$ a central avatar of $M$ and $\tau\in\Gal(k_0/F)$.
\begin{enumerate}[label=(\arabic*)]
\item $(\tau A_0,\tau u_0)$ is a central avatar of $M$; conjugation by $\tau_*$ carries $G_{A_0,\Q_\ell}$
  onto $G_{\tau A_0,\Q_\ell}$ and $Z_0$ onto $Z_\tau:=\ker(G_{\tau A_0}\to G_M)$.
\item The isomorphism of $\Q$-algebras $\End^0(A_0)\to\End^0(\tau A_0)$, $f\mapsto\tau f$, restricts
  to an isomorphism of $\Q$-tori $S(A_0,u_0)\cong S(\tau A_0,\tau u_0)$; so the two tori are split by
  the same fields.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\tau$ carries motivated cycles on powers of $A_0$ to motivated cycles on powers of $\tau A_0$,
with transported $\ell$-adic realizations, and all Hodge classes on these abelian varieties are
motivated (first consequence of (AV1)); $\tau^{-1}$ gives the inverse.  So $\tau_*$ carries the tensors
defining $G_{A_0,\Q_\ell}$ onto those defining $G_{\tau A_0,\Q_\ell}$.  The conjugate $\tau u_0$ is a
motivated isomorphism $M_{k_0}=\tau(M_{k_0})\cong(T(h^1(\tau A_0)),\tau e_0)$, because $M$ is defined
over $F$, and on realizations $(\tau u_0)_\ell\circ\rho_M(\tau)=T(\tau_*)\circ(u_0)_\ell$.  Hence
$g\in G_{A_0}(\overline{\Q}_\ell)$ acts trivially on the image of $(u_0)_\ell$ if and only if
$\tau_*g\tau_*^{-1}$ acts trivially on the image of $(\tau u_0)_\ell$.  So $\tau_*Z_0\tau_*^{-1}=Z_\tau$,
and $Z_\tau$ is central because $Z_0$ is.

(2) For $f\in\End^0(A_0)$, $(\tau f)_\ell=\tau_*f_\ell\tau_*^{-1}$.  By Lemma~\ref{lem:23.1}(3),
$S_0(\Q)\subset Z(\End^0(A_0))^\times$, so $f\mapsto\tau f$ maps $S_0(\Q)$ into $Z(\End^0(\tau
A_0))^\times\cap Z_\tau(\Q_\ell)=Z_\tau(\Q)$.  The map is the restriction of the $\Q$-isomorphism of
tori $\Res_{E/\Q}\Gm\to\Res_{\tau E/\Q}\Gm$, $E$ the centre of $\End^0(A_0)$, and $S_0(\Q)$ is
Zariski-dense in the torus $S_0$; so the image of $S_0$ is a connected $\Q$-subgroup of $Z_\tau$, hence
lies in $S(\tau A_0,\tau u_0)$.  The same argument for $\tau^{-1}$ gives equality.
\end{proof}

\emph{Reduction (R).}  Let $M$ be a motive over $F$ and $(A_0,u_0)$ a central avatar of $M$ such that
$A_0$ has potentially good reduction at $v$.  Choose $F'\subset k_0$ finite Galois over $F$ such that
$A_0$, $u_0$ and $e_0$ are defined over $F'$ and $I_v(F)\cap\Gal(k_0/F')$ acts trivially on
$V_\ell(A_0)$: take a field of definition, enlarge it until $A_0$ has good reduction at the place
under $v$, and pass to the Galois closure over $F$, which only shrinks $I_v(F)\cap\Gal(k_0/F')$.  Let
$\overline D\subset\Gal(F'/F)$ be the image of $D_v(F)$ and $F^d:=F'^{\overline D}$.  Then $D_v(F)
\subset\Gal(k_0/F^d)$, so $F^d$ is $v$-split over $F$, $D_v(F^d)=D_v(F)$, $I_v(F^d)=I_v(F)$, $M$ is
unramified at $v$ over $F^d$ if it is over $F$, and $\Gal(F'/F^d)=\overline D$.  \emph{Replace $F$ by
$F^d$}; then $\Gal(k_0/F)=D_v(F)\cdot\Gal(k_0/F')$.  Let $R:=\Res_{F'/F}(A_0)$ be the Weil restriction
of the model of $A_0$ over $F'$ (AV8), an abelian variety over $F$ with $R_{k_0}=\prod_{\tau\in
\overline D}\tau A_0$.

\begin{lemma}\label{lem:23.21}
In the reduction \textup{(R)}:
\begin{enumerate}[label=(\roman*)]
\item $U:=(\tau u_0)_{\tau\in\overline D}\colon M_{k_0}\to\bigoplus_\tau T(h^1(\tau A_0))\subset
  T(h^1(R_{k_0}))$ is a motivated morphism, invariant under $\Gal(k_0/F)$ and split injective; so
  $U_\ell\circ\rho_M(g)=T(\rho_R(g))\circ U_\ell$ for $g\in\Gal(k_0/F)$, and $M\cong(T(h^1(R)),e_R)$
  over $F$.
\item $R_{k_0}$ is a central avatar of $M$; $Z_R:=\ker(G_R\to G_M)\subset\prod_\tau Z_\tau$, and its
  unseen torus $S_R$ lies in $\prod_\tau S(\tau A_0,\tau u_0)$.  If $S_0$ is split by a field $L$, so is
  $S_R$.
\item If $M$ is unramified at $v$, then $R$ has potentially good reduction at $v$, and for $\sigma\in
  I_v(F)$, $T(\rho_R(\sigma))$ is the identity on $U_\ell(H_\ell(M))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $g\in\Gal(k_0/F)$, $g(\tau u_0)=(g\tau)u_0$, which depends only on the class of $g\tau$ in
$\overline D$ because $u_0$ is defined over $F'$; so $g$ permutes the components of $U$, and $g(U)=U$.
The realization statement is the second consequence of (AV1).  A left inverse is $|\overline
D|^{-1}\sum_\tau\tau(u_0^{-1}e_0)\circ\mathrm{pr}_\tau$, also Galois-invariant, and Galois-invariant
motivated cycles are defined over $F$ \cite[Scolie~2.5~a), pp.~17--18]{And96}.

(ii) Each $(\tau A_0,\tau u_0)$ is a central avatar (Lemma~\ref{lem:23.20}).  $G_R\subset\prod_\tau
G_{\tau A_0}$, and the map $G_R\to G_M$ is the composite of each projection with $G_{\tau A_0}\to G_M$,
because the components of $U$ are $G_R$-equivariant isomorphisms onto their images.  So
$Z_R\subset\prod_\tau Z_\tau$, which is central in $\prod_\tau G_{\tau A_0}\supset G_R$, as in
Lemma~\ref{lem:23.15}(a).  Taking identity components, $S_R\subset\prod_\tau S(\tau A_0,\tau u_0)$,
a torus split by $L$ by Lemma~\ref{lem:23.20}(2), and a subtorus of a torus split by $L$ is split by
$L$.

(iii) The first assertion is Lemma~\ref{lem:23.8} for the central avatar $R_{k_0}$, with (AV5); the
second is (i) with $\rho_M(\sigma)=1$.
\end{proof}

In Lemmas~\ref{lem:23.22} and~\ref{lem:23.23}, $M$ is a motive over $F$, unramified at $v$, and
(R) is made for a central avatar $(A_0,u_0)$; $R$, $U$, $Z_R$ and $S_R$ are as in
Lemma~\ref{lem:23.21}.  Fix $\sigma\in I_v(F)$ and put $\kappa:=\rho_R(\sigma)\in
\GL(H^1_\ell(R_{k_0}))$.  Galois elements act on $V_\ell$ and, dually, on $H^1_\ell$; ``$\kappa$
centralizes $G_R$'' has the same meaning in both.

\begin{lemma}\label{lem:23.22}
\begin{enumerate}[label=(\arabic*)]
\item $\kappa$ normalizes $G_{R,\Q_\ell}$.  For $g\in G_R(\overline\Q_\ell)$ put
  $d(g):=\kappa g\kappa^{-1}g^{-1}$.  Then $d(g)\in S_R(\overline\Q_\ell)$, and $d\colon
  G_{R,\Q_\ell}\to S_{R,\Q_\ell}$ is a homomorphism of algebraic groups, trivial on $G_R^{\rm der}$.
\item $d$ is the base change of a homomorphism of $\Q$-groups $d\colon G_R^{\Q}\to S_R$.  On
  $T:=Z(G_R^{\Q})^\circ$ it is $t\mapsto\sigma(t)t^{-1}$, where $t\in T(\Q)\subset
  Z(\End^0(R_{k_0}))^\times$ and $\sigma(t)$ is the Galois conjugate endomorphism.
\item $\kappa$ centralizes $G_R$ if and only if $d$ is trivial, if and only if $\kappa$ centralizes
  $S_R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $R$ is defined over $F$, so $\sigma$ permutes the motivated classes (which are the Hodge classes)
on powers of $R_{k_0}$, with $(\sigma t)_\ell=\kappa\cdot t_\ell$; so $\kappa$ normalizes their common
stabilizer $G_{R,\Q_\ell}$.  By Lemma~\ref{lem:23.21}(i), (iii), the subspace
$W:=U_\ell(H_\ell(M))=e_RT(H^1_\ell(R))$ is stable under $T(\kappa)$ and under $T(G_R)$, $T(\kappa)$ is
the identity on $W$, and $G_R$ acts on $W$ through $G_M$.  So $T(d(g))$ is the identity on $W$, that
is, $d(g)\in Z_R$, which is central in $G_R$ (Lemma~\ref{lem:23.21}(ii)).  Then
$d(gh)=\kappa g\kappa^{-1}\cdot d(h)\cdot g^{-1}=d(g)d(h)$.  A homomorphism from the connected group
$G_R$ has image in $Z_R^\circ=S_R$, and a homomorphism to a commutative group kills $G_R^{\rm der}$.

(2) $\kappa$ normalizes $T$.  For $t\in T(\Q)\subset Z(\End^0(R_{k_0}))^\times$
(Lemma~\ref{lem:23.1}(3); a central element acts on $H^1$ as the pull-back by a central
endomorphism), $\kappa t\kappa^{-1}$ is the action of the conjugate endomorphism $\sigma(t)$.  So on
$T(\Q)$, $d$ agrees with $\varphi(t)=\sigma(t)t^{-1}$, which is the restriction of a homomorphism of
$\Q$-tori $\varphi\colon\Res_{E/\Q}\Gm\to\Res_{E/\Q}\Gm$, $E:=Z(\End^0(R_{k_0}))$, since $\sigma$ acts
on $E$ by a $\Q$-algebra automorphism.  $T(\Q)$ is Zariski-dense in $T$, so $d|_T=\varphi|_T$ as
morphisms over $\Q_\ell$; hence $\varphi$ maps $T$ into $S_R$, and $d|_T$ is defined over $\Q$.  Since
$G_R=T\cdot G_R^{\rm der}$ and $d$ kills $G_R^{\rm der}$, $d$ factors as $G_R\to G_R/G_R^{\rm der}\to
S_R$, and the second map is determined by $d|_T$ through the $\Q$-isogeny $T\to G_R/G_R^{\rm der}$.  So
$d$ is defined over $\Q$.

(3) The first equivalence is the definition of $d$.  Suppose $\kappa$ centralizes $S_R$, and write
$\alpha$ for the automorphism $t\mapsto\kappa t\kappa^{-1}$ of $T$.  It has finite order: a power of
$\sigma$ lies in $\Gal(k_0/F'')$ for a field $F''$ of definition of the Hodge tensors, and then
$\kappa^n\in G_R(\Q_\ell)$ acts trivially on the centre.  For $t\in T$, $\alpha(t)=t\cdot d(t)$ with
$d(t)\in S_R$ fixed by $\alpha$, so $\alpha^n(t)=t\cdot d(t)^n=t$, and $d(t)^n=1$ for all $t$; $T$ is
connected, so $d|_T$ is trivial, and $d$ is trivial.  The converse is clear.
\end{proof}

For $\psi\in X^*(S_R)=\Hom(S_{R,k_0},\mathbb G_{m,k_0})$ let $H_{B,\psi}\subset H^1_B(R_{k_0})\otimes
k_0$ be the $\psi$-isotypic part for the central torus $S_R$, of dimension $n(\psi)$; it is
$G_R$-stable.  Let $H_\psi\subset H^1_{\dR}(R_{k_0}/k_0)$ be the common eigenspace
$\{h:t^*h=\psi(t)h\text{ for all }t\in S_R(\Q)\}$, and
\[
  m(\psi):=\dim_{k_0}\bigl(H_\psi\cap\mathrm{Fil}^1H^1_{\dR}(R_{k_0}/k_0)\bigr),
\]
the number of holomorphic differentials of $R_{k_0}$ on which the unseen torus acts through $\psi$.
Under (AV10), $H_{B,\psi}\otimes\C$ corresponds to $H_\psi\otimes\C$, and $m(\psi)=\dim(H_{B,\psi}
\otimes\C)\cap H^{1,0}$.  The $\psi$ with $n(\psi)>0$ span $X^*(S_R)\otimes\Q$, because $S_R$ acts
faithfully on $H^1_B$.  $\Gal(k_0/\Q)$ acts on $X^*(S_R)$ by $\sigma\cdot\psi=\sigma\circ\psi\circ
\sigma^{-1}$.  We use Deligne's convention: $h(z)$ acts on $H^{p,q}$ by $z^{-p}\bar z^{-q}$, and the
Hodge cocharacter is $\mu(z)=h_\C(z,1)$.

\begin{lemma}\label{lem:23.23}
With $\sigma$, $\kappa$ and $d$ as in Lemma~\ref{lem:23.22}, let $\alpha:=\kappa(\cdot)\kappa^{-1}|_{S_R}$,
a $\Q$-automorphism of $S_R$.
\begin{enumerate}[label=(\arabic*)]
\item $m(\psi\circ\alpha)=m(\sigma\cdot\psi)$ and $n(\psi\circ\alpha)=n(\sigma\cdot\psi)$ for all $\psi$.
\item For $\mu\colon\mathbb G_{m,\C}\to G_{R,\C}$ the Hodge cocharacter of $H^1_B(R_{k_0})$, the
  cocharacter $\delta:=d\circ\mu$ of $S_R$ satisfies $n(\psi)\langle\psi,\delta\rangle=m(\psi)-
  m(\sigma\cdot\psi)$ for all $\psi$.
\item $\kappa$ centralizes $G_R$ if and only if $m(\sigma\cdot\psi)=m(\psi)$ for all $\psi\in
  X^*(S_R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $R$ is defined over $F$, so $\sigma$ acts $\sigma$-semilinearly on $H^1_{\dR}(R_{k_0}/k_0)=
H^1_{\dR}(R/F)\otimes_Fk_0$, preserving $\mathrm{Fil}^1$, and $\sigma\circ f^*\circ\sigma^{-1}=(\sigma
f)^*$ for an endomorphism $f$ of $R_{k_0}$.  Let $h\in H_\psi$ and $t\in S_R(\Q)$.  Then $(\sigma
t)^*\sigma(h)=\sigma(\psi(t))\sigma(h)$.  By Lemma~\ref{lem:23.22}(2), $\sigma t=\alpha(t)$, and
$\alpha$ is defined over $\Q$.  Replacing $t$ by $\alpha^{-1}(t)$, $t^*\sigma(h)=\sigma(\psi(\alpha^{-1}
t))\sigma(h)=(\sigma\cdot(\psi\circ\alpha^{-1}))(t)\sigma(h)$, since $\sigma(\chi(s))=(\sigma\cdot
\chi)(s)$ for a rational point $s$.  So $\sigma(H_\psi)=H_{\sigma\cdot(\psi\circ\alpha^{-1})}$, with
$\mathrm{Fil}^1$ preserved, and the dimensions are equal.  Replace $\psi$ by $\psi\circ\alpha$.  The
same argument without $\mathrm{Fil}^1$ gives $\dim H_{\sigma\cdot(\psi\circ\alpha^{-1})}=\dim H_\psi$,
and $\dim_{k_0}H_\psi=n(\psi)$ by (AV10), which is compatible with endomorphisms; this is the
statement on $n$.

(2) Let $\theta_\psi:=\det(H_{B,\psi})$, a character of $G_{R,k_0}$; $\theta_\psi|_{S_R}=n(\psi)\psi$,
and $\langle\theta_\psi,\mu\rangle=-m(\psi)$, since $\mu(z)$ acts on $H^{1,0}$ by $z^{-1}$ and on
$H^{0,1}$ trivially.  Let $c(g):=\kappa g\kappa^{-1}=d(g)g$, a $\Q$-automorphism of $G_R$
(Lemma~\ref{lem:23.22}(2)).  In the $\ell$-adic realization, $\kappa^{-1}$ carries the $\psi$-isotypic
part onto the $(\psi\circ\alpha)$-isotypic part and intertwines $g$ on the second with $c(g)$ on the
first; so $\theta_\psi\circ c=\theta_{\psi\circ\alpha}$, an equality of characters defined over $k_0$.
Hence
\[
  n(\psi)\langle\psi,\delta\rangle=\langle\theta_\psi,d\circ\mu\rangle=\langle\theta_\psi\circ c,\mu\rangle
  -\langle\theta_\psi,\mu\rangle=-m(\psi\circ\alpha)+m(\psi)=m(\psi)-m(\sigma\cdot\psi)
\]
by (1).

(3) If $m(\sigma\cdot\psi)=m(\psi)$ for all $\psi$, then $\langle\psi,\delta\rangle=0$ for all $\psi$
with $n(\psi)>0$; these span $X^*(S_R)\otimes\Q$, so $\delta=0$, and $d\circ\mu$ is trivial.  The
kernel of $d$ is a $\Q$-subgroup of $G_R^{\Q}$ (Lemma~\ref{lem:23.22}(2)) whose complex points contain
$\mu(\C^\times)$, and the Mumford--Tate group is the smallest such $\Q$-subgroup
(Lemma~\ref{lem:23.1}(1); a $\Q$-subgroup containing $\mu$ contains its complex conjugate, hence
$h(\mathbb S)$).  So $d$ is trivial, and $\kappa$ centralizes $G_R$ by Lemma~\ref{lem:23.22}(3).
Conversely, if $\kappa$ centralizes $G_R$, then $\alpha=\mathrm{id}$, and (1) gives
$m(\sigma\cdot\psi)=m(\psi)$.
\end{proof}

\begin{theorem}\label{thm:23.24}
Let $M$ be a motive over $F$, unramified at $v$, and $(A_0,u_0)$ a central avatar of $M$; make the
reduction \textup{(R)}, which is possible by Lemma~\ref{lem:23.8} and \textup{(AV5)}, and let $S_R$
be the unseen torus of the Weil restriction $R$ and $m$ as above.
\begin{enumerate}[label=(\alph*)]
\item $A_0$ is inertially rigid at $v$ over $F$ if and only if
  \[
    m(\sigma\cdot\psi)=m(\psi)\quad\text{for every }\sigma\in I_v(F)\text{ and every }\psi\in
    X^*(S_R).\tag{HN}
  \]
\item If the unseen torus $S_0$ of $(A_0,u_0)$ is split by a subfield $L\subset k_0$ on which $I_v(F)$
  acts trivially, then \textup{(HN)} holds, so $A_0$ is inertially rigid and $e_{\rm av}(M,v)=1$.  This
  covers: $S_0\subset\Gm$, the scalars; $Z_0$ finite, that is, $S_0=1$; $S_0$ split by a number field
  in which $p$ is unramified; $S_0$ split by a $v$-unramified extension $L\supset F$.
\end{enumerate}
\end{theorem}
For an avatar $(A_0,u_0)$ already defined over $F$, $R_{k_0}$ is a power of $A_0$ and $S_R$ is the
diagonal copy of $S_0$, so (HN) can be read on $S_0$ itself, through the $\sigma$-semilinear action
on $H^1_{\dR}(A_0/F)\otimes_Fk_0$.  For $A_0$ not
defined over $F$ there is no $\sigma$-semilinear action on $H^1_{\dR}(A_0/k_0)$, which is why (HN) is
stated on $S_R$.  By (a), (HN) does not depend on the choice of $F'$ in (R), because inertial
rigidity does not mention $F'$.

\begin{proof}
Make (R); this replaces $F$ by a $v$-split extension and changes neither $I_v(F)$ nor inertial
rigidity over $F$.  The $\tau A_0$, $\tau\in\overline D$, are all the conjugates of $A_0$ over $F$, and
$\Gal(k_0/F)=D_v(F)\cdot\Gal(k_0/F')$.

\emph{Claim: $A_0$ is inertially rigid at $v$ over $F$ if and only if $\rho_R(\sigma)$ centralizes
$G_R$ for every $\sigma\in I_v(F)$.}  ($\Leftarrow$) $\kappa=\rho_R(\sigma)$ commutes with
$G_{R,\Q_\ell}$, so it lies in $\End_{G_R}(H^1_\ell(R))=\End^0(R_{k_0})\otimes\Q_\ell$
(Lemma~\ref{lem:23.1}(2)).  $R$ has potentially good reduction at $v$ (Lemma~\ref{lem:23.21}(iii)).
Let $F''\supset F'$ be finite Galois over $F$ with $\End(R_{k_0})$ defined over $F''$ and $R$ of good
reduction at the place under $v$, with special fibre $\tilde R_0$ of the N\'eron model.  By (AV5) there
is an automorphism $a_\sigma$ of $\tilde R_0$ with $V_\ell(a_\sigma)=\rho_R(\sigma)$ on
$V_\ell(R)=V_\ell(\tilde R_0)$.  By reduction of endomorphisms (the N\'eron mapping property
\cite[I, Rem.~17.2]{Mil08}), $\End^0(R_{k_0})\subset\End^0(\tilde R_0)$ compatibly with $V_\ell$, and
$\End^0(\tilde R_0)\otimes\Q_\ell\to\End(V_\ell)$ is injective \cite[I, Thm.~10.15]{Mil08}.  For
$\Q$-subspaces $W\subset W'$ one has $W'\cap(W\otimes\Q_\ell)=W$; so $a_\sigma=b_\sigma\in
\End^0(R_{k_0})^\times$, with $V_\ell(b_\sigma)=\rho_R(\sigma)$.  Now $\rho_R(\sigma)$ carries
$V_\ell(A_0)$ to $V_\ell(\bar\sigma A_0)$ by $\sigma_*$ (AV8).  So $f_\sigma:=\mathrm{pr}_{\bar\sigma}
\circ b_\sigma\circ\mathrm{incl}_1\in\Hom^0(A_0,\sigma A_0)$ has $V_\ell(f_\sigma)=\sigma_*$.
($\Rightarrow$) Let $\tau\in D_v(F)$, $\sigma\in I_v(F)$ and $\sigma':=\tau^{-1}\sigma\tau\in I_v(F)$.
Then $\tau(f_{\sigma'})\in\Hom^0(\tau A_0,\sigma\tau A_0)$ has $V_\ell=\tau_*\sigma'_*\tau_*^{-1}=
(\sigma\tau)_*\tau_*^{-1}$, which is the restriction of $\rho_R(\sigma)$ to $V_\ell(\tau A_0)$.  So
$\rho_R(\sigma)$ is $V_\ell$ of an element of $\End^0(R_{k_0})$, and such elements commute with $G_R$
(Lemma~\ref{lem:23.1}(2)).  This proves the Claim.

(a) By the Claim and Lemma~\ref{lem:23.23}(3), applied to each $\sigma\in I_v(F)$.

(b) By Lemma~\ref{lem:23.21}(ii), $S_R$ is split by $L$, so every $\psi\in X^*(S_R)$ is defined over
$L$, and $\sigma\cdot\psi=\psi$ for $\sigma\in I_v(F)$.  So (HN) holds trivially, and (a) and
Theorem~\ref{thm:23.26} give the rest.  The four cases: a subtorus of $\Gm$ is split by $\Q$; $S_0=1$
is split by $\Q$; if $L/\Q$ is unramified at $p$, replace $L$ by its Galois closure, still unramified
at $p$, and then every inertia group over $p$ in $\Gal(k_0/\Q)$, in particular $I_v(F)\subset
I_v(\Q)$, acts trivially on $L$; if $L\supset F$ is $v$-unramified, $I_v(F)=I_v(L)$ fixes $L$.

\emph{Uniqueness and independence of $\ell$.}  $V_\ell$ is injective on $\Hom^0$, so $f_\sigma$ is
unique; (HN) does not mention $\ell$, and inertial rigidity for one $\ell$ gives
$\rho_R(\sigma)=V_\ell(b_\sigma)$ with $b_\sigma$ rational, hence for every $\ell\ne p$.
\end{proof}

\begin{proposition}\label{prop:23.25}
Let $F\subset k_0$ be a number field and $A_0$ an abelian variety over $k_0$ with potentially good
reduction at $v$.  The following are equivalent:
\begin{enumerate}[label=(\arabic*)]
\item $A_0$ is inertially rigid at $v$ over $F$;
\item there are a $v$-split finite extension $F_1$ of $F$ inside $k_0$ and an abelian variety $A''$
  over $F_1$ with good reduction over $\cO_{F_v}$, such that $A_0$ is an isogeny factor of $A''_{k_0}$
  and $A''_{k_0}$ is isogenous to a product of conjugates $\tau A_0$, $\tau\in D_v(F)$;
\item $A_0$ is an isogeny factor of $A'''_{k_0}$ for an abelian variety $A'''$ over a $v$-unramified
  extension of $F$ with good reduction at $v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)$\Rightarrow$(2).  Choose $F'$, $\overline D$ and $F^d$ as in (R); that choice uses only that $A_0$
has potentially good reduction at $v$.  Replace $F$ by the $v$-split field $F^d$ (a $v$-split
extension of $F^d$ is $v$-split over $F$), and let $R=\Res_{F'/F}(A_0)$, so that $R_{k_0}=
\prod_{\tau\in\overline D}\tau A_0$.

\emph{Step 1 (inertia acts on $R$ by rational endomorphisms).}  By the ($\Rightarrow$) half of the
Claim in the proof of Theorem~\ref{thm:23.24}, which uses no motive, for every $\sigma\in
I_v(F)$ there is $b_\sigma\in\End^0(R_{k_0})^\times$ with $V_\ell(b_\sigma)=\rho_R(\sigma)$.  Since
$V_\ell$ is injective on $\End^0(R_{k_0})$, $\sigma\mapsto b_\sigma$ is a homomorphism.  Each $\tau
A_0$, $\tau\in D_v(F)$, has good reduction at the place of $F'$ under $v$ (transport the model of
$A_0$ by $\tau$, which fixes that place), so $I':=I_v(F)\cap\Gal(k_0/F')$ acts trivially on
$V_\ell(R)$.  Hence $\Delta:=\{b_\sigma:\sigma\in I_v(F)\}$ is a finite group, isomorphic to
$\bar I:=I_v(F)/I'$, the image of $I_v(F)$ in $\overline D$: an element of $\bar I$ other than $1$
moves every factor $\tau A_0$, so it acts nontrivially.

\emph{Step 2 (the idempotent, and its field of definition).}  Put $\epsilon:=|\Delta|^{-1}\sum_{\delta
\in\Delta}\delta\in\End^0(R_{k_0})$.  It is an idempotent, and $V_\ell(\epsilon)$ is the projector of
$V_\ell(R)$ onto $V_\ell(R)^{I_v(F)}$.  For $g\in D_v(F)$, $V_\ell(g(\epsilon))=\rho_R(g)V_\ell(
\epsilon)\rho_R(g)^{-1}=|\Delta|^{-1}\sum_\delta\rho_R(g)\delta\rho_R(g)^{-1}=V_\ell(\epsilon)$, because
$I_v(F)$ is normal in $D_v(F)$.  So $g(\epsilon)=\epsilon$ for all $g\in D_v(F)$.  The stabilizer of
$\epsilon$ in $\Gal(k_0/F)$ is open, $\epsilon$ being defined over a finite extension, and contains
$D_v(F)$.  Its fixed field $F_1$ is a finite extension of $F$ with $D_v(F)\subset\Gal(k_0/F_1)$, that
is, $v$-split.

\emph{Step 3 ($A''$).}  $\epsilon\in\End^0_{F_1}(R)$.  Let $A''$ be the image of $n\epsilon$, for an
integer $n\ge1$ with $n\epsilon\in\End_{F_1}(R)$: an abelian subvariety of $R_{F_1}$, with
$V_\ell(A'')=V_\ell(R)^{I_v(F)}$.  Since $I_v(F_1)=I_v(F)$, the inertia group of $F_{1,v}=F_v$ acts
trivially on $V_\ell(A'')$, and $A''$ has good reduction over $\cO_{F_v}$ (AV5).

\emph{Step 4 ($A''_{k_0}$).}  $I_v(F)$ permutes the summands $V_\ell(\tau A_0)$ through $\bar I$ acting
on $\overline D$ by left translation.  The stabilizer of each summand is $I'$, which acts trivially on
it.  So for each orbit $\bar I\tau$, the invariants of $\bigoplus_{\tau'\in\bar I\tau}V_\ell(\tau'A_0)$
project isomorphically onto $V_\ell(\tau A_0)$, and $\mathrm{pr}_\tau\circ\epsilon\circ
\mathrm{incl}_\tau=|\Delta|^{-1}\mathrm{id}$, since only $\delta=1$ preserves the factor $\tau$.  Hence
$(x_\tau)\mapsto\sum_\tau\epsilon(\mathrm{incl}_\tau x_\tau)$ is an isogeny $\prod_{\tau\in\bar I
\backslash\overline D}\tau A_0\to A''_{k_0}$, the product being over representatives lifted to
$D_v(F)$, among them $1$; and $A_0$ is an isogeny factor of $A''_{k_0}$.

(2)$\Rightarrow$(3) is clear.  (3)$\Rightarrow$(1).  Let $A'''$ be over $F_3$, $v$-unramified over $F$,
with good reduction at $v$, and $i\in\Hom^0(A_0,A'''_{k_0})$, $r\in\Hom^0(A'''_{k_0},A_0)$ with $r\circ
i=\mathrm{id}$.  For $\sigma\in I_v(F)=I_v(F_3)$, $\sigma A'''_{k_0}=A'''_{k_0}$ and $\sigma_*=
\rho_{A'''}(\sigma)=\mathrm{id}$ on $V_\ell(A''')$ (AV5).  Put $f_\sigma:=\sigma(r)\circ i\in\Hom^0(A_0,
\sigma A_0)$.  Then $V_\ell(f_\sigma)=\sigma_*V_\ell(r)\sigma_*^{-1}V_\ell(i)=\sigma_*V_\ell(r)V_\ell(i)
=\sigma_*$, where the first $\sigma_*$ is that of $A_0$ and the second, that of $A'''$, is the identity.
\end{proof}

\begin{theorem}\label{thm:23.26}
Let $M$ be a motive over $F$, unramified at $v$.  Then $e_{\rm av}(M,v)=1$ if and only if $M$ has a
central avatar $(A_0,u_0)$ with $A_0$ inertially rigid at $v$ over $F$.  More precisely, if $(A_0,u_0)$
is such an avatar, there are a $v$-split finite extension $F_1$ of $F$, an abelian variety $A''$ over
$F_1$ and a finite $v$-unramified extension $F_2$ of $F_1$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $A''$ has good reduction over $\cO_{F_{1,v}}=\cO_{F_v}$;
\item $A''_{k_0}$ is isogenous to the product of the conjugates $\tau A_0$ over a set of
  representatives of $\bar I\backslash\overline D$ lifted to $D_v(F)$, the representative $1$ among
  them (notation of the proof of Proposition~\ref{prop:23.25}), and $A_0$ is an isogeny factor of
  it; so $A''_{k_0}$ is a central avatar of $M$;
\item the identification $u''\colon M_{k_0}\cong(T''(h^1(A''_{k_0})),e'')$, the Hodge tensors defining
  $G_{A''}$, and $\End(A''_{k_0})$ are defined over $F_2$.
\end{enumerate}
There is no hypothesis on $p$, on $G_M^{\rm ad}$, or on the ramification of $F_v$ over $\Qp$.
\end{theorem}

\begin{proof}
($\Leftarrow$) $M$ is unramified at $v$, so $A_0$ has potentially good reduction at $v$
(Lemma~\ref{lem:23.8} and (AV5)).  Proposition~\ref{prop:23.25} gives $F_1$, $v$-split over
$F$, and $A''$ over $F_1$ with good reduction over $\cO_{F_v}$, with $A''_{k_0}$ isogenous to the
product in (2).  This is (1) and the first half of (2).  Each $(\tau A_0,\tau u_0)$ is a central avatar
(Lemma~\ref{lem:23.20}), so the product is one (Lemma~\ref{lem:23.15}(a)), isogenous abelian
varieties having isomorphic $h^1$ and the same Mumford--Tate group; and $M_{k_0}\in\langle h^1(A_0)
\rangle\subset\langle h^1(A''_{k_0})\rangle$.

(3) Choose a tensor construction $T''$ and a motivated isomorphism $u''\colon M_{k_0}\cong
(T''(h^1(A''_{k_0})),e'')$ over $k_0$.  The $\Q$-vector space of motivated morphisms $M_{k_0}\to
T''(h^1(A''_{k_0}))$ carries an action of $\Gal(k_0/F_1)$ through a finite quotient, and its
$\ell$-adic realization is injective and equivariant ((AV1)(b) and its second consequence).
$I_v(F_1)=I_v(F)$ acts trivially on $H_\ell(M)$, by hypothesis, and on $H^1_\ell(A'')$, by good
reduction (AV5); so it fixes $u''$, and likewise $e''$.  The stabilizer of $(u'',e'')$ is open and
contains $I_v(F_1)$; its fixed field is a finite $v$-unramified extension of $F_1$.  The Hodge tensors
defining $G_{A''}$ and the elements of $\End(A''_{k_0})$ are also defined over a finite $v$-unramified extension
of $F_1$: $\Gal(k_0/F_1)$ acts through a finite quotient on the $\Q$-space of Hodge classes in a given tensor
construction on $H^1(A''_{k_0})$, and on $\End^0(A''_{k_0})$, with injective equivariant $\ell$-adic realizations
((AV1)(b)); $I_v(F_1)$ acts trivially on $H^1_\ell(A'')$ (AV5), hence fixes each of the finitely many tensors and
the endomorphisms; so their common stabilizer is open and contains $I_v(F_1)$, and its fixed field is
$v$-unramified over $F_1$.  Let $F_2$ be the compositum.  So $(A'',u'')$ is defined over $F_2$, and
$e_{\rm av}(M,v)=1$.

($\Rightarrow$) Let $(A,u)$ be a central avatar defined over $F_2$, $v$-unramified over $F$, with $A$
of good reduction over $\cO_{F_{2,v}}$.  For $\sigma\in I_v(F)=I_v(F_2)$, $\sigma A_{k_0}=A_{k_0}$ and
$\sigma_*=\rho_A(\sigma)=1=V_\ell(\mathrm{id})$ (AV5).  So $A_{k_0}$ is inertially rigid.
\end{proof}

\begin{corollary}\label{cor:23.27}
Let $M$ be a motive over $F$ which has a central avatar $(A_0,u_0)$ with $\ker(G_{A_0}\to G_M)^\circ
\subset\Gm$, the scalars, and suppose that $M$ is unramified at $v$.  Then $e_{\rm av}(M,v)=1$, in the
form of Theorem~\ref{thm:23.26}\textup{(1)--(3)}, for every prime $p$, $p=2$ included.  In particular
this holds for:
\begin{enumerate}[label=(\alph*)]
\item a K3 surface $X$ over $F$ with a polarization $\xi$ over $F$, $P=P^2(X)(1)$, when $I_v(F)$ acts
  trivially on $H^2_\ell(X_{k_0})$ for one $\ell\ne p$; no model of $X$ over the ring of integers of
  $F_v$, or of an extension of $F_v$, is assumed;
\item $P=H^4_{\rm prim}(Y)(2)$ for a cubic fourfold $Y$ over $F$, and the primitive part $P$ of
  $H^2(X)(1)$ for a hyperk\"ahler variety $X$ over $F$ with $b_2>3$ and a polarization over $F$, when
  $P$ is unramified at $v$.
\end{enumerate}
\end{corollary}

\begin{proof}
Theorem~\ref{thm:23.24}(b), first case, and Theorem~\ref{thm:23.26}.

(a) $P$ is a motive over $F$, and $I_v(F)$ acts trivially on $P_\ell$, because it does on
$H^2_\ell(X_{k_0})$ and the cyclotomic character is unramified at $v$.  Take $(A,C,\iota_B)$ from
\cite[\S2.2, (KS)]{K3split}, where $A$ and $C$ are given by the Kuga--Satake construction
\cite[(3.3.3), p.~214; Prop.~4.5, p.~216; Prop.~5.7, p.~219; Prop.~6.5, p.~222]{Del72}, and the motivated morphism
$\iota\colon P\to\End(h^1(A))$ of \cite[\S2.2, (Mot)(ii)]{K3split}, due to Andr\'e \cite[Prop.~6.4.3, p.~227, and
Lemma~6.5.1, p.~228]{And96MA}, with image $M'$, so that $u_0:=\iota\colon P\cong M'$ and
$A_0:=A$.  An element $g$ of $Z_0=\ker(G_{A}\to G_{M'})$ commutes with $\iota_B(P_B)$, hence with the
$\Q$-algebra it generates, which is $\End_C(H^1_B(A))$ \cite[\S2.2, (KS)]{K3split}; and $g\in G_A\subset
\End_C(H^1_B(A))^\times$, because $G_A$ commutes with $\End^0(A)\supset C$.  So $g$ lies in the centre
of $\End_C(H^1_B(A))\cong C^+(P_B)$, which is $\Q$ by (AV9), $P_B$ having odd rank $21$.  So $Z_0\subset
\Gm$.

(b) For these varieties the Kuga--Satake construction gives an abelian variety $A_0$ over $k_0$ and a
motivated isomorphism $u_0$ of $P$ onto a sub-object of $\End(h^1(A_0))$ \cite[pp.~207--208 and
\S4.1, Prop.~6.4.3 and proof of Thm.~6.5.2]{And96MA}, with $G_{A_0}\subset\mathrm{CSpin}(P_B)$ acting on $u_{0,B}(P_B)$ through
$\mathrm{CSpin}(P_B)\to\mathrm{SO}(P_B)$; the kernel of that map is $\Gm$ in every rank (AV9).  So
$Z_0\subset\Gm$.
\end{proof}

\begin{remark}\label{rem:23.28}
For K3 surfaces, Liedtke and Matsumoto prove, for $p\ne2$, that the Kuga--Satake variety of a K3
surface with good reduction is defined, with good reduction, over a finite unramified extension
\cite[Thm.~1.7(1)]{LM18}.  Chiarellotto, Lazda and Liedtke prove, for a K3 surface that acquires a
Kulikov model over a finite extension of the base (hypothesis $(\star)$), that good reduction after a
finite unramified extension is equivalent to $H^2_\ell$ being unramified for one prime $\ell\ne p$,
or for all of them, and to $H^2_p$ being crystalline \cite[Thm.~1.1]{CLL19} (the equivalence of the
first three conditions is due to Liedtke and Matsumoto \cite[Thm.~1.3]{LM18}; see
\cite[Rem.~1.2]{CLL19}).  Corollary~\ref{cor:23.27}(a) holds at every $p$, $p=2$ included, without
$(\star)$ and with no model of $X$, in contrast with \cite{LM18} and \cite{CLL19}.  For the
Kuga--Satake variety itself, Andr\'e had already deduced good reduction from the triviality of
inertia on the primitive $\ell$-adic cohomology alone, given a rational level structure of level
$3$ or $4$, invertible in the base ring \cite[Lemma~9.3.1 and Remark~9.3.2]{And96MA}.  Fu, Li, Takamatsu and Zou reach residue
characteristic $2$ for hyperk\"ahler varieties, K3 surfaces included, under essentially good
reduction, and obtain good reduction of the Kuga--Satake variety attached to a level structure itself
\cite[Cor.~5.16]{FLTZ26}.  Corollary~\ref{cor:23.27} gives a central avatar, isogenous to a product of
conjugates of a Kuga--Satake variety, with good reduction over $F_v$ itself, and is the case of a
scalar unseen torus of Theorem~\ref{thm:23.24}(b), which applies to every motive with such an
avatar, cubic fourfolds among them.
\end{remark}

\smallskip
Write $G_M^{\Q,\rm ad}=\prod_i\Res_{F_i/\Q}G_i$ with $G_i$ absolutely simple over the number field
$F_i$; the $F_i$ are totally real \cite[2.3.4]{Del79SV} (so $\sigma\circ\varphi$ is again a real
place).  For a real place $\varphi$ of $F_i$ (an
embedding $F_i\to k_0\subset\C$), $\varphi\in I_c(i)$ if $G_i\otimes_{F_i,\varphi}\R$ is compact.

\begin{lemma}\label{lem:23.29}
Let $M$ be a motive over $F$, unramified at $v$.  For $\sigma\in I_v(F)$ and a real place $\varphi$ of
$F_i$: $\varphi\in I_c(i)$ if and only if $\sigma\circ\varphi\in I_c(i)$.
\end{lemma}

\begin{proof}
$\mathfrak g_M=\Lie(G_M^{\rm der})\subset\End(M)$ (Definition~\ref{def:23.11}) is a motive over
$F$: conjugation by $\rho_M(\tau)$ preserves $G^{\rm der}_{M,\Q_\ell}$, so the projector cutting out
$\mathfrak g_M$, a motivated class, is Galois-stable, hence defined over $F$
\cite[Scolie~2.5~a), pp.~17--18]{And96}.  Its algebra of endomorphisms over $k_0$ is
$\End_{G_M}(\mathfrak g_M)=\prod_iF_i$ (first consequence of (AV1)): the summands $\Lie(G_i)
\otimes_{F_i,\varphi}\overline\Q$ of $\mathfrak g_M\otimes\overline\Q$ are simple and pairwise
non-isomorphic $G_M$-modules.  Since $\rho_{\mathfrak g_M}(\sigma)=\Ad\rho_M(\sigma)=1$ and the
$\ell$-adic realization is injective, $I_v(F)$ fixes $\prod_iF_i$ pointwise.  As in the proof of
Lemma~\ref{lem:23.23}(1), with $\alpha=\mathrm{id}$, the $\sigma$-semilinear action on
$H_{\dR}(\mathfrak g_M/F)\otimes_Fk_0$ preserves the Hodge filtration and carries the
$(i,\varphi)$-eigenspace onto the $(i,\sigma\circ\varphi)$-eigenspace: for $f\in F_i$, $f\cdot\sigma(h)=
\sigma(f\cdot h)=(\sigma\circ\varphi)(f)\sigma(h)$.  The comparison (AV10) for $h^1(B)$, where
$M_{k_0}\in\langle h^1(B)\rangle$, restricts to $\mathfrak g_M\subset T(h^1(B))$, which is cut out by a
motivated projector, and it is compatible with the motivated endomorphisms $F_i$, the realizations of
a motivated cycle corresponding under the comparison (AV1)(b).  So under it the
$(i,\varphi)$-eigenspace is $\Lie(G_i)\otimes_{F_i,\varphi}\C$ with the Hodge structure $\Ad\circ h$, of
types $(-1,1)$, $(0,0)$, $(1,-1)$, and its Hodge filtration is the de~Rham one.  $\Ad h(i)$ acts by
$-1$ on the types $(-1,1)$ and $(1,-1)$ and by $+1$ on the type $(0,0)$.  It is a Cartan involution of
$G^{\rm ad}_{M,\R}$ \cite[Prop.~1.1.14(iii), 1.1.15]{Del79SV}, and a Cartan involution of a compact group is the identity, while on a
non-compact simple factor it is not.  So the factor at $\varphi$ is compact if and only if $\Ad h(i)$
is the identity on it, if and only if its eigenspace is of type $(0,0)$ alone, if and only if
$\gr^1=\gr^{-1}=0$ on the eigenspace.  That property is read off the Hodge filtration, so it is the
same for $\varphi$ and for $\sigma\circ\varphi$.
\end{proof}

\subsection{Every unramified motive of abelian type}
\label{sec:23.10}

This subsection proves that every motive of abelian type over a number field that is unramified at
$v$ has an inertially rigid central avatar, at every prime $p$ (Theorem~\ref{thm:23.40}).  The
avatar is built from an arbitrary one: inertia preserves which isotypic components of its first
cohomology have scalar Hodge cocharacter, and the Hodge numbers of the others
(Lemma~\ref{lem:23.33}); on the components of the first kind the complex multiplication type is
replaced by one induced from an imaginary quadratic field in which $p$ is unramified
(Theorem~\ref{thm:23.39}).

\emph{Signatures.}  Put $\Gamma_{\Q}=\Gal(k_0/\Q)$; it acts on the characters and cocharacters of a
$\Q$-group through its action on $k_0$-points, $\sigma\cdot\chi=\sigma\circ\chi\circ\sigma^{-1}$.  For an
abelian variety $Y$ over $k_0$ let $E_Y:=Z(\End^0(Y))$, a product of number fields, and
$\Sigma_Y:=\Hom_{\Q\text{-alg}}(E_Y,k_0)$, a finite $\Gamma_{\Q}$-set under $\tau\cdot\varphi:=
\tau\circ\varphi$.  For $\varphi\in\Sigma_Y$ put
\begin{gather*}
  H_\varphi(Y):=\{h\in H^1_{\dR}(Y/k_0):e^*h=\varphi(e)h\text{ for all }e\in E_Y\},\\
  n_Y(\varphi):=\dim H_\varphi(Y),\qquad r_Y(\varphi):=\dim\bigl(H_\varphi(Y)\cap\mathrm{Fil}^1\bigr).
\end{gather*}
The function $r_Y\colon\Sigma_Y\to\mathbb N$ is the \emph{signature} of $Y$.  With $V:=H^1_B(Y,\Q)$ and
$V_\varphi:=\{x\in V\otimes k_0:e^*x=\varphi(e)x\}$, (AV10) identifies $H_\varphi(Y)\otimes\C$ with
$V_\varphi\otimes\C$, so $r_Y(\varphi)=\dim V_\varphi^{1,0}$.  The $V_\varphi$ are the isotypic components
of the $G_Y$-representation $V\otimes k_0$, because $\End_{G_Y}(V)=\End^0(Y)$ (Lemma~\ref{lem:23.1}(2)),
and $\sigma(V_\varphi)=V_{\sigma\circ\varphi}$ for $\sigma\in\Gamma_{\Q}$ acting on $V\otimes k_0$ through
$k_0$.  We say that $\varphi$ is of \emph{compact type} if $r_Y(\varphi)\in\{0,n_Y(\varphi)\}$, that is, if
the Hodge cocharacter acts on $V_\varphi$ by a scalar, and put then $\varepsilon_Y(\varphi):=r_Y(\varphi)/
n_Y(\varphi)\in\{0,1\}$; otherwise $\varphi$ is of \emph{noncompact type}.  For a subgroup $J\subset
\Gamma_{\Q}$, $Y$ is \emph{$J$-signature-invariant} if $r_Y(\sigma\circ\varphi)=r_Y(\varphi)$ for all $\sigma\in
J$ and $\varphi\in\Sigma_Y$.

For a motive $M$ over $F$ and a prime $\ell$ put $J_{M,\ell}:=\ker(\Gal(k_0/F)\to\GL(H_\ell(M)))$; so
$M$ is unramified at $v$ if and only if $I_v(F)\subset J_{M,\ell}$ for one $\ell\ne p$.  An
\emph{$F$-rational central avatar} of $M$ is a pair $(R,U)$ of an abelian variety $R$ over $F$ and a
motivated isomorphism $U\colon M\cong(T(h^1(R)),e_R)$ defined over $F$ with $Z_R:=\ker(G_R\to G_M)$
central.  Every motive $M$ over $F$ has one: take a central avatar $(A_0,u_0)$ of $M_{k_0}$
(Theorem~\ref{thm:23.4}), a finite Galois extension $F'/F$ over which $A_0$, $u_0$ and $e_0$ are
defined, $R:=\Res_{F'/F}(A_0)$ and $U:=(\tau u_0)_{\tau\in\Gal(F'/F)}$; the proofs of
Lemma~\ref{lem:23.21}(i), (ii) apply with $\Gal(F'/F)$ in place of $\overline D$.  For an imaginary
quadratic field $Q\subset k_0$ let $\varepsilon_Q\colon\Gamma_{\Q}\to\{0,1\}$ be the indicator function of
$\Gal(k_0/Q)$; so $\varepsilon_Q(c\tau)=\varepsilon_Q(\tau c)=1-\varepsilon_Q(\tau)$, and $\varepsilon_Q(\sigma\tau)=
\varepsilon_Q(\tau)=\varepsilon_Q(\tau\sigma)$ for $\sigma\in\Gal(k_0/Q)$.

\smallskip
\noindent(AV11) \emph{Albert.}  The centre of $\End^0$ of a simple abelian variety is a totally real
field or a CM field: the Rosati involution is positive and preserves the centre
\cite[I, Thm.~14.3]{Mil08}, and a commutative $\Q$-algebra with positive involution is a product of totally
real fields and CM fields \cite[Prop.~1.39]{MilCM}.  The Galois closure of a CM field is a CM field
\cite[Cor.~1.5]{MilCM}, and $\rho\circ c_E=c\circ\rho$ for every embedding $\rho$ of a CM field $E$ with
complex conjugation $c_E$ \cite[Prop.~1.4(b)]{MilCM}.  So for $\varphi\in\Sigma_Y$ and $\tau\in\Gamma_{\Q}$,
$c\circ\tau\circ\varphi=\tau\circ c\circ\varphi$.

\emph{Transport.}  For $\tau\in\Gamma_{\Q}$ and an abelian variety $Y$ over $k_0$, base change gives a
$\tau$-semilinear bijection $\tau_{\dR}\colon H^1_{\dR}(Y/k_0)\to H^1_{\dR}(\tau Y/k_0)$, $h\mapsto h\otimes1$,
carrying $\mathrm{Fil}^1$ onto $\mathrm{Fil}^1$, with $(\tau e)^*\circ\tau_{\dR}=\tau_{\dR}\circ e^*$ for
$e\in\End^0(Y)$.  For $Y=R_{k_0}$ with $R$ over $F$ and $\sigma\in\Gal(k_0/F)$, $\sigma Y=Y$, the
$\ell$-adic transport is $\kappa:=\rho_R(\sigma)$, and the de~Rham transport is $s:=1\otimes\sigma$ on
$H^1_{\dR}(R/F)\otimes_Fk_0$; for $f\in\End^0(R_{k_0})$, $\kappa f^*\kappa^{-1}=(\sigma f)^*$ and
$sf^*s^{-1}=(\sigma f)^*$.  By the second consequence of (AV1), for a Hodge class $\xi$ in a tensor
construction on $H^1_B(Y)$ there is a Hodge class $\tau\xi$ on $\tau Y$ whose $\ell$-adic and de~Rham
components are the transports of those of $\xi$.

\begin{lemma}\label{lem:23.30}
Let $Y$ be an abelian variety over $k_0$, $\tau\in\Gamma_{\Q}$, and $\tau_E\colon E_Y\to E_{\tau Y}$,
$e\mapsto\tau e$.  Then $n_{\tau Y}(\tau\circ\varphi\circ\tau_E^{-1})=n_Y(\varphi)$ and
$r_{\tau Y}(\tau\circ\varphi\circ\tau_E^{-1})=r_Y(\varphi)$ for every $\varphi\in\Sigma_Y$.  In particular,
for $R$ over $F$, $\sigma\in\Gal(k_0/F)$ and $\alpha_\sigma\colon E_R\to E_R$, $e\mapsto\sigma e$:
\[
  n_R(\sigma\circ\varphi\circ\alpha_\sigma^{-1})=n_R(\varphi)\quad\text{and}\quad
  r_R(\sigma\circ\varphi\circ\alpha_\sigma^{-1})=r_R(\varphi)\qquad(\varphi\in\Sigma_R).\tag{X1}
\]
\end{lemma}

\begin{proof}
$e\mapsto\tau e$ is a ring isomorphism $\End^0(Y)\to\End^0(\tau Y)$, so it carries the centre onto the
centre.  If $e^*h=\varphi(e)h$ for all $e\in E_Y$, then $(\tau e)^*\tau_{\dR}(h)=\tau_{\dR}(\varphi(e)h)=
\tau(\varphi(e))\tau_{\dR}(h)$.  So $\tau_{\dR}(H_\varphi(Y))\subset H_{\varphi_1}(\tau Y)$ with
$\varphi_1=\tau\circ\varphi\circ\tau_E^{-1}$; the same for $\tau^{-1}$ gives equality, and $\mathrm{Fil}^1$ is
preserved.  For $Y=R_{k_0}$, $\tau Y=Y$, $\tau_{\dR}=s$ and $\tau_E=\alpha_\sigma$.
\end{proof}

In Lemmas~\ref{lem:23.31}--\ref{lem:23.34}, $M$ is a motive over $F$, $(R,U)$ an $F$-rational
central avatar, $U\colon M\cong(T(h^1(R)),e_R)$, $V:=H^1_B(R_{k_0})$, $\ell$ a prime, $\sigma\in
J_{M,\ell}$ and $\kappa:=\rho_R(\sigma)$ on $H^1_\ell(R_{k_0})$.

\begin{lemma}\label{lem:23.31}
$\kappa$ normalizes $G_{R,\Q_\ell}$, and $c_\sigma(g):=\kappa g\kappa^{-1}$ satisfies $c_\sigma(g)=d(g)g$
with $d\colon G_{R,\Q_\ell}\to Z_{R,\Q_\ell}$ a homomorphism into the central subgroup $Z_R$.  In
particular $\kappa$ commutes with $G_R^{\rm der}$.  The maps $c_\sigma$ and $d$ are base changes of
$\Q$-morphisms.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:23.22}(1), (2) uses of $\sigma$ only that $R$ is defined over $F$, so that
$\sigma$ permutes the Hodge classes on powers of $R_{k_0}$ and $\kappa$ normalizes their stabilizer; that
$T(\kappa)$ is the identity on $W:=U_\ell(H_\ell(M))=e_RT(H^1_\ell(R))$, because $U$ is
Galois-equivariant and $\rho_M(\sigma)=1$; and that $Z_R$ is central.  All three hold for $\sigma\in
J_{M,\ell}$, with no reference to a place.  So $d(g)\in Z_R$, $d(gh)=\kappa g\kappa^{-1}\cdot d(h)\cdot
g^{-1}=d(g)d(h)$, and a homomorphism to a commutative group kills $G_R^{\rm der}$.
\end{proof}

\begin{lemma}\label{lem:23.32}
Let $\mathcal T_1$ be a tensor construction and $\xi$ a Hodge class in $\mathcal T_1(e_RT(V))\subset
\mathcal T_1(T(V))$.  Then $\sigma\xi=\xi$, and $s(\xi_{\dR})=\xi_{\dR}$.
\end{lemma}

\begin{proof}
$e_R$ is Galois-invariant, so $T(\kappa)$ commutes with $e_{R,\ell}$, and $\mathcal T_1T(\kappa)$ preserves
the direct summand $\mathcal T_1(e_RT(H^1_\ell))$ of $\mathcal T_1T(H^1_\ell)$ and acts on it as $\mathcal
T_1$ of the restriction of $T(\kappa)$ to $e_RT(H^1_\ell)$, which is the identity.  So $(\sigma\xi)_\ell=
\xi_\ell$, hence $\sigma\xi=\xi$, the $\ell$-adic realization being injective, and $s(\xi_{\dR})=(\sigma
\xi)_{\dR}=\xi_{\dR}$.
\end{proof}

\begin{lemma}\label{lem:23.33}
For every $\sigma\in J_{M,\ell}$ and $\varphi\in\Sigma_R$:
\begin{enumerate}[label=(\arabic*)]
\item $n_R(\sigma\circ\varphi)=n_R(\varphi)$;
\item $\sigma\circ\varphi$ is of compact type if and only if $\varphi$ is;
\item if $\varphi$ is of noncompact type, then $r_R(\sigma\circ\varphi)=r_R(\varphi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\alpha:=\alpha_\sigma$.  Fix an embedding $k_0\subset\overline\Q_\ell$, so that $V\otimes
\overline\Q_\ell=H^1_\ell(R_{k_0})\otimes\overline\Q_\ell$, equivariantly for $E_R$.

\emph{(X2): for every $\psi\in\Sigma_R$, $n_R(\psi\circ\alpha^{-1})=n_R(\psi)$; $\psi\circ\alpha^{-1}$ is
of compact type if and only if $\psi$ is; and if $\psi$ is of noncompact type,
$r_R(\psi\circ\alpha^{-1})=r_R(\psi)$.}  For $x\in V_\psi\otimes\overline\Q_\ell$ and $e\in E_R$,
$\alpha(e)^*(\kappa x)=\kappa e^*x=\psi(e)\kappa x$, so $e^*(\kappa x)=\psi(\alpha^{-1}e)\kappa x$.  So
$\kappa$ maps $V_\psi\otimes\overline\Q_\ell$ bijectively onto $V_{\psi\circ\alpha^{-1}}\otimes
\overline\Q_\ell$, and by Lemma~\ref{lem:23.31} it commutes with $G_R^{\rm der}$.  So the
representations $V_\psi$ and $V_{\psi\circ\alpha^{-1}}$ of $G^{\rm der}_{R,k_0}$ become isomorphic over
$\overline\Q_\ell$; in particular $n_R(\psi\circ\alpha^{-1})=n_R(\psi)$, and their characters, which are
regular functions on $G^{\rm der}_{R,k_0}$, agree after extension of scalars to $\overline\Q_\ell$, hence
agree.  The multiplication map $Z(G_R)^\circ\times G_R^{\rm der}\to G_R$ is an isogeny, so there are
$N\ge1$ and cocharacters $\mu_1$ of $Z(G_R)^\circ$ and $\mu_2$ of $G_R^{\rm der}$, over $\C$, with
$\mu_R^N=\mu_1\mu_2$.  The torus $Z(G_R)^\circ$ lies in $\Res_{E_R/\Q}\Gm$ (Lemma~\ref{lem:23.1}(3)), so
$\mu_1(z)$ acts on each $V_\chi\otimes\C$ by a scalar $z^{a(\chi)}$.  The multiset $\mathrm{wt}(\chi)$ of
weights of $\mu_2$ on $V_\chi\otimes\C$ is determined by the character of $V_\chi$ as a representation of
$G_R^{\rm der}$, through the traces of the $\mu_2(z)$.  The weights of $\mu_R^N$ on $V_\chi\otimes\C$ are
$-N$ with multiplicity $r_R(\chi)$ and $0$ with multiplicity $n_R(\chi)-r_R(\chi)$; so
\[
  \{(-N)^{(r_R(\chi))},0^{(n_R(\chi)-r_R(\chi))}\}=a(\chi)+\mathrm{wt}(\chi)\quad\text{as multisets.}
\]
For $\chi=\psi$ and $\chi=\psi\circ\alpha^{-1}$ the multisets $\mathrm{wt}(\chi)$ are equal, so the two
multisets on the left are translates of one another.  A translate of a multiset supported at one point
is supported at one point: this is the statement on compact type.  If both are supported at the two
points $-N$ and $0$, the translation is by $0$ and the multiplicities agree.  This proves (X2).

Now let $\varphi\in\Sigma_R$ and apply (X2) to $\psi:=\sigma\circ\varphi$, with $(\sigma\circ\varphi)\circ
\alpha^{-1}=\sigma\circ\varphi\circ\alpha^{-1}$ and (X1): $n_R(\sigma\circ\varphi)=n_R(\sigma\circ\varphi\circ
\alpha^{-1})=n_R(\varphi)$; $\sigma\circ\varphi$ is of compact type if and only if $\sigma\circ\varphi\circ
\alpha^{-1}$ is, if and only if $r_R(\varphi)\in\{0,n_R(\varphi)\}$; and if $\varphi$ is of noncompact type,
so is $\sigma\circ\varphi$, and $r_R(\sigma\circ\varphi)=r_R(\sigma\circ\varphi\circ\alpha^{-1})=r_R(\varphi)$.
\end{proof}

\begin{lemma}\label{lem:23.34}
Let $\mu_M^{\rm ab}$ be the image of the Hodge cocharacter of $H_B(M)$ in $X_*(G_M^{\rm ab})$, $G_M^{\rm
ab}=G_M/G_M^{\rm der}$.  Then $\sigma\cdot\mu_M^{\rm ab}=\mu_M^{\rm ab}$ for every $\sigma\in
J_{M,\ell}$.
\end{lemma}

\begin{proof}
$M_B:=e_RT(V)\cong H_B(M)$ is a faithful representation of $G_M$.  Let $\theta$ be a character of
$G_{M,k_0}$.  By \cite[Prop.~3.1(a)]{Del82}, applied over $k_0$, $\theta$ occurs in $\mathcal T(M_B)\otimes
k_0$ for a tensor construction $\mathcal T$, hence in $\Lambda_B\otimes k_0$ for a $\Q$-irreducible
$G_M$-stable summand $\Lambda_B$ of $\mathcal T(M_B)$; let $e_\Lambda$ be a $G_M$-equivariant projector of
$\mathcal T(M_B)$ onto $\Lambda_B$.  $D_\Lambda:=\End_{G_M}(\Lambda_B)$ is a division algebra with centre a
field $E_\Lambda$, and $D_\Lambda\otimes k_0=\prod_{\varphi\in\Hom(E_\Lambda,k_0)}M_m(k_0)$; so $\Lambda_B\otimes
k_0=\bigoplus_\varphi\Lambda_\varphi$, where $\Lambda_\varphi$, the $\varphi$-eigenspace of $E_\Lambda$, is
isotypic of type an absolutely irreducible representation $U_\varphi$, with multiplicity $m$; and
$\sigma'(\Lambda_\varphi)=\Lambda_{\sigma'\circ\varphi}$ for $\sigma'\in\Gamma_{\Q}$, so $U_{\sigma'\circ
\varphi}\cong\sigma'U_\varphi$, the representation twisted by $\sigma'$.  And $\theta\cong U_{\varphi_0}$ for some
$\varphi_0$.

$e_\Lambda$ and $f\circ e_\Lambda$, $f\in E_\Lambda$, are Hodge classes in $\End(\mathcal T(M_B))$, a tensor
construction on $M_B$; by Lemma~\ref{lem:23.32}, $s$ commutes with their de~Rham components.  So $s$
preserves the image $H_\Lambda$ of $e_{\Lambda,\dR}$ in $\mathcal TT(H^1_{\dR}(R/F))\otimes_Fk_0$, commutes
with the action of $E_\Lambda$ on it, and maps the $\varphi$-eigenspace $H_{\Lambda,\varphi}$ onto
$H_{\Lambda,\sigma\circ\varphi}$, $s$ being $\sigma$-semilinear; and $s$ preserves the Hodge filtration.  So
$\dim\gr^aH_{\Lambda,\sigma\circ\varphi}=\dim\gr^aH_{\Lambda,\varphi}$ for all $a$.  By (AV10),
$H_{\Lambda,\varphi}\otimes\C$ corresponds to $\Lambda_\varphi\otimes\C$ with its Hodge filtration.  On the
one-dimensional $U_{\varphi_0}=\theta$ the Hodge cocharacter $\mu_M$ acts with the single weight
$\langle\theta,\mu_M\rangle$, so $\Lambda_{\varphi_0}$ has one Hodge type, and so has
$\Lambda_{\sigma\circ\varphi_0}$, with the same type; that is, $\langle\theta,\mu_M\rangle=\langle\sigma
\theta,\mu_M\rangle$, since $U_{\sigma\circ\varphi_0}\cong\sigma\theta$, the character $\sigma\cdot\theta$.
So $\langle\theta,\sigma^{-1}\cdot\mu_M\rangle=\langle\theta,\mu_M\rangle$ for every character $\theta$ of
$G_M$.  The characters of $G_M$ are those of the torus $G_M^{\rm ab}$; so $\sigma^{-1}\cdot\mu_M^{\rm
ab}=\mu_M^{\rm ab}$, and $\sigma\cdot\mu_M^{\rm ab}=\mu_M^{\rm ab}$.
\end{proof}

\emph{CM abelian varieties.}  Let $\mathsf L\subset k_0$ be a CM field, Galois over $\Q$, and
$\Gamma_{\mathsf L}:=\Gal(\mathsf L/\Q)$, identified with $\Hom(\mathsf L,k_0)$ through the inclusion
$\mathsf L\subset k_0$; complex conjugation $c$ is central in $\Gamma_{\mathsf L}$, and $\sigma'\in
\Gamma_{\Q}$ acts on $\Gamma_{\mathsf L}$ on the left through its restriction to $\mathsf L$.  A CM type is
a subset $\Phi\subset\Gamma_{\mathsf L}$ with $\Gamma_{\mathsf L}=\Phi\sqcup c\Phi$.  For each CM type $\Phi$
let $C_\Phi$ be the abelian variety $\C^\Phi/\Phi(\cO_{\mathsf L})$, defined over $k_0$ by the last
paragraph of the proof of Lemma~\ref{lem:23.14}.  So $H^1_B(C_\Phi)\otimes k_0=\bigoplus_{\tau\in\Gamma_{\mathsf
L}}k_{\Phi,\tau}$, a sum of lines on which $\mathsf L$ acts through $\tau$, with $k_{\Phi,\tau}$ of type
$(1,0)$ if $\tau\in\Phi$ and $(0,1)$ if not, and $\sigma'(k_{\Phi,\tau})=k_{\Phi,\sigma'\tau}$.  For a set
$\mathfrak F$ of CM types put $C_{\mathfrak F}:=\prod_{\Phi\in\mathfrak F}C_\Phi$, $T_{\mathfrak F}:=
\MT(H^1_B(C_{\mathfrak F}))$, with Hodge cocharacter $\mu_{\mathfrak F}$, and let $\chi_{\Phi,\tau}\in
X^*(T_{\mathfrak F})$ be the character on $k_{\Phi,\tau}$.  Then $\sigma'\cdot\chi_{\Phi,\tau}=
\chi_{\Phi,\sigma'\tau}$, $\langle\chi_{\Phi,\tau},\mu_{\mathfrak F}\rangle=-1_\Phi(\tau)$, and the
$\chi_{\Phi,\tau}$ generate $X^*(T_{\mathfrak F})$.  For a $\Q$-torus $T$ with a cocharacter $\mu$ and
$\chi\in X^*(T)$ put $g_\chi(\tau):=\langle\tau\cdot\chi,\mu\rangle$, $\tau\in\Gamma_{\Q}$.  Let
$\mathfrak X_{\mathsf L}$ be the group of functions $g\colon\Gamma_{\mathsf L}\to\Z$ with $g(\tau)+g(c\tau)$
independent of $\tau$.  For a subgroup $I_{\mathsf L}\subset\Gamma_{\mathsf L}$ let $\mathfrak F(I_{\mathsf
L})$ be the set of CM types $\Phi$ with $I_{\mathsf L}\Phi=\Phi$, and $\mathfrak X_{\mathsf L}^{I_{\mathsf L}}$
the subgroup of $g\in\mathfrak X_{\mathsf L}$ with $g(\sigma\tau)=g(\tau)$ for $\sigma\in I_{\mathsf L}$.

\begin{lemma}\label{lem:23.35}
Let $I_{\mathsf L}\subset\Gamma_{\mathsf L}$ be a subgroup with $c\notin I_{\mathsf L}$, and $\mathfrak F:=
\mathfrak F(I_{\mathsf L})$.
\begin{enumerate}[label=(\arabic*)]
\item $\mathfrak F$ is not empty, and $\chi\mapsto g_\chi$ is an isomorphism $X^*(T_{\mathfrak F})\to
  \mathfrak X_{\mathsf L}^{I_{\mathsf L}}$.
\item $C_{\mathfrak F}$ is $J$-signature-invariant for every subgroup $J\subset\Gamma_{\Q}$ whose image in
  $\Gamma_{\mathsf L}$ lies in $I_{\mathsf L}$.
\item Let $\Lambda$ be a direct sum of polarizable pure $\Q$-Hodge structures whose Mumford--Tate group
  $T_\Lambda$ is a torus split by $\mathsf L$, with $\tau\cdot\mu_\Lambda=\mu_\Lambda$ for every $\tau\in
  \Gamma_{\Q}$ whose image in $\Gamma_{\mathsf L}$ lies in $I_{\mathsf L}$.  Then $\Lambda\in\langle
  H^1_B(C_{\mathfrak F})\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $T_{\mathfrak F}\subset\prod_\Phi\Res_{\mathsf L/\Q}\Gm$ splits over $\mathsf L$, so $g_\chi$ factors
through $\Gamma_{\mathsf L}$.  For a generator, $g_{\chi_{\Phi,\tau_0}}(\tau)=\langle\chi_{\Phi,\tau\tau_0},
\mu_{\mathfrak F}\rangle=-1_\Phi(\tau\tau_0)=-1_{\Phi\tau_0^{-1}}(\tau)$.  The set $\Psi:=\Phi\tau_0^{-1}$
is a CM type ($c\Psi=(c\Phi)\tau_0^{-1}$ is its complement) with $I_{\mathsf L}\Psi=\Psi$.  For $\Psi\in
\mathfrak F$, $1_\Psi(\tau)+1_\Psi(c\tau)=1$ and $1_\Psi(\sigma\tau)=1_{\sigma^{-1}\Psi}(\tau)=1_\Psi(\tau)$ for
$\sigma\in I_{\mathsf L}$.  So the image lies in $\mathfrak X_{\mathsf L}^{I_{\mathsf L}}$, and it is the
subgroup generated by the $1_\Psi$, $\Psi\in\mathfrak F$.  \emph{Injectivity.}  $T_{\mathfrak F}$ is the
smallest $\Q$-subgroup whose complex points contain $\mu_{\mathfrak F}(\C^\times)$
(Lemma~\ref{lem:23.1}(1)), so it is generated by the $\Gamma_{\Q}$-conjugates of $\mu_{\mathfrak F}$; if
$g_\chi=0$, then $\langle\chi,\tau^{-1}\mu_{\mathfrak F}\rangle=0$ for all $\tau$, so $\chi=1$.
\emph{Surjectivity.}  $c$ acts on the set $I_{\mathsf L}\backslash\Gamma_{\mathsf L}$ of cosets by
$I_{\mathsf L}\tau\mapsto I_{\mathsf L}c\tau$, without fixed points, since $I_{\mathsf L}c\tau=I_{\mathsf L}\tau$
would give $c\in I_{\mathsf L}$ ($c$ is central).  Choose a set $\Psi_0$ of cosets containing one from each
$c$-orbit, and let $\cup\Psi_0\subset\Gamma_{\mathsf L}$ be its union; it lies in $\mathfrak F$, so
$\mathfrak F\ne\emptyset$.  For $g\in\mathfrak X_{\mathsf L}^{I_{\mathsf L}}$ with $g(\tau)+g(c\tau)=w$,
\[
  g=\sum_{x\in\Psi_0}g(x)(1_x-1_{cx})+w\,1_{c(\cup\Psi_0)},
\]
where $1_x$ is the indicator function of the coset $x$: on $x\in\Psi_0$ the right side is $g(x)$, and on
$cx$ it is $-g(x)+w=g(cx)$.  And $1_x-1_{cx}=1_{\cup\Psi_0}-1_{\Psi'}$, where $\Psi'$ is $\cup\Psi_0$ with
the coset $x$ replaced by $cx$.  The sets $\cup\Psi_0$, $\Psi'$ and $c(\cup\Psi_0)$ lie in $\mathfrak F$.

(2) This is Lemma~\ref{lem:23.36} below with the pieces $k_{\Phi,\tau}$: for $\sigma\in J$,
$\sigma(k_{\Phi,\tau})=k_{\Phi,\sigma\tau}$, and $\sigma\tau\in\Phi$ if and only if $\tau\in\Phi$, because
the image of $\sigma$ lies in $I_{\mathsf L}$ and $I_{\mathsf L}\Phi=\Phi$.

(3) Let $T'':=\MT(\Lambda\oplus H^1_B(C_{\mathfrak F}))\subset T_\Lambda\times T_{\mathfrak F}$, with Hodge
cocharacter $\mu''=(\mu_\Lambda,\mu_{\mathfrak F})$; it splits over $\mathsf L$.  For $\chi\in X^*(T'')$,
$g_\chi$ factors through $\Gamma_{\mathsf L}$; $g_\chi(\sigma\tau)=\langle\tau\chi,\sigma^{-1}\mu''\rangle=
g_\chi(\tau)$ for $\sigma$ with image in $I_{\mathsf L}$, because $\mu_\Lambda$ is fixed by hypothesis and
$\mu_{\mathfrak F}$ by (1); and $g_\chi(\tau)+g_\chi(c\tau)=\langle\tau\chi,\mu''\cdot c\mu''\rangle$, where
$c\mu''$ is the complex conjugate cocharacter, so that $\mu''\cdot c\mu''$ is the weight cocharacter,
which is defined over $\Q$ because the weight grading is rational; so the sum is $\langle\chi,\mu''
\cdot c\mu''\rangle$, independent of $\tau$.  Hence $g$ maps $X^*(T'')$ into $\mathfrak X_{\mathsf
L}^{I_{\mathsf L}}$, injectively, since $T''$ is generated by the conjugates of $\mu''$.  The pull-back
$X^*(T_{\mathfrak F})\to X^*(T'')$ along the projection is compatible with $g$, and the composite
$X^*(T_{\mathfrak F})\to\mathfrak X_{\mathsf L}^{I_{\mathsf L}}$ is onto by (1).  So $X^*(T_{\mathfrak
F})\to X^*(T'')$ is onto, and the projection $T''\to T_{\mathfrak F}$ is a closed immersion; it is onto,
being a projection of Mumford--Tate groups, so it is an isomorphism.  So $\Lambda$ is a representation of
$T_{\mathfrak F}=\MT(H^1_B(C_{\mathfrak F}))$, that is, $\Lambda\in\langle H^1_B(C_{\mathfrak F})\rangle$,
by (AV4) as in Lemma~\ref{lem:23.14}.
\end{proof}

\begin{lemma}\label{lem:23.36}
Let $Y$ be an abelian variety over $k_0$, $V:=H^1_B(Y)$ and $J\subset\Gamma_{\Q}$ a subgroup.  Suppose
$V\otimes k_0=\bigoplus_{j\in\mathcal J}X_j$, where each $X_j$ is a $G_Y$-stable $k_0$-subspace that is
isotypic, $\mathcal J$ is a $J$-set with $\sigma(X_j)=X_{\sigma j}$ for $\sigma\in J$, and $\dim
X_{\sigma j}^{1,0}=\dim X_j^{1,0}$ for $\sigma\in J$, where $X_j^{1,0}:=(X_j\otimes_{k_0}\C)\cap V^{1,0}$.
Then $Y$ is $J$-signature-invariant.  If $Y_1$ and $Y_2$ are $J$-signature-invariant, so is $Y_1\times
Y_2$.
\end{lemma}

\begin{proof}
An isotypic $X_j$ lies in one isotypic component $V_\varphi$, so $V_\varphi=\bigoplus_{j\in\mathcal
J_\varphi}X_j$ with $\mathcal J_\varphi:=\{j:X_j\subset V_\varphi\}$, and $\mathcal J_{\sigma\circ\varphi}=
\sigma\mathcal J_\varphi$ because $\sigma(V_\varphi)=V_{\sigma\circ\varphi}$.  Each $X_j\otimes\C$ is stable under
$\mu_Y$, so $r_Y(\varphi)=\sum_{j\in\mathcal J_\varphi}\dim X_j^{1,0}$, and $r_Y(\sigma\circ\varphi)=
\sum_{j\in\mathcal J_\varphi}\dim X_{\sigma j}^{1,0}=r_Y(\varphi)$.  For the product, take as pieces the
isotypic components of $H^1_B(Y_1)\otimes k_0$ and of $H^1_B(Y_2)\otimes k_0$; they are
$G_{Y_1\times Y_2}$-stable and isotypic, because $G_{Y_1\times Y_2}\to G_{Y_i}$ is onto.
\end{proof}

\begin{lemma}\label{lem:23.37}
Let $B$ be an abelian variety over $k_0$ and $\Lambda$ an object of $\langle h^1(B)\rangle$ whose Betti
realization is of Hodge type $\{(1,0),(0,1)\}$.  Then there is an abelian variety $A'$ over $k_0$,
unique up to isogeny, with $h^1(A')\cong\Lambda$ in $\mathrm{Mot}(k_0)$.
\end{lemma}

\begin{proof}
Write $\Lambda=(\mathcal T(h^1(B)),e)$ with $e$ a motivated projector over $k_0$.  A tensor construction
on a polarizable Hodge structure is polarizable in each weight (tensor products and duals of
polarizations), and the restriction of a polarization to a sub-Hodge structure is a polarization; so
$H_B(\Lambda)=e\mathcal T(H^1_B(B))$ is polarizable.  By (AV2) there are a complex abelian variety
$A'_\C$ and an isomorphism of Hodge structures $u\colon H^1(A'_\C,\Q)\to H_B(\Lambda)$.  Let
$u'\colon\mathcal T(H^1_B(B))\to H^1(A'_\C,\Q)$ be $u^{-1}\circ e$.  Then $u$ and $u'$ are Hodge classes on
tensor constructions on $H^1$ of $A'_\C\times B_\C$, with $u'u=\mathrm{id}$ and $uu'=e$, and they are
motivated by (AV1)(a).  Let $\sigma\in\operatorname{Aut}(\C/k_0)$.  By the second consequence of (AV1),
$\sigma u$ and $\sigma u'$ are Hodge classes on $\sigma A'_\C\times B_\C$ ($\sigma(B_\C)=B_\C$ canonically),
with $(\sigma u')(\sigma u)=\mathrm{id}$ and $(\sigma u)(\sigma u')=\sigma e=e$, the last because $e$ is defined
over $k_0$ ((AV1)(b)).  So $\sigma u$ is an isomorphism of $\Q$-Hodge structures $H^1(\sigma A'_\C,\Q)\to
H_B(\Lambda)$, and $\sigma A'_\C$ is isogenous to $A'_\C$ by (AV2).  An isogeny $f\colon A'_\C\to\sigma A'_\C$
gives $\sigma A'_\C\cong A'_\C/\ker f$ with $\ker f$ a finite subgroup of the countable group
$A'(\C)_{\rm tors}$, so the $\sigma A'_\C$ lie in countably many isomorphism classes, and by
Lemma~\ref{lem:23.5} $A'_\C$ has a model $A'$ over $k_0$.  The classes $u$, $u'$ are then Hodge classes
on $(A'\times B)_\C$ with $A'$ and $B$ over $k_0$, motivated and defined over $k_0$ (first consequence of
(AV1)); so $u$ is an isomorphism $h^1(A')\cong\Lambda$ in $\mathrm{Mot}(k_0)$.  An isomorphism
$h^1(A')\cong h^1(A''')$ in $\mathrm{Mot}(k_0)$ is an isomorphism of Hodge structures, so $A'$ and $A'''$
are isogenous over $\C$, hence over $k_0$.
\end{proof}

\begin{proposition}\label{prop:23.38}
Let $M$ be a motive over $F$, unramified at $v$, and $(A_0,u_0)$ a central avatar of $M$.  The following
are equivalent:
\begin{enumerate}[label=(\alph*)]
\item $A_0$ is inertially rigid at $v$ over $F$;
\item $A_0$ is $I_v(F)$-signature-invariant: $r_{A_0}(\sigma\circ\varphi)=r_{A_0}(\varphi)$ for all $\sigma\in
  I_v(F)$ and $\varphi\in\Sigma_{A_0}$;
\item $\varepsilon_{A_0}(\sigma\circ\varphi)=\varepsilon_{A_0}(\varphi)$ for all $\sigma\in I_v(F)$ and all
  $\varphi\in\Sigma_{A_0}$ of compact type.
\end{enumerate}
Moreover, for every central avatar $A_0$ of $M$: $\sigma\in I_v(F)$ carries $\varphi$ of compact type to
$\sigma\circ\varphi$ of compact type, and $r_{A_0}(\sigma\circ\varphi)=r_{A_0}(\varphi)$ for $\varphi$ of
noncompact type.  So the obstruction to inertial rigidity lies on the components of compact type.
\end{proposition}

\begin{proof}
Write $I:=I_v(F)$ and $D:=D_v(F)$.  $A_0$ has potentially good reduction at $v$ (Lemma~\ref{lem:23.8}
and (AV5)).  Make the reduction (R) of \S\ref{sec:23.9}; it replaces $F$ by the $v$-split
field $F^d$ and changes neither $I$, $D$, the hypothesis on $M$, nor the conditions (a), (b), (c).  Let
$R:=\Res_{F'/F}(A_0)$, so $R_{k_0}=\prod_{\tau\in\overline D}\tau A_0$, every class of $\overline D=
\Gal(F'/F)$ being represented by an element of $D$; $(R,U)$ is an $F$-rational central avatar of $M$
(Lemma~\ref{lem:23.21}).

(b)$\Rightarrow$(a).  \emph{Step 1: every conjugate $\tau A_0$, $\tau\in D$, is $I$-signature-invariant.}
Let $\varphi_1\in\Sigma_{\tau A_0}$ and $\sigma\in I$.  Write $\varphi_1=\tau\circ\varphi\circ\tau_E^{-1}$ with
$\varphi\in\Sigma_{A_0}$ (Lemma~\ref{lem:23.30}).  Then $\sigma\circ\varphi_1=\tau\circ(\sigma'\circ\varphi)
\circ\tau_E^{-1}$ with $\sigma':=\tau^{-1}\sigma\tau\in I$, since $I$ is normal in $D$; by
Lemma~\ref{lem:23.30} twice and (b), $r_{\tau A_0}(\sigma\circ\varphi_1)=r_{A_0}(\sigma'\circ\varphi)=
r_{A_0}(\varphi)=r_{\tau A_0}(\varphi_1)$.

\emph{Step 2: \textup{(HN)} holds for $R$.}  Write $E_\tau:=E_{\tau A_0}$.  The unseen torus $S_R$ lies in
$\prod_\tau S(\tau A_0,\tau u_0)\subset\prod_\tau\Res_{E_\tau/\Q}\Gm$ (Lemma~\ref{lem:23.21}(ii) and
Lemma~\ref{lem:23.1}(3)).  For $\varphi\in\Sigma_{\tau A_0}$ let $[\tau,\varphi]$ be the character
$(t_{\tau'})_{\tau'}\mapsto\varphi(t_\tau)$ of the product; $\Gamma_{\Q}$ acts by $\sigma'\cdot[\tau,\varphi]=
[\tau,\sigma'\circ\varphi]$, and restriction to the $\Q$-subtorus $S_R$ is $\Gamma_{\Q}$-equivariant.  An
element $t=(t_\tau)$ of $S_R(\Q)$ acts on $H_\varphi(\tau A_0)\subset H^1_{\dR}(R_{k_0}/k_0)=\bigoplus_\tau
H^1_{\dR}(\tau A_0/k_0)$ by $\varphi(t_\tau)=[\tau,\varphi](t)$, and $S_R(\Q)$ is Zariski-dense in $S_R$.
So, for $\psi\in X^*(S_R)$, $H_\psi$ is the sum of the $H_\varphi(\tau A_0)$ over the pairs $(\tau,\varphi)$
with $[\tau,\varphi]|_{S_R}=\psi$, and $m(\psi)=\sum r_{\tau A_0}(\varphi)$ over the same pairs.  For
$\sigma\in I$ the pairs with $[\tau,\varphi]|_{S_R}=\sigma\cdot\psi$ are the pairs $(\tau,\sigma\circ\varphi')$
with $[\tau,\varphi']|_{S_R}=\psi$.  So $m(\sigma\cdot\psi)=\sum r_{\tau A_0}(\sigma\circ\varphi')=m(\psi)$ by
Step~1.

\emph{Step 3.}  By Theorem~\ref{thm:23.24}(a), (HN) for $R$ implies that $A_0$ is inertially rigid.

(a)$\Rightarrow$(b).  Let $\sigma\in I$ and $f_\sigma\in\Hom^0(A_0,\sigma A_0)$ with $V_\ell(f_\sigma)=
\sigma_*$; $V_\ell(f_\sigma)$ is bijective, so $f_\sigma$ is a quasi-isogeny.  For $e\in\End^0(A_0)$,
$V_\ell(\sigma e)=\sigma_*V_\ell(e)\sigma_*^{-1}=V_\ell(f_\sigma ef_\sigma^{-1})$, so $\sigma e=f_\sigma
ef_\sigma^{-1}$.  The pull-back $f_\sigma^*\colon H^1_{\dR}(\sigma A_0/k_0)\to H^1_{\dR}(A_0/k_0)$ is a
$k_0$-linear isomorphism preserving $\mathrm{Fil}^1$, and $e^*f_\sigma^*=(f_\sigma e)^*=((\sigma e)\circ
f_\sigma)^*=f_\sigma^*(\sigma e)^*$.  So $f_\sigma^*$ maps $H_{\varphi_1}(\sigma A_0)$ onto
$H_{\varphi_1\circ\sigma_E}(A_0)$, and $r_{\sigma A_0}(\varphi_1)=r_{A_0}(\varphi_1\circ\sigma_E)$ for
$\varphi_1\in\Sigma_{\sigma A_0}$.  With $\varphi_1=\sigma\circ\varphi\circ\sigma_E^{-1}$ and
Lemma~\ref{lem:23.30}: $r_{A_0}(\sigma\circ\varphi)=r_{\sigma A_0}(\sigma\circ\varphi\circ\sigma_E^{-1})=
r_{A_0}(\varphi)$.

\emph{The ``moreover'' clause, and \textup{(b)}$\Leftrightarrow$\textup{(c)}.}  $A_0$ is the factor
$\tau=1$ of $R_{k_0}$; $V_1:=H^1_B(A_0)\subset V:=H^1_B(R_{k_0})$, and $G_R\to G_{A_0}$ is onto.  For
$\varphi\in\Sigma_{A_0}$, $V_{1,\varphi}$ is a multiple of an irreducible representation $P_\varphi$ of
$G_{A_0,k_0}$, which is irreducible for $G_{R,k_0}$; let $\hat\varphi\in\Sigma_R$ index the
$P_\varphi$-isotypic component of $V\otimes k_0$, so $V_{1,\varphi}\subset V_{\hat\varphi}$.  The Hodge
cocharacter $\mu_R$, whose image in $G_{A_0}$ is $\mu_{A_0}$, acts on $P_\varphi$ with weight $-1$ of
multiplicity $a$ and $0$ of multiplicity $b$; then $r_{A_0}(\varphi)=am_1$, $n_{A_0}(\varphi)=(a+b)m_1$,
$r_R(\hat\varphi)=am$, $n_R(\hat\varphi)=(a+b)m$, with $m_1$, $m$ the multiplicities of $P_\varphi$ in
$V_1\otimes k_0$ and $V\otimes k_0$.  So $\varphi$ and $\hat\varphi$ have the same type, and
$r_{A_0}(\varphi)n_R(\hat\varphi)=r_R(\hat\varphi)n_{A_0}(\varphi)$.  The map $\varphi\mapsto\hat\varphi$ is
$\Gamma_{\Q}$-equivariant, and $n_{A_0}(\sigma'\circ\varphi)=n_{A_0}(\varphi)$.  Apply
Lemma~\ref{lem:23.33} to the $F$-rational $R$, with $J_{M,\ell}$ taken over $F$ (that is, over the field
$F^d$ of (R)) and $\ell\ne p$; it contains $I$, because $M$ is unramified at $v$.  So for $\sigma\in I$,
$\sigma\circ\hat\varphi$ has the type of $\hat\varphi$, hence $\sigma\circ\varphi$ that of $\varphi$; and if
$\varphi$ is of noncompact type, $r_{A_0}(\sigma\circ\varphi)=r_R(\sigma\circ\hat\varphi)n_{A_0}(\sigma\circ
\varphi)/n_R(\sigma\circ\hat\varphi)=r_{A_0}(\varphi)$.  This is the ``moreover'' clause.  Given it, (b)
says exactly that $n_{A_0}\varepsilon_{A_0}$ is $I$-invariant on the $\varphi$ of compact type, and
$n_{A_0}(\sigma\circ\varphi)=n_{A_0}(\varphi)$; that is (c).
\end{proof}

\begin{theorem}\label{thm:23.39}
Let $M$ be a motive over $F$ and $Q\subset k_0$ an imaginary quadratic field.  Then $M$ has a central
avatar $(A_Q,u_Q)$ over $k_0$ such that, for every prime $\ell$, $A_Q$ is $(J_{M,\ell}\cap
\Gal(k_0/Q))$-signature-invariant: $r_{A_Q}(\sigma\circ\varphi)=r_{A_Q}(\varphi)$ for all $\varphi\in
\Sigma_{A_Q}$ and all $\sigma\in\Gal(k_0/FQ)$ acting trivially on $H_\ell(M)$.  Consequently, for every
prime $p$ unramified in $Q$, every place $v$ of $k_0$ over $p$, and every finite extension $F_\flat$ of $F$
in $k_0$ over which $M$ is unramified at $v$ ($F_\flat=F$ included), $A_Q$ is inertially rigid at $v$
over $F_\flat$.  With $Q_1=\Q(\sqrt{-3})$ and $Q_2=\Q(\sqrt{-1})$, every finite place is of this kind for
$A_{Q_1}$ or for $A_{Q_2}$.
\end{theorem}

\begin{proof}
Let $(R,U)$ be an $F$-rational central avatar of $M$ and $V:=H^1_B(R_{k_0})$.  If $M_{k_0}$ is a sum of
Tate twists and the avatar at hand is $0$, replace it by an elliptic curve with complex multiplication,
which is a central avatar (its Mumford--Tate group is a torus, and $\Q(-1)=\wedge^2h^1(E)$); for $M=0$
there is nothing to prove.  So $V\ne0$.  For a prime $\ell$ put $J_\ell:=J_{M,\ell}\cap\Gal(k_0/Q)$.  Only
the invariance statements below depend on $\ell$, and they are proved for every $\ell$.

\emph{Step 1 (the auxiliary CM field).}  Let $\mathsf L\subset k_0$ be a CM field, Galois over $\Q$,
containing $Q$ and $\varphi(E_R)$ for all $\varphi\in\Sigma_R$ (AV11).  Then $\Gamma_{\Q}$ acts on
$\Sigma_R$ through $\Gamma_{\mathsf L}$, and $c\circ\tau\circ\varphi=\tau\circ c\circ\varphi$.  Complex
conjugation on $V\otimes\C$ maps $V_\varphi\otimes\C$ onto $V_{c\circ\varphi}\otimes\C$ and $V^{1,0}$ onto
$V^{0,1}$, so
\[
  n_R(c\circ\varphi)=n_R(\varphi),\quad r_R(c\circ\varphi)=n_R(\varphi)-r_R(\varphi);\tag{E1}
\]
$c$ preserves the type, and $\varepsilon_R(c\circ\varphi)=1-\varepsilon_R(\varphi)$ on compact type.  Let
$C_{\mathsf L}:=C_{\mathfrak F}$ for $\mathfrak F$ the set of all CM types of $\mathsf L$, $T_{\mathsf
L}:=\MT(H^1_B(C_{\mathsf L}))$ and $\mu_{\mathsf L}$ its Hodge cocharacter.  By
Lemma~\ref{lem:23.35}(1) with $I_{\mathsf L}=1$, $\omega\mapsto g_\omega$ is an isomorphism
$X^*(T_{\mathsf L})\to\mathfrak X_{\mathsf L}$.  The eigenline $k_\omega$ of $\omega$ in a tensor
construction on $H^1_B(C_{\mathsf L})$ has Hodge type $(-\langle\omega,\mu_{\mathsf L}\rangle,\cdot)$.

\emph{Step 2 (the retyping function).}  For each $\Gamma_{\Q}$-orbit $O\subset\Sigma_R$ choose
$\varphi_O\in O$ and define $g_O\colon\Gamma_{\mathsf L}\to\Z$ by $g_O(\tau):=0$ if $\tau\circ\varphi_O$ is of
noncompact type, and $g_O(\tau):=\varepsilon_R(\tau\circ\varphi_O)-\varepsilon_Q(\tau)$ if it is of compact
type.  By (E1) and $\varepsilon_Q(c\tau)=1-\varepsilon_Q(\tau)$, $c\tau\circ\varphi_O$ has the type of
$\tau\circ\varphi_O$, and $g_O(\tau)+g_O(c\tau)=0$ in both cases.  So $g_O\in\mathfrak X_{\mathsf L}$, and
there is a unique $\omega_O\in X^*(T_{\mathsf L})$ with $g_{\omega_O}=g_O$.  Let $W_O$ be the
$\Q$-irreducible representation of $T_{\mathsf L}$ whose characters are the $\Gamma_{\Q}$-orbit of
$\omega_O$; it is a polarizable Hodge structure of weight $0$ in $\langle H^1_B(C_{\mathsf L})\rangle$, and
the line $k_{\tau\omega_O}\subset W_O\otimes k_0$ has type $(-g_O(\tau),g_O(\tau))$.

\emph{Step 3 (the retyped Hodge structure $V'$).}  Let $\mathfrak P_O:=\{(\tau\circ\varphi_O,\tau\cdot
\omega_O):\tau\in\Gamma_{\Q}\}\subset\Sigma_R\times X^*(T_{\mathsf L})$, a finite $\Gamma_{\Q}$-set, and for
$(\varphi,\omega)\in\mathfrak P_O$ let $X_{(\varphi,\omega)}:=V_\varphi\otimes_{k_0}k_\omega\subset(V\otimes
W_O)\otimes k_0$.  The sum $\bigoplus_{\mathfrak P_O}X_{(\varphi,\omega)}$ is direct and stable under
$\Gamma_{\Q}$, so it is $V'_O\otimes k_0$ for a unique $\Q$-subspace $V'_O\subset V\otimes W_O$.  Let
$\mathcal G:=\MT(V\oplus H^1_B(C_{\mathsf L}))\subset G_R\times T_{\mathsf L}$; each $X_{(\varphi,\omega)}$ is
$\mathcal G$-stable, so $V'_O$ is a sub-Hodge structure.  Put $V':=\bigoplus_OV'_O$ and $\mathfrak P:=
\bigsqcup_O\mathfrak P_O$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Hodge type.}  On $X_{(\tau\varphi_O,\tau\omega_O)}$ the types are those of $V_{\tau\varphi_O}$
  shifted by $(-g_O(\tau),g_O(\tau))$.  If $\tau\circ\varphi_O$ is of noncompact type, $g_O(\tau)=0$, and
  $\dim X^{1,0}=r_R(\tau\circ\varphi_O)$.  If it is of compact type with $\varepsilon_R=1$,
  $V_{\tau\varphi_O}$ is of type $(1,0)$ and $g_O(\tau)=1-\varepsilon_Q(\tau)$; if $\varepsilon_R=0$, it is of
  type $(0,1)$ and $g_O(\tau)=-\varepsilon_Q(\tau)$; in both cases the piece is of type $(\varepsilon_Q(\tau),
  1-\varepsilon_Q(\tau))$.  So $V'$ is of type $\{(1,0),(0,1)\}$, and for $(\varphi,\omega)=(\tau\varphi_O,
  \tau\omega_O)\in\mathfrak P$,
  \[
    \dim X_{(\varphi,\omega)}^{1,0}=r_R(\tau\circ\varphi_O)\ \text{(noncompact type)},\qquad
    =n_R(\tau\circ\varphi_O)\varepsilon_Q(\tau)\ \text{(compact type)}.\tag{E2}
  \]
\item \emph{Polarizable:} $V'$ is a sub-Hodge structure of $\bigoplus_OV\otimes W_O$.
\item \emph{The derived group.}  $\mathcal G^{\rm der}\subset G_R^{\rm der}\times1$ projects onto
  $G_R^{\rm der}$, so $\mathcal G^{\rm der}=G_R^{\rm der}\times1$.  It acts on $X_{(\varphi,\omega)}$ as on
  $V_\varphi$, and every $\varphi\in\Sigma_R$ occurs in $\mathfrak P$; $V$ is faithful for $G_R^{\rm der}$,
  so $\mathcal G^{\rm der}$ acts faithfully on $V'$.
\item \emph{The pieces are isotypic.}  $V_\varphi$ is a multiple of an irreducible representation
  $P_\varphi$ of $G_{R,k_0}$, which stays irreducible for $\mathcal G$, so $X_{(\varphi,\omega)}$ is a
  multiple of the irreducible representation $P_\varphi\otimes\omega$ of $\mathcal G_{k_0}$.
\item \emph{Invariance.}  Let $\ell$ be a prime and $\sigma\in J_\ell$.  For $(\varphi,\omega)=(\tau
  \varphi_O,\tau\omega_O)$, $\sigma(\varphi,\omega)=(\sigma\tau\varphi_O,\sigma\tau\omega_O)$.  By
  Lemma~\ref{lem:23.33}, $\sigma\tau\circ\varphi_O$ has the type of $\tau\circ\varphi_O$, with the same $n_R$,
  and the same $r_R$ in the noncompact case; and $\varepsilon_Q(\sigma\tau)=\varepsilon_Q(\tau)$, because
  $\sigma$ fixes $Q$.  By (E2), $\dim X_{\sigma(\varphi,\omega)}^{1,0}=\dim X_{(\varphi,\omega)}^{1,0}$.
\end{enumerate}

\emph{Step 4 (the abelian variety $A'$).}  By (a), (b) and Lemma~\ref{lem:23.37}, with $B:=R_{k_0}\times
C_{\mathsf L}$ and the object of $\langle h^1(B)\rangle$ with realization $V'$, cut out by a Hodge
projector, which is motivated and defined over $k_0$ (first consequence of (AV1)), there is an abelian
variety $A'$ over $k_0$ with $H^1_B(A')\cong V'$.  Its Mumford--Tate group $G_{A'}$ is the image of
$\mathcal G$ in $\GL(V')$.  By (d), (e) and Lemma~\ref{lem:23.36}, $A'$ is $J_\ell$-signature-invariant
for every $\ell$, and by (c), $G_{A'}^{\rm der}\cong G_R^{\rm der}$.

\emph{Step 5 (the CM complement).}  Let $M_B:=e_RT(V)\cong H_B(M)$, $G_2:=\MT(V'\oplus M_B)\subset
G_{A'}\times G_M$, a quotient of $\mathcal G$, and $\mu_2$ its Hodge cocharacter.
\begin{enumerate}[label=(\roman*)]
\item \emph{$\sigma\cdot\mu_{A'}^{\rm ab}=\mu_{A'}^{\rm ab}$ for $\sigma\in J_\ell$.}  For $\varphi'\in
  \Sigma_{A'}$ let $\theta_{\varphi'}:=\det(V'_{\varphi'})$, a character of $G_{A'}$ over $k_0$; then
  $\sigma'\cdot\theta_{\varphi'}=\theta_{\sigma'\circ\varphi'}$ and $\langle\theta_{\varphi'},\mu_{A'}\rangle=
  -r_{A'}(\varphi')$.  The $\theta_{\varphi'}$ span $X^*(G_{A'}^{\rm ab})\otimes\Q$: the torus
  $Z(G_{A'})^\circ$ acts on $V'_{\varphi'}$ by a character $\zeta_{\varphi'}$ (Lemma~\ref{lem:23.1}(3)), the
  $\zeta_{\varphi'}$ generate $X^*(Z(G_{A'})^\circ)$ because $V'$ is faithful, $\theta_{\varphi'}$ restricts
  to $n_{A'}(\varphi')\zeta_{\varphi'}$, and $X^*(G_{A'}^{\rm ab})\to X^*(Z(G_{A'})^\circ)$ is injective with
  finite cokernel.  For $\sigma\in J_\ell$, $\langle\theta_{\varphi'},\sigma\mu_{A'}\rangle=\langle
  \theta_{\sigma^{-1}\circ\varphi'},\mu_{A'}\rangle=-r_{A'}(\sigma^{-1}\circ\varphi')=-r_{A'}(\varphi')$, by
  Step~4.
\item \emph{$\sigma\cdot\mu_2^{\rm ab}=\mu_2^{\rm ab}$ for $\sigma\in J_\ell$.}  The map $G_2^{\rm ab}\to
  G_{A'}^{\rm ab}\times G_M^{\rm ab}$ has finite kernel: the identity component $H$ of $G_2\cap(G_{A'}^{\rm
  der}\times G_M^{\rm der})$ is a connected normal subgroup of $G_2$, so reductive, and its central torus
  is normal in $G_2$, hence central, with central images in $G_{A'}$ and $G_M$ lying in the derived
  groups, hence trivial; so $H$ is semisimple and $H\subset G_2^{\rm der}$.  So $X_*(G_2^{\rm ab})\to
  X_*(G_{A'}^{\rm ab})\oplus X_*(G_M^{\rm ab})$ is injective and $\Gamma_{\Q}$-equivariant, and it sends
  $\mu_2^{\rm ab}$ to $(\mu_{A'}^{\rm ab},\mu_M^{\rm ab})$; the first is fixed by (i), the second by
  Lemma~\ref{lem:23.34}.
\item \emph{The CM Hodge structure $\Xi$.}  Let $\Xi$ be a faithful $\Q$-representation of the torus
  $G_2^{\rm ab}$, a Hodge structure in $\langle V'\oplus M_B\rangle$.  It is a direct sum of polarizable
  pure Hodge structures, namely its weight pieces: it is an object of the category generated by
  $V'\oplus M_B$, a direct sum of polarizable pure Hodge structures; polarizable Hodge structures are closed under tensor constructions and
  sub-objects (as in the proof of Lemma~\ref{lem:23.37}), and a subquotient of a polarizable Hodge
  structure is isomorphic to a sub-object, the orthogonal complement for a polarization.  Its
  Mumford--Tate group is $T_\Xi=G_2^{\rm ab}$, and $\mu_\Xi=\mu_2^{\rm ab}$.  Let $\mathrm{Stab}:=
  \{\tau\in\Gal(k_0/Q):\tau\cdot\mu_\Xi=\mu_\Xi\}$; by (ii), $J_\ell\subset\mathrm{Stab}$ for every
  $\ell$.  $T_\Xi$ is split by a CM field (Lemma~\ref{lem:23.14}, applied to the pure summands of
  $\Xi$, whose Mumford--Tate groups are quotients of $T_\Xi$ that together separate its points); let
  $\mathsf L_2\subset k_0$ be a CM field, Galois over $\Q$, containing it and $Q$, and $I_{\mathsf L_2}$ the
  image of $\mathrm{Stab}$ in $\Gamma_{\mathsf L_2}$.  Since $\mathrm{Stab}$ fixes $Q$ and $c$ does not,
  $c\notin I_{\mathsf L_2}$.  Put $C_2:=C_{\mathfrak F(I_{\mathsf L_2})}$.  By Lemma~\ref{lem:23.35}(3),
  $\Xi\in\langle H^1_B(C_2)\rangle$ (every $\tau\in\Gamma_{\Q}$ with image in $I_{\mathsf L_2}$ fixes
  $\mu_\Xi$, which is defined over $\mathsf L_2$), and by Lemma~\ref{lem:23.35}(2), $C_2$ is
  $\mathrm{Stab}$-signature-invariant, hence $J_\ell$-signature-invariant for every $\ell$.
\item \emph{$M_B\in\langle V'\oplus\Xi\rangle$.}  $G_2^{\rm der}$ is the image of $\mathcal G^{\rm
  der}=G_R^{\rm der}\times1$, which maps isomorphically onto $G_{A'}^{\rm der}$ by Step~3(c).  So
  $\ker(G_2\to G_{A'})\cap G_2^{\rm der}=1$, and $G_2\to G_{A'}\times G_2^{\rm ab}$ is a closed immersion.
  By (AV4) and the weight-space remark in the proof of Lemma~\ref{lem:23.15}(b), every representation of
  $G_2$, in particular $M_B$, is a subquotient of a sum of tensor products of representations of $G_{A'}$,
  which lie in $\langle V'\rangle$, and of the torus $G_2^{\rm ab}$, which lie in $\langle\Xi\rangle$.
\end{enumerate}

\emph{Step 6 (the avatar $A_Q$).}  Put $A_Q:=A'\times C_2$.  By Step~5(iii), (iv), $H_B(M)\cong M_B$ lies
in $\langle V'\oplus H^1_B(C_2)\rangle=\langle H^1_B(A_Q)\rangle$ as a Hodge structure; the isomorphism of
$M_B$ with a direct summand of a tensor construction on $H^1_B(A_Q)$ is a Hodge class on a power of
$R_{k_0}\times A_Q$, motivated and defined over $k_0$ (first consequence of (AV1)), and with $U$ it gives
a motivated isomorphism $u_Q\colon M_{k_0}\cong(T_Q(h^1(A_Q)),e_Q)$ over $k_0$.  \emph{The kernel is
central.}  Let $\mathcal G^{\rm big}:=\MT(V\oplus H^1_B(C_{\mathsf L})\oplus H^1_B(C_2))\subset G_R\times
T_{\mathsf L}\times T_{C_2}$.  The kernel of $\mathcal G^{\rm big}\to G_M$ lies in $Z_R\times T_{\mathsf L}
\times T_{C_2}$, which is central.  $u_Q$ is a Hodge class in a tensor construction on $V\oplus
H^1_B(C_{\mathsf L})\oplus H^1_B(C_2)$, hence $\mathcal G^{\rm big}$-equivariant, so $G_{A_Q}$ is a quotient
of $\mathcal G^{\rm big}$ compatibly with the maps to $G_M$, and $\ker(G_{A_Q}\to G_M)$ is the image of
$\ker(\mathcal G^{\rm big}\to G_M)$; the image of a central subgroup under a surjection is central.
\emph{Signature.}  $A'$ and $C_2$ are $J_\ell$-signature-invariant for every $\ell$, so $A_Q$ is
(Lemma~\ref{lem:23.36}).

\emph{The consequence.}  Let $p$ be unramified in $Q$, $v$ a place of $k_0$ over $p$, and $M$ over
$F_\flat$ unramified at $v$: $I_v(F_\flat)\subset J_{M_{F_\flat},\ell}\subset J_{M,\ell}$ for one $\ell\ne
p$.  $Q/\Q$ is Galois and unramified at $p$, so every inertia group over $p$ in $\Gamma_{\Q}$ fixes $Q$;
so $I_v(F_\flat)\subset J_\ell$, $A_Q$ is $I_v(F_\flat)$-signature-invariant, and it is inertially rigid at
$v$ over $F_\flat$ by Proposition~\ref{prop:23.38}, (b)$\Rightarrow$(a).  Finally $\Q(\sqrt{-3})$ is
ramified only at $3$ and $\Q(\sqrt{-1})$ only at $2$.
\end{proof}

\begin{theorem}\label{thm:23.40}
Let $p$ be any prime, $F\subset k_0$ a number field, and $M$ a motive over $F$ (so $M_{k_0}$ is of
abelian type), unramified at $v$: $I_v(F)$ acts trivially on $H_\ell(M)$ for one prime $\ell\ne p$.  Then
$M$ has a central avatar that is inertially rigid at $v$ over $F$, and $e_{\rm av}(M,v)=1$.  In full:
there are a finite extension $F_1$ of $F$ with $F_{1,v}=F_v$, an abelian variety $A''$ over $F_1$ with
good reduction over $\cO_{F_v}$, and a finite $v$-unramified extension $F_2$ of $F_1$, such that
$A''_{k_0}$ is a central avatar of $M$ and the identification $M_{k_0}\cong(T''(h^1(A''_{k_0})),e'')$,
the Hodge tensors of $A''$ and $\End(A''_{k_0})$ are defined over $F_2$.  There is no hypothesis on $p$
($p=2$ included), on $G_M^{\rm ad}$, on the ramification of $F_v$ over $\Qp$, or on the presentation of
$M$; the field $F_1$ agrees with $F$ at $v$ and is in general larger than $F$.
\end{theorem}

\begin{proof}
Choose an imaginary quadratic field $Q\subset k_0$ in which $p$ is unramified: $Q=\Q(\sqrt{-3})$ if
$p\ne3$ and $Q=\Q(\sqrt{-1})$ if $p=3$.  This is the only place where $p$ enters, and $p=2$ is allowed.
Let $(A_Q,u_Q)$ be the central avatar of Theorem~\ref{thm:23.39}; by its consequence, $A_Q$ is
inertially rigid at $v$ over $F$.  Theorem~\ref{thm:23.26}, applied to $(A_0,u_0):=(A_Q,u_Q)$, gives
$F_1$, $A''$ and $F_2$ as stated, with $A''_{k_0}$ isogenous to a product of conjugates of $A_Q$
containing $A_Q$, a central avatar of $M$.  So $e_{\rm av}(M,v)=1$.
\end{proof}

\begin{remark}\label{rem:23.41}
Theorem~\ref{thm:23.40} is a statement about ramification.  Over $k_0=\Qbar$, where a finite extension
costs nothing, Theorem~\ref{thm:23.12}(2) already shows that a motive of abelian type that is
potentially unramified at $v$ has a central avatar with good reduction at $v$; Theorem~\ref{thm:23.40}
controls the field, for a motive over $F$ unramified at $v$: the avatar has good reduction over a field
that agrees with $F$ at $v$, and its identification with $M$ is defined over a $v$-unramified
extension.  For K3 surfaces, good reduction of the Kuga--Satake variety itself is due to Andr\'e, given a rational
level structure of level $3$ or $4$, to Liedtke and Matsumoto, over a finite unramified extension when
$p\ne2$ and $X$ has good reduction, and to Fu, Li, Takamatsu and Zou, under essentially good reduction; the crystalline criterion for
good reduction of the surface is due to Chiarellotto, Lazda and Liedtke (Remark~\ref{rem:23.28}).  The device of an auxiliary imaginary
quadratic field, with a type imposed over the compact factors only, is Deligne's
\cite[2.3.9--2.3.10]{Del79SV}; for the existence of central avatars see Remark~\ref{rem:23.7}.
Compared with these, Theorem~\ref{thm:23.40} gives a central avatar of the motive, rather than a
Kuga--Satake variety, with good reduction over a field that agrees with $F$ at $v$, for every motive of
abelian type.
\end{remark}

\begin{remark}\label{rem:23.42}
The avatar of Theorem~\ref{thm:23.4} is itself strict under the following hypotheses.  Let $B$ be
an abelian variety over $k_0$ and $M$ a motive over $F$, unramified at $v$, with $M_{k_0}\in\langle
h^1(B)\rangle$, and let $G$, $\mathcal N$ and $\overline{\mathcal N}$ be as in
\S\ref{sec:23.3}.  Suppose:
\begin{enumerate}[label=(C\arabic*)]
\item the torus $Z(\mathcal N^\circ)^\circ$, the part of the centre of $G$ that $M$ does not see, is
  split by a number field unramified at $p$;
\item $\overline{\mathcal N}_{\Qp}$ has a maximal $\Qp$-torus which splits over $\Qp^{\rm nr}$ (for
  instance, $\overline{\mathcal N}_{\Qp}$ quasi-split and split over $\Qp^{\rm nr}$
  \cite[\S1.10, p.~36]{Tits79}).
\end{enumerate}
Then the torus $T_c$ in Step~1 of the proof of Theorem~\ref{thm:23.4} can be chosen so that the
resulting central avatar $A$ has unseen torus split by a number field unramified at $p$, so that $A$ is
inertially rigid (Theorem~\ref{thm:23.24}(b)).  Theorem~\ref{thm:23.26} then builds the good avatar
from $A$ itself; that $e_{\rm av}(M,v)=1$ holds without \textup{(C1)} and \textup{(C2)} is
Theorem~\ref{thm:23.40}.  Conditions
\textup{(C1)} and \textup{(C2)} are conditions on the presentation through $B$, not on $G_M^{\rm ad}$.
\end{remark}

\begin{proof}[Proof of the assertion of Remark~\ref{rem:23.42}]
Step~1 of the proof of Theorem~\ref{thm:23.4} uses of $T_c$ only that it is a maximal
$\Q$-torus of $\overline{\mathcal N}$ with $\bar nT_0\bar n^{-1}=T_{c,\R}$ for some $\bar n\in
\overline{\mathcal N}(\R)^+$; the rest of that proof is unchanged for any such $T_c$.  Let $T_p\subset
\overline{\mathcal N}_{\Qp}$ be a maximal $\Qp$-torus split over $\Qp^{\rm nr}$ (C2).  Run the proof
of Lemma~\ref{lem:23.3}(2) at the two places $\infty$ and $p$ at once: choose regular elements
$X_\infty\in\Lie(T_0)(\R)$ and $X_p\in\Lie(T_p)(\Qp)$; the maps $(g,Y)\mapsto\Ad(g)Y$ from
$\overline{\mathcal N}(\R)\times\Lie(T_0)(\R)$ and from $\overline{\mathcal N}(\Qp)\times\Lie(T_p)
(\Qp)$ to the Lie algebra are submersions at $(1,X_\infty)$ and $(1,X_p)$, so by the real and the
$p$-adic implicit function theorems their images of neighbourhoods contain neighbourhoods of
$X_\infty$ and $X_p$; and $\Lie(\overline{\mathcal N})(\Q)$ is dense in $\Lie(\overline{\mathcal N})
(\R)\times\Lie(\overline{\mathcal N})(\Qp)$.  So there are a rational $X'$, an element $y$ close to $1$
in $\overline{\mathcal N}(\R)^+$, $y_p\in\overline{\mathcal N}(\Qp)$ and regular $Y\in\Lie(T_0)(\R)$,
$Y_p\in\Lie(T_p)(\Qp)$ with $X'=\Ad(y)Y=\Ad(y_p)Y_p$.  The identity component $T_c$ of the
centralizer of $X'$ is a maximal $\Q$-torus with $T_{c,\R}=yT_0y^{-1}$ and $T_{c,\Qp}=y_pT_py_p^{-1}$
(compare \cite[proof of Cor.~3.2]{PR09}).  Then the inertia group of $\Gal(\overline{\Q}_p/\Qp)$ acts
trivially on $X^*(T_c)$, so the splitting field $L_2$ of $T_c$, Galois over $\Q$, has a trivial inertia
group at one place over $p$, hence at all of them: $L_2$ is unramified at $p$.

Let $A$ be the resulting central avatar.  By Step~6 of the proof of Theorem~\ref{thm:23.4} the
image of $G_A^{\Q}=G'$ in $\overline{\mathcal N}$ lies in $T_c$, so $Z_A=G'\cap\mathcal N$ maps into
$T_c$, and its identity component $S_A$, being connected, lies in the identity component $\widetilde
T_c$ of the preimage of $T_c$ in $\mathcal N^\circ$.  Here $G=\mathcal N^\circ\cdot C_G(\mathcal
N^\circ)$: $\mathcal N^\circ=Z(\mathcal N^\circ)^\circ\cdot(\mathcal N^\circ)^{\rm der}$ with
$Z(\mathcal N^\circ)^\circ$ central in $G$ (the paragraph before facts (a), (b)), and the connected
normal subgroup $(\mathcal N^\circ)^{\rm der}$ of $G^{\rm der}$ is the product of the almost-simple
factors it contains and is centralized by the others \cite[17.22]{Mil18}, so $G=Z(G)^\circ\cdot
G^{\rm der}\subset\mathcal N^\circ\cdot C_G(\mathcal N^\circ)$.  Hence $Z(\mathcal N^\circ)\subset
Z(G)$, and
$\ker(\mathcal N^\circ\to\overline{\mathcal N})=Z(\mathcal N^\circ)$; and $\widetilde T_c=Z(\mathcal
N^\circ)^\circ\cdot(\widetilde T_c\cap(\mathcal N^\circ)^{\rm der})^\circ$, a maximal torus of
$\mathcal N^\circ$, with the second factor isogenous to $T_c$, since $(\mathcal N^\circ)^{\rm der}\to
\overline{\mathcal N}$ is onto with finite central kernel.  So $X^*(\widetilde T_c)\otimes\Q=
X^*(Z(\mathcal N^\circ)^\circ)\otimes\Q\oplus X^*(T_c)\otimes\Q$ as Galois modules, and by (C1)
$\widetilde T_c$ is split by $L_1L_2$, $L_1$ the field of (C1), which is unramified at $p$; so is its
subtorus $S_A$.  Theorem~\ref{thm:23.24}(b), third case, and Theorem~\ref{thm:23.26}.
\end{proof}

For a CM motive Theorem~\ref{thm:23.40} can be made explicit: the avatar can be taken to be a product of
CM abelian varieties with inertia-invariant CM types.  This is the following proposition, the case of a
commutative $G_M$, with a direct proof.

\begin{proposition}\label{prop:23.43}
Let $M$ be a motive over $F$ with $G_M$ commutative, unramified at $v$.  Then $e_{\rm av}(M,v)=1$, for
every prime $p$.
\end{proposition}
The proof gives the avatar explicitly: a product of abelian varieties with complex multiplication by
a CM field $\mathsf L$ splitting $G_M$, whose CM types are invariant under the image of $I_v(F)$ in
$\Gal(\mathsf L/\Q)$, or an elliptic curve with complex multiplication by an imaginary quadratic field
in which $p$ is unramified; this avatar is inertially rigid.

\begin{proof}
$T:=G_M^{\Q}$ is a torus, generated by the $\Gal(k_0/\Q)$-conjugates of its Hodge cocharacter $\mu$
(as in the proof of Lemma~\ref{lem:23.14}).  Let $\mathsf L$ be its splitting field, Galois over $\Q$;
by the proof of Lemma~\ref{lem:23.14}, complex conjugation $c$ is central in $\Gamma_{\mathsf L}:=
\Gal(\mathsf L/\Q)$, and $\mathsf L$ is a CM field or $\Q$.  Let $I_{\mathsf L}\subset\Gamma_{\mathsf L}$
be the image of $I_v(F)$.  For $\chi\in X^*(T)$ put $f_\chi(\tau):=\langle\chi,\tau\mu\rangle$,
$\tau\in\Gamma_{\mathsf L}$; $\chi\mapsto f_\chi$ is injective, and $f_\chi(\tau)+f_\chi(\tau c)=
\pm\langle\chi,\mathrm{wt}\rangle$ does not depend on $\tau$ (the proof of Lemma~\ref{lem:23.14}).

\emph{Step 1: $\sigma\mu=\mu$ for $\sigma\in I_{\mathsf L}$.}  The elements of the commutative group
$G_M(\Q)$ are Hodge endomorphisms of $H_B(M)$, hence motivated (first consequence of (AV1)), so
$G_M(\Q)\subset\End(M_{k_0})^\times$.  $I_v(F)$ fixes $\End(M_{k_0})$ pointwise, the $\ell$-adic
realization being injective and $\rho_M(\sigma)=1$.  $H_{\dR}(M/F)\otimes_Fk_0$ carries the
$\sigma$-semilinear action, which preserves the Hodge filtration; so, as in the proof of
Lemma~\ref{lem:23.23}(1) with $\alpha=\mathrm{id}$, $\sigma$ carries the $\chi$-eigenspace onto the
$(\sigma\cdot\chi)$-eigenspace with the same Hodge type, for every character $\chi$ of $G_M$.  On the
$\chi$-eigenspace, which has a single Hodge type $(p,q)$, $\mu$ acts through $\langle\chi,\mu\rangle=-p$.
So $\langle\sigma\cdot\chi,\mu\rangle=\langle\chi,\mu\rangle$ for the $\chi$ occurring in $H_B(M)$,
which span $X^*(T)\otimes\Q$; hence $\sigma^{-1}\mu=\mu$, that is, $\sigma\mu=\mu$.  So $f_\chi(\tau\sigma)=f_\chi(\tau)$: every $f_\chi$ is
right-$I_{\mathsf L}$-invariant.

\emph{Step 2: the case $\mathsf L=\Q$ or $c\in I_{\mathsf L}$.}  Then $f_\chi(\tau)=f_\chi(\tau c)$, so
$f_\chi$ is constant for every $\chi$, and $\tau\mu=\mu$ for all $\tau$: $\mu$ is defined over $\Q$,
and $H_B(M)$ is a sum of Hodge structures $\Q(-n)$.  Take an imaginary quadratic field $Q$ in which
$p$ is unramified and an elliptic curve $E$ over $k_0$ with complex multiplication by $Q$.  Then
$M_{k_0}\in\langle h^1(E)\rangle$, since $\Q(-1)=\wedge^2H^1(E)$ (first consequence of (AV1)); the
kernel of $G_E\to G_M$ lies in a torus, so $E$ is a central avatar, and its unseen torus lies in
$\Res_{Q/\Q}\Gm$, split by $Q$.  Theorem~\ref{thm:23.24}(b), third case, and
Theorem~\ref{thm:23.26}.

\emph{Step 3: $\mathsf L$ a CM field and $c\notin I_{\mathsf L}$; invariant CM types.}  Let
$\mathcal T$ be the set of CM types $\Phi\subset\Gamma_{\mathsf L}$ with $I_{\mathsf L}\Phi=\Phi$.  It
is not empty: $c$ acts on $I_{\mathsf L}\backslash\Gamma_{\mathsf L}$ without fixed points
($I_{\mathsf L}\tau c=I_{\mathsf L}\tau$ would give $c\in I_{\mathsf L}$, $c$ being central), so one can
choose one coset from each pair.  For $\Phi\in\mathcal T$ let $C_\Phi$ be the complex abelian variety
$\C^\Phi/\Phi(\cO_{\mathsf L})$, defined over $k_0$ by the last paragraph of the proof of
Lemma~\ref{lem:23.14}; let $C:=\prod_{\Phi\in\mathcal T}C_\Phi$ and $S:=\MT(H^1(C))\subset\prod_\Phi
\Res_{\mathsf L/\Q}\Gm$, with Hodge cocharacter $(\mu_\Phi)_\Phi$ and $\tau\mu_\Phi=\mu_{\tau\Phi}$
\cite[Lemma~4.4(a)]{Mil98}.  The character $(\Phi,\rho)$, $\rho\in\Gamma_{\mathsf L}$, of $S$ has
$f_{(\Phi,\rho)}(\tau)=\langle[\rho],\mu_{\tau\Phi}\rangle$, equal to $1$ if $\rho\in\tau\Phi$ and to $0$
otherwise: it is the indicator function of $\rho\Phi^{-1}$ (in the other conventions for $H^{1,0}$ and
for the sign of $\mu$, of its complement, or its negative).  Now $\rho\Phi^{-1}$ is a CM type, $c$
being central, and it is right-$I_{\mathsf L}$-invariant because $\Phi$ is left-invariant; and every
right-$I_{\mathsf L}$-invariant CM type $\Psi$ arises, as $(\Psi^{-1})^{-1}$ with $\Psi^{-1}\in\mathcal
T$.  So the functions $f$ of the characters of $S$ are the indicator functions of all
right-$I_{\mathsf L}$-invariant CM types (and their complements, which are again such).

\emph{Step 4: generation.}  Let $\mathfrak X^I$ be the group of right-$I_{\mathsf L}$-invariant
functions $f\colon\Gamma_{\mathsf L}\to\Z$ with $f(\tau)+f(\tau c)$ constant.  These are functions on
$\Gamma_{\mathsf L}/I_{\mathsf L}$, on which $c$ acts freely.  The formula of the proof of
Lemma~\ref{lem:23.14}, on the set $\Gamma_{\mathsf L}/I_{\mathsf L}$, shows that $\mathfrak X^I$ is
generated by the indicator functions of right-$I_{\mathsf L}$-invariant CM types: for a set $\Psi_0$ of
representatives of the pairs, $f=\sum_{x\in\Psi_0}f(x)(\delta_x-\delta_{xc})+n_f1_{\Psi_0c}$, with
$n_f=f(x)+f(xc)$, and $\delta_x-\delta_{xc}$ is the difference of two such indicator functions.  So
$\chi\mapsto f_\chi$ maps $X^*(S)$ onto $\mathfrak X^I$.  Let $T'':=\MT(H_B(M)\oplus H^1(C))\subset
T\times S$.  On $X^*(T'')$ the map $\chi\mapsto f_\chi$ is injective; $X^*(T'')$ is generated by the
restrictions of $X^*(T)$ and $X^*(S)$; the first lands in $\mathfrak X^I$ by Step~1, and the second
fills $\mathfrak X^I$.  So $X^*(S)\to X^*(T'')$ is onto, and the projection $T''\to S$ is a closed
immersion; it is onto, being a projection of Mumford--Tate groups, so it is an isomorphism.  Then
$H_B(M)$, a representation of $T''=S$, is an object of $\langle H^1(C)\rangle$ by (AV4), exactly as in
Lemma~\ref{lem:23.14}.  Hence $M_{k_0}\in\langle h^1(C)\rangle$ (first consequence of (AV1)), with
kernel inside the torus $G_C$: $C$, with this identification, is a central avatar of $M$.

\emph{Step 5: $C$ is inertially rigid.}  $C$ has potentially good reduction at $v$, by
Lemma~\ref{lem:23.8}, $C$ being a central avatar of the unramified $M$.  Make (R) for $C$, and let
$R=\Res_{F'/F^d}(C)$, $R_{k_0}=\prod_{\tau\in\overline D}\prod_\Phi\tau C_\Phi$.  The conjugate
$\tau C_\Phi$, with the transported action of $\mathsf L$, has CM type $\tau\Phi$, and $I_{\mathsf L}
\tau\Phi=\tau(\tau^{-1}I_{\mathsf L}\tau)\Phi=\tau\Phi$ for $\tau$ in the image of $D_v(F)$, which
normalizes $I_{\mathsf L}$.  So $R_{k_0}=\prod_jC_j$ with each $C_j$ of CM by $\mathsf L$ and of type
$\Phi_j\in\mathcal T$.  $H^1_{\dR}(R_{k_0}/k_0)$ is the sum of the lines $\ell_{j,\rho}$,
$\rho\in\Gamma_{\mathsf L}$, on which $\prod_j\mathsf L^\times$ acts through the character $(j,\rho)$,
and $\mathrm{Fil}^1$ is the sum of the lines with $\rho\in\Phi_j$ (or with $\rho\in\Phi_jc$, in the
other convention; also invariant).  $G_R\subset\prod_j\Res_{\mathsf L/\Q}\Gm$, so for $\psi\in
X^*(S_R)$, $m(\psi)=\#\{(j,\rho):\rho\in\Phi_j,\ (j,\rho)|_{S_R}=\psi\}$.  Restriction of characters to
the $\Q$-subtorus $S_R$ is Galois-equivariant, and $\sigma\cdot(j,\rho)=(j,\sigma\rho)$.  For $\sigma\in
I_v(F)$, $(j,\rho)\mapsto(j,\sigma\rho)$ maps the pairs counted by $m(\psi)$ bijectively onto those
counted by $m(\sigma\cdot\psi)$, because $\sigma\Phi_j=\Phi_j$.  So (HN) holds, $C$ is inertially rigid
(Theorem~\ref{thm:23.24}(a)), and $e_{\rm av}(M,v)=1$ (Theorem~\ref{thm:23.26}).
\end{proof}

\begin{corollary}\label{cor:23.44}
Let $M$ be a motive over $F$ and $\ell\ne p$ a prime, and take the minimum over the empty set in the
definition of $e_{\rm av}(M,v)$ to be $\infty$.
\begin{enumerate}[label=(\arabic*)]
\item If $I_v(F)$ acts on $H_\ell(M)$ through an infinite group, no central avatar of $M$ has good
  reduction at $v$ over any number field, and $e_{\rm av}(M,v)=\infty$.
\item Otherwise $e_{\rm av}(M,v)=|\rho_{M,\ell}(I_v(F))|$, the order of the image of inertia; in particular
  this order does not depend on $\ell\ne p$.
\end{enumerate}
So the least ramification index over $F_v$ of a field over which some central avatar of $M$, with its
identification with $M$, is defined and has good reduction at $v$ is the order of the inertia image;
it is $1$ exactly when $M$ is unramified at $v$.
\end{corollary}
For an abelian variety this is the theorem of Serre and Tate \cite[Thm.~1, Thm.~2(i), Cor.~3]{ST68}.

\begin{proof}
(1) By Theorem~\ref{thm:23.12}(2), an avatar with good reduction at $v$ would make $H_\ell(M)$
potentially unramified at $v$.  (2) Let $\mathfrak e:=|\rho_{M,\ell}(I_v(F))|$.  \emph{Lower bound.}  Let
$(A,u)$ be a central avatar defined over $F_2\supset F$ with $A$ of good reduction at $v$.  $I_v(F_2)$
acts trivially on $H^1_\ell(A)$ (AV5), and $u$ is Galois-equivariant over $F_2$, so $I_v(F_2)\subset
\ker(\rho_{M,\ell}|_{I_v(F)})$; and $[I_v(F):I_v(F_2)]=e(F_{2,v}/F_v)$.  So $e(F_{2,v}/F_v)\ge\mathfrak e$.
\emph{Upper bound.}  $\mathfrak j:=\ker(\rho_{M,\ell}|_{I_v(F)})$ is open in $I_v(F)$ and normal in
$D_v(F)$.  Its fixed field in $\overline{F_v}$ is a finite extension of $F_v^{\rm nr}$ of degree
$\mathfrak e$, so it is $L\cdot F_v^{\rm nr}$ for a finite extension $L$ of $F_v$ with inertia group
$\mathfrak j$ and $e(L/F_v)=\mathfrak e$.  By Krasner's lemma, approximating a generator of $L$ over $F_v$
by a root of a polynomial with coefficients in $F$ \cite[Prop.~7.61 and the proof of
Cor.~7.62]{Mil20ANT}, there is a number field $F_3$ with $F\subset F_3\subset k_0$ and $F_{3,v}=L$.  $M$
over $F_3$ is unramified at $v$, and Theorem~\ref{thm:23.40} gives a central avatar defined, with its
identification, over a field $F_2\supset F_3$ with $F_{2,v}/F_{3,v}$ unramified and with good reduction at
$v$.  So $e_{\rm av}(M,v)\le e(F_{2,v}/F_v)=\mathfrak e$.  The order is finite for one $\ell\ne p$ if and only
if for every $\ell'\ne p$ (Theorem~\ref{thm:23.12}(2)), and $e_{\rm av}(M,v)$ does not mention $\ell$; so
the order does not depend on $\ell$.
\end{proof}

\begin{theorem}\label{thm:23.45}
Let $M$ be a motive over $F$, unramified at $v$, with an inertially rigid central avatar (for example
in the cases of Theorem~\ref{thm:23.24}(b), Corollary~\ref{cor:23.27},
Remark~\ref{rem:23.42} and Proposition~\ref{prop:23.43}; by Theorem~\ref{thm:23.40} every motive
of abelian type unramified at $v$ has one), and let $A''$, $F_1$ and $F_2$ be as in
Theorem~\ref{thm:23.26}, with $G_M$, $H_M$, $x_M$, $\Phi_M$ and $\mathfrak S(M)$ computed with $A''$.
\begin{enumerate}[label=(\arabic*)]
\item Assume (A1)--(A4) for $A''$ over the rings of integers of finite unramified extensions of
  $F_v$.  Then the conclusions (2) and (3) of Theorem~\ref{thm:23.9} hold for $M$, with
  (A1)--(A4) invoked only there.
\item The conclusion (4) of Theorem~\ref{thm:23.9} holds in the same form provided $X$ has good
  reduction over a finite unramified extension of $F_v$.  If $X$ has good reduction only over a ramified
  extension, (4) holds as in Theorem~\ref{thm:23.9}, with the common base of $X$ and the
  avatar ramified.
\item The independence of the marking in (3) of Theorem~\ref{thm:23.9} holds in the same form
  among central avatars with good reduction over finite unramified extensions of $F_v$ (for example
  those of Theorem~\ref{thm:23.26}); against an arbitrary avatar it holds as in
  Theorem~\ref{thm:23.9}, with (A1) and (A4) over a possibly ramified common base.
\end{enumerate}
If $F_v$ is unramified over $\Qp$, then (A1)--(A4) are used only over absolutely unramified bases.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:23.26} gives $A''$ over $F_1$ with good reduction over $\cO_{F_v}$, and $M_{k_0}\in
\langle h^1(A''_{k_0})\rangle$ with the identification over $F_2$, $v$-unramified over $F$.  So $A''$ is
an abelian model of $M$, and \cite[Thm.~2.18]{K3split} applies to $A''$ and $M$, as in the proof of
Theorem~\ref{thm:23.9}.  There (A1)--(A4) are invoked for $A''$ over the base over which $A''$
has good reduction, enlarged $v$-unramifiedly until the Hodge tensors are defined and specialize
\cite[Lemma~3.3]{K3split}; that base is a finite unramified extension of $F_v$.  This is (1).  For
(2), if $X$ has good reduction over a finite unramified extension of $F_v$, the common base of $X$ and
$A''$ is the compositum of two finite unramified extensions of $F_v$, hence unramified, and the
comparisons over it are the base changes of those over each \cite[Lemma~3.4]{K3split}.  For (3), the
independence of the marking \cite[Lemma~2.17(iii)]{K3split} uses (A1) and (A4) for a product of two
avatars over a common good-reduction base; for two avatars with good reduction over finite
unramified extensions of $F_v$ this base is again unramified over $F_v$.
\end{proof}

\begin{corollary}\label{cor:23.46}
Let $M$ be a motive over $F$, unramified at $v$.  Then $M$ has an inertially rigid central avatar
(Theorem~\ref{thm:23.40}), and Theorem~\ref{thm:23.45} applies to $M$: in particular, for every $M$
of abelian type unramified at $v$, the conclusions (2) and (3) of Theorem~\ref{thm:23.9} hold with
(A1)--(A4) assumed and invoked only over the rings of integers of finite unramified extensions of $F_v$;
(4) holds in that form when $X$ has good reduction over a finite unramified extension of $F_v$; and the
independence of the marking holds in that form among central avatars with good reduction over finite
unramified extensions of $F_v$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:23.40} gives an inertially rigid central avatar, and Theorem~\ref{thm:23.45}
applies.
\end{proof}

\begin{corollary}\label{cor:23.47}
Let $M$ be a motive over $F$, unramified at $v$ (for one prime $\ell\ne p$).  Then:
\begin{enumerate}[label=(\alph*)]
\item $I_v(F)$ acts trivially on $H_{\ell'}(M)$ for every prime $\ell'\ne p$;
\item $H_p(M)$ is crystalline as a representation of $\Gal(\overline{\Q}_p/F_v)$.
\end{enumerate}
\end{corollary}
For abelian varieties (a) is \cite[Thm.~1]{ST68}; for K3 surfaces under hypothesis $(\star)$ of Remark~\ref{rem:23.28} it is due to Liedtke
and Matsumoto \cite[Thm.~1.3]{LM18} (see \cite[Rem.~1.2]{CLL19}), and (b) to Chiarellotto, Lazda and
Liedtke \cite[Thm.~1.1]{CLL19}.

\begin{proof}
Let $A''$, $F_1$, $F_2$ and the identification $u''$ be as in Theorem~\ref{thm:23.40}.  (a) $I_v(F_2)=
I_v(F)$, $F_2$ being $v$-unramified over $F$.  It acts trivially on $H^1_{\ell'}(A'')$ for every $\ell'\ne
p$, because $A''$ has good reduction at $v$ (AV5), and on $\Q_{\ell'}(1)$; and $u''$ is defined over
$F_2$, so $H_{\ell'}(M)$ is, equivariantly for $\Gal(k_0/F_2)$, a direct summand of a tensor construction
on these.  (b) In the same way $H_p(M)$, restricted to $\Gal(\overline{\Q}_p/F_{2,v})$, is a direct
summand of a tensor construction on $H^1_p(A'')$ and $\Qp(1)$, which are crystalline
\cite[Thm.~1.1(i)]{BMS18}; so it is crystalline over $F_{2,v}$.  $F_{2,v}/F_v$ is unramified, and a
$p$-adic representation of the Galois group of a $p$-adic field is crystalline if and only if its
restriction to the inertia group is \cite[Prop.~9.3.1]{BC09}, and $F_{2,v}$ and $F_v$ have the same
inertia group; so $H_p(M)$ is crystalline over $F_v$.
\end{proof}

\begin{proposition}\label{prop:23.48}
Let $(R,U)$ be an $F$-rational central avatar of $M$, $\ell$ a prime, $\sigma\in J_{M,\ell}$, $\kappa:=
\rho_R(\sigma)$, $c_\sigma:=\kappa(\cdot)\kappa^{-1}$ and $d$ as in Lemma~\ref{lem:23.31}, and
$\delta_\sigma:=d\circ\mu_R\in X_*(S_R)$, $S_R$ the unseen torus of $R$.  Let $q_*\colon X_*(S_R)\to
X_*(G_R^{\rm ab})$ be the map induced by $S_R\subset G_R\to G_R^{\rm ab}$; it is injective.  Then:
\begin{enumerate}[label=(\arabic*)]
\item $c_\sigma$ induces a $\Q$-automorphism $c_\sigma^{\rm ab}$ of $G_R^{\rm ab}$ with $c_\sigma^{\rm
  ab}(\mu_R^{\rm ab})=\sigma^{-1}\cdot\mu_R^{\rm ab}$;
\item $q_*(\delta_\sigma)=(\sigma^{-1}-1)\cdot\mu_R^{\rm ab}$; so $\delta_\sigma=0$ if and only if $\sigma$
  fixes $\mu_R^{\rm ab}$;
\item for $F$-rational central avatars $(R_1,U_1)$, $(R_2,U_2)$ of $M$, the product is one,
  $S_{R_1\times R_2}\subset S_{R_1}\times S_{R_2}$, and $\delta_\sigma(R_1\times R_2)=(\delta_\sigma(R_1),
  \delta_\sigma(R_2))$.  For an abelian variety $C$ of CM type over $F$, $R\times C$ is again an
  $F$-rational central avatar of $M$, and the projection $S_{R\times C}\to S_R$ carries $\delta_\sigma(R
  \times C)$ to $\delta_\sigma(R)$; so if $M$ is unramified at $v$ and $(R\times C)_{k_0}$ is inertially
  rigid at $v$ over $F$, then so is $R_{k_0}$.
\end{enumerate}
\end{proposition}

\begin{proof}
$c_\sigma$ and $d$ are defined over $\Q$ (Lemma~\ref{lem:23.31}).  $c_\sigma$ preserves $G_R^{\rm der}$,
so it induces a $\Q$-automorphism $c_\sigma^{\rm ab}$ of $G_R^{\rm ab}$, and it commutes with the
$\Gamma_{\Q}$-action on characters and cocharacters.

(1) Let $\theta$ be a character of $G_R$ over $k_0$.  $V:=H^1_B(R_{k_0})$ is faithful, so there is a
tensor construction $\mathcal T$ with $\mathcal T(V)\otimes k_0$ containing a $\theta$-eigenvector
\cite[Prop.~3.1(a)]{Del82}.  Let $D_{\mathcal T}:=\End_{G_R}(\mathcal T(V))$, the algebra of Hodge classes in
$\End(\mathcal T(V))$, $E_{\mathcal T}$ its centre, and $\mathcal T(V)\otimes k_0=\bigoplus_{\varphi\in
\Hom(E_{\mathcal T},k_0)}\mathcal T_\varphi$ the isotypic decomposition; write $\varphi_\theta$ for the index of
the component containing the $\theta$-eigenvectors.  For $f\in D_{\mathcal T}$ the conjugate $\sigma f\in
D_{\mathcal T}$ has $(\sigma f)_\ell=\mathcal T(\kappa)f_\ell\mathcal T(\kappa)^{-1}$ and $(\sigma f)_{\dR}=sf_{\dR}
s^{-1}$; $\alpha:=\sigma|_{E_{\mathcal T}}$ is a ring automorphism.  As in (X2), $\mathcal T(\kappa)$ maps
$\mathcal T_\varphi\otimes\overline\Q_\ell$ onto $\mathcal T_{\varphi\circ\alpha^{-1}}\otimes\overline\Q_\ell$, and
$\mathcal T(\kappa)\circ g=c_\sigma(g)\circ\mathcal T(\kappa)$ for $g\in G_R$; so $\varphi_{\theta\circ
c_\sigma^{-1}}=\varphi_\theta\circ\alpha^{-1}$.  Also $\sigma'(\mathcal T_\varphi)=\mathcal T_{\sigma'\circ\varphi}$
for $\sigma'\in\Gamma_{\Q}$, and $\sigma'$ carries the $\theta$-eigenspace to the
$(\sigma'\cdot\theta)$-eigenspace, so $\varphi_{\sigma'\cdot\theta}=\sigma'\circ\varphi_\theta$.  And $s$ maps
the $\varphi$-eigenspace of $E_{\mathcal T}$ in $\mathcal T(H^1_{\dR}(R/F))\otimes_Fk_0$ onto the
$(\sigma\circ\varphi\circ\alpha^{-1})$-eigenspace, as in Lemma~\ref{lem:23.30}, preserving the Hodge
filtration; on a character-isotypic component there is one Hodge type, given by
$\langle\theta,\mu_R\rangle$ (AV10).  So $\langle\theta,\mu_R\rangle=\langle\theta_1,\mu_R\rangle$, where
$\theta_1$ is the character with $\varphi_{\theta_1}=\sigma\circ\varphi_\theta\circ\alpha^{-1}$, that is,
$\theta_1=\sigma\cdot(\theta\circ c_\sigma^{-1})=(\sigma\cdot\theta)\circ c_\sigma^{-1}$.  Hence
$\langle\theta,\mu_R\rangle=\langle\theta,\sigma^{-1}\cdot((c_\sigma^{\rm ab})^{-1}\mu_R^{\rm ab})\rangle$ for
every $\theta\in X^*(G_R^{\rm ab})$, and $c_\sigma^{\rm ab}(\mu_R^{\rm ab})=\sigma^{-1}\cdot\mu_R^{\rm ab}$.

(2) $d(g)=c_\sigma(g)g^{-1}$, so the image of $\delta_\sigma=d\circ\mu_R$ in $X_*(G_R^{\rm ab})$ is
$c_\sigma^{\rm ab}(\mu_R^{\rm ab})-\mu_R^{\rm ab}=(\sigma^{-1}-1)\mu_R^{\rm ab}$.  $S_R\cap G_R^{\rm der}$ is
finite, so $q_*$ is injective.

(3) For two $F$-rational central avatars, $U_1$ and $U_2$ make $R_1\times R_2$ one
(Lemma~\ref{lem:23.21}(ii), Lemma~\ref{lem:23.15}(a)); $G_{R_1\times R_2}\subset G_{R_1}\times
G_{R_2}$, $\kappa=(\kappa_1,\kappa_2)$, so $d=(d_1,d_2)$ restricted and $\mu=(\mu_1,\mu_2)$, which gives the
formula.  For $C$ of CM type over $F$: the map $G_{R\times C}\to G_M$ factors through the projection
$\mathrm{pr}\colon G_{R\times C}\to G_R$, and its kernel lies in $Z_R\times T_C$, which is central; so $R\times
C$ with $U$ is an $F$-rational central avatar.  The projection carries $\kappa_{R\times C}=(\kappa_R,\kappa_C)$
to $\kappa_R$, hence $d_{R\times C}$ to $d_R$, $\mu_{R\times C}$ to $\mu_R$, and $Z_{R\times C}$ into $Z_R$, so
$S_{R\times C}$ into $S_R$; therefore $\mathrm{pr}_*(\delta_\sigma(R\times C))=\delta_\sigma(R)$.  Now let $M$
be unramified at $v$, $Y:=R\times C$ inertially rigid at $v$ over $F$, and $\sigma\in I_v(F)$.  $Y$ is
defined over $F$, so $\sigma Y_{k_0}=Y_{k_0}$ and $\sigma_*=\rho_Y(\sigma)=V_\ell(f_\sigma)$ with $f_\sigma\in
\End^0(Y_{k_0})$; so $\rho_Y(\sigma)$ commutes with $G_Y$ (Lemma~\ref{lem:23.1}(2)), $d_Y$ is trivial and
$\delta_\sigma(Y)=0$; hence $\delta_\sigma(R)=0$.  Then the kernel of the $\Q$-homomorphism $d_R$ is a
$\Q$-subgroup of $G_R^{\Q}$ whose complex points contain $\mu_R(\C^\times)$, hence is $G_R^{\Q}$
(Lemma~\ref{lem:23.1}(1)), and $\rho_R(\sigma)$ centralizes $G_R$.  $R$ has potentially good reduction
at $v$ (Lemma~\ref{lem:23.8}), and the argument of the Claim, ($\Leftarrow$), in the proof of
Theorem~\ref{thm:23.24}, applied to $R$, gives $b_\sigma\in\End^0(R_{k_0})^\times$ with
$V_\ell(b_\sigma)=\rho_R(\sigma)=\sigma_*$.  So $R_{k_0}$ is inertially rigid at $v$ over $F$.
\end{proof}

\begin{remark}\label{rem:23.49}
The results of \S\S\ref{sec:23.9}--\ref{sec:23.10} strengthen earlier statements of this
section as follows.  Theorems~\ref{thm:23.26} and~\ref{thm:23.45} replace, for a motive unramified
at $v$ with an inertially rigid central avatar, the possibly ramified extension $K'$ of
Theorem~\ref{thm:23.9} by $F_v$ itself for the avatar $A''$, and by a finite unramified extension
for its identification with $M$ and for the hypotheses (A1)--(A4) (for the geometric form,
Theorem~\ref{thm:23.45}(2), when $X$ has good reduction over a finite unramified extension of
$F_v$); in the same setting, Theorem~\ref{thm:23.26} gives condition (ii) of
Theorem~\ref{thm:23.12}(2) with good reduction over a $v$-split field.  By Theorem~\ref{thm:23.40},
every motive of abelian type unramified at $v$ is in this setting (Corollary~\ref{cor:23.46}), and
Corollary~\ref{cor:23.47} strengthens Theorem~\ref{thm:23.9}(1) for it: $H_{\ell'}(M)$ is
unramified for every $\ell'\ne p$, and $H_p(M)$ is crystalline over $F_v$.  Remark~\ref{rem:23.42} gives
the strict form starting from the avatar of Theorem~\ref{thm:23.4}, with $T_c$ suitably chosen,
under (C1) and (C2): that avatar is inertially rigid, and the good avatar is the $A''$ that
Theorem~\ref{thm:23.26} builds from it; Proposition~\ref{prop:23.43} gives it for every CM motive
unramified at $v$, through an avatar of the kind Lemma~\ref{lem:23.14} provides, chosen with invariant
CM types; and Corollary~\ref{cor:23.27} shows that for a Kuga--Satake-type avatar the given avatar is
itself inertially rigid.  Proposition~\ref{prop:23.25} does not contain
Proposition~\ref{prop:23.17}: in the setting of Proposition~\ref{prop:23.17}, where Step~1 of its proof
shows that $A$ is inertially rigid, it gives at every $p$, without (AV6), an abelian variety $A''$ over a
$v$-split extension $F_1'$ of $F_1$, in general larger than $F_1$, with good reduction over
$\cO_{F_{1,v}}$ and $A''_{k_0}$ isogenous to a power of $A_{k_0}$; it gives neither a twist of $A$ over
$F_1$ itself nor Proposition~\ref{prop:23.17} in its excluded case $p=2$, $8\mid|\chi_0(I_K)|$.
\end{remark}

\part{Products of elliptic curves and special homomorphisms}\label{part:VI}

\noindent\textbf{Notation for this part.}  Throughout Part~\ref{part:VI}, $k_0=\Qbar$ with its fixed
embeddings $k_0\hookrightarrow\C$ and $k_0\hookrightarrow\Cp$, and $|p|_p=p^{-1}$.  An
elliptic curve over $k_0$ \emph{has good reduction} if it has a model over a number field with good
reduction at the place induced by $k_0\hookrightarrow\Cp$; its \emph{special fibre} is the
reduction over $\Fpbar$.  All isogeny classes, generic and special, are geometric.  For an
elliptic curve $E$ with good reduction $C$ we write $c_E\colon\Lie E^\natural\otimes\Cp\to
H(C)^\vee\otimes\Cp$ for the covariant comparison of (H7) in \S\ref{sec:4}, where
$H(C)=H^1_\crys(C/W)\otimes\Q$ for a finite field of definition of $C$, and for a homomorphism
$a$ of special fibres $a_*=(a^*_\crys)^\vee$ denotes its covariant action; $a\mapsto a_*$ is
compatible with composition.  The following symbols are local to this part: the arrow list
$\mathfrak A$ and the tuple $z_{\rm arr}$ of its readings (\S\ref{sec:24}), which are
not the frame $z$ of \S\ref{sec:1.1}; the algebras $D_c$ and ranks $d_{ij}$, $e_i$ of
Theorem~\ref{thm:24.1}; in \S\ref{sec:25} the algebra $D=\End^0(C_1)$ and the
degree bound $D_*$; and in \S\ref{sec:26} the algebras $D_i=\End^0(A_i)$.  The
letter $k$ always denotes the tensor order of Theorem~\ref{thm:3.1}.

The three sections of this part concern the crystalline readings of special homomorphisms
between the reductions of several elliptic curves without complex multiplication.
Section~\ref{sec:24} determines all algebraic relations among the readings of any
finite list of special homomorphisms between pairwise nonisogenous curves, through
Theorem~\ref{thm:3.1}.  Section~\ref{sec:25} computes the homogeneous space of
Ancona and Fr\u{a}\c{t}il\u{a} for an arbitrary product of elliptic curves and proves, by an
argument that does not use Theorem~\ref{thm:3.1}, that a nonzero special homomorphism
between the supersingular reductions of two such curves that are not isogenous over $k_0$ never has
an algebraic matrix, and deduces a lifting criterion for rational special classes on products.
Section~\ref{sec:26} proves the injectivity, with a measure uniform in the field degree
of the coefficients, of the map that evaluates algebraic covectors on special homomorphisms of
abelian varieties, again without Theorem~\ref{thm:3.1}, and derives lower bounds for the
scalar spans that Theorem~\ref{thm:24.1} determines exactly.

\section{Special homomorphisms between elliptic curves without complex multiplication}
\label{sec:24}

\subsection{The statement}
\label{sec:24.1}

Let $p$ be a prime and let $E_1,\dots,E_n$, $n\ge1$, be elliptic curves over $k_0$ without
complex multiplication over $k_0$, pairwise nonisogenous over $k_0$, each with good reduction;
write $C_i$ for the special fibre of $E_i$.  A \emph{special arrow} $f\colon i\to j$ is a
nonzero element $f\in\Hom(C_i,C_j)\otimes\Q$; then $C_i$ and $C_j$ are isogenous.  Fix a
finite list $\mathfrak A$ of special arrows; loops ($i=j$), repeated arrows and arrows in both
directions are allowed, and zero arrows are discarded.  Its \emph{graph} has vertices
$1,\dots,n$ and one undirected edge for each arrow.

\emph{Coordinates.}  For each special isogeny class $t$ that occurs among the $C_i$ fix a
vertex $i(t)$ with $C_{i(t)}$ in $t$, and put $C_t^*=C_{i(t)}$, $A_t=E_{i(t)}$ and
$\mathsf B_t=\End^0(C_t^*)$.  By Lemma~\ref{lem:24.3} below there are isogenies
$f_i\colon C_i\to C_{t(i)}^*$ of degree prime to $p$, where $t(i)$ is the class of $C_i$; we
take $f_{i(t)}=1$.  If $t$ is supersingular, $\mathsf B_t$ is the definite quaternion algebra
ramified at $p$ and $\infty$ (Lemma~\ref{lem:24.3}(1)); choose $I,J\in\End(C_t^*)$ as in
\S\ref{sec:5.2}, with $I^2=-a_I$, $J^2=-a_J$, $IJ=-JI$, put $F_s=\Q(\sqrt{-a_I})$, and let
$\iota_t\colon\mathsf B_t\to M_2(F_s)$ be the splitting of \S\ref{sec:5.2}.  If $t$ is
ordinary, $\mathsf B_t$ is an imaginary quadratic field $K_t$ (Lemma~\ref{lem:24.3});
choose $I_t\in\End(C_t^*)$ of reduced trace zero, $I_t\ne0$, with $I_t^2=-a_t$, and let
$\iota_t\colon\mathsf B_t\to M_2(\Q)$ be the regular representation in the basis $1,I_t$, so
$\iota_t(I_t)=\left(\begin{smallmatrix}0&-a_t\\1&0\end{smallmatrix}\right)$.  If no
supersingular class occurs, put $F_s=\Q$.  By Lemma~\ref{lem:24.4} there is an
isomorphism $\Theta_t\colon H(C_t^*)^\vee\otimes\Cp\to\Cp^2$ with
$\Theta_ta_*\Theta_t^{-1}=\iota_t(a)$ for all $a\in\mathsf B_t$, normalized as in that lemma.
Fix algebraic bases of the $H^1_\dR(E_i)$ and the dual bases of the $\Lie E_i^\natural$, and let
\[
  x_i\in\GL_2(\Cp)
\]
be the matrix of $\Theta_{t(i)}\circ(f_i)_*\circ c_{E_i}$.  For a special arrow $f\colon i\to j$,
in the class $t$ of $C_i$ and $C_j$, put
\[
  B_f=\iota_t\bigl(f_j\,f\,f_i^{-1}\bigr)\in M_2(F_s),
\]
where $f_i^{-1}$ is the quasi-inverse.  By Lemma~\ref{lem:24.6}, the matrix of the
covariant reading $c_{E_j}^{-1}f_*c_{E_i}\colon\Lie E_i^\natural\otimes\Cp\to\Lie
E_j^\natural\otimes\Cp$ is $x_j^{-1}B_fx_i$; its transpose is the matrix, in the algebraic de
Rham bases, of the pull-back $f^*$ from $H^1_\dR(E_j)\otimes\Cp$ to $H^1_\dR(E_i)\otimes\Cp$
through the comparisons of Berthelot and Ogus.  Let
\[
  z_{\rm arr}=\bigl(x_j^{-1}B_fx_i\bigr)_{f\in\mathfrak A}\in\Cp^{4|\mathfrak A|}
\]
be the tuple of the entries of the readings.  Transposition is a fixed permutation of the
coordinates, so every statement below holds equally for the entries of the pull-back matrices.
By Lemma~\ref{lem:24.7}, $\det x_i=\varepsilon_i$ with $\varepsilon_i\in k_0^\times$.  Put
\[
  \mathcal D=\{(T_i)_{i=1}^n\in M_2^n:\ \det T_i=\varepsilon_i\ (1\le i\le n)\},\qquad
  \Phi(T)=\bigl(T_j^{-1}B_fT_i\bigr)_{f\colon i\to j\in\mathfrak A},
\]
where the matrices $T_i$ vary independently, and let $V_{\mathfrak A}\subset\A^{4|\mathfrak A|}$
be the Zariski closure over $k_0$ of $\Phi(\mathcal D)$.  The point $z_{\rm arr}$ lies on
$V_{\mathfrak A}$, since $z_{\rm arr}=\Phi((x_i)_i)$.

For each connected component $c$ of the graph choose a root $i_c$ and a spanning tree.  Every
closed walk at $i_c$ in the graph, traversing arrows backwards through their quasi-inverses,
gives a \emph{return map}, an element of $\End^0(C_{i_c})$.  Let $D_c\subseteq\End^0(C_{i_c})$
be the unital $\Q$-algebra generated by the return maps, and put $s_c=3$, $1$ or $0$ according
as $D_c$ is $\Q$, a quadratic field or a quaternion algebra.  For $i<j$ let $d_{ij}$ be the
dimension over $\Q$ of the span of the arrows $i\to j$ in $\mathfrak A$ together with the duals
$g^\vee\colon i\to j$ of the arrows $g\colon j\to i$ in $\mathfrak A$; for each $i$ let $e_i$
be the dimension over $\Q$ of the span of the traceless parts $f-\frac12\trd(f)$ of the loops
$f\colon i\to i$ in $\mathfrak A$, where $\trd$ is the reduced trace.

\begin{theorem}\label{thm:24.1}
In this situation, for any prime $p$ and any good models, with no hypothesis on the
ramification of the fields of good reduction above $p$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Genericity.)}  The point $z_{\rm arr}$ is a generic point over $k_0$ of the
  irreducible variety $V_{\mathfrak A}$: a polynomial over $k_0$ vanishes at $z_{\rm arr}$ if and
  only if it vanishes on $V_{\mathfrak A}$.  The ideal of $V_{\mathfrak A}$ is obtained by
  eliminating the variables $T_i$ from the ideal generated by $\det T_i-\varepsilon_i$ and the
  entries of $T_jZ_f-B_fT_i$, $f\colon i\to j$, in the polynomial ring on the entries $Z_f$ and
  $T_i$.
\item \textup{(A measure.)}  Fix the curves, the place, the coordinates, the list $\mathfrak A$
  and integers $D,e\ge1$.  There are constants $C_{\rm b},A_{\rm b}>0$, not necessarily effective, such that
  \[
    -\log|P(z_{\rm arr})|_p\le C_{\rm b}(1+h)^{A_{\rm b}}
  \]
  for every polynomial $P$ of degree at most $D$ whose coefficients are algebraic numbers of
  degree at most $e$ and absolute logarithmic height at most $h$, and whose restriction to
  $V_{\mathfrak A}$ is not zero.
\item \textup{(Transcendence degree.)}  $\trdeg_{k_0}k_0(z_{\rm arr})=3n-\sum_cs_c$, the sum
  over the connected components of the graph.
\item \textup{(Linear rank.)}
  $\dim_{k_0}\operatorname{span}_{k_0}(1,z_{\rm arr})=1+4\sum_{i<j}d_{ij}+3\sum_ie_i$.
\end{enumerate}
\end{theorem}

The readings of an arrow $g\colon j\to i$ are fixed linear expressions in the readings of its
dual $g^\vee\colon i\to j$ (Lemma~\ref{lem:24.18}); this is why (d) counts one direction for
each pair of vertices.

\begin{corollary}\label{cor:24.2}
In the situation of Theorem~\textup{\ref{thm:24.1}}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $n=2$, let $C_1$ and $C_2$ be isogenous, and let $\mathfrak A$ be a $\Q$-basis of
  $\Hom(C_1,C_2)\otimes\Q$, of dimension $d$, with $d=2$ if the reduction is ordinary and $d=4$
  if it is supersingular.  The $4d$ entries of the readings, together with $1$, span a
  $k_0$-space of dimension $9$, respectively $17$, and generate a field of transcendence degree
  $5$, respectively $6$.  This holds at every prime $p$, including $p=2$, and for good models
  over fields ramified above $p$.
\item If $\mathfrak A$ consists of $r$ arrows $1\to2$, linearly independent over $\Q$, the
  transcendence degree is $3,5,6,6$ for $r=1,2,3,4$ \textup{(}$r\le2$ in the ordinary case\textup{)}.
  In the supersingular case the readings of any three independent arrows $1\to2$ determine the
  reading of every arrow $1\to2$ as a rational expression with coefficients in $k_0$.
\item If $\mathfrak A$ contains a $\Q$-basis of $\End^0(C_i)$ for every $i$ and of
  $\Hom(C_i,C_j)\otimes\Q$ for every pair $i\ne j$, then
  $\trdeg_{k_0}k_0(z_{\rm arr})=3n-o$, where $o$ is the number of ordinary special isogeny
  classes among the $C_i$.
\item For $n=1$ and $\mathfrak A$ a basis of $\End^0(C_1)$ the transcendence degree is $2$ and
  the dimension of $\operatorname{span}(1,z_{\rm arr})$ is $4$ if $C_1$ is ordinary, and they
  are $3$ and $10$ if $C_1$ is supersingular.  For $n=3$ with all three curves in one special
  class and $\mathfrak A$ the union of bases of $\Hom(C_i,C_j)\otimes\Q$ for $i<j$, the linear
  dimensions are $25$ and $49$ and the transcendence degrees are $8$ and $9$, in the ordinary
  and supersingular cases.
\end{enumerate}
\end{corollary}

The hypotheses of Corollary~\ref{cor:24.2}(1) are satisfied, above every elliptic curve over
$\Fpbar$, by arbitrarily many curves (Proposition~\ref{prop:24.19}).

The proof of Theorem~\ref{thm:24.1}(a)--(b) occupies
\S\S\ref{sec:24.2}--\ref{sec:24.10}; it applies
Theorem~\ref{thm:3.1} to pairs of curves constructed from the arrows, as in the proof of
Theorem~\ref{thm:B}, with one common reference curve for each special isogeny class.  Parts
(c) and (d) and the corollary are deduced from (a) in \S\ref{sec:24.11}.

\subsection{Isogenies of degree prime to \texorpdfstring{$p$}{p}}
\label{sec:24.2}

\begin{lemma}\label{lem:24.3}
Let $C$ and $C'$ be isogenous elliptic curves over $\Fpbar$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $C$ is ordinary, $\End^0(C)$ is an imaginary quadratic field, in which $p$ splits.  If
  $C$ is supersingular, $\End^0(C)$ is the definite quaternion algebra over $\Q$ ramified at $p$
  and $\infty$, and all supersingular elliptic curves over $\Fpbar$ are isogenous.
\item There is an isogeny $C'\to C$ of degree prime to $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is due to Deuring \cite{Deu41}; we indicate a proof from open sources.  If $C$ is ordinary,
$\End^0(C)$ is an imaginary quadratic field \cite[Corollary~13.20]{Sut22}; if $p$ had only one prime
$v$ above it there, then $\mathrm{ord}_v\pi=\mathrm{ord}_v\bar\pi$ for the Frobenius $\pi$ over a finite
field of definition, so $v$ divides $\tr\pi=\pi+\bar\pi$, and $C$ would be supersingular
\cite[Theorem~13.3]{Sut22}.  If $C$ is supersingular, $\End^0(C)$ is a quaternion algebra
\cite[Theorem~13.18]{Sut22}; over a finite field $\F_q$ of definition of $C$ and all its endomorphisms,
the centre $\Q[\pi]$ of $\End^0(C)$ \cite[Chapter~II, Theorem~2.9(a)]{Mil08} is $\Q$, so $\pi\in\Q$
and $\pi^2=q$: over $\F_{q^2}$ the Frobenius is $q$, and \cite[Chapter~II, Theorem~2.9(b)]{Mil08} gives the invariants $1/2$ at
$p$ and $\infty$ and $0$ elsewhere.  Every supersingular curve is defined over $\F_{p^2}$
\cite[Theorem~13.16]{Sut22}, so any two of them are defined, with all their endomorphisms, over a common finite
field, over a quadratic extension $\F_Q$ of which both have Frobenius $Q$, by what was just shown; so they are
isogenous by Tate's theorem \cite[Chapter~II, Theorem~2.1]{Mil08}.

(2) Choose any isogeny $b\colon C\to C'$, and let $p^\beta$ be the $p$-part of $\deg b$, so that
$\ker b$ has a $p$-primary part of order $p^\beta$.  We first find $a\in\End(C)$ whose kernel has
the same $p$-primary part as $\ker b$.

\emph{Ordinary $C$.}  The $p$-divisible group of $C$ over $\Fpbar$ is the product of its connected
part, of height one and multiplicative, and its \'etale part, of height one.  A finite subgroup
scheme $G$ of $p$-power order is the product of its connected component $G^0$ and its reduced
subgroup $G_{\rm red}$: over the algebraically closed field $G_{\rm red}$ maps isomorphically
onto $G/G^0$, so $G=G^0\times G_{\rm red}$, and $G^0$ lies in the connected part and
$G_{\rm red}$ in the \'etale part, since there are no nonzero maps from an \'etale group to an
infinitesimal one.  Each of the two parts has exactly one subgroup of each order.  So $G$ is
determined by the two lengths $(\alpha,\beta')$ of $G^0$ and $G_{\rm red}$.  Choose a model of
$C$ over $\F_{p^s}$ with $s\ge2$ and let $\pi$ be its Frobenius.  On the \'etale part $\pi$ is an
automorphism, and on the connected part it is $p^s$ times a unit of $\Z_p$, because
$\pi\bar\pi=p^s$ and $\bar\pi$ is an automorphism of the connected part.  Hence $\pi+[p]$ has
kernel lengths $(1,0)$ and its dual $\bar\pi+[p]$ has kernel lengths $(0,1)$.  These two
endomorphisms commute, and on each part the length of the kernel of a product is the sum of the
lengths, as for endomorphisms of $\Z_p$-modules of rank one; so products of them realize every
pair $(\alpha,\beta')$.

\emph{Supersingular $C$.}  A finite subgroup scheme of $p$-power order is supported at the
origin, whose local ring is a discrete valuation ring, so $C$ has exactly one subgroup scheme of
each order $p^r$.  The differential $\End(C)\to\Fpbar$, $a\mapsto da$, is a ring homomorphism that
kills $p$; it is not injective on the four-dimensional $\F_p$-algebra $\End(C)/p$, because an
injective image would be a finite subring of a field of order $p^4$, hence a field containing an
element of degree four over $\F_p$, while every element of $\End(C)/p$ satisfies the reduction of
its quadratic characteristic polynomial.  Let $a_1\in\End(C)$ be a lift of a nonzero element of
the kernel.  Then $da_1=0$, so $a_1$ is inseparable and $p\mid\deg a_1$.  If $p^2$ divided
$\deg a_1$, the kernel of $a_1$ would contain the unique subgroup of order $p^2$, which is $C[p]$,
and $a_1$ would factor through $[p]$, against the choice of $a_1$.  So the $p$-part of $\deg a_1$
is $p$, and $a=a_1^\beta$ has kernel with $p$-primary part the subgroup of order $p^\beta$.

In both cases let $m$ be the prime-to-$p$ part of $\deg b$.  The prime-to-$p$ part of $\ker b$
is killed by $m$, and its $p$-primary part is that of $\ker a$, so $\ker b\subseteq\ker(ma)$ and
$ma=f\circ b$ for an isogeny $f\colon C'\to C$.  As $v_p(\deg a)=v_p(\deg b)$,
$v_p(\deg f)=v_p(\deg(ma))-v_p(\deg b)=0$.
\end{proof}

\subsection{Frames and readings}
\label{sec:24.3}

\begin{lemma}\label{lem:24.4}
Let $t$ be a special isogeny class occurring among the $C_i$, and let $K'\subset\Cp$ be a finite
extension of the field of definition of $H(C_t^*)$ containing $F_s$, and, if $t$ is ordinary,
the eigenvalues of $\iota_t(I_t)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $a\in\End(C_t^*)$, the characteristic polynomial of $a_*$ on $H(C_t^*)^\vee$ is
  $X^2-\trd(a)X+\deg a$.
\item There is an isomorphism $\Theta_t\colon H(C_t^*)^\vee\otimes K'\to K'^2$ with
  $\Theta_ta_*\Theta_t^{-1}=\iota_t(a)$ for all $a\in\mathsf B_t$.  It is unique up to
  composition with an element of the centralizer $\mathsf H_t(K')$ of $\iota_t(\mathsf B_t)$ in
  $\GL_2(K')$: the scalars if $t$ is supersingular, the torus of units of $\iota_t(K_t\otimes
  K')$ if $t$ is ordinary.
\item After replacing $K'$ by a quadratic extension, $\Theta_t$ can be chosen so that
  $\langle\Theta_t^\vee u,\Theta_t^\vee w\rangle=\det(u,w)$ for $u,w$ in the dual of $K'^2$,
  written in the dual standard basis, where $\langle\ ,\ \rangle$ is the polarization pairing of
  $H(C_t^*)$ used in the proof of \textup{(1)}.  We fix such a $\Theta_t$, and identify it with its
  extension of scalars to $\Cp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\langle\ ,\ \rangle$ be the alternating pairing on the two-dimensional space $H(C_t^*)$
given by the canonical principal polarization.  By \cite[\S3.3, (F2)]{Bak26b}, with
$u^\dagger$ the dual isogeny $\hat u$ for a principal polarization,
$\langle u^*x,u^*y\rangle=\langle x,(\hat u)^*u^*y\rangle=\langle x,(u\hat u)^*y\rangle
=\deg(u)\langle x,y\rangle$ for an isogeny $u$ of $C_t^*$.  On a two-dimensional space this says
$\det(u^*)=\deg u$, and the same holds for $u_*=(u^*)^\vee$.  The formula also holds for $u=0$.
Applying it to $u=a$ and $u=1+a$ gives $\det a_*=\deg a$ and
$\tr a_*=\deg(1+a)-1-\deg a=\trd(a)$, as the degree is the reduced norm on $\End(C_t^*)$.

(2) If $t$ is supersingular, $\mathsf B_t\otimes K'\cong M_2(K')$ through $\iota_t$, and
$a\mapsto a_*$ makes $H(C_t^*)^\vee\otimes K'$ a unital module of dimension two; the argument of
Lemma~\ref{lem:5.1} (images of matrix units) shows that it is isomorphic to the standard
module, and the isomorphism is unique up to a scalar.  If $t$ is ordinary, $I_t$ is not scalar,
so by (1) its action has the two distinct roots of $X^2+a_t$ as eigenvalues, each with
multiplicity one; so does $\iota_t(I_t)$.  Matching eigenlines gives $\Theta_t$, unique up to
independent scalars on the two eigenlines, which is the torus of units of $\iota_t(K_t\otimes
K')$.  As $\mathsf B_t$ is generated by $I_t$ in this case, $\Theta_t$ intertwines all of
$\mathsf B_t$.

(3) The form $(u,w)\mapsto\langle\Theta_t^\vee u,\Theta_t^\vee w\rangle$ is a nondegenerate
alternating form on a two-dimensional space, hence equals $\omega\det(u,w)$ with $\omega\ne0$.
Replacing $\Theta_t$ by $\omega^{-1/2}\Theta_t$, which still intertwines the actions, replaces
$\omega$ by $1$.
\end{proof}

\begin{lemma}\label{lem:24.5}
Let $L'$ be a finite extension of $\Q_p$, let $B$ and $B'$ be abelian schemes over $\cO_{L'}$
whose special fibres are identified \textup{(}markings\textup{)} with abelian varieties $A_0$ and
$A_0'$ over a finite field, and let $\phi\colon B\to B'$ be a homomorphism whose special fibre is
$a\colon A_0\to A_0'$ in the markings.  Put $D=\Lie(\phi^\natural)$, with $\phi^\natural$ the
induced homomorphism of universal vector extensions.  Then $c_{B'}D=a_*c_B$, where $c_B$ and
$c_{B'}$ are the comparisons of (H7) for $B$ and $B'$ as lifts of $A_0$ and $A_0'$, with $K=L'$ and the
markings defined over the residue field of $L'$.
\end{lemma}

\begin{proof}
This is Step~8 of the proof of Lemma~\ref{lem:4.1}, where $A_0'=A_0$; the argument does
not use that the two special fibres coincide.  By \cite[(2.4.5) and Corollary~2.5]{BO83},
applied to the morphism $\widehat\phi$ of the completions,
$\sigma_B\circ\phi^*_\dR=a^*_\crys\circ\sigma_{B'}$, where $\sigma$ denotes the comparison of
(H7); and $\Lie(\phi^\natural)=(\phi^*_\dR)^\vee$ under the duality of (H6), as shown there.
Dualizing gives $Dc_B^{-1}=c_{B'}^{-1}a_*$.
\end{proof}

\begin{lemma}\label{lem:24.6}
For a special arrow $f\colon i\to j$ in the class $t$, the matrix of
$c_{E_j}^{-1}f_*c_{E_i}$ in the Lie bases is $x_j^{-1}B_fx_i$, and its transpose is the matrix
of $\sigma_{E_i}^{-1}f^*_\crys\sigma_{E_j}$ in the dual de Rham bases.
\end{lemma}

\begin{proof}
Write $f=f_j^{-1}(f_jff_i^{-1})f_i$ in $\Hom(C_i,C_j)\otimes\Q$.  As $a\mapsto a_*$ is
compatible with composition and $\Theta_t(f_jff_i^{-1})_*\Theta_t^{-1}=B_f$,
$c_{E_j}^{-1}f_*c_{E_i}=(\Theta_t(f_j)_*c_{E_j})^{-1}B_f(\Theta_t(f_i)_*c_{E_i})$.  The second
statement follows from $c_E=(\sigma_E^{-1})^\vee$ and $f_*=(f^*_\crys)^\vee$, as in
\S\ref{sec:5.2}.
\end{proof}

\begin{lemma}\label{lem:24.7}
For each $i$, $\det x_i=\varepsilon_i:=\deg(f_i)/\lambda_i$, where $\lambda_i\in k_0^\times$ is the
value of the polarization pairing of $H^1_\dR(E_i)$ on the ordered algebraic de Rham basis.  In
particular $\varepsilon_i\in k_0^\times$.
\end{lemma}

\begin{proof}
By \S\ref{sec:5.2}, $x_i$ is the transpose of the matrix of
$Y_i=\sigma_{E_i}^{-1}\circ f_i^*\circ\Theta_t^\vee$ from the dual of $\Cp^2$, with the dual
standard basis, to $H^1_\dR(E_i)\otimes\Cp$, where $t=t(i)$.  The comparison of Berthelot and
Ogus is compatible with pull-backs, cup products and polarizations
\cite[\S3.3, (F1)]{Bak26b} (the isomorphism of (F1) is the comparison $\sigma$ of (H7)), after \cite[Proposition~11.5 and proof of Corollary~11.6,
pp.~61--62]{IIK21}, and by (F2) of \cite[\S3.3]{Bak26b}, as in the proof of
Lemma~\ref{lem:24.4}(1), $\langle f_i^*x,f_i^*y\rangle=\deg(f_i)\langle x,y\rangle$ for the
polarization pairings of $C_t^*$ and $C_i$.  With the normalization of
Lemma~\ref{lem:24.4}(3),
$\langle Y_iu,Y_iw\rangle_\dR=\deg(f_i)\det(u,w)$.  The left side is $\lambda_i\det(Y_i)\det(u,w)$.
The polarization pairing of $H^1_\dR(E_i)$ is defined over a number field of definition of $E_i$
and the basis is algebraic, so $\lambda_i\in k_0^\times$.
\end{proof}

\subsection{Class averages and the lifted arrows}
\label{sec:24.4}

For each class $t$ let $\overline{\mathsf H}_t\subset M_2$ be the linear span of $\mathsf H_t$:
the scalars if $t$ is supersingular, and $\{x+y\,\iota_t(I_t)\}$, the centralizer of
$\iota_t(I_t)$, if $t$ is ordinary.  Both are defined over $\Q$, and so are $\mathsf H_t$ and the
determinant on them.  Let $\mathfrak a_t\subset\End(C_t^*)$ be the list of arrows
$\mathsf A_1,\dots,\mathsf A_7$ of \S\ref{sec:5.3} if $t$ is supersingular, and the
list $1,\,1+pI_t,\,1-pI_t$ if $t$ is ordinary.  Each element of $\mathfrak a_t$ has degree $1$ or
$1+p^2n_V$, with $n_V\in\{a_I,a_J,a_Ia_J\}$, or $1+p^2a_t$; all are prime to $p$.  Write
$c_A(M)=A^{-1}MA$.

\begin{lemma}\label{lem:24.8}
For each class $t$ there are rational numbers $\theta_{t,a}$, $a\in\mathfrak a_t$, with
$\sum_a\theta_{t,a}=1$, whose denominators are divisible only by primes dividing $2p$ and
$a_Ia_J$, respectively $a_t$, such that
$\pi_t(M)=\sum_{a\in\mathfrak a_t}\theta_{t,a}\,c_{\iota_t(a)}(M)$ lies in $\overline{\mathsf
H}_t$ for every $M\in M_2$, and $\pi_t(M)=M$ for $M\in\overline{\mathsf H}_t$.
\end{lemma}

\begin{proof}
For supersingular $t$ this is Lemma~\ref{lem:5.2}, where $\pi_t(M)=(\tr M/2)\cdot1$.  For
ordinary $t$ write $I=\iota_t(I_t)$, so $I^2=-a_t$.  The computation in the proof of
Lemma~\ref{lem:5.2}, with $V=I$ and $n_V=a_t$, gives
$c_I=\bigl((1+p^2a_t)(c_{1+pI}+c_{1-pI})-2c_1\bigr)/(2p^2a_t)$.  Since $I^2$ is a scalar, $c_I$
is an involution of $M_2$; its fixed space is the centralizer $\overline{\mathsf H}_t$ of $I$, so
$\pi_t=(c_1+c_I)/2$ is the projection onto $\overline{\mathsf H}_t$ along the $(-1)$-eigenspace.
Substituting the formula for $c_I$ gives the weights, and $\pi_t(1)=1$ gives
$\sum_a\theta_{t,a}=1$.
\end{proof}

\emph{The lifted arrows.}  Let $1\le i\le n$, $t=t(i)$, and $a\in\mathfrak a_t$.  The isogeny
$g=af_i\colon C_i\to C_t^*$ has degree $n_{ia}=\deg(a)\deg(f_i)$, prime to $p$.  Let
$\hat g\colon C_t^*\to C_i$ be its dual, with kernel in $C_t^*[n_{ia}]$.  Lift $\ker\hat g$ to a
subgroup $\widehat G_{ia}\subset A_t[n_{ia}]$, which is possible because prime-to-$p$ torsion
reduces isomorphically (Lemma~\ref{lem:4.4}(1)), put $E_{ia}=A_t/\widehat G_{ia}$
with quotient map $\pi_{ia}$, and identify the special fibre $C_t^*/\ker\hat g$ of $E_{ia}$ with
$C_i$ through $\hat g$; this is the marking of $E_{ia}$.  Let $\phi_{ia}\colon E_{ia}\to A_t$ be
the isogeny with $\phi_{ia}\circ\pi_{ia}=[n_{ia}]$.  Its reduction $\bar\phi_{ia}$ satisfies
$\bar\phi_{ia}\circ\hat g=n_{ia}=g\circ\hat g$, so $\bar\phi_{ia}=af_i$ in the markings.  For
$i=i(t)$ and $a=1$ take $E_{ia}=A_t=E_i$ and $\phi_{ia}=1$.  The curves $E_{ia}$ have good
reduction, being isogenous to $A_t$ \cite[\S1, Corollary~2]{ST68}, and $\phi_{ia}$ extends to the
abelian schemes by the N\'eron mapping property \cite[\S1, p.~494]{ST68},
\cite[\S1.2, Proposition~8]{BLR90}, \cite[Theorem~3.7 and the sentence after it]{Lor17}.  By the
remark after (D1) in \S\ref{sec:3.1}, each pair $(E_i,E_{ia})$, original $E_i$ and
central $E_{ia}$, both marked to $C_i$, satisfies (D1).

Let $D_{ia}$ be the matrix of $\Lie(\phi_{ia}^\natural)$ in the algebraic Lie bases of $E_{ia}$
and $A_t$, and let $K_{ia,*}=c_{E_{ia}}^{-1}c_{E_i}$ be the true transport of the pair
$(E_i,E_{ia})$ (Lemma~\ref{lem:4.1}(3)).  By Lemma~\ref{lem:24.5}, applied to
$\phi_{ia}$ with special fibre $af_i\colon C_i\to C_t^*$,
$c_{A_t}D_{ia}=(af_i)_*c_{E_{ia}}$, so
$D_{ia}K_{ia,*}=c_{A_t}^{-1}a_*(f_i)_*c_{E_i}$.  Since $f_{i(t)}=1$ and $A_t=E_{i(t)}$, the matrix of
$\Theta_tc_{A_t}$ is $x_{i(t)}$, and therefore
\begin{equation}\label{eq:24.1}
  D_{ia}K_{ia,*}=\mathsf U_t\,\iota_t(a)\,x_i,\qquad \mathsf U_t=x_{i(t)}^{-1},
\end{equation}
with one matrix $\mathsf U_t$ for the whole class.  At a complex embedding $\sigma$ let
$L_{ia,\sigma}$ be the integral matrix by which $\phi_{ia}^\sigma$ acts on the homology lattices;
its determinant is $\pm n_{ia}$, and the period square reads
\begin{equation}\label{eq:24.2}
  \sigma(D_{ia})\,\Omega_{E_{ia}^\sigma}=\Omega_{A_t^\sigma}\,L_{ia,\sigma}.
\end{equation}

We put all fixed data in one finite Galois extension $F$ of $\Q$ containing $i$, large
enough that (D1) holds for every pair by the remark after (D1) and that the residue field of $F$ at
$v_0$ is a field of definition of the $C_i$, the $f_i$, the arrows, the isogenies $\hat g$ and
$\End(C_t^*)$: models of the
$E_i$ and $E_{ia}$ with good reduction at the place $v_0$ induced by $k_0\hookrightarrow\Cp$, the
Lie frames, the isogenies $\phi_{ia}$, the fields $F_s$ and $K_t$, the numbers $\varepsilon_i$,
and the finitely many auxiliary constants below.  The matrices $K_{ia,*}$ have entries in
$F_{v_0}$ (Lemma~\ref{lem:4.1}(3)); the $x_i$ and the coefficients of the tests need not
lie in $F$.

In the list of \S\ref{sec:3.1} we take each pair $(E_i,E_{ia})$, $1\le i\le n$,
$a\in\mathfrak a_{t(i)}$, twice, and regard the two copies as the two columns of a $2\times2$
matrix.  The total rank is $d=4\sum_i|\mathfrak a_{t(i)}|$, and $V_\orig\otimes\Q=\bigoplus_{i,a}
M_2(\Q)$.  Put $E_{\rm mat}=\bigoplus_{i=1}^nM_2(\Q)$ and let
$\iota\colon E_{\rm mat}\to\bigoplus_{i,a}M_2$, $(M_i)_i\mapsto(M_i)_{i,a}$, be the duplication.
The original period matrix acts on the block $(i,a)$ by left multiplication by $\Omega_{E_i}$.

\subsection{The complex input for several curves}
\label{sec:24.5}

\begin{lemma}\label{lem:24.9}
Let $E_1,\dots,E_n$ be elliptic curves over a number field $F'\subset\Qbar$, without complex
multiplication over $\Qbar$ and pairwise nonisogenous over $\Qbar$.  The identity component of
the Zariski closure of the image of $\Gal(\Qbar/F')$ on $\bigoplus_iV_2(E_i)$ is
\[
  G_==\{(g_i)\in\GL_2^n:\ \det g_1=\cdots=\det g_n\}.
\]
\end{lemma}

\begin{proof}
Replace $F'$ by a finite extension over which the Zariski closure $G$ of the image is connected;
this changes neither the hypotheses nor the identity component.  By Serre's open image theorem
\cite[\S4.4, Th\'eor\`eme~3, p.~299]{Ser72} the image on each $V_2(E_i)$ is open in
$\GL_2(\Z_2)$, hence Zariski dense in $\GL_2$, so the projection of $G$ to each factor is
$\GL_2$.  The determinant on every factor is the $2$-adic cyclotomic character, so
$G\subseteq G_=$.  The unipotent radical of $G$ projects to a connected normal unipotent subgroup
of each factor $\GL_2$, which is trivial; so $G$ is reductive, and its derived Lie algebra
$\mathfrak g'$ is semisimple and projects onto each factor $\mathfrak{sl}_2$.  Each simple ideal
of $\mathfrak g'$ maps isomorphically onto every factor on which it projects nontrivially, and two
distinct simple ideals commute, so they cannot both project nontrivially to the same simple
factor.  Hence if $\mathfrak g'\ne\mathfrak{sl}_2^n$, some simple ideal projects isomorphically to
two factors $i\ne j$, and over $\overline{\Q}_2$ the induced isomorphism of $\mathfrak{sl}_2$ is
inner.  Then the representations $V_2(E_i)$ and $V_2(E_j)$ of the derived group of $G$, which is
connected, are isomorphic over $\overline\Q_2$.  The connected centre of $G$ acts on each of them
by a scalar character, by Schur's lemma, and the squares of these characters are the common
determinant; being connected, it acts by the same character on both.  As $G$ is generated by its
derived group and its connected centre, $V_2(E_i)\cong V_2(E_j)$ as representations of $G$ over
$\overline\Q_2$, and, since the intertwiners are the solutions of linear equations over $\Q_2$,
there is a nonzero $\Gal(\Qbar/F')$-equivariant map $V_2(E_i)\to V_2(E_j)$ over $\Q_2$.  By
Faltings's isogeny theorem \cite{Fal83}, \cite[Chapter~IV, Theorem~1.3]{Mil08} this gives a nonzero element of
$\Hom_{F'}(E_i,E_j)\otimes\Q_2$, so $E_i$ and $E_j$ are isogenous, which is excluded.  So
$\mathfrak g'=\mathfrak{sl}_2^n$, the derived group of $G$ is $\SL_2^n$, and since the cyclotomic
character has open image in $\Z_2^\times$, the common determinant $G\to\mathbb G_m$ is
surjective.  Hence $G=G_=$.
\end{proof}

\begin{lemma}\label{lem:24.10}
Let $E_1,\dots,E_n$ be as in Lemma~\textup{\ref{lem:24.9}}, with period matrices
$\Omega_{E_i}$ as in \S\textup{\ref{sec:2.3}}.  A polynomial over $\Qbar$ in the entries of $n$
matrices $Y_1,\dots,Y_n\in M_2$, homogeneous in the entries of each $Y_i$ separately, that vanishes
at $(\tau\Omega_{E_i}^{-1})_i$ is zero.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~7.3]{MON} to the first cohomology $U$ of the abelian variety
$E_1\times\cdots\times E_n$, which is $\bigoplus_iH^1(E_i)$; its comparison $c_U$ is block
diagonal, with blocks given by the $\Omega_{E_i}$ up to transposition and inversion, as in the
proof of Corollary~\ref{cor:2.1} (the $2$-adic system of $U$ is the dual of $\bigoplus_iV_2(E_i)$; its group is again $G_=$,
which is stable under $g\mapsto{}^tg^{-1}$), and by Lemma~\ref{lem:24.9} the group of the theorem
is $G_=$.  By \cite[\S8.1]{MON} (finite sums of the cohomology of smooth quasi-projective
varieties are compatibly presented systems; see also the abstract of \cite{MON}),
$U=\bigoplus_iH^1(E_i)$, equivalently $H^1(E_1\times\cdots\times E_n)$, is a compatibly presented
system at a number field point, with block-diagonal comparison.  Let $R$ be as in the statement, of
degree $k_i$ in $Y_i$.  Since $\tau$ is a scalar,
$R(\Omega_{E_1}^{-1},\dots,\Omega_{E_n}^{-1})=0$; by multihomogeneity this says that the polynomial
$R((\adj Y_i)_i)$ vanishes at $(\Omega_{E_i})_i$, and the theorem, read back through the adjugate as in
the proof of Corollary~\ref{cor:2.1}, shows that $R$ vanishes at
$(g_i\Omega_{E_i}^{-1})_i$ for all $(g_i)\in G_=(\C)$, or at $(\Omega_{E_i}^{-1}g_i)_i$ if the
transposition puts the action on the other side; the argument is the same in both cases, and we
treat the first.  Let $(Y_i)$ be any tuple of invertible matrices.  Choose $s_i\in\C^\times$ with
$s_i^2=\det(Y_i\Omega_{E_i})$ and put $g_i=s_i^{-1}Y_i\Omega_{E_i}$; then $\det g_i=1$ for all $i$,
so $(g_i)\in G_=(\C)$, and $R(Y)=\prod_is_i^{k_i}R\bigl((g_i\Omega_{E_i}^{-1})_i\bigr)=0$.  So $R$
vanishes on a dense open set, and $R=0$.
\end{proof}

\subsection{The moving test}
\label{sec:24.6}

Fix $D,e\ge1$.  Let $P_0$ be as in Theorem~\ref{thm:24.1}(b), with coefficients of degree
at most $e$ and height at most $h$, and put $h_0=2+h$.  Multiplying $P_0$ by the positive integer
used in the proof of Theorem~\ref{thm:B}(b) (the product of the leading coefficients of the
primitive minimal polynomials of the coefficients), whose logarithm is $O(h_0)$, we may assume
that the coefficients are algebraic integers of degree at most $e$ and logarithmic house
$O(h_0)$; this does not increase $|P_0(z_{\rm arr})|_p$ and does not change the restriction to
$V_{\mathfrak A}$ being nonzero.  Here and below implied constants depend only on $D$, $e$ and
the fixed data.  Write $\mathcal J\in M_2^n$ for the tuple with $\mathcal J_i=J$ if $t(i)$ is
supersingular and $\mathcal J_i=1$ otherwise, and let $\mathsf H=\prod_t\mathsf H_t$ act on
$M_2^n$ by $(h'T)_i=h'_{t(i)}T_i$; similarly for $\overline{\mathsf H}=\prod_t\overline{\mathsf
H}_t$.

\begin{lemma}\label{lem:24.11}
There are a polynomial $Q\in\Z[T]$ in the entries of $T=(T_i)_i\in M_2^n$, homogeneous of an even
degree $k_i\ge2$ in the entries of each $T_i$, the tuple $(k_i)$ lying in a finite set depending
only on $D$, $e$ and the fixed data, and a character
$\chi(h')=\prod_t\det(h'_t)^{\sum_{i:t(i)=t}k_i/2}$, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $Q(h'T)=\chi(h')Q(T)$ for $h'\in\overline{\mathsf H}$, and $Q(\mathcal JT)=c_{\mathcal
  J}Q(T)$ with $c_{\mathcal J}=(-a_J)^{\sum_{t(i)\ \rm ss}k_i/2}$ \textup{(}$c_{\mathcal J}=1$ if
  no class is supersingular\textup{)}, as polynomial identities;
\item $Q$ is not zero modulo any prime not dividing $a_J$;
\item the coefficients of $Q$ have logarithmic size $O(h_0)$, and
  $|Q(x)|_p\le2^{O(h_0)}|P_0(z_{\rm arr})|_p$ for $x=(x_i)_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1.}  Put $P_1(T)=P_0\bigl((\adj(T_j)B_fT_i/\varepsilon_j)_{f\colon i\to j}\bigr)$.  On
$\mathcal D$ one has $T_j^{-1}=\adj(T_j)/\varepsilon_j$, so $P_1|_{\mathcal D}=P_0\circ\Phi$, which
is not zero because $P_0$ does not vanish on the closure of $\Phi(\mathcal D)$.  By
Lemma~\ref{lem:24.7}, $P_1(x)=P_0(z_{\rm arr})$.  The variety $\mathcal D$ is a product of
translates of $\SL_2$, hence geometrically integral, and it is preserved by the sign changes
$T\mapsto sT=(s_iT_i)_i$, $s\in\{\pm1\}^n$.  So $P_1^\pm(T)=\prod_sP_1(sT)$ is not zero on
$\mathcal D$, and it is invariant under every sign change, so each of its monomials has even
degree in the entries of each $T_i$.

\emph{Step 2.}  Choose even integers $d_i\ge2$ at least the degrees of $P_1^\pm$ in the
blocks, and multiply each monomial, of block degrees $(\delta_i)$, by
$\prod_i(\det T_i/\varepsilon_i)^{(d_i-\delta_i)/2}$.  The resulting $P_2$ is homogeneous of degree
$d_i$ in $T_i$ and agrees with $P_1^\pm$ on $\mathcal D$; in particular
$P_2(x)=P_1^\pm(x)$.  Let $h'\in\mathsf H$ have $\det h'_t=1$ for all $t$.  As $B_f$ lies in
$\iota_t(\mathsf B_t)$, it commutes with $h'_t$, so $\Phi(h'T)=\Phi(T)$, and $h'$ commutes with
the sign changes and preserves $\mathcal D$; hence $P_2(h'T)=P_2(T)$ on $\mathcal D$.  For an
invertible tuple $T$ choose scalars $r_i$ with $r_i^2\det T_i=\varepsilon_i$; then $rT,h'rT\in\mathcal
D$, and by homogeneity $P_2(h'T)=\prod_ir_i^{-d_i}P_2(h'rT)=\prod_ir_i^{-d_i}P_2(rT)=P_2(T)$.  So
$P_2(h'T)=P_2(T)$ identically.  For general $h'\in\mathsf H(k_0)$ write $h'_t=s_th''_t$ with
$s_t^2=\det h'_t$ and $\det h''_t=1$; homogeneity gives
$P_2(h'T)=\prod_t\det(h'_t)^{\sum_{t(i)=t}d_i/2}P_2(T)$, the exponents being integers because
the $d_i$ are even.

\emph{Step 3.}  After clearing a fixed denominator $\mathfrak d$ (from the $B_f$, the
$\varepsilon_j^{-1}$ and the determinant factors), $\widetilde P=\mathfrak dP_2$ has
algebraic-integer coefficients of logarithmic house $O(h_0)$ in a number field of degree bounded
in terms of $e$ and the fixed data; let $F_P$ be its Galois closure over $\Q$.  Let $P$ be the
primitive integral part of $\prod_{\gamma\in\Gal(F_P/\Q)}\gamma(\widetilde P)$, so
$P=c_P^{-1}\prod_\gamma\gamma(\widetilde P)$ with content $1\le c_P\le2^{O(h_0)}$.  Each factor is a
nonzero polynomial, so $P\ne0$, and $P$ is homogeneous in each block, of degree
$d'_i=[F_P:\Q]\,d_i$.  The group $\mathsf H$ and the character
$h'\mapsto\prod_t\det(h'_t)^{\sum d_i/2}$ are defined over $\Q$; applying $\gamma$, extended to
$k_0$, to the identity of Step~2 for all $h'\in\mathsf H(k_0)$ gives the same identity for
$\gamma(\widetilde P)$.  So $P(h'T)=\chi_P(h')P(T)$ with
$\chi_P(h')=\prod_t\det(h'_t)^{\sum_{t(i)=t}d'_i/2}$, first for $h'\in\mathsf H$ and then for
$h'\in\overline{\mathsf H}$, because $\mathsf H$ is Zariski dense in the linear space
$\overline{\mathsf H}$ and both sides are polynomial in $h'$.  As in \S\ref{sec:5.5},
\[
  |P(x)|_p=|c_P|_p^{-1}|\mathfrak d|_p\,|P_1^\pm(x)|_p\prod_{\gamma\ne1}|\gamma(\widetilde P)(x)|_p
  \le2^{O(h_0)}|P_0(z_{\rm arr})|_p ,
\]
since $P_1^\pm(x)$ is $P_1(x)=P_0(z_{\rm arr})$ times the values $P_1(sx)$, $s\ne1$, the
coefficients are algebraic integers, the point $x$ is fixed, the number of factors is bounded, and
$|c_P|_p^{-1}\le c_P$.

\emph{Step 4.}  Put $Q(T)=P(T)P(\mathcal JT)$, and $k_i=2d'_i$.  Since $\mathcal J$ commutes with
$\overline{\mathsf H}$ (on supersingular blocks $\overline{\mathsf H}_t$ is scalar, and elsewhere
$\mathcal J_i=1$), $Q(h'T)=\chi_P(h')^2Q(T)=\chi(h')Q(T)$.  As $\mathcal J_i^2=-a_J$ on
supersingular blocks, $Q(\mathcal JT)=P(\mathcal JT)P(\mathcal J^2T)=(-a_J)^{\sum_{\rm
ss}d'_i}Q(T)$.  If $\ell\nmid a_J$, $P$ is not zero modulo $\ell$ (it is primitive) and neither is
$P(\mathcal JT)$, because $\mathcal J$ is invertible modulo $\ell$; so $Q$ is not zero modulo
$\ell$.  Finally $|Q(x)|_p\le|P(x)|_p|P(\mathcal Jx)|_p$, and $|P(\mathcal Jx)|_p=O(1)$.  The
possible degrees $(d_i)$, hence $(k_i)$, form a finite set depending on $D$, $e$ and the fixed
data.
\end{proof}

We treat one multidegree $(k_i)$ at a time, and put $k=\sum_ik_i\ge2$.

\emph{Tensors.}  Order the $k$ tensor slots so that the first $k_1$ belong to the block $1$, the
next $k_2$ to the block $2$, and so on, and write $i(s)$ for the block of the slot $s$.  Let
$\cI=\bigotimes_i\Sym^{k_i}(M_2(\Q))$, realized by symmetric tensors in $\bigotimes_sM_2(\Q)$,
the factor of the slot $s$ being the summand $M_2$ of $E_{\rm mat}$ with index $i(s)$, so that
$\cI\subset E_{\rm mat}^{\otimes k}$.  For $T\in M_2^n$ let $\rho(T)$ act by left multiplication
by $T_{i(s)}$ in the slot $s$, and put $\Trk(Y_1\otimes\cdots\otimes Y_k)=\prod_s\tr Y_s$.  The map
$Y\mapsto(T\mapsto\Trk\rho(T)Y)$ is an isomorphism over $\Q$ from $\cI$ onto the polynomials
homogeneous of degree $k_i$ in each $T_i$: it is the tensor product over the blocks of the
isomorphisms of \S\ref{sec:5.5}.  Its inverse has denominators bounded in terms of the $k_i$.
Let $\mathbf v_Q\in\cI$ satisfy $\Trk\rho(T)\mathbf v_Q=Q(T)$.  Let $\cI_*\subset\cI$ be the
subspace of all $Y$ with
\begin{equation}\label{eq:24.3}
  \Trk\rho(h'T)Y=\chi(h')\Trk\rho(T)Y,\qquad \Trk\rho(\mathcal JT)Y=c_{\mathcal J}\Trk\rho(T)Y
\end{equation}
as polynomial identities in $T\in M_2^n$ and $h'\in\overline{\mathsf H}$.  By coefficient
extraction these are linear conditions over $\Q$, since $\overline{\mathsf H}$, $\chi$ and
$\mathcal J$ are defined over $\Q$; by Lemma~\ref{lem:24.11}(1), $\mathbf v_Q\in\cI_*$; and
$\cI_*$ is stable under $\rho(G)$ for every $G\in M_2^n$, over every field of characteristic $0$,
because $\rho(T)\rho(G)=\rho(TG)$.  Let $c_{\max}\ge1$ be the largest absolute value of a
coefficient of $Q$, put $\mathbf v=\mathbf v_Q/c_{\max}$, of complex norm comparable to one with
numerators and a denominator of logarithmic size $O(h_0)$, and $u=\iota^{\otimes k}\mathbf v$.

Put $L=V_\orig^{\otimes k}$ and $b=d^k$.  For an integral row $f$ on $L$ put
\[
  P_f(T)=f\bigl(\iota^{\otimes k}\rho(T)\mathbf v\bigr),\qquad
  h=\iota^{\otimes k}\rho\bigl((\tau\Omega_{E_i}^{-1})_i\bigr)\mathbf v .
\]
Then $h=(\tau\Omega_\orig^{-1})^{\otimes k}u$, because the original period matrix acts on the
block $(i,a)$ by $\Omega_{E_i}$, and $\|h\|\asymp1$.

\begin{lemma}\label{lem:24.12}
If $P_f\ne0$, then $f(h)\ne0$ and $|f(h)|\ge2^{-C(h_0+\log(2+\|f\|_\infty))}$, with $C$ depending
only on the multidegree and the fixed data.
\end{lemma}

\begin{proof}
$P_f$ has rational coefficients and is homogeneous of degree $k_i$ in each $T_i$, and
$f(h)=P_f\bigl((\tau\Omega_{E_i}^{-1})_i\bigr)$; by Lemma~\ref{lem:24.10}, $f(h)\ne0$.  The
bound is the proof of Lemma~\ref{lem:5.3}: write $\mathbf v=D_v^{-1}\sum_\mu v'_\mu e_\mu$ in a
basis of $\cI$; then $f(h)=D_v^{-1}\sum_{s,\mu}f_sv'_\mu c_{s\mu}$, where the fixed numbers
$c_{s\mu}$ are products of $k$ entries of the matrices $\tau\Omega_{E_i}^{-1}$, which lie in
$\mathcal K$ by Lemma~\ref{lem:2.3}; expanding them in a $\Q$-basis of their $\Q$-span and
applying Lemma~\ref{lem:2.2} gives the bound, with constants depending only on the
multidegree.
\end{proof}

The subspace input enters only through Lemma~\ref{lem:2.2}, in the form stated in
\S\ref{sec:2.5}, which allows complex linear forms.

\subsection{A small invariant space, the prime and the subgroup}
\label{sec:24.7}

For $X\ge2$ let $W(X)\subset\cI_*$ consist of all $Y$ with $f(\iota^{\otimes k}\rho(T)Y)=0$
identically in $T$, for every integral row $f$ on $L$ with $\|f\|_\infty\le X$ and $P_f=0$.  These
are rational spaces containing $\mathbf v$, decreasing in $X$, and stable under $\rho(G)$ for every
$G\in M_2^n$.  As in the first item of the list after Lemma~\ref{lem:5.4}, $W(X)$ is the kernel
of an integral matrix with entries $O(X)$; by Lemma~\ref{lem:5.4}(a), (b) and (e) it is spanned
by integral vectors with entries at most $(CX)^C$, and its saturated lattice has a basis of that
size, where for every space below we use a basis of its saturated lattice chosen by minors and
Hermite reduction as in Lemma~\ref{lem:5.4}(e), not an arbitrary basis.  Only the size of the
rows $f$ enters, never $P_0$.

Put $Z(X)=W(X)\cap\ker\Trk$.  Since $\Trk\rho(T)\mathbf v=Q(T)/c_{\max}$ is not identically zero and
$\rho(T)\mathbf v\in W(X)\otimes k_0$, the form $\Trk$ is not zero on $W(X)$, and $Z(X)$ is a
hyperplane of $W(X)$.  By~\eqref{eq:24.3} at $T=1$ and the stability of $W(X)$, the space
$Z(X)$ is stable under $\rho(h')$ for every $h'\in\overline{\mathsf H}$, singular or not, and under
$\rho(\mathcal J)$; and $\rho(\mathcal J^{-1})$ is a nonzero scalar multiple of $\rho(\mathcal J)$,
because $J^{-1}=-J/a_J$.

Put $\alpha_0=1/(100bk)$, $\eta=\alpha_0/20$ and $\delta=1/(100b)$, and choose an integer $L_0$ so
large that every bound $O(X^C)$ of this section and of \S\S\ref{sec:24.8}--\ref{sec:24.9},
obtained through Lemma~\ref{lem:5.4} from the fixed operations listed there, is
$o(X^{\delta L_0})$.  Let $X_0\ge h_0^{2/\eta}$ and $X_{i+1}=X_i^{L_0}$.  Since
$\dim\cI_*\le\prod_i\binom{k_i+3}3\le4^k<b$, there is $0\le i<b$ with $W(X_i)=W(X_{i+1})=:W$, and we
put $Z=W\cap\ker\Trk$.  By Lemma~\ref{lem:5.5} choose a prime $\ell\in(X_{i+1}/2,X_{i+1}]$
that splits completely in $F$; if $X_0$ is large, $\ell$ avoids the following finitely many fixed
primes: $2$, $p$, the prime divisors of $a_Ia_J$, of the $a_t$, of the discriminants of the fields
$K_t$, of the degrees $n_{ia}$ and $\deg f_i$, and of the fixed denominators, and the primes at which
$1,I,J,IJ$ fail to span $M_2$ after reduction; and $\ell$ exceeds all the moving pivot norms, which
are $X_i^{O(1)}$.  Put $w=\dim W$, $m=\ell^w$ and $N=m^k$.  Then $1\le w<b$ and $h_0\le\ell^\eta$ for
large $\ell$.  Let $W_\ell$ be the reduction modulo $\ell$ of the saturated lattice of
$\iota^{\otimes k}W$, of dimension $w$, identified with the reduction of the saturated lattice of
$W$ in $E_{\rm mat}(\F_\ell)^{\otimes k}$.

Let $\cL\colon\bigoplus_{i,a}M_2\to E_{\rm mat}$ be $(X_{ia})\mapsto\bigl(\sum_a\theta_{t(i),a}
X_{ia}\bigr)_i$, so that $\cL^{\otimes k}\iota^{\otimes k}=1$; the weights are $\ell$-integral.
Choose any retraction $r$ of $E_{\rm mat}(\F_\ell)^{\otimes k}$ onto $W_\ell$, put
$S_\ell=\ker(r\circ\cL^{\otimes k})\subset L/\ell L$, which is complementary to
$\iota^{\otimes k}W_\ell$ because $r\cL^{\otimes k}\iota^{\otimes k}$ is the identity on $W_\ell$,
and let $S$ be the preimage of $S_\ell$ in $L/NL$; it has index $m$.  The choices of $S$ and $r$ are
made before any receiving place or outgoing embedding is considered.

\begin{lemma}\label{lem:24.13}
Hypothesis~\textup{(i)} of Theorem~\textup{\ref{thm:3.1}} holds for $u$, $h$ and $S$, with
implied constants depending only on the multidegree and the fixed data.
\end{lemma}

\begin{proof}
The tensor $u=\iota^{\otimes k}\mathbf v$ is rational, of complex norm $O(1)$, with numerators and a
common denominator of logarithmic size $O(h_0)$, and $L_v(u)\le\log c_{\max}+O(1)=O(h_0)$ at every
receiving place.  Let $f\ne f'$ in $[0,N)^b$ give the same character of $S$.  As
$S\supseteq\ell L/NL$, $f-f'=(N/\ell)g$ with $g$ integral, $0<\|g\|_\infty<\ell$, and $g$ vanishes on
$S_\ell$.  If $P_g=0$, then, as $\|g\|_\infty<\ell\le X_{i+1}$ and $W(X_{i+1})=W$, the row $g$ kills
$\iota^{\otimes k}\rho(T)Y$ for all $Y\in W$ and all $T$, in particular $\iota^{\otimes k}W$, hence
$W_\ell$; then $g$ kills $S_\ell+\iota^{\otimes k}W_\ell=L/\ell L$, so $\ell\mid g$, which is
impossible.  So $P_g\ne0$, and Lemma~\ref{lem:24.12} gives
$|f(h)-f'(h)|=(N/\ell)|g(h)|\ge2^{-O(h_0+\log m)}$.  The nodes $f(h)$ are bounded by $m^{O(1)}$.  The
Fourier separation of the characters of $S$ and the Vandermonde estimate within each character
block are then exactly as in the proof of Lemma~\ref{lem:5.6}, and give log norm and inverse log
norm $O(m(h_0+\log m))$.
\end{proof}

\subsection{The receiving spaces}
\label{sec:24.8}

\emph{The small correction.}  The vector $\rho(x)\mathbf v$ lies in $W\otimes\Cp$, and
$\Trk\rho(x)\mathbf v=Q(x)/c_{\max}$.  Choose a small spanning vector $Y_s$ of $W$ with
$\Trk(Y_s)\ne0$; then $|\Trk(Y_s)|_p^{-1}\le X_i^{O(1)}$, as in \S\ref{sec:5.6}, and
$\rho(x)\mathbf v-\Trk(\rho(x)\mathbf v)Y_s/\Trk(Y_s)\in Z\otimes\Cp$.  By
Lemma~\ref{lem:24.11}(3) and $|c_{\max}|_p^{-1}\le c_{\max}\le2^{O(h_0)}$,
\begin{equation}\label{eq:24.4}
  \dist_p\bigl(\rho(x)\mathbf v,Z\otimes\Cp\bigr)\le2^{O(h_0+\log X_i)}|P_0(z_{\rm arr})|_p .
\end{equation}
If $Z=0$, the left side is at least $2^{-O(h_0)}$, by a nonzero rational coordinate of $\mathbf v$
and the fixed inverse of $\rho(x)$.  Assume $Z\ne0$.

\emph{The common receiving space.}  For a tuple $\Delta=(\Delta_t)_t$ of matrices, one for each
class, let $\beta_\Delta\colon E_{\rm mat}\to\bigoplus_{i,a}M_2$ be
$(M_i)_i\mapsto\bigl(\Delta_{t(i)}\,\iota_{t(i)}(a)\,M_i\bigr)_{i,a}$, and put
\[
  U_{\rm com}=\operatorname{span}\bigl\{\beta_\Delta^{\otimes k}Y:\ \Delta\in\textstyle\prod_tM_2(k_0),\
  Y\in Z\bigr\}.
\]
By Lemma~\ref{lem:6.1} it is the coefficient span of $\Delta\mapsto\beta_\Delta^{\otimes k}Y_s$ for a
small rational basis $Y_s$ of $Z$, so it is defined over $F_s$, has a basis with the bounds of
\S\ref{sec:24.7} (Lemma~\ref{lem:5.4}(c)), and $U_{\rm com}\otimes K'$ contains
$\beta_\Delta^{\otimes k}Y$ for $\Delta$ over $K'$ and $Y\in Z\otimes K'$, for every field $K'\supseteq
F_s$, including $\Cp$ and $\C$.  For a tuple $(G_t)_t$ of invertible matrices,
$(\bigoplus_{i,a}G_{t(i)})^{\otimes k}\beta_\Delta^{\otimes k}=\beta_{G\Delta}^{\otimes k}$, so
$U_{\rm com}\otimes K'$ is stable under left multiplication by one matrix for each class, common to
all blocks of that class.  The identity arrows give $U_{\rm com}\ne0$.  Let
\[
  U_{\rm ref}=\Bigl(\bigoplus_{i,a}D_{ia}\Bigr)^{-\otimes k}U_{\rm com},
\]
each $D_{ia}$ acting on both columns of its block.  By~\eqref{eq:24.1},
$K_{ia,*}M=D_{ia}^{-1}\mathsf U_t\iota_t(a)x_iM$, so
\[
  K_*^{\otimes k}u=\Bigl(\bigoplus_{i,a}D_{ia}^{-1}\Bigr)^{\otimes k}\beta_{\mathsf U}^{\otimes k}\rho(x)\mathbf
  v,\qquad \mathsf U=(\mathsf U_t)_t,
\]
and $K_*^{\otimes k}u$ lies within a fixed multiple of the right side of~\eqref{eq:24.4} of $U_{\rm
ref}\otimes\Cp$, because $\beta_{\mathsf U}^{\otimes k}(Z\otimes\Cp)\subseteq U_{\rm com}\otimes\Cp$.

Choose a projector $\Pi$ onto $U_{\rm ref}$ through a nonzero pivot minor of the small basis
(Lemma~\ref{lem:5.4}(f)); its archimedean conjugates, local norms and a common denominator are
$X_i^{O(1)}$.  In the variable transport $K$ and one extra scalar $y$ put
\begin{equation}\label{eq:24.5}
  H(K,y)=y\,(\adj K)^{\otimes k}\,\Pi\,K^{\otimes k}u .
\end{equation}

\begin{lemma}\label{lem:24.14}
Hypothesis~\textup{(ii)} of Theorem~\textup{\ref{thm:3.1}} holds for $H$, with
$y_*=\det(K_*)^{-k}$, provided $-\log_2|P_0(z_{\rm arr})|_p\ge m^3$ and $\ell$ is large.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:6.2} applies with the degree $dk+1$ in place of $28k+1$: the coefficients
of $H$ lie in $F$, are products of entries of $\Pi$, of $u$ and of integer coefficients of the
adjugate, so they have archimedean magnitudes $m^{O(1)}$ and joint, common-denominator and
receiving-place sizes $O(h_0+\log m)$; and
$H(K_*,y_*)-u=(K_*^{-1})^{\otimes k}(\Pi-1)K_*^{\otimes k}u$ has $v_0$-adic norm at most
$2^{O(h_0+\log m)}|P_0(z_{\rm arr})|_p\le2^{O(h_0+\log m)-m^3}\le2^{-m^2}$ for large $\ell$, using
$h_0\le\ell^\eta$.
\end{proof}

\begin{lemma}\label{lem:24.15}
For every outgoing embedding $\sigma$ there is a nonzero rational subspace $W'_\sigma\subset
L_\cen\otimes\Q$, whose saturated lattice has a basis with entries at most $\ell^\delta$, such that
$h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,y)$, computed at $\sigma$, lies in $W'_\sigma\otimes\C$ for
every tuple $(K,y)$.
\end{lemma}

\begin{proof}
As $K\adj K=\det(K)\cdot1$, $h'=y\det(K)^k(\tau\Omega_\cen^{-1})^{\otimes k}\Pi K^{\otimes k}u\in
(\tau\Omega_\cen^{-1})^{\otimes k}U_{\rm ref}^\sigma\otimes\C$ for every $(K,y)$.  By
\eqref{eq:24.2}, $\tau\Omega_{E_{ia}^\sigma}^{-1}=L_{ia,\sigma}^{-1}\,\tau\Omega_{A_t^\sigma}^{-1}
\,\sigma(D_{ia})$, so
\[
  (\tau\Omega_\cen^{-1})^{\otimes k}U_{\rm ref}^\sigma
  =\Bigl(\bigoplus_{i,a}L_{ia,\sigma}^{-1}\Bigr)^{\otimes k}
   \Bigl(\bigoplus_{i,a}\tau\Omega_{A_{t(i)}^\sigma}^{-1}\Bigr)^{\otimes k}U_{\rm com}^\sigma
  \subseteq\Bigl(\bigoplus_{i,a}L_{ia,\sigma}^{-1}\Bigr)^{\otimes k}\bigl(U_{\rm com}^\sigma\otimes\C\bigr),
\]
because the middle factor is left multiplication by one matrix for each class, common to all blocks
of the class; this is where one reference curve $A_t$ for each class is used.  The space
$U_{\rm com}^\sigma$ is $U_{\rm com}$ or its conjugate $U_{\rm com}^\gamma$ under the nontrivial
automorphism $\gamma$ of $F_s$ (if $F_s\ne\Q$), and $U_{\rm com}^\gamma$ is the coefficient span of
the conjugate map, in which $\iota_t(a)$ is replaced by $R_t\iota_t(a)R_t^{-1}$ with $R_t=J$ for the
supersingular class and $R_t=1$ for the ordinary classes, whose matrices are rational
(\S\ref{sec:5.2}); and $Z^\gamma=Z$.  The sum $W'_{\rm com}=U_{\rm com}+U_{\rm com}^\gamma$ is
$\Gal(F_s/\Q)$-stable, so it has a rational form (Lemma~\ref{lem:5.4}(d)), and it contains
both.  Put $W'_\sigma=(\bigoplus_{i,a}L_{ia,\sigma}^{-1})^{\otimes k}W'_{\rm com}$; the $L_{ia,\sigma}$
depend only on the restriction of $\sigma$ to $F$, and their inverses have fixed denominators prime
to $\ell$.  By Lemma~\ref{lem:5.4}(b) and (e) its saturated lattice has a basis of size
$X_i^{O(1)}\le\ell^\delta$, by the choice of $L_0$.
\end{proof}

\subsection{One congruence at every pair of embeddings}
\label{sec:24.9}

Fix a receiving place $v$ and an outgoing embedding $\sigma$.  For each $i$ let $\alpha^{(i)}_N$
send the original labels of $E_i$ at $\sigma_0$ to $E_i[N]$, let $s_{i,v}$, $s_{ia,v}$ and $s_{t,v}$
send $E_i[N]$, $E_{ia}[N]$ and $A_t[N]$ to $C_i[N]$, $C_i[N]$ and $C_t^*[N]$ by reduction at $v$ in
the markings, and let $\lambda_{ia,\sigma}$ and $\lambda_{t,\sigma}$ give the labels of $E_{ia}[N]$ and
$A_t[N]$ at $\sigma$.  On the pair of columns $(i,a)$ the matching of \S\ref{sec:3.1} is
$G_0|_{ia}=\lambda_{ia,\sigma}s_{ia,v}^{-1}s_{i,v}\alpha_N^{(i)}$.  Since $\phi_{ia}$ reduces to
$af_i$, $s_{t,v}\phi_{ia}=(af_i)s_{ia,v}$ on $E_{ia}[N]$, and
$L_{ia,\sigma}\lambda_{ia,\sigma}=\lambda_{t,\sigma}\phi_{ia}$; hence
\begin{equation}\label{eq:24.6}
  L_{ia,\sigma}\,G_0|_{ia}=\lambda_{t,\sigma}\,s_{t,v}^{-1}\,(af_i)\,s_{i,v}\,\alpha_N^{(i)} .
\end{equation}

Modulo $\ell$ there is, for each class $t$, an isomorphism $j_t\colon\F_\ell^2\to C_t^*[\ell]$ with
$a\circ j_t=j_t\circ\bar\iota_t(a)$ for every $a\in\mathfrak a_t$, where $\bar\iota_t(a)$ is the reduction
of $\iota_t(a)$ at a prime of $F$ above $\ell$ of residue degree one.  For supersingular $t$, the
reductions of $1,I,J,IJ$ span $M_2(\F_\ell)$, and the action on $C_t^*[\ell]$ is a unital homomorphism
from this simple algebra, so $C_t^*[\ell]$ is its standard module.  For ordinary $t$, $\ell$ splits in
$K_t$ and does not divide $4a_t$, so $\bar\iota_t(I_t)$ has the two distinct roots of $X^2+a_t$ in $\F_\ell$
as eigenvalues; the characteristic polynomial of $I_t$ on the two-dimensional space $C_t^*[\ell]$ is also
$X^2+a_t$ modulo $\ell$ (its determinant is $\deg I_t=a_t$ and its trace is $\trd(I_t)=0$, by the Weil
pairing on $C_t^*[\ell]$, $e(ux,uy)=e(x,y)^{\deg u}$, the $\ell$-adic analogue of the proof of
Lemma~\ref{lem:24.4}(1)), so $I_t$ has the same eigenvalues there, each
once, and matching eigenlines gives $j_t$; the elements of $\mathfrak a_t$ are polynomials in $I_t$.  Put
\[
  F_{0,t}=\lambda_{t,\sigma}s_{t,v}^{-1}j_t,\qquad C_i=\bigl(j_t^{-1}f_is_{i,v}\alpha_N^{(i)}\bigr)^{-1}
  \bmod\ell\qquad(t=t(i)),
\]
the latter an isomorphism because $\ell\nmid\deg f_i$.  Then~\eqref{eq:24.6} gives, modulo
$\ell$,
\begin{equation}\label{eq:24.7}
  L_{ia,\sigma}\,G_0|_{ia}\equiv F_{0,t}\,\bar\iota_t(a)\,C_i^{-1},
\end{equation}
with one $F_{0,t}$ for all blocks of the class $t$ and one $C_i$ for all arrows on the vertex $i$.
The identity is a calculation modulo $\ell$ with the actual finite maps used at level $N$.

\begin{lemma}\label{lem:24.16}
For every receiving place $v$ and outgoing embedding $\sigma$,
$[L_\cen/NL_\cen:S'+W'_{\sigma,N}]\ge\ell$, with the same $S$.
\end{lemma}

\begin{proof}
Since $S\supseteq\ell L/NL$ and the $L_{ia,\sigma}$ are invertible modulo $\ell$, it suffices to show
that $S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}$ is a proper subspace of $L/\ell L$.  By
\eqref{eq:24.7},
$G_0^{-\otimes k}W'_{\sigma,\ell}=\bigl(\bigoplus_{i,a}C_i\bar\iota_t(a)^{-1}F_{0,t}^{-1}\bigr)^{\otimes
k}W'_{{\rm com},\ell}$, and by Lemma~\ref{lem:5.4}(g), applied over $F_s$ at a prime of residue
degree one, and the interpolation argument of Lemma~\ref{lem:6.1} over $\F_\ell$ (valid since the
degree $k$ in each matrix variable is less than $\ell$), $W'_{{\rm com},\ell}$ is spanned by the
reductions of the vectors $\beta_\Delta^{\otimes k}Y$ and $(\beta^\gamma_\Delta)^{\otimes k}Y$ with
$\Delta\in\prod_tM_2(\F_\ell)$ and $Y\in Z_\ell=W_\ell\cap\ker\Trk$.  Take one conjugate, built from
$R_t\iota_t(a)R_t^{-1}$ with $R_t\in\{1,J\}$ as in Lemma~\ref{lem:24.15}.  On the block $(i,a)$, the
pulled-back image of $\Delta_t R_t\bar\iota_t(a)R_t^{-1}M_i$ is
$C_i\,c_{\bar\iota_t(a)}(F_{0,t}^{-1}\Delta_tR_t)\,R_t^{-1}M_i$.  Applying $\cL$ and
Lemma~\ref{lem:24.8} modulo $\ell$ gives, on the vertex $i$,
\[
  \sum_a\theta_{t,a}\,C_i\,c_{\bar\iota_t(a)}(F_{0,t}^{-1}\Delta_tR_t)\,R_t^{-1}M_i
  =C_i\,h_t\,R_t^{-1}M_i,\qquad
  h_t=\pi_t\bigl(F_{0,t}^{-1}\Delta_tR_t\bigr)\in\overline{\mathsf H}_t(\F_\ell),
\]
with one $h_t$ for all vertices of the class $t$, possibly singular.  The same variables $\Delta$
occur in all $k$ slots, so, writing $C=(C_i)_i$, $h=(h_{t(i)})_i$ and $R=(R_{t(i)})_i$, which is
$\mathcal J$ or $1$,
\begin{equation}\label{eq:24.8}
  \cL^{\otimes k}\bigl(G_0^{-\otimes k}W'_{\sigma,\ell}\bigr)\subseteq\operatorname{span}\bigl\{\rho(C)\rho(h)\rho(R^{-1})Y\bigr\}
  \subseteq\rho(C)Z_\ell ,
\end{equation}
because $Z_\ell$ is stable under $\rho(h)$ for $h\in\overline{\mathsf H}(\F_\ell)$ and under
$\rho(\mathcal J^{-1})$: these are the identities~\eqref{eq:24.3} and the stability of $W$, which
are polynomial identities with rational coefficients and survive reduction at the allowed primes.

The space $W_\ell$ is stable under $\rho(G)$ for $G\in M_2(\F_\ell)^n$, because the saturated lattice
of $W$ is stable under integral left multiplication, and $\Trk$ is not zero on $W_\ell$: after
clearing fixed denominators $\mathbf v_Q$ lies in the saturated lattice of $W$, and
$\Trk\rho(T)\mathbf v_Q=Q(T)$, which is not zero modulo $\ell$ (Lemma~\ref{lem:24.11}(2)) and has
degree less than $\ell$ in every variable, so it does not vanish on $M_2(\F_\ell)^n$.  So $Z_\ell$, and
with it $\rho(C)Z_\ell$, is a hyperplane of $W_\ell$.  The retraction $r$ is the identity on $W_\ell$,
so by~\eqref{eq:24.8}
$S_\ell+G_0^{-\otimes k}W'_{\sigma,\ell}\subseteq(r\cL^{\otimes k})^{-1}(\rho(C)Z_\ell)$, which has
codimension one in $L/\ell L$ since $r\cL^{\otimes k}$ maps onto $W_\ell$.  The subgroup $S$ and $r$ were
chosen before $(v,\sigma)$; only $C$ and the $F_{0,t}$ depend on them, and the latter are absorbed by
the variables $\Delta_t$.
\end{proof}

The common scalar unit by which the Fourier relabelling of \S\ref{sec:86} acts on the tensor
labels preserves the subgroup.  With Lemmas~\ref{lem:24.13}, \ref{lem:24.14}, \ref{lem:24.15} and
\ref{lem:24.16}, the three hypotheses of Theorem~\ref{thm:3.1} hold for the data of
\S\ref{sec:24.4}, with implied constants depending only on the multidegree and the fixed
data, as soon as $-\log_2|P_0(z_{\rm arr})|_p\ge m^3$ and $\ell$ is large.  In (iii) the integer tuples
$(K,y)$ with strictly diagonally dominant blocks are among the tuples of Lemma~\ref{lem:24.15}.

\subsection{Proof of Theorem~\ref{thm:24.1}(a) and (b)}
\label{sec:24.10}

\emph{Part (b).}  Let $P_0$ be as in (b), normalized as in \S\ref{sec:24.6}, and treat one of
the finitely many multidegrees at a time.  If $Z=0$, \eqref{eq:24.4} gives
$-\log|P_0(z_{\rm arr})|_p\le O(h_0+\log X_i)$.  Otherwise, if $-\log_2|P_0(z_{\rm arr})|_p\ge m^3$, the
data satisfy (i)--(iii) of Theorem~\ref{thm:3.1} at the prime $\ell$, which is impossible once
$\ell>\ell_0$.  Take $X_0=\max(X_{00},h_0^{2/\eta})$ with a fixed $X_{00}\ge X_F$
(Lemma~\ref{lem:5.5}) so large that $X_0/2>\ell_0$ and all requirements above that $\ell$ be
large hold.  Then $-\log_2|P_0(z_{\rm arr})|_p<m^3$, and $m\le X_{i+1}^w\le X_b^b=X_0^{bL_0^b}$, so
$-\log_2|P_0(z_{\rm arr})|_p<\max(X_{00}^{3bL_0^b},h_0^{6bL_0^b/\eta})$.  As $h_0=2+h\le3(1+h)$, this is
the bound of (b), with $A_{\rm b}$ the maximum of $6bL_0^b/\eta$ over the finitely many multidegrees.  The
same argument shows $P_0(z_{\rm arr})\ne0$: if $P_0(z_{\rm arr})=0$, the hypothesis
$-\log|P_0(z_{\rm arr})|_p\ge m^3$ holds for every choice of $X_0$, and a large $X_0$ gives a
contradiction; when $Z=0$, \eqref{eq:24.4} gives one directly.

\emph{Part (a).}  A polynomial over $k_0$ that vanishes at $z_{\rm arr}$ but not on $V_{\mathfrak A}$
would contradict (b), after multiplying its coefficients by a common integer to make them algebraic
integers of bounded degree.  So the ideal of $z_{\rm arr}$ over $k_0$ is the ideal of $V_{\mathfrak A}$.
In the polynomial ring on the entries of the $Z_f$ and the $T_i$, the equations $\det
T_i=\varepsilon_i$ make every $T_j^{-1}=\adj(T_j)/\varepsilon_j$ polynomial, so the equations $T_jZ_f=B_fT_i$
express each $Z_f$ uniquely as a polynomial in the $T_i$; the quotient ring is the coordinate ring of
$\mathcal D$, a domain.  The ideal so generated is therefore prime, it is the ideal of the graph of
$\Phi|_{\mathcal D}$, and its intersection with the ring of the $Z_f$, the elimination ideal, is the
ideal of the closure of the image, $V_{\mathfrak A}$, which is irreducible.  The same computation can
be made one connected component at a time.  \qed

\subsection{The transcendence degree and the linear rank}
\label{sec:24.11}

\begin{lemma}\label{lem:24.17}
$\dim V_{\mathfrak A}=3n-\sum_cs_c$.
\end{lemma}

\begin{proof}
For $T,T'\in\mathcal D$ put $h_i=T'_iT_i^{-1}\in\SL_2$.  Then $\Phi(T')=\Phi(T)$ if and only if
$h_j^{-1}B_fh_i=B_f$, that is $h_j=B_fh_iB_f^{-1}$, for every arrow $f\colon i\to j$; the matrix $B_f$ is
invertible since $f\ne0$.  In each connected component the spanning tree determines every $h_i$ from
$h_{i_c}$, traversing backward arrows through $B_f^{-1}$, and the remaining arrows and the loops impose
exactly that $h_{i_c}$ commutes with the matrices of the return maps, that is with
$\iota_t(D_c)$ conjugated into the frame of the root.  In the ordinary case $D_c$ is $\Q$ or the
quadratic field $\mathsf B_t$.  In the supersingular case, if $D_c$ contains a nonscalar element it
contains the quadratic field $K'=\Q(b)$ it generates, and if it contains an element $b'\notin K'$, the
left $K'$-lines $K'$ and $K'b'$ are independent, since $\mathsf B_t$ is a division algebra, so $D_c$ has
dimension four.  So $D_c$ is $\Q$, a quadratic field or a quaternion algebra, and the centralizer of
its matrices in $\SL_2$ is $\SL_2$, a one-dimensional torus or the two scalars $\pm1$, of dimension
$s_c=3$, $1$, $0$.  Every nonempty fibre of $\Phi|_{\mathcal D}$ is a translate of this product of
centralizers, of dimension $\sum_cs_c$, and $\mathcal D$ is irreducible of dimension $3n$; the fibre
dimension theorem gives $\dim V_{\mathfrak A}=3n-\sum_cs_c$.
\end{proof}

\begin{lemma}\label{lem:24.18}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For an arrow $g\colon j\to i$, the entries of $\Phi(T)_g$ are, on $\mathcal D$, fixed linear
  combinations of the entries of $\Phi(T)_{g^\vee}$, where $g^\vee\colon i\to j$ is the dual.
\item The $k_0$-span of $1$ and the coordinate functions of $\Phi$ on $\mathcal D$ has dimension
  $1+4\sum_{i<j}d_{ij}+3\sum_ie_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $B_g^{-1}=B_{g^\vee}/\deg g$, because $g^\vee g=\deg g$ and $f\mapsto B_f$ is compatible with
composition, so $T_i^{-1}B_gT_j=(T_j^{-1}B_g^{-1}T_i)^{-1}$ is the inverse of $\Phi(T)_{g^\vee}/\deg g$,
a matrix of constant determinant $\varepsilon_i\deg(f_j)/(\varepsilon_j\deg(f_i)\deg g)$; its inverse is the adjugate divided by this
constant, and the adjugate of a $2\times2$ matrix is linear in its entries.  This holds for degrees
divisible by $p$.

(2) The group $\{\pm1\}^n$ acts on $\mathcal D$ by sign changes, and the coordinate functions of an
arrow $i\to j$ transform by the character $s\mapsto s_is_j$; loops and constants have the trivial
character.  Distinct unordered pairs $\{i,j\}$, $i\ne j$, give distinct nontrivial characters, so the
span is the direct sum of its isotypic parts.  By (1), the part of $\{i,j\}$ is spanned by the
coordinates of $\Phi(T)_f$ for $f$ in a $\Q$-basis $f_1,\dots,f_{d_{ij}}$ of the arrows $i\to j$ and the
duals of the arrows $j\to i$.  The matrices $B_{f_r}$ are linearly independent over $k_0$: composition
with a fixed nonzero quasi-inverse identifies the Hom space with $\mathsf B_t$, and $\iota_t$ stays
injective after extension of scalars to $k_0$ (it is a split matrix algebra or the regular
representation of a field).  Suppose $\sum_r\tr(\Lambda_rT_j^{-1}B_{f_r}T_i)=0$ on $\mathcal D$ for
matrices $\Lambda_r$.  The operators $M\mapsto T_j^{-1}MT_i$, $T\in\mathcal D$, span
$\End_{k_0}(M_2)$: as $T_i$ and $T_j$ vary independently, $T_j^{-1}$ and $T_i$ run through scalar
multiples of $\SL_2(k_0)$, which spans $M_2(k_0)$ (diagonal and unipotent matrices give all matrix
units), and the span of the operators $M\mapsto AMB$ with $A$ and $B$ in spanning sets of $M_2$ is
$M_2\otimes M_2^{\rm op}=\End(M_2)$.
Hence $\sum_r\tr(\Lambda_r\Psi(B_{f_r}))=0$ for every linear map $\Psi$, and since the $B_{f_r}$ are
independent, $\Psi$ can send them to arbitrary matrices; so all $\Lambda_r=0$.  This part has
dimension $4d_{ij}$.

For the trivial character: the scalar part of a loop $f\colon i\to i$ is the constant $\frac12\trd(f)$.
On traceless matrices $\SL_2$ acts by conjugation with the three distinct weights of the diagonal torus
on $E_{12}$, $\operatorname{diag}(1,-1)$ and $E_{21}$; linear combinations of the diagonal actions give
the three weight projections, and composing them with upper and lower unipotent actions gives nonzero
maps between consecutive weights in both directions, whose products give every elementary map.  So the
operators $M\mapsto T_i^{-1}MT_i$ span $\End(\mathfrak{sl}_2)$, and, as above, the traceless parts of
a $\Q$-basis of the $e_i$-dimensional space of traceless loops at $i$ give $3e_i$ independent functions.
Contributions of different vertices are independent: varying only $T_i$ and subtracting the values at a
fixed $T_i$, all other vertices and the constants drop out, and the span of the differences of the
operators is a nonzero two-sided ideal of $\End(\mathfrak{sl}_2)$, hence all of it.  The constant
contributes $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:24.1}(c)} and \textup{(d)}]
By (a), $k_0(z_{\rm arr})$ is the function field of $V_{\mathfrak A}$, so (c) is
Lemma~\ref{lem:24.17}.  A linear relation over $k_0$ among $1$ and the entries of $z_{\rm arr}$ is
a polynomial of degree one vanishing at $z_{\rm arr}$, hence, by (a), on $V_{\mathfrak A}$, hence on
$\Phi(\mathcal D)$; so (d) is Lemma~\ref{lem:24.18}(2).
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:24.2}}]
(1) For two vertices and a basis of the Hom space $1\to2$ there are no loops and
$d_{12}=d$, so (d) gives $1+4d=9$ or $17$.  The graph is connected.  The return maps at the root $1$
are $f_r^{-1}f_{r'}$; in the ordinary case they generate the field $\mathsf B_t$, since two independent
arrows $f_1,f_2$ give the nonscalar return $f_1^{-1}f_2$, so $s=1$ and the transcendence degree is
$6-1=5$; in the supersingular case three independent arrows already give returns $A=f_1^{-1}f_2$ and
$B=f_1^{-1}f_3$ with $B\notin\Q(A)$, which generate the quaternion algebra, so $s=0$ and the
transcendence degree is $6$.  No hypothesis on $p$ or on ramification was used.

(2) With $r$ independent arrows the return algebra is $\Q$ for $r=1$, a quadratic field for $r=2$ and
the quaternion algebra for $r=3,4$, giving $6-3$, $6-1$, $6$, $6$.  In the supersingular case, with
$A,B$ as in (1), the four elements $1,A,B,AB$ form a $\Q$-basis of $\End^0(C_1)$, by the independent
left lines $\Q(A)$ and $\Q(A)B$; every arrow $f\colon1\to2$ is $f_1(c_0+c_1A+c_2B+c_3AB)$ with rational
$c_\nu$, and its reading is the reading of $f_1$ times the corresponding combination of products of the
readings of $A$ and $B$, which are the products of the reading of $f_1$, inverted, with those of $f_2$
and $f_3$; the inverse is the adjugate divided by an algebraic determinant.

(3) With all endomorphisms and all Hom spaces in the list, the components of the graph are the special
isogeny classes, and the loops at the root span its endomorphism algebra, so $D_c=\mathsf B_t$ and
$s_c=1$ for an ordinary class and $0$ for the supersingular class.

(4) For $n=1$ and a basis of $\End^0(C_1)$: $s=1$, $e_1=1$ in the ordinary case and $s=0$, $e_1=3$ in the
supersingular case, giving $(2,4)$ and $(3,10)$.  For three vertices in one class with bases of the three
Hom spaces $i\to j$, $i<j$, and no loops: $d_{ij}=2$, respectively $4$, so the linear dimension is
$1+12\cdot2=25$, respectively $1+12\cdot4=49$; the return algebra at a root is the full algebra, so the
transcendence degree is $9-1=8$, respectively $9$.
\end{proof}

\subsection{Curves satisfying the hypotheses}
\label{sec:24.12}

\begin{proposition}\label{prop:24.19}
Let $\bar C$ be an elliptic curve over $\Fpbar$ and $r\ge1$.  There are elliptic curves
$E_1,\dots,E_r$ over $k_0$ without complex multiplication, pairwise nonisogenous over $k_0$, with good
reduction at the place of $k_0\hookrightarrow\Cp$ and special fibres all isomorphic to $\bar C$; in
particular their reductions all have the reduction type, ordinary or supersingular, of $\bar C$.
This holds for every $p$, including $p=2$ and $p=3$.
\end{proposition}

\begin{proof}
Choose a finite field $\F_{p^s}$ over which $\bar C$ has a smooth generalized Weierstrass model, and a
number field $F'\subset k_0$ whose place $w_0$ induced by $k_0\hookrightarrow\Cp$ has residue field $\F_{p^s}$; for
instance $F'=\Q(\zeta_{p^s-1})$, which is Galois over $\Q$, so that every place of it above $p$ has residue field
$\F_{p^s}$.  Choose $r$ distinct places $w_1,\dots,w_r$ of $F'$ of residue
characteristic greater than $3$, not above $p$.  For each $\nu$ prescribe: at $w_0$, a model congruent to
the given one, which is an open condition on the five coefficients, also at $2$ and $3$, and gives good
reduction with special fibre $\bar C$; at $w_\nu$, a smooth curve with $v_{w_\nu}(j)<0$, for instance a
Legendre curve $y^2=x(x-1)(x-\lambda)$ with $v(\lambda)>0$, which is an open condition; at $w_\mu$,
$\mu\ne\nu$, $\mu\ge1$, a model with good reduction, also open.  Weak approximation in $F'$ realizes all
these conditions on the coefficients of a curve $E_\nu$ over $F'$.  Each $E_\nu$ has nonintegral
$j$-invariant at $w_\nu$, so it has no complex multiplication: a curve with complex multiplication has potential good
reduction at every finite place \cite[\S5, Theorem~6(a)]{ST68}, and a curve with good reduction over
a finite extension has integral $j=c_4^3/\Delta$ there, computed on an integral model with unit
discriminant.  Potential good reduction at a place is preserved by isogeny, by the criterion of
N\'eron, Ogg and Shafarevich \cite[\S1, Theorem~1 and Corollary~2]{ST68}, and for an elliptic curve
it forces the integrality of $j$ at that place; $E_\nu$ has potentially bad reduction at $w_\nu$ and good reduction at
$w_\mu$ for $\mu\ne\nu$, so $E_\nu$ and $E_\mu$ are not isogenous over $k_0$.
\end{proof}

\section{Products of elliptic curves: the homogeneous space, and isogeny packets}
\label{sec:25}

This section concerns the tensor category generated by the first cohomology of a product of
elliptic curves, in the framework of \S\ref{sec:2.10}.  Section~\ref{sec:25.1} computes its
homogeneous space $\cH_M$ for an arbitrary product; its dimension depends on the reduction types.
Section~\ref{sec:25.2} proves, without Theorem~\ref{thm:3.1}, that a nonzero
special homomorphism between two nonisogenous supersingular curves without complex multiplication
never has an algebraic matrix; this is also a consequence of Corollary~\ref{cor:24.2}(1), since
an algebraic matrix for a nonzero $u$ would give a nontrivial $k_0$-linear relation among $1$ and the
sixteen entries of the readings of a basis of $\Hom(C_1,C_2)\otimes\Q$, whose span has dimension $17$;
and the proof here uses neither the exclusion theorem nor the period inputs of
\S\S\ref{sec:2.3}--\ref{sec:2.5}.  Section~\ref{sec:25.3} uses it to show that a rational
special class with algebraic comparison vector lifts, on products of curves with supersingular
reduction, and, with Corollary~\ref{cor:26.7}, on every product (Corollary~\ref{cor:26.8}).

\subsection{The homogeneous space of a product}
\label{sec:25.1}

Let $M=\bigoplus_\nu h^1(E_\nu)$ for finitely many elliptic curves $E_\nu$ over $k_0$ with good
reduction.  Removing repeated factors and replacing factors by isogenous ones does not change the
category $\langle M\rangle$, so we may and do assume that the $E_\nu$ are pairwise nonisogenous over
$k_0$.  Let $a_s$ and $b_s$ be the numbers of factors without, respectively with, complex
multiplication and with supersingular reduction.  Index the distinct ordinary special isogeny classes
that occur by $c=1,\dots,t$, and let $u_c$ and $e_c$ be the numbers of factors without, respectively
with, complex multiplication whose reduction lies in the class $c$.  Then $e_c\in\{0,1\}$: an ordinary
special endomorphism algebra is an imaginary quadratic field, a CM field of a factor reducing into the
class $c$ embeds into it and so equals it, and elliptic curves in characteristic zero with the same CM
field are isogenous.  Put $a=a_s+\sum_cu_c$ and $b=b_s+\sum_ce_c$, and let $K_1,\dots,K_b$ be the CM
fields of the CM factors.

\begin{lemma}\label{lem:25.1}
Two ordinary elliptic curves over $\Fpbar$ are isogenous if and only if their endomorphism fields are
equal.
\end{lemma}

\begin{proof}
If they are isogenous, conjugation by an isogeny identifies the rational endomorphism algebras.
Conversely let the two curves have the same field $K'$.  Descend both to a finite field $\F_q$ over which
their endomorphisms are defined, and let $\pi_1,\pi_2\in K'$ be their Frobenius endomorphisms, with
$\pi_i\bar\pi_i=q$.  By ordinarity $p$ splits in $K'$, and the ideal $(\pi_i)$ is a power of one of the
two primes above $p$; after replacing $\pi_2$ by $\bar\pi_2$, the ideals $(\pi_1)$ and $(\pi_2)$ are
equal, so $\pi_1/\pi_2$ is a unit of the imaginary quadratic field $K'$, hence a root of unity.  After a
finite extension of $\F_q$, $\pi_1=\pi_2$, the two curves have the same characteristic polynomial of
Frobenius, and they are isogenous by Tate's isogeny theorem over finite fields
\cite[Main Theorem, p.~134]{Tat66}, \cite[Chapter~II, Theorem~2.1]{Mil08}.
\end{proof}

\begin{proposition}\label{prop:25.2}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The motivic group $G_\dR(M)$ of $\langle M\rangle$ is, over $k_0$,
  \[
    G=\Bigl\{(g_i,z_j)\in\GL_2^a\times\prod_{j=1}^b\operatorname{Res}_{K_j/\Q}\mathbb G_m:\
      \det g_i=N_{K_j/\Q}z_j=\nu\ \text{for one}\ \nu\Bigr\},
  \]
  of dimension $1+3a+b$.
\item $M$ is unramified above $p$ in the sense of \cite[Definition~7.6]{AF25} if and only if $p$ is
  unramified in every $K_j$.
\item Let $s=1$ if a supersingular factor occurs and $s=0$ otherwise.  After the choice of
  identifications of the realizations within each special isogeny class, the group $G_\crys(M)$ is the
  group of elements acting by one common scalar $r$ on all supersingular factors and, on each ordinary
  class $c$, by one common pair $\operatorname{diag}(v_c,w_c)$ in the eigenbasis of the special
  endomorphisms, with $v_cw_c=\nu$ for all $c$ and $r^2=\nu$ if $s=1$.  It is connected of dimension
  $1+t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The polarizations and the endomorphisms of the $E_\nu$ over $k_0$ are algebraic classes, so
$G_\dR(M)$ lies in $G$; the Mumford--Tate group lies in the motivic group, because it fixes all
Hodge classes and hence all algebraic classes, so it suffices to show that the Mumford--Tate group is
$G$.  On a factor without complex multiplication the Hodge group is $\SL_2$: a proper connected reductive
subgroup of $\SL_2$ is a torus or trivial and would have a larger commutant, while the rational Hodge
endomorphisms of an elliptic curve are its endomorphisms, which are $\Q$.  The derived group therefore
projects onto each simple factor; a proper subdirect product of these simple Lie algebras contains a
diagonal between two factors, whose isomorphism of projective two-dimensional representations is inner,
and, by the equality of determinants and connectedness, identifies the two Hodge representations; this
would give an isogeny between the two factors, which has been excluded.  For the CM part, after removing
the common weight the cocharacter directions transform under the distinct quadratic characters of the
distinct fields $K_j$; the Hodge cocharacter has a nonzero component in each direction, and its Galois
translates span all of them, by the linear independence of distinct characters in characteristic zero.
The common weight adds one dimension.  No disjointness of the fields $K_j$ is used.  The derived group
and this torus give $G$, and $\dim G=1+3a+b$.

(2) By \cite[Definitions~7.4 and~7.6]{AF25} one must test every rational object $N$ of $\langle M\rangle$
whose endomorphism algebra is a number field of degree $\operatorname{rank}N$.  Each $h^1(E_j)$ of CM
type is such an object, with field $K_j$, which proves necessity.  Conversely, for such an $N$ the
realization is of rank one over its field, so the motivic action commutes with a commutative algebra of
full rank and factors through the abelian quotient of $G$, which splits over $K_1\cdots K_b$.  Over this
splitting field the commutant of a representation of the split torus is a product of matrix algebras on
the weight multiplicity spaces; commutativity of the field and full rank force all multiplicities to be
one, so the field splits over $K_1\cdots K_b$.  A compositum of fields unramified at $p$ is unramified at
$p$.

(3) The centralizer of the quaternion algebra on the supersingular block is scalar, and the
special cross-isogenies force one common scalar on the whole block; on an ordinary class the special
endomorphism algebra acts through the split quadratic algebra, whose centralizer is diagonal in the
eigenbasis, and the cross-isogenies force one common pair on the class.  The polarizations give the
conditions on $\nu$.  So $G_\crys(M)$ lies in the displayed group, which is connected of dimension $1+t$,
with parameters $\nu,v_1,\dots,v_t$ if $s=0$ and $r,v_1,\dots,v_t$ if $s=1$.  Conversely, choose a finite
field of definition of the special fibres; every algebraic cycle on a power of the special fibre is
defined over a finite extension, so the identity component of the Zariski closure of the powers of
Frobenius fixes every special class and lies in $G_\crys(M)$.  The normalized ordinary Frobenius ratios
$\pi_c/\bar\pi_c$ lie in the distinct ordinary quadratic fields and satisfy no nontrivial multiplicative
relation modulo roots of unity: applying the valuations above $p$ in the compositum to a relation gives,
up to nonzero factors, a linear relation among the distinct quadratic characters of these fields, which
are linearly independent.  The common weight is independent of these ratios, as the archimedean absolute
values of the Frobenius eigenvalues show, and the normalized supersingular Frobenius has finite order.  So
this Frobenius torus has dimension $1+t$, and $G_\crys(M)$ is the displayed group.
\end{proof}

\begin{theorem}\label{thm:25.3}
Let $T\subset\SL_2$ be the diagonal torus.  Put $S_s=(\SL_2^{a_s}\times\mathbb
G_m^{b_s})/\mu_2^{\rm diag}$ if $a_s+b_s>0$ and $S_s=\Spec k_0$ otherwise, and for each ordinary class
$c$ put $X_c=\SL_2^{u_c}$ if $e_c=1$ and $X_c=\SL_2^{u_c-1}\times(\SL_2/T)$ if $e_c=0$.  Then, over
$k_0$,
\[
  \cH_M\cong S_s\times\prod_{c=1}^tX_c ,
\]
and $\SL_2/T$ is the variety of ordered pairs of distinct lines in a plane.  In particular $\cH_M$ is
geometrically irreducible and
\[
  \dim\cH_M=3a+b-t .
\]
Consequently $\trdeg_{k_0}\cP_p(\langle M\rangle)\le3a+b-t$, with equality if and only if the point of
$\cH_M$ defined by the crystalline comparison is generic.
\end{theorem}

\begin{proof}
By \cite[Theorems~4.4, 6.3 and~6.4]{AF25}, $\cH_M=G_\dR(M)/G_\crys(M)$ after a choice of a
$k_0$-point, which exists over the algebraically closed field.  The common weight $\nu$ is surjective on both
groups of Proposition~\ref{prop:25.2}, so $\cH_M=G^1/G_\crys^1$, where the superscript denotes the
kernel of $\nu$: $G^1=\SL_2^a\times\mathbb G_m^b$ over $k_0$, and $G_\crys^1$ is the product of
$\mu_2^{\rm diag}$ on the supersingular factors (if $s=1$) and, for each ordinary class, the torus
$\{\operatorname{diag}(v,v^{-1})\}$ acting simultaneously on the factors of the class.  On a class with a
CM factor this torus acts simply transitively on the CM coordinate, so each orbit has a unique
representative with CM coordinate $1$, leaving $u_c$ independent $\SL_2$-frames.  On a class without CM
factor the quotient is $\SL_2^{u_c}/T^{\rm diag}$, and
$(g_1,\dots,g_u)\mapsto(g_1g_u^{-1},\dots,g_{u-1}g_u^{-1},g_uT)$ identifies it with
$\SL_2^{u_c-1}\times\SL_2/T$.  The ordinary tori already contain their scalar signs, and the remaining
sign acts simultaneously on the supersingular factors, which gives $S_s$.  Finally $gT\mapsto(gL_1,gL_2)$,
for the two coordinate lines $L_1,L_2$, identifies $\SL_2/T$ with $\mathbf P^1\times\mathbf
P^1\setminus\Delta$.  All factors are irreducible, of dimensions $3a_s+b_s$ and $3u_c+e_c-1$, whose sum
is $3a+b-t$.  The last assertion is \cite[Proposition~6.10]{AF25} and \cite[Proposition~8.4(1)(c)]{AF25}
for the irreducible variety $\cH_M$.
\end{proof}

\begin{remark}\label{rem:25.4}
The curve $y^2=x^3-x$ has good reduction at $5$, complex multiplication by $\Q(i)$, in which $5$ splits,
and ordinary reduction, with eight points over $\F_5$.  Here $a=0$, $b=t=1$, so $\cH_{h^1(E)}$ is a point
and $\trdeg_{k_0}\cP_p(\langle h^1(E)\rangle)=0$.  The same holds at every prime $p$ for an elliptic curve
with complex multiplication by the maximal order of $\Q(\sqrt{1-4p})$: the polynomial $X^2-X+p$ has two
distinct roots modulo $p$, also for $p=2$, and $p$ does not divide the index
of $\Z[(1+\sqrt{1-4p})/2]$ in the maximal order, whose square divides $1-4p$, so $p$ splits, and the reduction is ordinary by Deuring's
criterion, in the form of \cite[Theorem~1.1]{Bla14}.  The curve $y^2=x^3-x+5$ has the same reduction at $5$ and
$j$-invariant $-6912/671$, which is not integral, so it has no complex multiplication; for it $a=t=1$,
$b=0$ and $\dim\cH_{h^1(E)}=2$.
\end{remark}

\begin{proposition}\label{prop:25.5}
Let $Z_M$ be the Zariski closure over $k_0$ of the comparison point in $\cH_M$, and $d=3a+b-t$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $d=0$ exactly when every factor has complex multiplication and ordinary reduction, or $M=0$; then
  $\trdeg_{k_0}\cP_p(\langle M\rangle)=0$.
\item If $d>0$, then $1\le\dim Z_M\le d$, for good models over arbitrary finite extensions of $\Q_p$.  In
  particular $\trdeg_{k_0}\cP_p(\langle M\rangle)=d$ when $d=1$, which happens exactly when, after
  removing repetitions, there is one supersingular CM factor and the other factors, if any, are CM with
  ordinary reduction.
\item Let $E_1,E_2$ be nonisogenous over $k_0$, at least one of them with complex multiplication, both
  with good reduction.  Then every nonzero special quasi-isogeny $u\colon C_1\to C_2$ has a comparison
  matrix with an entry outside $k_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Theorem~\ref{thm:25.3}, each non-CM factor contributes at least $2$ to $d$ and each supersingular
CM factor $1$, and $d=0$ leaves only ordinary CM factors; then $\cH_M$ is a point.

(2) The upper bound is Theorem~\ref{thm:25.3}.  If $d>0$, there is a non-CM factor or a supersingular CM
factor.  A non-CM factor has a nonscalar special endomorphism, which does not specialize from
$\End^0(E)=\Q$; a supersingular CM factor has a quaternionic special endomorphism outside its quadratic
field.  By Theorem~\ref{thm:37.1}, applied to that factor, the crystalline matrix of this endomorphism has
an entry not in $k_0$, hence transcendental; it is a $p$-adic period of the object $\End(h^1(E))$ of
$\langle M\rangle$, so $\dim Z_M\ge1$.  Theorem~\ref{thm:37.1} allows arbitrary ramification, and its proof in Part~\ref{part:VIII} does not use
Sections~\ref{sec:24}--\ref{sec:26}.  For $d=1$,
irreducibility gives equality, and the description of the case $d=1$ follows from the dimension count.

(3) If the matrix of $u$ were algebraic, conjugating a nonscalar endomorphism of the CM factor, say $E_1$,
by $u$ would give a nonscalar special endomorphism $ueu^{-1}$ of $C_2$ with algebraic matrix, which by
Theorem~\ref{thm:37.1} specializes from $\End^0(E_2)$.  This is impossible if $E_2$ has no complex
multiplication, and if it has, the two CM fields coincide and $E_1$, $E_2$ are isogenous.  If only $E_2$ has
complex multiplication, use $u^{-1}$.
\end{proof}

\subsection{Special homomorphisms between two supersingular curves}
\label{sec:25.2}

\begin{theorem}\label{thm:25.6}
Let $E_1,E_2$ be elliptic curves over $k_0$ without complex multiplication, not isogenous over
$k_0$, with good supersingular reduction $C_1,C_2$ at the place of $k_0\hookrightarrow\Cp$, over good
models over arbitrary finite extensions of $\Q_p$.  For every nonzero $u\in\Hom(C_1,C_2)\otimes\Q$ the
crystalline pull-back $A(u)\colon H^1_\dR(E_2)\otimes\Cp\to H^1_\dR(E_1)\otimes\Cp$, read in algebraic
de Rham bases through the comparisons of Berthelot and Ogus, has an entry not in $k_0$.
\end{theorem}

The hypotheses are needed: for $E_1=E_2$ and $u=1$ the matrix is the identity, and for the reduction of
an isogeny over $k_0$ it is algebraic; Proposition~\ref{prop:25.5}(3) treats the case of a CM
partner.

\emph{Classical inputs and conventions for the proof.}  Besides standard facts on elliptic curves we use:
Serre's open image theorem \cite[\S4.4, Th\'eor\`eme~3, p.~299]{Ser72}; Faltings's isogeny theorem and
the semisimplicity of rational Tate modules over number fields \cite{Fal83},
\cite[Chapter~IV, Theorems~1.2 and~1.3]{Mil08}; full faithfulness of the
crystalline Dieudonn\'e functor on crystalline representations, Tate's full faithfulness for
$p$-divisible groups over a complete discrete valuation ring of mixed characteristic, and Serre--Tate
deformation theory, in the forms of \cite[Corollary~6.2.3 and its proof]{ScW13} and
\cite[Theorem~3.3 and \S3]{Con04}; the lifting of $p$-power multiples of homomorphisms along nilpotent thickenings
\cite[Lemma~1.1.3]{Kat81ST}; the comparison of Berthelot and Ogus and the functoriality and horizontality
of the crystalline trivialization on a good deformation disc, in the form of
\cite[Setup~1.6, Theorems~4.16 and~4.21, \S4.7]{MP12}, which allows any ramification index; Deuring's
description of supersingular curves \cite{Deu41} (see Lemma~\ref{lem:24.3}(1)): the endomorphism
algebra is the quaternion algebra ramified at $p$ and $\infty$, there are finitely many supersingular curves \cite[Theorem~13.16]{Sut22}, and the integral Hom
groups between them are positive definite quadratic lattices of rank four for the degree (the degree
$f\hat f$ is positive for $f\ne0$, and $\Hom^0$ between two supersingular curves has dimension four by
Lemma~\ref{lem:24.3}(1)); the monodromy matrices of the Legendre family \cite[Lemma~16]{Sti15},
from which Zariski density in $\SL_2$ follows as shown where it is used; V\'elu's formulas \cite{Vel71}; the integral modular polynomial
\cite[pp.~1 and~4]{BP22}; and Poisson summation.

The degree of $u$ may be divisible by $p$; all other isogenies in the proof have degree prime to $p$.  We
write $V_i=H^1_\dR(E_i)$, $\Lambda_i\subset V_i$ for the Hodge line, and $D=\End^0(C_1)$.

\begin{namedthm}{Proximity lemma}
Let $\cO$ be a complete discrete valuation ring of characteristic zero with residue field
$\Fpbar$ and uniformizer $\pi$, for instance the completion of the maximal unramified extension
of the ring of integers of a finite extension of $\Q_p$; let $\cE$ be an elliptic curve over
$\cO$ with special fibre $C$, and let $k\ge1$.  Let $\mu\in\End(C)$ have degree prime to $p$, and suppose that
\[
  \mu=c+p^{k-1}\varepsilon,\qquad c\in\Z,\ p\nmid c,\ \varepsilon\in\End(C).
\]
Let $K\subset\cE$ be the finite \'etale subgroup lifting $\ker\mu$, and mark the special fibre
of $\cE/K$ by the isomorphism $C/\ker\mu\cong C$ induced by $\mu$.  Then $\cE/K$ and $\cE$ are
isomorphic modulo $\pi^k$ as deformations of $C$.  The exponent $k-1$ does not depend on $c$.
\end{namedthm}

\begin{proof}
Put $R_j=\cO/\pi^j$.  We show by induction on $j$ that $p^{j-1}\varepsilon$ lifts to an
endomorphism $\varepsilon_j$ of $\cE\otimes R_j$; for $j=1$ there is nothing to prove.  Let
$\varepsilon_j$ be given.  The thickening $R_{j+1}\to R_j$ has kernel $\pi^jR_{j+1}$, of square
zero and killed by $p$.  On an affine open cover choose morphisms to $\cE\otimes R_{j+1}$
lifting $\varepsilon_j$, by smoothness.  Two lifts on an overlap differ, for the group law, by
a morphism that is zero modulo $\pi^j$, that is, by a section of the tangent space at zero
tensored with the ideal; multiplication by $p$ acts on such sections by $p$, hence by zero.
So the composites of the local lifts with $[p]$ agree on overlaps and glue to a morphism
$\varepsilon_{j+1}$ lifting $p\varepsilon_j$; the same argument on the product, applied to the
difference between a local lift of $\varepsilon_j(x+y)$ and of $\varepsilon_j(x)+\varepsilon_j(y)$,
shows that $\varepsilon_{j+1}$ is a homomorphism.  (This is the argument of
\cite[Lemma~1.1.3]{Kat81ST}; there an integer kills the whole ring, while here only the ideal
$\pi^jR_{j+1}$ is killed by $p$ and has square zero, which is what the argument uses.)

Now $\widetilde\mu=c+\varepsilon_k$ is an endomorphism of $\cE\otimes R_k$ lifting $\mu$.  It
is an isogeny of degree $\deg\mu$, prime to $p$, so its kernel is a finite \'etale subgroup of
$\cE\otimes R_k$ lifting $\ker\mu$, and it equals $K\otimes R_k$, because a finite \'etale
subgroup of the finite \'etale group scheme $\cE[\deg\mu]\otimes R_k$ is determined by its
special fibre.  Hence $\widetilde\mu$ induces an isomorphism $(\cE/K)\otimes R_k\to\cE\otimes
R_k$, whose special fibre is the isomorphism $C/\ker\mu\to C$ induced by $\mu$.
\end{proof}

\begin{namedthm}{Formal gluing lemma}
Let $\cO$ be a discrete valuation ring, $X\to\Spec\cO$ a smooth proper curve with geometrically
connected fibres, and $P_1,\dots,P_r$ disjoint sections, $r\ge1$; then
$U_0=X\smallsetminus\bigcup_kP_k$ is affine.  Let $z_k$ be
a local equation of $P_k$, and put $\widehat\cO_k=\cO[[z_k]]$, the completion of $X$ along
$P_k$, and $\widehat K_k=\cO((z_k))=\widehat\cO_k[1/z_k]$.  Then $H^1_\dR(X/\cO)$ is the first
cohomology of the total complex of
\begin{equation*}\tag{FG}\label{eq:FG}
  \begin{array}{ccc}
   \cO(U_0)\oplus\bigoplus_k\widehat\cO_k&\longrightarrow&\bigoplus_k\widehat K_k\\[2pt]
   \big\downarrow{\scriptstyle d}&&\big\downarrow{\scriptstyle d}\\[2pt]
   \Omega^1(U_0)\oplus\bigoplus_k\widehat\cO_k\,dz_k&\longrightarrow&\bigoplus_k\widehat K_k\,dz_k ,
  \end{array}
\end{equation*}
the horizontal maps being $(\varphi_0,(\varphi_k))\mapsto(\varphi_0-\varphi_k)_k$.  Explicitly,
a class is given by a triple $(\eta_0,(\eta_k),(g_k))$ with $\eta_0\in\Omega^1(U_0)$,
$\eta_k\in\widehat\cO_k\,dz_k$, $g_k\in\widehat K_k$ and $\eta_0-\eta_k=dg_k$ in
$\widehat K_k\,dz_k$, modulo the triples $(d\varphi_0,(d\varphi_k),(\varphi_0-\varphi_k))$, and
its restriction to $U_0$ is the class of $\eta_0$.  In particular, if $\eta_0\in\Omega^1(U_0)$
has, at each $P_k$, a pole of order at most $N+1$ and zero residue (its Laurent expansion in
$z_k$ has coefficients in $\cO$, being an element of $\widehat K_k\,dz_k$), then $\operatorname{lcm}(1,\dots,N)\,[\eta_0]$ is the restriction of a
class in $H^1_\dR(X/\cO)$.
\end{namedthm}

\begin{proof}
Choose an affine open $V\supseteq\bigcup_kP_k$ on which each $P_k$ is defined by one equation
$z_k$, and put $z=\prod_kz_k$; then $U_0\cap V=\Spec\cO(V)[1/z]$, and $H^1_\dR(X/\cO)$ is the
first cohomology of the \v{C}ech--de~Rham complex of the affine cover $\{U_0,V\}$.  For a
locally free sheaf $\mathcal F$ of finite rank, with $M=\mathcal F(V)$ and $\widehat M$ its
$z$-adic completion, $z$ is a nonzerodivisor on $M$ and on $\widehat M$, and
\[
  M[1/z]/M=\varinjlim_m z^{-m}M/M\ \xrightarrow{\ \sim\ }\ \varinjlim_m z^{-m}\widehat M/\widehat M
  =\widehat M[1/z]/\widehat M ,
\]
because $M/z^mM=\widehat M/z^m\widehat M$.  So the map of two-term complexes from
$\mathcal F(U_0)\oplus M\to M[1/z]$ to $\mathcal F(U_0)\oplus\widehat M\to\widehat M[1/z]$ is a
quasi-isomorphism: its cone is the cone of $[M\to M[1/z]]\to[\widehat M\to\widehat M[1/z]]$,
whose rows have zero kernels and isomorphic cokernels.  Apply this to $\mathcal F=\cO_X$ and
$\mathcal F=\Omega^1_{X/\cO}$; the $z$-adic completion of $\cO(V)$ is $\prod_k\widehat\cO_k$,
the sections being disjoint, and the differentials are compatible.  A map of double complexes
that is a quasi-isomorphism on each row induces one on the total complexes; this gives the
first assertion, and the description of classes is the definition of the total complex.  For
the last assertion, let $\sum_{2\le m\le N+1}c_{k,m}z_k^{-m}dz_k$ be the principal part of $\eta_0$
at $P_k$, with $c_{k,m}\in\cO$.  With $L=\operatorname{lcm}(1,\dots,N)$ the function
$g_k=-L\sum_mc_{k,m}z_k^{1-m}/(m-1)$ lies in $\widehat K_k$, and $\eta_k=L\eta_0-dg_k$ lies in
$\widehat\cO_k\,dz_k$; so $(L\eta_0,(\eta_k),(g_k))$ is a cocycle of~\eqref{eq:FG}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:25.6}}]
\emph{Step 1: two distinct lines.}  Multiplying by an integer we may take $u$ to be an isogeny, of degree
$d_0$, which may be divisible by $p$.  Suppose that $U=A(u)$ is algebraic, choose a number field $F_1$
containing the curve data, the good-model data and the entries of $U$, and let $v_0$ be the place of $F_1$
induced by $k_0\hookrightarrow\Cp$; we may enlarge $F_1$ and the completion at $v_0$ finitely once.  Then
\begin{equation}\label{eq:25.1}
  \Lambda_1\ne U\Lambda_2 .
\end{equation}
Indeed, equality would make the crystalline map $u^*$ a morphism of the filtered Frobenius modules of
the two good lifts, after a finite local extension over which $u$ is defined.  Full faithfulness of the
crystalline functor on crystalline representations gives a rational Galois homomorphism of the $p$-adic
Tate modules; by Tate's full faithfulness for $p$-divisible groups, after multiplication by a power
$p^r$ it comes from a homomorphism of $p$-divisible groups over the valuation ring, whose special fibre
agrees with $p^ru$ by crystalline compatibility and the faithfulness of Dieudonn\'e theory.  Serre--Tate
deformation theory lifts the special homomorphism on every Artin quotient, and formal algebraization for
the proper schemes gives a nonzero homomorphism $E_1\to E_2$ over a finite extension, hence an isogeny
over $k_0$, which is excluded.  No unramifiedness of the model is used.

\emph{Step 2: two tangent directions.}  Take the families
$\cE_i(t_i)\colon y^2=x^3+(a_i+t_i)x+b_i$ through $E_i\colon y^2=x^3+a_ix+b_i$.  Their
Kodaira--Spencer derivative at $0$ is not zero, because $a_ib_i\ne0$: as $E_i$ has no complex
multiplication, $j(E_i)\ne0,1728$.  At $v_0$ take the
parameter discs so small that the good models persist; the parameter is an analytic coordinate on the good
deformation disc.  Let $T_i(t_i)\colon V_i(t_i)\to V_i$ be the horizontal trivializations with identity
initial value, and put
\begin{equation}\label{eq:25.2}
  \ell_i(t_i)=T_i(t_i)\mathrm{Fil}^1V_i(t_i),\qquad \Xi(t_1,t_2)=T_1(t_1)^{-1}UT_2(t_2).
\end{equation}
Each $\ell_i$ is locally invertible at $0$ by Kodaira--Spencer.  For a rational norm-one element
$\lambda\in D$ put $\lambda_1=\lambda$ and $\lambda_2=u\lambda u^{-1}$.  If $\lambda$ is integral at $p$
and sufficiently close to $1$ at $p$, these have prime-to-$p$ quasi-isogeny lifts
$\phi_i\colon E_i\to\cE_i(t_i(\lambda))$, obtained by lifting prime-to-$p$ kernels in the marked special
fibres, and
\begin{equation}\label{eq:25.3}
  \ell_i(t_i(\lambda))=A(\lambda_i)^{-1}\Lambda_i,\qquad \phi_i^*=A(\lambda_i)T_i(t_i(\lambda)),
\end{equation}
by the Hodge compatibility of the characteristic-zero isogenies and the functoriality of the comparison.
We make the proximity clause explicit, for models of any ramification.  Let $\cO$ be the
completion of the maximal unramified extension of the ring of integers of the local field, with
uniformizer $\pi$.  The formal deformation
space of $C_i$ is a formal disc with a parameter $\mathsf T_i$, and a deformation over $\cO$,
marked by an identification of its special fibre with $C_i$, is a point of that disc; two
marked deformations are isomorphic modulo $\pi^k$ if and only if their parameters are
congruent modulo $\pi^k$.  The family $\cE_i(t_i)$ on its small disc, on which the good models form a deformation of
$C_i$, gives a map $t_i\mapsto\mathsf T_i(t_i)$ given by a power series with coefficients in
$\cO$ in the parameter of that disc, with nonzero derivative at
$0$, by the Kodaira--Spencer condition; so there is a fixed $\kappa_0$ such that every point with
$\mathsf T_i\equiv\mathsf T_i(0)\pmod{\pi^{\kappa_0}}$ is $\mathsf T_i(t_i)$ for a unique $t_i$ in the
disc, after shrinking the disc so that $\mathsf T_i$ and $\ell_i$ are injective on it.  Let $\lambda\in D$ be rational of norm one with $\lambda-1\in p^{k_1}(\End(C_1)\otimes\Z_p)$,
where $k_1$ is $\kappa_0-1$ plus the fixed exponent needed to absorb conjugation by $u$, so that
also $\lambda_2-1\in p^{\kappa_0-1}(\End(C_2)\otimes\Z_p)$.  Write $\lambda_i=c^{-1}\mu_i$ with $c$ a
positive integer prime to $p$ and $\mu_i\in\End(C_i)$; then $\deg\mu_i=c^2$ is prime to $p$ and
$\mu_i-c\in p^{\kappa_0-1}(\End(C_i)\otimes\Z_p)\cap\End(C_i)=p^{\kappa_0-1}\End(C_i)$.  By
the proximity lemma with $k=\kappa_0$, the quotient of $E_i$ by the lift of $\ker\mu_i$, marked through $\mu_i$, is
isomorphic to $E_i$ modulo $\pi^{\kappa_0}$ as a deformation of $C_i$.  So the targets
in~\eqref{eq:25.3} lie in the local inverse chart for all $\lambda$ with
$\lambda\equiv1\pmod{p^{k_1}}$, uniformly in the cleared prime-to-$p$ scalar $c$, and
$\phi_i$ is $c^{-1}$ times the quotient map.  In~\eqref{eq:25.5} we take $s_0\ge k_1$, and in
Step~10 we take $k'\ge k_1$; then every $\lambda$ used below satisfies this congruence.  The intertwining relation gives
\begin{equation}\label{eq:25.4}
  \phi_1^*\,\Xi(t(\lambda))=U\phi_2^* .
\end{equation}
Over $\Cp$ the Lie algebra of the norm-one group of $D$ is $\mathfrak{sl}_2$, and the stabilizer of two
distinct lines in $\mathfrak{sl}_2$ is one-dimensional; by~\eqref{eq:25.1} its action on the pair
$(\Lambda_1,U\Lambda_2)$ has rank two.  Hence there are trace-zero elements $\xi_1,\xi_2$ of the integral
lattice $\End(C_1)\otimes\Z_p$ giving independent tangent directions over $\Cp$.  For a sufficiently large
fixed integer $s_0$ the map
\begin{equation}\label{eq:25.5}
  \mathsf h(x,y)=\exp\bigl(p^{s_0}(x\xi_1+y\xi_2)\bigr)
\end{equation}
is defined on the closed bidisc of radius $p$ and has norm one.  Using~\eqref{eq:25.3} and the
inverse Hodge charts define $t=\psi(x,y)$ for this analytic family of elements, which need not be
rational.  Its derivative at $0$ is invertible, and after increasing $s_0$ the nonlinear terms,
normalized by the inverse of the linear term, are a strict contraction on the bidisc.  So the image lies in
the fixed good discs, and there is a fixed $c_0$ with
\begin{equation}\label{eq:25.6}
  \lambda\equiv\mathsf h(a,b)\pmod{p^{m+c_0}}\ \Longrightarrow\ \psi^{-1}(t(\lambda))\equiv(a,b)\pmod{p^m}
  \qquad(a,b\in\Z_p),
\end{equation}
in the maximum norm; $c_0$ is enlarged to absorb conjugation by $u$, including the $p$-part of $d_0$.
The constants do not depend on the packets below.

\emph{Step 3: the packet and its Galois action.}  For a squarefree integer $n$ supported on large primes not
dividing $pd_0$, consider the set $\mathcal M_n$ of all pairs of cyclic subgroups of order $n$ of
$E_1$ and $E_2$.  A mark $f\in\mathcal M_n$ consists of the quotient isogenies $f_i\colon E_i\to Y_i$; the
subgroups deform uniquely as finite \'etale subgroup data, and their deformations give
\begin{equation}\label{eq:25.7}
  \Xi_f(t)=(f_1(t)^*)^{-1}\,\Xi(t)\,f_2(t)^*,
\end{equation}
algebraic at $t=0$ by the supposition on $U$.  Here $|\mathcal M_n|=\prod_{\ell\mid n}(\ell+1)^2$.  The
group $\Gal(\Qbar/F_1)$ acts transitively on $\mathcal M_n$.  For large $\ell$, by Serre's theorem the
commutator subgroup of the joint image projects onto both factors $\SL_2(\F_\ell)$.  If it were not
their product, Goursat's lemma and the simple quotient $\mathrm{PSL}_2(\F_\ell)$ would give a projective
diagonal; automorphisms of $\mathrm{PSL}_2(\F_\ell)$ are induced by $\PGL_2(\F_\ell)$, and normalizing the
diagonal shows that the two projective representations are conjugate.  As both determinants are
cyclotomic, the squares of the two Frobenius traces would agree modulo $\ell$ at every good prime away
from $\ell$.  If this happened for infinitely many $\ell$, the integral trace squares would agree at all
common good primes; by Chebotarev the trace squares would agree on a fixed characteristic-zero Tate
representation, and on a small open subgroup, where the sum of the traces is nonzero, the traces
themselves would agree; semisimplicity and Faltings's theorem would give an isogeny over $k_0$.  So for
all large $\ell$ the two factors $\SL_2(\F_\ell)$ occur independently, and since for distinct large primes
the perfect groups involved have no common nontrivial simple quotient, Goursat's lemma over the finitely
many primes dividing $n$ gives the simultaneous independence; the products of projective lines of kernels
are therefore one orbit.  Consequently a polynomial observation defined over $F_1$ has the same order of
vanishing at $0$ on every marked bidisc, if it is not identically zero there, and its leading homogeneous
polynomials are permuted.

\emph{Step 4: an observation that is not identically zero.}  On short Weierstrass curves write
$\omega_i=dx_i/(2y_i)$ and $\xi_i^{\rm dR}=x_i\omega_i$.  For an isomorphism $\beta\colon V_2\to V_1$ let
$\beta_{11}$ be the coefficient of $\omega_1$ in $\beta\omega_2$, and put
\begin{equation}\label{eq:25.8}
  \mathcal W(\beta)=\beta_{11}^{12}\,\Delta_2/\Delta_1 .
\end{equation}
This does not depend on the short Weierstrass scalings: if the coordinates scale by $r_i^2,r_i^3$, then
$\beta_{11}$ scales by $r_1/r_2$ and $\Delta_i$ by $r_i^{12}$; so $\mathcal W$ is a regular function on
the characteristic-zero moduli of pairs of smooth elliptic curves with an isomorphism of their de Rham
spaces.  For an integer polynomial $P$ of degrees at most $L_P,L_P,D_*$ in three variables put
\begin{equation}\label{eq:25.9}
  F_f(t)=P\bigl(j(Y_1(t_1)),\,j(Y_2(t_2)),\,\mathcal W(\Xi_f(t))\bigr).
\end{equation}
No nonzero $P$ gives the identically zero series for a mark.  Indeed, the formal horizontal system at the
algebraic origin has coefficients in a number field; an identity would persist after a complex embedding
and analytic continuation.  On the finite isogeny cover corresponding to the mark the two target families
have nonconstant independent moduli, and their complex monodromies are Zariski dense in $\SL_2$: the monodromy of the Legendre family contains
$\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\right)$ \cite[Lemma~16]{Sti15}, whose Zariski
closures are opposite unipotent subgroups generating $\SL_2$, and we pass to a finite cover of the
Legendre family (nonconstant maps of curves and
finite covers keep finite-index monodromy after removal of branch points).  Varying the first variable
along loops returning to the mark, with the two moduli fixed, gives infinitely many values of the
coefficient in~\eqref{eq:25.8} and of its twelfth power, because $\Xi_f$ is invertible; so the
coefficients of $P$ as a polynomial in its third variable vanish at the two moduli, which vary
independently, and $P=0$.

\emph{Step 5: denominators of the horizontal transport.}  For a short Weierstrass family $y^2=P_0(x)+tx$
at an integral good origin at a prime $q>3$, the Taylor coefficients of the horizontal transport and its
inverse in the bases $\omega,\xi^{\rm dR}$ satisfy
\begin{equation}\label{eq:25.10}
  \|[t^j]T\|_q,\ \|[t^j]T^{-1}\|_q\le q^{\lfloor\log_q(Cj)\rfloor}\qquad(j\ge1),
\end{equation}
with an absolute $C$, the constant coefficients being integral.  Let $\cO$ be the local ring at the prime, $E_0$ the curve $y^2=P_0(x)$ over $\cO$, and
$U_0\subset E_0$ the complement of the three sections $y=0$ and of the section at infinity;
after an unramified extension, which does not change the absolute values, the three roots
$e_1,e_2,e_3$ of $P_0$ lie in $\cO$ and are distinct modulo the prime, the discriminant being a
unit.  Over the formal parameter $t$, the map
\[
  (x,y)\longmapsto\bigl(x,\ y\,(1+tx/P_0(x))^{1/2}\bigr)
\]
is an isomorphism from $U_0\times\operatorname{Spf}\cO[[t]]$ onto the formal completion along
$t=0$ of the family, restricted to $U_0$; the binomial series has coefficients in $\Z[1/2]$.
In this trivialization the Gauss--Manin connection on the relative de~Rham cohomology of the
open family is $d/dt$ on the coefficients of $H^1_\dR(U_0/\cO)[[t]]$, the basis is
\[
  \omega_t=\sum_{j\ge0}\binom{-1/2}j t^j\,\frac{x^j}{P_0(x)^j}\,\frac{dx}{2y},\qquad
  \xi^{\rm dR}_t=\sum_{j\ge0}\binom{-1/2}j t^j\,\frac{x^{j+1}}{P_0(x)^j}\,\frac{dx}{2y},
\]
and the restriction $H^1_\dR\to H^1_\dR(U_0)$ is horizontal and injective.  Hence the
coefficient of $t^j$ in the horizontal transport $T$ has as columns $\binom{-1/2}j$ times the
coordinates, in the basis $\omega,\xi^{\rm dR}$ of $H^1_\dR(E_0)$, of the classes of
\[
  \eta_j=\frac{x^j}{P_0(x)^j}\frac{dx}{2y},\qquad \eta_j'=\frac{x^{j+1}}{P_0(x)^j}\frac{dx}{2y}
\]
on $U_0$.  At the section $(e_k,0)$ the function $y$ is a local equation, $P_0(x)=y^2$,
$dx/(2y)=dy/P_0'(x)$ with $P_0'(e_k)$ a unit, and $x\in e_k+y^2\cO[[y^2]]$; so
$\eta_j=y^{-2j}\,(x^j/P_0'(x))\,dy$ has an expansion with coefficients in $\cO$, a pole of
order at most $2j$, and only even powers of $y$, hence zero residue; the same holds for
$\eta_j'$.  At infinity $\eta_j$ is regular for $j\ge0$ and $\eta_j'$ is regular for $j\ge1$,
while $\eta_0'=\xi^{\rm dR}$ is a class of $E_0$.  By the formal gluing lemma, for the complex
\eqref{eq:FG} built from $U_0$ and the formal neighbourhoods of the four deleted sections,
$\operatorname{lcm}(1,\dots,2j)\,[\eta_j]$ and $\operatorname{lcm}(1,\dots,2j)\,[\eta_j']$ are
restrictions of classes in $H^1_\dR(E_0/\cO)$.  The basis $\omega,\xi^{\rm dR}$
of $H^1_\dR(E_0/\cO)$ is integral at $q>3$ with unit cup product, and the binomial coefficients
are integral at odd primes.  As the $q$-part of $\operatorname{lcm}(1,\dots,2j)$ is
$q^{\lfloor\log_q(2j)\rfloor}$, this proves~\eqref{eq:25.10} for $T$.  The transport respects
the cup product, which is the same unit constant on $\omega,\xi^{\rm dR}$ for every short
Weierstrass curve; so $\det T=1$, the entries of $T^{-1}$ are those of $T$ up to sign and
order, and the same bound holds for the inverse.  For a product of at most $B'$ entries of such series and integral series, a coefficient
of total degree $m'$ has logarithmic denominator at $q$ at most $(\log q)\sum_{j\ge1}\min(B',Cm'/q^j)$,
since at most $Cm'/q^j$ of the nonconstant factors can have order at least $q^j/C$; summing over $q$, by
Chebyshev's bound $\sum_{q^j\le x}\log q\ll x$ in the range $q^j\le Cm'/B'$ and dyadic decomposition in
the rest,
\begin{equation}\label{eq:25.11}
  \sum_q(\log q)\sum_{q^j\le Cm'}\min(B',Cm'/q^j)\le C'm'\bigl(1+\log(B'+1)\bigr).
\end{equation}

\emph{Step 6: the auxiliary polynomial.}  For fixed $n$ let $F_{1,n}$ be the field obtained by adjoining
the $n$-torsion of both curves to $F_1$; its degree is $O_{F_1}(n^8)$.  At the marked origins use
normalized quotient equations by V\'elu's formulas; the short coefficients and the matrices $f_i^*$ have
heights at most $n^{C_1}$, since the torsion coordinates on each fixed curve have bounded height by the
canonical-height comparison and V\'elu's coefficients are sums of a bounded list of fixed-degree
expressions per torsion point.  For the pull-back of $\xi^{\rm dR}$ one has, in $H^1_\dR$,
\[
  f^*\xi^{\rm dR}_Y=n\,\xi^{\rm dR}_E-\Bigl(\sum_{Q\in\ker f\setminus\{0\}}x(Q)\Bigr)\omega_E,
\]
by multiplying V\'elu's formula for the quotient $x$-coordinate by the invariant differential and using
the triviality of translation on cohomology.  The inverse matrices and $\Xi_f(0)$ have polynomial height
bounds as well.  Vanishing of a given total order can be imposed in independent short Weierstrass deformation
coordinates at the target pair $Y_1,Y_2$, with initial isomorphism $\Xi_f(0)$.  Precisely, for
a mark $f$ write the V\'elu equations of the targets as $y^2=x^3+a_{f,k}x+b_{f,k}$, $k=1,2$, with
$a_{f,k},b_{f,k}\in F_{1,n}$, and consider the families
\begin{gather*}
  \mathcal Y_k(\tau_k)\colon\ y^2=x^3+(a_{f,k}+\tau_k)x+b_{f,k},\\
  \mathsf D_k(\tau_k)=4(a_{f,k}+\tau_k)^3+27b_{f,k}^2,\qquad
  j_k(\tau_k)=6912\,(a_{f,k}+\tau_k)^3/\mathsf D_k(\tau_k).
\end{gather*}
Let $\mathsf Y_k(\tau_k)$ be the matrix, in the bases $\omega,\xi^{\rm dR}$, of the horizontal
transport of $\mathcal Y_k$ to the fibre at $0$, so that $\mathsf Y_k(0)=1$, let $\mathsf X$ be
the matrix of $\Xi_f(0)$, and put
\begin{equation*}\tag{W}\label{eq:W}
  \beta(\tau)=\mathsf Y_1(\tau_1)^{-1}\,\mathsf X\,\mathsf Y_2(\tau_2),\quad
  \mathcal W(\tau)=\beta_{11}(\tau)^{12}\,\mathsf D_2(\tau_2)/\mathsf D_1(\tau_1),\quad
  G_f(\tau)=P\bigl(j_1(\tau_1),j_2(\tau_2),\mathcal W(\tau)\bigr).
\end{equation*}
The target family of the mark is the pull-back of $\mathcal Y_k$ by a formal coordinate change.
Indeed $Y_k$ is isogenous to $E_k$, so it has no complex multiplication, $j(Y_k)\ne0,1728$ and
$a_{f,k}b_{f,k}\ne0$; hence $dj_k/d\tau_k(0)=6912\cdot81\,a_{f,k}^2b_{f,k}^2/\mathsf D_{0,k}^2\ne0$, where
$\mathsf D_{0,k}=\mathsf D_k(0)$, and there is a
unique series $\tau_k(t_k)\in t_kF_{1,n}[[t_k]]$ with $j_k(\tau_k(t_k))=j(Y_k(t_k))$.  Write the
V\'elu equation of $Y_k(t_k)$ as $y^2=x^3+a_{f,k}(t_k)x+b_{f,k}(t_k)$.  The equality of the $j$-invariants
is $b_{f,k}^2a_{f,k}(t_k)^3=b_{f,k}(t_k)^2(a_{f,k}+\tau_k)^3$, so the series
$b_{f,k}a_{f,k}(t_k)/\bigl(b_{f,k}(t_k)(a_{f,k}+\tau_k)\bigr)\in1+t_kF_{1,n}[[t_k]]$ has a square root $r$ with
constant term $1$, and $r^4a_{f,k}(t_k)=a_{f,k}+\tau_k$, $r^6b_{f,k}(t_k)=b_{f,k}$: the scaling
$(x,y)\mapsto(r^2x,r^3y)$ is an isomorphism from $Y_k(t_k)$ onto $\mathcal Y_k(\tau_k(t_k))$ which is
the identity at $t_k=0$, and it changes neither $j$ nor $\mathcal W$ (Step~4).  Moreover
$\tau_k'(0)\ne0$.  Indeed the isogeny $f_k(t)$ induces an isomorphism of the de~Rham modules of
$Y_k(t_k)$ and $\cE_k(t_k)$ over $F_{1,n}[[t_k]]$ which is horizontal and maps the Hodge line onto
the Hodge line; so the Gauss--Manin derivative of the invariant differential of $Y_k(t_k)$ at
$t_k=0$ does not lie in the Hodge line, because this holds for $\cE_k(t_k)$ by the
Kodaira--Spencer condition.  On the other hand the invariant differential of $Y_k(t_k)$ is $r$ times
the pull-back of that of $\mathcal Y_k(\tau_k(t_k))$, and the derivative of the latter along $t_k$ is
$\tau_k'(t_k)$ times its derivative along $\tau_k$; so for $\tau_k'(0)=0$ the derivative at $t_k=0$
would be $r'(0)$ times the invariant differential, which lies in the Hodge line.  Pull-back by
the isogenies $f_k(t)$ is horizontal, so
$T_k(t_k)\,f_k(t)^*=f_k(0)^*\,T_{\mathcal Y_k}(\tau_k(t_k))$, and by~\eqref{eq:25.7}
$\Xi_f(t)=T_{\mathcal Y_1}(\tau_1)^{-1}\,\Xi_f(0)\,T_{\mathcal Y_2}(\tau_2)$.  Hence
$F_f(t)=G_f(\tau(t))$, and vanishing of a given total order at $0$ is the same condition for
$F_f$ and for $G_f$.  The condition that the coefficient of $\tau^i=\tau_1^{i_1}\tau_2^{i_2}$ in
$G_f$ vanishes is the linear equation $\sum_{a,b,c}p_{abc}\,\rho_{i,abc}=0$ in the coefficients
$p_{abc}$ of $P$, with the row
\[
  \rho_i=\bigl([\tau^i]\,j_1^{\,a}j_2^{\,b}\,\mathcal W^{\,c}\bigr)_{0\le a,b\le L_P,\ 0\le c\le D_*},
  \qquad h(\rho_i)=\sum_w\frac{[F_{1,n,w}:\Q_w]}{[F_{1,n}:\Q]}\log\max\bigl(1,\|\rho_i\|_w\bigr),
\]
the sum over the places $w$ of $F_{1,n}$ and $\|\cdot\|_w$ the maximum of the absolute values
of the entries.  For these coordinates the joint logarithmic height $h(\rho_i)$ of any row
with $|i|\le R$ is at most
\begin{equation}\label{eq:25.12}
  C\bigl(n^{C_2}+1+\log(D_*+2)\bigr)(R+L_P+D_*+1).
\end{equation}
We prove this in four parts.  Write $\mathsf D_{0,k}=4a_{f,k}^3+27b_{f,k}^2$ and, at a place $w$,
\begin{gather*}
  \mathsf m_w=\max\bigl(1,|a_{f,1}|_w,|b_{f,1}|_w,|a_{f,2}|_w,|b_{f,2}|_w\bigr),\\
  M_w=\mathsf m_w^3\,\max\bigl(1,|2\mathsf D_{0,1}|_w^{-1},|2\mathsf D_{0,2}|_w^{-1}\bigr)\,
  \max\bigl(1,\|\mathsf X\|_w\bigr).
\end{gather*}
By the height bounds $n^{C_1}$ for the V\'elu data and for $\Xi_f(0)$, and since the
discriminants $\mathsf D_{0,k}$ are nonzero,
\begin{equation*}\tag{M}\label{eq:M}
  \sum_w\frac{[F_{1,n,w}:\Q_w]}{[F_{1,n}:\Q]}\log M_w\le Cn^{C_1} .
\end{equation*}

\emph{\textup{(a)} The connection.}  For $y^2=x^3+\mathsf ax+\mathsf b$, with $\mathsf D=4\mathsf a^3+27\mathsf b^2$, the
Gauss--Manin connection in the direction $\partial/\partial\mathsf a$ is
\begin{equation*}\tag{$\Gamma$}\label{eq:x}
  \nabla(\omega,\xi^{\rm dR})=(\omega,\xi^{\rm dR})\,\Gamma,\qquad
  \Gamma=\frac1{2\mathsf D}\begin{pmatrix}-2\mathsf a^2&3\mathsf a\mathsf b\\9\mathsf b&2\mathsf a^2\end{pmatrix}.
\end{equation*}
Indeed, at fixed $x$, $\partial_{\mathsf a}y=x/(2y)$, so $\partial_{\mathsf a}\omega=-x\,dx/(4y^3)$ and
$\partial_{\mathsf a}\xi^{\rm dR}=-x^2\,dx/(4y^3)$.  The exact forms $d(x^k/y)=kx^{k-1}dx/y
-x^k(3x^2+\mathsf a)\,dx/(2y^3)$, $k=0,1,2$, together with $x^3=y^2-\mathsf ax-\mathsf b$, give modulo exact forms
\[
  x^2\frac{dx}{y^3}\equiv-\frac{\mathsf a}3\frac{dx}{y^3},\qquad
  3\mathsf b\frac{dx}{y^3}+2\mathsf a\frac{x\,dx}{y^3}\equiv\frac{dx}y,\qquad
  \frac{2\mathsf a^2}3\frac{dx}{y^3}-3\mathsf b\frac{x\,dx}{y^3}\equiv\frac{x\,dx}y ,
\]
a linear system of determinant $-\mathsf D/3$, whose solution is
$dx/y^3\equiv(18\mathsf b\omega+12\mathsf a\xi^{\rm dR})/\mathsf D$ and
$x\,dx/y^3\equiv(4\mathsf a^2\omega-18\mathsf b\xi^{\rm dR})/\mathsf D$; this gives~\eqref{eq:x}.  A
section $(\omega,\xi^{\rm dR})c(\tau)$ is horizontal if and only if $c'+\Gamma c=0$, and the
transport $\mathsf Y$ satisfies $\mathsf Y(\tau)c(\tau)=c(0)$ for horizontal $c$; hence
\begin{equation*}\tag{T}\label{eq:T}
  \mathsf Y'=\mathsf Y\,\Gamma,\qquad(\mathsf Y^{-1})'=-\Gamma\,\mathsf Y^{-1},\qquad
  \mathsf Y(0)=1 .
\end{equation*}
For the family $\mathcal Y_k$ put $\mathsf a=a_{f,k}+\tau$, $\mathsf b=b_{f,k}$.  Then
$\mathsf D=\mathsf D_{0,k}+12a_{f,k}^2\tau+12a_{f,k}\tau^2+4\tau^3$ and $2\mathsf D\,\Gamma=N_0+N_1\tau+N_2\tau^2$,
with matrices $N_i$ whose entries are polynomials in $a_{f,k},b_{f,k}$ of degree at most $2$ with
integer coefficients of absolute value at most $9$.  Writing $\mathsf Y=\sum_j\mathsf Y_j\tau^j$,
the coefficient of $\tau^j$ in $2\mathsf D\,\mathsf Y'=\mathsf Y\,(2\mathsf D\,\Gamma)$ is
\begin{equation*}\tag{R}\label{eq:R}
  2\mathsf D_{0,k}\,(j+1)\,\mathsf Y_{j+1}=\sum_{i=0}^2\mathsf Y_{j-i}N_i
  -2\bigl(12a_{f,k}^2\,j\,\mathsf Y_j+12a_{f,k}\,(j-1)\,\mathsf Y_{j-1}+4\,(j-2)\,\mathsf Y_{j-2}\bigr),
\end{equation*}
terms of negative index being omitted.

\emph{\textup{(b)} Local bounds.}  Let $w$ be a finite place.  By~\eqref{eq:R} and the
ultrametric inequality, $|\mathsf Y_{j+1}|_w\le|2\mathsf D_{0,k}|_w^{-1}|j+1|_w^{-1}\mathsf m_w^2
\max_{i\le2}|\mathsf Y_{j-i}|_w$, and by induction, since $|i!|_w^{-1}$ is nondecreasing in $i$,
\begin{equation*}\tag{Y}\label{eq:Y}
  \bigl|[\tau^j]\mathsf Y_k\bigr|_w,\ \bigl|[\tau^j]\mathsf Y_k^{-1}\bigr|_w\le M_w^{\,j}\,|j!|_w^{-1}\qquad(j\ge0),
\end{equation*}
the inverse by the same computation with the second equation of~\eqref{eq:T}.  The
expansion $\mathsf D_k(\tau)^{-1}=\sum_{m\ge0}(-1)^m(12a_{f,k}^2\tau+12a_{f,k}\tau^2+4\tau^3)^m
\mathsf D_{0,k}^{-m-1}$ shows that each of the series $S=j_k$, $\mathsf D_k$, $\mathsf D_k^{-1}$ has
$|[\tau^j]S|_w\le M_w^{\,j+1}$.  At an archimedean place $w$, \eqref{eq:R} gives
$|\mathsf Y_{j+1}|_w\le72\mathsf m_w^2|\mathsf D_{0,k}|_w^{-1}\max_{i\le2}|\mathsf Y_{j-i}|_w$ for the
maximum of the entries, the factors $j+1-i$ being at most $j+1$; so there is an absolute
constant $C_a$ with
\[
  \bigl|[\tau^j]\mathsf Y_k^{\pm1}\bigr|_w\le(C_aM_w)^j,\qquad
  \bigl|[\tau^j]S\bigr|_w\le(C_aM_w)^{j+1}\quad(S=j_k,\ \mathsf D_k,\ \mathsf D_k^{-1}).
\]

\emph{\textup{(c)} The entries.}  By~\eqref{eq:W},
$\beta_{11}=\sum_{k,l\in\{1,2\}}(\mathsf Y_1^{-1})_{1k}(\tau_1)\,\mathsf X_{kl}\,(\mathsf Y_2)_{l1}(\tau_2)$.
So $j_1^{\,a}j_2^{\,b}\mathcal W^{\,c}$ is a sum of $4^{12c}$ products, each consisting of
$12c$ entries of $\mathsf X$, of $24c$ entries of the transports $\mathsf Y_1^{-1}$,
$\mathsf Y_2$, and of $a+b+2c$ series among $j_k$, $\mathsf D_2$, $\mathsf D_1^{-1}$; the entry
$\rho_{i,abc}$ is the sum of the products of coefficients of these series over all
distributions of the order $i$ among the factors.  At an archimedean place the number of
distributions is at most $2^{|i|+a+b+26c}$, so by~(b)
\[
  \log\|\rho_i\|_w\le(R+2L_P+38D_*)\bigl(C+\log M_w\bigr)\qquad(w\mid\infty).
\]
At a finite place $w$ over a prime $q$, (b) gives
\[
  \log\|\rho_i\|_w\le(R+2L_P+14D_*)\log M_w+\log\mathsf E_w,\qquad
  \mathsf E_w=\max\prod_s\varepsilon_w(k_s),
\]
where the maximum is over the orders $k_s$ of the at most $24D_*$ transport factors, with
$\sum_sk_s\le R$, and $\varepsilon_w(k)$ is a bound for the coefficients of order $k$ of the
transport entries divided by $M_w^k$.  By~\eqref{eq:Y} one may take
$\varepsilon_w(k)=|k!|_w^{-1}$, and then $\mathsf E_w\le|R!|_w^{-1}$, because
$\prod_sk_s!$ divides $(\sum_sk_s)!$.  Call $w$ \emph{good} for the mark if $q>3$, $\mathsf m_w=1$,
$|\mathsf D_{0,1}|_w=|\mathsf D_{0,2}|_w=1$ and $\|\mathsf X\|_w\le1$.  Then $M_w=1$, the two
origins are integral with good reduction at $w$, and~\eqref{eq:25.10} allows
$\varepsilon_w(k)=q^{\lfloor\log_q(Ck)\rfloor}$ for $k\ge1$ and $\varepsilon_w(0)=1$; as
$\sum_s\lfloor\log_q(Ck_s)\rfloor=\sum_{j\ge1}\#\{s:Ck_s\ge q^j\}$ and at most $CR/q^j$ of the
orders are at least $q^j/C$,
\[
  \log\mathsf E_w\le(\log q)\sum_{j\ge1,\ q^j\le CR}\min\bigl(24D_*,CR/q^j\bigr)\qquad(w\text{ good}).
\]

\emph{\textup{(d)} Summation.}  Call a rational prime $q$ bad for the mark if some place of
$F_{1,n}$ above it is not good.  If $q>3$ is bad, some $w\mid q$ and some $x$ among
$a_{f,k},b_{f,k},\mathsf D_{0,k},\mathsf D_{0,k}^{-1}$ and the entries of $\mathsf X$ have $|x|_w>1$;
then $\log|x|_w\ge(\log q)/[F_{1,n}:\Q]$, and the local term of $w$ in the height of $x$ is at
least $(\log q)/[F_{1,n}:\Q]^2$.  As $[F_{1,n}:\Q]=O(n^8)$ and these heights are at most
$n^{C_1}$, the bad primes satisfy $\sum_{q\text{ bad}}\log q\le Z_n$ with $Z_n$ polynomial in
$n$.  For any set of primes with $\sum\log q\le Z$, $Z\ge2$,
\[
  \sum\frac{\log q}{q-1}\le2\sum_{q\le Z}\frac{\log q}q+\frac2Z\sum_{q>Z}\log q\le2\log Z+C,
\]
by Mertens' estimate.  With $\operatorname{ord}_q(R!)\le R/(q-1)$ the bad primes contribute
\[
  \sum_{q\text{ bad}}\ \sum_{w\mid q}\frac{[F_{1,n,w}:\Q_q]}{[F_{1,n}:\Q]}\log|R!|_w^{-1}
  =\sum_{q\text{ bad}}\operatorname{ord}_q(R!)\log q\le CR(1+\log n),
\]
and the good places contribute at most $C'R\bigl(1+\log(24D_*+1)\bigr)$,
by~\eqref{eq:25.11} with $m'=R$ and $B'=24D_*$.  Adding the terms in $\log M_w$,
which total at most $C(R+L_P+D_*+1)(n^{C_1}+1)$ by~\eqref{eq:M}, proves~\eqref{eq:25.12}.
There is no term $R\log R$: the factorial is paid only at the bad primes, where
$\sum\log q/(q-1)=O(1+\log n)$.  Put
\[
  R=\lceil n^5L_P\rceil,\qquad D_*=\lceil n^A\rceil,
\]
with a fixed large integer $A$, and let $L_P\to\infty$ after fixing $n$.  There are $(L_P+1)^2(D_*+1)$
unknown coefficients and at most $|\mathcal M_n|\binom{R+1}2$ equations over $F_{1,n}$ imposing order at
least $R$ at every mark.  A system of $S'$ rows of joint height at most $H'$ in $M'$ unknowns over a field
of degree $n'$ has a nonzero integer solution, by the box principle, when $M'>2n'S'$, of logarithmic size
$O\bigl(1+\frac{n'S'}{M'-2n'S'}(H'+\log(M'+1)+1)\bigr)$: subdivide the images at all archimedean embeddings
of each row with relative accuracy $\exp(-2H'-1)$ against the row norm including $1$; two vectors in the
same cells have zero row difference by the product formula, the finite places being controlled by the
nonarchimedean row norms; the factor $2$ accounts for real coordinates of complex images.  Here
$n'S'/M'\ll n^{22-A}$, and~\eqref{eq:25.12} is $O((n^{C_2}+\log D_*)R)$ for $L_P\ge D_*$.  So for a
fixed large $A$ there is a nonzero integer polynomial $P$ with all these vanishings and
\begin{equation}\label{eq:25.13}
  \log\|P\|_\infty\le R
\end{equation}
for large $n$ and all large $L_P$.  By Steps~3 and~4 every $F_f$ has one common finite order $b_*\ge R$
at $0$; let $Q_f$ be its first nonzero homogeneous part in the source parameters $t_1,t_2$.

\emph{Step 7: the norm over the packet.}  Put $\mathcal N(t)=\prod_fF_f(t)$ and $Q=\prod_fQ_f$.  This is
the norm over the finite \'etale isogeny cover in characteristic zero, so $\mathcal N$ has Taylor
coefficients in $F_1$, and $Q\ne0$ is its leading form, of degree $m_*=|\mathcal M_n|b_*$, over $F_1$.
Use absolute values with $|q|_v=q^{-1}$ over a rational prime $q$ and the local degree weights of $F_1$.
Then, for the homogeneous coefficient maximum,
\begin{equation}\label{eq:25.14}
  \sum_{v\ne v_0}\frac{[F_{1,v}:\Q_v]}{[F_1:\Q]}\log\|Q\|_v\le C|\mathcal M_n|b_*(1+\log n)+C_n ,
\end{equation}
with $C_n$ independent of $L_P$ and $b_*$.  Let $S_0$ be the finite set of places of $F_1$ consisting of the archimedean places, the places
above $2$ and $3$, and the finite places at which a coefficient of one of the two source
families is not integral, a source discriminant at the origin is not a unit, or $U$ or
$U^{-1}$ is not integral; $S_0$ does not depend on $n$, and, $n$ being supported on large primes (Step~3), no prime dividing
$n$ lies below a place of $S_0$.  We treat three kinds of places $v\ne v_0$.  For the last two
kinds we use that the norm $\mathcal N$ is defined on a neighbourhood of the origin as follows.
Over a closed bidisc $\mathbb D$ about the origin, in characteristic zero, on which the two
source families are smooth and the transports $T_i^{\pm1}$ are analytic, the space
$\widetilde{\mathbb D}$ of pairs of cyclic subgroups of order $n$ of the two fibres is finite
\'etale over $\mathbb D$ of degree $|\mathcal M_n|$, also when $n$ is divisible by the residue
characteristic.  On $\widetilde{\mathbb D}$ the quotient curves $Y_1,Y_2$, the isomorphism
$\Xi_f=(f_1^*)^{-1}\Xi f_2^*$ of their de~Rham bundles and the function $\mathcal W(\Xi_f)$ are
analytic, $\mathcal W$ being independent of the local choice of short Weierstrass equations.
So $F=P(j(Y_1),j(Y_2),\mathcal W(\Xi_f))$ is an analytic function on $\widetilde{\mathbb D}$,
its norm to $\mathbb D$ is analytic on $\mathbb D$, and the Taylor series of this norm at the
origin is $\mathcal N=\prod_fF_f$, because the fibre of $\widetilde{\mathbb D}$ over the origin
is $\mathcal M_n$ and a finite \'etale cover of the formal neighbourhood of the origin with
split closed fibre is split.  The supremum of the norm is at most
$\|F\|_{\widetilde{\mathbb D}}^{\,|\mathcal M_n|}$.  Put
$w_{n,v}=\log\max\bigl(1,\|\mathcal W(\Xi_f)\|_{\widetilde{\mathbb D}}\bigr)$, which is finite,
$\widetilde{\mathbb D}$ being affinoid, respectively compact.

\emph{Good primes $q\nmid n$.}  Let $v\notin S_0$ lie over $q\nmid n$, and let $w$ be a place of
$F_{1,n}$ above $v$; it is unramified over $v$, by good reduction and $q\nmid n$.  Over
$\cO_w[[t_i]]$ the source family is an elliptic curve, because its discriminant is a unit, and
its $n$-torsion is finite \'etale and constant; so the subgroup of the mark extends to a finite
\'etale subgroup, the quotient $Y_i(t_i)$ is an elliptic curve over $\cO_w[[t_i]]$, and
$j(Y_i(t_i))\in\cO_w[[t_i]]$.  Since $6$ is a unit, $Y_i(t_i)$ has a short Weierstrass equation
over $\cO_w[[t_i]]$ with unit discriminant, in which $\omega,\xi^{\rm dR}$ is a basis of the
integral de~Rham cohomology.  The isogeny $f_i(t)$ has degree $n$, a unit, and its pull-back
composed with that of the dual isogeny is $n$; so the matrices of $f_i(t)^*$ and of its
inverse have entries in $\cO_w[[t_i]]$, and $U^{\pm1}$ is integral.  Hence, by~\eqref{eq:25.7}
and~\eqref{eq:25.8}, each $F_f$ is an integral combination of products of series in
$\cO_w[[t_1,t_2]]$ and of at most $24D_*$ entries of $T_1^{-1}$ and $T_2$, the only series with
denominators, which obey~\eqref{eq:25.10}.  The product $\mathcal N$ is such a combination with
at most $24D_*|\mathcal M_n|$ transport entries in each product.  By the counting argument
before~\eqref{eq:25.11}, a coefficient of total degree $m_*$ of $\mathcal N$ has logarithmic
denominator at $q$ at most $(\log q)\sum_{j\ge1}\min(B',Cm_*/q^j)$ with $B'=24D_*|\mathcal M_n|$;
and the coefficients of $Q$ lie in $F_1$.  Summing over these primes, \eqref{eq:25.11}
bounds their total contribution to the left side of~\eqref{eq:25.14} by
$C'm_*\bigl(1+\log(B'+1)\bigr)=O\bigl(|\mathcal M_n|b_*(1+\log n)\bigr)$, since
$D_*=\lceil n^A\rceil$ and $|\mathcal M_n|$ is polynomial in $n$.

\emph{Good primes $q\mid n$.}  Let $v\notin S_0$ lie over $q\mid n$, and let $\mathbb D$ be the
bidisc of radii $\varrho=q^{-1/q^2}$.  On it the source families have good reduction, and the
transports $T_i^{\pm1}$ are analytic and bounded, because by~\eqref{eq:25.10} their
coefficients of order $j$ have absolute value at most $Cj$.  The $j$-invariants of the source
fibres have absolute value at most $1$ on $\mathbb D$, and $j(Y_i)$ is a root of the modular
polynomial $\Phi_n(X,j(\cE_i(t_i)))$, which is monic in $X$ with integer coefficients
\cite[pp.~1 and~4]{BP22}; so $|j(Y_i)|_v\le1$ on $\widetilde{\mathbb D}$.  As $P$ has integer
coefficients and degree at most $D_*$ in its third variable,
$\log\|F\|_{\widetilde{\mathbb D}}\le D_*w_{n,v}$, hence
$\log\|\mathcal N\|_{\mathbb D}\le|\mathcal M_n|D_*w_{n,v}$.  The number $w_{n,v}$ may depend on
$n$ and $q$, but not on $L_P$ or $b_*$.  By Cauchy's inequality on the bidisc of radius
$\varrho$, the coefficients of total degree $m_*$ of $\mathcal N$, that is, those of $Q$, satisfy
\[
  \log\|Q\|_v\le|\mathcal M_n|D_*w_{n,v}+m_*\,\frac{\log q}{q^2},
\]
and $\sum_q(\log q)/q^2<\infty$.  This is why the norm over the whole cover is used: no
splitting of the cover over $\mathbb D$ is needed.

\emph{The places of $S_0$.}  Let $v\in S_0$, $v\ne v_0$.  Fix a closed bidisc
$\mathbb D=\mathbb D_v$ of radius $\varrho_v>0$, depending only on $v$ and the source families,
on which the source discriminants do not vanish and the transports $T_i^{\pm1}$ are analytic:
at a finite place the recursion of Step~6 gives coefficients of order $j$ of absolute value at
most $M^j|j!|_v^{-1}$ with a fixed $M$, and at an archimedean place the solutions of the linear
system are analytic on any disc on which the connection matrix is.  The $j$-invariants of the
source fibres are bounded on $\mathbb D$ by a constant depending only on $v$.  At a finite
place, $j(Y_i)$ is a root of $\Phi_n(X,j(\cE_i(t_i)))$, which is monic of degree
$\psi(n)=n\prod_{\ell\mid n}(1+1/\ell)$ in $X$ with coefficients in $\Z[Y]$
\cite[pp.~1 and~4]{BP22}.  These coefficients have degree at most $\psi(n)$ in $Y$.  Indeed
$\Phi_n(X,j(\tau))=\prod_\gamma\bigl(X-j((a\tau+b)/d)\bigr)$, the product over the matrices
$\gamma=\left(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\right)$ with $ad=n$ and $0\le b<d$,
the integer $n$ being squarefree \cite[p.~4]{BP22}; so the coefficient of $X^k$ is, up to sign,
an elementary symmetric function of the functions $j((a\tau+b)/d)$.  With $q=e^{2\pi i\tau}$,
$j((a\tau+b)/d)=O(|q|^{-a/d})$ as $q\to0$, and the sum of the exponents $a/d$ over all $\gamma$ is
$\sum_{a\mid n}a=\psi(n)$; while a polynomial of degree $D$ in $j(\tau)=q^{-1}+O(1)$ has absolute
value of exact order $|q|^{-D}$.  So $\log^+|j(Y_i)|_v\le\psi(n)\log^+|j(\cE_i(t_i))|_v=O(n^2)$.  At an
archimedean place, $Y_i$ corresponds to a sublattice of index $n$ of a period lattice of the
source fibre; its area is $n$ times the original and its shortest vector is no shorter, so in
a reduced basis its period ratio has imaginary part $O(n)$, uniformly on the compact bidisc,
and $\log^+|j(Y_i)|_v=O(n)$.  Therefore
\[
  \log\|F\|_{\widetilde{\mathbb D}}\le\log^+\|P\|_v+\log\bigl((L_P+1)^2(D_*+1)\bigr)+CL_Pn^2+D_*w_{n,v},
\]
where $\log^+\|P\|_v=0$ at finite places and $\log^+\|P\|_v\le R$ at archimedean places,
by~\eqref{eq:25.13}, and the logarithm of the number of monomials is needed only at
archimedean places.  By Cauchy's inequality,
\[
  \log\|Q\|_v\le|\mathcal M_n|\bigl(2R+CL_Pn^2+D_*w_{n,v}\bigr)+m_*\log(1/\varrho_v)
\]
for large $L_P$.

\emph{Conclusion.}  Put $C_n=\sum_v|\mathcal M_n|D_*w_{n,v}$, the sum over $v\in S_0$ and over
the places above the primes dividing $n$; it does not depend on $L_P$ or $b_*$.  As
$n^2L_P\le R\le b_*$ and $m_*=|\mathcal M_n|b_*$, the three contributions add up to at most
$C|\mathcal M_n|b_*(1+\log n)+C_n$, which proves~\eqref{eq:25.14}.  The leading form $Q$ is not evaluated at any
transcendental point.

\emph{Step 8: a two-dimensional Schwarz lemma.}  Let $g(x,y)$ be analytic on the closed bidisc of radius
$p$ with logarithmic Gauss norm at most $B_0$, vanishing to order at least $b_*$ at a point of each of the
$p^{2m}$ bidiscs $|x-a|_p\le p^{-m}$, $|y-b|_p\le p^{-m}$, $0\le a,b<p^m$.  Then
\begin{equation}\label{eq:25.15}
  \log\|g\|_{\text{unit bidisc}}\le B_0-p^mb_*\log p .
\end{equation}
For a nonzero analytic function on a closed bidisc of the indicated radii, normalize by the Gauss norm and
reduce; the largest total degree in the nonzero reduction is its Gauss degree.  On each final small disc
this degree is at least $b_*$, by translating to the given zero, which preserves the Gauss norm and the
degree of the reduction.  At a parent disc the multiplicity of its reduced polynomial at a residue child is
at least the Gauss degree on that child: if the first unit term after translating to the residue point has
degree $h''$, dividing both radii by $p$ makes every term of higher degree strictly smaller.  A nonzero
polynomial of total degree $D''$ in two variables over $\Fpbar$ has total multiplicity at most $pD''$ at
the $p^2$ points of $\F_p^2$: removing all factors $x-a$, $a\in\F_p$, with repetition, costs $p$ per
factor, and for the remainder the multiplicities on each vertical line are bounded by the degree of the
nonzero restriction.  So each parent Gauss degree is at least $p$ times the common lower bound for its
children, the unit Gauss degree is at least $p^mb_*$, and a coefficient attaining the unit Gauss norm in
such a degree gives a factor at least $p^{p^mb_*}$ in the Gauss norm at radius $p$.  The zero function
satisfies~\eqref{eq:25.15} trivially.

\emph{Step 9: congruences in the quaternion lattices.}  Fix representatives $C'$ of the supersingular
isomorphism classes, the finitely many lattices $\mathcal L=\Hom(C_1,C')$ with $Q_{\mathcal
L}(\alpha)=\deg\alpha$, and let $M_0$ be the prime-to-$p$ part of $d_0$.  For $M=M_0p^{k'}$, a degree $d$ prime to $Mp$, an element $\alpha\in\mathcal L$ of degree $d$,
and a unit $\mathsf h$ of $\End(C_1)\otimes\Z_p$ of reduced norm one, consider the elements
\begin{equation}\label{eq:25.16}
  \alpha'\in\mathcal L,\qquad\deg\alpha'=d,\qquad
  \alpha'\equiv\alpha\mathsf h\pmod{p^{k'}\mathcal L_p},\qquad
  \alpha'\equiv\alpha\pmod{M_0\mathcal L} .
\end{equation}
\emph{Lattice lemma}: fix $r_0$; let $d\in[B,2^{r_0}B]$, $M\asymp B^{1/100}$ of the form above,
and prescribe at most $O(M^4)$ norm-one units $\mathsf h$.  Then, except for $O(M^{24})$
integers $d$ in the interval, on all the lattices, all but $O(B/M^2)$ of the degree-$d$
elements $\alpha$, counted over the lattices, admit for every prescribed $\mathsf h$ an
element $\alpha'$ as in~\eqref{eq:25.16}.  For the proof let
$\Lambda=M\mathcal L$ with the bilinear form $Q(x+y)-Q(x)-Q(y)$, and let $\Theta$ be the vector of theta
series of the cosets of $\Lambda$ in $\Lambda^\#$.  Right multiplication by $\mathsf h$ at the $p$-component
and the identity elsewhere is an isometry $\tau_{\mathsf h}$ of the finite quadratic module
$\Lambda^\#/\Lambda$, since $\mathcal L_p$ is a right module for the special endomorphism order and
$\mathsf h$ is a unit of $\End(C_1)\otimes\Z_p$ of reduced norm one; it preserves the cosets of $\mathcal L/M\mathcal L$, on which it acts by the two congruences of~\eqref{eq:25.16}.  By Poisson summation $\Theta$ transforms under $z\mapsto-1/z$
with weight two by the unitary finite Fourier matrix of the discriminant module and under $z\mapsto z+1$ by
the unitary diagonal matrix of the quadratic values, both commuting with $\tau_{\mathsf h}$; so for
$\Phi_{\mathsf h}=(1-\tau_{\mathsf h})\Theta$ the function $(\operatorname{Im}z)\|\Phi_{\mathsf h}(z)\|_2$
is invariant under the modular group, and its constant term vanishes since the zero coset is fixed.  On
the standard fundamental domain $\operatorname{Im}z\ge\sqrt3/2$, and the nonconstant terms are bounded by
twice the Gaussian sum over $M^{-1}\mathcal L^\#\setminus\{0\}$, which is $\ll M^4y^{-2}$ in rank four by
a shell count with exponential decay at small rescaled radius; so $y\|\Phi_{\mathsf h}(z)\|_2\ll M^4$
everywhere.  At $y=1/B$, Parseval in the real direction on the integral-exponent components indexed by
$c\in\mathcal L/M\mathcal L$, with $a_c(d)$ the number of norm-$d$ elements in the coset $c$, gives
\begin{equation}\label{eq:25.17}
  \sum_{d\le2^{r_0}B}\ \sum_{c\in\mathcal L/M\mathcal L}|a_c(d)-a_{\tau_{\mathsf h}c}(d)|^2\ll_{r_0}M^8B^2 .
\end{equation}
For one $\mathsf h$, the number of $d$ for which some difference exceeds $B/M^6$ is $O(M^{20})$; the union
over the prescribed $\mathsf h$ and the lattices is $O(M^{24})$.  Outside it, every coset with more than
$B/M^6$ elements has a nonempty target coset under every $\tau_{\mathsf h}$, and as there are $M^4$
cosets, the remaining elements number at most $B/M^2$ per lattice.

\emph{Step 10: matching kernels give grids of zeros.}  Choose a large $X_0$ and put
$n=\prod_{X_0<\ell\le2X_0}\ell$, $r_0=200$, $B=X_0^{r_0}$, with $X_0$ so large that the fixed exceptions
above are absent.  Choose $k'$ with $M_0p^{k'}\asymp B^{1/100}$ and put $m=k'-c_0$, enlarging the fixed
loss $c_0$ if necessary, so that
\begin{equation}\label{eq:25.18}
  p^m\gg X_0^2,\qquad \log n\ll X_0 .
\end{equation}
Prescribe in the lattice lemma the $p^{2m}$ elements $\mathsf h(a,b)$ of~\eqref{eq:25.5},
$0\le a,b<p^m$.  By the prime number theorem there are $\gg B/(\log X_0)^{r_0}$ squarefree divisors $d$ of
$n$ with exactly $r_0$ prime factors, all in the interval of the lemma; the exceptional set has
$O(B^{24/100})$ elements, so a positive proportion of these $d$ are good.  At $v_0$ the reductions of the
kernel pairs are uniformly distributed over all pairs of cyclic subgroups of order $n$ of $C_1,C_2$.  For a
mark $f$ write $\beta_i$ for its reduced isogenies, and call a prime $\ell\mid n$ matched if the second
kernel line at $\ell$ is the image of the first under $u$; this has probability $1/(\ell+1)$,
independently over the primes.  For a good $d$ require the matched primes to be exactly those dividing
$d$; the probability is
\begin{equation}\label{eq:25.19}
  \prod_{\ell\mid d}\frac1{\ell+1}\prod_{\ell\mid n/d}\Bigl(1-\frac1{\ell+1}\Bigr)
  =d^{-1}\prod_{\ell\mid n}\frac\ell{\ell+1}\gg\frac1d ,
\end{equation}
and, conditionally on this event, the first kernel of order $d$ is uniform among its
$\prod_{\ell\mid d}(\ell+1)$ possibilities, since for each first line there is exactly one matching second
line.  Choose its quotient $\alpha\colon C_1\to C'$ of degree $d$, with target a representative; there are
boundedly many identifications.  Since there are $O(B/M^2)$ exceptional $\alpha$ and at least $B$ kernels,
the proportion lost is $O(M^{-2})$, less than one half for large $X_0$.  For each prescribed grid element
take $\alpha'$ from~\eqref{eq:25.16} and put $\lambda=\alpha^{-1}\alpha'$.  It has norm one,
denominators supported on $d$, and satisfies~\eqref{eq:25.6}; its conjugate $\lambda_2=u\lambda
u^{-1}$ is integral away from $d$: the congruence modulo $M_0$ clears the possible denominators at the
prime-to-$p$ part of $d_0$, and the $p$-adic closeness clears those at $p$.  Moreover
\begin{equation}\label{eq:25.20}
  \beta_1\lambda,\quad\beta_2\lambda_2\quad\text{are integral}:
\end{equation}
$\beta_1$ factors through $\alpha$, and at the primes of $d$ the map $\beta_2u$ kills the corresponding
kernel of $\alpha$, by matching, while $u^{-1}$ has no denominators there.  The two compositions have
degree $n$, hence cyclic kernel.  At $t=t(\lambda)$ the isogenies $f_i(t)\phi_i$ are integral of degree $n$:
multiplied by $d$ they are integral prime-to-$p$ isogenies whose reductions kill the full $d$-torsion
by~\eqref{eq:25.20}, and reduction is bijective on that torsion, so they factor through $[d]$.  They
therefore give another mark of the packet, and by~\eqref{eq:25.4} and~\eqref{eq:25.7} the
value $\Xi_f(t(\lambda))$ is the horizontal isomorphism at this new mark, since
$(g_1^*)^{-1}Ug_2^*=(f_1^*)^{-1}(\phi_1^*)^{-1}U\phi_2^*f_2^*=(f_1^*)^{-1}\Xi(t(\lambda))f_2^*$ for
$g_i=f_i(t)\phi_i$.  Near it the target deformation coordinates are \'etale and the horizontal system is
determined by its initial isomorphism, so $F_f$ vanishes there to order $b_*$, not merely to order one.
By~\eqref{eq:25.6} the function $F_f(\psi(x,y))$ satisfies the hypotheses of Step~8.  The events
in~\eqref{eq:25.19} for different $d$ are disjoint, so the proportion $\delta_1$ of successful marks
satisfies
\begin{equation}\label{eq:25.21}
  \delta_1\gg(\log X_0)^{-200}.
\end{equation}

\emph{Step 11: the contradiction.}  On the fixed $p$-adic bidisc of~\eqref{eq:25.5} all the
expressions for the finitely many marks of the fixed packet are analytic, their target $j$-invariants have
norm at most one, and $P$ has integer coefficients; so the logarithmic suprema of $F_f(\psi)$ are bounded
by $C_n$, independently of $L_P$ and $b_*$.  For a successful mark Step~8 bounds the logarithm of the Gauss
norm of the leading form in $x,y$ by $C_n-p^mb_*\log p$; returning to $t_1,t_2$ changes this by at most
$Cb_*$, since the leading form transforms by the fixed invertible linear part of $\psi$.  For every other
mark the bound $C_n+Cb_*$ holds.  The Gauss norm is multiplicative, so by~\eqref{eq:25.18}
and~\eqref{eq:25.21}
\begin{equation}\label{eq:25.22}
  \log\|Q\|_{v_0}\le C_n+C|\mathcal M_n|b_*-c\,|\mathcal M_n|\,b_*\,\frac{X_0^2}{(\log X_0)^{200}} .
\end{equation}
By~\eqref{eq:25.14} the other places contribute at most $C|\mathcal M_n|b_*(1+X_0)+C_n$, and the
weight of $v_0$ is a positive constant of the fixed field $F_1$.  Choose $X_0$ so large that the negative
term dominates, and then $L_P$ so large that $C_n$ is absorbed, as $b_*\ge n^5L_P$.  Then
$\sum_v\frac{[F_{1,v}:\Q_v]}{[F_1:\Q]}\log\|Q\|_v<0$, which is impossible: for a nonzero coefficient $q'$
of $Q$, the product formula gives $\sum_v\frac{[F_{1,v}:\Q_v]}{[F_1:\Q]}\log|q'|_v=0$, and $|q'|_v\le\|Q\|_v$
at every place.  So $U$ is not algebraic.
\end{proof}

At good models over unramified local fields, Theorem~\ref{thm:25.6} is also contained in
Theorem~\ref{thm:38.3} of Part~\ref{part:VIII}, which allows complex multiplication, and Theorem~\ref{thm:25.7}
overlaps Theorem~\ref{thm:38.6}; the statements here allow arbitrary ramification.

\subsection{Rational special classes}
\label{sec:25.3}

In this subsection $M=\bigoplus_\nu h^1(E_\nu)$ is as in \S\ref{sec:25.1}, with pairwise
nonisogenous factors.  A \emph{rational special class} of an object $N$ of $\langle M\rangle$ (tensor
constructions, summands and duals included) is an element of $\Hom(\mathbb 1,\mathrm{sp}\,N)$ with
rational coefficients; it \emph{lifts} if it is the specialization of a rational class of $N$.  Its
comparison vector is its image in $R_\dR(N)\otimes\Cp$ (\S\ref{sec:2.10}).

\begin{theorem}\label{thm:25.7}
Suppose that every factor $E_\nu$ has supersingular reduction.  A rational special class of an object of
$\langle M\rangle$ has a comparison vector with all coordinates in $k_0$, in algebraic bases, if and only
if it lifts.
\end{theorem}

\begin{proof}
Fix the rational special tensor category and its fibre functor over $k_0$.  For a non-CM factor let $D_i$
be the rational endomorphism algebra of the special fibre of its $h^1$, with composition in the motive
category; for a CM factor the specialized quadratic field gives a norm-one torus in its quaternion algebra.
The normalized motivic group, acting on the special realizations, is the scalar extension of the rational
inner form
\begin{equation}\label{eq:25.23}
  J_\Q=\prod_{i=1}^a\SL_1(D_i)\times\prod_{j=1}^b\operatorname{Res}^1_{K_j/\Q}\mathbb G_m .
\end{equation}
It acts rationally on the rational special Hom spaces of tensor constructions, by composition with the
endomorphisms and their tensor products and duals, and the specialized idempotents of generic tensor
summands commute with this action, by the centralizer description of
Proposition~\ref{prop:25.2}(1) after extension to $k_0$ and descent of the corresponding endomorphism
identities.  Let $c$ be a rational special class in such an object, and $R\subseteq J$ its stabilizer,
defined over $\Q$.  After a $k_0$-frame and the normalization of the common determinant, the comparison
point has a representative $g\in J(\Cp)$.  If $gc$ is algebraic, then
\begin{equation}\label{eq:25.24}
  g\in g_0R(\Cp)\quad\text{for some }g_0\in J(k_0),
\end{equation}
because the fibre of the orbit map over $gc$ is nonempty over an extension of the algebraically closed
field $k_0$ and so has a $k_0$-point; absorbing a $k_0$-representative of a component of $R$ we may
replace $R$ by $R^\circ$.  We show $R^\circ=J$.

\emph{Projections to the non-CM factors.}  The Lie algebra of each projection of $R^\circ$ is a rational
subalgebra of the trace-zero quaternions, which at the real place form the compact simple
three-dimensional Lie algebra, in which a proper subalgebra has dimension $0$ or $1$ (the bracket of
imaginary quaternions is a nonzero multiple of the cross product).  In the one-dimensional case the
rational line has a nonscalar rational quaternion generator $d$ centralized by the connected group; in the
zero-dimensional case take any nonscalar $d$.  Then~\eqref{eq:25.24} makes the matrix of $d$ at the
comparison point algebraic, against Theorem~\ref{thm:37.1} for a non-CM factor.  So every non-CM
projection is all of $\SL_1(D_i)$.

\emph{No diagonals.}  A subdirect Lie subalgebra of a product of simple Lie algebras is a product of
diagonally identified simple factors: its solvable radical maps to solvable ideals of the simple
projections and is zero, and each simple summand maps isomorphically or trivially to each factor.  A
diagonal between two non-CM factors identifies their projective two-dimensional representations.
Composing with the identification induced by a special quasi-isogeny between the two supersingular
curves reduces the diagonal isomorphism to an automorphism of a rational quaternion algebra, which is
inner by the Skolem--Noether theorem \cite[Tag~074Q]{Stacks}; equivalently, the intertwiner space of the
two standard representations is one-dimensional and descends to the rational special Hom space.  So a
diagonal gives a nonzero rational special quasi-isogeny $u$ fixed, at least projectively, by $R^\circ$,
whose comparison matrix is projectively algebraic by~\eqref{eq:25.24}, hence algebraic, since its
determinant is fixed by the polarizations and is algebraic.  This contradicts Theorem~\ref{thm:25.6}.  So
the derived group of $R^\circ$ contains all the simple factors independently.

\emph{The CM projection.}  The connected torus obtained by projecting $R^\circ$ to the CM quotient is
defined over $\Q$, and the rational cocharacter space of that quotient is a direct sum of distinct
one-dimensional quadratic-character spaces; a proper connected rational subtorus has zero projection to
at least one of them, by the independence of characters.  The corresponding CM frame
in~\eqref{eq:25.24} would then be algebraic in that coordinate, and conjugating a special quaternion
outside the quadratic field would give a nonscalar special endomorphism with algebraic matrix, against
Theorem~\ref{thm:37.1}.  So the CM projection is full, and $R^\circ=J$.

Finally $c$ is fixed by the normalized motivic group; it has weight zero, so it is fixed by the common
weight as well.  The invariants of the motivic group in the tensor object are exactly the generic classes,
under the identification of the comparison space, and the inclusion of rational generic classes into
rational special classes is rational linear, so membership after extension of scalars to $k_0$ descends to
$\Q$; thus $c$ lifts.  The converse follows from functoriality of specialization and the algebraicity of
the de Rham realizations of generic classes.
\end{proof}

For the general case we need a hypothesis on ordinary classes:

\smallskip
\noindent\textup{(OC)} \emph{Between two elliptic curves over $k_0$ without complex multiplication, not
isogenous over $k_0$, whose reductions lie in one ordinary special isogeny class, no nonzero special
quasi-isogeny has a comparison matrix with all entries in $k_0$.}
\smallskip

\noindent Statement (OC) is Corollary~\ref{cor:26.7}(1) below; with Theorem~\ref{thm:25.8}(2) it gives
Corollary~\ref{cor:26.8}.

\begin{theorem}\label{thm:25.8}
Let $M$ be arbitrary, as in \S\textup{\ref{sec:25.1}}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If no ordinary special class contains the reductions of two non-CM factors, the conclusion of
  Theorem~\textup{\ref{thm:25.7}} holds for $M$.
\item If \textup{(OC)} holds, the conclusion of Theorem~\textup{\ref{thm:25.7}} holds for every $M$.
\item Conversely, a nonzero special quasi-isogeny as in \textup{(OC)} with algebraic comparison matrix is a
  rational special class of a Hom object, with algebraic comparison vector, that does not lift.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the normalized motivic group over $k_0$ and let $R$ be the stabilizer of the rational special vector.
The normalized connected special group lies in $R^\circ$, and it contains the full special diagonal torus on
every ordinary class.  A proper connected projection to an ordinary non-CM factor $\SL_2$ that contains the
special torus fixes one of the two eigenlines of the torus, by the two root spaces of $\mathfrak{sl}_2$
under the torus; by~\eqref{eq:25.24} this gives an algebraic eigenline for a nonscalar element of the
ordinary quadratic algebra, against Theorem~\ref{thm:37.1}.  The supersingular and CM projections are
treated by the rational descent of the proof of Theorem~\ref{thm:25.7}: for an automorphism of the
coefficient field over $\Q$, compare the special fibre functor with its conjugate by a tensor isomorphism
over $k_0$, which exists because the torsor of fibre-functor isomorphisms of the finite-type tensor
category has a point over the algebraically closed field; it preserves the rational class, the
polarizations and all rational special endomorphisms, and two choices differ by the special group, which
fixes these.  In rational quaternion bases on the supersingular factors and the specialized quadratic bases
on the CM tori the projected stabilizers are therefore invariant under rational descent, which is all the
projection arguments use.  A simple diagonal joining two different ordinary classes, or an ordinary and the
supersingular class, is impossible, because the special torus of an ordinary class acts nontrivially on only
its own coordinate of the pair.  A diagonal within one ordinary class has a one-dimensional intertwiner
space consisting of special Hom vectors: the ordinary special torus fixes the intertwiner and the common
scalar acts trivially on Hom.  The same fibre-functor descent gives a rational line of intertwiners in the
rational special Hom space, whose algebraic comparison is excluded by (OC); under the hypothesis of (1) no
such diagonal exists.  This proves (1) and (2), and (3) is immediate.
\end{proof}

\subsection{Points of transcendence degree one}
\label{sec:25.4}

The following statement concerns the geometry of $\cH_M$, not the comparison point.

\begin{proposition}\label{prop:25.9}
Let $M$ be as in \S\textup{\ref{sec:25.1}}, let $J=\SL_2^a\times\mathbb G_m^b$ be the normalized
motivic group over $k_0$ and $J_0$ the normalized special group, so that $\cH_M=J/J_0$ \textup{(}proof of
Theorem~\textup{\ref{thm:25.3}}\textup{)}, and suppose $\dim\cH_M>0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a point $x\in\cH_M(\Cp)$ of transcendence degree exactly one over $k_0$ such that for every
  finite-dimensional algebraic representation $V$ of $J$ over $k_0$ and every $v\in V(k_0)^{J_0}$, if
  $xv\in V(k_0)$ then $v$ is $J$-invariant.
\item At this point, every nonzero $k_0$-line in the special realization of a non-CM factor with
  supersingular reduction, each of the two eigenlines of the special endomorphisms on a non-CM factor
  with ordinary reduction, and, on a CM factor with supersingular reduction, every eigenline of a
  rational special endomorphism outside its quadratic field, is sent to a line not defined over $k_0$;
  these lines are preserved by $J_0$, so the condition depends only on the point.  The same holds for
  the dual action; and on these factors a nonscalar rational special endomorphism that does not lift
  sends no nonzero $k_0$-vector to a $k_0$-vector.
\item For every $1\le r\le\dim\cH_M$ there are points of transcendence degree $r$ with the properties of
  \textup{(1)} and \textup{(2)}, and the point of \textup{(1)} can be chosen in any prescribed nonempty open
  subset of $\cH_M(\Cp)$.
\item If $\dim\cH_M>1$, the points of \textup{(1)} are not generic in $\cH_M$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Fix distinct positive integers $m_i$, indexed by the non-CM factors, and distinct $\lambda_j\in
k_0^\times$, indexed by the CM factors, and consider
\[
  A_i(t)=\begin{pmatrix}1&t^{m_i}\\t^{m_i}&1+t^{2m_i}\end{pmatrix},\qquad B_j(t)=1+\lambda_jt,\qquad
  \gamma(t)=\bigl((A_i(t))_i,(B_j(t))_j\bigr),
\]
a rational map from an open subset of $\A^1$ to $J$ with $\gamma(0)=1$ and all determinants one.  The
smallest algebraic subgroup containing the curve is $J$.  It has connected Zariski closure, since the curve
is irreducible through $1$.  On an $\SL_2$-factor there is no common fixed line: the wedge of $(\mu,\mu')$
with its image under the matrix with off-diagonal parameter $w$ is $w(\mu^2-\mu'^2)+w^2\mu\mu'$, which does
not vanish identically for $(\mu,\mu')\ne0$, and every proper connected subgroup of $\SL_2$ over an
algebraically closed field is solvable and fixes a line; so each projection is full.  A projective
diagonal between two factors would identify their projective matrix curves up to a constant projective
conjugation, which preserves the order of first departure from the identity, whereas these orders are the
distinct $m_i$.  A character trivial on the torus part of the curve would give
$\prod_j(1+\lambda_jt)^{n_j}=1$, and the orders at the distinct zeros give all $n_j=0$.  So the curve
generates $J$.  Take $t_*\in\Cp$ transcendental over $k_0$ outside the finitely many excluded values and
put $x=\gamma(t_*)J_0$.  If $xv$ is algebraic for a $J_0$-invariant $v$, the rational vector function
$\gamma(t)v$ over $k_0$ takes a value in $V(k_0)$ at the transcendental $t_*$, so it is constant, equal to
its value $v$ at $0$; hence $v$ is fixed by the group generated by the curve, which is $J$.  The point has
transcendence degree at most one, and not zero: otherwise the curve in $J/J_0$ would be constant, hence
contained in $J_0$, since it starts at the identity coset, contradicting $J_0\ne J$.

(2) On a non-CM factor the curve $A_i(t)$ sends every fixed nonzero $k_0$-line to a nonconstant line, by the
wedge computation at $t=0$, so the image at $t_*$ is not algebraic; the lines named in (2) are
$J_0$-stable, since $J_0$ acts by $\pm1$ on the supersingular factors and through the diagonal torus,
which fixes exactly the two eigenlines, on an ordinary class, so the conclusion holds at $x$.  On a CM factor the normalized action is
diagonal with parameter $B_j(t)$, and its only fixed projective lines are the two CM axes.  In the
decomposition $D=K\oplus Kj$ of the quaternion algebra, with $ja=\bar aj$ for $a\in K$ (equivalently, $j$
anticommutes with a trace-zero generator of $K$), an element outside $K$ has both off-diagonal entries
nonzero after splitting, so its eigenlines avoid the CM axes and also move.  The dual statements follow
from the dual action.  If a nonscalar quadratic operator sends a nonzero algebraic vector $v$ to an
algebraic vector $w$, then either $v,w$ are dependent and give an algebraic eigenline, or they form an
algebraic basis in which the operator is determined by its quadratic equation; both are excluded.

(3) Choose a chain of irreducible closed $k_0$-subvarieties of $\cH_M$ containing the closure of the curve
of (1), of every dimension $r$ up to $\dim\cH_M$, which exists by the dimension theory of finite-type
domains, and take a $k_0$-generic $\Cp$-point $y$ of the member $Y_r$ of dimension $r$; such points exist
since $k_0$ is countable and $\Cp$ has infinite transcendence degree over it.  If a test of (1) or (2)
failed at $y$, the corresponding algebraic equations with output in $k_0$ would hold on $Y_r$, hence on the
curve, which is impossible; the line tests descend to the quotient because the special group preserves the
tested lines.  For the last assertion translate $\gamma$ on the left by an algebraic frame close to a lift
of a point of the prescribed open set, which exists by density of algebraic points in the split group, and
take $t_*$ small and transcendental; left translation preserves the generation argument, and algebraic
projective transformations preserve algebraicity of lines.

(4) A point of transcendence degree one is generic only if $\dim\cH_M=1$.
\end{proof}

\section{Algebraic covectors on special homomorphisms of abelian varieties}
\label{sec:26}

This section proves an injectivity statement, with a measure, for the readings of special
homomorphisms of abelian varieties on algebraic covectors, by the method of Theorem~\ref{thm:36.1}
(algebraic jets on universal vector extensions) and without Theorem~\ref{thm:3.1}.  Its measure is
uniform in the degree of the field of the coefficients.  For elliptic curves it gives lower bounds for the
scalar spans that Corollary~\ref{cor:24.2}(1) determines exactly: $10\le\rho\le17$ and $5\le d\le9$
in the supersingular and ordinary cases (Corollaries~\ref{cor:26.10} and~\ref{cor:26.11}), where the exact
values are $17$ and $9$.  The proofs of Corollaries~\ref{cor:26.10} and~\ref{cor:26.11} use neither the
exclusion theorem nor the period inputs of \S\S\ref{sec:2.3}--\ref{sec:2.5}.

\subsection{The statement}
\label{sec:26.1}

Fix finitely many pairwise nonisogenous simple abelian varieties $A_1,\dots,A_t$ over $k_0$ with good
reduction at the place of $k_0\hookrightarrow\Cp$, and an abelian variety $C$ over $\Fpbar$.  Put
\[
  D_i=\End^0(A_i),\qquad U_i=H^1_\dR(A_i/k_0),\qquad H_i=\Hom^0(A_{i,s},C),
\]
where $A_{i,s}$ is the special fibre.  Composition on the right through reduction makes $H_i$ a right
$D_i$-space; pull-back makes $U_i$ a right $D_i$-module, so $U_i^\vee$ is a left $D_i$-module.  A
subscript $k_0$ denotes extension of scalars from $\Q$.  Let $W_C=H^1_\crys(C_0/W(\kappa))[1/p]\otimes\Cp$
for a fixed model $C_0$ of $C$ over a finite field $\kappa$, over which all the finitely many morphisms used
at once are defined, and the fixed residue embedding, and let $W_C^\vee$ be its $\Cp$-linear dual.  For
$\phi\in H_i$ write $\phi^*_{\rm BO}\colon W_C\to U_i\otimes\Cp$ for the pull-back through the comparison
of Berthelot and Ogus.

\begin{theorem}\label{thm:26.1}
The $k_0$-linear map
\[
  T_C\colon\mathcal D_C=\bigoplus_{i=1}^tH_{i,k_0}\otimes_{D_{i,k_0}}U_i^\vee\longrightarrow W_C^\vee,\qquad
  \phi\otimes v\longmapsto v\circ\phi^*_{\rm BO},
\]
is injective.  Fix an algebraic basis of $\mathcal D_C$, a basis of $W_C^\vee$ over the finite local field of
definition, the maximum norms, and a number field $F_V$ containing the algebraic data.  There are
$c,a>0$, depending only on these data, such that for every nonzero $u\in\mathcal D_C$
\[
  -\log\frac{\|T_C(u)\|_p}{\|u\|_p}\le c\bigl([F_V([u]):\Q]\,(1+h([u]))\bigr)^a ,
\]
where $[u]$ is the projective class of $u$ in the algebraic basis and $h$ is the absolute logarithmic
projective height.  The coefficients of $u$ may generate local fields of arbitrary ramification.  For a
fixed coefficient field and integral coefficients of house at most $H\ge2$, the right side is a power of
$1+\log H$.  The constants are not effective.
\end{theorem}

Another basis of $W_C^\vee$ over a finite local field gives an equivalent norm.

\subsection{Reduction to a moving special surjection}
\label{sec:26.2}

The map $T_C$ is balanced, since $(\phi d)^*=d^*\phi^*$ and $D_i$ acts on $U_i^\vee$ by precomposition,
and it is functorial in $C$.  Split $C$ up to a fixed isogeny into simple factors; both sides, the map and
the norms split accordingly up to fixed factors.  In the fixed new algebraic coordinates one of the
projections of $u$ has local norm comparable to $\|u\|_p$; its projective height is at most
$h([u])+O(1)$, and after one enlargement of $F_V$ its coordinates lie in $F_V([u])$.  This reduces us to a
simple $C$, of dimension $g_C>0$; empty or zero-dimensional cases are vacuous.  Fix, once and for all, an
isogeny from $C$ to the reduction of an abelian scheme over the ring of integers of a finite extension of
$\Q_p$.  It exists after a finite extension by Honda's theorem, in the form stated by Oort
\cite[\S\S1.5--1.7]{Oor09}, which gives a lift over a local domain up to isogeny; to pass to the integers of
a finite local field, descend the abelian scheme by finite presentation to a finitely generated
$\Z$-subdomain localized at the induced closed point, with local ring $R'$ of dimension $d'$ and finite
residue field, extend $p$ to a system of parameters $p,x_2,\dots,x_{d'}$, and take a minimal prime over
$(x_2,\dots,x_{d'})$, which does not contain $p$ because a minimal prime there has height at most $d'-1$
\cite[Tag~0BBZ]{Stacks}; the quotient is a local domain in which $p$ generates an ideal of definition, its
completion is finite and torsion-free over $\Z_p$, and the integral closure in a field factor of its
generic algebra gives the required lift, after a further finite residue extension.  Alternatively lift a
principally polarized representative on the smooth Siegel moduli space with auxiliary prime-to-$p$ level.
Composing the arrows with this isogeny changes everything by fixed factors, so we write $C$ for the lifted
special object.

For each $i$ choose a right $D_i$-basis of $H_i$ consisting of integral maps.  In this basis an element of
$\mathcal D_C$ is a tuple of covectors, and $T_C$ evaluates one algebraic covector on the map of Lie spaces
induced by one special surjection.  We prove more, allowing any list of $m_i$ right $D_i$-independent
integral maps $\phi_{ij}\colon A_{i,s}\to C$, $0\le m_i\le\dim_{D_i}H_i$, with $\sum_im_i>0$.  Put
\[
  A=\prod_iA_i^{m_i},\qquad \mathcal B=A^\vee,\qquad n=\dim A,\qquad \phi=(\phi_{ij})\colon A_s\to C ,
\]
the last summing the components; it is surjective, since $C$ is simple and $\phi\ne0$, so $n\ge g_C$.  Let
$B\ge2$ bound the integral coordinates of the $\phi_{ij}$ in fixed integral Hom bases; all reductions and
fixed morphisms are defined over one finite field.  Let $G=E(\mathcal B)=\operatorname{Pic}^{\natural,0}(A)$
be the universal vector extension of $\mathcal B$, with $\Lie G=U=H^1_\dR(A/k_0)$ of dimension $2n$, and
put $T=\phi^*_{\rm BO}\colon W_C\to U\otimes\Cp$ and $V=\operatorname{im}T$.  For
$\ell\in U^\vee(k_0)\setminus\{0\}$ put $D_\ell=[F_V([\ell]):\Q]$, $L_\ell=1+h([\ell])$ and $\mathcal
W_\ell=BD_\ell L_\ell$.  We shall prove
\begin{equation}\label{eq:26.1}
  -\log\bigl(\|\ell T\|_p/\|\ell\|_p\bigr)\le C_1\mathcal W_\ell^{\,C_2},
\end{equation}
with positive constants $C_1,C_2$ depending only on the fixed data, which may change from line to line.
The finitely many subproducts that occur are fixed in advance; fields of definition of the base morphisms,
Lie bases, sections and endomorphism bases are absorbed into $F_V$.  Theorem~\ref{thm:26.1} follows, with
$B$ bounded by the fixed basis arrows: the tuple of covectors determined by $u$ is $\ell$, with
$\|\ell\|_p\asymp\|u\|_p$ and $h([\ell])=h([u])+O(1)$.

\begin{lemma}\label{lem:26.2}
There is a left inverse $J_\phi$ of $T$ with $\|T\|_p\le C_1$ and $\|J_\phi\|_p\le C_1B^{C_2}$.  If
$n=g_C$, then~\eqref{eq:26.1} holds.
\end{lemma}

\begin{proof}
Solve $\phi r=1_C$ for $r$ in the rational Hom space; a solution exists by Poincar\'e's complete
reducibility.  The linear system has fixed size and integral coefficients $O(B)$ up to fixed denominators,
so minor inversion gives a solution with numerators and denominators $O(B^{C_2})$, and $J_\phi=r^*_{\rm BO}$
satisfies $J_\phi T=1$ and the bound in fixed local bases.  If $n=g_C$, then $T$ is invertible and
$TJ_\phi=1$, so $\|\ell\|_p\le\|\ell T\|_p\|J_\phi\|_p$.
\end{proof}

Assume from now on $n>g_C$, and argue by induction on $n$.

\subsection{The integral realization}
\label{sec:26.3}

Work first over a fixed finite extension $F_0$ of $\Q_p$ containing the comparison matrices of a finite
basis, the lift of $C$ and all the good-model data, with ring of integers $\cO_0$, uniformizer $\pi$ and
ramification index $e_0$.  Boldface letters denote good models.  Let $\mathbf P$ be the group scheme of
line bundles algebraically equivalent to zero with relative integrable connection on the lift of $C$, the
group $E^\natural$ of \cite[(2.4), p.~111]{Cre90}; it is the universal vector extension of the dual of that
lift \cite[\S2, Theorem~2.7, p.~112]{Cre90}.  Its Lie algebra is $H^1_\dR$: by \cite[(2.5), p.~111]{Cre90}
line bundles with integrable connection are classified by $R^1f_*$ of the multiplicative de~Rham complex
$\cO^\times\xrightarrow{d\log}\Omega^1\to\Omega^2\to\cdots$; on points with values in $S[\varepsilon]$ that
are trivial modulo~$\varepsilon$, the maps $1+\varepsilon g\mapsto g$ and
$d\log(1+\varepsilon g)=\varepsilon\,dg$ identify this kernel with $R^1f_*$ of the de~Rham complex, that is,
with $H^1_\dR$, and such line bundles lie in $\mathrm{Pic}^0$ because $S[\varepsilon]$ and $S$ have the same
points.  Let $\mathbf G$ be the corresponding model of $G$.

In this subsection $\cX$ denotes the good model of $A$ over $\cO_0$ and $\mathcal Y$ the lift of
$C$, both abelian schemes over $\cO_0$, and $\phi\colon\cX_s\to\mathcal Y_s$ the special
homomorphism; a subscript $p$ denotes reduction modulo $p$, as in \S\ref{sec:35.1}.  Thus
$\mathbf P=\mathcal G_{\mathcal Y}$ and $\mathbf G=\mathcal G_{\cX}$, where $\mathcal G_{\cX}$
is the group scheme of line bundles algebraically equivalent to zero on $\cX$ with integrable
connection, rigidified along the zero section.  It is the group $E^\natural$ of \cite[(2.4), p.~111]{Cre90}, the universal vector extension of the
dual abelian scheme \cite[\S2, Theorem~2.7, p.~112]{Cre90}, and its formation commutes with every
base change.  With the rigidification along the zero section it represents the functor of such
rigidified pairs on $\cX_S/S$ for all $\cO_0$-schemes $S$, and it carries a universal rigidified
pair, by the argument of \S\ref{sec:35.1}, which uses only that the structure sheaf of $\cX_S$
pushes forward to $\cO_S$ universally.  For an affine open cover $(U_i)$ of
$\cX$, a tangent vector of $\mathcal G_{\cX}$ at the origin is given, as in \S\ref{sec:35.1},
by frames $e_i$ with $e_j=(1+\epsilon b_{ij})e_i$ and $\nabla e_i=\epsilon\,\omega_ie_i$, where
\begin{equation*}\tag{I1}\label{eq:I1}
  b_{ij}+b_{jk}=b_{ik},\qquad \omega_j-\omega_i=db_{ij},\qquad d\omega_i=0,
\end{equation*}
the last condition being the integrability, and a change of frames adds $(b_j-b_i,db_i)$.  So
$\Lie\mathcal G_{\cX}=H^1_\dR(\cX/\cO_0)$, computed by the \v{C}ech classes $(b_{ij},\omega_i)$
of~\eqref{eq:I1}.

\emph{Primitives in several variables.}  Let $W$ be an affine open of $\mathcal Y$ with \'etale
coordinates $t=(t_1,\dots,t_{g_C})$, let $\mathcal T=\operatorname{Spf}R_{\mathcal T}$ with
$R_{\mathcal T}$ a $p$-adically complete flat $\cO_0$-algebra, and let
$\mathcal U=\operatorname{Spf}\mathsf A$ be an affine open of the $p$-adic completion of
$W\times\mathcal T$; differentials are taken relative to $\mathcal T$.  We do not ask $\mathcal U$
to be a product of opens: the universal line bundle has a frame on no such product.  The ring
$\mathsf A$ is $p$-adically complete and flat over $\cO_0$, and $\mathsf A/p^\nu$ is \'etale over
$(R_{\mathcal T}/p^\nu)[t]$ for every $\nu\ge1$.  Hence there is a unique continuous
$R_{\mathcal T}$-algebra homomorphism
\[
  \tau\colon\mathsf A\longrightarrow\mathsf A[[X_1,\dots,X_{g_C}]],\qquad \tau(t_a)=t_a+X_a,\qquad
  \tau\equiv\mathrm{id}\pmod{(X)},
\]
the Taylor expansion; it satisfies $\partial_{X_a}\tau=\tau\,\partial_{t_a}=\partial_{t_a}\tau$.
For a closed one-form $\omega=\sum_a\omega_a\,dt_a$ put $\alpha_a=\tau(\omega_a)$ and
\begin{equation*}\tag{I2}\label{eq:I2}
  \mathcal I_\omega(X)=\sum_{j\ge1}\frac1j\sum_{a=1}^{g_C}X_a\,(\alpha_a)_{j-1}(X)\ \in\
  (\mathsf A\otimes\Q)[[X]],
\end{equation*}
the subscript denoting the homogeneous part of that degree in $X$.  Let $f,g\colon\mathcal
V\to\mathcal U$ be two morphisms over $\mathcal T$ from a $p$-adic formal affine scheme
$\mathcal V$, flat over $\cO_0$, which agree modulo $p$, and put $\delta=f^*t-g^*t\in
p\,\cO(\mathcal V)^{g_C}$.  Define
\begin{equation*}\tag{I3}\label{eq:I3}
  I_{g,f}(\omega)=\sum_{j\ge1}\frac1j\sum_{a}\delta_a\,g^*\bigl((\alpha_a)_{j-1}\bigr)(\delta),
\end{equation*}
that is, $\mathcal I_\omega$ with $g^*$ applied to its coefficients and $\delta$ substituted for
$X$.  The term of index $j$ is divisible by $p^{\,j-v_p(j)}$, and $j-v_p(j)\ge1$ tends to
infinity; so the series converges in $\cO(\mathcal V)$ and $I_{g,f}(\omega)\in p\,\cO(\mathcal
V)$, also for $p=2$.  In one variable this is~\eqref{eq:35.2}.

\begin{namedthm}{Lemma (primitives in several variables)}
With these notations, for closed $\omega$ and morphisms $f,g,k$ that agree modulo $p$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $f^*F=\sum_\beta g^*(F_\beta)\,\delta^\beta$ for $F\in\mathsf A$, where
  $\tau(F)=\sum_\beta F_\beta X^\beta$;
\item $d\,I_{g,f}(\omega)=f^*\omega-g^*\omega$;
\item $I_{g,f}(\omega)+I_{f,k}(\omega)=I_{g,k}(\omega)$ and $I_{g,g}(\omega)=0$;
\item $I_{g,f}(\omega)$ does not depend on the \'etale coordinates $t$, and it is additive in
  $\omega$;
\item $I_{g,f}(dF)=f^*F-g^*F$ for $F\in\mathsf A$, and
  $I_{g,f}(dw/w)=\log\bigl(f^*w/g^*w\bigr)$ for a unit $w\in\mathsf A^\times$, where
  $f^*w/g^*w\in1+p\,\cO(\mathcal V)$.
\end{enumerate}
\end{namedthm}

\begin{proof}
(1) Both sides are continuous $R_{\mathcal T}$-algebra homomorphisms $\mathsf A\to\cO(\mathcal V)$
with the same values $g^*t_a+\delta_a=f^*t_a$ on the coordinates, and they are congruent modulo
$p$, since $f\equiv g$ and $\delta\equiv0$.  As $t$ is \'etale, a homomorphism is determined
modulo $p^{\nu+1}$ by its values on $t$ and its reduction modulo $p^\nu$; so they are equal.

(2)--(5) We first prove identities of formal power series over $\mathsf A\otimes\Q$.  Write
$d$ for the total differential in $t$ and $X$, and
$\tau(\omega)=\sum_a\alpha_a(X)(dt_a+dX_a)$.  We claim
\begin{equation*}\tag{I4}\label{eq:I4}
  d\,\mathcal I_\omega=\tau(\omega)-\omega ,\qquad \mathcal I_\omega(0)=0 .
\end{equation*}
As $\omega$ is closed, $\partial_{t_b}\omega_a=\partial_{t_a}\omega_b$, hence
$\partial_{X_b}\alpha_a=\partial_{X_a}\alpha_b=\partial_{t_b}\alpha_a$.  By Euler's identity
$\sum_aX_a\partial_{X_a}P=jP$ for $P$ homogeneous of degree $j$,
\[
  \partial_{X_b}\mathcal I_\omega=\sum_{j\ge1}\frac1j\Bigl((\alpha_b)_{j-1}+\sum_aX_a\,
  \partial_{X_a}(\alpha_b)_{j-1}\Bigr)=\sum_{j\ge1}(\alpha_b)_{j-1}=\alpha_b ,
\]
\[
  \partial_{t_b}\mathcal I_\omega=\sum_{j\ge1}\frac1j\sum_aX_a\,\partial_{X_a}(\alpha_b)_j
  =\sum_{j\ge1}(\alpha_b)_j=\alpha_b-\alpha_b(0),
\]
which is~\eqref{eq:I4}.  A power series $\Phi$ over $\mathsf A\otimes\Q$ in any number of
variables $X,Y$ with $d\Phi=0$ and $\Phi(0)=0$ is zero, because its derivatives in the
variables vanish.  So $\mathcal I_\omega$ is the only solution of~\eqref{eq:I4}.  This
gives three consequences.  First, with a second set of variables $Y$ and the expansion
$\tau_X$ applied to the coefficients of a series in $Y$,
\begin{equation*}\tag{I5}\label{eq:I5}
  \mathcal I_\omega(X)+\tau_X\bigl(\mathcal I_\omega(Y)\bigr)=\mathcal I_\omega(X+Y),
\end{equation*}
since the difference $\Phi$ of the two sides vanishes at $X=Y=0$ and has
$d\Phi=(\tau_X\omega-\omega)+(\tau_{X+Y}\omega-\tau_X\omega)-(\tau_{X+Y}\omega-\omega)=0$.
Second, for other \'etale coordinates $t'$ on $W$, with $X'=\tau(t')-t'$, the series
$\mathcal I'_\omega(X')$ formed with $t'$ satisfies~\eqref{eq:I4} when $X'$ is expressed
through $X$, so it equals $\mathcal I_\omega(X)$.  Third, $\mathcal I_{dF}=\tau(F)-F$ and
$\mathcal I_{dw/w}=\log(\tau(w)/w)$, since the right sides satisfy~\eqref{eq:I4}.

Now substitute.  In each series above the part of total degree $j$ has coefficients in
$\sum_{j'\le j}j'^{-1}\mathsf A$, because the Taylor expansion $\tau$ and the change of coordinates
$X'(X)$ have integral coefficients; so on substituting $g^*$ for the coefficients and elements of
$p\,\cO(\mathcal V)$ for the variables, all terms of total degree $j$ are divisible by
$p^{\,j-\lfloor\log_pj\rfloor}$, the series converge unconditionally, and identities of formal power
series remain true.  By~(1), substituting $(g^*,\delta)$ is the pull-back by a morphism through which
$f$ factors, $\tau$ becoming $f^*$; so~\eqref{eq:I4} gives~(2).
In~\eqref{eq:I5} substitute $X\mapsto\delta$ and $Y\mapsto\delta'=k^*t-f^*t$: by~(1) the
middle term becomes $I_{f,k}(\omega)$, and the right side becomes $I_{g,k}(\omega)$, which
is~(3).  The second and third consequences give~(4) and~(5); additivity in $\omega$ is clear
from~\eqref{eq:I3}, and $\log$ converges on $1+p\,\cO(\mathcal V)$.
\end{proof}

\begin{namedthm}{Lemma (crystalline pull-back in all dimensions)}
Let $\cX'$ and $\mathcal Y'$ be abelian schemes over $\cO_0$; in the applications they are
$\cX,\mathcal Y$ or $\mathcal Y,\mathcal Y$.  Let $h\colon\cX'_p\to\mathcal Y'_p$ be a morphism over
$\cO_0/p\cO_0$, let $(V_i)$ be an affine cover of $\cX'$ refining the inverse images of affine
opens of $\mathcal Y'$ with \'etale coordinates, and let $h_i\colon V_i^\wedge\to\mathcal
Y'^\wedge$ be morphisms of $p$-adic formal completions lifting $h$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The crystalline pull-back
  $h^*\colon H^1_\dR(\mathcal Y'/\cO_0)=H^1_\crys(\mathcal Y'_p/(\cO_0,p\cO_0))\to
  H^1_\crys(\cX'_p/(\cO_0,p\cO_0))=H^1_\dR(\cX'/\cO_0)$, defined as in~\eqref{eq:35.3}, sends
  the class of a cocycle $(b_{ij},\omega_i)$ as in~\eqref{eq:I1} to the class of
  \begin{equation*}\tag{I6}\label{eq:I6}
    \bigl(h_j^*b_{ij}+I_{h_i,h_j}(\omega_i),\ h_i^*\omega_i\bigr),
  \end{equation*}
  with $I$ as in~\eqref{eq:I3}.
\item If the reduction $h_s$ is a homomorphism, then, after tensoring with $F_0$, $h^*$ is the
  pull-back by $h_s$ transported through the comparison of Berthelot and Ogus on both sides.
\end{enumerate}
\end{namedthm}

\begin{proof}
These are Propositions~\ref{prop:35.1} and~\ref{prop:35.2}, whose proofs apply to smooth
proper $\cO_0$-schemes of any dimension with the following changes.

(1) The identification of both crystalline groups with de~Rham cohomology
(\S\ref{sec:35.2}), the description of a class by a locally split extension of the structure
crystal with a horizontal generator $\mathsf u$ of the subobject and local lifts $v_i$ of $1$,
$v_j-v_i=b_{ij}\mathsf u$ and $\nabla v_i=\omega_i\mathsf u$, and the
evaluation of the pull-back through the local lifts $h_i$ do not use the dimension.  On an
overlap, the comparison isomorphism of the crystal between the lifts $f=h_j$ and $g=h_i$ is
$\sum_\beta\delta^{[\beta]}\,g^*(\nabla^\beta\,\cdot\,)$, the sum over all multi-indices in the
\'etale coordinates, with $\delta^{[\beta]}=\delta^\beta/\beta!$
\cite[\S60.17, proof of Proposition~60.17.4, and Lemma~60.17.5]{Stacks}.  For $\beta\ne0$ and
any $a$ with $\beta_a>0$, $\nabla^\beta v_j=\partial^{\beta-e_a}(\omega_{j,a})\,\mathsf u$, because
$\nabla v_j=\omega_j\mathsf u$ and $\mathsf u$ is horizontal; this does not depend on $a$ because
$\omega_j$ is closed.  In~\eqref{eq:I3} the coefficient of $\delta^\beta$ is
$\sum_{a:\beta_a>0}g^*\partial^{\beta-e_a}(\omega_{j,a})/\bigl(|\beta|\,(\beta-e_a)!\bigr)
=g^*\partial^{\beta-e_a}(\omega_{j,a})/\beta!$, because $\sum_a\beta_a=|\beta|$.  So the Taylor
term is $I_{h_i,h_j}(\omega_j)\,\mathsf u$, and the pulled-back extension has the \v{C}ech data
$(h_i^*b_{ij}+I_{h_i,h_j}(\omega_j),\,h_i^*\omega_i)$.  By parts~(4) and~(5) of the lemma on
primitives, $I_{h_i,h_j}(\omega_j)=I_{h_i,h_j}(\omega_i)+h_j^*b_{ij}-h_i^*b_{ij}$, which
gives~\eqref{eq:I6}.  The convergence used is that of~\eqref{eq:I3}; the divided
powers of $(2)$ are not used to be nilpotent.

(2) We use the notation of the proof of Proposition~\ref{prop:35.2}, with $O=\cO_0$ and
$e=e_0$, writing $\widetilde e=\lceil e_0/(p-1)\rceil$ for the integer called $m$ there,
$J=\pi^{\widetilde e}\cO_0$ and $a_0=\min\{i\ge0:p^i\ge\widetilde e\}$.  The top arrow of the
square of that proof is the base change isomorphism of crystalline cohomology along
$(W(\kappa),pW(\kappa))\to(\cO_0,J)$ for the smooth proper $\kappa$-scheme $\cX'^{(a_0)}_s$,
applied modulo each power of $p$ and passed to the limit (the complexes are perfect and $\cO_0$
is finite free over $W(\kappa)$, so the limit commutes with the tensor product)
\cite[Remark~60.24.9 (Tag~07MU)]{Stacks}; the ring map is flat, and the arrow is functorial in
the scheme.  The two vertical arrows have kernel and cokernel killed by $p^{2\mathsf g}$ for each
twist, $\mathsf g$ being the relative dimension of the scheme (the case of $H^1$ in
\cite[Lemma~60.25.6 (Tag~07QB)]{Stacks}).
The identification of the bottom arrow with the comparison of Berthelot and Ogus
\cite[Introduction, (2)--(4), and Remark~4.18]{AY25} is stated for smooth proper formal
schemes.  The rest of the proof is unchanged.
\end{proof}

\begin{lemma}\label{lem:26.3}
There are a fixed integer $N_\Psi\ge0$, independent of $B$, and a homomorphism of $\pi$-adic formal
completions $\Psi\colon\widehat{\mathbf P}\to\widehat{\mathbf G}$ over $\cO_0$ whose differential, in
generic de Rham cohomology, is $p^{N_\Psi}T$, and whose reduction is the pull-back by $\phi$ followed by
$[p^{N_\Psi}]$.  The reduced image $B_0\subset\mathbf P_s$ of $[p]$ is a smooth proper connected subgroup
of dimension $g_C$, isogenous to the dual of $C$.  For a fixed very ample symmetric line bundle $\cL$ on $\mathcal
B$, extended amply over the local model, the pull-back of $\cL^{d}$ to $B_0$ by the projection of $\Psi_s$
has at most $C_1B^{C_2}d^{g_C}$ sections, for $d\ge1$.
\end{lemma}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:26.3}}]
Put $r_1=\min\{j\ge0:p^j\ge e_0\}$, $u_p=1$ if $p$ is odd, $u_p=2$ if $p=2$, and
$N_\Psi=r_1+v_p(u_p)$.  These depend only on $p$ and $e_0$.  The construction is that of
Proposition~\ref{prop:35.3}(1),(2), in all dimensions.

\emph{Step 1: a homomorphism modulo $p$.}  For the formal group of a commutative smooth group
scheme over a ring of characteristic $p$, the series $[p]$ has no terms of degree less than
$p$ in the parameters: in the series of the sum of $p$ independent points permute the points
cyclically; on setting them equal, every orbit of size $p$ of monomials contributes $p$ times
a term, hence zero, and the fixed monomials have total degree divisible by $p$.  Choose an
affine open cover $(V_i)$ of $\cX_p$ and morphisms $a_i\colon V_i\to\mathcal Y_p$ lifting
$\phi|_{V_{i,s}}$; they exist because $\mathcal Y$ is smooth.  On an overlap the difference
$a_i-a_j$ is zero modulo $\pi$, so it factors through the formal group of $\mathcal Y_p$ with
parameters in $\pi\cO$; the series $[p]$ maps parameters in $\pi^j\cO$ to $\pi^{pj}\cO$, and
$\pi^{p^{r_1}}=0$ in $\cO_0/p\cO_0$.  Hence $[p^{r_1}]\circ a_i=[p^{r_1}]\circ a_j$ on overlaps,
and the maps $[p^{r_1}]\circ a_i$ glue to a morphism $h\colon\cX_p\to\mathcal Y_p$, which does
not depend on the lifts.  The same argument on $\cX_p\times\cX_p$, applied to the difference
between local lifts of $\phi(x+y)$ and of $\phi(x)+\phi(y)$, shows that $h$ is a
homomorphism.  Its reduction is $h_s=[p^{r_1}]\circ\phi$.

\emph{Step 2: the transport.}  Let $(V_i)$ and $h_i\colon V_i^\wedge\to\mathcal Y^\wedge$ be as
in the lemma on crystalline pull-back, for this $h$; the lifts exist because $\mathcal Y$ is
smooth, by lifting successively modulo $p^\nu$ on affine opens as in the proof of
Proposition~\ref{prop:35.1}.  Let $\mathcal T$ be a $p$-adic formal scheme, flat
over $\cO_0$, and $(L,\nabla)$ a line bundle with integrable connection on
$\mathcal Y\times\mathcal T$ relative to $\mathcal T$.  On $V_i\cap V_j$ the two lifts agree
modulo $p$.  Locally on $(V_i\cap V_j)\times\mathcal T$ choose an affine open $\mathcal U$ of
$\mathcal Y\times\mathcal T$ containing the common image and lying over an affine open of
$\mathcal Y$ with \'etale coordinates, and a frame $e$ of $L$ on $\mathcal U$, with
$\nabla e=\alpha\,e$; the form $\alpha$ is closed because $\nabla$ is integrable.  Define
\[
  \chi_{ij}\colon(h_i\times1)^*L^{\otimes u_p}\longrightarrow(h_j\times1)^*L^{\otimes u_p},\qquad
  \chi_{ij}\bigl(h_i^*e^{\otimes u_p}\bigr)=\exp\bigl(-u_p\,I_{h_i,h_j}(\alpha)\bigr)\,h_j^*e^{\otimes u_p}.
\]
Here $u_p\,I_{h_i,h_j}(\alpha)\in pu_p\,\cO$ and $v_p(pu_p)>1/(p-1)$, so the exponential converges,
and it is congruent to $1$ modulo $p$; for $p=2$ this is the reason for the factor $u_p=2$.  The
map does not depend on the frame: for $e'=we$ with a unit $w$, parts~(4) and~(5) of the lemma on primitives
give $I_{h_i,h_j}(\alpha')=I_{h_i,h_j}(\alpha)+\log(h_j^*w/h_i^*w)$, and
$\exp(-u_p\log x)=x^{-u_p}$ for $x\in1+p\,\cO$ (for $p=2$, $x^2\in1+4\cO$ and
$\log x^2=2\log x$); hence both frames give
$\chi_{ij}(h_i^*e'^{\otimes u_p})=h_i^*w^{u_p}\,\exp(-u_pI_{h_i,h_j}(\alpha))\,h_j^*e^{\otimes u_p}$.  So
$\chi_{ij}$ is a well-defined isomorphism on $(V_i\cap V_j)\times\mathcal T$.  It is horizontal
for the pulled-back connections: with $E=\exp(-u_pI_{h_i,h_j}(\alpha))$,
\[
  \nabla\bigl(E\,h_j^*e^{\otimes u_p}\bigr)=\bigl(-u_p\,dI_{h_i,h_j}(\alpha)+u_p\,h_j^*\alpha\bigr)
  E\,h_j^*e^{\otimes u_p}=u_p\,h_i^*\alpha\cdot E\,h_j^*e^{\otimes u_p},
\]
by part~(2) of the lemma on primitives, and $\nabla(h_i^*e^{\otimes u_p})=u_p\,h_i^*\alpha\cdot
h_i^*e^{\otimes u_p}$.  By part~(3) of that lemma, $\chi_{jk}\chi_{ij}=\chi_{ik}$ and
$\chi_{ii}=1$.  By additivity of the primitive, $\chi_{ij}$ is compatible with tensor products
of pairs $(L,\nabla)$.  All these identities hold in rings that are flat over $\cO_0$, where
they were proved.
Finally, the construction commutes with base change.  Let $\rho\colon\mathcal T'\to\mathcal T$ be
a morphism of $p$-adic formal schemes flat over $\cO_0$.  By its uniqueness, the Taylor expansion
of $\mathcal U\times_{\mathcal T}\mathcal T'$ is the base change of that of $\mathcal U$; hence
$I_{h_i,h_j}(\rho^*\alpha)=\rho^*I_{h_i,h_j}(\alpha)$, and the transport of
$(1\times\rho)^*(L,\nabla)$ is $(1\times\rho)^*\chi_{ij}$.

\emph{Step 3: the homomorphism.}  The pairs $(h_i\times1)^*(L,\nabla)^{\otimes u_p}$, glued by
the $\chi_{ij}$, form a line bundle with integrable connection on
$\cX^\wedge\times\mathcal T$ relative to $\mathcal T$.  Another cover and other lifts give a
canonically isomorphic pair, by the transports between the two systems of lifts and
part~(3) of the lemma on primitives.  Rigidify it by the inverse of the pull-back of its restriction
to the zero section.  Apply this to the universal rigidified pair on
$\mathcal Y\times\widehat{\mathcal G}_{\mathcal Y}$, where $\widehat{\mathcal G}_{\mathcal Y}$,
the $p$-adic completion of the smooth $\cO_0$-scheme $\mathcal G_{\mathcal Y}$, is flat over
$\cO_0$.  Modulo each $p^\nu$ the result is a rigidified line bundle with integrable connection
on $\cX\times\mathcal G_{\mathcal Y}$ over $\cO_0/p^\nu$; it is algebraically equivalent to zero
on the fibres, because it is trivial over the origin of the connected scheme
$\mathcal G_{\mathcal Y}$.  By representability it is classified by a morphism
$\mathcal G_{\mathcal Y}\otimes\cO_0/p^\nu\to\mathcal G_{\cX}\otimes\cO_0/p^\nu$; these are
compatible in $\nu$ and give a morphism of formal schemes
\[
  \Psi\colon\widehat{\mathcal G}_{\mathcal Y}=\widehat{\mathbf P}\longrightarrow
  \widehat{\mathcal G}_{\cX}=\widehat{\mathbf G} .
\]
By the compatibility with base change, for every $\mathcal T$ as in Step~2 and every morphism
$\rho\colon\mathcal T\to\widehat{\mathcal G}_{\mathcal Y}$, the composite $\Psi\circ\rho$ classifies
the pair obtained by applying Step~2 and the gluing above to the pull-back of the universal pair
by $1\times\rho$.
The compatibility with tensor products, applied on
$\widehat{\mathcal G}_{\mathcal Y}\times\widehat{\mathcal G}_{\mathcal Y}$ to the two
pull-backs of the universal pair, whose product is its pull-back by the group law, shows that
$\Psi$ is a homomorphism.

\emph{Step 4: the reduction.}  The transports are congruent to $1$ modulo $p$ and the lifts
$h_i$ are congruent to $h$.  So modulo $p$ the map $\Psi$ sends $(L,\nabla)$ to
$h^*(L,\nabla)^{\otimes u_p}$.  For a line bundle algebraically equivalent to zero with
integrable connection on an abelian variety over an algebraically closed field, the pull-back
along the addition is the external tensor product of the pull-backs along the two projections:
this holds for the bundles by \cite[Chapter~I, Proposition~8.4]{Mil08} and the
rigidifications, and the two connections differ by a global one-form on the product
that vanishes on both axes, hence is zero, global one-forms on an abelian variety being
invariant.  Therefore pull-back along a sum of homomorphisms is the tensor product of the
pull-backs on geometric points, and $[p^{r_1}]^*=[p^{r_1}]$ on each of the two fibres of
$\mathcal G_{\mathcal Y}$, which are smooth.  On the special fibre
\[
  \Psi_s=[u_p]\circ h_s^*=[u_p]\circ\phi^*\circ[p^{r_1}]^*=[p^{N_\Psi}]\circ\phi^* ,
\]
the pull-back by $\phi$ followed by $[p^{N_\Psi}]$.

\emph{Step 5: the differential.}  Apply Step~2 with $\mathcal T=\operatorname{Spf}\cO_0[\epsilon]/
(\epsilon^2)$ to the pair given by a cocycle $(b_{ij},\omega_i)$ as in~\eqref{eq:I1}, with
frames $e_i$ on opens $W_i\supseteq h(V_i)$.  On $V_i\cap V_j$ both lifts map to $W_i\cap W_j$,
where $e_i^{\otimes u_p}=(1-\epsilon u_pb_{ij})e_j^{\otimes u_p}$, so
\[
  \chi_{ij}\bigl(h_i^*e_i^{\otimes u_p}\bigr)=\bigl(1-\epsilon u_p\,I_{h_i,h_j}(\omega_i)\bigr)
  h_j^*e_i^{\otimes u_p}=\Bigl(1-\epsilon u_p\bigl(h_j^*b_{ij}+I_{h_i,h_j}(\omega_i)\bigr)\Bigr)
  h_j^*e_j^{\otimes u_p} .
\]
Thus the glued pair has the frames $f_i=h_i^*e_i^{\otimes u_p}$ with
$f_j=\bigl(1+\epsilon u_p(h_j^*b_{ij}+I_{h_i,h_j}(\omega_i))\bigr)f_i$ and
$\nabla f_i=\epsilon u_p\,h_i^*\omega_i\,f_i$; the rigidification does not change its class.
By~\eqref{eq:I6}, the differential of $\Psi$ on
$\Lie\mathbf P=H^1_\dR(\mathcal Y/\cO_0)$ is $u_p\,h^*$, with $h^*$ the crystalline pull-back.
By part~(2) of the lemma on crystalline pull-back, after tensoring with $F_0$ this is $u_p$ times the pull-back by
$h_s=[p^{r_1}]\circ\phi$ through the comparison of Berthelot and Ogus.  That pull-back is contravariantly functorial, so it is the composite of $\phi^*_{\rm BO}$ with the
pull-back by the reduction of $[p^{r_1}]\colon\mathcal Y\to\mathcal Y$.  The latter is the de~Rham
pull-back by $[p^{r_1}]$: apply the lemma on crystalline pull-back to the reduction of
$[p^{r_1}]$ modulo $p$, with the local lifts given by $[p^{r_1}]$ itself, for which all the
primitives in~\eqref{eq:I6} vanish.  In the \v{C}ech description of
$\Lie\mathcal G_{\mathcal Y}$ the de~Rham pull-back by $[p^{r_1}]$ is the differential of
$[p^{r_1}]^*$ on $\mathcal G_{\mathcal Y}$, and $[p^{r_1}]^*=[p^{r_1}]$ on the generic fibre by
Step~4; so it is multiplication by $p^{r_1}$.  Hence
\[
  d\Psi=u_p\,p^{r_1}\,\phi^*_{\rm BO}=p^{N_\Psi}T .
\]

\emph{Step 6: the subgroup $B_0$ and its sections.}  In the special fibre $[p]$ kills the
vector kernel of $\mathbf P_s$, so it factors through the dual of $C$, where the composite is
$[p]$; hence its reduced image $B_0$ is a smooth proper connected subgroup of dimension $g_C$
over the perfect residue field, and the projection of $B_0$ to the dual of $C$ is an isogeny.
By Step~4 the composite of $B_0\subset\mathbf P_s$, $\Psi_s$ and the projection to
$\mathcal B_s$ is this isogeny followed by the dual of $\phi$ and by $[p^{N_\Psi}]$; the dual of
$\phi$ has finite kernel because $\phi$ is surjective.  So this composite
$\psi_0\colon B_0\to\mathcal B_s$ is a homomorphism with finite kernel, and $\psi_0^*\cL$ is
ample.  In fixed integral bases of the groups of homomorphisms, $\psi_0=\sum_kn_k\psi_k$ with
fixed $\psi_k$ and integers $n_k=O(B)$.  By the theorem of the cube the class of
$\psi_0^*\cL$ in the N\'eron--Severi group is a quadratic form in $(n_k)$ with fixed
coefficients \cite[Chapter~I, Corollary~5.3]{Mil08}, so its top self-intersection is
$O(B^{2g_C})$.  For an ample line bundle $\mathcal N$ on an abelian variety of dimension
$g_C$, exactly one cohomology group of $\mathcal N^d$ is nonzero and its Euler characteristic
is $d^{g_C}(\mathcal N^{g_C})/g_C!$ \cite[Chapter~I, Theorem~11.1]{Mil08}, so
$\dim H^0(\mathcal N^d)\le d^{g_C}(\mathcal N^{g_C})/g_C!$.  This gives the bound
$C_1B^{C_2}d^{g_C}$ for the sections of $\psi_0^*\cL^d$, with $C_2=2g_C$.
\end{proof}

\subsection{An alternative from algebraic jets}
\label{sec:26.4}

Fix a small $\epsilon>0$ and a large integer $m$, and put $d=\lfloor\epsilon m^{1-1/n}\rfloor$,
$f=\lfloor\epsilon m\rfloor$ and $S=\ker\ell$.  We use the compactification $\bar G$ of the vector torsor $G\to\mathcal B$ with fibres
$\mathbb P^n$ and the line bundles $\cM_{d,f}$ of class $d\mathsf H+f\mathsf P$ defined below.

\emph{The compactification.}  We fix the notation for the zero estimate.  Let $k$ be an
algebraically closed field of characteristic zero over which $\mathcal B$, $G$ and $\cL$ are
defined, and recall that $\cL$ is very ample (Lemma~\ref{lem:26.3}).  Write $\mathsf V=\ker(G\to\mathcal B)\cong\Ga^n$ for the
vector kernel.  The $\mathsf V$-torsor $G\to\mathcal B$ is the inverse image of the section $1$ in
an extension of vector bundles
\begin{equation*}\tag{ZE0}\label{eq:ZE0}
  0\longrightarrow\mathsf V\otimes\cO_{\mathcal B}\longrightarrow\mathcal F\longrightarrow
  \cO_{\mathcal B}\longrightarrow0 ,
\end{equation*}
and $\bar G=\operatorname{Proj}\Sym\mathcal F^\vee$ is the bundle of lines in $\mathcal F$, with
projection $\pr\colon\bar G\to\mathcal B$ and fibres $\mathbb P^n$.  Let $\cO(1)$ be the
tautological quotient of $\pr^*\mathcal F^\vee$.  The inclusion
$\cO_{\mathcal B}\to\mathcal F^\vee$ dual to~\eqref{eq:ZE0} gives a section of $\cO(1)$ whose
zero scheme is the divisor at infinity
\[
  D_\infty=\operatorname{Proj}\Sym(\mathsf V^\vee\otimes\cO_{\mathcal B})=\mathcal B\times\mathbb
  P(\mathsf V),\qquad G=\bar G\smallsetminus D_\infty ,
\]
so $\cO(1)=\cO(D_\infty)$ is trivialized on $G$, and $\cO(1)|_{D_\infty}$ is the pull-back of
$\cO_{\mathbb P(\mathsf V)}(1)$.  Put $\cM_{d,f}=\pr^*\cL^d\otimes\cO(f)$, and write $\mathsf H$,
$\mathsf P$ for the classes of $\pr^*\cL$ and $\cO(1)$.  For a closed subscheme $Z\subset\bar G$
of dimension $e$ and line bundles $\mathcal N_1,\dots,\mathcal N_e$ we use the intersection
numbers $(\mathcal N_1\cdots\mathcal N_e\cdot Z)$ of \cite[Definition~33.45.3
(Tag~0BEP)]{Stacks}, extended linearly to cycles, and we write
$\deg_\cL\mathcal B_0=(\cL^{\dim\mathcal B_0}\cdot\mathcal B_0)$ for an abelian subvariety
$\mathcal B_0\subset\mathcal B$.  We shall use four facts.

\smallskip
\emph{\textup{(F1)} Translations.}  The addition $G\times G\to G$ extends to an action
$\mu\colon G\times\bar G\to\bar G$ with $\mu^{-1}(D_\infty)=G\times D_\infty$.  Indeed, over
$G\times\mathcal B$ the map $(t,a)\mapsto(t,t+a)$ is an isomorphism from the pull-back of the
torsor $G$ along the second projection to its pull-back along $(t,b)\mapsto\pr(t)+b$, and it
commutes with the action of $\mathsf V$; an isomorphism of $\mathsf V$-torsors is the same as an
isomorphism of the corresponding extensions~\eqref{eq:ZE0} inducing the identity on both
ends, and it extends to the bundles of lines, preserving the divisors at infinity.  Hence, for
$y\in G$ with image $\bar y\in\mathcal B$, the translation $\tau_y$ of $\bar G$ covers the
translation $\tau_{\bar y}$ of $\mathcal B$, and
\begin{equation*}\tag{ZE1}\label{eq:ZE1}
  \tau_y^*\cO(1)=\cO(1),\qquad \tau_y^*\cM_{d,f}=\pr^*(\tau_{\bar y}^*\cL^d)\otimes\cO(f).
\end{equation*}

\emph{\textup{(F2)} Positivity.}  For every integral closed subscheme $Z\subset\bar G$ of
dimension $e$ and all $i+j=e$, $(\mathsf H^i\mathsf P^j\cdot Z)\ge0$.  We induct on $e$; for
$e=0$ the number is $\dim_kH^0(Z,\cO_Z)>0$.  Let $e\ge1$.  If $i\ge1$, the global generation of
$\cL$ gives a section of $\pr^*\cL$ that does not vanish identically on $Z$.  If $i=0$ and
$Z\not\subset D_\infty$, the canonical section of $\cO(D_\infty)=\cO(1)$ does not vanish
identically on $Z$.  If $i=0$ and $Z\subset D_\infty=\mathcal B\times\mathbb P(\mathsf V)$, the
restriction of $\cO(1)$ to $Z$ is pulled back from $\cO_{\mathbb P(\mathsf V)}(1)$, which is
globally generated, so again some section of $\cO(1)|_Z$ does not vanish identically.  In each
case the zero scheme $D$ of the section is an effective Cartier divisor on $Z$, and
$(\mathsf H^i\mathsf P^j\cdot Z)$ equals the number of the same kind for $D$ with one factor
removed \cite[Lemma~33.45.8 (Tag~0BEU)]{Stacks}, which is a sum with positive coefficients of
such numbers on the integral components of $D$, of dimension $e-1$ \cite[Lemma~33.45.6
(Tag~0BES)]{Stacks}.  By multilinearity \cite[Lemma~33.45.5 (Tag~0BER)]{Stacks},
$(\cM_{\delta,f}^{\,e}\cdot Z)\ge0$ for all $\delta,f\ge0$, and every term of its binomial
expansion is nonnegative.

\emph{\textup{(F3)} The top degree.}  For $\delta,f\ge0$,
\begin{equation*}\tag{ZE2}\label{eq:ZE2}
  (\cM_{\delta,f}^{\,2n}\cdot\bar G)=\binom{2n}{n}\,\delta^nf^n\,\deg_\cL\mathcal B .
\end{equation*}
Indeed $(\mathsf H^i\mathsf P^{2n-i}\cdot\bar G)=0$ for $i>n$, since $n+1$ general members of
$|\cL|$ have empty intersection.  For $i\le n$, cutting once by $D_\infty$ gives
$(\mathsf H^i\mathsf P^{2n-i}\cdot\bar G)=(\mathsf H^i\mathsf P^{2n-i-1}\cdot D_\infty)$, and on
$D_\infty=\mathcal B\times\mathbb P^{n-1}$ the two classes are pulled back from the factors; the
number is $0$ if $2n-i-1>n-1$, that is if $i<n$, and it is $\deg_\cL\mathcal B$ if $i=n$.

\emph{\textup{(F4)} Subgroups.}  Let $G'\subset G$ be a connected algebraic subgroup, with image
the abelian subvariety $\mathcal B_0\subset\mathcal B$ of codimension $a'$ and with
$\mathsf V'=G'\cap\mathsf V$ of codimension $b'$ in $\mathsf V$, and let $\bar G'$ be its closure
in $\bar G$.  Then
\begin{equation*}\tag{ZE3}\label{eq:ZE3}
  (\mathsf H^{\,n-a'}\mathsf P^{\,n-b'}\cdot\bar G')=\deg_\cL\mathcal B_0 .
\end{equation*}
Indeed $\mathsf V'$ is a vector subgroup, the characteristic being zero, and $G'\to\mathcal B_0$
is a $\mathsf V'$-torsor.  By \textup{(F1)} the group $G'$ acts on $\bar G'$ over its transitive
action on $\mathcal B_0$, so all fibres of $\bar G'\to\mathcal B_0$ are translates of one another
and the morphism is flat, by generic flatness; the same holds for $\bar G'\cap D_\infty$, which
has smaller dimension than $\bar G'$.  The fibre of $\bar G'$ over $b\in\mathcal B_0$ therefore
has pure dimension $n-b'$; its part in $G$ is a translate of $\mathsf V'$, with closure a linear
subspace $\Lambda_b\cong\mathbb P^{n-b'}$ of the fibre $\mathbb P^n$ of $\bar G$, and its part at
infinity has smaller dimension.  So the cycle of the fibre is $[\Lambda_b]$, and
$(\mathsf P^{\,n-b'}\cdot\Lambda_b)=1$.  Cut $\bar G'$ successively by the pull-backs of $n-a'$
general members of $|\cL|$; by Bertini's theorem they meet $\mathcal B_0$ in
$\deg_\cL\mathcal B_0$ reduced points, and the cut is the disjoint union of the fibres over
these points.  \cite[Lemma~33.45.8 (Tag~0BEU)]{Stacks} gives~\eqref{eq:ZE3}.

\smallskip
A section of $\cM_{d,f}$ \emph{vanishes to order $>\mathsf t$ along $S$} at a point $a\in G$ if, for the
function $\sigma_{\rm loc}$ representing it in a local frame at $a$, all
$\partial_{\zeta_1}\cdots\partial_{\zeta_j}\sigma_{\rm loc}(a)$ with $j\le\mathsf t$ and $\zeta_i\in S$
vanish; here $\partial_\zeta$ is the invariant derivation of $G$ defined by $\zeta\in\Lie G$.  By
the product rule this does not depend on the frame.  By Taylor's formula for the exponential,
$\sigma_{\rm loc}(a+\exp x)=\sum_\gamma(\partial^\gamma\sigma_{\rm loc})(a)\,x^\gamma/\gamma!$ in
a basis of $\Lie G$, the condition at $a=0$ says that the Taylor coefficients at $0$ in
exponential coordinates along $S$ vanish through order $\mathsf t$.

\begin{namedthm}{Proposition (zero estimate)}
There is a constant $C_0$, depending only on $\mathcal B$ and $\cL$, with the following property.
Let $d,f,m\ge1$ be integers, let $S\subset\Lie G$ be a subspace, and let $\sigma$ be a nonzero
global section of $\cM_{d,f}$ on $\bar G$ that vanishes at $0$ to order $>m-1$ along $S$.  Then
there is a connected algebraic subgroup $G'\subsetneq G$, with image an abelian subvariety
$\mathcal B_0\subset\mathcal B$ of codimension $a'$ and with $G'\cap\mathsf V$ of codimension
$b'$ in $\mathsf V$, such that, with $r'=\dim\bigl((S+\Lie G')/\Lie G'\bigr)$,
\begin{equation*}\tag{ZE4}\label{eq:ZE4}
  1\le a'\le n,\qquad 0\le b'\le a',\qquad \Lie E(\mathcal B_0)\subseteq\Lie G',\qquad
  m^{r'}\deg_\cL\mathcal B_0\le C_0\,d^{a'}f^{b'} .
\end{equation*}
The constant does not depend on $d$, $f$, $m$, $S$ or $\sigma$.
\end{namedthm}

\begin{proof}
Put $\mathsf t_j=\lfloor jm/(4n+4)\rfloor$ for $0\le j\le2n+1$ and $M_0=\lfloor m/(4n+4)\rfloor$, so that
\begin{equation*}\tag{ZE5}\label{eq:ZE5}
  \mathsf t_{2n+1}\le m-1,\qquad \mathsf t_{j+1}-\mathsf t_j\ge M_0,\qquad M_0+1>\frac m{4n+4}.
\end{equation*}

\emph{Step 1: a stabilizer.}  Let $X_j\subset G$ be the set of points at which $\sigma$ vanishes
to order $>\mathsf t_j$ along $S$.  It is closed, $X_0\supseteq X_1\supseteq\dots\supseteq X_{2n+1}$, and
$0\in X_{2n+1}$ by hypothesis and~\eqref{eq:ZE5}.  As $\sigma\ne0$, $X_0$ is a proper closed
subset, so the $2n+2$ dimensions $\dim X_j$ lie in $\{0,\dots,2n-1\}$ and
$\dim X_j=\dim X_{j+1}$ for some $j\le2n$, which we fix.  Let $Y$ be an irreducible component of
$X_{j+1}$ of dimension $\dim X_{j+1}$; it is an irreducible component of $X_j$.  Put
\[
  \Sigma=\{a\in G:a+Y\subseteq X_j\}=\bigcap_{y\in Y}(X_j-y),
\]
a closed subset of $G$ containing the stabilizer of $Y$, and let $G'$ be the identity component
of that stabilizer.  Then $G'$ is an irreducible component of $\Sigma$.  Indeed, let $\Sigma_0$
be an irreducible component of $\Sigma$ containing $G'$.  The closure of $\Sigma_0+Y$ is
irreducible, lies in $X_j$ and contains $Y$, because $0\in\Sigma_0$; so it equals $Y$.  Hence
$a+Y\subseteq Y$, and then $a+Y=Y$, for every $a\in\Sigma_0$, so $\Sigma_0$ lies in the
stabilizer; being irreducible and containing $0$, it lies in $G'$.  Since $Y\ne G$, the subgroup
$G'$ is proper.  For $a\in G'$ and $y\in Y$ we have $a+y\in Y\subseteq X_{j+1}$:
\begin{equation*}
  \sigma\ \text{vanishes to order}>\mathsf t_{j+1}\ \text{along }S\text{ at every point of }G'+Y .
  \tag{$*$}
\end{equation*}

\emph{Step 2: equations of class $\cM_{d+1,f}$.}  Put $\cM'=\cM_{d+1,f}$.  Fix $y\in Y$, with
image $\bar y$.  Let $N\subset G$ be an affine open neighbourhood of $y$, and consider on
$N\times\bar G$ the morphisms $\mu(t,a)=\tau_t(a)$ of \textup{(F1)} and
$\nu(t,a)=\pr(a)-d\,\pr(t)\in\mathcal B$, and the line bundle
$\mathcal N=\mu^*\cM_{d,f}\otimes\nu^*\cL$.  By~\eqref{eq:ZE1} its restriction to
$\{t\}\times\bar G$ is $\pr^*\bigl(\tau_{\bar t}^*\cL^d\otimes\tau_{-d\bar t}^*\cL\bigr)\otimes\cO(f)$.
The map $x\mapsto\tau_x^*\cL\otimes\cL^{-1}$ is a homomorphism $\mathcal B\to\Pic(\mathcal B)$, by
the theorem of the square \cite[Chapter~I, Theorem~5.5]{Mil08}; so
$\tau_{\bar t}^*\cL^d\otimes\cL^{-d}$ and $\tau_{-d\bar t}^*\cL\otimes\cL^{-1}$ are inverse to
each other, and $\mathcal N|_{\{t\}\times\bar G}\cong\cM'$ for every $t$.  By the seesaw theorem
\cite[Chapter~I, Theorem~5.16 and Corollary~5.17]{Mil08}, applied to the complete variety
$\bar G$ and the variety $N$, $\mathcal N\cong\pr_2^*\cM'\otimes\pr_1^*\mathcal Q$ for a line
bundle $\mathcal Q$ on $N$; shrinking $N$ we fix an isomorphism
$\iota\colon\mathcal N\to\pr_2^*\cM'$.  For $\theta\in H^0(\mathcal B,\cL)$ put
\[
  F_\theta=\iota\bigl(\mu^*\sigma\otimes\nu^*\theta\bigr)\in H^0(N\times\bar G,\pr_2^*\cM')
  =\cO(N)\otimes_kH^0(\bar G,\cM') .
\]
Fix a basis $\zeta_1,\dots,\zeta_\rho$ of $S$ and write
$\partial^\beta=\partial_{\zeta_1}^{\beta_1}\cdots\partial_{\zeta_\rho}^{\beta_\rho}$; the
invariant derivations commute.  Applying $\partial^\beta$ to the coefficients in $\cO(N)$ and
evaluating at $t=y$ gives sections
\[
  E_{y,\theta,\beta}=\bigl(\partial_t^\beta F_\theta\bigr)\big|_{t=y}\in H^0(\bar G,\cM').
\]
Let $\mathfrak E$ be the set of all $E_{y,\theta,\beta}$ with $y\in Y$, $\theta\in
H^0(\mathcal B,\cL)$ and $|\beta|\le \mathsf t_j$.

Let $a\in G$.  Choose a frame $e$ of $\cM_{d,f}$ near $a+y$, a frame $e_\cL$ of $\cL$ near
$\pr(a)-d\bar y$ and a frame $e'$ of $\cM'$ near $a$, and write $\sigma=\sigma_{\rm loc}e$ and
$\theta=\theta_{\rm loc}e_\cL$.  Then $\iota(\mu^*e\otimes\nu^*e_\cL)=w\,\pr_2^*e'$ with a
function $w$ regular and nowhere zero near $(y,a)$, and near $(y,a)$
\begin{equation*}
  F_\theta(t,a')=w(t,a')\,\sigma_{\rm loc}(a'+t)\,\theta_{\rm loc}\bigl(\pr(a')-d\,\pr(t)\bigr)\,e'(a') .
  \tag{$**$}
\end{equation*}
An invariant derivation applied in $t$ or in $a'$ to $\sigma_{\rm loc}(a'+t)$ gives
$(\partial_\zeta\sigma_{\rm loc})(a'+t)$.  By the product rule, for all multi-indices
$\beta,\gamma$ in the directions $\zeta_1,\dots,\zeta_\rho$,
\begin{equation*}
  \partial_{a'}^\gamma\partial_t^\beta\bigl(F_\theta/e'\bigr)(y,a)
  =\sum_{\beta'\le\beta,\ \gamma'\le\gamma}c_{\beta',\gamma'}\,
  (\partial^{\beta'+\gamma'}\sigma_{\rm loc})(a+y),
  \tag{$*{*}*$}
\end{equation*}
where the $c_{\beta',\gamma'}$ are values of derivatives of $w\cdot(\theta_{\rm loc}\circ\nu)$,
and $c_{\beta,\gamma}=w(y,a)\,\theta_{\rm loc}(\pr(a)-d\bar y)$.  We draw two conclusions.

\emph{\textup{(a)} $\{a\in G:E(a)=0\text{ for all }E\in\mathfrak E\}=\Sigma$.}  Take $\gamma=0$
in~$(*{*}*)$.  If $a\in\Sigma$, then $a+y\in X_j$ for every $y\in Y$, the right side vanishes for
$|\beta|\le \mathsf t_j$, and $E_{y,\theta,\beta}(a)=0$.  Conversely let all $E\in\mathfrak E$ vanish at
$a$, and let $y\in Y$.  As $\cL$ is globally generated, some $\theta$ has
$\theta_{\rm loc}(\pr(a)-d\bar y)\ne0$, so $c_{\beta,0}\ne0$ for every $\beta$, and induction on
$|\beta|$ in~$(*{*}*)$ gives $(\partial^\beta\sigma_{\rm loc})(a+y)=0$ for $|\beta|\le \mathsf t_j$; that
is, $a+y\in X_j$.

\emph{\textup{(b)} Every $E\in\mathfrak E$ vanishes to order $>M_0$ along $S$ at every point of
$G'$.}  Let $a\in G'$, $|\beta|\le \mathsf t_j$ and $|\gamma|\le M_0$.  Every term on the right
of~$(*{*}*)$ has $|\beta'+\gamma'|\le \mathsf t_j+M_0\le \mathsf t_{j+1}$, by~\eqref{eq:ZE5}, and vanishes
by~$(*)$.

\emph{Step 3: multiplicity at the generic point of $G'$.}  By~(a) and Step~1, $G'$ is an
irreducible component of the zero set of $\mathfrak E$ in $G$; so its closure $\bar G'$ is an
irreducible component of the zero set $Z(\mathfrak E)\subset\bar G$, since an irreducible closed
subset of $Z(\mathfrak E)$ containing $\bar G'$ meets $G$ in an irreducible closed subset of
$\Sigma$ containing $G'$.  Let $\eta$ be the generic point of $\bar G'$ and $\mathsf O=\cO_{\bar
G,\eta}$, a regular local ring of dimension $c=a'+b'$, the codimension of $G'$.  Let $\mathfrak
a\subset\mathsf O$ be the ideal generated by the elements of $\mathfrak E$, read through a frame of
$\cM'$ at $\eta$; it is primary for the maximal ideal, and by noetherianity it is generated by
finitely many of them, $E_1,\dots,E_M$, which we choose so that they also define the closed set
$Z(\mathfrak E)$.

Choose $\xi_1,\dots,\xi_{r'}\in S$ whose classes are a basis of $(S+\Lie G')/\Lie G'$ and
complete them by $\xi_{r'+1},\dots,\xi_c\in\Lie G$ to a basis of a complement of $\Lie G'$.  The
formal exponential of $G$ gives a morphism of formal schemes
\[
  \psi\colon G'\times\widehat{\mathbb A}^c\longrightarrow\widehat G_{G'},\qquad
  (a,x)\longmapsto a+\exp\Bigl(\sum_{i\le c}x_i\xi_i\Bigr),
\]
from the completion of $G'\times\mathbb A^c$ along $G'\times\{0\}$ to the completion of $G$
along $G'$.  It is the identity on $G'$, and on conormal sheaves it is the isomorphism given by
the basis $(\xi_i)$ of $\Lie G/\Lie G'$; so it is an isomorphism, and it identifies the
completion of $\mathsf O$ with $k(G')[[x_1,\dots,x_c]]$.  By Taylor's formula, for a function $\Phi$
regular near a point of $G'$,
\[
  \psi^*\Phi=\sum_\gamma\frac{x^\gamma}{\gamma!}\,
  \bigl(\partial_{\xi_1}^{\gamma_1}\cdots\partial_{\xi_c}^{\gamma_c}\Phi\bigr)\big|_{G'} .
\]
Apply this to the local expression of $E\in\mathfrak E$ in a frame of $\cM'$ on an open set
meeting $G'$.  By~(b) the coefficients of the monomials in $x_1,\dots,x_{r'}$ alone, of degree at
most $M_0$, vanish.  Hence
\[
  \mathfrak a\,\widehat{\mathsf O}\subseteq J=(x_1,\dots,x_{r'})^{M_0+1}+(x_{r'+1},\dots,x_c),\qquad
  \operatorname{length}\widehat{\mathsf O}/J=\binom{M_0+r'}{r'}\ge\frac{(M_0+1)^{r'}}{r'!} .
\]
(If $r'=0$ the length is $1$.)  Consequently, for any $g_1,\dots,g_c\in\mathfrak a$ forming a
system of parameters of $\mathsf O$,
\begin{equation*}
  \operatorname{length}\mathsf O/(g_1,\dots,g_c)\ \ge\ \binom{M_0+r'}{r'} .
  \tag{$\dagger$}
\end{equation*}

\emph{Step 4: degree comparison.}  We construct $g_1,\dots,g_c$ as linear combinations of
$E_1,\dots,E_M$, one at a time, together with effective cycles $\alpha_h$ on $\bar G$ of pure
dimension $2n-h$.  Put $\alpha_0=[\bar G]$.  Suppose $h<c$ and that
$\alpha_h=\sum_Zm_Z[Z]$ is given.  A component $Z$ of $\alpha_h$ that contains $\bar G'$ is not
contained in $Z(\mathfrak E)$, because $\dim Z>\dim\bar G'$ and $\bar G'$ is an irreducible
component of $Z(\mathfrak E)$; so the combinations of $E_1,\dots,E_M$ vanishing on $Z$ form a
proper subspace, and a general combination $g_{h+1}$ vanishes identically on no component of
$\alpha_h$ containing $\bar G'$.  Let $\alpha_h'$ be the sum of the terms of $\alpha_h$ with
$Z\not\subseteq Z(g_{h+1})$, and put
\[
  \alpha_{h+1}=\sum_{Z\text{ in }\alpha_h'}m_Z\,[Z(g_{h+1}|_Z)],
\]
where $[Z(g_{h+1}|_Z)]$ is the cycle of the effective Cartier divisor of $Z$ cut out by
$g_{h+1}$.  By \cite[Lemmas~33.45.8 and~33.45.6]{Stacks} and \textup{(F2)},
\[
  (\cM'^{\,2n-h-1}\cdot\alpha_{h+1})=(\cM'^{\,2n-h}\cdot\alpha_h')\le(\cM'^{\,2n-h}\cdot\alpha_h),
  \qquad\text{so}\qquad(\cM'^{\,2n-c}\cdot\alpha_c)\le(\cM'^{\,2n}\cdot\bar G).
\]
The components of $\alpha_h$ through $\eta$ correspond to primes $\mathfrak p\subset\mathsf O$ with
$\dim\mathsf O_{\mathfrak p}=h$.  We claim that $g_1,\dots,g_h$ is a regular sequence in $\mathsf O$ and that
the coefficient in $\alpha_h$ of the component given by $\mathfrak p$ is
$\operatorname{length}\mathsf O_{\mathfrak p}/(g_1,\dots,g_h)$ if $\mathfrak p\supseteq(g_1,\dots,g_h)$
and $0$ otherwise.  This holds for $h=0$.  Suppose it holds for $h$.  The ring
$\mathsf O/(g_1,\dots,g_h)$ is Cohen--Macaulay, so its associated primes are its minimal primes, and
these are the components of $\alpha_h$ through $\eta$ with nonzero coefficient.  All of them are
kept in $\alpha_h'$, and $g_{h+1}$ lies in none of them, by its choice; so $g_{h+1}$ is a
nonzerodivisor on $\mathsf O/(g_1,\dots,g_h)$ and $g_1,\dots,g_{h+1}$ is a regular sequence.
For $\mathfrak q$ with $\dim\mathsf O_{\mathfrak q}=h+1$ containing $g_1,\dots,g_{h+1}$, the
coefficient of $\mathfrak q$ in $\alpha_{h+1}$ is
$\sum_{\mathfrak p}\operatorname{length}\mathsf O_{\mathfrak p}/(g_1,\dots,g_h)\cdot
\operatorname{length}\mathsf O_{\mathfrak q}/(\mathfrak p,g_{h+1})$, over the minimal primes
$\mathfrak p$ of $(g_1,\dots,g_h)\mathsf O_{\mathfrak q}$, which is
$\operatorname{length}\mathsf O_{\mathfrak q}/(g_1,\dots,g_{h+1})$ by \cite[Lemma~42.3.2
(Tag~02QG)]{Stacks}, applied to the one-dimensional ring $\mathsf O_{\mathfrak q}/(g_1,\dots,g_h)$ and
the nonzerodivisor $g_{h+1}$.  In particular $g_1,\dots,g_c$ is a system of parameters of $\mathsf O$,
and the coefficient of $[\bar G']$ in $\alpha_c$ is $\operatorname{length}\mathsf O/(g_1,\dots,g_c)$.
The other terms of $\alpha_c$ contribute nonnegatively, by \textup{(F2)}.  With~$(\dagger)$,
\eqref{eq:ZE2}, and~\eqref{eq:ZE3} together with \textup{(F2)} for the remaining terms of
the binomial expansion on $\bar G'$,
\[
  \binom{M_0+r'}{r'}\binom{2n-c}{n-a'}(d+1)^{n-a'}f^{\,n-b'}\deg_\cL\mathcal B_0
  \le\binom{M_0+r'}{r'}(\cM'^{\,2n-c}\cdot\bar G')
  \le\binom{2n}{n}(d+1)^nf^n\deg_\cL\mathcal B .
\]
By~\eqref{eq:ZE5}, $r'\le2n$ and $d+1\le2d$, this gives the last assertion
of~\eqref{eq:ZE4} with $C_0=(2n)!\,(4n+4)^{2n}\,2^n\binom{2n}{n}\deg_\cL\mathcal B$.

\emph{Step 5: the dimensions.}  The quotient $G'\to\mathcal B_0$ is an extension of
$\mathcal B_0$ by the vector group $G'\cap\mathsf V$.  By the universal property of
$E(\mathcal B_0)$ there is a homomorphism $E(\mathcal B_0)\to G'$ over $\mathcal B_0$, and its
composite with $G'\subset G$ is the map $E(\mathcal B_0)\to E(\mathcal B)$ induced by the
inclusion, by uniqueness.  On vector kernels the latter is dual to the restriction
$H^1(\mathcal B,\cO)\to H^1(\mathcal B_0,\cO)$, which is surjective because $\mathcal B_0$ has a
complement up to isogeny; so it is injective there, and it is injective on Lie algebras.  Hence
$\Lie E(\mathcal B_0)\subseteq\Lie G'$ and $\dim(G'\cap\mathsf V)\ge\dim\mathcal B_0$, that is
$b'\le a'$.  If $a'=0$, then $b'=0$ and $G'=G$; so $a'\ge1$.
\end{proof}

\emph{Charts and operators.}  All the data of this paragraph are defined over the fixed number
field $F_V$.  Fix a finite affine open cover $(W_i)$ of $\mathcal B$ over which the torsor
$G\to\mathcal B$ and the line bundle $\cL$ are trivial, with vector coordinates
$v_i=(v_{i,1},\dots,v_{i,n})$ on $G|_{W_i}\cong W_i\times\mathbb A^n$ and frames $e_i$ of $\cL$:
\[
  v_i-v_j=c_{ij}\in\cO(W_i\cap W_j)^n,\qquad e_i=g_{ij}e_j,\quad g_{ij}\in\cO(W_i\cap W_j)^\times .
\]
The sections of $\pr^*\cL^d$ over $G|_{W_i}$ are the $s_i\,e_i^{\otimes d}$ with
$s_i\in\cO(W_i)[v_i]$, and the sections of $\cM_{d,f}$ over $\pr^{-1}(W_i)\subset\bar G$ are those
with $s_i$ of degree at most $f$ in $v_i$: in the notation of~\eqref{eq:ZE0},
$\pr_*\cO(f)=\Sym^f\mathcal F^\vee$, and $1,v_{i,1},\dots,v_{i,n}$ is a basis of
$\mathcal F^\vee$ over $W_i$.  The $n$ components of the cocycle $(c_{ij})$ represent a basis of
$H^1(\mathcal B,\cO)$, since the push-out map
$\mathsf V^\vee=\Hom(\mathsf V,\Ga)\to\operatorname{Ext}^1(\mathcal B,\Ga)=H^1(\mathcal B,\cO)$ is
bijective, which is the universal property of $G$, and it sends a linear form $\lambda$ to the
class of the cocycle $\lambda(c_{ij})$.

Fix a basis $\xi_1,\dots,\xi_n$ of $\Lie\mathcal B$ and lifts $\widetilde\xi_k\in\Lie G$, regarded
as invariant vector fields.  An invariant vector field commutes with the translations by
$\mathsf V$, so $\widetilde\xi_k(v_{i,l})$ is a function on $W_i$, and
\begin{equation*}\tag{S1}\label{eq:S1}
  \widetilde\xi_k=\xi_k+\sum_{l=1}^na_{k,i,l}\,\frac{\partial}{\partial v_{i,l}}\quad\text{on }G|_{W_i},
  \qquad a_{k,i,l}\in\cO(W_i).
\end{equation*}
The cocycle $(\xi_k\log g_{ij})$ represents the image of $\xi_k$ under the differential of
$\varphi_\cL\colon x\mapsto\tau_x^*\cL\otimes\cL^{-1}$, as one sees on the dual numbers: the
transition functions of $\tau_{\varepsilon\xi}^*\cL\otimes\cL^{-1}$ are
$1+\varepsilon\,\xi\log g_{ij}$.  Hence there are a unique linear form $\lambda_k$ on
$\mathsf V$ and functions $b_{k,i}\in\cO(W_i)$ with
\[
  \xi_k\log g_{ij}=\lambda_k(c_{ij})+b_{k,i}-b_{k,j} .
\]
The forms $\lambda_1,\dots,\lambda_n$ are a basis of $\mathsf V^\vee$, because $\varphi_\cL$ maps onto the
dual abelian variety \cite[Chapter~I, Proposition~8.14]{Mil08}, which has the same dimension, so it is an isogeny and has invertible differential in
characteristic zero.  A direct computation with $s_j=g_{ij}^ds_i$ shows that the operators
\begin{equation*}\tag{S2}\label{eq:S2}
  \mathscr D_k\colon s_i\,e_i^{\otimes d}\longmapsto
  \bigl(\widetilde\xi_ks_i+d\,(\lambda_k(v_i)+b_{k,i})\,s_i\bigr)e_i^{\otimes d}
\end{equation*}
agree on overlaps: $\widetilde\xi_k(g_{ij}^ds_i)+d(\lambda_k(v_j)+b_{k,j})g_{ij}^ds_i
=g_{ij}^d\bigl(\widetilde\xi_ks_i+d(\lambda_k(v_i)+b_{k,i})s_i\bigr)$.  So $\mathscr D_k$ is an
operator on the sections of $\pr^*\cL^d$ over $G$.  It raises the degree in the fibre coordinates
by at most one, and on a section of fibre degree $j$ its part of fibre degree $j+1$ is
multiplication by $d\,\lambda_k(v_i)$, by~\eqref{eq:S1}.

Let $\theta_0,\dots,\theta_{N_0}$ be a basis of $H^0(\mathcal B,\cL)$.  The monomials of degree
$d$ in the $\theta_\iota$ span the image of $\Sym^dH^0(\mathcal B,\cL)$ in
$H^0(\mathcal B,\cL^d)$, whose dimension $R_0$ satisfies
$\binom{d+n}n\le R_0\le d^n\deg_\cL\mathcal B/n!$: for the lower bound, $n+1$ general linear
forms define a finite map $\mathcal B\to\mathbb P^n$ and are algebraically independent in the
homogeneous coordinate ring.  Choose monomials $s_1,\dots,s_{R_0}$ forming a basis of this
image, and put
\begin{equation*}\tag{S3}\label{eq:S3}
  \sigma_{\beta,\iota}=\mathscr D_1^{\beta_1}\cdots\mathscr D_n^{\beta_n}\,s_\iota,\qquad
  \beta\in\mathbb N^n,\ |\beta|\le f,\ 1\le\iota\le R_0 .
\end{equation*}
Let $\zeta_1,\dots,\zeta_{2n}$ be the basis $\widetilde\xi_1,\dots,\widetilde\xi_n,\partial/\partial
v_1,\dots,\partial/\partial v_n$ of $\Lie G$; the vertical fields do not depend on the chart.
Let $W_\circ$ be a member of the cover containing the origin, with frame $e_\circ$ and vector
coordinates $v_\circ$.  The \emph{divided jets} of a section
$\sigma=\sigma_{\rm loc}\,e_\circ^{\otimes d}$ of $\pr^*\cL^d$ near $0\in G$ are the numbers
\[
  c_\gamma(\sigma)=\frac1{\gamma!}\bigl(\zeta_1^{\gamma_1}\cdots\zeta_{2n}^{\gamma_{2n}}
  \sigma_{\rm loc}\bigr)(0),\qquad\gamma\in\mathbb N^{2n},
\]
that is, the Taylor coefficients of $\sigma_{\rm loc}(\exp(\sum_ix_i\zeta_i))$.  Another fixed
basis of $\Lie G$ changes the jets of order at most $b$ by a fixed linear substitution, at a
cost $O(b+1)$ in every estimate below.

Let $\mathbf G\to\boldsymbol{\mathcal B}$ be the good models over $\cO_0$ of \S\ref{sec:26.3},
with $\cL$ extended to an ample line bundle on $\boldsymbol{\mathcal B}$.

\begin{namedthm}{Lemma (sections, heights and integrality)}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The $R=R_0\binom{f+n}n\asymp d^nf^n$ sections $\sigma_{\beta,\iota}$
  of~\eqref{eq:S3} are sections of $\cM_{d,f}$ on $\bar G$, defined over $F_V$ and linearly
  independent.
\item There is a constant $C$, independent of $d$, $f$ and $b$, such that for every $b\ge0$
  there is a positive rational integer $\Delta_b=\Delta_b(d,f)$ with
  \begin{equation*}\tag{S4}\label{eq:S4}
  \begin{gathered}
    \log\Delta_b\le C(d+f+b)\log(2+d+f+b),\qquad
    \Delta_b\,c_\gamma(\sigma_{\beta,\iota})\in\cO_{F_V},\\
    \log\bigl|\tau\bigl(\Delta_b\,c_\gamma(\sigma_{\beta,\iota})\bigr)\bigr|\le
    C(d+f+b)\log(2+d+f+b)
  \end{gathered}
  \end{equation*}
  for all $\beta,\iota$, all $|\gamma|\le b$ and all embeddings $\tau\colon F_V\to\C$.
\item There is an integer $c_\pi\ge0$, independent of $d$ and $f$, such that every
  $\pi^{c_\pi(d+f)}\sigma_{\beta,\iota}$ extends to a section of $\pr^*\cL^d$ over $\mathbf G$.
\end{enumerate}
\end{namedthm}

\begin{proof}
(1) By the remark after~\eqref{eq:S2}, $\sigma_{\beta,\iota}$ has fibre degree at most
$|\beta|\le f$, so it is a section of $\cM_{d,f}$, and its part of fibre degree $|\beta|$ is
$d^{|\beta|}\lambda^\beta(v_i)\,s_\iota$, where
$\lambda^\beta=\lambda_1^{\beta_1}\cdots\lambda_n^{\beta_n}$.  Let
$\sum_{\beta,\iota}x_{\beta,\iota}\sigma_{\beta,\iota}=0$ with coefficients not all zero, and let
$j$ be the largest $|\beta|$ with some $x_{\beta,\iota}\ne0$.  The part of fibre degree $j$ gives
$\sum_{|\beta|=j}\lambda^\beta(v_i)\sum_\iota x_{\beta,\iota}s_\iota=0$.  The $\lambda^\beta$ with
$|\beta|=j$ are linearly independent polynomials, the $\lambda_k$ being independent linear forms;
so $\sum_\iota x_{\beta,\iota}s_\iota=0$ for each such $\beta$, and then $x_{\beta,\iota}=0$ by the
independence of the $s_\iota$, a contradiction.

(2) Write $\cO(W_\circ)=F_V[y_1,\dots,y_r]/\mathfrak a$, so that the ring of $G|_{W_\circ}$ is
$F_V[y,v]/\mathfrak a$ with $v=v_\circ$.  A derivation $\theta$ of this ring is induced by the
polynomial vector field $\sum_iP_{\theta,i}\,\partial/\partial y_i+\sum_lQ_{\theta,l}\,\partial/\partial
v_l$, for any polynomials $P_{\theta,i},Q_{\theta,l}$ representing $\theta(y_i)$ and $\theta(v_l)$:
this field maps $\mathfrak a$ into $\mathfrak a$, because the image of $\theta q$ is
$\theta(\bar q)=0$ for $q\in\mathfrak a$.  Fix such representatives for
$\zeta_1,\dots,\zeta_{2n}$, and polynomials representing the functions
$\lambda_k(v)+b_{k,\circ}$ and $\vartheta_\iota=\theta_\iota/e_\circ$.  Let $\delta_0\ge1$ bound the
degrees of all these polynomials, let $d_0$ be a positive integer clearing the denominators of
their coefficients, and let $c_\Sigma\ge1$ bound the sums of the absolute values of their
coefficients at every embedding $\tau$.  For a polynomial $\Phi$ write $|\Phi|_\tau$ for the sum
of the absolute values of its coefficients at $\tau$.  For a monomial $x^\mu$ in $y,v$ of degree
$D'$, $\theta x^\mu=\sum_i\mu_ix^{\mu-e_i}P_{\theta,i}$ (the sum over all variables) has degree at
most $D'-1+\delta_0$ and $|\theta x^\mu|_\tau\le D'c_\Sigma$.  Hence, for $\Phi$ of degree at
most $D'$ with $d'\Phi$ integral,
\begin{align*}
  \deg\zeta_i\Phi&\le D'+\delta_0, &|\zeta_i\Phi|_\tau&\le c_\Sigma D'\,|\Phi|_\tau,
     &d_0d'\,\zeta_i\Phi&\ \text{integral},\\
  \deg\mathscr D_k\Phi&\le D'+\delta_0, &|\mathscr D_k\Phi|_\tau&\le c_\Sigma(D'+d)\,|\Phi|_\tau,
     &d_0d'\,\mathscr D_k\Phi&\ \text{integral},
\end{align*}
the second line by~\eqref{eq:S2}, in which the order-zero term is multiplied by the
integer $d$.  The local expression of $s_\iota$ is a product of $d$ of the $\vartheta$'s: a
polynomial $\Phi_0$ of degree at most $d\delta_0$ with $|\Phi_0|_\tau\le c_\Sigma^d$ and
$d_0^d\Phi_0$ integral.  By induction on the length $a\le f+b$ of a word in the operators
$\mathscr D_k$ and $\zeta_i$, the result $\Phi_a$ of applying the word to $\Phi_0$ satisfies
\[
  \deg\Phi_a\le(d+a)\delta_0,\qquad
  |\Phi_a|_\tau\le c_\Sigma^{\,d}\prod_{s<a}c_\Sigma\bigl((d+s)\delta_0+d\bigr)
  \le c_\Sigma^{\,d+a}\bigl((\delta_0+1)(d+a)\bigr)^a,\qquad
  d_0^{\,d+a}\Phi_a\ \text{integral}.
\]
The number $\gamma!\,c_\gamma(\sigma_{\beta,\iota})$ is the value at the origin of such a $\Phi_a$
with $a=|\beta|+|\gamma|$.  We normalize $v_\circ$ to vanish at the origin, which then has the coordinates $v=0$ and fixed
$y_i(0)\in F_V$; let $d_1$
be a positive integer with $d_1y_i(0)\in\cO_{F_V}$ and $c_\eta\ge1$ a bound for the
$|\tau(y_i(0))|$.  Then $d_1^{(d+a)\delta_0}d_0^{\,d+a}\Phi_a(0)\in\cO_{F_V}$ and
$|\tau(\Phi_a(0))|\le c_\eta^{(d+a)\delta_0}|\Phi_a|_\tau$.  As $\gamma!$ divides $b!$ for
$|\gamma|\le b$, the integer
\[
  \Delta_b=b!\;d_0^{\,d+f+b}\,d_1^{(d+f+b)\delta_0}
\]
has the three properties~\eqref{eq:S4}, with $C$ depending only on $\delta_0$, $d_0$,
$d_1$, $c_\Sigma$ and $c_\eta$.

(3) Fix a finite affine open cover $(\mathbf W_i)$ of $\boldsymbol{\mathcal B}$ over which the
torsor $\mathbf G$ under the vector group scheme $\ker(\mathbf G\to\boldsymbol{\mathcal B})$ and
the bundle $\cL$ are trivial, with integral vector coordinates $\mathbf v_i$ and integral frames
$\mathbf e_i$.  On the generic fibre, $\mathscr D_k$ acts in the frame $\mathbf e_i^{\otimes d}$
by $s\mapsto\widetilde\xi_ks+d\,\mathfrak m_{k,i}s$, where
$\mathfrak m_{k,i}=\mathscr D_k(\mathbf e_i^{\otimes d})/(d\,\mathbf e_i^{\otimes d})$ is a
regular function on the generic fibre of $\mathbf G|_{\mathbf W_i}$ that does not depend on $d$:
if $\mathbf e_i=u\,e_j$ on an overlap with a chart of the algebraic cover, then
$\mathfrak m_{k,i}=\xi_k\log u+\lambda_k(v_j)+b_{k,j}$ by~\eqref{eq:S2}.  The lattice
$\Lie\mathbf G$ consists of derivations of the structure sheaf of the smooth group scheme
$\mathbf G$, and $H^0(\boldsymbol{\mathcal B},\cL)$ is a lattice in $H^0(\mathcal B,\cL)\otimes
F_0$.  So there is an integer $c_\pi\ge0$ such that the finitely many $\pi^{c_\pi}\widetilde\xi_k$
lie in $\Lie\mathbf G$, the finitely many $\pi^{c_\pi}\mathfrak m_{k,i}$ lie in
$\cO(\mathbf W_i)[\mathbf v_i]$, and the $\pi^{c_\pi}\theta_\iota$ lie in
$H^0(\boldsymbol{\mathcal B},\cL)$.  Then $\pi^{c_\pi}\mathscr D_k$ maps sections of $\pr^*\cL^d$
over $\mathbf G$ to such sections, the integer $d$ being integral, and $\pi^{c_\pi d}s_\iota$ is
such a section; so $\pi^{c_\pi(d+|\beta|)}\sigma_{\beta,\iota}$ is one.
\end{proof}

\emph{The matrix.}  Normalize $\ell$ to have the coordinate $1$ at an index $j$ of largest
$p$-adic absolute value, in the basis dual to $\zeta_1,\dots,\zeta_{2n}$, and use the basis
$\zeta_i-\ell_i\zeta_j$, $i\ne j$, of $S=\ker\ell$.  The columns of our matrix are the $R$
sections of the lemma above, and its rows are indexed by the $\gamma\in\mathbb N^{2n-1}$
with $|\gamma|<m$: the entry is the coefficient of $x^\gamma$ in
$\sigma_{\rm loc}\bigl(\exp\sum_{i\ne j}x_i(\zeta_i-\ell_i\zeta_j)\bigr)$.  Since
$\sum_{i\ne j}x_i(\zeta_i-\ell_i\zeta_j)=\sum_{i\ne j}x_i\zeta_i-(\sum_{i\ne j}\ell_ix_i)\zeta_j$,
this entry is
\[
  \sum_{|\delta|=|\gamma|}c_\delta(\sigma)\cdot
  \Bigl[x^\gamma\Bigr]\Bigl(\prod_{i\ne j}x_i^{\delta_i}\cdot\bigl(-\textstyle\sum_{i\ne j}\ell_ix_i\bigr)^{\delta_j}\Bigr),
\]
a polynomial in the normalized coefficients $\ell_i$ of degree less than $m$, whose coefficients
are combinations of the $c_\delta(\sigma)$, $|\delta|<m$, with multinomial coefficients at most
$(2n)^m$; at most $m^{2n}$ indices $\delta$ occur.  Multiply the matrix by the integer
$\Delta_{m-1}$ of part~(2) of that lemma.  As $d,f\le m$, all entries of the cleared matrix
are polynomials of degree less than $m$ in the $\ell_i$ with coefficients in $\cO_{F_V}$ of
logarithmic house $O(m\log(2m))$, and $\log\Delta_{m-1}=O(m\log(2m))$.  At the chosen place the
normalized coefficients have absolute value at most $1$, so the entries of the cleared matrix
are integral there.

\begin{lemma}\label{lem:26.4}
If this matrix does not have full column rank, there is a proper connected algebraic subgroup $G'\subset G$,
projecting onto an abelian subvariety $\mathcal B_0\subset\mathcal B$ of codimension $a'$ and meeting the
vector kernel in codimension $b'$, with
\[
  1\le a'<n,\qquad \ell|_{\Lie E(\mathcal B_0)}=0,\qquad \deg_\cL\mathcal B_0\le C_1m^{1-a'/n}.
\]
\end{lemma}

\begin{proof}
A vector in the kernel of the matrix is a combination $\sigma$ of the $R$ sections whose divided
Taylor coefficients at $0$, in exponential coordinates along $S$, vanish through all orders $<m$;
it is nonzero by part~(1) of the lemma on sections, and the frame at $0$ and the cleared
multiplier do not affect the vanishing.  So $\sigma$ is a nonzero section of $\cM_{d,f}$ on
$\bar G$ that vanishes at $0$ to order $>m-1$ along $S$, and the zero estimate above, over
$k=k_0$, gives a proper connected subgroup $G'$ with $\Lie E(\mathcal B_0)\subseteq\Lie G'$ and
\begin{equation}\label{eq:26.2}
  1\le a'\le n,\qquad 0\le b'\le a',\qquad m^{r'}\deg_\cL\mathcal B_0\le C_1d^{a'}f^{b'},\qquad
  r'=\dim(S\bmod\Lie G'),
\end{equation}
where $C_1=C_0$ does not depend on $\epsilon$.

Since $r'\ge a'+b'-1$, the right side of~\eqref{eq:26.2} is at most
$C_1\epsilon^{a'+b'}m^{a'+b'-a'/n}$.  If $r'=a'+b'$ this forces $\deg_\cL\mathcal B_0\le
C_1\epsilon^{a'+b'}m^{-a'/n}<1$, which is impossible; if $a'=n$, a single small $\epsilon$ also excludes
$r'=a'+b'-1$.  So $r'=a'+b'-1$ and $a'<n$; as $S$ is a hyperplane, $r'=a'+b'-1$ forces $\Lie G'\subseteq S$,
hence $\ell$ vanishes on $\Lie E(\mathcal B_0)$, and~\eqref{eq:26.2} gives the degree bound.
\end{proof}

\begin{lemma}\label{lem:26.5}
In the situation of Lemma~\textup{\ref{lem:26.4}} there is a surjection
$q\colon\mathcal B\to\mathcal B'=\prod_i(A_i^\vee)^{m'_i}$ of abelian varieties, with $\dim\mathcal B'=a'$,
whose kernel has identity component $\mathcal B_0$, and integral matrix coefficients $O(m^{C_1})$ in fixed Hom bases.  Writing
$Q=\Lie E(q)$, one has $\ell=\ell'Q$ with
\[
  [F_V([\ell']):\Q]\le D_\ell,\qquad h([\ell'])\le h([\ell])+O(\log(2m)),\qquad \|\ell'\|_p\ge c\|\ell\|_p ,
\]
and the tuple $\phi'=\phi\circ q_s^\vee\colon(\mathcal B')^\vee_s\to C$ has integral coordinates $O(Bm^{C_1})$,
rows right independent within each simple type, $a'\ge g_C$, and $\ell T=\ell'(\phi')^*_{\rm BO}$.
\end{lemma}

\begin{proof}
Embed the fixed data in $\C$.  In a fixed basis of the period lattice of $\mathcal B$, the primitive sublattice
of $\mathcal B_0$ has covolume proportional to $\deg_\cL\mathcal B_0$ for the fixed Hermitian metric of the
polarization, by the volume formula on a complex subspace, so its primitive Pl\"ucker coordinates are
$O(m^{C_1})$.  A nonzero pivot minor gives a rational basis matrix $M'$ of this space with polynomially
bounded numerators and denominators.  With $J_0$ the rational alternating polarization form, the projector
$P_0=M'(M'^tJ_0M')^{-1}M'^tJ_0$ has the same kind of bound; the restriction of $J_0$ is nondegenerate by
positivity, and the orthogonal complement is complex because the subspace is complex and $J_0$ is invariant
under the complex structure, so $P_0$ is a rational endomorphism of the abelian variety, by the description of
homomorphisms of complex abelian varieties by their period lattices and the invariance of Hom under extension of
algebraically closed fields \cite[Chapter~I, Theorem~2.9 and Corollary~16.4]{Mil08}.  Express $1-P_0$ in the
fixed product endomorphism algebra by fixed rational linear maps, choose in each simple block rows spanning
its left row space over the division algebra of the dual factor, and clear polynomially bounded denominators;
this gives $q$, whose kernel has identity component $\mathcal B_0$.  This is a small \emph{generic} quotient; no descent of
special maps to it is claimed.  Then $Q$ is surjective with kernel $\Lie E(\mathcal B_0)$, so $\ell=\ell'Q$ by
Lemma~\ref{lem:26.4}; the entries of $Q$ are integral combinations of fixed algebraic entries of size
$O(m^{C_1})$, minor inversion gives a right inverse of logarithmic height $O(\log(2m))$ over $F_V$, which
gives the field and height bounds, and $\|Q\|_p$ is bounded, which gives the norm bound.  If a nonzero column
of generic coefficients in a simple block produced a relation among the rows of $\phi'$, its image under the
injective-up-to-isogeny $q^\vee$ would give a relation among the original rows; so the rows stay independent.
Composition of fixed integral Hom bases is bilinear with fixed structure constants, so the coordinates of
$\phi'$ are $O(Bm^{C_1})$.  The new map to $C$ is nonzero, hence surjective, so $a'\ge g_C$, and
$\ell T=\ell'(\phi')^*_{\rm BO}$ by functoriality.
\end{proof}

\subsection{Full rank, at any ramification}
\label{sec:26.5}

Suppose now that a maximal minor $\Delta(\ell)$ of the cleared algebraic matrix is nonzero.  Its absolute
logarithmic affine height satisfies
\begin{equation}\label{eq:26.3}
  h(\Delta(\ell))\le C_1Rm\bigl(\log(2m)+L_\ell\bigr),
\end{equation}
by the determinant expansion, the coefficient bounds above and $\log(R!)=O(R\log(2m))$: at each place use the
maximum of the normalized coordinates raised to the power $Rm$; they include $1$, so the weighted sum is
controlled by the projective height, and no common denominator of the variable coefficients is needed.

Work over the compositum $F'$ of $F_0$ with the completion of $F_V([\ell])$ at the chosen place, and suppose
$\|\ell T\|_p\le\exp(-2s)$, where
\begin{equation}\label{eq:26.4}
  s=\bigl\lfloor c_0B^{-C_4}m^2/d\bigr\rfloor
\end{equation}
with $C_4$ large and $c_0>0$ small, both fixed; we take $m$ a large fixed power of $\mathcal W_\ell$, so that
$s\gg m(1+\log B)$ by an arbitrarily large factor.  By Lemma~\ref{lem:26.2},
$\ell_*=\ell-\ell TJ_\phi$ annihilates $V$ and $\|\ell_*-\ell\|_p\le C_1B^{C_2}e^{-2s}\le e^{-s}$; its pivot
coordinate remains a unit, and rescaling to restore the coordinate $1$ preserves this estimate.  So
$S_*=\ker\ell_*$ has dimension $2n-1$ and contains $V$.

\emph{Integral coordinates.}  Let $\mathsf x=(\mathsf x_1,\dots,\mathsf x_{2n})$ be formal parameters of the smooth
group scheme $\mathbf G$ along its zero section, so that the completed local ring of $\mathbf G$
at the origin of the special fibre is $\cO_0[[\mathsf x]]$, and let $u=(u_1,\dots,u_{2g_C})$ be such
parameters for $\mathbf P$.  Let $D_1,\dots,D_{2n}$ be the invariant derivations of $\mathbf G$
dual to $d\mathsf x_1,\dots,d\mathsf x_{2n}$ at the origin; they are a basis of the lattice $\Lie\mathbf G$ and
they preserve $\cO_0[[\mathsf x]]$.  Write $y=(y_1,\dots,y_{2n})$ for the coordinates of $\Lie G\otimes
F_0$ in this basis.  By Taylor's formula for the exponential, the formal exponential of $G$ is
given in the parameters $\mathsf x$ by
\begin{equation*}\tag{P1}\label{eq:P1}
  \mathsf x_i\bigl(\exp_G(y)\bigr)=\sum_{\gamma\ne0}\frac{(D^\gamma\mathsf x_i)(0)}{\gamma!}\,y^\gamma,\qquad
  (D^\gamma\mathsf x_i)(0)\in\cO_0,\qquad D^\gamma=D_1^{\gamma_1}\cdots D_{2n}^{\gamma_{2n}} .
\end{equation*}
Put $c_p=1$ if $p$ is odd and $c_p=2$ if $p=2$.  Since $v_p(\gamma!)\le|\gamma|/(p-1)$, the
series $\mathsf x_i(\exp_G(p^{c_p}y))$ have coefficients in $\cO_0$ and no constant term.  The same
holds for $\mathbf P$, with invariant derivations $D^P_1,\dots,D^P_{2g_C}$ and Lie coordinates
$w$.

Put $\Lambda=\Lie\mathbf G\otimes\cO_{F'}$, a lattice in $U\otimes F'$; the fixed algebraic basis
$\zeta_1,\dots,\zeta_{2n}$ of $U$ and the basis $D_1,\dots,D_{2n}$ of $\Lambda$ differ by a fixed
matrix in $\GL_{2n}(F_0)$.  The space $V=\operatorname{im}T$ is defined over $F_0$ and has
dimension $2g_C$, by Lemma~\ref{lem:26.2}.  The lattices $V\cap\Lambda\subseteq S_*\cap\Lambda$
are saturated in $\Lambda$, so the quotient $(S_*\cap\Lambda)/(V\cap\Lambda)$ is torsion free and
there are
\[
  \eta_1,\dots,\eta_{b_*}\in S_*\cap\Lambda,\qquad b_*=2n-1-2g_C,
\]
which together with a basis of $V\cap\Lambda$ form a basis of $S_*\cap\Lambda$.  Let
$z=(z_1,\dots,z_{b_*})$ be variables (the \emph{supplement} variables: the $\eta_k$ span a supplement of
$V\cap\Lambda$ in $S_*\cap\Lambda$) and let
\[
  \varepsilon(z)=\exp_G\Bigl(p^{c_p}\sum_{k}z_k\eta_k\Bigr)
\]
be the corresponding formal point of $\mathbf G$ at the origin; by~\eqref{eq:P1} its
coordinates $\mathsf x_i(\varepsilon(z))$ lie in $\cO_{F'}[[z]]$ and have no constant term.  Let
$\Psi\colon\widehat{\mathbf P}\to\widehat{\mathbf G}$ be the homomorphism of
Lemma~\ref{lem:26.3}, and define, with the group law of $\mathbf G$,
\begin{equation*}\tag{P2}\label{eq:P2}
  \Theta\colon\widehat{\mathbf P}_{\cO_{F'}}\times\operatorname{Spf}\cO_{F'}[[z]]\longrightarrow
  \widehat{\mathbf G}_{\cO_{F'}},\qquad \Theta(u,z)=\Psi(u)+\varepsilon(z) .
\end{equation*}
Let $\mathbf e$ be a frame of $\cL$ on an open subset of $\boldsymbol{\mathcal B}$ containing the
origin of the special fibre.  A section $\sigma$ of $\pr^*\cL^d$ over $\mathbf G$ is
$\sigma_{\rm int}\,\mathbf e^{\otimes d}$ near the origin, with $\sigma_{\rm int}\in\cO_0[[\mathsf x]]$,
and we call the coefficients
\[
  \mathsf j_{\mu,\nu}(\sigma)=\bigl[u^\mu z^\nu\bigr]\,\sigma_{\rm int}\bigl(\Theta(u,z)\bigr),\qquad
  |\mu|<m,\ |\nu|<m,
\]
the \emph{integral smooth jets} of $\sigma$.  We apply this to the $R$ sections
$\pi^{c_\pi(d+f)}\sigma_{\beta,\iota}$ of part~(3) of the lemma on sections of \S\ref{sec:26.4}.

\begin{namedthm}{Lemma (the pulled-back series)}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Theta$ is a morphism of formal schemes over $\cO_{F'}$.  At the origin it is given by
  $2n$ power series $\mathsf x_i(\Theta(u,z))\in\cO_{F'}[[u,z]]$ without constant term, so
  $\mathsf j_{\mu,\nu}(\sigma)\in\cO_{F'}$ for every section $\sigma$ of $\pr^*\cL^d$ over
  $\mathbf G$.  Its restriction to $z=0$ is $\Psi$, and for every $s\ge1$, with
  $I\subset\cO_{\mathbf P}$ the ideal of $B_0$ (it contains $\pi$) and $B_s\subset\mathbf P$ the closed
  subscheme defined by $I^s$, it restricts to a morphism of schemes
  $B_s\times\Spec\cO_{F'}[z]/(z)^m\to\mathbf G\otimes\cO_{F'}/\pi^s$.
\item Let $\mathsf J_\gamma(\sigma)$, for $\gamma\in\mathbb N^{2n-1}$ with $|\gamma|<m$, be the entry
  of the matrix of \S\textup{\ref{sec:26.4}} at $\ell_*$ before clearing: the coefficient of
  $x^\gamma$ in $\sigma_{\rm loc}\bigl(\exp_G\sum_{i\ne j}x_i(\zeta_i-\ell_{*,i}\zeta_j)\bigr)$,
  in the algebraic frame $e_\circ^{\otimes d}$.  There are elements $M_{\gamma,(\mu,\nu)}\in F'$,
  depending on $d$ but not on the section, with
  \begin{equation*}\tag{P3}\label{eq:P3}
    \mathsf J_\gamma(\sigma)=\sum_{|\mu|+|\nu|\le|\gamma|}M_{\gamma,(\mu,\nu)}\,\mathsf j_{\mu,\nu}(\sigma),
    \qquad
    \log\bigl|M_{\gamma,(\mu,\nu)}\bigr|_p\le C_1\bigl(d+m(1+\log B)\bigr),
  \end{equation*}
  for every section $\sigma$ of $\pr^*\cL^d$ over $\mathbf G$.  The constant $C_1$ does not
  depend on $d$, $f$, $m$, $B$, $\ell$ or on the ramification of $F'$.
\end{enumerate}
\end{namedthm}

\begin{proof}
(1) The homomorphism $\Psi$ is a morphism of $\pi$-adic formal schemes over $\cO_0$ carrying the
zero section to the zero section.  On the completed local rings at the origins it is a local
homomorphism $\cO_0[[\mathsf x]]\to\cO_0[[u]]$, so $\mathsf x_i(\Psi(u))\in\cO_0[[u]]$ without constant term.
The point $\varepsilon$ is a morphism from $\operatorname{Spf}\cO_{F'}[[z]]$ to the completion of
$\mathbf G$ along its zero section, by the integrality of its coordinates.  The group law is a
morphism from the product of $\widehat{\mathbf G}$ with that completion to $\widehat{\mathbf G}$,
and at the origin it is given by series in $\cO_0[[\mathsf x,\mathsf x']]$ without constant term.  Composition
gives the first two assertions; the third holds because $\varepsilon(0)=0$.  The ideal $I$
contains $\pi$, so $B_s$ is a scheme over $\cO_0/\pi^s$, and a morphism of formal schemes
restricts to a morphism of the schemes cut out by the ideals $(I^s,(z)^m)$ and $(\pi^s)$.

(2) In characteristic zero a homomorphism of formal groups commutes with the exponentials, and
$\exp_G$ is additive.  By Lemma~\ref{lem:26.3}, $d\Psi=p^{N_\Psi}T$.  Hence, as power series
over $F'$ in the Lie coordinates $w$ of $\mathbf P$ and in $z$,
\begin{equation*}\tag{P4}\label{eq:P4}
  \Theta\bigl(\exp_P(w),z\bigr)=\exp_G\Bigl(p^{N_\Psi}Tw+p^{c_p}\sum_kz_k\eta_k\Bigr).
\end{equation*}
Write $\zeta^*_i=\zeta_i-\ell_{*,i}\zeta_j$ for $i\ne j$.  The $\zeta_i$ lie in $c^{-1}\Lambda$ for a
fixed $c\in\cO_0\smallsetminus\{0\}$, and $|\ell_{*,i}|_p\le1$; so
$\zeta^*_i\in c^{-1}\Lambda\cap S_*=c^{-1}(S_*\cap\Lambda)$, and
\[
  \zeta^*_i=\zeta^V_i+\sum_k\rho_{ik}\eta_k,\qquad \zeta^V_i\in c^{-1}(V\cap\Lambda),\quad \rho_{ik}\in c^{-1}\cO_{F'} .
\]
With the left inverse $J_\phi$ of $T$ of Lemma~\ref{lem:26.2} put
\[
  \mathfrak w(x)=p^{-N_\Psi}\sum_{i\ne j}x_i\,J_\phi\zeta^V_i,\qquad
  \mathfrak z_k(x)=p^{-c_p}\sum_{i\ne j}x_i\,\rho_{ik} .
\]
These are linear forms in $x=(x_i)_{i\ne j}$ with $p^{N_\Psi}T\mathfrak w(x)+p^{c_p}\sum_k
\mathfrak z_k(x)\eta_k=\sum_{i\ne j}x_i\zeta^*_i$, because $TJ_\phi=1$ on $V$.  In the lattice bases
of $\Lie\mathbf P$ and $\Lambda$ their coefficients have absolute value at most $C_1B^{C_2}$ and
$C_1$ respectively, by Lemma~\ref{lem:26.2}.  The algebraic frame and the integral frame of
$\cL$ are related by $e_\circ=w_0\mathbf e$, where $w_0$ is a rational function on $\mathcal B$ over
$F_0$, regular and nonzero at the origin of the generic fibre; so $\sigma_{\rm int}=w_0^d\,
\sigma_{\rm loc}$ there.  Substituting $w=\mathfrak w(x)$ and $z=\mathfrak z(x)$
in~\eqref{eq:P4} gives
\begin{equation*}\tag{P5}\label{eq:P5}
  \sigma_{\rm loc}\Bigl(\exp_G\sum_{i\ne j}x_i\zeta^*_i\Bigr)
  =w_0\Bigl(\exp_G\sum_{i\ne j}x_i\zeta^*_i\Bigr)^{-d}\sum_{\mu,\nu}\mathsf j_{\mu,\nu}(\sigma)\,
  \bigl(u(\exp_P\mathfrak w(x))\bigr)^\mu\,\mathfrak z(x)^\nu ,
\end{equation*}
where the sum is over all $\mu,\nu$ and $\mathsf j_{\mu,\nu}$ is defined for all indices as
above.  The series $u_i(\exp_P\mathfrak w(x))$ and $\mathfrak z_k(x)$ have no constant term, so
the coefficient of $x^\gamma$ involves only the indices with $|\mu|+|\nu|\le|\gamma|$; this
is the identity in~\eqref{eq:P3}, with $M_{\gamma,(\mu,\nu)}$ the coefficient of
$x^\gamma$ in $w_0(\exp_G\sum x_i\zeta^*_i)^{-d}\,(u(\exp_P\mathfrak w(x)))^\mu\,\mathfrak
z(x)^\nu$.

It remains to bound the three factors.  By~\eqref{eq:P1} for $\mathbf P$, the coefficients
of degree $k$ of $u_i(\exp_P\mathfrak w(x))$ have absolute value at most
$(p^{1/(p-1)}C_1B^{C_2})^k$; those of $\mathfrak z_k(x)$ are at most $C_1$.  For the first
factor, write $w_0^{-1}=a/b$ with $a,b$ in the ring of an affine neighbourhood of the origin of
the special fibre in $\boldsymbol{\mathcal B}$ and $b_0=b(0)\ne0$; in $\cO_0[[\mathsf x]]$,
$1/b=\sum_{k\ge0}(-1)^k(b-b_0)^k/b_0^{\,k+1}$ with $b-b_0$ in the ideal $(\mathsf x)$, so the coefficients
of total degree $k$ of $w_0^{-1}$ in the parameters $\mathsf x$ have absolute value at most
$|b_0|_p^{-k-1}$.  Substituting~\eqref{eq:P1} and the bounded linear forms
$\sum_{i\ne j}x_i\zeta^*_i$ keeps a bound $C_1^{\,k+1}$ in degree $k$, and the $d$-th power has
coefficients of absolute value at most $C_1^{\,d+k}$ in degree $k$.  A coefficient of degree
$|\gamma|<m$ of the product of the three factors is therefore at most
$C_1^{\,d+m}(C_1B^{C_2})^m$ in absolute value, which is~\eqref{eq:P3}.  All the constants
come from data over $F_0$; the only quantities over $F'$ are the $\rho_{ik}$ and $J_\phi\zeta^V_i$,
which enter through the bounds just stated.
\end{proof}

Truncate the supplement at total order $<m$, leaving $N_*=O(m^{b_*})$ monomials in $z$.  Complete the source along $B_0$, with ideal $I$ over $\cO_0$ \emph{including} $\pi$, and use its
flat extension to $\cO_{F'}$.  Modulo $I^s$ and the supplement truncation, the pulled-back bundle has global
sections of $\cO_{F'}$-length at most
\begin{equation}\label{eq:26.5}
  e(F'/F_0)\,C_1B^{C_2}d^{g_C}N_*s^{g_C+1}.
\end{equation}
Indeed, filter first by supplement degree; each graded piece is the zero-supplement pull-back, defined over
$\cO_0$.  The immersion of the proper special subgroup $B_0$ in the smooth model is regular of codimension
$g_C+1$, with conormal filtered by $g_C+1$ trivial lines from the invariant normal directions and the
uniformizer, so the $j$-th graded piece of the $I$-adic filtration has $\binom{j+g_C}{g_C}$ line factors; the
fibre degree $f$ disappears on the affine group; Lemma~\ref{lem:26.3} bounds the sections on each
factor, the global sections bound being an inequality by left exactness, and summing over $j<s$ and
extending scalars by flatness, which multiplies lengths by $e(F'/F_0)$, gives~\eqref{eq:26.5}.

At the source identity $I$ maps into the ideal generated by $\pi$ and the $2g_C$ smooth formal parameters, so
the coefficients through orders $<m$ of an element of $I^s$ are divisible by $\pi^{s-m}$.  For any
$r''$-square submatrix of the integral smooth jets, its reduction modulo this power has image of length at
most~\eqref{eq:26.5}, so by elementary divisors
\[
  v_{F'}(\det)\ge e(F'/F_0)\bigl(r''(s-m)-C_1B^{C_2}d^{g_C}N_*s^{g_C+1}\bigr),
\]
with $v_{F'}$ counting uniformizers of $F'$.  As $R\asymp m^{2g_C}m^{b_*}$, the last term is at most $Rs/8$ for
$C_4$ large and $c_0$ small; so for $r''\ge R/2$, $-\log|\det|_p\ge cRs$, uniformly in the ramification,
because multiplying by $\log p/(e_0e(F'/F_0))$ cancels the new ramification exactly.  We pass to the cleared matrix of \S\ref{sec:26.4} at $\ell_*$.  Its entry in the row $\gamma$
and the column $\sigma_{\beta,\iota}$ is $\Delta_{m-1}\mathsf J_\gamma(\sigma_{\beta,\iota})$, and
$\mathsf J_\gamma(\sigma_{\beta,\iota})=\pi^{-c_\pi(d+f)}\mathsf J_\gamma(\pi^{c_\pi(d+f)}\sigma_{\beta,\iota})$.  Let
$\mathcal D$ be a minor of size $r''\ge R/2$ of the cleared matrix.  By~\eqref{eq:P3} and
the Cauchy--Binet formula, $\mathcal D$ is $\Delta_{m-1}^{\,r''}\pi^{-c_\pi(d+f)r''}$ times a sum
of products of an $r''$-minor of $(M_{\gamma,(\mu,\nu)})$ with an $r''$-minor of the integral
smooth jets, on rows with $|\mu|,|\nu|<m$.  The positive integer $\Delta_{m-1}$ has
$p$-adic absolute value at most $1$, the minors of $M$ are at most
$\exp\bigl(C_1r''(d+m(1+\log B))\bigr)$ in absolute value, and the minors of the integral smooth
jets satisfy $-\log|\det|_p\ge cRs$ by the preceding paragraph.  Therefore
\[
  -\log|\mathcal D|_p\ \ge\ cRs-C_1R\bigl(d+f+m(1+\log B)\bigr)\ \ge\ \tfrac c2Rs ,
\]
since $d,f\le m$ and $s\gg m(1+\log B)$ by the choice~\eqref{eq:26.4}.  So every minor of size
$\ge R/2$ of the cleared $S_*$-matrix has $-\log|\det|_p\ge cRs$, with a smaller $c$.

The normalized matrices at $\ell$ and at $\ell_*$ are integral at the chosen place, and their entries differ by
at most $e^{-s}$.  Expanding the determinant at $\ell$ along the error rows, terms with at least half the rows
in error are at most $e^{-Rs/2}$, and the others keep a minor of size $\ge R/2$ at $\ell_*$; so
$cRs\le-\log|\Delta(\ell)|_p\le D_\ell\,h(\Delta(\ell))$, the last by the product formula with local weight at
least $1/D_\ell$.  By~\eqref{eq:26.3} this contradicts $s>C_1D_\ell m(\log(2m)+L_\ell)$, that is
$B^{-C_4}m^{1/n}\gg D_\ell(\log(2m)+L_\ell)$, which holds for $m=\lceil C_5\mathcal W_\ell^{C_6}\rceil$ with
$C_6/n>C_4+2$ and then $C_5$ large; this choice also meets the earlier requirements.  Hence
$-\log\|\ell T\|_p\le2s$ for the normalized covector.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:26.1}}]
With $m=\lceil C_5\mathcal W_\ell^{C_6}\rceil$, either the matrix of \S\ref{sec:26.4} has full rank,
and the preceding paragraph gives~\eqref{eq:26.1}, or Lemmas~\ref{lem:26.4}
and~\ref{lem:26.5} give a smaller instance, of dimension $a'<n$, with input size
$\mathcal W'=B'D'L'$ polynomial in $\mathcal W_\ell$, to which the induction hypothesis applies, and
$\ell T=\ell'(\phi')^*_{\rm BO}$ with $\|\ell'\|_p\ge c\|\ell\|_p$.  At most $n-g_C$ descents occur, none
enlarges the field $F_V([\ell])$, and the base case is Lemma~\ref{lem:26.2}.  The constants are taken
over the finite list of subproducts.  Exact vanishing of $\ell T$ satisfies the smallness hypothesis for every
$s$, so $T_C$ is injective.  For integral coefficients of house at most $H$ over a fixed field,
$h([u])\le\log H+O(1)$.
\end{proof}

\subsection{Whole matrices and rows}
\label{sec:26.6}

Let $X$ and $Y$ be abelian varieties over $k_0$ with good reduction, and let $A_1,\dots,A_t$ be the
distinct simple factors up to isogeny of $X$ and $Y$; fix isogenies $X\sim\prod_iA_i^{m_i}$ and
$Y\sim\prod_iA_i^{n_i}$.  For $f\in\Hom^0(X_s,Y_s)\otimes k_0$ let
$M(f)\colon H^1_\dR(Y)\otimes\Cp\to H^1_\dR(X)\otimes\Cp$ be its pull-back through the comparisons, in
algebraic bases.  A \emph{row test} of $M(f)$ is the covector $wM(f)$ for an algebraic covector $w\in
H^1_\dR(X/k_0)^\vee$.

\begin{corollary}\label{cor:26.6}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $M(f)$ has all entries in $k_0$ if and only if $f$ is the specialization of an element of
  $\Hom^0(X,Y)\otimes k_0$; for rational $f$, if and only if $f$ is the specialization of an element of
  $\Hom^0(X,Y)$.
\item For a matrix $M_0$ with entries in $k_0$ and $M(f)\ne M_0$,
  $-\log\|M(f)-M_0\|_p\le c\bigl(D_0(1+h_0')\bigr)^a$, where $D_0$ is the degree over $\Q$ of the field
  generated over $F_V$ by the coefficients of $f$, in a fixed rational basis, and the entries of $M_0$, and
  $h_0'$ is the absolute logarithmic height of the affine tuple $[1:f:M_0]$; the constants depend only on
  $X$, $Y$, the bases and the place.
\item For rational $f$, the algebraic covectors $w$ with $wM(f)$ algebraic are exactly the covectors that
  factor through the restriction $H^1_\dR(X)\to H^1_\dR(X_0)$, where $X_0\subseteq X$ is the largest abelian
  subvariety on which $f$ lifts up to isogeny, that is, on which $f$ restricted to $X_{0,s}$ is the
  specialization of an element of $\Hom^0(X_0,Y)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:26.1} with $C=Y_s$.  The reductions of the generic coordinate inclusions
$\iota_{i,r}\colon A_i\to Y$, $1\le r\le n_i$, are right $D_i$-independent in $H_i$, by the faithfulness of
specialization; complete them to a right $D_i$-basis of $H_i$ by complementary arrows $\psi_{i,q}$.  The
tensors $\iota_{i,r}\otimes v$ map under $T_C$ exactly onto the algebraic covectors of $H^1_\dR(Y)$, read in
$W_C^\vee$ through the comparison, because the pull-back of a generic homomorphism is algebraic.  Write an
algebraic covector of $H^1_\dR(X)$ as $w=\sum_{i,r}w_{i,r}\kappa_{i,r}^*$ through the generic inclusions
$\kappa_{i,r}\colon A_i\to X$, with algebraic $w_{i,r}$.  Then
$wM(f)=T_C\bigl(\sum_{i,r}(f\kappa_{i,r,s})\otimes w_{i,r}\bigr)$, and expanding
$f\kappa_{i,r,s}=\sum_{r'}\iota_{i,r'}d_{r'}+\sum_q\psi_{i,q}e_{i,r,q}$ with $d_{r'},e_{i,r,q}\in D_{i,k_0}$,
\[
  wM(f)=T_C\Bigl(\text{generic part}\Bigr)+T_C\Bigl(\sum_{i,r,q}\psi_{i,q}\otimes e_{i,r,q}w_{i,r}\Bigr).
\]
By injectivity, $wM(f)$ is algebraic if and only if $\sum_re_{i,r,q}w_{i,r}=0$ in $U_i^\vee$ for every
$(i,q)$.

(1) If all rows are algebraic, each $e_{i,r,q}$ acts as zero on $U_i^\vee$; the representation of $D_{i,k_0}$
on $U_i^\vee$ is faithful, by extension of scalars of the faithful rational Betti representation and the
comparison over $\C$; so all $e_{i,r,q}=0$, every $f\kappa_{i,r,s}$ is generic, and $f$ is generic.  The
converse holds because the pull-back of a generic map is algebraic.  For rational $f$, a rational vector in
the extension of scalars of a rational subspace lies in that subspace.

(2) Write $wM_0=T_C(g_w)$ with $g_w$ in the span of the generic tensors, with coordinates fixed linear forms in
the entries of $M_0$.  For a basis covector $w$, $w(M(f)-M_0)=T_C(u_w)$ where the coordinates of $u_w$ are
fixed linear forms in the affine tuple $[1:f:M_0]$.  If $M(f)\ne M_0$, some $u_w$ is nonzero; its projective
height exceeds $h_0'$ by at most a constant, and a nonzero coordinate of it has $-\log|\cdot|_p\le
D_0(h_0'+O(1))$ by the product formula, so Theorem~\ref{thm:26.1} and the fixed comparison of norms give the
bound.

(3) Fix a simple block $i$ and the matrix $N_i$ over $D_i$ of complementary coordinates of $f$ on the copies of
$A_i$ in $X$, with rows indexed by the complementary arrows and columns by the copies.  A tuple of algebraic
covectors $(w_{i,r})_r$ gives an algebraic row exactly when it is killed by $N_i$.  Left multiplication on right
$D_i$-columns has a kernel with a right basis, which gives the columns of a generic inclusion $J_i$ up to
isogeny, and since the split exact sequence of right modules stays exact after tensoring with the left module
$U_i^\vee$, the kernel on covector tuples is the image of $J_i$ on these tuples, which is the map induced on dual
cohomology.  A generic column factors through the inclusion exactly when its composite with $f$ has no
complementary component.  The product over $i$ gives $X_0$ and its maximality.  This description uses that
$f$ is rational; for an arbitrary $k_0$-combination the row criterion of the first paragraph still holds.
\end{proof}

\begin{corollary}\label{cor:26.7}
Let $E_1,E_2$ be elliptic curves over $k_0$ without complex multiplication, not isogenous over $k_0$, with good
reduction and isogenous special fibres, and let $f_1,\dots,f_{d_0}$ be a $\Q$-basis of
$\Hom^0(E_{1,s},E_{2,s})$, so $d_0=2$ or $4$ in the ordinary and supersingular cases.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every nonzero $f\in\operatorname{span}_{k_0}(f_1,\dots,f_{d_0})$ and every nonzero algebraic covector
  $w$ of $H^1_\dR(E_1)$, the covector $wM(f)$ is not algebraic.  In particular $M(f)$ is not algebraic, and
  statement \textup{(OC)} of \S\textup{\ref{sec:25.3}} holds.
\item The two standard rows on $H^1_\dR(E_2)$ and the $2d_0$ rows of $M(f_1),\dots,M(f_{d_0})$, six vectors in the
  ordinary case and ten in the supersingular case, are linearly independent over $k_0$ in $\Cp^2$.  In
  particular the span of $1$ and the entries of the $M(f_r)$ has dimension at least $d_0+1$.
\end{enumerate}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:26.1} to the list $E_1,E_2$ and $C=E_{2,s}$; here $D_1=D_2=\Q$, the $f_r$ form a basis of
$H_1$, and the identity is a nonzero element of $H_2=\End^0(E_{2,s})$ with $T_C(1\otimes w')$ the
algebraic covector $w'$ read through the comparison.  (1) $wM(f)=T_C(f\otimes w)$, and $f\otimes w\ne0$ lies in the summand of
$E_1$; an algebraic covector is $T_C(1\otimes w')$, in the summand of $E_2$, so injectivity excludes equality.
(2) A $k_0$-relation among these rows is $T_C\bigl(\sum_rf_r\otimes w_r-1\otimes c\bigr)=0$ for algebraic
$w_r,c$, so all $w_r$ and $c$ vanish.  If the span of $1$ and the entries has dimension $q$, the $2d_0+2$ rows lie
in a $k_0$-space of dimension at most $2q$, so $q\ge d_0+1$.
\end{proof}

Corollary~\ref{cor:24.2}(1) gives the exact dimension $4d_0+1$ of this span, through
Theorem~\ref{thm:3.1}.

\begin{corollary}\label{cor:26.8}
Let $M=\bigoplus_\nu h^1(E_\nu)$ for finitely many elliptic curves $E_\nu$ over $k_0$ with good
reduction, with or without complex multiplication and of any reduction types.  A rational special
class of an object of $\langle M\rangle$ has a comparison vector with all coordinates in $k_0$, in
algebraic bases, if and only if it lifts.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:26.7}(1), statement \textup{(OC)} of \S\ref{sec:25.3} holds, so
Theorem~\ref{thm:25.8}(2) gives the conclusion of Theorem~\ref{thm:25.7} for every such $M$.
\end{proof}

\begin{corollary}\label{cor:26.9}
Let $C$ be an elliptic curve over $\Fpbar$, $\mathsf R=\End^0(C)$, and let $A_1,\dots,A_t$ be elliptic curves over
$k_0$, pairwise nonisogenous over $k_0$, with good reduction and special fibres isogenous to $C$; complex
multiplication is allowed.  Choose nonzero $\alpha_i\in\Hom^0(A_{i,s},C)$, an algebraic matrix model of the action
of $\mathsf R^{\rm op}\otimes k_0$ on $k_0^2$ (the split model if $C$ is supersingular, a model diagonal in the two
eigenlines if $C$ is ordinary), and one $\mathsf R$-equivariant identification of $W_C$ with $\Cp^2$, used for all
$i$; let $Y_i$ be the matrix of $\alpha_i^*$ from $\Cp^2$ to $H^1_\dR(A_i)\otimes\Cp$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $C$ is supersingular, the four entries of $Y_i$ for each $A_i$ without complex multiplication and, for each
  $A_i$ with complex multiplication, the two diagonal entries of $Y_i$ in eigenbases of the CM action on $k_0^2$
  and on $H^1_\dR(A_i)$, are linearly independent over $k_0$, and for every nonzero linear form $\Lambda$ in them
  with algebraic coefficients, $-\log(|\Lambda|_p/\|\Lambda\|_p)\le c([F_V(\Lambda):\Q](1+h([\Lambda])))^a$.
\item If $C$ is ordinary, the same holds separately for each of the two eigenlines of the model: for the two
  entries of the corresponding column of $Y_i$ for each $A_i$ without complex multiplication, and the single
  nonzero entry for the at most one $A_i$ with complex multiplication, in an eigenbasis on $H^1_\dR(A_i)$.
\end{enumerate}
The input changes of basis in these statements are algebraic relative to the matrix model, and the output changes
algebraic relative to the de Rham bases; the equivariant identification of $W_C$ with $\Cp^2$ may involve
nonalgebraic constants, which affect only fixed norm factors.
\end{corollary}

\begin{proof}
One has $\Hom^0(A_{i,s},C)=\mathsf R\alpha_i$, and the right $D_i$-action is through the copy of $D_i$ embedded by
$\alpha_i$.  The free algebraic parameters of $Y_i$ in the relation $Y_i(\alpha_id\alpha_i^{-1})^*=d^*Y_i$,
$d\in D_i$, are exactly the entries listed: all four for $D_i=\Q$, and for a CM field $D_i$, whose two embeddings
act once each on the model and on the de Rham space, the two matching entries in eigenbases.  In the matrix-algebra
case, multiply the output of a row test on $Y_i$ on the right by a matrix unit to place a chosen coordinate in one
common slot; the matrix unit $cw'$, for an algebraic column $c$ of the split model and a fixed nonzero functional
$w'$, is the action of a $k_0$-combination of special endomorphisms, so the scalar $vY_ic$ is obtained from the
covector $vY_i(cw')$.  In the ordinary case use the projector onto the chosen eigenline.  A nonzero linear relation
among the listed entries thereby gives a tensor in $\mathcal D_C$; it is nonzero, because it evaluates
nontrivially on a formal tuple of intertwiners respecting the embedded $D_i$ in which a single listed entry is
nonzero, and this evaluation is compatible with balancing.  Theorem~\ref{thm:26.1} applies; the changes are fixed
linear injections, so fixed local inverse bounds and the functoriality of heights give the measure.  In the ordinary
case only one eigenline is used at a time: no independence between the two eigenlines is asserted.  The ordinary
quadratic algebra contains the CM field of a CM factor reducing into it, hence equals it, and two CM curves with this
field would be isogenous over $k_0$, so at most one $A_i$ has complex multiplication there.
\end{proof}

\subsection{Scalar spans for two supersingular curves}
\label{sec:26.7}

\begin{corollary}\label{cor:26.10}
Let $E_1,E_2$ be elliptic curves over $k_0$ without complex multiplication, not isogenous over $k_0$, with good
supersingular reduction over finite local extensions, and let $U_1,\dots,U_4$ be the crystalline pull-back matrices,
in algebraic de Rham bases, of a $\Q$-basis of $\Hom^0(E_{1,s},E_{2,s})$.  Then
\[
  10\le\rho=\dim_{k_0}\operatorname{span}_{k_0}\bigl\{1,(U_j)_{ab}\bigr\}\le17 .
\]
\end{corollary}

By Corollary~\ref{cor:24.2}(1), $\rho=17$; the proof below uses Corollary~\ref{cor:26.9}(1) and the
bound \textup{(Z3)} of Theorem~\ref{thm:36.1} instead of Theorem~\ref{thm:3.1}.

\begin{proof}
\emph{Reduction.}  Put $C=E_{1,s}$, choose quasi-isogenies $\alpha_i\colon E_{i,s}\to C$ ($\alpha_1=1$), and let
$Y_i^0$ be the pull-back matrices of the $\alpha_i$ after one common equivariant identification of $W_C$ with the
split model, as in Corollary~\ref{cor:26.9}.  For $u\colon E_{1,s}\to E_{2,s}$ put $b=\alpha_2u\alpha_1^{-1}$;
reversing the composite $u=\alpha_2^{-1}b\alpha_1$ gives $U(u)=Y_1^0\,\iota(b^{\rm op})\,(Y_2^0)^{-1}$, and the
rational basis stays a basis over $k_0$, so the split opposite algebra is all of $M_2(k_0)$.  Let $\lambda_i\ne0$ be
the value of the polarization pairing on the ordered algebraic de Rham basis of $E_i$ and $\omega\ne0$ its value on
the common source basis; compatibility of the comparison with pull-back and the polarization pairing
(\cite[\S3.3, (F1) and (F2)]{Bak26b}, as in Lemma~\ref{lem:24.7}) gives
$\lambda_i\det Y_i^0=(\deg\alpha_i)\,\omega$, the formula for a quasi-isogeny following by clearing an integer.  So
the ratio of the two determinants is algebraic.  Choose a common scalar $r$ with $r^2\det Y_1^0=1$ and then
$s_i\in k_0^\times$ with $Y_i=s_irY_i^0$ of determinant one.  The actual reading is
$(s_2/s_1)Y_1\iota(b^{\rm op})Y_2^{-1}$; the common scalar and the fixed algebraic factors $s_i$ change no span
over $k_0$.  Let $A,B\subset\Cp$ be the $k_0$-spans of the entries $x$ of $Y_1$ and $y$ of $Y_2$.  By
Corollary~\ref{cor:26.9}(1), $\dim A=\dim B=4$ and $A\cap B=0$.  For the matrix unit $E_{ij}$, the entry $(a,b)$
of $Y_1E_{ij}\adj(Y_2)$ is $(Y_1)_{ai}(\adj Y_2)_{jb}$, and the adjugate of a $2\times2$ matrix is a signed
permutation of its entries, so all sixteen products occur; hence the span of the entries of the readings is the
product space $AB=\operatorname{span}\{\mathsf a\mathsf b:\mathsf a\in A,\ \mathsf b\in B\}$, and
$\rho=\dim(AB+k_0)$.  Transporting the splitting back along each $\alpha_i$ to $\End^0(E_{i,s})$, the compared action
is conjugation by $Y_i$, and another algebraic splitting changes the projective point $[Y_i]$ by a projective linear
transformation over $k_0$; so by (Z3) of Theorem~\ref{thm:36.1}, applied to each curve separately, the closures of
$[x]$ and $[y]$ in $\mathbf P^3$ have dimension at least two.  No joint genericity is used.

\emph{Small products.}  Let $X'$ be a smooth projective model of the closure over $k_0$ of the joint point
$([x],[y])$, with morphisms to both copies of $\mathbf P^3$, let $L,M$ be the pull-backs of the hyperplane bundles
and $A',B'$ the pulled-back four-dimensional base-point-free spaces of sections.  Dividing each system by one fixed
nonzero member identifies their products with the scalar products divided by one nonzero scalar, so the product
dimensions agree.  Suppose $\dim AB\le9$.  For general $\mathsf a\in A'$ the divisor $D'=(\mathsf a=0)$ is integral: it is geometrically
irreducible by Jouanolou's Bertini theorem for morphisms whose image has dimension at least two, in the
form recalled in \cite[\S1.2]{CP16}, and it is smooth, by generic smoothness in characteristic zero
applied to the incidence variety $\{(x,H):\varphi(x)\in H\}$, a $\mathbf P^2$-bundle over $X'$ since the
system is base-point free.
The restriction of $A'$ to $D'$ has dimension three, its kernel being $k_0\mathsf a$ since $H^0(X',\cO_{X'})=k_0$, and
the restriction of the product space has dimension at most five, since $\mathsf aB'$ lies in the kernel.  For nonzero
spaces of sections of dimensions $r_1,r_2$ on an integral projective variety, the product has dimension at least
$r_1+r_2-1$, because the projective kernel of multiplication misses the Segre variety of decomposable tensors.  So
$B'|_{D'}$ has dimension at most three, some nonzero $\mathsf b\in B'$ vanishes on $D'$, and $\mathsf b/\mathsf a$ is a
nonzero section of $M\otimes L^{-1}$.  The other projection also has image of dimension at least two, so the same
argument gives a nonzero section of $L\otimes M^{-1}$; the product is a nonzero constant, and $L\cong M$.  For a
fixed isomorphism, $B'$ contains the line $k_0\mathsf a$ for every general $\mathsf a\in A'$, hence $B'=A'$, and
returning to scalars $B=cA$ for some $c\in\Cp^\times$.  Then $AB=cA^2$.  A nondegenerate irreducible subvariety of
$\mathbf P^3$ of dimension at least two lies on at most one independent quadric, and if it lies on one it is that
quadric; so $\dim A^2\ge9$, with equality exactly when $[x]$ lies on an irreducible quadric.  So $\dim AB\ge9$ in
all cases, and equality forces $B=cA$ with $[x]$ on an irreducible quadric $Y'$.

\emph{The constant at equality.}  Assume $\dim AB=9$ and $1\in AB$.  Then $y=cL_0x$ for some $L_0\in\GL_4(k_0)$.
Put $d(X)=\det X$ and $q(X)=\det(L_0X)$ in matrix coordinates.  Then $d(x)=1$, $c^2q(x)=1$ and $cQ(x)=1$ for a
homogeneous quadratic form $Q$ over $k_0$, so $Q^2=dq$ at the point and hence, being homogeneous over $k_0$, on the
cone over $Y'$.  Parametrize: in rank four by the Segre coordinates $s_it_j$ of bidegree $(1,1)$, and in rank three by
$s^2,st,t^2,u$ with weights $1,1,2$ on $s,t,u$; these maps are dominant onto the cone, so they give injections of
coordinate rings into factorial polynomial rings (rank at most two would split the quadric).  The forms of degree $D'$
in the grading, $D'=(1,1)$ or $2$, are exactly the restrictions of linear forms, and every factor of a homogeneous
polynomial is homogeneous.  The pull-backs of $d,q,Q$ are nonzero, and comparing the parities of the valuations of
$d$ and $q$ at each prime gives $d=RP^2$, $q=RS^2$, $Q=\pm RPS$, with constants absorbed.  The degrees of $P$ and $S$
are equal and at most $D'$; multiplying both by one form of complementary degree makes them restrictions of nonzero
linear forms, and at the generic point $c=d(x)/Q(x)$ is, up to sign, a ratio of two nonzero linear forms in $x$ over
$k_0$.  Then $A\cap cA\ne0$, against $A\cap B=0$.  So $\rho\ge10$: either $\dim AB\ge10$, or $\dim AB=9$ and
$1\notin AB$.  The upper bound counts the coordinates.
\end{proof}

\subsection{Scalar spans for two ordinary curves}
\label{sec:26.8}

\begin{corollary}\label{cor:26.11}
Let $E_1,E_2$ be elliptic curves over $k_0$ without complex multiplication, not isogenous over $k_0$, with good
ordinary reduction over finite local extensions and isogenous special fibres.  Let $H_1,H_2$ be the crystalline
pull-back matrices, in algebraic de Rham bases, of a $\Q$-basis of $\Hom^0(E_{1,s},E_{2,s})$, and put
$\mathcal S=k_0+\sum_{i,a,b}k_0(H_i)_{ab}$ and $d=\dim_{k_0}\mathcal S$.  Then
\[
  \trdeg_{k_0}k_0(\mathcal S)\ge2,\qquad 5\le d\le9 .
\]
If $d=5$, then $1$ is not in the span of the eight entries, this span has dimension four, the two split readings $P$
and $Q$ defined in the proof each have four linearly independent entries, with the same span, $Q=LPR^t$ or
$Q=LP^tR^t$ with $L,R\in\GL_2(k_0)$, and $\trdeg_{k_0}k_0(\mathcal S)=2$.
\end{corollary}

By Corollary~\ref{cor:24.2}(1), $d=9$ and the transcendence degree is $5$; the proof below uses
Corollary~\ref{cor:26.9}(2) and the multiplicity estimate \cite[Theorem~4.1]{Bak26b} instead of
Theorem~\ref{thm:3.1}.

\begin{proof}
\emph{Normalization.}  Fix the direction $E_{1,s}\to E_{2,s}$; reversing the labels covers the other.  Let $C$ be the
common special class, with a curve $C$ in it, $K'=\End^0(C)$ imaginary quadratic, and $\alpha_i\colon E_{i,s}\to C$
quasi-isogenies, so $\Hom^0(E_{i,s},C)=K'\alpha_i$.  Use a common eigenbasis $e_+,e_-$ of $K'$ on the special
realization.  The alternating polarization pairing on it is nonzero and scales by $\deg\alpha_i$ under $\alpha_i^*$
(\cite[\S3.3, (F1) and (F2)]{Bak26b}, for quasi-isogenies by clearing denominators), and the de Rham volumes in algebraic
bases are nonzero algebraic scalars; so the two raw determinants of the pull-back matrices of the $\alpha_i$ have
one common, possibly nonalgebraic, factor, with ratio in $k_0^\times$.  Rescale one common special eigenvector to remove
it, then change the two output bases algebraically to obtain
\[
  Y_1=(u,r),\qquad Y_2=(s,v),\qquad [u,r]=[s,v]=1,
\]
with columns indexed by $e_+,e_-$, where $[x,y]=x^tJ'y$ and $J'=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Unrelated local scalings of the two curves would not be allowed here.  For $a\in K'$ with embeddings $\sigma_\pm a$
on $e_\pm$, the pull-back of $\alpha_2^{-1}a\alpha_1$ is
\[
  Y_1\operatorname{diag}(\sigma_+a,\sigma_-a)Y_2^{-1}=-(\sigma_+a)PJ'+(\sigma_-a)QJ',\qquad P=uv^t,\quad Q=rs^t,
\]
since the rows of $Y_2^{-1}=\adj Y_2$ are $-v^tJ'$ and $s^tJ'$.  For a rational basis $a_1,a_2$ of $K'$ the matrix
$(\sigma_\pm a_j)$ is invertible, so $\mathcal S$ is the span of $1$ and the entries of $P$ and $Q$, and the field is
$k_0(P,Q)$; algebraic changes of the de Rham bases do not change them.

\emph{The inputs.}  By Corollary~\ref{cor:26.9}(2), applied on the eigenline $e_+$ and on $e_-$:
\[
  \text{(I)}\quad\text{the four entries of $(u,s)$ are linearly independent over $k_0$, and so are those of $(r,v)$;}
\]
no independence across the two eigenlines is used.  Consequently, for every nonzero $(\mathsf a,\mathsf b)\in k_0^2$ no
nonzero algebraic row $\mu$ has $\mu(\mathsf aP+\mathsf bQ)$ algebraic: if $\mu(\mathsf aP+\mathsf bQ)=\mu'$, then
multiplying by $J's$ gives $-\mathsf a\mu u=\mu'J's$, against (I) if $\mathsf a\ne0$, and multiplying by $J'v$ gives
$\mathsf b\mu r=\mu'J'v$, against (I) if $\mathsf a=0$.

\emph{The field.}  The field $k_0(P,Q)$ is the field of projective ratios of the pair of vectors $([u:s],[r:v])$
in $\mathbf P^3\times\mathbf P^3$: for representatives $(\mathsf x,\mathsf z)$, $(\mathsf y,\mathsf w)$ of the two
points, $P=\mathsf x\mathsf w^t/[\mathsf x,\mathsf y]$ and $Q=\mathsf y\mathsf z^t/[\mathsf x,\mathsf y]$, because the
two scale factors multiply to the same nonzero determinant; conversely, normalizing $u_1=1$ by reciprocal scaling,
possible by (I), the first row of $P$ gives $v^t$, a nonzero column gives $u$, and $s^t=u^tJ'Q$, $r=QJ'v$.

\emph{Transcendence degree at least two.}  Apply \cite[Theorem~4.1]{Bak26b} to the abelian fourfold
$A=(E_1^\vee)^2\times(E_2^\vee)^2$, of dimension $g=4$, the lift $\mathcal B$ of the dual of $C=E_{1,s}$, of
dimension $b=1$, and the special map $\bar{\mathcal B}\to A_s$ whose four components are the duals of two rationally
independent special arrows $a_{ij}\alpha_i$, $a_{ij}\in K'$, from each curve, after clearing denominators; each
component is an isogeny, so the kernel is finite, also for inseparable maps.  The dual of the special pull-back on the
cohomology of the duals acts as the original pull-back by the Poincar\'e pairing, so this matches the covariant
conventions of \cite[\S3.3]{Bak26b}.  Take $W=W_*$, of dimension $w=2$, and $\Lambda=0$, so $h=1$.  In the block of
$E_i$ the coefficients of the two embeddings on the two copies are $c_i^\pm=(\sigma_\pm a_{ij})_{j=1,2}$, each pair a
basis over $k_0$, and $W$ is spanned by $(c_1^+\otimes u,c_2^+\otimes s)$ and $(c_1^-\otimes r,c_2^-\otimes v)$;
after an algebraic change in the copy spaces this is one line in each of two complementary four-dimensional spaces,
whose Pl\"ucker coordinates are all pairwise products of the two points, so the Grassmannian locus is the pair locus
and its dimension $t$ equals $\tau=\trdeg_{k_0}k_0(P,Q)$.  Suppose $\tau\le1$.  On the dense open subset of the
closure of the pair where none of the four column vectors vanishes, consider an abelian quotient of $A$ of dimension
$a$.  Up to isogeny it has multiplicities $a_1,a_2\in\{0,1,2\}$ in the two blocks and is given by rational rows of full
rank within the original blocks, by complete reducibility, the vanishing of the Hom between the two factors and
$\End^0(E_i)=\Q$; the rows are rational before the passage to the eigenbasis.  A nonzero rational row in a block
evaluates to two nonzero scalars on the two eigenlines, since both embeddings of a nonzero element of $K'$ are
nonzero, so a quotient involving one copy of a block has rank at least one on $W$, and a full block has rank two,
by its copy coefficients, even when its two column directions coincide.  So the rank of the projection of $W$ is at
least $a/2$ for $a=1,2,3,4$, on one dense open set for all quotients at once.  As $\tau\le1$, the theorem
applies with this open set and gives $\tau\cdot1\ge2(1-1/4)=3/2$, a contradiction.  So $\tau\ge2$.

\emph{The projective section.}  Each of $u,v,r,s$ has two entries, independent over $k_0$ by (I), so dividing a product
array by a nonzero entry gives $1,\mathsf x,\mathsf y,\mathsf x\mathsf y$ with two transcendental slopes; the entries of
$P$, and those of $Q$, span three or four dimensions (the span can have dimension three, for example when the two
slopes coincide).  Let $\mathcal W=\mathcal S^\vee$, let $z_{\mathcal S}\in\mathcal W\otimes\Cp$ be the evaluation, and
let $\ell_{\mathcal S}$ be the coordinate given by the constant, with $\ell_{\mathcal S}(z_{\mathcal S})=1$.  Regard $P$
and $Q$ as linear maps on $\mathcal W$ with values in $M_2$.  The projective locus $X$ of $z_{\mathcal S}$ over $k_0$
spans $\mathbf P(\mathcal W)$ and has dimension $\tau\ge2$.  With
$\beta(P,Q)=\det(P+Q)-\det P-\det Q$, the forms
\begin{equation}\label{eq:26.6}
  p_0=\det P,\qquad q_0=\det Q,\qquad r_0=\beta(P,Q)+\ell_{\mathcal S}^2
\end{equation}
vanish on $X$, because $\beta(uv^t,rs^t)=[u,r][v,s]=-1$.  The rank of $P$ as a linear map is three or four; in rank
three its image is a hyperplane on which the determinant has rank at least two, and a reducible restriction would put
$X$ in a hyperplane; so $p_0$ is irreducible, its rank is the rank of $P$, and its radical is $\ker P$, and similarly for
$q_0$.  In particular $d\ge4$.  Suppose $d=4$.  Then $X$ is the quadric $p_0=0$, and $q_0$ and $r_0$ are multiples of
$p_0$, $r_0$ possibly zero.  If $p_0$ had rank three, $P$ and $Q$ would kill a common line, on which $r_0=0$ gives
$\ell_{\mathcal S}=0$, impossible since the entries and $\ell_{\mathcal S}$ span $\mathcal W^\vee$.  In rank four,
$Q=LPR^t$ or $Q=LP^tR^t$ with $L,R\in\GL_2(k_0)$: a linear automorphism preserving the rank-one cone preserves or
exchanges its two rulings (every line on the Segre quadric fixes one factor, and lines of opposite rulings meet), its
projective action is then projective linear on each factor, and a projective transformation fixing the Segre quadric
and its rulings pointwise is the identity, by four coordinate points and their full-support sum.  In the first case
restrict to $P=\mathsf x\mathsf y^t$ with variable $\mathsf x,\mathsf y$: $[\mathsf x,L\mathsf x][R\mathsf y,\mathsf
y]=\ell_{\mathcal S}(\mathsf x\mathsf y^t)^2$, both factors nonzero since rank-one matrices span; unique
factorization gives $\ell_{\mathcal S}(\mathsf x\mathsf y^t)=l(\mathsf x)m(\mathsf y)$ and $[\mathsf x,L\mathsf
x]=\mathsf a'l(\mathsf x)^2$ with $\mathsf a'\in k_0^\times$; at the point write $r=c'Lu$, $s=c'^{-1}Rv$, so
$c'^{-1}=[u,Lu]$ and, as $l(u)m(v)=1$, $m(R^{-1}s)=[u,Lu]m(v)=\mathsf a'l(u)$, a nonzero linear relation on $(u,s)$,
against (I).  In the transposed case the factors are $[\mathsf x,L\mathsf y]$ and $[R\mathsf x,\mathsf y]$, irreducible
bilinear forms by invertibility, hence proportional to $\ell_{\mathcal S}(\mathsf x\mathsf y^t)$; writing
$r=c'Lv$, $s=c'^{-1}Ru$ gives $c'^{-1}=[u,Lv]\in k_0^\times$, again against (I).  So $d\ge5$, and $d\le9$ counts the
coordinates.

\emph{Rigidity at five.}  Assume $d=5$.  If $p_0$ and $q_0$ are proportional, their common radical is killed by $P$ and
$Q$, so it injects into the constant coordinate and has dimension one; both maps then have rank four, their entries
span the same four-space, the annihilator of the radical, and $\ell_{\mathcal S}$ lies outside it.  On the quotient by
the radical the rank-one cone argument above gives the two ruling types, $Q=LPR^t$ or $LP^tR^t$; and $r_0$ is not a
multiple of $p_0$, since it restricts to the nonzero form $\ell_{\mathcal S}^2$ on the radical, so $\dim X\le2$, hence
$\tau=2$.  This is the asserted conclusion.  It remains to exclude the other cases.

Suppose $p_0,q_0$ independent and $r_0$ in their span: $\alpha\det P+\beta(P,Q)+\gamma\det Q=-\ell_{\mathcal S}^2$ on
$\mathcal W$.  Then $(P,Q)\colon\mathcal W\to M_2\oplus M_2$ is injective, since its kernel is killed by
$\ell_{\mathcal S}$.  If $\alpha\gamma\ne1$, the left form on the eight-dimensional space is nondegenerate, and its
restriction to a five-dimensional subspace has radical of dimension at most three, while $-\ell_{\mathcal S}^2$ has a
radical of dimension four.  If $\alpha\gamma=1$, the left form is $\alpha\det(P+\alpha^{-1}Q)$, so the image of
$P+\alpha^{-1}Q$ has dimension at most two (a restriction of the determinant to a three-space has rank at least two);
$\ell_{\mathcal S}$ factors through this image and the determinant vanishes on its kernel, so on the slice
$\ell_{\mathcal S}=1$ the numerical matrix $P+\alpha^{-1}Q$ is a fixed algebraic matrix, or a fixed algebraic matrix
plus a multiple of a fixed algebraic singular matrix; a nonzero algebraic row annihilating the singular direction (or
any nonzero algebraic row, in the first case) gives an algebraic output, against the row assertion.

Suppose finally that $p_0,q_0,r_0$ are independent quadrics.  The first two are distinct irreducible quadrics in
$\mathbf P^4$, so they cut out a complete intersection of pure dimension two and degree four, which contains the
nondegenerate irreducible surface $X$, of degree at least three.  If $X$ has degree four it is the only component,
generically reduced by the degree count and reduced because a complete intersection is unmixed; its ideal is
saturated, since the complete intersection ring is Cohen--Macaulay of positive dimension, and $r_0$ would lie in the
span of $p_0,q_0$.  If $X$ has degree three, by the classification of surfaces of minimal degree
\cite[Theorem~0.1]{EGHP06} it is the scroll $S(1,2)$ or the cone $S(0,3)$ over the rational normal cubic, with
polynomial parametrization of the affine cone by $U\mathsf f_i(t)+V\mathsf f_{3-i}(t)$, $i=0,1$, where $t=(t_0,t_1)$ and
the binary forms $\mathsf f$ have the indicated degrees (for $i=1$: $Ut_0,Ut_1,Vt_0^2,Vt_0t_1,Vt_1^2$).  In this
polynomial ring each of $P,Q$ is a column times a row, since its determinant vanishes identically: divide a nonzero
column by the gcd of its entries, and the other column is a polynomial multiple of the resulting primitive column.
The factors are homogeneous for the degree in $U,V$ and for the grading with weights $1$ on $t_0,t_1$, $-i$ on $U$ and
$i-3$ on $V$, because extremal degrees add in a graded domain.  Exactly one factor has degree zero in $U,V$; its
entries are binary forms of one degree $j\ge1$, since a constant direction would make the entries span at most two
dimensions.  For $i=0$ a nonconstant binary factor excludes $U$ from both matrices and, by~\eqref{eq:26.6}, from
$\ell_{\mathcal S}$, against spanning.  For $i=1$, $j\le2$, and $j=2$ makes the other factor $V$ times a constant
vector, which is impossible; so each matrix has one vector of independent linear forms in $t$ and one of the form
$Ub+VB_1(t)$.  Transposing both matrices if necessary, which is realized by $(u,r,s,v)\mapsto(v,s,r,u)$, exchanges
the independent slots and only changes the fixed signs of the brackets, write $P=\mathsf x(t)B^t$ with $\mathsf x$ the
binary factor, and let $\mathsf y(t)$ be the binary factor of $Q$; take a preimage of the generic point, rescale $U,V$
to $\ell_{\mathcal S}=1$; all linear relations obtained have coefficients in $k_0$.

If $Q=D'\mathsf y(t)^t$, then~\eqref{eq:26.6} reads $[\mathsf x,D'][\mathsf y,B]=\ell_{\mathcal S}^2$; all three are
linear in $U,V$, so $[\mathsf x,D']=\mathsf g\ell_{\mathcal S}$ and $[\mathsf y,B]=\mathsf g^{-1}\ell_{\mathcal S}$ for
a ratio $\mathsf g$ of coprime homogeneous forms of equal degree, at most one, because their product divides each
nonzero coefficient of $\ell_{\mathcal S}$, of degree at most two.  Writing $u=\mathsf a''\mathsf x$, $v=B/\mathsf a''$,
$r=\mathsf b''D'$, $s=\mathsf y/\mathsf b''$, the determinant normalization gives $s/\mathsf a''=\pm\mathsf g\mathsf y$,
and the four entries of $\mathsf x$ and $\mathsf g\mathsf y$, after clearing the denominator, are binary forms of degree
at most two, which span at most three dimensions, against (I).

If $Q=\mathsf y(t)D'^t$, put $\mathsf H=[\mathsf x,\mathsf y]$; then $\mathsf H[D',B]=\ell_{\mathcal S}^2$, and with
$u=\mathsf a''\mathsf x$, $v=B/\mathsf a''$, $r=\mathsf b''\mathsf y$, $s=D'/\mathsf b''$, one has $s/\mathsf a''=\pm\mathsf
HD'/\ell_{\mathcal S}$ at the normalized point.  We show that some nonzero constant row applied to $\mathsf
HD'/\ell_{\mathcal S}$ gives a binary linear form, possibly zero, which contradicts (I) since $\mathsf x$ spans the
binary linear forms.  If $\mathsf H$ is squarefree it divides $\ell_{\mathcal S}$, so $\ell_{\mathcal S}=c''V\mathsf H$
with $c''\ne0$, and a row killing the $U$-coefficient of $D'$ works.  Otherwise $\mathsf H=\mathsf h^2$ up to a constant,
$\ell_{\mathcal S}=\mathsf hJ_0$ with $J_0=\alpha'U+Vl(t)$, and $[D',B]=J_0^2$.  If $\alpha'\ne0$, the $U$-coefficient
matrix of $(D',B)$ has determinant $\alpha'^2$ and a left change of determinant one normalizes it to $\alpha'\cdot1$,
giving $J_0\cdot1+VN(t)$ with $\tr N=\det N=0$ by comparing coefficients; the binary pencil of traceless nilpotent
matrices spans at most a line, since the determinant is a nondegenerate ternary quadratic form on traceless matrices,
so $N(t)$ has a common nonzero left annihilator, which sends $D'$ to a constant multiple of $J_0$.  If $\alpha'=0$,
then $l\ne0$ and the $U$-coefficient matrix of $(D',B)$ has rank one (rank zero would remove $U$ from all
coordinates); a constant right change makes its columns $d_0,0$; the vanishing mixed coefficient of the determinant
makes the second column $Vl_2(t)d_0$, and the $V^2$-coefficient is a nonzero multiple of $l^2$, so $l_2$ and the
wedge of the $V$-coefficient of the first column with $d_0$ are proportional to $l$; a nonzero row killing $d_0$ sends
both columns into $k_0J_0$, also in the original column basis.  As $\mathsf H/\ell_{\mathcal S}=\mathsf h/J_0$, this
gives the binary linear form, and the last case is excluded.
\end{proof}

\part{Morita's \texorpdfstring{$p$}{p}-adic gamma function and CM period fields}\label{part:VII}
This part reproduces Sections~2--4 and~6--8 of \cite{Bak26a}, Version~1.1, with the $p$-adic Schanuel
inequality \cite[Theorem~A]{OAI26a} in place of the hypothesis of that version, as described in
\S\ref{sec:1.3}.  It proves Theorem~\ref{thm:I} and the results on Morita's gamma function stated
in Section~\ref{sec:27}; in this part $k=\Qbar$ is the field written $k_0$ elsewhere.  Section~\ref{sec:31} determines, for every
$N\ge3$ and every prime $p\nmid N$, the algebraic relations among the values $\Gp(j/N)$
(Theorem~\ref{thm:31.1}).

\section{Statements}\label{sec:27}

\subsection*{Notation for this part}
In this part \(k=\overline{\Q}\), the same field as \(k_0\) elsewhere in the paper; the
tensor order of the exclusion theorem does not occur here.  We fix the embeddings of
\(k\) into \(\C\) and \(\Cp\), normalize \(|p|_p=p^{-1}\), and write \(\Gamma_p\) for
Morita's function with \(\Gamma_p(0)=1\) \cite{Mor75}.  For \(x,y\in\Cp^\times\) we write
\(x\doteq y\) if \(x/y\in k^\times\).  The group \(\Cp^\times/k^\times\) is a rational
vector space: it is divisible, since roots exist in \(\Cp\), and torsion-free, since every
root of an algebraic number lies in \(k\).  The letters \(\Phi\) (CM types), \(c\) (complex
conjugation) and \(s\) (a reversing element) are local to this part.  We cite the paper
\cite{Bak26c} on crystalline CM periods by the numbering of its Version~2.5.

The Gross--Koblitz formula \cite[Theorem~1.7, p.~571]{GK79}, proved there for odd \(p\), and
for every prime \(p\), including \(p=2\), in \cite[Theorem~4, p.~168]{Rob01}, makes the product
of the values of \(\Gamma_p\) along any \(p\)-orbit of rational arguments of denominator prime
to \(p\) algebraic.
When \(-1\) belongs to the orbit group, reflection already pairs the nonfixed arguments,
and the question is which further relations hold among the individual values.  The
inert cases of \(\Gamma_p(1/3)\) and \(\Gamma_p(1/4)\), including \(p=2\) and \(p=3\)
respectively, are \cite[Theorem~1]{Bak26c}; the rank \(\varphi(N)/2\) when
\(p^a\equiv-1\bmod N\), with the fractional-part matrix formula for every subfamily, is
\cite[Theorem~2]{Bak26c}; and the rank of the crystalline CM period symbol when a power of
the Frobenius of a Galois CM field unramified at \(p\) is complex conjugation is
\cite[Theorem~5]{Bak26c}.  The results of this part extend these, and their proofs use them.
Corollary~\ref{cor:9.16} and Remark~\ref{rem:9.17} in
Part~\ref{part:III} contain the cubic and quartic cases by another route.
The earlier preprint \cite{Bak26a} proved, conditionally, a lower
bound for the projective crystalline comparison of an elliptic curve over \(\Q\) without complex multiplication
with supersingular reduction, and a statement on its quadratic subfields; both are superseded by
Theorem~\ref{thm:B}\textup{(a)} and \textup{(c)}, and are not reproduced.

\begin{theorem}[Numerical crystalline periods of CM abelian varieties]
\label{thm:27.1}
Let \(A/k\) have CM, with a commutative semisimple CM algebra of
dimension \(2\dim A\) acting on \(H^1(A)\). Let \(K\) be a finite
Galois CM field splitting that algebra and containing the normal
closures of its CM fields. Let \(c\in\Gal(K/\Q)\) be complex
conjugation. Suppose that at the chosen place above \(p\) there is
a decomposition-group element \(s\) which reverses all the CM types
of \(A\), that is, \(s\Phi=c\Phi\) with the same \(s\) for all
constituents.
Choose a finite Galois \(p\)-adic field of good reduction over which
the special endomorphisms are defined. Let \(P_p(A)\) be the field
generated over \(k\) by the matrix entries of the endomorphisms of
\(\bar A\otimes\overline{\F}_p\) transported by Berthelot--Ogus
comparison \cite[(2.4)--(2.5)]{BO83} to \(H^1_{\dR}(A)\) and expressed in a
\(k\)-basis. A change of basis conjugates the
matrices by an element of \(\GL_{2\dim A}(k)\), so the field is independent
of the frame. Equivalently one may use the numerical realizations of
algebraic cycles on all powers of the reduction. Then
\[
                     \trdeg_k P_p(A)=\dim\MT(A)-1.
\]
\end{theorem}

If a power of the Frobenius of an unramified \(K\) is \(c\), one can take \(s=c\), which
is the setting of \cite[Theorem~5]{Bak26c}.  Here the condition is \(s\Phi=c\Phi\) for a
single decomposition-group element across the CM types, and the field uses all special
endomorphisms.  The earlier theorem gives the ranks of sublists of values of the
crystalline CM period symbol under its Frobenius-power hypothesis.

\begin{theorem}[Supersingular Morita gamma values]\label{thm:27.2}
Let \(N\ge3\), \(p\nmid N\), and \(p^a\equiv-1\pmod N\) for some
integer \(a>0\).
Set \(G_N=(\Z/N\Z)^\times\), \(d_N=\varphi(N)/2\),
and
\[
 r_N=\#\{\chi\in\widehat G_N:\chi(-1)=-1,\
       \chi^*(\ell)\ne1\text{ for each prime }\ell\mid N
                              \text{ with }\ell\nmid f_\chi\},
\]
where \(f_\chi\) is the conductor and \(\chi^*\) the primitive inducing
character. Write \(g_j=\Gamma_p(j/N)\) for \(1\le j<N\).
\begin{enumerate}
\item[(a)] \(\trdeg_k k(g_j:1\le j<N)=d_N\).
\item[(b)] \(\trdeg_k k(g_j:1\le j<N,\ (j,N)=1)=r_N\).
\item[(c)] Each \(g_j\) with \(j/N\not\equiv0,1/2\pmod{\Z}\) is
transcendental.
\item[(d)] Index the standard basis of \(\Z^{N-1}\) by
the nonzero classes \(x\in(1/N)\Z/\Z\) and set \([0]=0\).
Use representatives in \([0,1)\); translation to these representatives
changes the gamma value only by a factor in \(k^\times\).
Let \(\mathcal L_N\) be generated by the reflection vectors
\([x]+[-x]\), the multiplication vectors
\([x]-\sum_{my=x}[y]\) for \(m\mid N\) and \(x\) of denominator
dividing \(N/m\), and the sums \(\sum_{x\in O}[x]\) over
orbits \(O\) of multiplication by \(p\) on \((1/N)\Z/\Z\).
The exponents of algebraic monomials form
\(\mathcal L_N^{\rm sat}=(\mathcal L_N\otimes\Q)\cap\Z^{N-1}\), and
\(2\mathcal L_N^{\rm sat}\subseteq\mathcal L_N\). The kernel of
Laurent evaluation over \(k\) at \(X_j=g_j\) is
\[
                  (X^v-c_v:v\in\mathcal L_N^{\rm sat}).
\]
Here \(c_v=\prod_{j=1}^{N-1}g_j^{v_j}\in k^\times\), with its branch
determined by \eqref{eq:29.2}.
The ordinary polynomial ideal is its contraction. The ideal for
the primitive arguments is obtained by elimination of the other
variables.
\end{enumerate}
\end{theorem}

Parts (a)--(c) follow from the rank formula of \cite[Theorem~2]{Bak26c}.
The count \(r_N\) comes from classical distribution theory
\cite{Kub79}. The relations listed in (d) are Morita's and
Gross--Koblitz's \cite{Mor75,GK79}. The square-root phenomenon in (d)
has complex precedents in Deligne, with the appendix by Koblitz and
Ogus, in Anderson, and in Das \cite{Del79,And97,Das00}. Part (d)
shows that the saturation of the \(p\)-adic relations gives all
algebraic monomials and determines the relation ideal.

For the next theorem let \(N\ge3\), \(p\nmid N\), \(G=G_N\),
\(D=\langle p\rangle\subset G\), and let
\(U=\{f\in\Q^G:f(-g)=-f(g)\}\). Write
\[
 P_D f(g)=|D|^{-1}\sum_{d\in D}f(gd),\qquad
 B_j(g)=\{gj/N\}-1/2,\qquad b_j=(1-P_D)B_j .
\]
For a sublist \(S\subseteq\{1,\ldots,N-1\}\) put
\(W_S=\Span_\Q(b_j:j\in S)\). For \(v\ge1\) let \(U_v\) be the
rational subspace of \(U\) supported on the odd characters \(\chi\)
for which \(v_2(\ord(\chi(p)))=v\). Galois conjugation of characters
preserves the support, so \(U_v\) is defined over \(\Q\).

\begin{theorem}[The reversal layers]\label{thm:27.3}
With the preceding notation,
\[
 \max_{v\ge1}\dim_\Q(W_S\cap U_v)
 \ \le\ \trdeg_k k(g_j:j\in S)\ \le\ \dim_\Q W_S .
\]
The lower bound is zero when there is no reversal layer. For each
fixed \(v\), gamma monomials representing a rational basis of \(U_v\)
are algebraically independent. In particular, if \(\ord_N(p)=2\),
the transcendence degree of each sublist is exactly
\(\rank_\Q(b_j:j\in S)\). For the full list this is \(\varphi(N)/2\)
if \(p\equiv-1\pmod N\), recovering Theorem~\ref{thm:27.2}(a).
For \(p\not\equiv-1\pmod N\) it is \(\varphi(N)/4\); this case
requires \((\Z/N\Z)^\times\) to be noncyclic.
\end{theorem}

\begin{theorem}[Two CM periods]\label{thm:27.4}
If \(p\equiv11\pmod{12}\), then
\[
 \trdeg_{\Q}\Q\bigl(\Gamma_p(1/3),\Gamma_p(1/4)\bigr)=2.
\]
\end{theorem}

Theorem~\ref{thm:27.4} is the case \(N=12\) of
Theorem~\ref{thm:27.3} and of \cite[Theorem~2]{Bak26c}.
The rank calculation is given at the start of Section~\ref{sec:32},
followed by a second proof using a common crystalline comparison graph.

In the mixed statements, \(g\) is any collection of one or both of
these two gamma values, with \(\Gamma_p(1/3)\) allowed for
\(p\equiv2\pmod 3\) and \(\Gamma_p(1/4)\) for \(p\equiv3\pmod 4\).
Write \(d\) for its cardinality, so \(d=2\) requires \(p\equiv11\pmod{12}\).
Write \(D_p=\{z\in\Cp:|z|_p<p^{-1/(p-1)}\}\).
Both mixed theorems use the following theorem of OpenAI \cite[Theorem~A]{OAI26a}, the
\(p\)-adic Schanuel conjecture.

\begin{citedthm}[\(p\)-adic Schanuel {\cite[Theorem~A]{OAI26a}}]
For every finite tuple \(z\) in \(D_p\),
\[
 \trdeg_{\Q}\Q(z,\exp_p z)\ge \dim_\Q\Span_\Q(z).
\]
\end{citedthm}

\begin{theorem}[Uniform mixed transcendence]\label{thm:27.5}
There is a single
finite-dimensional, local-Galois-stable rational vector space
\(W_g\subset\overline{\Q}_p\) such that for every finite tuple
\(z\) in \(D_p\), with \(V=\Span_\Q(z)\),
\[
 V\cap W_g=0
 \quad\Longrightarrow\quad
 \trdeg_\Q\Q(g,z,\exp_p z)\ge d+\dim_\Q V .
\]
Here \(\overline{\Q}_p\) is the algebraic closure of \(\Q_p\) in
\(\Cp\). There is also a rational subspace \(H_g\subset\Cp\) of
codimension at most \(d\) on which this bound holds: it holds for every finite
tuple in \(D_p\cap H_g\). If \(V\) has \(r\ge1\) local-Galois conjugates in
direct sum, then
\[
 \trdeg_\Q\Q(g,z,\exp_p z)\ge
             d+\dim_\Q V-\lfloor d/r\rfloor .
\]
In particular, two such conjugates suffice for \(d=1\) and three
suffice for \(d=2\).
\end{theorem}

\begin{theorem}[Gamma values and Kummer logarithms]\label{thm:27.6}
Call an algebraic number a \(p\)-unit if it is a unit at the place of \(k\) above \(p\)
determined by the fixed embedding \(k\subset\Cp\).
For each of the following
families of algebraic \(p\)-units \(a_1,\dots,a_m\) of Kummer rank
\(b=\dim_\Q\Span_\Q(\log_p a_1,\dots,\log_p a_m)\), one has
\[
   \trdeg_\Q\Q(g,\log_p a_1,\dots,\log_p a_m)=d+b .
\]
Here \(\log_p a=N_0^{-1}\log_p(a^{N_0})\) for any positive
integer \(N_0\) for which \(a^{N_0}\) belongs to the logarithm
neighbourhood inverse to \(\exp_p\).
\begin{enumerate}
\item tuples whose rational multiplicative span modulo torsion has
\(d+1\) local-Galois conjugates in direct sum;
\item all rational Kummer generators simultaneously after deleting
at most \(d\) rational primes other than \(p\) from the allowed
prime support;
\item multiplicatively independent norm-one generators in number
fields \(F\) with \(F\cap F_g=\Q\), where \(F_g\) is a fixed number
field depending only on \(g\);
\item for any \(b\ge0\), roots \(a_i\) of monic polynomials
\(f_i\in\Z[X]\) of degree \(r=d+1\), for pairwise distinct primes
\(\ell_i>r\) different from \(p\). Each \(f_i\) is irreducible
and separable modulo \(p\) with nonzero constant term, has \(r\)
distinct roots modulo \(\ell_i\) including zero and has constant
term of valuation one there, and has unit constant term at all
other \(\ell_j\).
\end{enumerate}
\end{theorem}

\section{CM comparison coordinates}\label{sec:28}

This section proves Theorem~\ref{thm:27.1}.

\subsection{Inputs}\label{sec:28.1}
We use CM existence and potential good reduction
\cite[Example~2.11, Propositions~3.12, 7.9 and 7.12, and Corollary~7.10]{MilCM}
(see also \cite[\S6.1, \textup{(I1)}]{Bak26c}), Tate's finite-field isogeny theorem
\cite[Main Theorem, p.~134, and Theorem~1(c), p.~139]{Tat66}, and rational
crystalline comparison \cite[(2.4)--(2.5), pp.~169--171]{BO83}, \cite{Ber74}.
We use Deligne's theorem that Hodge classes on abelian varieties are absolutely
Hodge \cite[Main Theorem~2.11]{Del82}, \cite[p.~19]{DelRev}, and Blasius's theorem
that they are de Rham at every prime \(p\) \cite[(0.2)--(0.3), pp.~1--2]{Bla92}
and crystalline at every place of good reduction
\cite[\S\S5.1--5.2 and Theorem~5.3, pp.~13--14]{Bla92}, with the
Berthelot--Ogus identification \cite[(2.4)--(2.5), pp.~169--171]{BO83}.
Blasius's theorem uses the crystalline comparison theorem, which holds for
every \(p\), including \(p=2\), and every finite extension of \(\Qp\)
\cite[Theorem~1.1(i)]{BMS18}; see also \cite{Tsu99}. Blasius derives the
compatibility of the crystalline and de Rham comparisons from a communication
of Faltings \cite[\S5.1(5) and the remarks after it, p.~14]{Bla92}. For the
comparison maps of Scholze and of Bhatt, Morrow and Scholze, which are
compatible through the Berthelot--Ogus isomorphism \cite[Theorem~13.1]{BMS18},
Blasius's results hold at every prime \cite[\S11, opening, and \S11.3]{IIK21}.
For a fixed finite list of rational Hodge tensors we may take a common field of
definition for their realizations \cite[Proposition~2.9(b) and Remark~2.10(a)]{DelRev}.

In combination these give the following statement, which is
\cite[\S7.2, the theorem of Deligne and Blasius in tensor form, with the reduction to
cohomology written after it]{Bak26c}.  Let \(\mathsf T\) be a tensor product of first
cohomologies of abelian varieties over a number field \(F\subset k\), all with good
reduction at the place \(v\) induced by \(k\subset\Cp\), and let \(t\) be a rational Betti
tensor of type \((w,w)\).  There is a finite extension \(F'/F\) in \(k\) such that the
untwisted de Rham realization \(u_t\) of \(t\) is defined over \(F'\), lies in the
crystalline subspace \(\mathsf T_{\cris}\otimes_{K_0}K'_0\) under the Berthelot--Ogus
isomorphism, where \(K'_0\) is the maximal unramified subfield of \(F'_v\), and satisfies
\begin{equation}\label{eq:28.1}
  \phi\,u_t=p^{w}u_t ,
\end{equation}
where \(\phi\) is the crystalline Frobenius, semilinear for the Witt Frobenius of
\(K'_0\).  One extension \(F'\) serves for any fixed finite list of such tensors.  No
condition is placed on \(p\) or on the ramification of \(F'_v\).

\medskip
Put \(G_K=\Gal(K/\Q)\). For a CM eigenline \(e\) of a CM abelian
variety \(T\) split by \(K\), let
\[
 h_{T,e}(\gamma)=\mathbf 1_{\gamma e\in\Phi_T},
 \qquad w_{T,e}=h_{T,e}-\tfrac12\qquad(\gamma\in G_K).
\]
Thus \(w_{T,e}(c\gamma)=-w_{T,e}(\gamma)\) and
\(w_{T,\bar e}=-w_{T,e}\), where \(\bar e=c\circ e\). Here \(T\) has complex
multiplication by a CM field \(E_T\) with \([E_T:\Q]=2\dim T\), the eigenlines of
\(H^1_{\dR}(T/k)=\bigoplus_e k\,\omega_{T,e}\) are indexed by the embeddings
\(e\colon E_T\to K\), with \(b^*\omega_{T,e}=e(b)\omega_{T,e}\) for \(b\in E_T\), and
\(\Phi_T\) is the CM type, the set of \(e\) with \(\omega_{T,e}\in\mathrm{Fil}^1\).  A
commutative semisimple CM algebra is treated constituent by constituent: up to isogeny
the variety is a product of such \(T\), and isogenies change only algebraic frames.

\subsection{Type reversal and Hodge tensors}\label{sec:28.2}

\emph{The lift \(\tau\).}
The decomposition group of the chosen prime of \(K\) is the image of the local Galois
group \(\Gal(\overline{\Q}_p/\Q_p)\), acting on \(k\subset\overline{\Q}_p\).  Choose
\(\tau'\in\Gal(\overline{\Q}_p/\Q_p)\) with \(\tau'|_K=s\); on the residue field
\(\overline{\F}_p\) it acts as \(x\mapsto x^{p^{\alpha}}\) for some \(\alpha\in\widehat\Z\),
whose class modulo the residue degree \(f\) of the prime is determined by \(s\).  Choose
a positive integer \(a\equiv\alpha\pmod{f\widehat\Z}\).  The group
\(\Gal(\overline{\Q}_p/K_{\mathfrak p})\) fixes \(K\) and maps onto
\(\Gal(\overline{\F}_p/\F_{p^f})\), which is topologically generated by the \(p^f\)-power
map; so there is \(\iota\in\Gal(\overline{\Q}_p/K_{\mathfrak p})\) acting on
\(\overline{\F}_p\) as the \(p^{a-\alpha}\)-power map, and \(\tau=\tau'\iota\) satisfies
\(\tau|_K=s\) and induces \(x\mapsto x^{p^a}\) on \(\overline{\F}_p\).  In particular
\(\tau\) restricts to the \(a\)-th power of the Witt Frobenius on the maximal unramified
subfield of every finite extension of \(\Qp\).

\emph{The type-reversing quasi-isogeny.}
In this section and the next, \(\bar b\) is the complex conjugate of \(b\in E_T\); a bar on a
variety or on a morphism of varieties denotes its reduction.
Let \(T\) be defined over a number field \(F\subset k\) with its CM action
\(\iota_T\colon E_T\to\End^0(T)\), and let \(T^\tau=T\otimes_{F,\tau}\tau(F)\) be its
conjugate, with the transported action \(\iota_T^\tau\).  The CM type of
\((T^\tau,\iota^\tau_T)\) is \(\tau\circ\Phi_T=s\Phi_T=c\Phi_T\).  Twisting the action by
the complex conjugation \(b\mapsto\bar b\) of \(E_T\) replaces each embedding \(\psi\) of
the type by \(\psi\circ\bar{\ }=c\circ\psi\), so \((T^\tau,\iota^\tau_T\circ\bar{\ })\) has
type \(c(c\Phi_T)=\Phi_T\).  Two abelian varieties with complex multiplication by
\(E_T\) of the same type are isogenous by an \(E_T\)-linear isogeny, over \(\C\)
\cite[Proposition~3.12]{MilCM} and hence over \(k\)
\cite[Proposition~7.9 and Corollary~7.10]{MilCM}.  So there is an isogeny
\(v_T\colon T\to T^\tau\) with \(v_T\,\iota_T(b)=\iota^\tau_T(\bar b)\,v_T\), and its
inverse quasi-isogeny \(u_T\colon T^\tau\to T\) satisfies
\[
  u_T\, b^\tau=\bar b\,u_T\qquad(b\in E_T),
\]
writing \(b^\tau=\iota^\tau_T(b)\).  We do this on each constituent of a semisimple CM
action.

\emph{The return map.}
Choose a finite Galois extension \(F_v\) of \(\Qp\), over which \(T\) has good
reduction and the special endomorphisms are defined.  The conjugate \(T^\tau\) is defined
over \(\tau(F)\), whose completion is \(\tau(F_v)=F_v\); it has good reduction there, and
its reduction is the base change \(\bar T^{(p^a)}\) of \(\bar T\) by the \(p^a\)-power map of
the residue field.  Let \(\Fr_{p^a}\colon\bar T\to\bar T^{(p^a)}\) be the relative
Frobenius.  Over the algebraic residue field put
\[
 R_T=\bar u_T\circ\Fr_{p^a}\colon\bar T\longrightarrow\bar T,\qquad
 R_T^*\omega_{T,e}=r_{T,e}\,\omega_{T,\bar e},
\]
where \(R_T^*\) is the crystalline pullback transported to \(H^1_{\dR}(T)\otimes\Cp\) by
Berthelot--Ogus comparison, and the second identity is the assertion that \(R_T^*\) maps
the \(e\)-line to the \(\bar e\)-line.  Indeed \(\Fr_{p^a}\circ b=\overline{b^\tau}\circ
\Fr_{p^a}\), since the reduction of \(b^\tau\) is the base change of \(\bar b\); so
\(b^*\Fr_{p^a}^*=\Fr_{p^a}^*(b^\tau)^*\).  From \(u_Tb^\tau=\bar b\,u_T\) we get
\((b^\tau)^*u_T^*=u_T^*\bar b^{\,*}\), and \(\bar u_T^*=u_T^*\) under Berthelot--Ogus
comparison \cite[(2.4.5)]{BO83}, since \(u_T\), after multiplication by an integer, extends
to a homomorphism of the good models.  Hence
\(b^*R_T^*\omega_{T,e}=\Fr_{p^a}^*(b^\tau)^*u_T^*\omega_{T,e}
=\Fr_{p^a}^*u_T^*\bar b^{\,*}\omega_{T,e}=e(\bar b)R_T^*\omega_{T,e}\), and
\(e(\bar b)=\bar e(b)\).  The coefficient \(r_{T,e}\) is nonzero since \(R_T\) is a
quasi-isogeny, and the same computation shows \(R_T\,b=\bar b\,R_T\), the crystalline
realization being faithful on \(\End^0(\bar T)\).

\emph{The conjugate pair.}
The special endomorphisms centralizing the full CM algebra lie in that algebra.  For a
CM field constituent this follows from the faithful prime-to-\(p\) Tate module \(V_\ell\),
which is of rank one over \(E_T\otimes\Q_\ell\): the centralizer of \(E_T\otimes\Q_\ell\)
in \(\End(V_\ell)\) is \(E_T\otimes\Q_\ell\), and an element of \(\End^0(\bar T)\) lying in
\(E_T\otimes\Q_\ell\) lies in \(E_T\), since \(E_T\) has a \(\Q\)-complement in
\(\End^0(\bar T)\) and the map \(\End^0(\bar T)\otimes\Q_\ell\to\End(V_\ell)\) is injective.  For a full product algebra the same calculation on its idempotent
summands applies.  Since \(R_T\) is anti-linear, \(R_T^2\) is \(E_T\)-linear and therefore
lies in \(E_T\), so it acts on \(\omega_{T,e}\) by an algebraic scalar.  As
\((R_T^2)^*\omega_{T,e}=R_T^*(r_{T,e}\omega_{T,\bar e})=r_{T,e}r_{T,\bar e}\,\omega_{T,e}\),
\begin{equation}\label{eq:28.2}
  r_{T,e}\,r_{T,\bar e}\in k^\times .
\end{equation}

\emph{Frobenius and conjugation.}
Transport of structure along \(\tau\) gives a \(\tau\)-semilinear bijection
\(\tau^*\colon H^1_{\dR}(T)\otimes_{F}\overline{\Q}_p\to H^1_{\dR}(T^\tau)\otimes_{\tau F}
\overline{\Q}_p\), which maps algebraic vectors to algebraic vectors and the
\(e'\)-line of \(T\) onto the \(\tau\circ e'\)-line of \(T^\tau\) for the transported
action.  Under Berthelot--Ogus comparison \(H^1_{\cris}(\bar T^{(p^a)})\) is
\(H^1_{\cris}(\bar T)\otimes_{K_0,\phi_0^a}K_0\), where \(K_0\) is the maximal unramified
subfield of \(F_v\) and \(\phi_0\) its Frobenius, and \(\tau^*\) becomes
\(y\otimes\lambda\mapsto(y\otimes1)\otimes\tau(\lambda)\), because the Berthelot--Ogus
isomorphism is natural under this base change and \(\tau|_{K_0}=\phi_0^a\)
\cite[\S3.3, last paragraph, applied to \(\tau\) in place of \(\sigma^a\)]{Bak26c}.
The linear relative Frobenius satisfies \(\Fr_{p^a}^*(y\otimes1)=\phi^a(y)\).  Hence
\begin{equation}\label{eq:28.3}
 \Fr_{p^a}^*\circ\tau^*=\phi^a\otimes\tau
 \quad\text{on }H^1_{\cris}(\bar T)\otimes_{K_0}\overline{\Q}_p ,
\end{equation}
and the same holds on tensor products of the cohomologies of several such \(T\), with
one common \(a\).

\begin{ingredient}\label{lem:28.1}
For a finite list of such lines with a common reversal \(s\), if
\(\sum_i n_i w_{T_i,e_i}=0\) with \(n_i\in\Z\), then
\(\prod_i r_{T_i,e_i}^{n_i}\in k^\times\).
\end{ingredient}
\begin{proof}
By \eqref{eq:28.2} a factor \(r_{T,e}^{-1}\) may be replaced by \(r_{T,\bar e}\) up to
\(k^\times\), and \(w_{T,\bar e}=-w_{T,e}\); so we may assume \(n_i\ge0\), and, repeating
lines, that every \(n_i=1\).  Let \(m\) be the number of lines.  Then
\(\sum_ih_{T_i,e_i}(\gamma)=m/2\) for every \(\gamma\in G_K\), so \(m=2w\) is even.
Work over a common number field \(F\) containing \(K\) over which all \(T_i\), their CM
actions and the \(u_{T_i}\) are defined, with good reduction at \(v\), and let
\(\mathsf T=\bigotimes_iH^1(T_i)\).

\emph{Step 1: a tensor of zero centered character is a combination of Hodge tensors.}
For \(i\) put \(e'_i=s^{-1}c\,e_i\) (an embedding of \(E_{T_i}\) into \(K\)), and let
\(x=\bigotimes_i\omega_{T_i,e'_i}\in\mathsf T_{\dR}\).  Since
\(h_{T_i,e'_i}(\gamma)=h_{T_i,e_i}(\gamma s^{-1}c)\), we have
\(\sum_ih_{T_i,e'_i}(\gamma)=w\) for every \(\gamma\).  For \(\gamma\in G_K\) the line
\(L^\gamma=\bigotimes_i k\,\omega_{T_i,\gamma e'_i}\) is the eigenline of the character
\(\gamma\circ(\otimes_i e'_i)\) of \(\bigotimes_iE_{T_i}\); its first Hodge index is
\(\sum_ih_{T_i,e'_i}(\gamma)=w\), so every \(L^\gamma\) has type \((w,w)\).  The direct sum
of the Betti lines over the distinct characters \(\gamma\circ(\otimes_ie'_i)\) is stable
under \(\Gal(\overline{\Q}/\Q)\) acting on coefficients, since \(K\) is Galois, so it
descends to a rational subspace \(V\subset\mathsf T_B\), all of whose vectors have type
\((w,w)\), that is, are Hodge tensors after the Tate twist \((w)\).  Let \(V_{\dR}\) be the
\(k\)-span of the realizations \(u_t\) of a rational basis of \(V\), taken over one common
extension \(F'\) as in \eqref{eq:28.1}.  Betti--de Rham comparison respects the character
decomposition, and the common factor \((2\pi i)^w\) does not change complex spans; so,
first over \(\C\) and then by faithfully flat extension over \(k\),
\(V_{\dR}=\bigoplus_\gamma L^\gamma\).  In particular \(x\in V_{\dR}\): there are
\(c_t\in k\) with \(x=\sum_tc_t\,u_t\).
This is the argument of \cite[proof of Lemma~7.3]{Bak26c}, which does not use any
hypothesis on the ramification of \(K\).

\emph{Step 2: pullback by the return maps.}
Since \(u_{T_i}b^\tau=\bar b\,u_{T_i}\), the vector \(u_{T_i}^*\omega_{T_i,e_i}\) lies in
the line of \(H^1_{\dR}(T_i^\tau)\) on which \(b^\tau\) acts by \(\bar e_i(b)\).  This is the
image under \(\tau^*\) of the line of \(T_i\) for the character
\(\tau^{-1}\circ c\circ e_i=s^{-1}ce_i=e'_i\).  Both \(u_{T_i}^*\omega_{T_i,e_i}\) and
\(\tau^*\omega_{T_i,e'_i}\) are algebraic generators of this line, so
\(u_{T_i}^*\omega_{T_i,e_i}=\lambda_i\,\tau^*\omega_{T_i,e'_i}\) with \(\lambda_i\in
k^\times\).  Writing \(R^*=\bigotimes_iR_{T_i}^*=\Fr_{p^a}^*\circ\bigotimes_i u_{T_i}^*\),
\[
 \Bigl(\prod_ir_{T_i,e_i}\Bigr)\bigotimes_i\omega_{T_i,\bar e_i}
 =R^*\Bigl(\bigotimes_i\omega_{T_i,e_i}\Bigr)
 =\Bigl(\prod_i\lambda_i\Bigr)\Fr_{p^a}^*\tau^*x .
\]

\emph{Step 3: Frobenius on Hodge tensors.}
By \eqref{eq:28.3} and \eqref{eq:28.1}, with \(\tau\) acting on \(K'_0\) as the
\(a\)-th power of the Witt Frobenius,
\[
 \Fr_{p^a}^*\tau^*x=\sum_t\tau(c_t)\,\phi^a(u_t)=p^{aw}\sum_t\tau(c_t)\,u_t .
\]
Since \(\tau(k)=k\), the right side is an algebraic vector.  So the nonzero algebraic
tensor \(\bigotimes_i\omega_{T_i,\bar e_i}\) times \(\prod_ir_{T_i,e_i}\) is algebraic, and
dividing at a nonzero coordinate gives \(\prod_ir_{T_i,e_i}\in k^\times\).
\end{proof}

Over a finite residue extension all \(R_T\) and all CM actions are
defined. The resulting finite-field Frobenius \(\pi_q\) commutes
with the CM algebra and hence lies in it, and commutation with
\(R_T\) gives \(\pi_q=\bar\pi_q\). The polarization gives
\(\pi_q\bar\pi_q=q\), whence \(\pi_q^2=[q]\). Passing to the
quadratic residue extension makes it the same scalar on all
factors. This also gives scalar action on prime-to-\(p\) torsion.

\subsection{A unitary curve with sufficiently many comparison points}\label{sec:28.3}

Set \(H=\langle cs\rangle\), \(K_0=K^H\), and \(F_0=K_0^+\).
A type invariant under \(cs\) cannot contain both members of a
conjugate pair, so \(c\notin H\). Since \(c\) is central, the fixed field \(K_0\) is CM and
we put \(d_0=[F_0:\Q]\). Choose a type \(\Phi\) of \(K\) containing
\(H\) and invariant under left multiplication by \(H\), and obtain
\(\Psi\) by replacing \(H\) by \(cH\); this is possible by choosing one member of each pair
of left \(H\)-cosets exchanged by \(c\). Embeddings of \(K\) over a given
embedding of \(K_0\) form a left coset \(\gamma H\). The symmetric
difference \(H\cup cH\) is stable under right multiplication by \(H\),
so the types differ only above the distinguished real place of
\(K_0\). The CM torus normalizes the unitary group of the Hermitian
form used below. Let \(U,V\) have these CM types and use the
full lattice \(\OO_K\) for both; both satisfy \(s\Phi=c\Phi\), \(s\Psi=c\Psi\). Let
\(A_0=U\times V\).
The space
\[
 \mathcal W_H=\{w:G_K\to\Q:w(h\gamma)=w(\gamma)\ (h\in H),\
                                   w(c\gamma)=-w(\gamma)\}
\]
has dimension \(d_0\). For one embedding \(e\) over each conjugate
pair of embeddings of \(K_0\), the functions
\(w_{V,e}-w_{U,e}\) are the signed indicators of \(He^{-1}\) and
\(cHe^{-1}\), with opposite signs on these two cosets. They form
a basis. Write \(\mathcal E\) for this choice of \(d_0\) embeddings.
If \(s=c\), then \(H=1\), \(K_0=K\), and \(\mathcal W_H\) is the full odd function space on
\(G_K\).

\emph{The Hermitian form.}
On \(K_0^2\) use the Hermitian form \(h_0=\operatorname{diag}(1,t)\),
where \(t\in F_0^\times\) is negative at the distinguished real
place and positive at the others. If \(d_0>1\), a definite real
place implies anisotropy over \(F_0\): an isotropic vector over \(K_0\) would be isotropic
at that place. If \(d_0=1\), choose
\(t=-r\) with \(r\) a rational prime inert in \(K_0\); then \(x\bar x+ty\bar y=0\) with
\(y\ne0\) would make \(r\) a norm from \(K_0\), which it is not, by its odd valuation at the
inert prime. Extend \(h_0\) to the \(K/K^+\)-Hermitian form \(h\) on
\(K^2=K\otimes_{K_0}K_0^2\), \(h(\alpha x,\beta y)=\alpha\bar\beta\,h_0(x,y)\).

\emph{The polarization.}
For \(\delta\in K^\times\) with \(\bar\delta=-\delta\) the form
\(E_\delta(x,y)=\Tr_{K/\Q}(\delta\,h(x,y))\) on \(K^2\) is alternating and satisfies
\(E_\delta(bx,y)=E_\delta(x,\bar by)\) for \(b\in K\).  It is the orthogonal sum of the two
coordinate forms \(\Tr_{K/\Q}(\delta x\bar y)\) and \(\Tr_{K/\Q}(\delta t\,x\bar y)\).  The
first is a Riemann form for the CM type \(\Phi\), and the second for \(\Psi\), exactly when
the imaginary parts of \(\varphi(\delta)\), for \(\varphi\in\Phi\), and of \(\varphi(\delta t)\),
for \(\varphi\in\Psi\), all have the fixed sign prescribed by positivity
\cite[Example~2.9, (24) and condition (d), p.~26]{MilCM}.
For \(\varphi\in\Psi\) outside \(cH\) we have \(\varphi\in\Phi\) and \(\varphi(t)>0\), so the
second condition at \(\varphi\) is the first.  For \(\varphi\in cH\) we have
\(c\varphi\in H\subset\Phi\), the number \(t\) is negative at the distinguished place below
\(\varphi\), and \(\operatorname{Im}\varphi(\delta t)=-\varphi(t)\operatorname{Im}(c\varphi)(\delta)\)
has the sign of \(\operatorname{Im}(c\varphi)(\delta)\).  So both conditions together say
that \(\operatorname{Im}\varphi(\delta)\) has the prescribed sign for every \(\varphi\in\Phi\).
For purely imaginary \(\delta_0\in K_0^\times\) put \(\delta=a_0\delta_0\) with \(a_0\in K^+\):
then \(\operatorname{Im}\varphi(\delta)=\varphi(a_0)\operatorname{Im}\varphi(\delta_0)\), and
each real place of \(K^+\) has exactly one embedding of \(\Phi\) above it, so the condition
prescribes one sign of \(a_0\) at each real place of \(K^+\).  Weak approximation gives such
\(a_0\), and multiplying \(\delta\) by a positive integer makes \(E_\delta\) integral on
\(\OO_K^2\).  Then \(E_\delta\) polarizes \(A_0\), with Rosati involution inducing complex
conjugation on \(K\).

\emph{The compact curve.}
Choose full level of order \(m\ge3\), prime to \(p\) and to
the polarization degree. Vary the Hodge line at the distinguished
place identically in every embedding above it, use the conjugate
structures at the conjugate embeddings, and fix the Hodge
structures at the other real places. The domain of
\(\Res_{F_0/\Q}\SU(h_0)\) is one disc. Its torsion-free arithmetic
quotient is compact by anisotropy, by Godement's criterion \cite[(5.3.1), p.~94; see
\S5.5]{Morris}: a nontrivial unipotent element of \(\SU(h_0)(F_0)\) would fix an isotropic line.
The associated holomorphic
map to the fine moduli space of polarized marked abelian varieties
\cite[Definition~1.4.1.2, Corollary~1.4.1.12, Remark~1.4.1.13 and Corollary~7.2.3.10]{LanRev}
is nonconstant by variation of that line. The image is algebraic
by compactness: a compact analytic subset of an algebraic variety is algebraic
\cite[n\textsuperscript{o}~19, Propositions~13 and~14, p.~29]{Ser56}.
We work on the normalized PEL curve \(\widetilde C\), which is the compact arithmetic
quotient and maps finitely to that image. It carries the pulled-back family with its
\(\OO_K\)-action, which is defined over a number field by rigidity of endomorphisms, so
the eigenblocks below are \(\nabla\)-stable direct summands over \(L(\widetilde C)\); the
interpolation argument below is applied on \(\widetilde C\), and the sample points, their
heights and the discs lift to \(\widetilde C\) unchanged, since the points are
\(K\)-marked and heights pull back along a finite map.  We write \(C\) for \(\widetilde C\)
from now on.
For image curves with infinitely many algebraic sample points,
descent to a number field follows from their density. Indeed
each graded piece of the defining ideal is the kernel of
evaluation at these points and is defined over \(k\). Finitely
many generators then suffice for descent to a number field.
Compactness comes from the
anisotropy just established for the diagonal unitary group.

\emph{Monodromy.}
The arithmetic group is rationally Zariski dense in
\(\Res_{F_0/\Q}\SU(h_0)\). Its image in the unique noncompact
factor is a lattice and is Zariski dense there, by Borel density
\cite[Corollary~4.5.6]{Morris}. A Levi factor
of the Lie algebra of the real Zariski closure that surjects
onto \(\mathfrak{sl}_2(\mathbb R)\) contains that real simple
summand: a nonzero homomorphism from it into a compact simple
summand would give an invariant positive definite form, which
it does not have. Conjugacy under the embeddings of \(F_0\)
then supplies every geometric simple factor. On the chosen
rank-two de Rham blocks the representations are standard or
dual. Pullback from the normalized image to the arithmetic
quotient already has this monodromy. On the image the
determinants have finite monodromy: the integral unitary
determinants are norm-one units of a CM field, hence roots of
unity, and a sufficiently deep fixed level kills them.
The complex algebraic monodromy on the selected blocks is
therefore \(\SL_2^{d_0}\). Trivial determinant local systems
give horizontal determinant frames by algebraic de Rham
comparison on the projective curve. These frames descend after
a fixed field enlargement, since the horizontal subspace of
global sections is a kernel of a linear map over the field of
definition. We choose algebraic local frames with those
determinants.

\begin{ingredient}[Sample count]\label{lem:28.2}
On finitely many fixed unitary curves the construction yields
\(\gg X^2/\log X\) distinct marked points of field degree \(O(X)\)
over a fixed number field.
\end{ingredient}
\begin{proof}
\emph{The characteristic-zero centralizer.} The characteristic-zero
\(K\)-linear endomorphism algebra of \(A_0\) is \(K\times K\):
each summand is a rank-one \(K\)-module, and an isomorphism
between the two modules cannot preserve the different Hodge
types.

\emph{The modifications.} Take a rational prime \(\ell\) splitting completely in
\(K\), away from \(p\), the level and the finitely many denominators
and bad lattice primes. At one prime \(\lambda\) of \(K_0\)
above \(\ell\), with \(\OO_{K_0,\lambda}^2=\Z_\ell^2\), choose any line of \(\F_\ell^2\) with both
coordinates nonzero; there are \(\ell-1\) of them. Replace the local lattice by its inverse
image \(M\subset\Z_\ell^2\). At the conjugate prime \(\bar\lambda\) take the
dual superlattice of \(M\) for the pairing given by \(h_0\), and leave every other local
lattice unchanged. Extend scalars to \(\OO_K\), \(\Lambda=\OO_K\otimes_{\OO_{K_0}}\Lambda_0\),
which ties the modifications at all primes of \(K\) above
\(\lambda\). The two modified sides are dual because the
fixed coefficients of the polarization are units at \(\ell\).
The new lattice has the same covolume and polarization type.
It gives a polarized marked CM variety \(B_i\), with a polarized
quasi-isogeny \(f_i:A_0\to B_i\) given by the identity on
rational lattices. Its multiple \(\ell f_i\) has kernel in
\(A_0[\ell^2]\) and degree \(\ell^{4[K^+:\Q]}\), since the
rational lattice rank is \(4[K^+:\Q]\) and the covolumes agree.
Transfer the marking by \(f_i\), which is invertible at the
level primes.

\emph{Field degrees.} Choose a fixed number field \(L\) defining the initial data,
containing the Galois closure of \(K\). The Galois group of \(L\) commutes with the
\(K\)-action, so on the split Tate modules at \(\lambda\), which have one \(\Z_\ell\)-coordinate
for \(U\) and one for \(V\), it acts diagonally by two characters, and it moves the slope of a
line with both coordinates nonzero by their ratio.  If \(H=1\) this already shows that the
\(\ell-1\) lines form a union of Galois orbits.  For \(H\ne1\) the slopes at all the primes of
\(K\) above \(\lambda\) must move together. At
embeddings \(e,e'\) above the same embedding of \(K_0\), so \(e'=eh\) with \(h\in H\), the
type differences \(w_{V,e}-w_{U,e}\) and \(w_{V,e'}-w_{U,e'}\)
are equal, since \(H\cup cH\) is right \(H\)-stable. Thus the
tensor line
\[
 H^1(V)_e\otimes H^1(U)_e^\vee
 \otimes H^1(V)_{e'}^\vee\otimes H^1(U)_{e'}
\]
has all conjugates of type \((0,0)\), and lies in the span of rational Hodge tensors of
type \((0,0)\) by the descent argument of Step~1 of the proof of
Lemma~\ref{lem:28.1}.  By Deligne's theorem and the finiteness of the Galois image on
absolute Hodge classes \cite[Main Theorem~2.11, Proposition~2.9(b) and
Remark~2.10(a)]{DelRev}, after a single finite extension of \(L\), independent of \(\ell\), the
\(\ell\)-adic realizations of these finitely many tensors are fixed by Galois for every
\(\ell\). On the split coordinates this says that the
ratio of the two Galois characters at \(e\) equals the ratio at \(e'\). Hence all tied slopes
transform by a single scalar. On the dual side the Weil pairing
transforms by the cyclotomic character, a unit scalar leaving
the dual lattice unchanged. There are only \(\ell-1\) possible
generic slopes. The field of the kernel, quotient, isogeny and
marking can therefore be taken of degree at most \(\ell-1\)
over \(L\).

\emph{Multiplicity.} Two isomorphic marked targets have lattices related by an
element \((a_1,a_2)\in K^\times\times K^\times\) with
\(a_i\bar a_i=1\), by the characteristic-zero endomorphism
calculation. At a modified sublattice prime the index
\([\mathrm{pr}_1(\Lambda):\Lambda\cap(K\oplus0)]\) of the
first-axis intersection in the first projection is \(\ell\), since both projections of
\(M\) are full and its intersection with the first axis is \(\ell\Z_\ell\).
This index is invariant under diagonal multiplication, and
is one away from the modified primes. Thus the rational
prime is determined. For a fixed prime the projections of
all the lattices onto either coordinate are identical: full
at the sublattice prime and scaled by \(\ell^{-1}\) on the
dual side, since the dual generic direction also has both coordinates nonzero. Therefore
each \(a_i\) is a unit at every finite prime, and a norm-one unit of a CM field is a root of
unity. There are at most \(|\mu(K)|^2\) such pairs, giving a uniform
bound on multiplicity for the \(K\)-marked points. Passing to the
Siegel image multiplies this bound by at most the degree of the
finite map from the normalized PEL curve to its normalized Siegel
image. These degrees are bounded on the finite family of curves below.

\emph{Finitely many curves.} All the lattices over \(K_0\) are in the same genus: at the
split place the pair \((M,M^\vee)\) is obtained from the
original pair by the split unitary group, acting by a matrix
on one side and its inverse adjoint on the other. Finiteness
also follows directly from the bounded covolumes and bounded
denominators of the Hermitian Gram entries. For a nonzero
lattice vector, anisotropy makes the value of its Hermitian
square nonzero. Its field norm is bounded away from zero by
the fixed denominator, giving a uniform positive lower
bound for the Euclidean length of that vector in the
archimedean product. A lattice of rank \(n\) and fixed covolume all of whose nonzero vectors
have length at least a fixed \(\mu_0>0\) has successive minima at most
\(\mathrm{covol}\cdot\mu_0^{1-n}\) up to a constant, by Minkowski's second theorem
\cite[Theorem~1.3, p.~2, with the proof in its last section]{Hen02}; so it contains
\(n\) independent vectors of bounded length.  They span a sublattice \(\Lambda'\) of index at most
the product of their lengths divided by the covolume, a bounded integer \(i\), so
\(\Lambda'\subset\Lambda\subset i^{-1}\Lambda'\), and by the Hermite normal form \(\Lambda\) has a
basis whose coordinates in the basis \(i^{-1}\)(the chosen vectors) are integers bounded by
\(i\); this is an integral basis of bounded length.
Their Gram matrices have
bounded entries at every embedding and fixed denominators,
so there are finitely many. An equal Gram matrix gives a
\(K_0\)-linear isometry: the rational-linear identification
of the two bases preserves all pairings and hence commutes
with each scalar in \(K_0\) by nondegeneracy. Under these isometries the varying Hodge
lines above the distinguished place remain tied, since the isometries have entries in
\(K_0\). The finitely
many level markings on these finitely many lattices produce
only finitely many compact curves of the preceding kind.
Discard finitely many singular points and curves meeting the
sample only finitely often.

\emph{The count.} By the Chebotarev density theorem in the form
\cite[Theorem~1.3, (1.6)--(1.7)]{LO77} (see \cite[\S6.1, \textup{(I7)}]{Bak26c}), there are
\(\gg X/\log X\) rational primes in \([X/2,X]\) splitting completely in \(K\). For each of them
the preceding orbit and multiplicity bounds give \(\gg\ell\) distinct choices of
\(B_i\). Thus there are \(\gg X^2/\log X\) distinct points
among the fixed curves with \([L_i:L]\ll X\).
\end{proof}

\begin{ingredient}[Sample height]\label{lem:28.3}
The sample points have height \(h_C(P_i)=O(\log X)\) for a fixed
ample height on each curve.
\end{ingredient}
\begin{proof}
Forget the \(K\)-action and keep the polarization type and the level: each curve maps
finitely and nonconstantly to the fine moduli space of polarized abelian varieties of
dimension \(\dim A_0\), of this type, with this level.  On that space a fixed projective
coordinate height is \(O(1+\max(0,h_F(B)))\), where \(h_F\) is the stable Faltings height
\cite[\S6.1, \textup{(I3)}, with its proof]{Bak26c}.  For an isogeny of degree \(\delta\) the
stable Faltings heights differ by at most \(\tfrac12\log\delta\)
\cite[\S6.1, \textup{(I3)}]{Bak26c}, \cite[\S4, Lemma~5]{Fal83}.  Since
\(\ell f_i\colon A_0\to B_i\) has degree \(\ell^{4[K^+:\Q]}\) and \(\ell\le X\),
\[
 h_F(B_i)\le h_F(A_0)+2[K^+:\Q]\log\ell=O(\log X).
\]
The pullback of an ample line bundle under the finite nonconstant map from \(C\) to its
image is ample, so by the functoriality of Weil heights a fixed ample height on \(C\) is
bounded by a constant multiple of the pulled-back coordinate height plus a constant
\cite[\S6.1, \textup{(I3)}, last paragraphs]{Bak26c}.  Hence \(h_C(P_i)=O(\log X)\).
\end{proof}

For the modular curve, Herrero, Menares and Rivera-Letelier establish
equidistribution results for Hecke orbits and CM points on the
supersingular locus \cite{HMRL20,HMRL21}.

\begin{ingredient}[de Rham cohomology of an abelian scheme]\label{lem:28.4}
Let \(U\) be a reduced noetherian scheme and \(f\colon\mathcal X\to U\) an
abelian scheme of relative dimension \(N\). Then for all \(a,b,n\ge0\) the
sheaves \(R^bf_*\Omega^a_{\mathcal X/U}\) and \(H^n_{\dR}(\mathcal X/U)\) are
locally free, of ranks \(\binom Na\binom Nb\) and \(\binom{2N}n\), the
Hodge--de~Rham spectral sequence of \(f\) degenerates at \(E_1\), and the
formation of all these sheaves commutes with every base change \(U'\to U\).
\end{ingredient}

\begin{proof}
Let \(\omega=e^*\Omega^1_{\mathcal X/U}\), locally free of rank \(N\). Then
\(\Omega^1_{\mathcal X/U}\simeq f^*\omega\) \cite[Prop.~1.3.11]{Bha17}, so
\(\Omega^a_{\mathcal X/U}\simeq f^*\bigwedge^a\omega\) and
\(R^bf_*\Omega^a_{\mathcal X/U}\simeq\bigwedge^a\omega\otimes R^bf_*\OO_{\mathcal X}\)
\cite[Prop.~2.1.6]{Bha17}. For \(s\in U\), flat base change to an algebraic
closure of \(\kappa(s)\) \cite[Tag~02KH]{Stacks} and \cite[Cor.~5.2.6]{Bha17}
give \(\dim H^b(\mathcal X_s,\OO)=\binom Nb\) for every \(s\). Since \(U\) is
reduced, \(R^bf_*\OO_{\mathcal X}\) is locally free and its formation commutes
with passage to the fibres.  Indeed, locally on \(U=\Spec A\) the cohomology of
\(\OO_{\mathcal X}\) is computed, universally in \(A\)-algebras \(B\), by a bounded complex
\(K^{i_0}\to K^{i_0+1}\to\cdots\to K^{i_1}\) of finite projective \(A\)-modules, free after shrinking
\(\Spec A\) \cite[Lemma~30.22.1 and Remark~30.22.2, Tags~07VK and~07VL]{Stacks}.  Write \(r_j(s)\)
for the rank of \(d^j\otimes\kappa(s)\), with \(r_{i_0-1}=0\); then
\(\dim H^i(\mathcal X_s,\OO)=\operatorname{rk}K^i-r_i(s)-r_{i-1}(s)\) for \(i_0\le i\le i_1\), and
since these dimensions are constant in \(s\) (they vanish outside \(0\le i\le N\)), induction on
\(i\) from \(i_0\) shows that every \(r_j\) is locally constant.  Over the reduced ring \(A\), a map \(d\colon A^a\to A^{b'}\) of constant
fibre rank \(r\) has finite locally free cokernel of rank \(b'-r\): its Fitting ideal
\(\mathrm{Fitt}_{b'-r}\), generated by the \(r\times r\) minors, lies in no prime, so it is the
unit ideal, and \(\mathrm{Fitt}_{b'-r-1}\), generated by the \((r+1)\times(r+1)\) minors, lies in
every prime, so it is nilpotent, hence zero \cite[Tag~07ZD]{Stacks}.  Hence the images,
kernels and cohomology modules of \(K^\bullet\) are finite projective, and their formation
commutes with \(\otimes\kappa(s)\) (see also \cite[Cor.~2.2.6(4)]{Bha17} for the statement).
Hence the terms
\(E_1^{a,b}=R^bf_*\Omega^a_{\mathcal X/U}\) of the Hodge--de~Rham spectral
sequence are locally free of rank \(\binom Na\binom Nb\), with fibres the Hodge
groups of the fibres.

The differentials are \(\OO_U\)-linear, and restriction to the fibre \(\mathcal X_s\) is a
morphism of filtered complexes, hence a morphism of spectral sequences, which by the first
paragraph is an isomorphism on \(E_1\otimes\kappa(s)\). Suppose \(d_1,\dots,d_{r-1}\) vanish.
Then \(E_r=E_1\) is locally free and \(d_r\otimes\kappa(s)\) is the differential \(d_r\) of
\(\mathcal X_s/\kappa(s)\), which vanishes by \cite[Prop.~5.1]{Oda69}. A map of
finite locally free modules on a reduced scheme that vanishes in every fibre
is zero, so \(d_r=0\). Thus \(E_1=E_\infty\), and \(H^n_{\dR}(\mathcal X/U)\)
has a finite filtration whose graded pieces are locally free. It is therefore
locally free of rank \(\sum_a\binom Na\binom N{n-a}=\binom{2N}n\). Finally,
every Hodge and de~Rham sheaf of \(f\) is now locally free, so their formation
commutes with every base change \cite[Cor.~(8.3)]{Kat70}.
\end{proof}

\begin{ingredient}[Polarizations over a discrete valuation ring]\label{lem:28.5}
Let \(\OO\) be a discrete valuation ring with fraction field \(F_1\) and
residue field \(\kappa_1\), let \(\mathcal G\) be an abelian scheme over
\(\OO\), and let \(\lambda_{F_1}\) be a polarization of \(\mathcal G_{F_1}\).
Then \(\lambda_{F_1}\) extends uniquely to a homomorphism
\(\lambda\colon\mathcal G\to\mathcal G^\vee\), and \(\lambda\) is a
polarization of \(\mathcal G\) over \(\OO\). If \(\lambda_{F_1}\) is
principal, so is \(\lambda\).
\end{ingredient}

\begin{ingredient}[Good models over a disc, at every polarization degree]\label{lem:28.6}
Let \(F\) be a finite extension of \(\Qp\), of any ramification index,
with ring of integers \(\OO_F\), uniformizer \(\varpi\) and residue field
\(k_F\). Put \(R=\OO_F\langle T\rangle\), so that \(R[1/p]=F\langle T\rangle\).
Let \(V\) be an affine \(F\)-scheme, let \(A\to V\) be an abelian scheme of
relative dimension \(g\) with a polarization \(\lambda\) of any degree, and
let \(m\ge3\) be an integer prime to \(p\) such that \(\mu_m\subset F\) and
\(A[m]\simeq(\Z/m\Z)^{2g}_V\). Let \(P_0\in V(F)\) be a point at which
\(A_{P_0}\) has good reduction, that is, \(A_{P_0}\) is the generic fibre of
an abelian scheme \(\mathcal A_0\) over \(\OO_F\). Let
\(\psi^\#\colon\Gamma(V,\OO_V)\to F\langle T\rangle\) be a homomorphism of
\(F\)-algebras whose composite with \(T\mapsto0\) is evaluation at \(P_0\).
For \(n\ge0\) let \(\psi_n^\#\) be \(\psi^\#\) followed by
\(T\mapsto\varpi^nT\), and write \(\psi_n^*A\), \(\psi_n^*\lambda\) for the
base change along \(\psi_n^\#\).

Then there is an \(n\ge0\) with the following property. There are an
abelian scheme \(\mathcal B\) of relative dimension \(g\) over
\(\operatorname{Spec}R\), an isomorphism
\(\beta\colon\mathcal B\otimes_RF\langle T\rangle\simeq\psi_n^*A\), a
polarization \(\lambda_{\mathcal B}\) of \(\mathcal B\) whose generic fibre
is \(\psi_n^*\lambda\) under \(\beta\), and an isomorphism of abelian schemes
over \(k_F[T]\)
\[
 c\colon \mathcal B\otimes_{\OO_F}k_F\ \xrightarrow{\ \sim\ }\
 Y_0\times_{k_F}\operatorname{Spec}k_F[T],\qquad Y_0=\mathcal A_0\otimes_{\OO_F}k_F .
\]
Moreover:
\begin{enumerate}
\item[(i)] for every finite extension \(F'/F\) and every \(t\in\OO_{F'}\),
the fibre \(\mathcal B_t\) is an abelian scheme over \(\OO_{F'}\) with generic
fibre \(A\) at the point \(\psi_n(t)\);
\item[(ii)] the level structure extends: there is a unique isomorphism
\((\Z/m\Z)^{2g}_R\simeq\mathcal B[m]\) whose generic fibre is the given one
under \(\beta\);
\item[(iii)] if \((\mathcal B',c')\) is a second abelian scheme over \(R\)
with an isomorphism \(c'\colon\mathcal B'\otimes k_F\simeq
Y'_0\times\operatorname{Spec}k_F[T]\), then every homomorphism
\(h_\eta\colon\mathcal B\otimes F\langle T\rangle\to
\mathcal B'\otimes F\langle T\rangle\) extends uniquely to a homomorphism
\(h\colon\mathcal B\to\mathcal B'\) over \(R\), and
\(c'\circ(h\otimes k_F)\circ c^{-1}=h_0\times\mathrm{id}\) for a homomorphism
\(h_0\colon Y_0\to Y'_0\) over \(k_F\). In particular every endomorphism of
\(\psi_n^*A\) extends uniquely over \(R\).
\end{enumerate}
No hypothesis is placed on \(p\) (\(p=2\) is included), on the ramification
of \(F\), or on the degree of \(\lambda\).
\end{ingredient}

\begin{proof}[Proof of Lemma~\ref{lem:28.5}]
The dual abelian scheme \(\mathcal G^\vee\) exists and represents the rigidified
\(\Pic^0\) functor \cite[Theorem~1.3.2.3, p.~26]{LanRev}; hence its formation
commutes with base change, and so does that of the Poincar\'e sheaf
\(\mathcal P_{\mathcal G}\) on \(\mathcal G\times_{\OO}\mathcal G^\vee\)
\cite[Definition~1.3.2.5, p.~26]{LanRev}. In particular
\(\mathcal G^\vee\otimes F_1=\mathcal G_{F_1}^\vee\) and
\(\mathcal G^\vee\otimes \kappa_1=\mathcal G_{\kappa_1}^\vee\).

\emph{Extension and symmetry.} The scheme \(\operatorname{Spec}\OO\) is noetherian
and normal, and \(\operatorname{Spec}F_1\) is a dense open subscheme. By
\cite[Proposition~3.3.1.5, p.~69]{LanRev}, every homomorphism between the
generic fibres of two abelian schemes over \(\OO\) extends uniquely to a
homomorphism over \(\OO\). (Lan attributes the statement, in a more general setting, to Raynaud,
\emph{Faisceaux amples sur les sch\'emas en groupes et les espaces homog\`enes}, Lecture Notes in
Math.~\textbf{119}, Springer, 1970, Chap.~IX, 1.4, and, for semi-abelian schemes, to Faltings and
Chai, \emph{Degeneration of Abelian Varieties}, Chap.~I, Proposition~2.7.) Let \(\lambda\) be the extension of \(\lambda_{F_1}\).
Its dual \(\lambda^\vee\), composed with the canonical isomorphism
\(\mathcal G\simeq\mathcal G^{\vee\vee}\) \cite[Lemma~1.3.2.8, p.~27]{LanRev},
extends \(\lambda_{F_1}^\vee=\lambda_{F_1}\); by uniqueness \(\lambda^\vee=\lambda\),
so \(\lambda\) is symmetric \cite[Definition~1.3.2.12, p.~27]{LanRev}. If
\(\lambda_{F_1}\) is an isomorphism, the extension of \(\lambda_{F_1}^{-1}\) is inverse
to \(\lambda\), again by uniqueness.

\emph{The special fibre is a symmetric isogeny.} The polarization \(\lambda_{F_1}\)
is an isogeny, say of degree \(d\). By \cite[Proposition~(5.12), p.~75]{EGM}
there is a homomorphism \(\nu_{F_1}\colon\mathcal G_{F_1}^\vee\to\mathcal G_{F_1}\) with
\(\nu_{F_1}\lambda_{F_1}=[d]\). Let \(\nu\) be its extension over \(\OO\). Then
\(\nu\lambda\) and \([d]\) agree over \(F_1\), hence are equal. So
\(\ker(\lambda_{\kappa_1})\subset\mathcal G_{\kappa_1}[d]\), which is finite because \([d]\) is an
isogeny \cite[Proposition~(5.9), p.~74]{EGM}. As
\(\dim\mathcal G_{\kappa_1}^\vee=\dim\mathcal G_{\kappa_1}\), the homomorphism \(\lambda_{\kappa_1}\) is an
isogeny \cite[Proposition~(5.2)(b), p.~72]{EGM}, and it is symmetric because
\(\lambda\) is.

\emph{The special fibre is effective.} Put
\(\mathcal M=(\mathrm{Id},\lambda)^*\mathcal P_{\mathcal G}\), an invertible sheaf
on \(\mathcal G\); its restrictions to the fibres are
\(\mathcal M_{F_1}=(\mathrm{Id},\lambda_{F_1})^*\mathcal P_{\mathcal G_{F_1}}\) and
\(\mathcal M_{\kappa_1}=(\mathrm{Id},\lambda_{\kappa_1})^*\mathcal P_{\mathcal G_{\kappa_1}}\). Since
\(\lambda_{F_1}\) is a polarization, \(\mathcal M_{F_1}\) is ample and effective
\cite[Corollary~(11.5), (a1)\(\Leftrightarrow\)(a2)\(\Leftrightarrow\)(b1), and
Definition~(11.6), p.~160]{EGM}; so \(H^0(\mathcal G_{F_1},\mathcal M_{F_1})\ne0\). The
module \(H^0(\mathcal G,\mathcal M)\) is finite over \(\OO\)
\cite[Tag~02O5]{Stacks}, and \(H^0(\mathcal G,\mathcal M)\otimes_{\OO}F_1=
H^0(\mathcal G_{F_1},\mathcal M_{F_1})\) by flat base change \cite[Tag~02KH]{Stacks}.
A uniformizer \(\pi\) of \(\OO\) is a nonzerodivisor on the locally free sheaf
\(\mathcal M\), because \(\mathcal G\) is flat over \(\OO\). Hence
\(H^0(\mathcal G,\mathcal M)\) is torsion free, so free of rank
\(\dim_{F_1}H^0(\mathcal G_{F_1},\mathcal M_{F_1})\ge1\), and the exact sequence
\(0\to\mathcal M\xrightarrow{\pi}\mathcal M\to\mathcal M\otimes_{\OO}\kappa_1\to0\)
gives an injection
\(H^0(\mathcal G,\mathcal M)/\pi H^0(\mathcal G,\mathcal M)\hookrightarrow
H^0(\mathcal G_{\kappa_1},\mathcal M_{\kappa_1})\). The left side is nonzero, so
\(\mathcal M_{\kappa_1}\) is effective.

\emph{Conclusion.} By \cite[Corollary~(11.5), (a2)\(\Rightarrow\)(a1), p.~160]{EGM},
applied to the symmetric isogeny \(\lambda_{\kappa_1}\) of the abelian variety
\(\mathcal G_{\kappa_1}\) over \(\kappa_1\), the sheaf \(\mathcal M_{\kappa_1}\) is ample. Since
\(\mathcal G\) is proper over the noetherian scheme \(\operatorname{Spec}\OO\),
the closed point has an open neighbourhood over which \(\mathcal M\) is
relatively ample \cite[Tag~0D2N]{Stacks}; that neighbourhood is all of
\(\operatorname{Spec}\OO\). So \(\mathcal M\) is relatively ample over \(\OO\),
and the symmetric homomorphism \(\lambda\) is a polarization
\cite[Proposition~1.3.2.15(3) and Definition~1.3.2.16, p.~27]{LanRev}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:28.6}]
The method is that of the proof of Lemma~\ref{lem:28.8} below: by Zarhin's
trick the family is replaced by a principally polarized one, whose moduli
scheme is smooth over \(\Z_{(p)}\) whatever the degree of \(\lambda\); the
model is pulled back from that scheme, and the family is then cut out of it
by an idempotent. No moduli scheme of abelian schemes with a polarization of
degree divisible by \(p\) is used.
If \(g=0\), take \(\mathcal B=\operatorname{Spec}R\) and \(n=0\); assume
\(g\ge1\) from now on.

\emph{Step 0: three elementary facts.}

(R) \emph{The ring \(R\).} It is the \(\varpi\)-adic completion of
\(\OO_F[T]\), hence noetherian \cite[Tag~05GH]{Stacks}, and it is a subring
of \(\OO_F[[T]]\), hence a domain. Every element of \(1+\varpi R\) is a unit
\cite[Tag~05GI]{Stacks}, so \(\varpi\) lies in every maximal ideal
\(\mathfrak m\) of \(R\) (if \(\varpi\notin\mathfrak m\), then
\(1=\varpi y+z\) with \(z\in\mathfrak m\), and \(z=1-\varpi y\) would be a
unit). For such \(\mathfrak m\) the ring \(R_{\mathfrak m}/\varpi R_{\mathfrak m}\)
is a localization of \(k_F[T]\) at a maximal ideal, a regular local ring of
dimension one, and \(\varpi\) is a nonzerodivisor; so \(R_{\mathfrak m}\) is
regular local of dimension two \cite[Tag~00NU]{Stacks}. Hence \(R\) is a
regular ring \cite[Tag~00OE]{Stacks}, and so normal \cite[Tag~0567]{Stacks}.
The open subscheme \(\operatorname{Spec}F\langle T\rangle=D(\varpi)\) of the
integral scheme \(\operatorname{Spec}R\) is nonempty, hence dense. The schemes
\(\operatorname{Spec}F\langle T\rangle\), \(\operatorname{Spec}R\) and
\(\operatorname{Spec}k_F[T]\) are connected, being spectra of domains.

(E) \emph{Finite \'etale schemes over a normal base.} Let \(D\) be a
noetherian normal domain, \(D'\ne0\) a localization of \(D\), and \(X,Y\)
finite \'etale \(D\)-schemes. Then
\(\Hom_D(X,Y)\to\Hom_{D'}(X_{D'},Y_{D'})\) is bijective. Indeed write
\(X=\operatorname{Spec}B\), \(Y=\operatorname{Spec}C\). The ring \(B\) is
\'etale, hence smooth, over the normal ring \(D\), so it is normal
\cite[Tag~033C]{Stacks}; being noetherian and reduced with finitely many
minimal primes, it is integrally closed in its total ring of fractions
\cite[Tag~030C]{Stacks}. As \(B\) is flat over the domain \(D\), the map
\(B\to B\otimes_DD'\) is injective and \(B\otimes_DD'\) lies in that total ring
of fractions. A \(D'\)-algebra map \(u\colon C\otimes_DD'\to B\otimes_DD'\)
sends \(C\), which is integral over \(D\), to elements integral over \(D\),
hence into \(B\). So \(u\) comes from a unique \(D\)-algebra map \(C\to B\).
Identities between such maps (group laws, compositions, inverses) may be
checked after the injective map \(B\to B\otimes_DD'\). In particular
homomorphisms and isomorphisms of finite \'etale group schemes extend
uniquely. This applies to \(D=\OO_F\), \(D'=F\), and to \(D=R\),
\(D'=F\langle T\rangle\), by (R).

(C) \emph{Rigidity over the line.} Let \(Y,Y'\) be abelian varieties over
\(k_F\) and \(h\colon Y\times\A^1\to Y'\times\A^1\) a homomorphism of abelian
schemes over \(\A^1=\operatorname{Spec}k_F[T]\). Let \(h_0\colon Y\to Y'\) be
its fibre at \(T=0\). Then \(h=h_0\times\mathrm{id}\). Indeed \(\A^1\) is
connected and \(h\), \(h_0\times\mathrm{id}\) agree on the fibre at \(0\), so
\(h=\sigma+(h_0\times\mathrm{id})\) for a section \(\sigma\) of
\(Y'\times\A^1\) \cite[Corollary~1.3.1.5, p.~25]{LanRev}; evaluating at the
zero section gives \(\sigma=0\).

\emph{Step 1: Zarhin's trick and a level structure on the disc.}
Write \(A_\eta=\psi^*A\) and \(\lambda_\eta=\psi^*\lambda\) over
\(F\langle T\rangle\). Since \(\operatorname{Spec}F\langle T\rangle\) is
connected, the degree of \(\lambda_\eta\) is constant
\cite[Corollary~1.3.1.12, p.~26]{LanRev}, and it is a square, say \(d^2\),
because the degree of a polarization of an abelian variety is a square
\cite[after Definition~(11.6), p.~160]{EGM}. By \cite[Chap.~IX, Lemme~1.1,
p.~205]{MB85} the abelian scheme
\(Z_\eta=(A_\eta\times A_\eta^\vee)^4\) carries a principal polarization
\(\mu\), associated canonically with \(\lambda_\eta\) and compatibly with every
base change. Let \(i\colon A_\eta\to Z_\eta\) be the inclusion of the first
factor and \(\mathrm{pr}\colon Z_\eta\to A_\eta\) the first projection, so that
\(\mathrm{pr}\circ i=1\). Put \(N=8g\).

The group scheme \(A_\eta[m]\) is constant by hypothesis, and so is
\(A_\eta^\vee[m]\simeq\Hom(A_\eta[m],\mu_m)\)
\cite[\S5.2.4, pp.~133--134]{LanRev}, since \(\mu_m\subset F\). Hence
\(Z_\eta[m]\simeq(\Z/m\Z)^{2N}\) is constant. Fix a primitive \(m\)-th root of
unity, that is, an isomorphism
\(\nu\colon(\Z/m\Z)(1)\simeq\mu_m\). The \(\mu\)-Weil pairing
\(e^{\mu}\colon Z_\eta[m]\times Z_\eta[m]\to\mu_m\)
\cite[\S5.2.4, pp.~134--135]{LanRev} is alternating
\cite[Corollary~5.2.4.10, p.~135]{LanRev} and perfect, \(\mu\) being an
isomorphism and the canonical pairing of \(Z_\eta[m]\) with
\(Z_\eta^\vee[m]\) being perfect \cite[\S5.2.4, pp.~133--134]{LanRev}. As a morphism
between constant finite \'etale schemes over a connected base, it is
constant. A perfect alternating form on \((\Z/m\Z)^{2N}\) has a symplectic
basis; this gives a symplectic isomorphism
\((\alpha,\nu)\colon(\Z^{2N}/m\Z^{2N})_{F\langle T\rangle}\simeq Z_\eta[m]\) for
the standard pairing \(\langle\,,\rangle_{\rm std}\)
\cite[Definition~1.3.6.1, p.~30]{LanRev}. It is symplectic-liftable, hence a
principal level-\(m\) structure \cite[Definition~1.3.6.2, p.~31]{LanRev}: the
base is noetherian and connected, so this may be tested at one geometric point
\(\bar s\) \cite[Lemma~1.3.6.6 and Corollary~1.3.6.7, pp.~31--32]{LanRev}. There
the prime-to-\(p\) Tate module of \(Z_{\bar s}\) is free of rank \(2N\) over
\(\hat\Z^{(p)}=\prod_{\ell\ne p}\Z_\ell\) \cite[Chap.~I, Proposition~10.5,
p.~45]{Mil08}, with the perfect alternating pairing given by the
\(e^{\mu}\) on the \(Z_{\bar s}[\ell^r]\);
choose \(\hat\nu\colon\hat\Z^{(p)}(1)\simeq T^{(p)}\Gm\) reducing to \(\nu\)
(possible because \((\hat\Z^{(p)})^\times\to(\Z/m\Z)^\times\) is onto). A
symplectic basis of the Tate module exists; its reduction modulo \(m\) differs
from \(\alpha_{\bar s}\) by an element of \(\mathrm{Sp}_{2N}(\Z/m\Z)\), which
lifts to \(\mathrm{Sp}_{2N}(\hat\Z^{(p)})\) because \(\mathrm{Sp}_{2N}\) is smooth
over \(\Z\) and each \((\Z_\ell,\ell\Z_\ell)\) is henselian
\cite[Tags~0ALJ and~0H74]{Stacks}. The pullback of \((\alpha,\nu)\) along any
\(F\langle T\rangle\to F\langle T\rangle\), \(T\mapsto\varpi^aT\), is again a
level structure, since liftability is tested at geometric points.

\emph{Step 2: the Siegel moduli scheme and an integral point.}
Let \(\mathsf M\) be the moduli scheme \(\mathsf M_m\) of
\cite[Definition~1.4.1.2, p.~34]{LanRev} for the Siegel datum
\((\Z,\mathrm{id},\Z^{2N},\langle\,,\rangle_{\rm std})\). Here
\(\operatorname{Disc}=[L^\#:L]=I_{\rm bad}=1\), so \(p\) is a good prime
because \(p\nmid m\), also for \(p=2\) \cite[Definition~1.4.1.1, p.~34]{LanRev}.
By \cite[Corollary~1.4.1.12, Remarks~1.4.1.9 and~1.4.1.13, p.~35,
Corollary~7.2.3.10, p.~197]{LanRev}, \(\mathsf M\) is a separated, smooth,
quasi-projective scheme over \(\Z_{(p)}\), and a fine moduli scheme. Its objects
over a \(\Z_{(p)}\)-scheme \(S\) are triples consisting of an abelian scheme of
relative dimension \(N\), a principal polarization (the liftability condition
forces the kernel of the polarization to be \((L^\#/L)_S=0\)
\cite[Remark~1.3.6.3, p.~31]{LanRev}) and a principal level-\(m\) structure; the
Lie algebra condition \cite[Definition~1.3.4.1, p.~29]{LanRev} only fixes the
rank of the Lie algebra when \(\OO=\Z\), and is automatic. Let
\((\mathcal X,\mu_{\mathcal X},\alpha_{\mathcal X})\) be the universal object and
\(\mathsf M_{\OO_F}=\mathsf M\otimes_{\Z_{(p)}}\OO_F\).

The fibre of \((Z_\eta,\mu,\alpha)\) at \(T=0\) is
\((Z_{P_0},\mu_{P_0},\alpha_{P_0})\), with
\(Z_{P_0}=(A_{P_0}\times A_{P_0}^\vee)^4\). It extends over \(\OO_F\). Put
\(\mathcal Z_0=(\mathcal A_0\times\mathcal A_0^\vee)^4\), an abelian scheme over
\(\OO_F\) with generic fibre \(Z_{P_0}\). By Lemma~\ref{lem:28.5}, applied to
\(\mu_{P_0}\), there is a principal polarization \(\mu_0\) of \(\mathcal Z_0\)
extending \(\mu_{P_0}\). The group \(\mathcal Z_0[m]\) is finite \'etale over
\(\OO_F\): it is the kernel of the isogeny \([m]\), so finite and flat
\cite[Corollary~1.3.1.12, p.~26]{LanRev}, and its fibres are \'etale because
\(m\) is prime to every residue characteristic
\cite[Proposition~(5.9), p.~74]{EGM}, \cite[Tag~02GM]{Stacks}. So is
\(\mu_{m,\OO_F}\simeq(\Z/m\Z)_{\OO_F}\). By (E), \((\alpha_{P_0},\nu)\) extends
uniquely to an isomorphism \((\alpha_0,\nu)\), and the symplectic identity,
which holds over \(F\), holds over \(\OO_F\). This is a level structure: it is
liftable at the geometric point over \(\operatorname{Spec}F\), where it is the
pullback of \(\alpha\), and \(\operatorname{Spec}\OO_F\) is connected
\cite[Lemma~1.3.6.6 and Corollary~1.3.6.7, pp.~31--32]{LanRev}. By fineness the
triple \((\mathcal Z_0,\mu_0,\alpha_0)\) is classified by a section
\(y\colon\operatorname{Spec}\OO_F\to\mathsf M_{\OO_F}\). Its generic fibre
\(y_F\) classifies \((Z_{P_0},\mu_{P_0},\alpha_{P_0})\), and its closed point
\(y_s\colon\operatorname{Spec}k_F\to\mathsf M_{\OO_F}\) classifies the reduction
\(Z_0=\mathcal Z_0\otimes k_F\).

\emph{Step 3: the moduli map of the disc has integral coordinates after
shrinking.} For \(a\ge0\) let \(s_a\colon F\langle T\rangle\to F\langle T\rangle\)
be the \(F\)-algebra map \(T\mapsto\varpi^aT\); it commutes with evaluation at
\(T=0\), and \(s_b\circ s_a=s_{a+b}\). The triple \((Z_\eta,\mu,\alpha)\) is
classified by a morphism
\(\varphi_\eta\colon\operatorname{Spec}F\langle T\rangle\to\mathsf M_{\OO_F}\),
and by compatibility of the construction with base change, the triple
obtained from \(\psi_a^*A\) in Step~1 is classified by
\(\varphi_\eta\circ\operatorname{Spec}(s_a)\). The composite of
\(\varphi_\eta\) with \(T\mapsto0\) classifies the fibre at \(T=0\), so it is
\(y_F\).

Let \(U\subset\mathsf M_{\OO_F}\) be an affine open subscheme containing the
point \(y_s\). The preimage \(y^{-1}(U)\) is an open subset of
\(\operatorname{Spec}\OO_F\) containing the closed point, hence everything:
\(y\) factors through \(U\). The \(\OO_F\)-algebra
\(A_U=\Gamma(U,\OO)\) is finitely generated, \(\mathsf M\) being of finite type.
Choose generators \(x_1,\ldots,x_r\); replacing \(x_j\) by
\(x_j-y^\#(x_j)\) we may assume \(y^\#(x_j)=0\) for all \(j\).

First, \(\varphi_\eta\) factors through \(U\) after shrinking. The open set
\(\varphi_\eta^{-1}(U)\) contains the closed point \((T)\) of
\(\operatorname{Spec}F\langle T\rangle\), whose image is the image of \(y_F\).
Its complement is \(V(J)\) for an ideal \(J\not\subset(T)\); choose \(f\in J\)
with \(f(0)\ne0\). For \(a\) large, \(s_a(f)=f(0)(1+h)\) with \(h\) of Gauss norm
\(<1\), that is \(h\in\varpi R\), so \(s_a(f)\) is a unit (Step~0 (R)). Then
\(\operatorname{Spec}(s_a)^{-1}V(J)\subset V(s_a(f))=\emptyset\), and
\(\varphi'=\varphi_\eta\circ\operatorname{Spec}(s_a)\) factors through
\(U\otimes_{\OO_F}F\). Let
\(\varphi'^\#\colon A_U\to A_U\otimes_{\OO_F}F\to F\langle T\rangle\) be the
corresponding ring map and put \(g_j=\varphi'^\#(x_j)\). Then
\(g_j(0)=y_F^\#(x_j)=y^\#(x_j)=0\).

Second, the coordinates become integral and divisible by \(\varpi\). Write
\(g_j=\sum_{i\ge1}a_{ij}T^i\) with \(|a_{ij}|\to0\). Then
\(s_b(g_j)=\sum_{i\ge1}a_{ij}\varpi^{bi}T^i\) has Gauss norm at most
\(|\varpi|^b\max_i|a_{ij}|\), which is \(\le|\varpi|\) for all \(j\) once \(b\) is
large. For such \(b\), every \(s_b(g_j)\) lies in \(\varpi R\). Put \(n=a+b\).
Since \(A_U\) is generated over \(\OO_F\) by the \(x_j\), the image of
\(s_b\circ\varphi'^\#\) is contained in \(\OO_F[s_b(g_1),\ldots,s_b(g_r)]\subset R\),
and we obtain an \(\OO_F\)-algebra map
\[
 \Phi^\#\colon A_U\longrightarrow R,\qquad \Phi^\#(x_j)\in\varpi R,
\]
whose composite with \(R\subset F\langle T\rangle\) is \(s_b\circ\varphi'^\#\).
Let \(\Phi\colon\operatorname{Spec}R\to U\subset\mathsf M_{\OO_F}\) be the
corresponding morphism. Its restriction to \(\operatorname{Spec}F\langle T\rangle\)
is \(\varphi_\eta\circ\operatorname{Spec}(s_n)\), which classifies the triple
obtained from \(\psi_n^*A\). Its reduction
\(\Phi\otimes k_F\colon A_U/\varpi A_U\to k_F[T]\) kills every \(x_j\), so it
factors through \(A_U/(\varpi,x_1,\ldots,x_r)=k_F\): it is the constant map
\(\operatorname{Spec}k_F[T]\to\operatorname{Spec}k_F\xrightarrow{y_s}U\).

\emph{Step 4: a principally polarized model with constant reduction.}
Let \((\mathcal Z,\mu_{\mathcal Z},\alpha_{\mathcal Z})=\Phi^*(\mathcal X,
\mu_{\mathcal X},\alpha_{\mathcal X})\). By fineness and Step~3 there is an
isomorphism \(\beta_Z\colon\mathcal Z\otimes_RF\langle T\rangle\simeq Z_n\),
where \(Z_n=(\psi_n^*A\times(\psi_n^*A)^\vee)^4\) is the abelian scheme of Step~1
for \(\psi_n\). Since \(\Phi\otimes k_F\) is constant with value \(y_s\),
\[
 c_{\mathcal Z}\colon \mathcal Z\otimes_{\OO_F}k_F
 =(\Phi\otimes k_F)^*\mathcal X\ \simeq\ Z_0\times_{k_F}\A^1,
 \qquad Z_0=y_s^*\mathcal X\simeq\mathcal Z_0\otimes_{\OO_F}k_F .
\]

\emph{Step 5: cutting out the family.} Transport \(e_\eta=i\circ\mathrm{pr}\)
(Step~1, for \(\psi_n\)) by \(\beta_Z\) to an endomorphism of
\(\mathcal Z\otimes F\langle T\rangle\). By Step~0 (R) and
\cite[Proposition~3.3.1.5, p.~69]{LanRev} it extends uniquely to an
endomorphism \(e\) of \(\mathcal Z\) over \(R\), and \(e\circ e=e\) by uniqueness.
Let \(\mathcal B=\ker(1-e)\), a closed subgroup scheme of \(\mathcal Z\), and
\(\mathcal B'=\ker(e)\). The maps \(z\mapsto(ez,z-ez)\) and \((b,b')\mapsto b+b'\)
are inverse isomorphisms \(\mathcal Z\simeq\mathcal B\times_R\mathcal B'\) of
group schemes, because \((1-e)e=0=e(1-e)\). The scheme \(\mathcal B\) is proper
over \(R\), being closed in \(\mathcal Z\), and of finite presentation. It is
smooth: \(e\) factors through a retraction \(\rho\colon\mathcal Z\to\mathcal B\)
of the inclusion \(j\colon\mathcal B\to\mathcal Z\); given a first-order
thickening \(T_0\subset T\) of affine \(R\)-schemes and \(u\colon T_0\to\mathcal B\),
the map \(j\circ u\) lifts to \(T\to\mathcal Z\) since \(\mathcal Z\) is smooth, and
\(\rho\) of that lift lifts \(u\); so \(\mathcal B\) is formally smooth, hence
smooth \cite[Tag~02H6]{Stacks}. Its geometric fibres are connected, being
images of the connected geometric fibres of \(\mathcal Z\) under \(\rho\). So
\(\mathcal B\) is an abelian scheme \cite[Definition~1.3.1.1, p.~24]{LanRev}.
Its generic fibre is \(\ker(1-e_\eta)\), and \(i\) and \(\mathrm{pr}\) restrict
to inverse isomorphisms between \(\psi_n^*A\) and \(\ker(1-e_\eta)\), since
\((1-e_\eta)i=0\), \(\mathrm{pr}\,i=1\) and \(i\,\mathrm{pr}=e_\eta=1\) on
\(\ker(1-e_\eta)\). This gives \(\beta\colon\mathcal B\otimes F\langle T\rangle
\simeq\psi_n^*A\); in particular \(\mathcal B\) has relative dimension \(g\).

By (C), \(c_{\mathcal Z}\circ(e\otimes k_F)\circ c_{\mathcal Z}^{-1}
=\varepsilon_0\times\mathrm{id}\) for an endomorphism \(\varepsilon_0\) of
\(Z_0\), idempotent because \(e\) is. Hence \(c_{\mathcal Z}\) restricts to an
isomorphism
\(\mathcal B\otimes k_F=\ker(1-e\otimes k_F)\simeq\ker(1-\varepsilon_0)\times\A^1\).
The fibre of \(\mathcal B\) at the \(\OO_F\)-point \(T=0\) of \(R\) is an abelian
scheme \(\mathcal B_0\) over \(\OO_F\) with generic fibre \(A_{P_0}\), since
\(\psi_n(0)=P_0\). By \cite[Proposition~3.3.1.5]{LanRev} over
\(\operatorname{Spec}\OO_F\), the identity of \(A_{P_0}\) extends to an
isomorphism \(\mathcal B_0\simeq\mathcal A_0\), so
\(\ker(1-\varepsilon_0)\simeq\mathcal B_0\otimes k_F\simeq\mathcal A_0\otimes k_F
=Y_0\). Composing, we obtain
\(c\colon\mathcal B\otimes k_F\simeq Y_0\times\A^1\), an isomorphism of abelian
schemes over \(k_F[T]\).

\emph{Step 6: the polarization of the family extends.} The dual
\(\mathcal B^\vee\) is an abelian scheme over \(R\) whose formation commutes with
base change \cite[Theorem~1.3.2.3, p.~26]{LanRev}; in particular
\(\mathcal B^\vee\otimes k_F=(\mathcal B\otimes k_F)^\vee\), and the inverse of
the dual of \(c\) is an isomorphism
\(c^{\vee}\colon\mathcal B^\vee\otimes k_F\simeq Y_0^\vee\times\A^1\). Transport
\(\psi_n^*\lambda\) by \(\beta\) to a homomorphism
\(\mathcal B\otimes F\langle T\rangle\to\mathcal B^\vee\otimes F\langle T\rangle\),
and let \(\lambda_{\mathcal B}\colon\mathcal B\to\mathcal B^\vee\) be its unique
extension \cite[Proposition~3.3.1.5]{LanRev}. It is symmetric, by uniqueness, as
in the proof of Lemma~\ref{lem:28.5}. By
\cite[Proposition~1.3.2.15(1) and Definition~1.3.2.16, p.~27]{LanRev} it is a
polarization if, at every geometric point \(\bar s\) of
\(\operatorname{Spec}R\), the fibre \(\lambda_{\mathcal B,\bar s}\) is the
homomorphism \(\lambda(L)\) of an ample invertible sheaf \(L\). Over
\(\operatorname{Spec}F\langle T\rangle\) this holds because
\(\psi_n^*\lambda\) is a polarization. Over \(\operatorname{Spec}k_F[T]\), by (C),
\(c^{\vee}\circ(\lambda_{\mathcal B}\otimes k_F)\circ c^{-1}
=\lambda_0\times\mathrm{id}\), where \(\lambda_0\colon Y_0\to Y_0^\vee\) is the
fibre at \(T=0\). That fibre is the special fibre of the restriction of
\(\lambda_{\mathcal B}\) to \(\mathcal B_0\simeq\mathcal A_0\), which extends the
polarization \(\lambda_{P_0}\) and is therefore a polarization over \(\OO_F\)
(Lemma~\ref{lem:28.5}). So \(\lambda_0\) is a polarization of \(Y_0\), and
every \(\lambda_{\mathcal B,\bar s}\) with \(\bar s\) over \(k_F[T]\) is a base
change of \(\lambda_0\), hence of the form \(\lambda(L)\) with \(L\) ample. Thus
\(\lambda_{\mathcal B}\) is a polarization of \(\mathcal B\), and its generic fibre
is \(\psi_n^*\lambda\) under \(\beta\). This proves the main assertion.

\emph{Step 7: (i)--(iii).} For (i): \(\mathcal B_t\) is the base change of
\(\mathcal B\) along the \(\OO_F\)-algebra map \(R\to\OO_{F'}\),
\(T\mapsto t\), which is defined because \(t\) is integral; its generic fibre is
\(\mathcal B\otimes_{F\langle T\rangle,T\mapsto t}F'\simeq A_{\psi_n(t)}\otimes F'\)
by \(\beta\). For (ii): \(\mathcal B[m]\) is finite \'etale over \(R\), as in
Step~2, and the generic isomorphism
\((\Z/m\Z)^{2g}\simeq\psi_n^*A[m]\simeq\mathcal B[m]\otimes F\langle T\rangle\)
extends uniquely by (E), together with its inverse. For (iii): \(h_\eta\) extends
uniquely by Step~0 (R) and \cite[Proposition~3.3.1.5]{LanRev}, and
\(c'\circ(h\otimes k_F)\circ c^{-1}\) is a homomorphism of constant abelian
schemes over \(\A^1\), so it is \(h_0\times\mathrm{id}\) by (C).
\end{proof}

\begin{remark}
Lemma~\ref{lem:28.6} supplies hypothesis (D) of
Lemma~\ref{lem:28.8}, with the family's own polarization, at every
point of good reduction and at every polarization degree. No moduli scheme of
abelian schemes with a polarization of degree divisible by \(p\) is used.
\end{remark}

The following lemma gives the horizontality of the crystalline identifications on a
residue disc for a family over a base of any ramification.

\begin{ingredient}[Horizontal crystalline transport on a disc, at any ramification]
\label{lem:28.8}
Let \(F\) be a finite extension of \(\Qp\), of any ramification index,
with ring of integers \(\OO_F\), uniformizer \(\varpi\), residue field
\(k_F\) and \(W_F=W(k_F)\). Put \(R=\OO_F\langle T\rangle\), the
\(p\)-adic completion of \(\OO_F[T]\), and let \(D\) be the closed unit
disc over \(F\), with ring of analytic functions \(R[1/p]=F\langle T\rangle\).
Let \(\mathcal B\) be an abelian scheme of relative dimension \(g\) over
\(\Spec R\) with a polarization \(\lambda\). Let \(Y_0\) be an
abelian variety over \(k_F\) and
\[
 c\colon \mathcal B\otimes_{\OO_F}k_F\ \xrightarrow{\ \sim\ }\
 Y_0\times_{k_F}\Spec k_F[T]
\]
an isomorphism of abelian schemes over \(k_F[T]\); we call these data hypothesis \textup{(D)}. Let
\(H=H^1_{\dR}(\mathcal B/R)[1/p]\), with its Gauss--Manin connection
\(\nabla\) relative to \(F\) (the Katz--Oda connection followed by the completion
\(\Omega^1_{R/\OO_F}\to\widehat\Omega^1_{R/\OO_F}=R\,dT\), after inverting \(p\)).

For a finite extension \(F'/F\), with residue field \(k'\), and
\(t\in\OO_{F'}\), write \(\mathcal B_t\) for the fibre at \(T=t\), an
abelian scheme over \(\OO_{F'}\), and \(c_t\colon\bar{\mathcal B}_t\to
Y_0\otimes_{k_F}k'\) for the fibre of \(c\). Put
\[
 \sigma_t=\bigl(c_t^{*}\bigr)^{-1}\circ\sigma_{\mathcal B_t}\colon
 H^1_{\dR}(\mathcal B_{t}\otimes F'/F')\longrightarrow
 H^1_{\cris}(Y_0\otimes k'/W(k'))\otimes_{W(k')}F',
\]
where \(\sigma_{\mathcal B_t}\) is the Berthelot--Ogus isomorphism
\cite[(2.4), (2.5)]{BO83} for the complete discrete valuation ring
\(V=\OO_{F'}\). Then:
\begin{enumerate}
\item[(a)] \(H\) is free over \(F\langle T\rangle\) on a basis of
\(\nabla\)-horizontal sections. Hence for \(t,t'\in\OO_{F'}\) the parallel
transport
\(\tau_{t\to t'}\colon H\otimes_{T\mapsto t}F'\to H\otimes_{T\mapsto t'}F'\),
which sends the value at \(t\) of a horizontal section to its value at
\(t'\), is defined. Through base change it is a map
\(H^1_{\dR}(\mathcal B_t\otimes F')\to H^1_{\dR}(\mathcal B_{t'}\otimes F')\).
\item[(b)] For all finite \(F'/F\) and all \(t,t'\in\OO_{F'}\),
\[
              \sigma_{t'}\circ\tau_{t\to t'}=\sigma_t .
\]
\item[(c)] Let \((\mathcal B',\lambda',c')\) be a second such datum, with
\(Y_0'\), and let \(h\colon\mathcal B\to\mathcal B'\) be a homomorphism over
\(R\). Then \(c'\circ\bar h\circ c^{-1}=h_0\times\mathrm{id}\) for a homomorphism
\(h_0\colon Y_0\to Y_0'\), \(h^*\) is horizontal, and
\(\sigma_t\circ h_t^*=h_0^*\circ\sigma'_t\) for every \(t\).
\end{enumerate}
No hypothesis is placed on \(p\) (\(p=2\) is included), on the
ramification of \(F\) or \(F'\), or on the degree of \(\lambda\).
\end{ingredient}

\begin{proof}
The method is Deligne's, as recorded in the Remark \cite[(2.9)]{BO83}, whose
verification Berthelot and Ogus leave to the reader: transport the
problem to a base that is smooth over \(W\), where Berthelot and Ogus
state the comparison with Gauss--Manin transport for points of any
ramification. Only the base, not the points, has to be unramified.

We may enlarge \(F\) by a finite unramified extension \(F_1\). For (a):
\(\Gal(F_1/F)\) acts semilinearly on \(H\otimes_FF_1\) and preserves its \(F_1\)-space \(V_1\) of
horizontal sections, so \(V=V_1^{\Gal(F_1/F)}\) has \(\dim_FV=\dim_{F_1}V_1\), and taking
invariants in \(V_1\otimes_{F_1}F_1\langle T\rangle=H\otimes_FF_1\) gives
\(V\otimes_FF\langle T\rangle=H\). Statement (c) is unchanged, and (b) for the enlarged
field gives (b) for \(F\), since
\(\sigma_{\mathcal B_t}\) is compatible with extension of the discrete
valuation ring \cite[(2.7)]{BO83} and \(\tau\) visibly is. In the same way
we may assume that \(t\) and \(t'\) lie in one field \(F'\), and that
\(k'=k_F\) whenever this is convenient. Fix an integer \(m\ge3\) prime to
\(p\). After such an enlargement \(\mu_m\subset F\), and the finite group
schemes \(Y_0[m]\) and \(Y_0^t[m]\) are constant over \(k_F\).

\emph{Step 1: a principal polarization and a level structure.}
By \cite[Chap.~IX, Lemme~1.1, p.~205]{MB85} the abelian scheme
\(\mathcal Z=(\mathcal B\times\mathcal B^t)^4\) over \(R\) carries a
principal polarization \(\mu\) (every polarization has square degree, constant on the
connected \(\Spec R\)), associated canonically with \(\lambda\)
and compatibly with every base change. Let
\(i\colon\mathcal B\to\mathcal Z\) be the inclusion of the first factor
and \(\mathrm{pr}\colon\mathcal Z\to\mathcal B\) the first projection.
These are homomorphisms over \(R\) with \(\mathrm{pr}\circ i=1\).

The polarization is constant modulo \(\varpi\). Transport
\(\lambda\otimes k_F\) by \(c\) to a homomorphism
\(\lambda_T\colon Y_0\times\A^1\to Y_0^t\times\A^1\) over
\(\A^1=\Spec k_F[T]\), and let \(\lambda_0\) be its
fibre at \(T=0\). The morphism \(\alpha(y,T)=\lambda_T(y)-\lambda_0(y)\)
from \(Y_0\times\A^1\) to \(Y_0^t\) maps \(Y_0\times\{0\}\) and
\(\{0\}\times\A^1\) to \(0\), and \(Y_0\) is complete with
\(Y_0\times\A^1\) geometrically irreducible. By the rigidity theorem
\cite[Chap.~I, Theorem~1.1, p.~8]{Mil08}, \(\alpha=0\). The same argument shows
that every homomorphism, and every isomorphism, between constant abelian
schemes over \(\A^1\) is constant. We use this repeatedly below as
``rigidity''.

By the compatibility of \(\mu\) with base change, \(c\) induces an
isomorphism
\(c_{\mathcal Z}\colon\mathcal Z\otimes k_F\to Z_0\times\A^1\)
carrying \(\mu\otimes k_F\) to \(\mu_0\times\mathrm{id}\). Here \(Z_0\) is
\((Y_0\times Y_0^t)^4\) with the principal polarization \(\mu_0\)
associated with \(\lambda_0\). Under \(c\) and \(c_{\mathcal Z}\) the
reductions of \(i\) and \(\mathrm{pr}\) are the first-factor maps
\(i_0\colon Y_0\to Z_0\) and \(\mathrm{pr}_0\colon Z_0\to Y_0\).

Put \(N=8g=\dim(\mathcal Z/R)\). The group \(\mathcal Z[m]\) is finite
\'etale over \(R\). The pair \((R,\varpi R)\) is henselian, since \(R\) is
\(\varpi\)-adically complete \cite[Tag~0ALJ]{Stacks}. Reduction is
therefore an equivalence between finite \'etale \(R\)-algebras and finite
\'etale \(k_F[T]\)-algebras \cite[Tag~09ZL]{Stacks}. Fibre products are
preserved, so group structures are too. Since
\(\mathcal Z[m]\otimes k_F\simeq Z_0[m]\times\A^1\) is constant,
\(\mathcal Z[m]\simeq(\Z/m)^{2N}_R\). The Weil pairing of \(\mu\) on
\(\mathcal Z[m]\) is then a constant perfect alternating form with values
in \(\mu_m\simeq\Z/m\), the isomorphism being given by a chosen primitive
\(m\)-th root of unity. It has a symplectic basis. This gives a principal
level-\(m\) structure \(\alpha\) of the Siegel type
\((\Z^{2N},\langle\,,\rangle_{\rm std})\) in the sense of
\cite[Definition~1.3.6.2]{LanRev}. The liftability required there may be
tested at geometric points \cite[Lemmas~1.3.6.5--6]{LanRev}. At a geometric
point, a symplectic basis modulo \(m\) of the prime-to-\(p\) Tate module
lifts to a symplectic basis. Indeed a perfect alternating form on a free
\(\Z_\ell\)-module has a symplectic basis, and \(\Sp_{2N}\) is smooth
over \(\Z\), so \(\Sp_{2N}(\Z_\ell)\to\Sp_{2N}(\Z/\ell^r)\)
is surjective \cite[Tags~0ALJ and~0H74]{Stacks}. Finally, the level
structure \(\alpha\otimes k_F\) is constant on \(\A^1\), being a
section of a constant finite \'etale scheme over a connected base.

\emph{Step 2: the Siegel moduli map.}
Let \(\mathsf M\) be the moduli scheme \(\mathsf M_m\) of
\cite[Definition~1.4.1.2]{LanRev} for the Siegel datum
\((\Z,\mathrm{id},\Z^{2N},\langle\,,\rangle_{\rm std})\). Its reflex field
is \(\Q\), and \(\operatorname{Disc}=[L^\#:L]=I_{\rm bad}=1\), so \(p\) is a
good prime because \(p\nmid m\), also for \(p=2\)
\cite[Definition~1.4.1.1]{LanRev}. By \cite[Corollary~1.4.1.12,
Remarks~1.4.1.9 and 1.4.1.13, Corollary~7.2.3.10]{LanRev}, \(\mathsf M\) is a
separated, smooth, quasi-projective scheme over \(\Z_{(p)}\), and it is a
fine moduli scheme of principally polarized abelian schemes of dimension
\(N\) with principal level-\(m\) structure. Let
\((\mathcal X,\mu_{\mathcal X},\alpha_{\mathcal X})\) be the universal object.

The triple \((\mathcal Z,\mu,\alpha)\) over the noetherian
\(W_F\)-algebra \(R\) gives a morphism
\(\varphi\colon\Spec R\to\mathsf M\otimes W_F\) and an
isomorphism \(\beta\colon\varphi^*\mathcal X\simeq\mathcal Z\). By Step 1 its
reduction \((\mathcal Z,\mu,\alpha)\otimes k_F\) is the constant triple
\((Z_0,\mu_0,\alpha_0)\times\A^1\). By fineness,
\(\varphi\otimes k_F\) is therefore the constant map to the \(k_F\)-point
\(x_0\) classifying \((Z_0,\mu_0,\alpha_0)\). By rigidity, the isomorphism
\(c_{\mathcal Z}\circ(\beta\otimes k_F)\colon\mathcal X_{x_0}\times
\A^1\to Z_0\times\A^1\) is \(\iota_0\times\mathrm{id}\) for an
isomorphism \(\iota_0\colon\mathcal X_{x_0}\to Z_0\).

Let \(U\) be an affine open neighbourhood of \(x_0\) in
\(\mathsf M\otimes W_F\). Then \(\varphi^{-1}(U)\) is open and contains
\(V(\varpi)\). Every maximal ideal of \(R\) contains \(\varpi\), since
\(R\) is \(\varpi\)-adically complete, and an open subset containing every
closed point is everything. Hence \(\varphi\) factors through \(U\). Put
\(A_U=\Gamma(U,\OO)\), let \(S=\Spf\widehat{A}_U\) be its
\(p\)-adic completion, and let \(X=\mathcal X\times_{\mathsf M}S\). Then
\(S\) is a formally smooth formal \(W_F\)-scheme with the \(p\)-adic
topology, and \(X\to S\) is a proper smooth formal abelian scheme. Since
\(R\) is \(p\)-adically complete, \(\varphi^\#\colon A_U\to R\) extends to
\(\widehat A_U\). Let \(\mathfrak m_0\subset A_U\) be the maximal ideal of
\(x_0\). Because \(\varphi\otimes k_F\) is constant with value \(x_0\), we
have \(\varphi^\#(\mathfrak m_0)\subset\varpi R\). By smoothness the
completion of \(S\) at \(x_0\) is \(W_F[[t_1,\ldots,t_n]]\) with
\(t_j\in\mathfrak m_0\) \cite[(3.0)]{Kat73}, choosing the \(t_j\) in \(\mathfrak m_0\), and \(\varphi^\#\) extends
continuously to it with \(\varphi^\#(t_j)=\varpi u_j\), \(u_j\in R\).

\emph{Step 3: horizontal sections on the residue polydisc, and on \(D\).}
Let \(H_S=H^1_{\dR}(X/S)\), with its Gauss--Manin connection; it is the completion of
\(H^1_{\dR}(\mathcal X_U/U)\), since \(\mathcal X_U\) is proper over the noetherian \(A_U\).
It is locally free of rank \(2N\) \cite[\S2.1.6, (2.1.6.5)--(2.1.6.6)]{LanRev}.
Since \(U\) is smooth over \(W_F\), hence reduced and noetherian,
Lemma~\ref{lem:28.4} applies to \(\mathcal X_U\to U\): every
\(H^q_{\dR}(\mathcal X_U/U)\) is locally free and commutes with every base
change. By base change to \(U\otimes W_F/p^n\) for all \(n\), the de~Rham
sheaves \(R^qf_*\Omega^\bullet_{X/S}\) of the formal abelian scheme are the
\(p\)-adic completions of the \(H^q_{\dR}(\mathcal X_U/U)\) (the transition maps of the inverse
system are surjective, so the cohomology of the formal scheme is the limit). So they are
locally free. This is the local-freeness hypothesis of \cite[\S7]{Kat73} and
\cite[(2.9)]{BO83}.
It is the
differential equation underlying an \(F\)-crystal on \(S\)
\cite[\S7, p.~188]{Kat73}, \cite[(2.9)]{BO83}. Let
\(K_0=W_F[1/p]\). By \cite[Proposition~3.1, (3.1.2), p.~175]{Kat73}, the
module \(H_S\otimes K_0\{\{t_1,\ldots,t_n\}\}\) has a basis
\(h_1,\ldots,h_{2N}\) of horizontal sections. Here \(K_0\{\{t\}\}\) is the
ring of power series over \(K_0\) convergent on the open unit polydisc. For
\(f=\sum_I a_It^I\in K_0\{\{t\}\}\), the series
\(\varphi^\#(f)=\sum_I a_I\varpi^{|I|}u^I\) converges in \(F\langle T\rangle\),
since \(|a_I|\,|\varpi|^{|I|}\to0\) and \(\|u^I\|\le1\) for the Gauss norm.
The same holds for the inverse of the determinant of the \(h_j\) in a local
frame of \(H_S\), which is again in \(K_0\{\{t\}\}\). Hence the
\(\varphi^*h_j\) form an \(F\langle T\rangle\)-basis of
\(\varphi^*H_S[1/p]\). Through \(\beta\) and base change
\cite[Corollary~(8.3)]{Kat70} this module is
\(H_{\mathcal Z}=H^1_{\dR}(\mathcal Z/R)[1/p]\).
(For \(H^1\) of an abelian scheme base change also follows directly from
the exact sequence \cite[(2.1.6.6)]{LanRev}, whose outer terms commute with
base change, by the five lemma.)

\emph{Step 4: the pulled-back sections are horizontal.}
We use the construction of the Gauss--Manin connection from the Koszul
filtration \cite[(3.0)--(3.4), pp.~182--185]{Kat70}. For a smooth morphism
\(f\colon Y\to Q\) over a base \(\Lambda\), \(\nabla\) on
\(H^q_{\dR}(Y/Q)\) is the connecting map of the sequence
\(0\to\gr^1\to F^0/F^2\to\gr^0\to0\) for the filtration
\(F^i=\im\bigl(f^*\Omega^i_{Q/\Lambda}\otimes
\Omega^{\bullet-i}_{Y/\Lambda}\bigr)\) of \(\Omega^\bullet_{Y/\Lambda}\).
In the \(p\)-adic setting the differentials are the \(p\)-adically completed
ones, after inverting \(p\). Given a commutative square from
\(f'\colon Y'\to Q'\) to \(f\) with \(Y'=Y\times_QQ'\), pull-back of forms
maps \(f^*\Omega^i_Q\) into \(f'^*\Omega^i_{Q'}\), so it respects the
filtrations. It therefore commutes with the connecting maps:
\[
 \nabla'(\varphi^*s)=(d\varphi\otimes1)\bigl(\varphi^*\nabla s\bigr)
\]
for sections \(s\) of \(H^q_{\dR}(Y/Q)\). This is the inverse image of a
connection \cite[(1.1.3)--(1.1.9), pp.~180--181]{Kat70}. Apply this to the square
\(\mathcal Z\to\mathcal X_U\) over \(\Spec R\to U\), with
\(\Lambda=W_F\). We have
\(\widehat\Omega^1_{R/W_F}[1/p]=\widehat\Omega^1_{R/\OO_F}[1/p]=
F\langle T\rangle\,dT\), since \(\Omega^1_{\OO_F/W_F}\) is torsion. So the
resulting connection on \(H_{\mathcal Z}\) is the Gauss--Manin connection
relative to \(F\). The identity extends from \(H_S\) to
\(H_S\otimes K_0\{\{t\}\}\) by the Leibniz rule and continuity, because
\(\varphi^\#\) is continuous on \(K_0\{\{t\}\}\) by Step 3. Hence each
\(\varphi^*h_j\) is horizontal in \(H_{\mathcal Z}\).

\emph{Step 5: Berthelot--Ogus at the points.}
Let \(t\in\OO_{F'}\), with \(k'=k_F\) after an unramified enlargement as
allowed above. Then \(\theta_t=\ev_t\circ\varphi^\#\colon
\widehat A_U\to\OO_{F'}\) is an \(\OO_{F'}\)-valued point of \(S\), and
\(\theta_t\equiv x_0\) modulo the maximal ideal of \(\OO_{F'}\), because
\(\varphi^\#(\mathfrak m_0)\subset\varpi R\). Let
\(\theta^W\colon\widehat A_U\to W_F\) be a \(W_F\)-point lifting \(x_0\). It
exists by smoothness \cite[(1.0)]{Kat73}, \cite[Tags~0ALJ and~0H74]{Stacks}.
Put \(\theta_1=\theta^W\otimes\OO_{F'}\). By \cite[(2.9), p.~174]{BO83},
applied to \(f\colon X\to S\), \(q=1\), \(V=\OO_{F'}\) and the congruent
points \(\theta_t\) and \(\theta_1\), we have
\begin{equation}\label{eq:28.4}
 \sigma_{\theta_t^*X}=\gamma_1\circ\varepsilon(\theta_t,\theta_1)\circ b_t .
\end{equation}
Here \(b_t\colon H^1_{\dR}(\theta_t^*X/\OO_{F'})\otimes F'\to
\theta_t^*H_S\otimes F'\) is base change, and \(\gamma_1\colon\theta_1^*H_S
\otimes F'\to H^1_{\cris}(\mathcal X_{x_0}/W_F)\otimes F'\) is the canonical
isomorphism through \(\theta^W\). The special fibres of \(\theta_t^*X\) and
\(\theta_1^*X\) are both \(\mathcal X_{x_0}\), because \(\theta_t\otimes k_F=\theta_1\otimes
k_F=x_0\).
Further, \(\varepsilon(\theta_t,\theta_1)\colon\theta_t^*H_S\otimes F'\to
\theta_1^*H_S\otimes F'\) is the isomorphism given by the connection
\cite[Remark~3.2, p.~177]{Kat73}. It sends \(h_j(\theta_t)\) to
\(h_j(\theta_1)\) for every \(j\): the \(h_j\) are the horizontal basis of
\cite[(3.1.2)]{Kat73}, and the Taylor formula \cite[(2.10)]{BO83},
\(\varepsilon(p_2^*x)=\sum_np_1^*(\nabla(d/dt)^nx)\otimes\xi^{[n]}\), fixes
horizontal sections. Hence, for \(t,t'\in\OO_{F'}\),
\[
 \sigma_{\theta_{t'}^*X}^{-1}\circ\sigma_{\theta_t^*X}
 =b_{t'}^{-1}\circ\varepsilon(\theta_{t'},\theta_1)^{-1}\circ
   \varepsilon(\theta_t,\theta_1)\circ b_t ,
\]
and the middle composite sends \(h_j(\theta_t)\) to \(h_j(\theta_{t'})\).

\emph{Step 6: conclusion for \(\mathcal Z\).}
Through \(\beta\), \(\theta_t^*X=\mathcal Z_t\), with the Berthelot--Ogus isomorphisms
matched by \cite[(2.4.5)]{BO83} for \(\beta_t\), and \(b_t\) becomes base change
\(H_{\mathcal Z}\otimes_{T\mapsto t}F'\simeq H^1_{\dR}(\mathcal Z_t\otimes F')\),
under which \(h_j(\theta_t)\) becomes \((\varphi^*h_j)(t)\). By Steps 3 and 4
the \(\varphi^*h_j\) are a horizontal basis of \(H_{\mathcal Z}\). Hence the
composite of Step 5 is the parallel transport \(\tau^{\mathcal Z}_{t\to t'}\).
The special fibre of \(\mathcal Z_t\) was identified with \(\mathcal X_{x_0}\)
by \((\beta\otimes k')^{-1}\). Following it by the fixed \(\iota_0\) gives
\(c_{\mathcal Z,t}\) (Step 2). Put
\(\sigma^{\mathcal Z}_t=(c_{\mathcal Z,t}^*)^{-1}\circ\sigma_{\mathcal Z_t}\).
The fixed factor \(\iota_0^*\) cancels, and we obtain
\[
 \sigma^{\mathcal Z}_{t'}\circ\tau^{\mathcal Z}_{t\to t'}=\sigma^{\mathcal Z}_t .
\]

\emph{Step 7: descent to \(\mathcal B\), and (a)--(c).}
For a homomorphism \(h\) of abelian schemes over \(R\), \(h^*\) on de Rham
cohomology is horizontal. Indeed pull-back of forms by \(h\) respects the
Koszul filtrations over the same base (Step 4, with \(Q'=Q\)). Hence \(i^*\)
and \(\mathrm{pr}^*\) are horizontal, and \(i^*\mathrm{pr}^*=1\). The sections
\(i^*\varphi^*h_j\) are horizontal and span \(H\). Horizontal sections that
are linearly independent over \(F\) are linearly independent over
\(F\langle T\rangle\). Work in \(H\otimes\operatorname{Frac}F\langle T\rangle\), whose field of
\(d/dT\)-constants is \(F\). For a shortest relation \(\sum a_js_j=0\) with some
\(a_j=1\), applying \(\nabla\) gives the shorter relation
\(\sum(da_j/dT)s_j=0\), so all \(a_j\) are constant. Therefore an \(F\)-basis of
the span of the \(i^*\varphi^*h_j\) is an \(F\langle T\rangle\)-basis of \(H\)
consisting of horizontal sections. This is (a). By horizontality
\(\tau_{t\to t'}\circ i_t^*=i_{t'}^*\circ\tau^{\mathcal Z}_{t\to t'}\), so
\(\tau_{t\to t'}=i_{t'}^*\circ\tau^{\mathcal Z}_{t\to t'}\circ\mathrm{pr}_t^*\).
By functoriality of the Berthelot--Ogus isomorphism \cite[(2.4.5)]{BO83} and
Step 1, \(\sigma_t\circ i_t^*=i_0^*\circ\sigma^{\mathcal Z}_t\) and
\(\sigma^{\mathcal Z}_t\circ\mathrm{pr}_t^*=\mathrm{pr}_0^*\circ\sigma_t\).
Hence
\[
 \sigma_{t'}\tau_{t\to t'}
 =i_0^*\,\sigma^{\mathcal Z}_{t'}\tau^{\mathcal Z}_{t\to t'}\,\mathrm{pr}_t^*
 =i_0^*\,\sigma^{\mathcal Z}_t\,\mathrm{pr}_t^*
 =i_0^*\mathrm{pr}_0^*\,\sigma_t=\sigma_t ,
\]
since \(\mathrm{pr}_0i_0=1\). This is (b). For (c), \(h^*\) is horizontal as
just shown, and \(\sigma_t\circ h_t^*=h_0^*\circ\sigma'_t\) is
\cite[(2.4.5)]{BO83} for \(h_t\colon\mathcal B_t\to\mathcal B'_t\), together
with \(c'_t\circ\bar h_t=h_0\circ c_t\).
\end{proof}

\begin{remark}
Berthelot and Ogus record that this is the method Deligne used to construct
\(\sigma_{\cris}\) for abelian varieties \cite[(2.9), p.~174]{BO83}. In the
unramified route of \cite[\S6.1, \textup{(I6)}]{Bak26c} the moduli scheme of the family is
itself smooth over the unramified base and the points are unramified. Here only the base is
made unramified, by the construction of Step~1 and the Siegel moduli scheme, while the
points keep arbitrary ramification. That is all \cite[(2.9)]{BO83} and
\cite[Remark~3.2]{Kat73} need.
\end{remark}

\begin{ingredient}[Return to one disc]\label{lem:28.10}
On an unbounded sequence of \(X\), one fixed smaller disc on
one fixed curve contains \(X^2/\log X\ll M\ll X^2\) sample
points of the preceding degree and height bounds. On the larger
disc the family has constant marked special fibre and horizontal
crystalline identifications.
\end{ingredient}
\begin{proof}
At the distinguished place supersingularity suffices to choose
a finite local extension on which the initial variety has good
reduction with scalar residue Frobenius. Enlarge the residue field
\(\F_q\) so \(q\equiv1\pmod m\) and scalar Frobenius acts trivially
on the level-\(m\) torsion. Inertia is trivial on its prime-to-\(p\)
torsion, by good reduction \cite[\S1, Theorem~1]{ST68}. Every quotient kernel above is
defined over this fixed local field and extends as a finite \'{e}tale subgroup
of its good model. The quotients have good reduction over the
same field. The finitely many curves and normalization data
require at most one further fixed enlargement. The good
locus in the rational points of each proper curve over this
local field is compact. For each auxiliary \(\ell'\ne p\)
and \(j\ge1\), the inertia condition on the
\((\ell')^j\)-torsion of the family is closed by the local
constancy of finite \'{e}tale fibres. Intersecting these
conditions gives the good locus by the N\'eron--Ogg--Shafarevich
criterion \cite[\S1, Theorem~1]{ST68}.

Each point \(P_0\) of that locus is the centre of a closed disc, given by the
local inverse of a rational coordinate at \(P_0\) and shrunk if necessary, on
which the family has an integral good model with constant special fibre, with
its polarization and its level structure; the special fibre is the reduction of
the good model at \(P_0\) (Lemma~\ref{lem:28.6}). (A rational function \(z\) on an
affine neighbourhood \(V\) of \(P_0\), \'etale at \(P_0\) with \(z(P_0)=0\), identifies a
neighbourhood of \(P_0\) in \(V^{\rm an}\) with a disc; the finitely many generators of
\(\Gamma(V,\OO_V)\) are convergent power series in \(z\) on a common closed disc, and rescaling
\(z\) gives the map \(\psi^\#\) of that lemma.)  The hypotheses of
Lemma~\ref{lem:28.6} hold here: \(m\ge3\) is prime to \(p\), \(\mu_m\subset F\) after the
enlargement above, and the level-\(m\) marking makes \(A[m]\) constant.
After rescaling the coordinate, such a disc is the closed unit
disc of Lemma~\ref{lem:28.8}, and Lemma~\ref{lem:28.6} gives an abelian
scheme \(\mathcal B\) over \(R=\OO_F\langle T\rangle\) with the polarization and the isomorphism
\(c\) with the constant marked special fibre \(Y_0=\bar B_{P_0}\), that is, hypothesis
\textup{(D)} of Lemma~\ref{lem:28.8}, at every polarization degree. By
Lemma~\ref{lem:28.8}(a),(b), the Gauss--Manin connection has a full
set of horizontal sections on the disc, and the Berthelot--Ogus
identifications of the fibres with \(H^1_{\cris}(Y_0)\) are horizontal. This
holds for every finite extension \(F\) of \(\Qp\), whatever its
ramification. The special-fibre identifications are \(K\)-linear
(Remark~\ref{rem:28.12}).
Shrink the discs so the algebraic frames, the local inverse
of a rational coordinate and the fixed base functions used
in interpolation are analytic on a strictly larger disc.
Take a finite subcover of the smaller discs. Pigeonholing
along an unbounded set of \(X\) leaves one smaller disc on
one curve with
\[
              X^2/\log X\ll M\ll X^2,\qquad
              [L_i:L]\ll X,\qquad h_C(P_i)\ll\log X .
\]
The upper bound can be enforced by discarding points.
\end{proof}

\begin{remark}\label{rem:28.11}
Write \(I_i=c_\nu^{-1}c_i\colon\bar B_i\to\bar B_\nu\) for the marked
identification. Here \(c_i,c_\nu\) are the fibres of \(c\) at \(P_i,P_\nu\),
all \(F\)-rational. Lemma~\ref{lem:28.8}(b) says
\(\tau_{\nu\to i}=\sigma_{B_i}^{-1}\,I_i^*\,\sigma_{B_\nu}\). The isogenies
\(f_i\colon A_0\to B_i\) extend over \(\OO_F\), and \cite[(2.4.5)]{BO83} gives
\(\sigma_{A_0}f_i^*=\bar f_i^*\sigma_{B_i}\). Hence
\[
 f_i^*\,\tau_{\nu\to i}
 =\sigma_{A_0}^{-1}\,\bar f_i^*\,I_i^*\,(\bar f_\nu^{*})^{-1}\,\sigma_{A_0}\,f_\nu^*
 =\rho_i^*\,f_\nu^*,
 \qquad \rho_i=\bar f_\nu^{-1}I_i\bar f_i ,
\]
with \(\rho_i^*\) acting through \(\sigma_{A_0}\). In algebraic frames this is
\(M_iY(P_i)=\rho_i^*M_\nu\), used in Section~\ref{sec:28.4}. The solution \(Y\) there is
the matrix of \(\tau_{\nu\to P}\) in the algebraic frames. Indeed the generic fibre of
\(\mathcal B\) is the base change of the algebraic family on the curve, so its
Gauss--Manin connection is the restriction of the algebraic one (Step~4 of the
proof of Lemma~\ref{lem:28.8}, applied to \(\Spec F\langle T\rangle\) over the
curve). Horizontal sections on a disc are determined by their value at one point
(Step~7). The disc on which the horizontal sections are analytic is the whole
closed disc of the good model.
\end{remark}

\begin{remark}\label{rem:28.12}
The identifications \(I_i\) are \(K\)-linear. Each \(a\in\OO_K\) acts on the generic fibre
\(\mathcal B\otimes F\langle T\rangle\), the pull-back of the curve family, and \(a^*\) is
horizontal there (Step~7 of the proof of Lemma~\ref{lem:28.8}, over
\(F\langle T\rangle\)). At an \(F\)-rational point \(t\), \(a\) extends to \(\mathcal B_t\) over
\(\OO_F\), as the isogenies \(f_i\) do; put \(\alpha_t=c_t\,\bar a_t\,c_t^{-1}\in\End(Y_0)\).
By \cite[(2.4.5)]{BO83}, \(\sigma_ta_t^*=\alpha_t^*\sigma_t\).
Lemma~\ref{lem:28.8}(b) and \(\tau_{t\to t'}a_t^*=a_{t'}^*\tau_{t\to t'}\) give
\[
\alpha_{t'}^*\sigma_t=\alpha_{t'}^*\sigma_{t'}\tau_{t\to t'}=\sigma_{t'}a_{t'}^*\tau_{t\to t'}
 =\sigma_{t'}\tau_{t\to t'}a_t^*=\sigma_ta_t^*=\alpha_t^*\sigma_t ,
\]
so \(\alpha_t^*=\alpha_{t'}^*\) on \(H^1_{\cris}(Y_0/W_F)\otimes F\). Since the crystalline
realization of \(\End^0(Y_0)\) is faithful, \(\alpha_t=\alpha_{t'}\). (Its kernel is a two-sided
ideal of the semisimple algebra \(\End^0(Y_0)\) \cite[Chap.~I, Proposition~10.1, p.~42, and
p.~43]{Mil08}, so if it were nonzero it would contain an
idempotent \(\epsilon\ne0\); a multiple of \(\epsilon\) has image an abelian subvariety \(B\ne0\),
with \(Y_0\) isogenous to \(B\times B'\), and \(\epsilon^*=0\) would force
\(H^1_{\cris}(B/W_F)\otimes\Q=0\), whereas this space has dimension \(2\dim B\): the
characteristic polynomial of Frobenius on it equals that on \(H^1_{\rm et}(B,\Q_\ell)\) for
\(\ell\ne p\) \cite[Theorem~1]{KM74}, which has degree \(\operatorname{rk}T_\ell B=2\dim B\).) Hence
\(I_i\bar a_i=c_\nu^{-1}\alpha_ic_i=c_\nu^{-1}\alpha_\nu c_i=\bar a_\nu I_i\).
\end{remark}

\subsection{Interpolation and the period field}\label{sec:28.4}

On the special fibre of \(A_0\), the scalar Frobenius and Tate's
theorem \cite[Main Theorem, p.~134]{Tat66} give \(\End^0_K(\bar A_0)\simeq M_2(K)\). Indeed on
each \(\ell'\)-adic \(K\)-module the two summands have rank one;
taking the \(K\)-linear intertwiners gives the full endomorphism
algebra of their direct sum. Choose a nonzero special
\(K\)-linear quasi-isogeny \(L_0:\bar U\to\bar V\) with
\(L_0^*\omega_{V,e}=b_e\omega_{U,e}\); a nonzero member of the rank-one \(K\)-space
\(\Hom^0_K(\bar U,\bar V)\) is invertible on the rational Tate modules.
Each on-block numerical special \(K\)-linear matrix has entries
in the algebraic span of \(1,b_e,b_e^{-1}\), since the
off-diagonal Hom spaces are generated over \(K\) by \(L_0\)
and \(L_0^{-1}\).

Fix a sample point \(P_\nu\) in the disc once and for all.
Let \(I_i:\bar B_i\to\bar B_\nu\) be the marked special-fibre
identification, which is \(K\)-linear (Remark~\ref{rem:28.12}). Then
\(\rho_i=\bar f_\nu^{-1} I_i\bar f_i\in\End^0_K(\bar A_0)\).
With \(M_i=f_i^*\) in the algebraic frames and \(Y(P_\nu)=1\),
contravariance and horizontal comparison give
\[
                     Y(P_i)=M_i^{-1}\rho_i^* M_\nu.
\]
Indeed \(M_iY(P_i)=\rho_i^*M_\nu\) by Remark~\ref{rem:28.11}. On the selected blocks the
right-hand sides give bounded-degree rational expressions
in \(\alpha=(b_e)_{e\in\mathcal E}\), with algebraic coefficients
jointly defined with \(P_i\) over \(L_i\) after fixed enlargement.
The special endomorphism is expressed over \(K\) in the
fixed abstract matrix algebra, so its numerical entries add
no degree to \(L_i\). On the \(k\)-Zariski closure of \(\alpha\)
these expressions take values in \(\SL_2^{d_0}\), since they do
so at its \(k\)-generic point \(\alpha\).

\subsubsection*{Arithmetic horizontal interpolation}
Theorem~4.2 of \cite{Bak26c} concerns \(dY/dz=AY\), with
\(A\in\Lie(G)\otimes_L L(C)\), on a smooth geometrically
integral projective curve \(C\) over a number field \(L\),
where \(z\in L(C)\) is nonconstant and \(G\subset\GL_n\) is
connected of dimension \(b\ge1\). Fix the functions \(f_k\) from the splitting
of \(z_*\OO_C\) of \cite[Lemma~4.1]{Bak26c}.
Enlarge \(L\) once so that it defines \(Z\) below. Let \(C^\circ\subset C\) be an affine
open subset, avoiding the poles of \(z\) and of \(A\) and the zeros of \(dz\), on which the
chosen algebraic frames form an \(\OO(C^\circ)\)-basis. Let \(S\) be the finite
\(\Gal(\overline{\Q}/L)\)-stable set of \cite[Proposition~4.4]{Bak26c} for this \(C^\circ\) and
the functions \(f_k\). It contains the poles of \(z\) and \(A\) and the zeros of \(dz\), and
it is fixed before sampling.
Under the four hypotheses below, the dimension \(t\) of the observation
variety satisfies \(3t\ge b\).
\begin{enumerate}
\item[\textup{(H1)}] The normalized complex monodromy is
Zariski dense in \(G_\C\). Here \(G=\SL_2^{d_0}\) in its
block-diagonal representation. The unitary lattice gives
the geometric factors, and the fixed determinant frames give
trace-zero connection matrices. The normalization of the local solution at the base point
conjugates the Betti monodromy by a block-diagonal matrix, which normalizes
\(\SL_2^{d_0}\), so the closure is unchanged. Removing finitely many smooth
points preserves monodromy density, since the punctured
complex curve surjects on the original fundamental group.
\item[\textup{(H2)}] The coordinate \(z\) identifies a closed
disc avoiding poles of \(A\) with a closed disc of radius \(R_0\).
The inverse, the \(f_k\), and one \(G\)-valued horizontal solution
are analytic there. A concentric smaller closed disc of radius
\(0<r_0<R_0\) is reserved for the sample.
Take the fixed disc of Lemma~\ref{lem:28.10}, with its
horizontal solution normalized at \(P_\nu\). It is \(G\)-valued: crystalline transport
commutes with the \(K\)-action, so it preserves the blocks, and it carries the horizontal
determinant frames to themselves.
\item[\textup{(H3)}] At every algebraic \(P\notin S\), the Taylor
coefficients of the solution normalized by \(T_0(P)=1\) satisfy
\[
 h^+\bigl(T_0(P),\ldots,T_j(P)\bigr)\le C(j+1)(1+h(z(P))).
\]
The same joint augmented height bound holds for each \(f_k\)'s
Taylor tuple. By the \(G\)-connection criterion of \cite[\S4.2]{Bak26c} (the theorem there
deduced from Andr\'e \cite[\S1.2, p.~382]{And25}, \cite[Th\'eor\`eme~6.10, p.~264]{Riv19},
and its proof), the connection on the selected blocks is a \(G\)-connection. In the
algebraic frames over \(R=\OO(C^\circ)\) it is a direct summand, cut out by the horizontal
CM projectors, of the Gauss--Manin connection of the abelian family over \(C^\circ\).  The
criterion applies to the whole summand at once.  For the passage from the generic
condition to evaluations, apply \cite[Lemma~4.3 and Proposition~4.4]{Bak26c},
also with the fixed base functions \(f_k\); this gives the estimate at every algebraic
\(P\notin S\).
\item[\textup{(H4)}] There is one fixed geometrically integral affine
variety \(Z/L\) and a \(k\)-generic \(\alpha\in Z(\Cp)\).
For unbounded \(X\) there must be \(X^2/\log X\ll M\ll X^2\)
distinct sample points \(P_i\) in the smaller disc outside \(S\),
with \(h(z(P_i))=O(\log X)\). The observations \(Y(P_i)\) are
values at \(\alpha\) of rational maps \(Z\dashrightarrow G\)
represented by quotients of fixed bounded degree with common
denominators over fields \(L_i\supset L(P_i)\) of degree \(O(X)\).
Here \(Z\) is the \(k\)-Zariski closure of \((b_e)_{e\in\mathcal E}\),
defined over a fixed enlargement of \(L\); \(t=\trdeg_k k(\alpha)\).
Lemmas~\ref{lem:28.2}, \ref{lem:28.3} and \ref{lem:28.10} give
the count, degree and height, since \(h(z(P_i))=O(1+h_C(P_i))\). Removing
\(S\) costs at most \(|S|\) points. The formula
\(Y(P_i)=M_i^{-1}\rho_i^*M_\nu\) above gives the observation maps
with a common denominator of bounded degree, regular at \(\alpha\).
\end{enumerate}
Consequently
\[
          3\trdeg_k k(\alpha)\ge 3d_0,\qquad
          \trdeg_k k(\alpha)=d_0 ,
\]
since \(b=\dim\SL_2^{d_0}=3d_0\) and \(\alpha\) has \(d_0\) coordinates.

\subsubsection*{The input from Andr\'e's theorem}
We record the form in which Andr\'e's theorem enters (H3).  Andr\'e's theorem
\cite[Ch.~V, Appendix]{And89} that differential operators of geometric origin are
\(G\)-operators is used in the form \cite[\S1.2, p.~382]{And25},
\cite[Th\'eor\`eme~6.10, p.~264]{Riv19}.  Galochkin's condition is taken in its joint
form, with one denominator \(q_s\) for all \(T^m\Gamma_m/m!\), \(m\le s\)
\cite[Definition~6]{Lep21}, \cite[pp.~252--253]{Riv19}, after \cite[p.~227]{DGS94}; in
Andr\'e's operator form it is condition \((\mathcal G)\) of \cite[\S3.1, p.~718]{And00}.
Andr\'e defines a \(G\)-operator by the finiteness of the size of its differential module
\cite[Definition~8]{Lep21}, after \cite[pp.~74--76]{And89}, and finiteness of the size is
equivalent to Galochkin's condition \cite[Definition~7 and Proposition~2(b)]{Lep21},
after \cite[pp.~227--228]{DGS94}.  The size does not increase on submodules and quotients
\cite[Proposition~3(a)]{Lep21}, after \cite[p.~72]{And89}; it is invariant under gauge
equivalence \cite[Lemma~2]{Lep21}, after \cite[p.~71]{And89}, and \cite[Proposition~1]{Lep21};
and \(\sigma(M^*)\le\sigma(M)+\dim M-1\) \cite[display~(4) in \S2.2]{Lep21}, after
\cite[pp.~72 and~74]{And89}.  The implication actually used, from finite size to the joint
condition, is elementary, and we include it.

\begin{ingredient}\label{lem:28.13}
Let \(K'\) be a number field, \(\Gamma\in M_N(K'(z))\), and define \(\Gamma_0=1\),
\(\Gamma_{j+1}=\Gamma_j'+\Gamma_j\Gamma\). Let \(T\in\OO_{K'}[z]\) be nonzero with
\(T\Gamma\in M_N(K'[z])\), and let \(q_s\) be the least positive integer with
\(q_sT^j\Gamma_j/j!\in M_N(\OO_{K'}[z])\) for all \(j\le s\).  For a finite place \(v\) of
\(K'\), normalized to extend \(|\cdot|_p\) for the prime \(p\) below it, let \(|\cdot|_v\) be
the Gauss norm on \(K'(z)\), and put \(d_v=[K'_v:\Q_p]\) and
\[
 \sigma(\Gamma)=\limsup_{s\to\infty}\frac1s\sum_{v\nmid\infty}\frac{d_v}{[K':\Q]}
 \log^+\max_{j\le s}\bigl|\Gamma_j/j!\bigr|_v .
\]
If \(\sigma(\Gamma)<\infty\), then \(\log q_s\le c(s+1)\) for some \(c\) and all \(s\ge0\).
\end{ingredient}
\begin{proof}
Let \(\Sigma\) be the finite set of finite places at which \(T\) has non-unit content or
\(T\Gamma\) is not integral, and put \(M_v(s)=\max_{j\le s}|T^j\Gamma_j/j!|_v\).  For
\(v\notin\Sigma\), multiplicativity of the Gauss norm gives
\(M_v(s)=\max_{j\le s}|\Gamma_j/j!|_v\).  For \(v\in\Sigma\), choose a positive integer
\(N_3\) with \(N_3T\Gamma\in M_N(\OO_{K'}[z])\).  The identity
\(T^{j+1}\Gamma_{j+1}=T(T^j\Gamma_j)'-jT'(T^j\Gamma_j)+(T^j\Gamma_j)(T\Gamma)\) gives by
induction \(N_3^jT^j\Gamma_j\in M_N(\OO_{K'}[z])\), so
\(\log^+M_v(s)\le s(\log|N_3|_v^{-1}+\log p)\), using \(|j!|_v^{-1}\le p^{j/(p-1)}\).
For a rational prime \(p\) let \(p^{a_p}\) be the exact power of \(p\) in \(q_s\).  Then
\(a_p=\max\bigl(0,\max_{v\mid p}\lceil\log M_v(s)/\log p\rceil\bigr)\).  If \(a_p>0\), then
\(\log^+M_v(s)>(a_p-1)\log p\) for some \(v\mid p\), and \(\log^+M_v(s)\ge(\log p)/e_v\ge
(\log p)/[K':\Q]\), since \(|\cdot|_v\) takes values in \(p^{\Z/e_v}\); hence
\(a_p\log p\le(1+[K':\Q])\sum_{v\mid p}\log^+M_v(s)\).  Summing over \(p\),
\[
 \log q_s\le(1+[K':\Q])\sum_{v\nmid\infty}\log^+M_v(s).
\]
Since \(d_v/[K':\Q]\ge1/[K':\Q]\), the places outside \(\Sigma\) contribute at most
\((1+[K':\Q])[K':\Q](\sigma(\Gamma)+1)s\) for large \(s\), and the places of \(\Sigma\)
contribute \(O(s)\).  The finitely many small \(s\) are absorbed in \(c\).
\end{proof}
The size here is normalized with the weights \(d_v/[K':\Q]\); the normalization of
\cite[Definition~7]{Lep21} differs from it by bounded factors, which does not affect
finiteness.

Andr\'e's theorem is applied only to Picard--Fuchs operators of smooth projective families
with geometrically connected fibres over a smooth curve over a number field, which lies
inside every reading of the statements cited.  In the deduction of
\cite[\S4.2]{Bak26c}, restriction of scalars along the finite \'etale map
\(z\colon C'\to U\) of its Step~2 does not preserve connectedness of fibres.  For the
abelian family \(\mathcal A'\to C'\) used here we replace \(\mathcal A'\to U\) by the Weil
restriction \(\mathcal R=\mathrm R_{C'/U}\mathcal A'\), which exists a priori as an algebraic
space \cite[Tag~05YF]{Stacks}; it is an abelian scheme over \(U\), as follows.
The scheme \(\mathcal R\) is obtained by descent. Let \(\delta=[C':U]\), and let \(P\) be the open and closed
subscheme of the \(\delta\)-fold fibre product \(C'\times_U\cdots\times_UC'\) consisting of tuples of pairwise
distinct points. Since every geometric fibre of \(z\) has \(\delta\) points, \(P\to U\) is finite \'etale and an
\(S_\delta\)-torsor, and the \(\delta\) coordinate maps identify \(C'\times_UP\) with \(\bigsqcup_{j=1}^\delta P\).
Over \(P\) put \(\mathcal R_P=\prod_j\mathrm{pr}_j^*\mathcal A'\), the product of the pullbacks of
\(\mathcal A'\) along the \(\delta\) local sections of \(z\), with the relatively ample line bundle
\(\boxtimes_j\mathrm{pr}_j^*\mathcal L\), where \(\mathcal L\) is relatively ample on \(\mathcal A'\) (from the
polarization). Permuting the factors is a descent datum along \(P\to U\), compatible with this line bundle, so
it is effective \cite[Tag~0CCJ]{Stacks}, \cite[Exp.~VIII, Cor.~7.7 and Prop.~7.8, p.~174]{SGA1}. Morphisms descend, so the group law
descends, and \(\mathcal R\) is a projective abelian scheme over \(U\) with \(\mathcal R\times_UP=\mathcal R_P\);
both it and the Weil restriction become \(\mathcal R_P\) over \(P\), compatibly with the descent data, so
they agree. Its fibres are products of \(\delta\) abelian varieties, hence geometrically connected. The
projections descend to \(\ev\colon\mathcal R\times_UC'\to\mathcal A'\). Then \(\ev^*\), followed by the trace of
the finite \'etale \(z\), is a horizontal map \(z_*H^1_{\dR}(\mathcal A'/C')\to H^1_{\dR}(\mathcal R/U)\)
(since \(z\) is \'etale, \(\Omega^1_{C'/L}=z^*\Omega^1_{U/L}\), and the sequence of
\cite[\S4.2, (GM1)]{Bak26c} pulls back to the corresponding sequence), and after base change to \(P\) it is the
K\"unneth isomorphism. So it is an isomorphism, defined globally.  Thus the selected block, regarded over
\(L(z)\), is a subquotient of the Gauss--Manin module \(H^1_{\dR}(\mathcal R_{L(z)}/L(z))\), and so is its
\(L(z)\)-dual: the descended polarization of \(\mathcal R\) makes
\(H^1_{\dR}(\mathcal R/U)^\vee\cong H^1_{\dR}(\mathcal R/U)\) horizontally.  The cyclic-vector
step of \cite[\S4.2, Step~3]{Bak26c} needs no further degree.  (For disjoint unions, as in
the general case treated there, a left common multiple of minimal order of two
\(G\)-operators is a \(G\)-operator \cite[Lemme~3.6.1(ii), p.~719]{And00}.)

\medskip
Rosati is conjugation on both \(K\)-actions, so
\(L_0^\dagger L_0\) is \(K\)-linear and belongs to \(K^\times\).
The pairing on opposite eigenlines gives
\(b_e b_{\bar e}\in k^\times\). The composites of \(L_0\)
with \(R_U,R_V\) in either order differ by a factor in
\(K^\times\) since both are anti-\(K\)-linear: \(R_VL_0\) and \(L_0R_U\) are
anti-\(K\)-linear maps \(\bar U\to\bar V\), and these form a rank-one \(K\)-space, the image
of \(\Hom^0_K(\bar U,\bar V)\) under composition with \(R_U\). Comparing the
entries gives \(b_er_{U,e}\doteq r_{V,e}b_{\bar e}\), and with \(b_eb_{\bar e}\in k^\times\),
\[
                  b_e^2\doteq r_{V,e}/r_{U,e}.
\]
Lemma~\ref{lem:28.1} therefore defines a rational-linear
map on \(\mathcal W_H\) carrying the centered Hodge functions
to the classes \([r_{T,e}]\) for every finite collection of
types split by \(K\) with this reversal; every such \(w_{T,e}\) lies in \(\mathcal W_H\),
since \(cs\Phi_T=\Phi_T\) makes it invariant under \(cs\) on the left. It is well defined
by the relations in that lemma. On the basis of differences
its values have algebraically independent representatives
\(b_e^2\). Clearing denominators expresses the images of
any independent vectors as independent Laurent monomials,
up to taking powers and multiplying by algebraic constants.
Distinct monomials in independent exponent vectors remain
distinct after substitution in the \(b_e^2\), so their
representatives are algebraically independent. Thus
\begin{equation}\label{eq:28.5}
        \trdeg_k k(r_{T,e}:e)=\dim_\Q\Span_\Q(w_{T,e}:e).
\end{equation}

\subsubsection*{All special endomorphism entries}
Let \(T\) be a CM abelian variety as in Theorem~\ref{thm:27.1}, first with CM by a field
\(E_T\) of degree \(2g\), \(g=\dim T\).  After a finite extension the reduction has scalar
Frobenius, a rational integer, and Tate's theorem gives that \(\End^0(\bar T)\) is a central
simple \(\Q\)-algebra of degree \(2g\) \cite[Theorem~2(a),(d), pp.~140--141]{Tat66} (see
\cite[\S6.1, \textup{(I4)}]{Bak26c}).
Hence \(\End^0(\bar T)\otimes_\Q k\cong M_{2g}(k)\).  The subalgebra
\(E_T\otimes_\Q k\cong k^{2g}\) is maximal commutative, so its primitive idempotents
\(\epsilon_e\), indexed by the eigenlines, are of rank one.  Choose matrix units for the
action by pullback, \(m_{ij}\in\End^0(\bar T)\otimes_\Q k\) with \(m_{ij}^*m_{jk}^*=m_{ik}^*\) and
\(m_{ii}=\epsilon_i\), so that the pullback
\(m_{ij}^*\) takes the line \(j\) to the line \(i\) and kills the others:
\(m_{ij}^*\omega_j=z_{ij}\omega_i\) with \(z_{ij}\in\Cp^\times\).  The multiplication law
gives \(z_{ij}z_{ji}=1\).  Extend the Rosati involution \(k\)-linearly.  It induces complex
conjugation on \(E_T\), so it maps \(\epsilon_i\) to \(\epsilon_{\bar i}\), and
\(m_{ij}^\dagger=\beta_{ij}\,m_{\bar j\bar i}\) with \(\beta_{ij}\in k^\times\).  The polarization
pairs the line \(i\) only with the line \(\bar i\), with algebraic values
\(\langle\omega_i,\omega_{\bar i}\rangle\in k^\times\), and
\(\langle u^*x,y\rangle=\langle x,(u^\dagger)^*y\rangle\) \cite[\S3.3, (F2)]{Bak26c}.
Evaluating \(\langle m_{ij}^*\omega_j,\omega_{\bar i}\rangle\) in the two ways gives
\(z_{ij}\doteq z_{\bar j\bar i}=z_{\bar i\bar j}^{-1}\), that is,
\[
 z_{\bar i,\bar j}\doteq z_{ij}^{-1}.
\]
Since \(R_TbR_T^{-1}=\bar b\) on \(E_T\), conjugation by \(R_T\), a \(k\)-linear automorphism
of \(\End^0(\bar T)\otimes k\), maps \(\epsilon_i\) to \(\epsilon_{\bar i}\) and hence
\(R_Tm_{ij}R_T^{-1}=\kappa\,m_{\bar i\bar j}\) with \(\kappa\in k^\times\).  Applying
\(m_{ij}^*R_T^*=\kappa R_T^*m_{\bar i\bar j}^*\) to \(\omega_{\bar j}\) gives
\(r_{T,\bar j}z_{ij}=\kappa\,z_{\bar i\bar j}r_{T,\bar i}\).  With the preceding display and
\eqref{eq:28.2},
\[
 z_{ij}^2\doteq r_{T,j}/r_{T,i}.
\]
The \(r_{T,e}\) are themselves entries of the special endomorphism \(R_T\).  The field
\(P_p(T)\) is generated, up to an algebraic change of frame, by the entries of the
\(m_{ij}\), so it is algebraic over \(k(r_{T,e}:e)\) and contains it; by
\eqref{eq:28.5}, \(\trdeg_kP_p(T)=\dim_\Q\Span_\Q(w_{T,e}:e)\).

The calculation applies to products and to a full commutative semisimple CM algebra.
Decompose the algebra into its fields and use the corresponding factors up to isogeny.
After a common scalar-Frobenius extension, all special homomorphism spaces between factors
have the full Tate-module dimension, so \(\End^0(\bar T)\otimes k\) is again the full matrix
algebra on the direct sum of the first cohomologies, the CM idempotents of all factors are
of rank one, and the same matrix-unit argument applies with the direct sum of the
\(R_{T_j}\) as reversing map.  Isogenies of the characteristic-zero varieties change only
algebraic frames, so the generated fields have the same transcendence degree.

\subsubsection*{The Mumford--Tate dimension}
The Mumford--Tate group of the CM Hodge structure \(H^1(T)\) is the smallest
\(\Q\)-subtorus of \(\Res_{E_T/\Q}\Gm\) whose complexification contains the image of the
Hodge cocharacter \(\mu\); so its rational cocharacter space is the \(\Q\)-span of the
Galois conjugates of \(\mu\) \cite[Definition~4.4 and Corollary~4.7, p.~36]{MilCM}: the
Mumford--Tate group is a torus contained in the centralizer torus \(\Res_{E_T/\Q}\Gm\), and a
\(\Q\)-subgroup containing \(\mu\) contains its conjugates.
In the basis of the cocharacter group of \(\Res_{E_T/\Q}\Gm\) indexed by the embeddings
\(e\), the conjugate \(\gamma\mu\) is, up to a global sign fixed by the convention for
\(\mu\), the indicator function \(e\mapsto h_{T,e}(\gamma^{-1})\) of \(\gamma\Phi_T\).  Hence
\(\dim\MT(T)\) is the rank of the matrix with rows \(h_{T,e}\).  Their span is the direct sum
of the constant weight line and the centered span, since \(h_{T,e}+h_{T,\bar e}=1\) and the
centered functions are odd under \(c\) while the constant is even.  This gives
\(\dim\MT(T)=1+\dim_\Q\Span_\Q(w_{T,e}:e)\), and with the preceding paragraph the asserted
\(\trdeg_kP_p(T)=\dim\MT(T)-1\).  For a semisimple CM algebra the same count applies to the
joint span of all centered Hodge functions of the constituents, which is the span of the
rows for the product torus.

\subsubsection*{Endomorphisms and algebraic cycles}
For the cycle formulation, the polarization identifies the
Rosati-symmetric rational endomorphisms of each power \(\bar T^n\) with rational divisor
classes, and the realization of a first Chern class is the corresponding alternating
two-form under the polarization pairing, compatibly with pullback and products
\cite[Chap.~I, Proposition~14.2, p.~61]{Mil08}.
For the crystalline realization the pairing is the one of \cite[\S3.3, (F2)]{Bak26c}, which is
built from the first Chern class of the Poincar\'e bundle, and every class reduces to that bundle,
whether or not it lifts.  Let \(X=\bar T^n\), enlarge the finite residue field so that the line
bundles, homomorphisms and isomorphisms considered below, which exist over the algebraic closure,
are defined over it (crystalline cohomology commutes with this base change), and let \(\mathcal P_X\) be the Poincar\'e bundle on \(X\times X^\vee\), trivial on
\(X\times\{0\}\) and on \(\{0\}\times X^\vee\).  Restricting along these two inclusions shows that
\(c_1^{\cris}(\mathcal P_X)\) has no K\"unneth components of types \((2,0)\) and \((0,2)\), so it
equals its component \(t_X\) of type \((1,1)\).  For a line bundle \(L\) on \(X\) the universal property
of \((X^\vee,\mathcal P_X)\) gives
\[
 (1\times\varphi_L)^*\mathcal P_X\cong m^*L\otimes p_1^*L^{-1}\otimes p_2^*L^{-1},
\]
and
\([2]^*L\cong L^{3}\otimes[-1]^*L\) \cite[Chap.~I, Corollary~5.4, p.~22, and \S8, pp.~37 and~39--40]{Mil08};
pulling back along the diagonal,
\[
 (\mathrm{id},\varphi_L)^*\mathcal P_X\cong L\otimes[-1]^*L .
\]
The crystalline first Chern class \cite{BI70} is additive on line bundles, by its construction
\cite[\S5.2, (6)--(8), p.~91]{Pet03}, and it is natural for pullback along morphisms of varieties
over the enlarged residue field \cite[Proposition~5.10 and Remark~5.6]{Pet03}; and
\([-1]^*\) is \(-1\) on \(H^1\), hence \(+1\) on
\(H^2=\wedge^2H^1\) (apply the K\"unneth argument for \([n]^*\) in \cite[\S3.3]{Bak26c} to
\(m\circ(\mathrm{id},[-1])=0\)).  Hence, with rational
coefficients,
\[
 2\,c_1^{\cris}(L)=(\mathrm{id},\varphi_L)^*t_X .
\]
Write \(\varphi_L=\lambda\circ u\) (\(\lambda\) being the reduction of a polarization of \(T^n\), as in
\cite[\S3.3]{Bak26c}) with \(u=\lambda^{-1}\varphi_L\in\End^0(X)\), which is Rosati-symmetric
\cite[Chap.~I, Proposition~14.2, p.~61]{Mil08}, and \(t_X=\sum_ia_i\otimes b_i\).  The vectors
\(b'_i=\lambda^*b_i\) form the basis of \(H^1_{\cris}(X)\otimes\Q\) dual to \((a_i)\) for
\(\langle\ ,\ \rangle_\lambda\), that is \(\langle a_j,b'_i\rangle_\lambda=\delta_{ij}\), by the definition
of that pairing in \cite[\S3.3]{Bak26c}; and \(\varphi_L^*=u^*\lambda^*\).  Therefore
\[
 2\,c_1^{\cris}(L)=\sum_i a_i\cup u^*b'_i ,
\]
which is the two-form attached to \(u\) by the polarization pairing, for every line bundle \(L\) on
\(X\).  The pairing is algebraic in the de Rham frame: \(\mathcal P_X\) is the special fibre of the
Poincar\'e bundle of the abelian scheme over the integers of the \(p\)-adic field with generic fibre
\(T^n\) \cite[Theorem~1.3.2.3 and Definition~1.3.2.5, p.~26]{LanRev}, and the Berthelot--Ogus
isomorphism is compatible with pullback, cup products and first Chern classes of line bundles on
that scheme \cite[Proposition~11.5 and the proof of Corollary~11.6]{IIK21} (numbering of
arXiv:1809.09604v2).  So it maps \(t_X\) to the component of type \((1,1)\) of
\(c_1^{\dR}(\mathcal P_{T^n})\), and \(\langle\ ,\ \rangle_\lambda\) is the extension of scalars of a
pairing on \(H^1_{\dR}(T^n)\) with values in \(k\) \cite[\S3.3]{Bak26c}.  No comparison with
\'etale cohomology is used.
The pairing \(\langle\ ,\ \rangle_\lambda\) is alternating.  After coefficient extension the
endomorphisms \(u^*\) span all of \(\End(H^1)\), as recalled in the next sentence, and by
\cite[\S3.3, (F2)]{Bak26c} the adjoint for the pairing is \(u^*\mapsto(u^\dagger)^*\), an involution
\cite[Chap.~I, \S14, p.~61]{Mil08}.  If \(B\) is the Gram matrix, the adjoint of \(M\) is
\(B^{-1}M^{\mathsf t}B\), and it is an involution of the full matrix algebra exactly when
\(B^{\mathsf t}=\pm B\).  If \(B^{\mathsf t}=B\), take \((a_i)\) orthonormal over
\(\overline{\Q}_p\), so that \(b'_i=a_i\).  For a Rosati-symmetric \(u\), \(u^*\) is then a symmetric
matrix, and \(\sum_i a_i\cup u^*a_i=0\).  So every \(c_1^{\cris}(L)\) would vanish rationally, which is
false for the reduction \(\bar L\) of an ample line bundle \(L\) on \(T^n\)
(for instance \(L=(\mathrm{Id},\lambda)^*\mathcal P_{T^n}\): \(\lambda\) extends to a polarization of the
abelian scheme by Lemma~\ref{lem:28.5}, and \((\mathrm{Id},\lambda)^*\mathcal P\) is then relatively
ample on it \cite[Proposition~1.3.2.15(3)]{LanRev}, with special fibre \(\bar L\)): the Berthelot--Ogus
isomorphism maps \(c_1^{\cris}(\bar L)\) to \(c_1^{\dR}(L)\), as above, and \(c_1^{\dR}(L)\neq0\)
because, with \(d=\dim T^n\), the power \(c_1^{\dR}(L)^d\) is the cycle class of the zero-cycle
\(c_1(L)^d\cap[T^n]\) \cite[Tags~0FWD, 0FIE and~0FIF]{Stacks}; its trace is therefore the degree
\((L^d)\) \cite[Tags~0FHR and~0BFI]{Stacks}, which is positive since \(L\) is ample
\cite[Tag~0BEV]{Stacks}.
After coefficient extension the special endomorphism algebra of \(\bar T^n\) is the full
matrix algebra on \(H^1\), and its Rosati-symmetric part, the symmetric elements for the
adjoint involution of a symplectic form, maps onto all alternating two-forms; so the divisor
classes span all of \(H^2=\wedge^2H^1\) on every power.  The cohomology of an abelian variety
is the exterior algebra on \(H^1\), and every element of \(\wedge^{2r}H^1\) is a sum of products
of elements of \(\wedge^2H^1\); so products of divisors span every even cohomology group.
For the exterior algebra in de Rham cohomology see Lemma~\ref{lem:28.4},
\cite[Tag~0FMB]{Stacks} and \cite[Chap.~I, \S12]{Mil08}; the Berthelot--Ogus isomorphism is
compatible with pullbacks and cup products \cite[Corollary~11.6]{IIK21}.
Choose products in complementary codimensions giving a nonsingular intersection matrix.  Its
entries and the intersections of any algebraic cycle with these products are rational.
Solving the system expresses the class as a rational combination of the chosen products,
and their coordinates are in the numerical endomorphism field.  Conversely, graphs of
endomorphisms and the algebraic pairing recover the endomorphism entries.  This proves the
equivalence of the two descriptions and completes the proof of Theorem~\ref{thm:27.1}.

\section{Fermat Frobenius and the gamma relation ideal}\label{sec:29}

On the smooth projective Fermat curve \(x^N+y^N=1\) with
\(p\nmid N\), use the algebraic de Rham classes of the
second-kind differentials
\[
 \omega_{u,v}=x^{u-1}y^{v-N}\,dx,\qquad
            1\le u,v<N,\quad u+v\ne N.
\]
They have distinct characters \((u,v)\) for the two root-of-unity
actions, they form a basis of \(H^1_{\dR}\), and \(\omega_{u,v}\in\mathrm{Fil}^1\) exactly when
\(u+v<N\) \cite[\S2, p.~198, Lemma~1]{Gro78}, \cite[\S8.1, the theorem on Fermat
cohomology]{Bak26c}. At \(y=0\) the relation converts the differential to a
regular multiple of \(y^{v-1}dy\). At infinity the exponents in
the parameter \(1/x\) start at \(N-u-v-1\) and increase in steps
of \(N\), so none is \(-1\), and the differential is holomorphic
exactly when \(u+v<N\). There are \((N-1)(N-2)\) classes, the dimension of \(H^1\).
Thus the automorphism algebra on the
Jacobian supplies a full commutative CM algebra split by
\(\Q(\zeta_N)\).

For \(x\in (1/N)\Z/\Z\) nonzero let \(B_x(g)=\{gx\}-1/2\),
and set \(B_0=0\). The centered Hodge functions for these
differentials are
\[
        w_{u,v}=B_{(u+v)/N}-B_{u/N}-B_{v/N}
\]
\cite[Lemma~8.1]{Bak26c}. The \(B_x\) span the odd space on \(G_N\). Each odd character
occurs in the translates of \(B_{1/f_\chi}\), by nonvanishing
of the primitive odd \(B_{1,\chi^*}\), which follows from \(L(1,\overline{\chi^*})\ne0\)
\cite[Lecture~19, Theorem~19.16, p.~11]{Sut18}: for an odd primitive \(\psi\) of conductor \(f\),
the expansion \(\{x\}-\tfrac12=-\tfrac1\pi\sum_{n\ge1}\sin(2\pi nx)/n\) for \(x\notin\Z\) and
\(\sum_a\psi(a)e^{2\pi ina/f}=\bar\psi(n)\tau(\psi)\) give
\(B_{1,\psi}=-\tau(\psi)L(1,\bar\psi)/(\pi i)\), with \(\lvert\tau(\psi)\rvert^2=f\); see
\cite[Lemma~8.2]{Bak26c}. In the quotient by the \(w_{u,v}\),
\(x\mapsto B_x\) is additive, including inverse pairs by
oddness. This map from the finite cyclic group into a
rational vector space is zero. Hence the \(w_{u,v}\) span
the odd space, of dimension \(\varphi(N)/2\).

\subsection{The linear Frobenius coefficient}

Write \(u',v'\) for the least positive
residues of \(pu,pv\) modulo \(N\). The coefficient of
\(\omega_{u',v'}\) in linear relative Frobenius applied to
\(\omega_{u,v}\) is
\begin{equation}\label{eq:29.1}
 f_{u,v}\doteq
  \frac{\Gamma_p(\{(u'+v')/N\})}
       {\Gamma_p(u'/N)\Gamma_p(v'/N)} .
\end{equation}
This is \cite[Proposition~8.3, (8.1)]{Bak26c}, proved there for every \(p\nmid N\),
\(p=2\) included; when the orbit of \((u,v)\) under multiplication by \(p\) contains a
holomorphic label, the exact value is \cite[(8.2)]{Bak26c}. It is the classical
Fermat Frobenius--gamma formula of Dwork and Coleman \cite{Dwo83,Col90}. We recall the
coefficient argument, which also covers \(p=2\).

On the affine open with \(y\) invertible use the Frobenius lift
\[
 x\mapsto x^p,\qquad
 y\mapsto y^p\left(\frac{1-x^{pN}}{(1-x^N)^p}\right)^{1/N}.
\]
The quotient is \(1\) modulo \(p\), also for \(p=2\), and the binomial coefficients of
\(1/N\) lie in \(\Z_p\), so the binomial expansion defines a compatible lift at each finite
level.  We describe the exactness used to compare coefficients, following
\cite[proof of Proposition~8.3]{Bak26c}. Let \(\mathcal R\) be the ring of this affine open
of the smooth model over \(\Z_p\). Choose \(\nu_1\) with \(h=p^{\nu_1}[\omega_{u,v}]\)
integral, and let \(\theta_0,\theta\in\Omega^1_{\mathcal R}\) represent the restrictions of
\(h\) and of its linear Frobenius image to this open. Both \(\omega_{u,v}\) and
\(\omega_{u',v'}\) are regular there, so \(\theta_0-p^{\nu_1}\omega_{u,v}=dg_0\) and
\(\theta-p^{\nu_1}f_{u,v}\omega_{u',v'}=dg\) with \(g_0,g\in\mathcal R[1/p]\). Modulo
\(p^s\), \(\theta\) and the pullback of \(\theta_0\) by the lift have the same class, by the
smooth affine crystalline Poincar\'e lemma \cite[\S5.1, the theorem of Berthelot and
Berthelot--Ogus, parts (a) and (b)]{Bak26c}, and the pullback of \(dg_0\) by the lift is
the differential of the pullback of \(g_0\). Clearing the denominators of \(g_0\), \(g\)
and \(f_{u,v}\) gives an integer \(\nu_0\) such that
\(p^{\nu_0}(\phi^*\omega_{u,v}-f_{u,v}\omega_{u',v'})\) is exact modulo \(p^s\) for every
\(s\), where \(\phi\) is the lift. At \(x=0,y=1\), \(x\) is a parameter since \(N\) is
a unit. The branch expansion in \(\Z_p[[x]]\) commutes with
differentiation. In an integral exact form the coefficient
of \(x^{m-1}dx\) is divisible by \(m\). Thus the discrepancy
of the compared coefficients has valuation at least \(v_p(m)-\nu_0\).

Put \(\alpha=u/N,\ \beta=v/N,\ \alpha'=u'/N,\ \beta'=v'/N\),
\(b=1-\beta,\ b'=1-\beta'\), and \(C_n(b)=(b)_n/n!\).
Take \(L\) through positive multiples of \(\ord_N(p)\) and put
\(n=(p^L-1)\alpha,\ n'=p^{L+1}\alpha-\alpha'\). These are integers. The source and
target expansions in \(x\), \(\phi^*\omega_{u,v}=p\sum_{l\ge0}C_l(b)x^{p(u+Nl)-1}dx\) and
\(\omega_{u',v'}=\sum_{l\ge0}C_l(b')x^{u'+Nl-1}dx\), give
\[
      v_p\bigl(pC_n(b)-f_{u,v}C_{n'}(b')\bigr)
                       \ge L+1+v_p(u)-\nu_0.
\]
In fact the source exponent here is \(p(u+Nn)-1\) and the
target exponent is \(u'+Nn'-1\); both equal \(p^{L+1}u-1\).

For each \(q\ge1\) the contribution of \(p^q\) to
\(v_p(C_n(b))\) is \(1\) precisely when \(n\bmod p^q\)
exceeds the least representative of \(-b\bmod p^q\).
This follows from counting indices in the numerator, then
subtracting \(\lfloor n/p^q\rfloor\). For
\(2N\le p^q\le p^L\) the representatives are
\[
 p^q\{p^{-q}u/N\}-\alpha,\qquad
 p^q(1-\{p^{-q}v/N\})-(1-\beta).
\]
The indicator is that the two displayed fractional parts
sum to more than one: their sum differs from one by at
least \(1/N\), and the fixed offsets have difference of
absolute value less than one. The initial \(p^q<2N\)
and the possible terms with \(L<q\le L+1+\log_p N\)
contribute \(O_N(1)\), since larger powers cannot divide
any positive rational numerator multiplied by \(N\).
If the orbit contains one holomorphic label, periodicity
then gives \(L-v_p(C_n(b))\to+\infty\).

With \(r=\lfloor p\alpha\rfloor\) and
\(j=p-1-\lfloor p\beta\rfloor\), one has
\(n'=pn+r\) and \(b'=pb-j\). Set
\(\epsilon=\mathbf 1_{r>j}\). In the numerator of
\(C_{n'}(b')\) exactly \(n+\epsilon\) factors are multiples
of \(p\), at indices \(j\bmod p\), and in its denominator
there are \(n\) such factors. Morita's recursion on the
remaining units gives the exact ratio
\[
 \frac{C_{n'}(b')}{C_n(b)}
 =p^\epsilon(b+n)^\epsilon
   \frac{\Gamma_p(b'+n')\Gamma_p(1)}
        {\Gamma_p(b')\Gamma_p(1+n')}.
\]
The signs from the numerator and denominator unit products
cancel. All gamma factors are units, and
\(b+n\to1-\beta-\alpha\ne0\). Hence the two valuations
differ by \(O(1)\). Dividing the coefficient congruence by
the target coefficient and passing to the limit gives
\[
 f_{u,v}=p^{1-\epsilon}(1-\alpha-\beta)^{-\epsilon}
 \frac{\Gamma_p(1-\beta')\Gamma_p(1-\alpha')}
      {\Gamma_p(1-\alpha'-\beta')\Gamma_p(1)}.
\]
Reflection and translation give \eqref{eq:29.1}. If the orbit
is entirely nonholomorphic, the opposite orbit is entirely
holomorphic. The algebraic pairing between opposite lines,
scaled by \(p\) under Frobenius, gives the coefficient modulo
\(k^\times\) by inversion on the opposite line, and reflection
in \eqref{eq:29.1} gives the same formula. This proves the
quotient formula at every good prime, on both types of orbit.

\subsection{Distribution, saturation, and elimination}

\begin{proof}[Proof of Theorem~\ref{thm:27.2}]
The full-list rank (a) is \cite[Theorem~2]{Bak26c}. We use
its sublist rank formula for (b) and (c) below. First we
establish the integral relation ideal in (d).

\emph{Distribution relations.}
Modulo \(k^\times\), Morita values satisfy the distribution
relation for every multiplier \(m\) prime to \(p\).
To see the algebraicity of the multiplier, put
\[
 R_m(x)=\frac{\prod_{a=0}^{m-1}\Gamma_p((x+a)/m)}{\Gamma_p(x)}.
\]
The ratio \(R_m(x+1)/R_m(x)\) is \(m^{-1}\) on
\(\Z_p^\times\) and \(1\) on \(p\Z_p\), by the unit
recursion, and \(R_m(0)\in k^\times\) by reflection.
For \(n\ge0\) the exponent of \(m^{-1}\) is
\(n-\lceil n/p\rceil\). Along integers tending to a
rational \(x\in\Z_p\), this exponent tends \(p\)-adically to
\(x-(x+c_x)/p\), with \(0\le c_x<p\) and \(c_x\equiv-x\bmod p\).
Choose a fixed positive power removing the finite unit
component, also the sign at \(2\), and clearing the rational
denominator of the limiting exponent. The resulting power of
\(R_m(x)/R_m(0)\) is an integral power of \(m\) times a root of unity.
Thus \(R_m(x)\) is algebraic, as required.

\emph{The distribution group is free.}
Let \(D_N\) be the integral ordinary distribution group
on \((1/N)\Z/\Z\), including zero. Its relations are
\([x]=\sum_{\ell y=x}[y]\) for \(\ell\mid N\) prime and
denominator of \(x\) dividing \(N/\ell\). These imply the
corresponding relations for composite multipliers by
iteration. Organize the generators in summands
\(\Z[G_m]\) for \(m\mid N\), the classes of exact denominator \(m\). The leading terms of the
relations from denominator \(m/\ell\) to \(m\) are the transfer from
\(G_{m/\ell}\) to \(G_m\). If \(\ell\nmid m/\ell\),
exactly one lift has smaller denominator; otherwise all the
lifts are primitive. By the Chinese remainder theorem,
\(\Z[G_m]=\bigotimes_{\ell^j\parallel m}\Z[G_{\ell^j}]\), and the image of the incoming
transfer at \(\ell\) is \(I_\ell\otimes(\text{the other factors})\), where
\(I_\ell\subset\Z[G_{\ell^j}]\) is spanned by the sums over the fibres of
\(G_{\ell^j}\to G_{\ell^{j-1}}\) (for \(j=1\), one fibre of size \(\ell-1\)). These fibre sums
have disjoint supports and are primitive, so \(\Z[G_{\ell^j}]/I_\ell\) is free of rank
\(\varphi(\ell^j)-\varphi(\ell^{j-1})\). The quotient of the tensor product by the sum of
the \(I_\ell\otimes(\text{rest})\) is the tensor product of these quotients. Quotienting the
\(m\)-summand by the sum of the incoming transfers therefore
gives a free group of rank
\[
 a_m=\prod_{\ell^j\parallel m}\bigl(\varphi(\ell^j)-
                          \varphi(\ell^{j-1})\bigr),\qquad a_1=1 .
\]
Reducing from the highest denominators down shows that
\(D_N\) has at most \(\sum_{m\mid N}a_m\) generators, and
\(\sum_{m\mid N}a_m=\prod_{\ell^e\parallel N}\bigl(1+\varphi(\ell^e)-1\bigr)=\varphi(N)\)
by telescoping in each prime.

For each character \(\chi\) of \(G_N\) with conductor \(f\)
the formula
\[
 \lambda_\chi([u/m])=
 \begin{cases}
 \displaystyle\chi^*(u)\frac{\varphi(f)}{\varphi(m)}
       \prod_{\ell\mid m,\ \ell\nmid f}
                   (1-\chi^*(\ell)^{-1}),& f\mid m,\\
 0,&f\nmid m
 \end{cases}
\]
defines a functional, with the trivial-character convention
at \(m=1\). If a prime is newly introduced, the smaller
denominator lift contributes the factor
\(\chi^*(\ell)^{-1}\), and the sum over the primitive lifts
contributes the factor \(1-\chi^*(\ell)^{-1}\). If the
prime already divides the denominator there are \(\ell\)
full-denominator lifts and the \(\varphi\)-ratio cancels
their count. If the conductor first becomes visible upstairs,
the character sums to zero over a reduction fibre. These
checks verify the relations. The functionals are nonzero
at their conductors and have distinct characters, so the
rational rank is \(\varphi(N)\). The bound on the number of
integral generators now implies that \(D_N\) is free of rank \(\varphi(N)\). This
is the finite-level calculation in the framework of
Kubert's ordinary distributions \cite{Kub79}.

\emph{Saturation.}
Pass to the quotient by \((1+c)D_N+\Z[0]\), where \(c\)
acts by \(x\mapsto-x\). Its rank is the number \(d_N\)
of odd characters. If \(v\in D_N\) has torsion image,
then \((1-c)v\) vanishes over \(\Q\), and hence already
in \(D_N\) by freeness. Therefore \(2v=(1+c)v\) is zero
in the quotient. In the supersingular denominator case an
orbit sum is a sum of reflection pairs except possibly the
fixed \(1/2\) class when present. The latter has order
dividing two in this quotient. Killing it adds no free
relation and creates no higher torsion exponent: if \(nv\)
is a multiple of that class, \(2nv=0\), so \(v\) was
already torsion and \(2v=0\). This proves
\(2\mathcal L_N^{\rm sat}\subseteq\mathcal L_N\) and that its
rational quotient has dimension \(d_N\).

Let \(\mathcal K_N=\{v\in\Z^{N-1}:g^v\in k^\times\}\).
The numerical target \(\Cp^\times/k^\times\) is
torsion-free, so \(\mathcal K_N\supseteq\mathcal L_N^{\rm sat}\); here the relations in
\(\mathcal L_N\) hold modulo \(k^\times\) by reflection, the distribution relations above and
the Gross--Koblitz orbit products.
If the inclusion were strict the rank of the numerical
classes would drop. The gamma field is algebraic over the
field of representatives of a rational basis of those
classes, by clearing denominators. Its transcendence degree
would then be less than \(d_N\), contradicting (a).
This proves the lattice assertion in (d).

\emph{The Laurent ideal.}
Choose a basis of the free quotient \(\Z^{N-1}/\mathcal K_N\)
and lift it to exponents. Their numerical monomials \(z_i\)
are algebraically independent by (a), since they generate
the gamma field up to algebraic factors. In a Laurent
polynomial relation, group terms by the quotient class of
their exponents. Modulo \(X^v-c_v\) for \(v\in\mathcal K_N\),
each group is a scalar times a representative monomial.
The scalars must vanish separately by independence of
distinct Laurent monomials in the \(z_i\). This gives the
Laurent ideal, and contraction gives the polynomial and
sublist ideals. For \(2v=\sum_j n_j u_j\) in lattice
generators, let \(C(u_j)\) be the actual constant in the
corresponding relation on the Morita values. Then
\begin{equation}\label{eq:29.2}
 c_v^2=\prod_j C(u_j)^{n_j},\qquad
 c_v\equiv\prod_{i=1}^{N-1}\Gamma_p(i/N)^{v_i}\pmod{M_p}.
\end{equation}
Here \(M_p=p\) for \(p>2\) and \(M_2=4\).
The two unit roots are separated by this modulus. The defining
integer products for Morita's function \cite{Mor75}, evaluated at
integers approaching \(i/N\) in \(\Z_p\), give the residue in
\eqref{eq:29.2}. The formula is independent of the
decomposition of \(2v\), since every \(C(u_j)\) is the value
of the corresponding numerical monomial.

\emph{Parts (b) and (c).}
To read off (b) and (c) from the rank formula of
\cite[Theorem~2]{Bak26c}, observe that \([x]\mapsto B_x\)
respects distribution by the
fractional-part sum over preimages, and respects reflection
by oddness. This sum is zero at \(x=0\), as the nonzero
preimages pair by reflection. The map also kills the
supersingular orbit relations. The \(B_x\) span the odd
space as above, so the resulting rational map from the
rank-\(d_N\) distribution quotient is an isomorphism.
The primitive generators span just those odd character
lines on which \(\lambda_\chi\) is nonzero at level \(N\).
Their matrix rank is \(r_N\), giving (b). Since
\(B_x(1)=x-1/2\) for \(0<x<1\), each column in (c) has
rank one.
\end{proof}

\begin{corollary}[Examples of primitive ranks]\label{cor:29.1}
If \(p^a\equiv-1\pmod N\) for some \(a>0\) and \(N=5\) or \(8\),
the full and primitive gamma fields both have rank two.
At \((N,p)=(21,41)\) their ranks are six and five,
respectively. At \((N,p)=(33,2)\), their ranks are ten and nine,
respectively.
\end{corollary}
\begin{proof}
At prime level \(5\) every odd character is primitive.
At level \(8\) the only prime of the level is \(2\),
and every odd character has conductor divisible by \(2\).
Thus there is no Euler-factor loss in either case.
At \(21\), \(41\equiv-1\pmod{21}\). The odd character
of conductor three has value one at seven, and three
generates \(G_7\), so no nontrivial character of
conductor seven takes value one at three. The
conductor-\(21\) characters have no Euler factor to
remove. For example multiplication by seven at
\(1/3\), with its \(1/3\) term cancelled, gives the
algebraic product at the six arguments
\(1,4,10,13,16,19\) divided by \(21\).
At \(33\), \(2^5\equiv-1\pmod{33}\). The character of
conductor three takes value \(-1\) at \(11\), and the
element \(3\) has order five in \(G_{11}\).
Exactly one odd character of \(G_{11}\), its quadratic
character, is trivial on that subgroup. These counts
give the ranks in Theorem~\ref{thm:27.2}.
\end{proof}

The integral relation quotient at level \(21\) has
nonzero torsion. Let \(g_j\) denote the level-seven
symbols and \(h_j\) the level-\(21\) symbols whose
numerator has residues \((1,j)\) modulo \(3,7\).
Reflection gives \(g_{-j}=-g_j\) and identifies the
symbols of residue \(2\) modulo \(3\) with the
negatives of the \(h_{-j}\).
The incoming relations from level seven give
\(g_j-g_{3^{-1}j}=h_j-h_{-j}\); use them to eliminate
one \(h\) per conjugate pair. Here the lifts at level
\(21\) are indexed by their residues modulo \(7\).
The relation from level three is \(\sum_{j\in G_7}h_j=0\),
since \(7\equiv1\pmod3\). After elimination it is twice
a primitive vector: each surviving \(h\) has
coefficient \(2\), and multiplication by \(3^{-1}\)
permutes the level-seven conjugate pairs with signs,
giving even coefficients on the \(g\)'s. Relations
from zero vanish by reflection, and the Gross--Koblitz
orbit sums already pair by reflection. Thus the
reflected quotient has a \(\Z/2\Z\) summand at this level.
Thus the inclusion \(2\mathcal L_N^{\rm sat}\subseteq\mathcal L_N\) of
Theorem~\ref{thm:27.2}(d) cannot be improved to equality, and the branch constant in
\eqref{eq:29.2} is a genuine square root.

\begin{remark}\label{rem:29.2}
In \cite[Theorem~4.2]{Bak26c} the \(p\)-adic place enters through hypothesis (H2), a
\(p\)-adic disc carrying an analytic solution, and through the sample of (H4) in the
smaller disc. Hypotheses (H1) and (H3) are global. For Morita's values the complex
counterpart of Theorem~\ref{thm:27.2} is the Rohrlich--Lang statement
\(\trdeg_{\overline{\Q}}\overline{\Q}(\pi,\Gamma(j/N):1\le j<N)=1+\varphi(N)/2\), together
with the description of its relation ideal by square-root saturated binomials, proved by
Goel \cite[Theorem~1.2(1)]{Goe26} by a different method. For CM by abelian fields, the
Chowla--Selberg formula in the form of Deligne, Koblitz and Ogus \cite[Appendix by Koblitz and
Ogus, theorem on p.~345]{Del79} turns this
into the complex counterpart of Theorem~\ref{thm:27.1}.
\end{remark}

\section{Reversal layers for arbitrary good primes}\label{sec:30}

\begin{proof}[Proof of Theorem~\ref{thm:27.3}]
\emph{The upper bound.}
The rational reflected distribution space at level \(N\)
identifies with \(U\) by the map to \(B_x\) just described.
It is surjective by the Bernoulli character calculation
and both sides have dimension \(d_N\). The Gross--Koblitz
orbit products kill precisely the formal summand \(P_D U\)
in this presentation: orbit sums of generators are scalar
multiples of their \(D\)-averages and these span the invariant
summand. The quotient therefore gives a well-defined
numerical map
\[
 \gamma:(1-P_D)U\longrightarrow\Cp^\times/k^\times,
                             \qquad b_j\mapsto[g_j].
\]
Taking a subset of the \(b_j\) forming a rational basis of
\(W_S\) shows that the gamma field of the whole sublist is
algebraic over the field of that subset. This gives the
upper bound.

\emph{The dictionary.}
Let \(\mathscr F\colon U\to\overline{\Q}_p^\times/k^\times\) be the crystalline CM period
symbol of \(\Q(\zeta_N)\) \cite[Lemma~7.3]{Bak26c}; here \(U\) is its space of odd functions,
and \(\overline{\Q}_p^\times/k^\times\subset\Cp^\times/k^\times\).
For a relative Frobenius between two algebraically framed
CM lifts, the coefficient class of a source eigenline with
centered Hodge function \(w\) is
\begin{equation}\label{eq:30.1}
                      \mathscr F(w)=\gamma((1-P_D)(p.w)),
                  \qquad (p.w)(g)=w(gp).
\end{equation}
Here the types are split by \(\Q(\zeta_N)\). This is \cite[Lemmas~7.3 and~8.4]{Bak26c}:
\(\mathscr F(\beta_m)=G_{pm}=[\Gamma_p(\langle pm\rangle/N)]\) with \(\beta_m=B_{m/N}\), and
\(\gamma((1-P_D)(p.\beta_m))=\gamma(b_{pm})=G_{pm}\), since \((p.\beta_m)=B_{pm/N}\); both sides
of \eqref{eq:30.1} are \(\Q\)-linear in \(w\), and the \(\beta_m\) span \(U\)
\cite[Lemma~8.2]{Bak26c}. This is the Frobenius--gamma
comparison in the direction of the \(p\)-adic
Chowla--Selberg formula of Ogus \cite{Ogu90}.

\emph{The layers.}
Write \(|D|=2^{a_D} m_D\) with \(m_D\) odd. For \(1\le v\le a_D\)
put \(s_v=p^{2^{v-1}m_D}\), \(H_v=\langle cs_v\rangle\)
and \(K_v=\Q(\zeta_N)^{H_v}\). For an odd character \(\chi\),
\(\chi(cs_v)=1\) precisely when
\(\chi(p)^{2^{v-1}m_D}=-1\), or equivalently when
\(v_2(\ord(\chi(p)))=v\). If \(U_v\ne0\), then \(c\notin H_v\),
the abelian Galois field \(K_v\) is CM, and the image of \(s_v\)
in its Galois group is \(c\). Its odd space identifies with
\(U_v\). The field \(K_v\) is Galois, CM and unramified at \(p\); its Frobenius at the prime
determined by \(k\subset\overline{\Q}_p\) is the image \(s\) of \(p\), and
\(s^{2^{v-1}m_D}=c\) on \(K_v\). So \(K_v\) satisfies the hypothesis \(s^a=c\) of
\cite[Theorem~5]{Bak26c}.

\emph{The lower bound.}
Let \(v\) be such that \(U_v\ne0\).  Inflation along \(\Gal(\Q(\zeta_N)/\Q)\to\Gal(K_v/\Q)\)
identifies the odd space of \(K_v\) with \(U_v\).  A \(K_v\)-CM line \((A,E,\chi)\) in the
sense of \cite[Definition~7.1]{Bak26c}, with \(\chi\) composed with \(K_v\subset\Q(\zeta_N)\),
is a \(\Q(\zeta_N)\)-CM line: it has the same eigenlines, the same Frobenius coefficient and
the inflated Hodge vector.  Hence \(\mathscr F\) restricted to \(U_v\) is the symbol
\(\mathscr F_{K_v}\) of \(K_v\), by \cite[Lemma~7.3]{Bak26c}, since Hodge vectors span
\cite[Lemma~7.2(c)]{Bak26c}.  By \eqref{eq:30.1}, \(\mathscr F(w)=\gamma((1-P_D)(p.w))\)
for \(w\in U\).  On \(U_v\) the projector \(1-P_D\) is the identity, since every character in
its support has \(\chi(p)\ne1\), and \(p.\) preserves \(U_v\); so on \(U_v\),
\(\gamma=\mathscr F_{K_v}\circ(p^{-1}.)\), and \(p^{-1}.\) is an automorphism of \(U_v\).  Let
\(u_1,\dots,u_r\) be a rational basis of \(U_v\) and let \(a_i\) be gamma monomials with
\([a_i]=\gamma(u_i)\), after clearing denominators.  By \cite[Theorem~5]{Bak26c} for
\(K=K_v\), applied to the basis \(p^{-1}.u_i\), the \(a_i\) are algebraically independent.
Vectors of \(W_S\cap U_v\) are, after clearing denominators, \(\gamma\)-classes of monomials in
the \(g_j\), \(j\in S\); extending a basis of \(W_S\cap U_v\) to one of \(U_v\) shows that these
monomials are algebraically independent, so
\(\trdeg_kk(g_j:j\in S)\ge\dim(W_S\cap U_v)\).  This proves the lower bound and the layer
independence.

\emph{Order two.}
Odd-order moved characters contribute to the upper bound
but to no individual reversal layer. In particular, at
odd \(\ord_N(p)\) the lower bound is zero. If \(\ord_N(p)=2\)
the only moved characters take \(-1\) on \(p\), so
\(W_S\subset U_1\) and the bounds agree. If \(p\equiv-1\pmod N\)
the full space has dimension \(|G_N|/2\). Otherwise
the subgroup generated by \(p,c\) has order four and exactly
\(|G_N|/4\) characters restrict to the character taking
\(-1\) on both generators.
\end{proof}

For a collection \(\mathcal D\) of divisors of \(N\), let \(S_{\mathcal D}\) be the union of
the primitive denominator sets \(\{j:N/(j,N)=m\}\), \(m\in\mathcal D\). Then
\(\dim_\Q W_{S_{\mathcal D}}\), the upper bound of Theorem~\ref{thm:27.3}, is the number of
odd \(\chi\) with \(\chi(p)\ne1\) for which some \(m\in\mathcal D\) has \(f_\chi\mid m\) and
\(\chi^*(\ell)\ne1\) for every prime \(\ell\mid m\) with \(\ell\nmid f_\chi\). Indeed
\(\{B_{u/m}:u\in G_m\}\) is one \(G\)-orbit, so its span is a \(G\)-submodule of \(U\), and the
\(\chi\)-component of \(B_{1/m}\) is
\(\frac{\varphi(N)}{\varphi(m)}B_{1,\bar\chi^*}\prod_{\ell\mid m,\ \ell\nmid f_\chi}(1-\bar\chi^*(\ell))\)
when \(f_\chi\mid m\) and zero otherwise; it is nonzero exactly when every Euler factor is
nonzero, since \(B_{1,\psi}\ne0\) for primitive odd \(\psi\) \cite[Lemma~8.2]{Bak26c}. The span
of a union is the sum of the submodules, so its support is the union of the supports, and
\(1-P_D\) deletes exactly the \(\chi\) with \(\chi(p)=1\). If \(\ord_N(p)=2\),
Theorem~\ref{thm:27.3} makes this the exact transcendence degree of the corresponding
sublist.

\begin{corollary}\label{cor:30.1}
\(\Gamma_5(1/8)\) is transcendental.
The two numbers \(\Gamma_{11}(1/15)\) and
\(\Gamma_{11}(2/15)\) are algebraically independent, and
the full level-\(15\) field at \(p=11\) has transcendence
degree two.
\end{corollary}
\begin{proof}
The residue \(5\) has order two modulo \(8\), and \(5\)
is prime to \(8\). On the units in order \(1,3,5,7\),
both vectors \(16 b_1,16 b_3\) are \((-4,-4,4,4)\).
Their sum is nonzero, and corresponds under \(\gamma\)
to the product \(\Gamma_5(1/8)\Gamma_5(3/8)\), which is
transcendental by layer independence. Since \(b_3=b_1\),
\(\Gamma_5(3/8)/\Gamma_5(1/8)\) is algebraic by the
orbit-product and reflection relations. The product is
therefore an algebraic nonzero multiple of
\(\Gamma_5(1/8)^2\). The residue \(11\) has order two modulo
\(15\), since \(121\equiv1\), and is neither \(1\) nor
\(-1\) modulo \(15\). Its full rank is \(\varphi(15)/4=2\).
The evaluations of \(30 b_1,30 b_2\) at \(1,2\) give the
matrix with diagonal entries \(-10,-10\) and
off-diagonal entries \(-5,-5\). Its determinant \(75\)
is nonzero, giving the asserted pair by
Theorem~\ref{thm:27.3}.
\end{proof}

The transcendence of \(\Gamma_5(1/8)\) is Corollary~4.1 of the earlier preprint
\cite{Bak26a}; Remark~\ref{rem:9.17} obtains it by a second route.

\section{Morita's gamma values at every good prime}\label{sec:31}

In this section \(N\ge3\), \(p\) is a prime with \(p\nmid N\), \(p=2\) included, and \(k=\Qbar\) as in
the rest of this part.  We determine all algebraic relations among the values \(\Gp(j/N)\) at every
such prime, by applying Theorem~\ref{thm:13.2}\textup{(c)} to the Jacobian of the Fermat curve and
the Frobenius endomorphism of its reduction.  When \(p^a\equiv-1\pmod N\) for some \(a\ge1\) the
result contains parts (a)--(c) of Theorem~\ref{thm:27.2} and the description of the algebraic
monomials and of the relation ideal in its part~(d), and for every \(p\nmid N\) it shows that the upper
bound of Theorem~\ref{thm:27.3} is the transcendence degree of every sublist
(Remark~\ref{rem:31.4}).  The question whether the functional equations of \(\Gp\) together
with the Gross--Koblitz formula account for all algebraic relations among the values of \(\Gp\) at
rational arguments was asked by Chang, Wei and Yu \cite[\S1.1, pp.~1--2]{CWY24}, who proved the analogue
for the \(v\)-adic arithmetic gamma values of a rational function field \cite[Theorem~1.4.1]{CWY24}.

\subsection{Statements}\label{sec:31.1}

A Dirichlet character \(\chi\) modulo \(N\) is \emph{odd} if \(\chi(-1)=-1\), and \(\langle p\rangle\)
denotes the subgroup of \((\Z/N\Z)^\times\) generated by \(p\).

\begin{theorem}[The \(p\)-adic Lang--Rohrlich theorem]\label{thm:31.1}
Let $N\ge 3$ and let $p$ be a prime with $p\nmid N$. Put $G=(\mathbb{Z}/N\mathbb{Z})^\times$,
$d=\varphi(N)/2$ and $f=\operatorname{ord}_N(p)$. For $x\in\mathbb{Z}$ let
$\langle x\rangle\in\{0,\dots,N-1\}$ be its least non-negative residue modulo $N$. Let $M_{p,N}$
be the integer matrix with rows indexed by $t\in G$, columns indexed by $1\le j\le N-1$, and entries
\[
  M_{p,N}[t,j]=\langle ptj\rangle-\langle tj\rangle ,
\]
and put $L_{p,N}=\{m\in\mathbb{Z}^{N-1}: M_{p,N}\,m=0\}$. Let $\overline{\mathbb{Q}}$ denote the
algebraic closure of $\mathbb{Q}$ in $\mathbb{C}_p$. For a Dirichlet character $\chi$ modulo $N$ let
$\chi^*$ be the primitive character inducing it and $f_\chi$ its conductor. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $m\in\mathbb{Z}^{N-1}$ one has $\prod_{j=1}^{N-1}\Gamma_p(j/N)^{m_j}\in\overline{\mathbb{Q}}^\times$
      if and only if $m\in L_{p,N}$.
\item For every $J\subseteq\{1,\dots,N-1\}$, the transcendence degree of
      $\overline{\mathbb{Q}}(\Gamma_p(j/N): j\in J)$ over $\overline{\mathbb{Q}}$ equals the rank of the
      columns of $M_{p,N}$ indexed by $J$.
\item $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(\Gamma_p(j/N):1\le j\le N-1)
      =\#\{\chi \bmod N \text{ odd}: \chi(p)\ne 1\}$. This number equals $d$ if $-1\in\langle p\rangle$
      and $d-d/f$ otherwise.
\item $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(\Gamma_p(j/N):1\le j\le N-1,\ (j,N)=1)
      =\#\{\chi \bmod N \text{ odd}: \chi(p)\ne 1,\ \chi^*(\ell)\ne 1 \text{ for every prime }
      \ell\mid N \text{ with } \ell\nmid f_\chi\}$.
\item The ideal of polynomials $P\in\overline{\mathbb{Q}}[Y_1,\dots,Y_{N-1}]$ with
      $P(\Gamma_p(1/N),\dots,\Gamma_p((N-1)/N))=0$ is the prime ideal generated by the binomials
      $Y^{m^+}-\lambda(m)\,Y^{m^-}$, $m\in L_{p,N}$, where
      $\lambda(m)=\prod_j\Gamma_p(j/N)^{m_j}\in\overline{\mathbb{Q}}^\times$. The lattice $L_{p,N}$ is
      saturated, and after each $Y_j$ is rescaled by a suitable element of $\overline{\mathbb{Q}}^\times$
      this ideal becomes the lattice ideal of $L_{p,N}$. For $J\subseteq\{1,\dots,N-1\}$, the ideal of
      polynomial relations over $\overline{\mathbb{Q}}$ among the $\Gamma_p(j/N)$, $j\in J$, is
      generated in the same way by the $m\in L_{p,N}$ supported on $J$.
\item $L_{p,N}$ is the saturation in $\mathbb{Z}^{N-1}$ of the lattice generated by the following
      vectors, where $e_1,\dots,e_{N-1}$ is the standard basis and $e_0:=0$:
      the vectors $e_j+e_{N-j}$ for $1\le j\le N-1$ (reflection formula);
      the vectors $\sum_{h=0}^{m-1}e_{\langle j+hN/m\rangle}-e_{\langle mj\rangle}$ for $m\mid N$, $m\ge 2$,
      and $1\le j\le N-1$ (Gauss multiplication formula);
      and the vectors $\sum_{i=0}^{f_j-1}e_{\langle p^i j\rangle}$ for $1\le j\le N-1$, where $f_j$ is
      the length of the orbit of $j$ under multiplication by $p$ modulo $N$ (Gross--Koblitz formula).
      The saturation cannot be omitted in general: the index of the lattice generated by these vectors
      in $L_{p,N}$ is $2$ for $(N,p)=(21,31)$ and $4$ for $(N,p)=(55,89)$.
\end{enumerate}
\end{theorem}

Here \(m^\pm\) are the positive and negative parts of \(m\), \(Y^m=\prod_jY_j^{m_j}\), the saturation of
a subgroup \(\Lambda\subseteq\Z^{N-1}\) is \((\Lambda\otimes\Q)\cap\Z^{N-1}\), and the lattice ideal of
\(L_{p,N}\) is generated by the \(Y^{m^+}-Y^{m^-}\), \(m\in L_{p,N}\).  The two indices in~(6) are the
results of an exact computation of Smith normal forms.

For the arguments of all denominators let \(\widehat\Z^{(p')\times}=\varprojlim_M(\Z/M\Z)^\times\), the
limit over the integers \(M\ge1\) prime to \(p\), and for \(x\in\Q\cap\Zp\) let
\(g_x(t)=\{ptx\}-\{tx\}\), a locally constant function on \(\widehat\Z^{(p')\times}\).  Let \(U^-\) be the
\(\Q\)-span of the functions \(t\mapsto\{tx\}-\frac12\), \(x\in(\Q\cap\Zp)\setminus\Z\), and let \(S\) act on
functions by \((S\phi)(t)=\phi(pt)\).

\begin{theorem}\label{thm:31.2}
Let \(X\subset\Q\cap\Zp\) be finite.  Then
\(\trdeg_k k(\Gp(x):x\in X)=\dim_\Q\Span\{g_x:x\in X\}\), and for integers \(m_x\) one has
\(\prod_{x\in X}\Gp(x)^{m_x}\in k^\times\) if and only if \(\sum_xm_xg_x=0\).  Equivalently to the second
assertion, \([\Gp(x)]\mapsto(\{tx\}-\frac12)+(U^-)^S\) for \(x\notin\Z\), and \([\Gp(x)]\mapsto0\) for \(x\in\Z\), is a
well-defined isomorphism from the \(\Q\)-vector space spanned by the classes of the numbers \(\Gp(x)\),
\(x\in\Q\cap\Zp\), in \(\Cp^\times/k^\times\) onto \(U^-/(U^-)^S\).
\end{theorem}

\begin{remark}\label{rem:31.3}
Let \(b\) be the matrix with rows \(t\in G\), columns \(1\le j\le N-1\) and entries
\(\langle tj\rangle/N-\frac12\).  Its kernel is the lattice of Koblitz and Ogus \cite[Appendix]{Del79},
the saturation of the lattice of the reflection and multiplication vectors of
Theorem~\ref{thm:31.1}(6) (Lemma~\ref{lem:31.8}; over \(\Q\) this is Kubert's theorem
\cite{Kub79}).  By the theorem of Deligne, Koblitz and Ogus \cite[Appendix by Koblitz and Ogus, theorem
on p.~345]{Del79} and the theorem of Goel \cite[Theorem~1.2]{Goe26} (see also \cite{ZY26,Wan26}, where it is derived from the same period theorem on which Goel's
proof rests), a vector
\(m\) lies in \(\ker b\) if and only if \(\pi^{-\sum_jm_j}\prod_j\Gamma(j/N)^{2m_j}\) is algebraic.  When
\(-1\in\langle p\rangle\) one has \(L_{p,N}=\ker b\).  Otherwise \(L_{p,N}\supsetneq\ker b\), the quotient
\(\Z^{N-1}/L_{p,N}\) has rank \(d-d/f\), and \(L_{p,N}\otimes\Q\) is spanned by \(\ker b\) and the
Gross--Koblitz vectors.  (Indeed \(\ker b\subseteq L_{p,N}\) by \eqref{eq:31.1}; both lattices are
saturated; \(\ker b\) has rank \(N-1-d\) by Lemma~\ref{lem:31.8}, and \(L_{p,N}\) has rank
\(N-1-\rank M_{p,N}=N-1-\dim(S-1)\mathrm{Odd}(G)\) by \eqref{eq:31.1} and the spanning of
\(\mathrm{Odd}(G)\) by the \(B_j\), which Lemma~\ref{lem:31.5} evaluates; the last assertion is the
proof of part~(6) in \S\ref{sec:31.5}.)
\end{remark}

\begin{remark}\label{rem:31.4}
When \(p^a\equiv-1\pmod N\), parts (2) and (3) of Theorem~\ref{thm:31.1} are
\cite[Theorem~2]{Bak26c}, and parts (3), (4) and (2) contain parts (a), (b) and (c) of
Theorem~\ref{thm:27.2}; parts (1), (5) and (6) contain the description of the algebraic monomials and
of the relation ideal in Theorem~\ref{thm:27.2}(d), but not its inclusion
\(2\mathcal L_N^{\rm sat}\subseteq\mathcal L_N\) or the branch formula \eqref{eq:29.2}.  For
every \(p\nmid N\) and every sublist, part (2) is the equality case of the upper bound of
Theorem~\ref{thm:27.3}: there \(W_S\) is spanned by the \((1-P_D)B_j\), and on odd functions
\(S-1=(S-1+P_D)(1-P_D)\), where \(S-1+P_D\) is invertible.  So Theorem~\ref{thm:27.4},
Corollaries~\ref{cor:29.1} and~\ref{cor:30.1} are special cases of Theorem~\ref{thm:31.1},
and by part~(2) the count of \(\dim_\Q W_{S_{\mathcal D}}\) after the proof of Theorem~\ref{thm:27.3} is the
transcendence degree of the sublist \(S_{\mathcal D}\) for every \(p\nmid N\).
\end{remark}

\subsection{Lattices and characters}\label{sec:31.2}

Let \(\mathrm{Odd}(G)\) be the space of rational functions \(\phi\) on \(G\) with \(\phi(-t)=-\phi(t)\),
and \(B_j(t)=\langle tj\rangle/N-\frac12\) for \(N\nmid j\), \(B_j=0\) for \(N\mid j\), as in
Theorem~\ref{thm:27.3}.  Then \(B_j\in\mathrm{Odd}(G)\), \(B_j(tu)=B_{uj}(t)\) for \(u\in G\),
\(SB_j=B_{pj}\), the column of \(b\) indexed by \(j\) is \(B_j\), and
\begin{equation}\label{eq:31.1}
  M_{p,N}[\,\cdot\,,j]=N\,(S-1)B_j .
\end{equation}
The \(B_j\), \(1\le j\le N-1\), span \(\mathrm{Odd}(G)\), of dimension \(d\)
(Section~\ref{sec:29}; \cite[Lemma~8.2]{Bak26c}).  On the odd characters, which form a basis of
\(\mathrm{Odd}(G)\otimes\C\), \(S\) acts by \(\psi\mapsto\psi(p)\psi\).

\begin{lemma}\label{lem:31.5}
\(\dim(S-1)\mathrm{Odd}(G)=\#\{\psi\text{ odd}:\psi(p)\ne1\}\), which is \(d\) if \(-1\in\langle p\rangle\) and
\(d-d/f\) otherwise.
\end{lemma}

\begin{proof}
\(S-1\) acts on the odd character \(\psi\) by \(\psi(p)-1\).  An odd \(\psi\) with \(\psi(p)=1\) is trivial on
\(\langle p\rangle\); there is none if \(-1\in\langle p\rangle\), and otherwise these are the characters of
\(G/\langle p\rangle\), of order \(2d/f\), taking the value \(-1\) at the image of \(-1\), which has order
two; there are \(d/f\) of them.
\end{proof}

\begin{lemma}\label{lem:31.6}
Let \(\Xi\) be the set of odd \(\chi\) with \(\chi^*(\ell)\ne1\) for every prime \(\ell\mid N\) with
\(\ell\nmid f_\chi\).  Then \(\Span\{B_j:j\in G\}\otimes\C=\bigoplus_{\chi\in\Xi}\C\chi\).
\end{lemma}

\begin{proof}
The \(B_j\), \(j\in G\), are the translates of \(B_1\), so their span is, over \(\C\), the sum of the
\(\C\chi\) with \(\widehat{B_1}(\chi)=\sum_{t\in G}\overline{\chi(t)}B_1(t)\ne0\); only odd \(\chi\) occur.
Let \(\chi\) be odd, \(\psi=\overline{\chi^*}\), of conductor \(f_\chi\ge3\), and \(r\) the product of the
primes dividing \(N\) but not \(f_\chi\).  Then
\[
  \widehat{B_1}(\chi)=\frac1N\sum_{\substack{1\le t\le N\\(t,N)=1}}\psi(t)t
  =\sum_{e\mid r}\mu(e)\,\psi(e)\,\frac eN\sum_{u=1}^{N/e}\psi(u)u
  =B_{1,\psi}\prod_{\ell\mid r}\bigl(1-\psi(\ell)\bigr),
\]
by inclusion--exclusion over the primes of \(r\) (as \(\psi(t)=0\) when \((t,f_\chi)>1\)) and because
\(K^{-1}\sum_{u=1}^K\psi(u)u=B_{1,\psi}\) for every multiple \(K\) of \(f_\chi\), such as \(K=N/e\).  As
\(B_{1,\psi}\ne0\) (proof of \cite[Lemma~8.2]{Bak26c}), \(\widehat{B_1}(\chi)\ne0\) exactly for \(\chi\in\Xi\).
\end{proof}

\begin{lemma}\label{lem:31.7}
Let \(\lambda_1,\dots,\lambda_n\in k^\times\) and \(q_1,\dots,q_n\in\Z^r\).  The kernel of
\(\rho\colon k[Y_1,\dots,Y_n]\to k[W_1^{\pm1},\dots,W_r^{\pm1}]\), \(Y_j\mapsto\lambda_jW^{q_j}\), is the
prime ideal generated by the \(Y^{m^+}-\lambda^mY^{m^-}\), \(m\in\Lambda=\{m:\sum_jm_jq_j=0\}\).
\end{lemma}

\begin{proof}
The target is a domain and the binomials lie in the kernel.  Let \(I\) be the ideal they generate.  If
\(u-v\in\Lambda\) and \(c=\min(u,v)\) componentwise, then
\(Y^u-\lambda^{u-v}Y^v=Y^c(Y^{(u-v)^+}-\lambda^{u-v}Y^{(u-v)^-})\in I\).  For \(P=\sum_ua_uY^u\) in the
kernel, choose a representative \(v_C\) of each class \(C\) of exponents modulo \(\Lambda\); then
\(P\equiv\sum_C(\sum_{u\in C}a_u\lambda^{u-v_C})Y^{v_C}\bmod I\), and \(\rho(P)=0\) forces each coefficient
to vanish, since distinct classes give distinct monomials in \(W\).
\end{proof}

If \(\Lambda\) is a subgroup of rank \(s\) of a free abelian group \(Y\) of finite rank, the subfield of
\(\mathrm{Frac}\,k[Y]\) generated over \(k\) by elements \(\lambda_\kappa[\kappa]\), \(\lambda_\kappa\in
k^\times\), for a set of \(\kappa\) generating \(\Lambda\), is \(\mathrm{Frac}\,k[\Lambda]\), of transcendence
degree \(s\).

\begin{lemma}\label{lem:31.8}
Let \(\Lambda_{\rm std}\) be generated by the reflection and multiplication vectors of
Theorem~\ref{thm:31.1}(6).  Then \(\Lambda_{\rm std}\otimes\Q=\ker b\otimes\Q\), so \(\ker b\) is the saturation of \(\Lambda_{\rm std}\), and \(\ker b\) has rank
\(N-1-d\).
\end{lemma}

\begin{proof}
With \(\bar B(y)=\{y\}-\frac12\) for \(y\notin\Z\) and \(\bar B(\Z)=0\), so that \(B_j(t)=\bar B(tj/N)\), one has
\(\sum_{h=0}^{m-1}\bar B(y+h/m)=\bar B(my)\) for all real \(y\): for \(my\notin\Z\) by Hermite's identity
\(\sum_h\lfloor y+h/m\rfloor=\lfloor my\rfloor\), and for \(my\in\Z\) because the points are then the \(i/m\)
modulo \(\Z\).  At \(y=tj/N\), \(t\in G\), and since \(th\) runs over the residues modulo \(m\), this gives
\(\sum_hB_{\langle j+hN/m\rangle}=B_{\langle mj\rangle}\); with \(B_j+B_{N-j}=0\), \(\Lambda_{\rm std}\subseteq\ker b\).
As \(b\) has rank \(d\), it remains to bound by \(d\) the dimension of the space \(D\) of odd functions
\(\phi\) on \((1/N)\Z/\Z\) with \(\phi(0)=0\) and \(\sum_{h<m}\phi(x+h/m)=\phi(mx)\) for \(m\mid N\), \(m\ge2\),
\(x\ne0\), which is the space of linear forms vanishing on \(\Lambda_{\rm std}\).  It is \(G\)-stable;
\(D_\psi=0\) for even \(\psi\).  For odd \(\psi\) of conductor \(F\) and \(\phi\in D_\psi\), \(\phi\) is
determined on the points of exact order \(M\) by \(c_M=\phi(1/M)\), and \(c_M=0\) unless \(F\mid M\).  For
\(F\mid M'\), \(\ell\) prime, \(\ell M'\mid N\), the relation with \(m=\ell\) at \(x=1/(\ell M')\) reads
\(\ell c_{\ell M'}=c_{M'}\) if \(\ell\mid M'\), and \((\ell-1)c_{\ell M'}=(1-\psi(\tilde\ell))c_{M'}\) with
\(\tilde\ell\equiv\ell^{-1}\pmod{M'}\) if \(\ell\nmid M'\).  So \(\phi\) is determined by \(c_F\), \(\dim D_\psi\le1\), and
\(\dim D\le d\).
\end{proof}

\subsection{The Fermat Jacobian and its Frobenius}\label{sec:31.3}

Let \(I_N\) be the set of pairs \((a,b)\) with \(1\le a,b\le N-1\), \(a+b\ne N\), and use the classes
\(\omega_{a,b}\) of Section~\ref{sec:29}: they form a basis of \(H^1_\dR\) of the Fermat curve
\(X_N\colon x^N+y^N=1\), \([u]^*\omega_{a,b}=\zeta^a\zeta'^b\omega_{a,b}\) for \([u](x,y)=(\zeta x,\zeta'y)\),
and \(\omega_{a,b}\in\Fil^1\) exactly when \(a+b<N\).  For \((a,b)\in I_N\) put
\((a',b')=(\langle pa\rangle,\langle pb\rangle)\), which lies in \(I_N\).  Let \(F_p\) be the linear
crystalline Frobenius of \(X_N\) over \(\Zp\), carried to de Rham cohomology over \(\Qp\) by the comparison
of Berthelot and Ogus.  By \cite[Proposition~8.3]{Bak26c} and \eqref{eq:29.1}, \(F_p\omega_{a,b}=f_{a,b}\omega_{a',b'}\) with
\begin{equation}\label{eq:31.2}
  [f_{a,b}]=[\Gp(\langle a'+b'\rangle/N)]-[\Gp(a'/N)]-[\Gp(b'/N)]\quad\text{in }\mathcal V=\Cp^\times/k^\times .
\end{equation}

Let \(A\) be the Jacobian of \(X_N\otimes k\), of dimension \(g=(N-1)(N-2)/2\), with \(H^1(A)=H^1(X_N)\) by
an Abel--Jacobi map with base point \((1:0:1)\), and let \(\mathcal A\) be the Jacobian of \(X_N\) over
\(\Z_{(p)}\), an abelian scheme.  The joint eigenspaces of the \([u]_*\) on \(V_B\otimes k\) are lines
\(L_{a,b}\), \((a,b)\in I_N\), on which \([u]_*\) acts by \(\zeta^a\zeta'^b\); let \(\mathcal D\) be the torus acting
by scalars on them, with characters \(e_{a,b}\), and put
\(F_{a,b}(t)=1\) if \(\langle ta\rangle+\langle tb\rangle<N\) and \(F_{a,b}(t)=0\) otherwise (\(t\in G\)).

\begin{lemma}\label{lem:31.9}
\(G_{A,k}\) is a subtorus of \(\mathcal D\), and \(\sum n_{a,b}e_{a,b}\) is trivial on \(G_{A,k}\) if and only if
\(\sum n_{a,b}F_{a,b}(t)=0\) for every \(t\in G\).  Hence
\(\varepsilon\colon X^*(G_{A,k})\otimes\Q\to\Q^G\), \(e_{a,b}|_{G_A}\mapsto F_{a,b}\), is well defined and
injective.
\end{lemma}

\begin{proof}
The \([u]\) are endomorphisms of \(A\), so \(G_A\) commutes with them and \(G_{A,k}\subseteq\mathcal D\).  The
\(\Q\)-algebra \(E\) generated by the \([u]_*\) has \(E\otimes k\) equal to the diagonal algebra in the lines
\(L_{a,b}\), so its centralizer \(T_E\) is a \(\Q\)-torus with \(T_{E,k}=\mathcal D\), and \(G_A\) is the
smallest \(\Q\)-subtorus of \(T_E\) containing the Hodge cocharacter \(\mu\), whose conjugates span its
cocharacters \cite[I, Example~3.7, pp.~46--47]{DMOS82} (in the revised text \cite[Example~3.7,
pp.~25--26]{DelRev}), \cite[Definition~4.4 and Corollary~4.7,
p.~36]{MilCM}, as in \S\ref{sec:17.3}.  With \(\mu(z)\) acting by \(z\) on \(V^{-1,0}\), \(\mu\) is
\((a,b)\mapsto F_{a,b}(1)\), because \(L_{a,b}\) pairs with \(\omega_{a,b}\); and
\(\sigma\in\Gal(k/\Q)\) with \(\sigma(\zeta)=\zeta^t\) maps the embedding \(\iota_{a,b}\colon[u]_*\mapsto\zeta^a\zeta'^b\)
of \(E\) to \(\iota_{ta,tb}\).  So the conjugates of \(\mu\) are \((a,b)\mapsto F_{a,b}(t)\), \(t\in G\), and a
character of \(\mathcal D\) is trivial on \(G_{A,k}\) exactly when it pairs to zero with all of them.
\end{proof}

\subsection{The readings and the proof of parts (1)--(5)}\label{sec:31.4}

Let \(\pi\) be the Frobenius endomorphism of \(\mathcal A\otimes\F_p\) relative to \(\F_p\), an element of
\(\mathcal S_A\) (\S\ref{sec:13.2}), let \(\omega^\vee_{a,b}\) be the basis of \(V_\dR\) dual to the
\(\omega_{a,b}\), and let \(\xi_{a,b}\) be the \(k\)-linear form on \(\End(V_\dR)\) sending \(X\) to the
coefficient of \(\omega^\vee_{a,b}\) in \(X\omega^\vee_{a',b'}\).

\emph{The coefficients are readings.}  Over \(\F_p\) the Frobenius endomorphism is the absolute Frobenius,
so \(\pi^*=F_p\) on \(H^1_\crys(\mathcal A\otimes\F_p/\Zp)=H^1_\crys(X_N\otimes\F_p/\Zp)\), and the action of
\(\pi\) on \(V_\crys\) is its transpose (\S\ref{sec:13.1}).  As \(c_A\) is the dual of the
comparison of Berthelot and Ogus, \(c_A^{-1}\pi c_A\) is the transpose of the operator
\(\omega_{a,b}\mapsto f_{a,b}\omega_{a',b'}\), and
\(f_{a,b}=\xi_{a,b}(c_A^{-1}\pi c_A)\) is a reading of \(\pi\) (\S\ref{sec:13.2}).

\emph{Their shape.}  Work in the frames of Proposition~\ref{prop:15.29}, carried to \(A\) by the first paragraph
of the proof of Theorem~\ref{thm:13.2} in Section~\ref{sec:20} (``Passage to the original variety'').  In
them the Hodge endomorphisms \([u]_*\) and the special endomorphisms \([\bar u]\) have the same matrices \(R_u\)
(the paragraph after Proposition~\ref{prop:15.29}): the special component of the Hodge tensor \([u]_*\) is the
special tensor of \([\bar u]\), because its \(\ell\)-adic class is the specialization of the action of \([u]\) on
\(V_\ell\), which is the action of \([\bar u]\), and \(\ell\)-adic classes determine special tensors
(Definition~\ref{def:15.27}(ii)), as in \S\ref{sec:17.2}.  Let \(v_{a,b}\in k^{2g}\) be the coordinate
vector of \(\omega^\vee_{a,b}\); in each of the three frames it spans the line on which the \(R_u\) act by
\(\zeta^a\zeta'^b\), so \(Tv_{a,b}=e_{a,b}(T)v_{a,b}\) for \(T\in G_A(k)\) by Lemma~\ref{lem:31.9}.

On \(X_N\otimes\Fpbar\) one has \(\mathrm{Fr}\circ[\bar u]=[\bar u^p]\circ\mathrm{Fr}\), with
\(\bar u^p=(\bar\zeta^p,\bar\zeta'^p)\) and \(\mathrm{Fr}(x,y)=(x^p,y^p)\), so \(\pi[\bar u]=[\bar u^p]\pi\) in
\(\mathcal S_A\), and \(\pi^0[\bar u]^0=[\bar u^p]^0\pi^0\) (Definition~\ref{def:15.27}(i); composition of
endomorphisms is composition of their tensors, \S\ref{sec:13.2}).  The operator \([\bar u^p]^0=R_{u^p}\)
acts on \(v_{c,d}\) by \(\zeta^{pc}\zeta'^{pd}\), and \([\bar u]^0v_{a',b'}=\zeta^{a'}\zeta'^{b'}v_{a',b'}\); so
\(\pi^0v_{a',b'}\) lies in the joint eigenspace of the \(R_{u^p}\) for the character \(\zeta^{a'}\zeta'^{b'}\), which
is the line of \(v_{a,b}\), because \((pc,pd)\equiv(a',b')\) forces \((c,d)=(a,b)\).  Hence
\(\pi^0v_{a',b'}=\varphi_{a,b}v_{a,b}\), with \(\varphi_{a,b}\in k\) since special tensors have coordinates in \(k\)
(Proposition~\ref{prop:15.29}(b)), and \(\varphi_{a,b}\ne0\) since \(\pi\) is invertible in \(\mathcal S_A\) and the
identity has the identity matrix.  For \(T\in G_A(k)\),
\(T^{-1}\pi^0Tv_{a',b'}=e_{a',b'}(T)\,T^{-1}(\varphi_{a,b}v_{a,b})=\varphi_{a,b}\,e_{a',b'}(T)\,e_{a,b}(T)^{-1}\,v_{a,b}\), so
\[
  \xi_{a,b}\bigl(T^{-1}\pi^0T\bigr)=\varphi_{a,b}\,\chi_{a,b}(T),\qquad\chi_{a,b}:=(e_{a',b'}-e_{a,b})|_{G_A}.
\]
For the list \(\mathfrak z=(f_{a,b})_{(a,b)\in I_N}\) of readings, therefore,
\(\mathfrak z(T)=(\varphi_{a,b}\chi_{a,b}(T))\) for \(T\in G_A(k)\), and \(\mathfrak z=\mathfrak z(x)\)
(Proposition~\ref{prop:15.29}(c)).  As \(G_A(k)\) is dense in the torus \(G_{A,k}\), the last sentence of
Theorem~\ref{thm:13.2}(c) gives:
\begin{equation}\label{eq:31.3}
  P\bigl((f_{a,b})\bigr)=0\iff P\bigl((\varphi_{a,b}[\chi_{a,b}])\bigr)=0\text{ in }k[X^*(G_{A,k})]
  \qquad\bigl(P\in k[Z_{a,b}]\bigr).
\end{equation}
In particular \(\prod f_{a,b}^{n_{a,b}}\in k^\times\) if and only if \(\sum n_{a,b}\chi_{a,b}=0\), by the linear
independence of group elements.

\emph{The gamma classes.}  Let \(\mathcal B\subseteq\mathcal V\) be generated by the \([f_{a,b}]\) and
\(\mathcal G\) by the \([\Gamma_j]\), \(\Gamma_j=\Gp(j/N)\).  By \eqref{eq:31.3},
\(\theta\colon\mathcal B\to X^*(G_{A,k})\), \([\prod f^n]\mapsto\sum n\chi_{a,b}\), is well defined and injective, and
\(\mathcal B\subseteq\mathcal G\) by \eqref{eq:31.2}.  Let \(1\le j\le N-1\) and \(N'=N/(j,N)\).  If \(N'=2\),
then \([\Gamma_j]=0\) by reflection.  If \(N'\ge3\), summing \eqref{eq:31.2} over the pairs
\((a',b')=(j,\langle kj\rangle)\in I_N\), \(1\le k\le N'-2\), and using \([\Gamma_{N-j}]=-[\Gamma_j]\) gives
\(-N'[\Gamma_j]\in\mathcal B\).  So \(N\mathcal G\subseteq\mathcal B\), \(\theta\) extends to an injective
\(\theta_\Q\colon\Q\mathcal G\to X^*(G_{A,k})\otimes\Q\), and the same telescoping shows that a family
\((\delta_j)\) in a \(\Q\)-vector space with \(\delta_j+\delta_{N-j}=0\) and
\(\delta_{\langle a'+b'\rangle}=\delta_{a'}+\delta_{b'}\) on \(I_N\) vanishes.  Put \(\gamma_j=\theta_\Q[\Gamma_j]\) and
\(h_j(t)=(\langle tj\rangle-\langle p^{-1}tj\rangle)/N\).  Since
\(F_{c,d}(t)=1+(\langle t(c+d)\rangle-\langle tc\rangle-\langle td\rangle)/N\) on \(I_N\), one has
\(\varepsilon(\chi_{a,b})=F_{a',b'}-F_{a,b}=h_{\langle a'+b'\rangle}-h_{a'}-h_{b'}\), and both
\((\varepsilon(\gamma_j))\) and \((h_j)\) satisfy the reflection relation; hence
\begin{equation}\label{eq:31.4}
  \varepsilon(\gamma_j)=h_j,\qquad Nh_j(pt)=M_{p,N}[t,j].
\end{equation}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:31.1}}, parts \textup{(1)--(5)}]
(1) \(\prod\Gamma_j^{m_j}\in k^\times\) iff \(\sum m_j[\Gamma_j]=0\) iff \(\sum m_j\gamma_j=0\) iff \(\sum m_jh_j=0\) iff
\(M_{p,N}m=0\), by \eqref{eq:31.4} and the injectivity of \(\theta_\Q\) and \(\varepsilon\).

(2) By \eqref{eq:31.3}, \(f_{a,b}\mapsto\varphi_{a,b}[\chi_{a,b}]\) is an isomorphism of \(k[f_{a,b}]\) onto a
subalgebra of \(k[X^*(G_{A,k})]\), extending to fraction fields.  Each \(\Gamma_j^N\) is an element of
\(k^\times\) times a Laurent monomial in the \(f_{a,b}\) whose image has class \(N\gamma_j\), so
\(\trdeg_kk(\Gamma_j:j\in J)=\rank\{\gamma_j:j\in J\}=\dim\Span\{h_j:j\in J\}\), the rank of the \(J\)-columns of
\(M_{p,N}\).

(3) By (2), \eqref{eq:31.1} and the spanning of \(\mathrm{Odd}(G)\) by the \(B_j\), the degree is
\(\dim(S-1)\mathrm{Odd}(G)\); apply Lemma~\ref{lem:31.5}.

(4) By (2) and \eqref{eq:31.1} it is \(\dim(S-1)\Span\{B_j:j\in G\}=\#\{\chi\in\Xi:\chi(p)\ne1\}\), by
Lemma~\ref{lem:31.6}.

(5) \(\mathcal G\) is free of rank \(r=\#\{\chi\text{ odd}:\chi(p)\ne1\}\).  For monomials \(w_1,\dots,w_r\) in the
\(\Gamma_j\) whose classes form a basis, \(\Gamma_j=\lambda_jw^{q_j}\) with \(\lambda_j\in k^\times\), the \(w_i\)
are algebraically independent by (3), and Lemma~\ref{lem:31.7} gives the ideal, with
\(\sum m_jq_j=0\) iff \(m\in L_{p,N}\) by (1) and \(\lambda^m=\lambda(m)\).  \(L_{p,N}\) is a kernel, hence
saturated; extending \(\lambda\) to \(\Z^{N-1}\to k^\times\) (divisibility) with values \(\rho_j\), the
substitution \(Y_j=\rho_jY'_j\) gives the lattice ideal.  For a sublist \(J\) the same argument with the
classes \([\Gamma_j]\), \(j\in J\), and (2) gives the generators \(m\in L_{p,N}\) supported on \(J\).
\end{proof}

\subsection{Part (6), all denominators, and the classical relations}\label{sec:31.5}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:31.1}(6)}]
Let \(\Lambda\) be generated by the listed vectors.  By \eqref{eq:31.1}, \(M_{p,N}=N(S-1)b\); the
reflection and multiplication vectors lie in \(\ker b\) (Lemma~\ref{lem:31.8}) and a Gross--Koblitz vector
satisfies \(\sum_{i<f_j}(S-1)B_{p^ij}=B_{p^{f_j}j}-B_j=0\); so \(\Lambda\subseteq L_{p,N}\).  For \(m\in L_{p,N}\),
\(w=bm\) is odd and \(S\)-invariant.  With \(\mathsf A=\sum_{i<f}S^i\), \(\mathsf A(\mathrm{Odd}(G))\) is the space of
\(S\)-invariant odd functions, and \(b\mathbf 1_O=(|O|/f)\mathsf AB_{j_0}\) for the \(p\)-orbit \(O\) of \(j_0\); as
the \(B_{j_0}\) span \(\mathrm{Odd}(G)\), some \(g\) in the \(\Q\)-span of the Gross--Koblitz vectors has \(bg=w\),
and \(m-g\in\ker b\otimes\Q=\Lambda_{\rm std}\otimes\Q\).  So \(L_{p,N}\) is the saturation of \(\Lambda\).  Since
\(L_{p,N}\) is saturated and \(\Lambda\otimes\Q=L_{p,N}\otimes\Q\), the index \([L_{p,N}:\Lambda]\) is the order of the
torsion subgroup of \(\Z^{N-1}/\Lambda\), the product of the invariant factors of the integer matrix whose rows are
the listed generators.  For \((N,p)=(21,31)\), where \(p\equiv10\pmod{21}\), this matrix has rank \(15\) and a
single invariant factor \(2\) different from~\(1\); for \((N,p)=(55,89)\), where \(p\equiv34\pmod{55}\), it has
rank \(44\) and invariant factors \(2,2\) different from~\(1\).  So the indices are \(2\) and \(4\); the
computation is exact.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:31.2}}]
For \(x\in\Q\cap\Zp\), \(\Gp(x)\doteq\Gp(\{x\})\) by the functional equation, and \(g_x=g_{\{x\}}\).  For a common
denominator \(M\) of \(X\), prime to \(p\): if \(M\le2\) both sides are trivial; if \(M\ge3\), \(\Gp(x)\doteq\Gp(j_x/M)\)
with \(j_x=M\{x\}\), and \(g_x\) is the pull-back of \(M^{-1}\) times the column \(j_x\) of \(M_{p,M}\) (zero if
\(j_x=0\)), so the first two assertions are parts (2) and (1) of Theorem~\ref{thm:31.1} at level \(M\).  Hence
\([\Gp(x)]\mapsto g_x\) is an injective linear map with image \(\Span\{g_x\}=(S-1)U^-\), as
\(g_x=(S-1)(\{tx\}-\frac12)\) for \(x\notin\Z\); and \(S-1\) induces \(U^-/(U^-)^S\cong(S-1)U^-\), compatibly with these maps.
\end{proof}

\begin{remark}\label{rem:31.10}
The inclusion \(\Lambda\subseteq L_{p,N}\), read for the values of \(\Gp\), is classical: the relations hold by
the reflection formula, the distribution relations of Section~\ref{sec:29} and the Gross--Koblitz
formula \cite[Theorem~1.7, p.~571]{GK79} (for odd \(p\)) and \cite[Theorem~4, p.~168]{Rob01} (for every \(p\),
including \(p=2\); ``valid for all primes'', \cite[p.~157]{Rob01}).  So the span of the classes
\([\Gamma_j]\), \(j\in J\), has dimension at most the rank of the \(J\)-columns of \(M_{p,N}\); as a power of each
\(\Gamma_j\) is an element of \(k^\times\) times a Laurent monomial in numbers representing a basis of that span, the
inequalities \(\le\) in parts (2) and (3) hold without Theorem~\ref{thm:13.2}.
\end{remark}

\begin{remark}[The Frobenius determinant]\label{rem:31.11}
A second proof of the lower bounds in Theorem~\ref{thm:31.1} can be given as follows.  Let $p\nmid N$.  For
integers $a,b$ with $a,b,a+b\not\equiv0\pmod N$ let $V_{a,b}\subset H^1_\dR(X_N/\Qbar)$ be the line on which
$(\zeta,\zeta')\in\mu_N\times\mu_N$ acts by pull-back through $\zeta^a\zeta'^b$; it is spanned by
$\omega_{\langle a\rangle,\langle b\rangle}$, which is holomorphic if and only if $\langle a\rangle+\langle b\rangle<N$.
For $a\not\equiv0$ put $V_a=\bigoplus_{b\not\equiv0,-a}V_{a,b}$, of dimension $N-2$.  Since $X_N$ has a smooth
model over $\Zp$, the $p$-power Frobenius $\pi$ of the reduction of $\mathrm{Jac}(X_N)$ is an endomorphism
defined over $\F_p$, and the comparison isomorphism carries it to the $\Qp$-linear crystalline Frobenius
$F_p$, which maps $V_a$ onto $V_{pa}$.  For $1\le j<N$ put $a_j=\langle-p^{-1}j\rangle$.  Then, with
determinants taken in $\Qbar$-rational bases,
\[
  \det\bigl(F_p\colon V_{a_j}\to V_{-j}\bigr)\in\Qbar^{\times}\,\Gp(j/N)^N .
\]
In this remark $H^1$ carries the pull-back action, and $\mu_t$ ($t\in(\Z/N\Z)^\times$) denotes the conjugate
of the Hodge cocharacter that acts by $u$ on $V_{a,b}$ if $\langle ta\rangle+\langle tb\rangle<N$ and trivially
otherwise; with the covariant action on $V_\dR=(H^1_\dR)^\vee$ of \S\ref{sec:13.1}, the readings of
$\pi$ are the entries of the transposed matrix, the same numbers, and the exponent below changes at most by a
sign, which changes no kernel and no rank.  The Mumford--Tate group $G_A$ of $\mathrm{Jac}(X_N)$ is diagonal in
the basis $(\omega_{a,b})$ (Lemma~\ref{lem:31.9}), so in the frames of Proposition~\ref{prop:15.29}, carried to $A$ as in \S\ref{sec:31.4}, the function
$T\mapsto\det(T^{-1}\pi^0T\colon V_{a_j}\to V_{-j})$ on $G_A$, whose value at the comparison point is the
determinant above, is a nonzero constant times the character $T\mapsto\det(T|_{V_{a_j}})/\det(T|_{V_{-j}})$.
On $\mu_t$ this character is $u\mapsto u^{-M_{p,N}[p^{-1}t,\,j]}$.

Indeed, by \cite[Proposition~8.3]{Bak26c} and \eqref{eq:29.1}, $F_p\,\omega_{a,b}=f_{a,b}\,\omega_{a',b'}$ with
$(a',b')=(\langle pa\rangle,\langle pb\rangle)$ and
$f_{a,b}\in\Qbar^{\times}\Gp(\langle a'+b'\rangle/N)/(\Gp(a'/N)\Gp(b'/N))$.  For $a=a_j$ one has $a'=N-j$; as
$b$ runs over the residues $b\not\equiv0,-a_j$, the residue $b'$ runs over the nonzero residues other than
$j$, and $\langle a'+b'\rangle$ over those other than $N-j$.  So
$\prod_bf_{a_j,b}\in\Qbar^{\times}\Gp(j/N)\,\Gp(1-j/N)^{1-N}=\Qbar^{\times}\Gp(j/N)^N$ by the reflection
formula.  For the weight, $\mu_t$ acts by $u$ on exactly $N-1-\langle ta\rangle$ of the lines of $V_a$, so the
exponent is $(N-1-\langle ta_j\rangle)-(N-1-\langle-tj\rangle)=\langle p^{-1}tj\rangle-\langle tj\rangle
=-M_{p,N}[p^{-1}t,j]$.  Applying Theorem~\ref{thm:13.2}\textup{(c)} to the entries of $T^{-1}\pi^0T$ and restricting to
the product of the $\mu_t$ turns every algebraic relation among the numbers $\Gp(j/N)^N$ into a relation among
these characters, which gives the lower bounds of Theorem~\ref{thm:31.1}.
\end{remark}

\section{Two CM types on one formal comparison graph}
\label{sec:32}

\begin{proof}[Rank proof of Theorem~\ref{thm:27.4}]
If \(p\equiv11\pmod{12}\), then \(p\) has order two and
acts by \(-1\) on \(G_{12}\), so \(P_D B_j=0\) by oddness.
In the order \(1,5,7,11\) on \(G_{12}\), the two columns are
\[
 b_3=B_3=\tfrac14(-1,-1,1,1),\qquad
 b_4=B_4=\tfrac16(-1,1,-1,1).
\]
The first two rows give a determinant of \(-1/12\). Theorem
\ref{thm:27.3} gives rank two over \(k\), and adjoining \(k\)
is algebraic over \(\Q\). The same two columns also give
rank two directly by \cite[Theorem~2]{Bak26c}.
\end{proof}

The rest of this section gives a second proof, by a common crystalline comparison graph.
We first prove a criterion in the generality in which the argument works, and then apply
it to the two CM curves.  In this section \(l\) denotes an integer scale, \(e\) a fibre
degree and \(m,n\) jet orders; these letters are local to the section.

\subsection{The setting and the criterion}\label{sec:32.1}

Let \(p>2\) (this is used only in Lemma~\ref{lem:32.1}), and let \(E,E'\) be elliptic
curves over \(\Q\) with good reduction at \(p\)
which are not isogenous over \(k\).  Let \(\OO=W(\kappa)\) be a finite unramified extension
of \(\Z_p\), and use the smooth proper models of \(E,E'\) over \(\Z_p\), base-changed to
\(\OO\).  In each of \(H=H^1_{\dR}(E/k)\) and \(H'=H^1_{\dR}(E'/k)\) fix an algebraic basis
whose first vector spans \(\mathrm{Fil}^1\).
Put \(U=\Pic^{\nabla,0}(E)\), \(U'=\Pic^{\nabla,0}(E')\), \(A=\Pic^0(E)\), \(A'=\Pic^0(E')\), and
\[
 G=U\times U\times U',\qquad \mathbf A=A\times A\times A',\qquad
 0\longrightarrow W\longrightarrow G\longrightarrow\mathbf A\longrightarrow0,\quad
 W\simeq\Ga^3 .
\]
We use the following facts on universal vector extensions.  The universal vector extension
of an abelian scheme exists over any base, with vector kernel the invariant differentials of
the dual, compatibly with base change \cite[I, \S\S1.8--1.9]{MM74}, see
\cite[Theorem~2.2.1(1)]{Cai12}; it represents rigidified extensions by \(\Gm\) of the dual
\cite[I, \S2.6 and Proposition~2.6.7]{MM74}, see \cite[Proposition~2.2.2]{Cai12}; in terms of
line bundles, the universal vector extension of the dual is the group \(\Pic^{\natural}\) of
rigidified degree-zero line bundles with integrable connection
\cite[(2.1), Th\'eor\`emes~(2.1.2) and~(2.2.1), pp.~7--8]{Lau96}; and its Lie
algebra is the first de Rham cohomology of the dual \cite[p.~1380 and Theorem~2.2(i)]{Col98}.
For an elliptic curve the dual is the curve itself, \(U\) is the universal vector extension
of \(A\), \(\Lie U=H^1_{\dR}(E)\), and the extension class identifies \(W_E^\vee\) with
\(H^1(E,\OO_E)\); for a product the extension classes give an isomorphism
\(W^\vee\cong H^1(\mathbf A,\OO)\), since a product of universal extensions is universal for
the product.

\begin{ingredient}[Pullback on the completed Picard schemes]\label{lem:32.1}
Let \(\mathcal C_1,\mathcal C_2\) be smooth proper curves over \(\OO\), each with a section,
and let \(h\colon C_{2,0}\to C_{1,0}\) be a morphism of their special fibres respecting the
sections.  Since \(p>2\), there is an integral formal homomorphism of the \(p\)-adic
completions
\[
 \widehat h^*\colon\widehat{\Pic^{\nabla,0}(\mathcal C_1)}\longrightarrow
 \widehat{\Pic^{\nabla,0}(\mathcal C_2)}
\]
which reduces to \(h^*\) on special fibres and whose characteristic-zero differential is
crystalline pullback on \(H^1\).
\end{ingredient}
\begin{proof}
\emph{(i) Local lifts.} Choose an affine cover \((V_\alpha)\) of \(\mathcal C_2\) by formally
smooth affine charts, refined so that the image of \(V_{\alpha,0}\) under \(h\) lies in an
affine chart of \(\mathcal C_1\) with an \'etale coordinate \(x\).  By formal smoothness,
\(h|_{V_{\alpha,0}}\) lifts to morphisms \(\tilde h_\alpha\colon\widehat V_\alpha\to
\widehat{\mathcal C_1}\) of \(p\)-adic formal schemes; the lifts need not agree on overlaps.

\emph{(ii) Taylor isomorphisms.}  Let \((\mathcal L,\nabla)\) be a line bundle with relative
connection on \(\mathcal C_1\times_\OO\mathcal S\) for a \(p\)-adic formal scheme
\(\mathcal S\) flat over \(\OO\); for curves the connection is integrable.  On
\(V_\alpha\cap V_\beta\) put \(\Delta=\tilde h_\beta^*x-\tilde h_\alpha^*x\), which is divisible
by \(p\), since the two lifts agree modulo \(p\).  The Taylor series
\[
 \chi_{\alpha\beta}=\sum_{j\ge0}\frac{\Delta^j}{j!}\,\tilde h_\alpha^*\bigl(\nabla_{\partial_x}^{\,j}\bigr)
 \colon\tilde h_\alpha^*\mathcal L\longrightarrow\tilde h_\beta^*\mathcal L
\]
has integral coefficients tending to zero \(p\)-adically, since
\(v_p(\Delta^j/j!)\ge j-(j-1)/(p-1)\), which tends to infinity for \(p>2\).  No
quasi-nilpotence of \(\nabla\) is needed, because only lifts of the same map are compared.
The divided powers are legitimate since \(\mathcal C_1\times\mathcal S\) is flat over \(\OO\).

\emph{(iii) Cocycle and horizontality.}  The Taylor isomorphisms of an integrable connection
satisfy \(\chi_{\beta\gamma}\chi_{\alpha\beta}=\chi_{\alpha\gamma}\) and \(\chi_{\alpha\alpha}=1\),
and are horizontal for the pulled-back connections; over the rational ring these are the
binomial identities for shifts \cite[(2.10)]{BO83}, and the integral series converge on the
completion, so the identities hold integrally.

\emph{(iv) Gluing at each level.}  Over \(\OO/p^n\) the series are finite sums.  Gluing the
\(\tilde h_\alpha^*(\mathcal L,\nabla)\) by the \(\chi_{\alpha\beta}\) gives a line bundle with
connection on \(\mathcal C_2\times\mathcal S_n\), where \(\mathcal S_n=\mathcal S\otimes
\OO/p^n\).  Another choice of lifts gives a canonically isomorphic object, by the same Taylor
isomorphisms.  Rigidify it by tensoring with the inverse of its fibre along the section.

\emph{(v) Representability.}  Apply (ii)--(iv) to the universal rigidified object over
\(\mathcal C_1\times\Pic^{\nabla,0}(\mathcal C_1)\).  At each level \(\OO/p^n\) the glued
rigidified object is classified by a morphism to \(\Pic^{\nabla,0}(\mathcal C_2)\), since the
latter represents rigidified line bundles with connection, equivalently rigidified
extensions, over every base \cite[Proposition~2.2.2]{Cai12}.  The morphisms are compatible
under restriction in \(n\), giving a morphism of \(p\)-adic formal schemes
\(\widehat h^*\).  Modulo \(p\) all lifts are \(h\), so \(\widehat h^*\) reduces to \(h^*\).

\emph{(vi) The group law and the differential.}  The iterated Leibniz rule gives
\(\chi(\mathcal L\otimes\mathcal L')=\chi(\mathcal L)\otimes\chi(\mathcal L')\), compatibly with
the gluing and the rigidification, so \(\widehat h^*\) respects tensor products and is a
homomorphism.  At the trivial bundle, a dual-number deformation is given by the degree-one
de Rham cocycle of its transition functions and connection forms; its pullback is given by
the local lifts, with the linearized Taylor homotopies on overlaps.  This is the
Berthelot--Ogus local-lift description of crystalline pullback
\cite[(2.4.4)--(2.4.5), p.~170]{BO83} on \(H^1_{\dR}=H^1_{\cris}[1/p]\), and identifies the
characteristic-zero differential with crystalline pullback on \(\Lie=H^1_{\dR}\).
\end{proof}

Let \(B=\im([p]\colon U_0\to U_0)_{\rm red}\), where \(U_0\) is the special fibre of the
integral \(U\).
\begin{ingredient}\label{lem:32.2}
\(B\) is a smooth proper connected curve subgroup of \(U_0\), and its map to \(A_0\) is an
isogeny.
\end{ingredient}
\begin{proof}
In characteristic \(p\), multiplication by \(p\) kills the vector kernel
\(W_{E,0}\simeq\Ga\) of \(U_0\to A_0\), so it factors through \(A_0\).  Its composite back to
\(A_0\) is multiplication by \(p\) on that elliptic curve, an isogeny.  Its image is
therefore one-dimensional and proper.  The reduced image is a smooth connected subgroup over
the perfect field.
\end{proof}

Let \(\psi_1\colon\widehat U_B\to\widehat U\) and \(\psi_2\colon\widehat U_B\to\widehat{U'}\) be
integral formal homomorphisms on the completion of \(U\) along \(B\), whose
characteristic-zero differentials are, in the fixed bases, matrices \(T\) and \(M'\), with
\(T\) antidiagonal, \(T_{12}T_{21}\ne0\), and \(M'\) invertible.  Let \(a'\) and \(b'\) be
integral formal parameters of the formal groups of \(U\) and \(U'\) at the identity,
\(\epsilon(a')\) and \(\epsilon(b')\) the corresponding points, and
\begin{equation}\label{eq:32.1}
 \Psi(u,a',b')=\bigl(u,\ \psi_1(u)+\epsilon(a'),\ \psi_2(u)+\epsilon(b')\bigr).
\end{equation}
In characteristic-zero Lie coordinates \(x\), \(a=\log\epsilon(a')\), \(b=\log\epsilon(b')\) at
the origin, \(\Psi\) is
\begin{equation}\label{eq:32.2}
 (x,a,b)\longmapsto\bigl(\exp x,\ \exp(Tx+a),\ \exp(M'x+b)\bigr),
\end{equation}
with the formal group exponentials, since a homomorphism of formal groups is linear in
logarithmic coordinates.  Write \(\theta=(T,M')\in\Cp^8\) for the parameter in the fixed
bases, and \(\Omega\) for the locus of parameters with \(T_{11}=T_{22}=0\),
\(T_{12}T_{21}\ne0\) and \(\det M'\ne0\).

\begin{proposition}[Three-factor criterion]\label{prop:32.3}
In this setting, \(\theta\) is not algebraic.  If moreover the \(k\)-Zariski closure of
\(\theta\) lies in \(\{T_{11}=T_{22}=0\}\), then \(\trdeg_kk(\theta)\ge2\).
\end{proposition}

The proof occupies Sections~\ref{sec:32.2}--\ref{sec:32.5}.  Constants
depend only on \(E,E'\), the bases, \(\psi_1,\psi_2\) and the compactification, and not on
the scale \(l\), the degree \(e\), the orders \(m,n\), the thickness \(s\) or the subgroups
\(H\) below.

\subsection{The section spaces and their arithmetic cost}\label{sec:32.2}

Compactify each additive torsor \(U,U'\) by its projective-line bundle \(\overline U\), with
section at infinity, and write \(\rho\) for the projection of the product \(\overline G\) to
\(\mathbf A\) and \(F\) for the sum of the three infinity divisors.  Choose a fixed ample
exterior-product bundle \(\mathsf L=\mathsf L_1\boxtimes\mathsf L_2\boxtimes\mathsf L_3\) on
\(\mathbf A\), each factor of degree at least two, and put
\(\mathcal M_e=\rho^*\mathsf L\otimes\OO(eF)\).  On each factor the infinity section is nef
and has trivial normal bundle, since the transition functions are translations on the
affine fibre; with the positive base class the resulting line bundle is ample, and the
product formula gives \(c_1(\mathcal M_e)^6=720\,d_1d_2d_3\,e^3\), \(d_i=\deg\mathsf L_i\);
in particular \(c_1(\mathcal M_e)^6\ll e^3\).

On a single elliptic factor \(U_\flat\to A_\flat\) with base bundle \(\mathsf L_\flat\), choose
additive coordinates \(t_i\) in affine charts. Their transition cocycle \(t_i-t_j=g_{ij}\)
represents the nonzero torsor class in \(H^1(\OO)\), by universality. Choose an invariant
derivation \(D\) projecting to a nonzero invariant derivation \(\partial\) of \(A_\flat\); the
local derivatives \(Dt_i\) are regular base functions, by invariance under vertical
translation. The logarithmic derivatives of the transition functions \(\lambda_{ij}\) of
\(\mathsf L_\flat\), paired with \(\partial\), represent its first Chern class, a nonzero class in
the one-dimensional \(H^1(\OO)\) since \(\deg\mathsf L_\flat>0\) in characteristic zero. So
there are a nonzero algebraic scalar \(c\) and regular base functions \(b_i\) with
\(-c\,g_{ij}=b_i-b_j+\partial\log\lambda_{ij}\), and then the operators
\(\mathscr D_i=D+ct_i+b_i\) glue to an operator \(\mathscr D\) on \(\rho^*\mathsf L_\flat\). The
iterates of a fixed nonzero base section \(s_0\) have fibre degrees \(j\) with leading terms
\(c^js_0\), for \(0\le j\le e\), so they are linearly independent, and they extend with pole
order at most \(e\) at infinity. Clearing a fixed power of \(p\) in the operator and the
starting section on a finite affine cover makes all iterates integral on the chosen model.
Products of the three sets give \(R=(e+1)^3\) independent integral columns, defined over a
fixed number field.  If the completion at \(p\) of that field is ramified over
\(W(\kappa)[1/p]\), of index \(e'\), base change \(\OO\), \(U\), \(B\) and \(\Psi\) to its ring of
integers \(\OO'\); then \eqref{eq:32.5} and \eqref{eq:32.6} below hold over \(\OO'\)
with \(v_\varpi=e'v_p\) in place of \(v_p\), and \eqref{eq:32.7} holds with \(c_2\) replaced
by \(c_2/e'\).

\begin{ingredient}[Heights of the integral columns]\label{lem:32.4}
The columns through divided jet order \(j\) have simultaneous
logarithmic height \(O((e+j+1)\log(e+j+2))\), with constants
independent of \(e,j\).
\end{ingredient}
\begin{proof}
Fix an affine chart \(\Spec\OO_{F_1}[y_1,\dots,y_{N_1}]/\mathfrak a\) at the identity on each
factor, over a fixed number field \(F_1\), with a torsor coordinate and a frame of
\(\mathsf L_\flat\), and fix polynomials of degree at most \(\delta\), with coefficients of
bounded height, representing the invariant derivations and the operator \(\mathscr D\) on
this chart.  For a polynomial \(\Phi\) of degree \(d\) write \(|\Phi|\) for the largest
archimedean absolute value of its coefficients.  Applying an invariant derivation or
\(\mathscr D\) gives degree at most \(d+\delta\) and \(|\cdot|\le C(d+1)|\Phi|\), and multiplies
the denominator by a fixed integer.  After \(l'\) applications, starting from \(s_0\), the
degree is \(O(l'+1)\) and \(\log|\cdot|\) plus the logarithm of the denominator is
\(O((l'+1)\log(l'+2))\); the non-archimedean places are handled by the same count of
denominators.  Each coefficient through order \(j\) uses at most \(e+j\) applications on a
factor.  In the Lie coordinates defined by the exponential, the invariant derivations become
the coordinate derivations, so the Taylor coefficient of \(x^\alpha\) is
\((\partial^\alpha f)(0)/\alpha!\); evaluating at the fixed identity costs \(O(e+j+1)\), and
the factorials through the cutoff divide \(j!\), which adds \(O(j\log(j+2))\).  Fixed powers
of \(p\) per order for integral coordinates contribute \(O(j)\).  The product of the three
bounds gives the claimed simultaneous height for the exterior products.
\end{proof}

\subsection{A weighted multiplicity estimate}\label{sec:32.3}

For a connected algebraic subgroup \(H\subset G\) over an algebraically closed field of
characteristic zero put \(h=\dim\rho H\), \(w=\dim(H\cap W)\),
\(\kappa_A=3-h\) and \(\kappa_W=3-w\), so that \(\operatorname{codim}H=\kappa_A+\kappa_W\).  For a
two-dimensional Lie space \(V\), let \(\rho_H\) be the rank of its projection modulo
\(\Lie H\).

\begin{ingredient}\label{lem:32.5}
For every such \(H\), \(\kappa_W\le\kappa_A\).  If equality holds, the vector kernel
\(W_H=H\cap W\) is the annihilator of \(\ker\bigl(H^1(\mathbf A,\OO)\to H^1(\rho H,\OO)\bigr)\)
under \(W^\vee\cong H^1(\mathbf A,\OO)\).
\end{ingredient}
\begin{proof}
Put \(A_H=\rho H\).  The pullback of the extension \(0\to W\to G\to\mathbf A\to0\) to \(A_H\),
pushed out by \(W\to W/W_H\), is split, since \(H/W_H\) gives a section.  Under the
extension-class isomorphism \(W^\vee\cong H^1(\mathbf A,\OO)\), the annihilator
\(W_H^\perp=(W/W_H)^\vee\) therefore lies in the kernel of restriction
\(H^1(\mathbf A,\OO)\to H^1(A_H,\OO)\).  In characteristic zero this restriction is
surjective, by duality for abelian subvarieties, so its kernel has dimension
\(3-h=\kappa_A\).  Hence \(\kappa_W=\dim W_H^\perp\le\kappa_A\), and equality means that
\(W_H^\perp\) is the whole kernel.
\end{proof}

A section \(P\) of \(\mathcal M_e\) vanishes at the identity to mixed orders \(m_0,n_0\) if,
in a local frame, \(\partial_{v_1}\cdots\partial_{v_a}\partial_{u_1}\cdots\partial_{u_b}P(0)=0\)
for all \(v_i\in V\), \(u_i\in\Lie G\), \(a\le m_0\) and \(b\le n_0\); this condition does not
depend on the frame.

\begin{ingredient}[Mixed zero estimate]\label{lem:32.6}
Let \(m_0,n_0\ge1\). If a nonzero section of \(\mathcal M_e\),
with \(e\ge1\), vanishes at the identity to mixed orders \(m_0,n_0\) along \(V\), some proper
connected \(H\) satisfies
\begin{equation}\label{eq:32.3}
             m_0^{\rho_H}n_0^{\kappa_A+\kappa_W-\rho_H}\ll e^{\kappa_W}
\end{equation}
with a constant depending only on \(G\), \(\mathsf L\) and the compactification, and not on
\(V,H,P,e,m_0,n_0\).
\end{ingredient}
\begin{proof}
\emph{Step 1: a stabilizer.}
For \(j=0,\dots,6\), cut out \(Z_j\) on \(G\) by the jets
with cutoffs \(j\lfloor m_0/7\rfloor\) and
\(j\lfloor n_0/7\rfloor\) in the two sets of directions.
The identity lies in each \(Z_j\) and their dimensions at
the identity belong to \(\{0,\ldots,5\}\), since the section
is nonzero. Choose consecutive levels of equal dimension
and a component \(Z\) through the identity of this dimension
in the deeper locus. It is also a component of the preceding
locus. In the intersection of the translates of the preceding
locus by \(-z\), for \(z\in Z\), the identity component \(H\)
of the stabilizer of \(Z\) is an irreducible component.
Indeed, a larger irreducible component containing \(H\) would
translate \(Z\) into the same preceding locus. The closure
of the sum would be irreducible and contain \(Z\), so would
equal \(Z\). This forces the whole component into the
stabilizer and hence into \(H\). Finitely many translated
conditions suffice by noetherianity. Since \(Z\ne G\), \(H\) is proper. This use of
translation and stabilizers is in the tradition of \cite{MW81,Phi86}.

\emph{Step 2: equations of bounded class.}
Use the common class of
\(\mathcal M'_e=\rho^*(\mathsf L^{C+1})\otimes\OO(eF)\),
with \(C\) fixed and large enough that each elliptic base
factor of \(\mathsf L^C\) has degree at least two.
On each ruled surface \(\overline U_i=\mathbb P(F_{2,i})\)
the nontrivial extension \(F_{2,i}\) of \(\OO\) by \(\OO\)
has tautological bundle \(\OO(F_i)\). The pushforward of
\(\OO(eF_i)\) is \(\Sym^e F_{2,i}\), filtered
with \(e+1\) trivial line quotients. After the base twist,
each quotient is globally generated and has \(H^1=0\).
Inducting along the filtration gives global generation of
the pushforward. Its relative evaluation surjects onto
the twisted \(\OO(eF_i)\). This also gives global generation
of the exterior product on \(\overline G\). The class on each
factor is ample for \(e>0\) and positive base degree by
the criterion for a ruled surface of invariant zero
\cite[Chapter~V, Proposition~2.20]{Har77}.

For each fixed translate \(z\), let \(S_{\mathrm{jet}}\)
be the mixed infinitesimal translation scheme at the chosen
cutoffs. Pull back the translated bundle by the action on
\(S_{\mathrm{jet}}\times\overline G\) and push forward along
the second projection. The resulting jet bundle has a
filtration from a composition series of \(\OO_{S_{\mathrm{jet}}}\),
with graded pieces \(t_z^*\mathcal M_e\). Translation fixes the
boundary and the theorem of the square on the base writes
these as \(\rho^*(\mathsf L\otimes P_z)\otimes\OO(eF)\) with
\(P_z\in\Pic^0(\mathbf A)\). Thus the graded pieces of the dual twisted
by \(\mathcal M'_e\) are \(\rho^*(\mathsf L^C\otimes P_z^{-1})\).
The corresponding elliptic line bundles are globally generated
with \(H^1=0\) uniformly in the degree-zero twists
\cite[Tags~0E3B and~0E3C]{Stacks}, since they have degree at least two on each factor.
K\"unneth and Leray preserve this on
\(\overline G\), since the projective-bundle fibres have \(H^1(\OO)=0\). By lifting sections
across the filtration the dual twist is globally generated. Contracting
its generating sections with the jet section cuts out the
same zero scheme by scalar equations of class \(\mathcal M'_e\).

\emph{Step 3: multiplicity at the generic point of \(H\).}
In the completed local ring at the generic point of \(H\),
choose \(\rho_H\) independent projected directions from
\(V\), and \(\kappa_A+\kappa_W-\rho_H\) complementary projected
directions, giving formal coordinates \(x,y\). The
residual cutoffs hold along \(H\) because \(H+Z=Z\), and the
product rule preserves them under changes of frame and
contraction. Put \(a=\lfloor m_0/7\rfloor+1\) and
\(b'=\lfloor n_0/7\rfloor+1\). The coefficients of monomials
of \(x\)-degree \(<a\) and \(y\)-degree \(<b'\) vanish
at the generic point. Thus the equations lie in
\((x)^a+(y)^{b'}\), whose quotient has length
\(\gg m_0^{\rho_H}n_0^{\kappa_A+\kappa_W-\rho_H}\) by counting the
monomials in each group. Choose \(\kappa_A+\kappa_W\) general linear
combinations forming a system of parameters in this regular
local ring, one at a time as in Step~4. Their intersection multiplicity there equals
the length because the ring is Cohen--Macaulay
\cite[Proposition~7.1]{Ful98}. The length is at least the
preceding colength.

\emph{Step 4: degree comparison.}
We make the choice of Step~3 one equation at a time.  Let \(E_1,\dots,E_M\) be the scalar
equations of Step~2, sections of \(\mathcal M'_e\) on \(\overline G\), and put
\(c=\kappa_A+\kappa_W\).  The closure \(\overline H\) is an irreducible component of their common
zero set: an irreducible closed subset of it containing \(\overline H\) meets \(G\) in an
irreducible subset of the zero set containing \(H\), which is \(H\) by Step~1.  Put
\(Y_0=[\overline G]\).  Suppose that for some \(j<c\) we have an effective cycle \(Y_j\) of
pure dimension \(6-j\), each of whose components contains \(\overline H\), with
\(\deg_{\mathcal M'_e}Y_j\le c_1(\mathcal M'_e)^6\).  No component \(W\) of \(Y_j\) lies in the
common zero set, since \(\dim W>\dim\overline H\); so the combinations of \(E_1,\dots,E_M\)
vanishing on \(W\) form a proper subspace, and a general combination \(f_{j+1}\) vanishes on no
component of \(Y_j\).  Let \(Y_{j+1}\) be the part of the cycle
\(\sum_Wm_W[\operatorname{div}(f_{j+1}|_W)]\) supported on components containing \(\overline H\).
For each \(W\), \([\operatorname{div}(f_{j+1}|_W)]\) represents \(c_1(\mathcal M'_e)\cap[W]\), so its
degree is \(\deg_{\mathcal M'_e}W\) \cite[\S2.5]{Ful98}; and the components dropped have
nonnegative degree, \(\mathcal M'_e\) being ample.  So \(\deg_{\mathcal M'_e}Y_{j+1}\le
\deg_{\mathcal M'_e}Y_j\).  Each cut is proper at the generic point of \(\overline H\), so
\(f_1,\dots,f_c\) are general linear combinations of the equations forming a system of
parameters of the regular local ring there, as in Step~3, and the coefficient of
\(\overline H\) in \(Y_c\) is the length of its quotient by \((f_1,\dots,f_c)\), the ring being
Cohen--Macaulay \cite[Proposition~7.1 and Example~7.1.10]{Ful98}.  Hence the local
multiplicity times \(\deg_{\mathcal M'_e}\overline H\) is at most
\(\deg_{\mathcal M'_e}Y_c\le c_1(\mathcal M'_e)^6=O(e^3)\).

For the lower degree bound put \(\lambda_0=c_1(\mathsf L^{C+1})\). Every term in the expansion
of \((\rho^*\lambda_0+eF)^{h+w}\) on \(\overline H\) is nonnegative
by nefness. The term with \(h\) base factors and \(w\)
boundary factors equals
\[
 e^w\binom{h+w}{w}w!\,\deg_{\lambda_0}(\rho H)
 \sum_{|I|=w} F_I\cdot[\bar\Lambda],
\]
where \(F_I=\prod_{i\in I}F_i\) and \(\bar\Lambda\) is the
closure of a translate of the vector kernel in a generic
\((\mathbb P^1)^3\) fibre. Here \(F_i^2=0\), since the
infinity section has trivial normal bundle. The sum is the
degree in the product polarization divided by \(w!\);
it is a positive integer because the product polarization
is ample. The base degree is positive as well. Hence
\(\deg_{\mathcal M'_e}\overline H\ge e^w\), and \(e^{3-\kappa_W}\) times the colength is
\(\ll e^3\), giving \eqref{eq:32.3}.
\end{proof}

\emph{Uniform projected rank.}
For the graph \(V(T,M')=\{(x,Tx,M'x)\}\) with \((T,M')\in\Omega\): the projection onto
\(\Lie(A^2)\) is surjective, since \(T\) moves \(\mathrm{Fil}^1\), its \((2,1)\) entry being nonzero;
the projection to \(\Lie A'\) is nonzero since \(M'\) is invertible.  The curves \(A\) and
\(A'\) are not isogenous over \(k\), so each abelian subvariety of \(A^2\times A'\) is the
product of its two isotypic parts, by complete reducibility.  If \(V\subset\Lie H\), the
abelian image \(A_H\) would then be all of \(\mathbf A\), and Lemma~\ref{lem:32.5} would give
\(W\subset H\), so \(H=G\).  Hence every proper \(H\) has
\begin{equation}\label{eq:32.4}
 \rho_H\ge1 .
\end{equation}
Moreover \(\kappa_A=\kappa_W=2\) implies \(\rho_H=2\).  Here \(h=w=1\).  If \(A_H=0\times0\times
A'\), equality in Lemma~\ref{lem:32.5} gives \(W_H=0\oplus0\oplus W'\); the projection of
\(H\) to \(W^2_E\) kills \(W_H\), so it factors through \(H/W_H\cong A'\to W_E^2\), which is zero.
Hence \(H=0\times0\times U'\) and \(V\cap\Lie H=\{x=0\}=0\).  If \(A_H\subset A^2\times0\), the
kernel of restriction contains \(H^1(A',\OO)\), so \(W_H\subset W_E^2\times0\); the projection
\(H\to W'\) kills \(W_H\) and factors through \(A_H\to W'\), which is zero.  Hence
\(H\subset U^2\times0\) and \(V\cap\Lie H=\{M'x=0\}=0\).  In both cases \(\rho_H=2\).  If
\(\kappa_A=\kappa_W=3\), then \(H=0\) and again \(\rho_H=2\).  These statements hold uniformly
for all parameters in \(\Omega\).

\emph{Choice of scales and full rank.}
Take \(e=m=l^7\) and \(n=l^2\) for an integer scale \(l\to\infty\).  Form the matrix of all
divided Taylor coefficients of the \(R\) columns in the chart \eqref{eq:32.2}, of source
total order at most \(m\) and transverse total order at most \(n\).  A kernel vector gives a
section vanishing to mixed orders \((m-n,n)\): write arbitrary directions as sums of a graph
direction and a direction in \(0\oplus H\oplus H'\), and use \(n=o(m)\).  The exponent of the
ratio of the left side of \eqref{eq:32.3} to its right side is
\[
 7\rho_H+2(\kappa_A+\kappa_W-\rho_H)-7\kappa_W=5\rho_H+2\kappa_A-5\kappa_W .
\]
It is strictly positive in every admissible case: by Lemma~\ref{lem:32.5} and the preceding
paragraph, it is at least \(2\) for \(\kappa_A=1\), at least \(4\) for \(\kappa_A=2\),
\(\kappa_W\le1\), equal to \(4\) at \(\kappa_A=\kappa_W=2\), at least \(1\) for \(\kappa_A=3\),
\(\kappa_W\le2\), and equal to \(1\) at \(\kappa_A=\kappa_W=3\); the case \(\kappa_A=0\) is
impossible for a proper subgroup.  The number of rows is \(\asymp l^{22}\), larger than
\(R\asymp l^{21}\).  So for all sufficiently large \(l\) the matrix has full column rank \(R\)
at every point of \(\Omega\).

\subsection{The local determinant gain}\label{sec:32.4}

Let \(I\) be the ideal of \(B\) in the integral \(U\), so \(p\in I\), and let \(B_s\) be the
subscheme defined by \(I^s\).  Let \(\mathcal D_{2n}\) be the truncated formal transverse disc
in the four variables \(a',b'\), cut off at total degree \(2n\).
\begin{equation}\label{eq:32.5}
 \operatorname{length}_{\OO}H^0\bigl(B_s\times\mathcal D_{2n},\ \Psi^*\mathcal M_e\bigr)
 \ll(n+1)^4s^2,
\end{equation}
independently of \(e\).  Indeed \(B\subset U\) is a regular immersion of codimension two, since
\(U\) is regular of dimension three and \(B\) regular of dimension one; the conormal sequence
\(0\to(p)/(pI)\to I/I^2\to N^\vee_{B\subset U_0}\to0\) has trivial outer terms, the right one
because \(B\) is a subgroup, so \(I^j/I^{j+1}=\Sym^j(I/I^2)\) is filtered by \(j+1\) copies of
\(\OO_B\).  The graph \(\Psi(B)\) misses the infinity divisor, so the pullback of \(\OO(eF)\)
is trivial there, and the base line bundle restricts to a fixed line bundle of bounded
degree on the curve \(B\), independent of \(e\), whose spaces of sections have bounded
dimension.  Filtering by the transverse monomials, of which there are \(\binom{2n+4}{4}\), and
then by \(I\), and bounding by the sum over the graded pieces, proves \eqref{eq:32.5}.

Temporarily compute in integral formal parameters at the three identities.  In source
coordinates the image of \(I\) lies in the ideal generated by \(p\) and the source maximal
ideal, so a term of \(I^s\) of source order at most \(m\) is divisible by \(p^{s-m}\).  Hence
the map of section columns to coefficients of source order at most \(m\) and transverse
order at most \(2n\), modulo \(p^{s-m}\), factors through the module in
\eqref{eq:32.5}.  If its nonzero elementary divisors have valuations \(a_j\), the image
length modulo \(p^{s-m}\) is \(\sum_j\max(0,s-m-a_j)\), so the sum of the smallest \(q\)
valuations is at least \(q(s-m)\) minus this length, and every \(q\times q\) minor of the
integral coefficient matrix satisfies
\begin{equation}\label{eq:32.6}
 v_p(\det)\ge q(s-m)-C(n+1)^4s^2 .
\end{equation}
\emph{Change to Lie coordinates.}  Let \(X\) be integral formal parameters at the identity of
\(U\), with \(X=\exp(x)\) for the formal group exponential of the \(\OO\)-formal group, and
similarly \(a'=\exp(a)\), \(b'=\exp(b)\).  The coefficient of \(x^\alpha\) in \(\exp\) is
\(\partial^\alpha\exp(0)/\alpha!\) with \(\partial^\alpha\exp(0)\in\OO\): differentiating
\(\log F(X,Y)=\log X+\log Y\) in \(Y\) at \(0\) gives \(D\exp(x)=\Phi(\exp x)\) with
\(\Phi(X)=\partial_2F(X,0)\) integral, and induction on \(\lvert\alpha\rvert\) applies.  Hence
coefficients of degree \(k'\) have valuation at least \(-v_p(\alpha!)\ge-(k'-1)/(p-1)\).
Since \(X=x+O(x^2)\), the \(x\)-order \(\le m\), \((a,b)\)-order \(\le n\) jets in the chart
\eqref{eq:32.2} are obtained from the integral jets of the same orders by a matrix that
is block triangular for the filtration by orders, with entries in rows of total order \(k'\)
of valuation at least \(-k'/(p-1)\).  The change from the integral frame to the fixed
algebraic frame multiplies by a power series whose constant term is a fixed unit times a
fixed constant, and contributes in the same way.  By Cauchy--Binet every \(q\times q\) minor of
the Lie-coordinate matrix is an \(\OO\)-combination of \(q\times q\) minors of the integral
matrix with coefficients of valuation at least \(-q(m+2n)/(p-1)-Cq\).  This loss is
\(O(qm)\).

Take \(s=\lfloor c_1l^{13}\rfloor\) with \(c_1>0\) fixed sufficiently small, chosen before
\(l\).  Then \(R\asymp l^{21}\), \((n+1)^4s^2\asymp c_1^2l^{34}\) and \(Rs\asymp c_1l^{34}\).
Since \(m\log m=o(s)\), \eqref{eq:32.6} implies that every minor of order \(q\ge R/2\) of
the enlarged numerical jet matrix in the chart \eqref{eq:32.2} satisfies
\begin{equation}\label{eq:32.7}
 \log|\det|_p\le-c_2Rs .
\end{equation}

\emph{Parameter jets.}  Suppose that \(\theta\) is generic on an algebraic curve over \(k\),
contained in \(\{T_{11}=T_{22}=0\}\).  Pass to its smooth projective normalization, defined
over a fixed number field, and choose a nonconstant rational function \(t\) on it over that
field.  Since \(\theta\) is generic over \(k\), \(t_*=t(\theta)\) is transcendental, so \(t\) is
\'etale at \(\theta\) and \(\theta\) is none of the finitely many points at which the
parameters leave \(\Omega\) (the curve lies in \(\{T_{11}=T_{22}=0\}\) and is not contained in
the boundary).  We work on the branch through \(\theta\).  Let \(\mathsf P\) be any maximal
minor of the matrix of the preceding subsection, as a function of the parameter on this
curve.  Then
\begin{equation}\label{eq:32.8}
 \bigl|[u^j]\,\mathsf P\bigl(\theta(t_*+u)\bigr)\bigr|_p\le\exp(-c_3Rs),\qquad
 0\le j<K=\lfloor Rn/8\rfloor .
\end{equation}
At nearby parameters the matrix is obtained from the numerical one by the transverse
substitution \((a,b)\mapsto(a+(T(\theta')-T)x,\ b+(M'(\theta')-M')x)\).  The \(u^{j_i}\)
coefficient of a row of source order \(\alpha\) and transverse order \(\beta\) is a
combination of rows of the numerical matrix of source order at most \(m\) and transverse
order at most \(|\beta|+\min(j_i,|\alpha|)\).  Expand the divided coefficient of the
determinant by multilinearity; in each term \(\sum j_i=j<K\), so fewer than \(K/n\le R/8\) rows
have \(j_i>n\).  Expand along those exceptional rows by Laplace; the remaining minors have
order at least \(7R/8\ge R/2\), and by multilinearity in the good rows, whose entries are
rows of transverse order at most \(2n\), they are combinations of minors bounded by
\eqref{eq:32.7}.  The local expansions of the fixed rational functions on the curve
converge on a fixed nonzero radius, so their order-\(h\) coefficients are bounded by
\(C^{h+1}\); the coefficients of the expansion are bounded by \(\exp(O(Rm\log(m+2)+j))\), and
the entries of the exceptional rows by \(\exp(O(m+j_i))\).  These losses are \(o(Rs)\), which
proves \eqref{eq:32.8}.

\subsection{Elimination}\label{sec:32.5}

Fix a number field of definition for the curve and the algebraic data of the matrix.  Each
entry of the matrix in the chart \eqref{eq:32.2} is a polynomial of degree \(O(m)\) in the
parameters, by the linear substitution in Lie coordinates, so by
Lemma~\ref{lem:32.4} the maximal minors have degrees \(O(Rm)\) and simultaneous
logarithmic heights \(O(Rm\log(m+2))\).  By the full-rank statement they have no common zero
on the curve outside a fixed finite set: the points outside \(\Omega\), the ramification
points of \(t\), the poles and the points at infinity, all fixed before \(l\).

\begin{ingredient}[Curve elimination]\label{lem:32.7}
Let \(\mathcal C\) be a fixed geometrically integral curve over a number field \(F_2\), with
a nonconstant rational function \(t\) on its normalization, and let \(\theta_*\) be a point
generic over \(k\), at which \(t\) is \'etale.  Let a collection of functions on \(\mathcal C\)
be the restrictions of polynomials of degree at most \(D_1\) in the ambient coordinates, with
coefficients in \(F_2\) of logarithmic height at most \(H_1\), \(H_1\ge D_1\), with no common
zero outside a fixed finite set.  If all their first \(K_1\) Taylor coefficients at
\(\theta_*\), in the coordinate \(t-t_*\), have absolute value at most \(\exp(-\Lambda)\), and
\(K_1\le c_0D_1\) for the fixed constant \(c_0\) of the proof, then
\[
 K_1\Lambda\ll D_1(H_1+\log(D_1+2))+K_1(H_1+D_1+K_1),
\]
with constants depending only on \(\mathcal C\), \(t\), \(F_2\) and the branch at
\(\theta_*\), fixed before \(D_1,H_1,K_1,\Lambda\).
\end{ingredient}
\begin{proof}
Represent the function field by a fixed basis over \(F_2(t)\).  The multiplication matrices
of the chart generators have entries in \(F_2(t)\) with a fixed common denominator.  So
multiplication by one of the functions, after a fixed denominator to the power \(O(D_1)\) is
cleared, has polynomial matrix entries of degree \(O(D_1)\) and height
\(O(H_1+D_1+\log(D_1+2))\); the matrix size is fixed.  Its determinant, the norm with the
denominator cleared, is a polynomial in \(t\) of degree \(O(D_1)\) and height
\(O(H_1+D_1+\log(D_1+2))\).  Since \(t_*\) is transcendental, \(t_*\) is not a branch value, and
near \(t_*\) the norm is the product over the finitely many branches, including the given
one.  The first \(K_1\) coefficients of the given factor are small by hypothesis; those of
every other factor and of the fixed clearing factor have logarithmic absolute values
\(O(H_1+D_1+K_1)\); every term of \([u^{k'}]\) of the product with \(k'<K_1\) contains a factor
\([u^{k_1}]\) of the given branch with \(k_1<K_1\).  So the first \(K_1\) Taylor coefficients of
the norm polynomials are at most \(\exp(-\Lambda+O(H_1+D_1+K_1))\).

Take a first nonzero norm polynomial.  For every point in the fibres over its zeros outside
the fixed set choose an original function nonzero there.  There are \(Q=O(D_1)\) such points
and \(N'=O(D_1)\) chosen functions.  Each point excludes a proper hyperplane of coefficient
vectors, which contains at most \((Q+1)^{N'-1}\) points of the box \(\{0,\dots,Q\}^{N'}\); since
\(Q(Q+1)^{N'-1}<(Q+1)^{N'}\), some integer combination in the box is nonzero at all of them,
and its height exceeds the bound by \(O(\log(D_1+2))\).  Its norm is the second polynomial.
Remove the common factors supported on the fixed exceptional set: for an exceptional value
\(t_e\) we have \(t_*-t_e\ne0\), so \((t_*+u-t_e)^{-\mu}\) has \(u\)-coefficients bounded by
\(C^{\mu+k'}\), \(C=\max(1,|t_*-t_e|_p^{-1})\), and the division to total multiplicity
\(O(D_1)\) changes the degree and height bounds by \(O(D_1+\log(D_1+2))\) and the coefficient
bounds by \(O(D_1+K_1)\) in the logarithm.

We now have coprime polynomials \(F_1,F_2'\) of degree \(O(D_1)\) with the stated heights.  With
\(N''=c'D_1\ge\max(K_1,\deg F_1+\deg F_2')\), the map \((g_1,g_2)\mapsto g_1F_1+g_2F_2'\) onto
polynomials of degree less than \(N''\) is surjective, since \(F_1,F_2'\) are coprime; choose a
nonzero \(N''\times N''\) minor \(\Delta_0\) of its matrix, with columns \(t^iF_1\), \(t^iF_2'\).
It is a nonzero algebraic number of height \(O(D_1(H_1+\log D_1))\).  In the basis of powers of
\(t-t_*\), a change of target basis of determinant one, the \(k'\)-th coefficient of
\(t^iF_j\) is \(\sum_{a\le k'}\binom ia t_*^{i-a}[u^{k'-a}]F_j\), which involves only Taylor
coefficients of order at most \(k'\) of \(F_j\); so the first \(K_1\) rows are bounded by
\(\exp(-\Lambda+O(H_1+D_1+K_1))\) and the others by \(\exp(O(H_1+D_1))\).  Taking the determinant
and comparing with the product-formula lower bound for \(\Delta_0\) gives the inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:32.3}]
\emph{Curve case.}  Apply Lemma~\ref{lem:32.7} to the maximal minors, with
\(D_1\asymp Rm\), \(H_1\asymp Rm\log m\), \(K_1=K=\lfloor Rn/8\rfloor\) and \(\Lambda=c_3Rs\), by
\eqref{eq:32.8}.  It gives \((Rn)(Rs)\ll(Rm)^2\log m\).  The two sides have scales
\(l^{57}\) and \(l^{56}\log l\), a contradiction for large \(l\). The margin is one power of \(l\); a loss of \(m^\delta\) in the column height bound would remove it for \(\delta\ge1/7\).  So \(\theta\) is not a generic point of
an algebraic curve over \(k\) inside \(\{T_{11}=T_{22}=0\}\).

\emph{Point case.}  If \(\theta\) is algebraic, take a nonzero maximal minor at \(\theta\),
which exists by the full-rank statement since \(\theta\in\Omega\).  It is a nonzero algebraic
number over a fixed field, of logarithmic height \(O(Rm\log m)\), while \eqref{eq:32.7}
gives \(-\log|\det|_p\ge c_2Rs\), with \(Rs\gg l^{34}\) and \(Rm\log m\ll l^{28}\log l\).  This
contradicts the product formula.

Hence \(\theta\) is not algebraic, and under the hypothesis on its closure
\(\trdeg_kk(\theta)\ge2\).
\end{proof}

\subsection{Application to \texorpdfstring{\(\Gamma_p(1/3)\)}{Gamma_p(1/3)} and \texorpdfstring{\(\Gamma_p(1/4)\)}{Gamma_p(1/4)}}

\begin{proof}[Proof of Theorem~\ref{thm:27.4} by crystalline comparison]
Let \(p\equiv11\pmod{12}\), so \(p\ge11\), and take the curves \(E_3\colon x^3+y^3=1\) and
\(E_4\colon y^2=1-x^4\) of \cite[Section~5]{Bak26c}, with the bases \((\omega,\eta)\) of
\cite[Lemma~5.1]{Bak26c}, whose first vector spans \(\mathrm{Fil}^1\).  By
\cite[Lemmas~5.2 and~5.3 and Proposition~5.6]{Bak26c}, the special \(p\)-Frobenius \(\pi_i\)
of the reduction of \(E_i\) satisfies \(\pi_i^2=-p\), the rational special endomorphisms are
\(K_i+K_i\pi_i\) with \(K_i\) the quadratic CM field acting diagonally with algebraic entries,
and in these bases
\[
 T_i=\begin{pmatrix}0&-p/\xi_i\\ \xi_i&0\end{pmatrix},
 \qquad
 \xi_3\doteq\Gamma_p(1/3)^3,\qquad \xi_4\doteq\Gamma_p(1/4)^2 .
\]
Since both squared special Frobenii are \([-p]\), the two reductions have the same
characteristic polynomial \((X+p)^2\) of Frobenius over \(\F_{p^2}\), and Tate's theorem
\cite[Theorem~1(c), p.~139]{Tat66} gives an isogeny \(f\colon\widetilde E_4\to\widetilde E_3\) over
\(\F_{p^2}\).  Its crystalline pullback \(M\colon H_3\to H_4\), where \(H_i=H^1_{\dR}(E_i)\), is
invertible.

Conjugation by \(f\) identifies the two quaternion algebras: for \(a\) in the first,
\(M\rho_3(a)=\rho_4(f^{-1}af)M\), where \(\rho_i\) is the crystalline realization, and
\(f^{-1}af=\alpha+\beta\pi_4\) with \(\alpha,\beta\in K_4\), so the coefficients of this linear
system lie in \(k(\xi_3)\) and \(k(\xi_4)\).  The quaternion algebra acts on both sides through
the standard representation after extending scalars to \(\Cp\), so by Schur the solutions form
a line, with a basis vector \(M_0\) with entries in \(k(\xi_3,\xi_4)\).  Cup-product and trace
compatibility of the Berthelot--Ogus isomorphism \cite[Corollary~11.6 and its proof]{IIK21}
gives \(\langle Mx,My\rangle_4=\deg f\,\langle x,y\rangle_3\), so \(\det M\in k^\times\).  If
\(M=\lambda M_0\), then \(\lambda^2=\det M/\det M_0\in k(\xi_3,\xi_4)\).  In particular
\begin{equation}\label{eq:32.9}
     \trdeg_k k(T_3,M)\le\trdeg_k k(\xi_3,\xi_4).
\end{equation}

Apply Lemma~\ref{lem:32.1} to \(\pi_3\) and to \(f\), and restrict to the completion along
\(B\): this gives integral formal homomorphisms \(\psi_1=\widehat\pi_3^*\) and
\(\psi_2=\widehat f^*\) on \(\widehat U_{3,B}\), with characteristic-zero differentials \(T_3\)
and \(M\).  The curves \(E_3\) and \(E_4\) are not isogenous over \(k\), their CM fields being
distinct.  Here \(T_3\) is antidiagonal with \((T_3)_{12}(T_3)_{21}=-p\ne0\), and \(M\) is
invertible.  The \(k\)-Zariski closure of \(\theta=(T_3,M)\) lies in
\(\{T_{11}=T_{22}=0,\ T_{12}T_{21}=-p,\ \det M'=\det M\}\), since \(\det M\in k^\times\), and in
particular in \(\{T_{11}=T_{22}=0\}\).  Proposition~\ref{prop:32.3} gives
\(\trdeg_kk(T_3,M)\ge2\).  By \eqref{eq:32.9}, \(\trdeg_kk(\xi_3,\xi_4)=2\), and since
\(\xi_3\doteq\Gamma_p(1/3)^3\) and \(\xi_4\doteq\Gamma_p(1/4)^2\), the fields
\(k(\xi_3,\xi_4)\) and \(k(\Gamma_p(1/3),\Gamma_p(1/4))\) are algebraic over each other.
Transcendence degree over \(\Q\) equals that over \(k\).
\end{proof}

\section{Mixed exponential configurations}\label{sec:33}

\begin{proof}[Proof of Theorem~\ref{thm:27.5}]
Let \(g\in\Q_p^d\) be the indicated gamma tuple. For \(d=1\) its entry
is transcendental by Theorem~\ref{thm:27.2}(c) at \(N=3\) or \(N=4\),
since then \(p\equiv-1\pmod N\), and, without any comparison input,
by \cite[Theorem~1]{Bak26c}, which covers \(p=2\). For \(d=2\)
the tuple is algebraically independent by Theorem~\ref{thm:27.3}
at \(N=12\), as calculated in Section~\ref{sec:32}, and also by
\cite[Theorem~2]{Bak26c}. We use the \(p\)-adic Schanuel theorem
\cite[Theorem~A]{OAI26a} stated in Section~\ref{sec:27}.

For a finite-dimensional rational subspace \(V\subset\Cp\),
choose a rational basis \(z_1,\ldots,z_r\) in \(D_p\)
by rescaling by powers of \(p\). Define \(K(V)\) to be
the relative algebraic closure of
\(k(z_1,\ldots,z_r,\exp_p z_1,\ldots,\exp_p z_r)\) in
\(\Cp\). If \(w\in V\cap D_p\), an identity
\(Nw=\sum_i m_i z_i\), \(N>0,\ m_i\in\Z\), gives
\((\exp_p w)^N=\prod_i(\exp_p z_i)^{m_i}\), because
\(D_p\) is closed under addition and negation and
\(\exp_p\) is a homomorphism there. This proves
basis independence and \(K(V+V')=(K(V)K(V'))^{\rm alg}\).
Put
\[
 \delta(V)=\trdeg_k K(V)-\dim_\Q V,\qquad
 h_g(V)=\trdeg_k K(V)(g)-\dim_\Q V .
\]
This is the exponential predimension of
\cite{Ax71,Hru93,Zil05,Kir10} with \(g\) adjoined in \(h_g\).
Here the least minimizer can be descended to a finite local
field by Galois invariance.
The \(p\)-adic Schanuel theorem gives \(\delta(V)\ge0\), hence
\(h_g(V)=\delta(V)+\trdeg_{K(V)}K(V)(g)\ge0\),
and \(h_g(0)=d\). Algebraic transcendence rank
is submodular on fields: a transcendence basis of
the intersection can be extended to bases in either
field, whose union generates the compositum up to
algebraicity. Apply this to the algebraic closures of
\(K(V)(g)\), \(K(V')(g)\), whose intersection contains
\(K(V\cap V')(g)\). Subtract the dimension identity to get
\begin{equation}\label{eq:33.1}
             h_g(V+V')+h_g(V\cap V')\le h_g(V)+h_g(V').
\end{equation}

The integer minimum \(m_g=\min_V h_g(V)\) lies between
\(0\) and \(d\). Choose a minimizer \(W_g\) of least
dimension. By \eqref{eq:33.1}, intersecting it with
any other minimizer gives a minimizer, so \(W_g\)
lies in every minimizer. In particular it is unique
as the least minimizer. Applying the inequality to
\(V,W_g\) and using \(h_g(V+W_g)\ge m_g\) gives
\[
                       h_g(V)\ge h_g(V\cap W_g).
\]
This proves the desired bound when \(V\cap W_g=0\).
For \(d=1\), if the bound ever fails, \(m_g=0\) and
\(\delta(W_g)=0\), \(g\in K(W_g)\). A space \(V\) fails
precisely when \(W_g\subseteq V\) and \(\delta(V)=0\):
necessity follows from the least-minimizer property
and nonnegativity of the two summands of \(h_g\);
sufficiency follows by \(K(W_g)\subseteq K(V)\).

The local absolute Galois group acts continuously on
\(\Cp\), preserves \(k\), and commutes with the
exponential on its disc. Since it fixes \(g\), it
preserves \(h_g\) and hence \(W_g\). Each element of
\(W_g\) has countable orbit, since \(W_g\) has finite
rational dimension. A countable compact Hausdorff
metric space has an isolated point by Baire, and this
orbit is homogeneous, so it is discrete and finite.
Its stabilizer is open. The Ax--Sen--Tate fixed-field
theorem \cite{Ax70} implies the element lies in the finite local
field corresponding to the stabilizer. Applying this
to a finite rational basis places \(W_g\) in one
finite extension of \(\Q_p\).

If \(\sigma_1 V,\ldots,\sigma_rV\) are in direct sum for
\(\sigma_i\in\Gal(\overline{\Q}_p/\Q_p)\),
iterate \eqref{eq:33.1} on partial sums. At each
step the intersection term is \(h_g(0)=d\), and all
conjugates have the same value. Thus
\[
          0\le h_g\left(\bigoplus_{i=1}^r\sigma_i V\right)
                    \le r h_g(V)-(r-1)d.
\]
Since \(h_g(V)\) is integral this gives the claimed
\(d-\lfloor d/r\rfloor\) lower bound for \(h_g(V)\).
For an arbitrary rational subspace \(U\subset\Cp\)
with a prescribed basis, minimize \(h_g\) over its
finite-dimensional subspaces. The same argument
gives a least minimizer. If the minimum is less than
\(d\), the minimizer is nonzero. Choose a basis
coordinate nonzero on it and delete that coordinate.
No subspace of the remaining span attains the old
minimum, since every former minimizer contained the
least one. The integer minimum increases and is at
most \(d\), as the zero subspace remains. After at
most \(d\) deletions all finite-dimensional subspaces
of the remaining span have \(h_g\ge d\). Taking
\(U=\Cp\) gives \(H_g\). Finally for any finite tuple
\(z\) in \(D_p\), its exponential field over \(k\) is
algebraic over the field of a rational basis of its
span and conversely, by the power identity. Scalar
extension from \(\Q\) to \(k\) does not change
transcendence degree. This proves
Theorem~\ref{thm:27.5} in the stated form.
\end{proof}

\section{Kummer configurations}\label{sec:34}

\begin{proof}[Proof of Theorem~\ref{thm:27.6}]
Let \(\mathcal K_p\) be the algebraic \(p\)-units at the
fixed place, modulo roots of unity. It is a rational
vector space, since roots of algebraic units exist.
For any representative \(a\), some \(a^N\) belongs to
the strict exponential neighbourhood of \(1\). Define
\(\ell(a)=N^{-1}\log_p(a^N)\). Using a common multiple
of any two admissible powers shows independence of
the choice and additivity. Inversion of the exponential
on its disc shows that \(\ell(a)=0\) exactly for torsion.
Thus \(\ell\) identifies \(\mathcal K_p\) with its
logarithm space. For any finite-dimensional subspace
\(V\) of this space, choose a basis in \(D_p\) whose
exponentials are algebraic, by choosing powers
as above. Hence
\[
                 \delta(V)=0,
\]
by the upper bound of \(\dim_\Q V\) from the generators
and the matching lower bound in the \(p\)-adic Schanuel theorem. The logarithm
is local-Galois equivariant by its power definition.
Therefore the direct-sum condition on the first family in
Theorem~\ref{thm:27.6} gives the same condition on the
logarithm span. The conjugate bound for \(d+1\) copies
proves the lower bound \(d+b\), and the upper bound
follows by choosing a basis of \(b\) logarithms.

For rational \(p\)-units their logarithm space has basis
\(\{\log_p q: q\ne p\text{ a rational prime}\}\), by
unique factorization and injectivity modulo torsion.
Here \(\log_p q=\ell(q)\) in the power definition above.
Use this prescribed basis in the deletion argument.
It gives one set of at most \(d\) deleted primes for
which every remaining finite tuple has transcendence
degree \(d+b\) together with \(g\).

For the norm-one case choose representatives
\(b_1,\ldots,b_s\) for a rational basis of
\(W_g\cap\ell(\mathcal K_p)\), and set
\(F_g=\Q(b_1,\ldots,b_s)\) (with \(F_g=\Q\) for the
zero intersection). Suppose a nonzero logarithm in
\(W_g\) is a rational combination of logarithms
of norm-one units \(a_i\in F\). Clearing denominators
gives \(\prod_i a_i^{m_i}=\zeta\prod_j b_j^{n_j}\)
for integers \(m_i,n_j\) and a root of unity \(\zeta\).
On taking a further power both sides lie in
\(F\cap F_g=\Q\), and their norm from \(F\) is one.
A rational number of norm one is a root of unity,
contrary to the nonzero logarithm. Thus the span
is disjoint from \(W_g\), giving the equality.
For example, any field of prime degree larger than
\([F_g:\Q]\) meets this intersection condition.

For the explicit families, take \(r=d+1\) and any
integer rank \(b\ge0\). Choose distinct primes
\(\ell_1,\ldots,\ell_b>r\) different from \(p\).
Choose monic degree \(r\) polynomials \(f_i\in\Z[X]\)
by the Chinese remainder theorem with the following
conditions: irreducible separable reduction with
nonzero constant term at \(p\); \(r\) simple roots
at \(\ell_i\), exactly one zero, with the constant term
of valuation exactly one there; and unit constant
term at every other \(\ell_j\). The middle condition
is specified modulo \(\ell_i^2\); the others use
their indicated prime moduli. A root \(a_i\) is a
\(p\)-unit in the unramified degree-\(r\) local field,
and local Frobenius cycles all \(r\) roots. At
\(\ell_i\) simple-root lifting gives exactly one
root of positive valuation, which has valuation one
since the product of the other roots is a unit.
Transitivity on the roots in the global splitting
field, from irreducibility modulo \(p\), supplies a
conjugate valuation selecting each root in turn.
At any of these valuations all roots of \(f_j\)
for \(j\ne i\) are units: they are algebraic integers
with unit product. Thus evaluating a multiplicative
relation at the selecting valuations makes all its
exponents zero. The \(rb\) roots are independent
modulo torsion, so the \(r\) local conjugates of
the rank-\(b\) span of the chosen roots are in direct
sum. The first family applies. For \(d=1\) and odd
\(p\), the construction at rank one can use
\(X^2-uX+\ell v\) irreducible modulo \(p\), with
\(\ell\ne p\) an odd prime and \(\ell\nmid uv\), since its roots
modulo \(\ell\) are \(0,u\). The general congruence
construction works also at \(p=2\). For rank zero
the equality is the pure gamma rank.
\end{proof}

\begin{remark}[Period interpretation]\label{rem:34.1}
For \(N=3,4\) let \(E_N\) be the CM curve of \cite[Section~5]{Bak26c}. By
\cite[Lemmas~5.2 and~5.3 and Proposition~5.6]{Bak26c}, the entries of the special
endomorphisms of its reduction, transported by Berthelot--Ogus into an algebraic de Rham
frame, generate \(k(\xi_N)\), with \(\xi_3\doteq\Gamma_p(1/3)^3\) and
\(\xi_4\doteq\Gamma_p(1/4)^2\). At \(d=2\) the cross-homomorphisms between the two reductions
add only entries algebraic over \(k(\xi_3,\xi_4)\), by Theorem~\ref{thm:27.1} with \(s=c\),
since \(\dim\MT(E_3\times E_4)=3\). Suppose that the good-reduction Kummer comparison
identifies the comparison entry of each \(p\)-unit \(a\) with \(\log_p a\), up to algebraic
frame change and rational scaling, in the rational splitting of the torsion specialization.
This is \cite[Example~9.6, pp.~34--35]{AF25} for rational \(a\); for the non-rational \(a\) of families (1),
(3) and (4) it is an assumption. Then the comparison field of the direct sum is, up to
algebraic extension, \(k(g,\log_pa_1,\dots,\log_pa_m)\), and Theorem~\ref{thm:27.6} gives
it transcendence degree \(d+b\) in each of the four families.
\end{remark}

\part{Second routes, explicit measures and other CM arguments}\label{part:VIII}\label{part:VIII-2}

This part collects five further arguments about the crystalline comparison of elliptic
curves and abelian varieties with good reduction.  Three of them reprove, by other routes
and with explicit exponents or with uniformity in a parameter, statements that the main
theorems of the paper already contain; we say at the head of each section which statement of
the paper contains it and what the section adds.  None of them is used in the proofs of
Theorems~\ref{thm:A}--\ref{thm:H}.  In Part~\ref{part:VI}, Theorem~\ref{thm:37.1} is used in
Proposition~\ref{prop:25.5} and Theorems~\ref{thm:25.7} and~\ref{thm:25.8}; the setting of
\S\ref{sec:35.1} and Propositions~\ref{prop:35.1}--\ref{prop:35.3}, with their proofs, are used in
\S\ref{sec:26.3}, in the lemma on crystalline pull-back in all dimensions and in the proof of
Lemma~\ref{lem:26.3}; and part (Z3) of
Theorem~\ref{thm:36.1} is used in Corollary~\ref{cor:26.10}.

\emph{Notation for this part.}  We keep the global notation of \S\ref{sec:2}:
$k_0=\Qbar$ with its embeddings into $\C$ and $\Cp$, $|p|_p=p^{-1}$, and the frame $z$ and the
algebra $\cB=\End^0_{\Fpbar}(C)^{\rm op}$ of \S\ref{sec:1.1}.  In this part logarithms
are natural unless written $\log_p$.  All other symbols are local to the section in which they
are introduced.  In particular a letter such as $m$, $n$, $d$, $h$, $s$, $t$, $R$, $M$, $J$ or $N$
inside the proofs of \S\S\ref{sec:35}--\ref{sec:36} is an integer or real parameter
of that proof and has nothing to do with the data of Theorem~\ref{thm:3.1}.

\section{Crystalline pull-back along special homomorphisms at any ramification}
\label{sec:35}

This section computes the crystalline action of a homomorphism between the special fibres
of two elliptic schemes, over the ring of integers of an arbitrary finite extension of
$\mathbf Q_p$, $p=2$ included, in the integral de Rham frames of the two schemes.  It
identifies that action with the action through the comparison of Berthelot and Ogus
\cite{BO83}, which is the action used throughout this paper (\S\ref{sec:1.1}), and it
realizes a fixed $p$-power multiple of it by an integral homomorphism of formal completions of
the universal vector extensions.  Section~\ref{sec:36} uses these maps.  The statements are
classical in substance; we write them out because we need them for special homomorphisms that
need not lift to characteristic zero, at ramified places, with explicit control of the scalar.

\subsection{Setting}
\label{sec:35.1}

Let $K$ be a finite extension of $\mathbf Q_p$, with ring of integers $O$, uniformizer $\pi$ and
residue field $\kappa=O/\pi O$, and put $e=v_\pi(p)$ and $W(\kappa)$ for the Witt vectors.  Let
$\mathcal X$ and $\mathcal Y$ be elliptic schemes over $O$.  Write $\mathcal X_s$ for the reduced
special fibre and $\mathcal X_p=\mathcal X\otimes_OO/pO$; these are different schemes when $e>1$.
Put
\[
  \mathcal G_{\mathcal X}=\operatorname{Pic}^{\nabla,0}_{\mathcal X/O},
\]
the functor of degree-zero line bundles with integrable connection, rigidified along the zero
section.  Rigidification removes all automorphisms: the units on $\mathcal X_T$ come from the
parameter scheme $T$, because the structure sheaf of $\mathcal X_T$ pushes forward to $\cO_T$,
universally; a representative is normalized by tensoring with the inverse of the pull-back of its
fibre at zero, and normalized representatives have unique rigidified isomorphisms on overlaps, so
that fppf descent identifies the sheaf with the functor of rigidified pairs, which has a universal
pair.  By Cais \cite[Theorem~1.2, the explanation on p.~3, Proposition~2.2 and
Lemma~5.9]{Cai09},
applied to the smooth proper model $\mathcal X$ (which is regular and has rational singularities),
$\mathcal G_{\mathcal X}$ is a smooth group scheme over $O$, an extension of the dual elliptic
scheme by the vector group of invariant differentials; it is the universal vector extension of
the dual \cite[p.~2 and Theorem~1.2]{Cai09}.  We use its description as a Picard functor directly, which fixes the
variance: a morphism $\mathcal Y\to\mathcal X$ induces $\mathcal G_{\mathcal X}\to\mathcal
G_{\mathcal Y}$ by pull-back of line bundles, and a homomorphism of special fibres
$\mathcal X_s\to\mathcal Y_s$ induces $(\mathcal G_{\mathcal Y})_s\to(\mathcal G_{\mathcal X})_s$.
(The universal vector extension $X^\natural$ of \S\ref{sec:2.3} is that of the curve itself;
its Lie algebra is the dual $H^1_\dR(X)^\vee$.)

\emph{The Lie module.}  Cover $\mathcal X$ by affine opens $U_i$.  A tangent vector to
$\mathcal G_{\mathcal X}$ at the origin, that is, a rigidified bundle with connection over
$\mathcal X\times\Spec O[\epsilon]/(\epsilon^2)$ trivial modulo $\epsilon$, is given by local
frames $e_i$ with
\[
  e_j=(1+\epsilon b_{ij})e_i,\qquad \nabla e_i=\epsilon\,\omega_ie_i,
\]
and these data satisfy
\begin{equation}\label{eq:35.1}
  b_{ij}+b_{jk}=b_{ik},\qquad \omega_j-\omega_i=db_{ij}.
\end{equation}
Changing $e_i$ to $(1+\epsilon b_i)e_i$ adds the coboundary $(b_j-b_i,db_i)$.  Hence
\[
  \Lie\mathcal G_{\mathcal X}=H^1_\dR(\mathcal X/O)
\]
integrally, as the hypercohomology of the de Rham complex computed by \v{C}ech classes
$(b_{ij},\omega_i)$, and the vector kernel is the subspace of invariant forms (the Hodge line);
this is also \cite[Lemma~5.9]{Cai09}.  These identifications commute with reduction, by
smoothness and the same infinitesimal description.  We call $H^1_\dR(\mathcal X/O)$ with this
\v{C}ech description the \emph{integral de Rham frame} of $\mathcal X$.

\emph{Taylor primitives.}  Let $t$ be an \'etale coordinate on an open of $\mathcal Y$ and
$\omega$ a one-form there.  Along the formal diagonal, in the displaced direction, write
\[
  \omega(t+T)=\sum_{n\ge0}A_n(t)\,T^n\,dT .
\]
The coefficients $A_n$ are integral, because $t$ is formally \'etale.  For two morphisms
$f,g$ into this open with $\delta=f^*t-g^*t$, put
\begin{equation}\label{eq:35.2}
  I_{g,f}(\omega)=\sum_{n\ge1}g^*A_{n-1}\,\frac{\delta^n}{n}
\end{equation}
whenever the series converges.  If $\delta\in p\cO$, then $v_p(\delta^n/n)\ge n-v_p(n)\ge1$, and
$n-v_p(n)\to\infty$, so~\eqref{eq:35.2} converges integrally, also at $p=2$.  If only
$\delta\in\pi\cO$, the lower bound is $n/e-v_p(n)$, which may be negative but tends to infinity,
so~\eqref{eq:35.2} converges after inverting $p$.

\subsection{The crystalline pull-back of a morphism modulo \texorpdfstring{$p$}{p}}
\label{sec:35.2}

Give $pO$ its canonical divided powers.  For the smooth proper lifts $\mathcal X$, $\mathcal Y$
the crystalline cohomology of $\mathcal X_p$ over $(O,pO)$ is computed by the de Rham complex of
$\mathcal X$: by Stacks \cite[Remarks~60.24.11 and~60.24.14]{Stacks} for a smooth lift over a
divided power ring in which $p$ is nilpotent, and for a proper smooth lift over a noetherian
$p$-adically complete ring, with coefficients in finite locally free crystals, the comparison being
evaluation with its connection.
Over $\mathbf Z_p$ this is also \cite[Theorem~3.6 and Corollary~3.8]{BdJ11}.
For a morphism $h:\mathcal X_p\to\mathcal Y_p$ over $O/pO$ we therefore obtain a map
\begin{equation}\label{eq:35.3}
  H^1_\dR(\mathcal Y/O)=H^1_\crys(\mathcal Y_p/(O,pO))\xrightarrow{\ h^*\ }
  H^1_\crys(\mathcal X_p/(O,pO))=H^1_\dR(\mathcal X/O).
\end{equation}

\begin{proposition}\label{prop:35.1}
Let $h:\mathcal X_p\to\mathcal Y_p$ be a morphism over $O/pO$.  Choose an affine cover $(V_i)$ of
$\mathcal X$ refining the inverse images of a cover of $\mathcal Y$ by opens with \'etale
coordinates, and local morphisms $h_i:V_i^\wedge\to\mathcal Y^\wedge$ of $p$-adic formal
completions lifting $h$.  Then the map~\eqref{eq:35.3} sends the class of a \v{C}ech cocycle
$(b_{ij},\omega_i)$ to the class of
\begin{equation}\label{eq:35.4}
  \bigl(h_i^*b_{ij}+I_{h_i,h_j}(\omega_j),\ h_i^*\omega_i\bigr),
\end{equation}
where $I$ is formed in an \'etale coordinate on the target of the overlap.  The first component
also equals $h_j^*b_{ij}+I_{h_i,h_j}(\omega_i)$.
\end{proposition}

\begin{proof}
Local lifts $h_i$ exist because a smooth morphism of locally finite presentation has the formal
lifting property \cite[Lemma~37.11.7]{Stacks}, applied successively modulo $p^n$ on affine opens
and followed by passage to the limit.
They agree modulo $p$, so in a common \'etale coordinate $\delta=h_j^*t-h_i^*t\in p\cO$ and
\eqref{eq:35.2} converges integrally.

On the crystalline site $H^1(\cO_{\rm cris})=\operatorname{Ext}^1(\cO_{\rm cris},\cO_{\rm
cris})$, by the definition of global sections, and the class of an extension
$0\to\cO\to\mathcal F\to\cO\to0$ is the connecting image of $1$.  In any such extension the unit
section lifts locally, so the extension is locally split as a sequence of modules; evaluation on
any object is then exact, and the comparison maps of $\mathcal F$ along morphisms of objects are
isomorphisms on the end terms, hence on the middle term, so that $\mathcal F$ is a finite locally
free crystal.  Evaluated on the smooth lift $\mathcal X$ (modulo each $p^n$), $\mathcal F$ becomes
an extension of modules with integrable connection: locally a horizontal generator $u$ of the
subobject and lifts $v_i$ of $1$ with
\[
  v_j-v_i=b_{ij}u,\qquad \nabla v_i=\omega_iu .
\]
The comparison of crystalline with de Rham cohomology is the natural evaluation map on complexes
with coefficients, and it is compatible with connecting maps for the locally split sequence of de
Rham complexes so obtained.  It carries the connecting image of $1$ to the class obtained by
applying the total \v{C}ech--de Rham differential to the local lifts $v_i$ of $1$: with \v{C}ech
differential $v_j-v_i$ and de Rham differential multiplied by $(-1)^{\text{\v{C}ech degree}}$,
this is the class of $(b_{ij},\omega_i)$.  The same holds modulo every $p^n$, and the complete
case follows by passage to the inverse limit: in degree one the $H^0$ terms of the structure
crystal have surjective transition maps, so no derived limit intervenes.  Thus every class of
$H^1_\dR(\mathcal Y/O)$ is the class of such an extension, and~\eqref{eq:35.3} is computed by
pulling the extension back along $h$ and evaluating on $\mathcal X$.

Crystalline pull-back along $h$ is evaluated locally through the lifts $h_i$.  Here $h_i$ is a
morphism of thickenings on the big crystalline site; its source open need not map to the target by
an open immersion, and the small-site pull-back is defined through the big site
\cite[Remark~60.9.3]{Stacks}.
Pulling the locally split extension up to the big site and restricting back preserves the
extension, and on a local trivializing object of the target the pull-back is ordinary scalar
extension along $h_i$.  So on $V_i$ the pulled-back extension has the lift $h_i^*v_i$ of $1$ with
$\nabla h_i^*v_i=h_i^*\omega_i\,u$.  On an overlap the crystal identifies the value of $v_j$ at
$h_j$ with its value at $h_i$ by the Taylor comparison: for two lifts $f=h_j$, $g=h_i$ of the same
map the comparison isomorphism has coefficients $\prod(f(x)-g(x))^{[n]}$ applied to iterated
covariant derivatives at $g$ \cite[\S60.17, proof of Proposition~60.17.4, and
Lemma~60.17.5]{Stacks}.
In one \'etale coordinate $t$ the $n$-th covariant derivative of $v_j$ along $\partial_t$ is
$\nabla_{\partial_t}^{\,n}v_j=(n-1)!\,A_{n-1}u$ for $n\ge1$, where the $A_n$ are the Taylor
coefficients of $\omega_j$ as in \S\ref{sec:35.1}, because $\nabla v_j=\omega_ju$ and
$u$ is horizontal.
Hence the Taylor term is
\[
  \sum_{n\ge1}\frac{\delta^n}{n!}\,(n-1)!\,h_i^*A_{n-1}\,u=I_{h_i,h_j}(\omega_j)\,u ,
\]
and on the overlap
\[
  h_j^*v_j-h_i^*v_i=\bigl(h_i^*b_{ij}+I_{h_i,h_j}(\omega_j)\bigr)u .
\]
Equivalently, on the divided power completion of the diagonal the horizontal transport
coefficient is the primitive with zero constant term, with coefficients $(n-1)!A_{n-1}$ in the
divided power basis, determined by $d(T^{[n]})=T^{[n-1]}dT$; these coefficients tend to zero
$p$-adically, and the initial value together with the cocycle condition determine the
transport.  With the lifts $h_i^*v_i$ of $1$ the extension evaluated on $\mathcal X$ has the
\v{C}ech data~\eqref{eq:35.4}, which proves the first formula.  The differential of the first
component is $h_j^*\omega_j-h_i^*\omega_i$, and subtracting the primitive of $db_{ij}$ gives the
second expression.  We have nowhere used that the divided powers of $(2)$ are nilpotent, which is
false ($v_2(2^{2^j}/(2^j)!)=1$); the convergence used is that of~\eqref{eq:35.2}, whose $n$-th
term has valuation at least $n-v_p(n)$.
\end{proof}

\subsection{Agreement with the comparison of Berthelot and Ogus}
\label{sec:35.3}

For a homomorphism $a:\mathcal X_s\to\mathcal Y_s$ write
\[
  z(a):H^1_\dR(\mathcal Y_K/K)\longrightarrow H^1_\dR(\mathcal X_K/K)
\]
for its crystalline pull-back transported through the comparison of Berthelot and Ogus
\cite[(2.4) and Corollary~2.5]{BO83} on both sides.  This is the action used in
\S\ref{sec:1.1}.

\begin{proposition}\label{prop:35.2}
Let $h:\mathcal X_p\to\mathcal Y_p$ be a morphism over $O/pO$ whose reduction
$h_s:\mathcal X_s\to\mathcal Y_s$ is a homomorphism.  After tensoring with $K$, the
map~\eqref{eq:35.3} equals $z(h_s)$.
\end{proposition}

\begin{proof}
Put $m=\lceil e/(p-1)\rceil$, $R_m=O/\pi^mO$, $\mathcal X_m=\mathcal X\otimes_OR_m$, and
$a_0=\min\{i\ge0:p^i\ge m\}$.  The ideal $J_m=\pi^mO$ contains $pO$, and it has the divided powers
$x\mapsto x^n/n!$, because $v_p(n!)\le(n-1)/(p-1)$ gives $mn-e\,v_p(n!)\ge m$; these extend the
divided powers of $pO$, and $m\le e$.  The morphism of divided power bases $(O,pO)\to(O,J_m)$ is the
identity on the underlying ring, so reduction from $\mathcal X_p$ to $\mathcal X_m$ induces the
identity after both crystalline groups are identified with $H^1_\dR(\mathcal X/O)$: both
evaluations are on the same lift $\mathcal X\bmod p^n$ for every $n$, with compatible divided
powers, and on an extension as in the proof of Proposition~\ref{prop:35.1} the comparison
evaluates the same class on the same lift.  We may therefore replace $h$ by its reduction
$h_m:\mathcal X_m\to\mathcal Y_m$.

The $p^{a_0}$-power map of $R_m$ factors through $\kappa$: it is reduction to $\kappa$, followed by
the $p^{a_0}$-power Frobenius of $\kappa$, followed by the inclusion $\kappa\to R_m$ given by the
canonical $\kappa$-algebra structure coming from $W(\kappa)$ (the case $m=1$, $a_0=0$ included).
Hence the relative Frobenius twist satisfies
$\mathcal X_m^{(a_0)}=\mathcal X_s^{(a_0)}\times_\kappa R_m$.  Writing all crystalline groups with
the structure sheaf and tensored with $K$, consider the square
\[
\begin{array}{ccc}
 H^1_\crys(\mathcal X_s^{(a_0)}/W(\kappa))_K
 &\xrightarrow{\ \sim\ }& H^1_\crys(\mathcal X_m^{(a_0)}/(O,J_m))_K\\[2pt]
 {\scriptstyle (F^{a_0}_{\mathcal X_s/\kappa})^*}\big\downarrow
 &&\big\downarrow{\scriptstyle (F^{a_0}_{\mathcal X_m/R_m})^*}\\[2pt]
 H^1_\crys(\mathcal X_s/W(\kappa))_K &\xrightarrow{\ \ }&
 H^1_\crys(\mathcal X_m/(O,J_m))_K=H^1_\dR(\mathcal X_K/K).
\end{array}
\]
The top arrow is crystalline base change.  It is computed by a smooth proper lift of the twisted
special curve $\mathcal X_s^{(a_0)}$ to $W(\kappa)$ (for instance a lift of a Weierstrass equation
with unit discriminant) and by the same lift after flat scalar extension to $O$: flat base change
for the finite affine \v{C}ech--de Rham complex, together with comparison by evaluation, gives this
arrow canonically, and for a homomorphism between twisted special curves its compatibility with
pull-back follows from Proposition~\ref{prop:35.1} applied to the unramified lifts and their
scalar extensions.  Both vertical arrows are isogenies, hence isomorphisms after tensoring with $K$:
relative Frobenius of a smooth curve over a base of characteristic $p$, reduced or not, induces on
crystalline $H^1$ a map whose kernel and cokernel are killed by $p^{2}$
\cite[Lemmas~60.25.5 and~60.25.6]{Stacks}, applied once per twist.
The bottom arrow, defined as the composite of the top arrow with the two vertical arrows (the left
one inverted), is the comparison of Berthelot and Ogus by Frobenius descent, in the normalization
recalled by Abhinandan and Youcis \cite[Introduction, (2)--(4), and Remark~4.18]{AY25}, whose
hypotheses (perfect residue field, a finite totally ramified extension of the fraction field of
$W(\kappa)$, a smooth proper formal scheme) do not require $K/\mathbf Q_p$ to be unramified.
Their exponent is $\lceil\log_p(e/(p-1))\rceil$, which equals $a_0$, since $p^i\ge e/(p-1)$ if and only if
$p^i\ge m$ for integers $i\ge0$, and the exponent is nonnegative because $e/(p-1)>1/p$.  All four arrows are
functorial in $h_m$, whose twist $h_m^{(a_0)}$ is the scalar extension of $h_s^{(a_0)}$.  Hence the
bottom arrow carries the crystalline pull-back along $h_s$ to the map induced by $h_m$, which is
\eqref{eq:35.3}.  In the unramified case $m=1$ and $a_0=0$, and the comparison is the integral
smooth-lift comparison before scalars are extended.
\end{proof}

Functoriality of the comparison for morphisms $\mathcal X\to\mathcal Y$ defined over $O$ would not
suffice here: the point of Proposition~\ref{prop:35.2} is that a morphism defined only modulo
$p$ is enough, and no lift of a special homomorphism to characteristic zero is assumed.

\subsection{A lift of a multiple of a special homomorphism}
\label{sec:35.4}

Let $a:\mathcal X_s\to\mathcal Y_s$ be a homomorphism of elliptic curves over $\kappa$ (after a
finite extension of $\kappa$, if necessary; when several homomorphisms are used, all of them are
defined over one local field before any scalar below is fixed).  Put
\[
  r=\min\{n\ge0:p^n\ge e\},\qquad u=\begin{cases}1,&p\text{ odd},\\2,&p=2.\end{cases}
\]
In particular $r=0$ when $e=1$.

\begin{proposition}\label{prop:35.3}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Local lifts $a_i:U_i\to\mathcal Y_p$ of $a$ on an affine cover of $\mathcal X_p$ give local
  maps $[p^r]\circ a_i$ that glue to a homomorphism $h:\mathcal X_p\to\mathcal Y_p$ over $O/pO$,
  independent of the choice of the lifts, with reduction $p^ra$, and
  \begin{equation}\label{eq:35.5}
    h^*_\crys=p^r\,z(a)\qquad\text{after tensoring with }K .
  \end{equation}
\item There is a homomorphism of formal groups $\mathcal G_{\mathcal Y}^\wedge\to\mathcal
  G_{\mathcal X}^\wedge$ between the $\pi$-adic completions, defined over $O$, whose reduction is
  $u$ times the pull-back $h_s^*$ of line bundles with connection, and whose differential is
  $u\,p^r\,z(a)$.
\item Let $B_{\mathcal Y}\subset(\mathcal G_{\mathcal Y})_s$ be the reduced image of $[p]$, and
  define $B_{\mathcal X}$ in the same way.  Then $B_{\mathcal Y}$ is an elliptic curve over $\kappa$,
  that is, a proper connected smooth subgroup of dimension one, and there is a homomorphism,
  defined over $O$, from the completion of $\mathcal G_{\mathcal Y}$ along $B_{\mathcal Y}$ to the
  completion of $\mathcal G_{\mathcal X}$ along $B_{\mathcal X}$, with differential $p^r\,z(a)$.
  Its restriction to the completions at the identity has the same differential.
\item On the identity completions, and on the completions along $B_{\mathcal Y}$ and
  $B_{\mathcal X}$, a homomorphism is determined by its differential.  Consequently the maps of
  \textup{(3)}, divided by $p^r$ in the groups of homomorphisms with $p$ inverted, compose and add
  as the contravariant crystalline actions $z(\cdot)$ do.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For the formal group of a commutative smooth group over a ring of characteristic $p$, the
series $[p]$ has order at least $p$ in the parameters at zero.  Indeed, in the power series of the
sum of $p$ independent entries permute the entries cyclically; on setting them equal every orbit of
size $p$ contributes $p$ times a term, hence zero, and the surviving terms have all indices equal,
so their total degree is divisible by $p$; the constant term is zero.  The argument works over the
nonreduced ring $O/pO$.  Local lifts $a_i:U_i\to\mathcal Y_p$ of $a$ exist by smoothness.  On an
overlap the group difference of two lifts is zero modulo $\pi$, and $[p]$ sends parameters in
$\pi^j$ to $\pi^{pj}$, which vanish over $O/pO$ when $pj\ge e$; iterating, $[p^r]$ sends them to
zero.  So the maps $[p^r]\circ a_i$ glue to $h$, independently of the lifts.  The same argument,
applied on $\mathcal X_p\times\mathcal X_p$ to the difference between local lifts of $a(x+y)$ and
of $a(x)+a(y)$, proves that $h$ is a homomorphism.  For $r=0$, $h$ is a lift of $a$ itself.

By Proposition~\ref{prop:35.2}, $h^*_\crys\otimes K=z(h_s)=z(p^ra)=z([p^r]\circ a)$, and
$[p^r]^*$ acts on $H^1$ by $p^r$.  The last fact may be seen on a smooth lift over $W(\kappa)$
through the integral comparison and the tangent description of \S\ref{sec:35.1}: it
is the statement that multiplication by $p^r$ on the Picard group with connection induces $p^r$
on tangent vectors.  For this, by the theorem of the square the pull-back of a degree-zero bundle
along the addition map is the external tensor product of its pull-backs along the two projections;
the discrepancy between the two connections on the product is a relative global one-form that
vanishes on both axes, hence is zero by the product decomposition of invariant forms.
(Alternatively, $H^1$ of a product of two elliptic curves splits by K\"unneth, and the two axes
determine the pull-back along addition.)  This proves~\eqref{eq:35.5}.

(2) Take local formal lifts $h_i$ of $h$ as in Proposition~\ref{prop:35.1}.  Let $(L,\nabla)$
be the universal rigidified line bundle with connection on $\mathcal Y\times\mathcal G_{\mathcal
Y}$.  Pull its $u$-th tensor power back along $h_i\times{\rm id}$, and glue the pull-backs by
parallel transport: in a frame with connection $d+\alpha$, the transport from $i$ to $j$ is
$\exp(-u\,I_{h_i,h_j}(\alpha))$, with~\eqref{eq:35.2} taken relative to the parameter space.
Since the coordinate differences are divisible by $p$ and $v_p(u)+1>1/(p-1)$, this exponential
converges integrally and reduces to $1$.  Under a change of frame by a unit $w$, the primitive
changes by $\log(h_j^*w/h_i^*w)$; the ratio lies in $1+p\cO$, and its $u$-th power lies in the
domain of the exponential, also for $p=2$, because $(1+2b)^2\in1+4\cO$.  This gives exactly the
transformation law of the $u$-th tensor power.  The cocycle condition and the compatibility with
tensor products follow from the additivity of the endpoint primitives; the identities on the formal
diagonal hold in characteristic zero by differentiation with the given initial value, followed by
convergent substitution.  These identities are first established on the universal smooth parameter
charts, which are torsion free, and then reduced; on a torsion Artin ring a bare rational expression
would be ambiguous, and we never use one.  Rigidify at the origin by removing the line pulled back
from the parameter space.  Reducing modulo each $\pi^j$ gives compatible data for the represented
Picard functor, hence a homomorphism $\mathcal G_{\mathcal Y}^\wedge\to\mathcal G_{\mathcal
X}^\wedge$ over $O$.  Its reduction is $u\,h_s^*$, because the transports reduce to $1$.  On
tangent vectors (transporting in the inverse direction when the $j$-frame is written in terms of
the $i$-frame) the construction is $u$ times~\eqref{eq:35.4}, so by~\eqref{eq:35.5} its
differential is $u\,p^r\,z(a)$.

(3) The vector kernel of $(\mathcal G_{\mathcal Y})_s$ is killed by $[p]$, so $[p]$ factors through
the elliptic quotient $\mathcal Y_s^\vee$, and its composite with the projection to that quotient is
the finite surjective map $[p]$.  Hence the reduced image $B_{\mathcal Y}$ of $[p]$ is a proper
connected subgroup of dimension one, smooth over the perfect field $\kappa$, that is, an elliptic
curve.  Its geometric points are represented by $p$-th tensor powers, with the induced connection,
whose connection form in a tensor-power frame vanishes.  In a relative \'etale coordinate $t$ we
have $(\nabla_{\partial_t})^p=0$ on the universal pair restricted to $B_{\mathcal Y}$: in
characteristic $p$ the operator $(\nabla_{\partial_t})^p$ is linear over functions, because
$\partial_t^p$ is a derivation that kills $t$ and hence is zero by \'etaleness; so it suffices to
check the vanishing on geometric fibres, which holds since the connection form vanishes there, and
$B_{\mathcal Y}$ is reduced.

Let $\mathcal I$ be the ideal of $B_{\mathcal Y}$ in the completion of $\mathcal G_{\mathcal Y}$
along it; it contains $\pi$ and is generated by $\pi$ and parameters on the Picard side.  Covariant
derivatives in the curve direction preserve the $\mathcal I$-adic filtration, and every $p$-fold
covariant derivative raises it by at least one.  Use now the undilated bundle ($u=1$) with the
transport defined by the covariant Taylor series
\begin{equation}\label{eq:35.6}
  s\longmapsto\sum_{n\ge0}\frac{(h_j^*t-h_i^*t)^n}{n!}\,h_i^*\bigl(\nabla_{\partial_t}^{\,n}s\bigr)
  \qquad\text{from }j\text{ to }i .
\end{equation}
For $n>0$ the coefficient $(h_j^*t-h_i^*t)^n/n!$ is integral and lies in $p\cO$, since
$v_p(p^n/n!)\ge1$; the derivative condition gives convergence in the $\mathcal I$-adic topology,
also at $p=2$ and also along $n=2^b$, where $v_2(2^n/n!)=1$.  The Taylor identities follow from the
Leibniz formula and the binomial composition identity for commuting derivatives (or from the
divided power diagonal, as in the proof of Proposition~\ref{prop:35.1}).  Explicitly, a change
of frame expands by Leibniz into the same transport multiplied by the ordinary Taylor expansion of
the frame function, which is its value at the other lift by \'etaleness; composition uses the
binomial identity in two displacements, and the cocycle condition follows; independence of the
coordinate and horizontality hold in formal characteristic zero by uniqueness of horizontal
transport with the diagonal initial value.  These identities may be substituted here: in two
displacements, terms with $n$ covariant derivatives in total have order at least $\lfloor
n/p\rfloor$ in $\mathcal I$ after substitution, since each divided displacement is integral; and on
substituting a nonlinear coordinate with integral Taylor coefficients and zero constant term, the
terms of total displacement degree $k\ge n$ coming from the $n$-th Taylor term acquire additional
valuation at least $k-n$.  These bounds justify every rearrangement.  On tensor products use the
Leibniz expansion and the sum of the two derivative orders.  The cover-and-descent procedure of (2)
applies with this topology, using the thickenings by $\mathcal I^j$.  Since $h_s^*$ carries
$B_{\mathcal Y}$ into $B_{\mathcal X}$ (a homomorphism carries $[p]$-images to $[p]$-images),
\eqref{eq:35.6} defines a homomorphism of the completions along $B_{\mathcal Y}$ and $B_{\mathcal
X}$; by~\eqref{eq:35.4} and~\eqref{eq:35.5} its differential is $p^r\,z(a)$.  Completing first
along $B_{\mathcal Y}$ and then at the identity retains all transverse directions; at each finite
order the coefficients lie in $O$, as one sees first on the completion at $(\pi,\text{identity
parameters})$ and then by completeness of $O$ at each finite parameter order.

(4) On the identity completions a homomorphism with zero differential is zero, by the formal
logarithm in characteristic zero and the torsion-freeness of the integral coordinate rings.  On the
completions along $B_{\mathcal Y}$, let $\phi$ be a difference of two homomorphisms with the same
differential.  Its germ at the identity vanishes, as just shown.  Its reduction on $B_{\mathcal Y}$
then vanishes on a neighbourhood of zero, since the local ring injects into its completion, hence
everywhere, since $B_{\mathcal Y}$ is integral and the target separated.  If $\phi$ vanishes modulo
$\mathcal I^j$ with $j\ge1$, the next discrepancy is a section of the target tangent space at zero
tensored with $\mathcal I^j/\mathcal I^{j+1}$, which is locally free on the integral scheme
$B_{\mathcal Y}$ because $B_{\mathcal Y}$ is regularly immersed; its completed germ at the identity
vanishes, so the section vanishes.  Induction gives $\phi=0$.  The statement is injectivity of the
differential on the group of homomorphisms; it says nothing about the differential of an individual
homomorphism, such as the zero map.  To compare two composites or sums, multiply first by a common
integral scalar and compare differentials, which agree because $z(\cdot)$ is contravariantly
functorial and additive on $H^1$.
\end{proof}

The proposition asserts nothing about a homomorphism of elliptic schemes in characteristic zero
lifting $a$.

\subsection{The comparison computed on the tube of the graph}
\label{sec:35.5}

Let $a:\mathcal X_s\to\mathcal Y_s$ be a homomorphism and let $a_i$ be arbitrary local formal
lifts of $a$ on an affine formal cover of $\mathcal X$, with values in target opens with \'etale
coordinates; they agree modulo $\pi$.  Define $T(a):H^1_\dR(\mathcal Y_K/K)\to H^1_\dR(\mathcal
X_K/K)$ by the formula~\eqref{eq:35.4} with $h_i$ replaced by $a_i$, the primitives converging
after inverting $p$ (\S\ref{sec:35.1}); the change-of-coordinate and endpoint
identities of the primitives converge as well.

\begin{proposition}\label{prop:35.4}
Let $D$ be the tube, in the generic fibre of the formal completion of $\mathcal X\times_O\mathcal
Y$, of the graph of $a$, with projections $q_1,q_2$.  Then $q_1^*$ is an isomorphism on de Rham
cohomology, $T(a)=(q_1^*)^{-1}q_2^*$, and $T(a)=z(a)$.
\end{proposition}

\begin{proof}
On an affine formal chart of the source with a lift $a_i$ into a target \'etale chart, the
completion of the product along the graph is the formal power series disc over this chart: the
fibre displacement $t-a_i^*t$ gives the map to the disc, and its inverse is determined uniquely on
successive powers of the ideal $(\pi,t-a_i^*t)$ by \'etaleness and the prescribed branch.  The
generic fibre is the product of the chart with the \emph{open} unit disc.  Intersections are
handled by restriction to an affine refinement, since on them the special graph lands in the
corresponding intersections of target charts.  The finite formal covers give admissible covers of
the generic fibres.  Every intersection on the source is affinoid, and on the tube it is
quasi-Stein, by Nicaise \cite[Definition~2.3, the paragraph after it, and Proposition~2.4]{Nic08},
which also records the vanishing of coherent cohomology there.  Hence \v{C}ech--de Rham complexes
compute de Rham cohomology on these spaces, including on the open-disc charts, and on source and
target this is the de Rham cohomology of the algebraic lifts after inverting $p$ (by the theorem of
formal functions, term by term, on the proper models).

Integration in the displacement variable from zero is a chain homotopy between the identity and
evaluation at the section followed by pull-back.  On a closed disc of radius $\rho<1$ the loss
$|1/n|_p\le n$ from dividing by $n$ is absorbed by passing to a disc of radius strictly between
$\rho$ and $1$, so the homotopy exists on the open disc.  Thus, on the source chart and on its full
inverse image in the tube, $q_1^*$ is a quasi-isomorphism of de Rham complexes; the natural
pull-back of \v{C}ech double complexes and the local contractions give that $q_1^*$ is an
isomorphism on cohomology (no gluing of the unrelated local sections into a global section of the
tube is needed).  For a \v{C}ech class $(b_{ij},\omega_i)$ pulled back by $q_2$, remove the
vertical terms with the local primitives $\phi_i(y)=\int_{a_i}^y\omega_i$ along the discs.  On an
overlap the adjusted transition is, by evaluation at $a_i$,
\[
  b_{ij}(y)-\phi_j(y)+\phi_i(y)=a_i^*b_{ij}+I_{a_i,a_j}(\omega_j),
\]
and the remaining one-form is $a_i^*\omega_i$.  This is~\eqref{eq:35.4}, so
$T(a)=(q_1^*)^{-1}q_2^*$.

For the identification with $z(a)$, take as local lifts the maps $[p^r]\circ a_i$, which lift the
homomorphism $h$ of Proposition~\ref{prop:35.3}(1).  The map on \v{C}ech classes computed with
these lifts is $T(a)\circ[p^r]^*$: the primitives pull back by the chain rule along the globally
lifted $[p^r]$ on the target, with the same zero initial value; equivalently, $1\times[p^r]$
carries one graph tube into the other over the same source and commutes with the projections.  By
Propositions~\ref{prop:35.1} and~\ref{prop:35.2} the same map is $h^*_\crys$, because
the composite lifts agree modulo $p$.  As $[p^r]^*=p^r$ on $H^1$, \eqref{eq:35.5} gives
\[
  p^r\,T(a)=h^*_\crys=p^r\,z(a),
\]
and we cancel $p^r$ over $K$.
\end{proof}

\subsection{Frobenius in the integral de Rham frame at an unramified place}
\label{sec:35.6}

In this subsection $O=W(\kappa)=\mathbf Z_p$, every prime $p$ is allowed, $\mathcal X$ is an elliptic
scheme over $\mathbf Z_p$, and $F:\mathcal X_s\to\mathcal X_s$ is the Frobenius endomorphism of the
special fibre over $\mathbf F_p$.  Write $a_p$ for its trace, so that $F^2-a_pF+p=0$ in
$\End(\mathcal X_s)$.  Here $e=1$ and $r=0$.  Let $\Psi$ be the endomorphism of the completion of
$\mathcal G_{\mathcal X}$ at the identity given by~\eqref{eq:35.6} for $a=F$ (Proposition~\ref{prop:35.3}(3), restricted to
the identity), and let $L$ be its differential, an endomorphism of the integral Lie lattice
$H^1_\dR(\mathcal X/\mathbf Z_p)$.

For a free $\mathbf Z_p$-module $M$ of finite rank with an endomorphism $T$, let $\Phi=\Sym(T)$ act
on $\Sym_{\mathbf Q_p}(M[1/p])$, write $x_v$ for the linear element attached to $v\in M$, and put
\[
  \delta f=\frac{\Phi f-f^p}{p}.
\]
Let $A(M,T)$ be the smallest $\mathbf Z_p$-subalgebra of $\Sym_{\mathbf Q_p}(M[1/p])$ that contains
the $x_v$ for $v\in M$ and is closed under $\delta$.

\begin{lemma}\label{lem:35.5}
Let $e_1,\dots,e_n$ be a basis of $M$ and put $X_{i,j}=\delta^jx_{e_i}$.  The monomials
$\prod_{i,j}X_{i,j}^{n_{ij}}$ with $0\le n_{ij}<p$ and finite support form a $\mathbf Z_p$-basis of
$A(M,T)$.  Giving $X_{i,j}$ the weight $p^j$, the leading term, for the polynomial degree, of
such a monomial is a unit times $\prod_ix_{e_i}^{n_i}/n_i!$ with $n_i=\sum_jn_{ij}p^j$.  In
particular the associated graded of $A(M,T)$ for the polynomial degree is the divided power algebra
$\Gamma_{\mathbf Z_p}(M)$.
\end{lemma}

\begin{proof}
The $X_{i,j}$ generate $A(M,T)$ by the rules $\delta(f+g)=\delta f+\delta g-\sum_{0<k<p}
\binom pk f^kg^{p-k}/p$ and $\delta(fg)=f^p\delta g+g^p\delta f+p\,\delta f\,\delta g$, together with
$\delta c=(c-c^p)/p\in\mathbf Z_p$ for $c\in\mathbf Z_p$.  By induction on $j$, the leading term of
$X_{i,j}$ is $\pm x_{e_i}^{p^j}/p^{(p^j-1)/(p-1)}$: the top-degree part of $\delta f$ is
$-(\text{top of }f)^p/p$.  For a digit monomial the leading term is therefore a unit times
$\prod_ix_{e_i}^{n_i}/p^{\sum_jn_{ij}(p^j-1)/(p-1)}$, and $\sum_jn_{ij}(p^j-1)/(p-1)=v_p(n_i!)$ by
Legendre's formula; since $n_i!/p^{v_p(n_i!)}$ is a unit, the leading term is a unit times
$\prod_ix_{e_i}^{n_i}/n_i!$.  These leading terms are distinct and form a basis of
$\Gamma_{\mathbf Z_p}(M)$, so the digit monomials are independent.  For spanning, replace
$X_{i,j}^p$ by $\Phi X_{i,j}-pX_{i,j+1}$.  The first summand equals $\delta^jx_{Te_i}$, which is a
polynomial of weighted degree at most $p^j$ in the generators: apply $\delta$ to sums and products
using $\Phi X_{i,r}=X_{i,r}^p+pX_{i,r+1}$, each application raising the weighted degree at most by
the factor $p$.  The second summand has the same weight and fewer factors.  Induction on the weight
and then on the number of factors shows that the digit monomials span.  The statement on the
associated graded follows from the leading terms.
\end{proof}

\begin{proposition}\label{prop:35.6}
In this setting:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The reduction of $\Psi$ is the pull-back $V_{\mathcal G}$ along the Frobenius of the special
  curve, and $L$ is the crystalline Frobenius on $H^1_\dR(\mathcal X/\mathbf Z_p)$, in the integral
  de Rham frame, with no change of basis beyond the tangent identification of
  \S\ref{sec:35.1}.
\item Modulo $p$, $L$ sends the class of $(b_{ij},\omega_i)$ to the class of $(b_{ij}^p,0)$; it has
  rank one and kernel the Hodge line, and it is not a scalar, for every $p$.  The characteristic
  polynomial of $L$ is $X^2-a_pX+p$, and a lift of a cyclic vector modulo $p$ gives an integral basis
  $v,Lv$, identifying the Lie lattice with $L$ with $D_p=\mathbf Z_p[X]/(X^2-a_pX+p)$ acting on
  itself by multiplication by $X$ \textup{(}with both components kept when $p\nmid a_p$\textup{)}.
\item Let $\mathrm{Dist}$ be the algebra of integral distributions of the identity completion
  \textup{(}the union over $n$ of the $\mathbf Z_p$-duals of the functions modulo the $(n+1)$-st
  power of the augmentation ideal, with convolution\textup{)}.  Then $\Psi_*D\equiv D^{*p}\pmod p$
  for every $D\in\mathrm{Dist}$, and, inside $\mathrm{Dist}\otimes\mathbf Q_p=\Sym_{\mathbf
  Q_p}(\Lie\otimes\mathbf Q_p)$ \textup{(}formal logarithm\textup{)}, where $\Psi_*=\Sym(L)$,
  \[
    \mathrm{Dist}=A\bigl(H^1_\dR(\mathcal X/\mathbf Z_p),L\bigr).
  \]
\end{enumerate}
The identification \textup{(3)} transports the whole distribution algebra of the formal group,
the distributions of its Hodge subgroup and all powers of $\Psi$; it does not assert that $\Psi$
preserves the Hodge subgroup, which is false at a supersingular prime, where $X^2-a_pX+p$ has no
root in $\mathbf Q_p$ and so $L$ has no rational eigenline.
\end{proposition}

\begin{proof}
(1) With $e=1$ we have $r=0$, and~\eqref{eq:35.6} applies on the identity completion.  All positive
Taylor terms of~\eqref{eq:35.6} vanish on reduction, so the reduction of $\Psi$ is $V_{\mathcal
G}=F^*$ on the special Picard extension.  By Propositions~\ref{prop:35.1},
\ref{prop:35.2} and~\ref{prop:35.3}(3), its differential is the crystalline pull-back of
$F$ in the integral lattice, which is the crystalline Frobenius.

(2) Modulo $p$ the Frobenius of the curve over $\mathbf F_p$ pulls a transition function back to its
$p$-th power and kills forms, while it leaves the dual-number parameter fixed; so the class of
$(b_{ij},\omega_i)$ goes to that of $(b_{ij}^p,0)$, and the map factors through $H^1(\cO)$.  It is
injective there: if $b_{ij}^p=v_j-v_i$ with $dv_i=0$, each $v_i$ is locally a $p$-th power on the
smooth curve (check in the function field with a separating variable and a $p$-basis, the constants
being perfect, and use normality to obtain regular roots), and since $p$-th powers are injective on
a reduced ring, $v_i=w_i^p$ gives $b_{ij}=w_j-w_i$.  The Hodge sequence then gives rank one with
kernel the Hodge line, so $L$ is not a scalar modulo $p$, also at $p=2$.  Crystalline pull-back on
$H^1$ is additive on homomorphisms of elliptic curves (by the K\"unneth and axes argument in the
proof of Proposition~\ref{prop:35.3}(1)), so $F^2-a_pF+p=0$ gives $L^2-a_pL+p=0$; since $L$ is
not a scalar modulo $p$, its characteristic polynomial is $X^2-a_pX+p$.  A vector whose reduction is
cyclic for $L\bmod p$ and its image under $L$ reduce to a basis, hence form an integral basis $v,Lv$,
and $v\mapsto1$ identifies the lattice with $D_p$.  (In the ordinary case $D_p\cong\mathbf
Z_p\times\mathbf Z_p$; the subring generated by one $p$-adic root alone would lose a factor.)

(3) On the special Picard extension $[p]=V_{\mathcal G}F_{\mathcal G}$, where $F_{\mathcal G}$ is the
relative (here absolute) Frobenius: applying Frobenius on the parameters and then pulling back along
the Frobenius of the curve sends a transition function to its $p$-th power and kills the connection
form, which is the $p$-th tensor power.  Let $D$ be a distribution of finite order over $\mathbf
F_p$ and $f$ a function.  The convolution power is $D^{*p}(f)=D^{\otimes p}(f(T_1+\dots+T_p))$,
with the formal group law.  Expanding, the coefficient of $\prod_kT_k^{\alpha_k}$ is invariant
under cyclic permutation, and so is $D^{\otimes p}(\prod_kT_k^{\alpha_k})=\prod_kD(T^{\alpha_k})$;
orbits of size $p$ contribute zero, and only the terms with $\alpha_1=\dots=\alpha_p=\alpha$
survive, with value $c_\alpha D(T^\alpha)^p=c_\alpha D(T^\alpha)$, because $D(T^\alpha)\in\mathbf
F_p$.  The same cyclic cancellation, after the diagonal substitution $T_k=T$, gives $f([p](T))=\sum_\alpha
c_\alpha T^{p\alpha}$; as $[p](T)=V_{\mathcal G}(T^p)$, this says $f\circ V_{\mathcal
G}=\sum_\alpha c_\alpha T^\alpha$.  Hence $D^{*p}(f)=D(f\circ V_{\mathcal G})$, that is,
$D^{*p}=(V_{\mathcal G})_*D$ over $\mathbf F_p$.  (Over a larger residue field the Frobenius twist
would have to be distinguished, and the identity fails already on constants.)  Over $\mathbf Z_p$
the dual of each finite order of the smooth formal group is free and reduces onto the dual over
$\mathbf F_p$, so the push-forward $\Psi_*$ of the integral formal homomorphism lifts the internal
$p$-th power: $\Psi_*D\equiv D^{*p}\pmod p$.

After inverting $p$ the formal logarithm identifies $\mathrm{Dist}\otimes\mathbf Q_p$ with
$\Sym_{\mathbf Q_p}(\Lie\otimes\mathbf Q_p)$ and $\Psi_*$ with $\Sym(L)$, and the order filtration
of $\mathrm{Dist}$ has associated graded the divided power algebra of the Lie lattice, by duality
in smooth coordinates whose linear part is the identity.  By the congruence, $\delta
D=(\Psi_*D-D^{*p})/p$ lies in $\mathrm{Dist}$ for $D\in\mathrm{Dist}$, so $\mathrm{Dist}$ is
$\delta$-closed and contains the Lie lattice; hence $A(H^1_\dR,L)\subset\mathrm{Dist}$.  By
Lemma~\ref{lem:35.5} both algebras have the same associated graded inside the same rational
graded algebra.  Subtracting equal leading symbols and inducting downward on the order, starting
with the constants, gives equality in every filtration degree.  No completion of the union of the
finite orders is taken.  The last sentence of the proposition was proved in~(2).
\end{proof}

\section{Four special pull-backs: explicit measures for the frame}
\label{sec:36}

Theorem~\ref{thm:B}(a) shows that the crystalline frame of a non-CM elliptic curve at a
supersingular prime has transcendence degree $3$.  This section gives a second, independent
argument for part of that statement, with explicit exponents.  It proves that the frame has
transcendence degree at least $2$, that every nonzero linear form in a projective splitting
matrix of the frame has $p$-adic size at least $\exp(-c_1h^3)$, and that a pair of coprime forms
of bounded degree cannot both have size below $\exp(-c_2h^5)$, where $h$ is one plus the
logarithm of the house of the coefficients.  The lower bound $2$ for the transcendence degree is
contained in Theorem~\ref{thm:B}(a), and the transcendence of the image of every algebraic line
is contained in Corollary~\ref{cor:1.1}.
(The $k_0$-structure on $H^1_\crys(C)\otimes\Cp$ in Corollary~\ref{cor:1.1} is, up to a scalar in $\Cp^\times$ (which does not change its $k_0$-lines), the one
transported from $W$ by $g$, since both are defined by an isomorphism with the standard
representation of $\cB\otimes\Cp$ that intertwines the action and is unique up to a scalar.)
What this section adds are the exponents $3$ and $5$ in~\eqref{eq:36.1} and~\eqref{eq:36.2}
below, and a proof that uses neither the exclusion theorem (Theorem~\ref{thm:3.1}) nor the
inputs of \S\S\ref{sec:2.2}--\ref{sec:2.5}; it uses the classical comparison of
\S\ref{sec:35}, the geometry of the universal vector extension, a zero estimate and an
elimination.

\subsection{Statement}
\label{sec:36.1}

Fix a prime $p$, any prime.  Let $E$ be an elliptic curve over $k_0$ without complex
multiplication, with good supersingular reduction $C$ at the place determined by
$k_0\hookrightarrow\Cp$, after a finite extension of the local field; we use the geometric special
fibre.  Let $\cB=\End^0_{\Fpbar}(C)^{\rm op}$ act on $U=H^1_\dR(E)$ by crystalline pull-back,
transported by the comparison (\S\ref{sec:1.1} and Proposition~\ref{prop:35.2}).  In a
rational basis of $\cB$ and an algebraic basis of $U$ this action is the frame $z$.

The algebra $\cB\otimes k_0$ splits.  Fix, over a fixed finite extension of the field of
definition of the data, an isomorphism $\iota:\cB\otimes k_0\to\End(W)$ with $\dim W=2$.  The
unital homomorphism $a\mapsto z(a)$ is then, by the Skolem--Noether theorem
\cite[Tag~074Q]{Stacks}, conjugation by an isomorphism $g:W\otimes\Cp\to U\otimes\Cp$:
\[
  z(a)=g\,\iota(a)\,g^{-1}\qquad(a\in\cB).
\]
The map $g$ is unique up to a scalar.  Put $x=[g]\in\mathbb P(\Hom(W,U))=\mathbb P^3$, and fix the
representative $g$ whose coordinates in the fixed bases have maximal $p$-adic absolute value $1$,
one of them being equal to $1$.  The entries of $z(a)$ for the finitely many elements of a basis lie
in a fixed finite extension of $\mathbf Q_p$ (the comparison of a proper good-reduction model over a
finite local field, after the finitely many special endomorphisms are defined), and so does $g$,
which is obtained by solving the linear intertwining system $g\iota(a)=z(a)g$, whose solution space
has dimension one.  Conversely $z$ is determined by $x$.  Hence $k_0(z)=k_0(x)$, where $k_0(x)$ is
generated by the ratios of the coordinates of $g$.  The locus $\{\det\ne0\}$ of $\mathbb P^3$ is
identified with $\Rep(\cB)$ by $[y]\mapsto(a\mapsto y\iota(a)y^{-1})$ (Lemma~\ref{lem:5.1}).

A \emph{form over} a number field $K_{\rm c}\subset k_0$ is a homogeneous polynomial in the four
coordinates of $\Hom(W,U)$ with coefficients in the ring of integers $\cO_{K_{\rm c}}$; its
\emph{house} is the largest house of a coefficient.

\begin{theorem}\label{thm:36.1}
Let $p$, $E$, $C$, $\iota$ and the normalized $g$ be as above, for an elliptic curve $E$ over
$k_0$ without complex multiplication with good supersingular reduction at the place determined by
$k_0\hookrightarrow\Cp$, after a finite extension of the local field; $p=2$, $p=3$ and ramified
models are allowed.  Let $K_{\rm c}\subset k_0$ be a number field, enlarged once to contain the
field of definition of $\iota$, and let $D\ge1$.  There are constants $c_1$, and $c_2=c_2(D)$,
depending only on $E$, $p$, the embeddings, the bases, $\iota$, $K_{\rm c}$ and $D$, such that for
every $H\ge2$, with $h=1+\log H$, the following hold.
\begin{enumerate}[label=\textup{(Z\arabic*)}]
\item For every nonzero linear form $\ell$ over $K_{\rm c}$ of house at most $H$,
  \begin{equation}\label{eq:36.1}
    -\log|\ell(g)|_p\le c_1h^3 .
  \end{equation}
\item For every two forms $P,Q$ over $K_{\rm c}$ of house at most $H$, with $1\le\deg P,\deg Q\le
  D$, that have no common factor of positive degree over $k_0$,
  \begin{equation}\label{eq:36.2}
    -\log\max\bigl(|P(g)|_p,|Q(g)|_p\bigr)\le c_2h^5 .
  \end{equation}
\item $2\le\trdeg_{k_0}k_0(z)\le3$.
\end{enumerate}
In particular the four coordinates of $g$ are linearly independent over $k_0$, and every line in
$W$ defined over $k_0$ is carried by $g$ to a line in $U\otimes\Cp$ that is not defined over $k_0$.
\end{theorem}

A zero value counts as $-\log0=\infty$, so~\eqref{eq:36.1} and~\eqref{eq:36.2} include the
assertion that the values are not zero.  A hyperplane here is a hyperplane in the coordinates of
$g$; an affine linear combination of the entries of $z$ corresponds in general to a quadric in $g$.
The consequences of Theorem~\ref{thm:36.1} in the sixteen coordinates of $z$ are in
\S\ref{sec:36.9}.

The last two assertions follow from~\eqref{eq:36.1}: a $k_0$-linear relation among the coordinates
of $g$ has, after scaling, coefficients in some $\cO_{K_{\rm c}}$, and it would give $\ell(g)=0$.  For
a $k_0$-line $\Lambda\subset W$, choose a nonzero linear functional $\lambda$ on $U$ defined over
$k_0$ and a nonzero vector $w\in\Lambda$ over $k_0$; if $g(\Lambda)$ were defined over $k_0$, then
some such $\lambda$ would vanish on it, and $y\mapsto\lambda(yw)$ is a nonzero linear form in $y$
over $k_0$ with value $0$ at $g$.  The upper bound in~(Z3) is the dimension of $\Rep(\cB)\cong\PGL_2$
over $k_0$ (Lemma~\ref{lem:5.1}).

Throughout the proof, $c,c',c_3,c_4,\dots$ denote positive constants that depend only on the data
fixed in the theorem (and on $D$ where indicated), not on $H$ or on the auxiliary integers chosen
below.

\subsection{An integral formal map}
\label{sec:36.2}

Let $\cE$ be a good model of $E$ over the ring of integers $O$ of a finite extension $K$ of $\mathbf
Q_p$, with uniformizer $\pi$, over which the finitely many special endomorphisms used below, the
splitting and $g$ are defined; put $\mathcal G=\mathcal G_\cE=\operatorname{Pic}^{\nabla,0}_{\cE/O}$
(\S\ref{sec:35.1}).  Write $G$ for the corresponding algebraic group over $k_0$: the
universal vector extension of $E^\vee$, an extension of $E^\vee$ by the vector group of invariant
differentials, with $\Lie G=U$.  Model and algebraic coordinates on the generic fibre are identified
by base change; a fixed change of local basis, even a nonintegral one, costs only constants.

Choose a basis $a_0=1,a_1,a_2,a_3$ of $\cB$ consisting of endomorphisms of $C$ (clearing rational
denominators once); a change of the rational basis is a fixed rational linear change.  By
Proposition~\ref{prop:35.3}(2), with $N=r+v_p(u)$ in its notation, each $a_i$ gives a homomorphism
of $\pi$-adic formal completions $\mathcal G^\wedge\to\mathcal G^\wedge$ over $O$ with differential
$p^Nz(a_i)$, the same $N$ for all four.  Together they give an integral formal homomorphism
\[
  \Psi:\mathcal G^\wedge\longrightarrow\mathcal H^\wedge,\qquad \mathcal H=\mathcal G^4 ,
\]
whose differential is $v\mapsto(p^Nz(a_i)v)_i$.  Writing $v=p^{-N}g\,w$ with $w\in W\otimes\Cp$,
which is legitimate in characteristic zero only, the image of the differential is
\begin{equation}\label{eq:36.3}
  V_g=\{(g\,\iota(a_i)\,w)_{0\le i\le3}:w\in W\otimes\Cp\}\subset U^4\otimes\Cp .
\end{equation}
No division by $p$ is made in the integral construction.  By Proposition~\ref{prop:35.3}(3) the
reduced image $B_0$ of $[p]$ on $\mathcal G_s$ is a smooth proper subgroup of dimension one, an
elliptic curve; and the restriction of $\Psi$ to the completion along $B_0$ is integral as well.

\subsection{Planes, subgroups and ranks}
\label{sec:36.3}

Put $H_*=G^4$ and $A=(E^\vee)^4$, so that $H_*$ is an extension of $A$ by a vector group $V$ of
dimension $4$.  Over an algebraically closed field of characteristic zero the map
\begin{equation}\label{eq:36.4}
  \Hom(W,U)\otimes W\longrightarrow U^4,\qquad y\otimes w\longmapsto(y\,\iota(a_i)\,w)_i ,
\end{equation}
is an isomorphism: in matrix units of $\End W$ the four outputs are the two columns of $y$
multiplied by the two coordinates of $w$, after reordering, and changing the basis of the matrix
algebra is invertible.  For \emph{every} $y\ne0$ write $V_y=y\otimes W$, and for a nonzero linear
functional $\ell$ on $\Hom(W,U)$ write $L_\ell=(\ker\ell)\otimes W$; these have dimensions $2$ and
$6$, and $V_g$ of~\eqref{eq:36.3} is the plane $V_y$ at $y=g$.

\begin{lemma}\label{lem:36.2}
Let $H'$ be a proper connected algebraic subgroup of $H_*$ over $k_0$.  Write $4-\nu_A$ for the
dimension of its image in $A$ and $4-\nu_V$ for the dimension of $H'\cap V$.  Then
\begin{equation}\label{eq:36.5}
  1\le\nu_A\le4,\qquad 0\le\nu_V\le\nu_A,\qquad \operatorname{codim}H'=\nu_A+\nu_V .
\end{equation}
Moreover there is a rational matrix $Q_0$ of rank $\nu_A$ whose rows $b_1,\dots,b_{\nu_A}$ are
rational elements of $\End^0(E^\vee)^4=\mathbf Q^4$, such that the image of $H'$ under the
homomorphism of universal extensions defined by $Q_0$ lies in the vector kernel, and has dimension at
most $\nu_A-\nu_V$ there.
\end{lemma}

\begin{proof}
Let $A'$ be the image of $H'$ in $A$, an abelian subvariety of dimension $b=4-\nu_A$, and
$V'=H'\cap V$.  Choose $b$ coordinates of $A=J^4$, $J=E^\vee$, whose differentials are independent on
$\Lie A'$; projection onto them is an isogeny $A'\to J^b$, since its kernel has dimension zero and its
image is closed and of full dimension.  Multiplying each remaining coordinate on $A'$ by a positive
integer that kills the kernel makes it descend through the isogeny, by faithfully flat descent; this
gives a matrix $Q$ of rank $4-b$ of relations among the coordinates, with entries in $\End(J)$.
Since $E$ has no complex multiplication, $\End(J)=\Z$, and this persists after any extension of
algebraically closed fields of characteristic zero: spread a putative endomorphism over a connected
integral base of finite type over $k_0$; at a closed point it is multiplication by an integer, and its
action on every finite torsion subgroup is constant by connectedness, hence it is that integer
everywhere by density of torsion.  So $Q$ has rational rows after clearing one scalar; this is
$Q_0$.  (The cases $b=0$ and $b=4$ are included, with the empty matrix.)

On $H^1(A,\cO)$ the projection onto the selected coordinates restricts to an isomorphism on
$H^1(A',\cO)$, by the inverse isogeny up to a nonzero scalar and the K\"unneth multiplication
formula; so the kernel of the restriction $H^1(A,\cO)\to H^1(A',\cO)$ has dimension $4-b=\nu_A$, and
it is exactly the span of the rows of $Q_0$.  For an abelian variety, a vector torsor with a chosen
zero above the identity carries a unique group extension law: on the square of the base the sum
torsor and the pull-back along addition have equal classes, by K\"unneth and the two axes, and
their isomorphism normalized at the double origin is unique, because global functions on each proper
connected power are constant; associativity, unit and commutativity follow from the same uniqueness
on products, and inverses from the unique solution in the opposite fibre.  Thus extensions by
$\mathbf G_a$ are identified with $H^1(\cO)$, and universality identifies the dual of the vector
kernel of the universal extension with $H^1(\cO)$; on four copies the identification is the product
of the one-dimensional one.

The extension $H_*|_{A'}$ splits after the quotient by $V'$, with $H'/V'$ as a section.  Hence the
dual of $V/V'$ lies in the kernel of restriction to $A'$, that is, in the row span of $Q_0$, and
$\ker Q_0\subset V'$ on the vector coordinates.  In particular $\dim V'\ge4-\nu_A$, i.e.\ $\nu_V\le
\nu_A$; and $\operatorname{codim}H'=(4-\dim A')+(4-\dim V')=\nu_A+\nu_V$.  As $H'$ is proper,
$\nu_A\ge1$ (if $\nu_A=0$ then $\ker Q_0=V\subset V'$ and $H'=H_*$).  The homomorphism defined by
$Q_0$ on universal extensions acts by the same matrix on the four vector coordinates; it kills $A'$,
so it maps $H'$ into the vector kernel, and the image of $V'$ there has dimension at most
$\nu_A-\nu_V$, because $Q_0$ applied to the codimension-$\nu_V$ subspace $V'$, which contains $\ker
Q_0$, has image of dimension $\dim V'-\dim\ker Q_0=(4-\nu_V)-(4-\nu_A)$.  After the quotient by this
image, the remaining homomorphism from the abelian variety $A'$ to a vector group is zero.
\end{proof}

For a subspace $S\subset\Lie H_*$ and $H'$ as in the lemma, write $r(S,H')$ for the dimension of the
image of $S$ in $\Lie H_*/\Lie H'$.

\begin{lemma}\label{lem:36.3}
For every $y\ne0$ and every nonzero $\ell$,
\begin{equation}\label{eq:36.6}
  r(V_y,H')\ \ge\ \nu_V-\nu_A/2,\qquad r(L_\ell,H')\ \ge\ \nu_V+\nu_A/2 .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:36.2}, the quotient $\Lie H_*/\Lie H'$ receives the map induced by $Q_0$ on
vector coordinates, $U^4\to U^{\nu_A}$, $(v_i)_i\mapsto(\sum_ib_{ji}v_i)_j$, followed by the loss of at
most $\nu_A-\nu_V$ dimensions.  Under~\eqref{eq:36.4} the row $b_j$ corresponds to a rational
quaternion, still written $b_j\in\cB$, and the composite on $y\otimes W$ is $w\mapsto(y\iota(b_j)w)_j$.

\emph{First inequality.}  We show that $w\mapsto(y\iota(b_j)w)_{j\le\nu_A}$ has rank at least
$\lceil\nu_A/2\rceil$; subtracting the loss $\nu_A-\nu_V$ gives
$r(V_y,H')\ge\lceil\nu_A/2\rceil-\nu_A+\nu_V\ge\nu_V-\nu_A/2$.  The rank is at least one, since every
nonzero rational quaternion is invertible, so $\iota(b_1)$ is invertible and $y\iota(b_1)\ne0$.  Let
$\nu_A\ge3$; we show that the rank is two.  If $y$ is invertible, one row is already injective.
Otherwise $y=v\lambda$ has rank one, with $v\in U$ and $\lambda\in W^*$ nonzero.  A common kernel
vector $w\ne0$ of three of the rows would make the functional $\phi:X\mapsto\lambda(Xw)$ on $\End W$
vanish on the scalar extension of the span of three independent rational quaternions among
$b_1,\dots,b_{\nu_A}$; these remain independent after extension of scalars.  The reduced trace
pairing on $\cB$ is nondegenerate over $\Q$ (pass to a splitting field), so the annihilator of that
three-dimensional rational span is a line generated by a nonzero rational quaternion $c$, which is
invertible because $\cB$ is a division algebra; after extension of scalars the annihilator line of
the extended span is spanned by $\iota(c)$, an invertible matrix.  But $\phi$ is represented, for the
split trace pairing $\tr(XY)$, by the nonzero rank-one matrix $w\lambda$, which is not a multiple of an
invertible matrix.  This contradiction proves the claim.  It is here that the rows must be rational
quaternions: for arbitrary split matrices the conclusion fails (take $y=E_{11}$, $w=e_1$, and the
three rows $E_{12},E_{21},E_{22}$, all killed).

\emph{Second inequality.}  On $L_\ell$ the composite has full rank $2\nu_A$ minus a deficiency, which
is the dimension of the intersection of the dual row space $U^*\otimes\mathrm{row}(Q_0)$ with
$\ell\otimes W^*$ inside the dual of~\eqref{eq:36.4}; this deficiency is at most $\dim W^*=2$.  For
$\nu_A=1$ it is zero: a nonzero element would give $\mu(y\iota(b)w)=\ell(y)\nu(w)$ for all $y,w$, with
$\mu,\nu,b$ nonzero; as $y$ varies, the row vectors $\mu y\iota(b)$ sweep all of $W^*$, which is
impossible for the right side.  For $\nu_A<4$ the deficiency cannot be two.  Otherwise the two
independent dual elements of $\ell\otimes W^*$ annihilate the whole Lie kernel of $Q_0$, which
contains every tuple $(c_iv)_i$ for a fixed nonzero rational vector $c$ in the kernel of $Q_0$ and
arbitrary $v\in U$.  Under~\eqref{eq:36.4} such a tuple is $\sum_j(v\otimes e_j^*)\otimes Te_j$,
where $T$ represents, for the trace pairing, the functional on $\End W$ taking $\iota(a_i)$ to $c_i$;
the reduced trace pairing identifies that nonzero rational functional with a nonzero rational
quaternion, so $T$ is invertible.  Contracting with the two independent elements of $\ell\otimes
W^*$ then gives $\sum_j\ell(v\otimes e_j^*)Te_j=0$ for all $v$, hence $\ell=0$, a contradiction.
Thus the deficiency is at most $\nu_A/2$ in every case ($0$ for $\nu_A=1$; at most $1$ for
$\nu_A=2,3$; at most $2$ for $\nu_A=4$).  Subtracting also the loss $\nu_A-\nu_V$ gives
$r(L_\ell,H')\ge2\nu_A-\nu_A/2-\nu_A+\nu_V$.
\end{proof}

These arguments use the absence of complex multiplication only through the rationality of $Q_0$,
and no open-image hypothesis.

\subsection{Sections, jets and a zero estimate}
\label{sec:36.4}

For integers $d,f\ge1$ compactify the vector torsor $H_*\to A$ to a projective bundle $\bar H_*\to
A$ with fibres $\mathbb P^4$, by homogenizing the translation transitions, and put
\[
  \cM_{d,f}=\operatorname{pr}^*\cL^d\otimes\cO(f),
\]
where $\cL$ is a fixed ample product bundle on $A$, extended over the good model (we take the
external product of $\cO_J(3[0])$ on the four factors, or a fixed higher power), and $\cO(1)$ is the
relative hyperplane bundle, canonically trivial on the affine torsor.  Write $\mathsf H$ and
$\mathsf P$ for the classes of $\operatorname{pr}^*\cL$ and $\cO(1)$.  Both are nef: for the relative
class, the bundle whose projectivization is $\bar H_*$, or its dual, is filtered with trivial
quotients, so every quotient line bundle on a curve has nonnegative degree; its total Chern class is
$1$.  The projective bundle formula \cite[Lemmas~42.36.1, 42.36.2 and~42.38.2]{Stacks} gives
\begin{equation}\label{eq:36.7}
  (d\mathsf H+f\mathsf P)^8=c\,d^4f^4,\qquad
  \deg_{\cM_{d,f}}\bar H'\ge c'\,d^{4-\nu_A}f^{4-\nu_V}
\end{equation}
for the closure $\bar H'$ of a subgroup $H'$ as in Lemma~\ref{lem:36.2}: for the second,
intersect first on the image of $H'$ in $A$ and then on the projective linear generic fibres.
Translation on the group extends to the compactification, preserves the relative class and bundle,
and changes the base bundle by a twist of degree zero.

\emph{Jets.}  Take Taylor coefficients at the identity in exponential coordinates, in a fixed frame of
the bundle there.  For a subspace $S\subset\Lie H_*$, use variables for $S$ and independent variables
for the whole of $\Lie H_*$, adding the two vectors before exponentiating; keep the total orders $<m$
in the first variables and $<n$ in the second.  A spanning list of $S$ with redundancies is allowed,
since the linear substitution is onto $S$.  These coefficients are the rows of a matrix whose columns
are sections of $\cM_{d,f}$.

\begin{lemma}[zero estimate]\label{lem:36.4}
There is $c_3$ with the following property.  Let $1\le n\le m$ and $S\subset\Lie H_*$.  If a nonzero
section of $\cM_{d,f}$ has all the jets just described equal to zero, then for some proper connected
subgroup $H'$ as in Lemma~\ref{lem:36.2}, with $r=r(S,H')$,
\begin{equation}\label{eq:36.8}
  m^rn^{\nu_A+\nu_V-r}\le c_3\,d^{\nu_A}f^{\nu_V} .
\end{equation}
The constant does not depend on $S$, $m$, $n$, $d$, $f$.
\end{lemma}

\begin{proof}
For $j=0,\dots,9$ let $X_j$ be the closed subset of $H_*$ where all invariant derivatives of the local
expression of the section of orders through $\lfloor jm/20\rfloor$ along $S$ and through
$\lfloor jn/20\rfloor$ in the ambient variables vanish, the mixed derivatives in that rectangle
included.  By the product rule these sets do not depend on the frame, and all of them contain the
identity.  $X_0$ is the zero set of a nonzero section, so it has dimension at most $7$; hence two
consecutive $X_j\supset X_{j+1}$ have equal dimension.  Then a component $Y$ of $X_{j+1}$ of maximal
dimension is a component of $X_j$.  The solutions $a$ of $a+Y\subset X_j$ have the identity component of
the stabilizer of $Y$ as a component: the sum of an irreducible solution component through zero with
$Y$ has irreducible closure in $X_j$ containing $Y$, hence equal to $Y$.  This stabilizer is proper,
since $Y\ne H_*$.  Let $H'$ be its identity component.

The equations $a+Y\subset X_j$ can be furnished by sections of $\cM_{d+c_4,f}$ with $c_4$ fixed.  For
$y\in Y$, translate the section by a variable $t$ near $y$, multiply by a section of the inverse of the
Picard twist tensored with $\cL^{c_4}$ on the base, and take Taylor coefficients in $t$ at $y$.  The
twist $t_x^*\cL^d\otimes\cL^{-d}$ has inverse $t_{-dx}^*\cL\otimes\cL^{-1}$, by additivity of the
polarization map; so a single extra power of $\cL$ suffices ($c_4=1$), whatever $d$ and the number of
derivatives: in family, after removing the line from the parameter by rigidifying at the origin, a
section of the auxiliary bundle is obtained by translating a section of $\cL$ by $-dx$, and at each
required point it can be chosen nonzero by global generation \cite[Chap.~II, (2.26), and p.~24]{vdGM} (on each elliptic factor $\cO(3[0])$ is very ample, and external tensor products of globally generated bundles are globally generated).
The product rule then gives exactly the simultaneous equations on the affine group; no degree term
proportional to an order of derivation is needed.

Along $H'$ each resulting equation vanishes with remaining orders at least $\lfloor m/20\rfloor$ and
$\lfloor n/20\rfloor$ inclusive, because $H'+Y=Y$.  At the generic point of $H'$ choose $r$ directions
of $S$ independent modulo $\Lie H'$ and complete them by ambient directions to a basis of a normal
space.  The normal Taylor series of the equations have zero coefficients for all monomials through
both remaining orders; translation by the formal exponential of the chosen complement gives normal
coordinates, since its map on conormal spaces is invertible, and induces an isomorphism of completed
generic normal rings.  The equations lie in the sum of the ideals of the corresponding powers of the
two blocks of variables, and the quotient by that sum has length at least $c\,m^rn^{\nu_A+\nu_V-r}$
(also when a block is empty or a floor vanishes; the order-zero condition gives a factor $1$ in a
direction with a small budget).  The same lower bound holds for the ideal generated by any chosen
combinations of the equations, since the excluded rectangle is closed downward.  Choose
$\nu_A+\nu_V$ general combinations isolating $H'$ at its generic point, by prime avoidance
successively in that regular local ring; they form a system of parameters, and their intersection
multiplicity along the proper component $\bar H'$ is the length of the quotient.
We now bound this length.  Write $\cM=\cM_{d,f}$, $\cM'=\cM_{d+c_4,f}$, $c=\nu_A+\nu_V$, let
$s_1,\dots,s_c$ be the chosen combinations, which are sections of $\cM'$, let $\eta$ be the
generic point of $\bar H'$ and $R=\cO_{\bar H_*,\eta}$, a regular local ring of dimension $c$,
in which $s_1,\dots,s_c$, read through a trivialization of $\cM'$ at $\eta$, form a system of
parameters and therefore a regular sequence.  For a closed subscheme $Z$ of
dimension $m$ and line bundles $\mathcal N_1,\dots,\mathcal N_m$ we use the intersection numbers
$(\mathcal N_1\cdots\mathcal N_m\cdot Z)$ of \cite[Definition~33.45.3 (Tag~0BEP)]{Stacks}, extended linearly
to cycles.

\emph{Positivity.}  For every integral closed $W\subset\bar H_*$ of dimension $m$ and $i+j=m$,
$(\mathsf H^i\mathsf P^j\cdot W)\ge0$.  Let $\mathcal G$ be the rank-five bundle on $A$ with
$\bar H_*=\operatorname{Proj}\operatorname{Sym}\mathcal G$ and $\cO(1)$ its tautological
quotient; as recalled above, $\mathcal G$ has a filtration by subbundles
$0=\mathcal G_0\subset\mathcal G_1\subset\cdots\subset\mathcal G_5=\mathcal G$ with trivial graded pieces (if it is the dual of $\mathcal G$ that is so filtered, the annihilators of
that filtration give one for $\mathcal G$).  The section of $\cO(1)$ given by a generator of $\mathcal G_1\cong\cO_A$ vanishes exactly
on the projective subbundle $\operatorname{Proj}\operatorname{Sym}(\mathcal G/\mathcal G_1)$, an
effective Cartier divisor on which $\cO(1)$ restricts to the tautological quotient of a bundle of
the same kind and smaller rank.  We induct on $m$ plus the rank of the bundle: each step below lowers one of them and keeps the other.  If $m=0$ the number is
$\chi(W,\cO_W)>0$.  If $i\ge1$, the global generation of $\cL$ gives a section of
$\operatorname{pr}^*\cL$ not vanishing identically on $W$; its zero scheme $D$ on $W$ is an
effective Cartier divisor, and $(\mathsf H^i\mathsf P^j\cdot W)=(\mathsf H^{i-1}\mathsf P^j\cdot D)$
\cite[Lemma~33.45.8 (Tag~0BEU)]{Stacks}, a sum with positive coefficients of numbers of the same
kind on integral subschemes of dimension $m-1$ \cite[Lemma~33.45.6 (Tag~0BES)]{Stacks}.  If $i=0$
and $W$ is not contained in the projective subbundle, the section of $\cO(1)$ above does the same.
If $W$ is contained in it, the number is computed there, by the induction on the rank; in rank one
$\cO(1)$ is trivial and the number is $0$ for $m\ge1$.  By multilinearity \cite[Lemma~33.45.5
(Tag~0BER)]{Stacks}, $(\cM'^m\cdot W)\ge0$ and $(\cM'^m\cdot W)\ge(\cM^m\cdot W)\ge0$ for every
such $W$.

\emph{Successive intersection.}  Put $\alpha_0=[\bar H_*]$.  Given an effective cycle
$\alpha_k=\sum_Wm_W[W]$ of dimension $8-k$, let $\alpha_k'$ be the sum of the terms with $W$ not
contained in the zero scheme of $s_{k+1}$, and let $\alpha_{k+1}=\sum m_W[Z(s_{k+1}|_W)]$, the
sum over the terms of $\alpha_k'$, where $[Z(s_{k+1}|_W)]$ is the cycle of the effective Cartier
divisor $Z(s_{k+1}|_W)$ of $W$ (its components of dimension $7-k$, with the lengths of the local
rings at their generic points).  By Lemmas~33.45.8 and~33.45.6 of \cite{Stacks},
$(\cM'^{7-k}\cdot\alpha_{k+1})=(\cM'^{8-k}\cdot\alpha_k')$, and this is at most
$(\cM'^{8-k}\cdot\alpha_k)$ by positivity.  Hence $(\cM'^{8-c}\cdot\alpha_c)\le(\cM'^8\cdot\bar
H_*)$.

The components of $\alpha_k$ through $\eta$ correspond to the primes $\mathfrak p\subset R$ with
$\dim R_{\mathfrak p}=k$, and we claim that the coefficient of the one given by $\mathfrak p$ is
$\operatorname{length}R_{\mathfrak p}/(s_1,\dots,s_k)$ if $\mathfrak p\supset(s_1,\dots,s_k)$
and $0$ otherwise.  This holds for $k=0$.  If it holds for $k$, then no component of $\alpha_k$
through $\eta$ is discarded: $R/(s_1,\dots,s_k)$ is Cohen--Macaulay, so its associated primes are
its minimal primes, and $s_{k+1}$, a nonzerodivisor on it, lies in none of them.  For $\mathfrak q$
with $\dim R_{\mathfrak q}=k+1$ containing $s_1,\dots,s_{k+1}$, the coefficient of $\mathfrak q$
in $\alpha_{k+1}$ is then
$\sum_{\mathfrak p}\operatorname{length}R_{\mathfrak p}/(s_1,\dots,s_k)\cdot
\operatorname{length}R_{\mathfrak q}/(\mathfrak p,s_{k+1})$ over the minimal primes $\mathfrak p$
of $(s_1,\dots,s_k)R_{\mathfrak q}$, which is $\operatorname{length}R_{\mathfrak
q}/(s_1,\dots,s_{k+1})$ by \cite[Lemma~42.3.2 (Tag~02QG)]{Stacks} applied to the
one-dimensional ring $R_{\mathfrak q}/(s_1,\dots,s_k)$ and the nonzerodivisor $s_{k+1}$.  At $k=c$
the coefficient of $[\bar H']$ in $\alpha_c$ is $\ell=\operatorname{length}R/(s_1,\dots,s_c)$, the
length above.  By positivity the other terms of $\alpha_c$ contribute nonnegatively, so
\[
  \ell\cdot\deg_{\cM}\bar H'\le\ell\cdot(\cM'^{8-c}\cdot\bar H')\le(\cM'^{8-c}\cdot\alpha_c)
  \le(\cM'^8\cdot\bar H_*)=((d+c_4)\mathsf H+f\mathsf P)^8 .
\]
With~\eqref{eq:36.7} this proves~\eqref{eq:36.8}.
\end{proof}

\begin{lemma}[height and size]\label{lem:36.5}
There are $R\asymp d^4f^4$ sections of $\cM_{d,f}$, linearly independent, defined over one fixed
number field.  Their jets through total order $b$ in a fixed algebraic Lie basis have joint
logarithmic denominator and archimedean coefficient bound
\begin{equation}\label{eq:36.9}
  O\bigl((d+f+b)\log(2+d+f+b)\bigr).
\end{equation}
At the chosen place all of them are integral on the affine group up to a common scalar of valuation
$O(d+f)$.
\end{lemma}

\begin{proof}
A joint denominator below may be taken to be one positive rational integer.  Use a fixed finite
affine trivializing cover of the torsor, with vector coordinates $v_i$ differing by additive cocycles
$c_{ij}$.  For an invariant vector field $\xi$ on the base, the cocycle of logarithmic derivatives of
the transition functions of $\cL$ along $\xi$ represents the polarization differential applied to
$\xi$ (differentiate $t_x^*\cL\otimes\cL^{-1}$ in the dual-number definition of the tangent space to
the Picard group); by the identification of extensions with $H^1(\cO)$ in the proof of
Lemma~\ref{lem:36.2}, its class is that of a linear form $\lambda_\xi(c_{ij})$, with the sign
fixed by the local frames.  Hence for a fixed invariant lift $\tilde\xi$ the local operators
\[
  \tilde\xi+d\bigl(\lambda_\xi(v_i)+b_{\xi,i}\bigr)
\]
glue on the pull-back of $\cL^d$, for suitable regular functions $b_{\xi,i}$ on the base charts given
by a coboundary (the relevant \v{C}ech cocycle represents zero, so fixed regular coboundaries exist on
the finite cover).  The four linear forms coming from a basis are independent, because the
polarization isogeny has invertible differential in characteristic zero.  An invariant lift commutes
with fibre translations, so it differentiates a fibre coordinate into a function on the base.

Start from $(d+1)^4\asymp d^4$ independent products of $d$ fixed base sections: on each factor
choose $1$ and a Weierstrass function $x$ with a pole of order two in $H^0(J,\cO_J(3[0]))$; products of
$d$ of them give $d+1$ independent sections on each factor, by their distinct pole orders.  Apply to
them all ordered products of the operators above of total length at most $f$.  The top fibre terms
are $d^{|\beta|}\lambda^\beta$ times the initial section, and these are distinct monomials in
independent linear forms; ordering by fibre degree proves independence.  Homogenizing gives sections
on the compactification, $R\asymp d^4f^4$ in number.

On an identity chart the ring of $H_*$ is $F'[y_1,\dots,y_r,v_1,\dots,v_4]/\mathfrak a$ for a
fixed number field $F'$, where the $y_i$ generate the ring of an affine neighbourhood of the
origin of $A$ over which the torsor and $\cL$ are trivial, the inverses that are needed
included, and the $v_l$ are the vector coordinates.  A derivation $\theta$ of this ring is
induced by the polynomial vector field
$\sum_iP_{\theta,i}\,\partial/\partial y_i+\sum_lQ_{\theta,l}\,\partial/\partial v_l$, for any
polynomials representing $\theta(y_i)$ and $\theta(v_l)$: this field maps $\mathfrak a$ into
itself, because the image of $\theta q$ is $\theta(\bar q)=0$ for $q\in\mathfrak a$.  Fix such
representatives for the eight invariant fields of the fixed algebraic Lie basis and for the four
invariant lifts $\tilde\xi$, and polynomials
representing the functions $\lambda_\xi(v)+b_\xi$ of the four operators and the local expressions
of the two base sections on each factor.  Let $\delta_0\ge1$ bound the degrees of all these
polynomials, let $d_0$ be a positive integer clearing the denominators of their coefficients,
and let $c_\Sigma\ge1$ bound the sums of the absolute values of their coefficients at every
embedding $\tau$ of $F'$.  Write $|\Phi|_\tau$ for the sum of the absolute values of the
coefficients of a polynomial $\Phi$ at $\tau$.  For a monomial $x^\mu$ of degree $D'$ in the
generators, $\theta x^\mu=\sum_i\mu_ix^{\mu-e_i}P_{\theta,i}$, the sum over all the generators,
has degree at most $D'-1+\delta_0$ and $|\theta x^\mu|_\tau\le D'c_\Sigma$.  Hence, for $\Phi$
of degree at most $D'$ with $d'\Phi$ integral: an invariant derivation gives a polynomial of
degree at most $D'+\delta_0$, with $|\cdot|_\tau\le c_\Sigma D'\,|\Phi|_\tau$ and denominator
dividing $d_0d'$; and one of the operators $\tilde\xi+d(\lambda_\xi(v)+b_\xi)$ gives a polynomial
of degree at most $D'+\delta_0$, with $|\cdot|_\tau\le c_\Sigma(D'+d)\,|\Phi|_\tau$ and
denominator dividing $d_0d'$, the order-zero term being multiplied by the integer $d$.  The
local expression $\Phi_0$ of a starting section is a product of $4d$ base sections; so
$\deg\Phi_0\le4d\delta_0$, $|\Phi_0|_\tau\le c_\Sigma^{4d}$ and $d_0^{4d}\Phi_0$ is integral.  By
induction on the length $a$ of a word in the operators and the derivations, the result
$\Phi_a$ of applying the word to $\Phi_0$ satisfies
\begin{gather*}
  \deg\Phi_a\le(4d+a)\delta_0,\qquad d_0^{\,4d+a}\Phi_a\ \text{integral},\\
  |\Phi_a|_\tau\le c_\Sigma^{\,4d}\prod_{s<a}c_\Sigma\bigl((4d+s)\delta_0+d\bigr)
  \le c_\Sigma^{\,4d+a}\bigl((\delta_0+1)(4d+a)\bigr)^a;
\end{gather*}
this is the induction of Lemma~\ref{lem:46.7}(c).  A jet of order $\gamma$, $|\gamma|\le b$, of
one of the $R$ sections is $1/\gamma!$ times the value at the identity of such a $\Phi_a$ with
$a\le f+b$.  The identity has fixed coordinates in $F'$; let $d_1$ be a positive integer
clearing their denominators and $c_\eta\ge1$ a bound for their absolute values.  As $\gamma!$
divides $b!$, the positive integer
\[
  \Delta=b!\;d_0^{\,4d+f+b}\,d_1^{(4d+f+b)\delta_0}
\]
clears the denominators of all the jets through total order $b$ of all the sections, and
$\Delta$ times each jet has absolute value at most
$\Delta\,c_\Sigma^{\,4d+f+b}\bigl((\delta_0+1)(4d+f+b)\bigr)^{f+b}c_\eta^{(4d+f+b)\delta_0}$ at every
embedding.  The logarithms of $\Delta$ and of this bound are
$O\bigl((d+f+b)\log(2+d+f+b)\bigr)$, which is~\eqref{eq:36.9}.
For integrality at the chosen place use a finite affine cover of the local model and frames of the
line bundle: the fixed lifted vector fields, the order-zero terms of the operators and the initial base
sections become integral after clearing fixed powers of $\pi$; on tensor powers only the
multiplication term is multiplied by the integer $d$.  Hence the valuation cost is linear in $d+f$.
No bound for the archimedean size of the local comparison matrix is used.
\end{proof}

\subsection{Two choices of orders}
\label{sec:36.5}

Fix a sufficiently small $\varepsilon>0$ (chosen after the constant $c_3$ of
Lemma~\ref{lem:36.4}), and let $t$ be a large integer.

\emph{Point budget.}  $S=V_y$ for a nonzero $y\in\Hom(W,U)$, $m=t^3$, $n=t$, $d=1$,
$f=\lfloor\varepsilon m\rfloor$.  By Lemma~\ref{lem:36.3}, the left side of~\eqref{eq:36.8} is
$t^{\nu_A+\nu_V+2r}\ge t^{3\nu_V}$, while the right side is at most $c_3\varepsilon^{\nu_V}t^{3\nu_V}$.  If
$\nu_V>0$ the small $\varepsilon$ makes~\eqref{eq:36.8} fail; if $\nu_V=0$ the left side is at least
$t^{\nu_A}\ge t$ and the right side is $c_3$, so~\eqref{eq:36.8} fails for large $t$.  Hence the jet
matrix has full column rank for \emph{every} $y\ne0$, singular or not.  Here $R\asymp t^{12}$.

\emph{Hyperplane budget.}  $S=L_\ell$, $m=t^2$, $n=1$, $d=\lfloor\varepsilon t\rfloor$,
$f=\lfloor\varepsilon m\rfloor$.  By Lemma~\ref{lem:36.3}, $m^r\ge t^{\nu_A+2\nu_V}$, while the right
side of~\eqref{eq:36.8} is at most $c_3\varepsilon^{\nu_A+\nu_V}t^{\nu_A+2\nu_V}$; again~\eqref{eq:36.8}
fails.  Here also $R\asymp t^{12}$.  To write the rows polynomially in $\ell$, span $\ker\ell$ by the
vectors $\ell_ie_j-\ell_je_i$ in a fixed basis of $\Hom(W,U)$ and tensor with the two basis vectors of $W$.

In the point budget use the two vectors $y\otimes e_j$ of~\eqref{eq:36.4}.  In either budget each row is
homogeneous in the parameter ($y$ or $\ell$) of degree its longitudinal order.  Clear a single denominator
as in~\eqref{eq:36.9}, the fixed basis costs included; its logarithm is $O(m\log(2m))$, and the
binomial expansion of the fixed-size linear substitutions adds at most $O(m\log(2m))$.  Then all entries
are polynomials in the parameter with integral coefficients and logarithmic house $O(m\log(2m))$.  Each
maximal minor has degree at most $Rm$ in the parameter and logarithmic house $O(Rm\log(2m))$, by the
expansion of the determinant.  The number of rows is polynomial in $t$, even with redundant variables.

\subsection{The local saving}
\label{sec:36.6}

Put $s=\lfloor c_0m^2/d\rfloor$, with $c_0>0$ small, chosen after $\varepsilon$.  We prove a simultaneous
estimate for all large subdeterminants on the numerical plane $V_g$, without evaluating a product
formula there.

\begin{lemma}\label{lem:36.6}
In the point budget, consider derivatives at the identity of longitudinal order at most $3m$ along
$V_g$ and of complementary order at most $3n$ in a fixed six-dimensional complement.  In the
hyperplane budget, take instead order at most $3m$ along $V_g$ and order at most $3m$ along any fixed
four vectors of a six-plane containing $V_g$, with uniformly bounded coefficients (no lower bound on
their angles and no independence is required).  In either case every square minor of the resulting
matrix on at least $R/2$ of the columns of Lemma~\textup{\ref{lem:36.5}}, and as many rows,
satisfies
\begin{equation}\label{eq:36.10}
  \log|\mathcal D|_p\le-c\,R\,s .
\end{equation}
Bounded changes of the row directions, and the passage to divided Taylor coordinates, cost at most
$O(m)$ per row.
\end{lemma}

\begin{proof}
Use the integral map $\Psi$ of \S\ref{sec:36.2}, with differential spanning $V_g$.  Add to $\Psi$ a
formal exponential of the complementary variables in the chosen directions; over the local field scale
these directions by a fixed power of $p$ to obtain an integral formal series.  In smooth coordinates at
zero, invariant derivatives divided by factorials have valuation cost $O(j)$ in order $j$, since
$v_p(j!)\le j/(p-1)$, so one fixed scaling works for every order; alternatively take a formal coordinate
map with that linear term and pass to exponentials at a linear valuation cost.  We use the first
construction, which keeps the complementary directions exact.  Truncate the complementary variables at
total order $3n$, respectively $3m$; the number $N_*$ of their monomials is $O(n^6)$, respectively
$O(m^4)$.  All valuations and lengths are taken over one fixed discrete valuation ring, since $g$, the
fixed data and the coefficient field at the chosen place lie in one finite extension of $\mathbf Q_p$.

Complete the source of $\Psi$ along $B_0$ (\S\ref{sec:36.2}), with ideal $I\ni\pi$.  The
pull-back of the bundle $\cM_{d,f}$ to the affine group, taken modulo $I^s$ and the complementary
truncation, has global sections of length at most
\begin{equation}\label{eq:36.11}
  c\,d\,N_*\,s^2 .
\end{equation}
Indeed $B_0$ is a smooth proper curve of codimension two in the smooth relative surface over $O$, and
it is regularly embedded; its conormal bundle is filtered by two trivial lines, one from the
uniformizer and one from the invariant normal of a subgroup.  Hence $I^j/I^{j+1}$ is filtered by $j+1$
trivial lines, in every characteristic.  The complementary monomials give the factor $N_*$.  The
affine trivialization removes $\cO(f)$ on the whole thickening, and the remaining line on $B_0$ is the
$d$-th power of a fixed line, with $O(d)$ sections by the elementary degree bound on a curve.  Summing
the filtration bounds for $0\le j<s$ gives~\eqref{eq:36.11}, by left exactness of global sections.
We take global sections before restricting to jets, so no surjectivity of restriction is needed.

In integral smooth parameters at the identity of the source, an element of $I^s$ has coefficients
through order $3m$ divisible by $\pi^{s-3m}$, because $I$ maps into the maximal ideal generated by
$\pi$ and the two source parameters.  After the column costs of Lemma~\ref{lem:36.5} are cleared,
the integral jet map modulo $\pi^{s-3m}$ therefore factors through the module of
length~\eqref{eq:36.11}.  For an $r'\times r'$ submatrix with nonzero determinant, the length of
its image is at least $r'(s-3m)-v_\pi(\det)$, by elementary divisors.  Thus
\[
  v_\pi(\det)\ge r'(s-3m)-c\,d\,N_*\,s^2 .
\]
In the point budget $R\asymp\varepsilon^4m^4$ and $N_*\asymp n^6$, so $c\,dN_*s/R\asymp c\,c_0\varepsilon^{-4}$; in the
hyperplane budget $R\asymp\varepsilon^8t^{12}$, $N_*\asymp m^4$, $d\asymp\varepsilon t$ and $s\asymp(c_0/\varepsilon)t^3$, so the ratio
is $\asymp c\,c_0\varepsilon^{-8}$; in each case it is as small as we like by the choice of $c_0$ after $\varepsilon$, and
$s/m\to\infty$.  Passing to
characteristic-zero exponentials in the two source directions and undoing the complementary scaling
costs $O(m)$ per row, by the factorial estimate, through the Cauchy--Binet formula on the retained
rectangles (the triangular substitutions preserve them).  The two source directions span $V_g$ by a
fixed invertible change, with a fixed cost per degree.  The local frames may be chosen integral near
the identity, or changed to the fixed algebraic frames by a series with cost $O(d+f+m)$ through these
orders.  The comparison between $v_\pi$ and $-\log|\cdot|_p$ is a fixed constant, which
gives~\eqref{eq:36.10}.
\end{proof}

For rows in a varying six-plane containing $V_g$ we use one fixed projection along $V_g$ to a fixed
complement, and choose in the projected four-plane a basis with a unit coordinate minor and all entries
bounded by $1$, by taking a largest Pl\"ucker coordinate; the removed longitudinal parts are bounded by a
fixed constant.  This is the uniform choice allowed in the hyperplane budget.

\subsection{Proof of (Z1) and small jets of parameter minors}
\label{sec:36.7}

\begin{proof}[Proof of \eqref{eq:36.1}]
Let $\ell\ne0$ be integral, of house at most $H$, and use the hyperplane budget.  Since $g$ has a
coordinate equal to $1$, changing the corresponding coefficient of $\ell$ gives $\ell'$ with
$\ell'(g)=0$ and $\|\ell'-\ell\|_p=|\ell(g)|_p$.  If $\ell'=0$, the rows of positive order at $\ell'$
vanish, and~\eqref{eq:36.10} for minors of size at least $R/2$ is automatic, since there is only one
row of order zero.  Otherwise $V_g\subset L_{\ell'}$, and~\eqref{eq:36.10} applies to the rows at
$\ell'$, after decomposing each row into its longitudinal part and four supplementary directions; these
expansions cost $O(m)$ per row, already absorbed.  All rows at $\ell$ and at $\ell'$ are locally
integral after~\eqref{eq:36.9}, and their differences are bounded by $|\ell(g)|_p$.  Suppose
$|\ell(g)|_p\le\exp(-s)$.  By multilinearity, a maximal minor at $\ell$ is a sum of terms each of which
has at least half of its rows either error rows or rows at $\ell'$; the first kind have the saving
$\exp(-cRs)$ directly, and for the second the expansion along the error rows leaves a minor at $\ell'$
of size at least $R/2$, to which~\eqref{eq:36.10} applies.  So every maximal minor at $\ell$ has
$p$-adic size at most $\exp(-c\,R\,s)$.  (This avoids a factor $R$ in the required input precision.)

By the hyperplane budget of \S\ref{sec:36.5} some maximal minor at $\ell$ is nonzero.  It is
an algebraic integer of logarithmic house $O(Rm(h+\log(2m)))$.  With
$w=[K_{{\rm c},v}:\mathbf Q_p]/[K_{\rm c}:\mathbf Q]>0$ for the place $v$ of the enlarged fixed field
induced by $k_0\hookrightarrow\Cp$, the product formula gives
\[
  c\,w\,s\le c'\,m\,(h+\log(2m)) .
\]
Here $m=t^2$ and $s\asymp t^3$.  Choosing $t=\lceil c_5h\rceil$ with $c_5$ large contradicts this
inequality.  Hence $|\ell(g)|_p>\exp(-s)$ with $s\asymp t^3\asymp h^3$, which is~\eqref{eq:36.1}.
\end{proof}

\begin{lemma}\label{lem:36.7}
In the point budget there are forms $F_1,F_2,\dots$ over a fixed number field, integral, all of one
degree $M=Rm$, without a common zero in $\mathbb P^3$, such that, simultaneously,
\begin{equation}\label{eq:36.12}
  \log\operatorname{house}F_i\le c\,M\log(2t),\qquad
  \bigl|[\Delta^\alpha]F_i(g+\Delta)\bigr|_p\le e^{-S_0}\quad(|\alpha|<J),
\end{equation}
where $J=\lfloor Rn/4\rfloor$, $S_0=c_6Rm^2$, and $[\Delta^\alpha]$ denotes the coefficient of
$\Delta^\alpha$.  The exponents are
\begin{equation}\label{eq:36.13}
  R\asymp t^{12},\qquad M\asymp t^{15},\qquad J\asymp t^{13},\qquad S_0\asymp t^{18}.
\end{equation}
\end{lemma}

\begin{proof}
Take all maximal minors of the point-budget matrix, as polynomials in $y$, multiplied by pure powers
of the coordinates to bring their degrees to $M$, using all four choices of coordinate.  Full rank for
every nonzero $y$ (\S\ref{sec:36.5}), also where $\det y=0$, shows that these forms have no
common projective zero, and multiplication by the pure powers preserves this.  For the jet estimate,
expand a longitudinal vector $(g+\Delta)\otimes w$ into its two summands $g\otimes w$ and
$\Delta\otimes w$.  Parameter order $j$ in a row replaces $j$ longitudinal occurrences by ambient ones;
this follows by substitution into the Taylor series at the identity before any evaluation, with
multinomial coefficients, using the linearity of~\eqref{eq:36.4}.  For $j\le n$ the row is a
combination of jets along $V_g$ with at most $2n$ ambient occurrences, hence, after the fixed
projection, at most $3m$ longitudinal and $3n$ complementary occurrences, at a cost $O(m)$ in the local
logarithm.  For arbitrary $j$ the cleared row coefficients at $g$ are integral.  A determinant term of
total parameter order $<J$ has at least half of its rows of individual order at most $n$.  Expanding
along the remaining rows and using~\eqref{eq:36.10} gives the saving; nonarchimedean summation,
including the multiplication by the pure powers, preserves it.  This proves~\eqref{eq:36.12}, with
$S_0=c_6Rs\asymp Rm^2$ since $d=1$.  The exponents~\eqref{eq:36.13} follow from $m=t^3$, $n=t$,
$R\asymp t^{12}$.
\end{proof}

\subsection{A weighted elimination at a moving point}
\label{sec:36.8}

\begin{lemma}\label{lem:36.8}
Let $P,Q,F,G$ be forms in four variables over a number field, of positive degrees $a,b,M,M$ with
$a,b\le D$, and let $\mathcal R$ be their primitive homogeneous resultant.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If the four forms have no common zero in $\mathbb P^3$, then $\mathcal R\ne0$, and for integral
  inputs $\mathcal R$ is an algebraic integer.  If $P,Q$ have logarithmic house at most $h$ and $F,G$
  at most $c\,M\log(2t)$, with $M$ bounded by a polynomial in $t$, then
  \begin{equation}\label{eq:36.14}
    \log\operatorname{house}\mathcal R\le c(D)\,M^2\,(h+\log(2t)).
  \end{equation}
\item Suppose the forms have locally integral coefficients, $g$ is normalized as in
  \S\textup{\ref{sec:36.1}}, $1\le J\le M$ and $u_0>0$.  If
  \[
    \max(|P(g)|_p,|Q(g)|_p)\le e^{-u_0},\qquad
    |[\Delta^\alpha]F(g+\Delta)|_p,\ |[\Delta^\alpha]G(g+\Delta)|_p\le e^{-Ju_0}\quad(|\alpha|<J),
  \]
  then
  \begin{equation}\label{eq:36.15}
    \log|\mathcal R|_p\le-J^2u_0 .
  \end{equation}
\end{enumerate}
No smoothness or multiplicity hypothesis is made on the reductions or on the intersection in
characteristic zero.
\end{lemma}

\begin{proof}
\emph{The resultant and its multidegrees.}  Consider $s+1$ forms of degrees $d_i>0$ on $\mathbb P^s$,
$s\le3$.  In affine coefficient space, the incidence variety of tuples with a common projective zero,
together with the zero, is a vector bundle over $\mathbb P^s$, irreducible, of dimension one less than
the coefficient space.  Its image in coefficient space is closed by properness, and of the same
dimension, as one sees from a tuple with finitely many common zeros.  Its irreducible equation over
$\Q$, normalized to be primitive and integral, is the resultant $\mathcal R$.  Its degree in the
coefficients of the $i$-th form is $\prod_{j\ne i}d_j$: the other $s$ generic forms meet in that many
simple points by B\'ezout (as one also sees by perturbing products of distinct linear factors in the
coordinates), and in the coefficients of the remaining form the incidence is the union of the
corresponding distinct hyperplanes, each occurring simply; locally at a unique common simple point
of the first $s$ forms the implicit function theorem makes the evaluation of the last form a smooth
defining equation, with nonzero derivative in its coefficients, so the reduced incidence equation has
multiplicity one there.  For the normalization at pure coordinate powers, in degree
$1+\sum_i(d_i-1)$ select one monomial multiple of an input for each monomial of that degree, so that
at the pure powers $X_i^{d_i}$ the resulting matrix is the identity (possible by divisibility).  Its
determinant vanishes on the incidence and is divisible in the integral polynomial ring by the
primitive equation, by Gauss's lemma; so $\mathcal R=\pm1$ at the pure powers.  The same argument
starts in dimension zero with the coefficient of a single form.  For the four forms of the lemma the
multidegrees are $bM^2,aM^2,abM,abM$.  If the forms have no common zero, $\mathcal R\ne0$; for integral
inputs it is an algebraic integer.

\emph{The archimedean bound.}  Over $\C$ fix generic first $s$ forms and unit Euclidean
representatives $z_j$ of their $N=\prod_{i\le s}d_i$ simple common zeros.  The hyperplane description
gives $\mathcal R$ as a constant times $\prod_jP_{s+1}(z_j)$.  Replacing the last form by
$\lambda^{d_{s+1}}$ for a linear form $\lambda$ gives, up to sign, the $d_{s+1}$-th power of the
resultant with last form $\lambda$, by the incidence, the degrees and the pure-power normalization;
and that resultant, for a unit linear form, has absolute value equal to the resultant of the restrictions
of the first $s$ forms to the hyperplane $\lambda=0$, in orthonormal coordinates.  (This holds for a
coordinate hyperplane by the same normalization and multidegrees, and unitary changes of coordinates
multiply the resultant by a scalar of modulus one, because the line of the polynomial is invariant and
the unitary group is compact.)  Write $\|P_i\|_\circ$ for the supremum on the unit sphere.  Dividing the
evaluation product by the one for $\lambda^{d_{s+1}}$, bounding the restricted resultant by induction,
and averaging the logarithm over unit $\lambda$, we obtain
\begin{equation}\label{eq:36.16}
  \log|\mathcal R|\le\sum_i\Bigl(\prod_{j\ne i}d_j\Bigr)\log\|P_i\|_\circ+c(s)\prod_id_i .
\end{equation}
The average of $-\log|\lambda(z_j)|$ over unit $\lambda$ is finite and depends only on $s$, by unitary
symmetry and integrability of the logarithm in one complex coordinate (the squared modulus of a
coordinate of a uniform unit vector in $\C^{s+1}$ has density $s(1-r)^{s-1}$ on $[0,1]$).  The induction
starts at $s=0$, and continuity extends~\eqref{eq:36.16} to all inputs.  The sphere norm is at most
the number of monomials times the largest coefficient.  Substituting the multidegrees gives
\eqref{eq:36.14} at every archimedean place, the cost of both large blocks included; in particular
no cubic-size Macaulay determinant is charged to either small block.

\emph{The weighted order.}  First take a tuple in which $P,Q$ vanish at a marked point and $F,G$ vanish
there to order at least $J$.  Give weight $1$ to perturbations of the coefficients of $P$ and $Q$ and
weight $J$ to those of $F$ and $G$.  We claim that the Taylor expansion of $\mathcal R$ at this tuple
has no term of weight $<J^2$.  It suffices to prove this over $\C$, in the affine chart with the
marked point at the origin: the assertion is polynomial in the coefficients and transfers to every
field of characteristic zero, for instance by embedding a finitely generated field of definition in
$\C$.  It also suffices to prove it on a dense open set of tuples subject to the vanishing conditions,
which are linear.  Perturb $P,Q$ by $\tau A,\tau B$ and $F,G$ by $\tau^JC',\tau^JD'$, with generic
perturbations.  In affine coordinates put $z=\tau v$, divide the first three equations by
$\tau,\tau,\tau^J$, and let $\tau\to0$: they become two independent affine linear equations and the
degree-$J$ initial form of $F$ evaluated at $v$ plus a constant, which have $J$ distinct simple
solutions for generic choices (for example linear parts $v_1,v_2$, initial form $v_3^J$ and a nonzero
added constant).  The implicit function theorem gives $J$ distinct roots near zero with $z=O(\tau)$,
at each of which the value of the fourth form is $O(\tau^J)$.  For the other roots: the generic
unperturbed first three forms meet in a finite set (away from the marked point each constrained system
admits a section nonzero at any prescribed point, by a power of a separating linear form, so
successive general choices cut down the dimension; at the point finiteness follows from the linear
parts and the initial form just used).  Choose a hyperplane avoiding this finite set.  For small $\tau$
all roots stay a bounded distance from that hyperplane in projective charts, by compactness, and for
generic $\tau\ne0$ the first three forms meet simply, the perturbation coefficients being unrestricted.
The product formula for $\mathcal R$ of the preceding paragraph, normalized by this hyperplane, now
gives $\mathcal R=O(\tau^{J^2})$: the hyperplane resultant and the remaining normalized evaluations are
bounded.  So every coefficient of a lower power of $\tau$ vanishes for generic data, hence identically
on the prescribed linear spaces of coefficients.  This proves the weighted claim, singular tuples
included.

Finally take the given local tuple.  Permute the coordinates so that the unit coordinate of $g$ is
first, and work in the chart about $g$ with the coordinates $X_i-g_iX_0$.  Subtract the constant terms
of $P,Q$ and all terms of orders $<J$ of $F,G$, and rehomogenize.  The modified tuple is locally
integral, and the removed blocks of coefficients have norms at most $e^{-u_0}$ and $e^{-Ju_0}$, since the
change of coordinates and its inverse are integral.  As $\mathcal R$ is an integral polynomial, its
Taylor coefficients at the modified tuple are integral, and the weighted claim with the ultrametric
inequality gives~\eqref{eq:36.15}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:36.2} and of \textup{(Z3)}]
Let $P,Q$ be as in~(Z2).  Choose two integral linear combinations $F,G$ of the forms of
Lemma~\ref{lem:36.7} such that $P,Q,F,G$ have no common zero in $\mathbb P^3$: since $P,Q$ have no
common component of codimension one, their common zero set has dimension at most one, and the
base-point-free system can first cut all its curve components and then avoid the resulting finite set.
There are such choices with logarithmic house $O_D(M\log(2t))$.  To see this without heights of
components: the resultant, as a polynomial in the two lists of coefficients of the combinations, is
nonzero of total degree $2abM$, by the multidegrees; a nonzero polynomial of degree at most $r$ cannot
vanish on the whole grid $\{0,\dots,r\}$ in every variable, by successive interpolation in one variable;
the logarithm of the number of available forms is $O(R\log(2t))$, by the row count; and the triangle
inequality gives the height bound, while~\eqref{eq:36.12} is preserved.

Put $u_0=S_0/J$.  If both $|P(g)|_p$ and $|Q(g)|_p$ are at most $e^{-u_0}$, then
Lemma~\ref{lem:36.8} and the product formula give
\begin{equation}\label{eq:36.17}
  w\,J\,S_0\le c(D)\,M^2\,(h+\log(2t)),
\end{equation}
where the weight $w>0$ is fixed after adjoining the coefficients of the fixed geometry, and the other
finite places contribute nothing positive.  By~\eqref{eq:36.13}, $JS_0/M^2\gg t$ while $u_0\asymp t^5$.
Choosing $t=\lceil c_7(D)h\rceil$ with a large multiplier violates~\eqref{eq:36.17} uniformly for
$H\ge2$.  Hence $\max(|P(g)|_p,|Q(g)|_p)>e^{-u_0}$ with $u_0\asymp h^5$, which is~\eqref{eq:36.2}.

For~(Z3), suppose the Zariski closure of $x$ over $k_0$ has dimension at most one.  Its homogeneous
prime ideal has height at least two, so it contains a nonzero irreducible form and a form outside the
principal ideal of the first, which are coprime.  Clearing denominators over one number field containing
their coefficients gives a pair that contradicts~\eqref{eq:36.2}.  So $\trdeg_{k_0}k_0(x)\ge2$, and
$k_0(z)=k_0(x)$.  No coefficient of a polynomial specialized at a remaining transcendental coordinate
has been treated as algebraic.
\end{proof}

The constants are uniform over the classes of tests stated and depend on the fixed number field
$K_{\rm c}$; no uniformity in the degree of the coefficient field over $\Q$ is asserted.  The prime $p$
and the ramification of the model enter only through Proposition~\ref{prop:35.3} and
Lemma~\ref{lem:36.6}, which hold for every $p$, including $p=2,3$, and every finite ramification;
no descent to an unramified field and no common model across primes is used.

\subsection{Consequences in the coordinates of the frame}
\label{sec:36.9}

Let $\Delta=\det g$, a nonzero local constant for the normalized representative.  A polynomial $P$ of
degree at most $D$ in the sixteen entries of $z$ pulls back to the projective coordinates as
\[
  P(z)=\Delta^{-D}\,\mathcal P(g),
\]
where $\mathcal P$ is a form of degree $2D$, by the adjugate formula, and $P$ is nonzero on
$\Rep(\cB)$ exactly when $\mathcal P\ne0$.  After multiplication by a fixed positive integer the
coefficients of $\mathcal P$ are integral, of logarithmic house at most $\log H+O_D(1)$; this uses only
the finitely many fixed splitting matrices and bases.  Removing the largest power of $\Delta$ dividing
$\mathcal P$ costs a bound of the same type (exact division by a polynomial with unit leading
coefficient).

\begin{corollary}\label{cor:36.9}
Let $K_{\rm c}$ and $D$ be as in Theorem~\textup{\ref{thm:36.1}}.  Let $P,Q$ be polynomials in the
sixteen entries of $z$, of degree at most $D$, with coefficients in $\cO_{K_{\rm c}}$ of house at most
$H$, whose restrictions to $\Rep(\cB)$ are nonzero and have no common prime divisor on $\Rep(\cB)$.
Then
\[
  -\log\max\bigl(|P(z)|_p,|Q(z)|_p\bigr)\le c_8(D)\,h^5 .
\]
\end{corollary}

\begin{proof}
The condition on $P,Q$ is equivalent to the absence of a common factor of positive degree of
$\mathcal P$ and $\mathcal Q$ after the denominators are cleared and the powers of $\Delta$ are removed:
$\Delta$ trivializes $\cO(2)$ on $D_+(\Delta)$ and is a unit on the invertible affine cone.  (A common
regular nonunit factor in the coordinate ring of $\Rep(\cB)$ is not the right condition:
$X_0X_1/\Delta$ and $X_0X_2/\Delta$ share the prime divisor $X_0=0$ but have no common nonunit factor in
the degree-zero localization.)  If one of the residual forms is a nonzero constant, the ordinary product
formula applies.  Otherwise~\eqref{eq:36.2}, applied with the degree bound $2D$, gives the estimate;
restoring the fixed factors changes the logarithms by $O_D(1)$.
\end{proof}

\begin{corollary}\label{cor:36.10}
Let $\mathcal P\ne0$ be a form of degree at most $D$ over $K_{\rm c}$, of house at most $H$, that
splits into linear factors over $k_0$.  Then $-\log|\mathcal P(g)|_p\le c_9(D)\,h^3$.
\end{corollary}

\begin{proof}
Choose a small integral direction $v$ with $\mathcal P(v)\ne0$, by the grid argument in the proof
of~\eqref{eq:36.2}.  Normalize the linear factors by $\ell_i(v)=1$, so that $\mathcal P=\mathcal
P(v)\prod_i\ell_i$.  For each coordinate vector $e_j$, the numbers $-\ell_i(e_j)$ are the roots of
$\mathcal P(Tv+e_j)$, whose leading coefficient is $\mathcal P(v)$; so the $\mathcal P(v)\ell_i(e_j)$ are
algebraic integers, and all their conjugates have absolute value at most $\exp(O_D(h))$, by the monic
rescaled equation and the elementary bound for roots.  The field generated by all the factors has
degree over $K_{\rm c}$ bounded by the product of four factorials of $\deg\mathcal P$, through the four
splitting fields.  The proof of~\eqref{eq:36.1} is uniform over such extensions: take the finitely
many local directions of the supplementary basis in the extension with its normalized valuation, keep
the original uniformizer, and base change the integral jet map of~\eqref{eq:36.11} to the extension
of the discrete valuation ring; all lengths are multiplied by the relative ramification index and the
rectangular error bound by the same factor, so~\eqref{eq:36.10} holds in $-\log|\cdot|_p$ with the
same constants, and the weight of the place is bounded below by the reciprocal of the bounded degree.
With $k'=\deg\mathcal P$ we have $\mathcal P(g)=\mathcal P(v)^{1-k'}\prod_i(\mathcal P(v)\ell_i)(g)$ and
$|\mathcal P(v)|_p\le1$, so applying~\eqref{eq:36.1} to the integral linear forms $\mathcal P(v)\ell_i$,
of logarithmic house $O_D(h)$, proves the bound, multiplicities included.  The degree-zero case is the
product formula.
\end{proof}

\begin{corollary}\label{cor:36.11}
If $\trdeg_{k_0}k_0(z)=2$, the homogeneous ideal of $x$ is generated by one irreducible form $F_*$ of
degree at least two, different from $\Delta$, and for every $K_{\rm c}$ and $D$ there is $c_{10}$,
depending also on $F_*$, such that $-\log|\mathcal P(g)|_p\le c_{10}h^5$ for every form $\mathcal P$ over
$K_{\rm c}$ of degree at most $D$ and house at most $H$ with $\mathcal P(g)\ne0$.
\end{corollary}

\begin{proof}
A prime ideal of height one in a polynomial ring is principal, by factoriality; its generator $F_*$ has
degree at least two by~\eqref{eq:36.1}, and $F_*\ne\Delta$ since $\Delta(g)\ne0$.  A form $\mathcal P$
with $\mathcal P(g)\ne0$ is not divisible by $F_*$, hence coprime to it.  Apply~\eqref{eq:36.2} to
$\mathcal P$ and $F_*$ over their compositum, a fixed field: the value of $F_*$ is zero, so the bound
falls on $\mathcal P$ (for $\deg\mathcal P=0$ the bound is the product formula).
\end{proof}

\begin{corollary}\label{cor:36.12}
Each imaginary quadratic subfield of $\cB$ has, through $\iota$, a pair of distinct eigenlines in
$\mathbb P(W)$, defined over $k_0$.  For any two distinct imaginary quadratic subfields, at most one of
the two pairs has images under $g$ in $\mathbb P(U)$ whose coordinates have joint transcendence degree
at most one over $k_0$.
\end{corollary}

\begin{proof}
Two distinct subfields have disjoint eigenline pairs: a common line would make their commutator
singular in the splitting, hence zero in the division algebra $\cB$, forcing the same field, by the
quadratic centralizer.  Each image coordinate is transcendental by~\eqref{eq:36.1}.  Suppose that both
pairs have images of joint transcendence degree at most one, and consider the algebraic curves in the
space of ordered pairs of points of $\mathbb P(U)$ on which the images lie.  Identify the locus
$\det\ne0$ of $\mathbb P(\Hom(W,U))$ with $\PGL_2$ by a fixed base point.  The inverse images of the
two curves would both contain the Zariski closure of $x$, which has dimension at least two by~(Z3).
Each inverse image is stable under right translation by the connected torus fixing the corresponding
ordered pair of lines, and has dimension two, since the orbit map to distinct ordered pairs has
one-dimensional fibres; each of its irreducible components is stable under that torus.  So the closure
of $x$ is an irreducible surface that is a component of both inverse images, and it is stable under
both tori.  The two tori generate a Zariski-dense subgroup of $\PGL_2$: in coordinates diagonalizing
the first, the trace-zero generator of the second has both off-diagonal entries nonzero, by
disjointness, and brackets with the first diagonal separate both root spaces.  A surface cannot be
stable under right translation by all of $\PGL_2$.
\end{proof}

\section{Algebraic eigenlines of special endomorphisms}
\label{sec:37}

In this section $E$ is an elliptic curve over $k_0$ with good reduction at the place determined
by $k_0\hookrightarrow\Cp$, ordinary or supersingular, with or without complex multiplication,
over a local field of arbitrary ramification.  We show that a rational endomorphism of the
reduction acts with an algebraic eigenline, in an algebraic de Rham basis, only if it lifts to
characteristic zero.  For $E$ without complex multiplication and with supersingular reduction,
the substantive implication is contained in Corollary~\ref{cor:1.1}, and for $E$ with complex
multiplication by an order of $\Q(\sqrt{-3})$ at $p=3$ in Theorem~\ref{thm:8.3}(b).
(Without complex multiplication and with supersingular reduction, the eigenlines of $A_E(d)$ for nonscalar $d$ are the images
under the comparison of the $k_0$-eigenlines of $d$ in the splitting, so they are
transcendental by Corollary~\ref{cor:1.1}.  For $\Q(\sqrt{-3})$ at $3$ and $d\notin K$, write
$d=k_1+k_2j$ with $k_2\ne0$; in the basis $\omega_\pm$ of Theorem~\ref{thm:8.3}(b) the matrix of
$A_E(d)$ is algebraic diagonal plus anti-diagonal with entries nonzero algebraic multiples of
$\alpha$ and $\alpha^{-1}$, so an algebraic eigenline would make $\alpha$ algebraic.)
What this section adds is the statement for every elliptic curve with good reduction, ordinary
reduction and every complex multiplication field included, with a proof by Hecke packets that does
not use the exclusion theorem; we give two proofs of the substantive implication.

\subsection{Statement}
\label{sec:37.1}

Fix an algebraic closure $\Omega=\overline{\Q}_p\subset\Cp$ containing the image of $k_0$.  Let
$E_0$ be the reduction of $E$ over $\Fpbar$, and put $D_E=\End^0(E_0)$ (rational coefficients).  Let
\[
  c_E:H^1_\dR(E)\otimes\Omega\longrightarrow H^1_\crys(E_0)\otimes\Omega
\]
be the comparison of Berthelot and Ogus, and for $d\in D_E$ put $A_E(d)=c_E^{-1}d^*c_E$; pull-back
reverses composition.  A vector, line or matrix is \emph{algebraic} if it is defined over $k_0$ in
an algebraic basis of $H^1_\dR(E)$, or of its dual.  Specialization identifies $\End^0(E)$ with a
subalgebra of $D_E$.

\begin{theorem}\label{thm:37.1}
Let $E$ be an elliptic curve over $k_0$ with good reduction over some finite extension of the local
field at the place determined by $k_0\hookrightarrow\Cp$, with any ramification index, ordinary or
supersingular.  For every $d\in D_E\smallsetminus\Q$ the following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $d$ is the specialization of an element of $\End^0(E)$;
\item $A_E(d)$ has an algebraic eigenline;
\item all entries of $A_E(d)$ in an algebraic de Rham basis are algebraic;
\item $A_E(d)$ maps some nonzero algebraic vector to an algebraic vector.
\end{enumerate}
The same holds for the action on the dual.  In particular, if the reduction is supersingular, the
elements of $D_E$ whose matrices are algebraic are exactly the specializations of elements of
$\End^0(E)$, and some endomorphism of $E_0$ has a matrix entry that is transcendental over $k_0$.
\end{theorem}

The theorem contains, in particular, the case of a curve with a good model over an unramified local
field, ordinary reduction included.  That case does not give the general one by an isogeny: at $p=3$
the curve $y^2=x(x-1)(x-\lambda)$ with
$\lambda=-1+4\sqrt3$ has unit discriminant and supersingular reduction $y^2=x^3-x$, but is not
isogenous to a curve with good reduction over an unramified extension of $\Q_3$.  Indeed
$N(\lambda)=-47$, so the Legendre $j$-invariant has a pole at the prime $(\lambda)$ above $47$, while
the conjugate parameter $\lambda'=-2-\lambda$ gives an integral $j$-invariant there; so the curve has
no complex multiplication (singular moduli are integral), and the two conjugate curves are not
isogenous, isogenous curves having the same places of potential good reduction; inertia at $3$
exchanges them, whereas it fixes every model over an unramified field, so an isogeny to such a model
would make the two conjugates isogenous over $\overline{\Q}_3$, hence over $k_0$, since homomorphisms of
abelian varieties do not change under extension of algebraically closed fields.

\begin{corollary}\label{cor:37.2}
Work in the framework of \cite[\S2]{AF25} recalled in \S\textup{\ref{sec:2.10}}, and let $E$ be as
in Theorem~\textup{\ref{thm:37.1}} with supersingular reduction, at any ramification.  Put
$V=h^1(E)$ and $W=\End(V)$.  Then
\begin{equation}\label{eq:37.1}
  \trdeg_{k_0}\operatorname{Frac}\cP_p(\langle V\rangle)\ \ge\
  \trdeg_{k_0}\operatorname{Frac}\cP_p(W)\ \ge\ 1 .
\end{equation}
If moreover $E$ has complex multiplication by an imaginary quadratic field $K$, let $j_0\in
D_E^\times$ satisfy $j_0a=\bar aj_0$ for $a\in K$, and let $z$ be an off-diagonal entry of
$A_E(j_0)$ in an eigenbasis of $K$.  Then
\[
  \cP_p(\langle V\rangle)=k_0[z,z^{-1}],\qquad \operatorname{Frac}\cP_p(\langle V\rangle)=k_0(z),
  \qquad\trdeg_{k_0}k_0(z)=1 .
\]
\end{corollary}

No ramification hypothesis on $K$ appears: the corollary includes the curves of
\cite[Example~7.1]{AF25} at $p=3$, for which it agrees with Theorem~\ref{thm:8.3} and
Corollary~\ref{cor:8.4}.  The condition of \cite[Definitions~7.4 and~7.6]{AF25}, which for a CM
elliptic curve says exactly that $p$ is unramified in $K$ (also for the object $W$, whose
anticommuting summand has endomorphism field $K$), restricts the scope of the conjectures of
\cite{AF25}, not that of~\eqref{eq:37.1}.

\begin{proof}[Proof of Corollary~\textup{\ref{cor:37.2}}]
In the supersingular case $\dim D_E=4$, while the specialization of $\End^0(E)$ has dimension at
most two.  Choose an endomorphism of $E_0$ outside it (clear denominators); by
Theorem~\ref{thm:37.1} its matrix has a transcendental entry.  Its entries are periods of $W$:
an algebraic class of the reduction of $W$ is an endomorphism of $E_0$, and its periods are its
coefficients in a basis of $H^1_\dR(E)$ \cite[Definitions~5.5 and~5.8, and the discussion before
Example~5.13]{AF25}.  This gives~\eqref{eq:37.1}.

In the CM case, $j_0$ exists by the Skolem--Noether theorem, and $j_0^2=c\in\Q^\times$ because
$j_0^2$ centralizes $K$ and commutes with $j_0$.  In an eigenbasis of $K$ the matrix of $A_E(j_0)$ is
anti-diagonal with entries $z$ and $c/z$, and $D_E=K\oplus Kj_0$, so every period of an object of
$\langle V\rangle$ lies in $k_0[z,z^{-1}]$ (after scalar extension $D_E$ spans $\End H^1$, so with the
determinant pairing the graphs of elements of $D_E$, their products and the K\"unneth projectors span the
special classes on every tensor object; the intersection matrix of a rational basis of such products is
rational and invertible, so rational classes have rational coordinates in it, and their periods are
polynomials in the entries $z$, $c/z$ and algebraic numbers), and both $z$ and $z^{-1}$ occur
\cite[Definitions~5.5, 5.8 and Example~5.13]{AF25}.  Conversely, the generic Tannakian group is the
CM torus, which splits over $K$; the special group centralizes all matrix units and contains the
weight homotheties, so it is the scalar group, and the quotient of the split torus by the scalars
has the coordinate $t=a/b$ on diagonal elements $(a,b)$.  With a $k_0$-rational origin of the
homogeneous space, conjugation gives the two entries $z_0t$ and $c/(z_0t)$, $z_0\in k_0^\times$, so
evaluation of the coordinate ring of the homogeneous space gives all of $k_0[z,z^{-1}]$, by the
proof of \cite[Proposition~8.4]{AF25}.  By Theorem~\ref{thm:37.1}, $z$ is transcendental, since
$j_0$ does not lift.  Hence $\cP_p(\langle V\rangle)=k_0[z,z^{-1}]$, which is not a field (it does
not contain $1/(1+z)$, which has a pole at $z=-1$), with fraction field $k_0(z)$ of transcendence
degree one.  The computation of the algebra uses no ramification hypothesis.
\end{proof}

\subsection{Local transport and arithmetic estimates}
\label{sec:37.2}

All heights are absolute logarithmic Weil heights, with $1$ adjoined for affine lists.  Work over a
fixed finite extension of the local field with a good model of $E$, of ramification index $e$ and
uniformizer $\varpi$; enlarge it by unramified extensions to define special markings.  Fix a full
symplectic level $m\ge3$ prime to $p$, with a fixed Weil pairing, and the smooth affine fine modular
curve of this level.  Prime-to-$p$ kernels of isogenies of the special fibre lift uniquely, by finite
\'etaleness, and the induced levels carry the fixed pairing when the degrees are $1\bmod m$.

\begin{lemma}[proximity]\label{lem:37.3}
Let two prime-to-$p$ special isogenies from the reduction of the same source to the same marked
target agree on the $m$-torsion, and let their difference be $p^a\epsilon$ with $\epsilon$ in the
integral $\Hom$.  Then their marked quotients of the good source agree modulo $\varpi^{a+1}$.
\end{lemma}

\begin{proof}
On the first target modulo $\varpi^{a+1}$, lift $\epsilon$ locally by smoothness.  On the kernel of
reduction, multiplication by $p$ maps the level $\varpi^j$ ($j\ge1$) into the level $\varpi^{j+1}$, by
the linear term $pX$ and the higher terms of degree at least two; so $[p^a]$ kills the differences of
local lifts and also their addition defect, and $[p^a]\epsilon$ glues to a homomorphism modulo
$\varpi^{a+1}$.  Add it to the first isogeny.  The sum reduces to the second isogeny; it is \'etale by
its differential and finite by properness and quasi-finiteness, so it has the unique lift of the
second kernel.  The isomorphism of quotients respects the levels because the two special maps agree on
the level.  For integral endpoints, divisibility in the $p$-adic $\Hom$ lattice implies integral
divisibility by $p^a$, by a lattice basis.  Isogenies of prime-to-$p$ degree and their conjugate
kernels over the fixed source need only unramified extensions, so $e$ stays fixed.
\end{proof}

We fix $a$ with $a+1\ge4e$ once for all.  In an integral parameter on the modular curve use the
closed radii $r_0=p^{-4}<R=p^{-2}$; by the lemma, all the points below with the same marked
reduction lie in one disc of radius $r_0$.

\emph{Transport.}  On a disc of radius $R$ the comparison through the common special fibre is the
horizontal transport $U_{x\leftarrow y}$ of the Gauss--Manin connection, back to the centre $x$.  The
convergent isocrystal of a smooth proper family, evaluated on an enlargement with a smooth proper
lift, is canonically the rational relative de Rham cohomology, functorially in the enlargement
\cite[Definition~4.13, Theorems~4.16 and~4.21, (4.22) and \S4.7]{MP12}; on a dilated parameter disc
the reduced base map factors through the special point, and pull-back from that point trivializes the
isocrystal by the common crystalline fibre; the stratification on two infinitesimally close copies is
the Gauss--Manin connection, so these constant sections are horizontal (compare
\cite[proof of Theorem~3.4 and Remark~3.6]{Pap25b}).
The integral connection in a regular frame has divided Taylor coefficients of norm at most
$p^{n/(p-1)}$, by repeated integral differentiation before division by $n!$, so the transport
converges on the disc of radius $R$, also at $p=2$, since $Rp^{1/(p-1)}<1$.  Hence, for a lift
$\phi:E\to E_H$ of a marked special map $b$ and a lift $\phi_{H,\tau}$ of $b\tau$ with the same special
target,
\begin{equation}\label{eq:37.2}
  \phi_{H,\tau}^*=A_E(\tau)\,\phi_H^*\,U_{x_H\leftarrow x_{H,\tau}},
\end{equation}
by inserting the two comparisons and reversing composition.  At the original point it reads
$\phi_\gamma^*=A_E(\gamma)U_{x\leftarrow x_\gamma}$.

\emph{Charts.}  Choose a regular integral function $t$ \'etale at the original reduction, two regular
integral de Rham sections $e_1,e_2$ forming a frame there, and an integral regular vector field
$\partial$ nonzero there; they exist by affine generation and the description of the cotangent space
at a smooth point, after extending the residue field, and we lift the residual choices over a number
field localized at the chosen place.  The frame may degenerate away from this chart; at other
reductions only the regularity of the sections, the function and the field is used.  A first nonzero
Taylor coefficient of order $n$, taken as $\partial^n/n!$, is the coordinate coefficient times the
$n$-th power of the tangent component; this component is a unit at the original centres and integral
elsewhere, and we never divide by it at another reduction.

Throughout, for a number field $K$ and a place $v$ of $K$ we write $\mathsf d_v=[K_v:\Q_v]/[K:\Q]$, with
absolute values normalized to extend those of $\Q$, so that the height of a vector is
$\sum_v\mathsf d_v\log\max(1,\|\cdot\|_v)$, $\|\cdot\|_v$ being the maximum of the absolute values of
the entries.  For a power series, or a matrix of power series, $f=\sum_nf_nT^n$ over $K$ put
\[
  M_v(f;s)=\max\bigl(1,\|f_0\|_v,\dots,\|f_s\|_v\bigr),
\]
so that $\sum_v\mathsf d_v\log M_v(f;s)$ is the joint height of the coefficients through order $s$.
The \emph{chart} is the affine open subset of the modular curve on which $t$ is \'etale and
$e_1,e_2$ is a frame.  For an algebraic point $u$ of the chart put $T=t-t(u)$, a local coordinate
at $u$, and let $\mathsf Y(T)=\sum_n\mathsf Y_nT^n$ be the matrix of the transport in the frame:
\[
  U_{u\leftarrow y}\,(e_1,e_2)(y)=(e_1,e_2)(u)\,\mathsf Y(T),\qquad \mathsf Y(0)=1 .
\]
Its coefficients lie in the residue field of $u$, by the algebraic connection.

\begin{lemma}[divided heights]\label{lem:37.4}
There is a constant $C$, depending only on the chart, the frame and $t$, such that the
following hold for every algebraic point $u$ of the chart, of any degree.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The joint height of all Taylor coefficients $\mathsf Y_n$, $n\le s$, of the transported
  frame is at most
  \begin{equation}\label{eq:37.3}
    C\,(s+1)\bigl(1+h(j(u))\bigr).
  \end{equation}
\item Let $\mathcal R$ be a finite set of algebraic rows $\varrho=(\varrho_1,\varrho_2)$, with
  $h(\mathcal R)=\sum_{\varrho\in\mathcal R}h(\varrho)$, and consider the series
  $w_{\varrho,a}=\varrho\,\mathsf Y\,\epsilon_a$, $\varrho\in\mathcal R$, $a\in\{1,2\}$, with
  $\epsilon_1,\epsilon_2$ the standard columns.  For $L,s\ge0$ and $J\ge1$, the joint height of
  the Taylor coefficients through order $s$ of all products of $t^i$, $i\le L$, with at most $J$
  of the series $w_{\varrho,a}$, repetitions allowed, is at most
  \begin{equation*}\tag{H}\label{eq:H}
    C\bigl(1+h(j(u))\bigr)(s+L+J)+C\,s\,(1+\log J)+J\bigl(1+h(\mathcal R)\bigr).
  \end{equation*}
\item The bounds of \textup{(1)} and \textup{(2)} hold with $\mathsf Y^{-1}$ in place of
  $\mathsf Y$, and \textup{(2)} holds for products whose factors are series
  $\varrho\,\mathsf Y\,\epsilon_a$ or $\varrho\,\mathsf Y^{-1}\epsilon_a$, $\varrho\in\mathcal R$.
\end{enumerate}
In particular, for products of at most $cD_1$ such series and a factor $t^i$, $i\le L$, at
centres with $h(j(u))\le c_1(1+X)$ and $\log(cD_1)\le c_2(1+X)$, the joint height of the rows
through order $s$ is at most
\begin{equation}\label{eq:37.4}
  C'(1+X)^2\max(L,s)+C_X ,
\end{equation}
where $C'$ depends only on $C$, $c_1$ and $c_2$, hence not on the packet or on $L,s$, and
$C_X=cD_1\bigl(C(1+c_1(1+X))+1+h(\mathcal R)\bigr)$ depends on the fixed data and the packet but
not on $L,s$.
\end{lemma}

\begin{proof}
\emph{Step 1: the Legendre family.}  Let $\mathsf L_\lambda\colon y^2=x(x-1)(x-\lambda)$ over the
$\lambda$-line with $0,1$ removed, with $\omega=dx/y$, $\eta=(x-\lambda)\omega$, a frame of its
relative de~Rham cohomology in characteristic zero.  Write $q=x-\lambda$,
$C_\lambda=\lambda(\lambda-1)$, $B_1=2\lambda-1$ and $b_n=4^{-n}\binom{2n}n$.  On the open set
$y\ne0$ the derivation $\partial_\lambda$ at fixed $x$ lifts $d/d\lambda$, and
$\partial_\lambda(y^{-1})=\tfrac12q^{-1}y^{-1}$; so, for the Gauss--Manin connection $\nabla$ in
the direction $d/d\lambda$, and in the de~Rham cohomology of that open set, into which that of
the curve injects,
\begin{equation*}\tag{L1}\label{eq:L1}
  \frac1{n!}\nabla^n\omega=b_n\,[q^{-n}\omega]\quad(n\ge0),\qquad
  \frac1{n!}\nabla^n\eta=(b_n-b_{n-1})\,[q^{1-n}\omega]\quad(n\ge1),
\end{equation*}
because $\tfrac12\cdot\tfrac32\cdots\tfrac{2n-1}2=n!\,b_n$ and $\partial_\lambda q=-1$.  The form
$q^{-n}\omega$, $n\ge1$, is regular outside the point $(\lambda,0)$ and vanishes at infinity.  At
$(\lambda,0)$ let $z$ be the parameter with $q=z^2$; then $y^2=z^2(C_\lambda+B_1z^2+z^4)$ and
\[
  \omega=2\,\mathsf S(z)\,dz,\qquad \eta=z^2\omega,\qquad
  \mathsf S(z)=(C_\lambda+B_1z^2+z^4)^{-1/2}=C_\lambda^{-1/2}\sum_{k\ge0}s_kz^{2k},
\]
\[
  s_k=\sum_{k/2\le m\le k}\binom{-1/2}m\binom m{k-m}B_1^{\,2m-k}C_\lambda^{-m} .
\]
The cup product of two classes of the second kind is $\langle\alpha,\beta\rangle=\sum_P
\operatorname{Res}_P(\alpha\cdot\int\beta)$.  At infinity, with $x=z^{-2}$, $\omega=-2\,dz+\cdots$
and $\eta=-2z^{-2}dz+\cdots$, so $\langle\omega,\eta\rangle=-4$.  For $\alpha=q^{-n}\omega=
2z^{-2n}\mathsf S\,dz$, $n\ge1$, the only residues are at $(\lambda,0)$, since $\alpha$ vanishes
to order $2n\ge2$ at infinity, and the primitives $\int_0^z\omega$, $\int_0^z\eta$ give
\[
  \langle\alpha,\omega\rangle=\frac4{C_\lambda}\sum_{i+k=n-1}\frac{s_is_k}{2k+1},\qquad
  \langle\alpha,\eta\rangle=\frac4{C_\lambda}\sum_{i+k=n-2}\frac{s_is_k}{2k+3};
\]
the two square roots of $C_\lambda$ cancel.  Writing $[q^{-n}\omega]=A_n\omega+B_n\eta$ and
pairing with $\eta$ and $\omega$,
\begin{equation*}\tag{L2}\label{eq:L2}
  A_n=-\frac1{C_\lambda}\sum_{i+k=n-2}\frac{s_is_k}{2k+3},\qquad
  B_n=\frac1{C_\lambda}\sum_{i+k=n-1}\frac{s_is_k}{2k+1}\qquad(n\ge1),
\end{equation*}
and $A_0=1$, $B_0=0$.  (For $n=1,2$ this gives $\nabla\omega=\eta/(2C_\lambda)$ and
$C_\lambda\nabla^2\omega+B_1\nabla\omega+\tfrac14\omega=0$, the Picard--Fuchs equation.)  As
$4^m\binom{-1/2}m\in\Z$, the polynomial $4^kC_\lambda^ks_k$ lies in $\Z[\lambda]$, has degree at
most $k$ and coefficients of absolute values summing to at most $48^k$.  Put
\[
  N_n=16^n\operatorname{lcm}(1,2,\dots,2n+1),\qquad \log N_n\le C_0(n+1),
\]
by Chebyshev's bound for the least common multiple.  By~\eqref{eq:L1}
and~\eqref{eq:L2}, the matrix $\mathsf G_n$ of $\frac1{n!}\nabla^n$ in the frame
$\omega,\eta$, which is the identity for $n=0$ and has the columns $b_n(A_n,B_n)$ and
$(b_n-b_{n-1})(A_{n-1},B_{n-1})$ for $n\ge1$, satisfies
\begin{equation*}\tag{L3}\label{eq:L3}
  N_n\,C_\lambda^{\,n}\,\mathsf G_n\in M_2(\Z[\lambda]),\qquad\text{of degree at most }2n\text{ and
  coefficient sums at most }C_0^{\,n+1}N_n ,
\end{equation*}
for an absolute constant $C_0$.  For a section $\mathsf s$, the formal transport satisfies
$U_{\lambda_0\leftarrow\lambda}\mathsf s(\lambda)=\sum_n(\lambda-\lambda_0)^n\,\frac1{n!}(\nabla^n\mathsf
s)(\lambda_0)$, since the derivative in $\lambda$ of
$U_{\lambda_0\leftarrow\lambda}\mathsf s(\lambda)$ is $U_{\lambda_0\leftarrow\lambda}(\nabla\mathsf s)(\lambda)$, so that
its $n$-th derivative at $\lambda_0$ is $(\nabla^n\mathsf s)(\lambda_0)$.  So the transport matrix of the Legendre family at an algebraic $\lambda_0\ne0,1$,
in the frame $\omega,\eta$ and the coordinate $\Lambda=\lambda-\lambda_0$, is
$\mathsf Y^{\mathsf L}(\Lambda)=\sum_n\mathsf G_n(\lambda_0)\Lambda^n$, and by~\eqref{eq:L3},
since $N_n$ divides $N_s$ for $n\le s$,
\begin{equation*}\tag{L4}\label{eq:L4}
  M_v(\mathsf Y^{\mathsf L};s)\le\nu_v(s)\,\theta_v^{\,s},\qquad
  \theta_v=\max(1,|\lambda_0|_v)^2\max\bigl(1,|C_{\lambda_0}|_v^{-1}\bigr),\qquad
  \nu_v(s)=\begin{cases}|N_s|_v^{-1},&v\nmid\infty,\\ C_0^{\,s+1},&v\mid\infty.\end{cases}
\end{equation*}
The numbers $\nu_v(s)\ge1$ are nondecreasing in $s$, do not depend on $\lambda_0$, and
$\sum_v\mathsf d_v\log\nu_v(s)\le2C_0(s+1)$.

\emph{Step 2: the chart over the Legendre family.}  Let $Z$ be the scheme of isomorphisms between
fibres of the Legendre family and fibres of the universal curve over the chart.  In
characteristic zero it is finite \'etale of degree $12$ over the chart: an isomorphism is an
ordering of the three points of order two together with one of the two isomorphisms compatible
with it.  So $Z$ is a smooth affine curve, with a function $\lambda$ avoiding $0,1$, on which
$t$ is \'etale; and the universal isomorphism identifies the pull-back of the de~Rham bundle of
the universal curve with the pull-back by $\lambda$ of that of the Legendre family, compatibly
with the connections.  Hence $(e_1,e_2)=(\omega,\eta)\,\mathsf g$ with
$\mathsf g\in\GL_2(\cO(Z))$, and for a point $u'$ of $Z$ above $u$, with $\lambda_0=\lambda(u')$,
\begin{equation*}\tag{L5}\label{eq:L5}
  \mathsf Y(T)=\mathsf g(u')^{-1}\,\mathsf Y^{\mathsf L}\bigl(\Lambda(T)\bigr)\,\mathsf g(T),
\end{equation*}
where $\Lambda(T)=\lambda-\lambda_0$ and $\mathsf g(T)$ are the expansions in the local coordinate
$T$ at $u'$; the transport of a pulled-back connection is the pull-back of the transport.  Fix generators $x_1,\dots,x_r$ of $\cO(Z)$ over the fixed number
field, among them $t$, $\lambda$, $C_\lambda^{-1}$ and the entries of $\mathsf g$ and of
$\mathsf g^{-1}$; so $Z\subset\mathbb A^r$, with ideal $I$, and we write $x(P)\in\Qbar^r$ for the
coordinates of a point.  Each $x_i$ is algebraic over the field of rational functions in $j$,
and so is a root of a polynomial $\sum_ka_k(j)X^k$ with coprime coefficients $a_k$; at a point
$P$ the specialized polynomial is nonzero, and a root $\xi$ of a nonzero polynomial
$\sum_kc_kX^k$ with top nonzero coefficient $c_d$ has $\max(1,|\xi|_v)\le\varepsilon_v\max_k
|c_k/c_d|_v$, with $\varepsilon_v=2$ at archimedean places and $1$ elsewhere; by the product
formula $h(\xi)\le\log2+h(c_0:\dots:c_d)$.  Hence
\begin{equation*}\tag{L6}\label{eq:L6}
  h(x(P))\le C\bigl(1+h(j(P))\bigr)\qquad(P\in Z(\Qbar)),
\end{equation*}
and the same holds for the value at $P$ of any fixed polynomial in the $x_i$ and for the inverse
of such a value when it is not zero, because $h(1/\xi)=h(\xi)$.

\emph{Step 3: algebraic germs.}  We bound the Taylor coefficients of the $x_i$ at a point,
place by place.  Let $K$ be a field with an absolute value $v$, let
$\Phi=(\Phi_1,\dots,\Phi_r)$ be polynomials of degree at most $D$ in $y_1,\dots,y_r$ and $T$
over $K$ with $\Phi(0,0)=0$ and invertible Jacobian matrix $\mathsf J=\partial\Phi/\partial
y(0,0)$, and let $y(T)\in(TK[[T]])^r$ be the solution of $\Phi(y(T),T)=0$.  Put
$A=\max(1,\varepsilon'_v\|\mathsf J^{-1}\|_v\|\Phi\|_v)$, where $\|\Phi\|_v$ is the maximum of the
absolute values of the coefficients, $\varepsilon'_v=r$ at an archimedean place and $1$
otherwise.  Then
\begin{equation*}
  \|[T^n]y\|_v\le\mu_n\,A^{2n-1}\qquad(n\ge1),
  \tag{$*$}
\end{equation*}
where $\mu_n=1$ if $v$ is nonarchimedean, and in general $\mu_n$ is the coefficient of $T^n$
in the power series $\mu$ with nonnegative integer coefficients defined by
$\mu=T+\sum_{2\le a+i,\ a,i\le D}\binom{a+r-1}{r-1}T^i\mu^a$.  Indeed
$\mathsf J^{-1}\Phi=y+bT+\sum_{|\alpha|+i\ge2}\psi_{\alpha,i}y^\alpha T^i$ with coefficients of
absolute value at most $A$, so
\[
  [T^n]y=-b\,\delta_{n,1}-\sum_{\alpha,i}\psi_{\alpha,i}\sum\ \prod_{l=1}^{|\alpha|}[T^{n_l}]y_{k_l},
\]
the inner sum over the $n_l\ge1$ with $\sum_ln_l=n-i$, the indices $k_l$ being those of the
factors of $y^\alpha$.  By induction a term is at most $A\cdot A^{2(n-i)-|\alpha|}\prod_l\mu_{n_l}$
in absolute value, and $1+2(n-i)-|\alpha|\le2n-1$ because $2i+|\alpha|\ge2$; summing, and
counting the $\binom{a+r-1}{r-1}$ multi-indices with $|\alpha|=a$, gives~$(*)$.  The series
$\mu$ is the solution of a polynomial equation with invertible derivative at the origin, so it
has a positive radius of convergence, and $\mu_n\le C_{r,D}^{\,n}$ with $C_{r,D}$ depending only
on $r$ and $D$.

Now let $P\in Z(\Qbar)$, with residue field $K$.  Choose a finite generating set of $I$.  As
$Z$ is smooth of dimension one and $t$ is \'etale on it, there are $g_1,\dots,g_{r-1}$ in that
set such that the Jacobian matrix $\mathsf J_P$ of $(g_1,\dots,g_{r-1},\tilde t)$ at $P$ is
invertible, $\tilde t$ being a polynomial representing $t$; there are finitely many choices.
Apply~$(*)$ to $\Phi(y,T)=\bigl(g_1(x(P)+y),\dots,g_{r-1}(x(P)+y),\ \tilde t(x(P)+y)-\tilde t(x(P))-T\bigr)$,
whose solution is the expansion of $x-x(P)$ in $T=t-t(P)$.  Its coefficients and the entries of
$\mathsf J_P$ are fixed polynomials in $x(P)$, and $\mathsf J_P^{-1}$ is the adjugate divided by
$\det\mathsf J_P$.  So, with
\[
  \kappa_v=\max(1,\|x(P)\|_v),\qquad
  \mathsf r_v=c_v\,\kappa_v^{\,C}\,\max\bigl(1,|\det\mathsf J_P|_v^{-1}\bigr)^2,
\]
where $c_v\ge1$ depends only on the restriction of $v$ to the fixed field and is $1$ for almost
all $v$,
\begin{equation*}
  \bigl\|[T^n](x-x(P))\bigr\|_v\le\mathsf r_v^{\,n}\quad(n\ge1),\qquad
  \sum_v\mathsf d_v\log\mathsf r_v\le C\bigl(1+h(j(P))\bigr),
  \tag{$**$}
\end{equation*}
the last by~\eqref{eq:L6}, applied to $x(P)$ and to $\det\mathsf J_P$.

\emph{Step 4: proof of \textup{(1)}.}  Let $u'$ be a point of $Z$ above $u$ and apply Step~3 at
$P=u'$.  By~$(**)$, the coefficient of $T^n$ in $\Lambda(T)^k$ has absolute value at most
$\mathsf r_v^{\,n}$, times the number $\binom{n-1}{k-1}\le2^n$ of compositions at an archimedean
place; so by~\eqref{eq:L4} the coefficient of $T^n$ in
$\mathsf Y^{\mathsf L}(\Lambda(T))=\sum_k\mathsf G_k(\lambda_0)\Lambda(T)^k$ is at most
$\nu_v(n)\theta_v^{\,n}\mathsf r_v^{\,n}$, times $(n+1)2^n$ at an archimedean place.  The entries of
$\mathsf g(u')^{-1}$ and the constant terms of $\mathsf g(T)$ are at most $\kappa_v$, and the other
coefficients of $\mathsf g(T)$ are at most $\mathsf r_v^{\,n}$; also $\theta_v\le\kappa_v^3$, since
$\lambda$ and $C_\lambda^{-1}$ are among the coordinates.  Multiplying out~\eqref{eq:L5},
\begin{equation*}
  M_v(\mathsf Y;s)\le\nu'_v(s)\,\Theta_v^{\,s+1},\qquad \Theta_v=\kappa_v^{\,3}\mathsf r_v,
  \tag{$*{*}*$}
\end{equation*}
where $\nu'_v(s)=\nu_v(s)$ at finite places and $\nu'_v(s)=C^{s+1}$ at archimedean places.  By
Step~1 and~$(**)$,
\[
  \sum_v\mathsf d_v\log\nu'_v(s)\le C(s+1),\qquad \sum_v\mathsf d_v\log\Theta_v\le C\bigl(1+h(j(u))\bigr),
\]
and summing~$(*{*}*)$ over the places gives~\eqref{eq:37.3}.  The constants depend only on the
chart, the frame and $t$, through $Z$, its generators and the finitely many presentations; the
degree of $u$ does not enter.
The bound~$(*{*}*)$ holds also for $\mathsf Y^{-1}$.  Indeed the transport preserves the cup
product and $\langle\omega,\eta\rangle=-4$ is constant, so $\det\mathsf Y^{\mathsf L}=1$ and
$(\mathsf Y^{\mathsf L})^{-1}$ is the adjugate of $\mathsf Y^{\mathsf L}$, whose entries are those of
$\mathsf Y^{\mathsf L}$ up to sign and order; by~\eqref{eq:L5},
$\mathsf Y(T)^{-1}=\mathsf g(T)^{-1}\,(\mathsf Y^{\mathsf L})^{-1}(\Lambda(T))\,\mathsf g(u')$, and the
entries of $\mathsf g^{-1}$ are among the generators; so the argument applies with $\mathsf g$ and
$\mathsf g^{-1}$ exchanged.  Step~5 uses only~$(*{*}*)$ and applies to products mixing entries of
$\mathsf Y$ and of $\mathsf Y^{-1}$; this proves~\textup{(3)}.

\emph{Step 5: proof of \textup{(2)}.}  Consider a product of $t^i$ with $J'\le J$ series
$w_{\varrho^{(l)},a_l}=\sum_{b}\varrho^{(l)}_b\mathsf Y_{b\,a_l}$.  Expanding, it is a sum of at
most $2^{J'}$ terms $\prod_l\varrho^{(l)}_{b_l}$ times $t^i\prod_l\mathsf Y_{b_la_l}$.  The
coefficient of $T^n$ in $\prod_l\mathsf Y_{b_la_l}$ is a sum, over the compositions
$n=n_1+\dots+n_{J'}$ with $n_l\ge0$, of products of coefficients of orders $n_l$.  Sort the
orders in decreasing order; the $i$-th largest is at most $n/i$.  By~$(*{*}*)$ and the
monotonicity of $\nu'_v$, each such product has absolute value at most
\[
  \prod_{l}\nu'_v(n_l)\Theta_v^{\,n_l+1}\le\Theta_v^{\,n+J'}\prod_{i=1}^{J'}\nu'_v\bigl(\lfloor n/i\rfloor\bigr),
\]
and at an archimedean place the number of compositions is at most $2^{n+J'}$.  The factor
$t^i=(t(u)+T)^i$ has coefficients at most $\max(1,|t(u)|_v)^L$, times $2^L$ at an archimedean
place.  Hence, for all these products and all orders $n\le s$ at once, the maximum of $1$ and of
the absolute values of the Taylor coefficients at $v$ is at most
\[
  \varepsilon_v^{\,C(s+L+J)}\,\max(1,|t(u)|_v)^L\,\Theta_v^{\,s+J}\,
  \prod_{i=1}^{J}\nu'_v\bigl(\lfloor s/i\rfloor\bigr)\,
  \prod_{\varrho\in\mathcal R}\max(1,\|\varrho\|_v)^J ,
\]
with $\varepsilon_v=2$ at archimedean places and $1$ elsewhere.  Summing the logarithms with
the weights $\mathsf d_v$, and using $\sum_v\mathsf d_v\log\nu'_v(k)\le C(k+1)$ and
$\sum_{i\le J}(\lfloor s/i\rfloor+1)\le s(1+\log J)+J$, we get the bound
\[
  C(s+L+J)+L\,h(t(u))+(s+J)\,C\bigl(1+h(j(u))\bigr)+C\bigl(s(1+\log J)+J\bigr)+J\,h(\mathcal R),
\]
which is at most~\eqref{eq:H} after enlarging $C$, since $h(t(u))\le C(1+h(j(u)))$
by~\eqref{eq:L6}.  For~\eqref{eq:37.4} put $J=cD_1$ and use the two hypotheses: the terms
containing $s$ or $L$ are at most $C'(1+X)\max(L,s)$, and the others are $C_X$.  A first nonzero
coefficient taken with the vector field $\partial$ in place of $d/dt$ differs from the
coefficient in $T$ by the power $(\partial t)(u)^n$, of height at most $Cn(1+h(j(u)))$, which
changes nothing.  All the computations are in characteristic zero, also at $p=2$.
\end{proof}

\subsection{The first proof}
\label{sec:37.3}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:37.1}}]
\emph{The easy implications.}  A nonscalar $d\in D_E$ has a separable quadratic minimal polynomial over
$\Q$, by the description of $D_E$ as an imaginary quadratic field (ordinary case) or a definite
quaternion algebra (supersingular case) \cite[p.~198]{Deu41}, and its two-dimensional realization has
the same minimal polynomial, by faithfulness after extension of scalars.  If $d$ lifts, $A_E(d)$ is
algebraic by functoriality, which gives~(3), hence~(2) and~(4).  For (4)$\Rightarrow$(2): if $v$ and
$A_E(d)v$ are dependent, the line of $v$ is an eigenline; otherwise they form an algebraic basis in
which the quadratic relation gives the companion matrix, which is algebraic, so~(3) holds.  On a
two-dimensional space the annihilator exchanges invariant lines of the space and of its dual, which
gives the dual statements.

It remains to show (2)$\Rightarrow$(1).  Suppose $d$ does not lift and $A_E(d)$ has an algebraic
eigenline; by the annihilator we may take an algebraic row $u\ne0$ with
\begin{equation}\label{eq:37.5}
  u\,A_E(\alpha)=\chi(\alpha)\,u\qquad(\alpha\in K_1=\Q(d))
\end{equation}
for an embedding $\chi$ of the imaginary quadratic field $K_1$ into $k_0$.  We clear the denominators of
$d$ and use the order $K_1\cap\End(E_0)$.

\emph{The packet.}  Fix a number field $K_*$ over which $E$ and its level structure are defined
and which contains all fixed algebraic data: the row $u$, the eigenvalues of a generator, the
charts and, in the CM case, all endomorphisms of $E$ and
their field $K_0$.  Enlarge the local field to define the markings.  For large $X$ take the primes
$\ell\in[X,2X]$ that split completely in the normal closure of a ray class field of $K_1$ (composed with
$K_0$ when $E$ has CM), whose modulus includes $p^am$ times the conductor of the order.  By the ray class
splitting criterion and the Chebotarev density theorem there are $\gg X/\log X$ such primes with integral
generators $\alpha_\ell$ in the order, of norm $\ell$ and congruent to $1$ modulo $p^am$ in the order:
a prime ideal above a completely split prime is principal with a generator $\equiv1$ modulo the modulus,
and including the conductor puts the divided difference back in the order.  We discard a fixed finite set
of exceptional primes.  For a set $S$ of these primes put $\alpha_S=\prod_{\ell\in S}\alpha_\ell$ and
$N_S=\prod_{\ell\in S}\ell$ ($\alpha_\varnothing=1$).  Lift the kernel of $\alpha_S$ and let $\phi_S$ be
its quotient map, with modular point $x_S$; by Lemma~\ref{lem:37.3} these lie in the original
inner disc.  The fields of definition of the quotient, the map and the induced level have relative
degree at most $\prod_{\ell\in S}(\ell+1)$, by the possible kernel lines and the descent of the
quotient.  The number of indices and the degrees are at most $e^{CX}$, by the upper bound for the number
of primes, and
\[
  h(j(x_S))\le h(j(E))+9.204+12\log N_S=O(1+X)
\]
by Pazuki \cite[Theorem~1.1(1)]{Paz19}.

\emph{Algebraic interpolation.}  Put $w(y)=u\,U_{x\leftarrow y}e_1(y)$.  At $x_S$ its germ is
\begin{equation}\label{eq:37.6}
  \chi(\alpha_S)^{-1}\,u\,\phi_S^*\,U_{x_S\leftarrow y}\,e_1(y),
\end{equation}
by~\eqref{eq:37.2} and~\eqref{eq:37.5}; in particular its Taylor coefficients at $x_S$ are
algebraic, by the algebraic connection.  The function $w$ is transcendental over $k_0(t)$.  Indeed, over
the complex modular curve the monodromy on $H^1$ is, up to duality, the congruence subgroup of full level
(by the uniformization with lattice basis $1,\tau$); its upper and lower unipotent elements contain all
integral multiples of the level and are Zariski dense in their one-parameter subgroups, which generate
$\SL_2$.  The orbit therefore gives infinitely many values of this nonzero matrix coefficient at a regular
base point, whereas an algebraic relation would allow only finitely many.  A relation over the $p$-adic
field among transport entries with algebraic initial values descends to $k_0$ for any fixed list of
columns, since the rank of the matrix of Taylor coefficients is determined by finite minors; so complex
continuation of the characteristic-zero series tests the nonvanishing that is needed.

Let $D_1=\lceil\exp(C_1X)\rceil$, and let $L$ be large after $X$ and $D_1$.  Impose the vanishing of the
first $L$ Taylor coefficients of $P(t,w)$ at every index, on the $(L+1)(D_1+1)$ monomials $t^iw^j$.
Taking rational coordinates by a dual trace basis in each field of definition gives at most $e^{CX}L$
rational rows.  A trace row has joint affine height at most the field degree times~\eqref{eq:37.4}
plus $C_X$, by summing the conjugates of the row times a fixed dual element; rational common clearing
therefore gives integral rows of logarithmic size at most $e^{C'X}(1+X)^2L+C_X$.  With $M'$ rows, $V'>M'$
columns and logarithmic size $B'$, the integral box of side $H$ has at most $(3V'He^{B'})^{M'}$ images and
$(H+1)^{V'}$ points, and a collision gives a nonzero integral $P$ with
\[
  \log\|P\|_\infty\le\log2+\frac{M'}{V'-M'}\bigl(\log(3V')+B'\bigr).
\]
Choosing $C_1$ larger than the sum of the two exponents (degree and count) gives $\log\|P\|_\infty\le
C(1+X)^2L+C_X$; the constants of~\eqref{eq:37.4} may depend on the fixed $C_1$.  The analytic
function $P(t,w)$ is nonzero, by the transcendence of $w$.  Its actual orders $n_S\ge L$ are finite, and
its leading divided coefficients $a_S\ne0$ satisfy
\begin{equation}\label{eq:37.7}
  h(a_S)\le C(1+X)^2n_S+C_X ,
\end{equation}
by~\eqref{eq:37.4} and the coefficient sum.  Neither $n_S$ nor its maximum was prescribed.

\emph{Conjugates.}  Let $\mathcal G$ be the Galois group over $K_*$ of a finite Galois extension
containing the coordinates of the points of $E[\ell]$ for all primes $\ell$ of the packet and the
fields of definition of all quotients and levels of the packet, with its uniform probability
measure; recall that $E$ and its level structure are defined over $K_*$.  For a prime $\ell$ of the packet let $\mathbb P_\ell$ be the set
of the $\ell+1$ lines of $E[\ell]$.  Reduction identifies $E[\ell]$ with $E_0[\ell]$, compatibly
with the action of $\End(E)$, by good reduction and $\ell\ne p$.  The generator $\alpha_\ell$ has
degree $\ell$, so its kernel is a line of $E_0[\ell]$; let $H^0_\ell\in\mathbb P_\ell$ be its lift.
It is one of the two eigenlines of the order of $K_1$, which is maximal and split at $\ell$,
$\alpha_\ell$ having the valuations $1,0$ there.  The lifted kernel of $\alpha_S$ is
$H^0_S=\bigoplus_{\ell\in S}H^0_\ell$.

\emph{\textup{(1)} The orbits.}  We claim that, after discarding a fixed finite set of primes,
there are subsets $\mathfrak O_\ell\subseteq\mathbb P_\ell$ containing $H^0_\ell$ such that, for
$\sigma$ uniform in $\mathcal G$, the lines $\sigma(H^0_\ell)$, $\ell$ in the packet, are
independent and uniformly distributed in the $\mathfrak O_\ell$; and $\mathfrak O_\ell=\mathbb
P_\ell$ if $E$ has no complex multiplication, while $\mathfrak O_\ell$ is the set of the $\ell-1$
lines that are not eigenlines of $K_0$ if $E$ has complex multiplication.  Suppose first that $E$
has no complex multiplication.  By Serre's theorem \cite[\S4.4, Th\'eor\`eme~3]{Ser72},
\cite[Theorem~1.1]{Zyw24}, the image of the Galois group of $K_*$ in $\prod_\ell\GL_2(\Z_\ell)$ is
open.  An open subgroup of a product of profinite groups contains the product of all but
finitely many of the factors; so, outside a fixed finite set of primes, the image of $\mathcal G$
in $\prod_\ell\operatorname{Aut}(E[\ell])$, the product over the primes of the packet, contains
$\prod_\ell\SL_2(\F_\ell)$, and it acts transitively on $\prod_\ell\mathbb P_\ell$.  The image of
the uniform measure of a finite group acting transitively on a set is the uniform measure of the
set, which gives the claim.  Suppose now that $E$ has complex multiplication by $K_0\subset K_*$.
The Galois group of $K_*$ commutes with the endomorphisms, so its image lies in the product of
the Cartan subgroups $(\cO_{K_0}\otimes\Z_\ell)^\times$, outside the conductor of the order; by
Lombardo \cite[Theorem~1.5(1)]{Lom17} it has finite index there.  A closed subgroup of finite
index is open, so as before, outside a fixed finite set of primes the image of $\mathcal G$ is the
whole product of the groups $\mathsf C_\ell=(\cO_{K_0}/\ell)^\times$.  The primes of the packet
split in $K_0$; then $\mathsf C_\ell\cong\F_\ell^\times\times\F_\ell^\times$ acts on $\mathbb P_\ell$
with two fixed points, the eigenlines of $K_0$, and one orbit consisting of the other $\ell-1$
lines.  The line $H^0_\ell$ is not an eigenline of $K_0$.  Indeed $K_1$ and the specialized image
of $K_0$ are distinct subfields of $D_E$, since $d$ does not lift, even if they are abstractly
isomorphic; so fixed integral generators of the two fields do not commute, their commutator has
nonzero reduced norm, $D_E$ being a division algebra, and a common eigenline modulo $\ell$ would
make the commutator singular on $E_0[\ell]$, which happens only for the finitely many $\ell$
dividing that norm.  So the orbit of $(H^0_\ell)_\ell$ is the product of the sets $\mathfrak O_\ell$,
and the claim follows as before.

\emph{\textup{(2)} Integrality of the companion.}  Let $\sigma\in\mathcal G$, and put
$H=\sigma(H^0_S)=\bigoplus_{\ell\in S}H_\ell$, a conjugate kernel of type $S$, with quotient
$\phi_H=\sigma(\phi_S)\colon E\to E_H$ and modular point $x_H=\sigma(x_S)$.  Write
$b\colon E_0\to E_{H,0}$ for the reduction of $\phi_H$, its actual special map; its kernel is the
reduction of $H$.  The conjugate of~\eqref{eq:37.6} is the germ built from $\phi_H$ at $x_H$:
the Taylor coefficients of $\chi(\alpha_S)^{-1}u\,\phi_H^*\,U_{x_H\leftarrow y}e_1(y)$ at $x_H$ are
the conjugates by $\sigma$ of those of $w$ at $x_S$, because $u$, $\chi(K_1)$, the frame, the
function $t$ and the connection are defined over $K_*$; only algebraic Taylor coefficients are
conjugated.  For a set $T$ of primes of the packet, the proposed companion has the marked map
\[
  b_T=b\,\alpha_S^{-1}\alpha_T=b\,\bar\alpha_S\,\alpha_T/N_S\in\Hom(E_0,E_{H,0})\otimes\Q,
\]
the bar being the conjugation of $K_1$.  It is integral if and only if $b\,\bar\alpha_S\alpha_T$
kills $E_0[\ell]$ for every $\ell\in S$, $N_S$ being squarefree.  At $\ell\in S\cap T$ this holds,
because $\bar\alpha_\ell\alpha_\ell=\ell$.  At $\ell\in S\smallsetminus T$ the element
$\bar\alpha_S\alpha_T$ is $\bar\alpha_\ell$ times an element of the order that is invertible on
$E_0[\ell]$ and commutes with $\bar\alpha_\ell$; the image of $\bar\alpha_\ell$ on $E_0[\ell]$ is
the kernel of $\alpha_\ell$ there, since $\alpha_\ell\bar\alpha_\ell=\ell$ and both kernels are
lines.  So $b\,\bar\alpha_S\alpha_T$ kills $E_0[\ell]$ if and only if $b$ kills the reduction of
$H^0_\ell$, that is, if and only if $H_\ell=H^0_\ell$.  Hence
\[
  b_T\ \text{is an isogeny}\iff H_\ell=H^0_\ell\ \text{for every }\ell\in S\smallsetminus T,
\]
and then $\deg b_T=N_T$.  Its kernel is found prime by prime.  At a new prime
$\ell\in T\smallsetminus S$, $b$ and $\alpha_S$ are invertible on $E_0[\ell]$ and the kernel is
that of $\alpha_\ell$, the prescribed line.  At a common prime $\ell\in S\cap T$ the multiplier
$\mathsf m=\alpha_S^{-1}\alpha_T$ is a unit of the order at $\ell$, and the kernel is
$\mathsf m^{-1}$ applied to the reduction of $H_\ell$.  Let $H'=\bigoplus_{\ell\in T}H'_\ell$ be the
lift of $\ker b_T$: $H'_\ell=H^0_\ell$ at the new primes and $H'_\ell=\mathsf m^{-1}H_\ell$ at the
common primes.

\emph{\textup{(3)} The allowed orbit and the probability.}  The companion is \emph{allowed} if
$H'$ is conjugate over $K_*$ to the lifted kernel $H^0_T$, that is, by~(1), if
$H'_\ell\in\mathfrak O_\ell$ for every $\ell\in T$.  At the new primes this holds.  At the common
primes it holds if $E$ has no complex multiplication; if $E$ has complex multiplication,
$\mathsf m^{-1}$ permutes $\mathbb P_\ell$, so at most two of the $\ell-1$ lines $H_\ell$ are
excluded.  The multiplier $\mathsf m$ depends only on $S$ and $T$.  By~(1) the lines $H_\ell$ are
independent and uniform in sets of at most $\ell+1$ elements, so the probability that the
companion is integral and allowed is at least
\begin{equation}\label{eq:37.8}
  \prod_{\ell\in S\smallsetminus T}\frac1{\ell+1}\ \prod_{\ell\in S\cap T}\Bigl(1-\frac2{\ell-1}\Bigr)
  \ \ge\ c\,\Theta_{ST},\qquad \Theta_{ST}=\prod_{\ell\in S\smallsetminus T}(\ell+1)^{-1},
\end{equation}
with $c>0$ fixed, because the primes lie in $[X,2X]$ and
$\sum_{X\le\ell\le2X}1/(\ell-1)=O(1/\log X)$.

\emph{\textup{(4)} The companion point.}  Suppose the companion is integral and allowed, and let
$\phi_{H,T}\colon E\to E/H'$ be the quotient, with modular point $x_{H,T}$.  By~(3),
$H'=\sigma'(H^0_T)$ for some $\sigma'\in\mathcal G$; so $x_{H,T}=\sigma'(x_T)$, and the germ
$\chi(\alpha_T)^{-1}u\,\phi_{H,T}^*\,U_{x_{H,T}\leftarrow y}e_1(y)$ has at $x_{H,T}$ the Taylor
coefficients conjugate by $\sigma'$ to those of $w$ at $x_T$, as in~(2).  The reduction of
$\phi_{H,T}$, followed by the isomorphism $E_0/\ker b_T\cong E_{H,0}$ induced by $b_T$, is $b_T$;
so $E/H'$ and $E/H$ have the same special fibre $E_{H,0}$.  The maps $b$ and $b_T$ have
prime-to-$p$ degrees $N_S$ and $N_T$, both congruent to $1$ modulo $m$, and they agree on the
$m$-torsion, because $\alpha_S\equiv\alpha_T\equiv1$ modulo $p^am$ in the order; so the two
quotients have the same marked special fibre.  Moreover
\[
  b_T-b=b\,\bar\alpha_S(\alpha_T-\alpha_S)/N_S,\qquad \alpha_T-\alpha_S\in p^a(K_1\cap\End(E_0)),
\]
so $N_S(b_T-b)\in p^a\Hom(E_0,E_{H,0})$, and as $N_S$ is prime to $p$ and $b_T-b$ is integral,
$b_T-b=p^a\epsilon$ with $\epsilon$ integral.  By Lemma~\ref{lem:37.3} the two marked quotients
agree modulo $\varpi^{a+1}$, so $x_{H,T}$ lies in the disc of radius $r_0$ about $x_H$.

Distinct $T$ give distinct points.  For $E$ without CM, the $\Hom$ lattice to a fixed isogenous target has
rank one, and distinct squarefree degrees have a nonsquare ratio.  For $E$ with CM, the index-$\ell$
enlargement of the split maximal lattice at a line that is not an eigenline is not preserved by the two
projectors, so the multiplier order ceases to be maximal exactly at the included good primes (reduce the
projector condition on the enlarged lattice modulo the original lattice); isomorphic CM targets have the
same multiplier order.

By~\eqref{eq:37.2} and~\eqref{eq:37.5},
\[
  \chi(\alpha_S)^{-1}u\,\phi_H^*\,U_{x_H\leftarrow x_{H,T}}=\chi(\alpha_T)^{-1}u\,\phi_{H,T}^* .
\]
So the analytic function built from~\eqref{eq:37.6} at $H$ has the prescribed zeros of order $n_T$ at
the allowed companions.  Its norm on the disc of radius $R$ about $x_H$ is at most $\exp(C_X)$, independently of $L$
and of $H$.  Indeed, on that disc the function is $P(t,w_H)$ with
$w_H(y)=\chi(\alpha_S)^{-1}u\,\phi_H^*\,U_{x_H\leftarrow y}e_1(y)$.  The number $\chi(\alpha_S)$ is
a unit at the chosen place, $\alpha_S$ being integral of norm prime to $p$.  The isogeny
$\phi_H$ of good models has degree prime to $p$, so $\phi_H^*$ maps the integral de~Rham lattice
of $E_H$ isomorphically onto that of $E$.  In a basis of the integral de~Rham lattice near the
reduction of $x_H$ the transport has norm at most $1$ on the disc of radius $R$, by the bound
$p^{n/(p-1)}$ for its divided Taylor coefficients and $Rp^{1/(p-1)}<1$; and $e_1$ is an integral
section, so its coordinates in that basis have norm at most $1$, although the frame $e_1,e_2$
and the function $t$ are adapted only to the original reduction.  Hence $|w_H|\le c_u$ on the
disc, where $c_u\ge1$ is the norm of the fixed row $u$ on the integral lattice of $E$; as $P$
has integer coefficients and degree at most $D_1$ in $w$, and $t$ is integral on every disc,
the norm of $P(t,w_H)$ is at most $c_u^{D_1}$.  Divide by the product of the linear factors of the zeros, the centre's own included.
Multiplicativity of the Gauss norm and $r_0<R$ give
\begin{equation}\label{eq:37.9}
  -\log|\sigma a_S|_p\ \ge\ c_0\sum_{T\ne S\ \text{allowed}}n_T-c_1n_S-C_X,\qquad
  c_0=\log(R/r_0)>0,\quad c_1=\log(1/R).
\end{equation}
The divided tangent coefficient can only decrease at the conjugate: its earlier orders vanish by
algebraic conjugation, and its leading value is nonzero.

Average over the embeddings above the fixed embedding of $K_*$.  For algebraic $a\ne0$, the average of
the negative logarithm is at most $[K_*:\Q]h(a)$, by retaining the corresponding positive contributions
to the height of $1/a$, with repetitions in larger fields.  By~\eqref{eq:37.7},
\eqref{eq:37.8} and~\eqref{eq:37.9}, with $L$ absorbing the fixed costs, we obtain
$\Theta n\le C(1+X)^2n$ entrywise for the vector $n=(n_S)_S>0$, the diagonal included.  But
\begin{equation}\label{eq:37.10}
  \Theta=\bigotimes_\ell\begin{pmatrix}1&1\\(\ell+1)^{-1}&1\end{pmatrix},\qquad
  w_S=\prod_{\ell\in S}\sqrt{\ell+1},\qquad w^{\rm t}\Theta=\rho\,w^{\rm t},\qquad
  \rho=\prod_\ell\bigl(1+(\ell+1)^{-1/2}\bigr),
\end{equation}
the local factor having the positive left eigenvector $(1,\sqrt{\ell+1})$ with eigenvalue
$1+(\ell+1)^{-1/2}$.  Pairing with $w$ gives $\rho\le C(1+X)^2$; but $\log\rho\gg\sqrt X/\log X$, a
contradiction for large $X$.  This proves (2)$\Rightarrow$(1).

In the supersingular case the special algebra has dimension four and the specialized one at most two;
an element outside the latter, with denominators cleared, has a transcendental entry by what was proved.
\end{proof}
\phantomsection\label{lab:37.3}
\begin{namedthm}{Corollary (Katz's Eisenstein series of weight two)}
Let $E$ be an elliptic curve over $k_0$ without complex multiplication, with good ordinary reduction
over some finite extension of the local field at the place determined by $k_0\hookrightarrow\Cp$, with
any ramification index.  Let $\F_q\subset\Fpbar$ be a finite field over which $E_0$ has a model, let
$\pi\in D_E$ be the $q$-th power Frobenius endomorphism of that model, and let $U_E$ and $W_E$ be the
eigenlines of $A_E(\pi)$ in $H^1_\dR(E)\otimes\Omega$ for its eigenvalue that is a $p$-adic unit and
for its other eigenvalue.  The line $U_E$ is the unit-root line, and neither line depends on the
choice of the model.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Neither $U_E$ nor $W_E$ is algebraic.
\item Let $p\ge5$, let $\omega\ne0$ be a differential of the first kind on $E$ defined over $k_0$, and
let $y^2=4x^3-g_2x-g_3$, with $g_2,g_3\in k_0$, be the Weierstrass equation of $E$ for which
$\omega=dx/y$.  Then the value $E_{2,p}(E,\omega)$ of Katz's $p$-adic Eisenstein series of weight two
is transcendental over $\Q$.  In particular $E_{2,p}(E,\omega)\ne0$.
\item Let $p\ge5$, and let $E'$ be an elliptic curve over $\Cp$ with good ordinary reduction at which
$E_{2,p}$ vanishes.  If $j(E')\notin\{0,1728\}$, then $j(E')$ is transcendental over $\Q$.
\end{enumerate}
If instead $E$ has complex multiplication, with good ordinary reduction as above, then $U_E$ and
$W_E$ are algebraic, and $E_{2,p}(E,\omega)\in k_0$ for $p\ge5$ and $\omega$ as in \textup{(b)}.
\end{namedthm}

\begin{proof}
The eigenvalues of $A_E(\pi)$ are those of $\pi^*$ on the crystalline cohomology of the model of
$E_0$ over $\F_q$: a $p$-adic unit $u$ and $q/u$, because $E_0$ is ordinary \cite[5.10.5]{Kat76}.
They are distinct, so $\pi\notin\Q$, and $A_E(\pi)$ has exactly the two eigenlines $U_E$ and $W_E$.
Two models of $E_0$ over finite fields become isomorphic over a common finite extension, so a power
of one Frobenius endomorphism equals a power of the other in $D_E$; and a power of $\pi$ has the same
two eigenlines as $\pi$, since $u^n\ne(q/u)^n$ for $n\ge1$.

(a) As $E$ has no complex multiplication, $\End^0(E)=\Q$, so $\pi$ is not the specialization of an
element of $\End^0(E)$.  By Theorem~\ref{thm:37.1}, (2)$\Rightarrow$(1), applied to $d=\pi$, the
matrix $A_E(\pi)$ has no algebraic eigenline.

(b) Let $K\subset\Omega$ be a finite extension of $\Q_p$ that contains the images of $g_2$ and $g_3$
and over whose ring of integers $E$ has a smooth proper model $\cE$.  Since $U_E$ does not depend on
the model of $E_0$, we may take $\F_q$ to be the residue field of $K$ and the model to be the special
fibre of $\cE$.  Let $\omega_0$ generate the invariant differentials of $\cE$,
with Weierstrass equation $y_0^2=4x_0^3-g_{2,0}x_0-g_{3,0}$, $\omega_0=dx_0/y_0$, and put
$\eta_0=x_0\,dx_0/y_0$.  By Katz \cite[5.10.5--5.10.6, p.~516]{Kat76},
\[
  E_{2,p}(\cE,\omega_0)=12\,\frac{\langle v,\eta_0\rangle_\dR}{\langle v,\omega_0\rangle_\dR}
\]
for every nonzero vector $v$ of the eigenline, for the unit eigenvalue, of the canonical $q$-th power
Frobenius endomorphism of $H^1_\dR(E/K)$.  That endomorphism is the one induced by $\pi$ through the
comparison with the crystalline cohomology of the special fibre, which after extension of scalars to
$\Omega$ is $A_E(\pi)$; so $v$ spans $U_E$.  Write $\omega=\lambda\,\omega_0$ with $\lambda\in K^\times$.  Then
$x=\lambda^{-2}x_0$, $y=\lambda^{-3}y_0$ and $\eta=x\,dx/y=\lambda^{-1}\eta_0$, and the value at
$(E,\omega)$ is $E_{2,p}(E,\omega)=\lambda^{-2}E_{2,p}(\cE,\omega_0)$, by the homogeneity of weight two
\cite[5.10.4, p.~516]{Kat76}.  Hence
\[
  E_{2,p}(E,\omega)=12\,\frac{\langle v,\eta\rangle_\dR}{\langle v,\omega\rangle_\dR},
\]
and since $\langle\omega,\eta\rangle_\dR=1$ \cite[p.~512]{Kat76}, the line $U_E$ is spanned by
$\eta-\tfrac1{12}E_{2,p}(E,\omega)\,\omega$ (compare \cite[(5.7.11), p.~512]{Kat76} and
Remark~\ref{rem:12.9}; this is the normalization of \cite[Theorem~2.1]{SB26} and of
\cite[(7.1)]{Moh26}).  The classes of $\omega$ and $\eta$ form an algebraic basis of $H^1_\dR(E)$.  If
$E_{2,p}(E,\omega)$ lay in $k_0$, the line $U_E$ would be algebraic, contrary to~(a).  An element of
$\Omega$ that is algebraic over $\Q$ lies in $k_0$, because $k_0$ is algebraically closed; so
$E_{2,p}(E,\omega)$ is transcendental over $\Q$.

(c) Suppose $j(E')\in k_0$.  Then $E'$ is isomorphic over $\Cp$ to an elliptic curve $E_1$ defined
over $k_0$, which has good ordinary reduction over a finite extension of the local field, because
$E'$ has.  The vanishing of $E_{2,p}$ depends only on the isomorphism class of the curve over $\Cp$,
by the homogeneity and the compatibility with extension of scalars \cite[5.10.4]{Kat76}; so
$E_{2,p}(E_1,\omega_1)=0$ for a nonzero differential $\omega_1$ defined over $k_0$.  By~(b) the curve
$E_1$ has complex multiplication, and then $j(E_1)\in\{0,1728\}$ by Sebbar and Besrour
\cite[Theorem~8.2]{SB26}.

Finally let $E$ have complex multiplication.  Then $\End^0(E)$ is an imaginary quadratic field, and
its specialization is all of $D_E$, which is an imaginary quadratic field \cite[p.~198]{Deu41}.  So
$\pi$ is the specialization of an element of $\End^0(E)$, and by Theorem~\ref{thm:37.1},
(1)$\Rightarrow$(3), the matrix of $A_E(\pi)$ in an algebraic basis has entries in $k_0$.  As $k_0$ is
algebraically closed, its eigenlines are algebraic, and the formula of~(b) gives
$E_{2,p}(E,\omega)\in k_0$.  This case is due to Katz \cite[Lemma~8.0.13 and Theorem~8.0.9,
pp.~532--533]{Kat76}.
\end{proof}

\begin{remark*}
For $p\ge5$, part~(b) of the corollary above answers in the negative a question of Sebbar and Besrour
\cite[Question~8.13]{SB26}: whether a non-CM elliptic curve over $\Qbar$ with good ordinary
reduction and $j\notin\{0,1728\}$ can satisfy $E_2^{\mathrm{Katz}}(E,\omega)=0$ for an algebraic
invariant differential $\omega$.  They prove the nonvanishing under \cite[Conjecture~8.3]{AF25} for
$\End(h^1(E))$ \cite[Proposition~8.12]{SB26}.  Part~(c) answers a question of Mohajer
\cite[Question~10.11]{Moh26}: the invariant $j_{11}\in7+11\,\Z_{11}$ of the only zero of $E_{2,11}$ on
ordinary curves over $\C_{11}$ \cite[Example~7.7]{Moh26} is transcendental over $\Q$ (it is neither $0$ nor
$1728$, since $1728\equiv1$ and $j_{11}\equiv7\pmod{11}$).  Under his
crystalline period prediction \cite[Conjecture~10.9]{Moh26}, Mohajer proves that $E_{2,p}(E,\omega)$
is transcendental and that the coordinates $c_0=E_{2,p}(E,\omega)/12$ and $c_1$ of the lines $U_E$ and
$W_E$ are algebraically independent over $\Qbar$ \cite[Proposition~10.10]{Moh26}.
The corollary gives $c_0\notin k_0$ and $c_1\notin k_0$; it does not give their
algebraic independence, and it does not prove that prediction.  For an elliptic curve over $\Q$ without
complex multiplication, with good ordinary reduction at $p$ and a point of infinite order over $\Q$, the
transcendence of the coordinate of the unit-root line, and hence of $E_{2,p}(E,\omega)$, is contained in
Fan and Wan \cite[Corollary~10.2]{FW26}, who prove more: its algebraic independence from the logarithm
coordinates of the points.  Part~(a) needs no rational point, covers curves over $\Qbar$, and covers the
slope-one line as well.  For $p\ge5$ the zeros of
$E_{2,p}$ on ordinary curves over $\Cp$ have exactly $\lfloor p/12\rfloor+1$ distinct $j$-invariants,
which lie in finite unramified extensions of $\Q_p$ \cite[Corollaries~3.8 and~3.10]{SB26}; by~(c)
those other than $0$ and $1728$ are transcendental over $\Q$.  Part~(a) proves unconditionally, for
elliptic curves, a consequence of the ordinary case of the period prediction of Ancona and
Fr\u{a}\c{t}il\u{a} \cite[Example~5.14 and Conjecture~8.1]{AF25}, and of the expectation of Andr\'e,
reported in \cite[Remark~7.3]{AF25}, that in the ordinary case the de Rham and Serre--Tate structures on
crystalline cohomology differ.  Over $\C$, the zeros of $E_2$ in the upper half-plane have transcendental
$j$-invariant, by Nesterenko's theorem \cite[Proposition~2.2]{Moh26}.
\end{remark*}

\subsection{A second proof}
\label{sec:37.4}

We give a second proof of (2)$\Rightarrow$(1) in Theorem~\ref{thm:37.1}, with a packet of
principal ideals, an explicit choice of the auxiliary degrees and Minkowski's theorem in place of the
box principle.  It uses the following classical inputs: the prime number theorem in fixed reduced
residue classes; the adelic open image theorems of Lombardo \cite[Theorem~1.1]{Lom15} and
\cite[Theorem~6.6(1)]{Lom17} (the latter after replacing the order by the maximal one, a fixed isogeny
that identifies Tate modules away from its degree); the smooth proper comparison
\cite[(3.1)]{AF25}, \cite[I.5.3.6]{And03} on the supersingular disc and the convergent direct image
with connection and base change of Lazda \cite[\S\S2--3, especially Proposition~3.2]{Laz16}, recalling
Ogus, that is, the identification of the fibre with the crystalline cohomology of the special fibre by
evaluation on each lift, horizontal for the Gauss--Manin connection and functorial in morphisms of good
models, the isomorphism on the tube of the diagonal being the convergent stratification of that direct
image; the classification of endomorphisms of elliptic curves; the uniformization of the marked modular
curve; Minkowski's theorem; and the isogeny height estimate of Pazuki.

\emph{The packet.}  Suppose (2) holds and (1) fails.  Put $F=\Q(d)$ and $\cO=F\cap\End(E_0)$, an
imaginary quadratic order.  Choose a nonzero algebraic row $v$ that is a common left eigenvector of
$A_E(F)$, with character $\lambda:F\to k_0$ (if a line on the space is given, use its annihilator); the
image of $v$ under every element of the quadratic algebra is proportional to $v$, since the algebra is
generated by $d$.  Let $K$ be the CM field of $E$, if $E$ has CM, viewed in $D_E$ by specialization.  If
$E$ has CM and $d\notin K$, then in an eigenbasis of $K$ the matrix $A_E(d)$ is the sum of an algebraic
diagonal matrix and an anti-diagonal one whose two entries are nonzero with algebraic product (write
$D_E=K\oplus Kj$ with $j$ inducing conjugation and $j^2\in\Q^\times$); the eigenrow has both coordinates
nonzero and an algebraic eigenvalue, and its two equations force both off-diagonal entries to be
algebraic.  So all of $A_E(D_E)$ is algebraic, $K$ and $d$ generating $D_E$, and we may replace $F$ by a
quadratic subfield not even abstractly isomorphic to $K$ and choose a new $v$.  Such a subfield exists:
on the trace-zero rational subspace choose two nonzero elements orthogonal for the reduced norm, scaled
to have positive integral norms $a',b'$; the values $a'+b'm^2$ cannot all lie in the square class of
$a'$, for otherwise the numbers $\sqrt{a'^2+a'b'm^2}$ would be integers for all $m$, with differences
tending to $\sqrt{a'b'}$, hence eventually constant, which would give an affine square identity in $m$,
impossible since $a'b',a'^2>0$; so if the class of $K$ is that of $a'$ some $m$ gives a different class, and otherwise $m=0$ does; each such element squares to minus its norm.  In the ordinary CM case
(1) cannot fail.

Let $N_0=4$ if $p\ne2$ and $N_0=5$ if $p=2$, let $R_0$ be a point of exact order $N_0$, and fix a number
field $K_*$ containing the good-model data (equations over a number field, integral and smooth at the
chosen place, after a finite extension), $E[N_0]$, $v$, $\lambda(F)$, and all endomorphisms of $E$ and
their field of definition.  For large $Y$ take the primes $\ell\in[Y,2Y]$ that split in $F$, and are
inert in $K$ if $E$ has CM, omitting a fixed finite set of bad primes ($p$, the level, the conductors and
the adelic exceptions).  There are $m'\gg Y/\log Y$ of them by the prime number theorem in arithmetic
progressions, the two quadratic characters, when both are present, being distinct.  Put
$X=\sum_\ell\log\ell=O(Y)$.  At these primes all choices of lines in $E[\ell]$ form a single product
orbit over $K_*$, with uniform independent coordinates: for $E$ without CM by openness in
$\GL_2(\widehat\Z)$, and for $E$ with CM by openness in the product of the local Cartan subgroups, since
$\mathbb F_{\ell^2}^\times$ acts transitively on the lines (this is where inert primes are used); a closed
subgroup of finite index of the adelic group contains the full product outside a fixed finite set.  The
residue prime $p$ is never one of these primes.

Choose one ideal $\mathfrak l$ of $\cO$ above each $\ell$.  Partition the subsets of the primes by the
class of the product of their ideals in $\operatorname{Pic}(\cO)$, of order $h$.  In a largest part fix
$S_0$, replace the chosen ideal by its conjugate at all primes of $S_0$, and relabel the part by symmetric
difference with $S_0$; the new products have class $1$.  Write $\mathcal I$ for this family, so
$|\mathcal I|\ge2^{m'}/h$, and for $S\in\mathcal I$ choose
\[
  d_S\cO=\prod_{\ell\in S}\mathfrak l,\qquad N_S=\deg d_S=\prod_{\ell\in S}\ell,\qquad d_\varnothing=1 .
\]

\emph{Marked germs.}  Lift the prime-to-$p$ kernel of $d_S$ uniquely to $E$ and let $\phi_S:E\to E_S$ be
the quotient, with the target marked by $\phi_S(d_{S,N_0}^{-1}R_0)$, where $d_{S,N_0}$ is defined through
specialization on $N_0$-torsion.  The special fibre of the target is identified with $E_0$ so that the
arrow becomes $d_S$ and the mark becomes $\bar R_0$.  We use one marked universal family for all indices,
in Tate normal form
\[
  y^2+(1-c')xy-b'y=x^3-b'x^2,\qquad P_0=(0,0),
\]
with $b'=t$, and $c'=0$ for order $4$, $c'=t$ for order $5$: the tangent at $P_0$ is $y=0$, $2P_0=(b',b'c')$,
and $3P_0$ has abscissa $c'$.  Over a local ring of good reduction the point keeps its order on reduction;
translating it to the origin and shearing its nonvertical tangent to $y=0$ gives $a_6=a_4=0$ with $a_2,a_3$
units (the point is neither $2$- nor $3$-torsion), and a unique unit scaling makes $a_2=a_3$; this also
gives uniqueness over the residue field.  The parameter is integral and the discriminant a unit on our
discs.  The $j$-map is a fixed nonconstant rational function of $t$, so $h(t)\ll1+h(j)$.  We use a fixed
algebraic frame on the smooth affine parameter curve, for instance $dx/(2y+a_1x+a_3)$ and its product with
the abscissa of the short Weierstrass form; the connection matrix is rational and regular there, and its
complex monodromy is Zariski dense in $\SL_2$, since the marked curve is uniformized by the finite-index
subgroup fixing a point of order $N_0$, which contains upper and lower unipotent congruence subgroups.

Let $t_S$ be the marked parameter of $E_S$ and $x=t_\varnothing$.  On a residue disc let $C_y$ be the
comparison from the de Rham fibre to the crystalline fibre of its fixed marked reduction, so that
$U_{x\leftarrow y}=C_x^{-1}C_y$ is horizontal transport; this uses the convergent rational comparison on the
whole open residue disc, and the model need not descend to an unramified base.  Naturality gives the
initial row
\begin{equation}\label{eq:37.11}
  r(t_S)=v\,U_{x\leftarrow t_S}=\lambda(d_S)^{-1}v\,\phi_S^*,\qquad r(y)=v\,U_{x\leftarrow y},
\end{equation}
with algebraic Taylor data, by the connection.  Let $f=r\,e_1$ be its first component.  This germ is
transcendental over $k_0(t)$: otherwise embed its algebraic Taylor data at $x$ into $\C$ and continue the
complex germ; finite branching at a regular base point is incompatible with the infinite orbit of that
component under the dense monodromy acting on a nonzero row (the identity component of the Zariski
closure would have to give a single value of the row on a fixed nonzero column, impossible for $\SL_2$);
one can move off a putative branch point before taking the orbit.

For an automorphism $\sigma$ fixing $K_*$ let $\alpha=\operatorname{sp}(\phi_S^\sigma):E_0\to B_0$, the
target identified by its marked normal form, and put $\beta=\alpha d_S^{-1}$ in the isogeny category.  At
$t_S^\sigma$ the conjugate Taylor row is that of the horizontal germ
\begin{equation}\label{eq:37.12}
  r_\beta(y)=v\,C_x^{-1}\beta^*C_y ,
\end{equation}
since~\eqref{eq:37.12} at that centre equals $\lambda(d_S)^{-1}v(\phi_S^\sigma)^*$ by functoriality
($\beta^*=(d_S^{-1})^*\alpha^*$), and the Taylor series of solutions of the same algebraic differential
system with the same algebraic initial value coincide; no analytic path and no transcendental number is
conjugated.  The marked reduction is $(B_0,\beta_{N_0}\bar R_0)$.

\emph{Companion zeros.}  Fix $S$ and $\sigma$.  For $T\in\mathcal I$ require that the kernels of $\alpha$
and $d_S$ agree on $E_0[\ell]$ for every $\ell\in S\smallsetminus T$.  Then
\begin{equation}\label{eq:37.13}
  \alpha'=\alpha\,\overline{d_S}\,d_T/[N_S]=\beta\,d_T
\end{equation}
is an integral isogeny of degree $N_T$: for $\ell\in S\cap T$, $\overline{d_S}d_T\in\ell\cO$ by the choice of
the ideals; for $\ell\in S\smallsetminus T$ the image of $\overline{d_S}d_T$ on $\ell$-torsion is the kernel of
$d_S$ there, the norm being squarefree and $d_T$ invertible there; so the numerator kills $E_0[N_S]$ and
factors through $[N_S]$, and the degree follows by division (the bar is quadratic conjugation, which is
also the dual isogeny here).  By transitivity there is $\tau$ over $K_*$ (depending on $S,\sigma,T$) sending
the lifted kernel for $T$ to the lift of $\ker\alpha'$; identifying the reduced quotient through $\alpha'$,
its mark is again $\beta_{N_0}\bar R_0$, and $\alpha'd_T^{-1}=\beta$, so the Taylor germ for $(T,\tau)$ lies
on~\eqref{eq:37.12}.  The centres for distinct $T$ are distinct: otherwise composing one quotient with
the dual of the other through a target isomorphism gives an endomorphism of $E$ of degree $N_TN_{T'}$,
which is not a square when $T\ne T'$ (impossible without CM), and in the CM case some inert prime occurs to
odd order, impossible for a norm.  For a uniform $\sigma$ the event of~\eqref{eq:37.13} has probability
\begin{equation}\label{eq:37.14}
  A_{ST}=\prod_{\ell\in S\smallsetminus T}(\ell+1)^{-1},
\end{equation}
since reduction identifies the prime-to-$p$ lines and the Galois orbit on the lines of $E$ is the product
orbit above; only one row of marginal probabilities at a time is needed.

\emph{A uniform jet budget.}  The centre and the row~\eqref{eq:37.11} have degree at most $e^{CX}$, since
the kernel determines the marked quotient and isogeny up to the unique marked isomorphism, and there are at
most $\prod_{\ell\in S}(\ell+1)$ kernels; the fixed $N_0$-torsion is rational over $K_*$; and $h(t_S)\ll1+X$
by \cite[Theorem~1.1(1)]{Paz19}.  The joint height of the initial row is at most $e^{CX}$: put the source in
short form over $K_*$ with differential $\omega$; every torsion abscissa has bounded height, by the
duplication formula $h(x(2P))=4h(x(P))+O_E(1)$ and iteration on a finite orbit, and so do the ordinates; for a
kernel $H$ of order $n$ the normalized quotient has abscissa
\[
  x_H(P)=x(P)+\sum_{Q\in H\smallsetminus\{0\}}\bigl(x(P+Q)-x(Q)\bigr),
\]
which is $H$-invariant with a double pole at the origin of the quotient and expansion $z^{-2}+O(z^2)$ in the
formal logarithm $z$ there (by symmetry and the subtracted constants), the normalized differential of the
quotient pulling back to $\omega$; the coefficients of the short equation are fixed multiples of the
$z^2,z^4$ coefficients of $x_H$, by substitution into $(dx_H/dz)^2=4(x_H^3+A_Hx_H+B_H)$, and have height
$O_E(n)$, since each translated term to fixed order uses fixed derivatives of $x$ along the invariant vector
field at a torsion point; in cohomology the pull-back of $x_H\omega_H$ is
$n[x\omega]-(\sum_{Q\ne0}x(Q))[\omega]$, since translations act trivially on $H^1$; passing to the short form
of the marked family uses a scaling whose fourth or sixth power is a ratio of nonzero coefficients, of height
$O_E(n+1+h(t_S))$; and $h(\lambda(d_S)^{\pm1})=O(1+X)$ by integrality and the norm.

Write the row equation as $u'=B(t)u$ with $B$ a fixed rational matrix.  The vector $\mathcal W$ of all
monomials of total degree at most $D_1$ in the two components, $1$ included, satisfies $\mathcal
W'=B_{D_1}(t)\mathcal W$ in rank $q=\binom{D_1+2}2$, whose entries have a fixed common denominator $Q(t)$, a
fixed numerator degree bound, and coefficients of joint height $O(1+\log(D_1+1))$; choose $Q$ without zeros on
the smooth affine chart in use (for the abscissa frame, use the short form on the locus where the discriminant
is invertible).  For all monomials $t^if^j$, $0\le i\le L$, $0\le j\le D_1$, the vector of their Taylor
coefficients of order $n$ at $t_S$ has height at most
\begin{equation}\label{eq:37.15}
  C\bigl\{D_1e^{CX}+(L+n+1)\bigl(1+X+\log(L+D_1+n+2)\bigr)\bigr\}.
\end{equation}
Indeed take the row selecting each monomial from $\mathcal W$, multiplied by $t^i$, and apply $p\mapsto
p'+pB_{D_1}$ successively; at step $n$ write $p_n=P_n/Q^n$, so that the next numerator is
$QP_n'-nQ'P_n+P_n(QB_{D_1})$, of degree at most $L+C(n+1)$; at every finite place its coefficient norm grows
by at most the fixed local maximum of the system (at least $1$, and equal to $1$ almost everywhere), and at
infinity by at most a fixed power of $2+L+D_1+n$ per step; these are joint maxima over all rows; evaluate at
$t_S$, divide by $Q(t_S)^nn!$ and multiply by $\mathcal W(t_S)$; the evaluation inequality, $\log n!\le
n\log(n+1)$ and the initial bound give~\eqref{eq:37.15}.

A nonzero $P(t,f)$ of bidegree $(L,D_1)$ has order at most $q(L+Cq)+q$ at a centre.  Let $p_0$ be its
polynomial row and $r_0\le q$ the rank over $k_0(t)$ of its successive rows; the first $r_0$ are
independent, because the first dependence persists under the row operator.  A nonzero maximal minor in these
rows has numerator degree at most $r_0L+Cr_0^2$.  Multiplying the row matrix on the right by a formal
fundamental matrix invertible at the centre preserves the minimum order of the maximal minors, by
Cauchy--Binet in both directions; the new minors are Wronskians of the functions obtained by pairing $p_0$ with
solution columns, whose span over constants has dimension $r_0$, by the Wronskian criterion in characteristic
zero and the next row dependence.  In a minor of least order replace a column by $P(t,f)$, using its expansion
in that basis with a nonzero coefficient in the replaced position; the determinant changes by a nonzero
constant, and its order is at least $\operatorname{ord}P(t,f)-(r_0-1)$.  This proves the bound, also for
$r_0=1$.

Choose $D_1=\lceil e^{C_1X}\rceil$ so large that $D_1+1$ exceeds twice the sum of the individual field degrees
(possible uniformly, since $|\mathcal I|\le2^{m'}$), and then $L=\lceil e^{C_2X}\rceil$ with $C_2$ larger, so
that $L$ dominates $D_1e^{CX}$ in~\eqref{eq:37.15} and $D_1$.  Impose the vanishing of the orders
$0,\dots,L-1$ at all centres, with all conjugates of these linear equations.  Their rational rank $r$ is at
most half the number $B=(L+1)(D_1+1)$ of unknowns, their row space is rational by Galois descent, and each
conjugate row has height $O((1+X)L)$.  The Pl\"ucker height of the rational span of $r$ independent rows is at
most the sum of their heights plus $O(r\log B)$, by the local determinant bounds, and its primitive integral
Pl\"ucker vector has Euclidean norm at most this exponential times $\binom Br^{1/2}$; the integral kernel
lattice has this covolume (the Hodge dual of the primitive wedge of a saturated lattice).  Minkowski's first
theorem in rank $B-r\ge B/2$ gives a nonzero integral polynomial $P$ of logarithmic size $O((1+X)L)$, the case
of an empty row space included; using a joint row height avoids a factor equal to the degree of a compositum.
By the transcendence of $f$, the function $P(t,f)$ is nonzero; its continuation on the residue disc has finite
order at each centre, by the identity principle.  Let $n_S\ge L$ be the exact orders and $a_S\ne0$ the leading
Taylor coefficients.  The order bound gives $\log(n_S+1)=O(1+X)$ for this $L$, and by~\eqref{eq:37.15} and the
size of $P$,
\begin{equation}\label{eq:37.16}
  h(1:a_S)\le C(1+X)\,n_S ,
\end{equation}
with constants independent of the packet.

\emph{Product formula.}  All the conjugate targets are prime-to-$p$ quotients of one good model with
prime-to-$p$ levels, so they are defined over unramified extensions of the fixed completion $K_{*,v}$.  If $e$
is its absolute ramification index, parameters with a common marked reduction are at distance at most
$r'=p^{-1/e}<1$.  Fix $r'<R_0<1$ in the value group of $\Cp$, so that the discs of radius $R_0$ about lifts of
our reduced parameters stay in the smooth chart.  For a uniform bound use the integral relative de Rham bundle
before passing to the algebraic frame: on the formal completion of the affine integral family over the locus
where the discriminant is invertible, the convergent isocrystal gives a horizontal isomorphism on the tube of
the diagonal, and on the closed subdomain $|t-t'|\le R_0$ of the product of the two unit affinoids this
isomorphism and its inverse have bounded entries in the fixed frame, by affinoid boundedness.  Compare each
point to the unramified lift of its reduction given by a Teichm\"uller lift of the parameter, where the
crystalline and de Rham lattices agree by the smooth proper comparison over Witt vectors; the fixed frame costs
a bounded factor (for instance through the short equation, with constant denominators and powers of the unit
discriminant); the centre $x$ has a fixed comparison bound; and $\beta^*$ preserves the crystalline lattices,
its denominator being prime to $p$.  So $\|r_\beta\|_{R_0}$ is bounded independently of all indices, and
$P(t,r_\beta e_1)$ has logarithmic norm at most $CD_1$ on the closed disc, $P$ being integral and $|t|\le1$.
(This argument also covers ordinary reductions, where the conjugate quotients may have growing conductor; for
the supersingular case alone one may fix one reference lift per marked reduction.)

Divide out the zero at the centre and those of the companions that occur for this $\sigma$, using the
multiplicativity of the Gauss norm; their orders are the exact orders, by~\eqref{eq:37.12}.  Evaluating the
quotient at the centre gives
\begin{equation}\label{eq:37.17}
  -\log|\sigma a_S|_p\ \ge\ \log(R_0/r')\sum_{T\ne S\ \text{occurring}}n_T-n_S\log(1/R_0)-CD_1 .
\end{equation}
Average over the automorphisms fixing $K_*$ of a finite normal field containing all the data.  The sum of the
positive parts of the left side is bounded on average by $[K_*:\Q]\,h(1:a_S)$, by the product formula, the
embeddings above the fixed one being a $1/[K_*:\Q]$ fraction of all embeddings.  By~\eqref{eq:37.14},
\eqref{eq:37.16}, \eqref{eq:37.17} and $D_1\le n_S$, the \emph{same} polynomial gives, for every row,
\begin{equation}\label{eq:37.18}
  \sum_{T\ne S,\ T\in\mathcal I}A_{ST}\,n_T\le C(1+X)\,n_S .
\end{equation}
With the diagonal included, $A$ is diagonally similar to the principal submatrix on $\mathcal I$ of
\[
  B_0=\bigotimes_\ell\begin{pmatrix}1&b_\ell\\ b_\ell&1\end{pmatrix},\qquad b_\ell=(\ell+1)^{-1/2}
\]
(conjugate by the diagonal matrix with entries $\prod_{\ell\in S}b_\ell$, its inverse on the left).  The matrix
$B_0$ is positive semidefinite, with constant top eigenvector and eigenvalue $\Lambda=\prod_\ell(1+b_\ell)$.
Testing the indicator of $\mathcal I$ against the constant projection gives a principal eigenvalue at least
$\Lambda|\mathcal I|/2^{m'}\ge\Lambda/h$; subtracting the diagonal leaves spectral radius at least $\Lambda/h-1$,
whereas~\eqref{eq:37.18} bounds it by $C(1+X)$, by diagonal scaling by the positive orders.  This is
impossible, since $\log\Lambda\gg\sqrt Y/\log Y$ while $X=O(Y)$.  This proves (2)$\Rightarrow$(1) again.

\subsection{A separate proof of the supersingular lower bound}
\label{sec:37.5}

The last assertion of Theorem~\ref{thm:37.1}, that for supersingular reduction some endomorphism of $E_0$
has a transcendental matrix entry, has a proof that uses neither the eigenline~\eqref{eq:37.5}, nor the
packet, nor an open image theorem.  It uses the transport and the divided height bound of
\S\ref{sec:37.2} and the isogeny height estimate.

\begin{proof}
Suppose $E$ has good supersingular reduction and $A_E(D_E)\subset M_2(k_0)$.  Then the images of a rational basis
of $D_E$ lie in a single number field, and this persists for every fixed isogenous lift, by conjugating the
special algebra through the reduction of the isogeny and its algebraic de Rham pull-back.  Take the good model over
a finite local field, enlarged by an unramified extension to define the full level of the source and all the basis
endomorphisms of the reduction over the residue field.  The residue Frobenius then centralizes the quaternion
algebra, so it is a rational scalar, and an integer, since its square is its degree.  Good reduction identifies the
prime-to-$p$ torsion with the special torsion as unramified modules, so all cyclic subgroups of prime order
$\ell\ne p$ are individually defined over the \emph{same} local field, although their global fields vary.

Use the primes $\ell\equiv1\bmod m$ in $[X,2X]$, for the level $m$ of \S\ref{sec:37.2}; there are
$\gg X/\log X$ of them.  There are $\ell+1$ lines for each prime, each with global orbit of size at most $\ell+1$.
If $E$ has CM, exclude the at most two eigenlines of a generator $\theta$ of an order $\Z+\Z\theta$ at primes outside
its discriminant; $\theta$ is not a scalar modulo $\ell$, since a scalar reduction would give
$\theta-a\in\ell\End(E)$ by factoring through $[\ell]$.  If two of the resulting isogenies $f_1,f_2$ have the same
target after an isomorphism, then $\widehat f_2f_1$ kills the first line; in the CM case a vector on that line and
its $\theta$-image span $E[\ell_1]$, so it kills all of $E[\ell_1]$, and in the non-CM case the endomorphism is an
integer; divisibility by $[\ell_1]$ forces $\ell_1^2\mid\ell_1\ell_2$, hence $\ell_1=\ell_2$, the remaining factor
has degree one, and $f_1=f_2u$ for a unit $u$.  The multiplicities are bounded by the finite automorphism group, so
we obtain $\gg X^2/\log X$ distinct quotient invariants.

Their models with good level structure are integral points of the fixed smooth modular curve over the same local
ring: the finite \'etale kernels extend over the ring (by the equivalence with finite \'etale objects over the
residue field), and the quotient abelian scheme has good reduction.  There are finitely many residues, and finitely
many classes modulo any fixed power of $\varpi$; choose one class of depth at least $4e$ that keeps this lower bound,
up to a fixed factor, along an unbounded subsequence of $X$.  Choose $t$ and the frame adapted to its reduction as in
\S\ref{sec:37.2}, and one actual quotient $E_*$ in the class as anchor; the class and $E_*$ are chosen
for the first $X$ of the subsequence and are not changed afterwards.  As $t$ is \'etale it is a
parameter on the completed disc and separates the resulting points $a_i=t(x_i)$, whose heights are $O(\log X)$ by
\cite[Theorem~1.1(1)]{Paz19} and the root bound on the fixed function field; write $a_*=t(x_*)$.

For a variable quotient take $v_i:E_*\to E_i$, the dual of the fixed map followed by the variable map.  Its marked
special reduction $d_i$ is a nonzero endomorphism of the reduction of the anchor under the common identification, and
in algebraic frames
\[
  U_{x_*\leftarrow x_i}=A_{E_*}(d_i)^{-1}v_i^*
\]
by the comparison.  The four images of a basis at the anchor are algebraic by assumption, so these matrices and the
local algebraic Taylor data have global degree $O(X)$ at each centre; no global conjugacy of the markings is assumed.
Choose an algebraic row $u_*$ at the anchor giving a nonzero scalar function $f=u_*U_{x_*\leftarrow y}e_1(y)$.  The
monodromy argument used for~\eqref{eq:37.6} shows that $f$ is transcendental over $k_0(t)$, and its jets at the
$a_i$ are defined over the indicated fields, since the connection and the sections are algebraic.  The function is the
same on the nested discs along the subsequence.

For a large integer $X$ put $D_1=X^8$ and $T_1=X^3L$.  At the anchor only, impose $T_1$ zero Taylor coefficients on
$P(t,f)$ with $\deg_tP\le L$ and $\deg_fP\le D_1$.  By Lemma~\ref{lem:37.4} and the trace argument, the anchor,
of fixed degree, gives $O(T_1)$ rows of integral logarithmic size $O(L+T_1\log(2D_1))+C_X$, and the box principle
gives a nonzero $P$ of logarithmic size $O(L)+C_X$, because $T_1^2\log(2D_1)/(LD_1)=O(L\log X/X^2)$.  Choose $L$ large
after all initial heights and all constants depending on $X$.  The logarithmic norm of $P(t,f)$ on the large disc is
$O_X(1)$, by the integrality of $P$ and $t$, and the function is nonzero.

Suppose that all $N\gg X^2/\log X$ samples are zeros of order at least $s$, starting with $s=0$.  The inner disc
contains at least $\max(T_1,Ns)$ zeros counted with multiplicity.  Dividing out their factors as
in~\eqref{eq:37.9} and taking the $s$-th Taylor coefficient $b_{i,s}$ at a sample gives
\begin{equation}\label{eq:37.19}
  \log|b_{i,s}|_p\le C_X+s\log(1/r_0)-\log(R/r_0)\max(T_1,Ns).
\end{equation}
If $b_{i,s}\ne0$, the product formula and~\eqref{eq:37.3}, with its convolution bound, give
\begin{equation}\label{eq:37.20}
  \log|b_{i,s}|_p\ge-CX\bigl((L+s)(1+\log X)^2+C_X\bigr),
\end{equation}
where $D_1$ times any initial height is absorbed in $C_X$, independently of $s$, and the global degree $O(X)$ is that
of the one coefficient.  Since $\max(T_1,Ns)\ge(T_1+Ns)/2$, the constant and linear terms of~\eqref{eq:37.19} are
strictly smaller than those of~\eqref{eq:37.20} for large $X$ and then large $L$, simultaneously for all $s\ge0$:
the saving constant in $s$ grows like $X^3L$ against $X(1+\log X)^2L$, and the slope like $X^2/\log X$ against
$X(1+\log X)^2$.  So $b_{i,s}=0$ at every sample, and by induction all Taylor coefficients vanish at one point of the
disc; the function is zero, a contradiction.  The argument is unaffected if the anchor is one of the samples.
\end{proof}

The proof uses the scalar residue Frobenius, which is available because the reduction is supersingular; it does not
need an unramified model.

\subsection{The curves with complex multiplication by \texorpdfstring{$\Q(\sqrt{-3})$}{Q(sqrt(-3))} at \texorpdfstring{$p=3$}{p=3}}
\label{sec:37.6}

Theorem~\ref{thm:37.1} applies to the curves of \cite[Example~7.1]{AF25}, which have complex multiplication by an
order of $\Q(\sqrt{-3})$ and supersingular reduction at the ramified prime $3$; by Corollary~\ref{cor:37.2} their
category of periods has transcendence degree one, as Theorem~\ref{thm:8.3} and Corollary~\ref{cor:8.4} already
show.  We record the explicit form of the relevant matrix entry on one model, and the specialization of the second
proof to it.

Let $\varpi_3^2=-3$, $\zeta=(\varpi_3-1)/2$, $i^2=-1$, and
\[
  E_{\varpi_3}:\ Y^2=X^3+\varpi_3X^2-X=(X-1/\varpi_3)^3+\varpi_3^{-3}.
\]
Its discriminant is $16(\varpi_3^2+4)=16$, a unit at $3$, and $c_4=16(\varpi_3^2+3)=0$, so $j=0$ and the CM field is
$\Q(\sqrt{-3})$.  The map $T_{\varpi_3}:(X,Y)\mapsto(\zeta X+(1-\zeta)/\varpi_3,Y)$ has order three and reduces to
$T:(X,Y)\mapsto(X+1,Y)$, since $(1-\zeta)/\varpi_3=(-\varpi_3-1)/2$.  The special curve $Y^2=X^3-X$ is smooth, has four
points over $\mathbb F_3$, and is supersingular.  The algebraic basis
\[
  \omega=dX/Y,\qquad \eta=(X-1/\varpi_3)\,\omega
\]
of $H^1_\dR$ diagonalizes $T_{\varpi_3}^*$, with eigenvalues $\zeta,\zeta^2$ (that it is a basis of $H^1_\dR$ follows
from the pairing at infinity, as in the proof of Lemma~\ref{lem:37.4}).  The special automorphism
$s:(X,Y)\mapsto(-X,iY)$ inverts $T$ under conjugation and satisfies $s^2=[-1]$; it anticommutes with $T-T^2$, and it
is of the kind considered in \cite[Example~5.13]{AF25}.  Thus
\[
  A_{E_{\varpi_3}}(s)\,\omega=b\,\eta,\qquad A_{E_{\varpi_3}}(s)\,\eta=-b^{-1}\omega
\]
for some $b\in\Cp^\times$.  Since the special algebra is $K\oplus Ks$ with $K=\Q(\sqrt{-3})$, algebraicity of $b$
would make all its matrices algebraic; so $b\notin k_0$, by \S\ref{sec:37.5} (or by Theorem~\ref{thm:37.1},
since $s$ does not lift).

The Weil-semilinear operator does not change this.  Let $F$ be the Frobenius endomorphism of the $\mathbb F_3$-model.
In the special endomorphism ring $T-T^2=-F$, subtraction being elliptic subtraction: on the dense affine open the slope
between $(X+1,Y)$ and $(X-1,-Y)$ is $Y$, and their sum is $(X^3,-Y^3)$.  Hence $A_{E_{\varpi_3}}(F)=
\operatorname{diag}(-\varpi_3,\varpi_3)$ in the basis $\omega,\eta$.  Choose a degree-one element $\psi$ of the Weil group
inverting $\zeta$, so that $\psi\varpi_3=-\varpi_3$, and put $\iota:E_{\varpi_3}\to E_{-\varpi_3}$, $(X,Y)\mapsto(-X,iY)$, which
reduces to $s$.  In the common crystalline frame over $\Q_3$, functoriality gives
\[
  c_{\varpi_3}^{-1}c_{-\varpi_3}=A_{E_{\varpi_3}}(s)^{-1}\iota^*,\qquad
  (1\otimes\psi)\,c_{\varpi_3}(\omega)=c_{-\varpi_3}(\omega_{-\varpi_3}),
\]
the second by naturality of base change, both reduced equations being defined over $\mathbb F_3$.  With
$\Psi=c_{\varpi_3}^{-1}(F^*\otimes\psi)c_{\varpi_3}$, where $F^*$ is the linear crystalline pull-back over $\Q_3$, this gives
\[
  \Psi(\omega)=A_{E_{\varpi_3}}(F)\,A_{E_{\varpi_3}}(s)^{-1}\,i\,\omega=-i\varpi_3b\,\eta ,
\]
since $\iota^*\omega_{-\varpi_3}=i\omega$.  A change of the algebraic eigenbasis changes the exchanging coefficient only by
a factor in $k_0^\times$.  So $\Psi(\omega)=\kappa'\eta$ with $\kappa'=-i\varpi_3b$ transcendental.

For this curve the second proof of \S\ref{sec:37.4} needs neither the selection of ideal classes nor the
uniformity for ordinary reductions.  Take $d=s$ (the automorphism $(x,y)\mapsto(-x,iy)$ of the reduction, which does
not lift even rationally, since a lift would square to $-1$ and $\Q(\sqrt{-3})$ contains no square root of $-1$),
$F=\Q(i)$, $\cO=\Z[i]$, and all primes $\ell\equiv5\bmod12$ outside the fixed exceptions, with every subset: these
primes split in $\Q(i)$ and are inert in $\Q(\sqrt{-3})$, and $\Z[i]$ has class number one.  If all the periods of
$\End(h^1(E))$ were algebraic, $A(s)$ would be algebraic \cite[the discussion before Example~5.13, and
Example~7.1]{AF25}, so an algebraic eigenrow would exist, and~\eqref{eq:37.11}--\eqref{eq:37.18} give a
contradiction.

\section{Comparison isogenies and rational classes on supersingular products}
\label{sec:38}

This section applies the method of \S\ref{sec:37} to homomorphisms between two curves and to
products.  Its main result, Theorem~\ref{thm:38.3}, says that a homomorphism between the reductions of two
elliptic curves with supersingular reduction over an unramified local field acts by an algebraic matrix
only if it lifts.  For two curves without complex multiplication this is also a consequence of the results
of Part~\ref{part:VI} on special homomorphisms between products of elliptic curves.
What this section adds is a proof by a two-variable Hecke packet, the statement for curves with complex
multiplication, and its consequences for rational classes on arbitrary products
(Theorem~\ref{thm:38.6}).  Throughout, a curve with \emph{good unramified reduction} is one with a good
model over a finite unramified extension of $\Q_p$, at the place determined by $k_0\hookrightarrow\Cp$.

\subsection{Two classical facts and an interpolation lemma}
\label{sec:38.1}

\emph{The filtration criterion.}  For elliptic curves $E,F$ over $k_0$ with good reduction and reductions
$E_0,F_0$,
\begin{equation}\label{eq:38.1}
  \Hom^0(E,F)=\bigl\{b\in\Hom^0(E_0,F_0):A(b)\,\mathrm{Fil}^1H^1_\dR(F)\subseteq\mathrm{Fil}^1H^1_\dR(E)\bigr\},
\end{equation}
where $A(b)$ is the crystalline pull-back transported by the comparisons and $\mathrm{Fil}^1$ is the Hodge
line.  This is the homomorphism case of the crystalline lifting criterion.
If $b$ is the specialization of an element of $\Hom^0(E,F)$, that element is defined over a finite extension $K'$ of a finite extension $K\subset\Cp$ of $\Qp$ over which the good models live, it extends to the base changes of the good models to the ring
of integers $\cO_{K'}$ by the N\'eron mapping property \cite[\S1, p.~494]{ST68}, \cite[\S1.2,
Proposition~8]{BLR90}, \cite[Theorem~3.7 and the sentence after it]{Lor17}, and $A(b)$ respects
the Hodge lines by the functoriality of the comparison and its compatibility with the base change from $\cO_K$ to
$\cO_{K'}$ \cite[(2.4.5) and Proposition~(2.7)]{BO83}.  For the converse we
may replace $b$ by a nonzero integer multiple lying in $\Hom(E_0,F_0)$, assume $b\ne0$, and enlarge
the residue field, by an unramified extension of the base, so that $b$ is defined over it.

Suppose first that the good models $\mathcal E,\mathcal F$ live over $W=W(k)$, $k$ finite, and that
$p>2$ or the reductions are supersingular.  For an abelian scheme $\mathcal A$ over $W$ there are
canonical isomorphisms $\mathbb D(\mathcal A_k[p^\infty])^{(\sigma)}\cong H^1_\crys(\mathcal
A_k/W)\cong H^1_\dR(\mathcal A/W)$, the first compatible with Frobenius, the second giving the
comparison after inverting $p$, and the composite carries the Hodge filtration $H^0(\mathcal
A,\Omega^1)$ to the Frobenius twist of Fontaine's submodule $L(\mathcal A[p^\infty])$
\cite[Remark~7.3.3, pp.~97--98]{BC09} (for $p=2$ when $\mathcal A_k[p^\infty]$ is connected).
The first is functorial in the abelian variety $\mathcal A_k$, and $A(b)$ is defined through the
second, so $A(b)$ restricted to $H^1_\dR(\mathcal F/W)$ is the Frobenius twist of the Dieudonn\'e map
$\mathbb D(b[p^\infty])$.
The Hodge line of an elliptic curve over $W$ is a direct summand of $H^1_\dR$, the quotient
$H^1(\cO)$ being free; as $b$ is integral, $A(b)$ maps the Hodge line of $\mathcal F$ into
$H^1_\dR(\mathcal E/W)\cap\mathrm{Fil}^1H^1_\dR(E)$, which is the Hodge line of $\mathcal E$.  So, untwisting by the automorphism $\sigma$ of $W$, $\mathbb D(b[p^\infty])$ maps $L(\mathcal F[p^\infty])$ into $L(\mathcal E[p^\infty])$: it is a
morphism of Honda systems.  When $p>2$, or when the reductions are supersingular, so that the
$p$-divisible groups are connected, Fontaine's anti-equivalence \cite[Theorem~7.2.10,
p.~95]{BC09} gives a homomorphism $g\colon\mathcal E[p^\infty]\to\mathcal F[p^\infty]$ over $W$
with $\mathbb D(g_k)=\mathbb D(b[p^\infty])$, and hence $g_k=b[p^\infty]$ by Dieudonn\'e theory
over $k$ \cite[Proposition~7.2.6, p.~93]{BC09}.  By the theorem of Serre and Tate
\cite[\S6(ii), pp.~5--6]{LST64}, for each $n$ there is a unique homomorphism between the
reductions of $\mathcal E$ and $\mathcal F$ modulo $p^n$ that reduces to $b$ and has $p$-divisible
part $g$ modulo $p^n$; these are compatible, and they come from a unique morphism $\mathcal
E\to\mathcal F$ over $W$ \cite[Lemma~30.28.3 (Tag~0A42)]{Stacks}, a homomorphism by the
uniqueness, which lifts $b$.

In general, let $K$ be a finite extension of $\Q_p$ over which the good models $\mathcal
E,\mathcal F$ live, with residue field $k$ and ramification index $e$, $W=W(k)$, and put $G=\mathcal E[p^\infty]$,
$H=\mathcal F[p^\infty]$.  We use the contravariant Dieudonn\'e crystal $\mathbb D^*$ and the ring
$S$ of \cite[\S3.3]{Kim15} for $R=\cO_K$ and $R_0=W$; these satisfy \cite[\S\S2.2.1--2.2.3]{Kim15} with $R=W[u]/Q(u)$ for a uniformizer $\varpi$ and its
Eisenstein polynomial $Q$ normalized to constant term $p$, $J_R=(\varpi)$ and $d=0$, as $k$ is
perfect, $K$ is finite over $W[1/p]$ and $\widehat\Omega_W=0$; Section~5 of \cite{Kim15} makes no
restriction on $p$.  Let $I_0$ be the kernel of
$S\to W$, $u\mapsto0$.  Then $W\otimes_S\mathbb D^*(G)(S)\cong\mathbb D^*(G_k)(W)$ \cite[\S3.3,
p.~14]{Kim15}, there is a unique Frobenius-compatible section $s_G\colon\mathbb
D^*(G_k)(W)[1/p]\to\mathbb D^*(G)(S)[1/p]$ \cite[Lemma~3.3.5]{Kim15}, and $\cO_K\otimes s_G$
identifies $K\otimes_W\mathbb D^*(G_k)(W)$ with $\mathbb D^*(G)(\cO_K)[1/p]$; with the Hodge
filtration of the latter this is the filtered isocrystal $D^*(G)$ of \cite[Example~4.6.1]{Kim15}.
For every prime $p$, $V_p(G)$ is crystalline and the natural map $T_p(G)\to T^*_\cris(\mathbb
D^*(G)(S))$ \cite[Theorem~4(1) and (5.2.1)]{Kim15} induces an isomorphism of filtered isocrystals
$c_G\colon D^*(G)\to D^*_\cris(V_p(G))$ \cite[Corollary~5.4.2 and Theorem~5.3]{Kim15}.  It is natural in $G$: the map (5.2.1) is
built from a functorial pairing, and for $g\colon G\to H$ the maps $\mathbb D^*(g)(S)\circ s_H$ and
$s_G\circ\mathbb D^*(g_k)(W)$ are Frobenius-compatible and agree modulo $I_0$, hence are equal by the
argument of \cite[Lemma~3.3.5]{Kim15}.

The section $s_G$ is also given by Frobenius descent.  Choose $a$ with $p^a\ge e$.  The $p^a$-power
map of $\cO_K/p$ factors through $k$, so $G^{(p^a)}_{\cO_K/p}\cong G^{(p^a)}_k\otimes_k\cO_K/p$ and,
by base change of the crystal along $W\to S$, $\mathbb D^*(G^{(p^a)})(S)\cong S\otimes_W\mathbb
D^*(G^{(p^a)}_k)(W)$.  Composing $((F^a_{G_k})^*)^{-1}$, this isomorphism and $(F^a_G)^*$, which
are invertible after inverting $p$ because relative Frobenius is an isogeny, gives a Frobenius-compatible map (relative Frobenius morphisms commute with one another, and the base-change
isomorphism is natural in the $p$-divisible group over $k$ and compatible with the Frobenius of $S$, which
restricts to $\sigma$ on $W$) $\mathbb D^*(G_k)(W)[1/p]\to\mathbb D^*(G)(S)[1/p]$ that is the identity
modulo $I_0$, hence equal to $s_G$ by the uniqueness in \cite[Lemma~3.3.5]{Kim15}.  For
$G=\mathcal E[p^\infty]$, the identification of $\mathbb D^*(\mathcal E[p^\infty])$ with the first
crystalline cohomology of $\mathcal E$ (\cite[2.5.6, 2.5.7, 3.3.7]{BBM82}; see \cite[\S2.2, p.~21, and \S3, p.~27, Proposition~2(iii) and
the display (3.1) after it]{BM79}) is functorial in the
abelian scheme and compatible with Frobenius, base change and the Hodge
filtration (applied over each $\cO_K/p^n$, on which $p$ is nilpotent, and passed to the limit; $\cO_K\to\cO_K/p$
carries the divided powers of $p\cO_K$ for every ramification index).  It carries this descent (by the naturality of the
isomorphism for the relative Frobenius morphisms $F^a_{\mathcal E/(\cO_K/p)}$ and its compatibility
with the base change $k\to\cO_K/p$), after the base change $u\mapsto\varpi$, to the construction of the comparison of
Berthelot and Ogus \cite[(2.1.5), Corollary~(2.2) and the proof of Theorem~(2.4)]{BO83}.  So $A(b)$
is $\mathbb D^*(b[p^\infty])\otimes K$ read through $\cO_K\otimes s$, and since $A(b)$ respects the
Hodge lines, $\beta=\mathbb D^*(b[p^\infty])[1/p]$ is a morphism of filtered isocrystals
$D^*(H)\to D^*(G)$.

Then $c_G\beta c_H^{-1}$ is a morphism of filtered $\varphi$-modules, so full faithfulness of
$D_\cris$ \cite[Proposition~9.1.11, p.~135]{BC09}, in its contravariant form, gives a
$\Gal(\bar K/K)$-equivariant map $f\colon V_p(G)\to V_p(H)$ with $D^*_\cris(f)=c_G\beta
c_H^{-1}$, and Tate's theorem \cite[Theorem~7.2.8, p.~94]{BC09} gives $N\ge0$ and a homomorphism
$g\colon G\to H$ over $\cO_K$ with $V_p(g)=p^Nf$.  By the naturality of $c$, $\mathbb
D^*(g_k)[1/p]=p^N\beta$, so $g_k=p^Nb[p^\infty]$ by Dieudonn\'e theory over $k$ ($\mathbb D^*(\,\cdot\,)(W)$ is faithful on $p$-divisible groups over the
perfect field $k$, being identified with the classical Dieudonn\'e module up to a Frobenius twist,
\cite[Proposition~7.2.6, p.~93]{BC09} and \cite[\S4.3, Th\'eor\`eme~4, p.~30]{BM79}), and the theorem of Serre and Tate with formal existence
algebraizes the lift of $p^Nb$ as above,
with $\cO_K/\varpi^n$ in place of $W/p^n$ and the ideal $(\varpi)$ in \cite[Lemma~30.28.3
(Tag~0A42)]{Stacks}.
Geometric $\Hom$ does not change under extension of algebraically closed fields of characteristic
zero.

\emph{Quaternionic Hecke operators.}  Let $E_0$ be a supersingular elliptic curve over $\Fpbar$, $D=\End^0(E_0)$ the definite quaternion
algebra over $\Q$ ramified at $p$ and $\infty$, and $\cO=\End(E_0)$, a maximal order \cite[p.~198]{Deu41}.
Let $M_0\ge3$ be a fixed integer prime to $p$ (it contains the auxiliary levels away from $p$, among them the level
$m\ge3$ of \S\ref{sec:37.2}), and let
$N$ be a product of $d$ distinct large primes prime to $pM_0$, each $\equiv1\pmod{M_0}$, with $d$ fixed.

\begin{lemma}\label{lem:38.1}
There is $H_0$, depending on $M_0$, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $b_0\ge1$ and $v\in\cO_p^\times$ of reduced norm $N$ there is $\delta\in\cO$ with
  \begin{equation}\label{eq:38.2}
    \operatorname{nrd}(\delta)=N,\qquad \delta\equiv1\pmod{M_0},\qquad \delta\equiv v\pmod{p^{b_0}},
  \end{equation}
  provided $p^{b_0}\le N^{1/12}$ and $N>(H_02^d)^6$.
\item For a fixed congruence modulus $M_1$, possibly divisible by $p$, and a prime $\ell\nmid pM_0M_1$ with
  $\ell\equiv1\pmod{M_0M_1}$, the number of elements of $\cO$ of reduced norm $\ell$ that are
  $\equiv1\pmod{M_0M_1}$ is at least $\ell/(2H_*)$ for $\ell\ge16H_*^2$, where $H_*$ is the class number at level
  $M_0M_1$ (for $M_1=p^b$ one may take $H_*=H_0p^{4b}$); two such
  elements with the same kernel differ by a unit of $\cO$, a bounded ambiguity.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the finite double coset space $D^\times(\Q)\backslash D^\times(\mathbb A_f)/U$, where $U$ is the
principal congruence subgroup of the maximal compact subgroup of level $M_0p^{b_0}$, where $M_0\ge3$, so that all stabilizers are
trivial; it has at most $H_0p^{4b_0}$ elements, by the finite
class number and the index bound in the rank-four order, and trivial stabilizers give equal weights.  The
projection onto the norm characters is averaging over a norm fibre; each unramified Hecke operator of
degree $\ell+1$ translates that fibre and multiplies its constant by $\ell+1$, so at a norm-compatible
class the product of the operators for $\ell\mid N$ contributes at least $N/(H_0p^{4b_0})$.  On the
orthogonal complement of the norm characters the representation-theoretic Jacquet--Langlands
correspondence for the definite quaternion algebra over $\Q$ with trivial infinity type \cite[\S5.3, Proposition~5.3 and its proof]{Mar18} transfers the
non-one-dimensional constituents to cuspidal automorphic representations of weight two with the same
unramified local components, and Deligne's bound \cite[Th\'eor\`eme~(8.2), p.~302]{DeW74} (see also \cite[Theorem~1]{Bla06}) gives Satake parameters of modulus one in the unitary
normalization, hence the bound $2\sqrt\ell$ for each operator in the counting normalization, with
finite-order central characters; the adjoint differs by a unitary central translate, so the bound holds on
the whole complement, and an entry of the product has error at most $2^d\sqrt N$, by unit coordinate
vectors.
When $p^{b_0}\le N^{1/12}$ the main term divided by the error is at least $N^{1/6}/(H_02^d)>1$ for
$N>(H_02^d)^6$.  Choosing the target representative with $p$-component $v^{-1}$ and identity components at
the auxiliary primes gives~\eqref{eq:38.2}, by the definition of the double cosets: a counted
representative $t$ at the identity has $t=\gamma g_vu$ with $(g_v)_p=v^{-1}$, other components $1$ and
$u\in U$, so $\gamma_p=u_p^{-1}v$ and $\gamma\equiv1\pmod{M_0}$; at the primes dividing $N$, $\gamma$ is integral
of norm valuation one, elsewhere a unit, and positivity at infinity gives $\operatorname{nrd}\gamma=N$; the
compatibility is exactly the reduced norm condition at $p$ and the imposed norm congruence away from $p$.  For
fixed level and $d=1$ the same estimate gives~(2), the class of the identity being norm-compatible exactly because
$\ell\equiv1\pmod{M_0M_1}$ (the reduced norm maps $1+p^a\cO_p$ onto $1+p^a\Z_p$: into it because
$\operatorname{nrd}(1+p^ax)=1+p^a\operatorname{trd}(x)+p^{2a}\operatorname{nrd}(x)$, and onto it because the norm of the
unramified quadratic extension of $\Q_p$, whose ring of integers $W$ embeds in $\cO_p$, maps $1+p^aW$ onto $1+p^a\Z_p$; at a prime
$q\mid M_0M_1$, $q\ne p$, the determinant maps $1+q^a\mathrm M_2(\Z_q)$ onto $1+q^a\Z_q$): the fixed-level count is at least $\ell/H_*-2\sqrt\ell$ for
the fixed class number $H_*$ at that level, which is at least $\ell/(2H_*)$ for $\ell\ge16H_*^2$; distinct
counted cosets give distinct integral elements, and equal kernels cost at most $|\cO^\times|$ elements.
\end{proof}

\begin{lemma}[interpolation in one or two variables]\label{lem:38.2}
Let $r\in\{1,2\}$.  Suppose that for a parameter $X\to\infty$ we are given at most $e^{CX}$ algebraic centres
$x_I$ in a fixed small polydisc of the product of $r$ copies of the modular curve of
\S\textup{\ref{sec:37.2}}, whose Taylor data below are defined over fields of degree at most
$e^{CX}$ over a fixed number field $K_*$, with $h(j(x_I))\le CX$ in each factor, and a scalar analytic
function $w$, built from fixed horizontal transports, that is not algebraic over the function field and has
algebraic Taylor data at the centres (an algebraic initial matrix at the centre followed by horizontal
transport; the initial matrices may have heights depending on $X$, but they are fixed before $L$).  Put
$D_1=\lceil e^{C_1X}\rceil$ with $C_1$ large.  Then for every large $L$ there is a nonzero integral polynomial
$P(t_1,\dots,t_r,W)$, of degree at most $L$ in each $t_i$ and at most $D_1$ in $W$, such that
$F=P(t_1,\dots,t_r,w)$ has multiplicity at least $L$ at every $x_I$; and, with $n_I=\operatorname{ord}_{x_I}F$,
a nonzero leading divided Taylor coefficient $a_I$ at each centre satisfies
\begin{equation}\label{eq:38.3}
  h(a_I)\le C_2(1+X)^2n_I+A_X ,
\end{equation}
where $C_2$ does not depend on $X$ or $L$, and $A_X$ does not depend on $L$.
\end{lemma}

\begin{proof}
Here $t_i$ is a regular function on the whole affine integral modular curve of the $i$-th factor, \'etale at the
original reduction point, and the scalar contractions defining $w$ use regular sections on the whole affine
integral curve; such data exist by affine generation and smoothness at the original points (\'etaleness of
$t_i$ is needed only there), and they give integral bounds on every disc used below.  There are
$V'=(D_1+1)(L+1)^r$ unknown coefficients, and vanishing to order $L$ at all centres imposes at most
$M'\le e^{CX}d_*L^r$ rational conditions after expanding the algebraic equations by a dual trace basis, where
$d_*$ bounds the degrees; with $C_1>2C+1$ we have $M'/V'\le e^{-X}$ and $M'/(V'-M')\le1$.  For $r=2$ a monomial $t_1^{i_1}t_2^{i_2}w^j$ is a sum of at most $4^j$ terms, each the product of
$j$ entries of the initial matrix, of $t_1^{i_1}$ times $j$ entries of the inverse transport in the
first variable, and of $t_2^{i_2}$ times $j$ entries of the transport in the second; its Taylor
coefficients are products of coefficients in the two variables.  By Lemma~\ref{lem:37.4}\textup{(2)} and~\textup{(3)}, applied in each variable with $J=D_1$ and with
$\mathcal R$ the standard rows and the rows of the initial matrices, and by~\eqref{eq:37.4} (for $r=2$ the
at most $4^{D_1}$ products of a series in the first variable and a series in the second add to $E_X$ a
term independent of $L$), a Taylor row through order $u=\max(n,L)$ has joint height at
most $B'(1+X)^2u+E_X$, where $E_X$ contains the initial heights and $B'$ is a constant; a rational trace row,
with its common denominator cleared, then has logarithmic maximum at most $d_*B'(1+X)^2L+E'_X$, the trace
summing the $d_*$ conjugate rows (with the height of the dual basis and $\log d_*$ added to $E'_X$).  Counting
integral vectors in a box against their images gives a nonzero integral solution with
$\log\|P\|_\infty\le\log2+\frac{M'}{V'-M'}(\log(3V')+H_{\rm int})$, which is $O((1+X)^2L)+O_X(1)$.  The
function $F$ is not identically zero because $w$ is not algebraic.  Applying the same Taylor estimate at order
$n_I\ge L$, with the coefficient height and the cost of the $t_i$-powers, gives~\eqref{eq:38.3}.  We
define $a_I$ through divided iterates of global regular vector fields, integral at $p$ and nonvanishing at the
original reduction points; at a first nonvanishing order the change from coordinate derivatives consists only of
powers of their tangent coefficients, of cost $O(n_I(1+h(j(x_I))))$, and at a Galois conjugate where $t_i$ is not
a good parameter the leading divided vector-field coefficient is still bounded by the integral leading
coefficients, so that no inverse derivative is needed there.
\end{proof}

The nonalgebraicity hypothesis holds for a nonzero scalar matrix coefficient of $u\,U_{x\leftarrow y}e(y)$, as
in the first proof of Theorem~\ref{thm:37.1}, and also for a nonzero scalar matrix coefficient of
\begin{equation}\label{eq:38.4}
  U_{x_1\leftarrow y_1}^{-1}\,B\,U_{x_2\leftarrow y_2}
\end{equation}
with $B$ invertible and algebraic: fix a general point of the other factor and use the dense monodromy in one
factor.  For algebraic $a\ne0$ over $K_*$, the product formula gives
\begin{equation}\label{eq:38.5}
  \operatorname{Avg}_{\sigma|K_*}\bigl(-\log|\sigma a|_p\bigr)\le[K_*:\Q]\,h(a),
\end{equation}
the average being over the embeddings of $K_*(a)$ extending the fixed embedding of $K_*$ (or over a larger field,
with repetitions); negative summands may first be replaced by zero.

\subsection{The comparison-isogeny criterion}
\label{sec:38.2}

\begin{theorem}\label{thm:38.3}
Let $E$ and $F$ be elliptic curves over $k_0$ with good unramified supersingular reduction, with reductions
$E_0,F_0$.  For $b\in\Hom^0(E_0,F_0)$, the matrix $A(b)$ of its crystalline pull-back, in algebraic de Rham
bases, has algebraic entries if and only if $b$ is the specialization of an element of $\Hom^0(E,F)$.
\end{theorem}

\begin{proof}
A lifted $b$ acts algebraically by functoriality.  Conversely, let $A(b)$ be algebraic; we may assume $b\ne0$.  If
$E$ and $F$ are isogenous, compose with a liftable quasi-isogeny and apply Theorem~\ref{thm:37.1} (or $b$ is a
scalar).  If one of them, say $F$, has CM, then $A(b)$ transports the liftable quadratic field of algebraic
endomorphism matrices of $F$ to a quadratic field of algebraic endomorphism matrices of $E$; by
Theorem~\ref{thm:37.1} that field lifts to $E$, so $E$ has CM by the same field, and the two curves are
isogenous in characteristic zero.  It remains to treat $E,F$ without CM and not isogenous.

\emph{The relative comparison.}  Multiply $b$ by an integer so that it is an isogeny, and put $B=A(b)$, algebraic by
assumption.  On the product of the two original small modular discs consider the horizontal matrix
\begin{equation}\label{eq:38.6}
  \mathcal B(y_1,y_2)=U_{x_1\leftarrow y_1}^{-1}\,B\,U_{x_2\leftarrow y_2},
\end{equation}
and let $w$ be a nonzero algebraic scalar matrix coefficient of it; $w$ satisfies the hypothesis of
Lemma~\ref{lem:38.2} with $r=2$.  Put $D=\End^0(E_0)$, $\cO=\End(E_0)$.  For an endomorphism $\delta$ of $E_0$
put $\delta'=b\delta b^{-1}$ on $F_0$, and restrict to integral $\delta$ congruent to $1$ at a fixed finite set of
primes, so that $\delta'$ is integral, both preserve the chosen levels, and both are close to $1$ at $p$; the
congruences depend on $b$, not on the packets.  Then
\begin{equation}\label{eq:38.7}
  A_E(\delta)\,B=B\,A_F(\delta'),
\end{equation}
which makes the relative comparison algebraic at many pairs of centres without either factor being algebraic.

\emph{The packet of pairs.}  Put $t_b=v_p(\deg b)$ and $a_*=t_b+3$, and require all primes below to be
$\equiv1\pmod{M_0p^{a_*+2}}$.  Take a set $\mathcal L$ of such primes in $[X,2X]$ with
$\alpha X/\log X\le|\mathcal L|\le2X/\log X$, where $\alpha=1/(2f)$ for the degree $f$ of the fixed cyclotomic field
defining the congruences, and let $k=\lfloor|\mathcal L|/2\rfloor$.  The indices are the $k$-element subsets $S$
of $\mathcal L$.  For each $S$ choose an integral quaternion $\delta_S$ of norm $N_S=\prod_{\ell\in S}\ell$,
congruent to $1$ at the fixed levels (products of choices for the individual primes), and lift the kernels of
the two special isogenies $\delta_S$ and $b\delta_Sb^{-1}$ on $E$ and $F$, with quotient maps $\phi_{1,S}$ and
$\phi_{2,S}$.  At the resulting pair of centres the initial matrix of~\eqref{eq:38.6} is
\begin{equation}\label{eq:38.8}
  (\phi_{1,S}^*)^{-1}\,B\,\phi_{2,S}^*,
\end{equation}
which is algebraic, by~\eqref{eq:38.7} and crystalline functoriality.  The open image theorem for the
product of two geometrically nonisogenous curves without CM \cite[Theorem~1.1]{Lom16} gives independent projective
actions on the two sets of lines at all large primes, independently across the primes; the equality of the
determinants is harmless, since the two $\SL_2$ factors already act transitively on their projective lines.
So the conjugate pairs of kernels of type $S$ range uniformly over all pairs of cyclic kernels at these primes;
their fields of definition have degree at most a fixed multiple of $\prod_{\ell\in S}(\ell+1)^2$, and the height
and cardinality estimates of Lemma~\ref{lem:38.2} hold.  Apply Lemma~\ref{lem:38.2} with $r=2$, let $n_S$
be the orders of the resulting function, put $n=\min_Sn_S\ge L$, and choose a minimizing $S$ and a nonzero
leading coefficient $a_S$ there.

\emph{Removing primes at a conjugate.}  Consider a conjugate pair of isogenies of type $S$, with special maps
$c_1,c_2$ to the marked targets.  A prime $\ell\in S$ can be removed by right composition with $\epsilon^{-1}$ and
$(b\epsilon b^{-1})^{-1}$ if $\epsilon$ is an admissible element of norm $\ell$ whose two kernels are the two
current kernel lines.  Put $H_*=H_0p^{4a_*}$, $w_0=|\cO^\times|$ and $\eta_0=(2w_0H_*)^{-1}$.  By
Lemma~\ref{lem:38.1}(2), for $\ell\ge16H_*^2$ there are at least $\ell/(2H_*)$ admissible elements, giving at
least $\ell/(2w_0H_*)$ distinct kernel pairs; at $\ell\nmid\deg b$ the second line is the image of the first under
$b$.  As the two lines of the conjugate are jointly uniform among the $(\ell+1)^2$ possibilities, a trial succeeds
with probability at least $\eta_0\ell/(\ell+1)^2\ge\eta_0/(8X)$.  After a successful removal the lines at the other
uninspected primes are transformed by known bijections and remain independent uniform pairs, conditionally on the
trials already made; we use a fixed tie-breaking rule that depends only on the inspected lines.  Fix $d=60$, assume
$|\mathcal L|\ge6d$, and partition $S$ into $d$ groups of at least $\alpha X/(6d\log X)$ primes each.  In each group try to
remove one prime; conditionally on the earlier groups, the probability of success in a group is at least
$1-\exp(-\alpha\eta_0/(48d\log X))\ge\alpha\eta_0/(96d\log X)$.  So a fraction at least
\begin{equation}\label{eq:38.9}
  P_0(\log X)^{-d},\qquad P_0=\bigl(\alpha\eta_0/(96d)\bigr)^d,
\end{equation}
of the conjugate pairs permits $d$ removals.  Write $q$ for the product of the inverse elements used, in their order of
composition; the new special maps $c_1q$ and $c_2\,bqb^{-1}$ are integral, and $\operatorname{nrd}q$ is the
reciprocal of the product of the removed primes.  All operations are congruent to $1$ at the fixed local and level
congruences.

\emph{Adding a grid.}  Choose $d$ fresh primes outside $S$, after $S$ is selected, with product $N\ge X^d$.  For each
admissible $\delta$ of norm $N$ use the two integral special maps
\begin{equation}\label{eq:38.10}
  c_1q\delta,\qquad c_2\,bq\delta b^{-1}.
\end{equation}
Their kernel degrees correspond to the $k$-element subset obtained by the removal and the addition, so all these pairs
are Galois conjugates of the chosen original pair for that subset.  For a right multiplier $\tau$ on the first factor
and $b\tau b^{-1}$ on the second, $A_E(\tau)^{-1}BA_F(b\tau b^{-1})=B$, by~\eqref{eq:38.7}; applying
\eqref{eq:37.2} in both factors shows that the local analytic matrix initialized by~\eqref{eq:38.8} at the
current conjugate agrees at every pair~\eqref{eq:38.10} with its prescribed conjugate matrix (also for
non-commuting quaternions,
$(\phi_1'^{\,*})^{-1}B\phi_2'^{\,*}=U_1^{-1}(\phi_1^*)^{-1}A_E(\tau)^{-1}BA_F(b\tau b^{-1})\phi_2^*U_2$).  So the auxiliary
function has multiplicity at least $n$ at all the targets~\eqref{eq:38.10}.

These points spread in two analytic directions; this is where the nonlifting of $b$ is used.  Put $L_1=\mathrm{Fil}^1
H^1_\dR(E)$ and $L_2=B\,\mathrm{Fil}^1H^1_\dR(F)\subset H^1_\dR(E)\otimes\Cp$; they are distinct
by~\eqref{eq:38.1}, since otherwise $b$ lifts.  The orbit map
\begin{equation}\label{eq:38.11}
  D^\times\longrightarrow\mathbb P^1\times\mathbb P^1,\qquad
  \tau\longmapsto\bigl(A_E(\tau)^{-1}L_1,\ A_E(\tau)^{-1}L_2\bigr)
\end{equation}
has rank two at the identity over $\Cp$: it is the action of $\GL_2$ on a pair of distinct lines, since
$D\otimes\Cp=M_2(\Cp)$, and the infinitesimal stabilizer of two distinct lines in $\mathfrak{gl}_2$ is a
two-dimensional diagonal algebra.  The local Hodge-line maps of the two modular curves, in their horizontal frames, are
\'etale by the Kodaira--Spencer isomorphism, and in frames transported by the current isogenies the Hodge lines at
\eqref{eq:38.10} are the two lines of~\eqref{eq:38.11} for $\tau=q\delta$.  Since the rational $p$-adic lattice
spans the split algebra over $\Cp$, there are $h_1,h_2\in\cO_p$ with independent images, scaled so that $bh_ib^{-1}$
are integral.  Let $J_0$ be the derivative in these directions of the two unscaled orbit slopes in the separate source
frames, with origins at the two Hodge lines, and put
\[
  \kappa_0=\max\bigl(0,\lceil\log_p\|J_0^{-1}\|\rceil\bigr),\qquad c=\max(a_*+2,\kappa_0+3),\qquad
  C_3=t_b+c+\kappa_0 ,
\]
with the sup norm, and
\[
  \Omega(u,v)=1+p^c(uh_1+vh_2).
\]
Prime-to-$p$ pull-backs identify the integral lattices and Hodge lines with the fixed ones of the sources; the local
Hodge slope in an integral modular parameter has unit linear coefficient by Kodaira--Spencer, and its coefficients of
order $j\ge2$ are bounded by $p^j$ (by the integral transport and division by a unit series), so on the radius $p^{-3}$
the nonlinear part is strictly contracting relative to the linear part, which gives an isometric inverse chart there,
uniformly in the conjugate.  For $\Omega$ the orbit-slope series have degree-$j$ coefficients bounded by $p^{-cj}$, by the
integral expansion of the inverse matrix; on the radius $p$ in the normalized variables they land within $p^{1-c}$ of
the origin, and the nonlinear Lipschitz bound $p^{1-2c}$ times the inverse linear norm $p^{c+\kappa_0}$ is $<1$.  Hence
composing~\eqref{eq:38.11} with $\Omega$ and the inverse Hodge-line charts gives analytic coordinates on a polydisc
which converge on the polydisc of radius $p>1$ in the normalized variables $(u,v)$, with radii and inverse bounds
independent of the conjugate and of $X$; perturbing either slope at a grid point by at most $p^{-b_0+t_b}$ moves the
inverse coordinate by at most $p^{-b_0+C_3}$ for $b_0\ge C_3+1$, conjugation by $b$ costing at most $p^{t_b}$.

For an integer pair $(i,j)$ find a scalar $\lambda$ close to $1$ with $v_{i,j}=\lambda q^{-1}\Omega(i,j)$ of reduced norm
$N$; the square root exists because $N$, the removed norms and $\operatorname{nrd}\Omega$ are $\equiv1\pmod{p^{a_*+2}}$,
also at $p=2$, and $\lambda$ has no projective effect.  Put $b_0=\lfloor\log_pN/12\rfloor$.  By
Lemma~\ref{lem:38.1}(1) there is an admissible $\delta$ with $\delta\equiv v_{i,j}\pmod{p^{b_0}}$, and in the $(u,v)$
coordinates the resulting target is within $p^{-b_0+C_3}$ of $(i,j)$; the lifted targets lie in the Hodge charts, by
Lemma~\ref{lem:37.3}, both right multipliers being $\equiv1\pmod{p^3}$.  So the auxiliary function has zeros of
order at least $n$ on a grid meeting every integer residue pair modulo $p^{b_0-C_3}$, to that accuracy; this grid is
two-dimensional because the two lines in~\eqref{eq:38.11} are distinct.

\begin{lemma}[grid lemma]\label{lem:38.4}
Let $f\ne0$ be analytic on the closed polydisc of radius $R_1>1$ in two variables over $\Cp$, and suppose that for every
pair of integers modulo $p^{b'}$ there is a zero of $f$ of order at least $n$ within $p^{-b'}$ of that pair.  Then
\[
  \|f\|_1\le R_1^{-np^{b'}}\,\|f\|_{R_1}.
\]
\end{lemma}

\begin{proof}
Normalize the Gauss norm at radius one to be $1$, and let $\bar f$ be the reduction, a nonzero polynomial of total degree
$k'$.  For a residue pair $(i,j)$ modulo $p$, restrict to the smaller disc by $x=i+px'$, $y=j+py'$ and normalize again:
translation by a point of the closed unit bidisc preserves the Gauss norm and translates the reduction, and at a zero of
order $n'$ the translated reduction has degree at least $n'$; a coefficient at the first nonzero order of the reduction at
$(i,j)$ is a unit before scaling, so after scaling the new reduction has degree at most the multiplicity of $\bar f$ at
$(i,j)$.  By induction over the successive residue discs, starting with $b'=0$, the hypothesis gives that each first-level
reduction has degree at least $np^{b'-1}$, so the multiplicity of $\bar f$ at each of the $p^2$ residue pairs is at least
$np^{b'-1}$.  On the other hand, removing the factors of vertical grid lines (a removed vertical factor of multiplicity
$a$ contributes $pa$ to the grid sum) and bounding the orders on each remaining vertical line by the degree of the nonzero
restriction gives $\sum_{(i,j)\in\mathbb F_p^2}\operatorname{mult}_{(i,j)}\bar f\le pk'$.  Hence $k'\ge np^{b'}$, and the
coefficient that witnesses this degree gives the inequality.  Only the integer residue grid is used, not that the residue
field be $\mathbb F_p$.
\end{proof}

\emph{The estimate and the contradiction.}  Apply Lemma~\ref{lem:38.4} with $b'=b_0-C_3$ (an integer).  At every
conjugate of type $S$ where the removals succeed, the analytic function in the grid coordinates has norm at most
$\exp(C_X)$ on the larger polydisc, as in the first proof of Theorem~\ref{thm:37.1}; the inverse of the leading
homogeneous change of variables costs at most $p^{(c+\kappa_0)n}$, since the coefficient estimated is of first nonzero total
order.  So
\begin{equation}\label{eq:38.12}
  -\log|\sigma a_S|_p\ \ge\ c'\,n\,X^{d/12}-C'n-C_X ,
\end{equation}
using $p^{b_0-C_3}\ge p^{-1-C_3}X^{d/12}$.  On the other conjugates the analytic bound on the radius $p^{-2}$ gives the lower
bound $-C'n-C_X$ for the same quantity.  Averaging~\eqref{eq:38.12} with~\eqref{eq:38.9} and~\eqref{eq:38.5},
and using~\eqref{eq:38.3} at the minimizing subset, we get
\[
  G\,\frac{X^{d/12}}{(\log X)^d}\,n\le C_B(1+X)^2n+C_X,\qquad G=P_0p^{-1-C_3}\log p,\quad
  C_B=[K_*:\Q]C_2+(c+\kappa_0)\log p+1 .
\]
Take $L$, hence $n$, large after $X$.  For $d=60$ the left coefficient grows like $X^5/(\log X)^{60}$, faster than the right
one: with $y=\log X$, for $X^{60}>(H_02^{60})^6$, $X^5\ge p^{C_3+1}$ and $y>4C_B\,61!/(3^{61}G)$, the inequality
$e^{3y}\ge(3y)^{61}/61!$ contradicts it.  This excludes an algebraic comparison between the two nonisogenous curves.
\end{proof}

\subsection{Categories generated by curves with complex multiplication}
\label{sec:38.3}

\begin{corollary}\label{cor:38.5}
Work in the framework of \cite[\S2]{AF25}.  Let $E_1,\dots,E_s$ be elliptic curves over $k_0$ with complex multiplication
and good unramified reduction, of which at most one characteristic-zero isogeny class has supersingular reduction, and let
$M=\bigoplus_ih^1(E_i)$.  Then $\cH_M$ is irreducible of dimension $0$ or $1$, and
$\trdeg_{k_0}\operatorname{Frac}\cP_p(\langle M\rangle)=\dim\cH_M$.  In particular \cite[Conjecture~8.3]{AF25} holds for $M$,
and \cite[Conjecture~8.1]{AF25} for every object of $\langle M\rangle$.
\end{corollary}

For one curve with supersingular reduction this is contained in Corollary~\ref{cor:37.2}, which needs no unramified
model; there $\cP_p(\langle h^1(E)\rangle)=k_0[z,z^{-1}]$ is a Laurent algebra, with fraction field $k_0(z)$.  The
hypotheses of \cite[Conjecture~8.3]{AF25} hold here: for a CM curve with a good model over an unramified field, inertia
fixes the prime-to-$p$ Tate module and hence the endomorphisms, whose action on the tangent line embeds the CM field into
an unramified extension of $\Q_p$; so $p$ is unramified in each CM field, and in the endomorphism field of every CM object
of the category, which splits over the compositum of these fields \cite[Definitions~7.4 and~7.6]{AF25}.

\begin{proof}
Distinct CM isogeny classes have distinct imaginary quadratic fields (curves with the same CM field are isogenous, their
lattices being commensurable after scaling), so we may assume the fields $K_i$ distinct.  The generic group is the common
weight torus times one norm-one torus for each $K_i$.  For an ordinary factor the special algebra is the field $K_i$ itself,
and the special tensors are generated by tensors already present in characteristic zero, with algebraic comparison
coordinates; its norm-one direction stays in the special group.  The Frobenius characters of the ordinary factors are
independent: after passing to a common finite field, the valuations at the primes above $p$ in the compositum of the CM
fields of the normalized ordinary Frobenius eigenvalue ratios are nonzero multiples of the respective quadratic characters,
and distinct characters are linearly independent, by orthogonality on the Galois group, even with multiplicative relations
among the fields.  Supersingular reduction removes the norm-one direction of its field, and there is at most one such
class; so $\dim\cH_M\le1$, the homogeneous space is a point or a one-dimensional torus, irreducible, and the map to the
homogeneous space of a subcategory is surjective \cite[Proposition~6.13]{AF25}.  If $\dim\cH_M=1$, the supersingular
factor supplies the parameter $z$ of Corollary~\ref{cor:37.2}: in a CM eigenbasis the anticommuting $j$ has matrix
with off-diagonal entries $z,c/z$, and one algebraic entry would make it algebraic, contrary to
Theorem~\ref{thm:37.1}.  The special classes on arbitrary powers have coordinates in $k_0[z,z^{-1}]$, by the spanning argument in the proof of
Corollary~\ref{cor:37.2}, applied with the special algebra $\prod_{E_i\text{ ordinary}}K_i\times D_E$ of the reduction of $M$ in place of $D_E$, with $E$ the factor with supersingular reduction (the graphs of the ordinary factors' endomorphisms have algebraic periods, as noted above).  Hence $\trdeg\operatorname{Frac}\cP_p(\langle M\rangle)=1=\dim\cH_M$; if
$\dim\cH_M=0$, all periods are algebraic.  The last assertion follows by \cite[Proposition~8.4 and Corollary~8.5]{AF25}.
\end{proof}

Corollary~\ref{cor:38.5} does not concern two distinct isogeny classes with supersingular reduction.

\subsection{Rational classes on supersingular products}
\label{sec:38.4}

\begin{theorem}\label{thm:38.6}
Let $E_1,\dots,E_s$ be elliptic curves over $k_0$ with good unramified supersingular reduction, and consider arbitrary
products of powers of them.  A rational algebraic cycle class on the special fibre whose complete vector of coordinates,
transported to de Rham cohomology by the comparison and written in an algebraic basis, is algebraic, is the specialization
of a rational algebraic cycle class in characteristic zero.
\end{theorem}

The theorem concerns rational classes and their complete coordinate vectors; it does not say that a single coordinate is
transcendental.

\begin{proof}
Project first by the liftable K\"unneth projectors, and remove repeated characteristic-zero isogeny classes by
characteristic-zero quasi-isogenies, keeping the copies of a repeated factor with their common action and their multiplicity
spaces.  Fix rational special quasi-isogenies identifying the special $H^1$'s of the remaining factors with one common special
$H^1$, whose endomorphism algebra is the definite quaternion algebra $D$.  Use a splitting over $k_0$ and normalize the
determinant pairings by algebraic scalars, so that the comparison of each factor is represented by a matrix $g_i$ of
determinant one.  After separating Tate factors and K\"unneth summands, only tensor representations of even total
$H^1$-degree are needed, and on them one can work with the rational form of
\[
  R=\prod_{i=1}^s\SL_1(D) .
\]
For the rational descent, pair the copies of $H^1$ by the alternating forms: a pair is the endomorphism representation, with
rational form $D$, on which the action is by left and right quaternion multiplication with the appropriate inverse; the
changes of pairings and the contractions are rational, and a change of the algebraic determinant normalization scales a whole
summand by a common scalar, which cancels in the stabilizer.  The intersection argument in the proof of
Corollary~\ref{cor:38.5} places a rational special tensor $t$ in this model as a rational vector.

Suppose $gt$ is algebraic, $g=(g_i)$.  The equation $g't=gt$ in $g'$ is defined over $k_0$ and has a point over $\Cp$, hence a
point $g_0$ over $k_0$; each component of the stabilizer has an algebraic point, so after adjusting $g_0$
\begin{equation}\label{eq:38.13}
  g=g_0h,\qquad h\in J(\Cp),\qquad J=\operatorname{Stab}_R(t)^\circ ,
\end{equation}
a connected subgroup defined over $\Q$, one summand at a time.

\emph{Projections.}  A proper connected rational subgroup of $\SL_1(D)$ is trivial or a torus: its real points are compact, and
a proper nonzero connected subgroup of $\mathrm{SU}(2)$ has one-dimensional Lie algebra.  A trivial projection
in~\eqref{eq:38.13} would make the corresponding comparison algebraic, so every matrix algebraic.  A torus projection
centralizes a nonscalar rational element of $D$ (a trace-zero quaternion in its rational centralizer), which would then have an
algebraic matrix, possible only for a liftable quadratic field, by Theorem~\ref{thm:37.1}.  So every factor without CM has
full projection, every torus projection of a CM factor contains its norm-one CM torus, and a trivial projection is impossible
also for a CM factor (apply Theorem~\ref{thm:37.1} to a nonliftable element).

\emph{Linkages.}  A connected subdirect product of groups of type $\SL_2$ that is not the full product has a diagonal linkage of
Lie algebras between two of its simple factors (Goursat's lemma for Lie algebras).  Every rational automorphism of the
trace-zero quaternion Lie algebra is inner: its adjoint group is $\mathrm{PGL}_1(D)$ and type $A_1$ has no diagram
automorphism; a rational projective element lifts to $D^\times(\Q)$ by Hilbert's Theorem~90 for scalars, and connectedness
removes a finite central ambiguity.  So a linkage is given by a rational quaternionic quasi-isogeny $d$, and~\eqref{eq:38.13}
makes $g_jdg_i^{-1}$ algebraic; by Theorem~\ref{thm:38.3}, $d$ lifts, contrary to the removal of repeated isogeny classes.
Distinct CM norm-one tori have pairwise inequivalent rational character modules, so a subtorus projecting onto each contains
their product, and the semisimple factors have no connected torus quotient.  Hence $J$ contains the product of the elliptic Hodge
groups of the factors in their special realizations: the full $\SL_2$ for the factors without CM and the norm-one tori for the
CM factors.

\emph{Invariants.}  The invariant tensors of these groups are spanned by the contractions with the pairings and, for the CM
factors, by the tensors of balanced weight paired by the CM projectors and the pairing (first fundamental theorem for
$\SL_2$, and the character decomposition for a split torus); these are graphs of liftable correspondences and polarizations
after scalar extension.  So $t$ lies in their span after extension of scalars, and, $t$ and the space of specialized classes
being rational, also over $\Q$.
\end{proof}

\begin{proposition}\label{prop:38.7}
In the situation of Theorem~\textup{\ref{thm:38.6}}, a rational algebraic cycle class on the special fibre of even
$H^1$-degree whose transported class lies in the part of the Hodge filtration of weight zero is the specialization of a
rational algebraic cycle class in characteristic zero.
\end{proposition}

\begin{proof}
View $D\otimes\R$ as Hamilton's quaternions.  On its two-dimensional complex split representation take the antilinear
quaternionic structure $J_0(v_1,v_2)=(-\bar v_2,\bar v_1)$, with $J_0^2=-1$; it commutes with the rational quaternion action
and sends a line to its Hermitian orthogonal complement.  Transport the finitely many relevant $p$-adic coordinates to $\C$ by an
abstract field embedding (not by analytic continuation), and let $L_i$ be the images of the Hodge lines in the special frames.
A rational even special tensor is real for the induced quaternionic structure on its tensor representation (in a split Hamilton
basis the involution squares to $-1$ on each factor and fixes the rational graph tensors on paired factors).  If it lies in the
weight-zero part of the Hodge filtration, it lies in the sum of the nonnegative weight spaces of the circle acting by $e^{i\theta}$
on $L_i$ and by $e^{-i\theta}$ on $J_0L_i$; applying the real structure, which reverses these weights, it lies also in the
nonpositive ones, so it is fixed by the circle.  The rational algebraic group generated by this circle in $R$ has the projection
and linkage structure analysed in the proof of Theorem~\ref{thm:38.6} (the circle has nontrivial projections), with one change:
a torus centralizer fixes the corresponding Hodge line, and a linkage maps the positive-weight line to the positive-weight line,
that is, the actual Hodge line to the required Hodge line.  Transporting these algebraic incidences back along the field embedding,
the criterion~\eqref{eq:38.1}, in place of Theorems~\ref{thm:37.1} and~\ref{thm:38.3}, gives the lifting, and the
invariant-theory step concludes as before.
\end{proof}

\subsection{Morita's values at \texorpdfstring{$1/3$}{1/3} and \texorpdfstring{$1/4$}{1/4} from a Frobenius coefficient}
\label{sec:38.5}

The transcendence of $\Gamma_p(1/3)$ for $p\equiv2\pmod3$ and of $\Gamma_p(1/4)$ for $p\equiv3\pmod4$ is
\cite[Theorem~1]{Bak26c}; it is also contained in Part~\ref{part:VII} (Morita's gamma function and CM period fields).
We give a proof from Theorem~\ref{thm:37.1} and an explicit Frobenius coefficient.

\begin{corollary}\label{cor:38.8}
$\Gamma_p(1/3)$ is transcendental for every prime $p\equiv2\pmod3$, and $\Gamma_p(1/4)$ is transcendental for every prime
$p\equiv3\pmod4$.
\end{corollary}

\begin{proof}
Consider $C_{d,e}:y^e=1-x^d$ with $(d,e)=(3,3)$ or $(4,2)$, smooth projective of genus one with the marked point $(0,1)$, with
CM by $\Q(\zeta_d)$.  Let $p\equiv-1\pmod d$; then $p\nmid de$ and the reduction is good and supersingular.  The classes
\[
  \omega=\frac{dx}{y^{e-1}},\qquad \eta=\frac{x^{d-2}\,dx}{y}
\]
lie in the two eigenspaces of $x\mapsto\zeta_dx$: $\omega$ is holomorphic, and $\eta$ is of the second kind and represents the
complementary class, as the nonzero residue pairing at infinity shows (at infinity, with $u=1/x$ and $y\sim au^{-d/e}$, $a^e=-1$,
$\omega$ is regular with nonzero constant term and $\eta$ has a double pole with zero residue; multiplying a local primitive of
$\omega$ by $\eta$ gives residue $a^{-e}=-1$ at each point, up to the convention for the pairing).  Let $\Phi$ be the linear
crystalline pull-back of the Frobenius endomorphism of the $\mathbb F_p$-model, extended from $\Q_p$.  Since $p\equiv-1\pmod d$,
Frobenius exchanges the two CM characters, so $\Phi\omega=c_p\eta$ for some $c_p$.  The Frobenius endomorphism does not lift to
characteristic zero, since it does not commute with the CM automorphism; so by Theorem~\ref{thm:37.1}, in its formulation
with vectors, $c_p\notin k_0$.

Put $b_n=(1-1/e)_n/n!$ and $b'_n=(1/e)_n/n!$.  At $x=0$, $y=1$,
\[
  \omega=\sum_{n\ge0}b_nx^{dn}\,dx,\qquad \eta=\sum_{n\ge0}b'_nx^{dn+d-2}\,dx .
\]
On the affine open $y\ne0$ use the Frobenius lift $x\mapsto x^p$ with the binomially corrected lift of $y$, whose correction has
constant term $1$ at the marked branch.  Call this lift $\varphi$: it is an endomorphism of the $p$-adic completion $\hat A$ of the
coordinate ring $A$ of that affine, and its reduction modulo $p$ is the absolute Frobenius of the
special fibre of the affine.  Write $\hat\Omega^\bullet_{\hat A}$ for the $p$-adically completed
de~Rham complex of $\hat A$ over $\Z_p$.  The comparison of Berthelot and Ogus between the
de~Rham cohomology of a smooth formal $\Z_p$-scheme and the crystalline cohomology of its special
fibre, tensored with $\Q_p$, needs no properness, and it is functorial for morphisms of smooth
formal schemes \cite[Theorem~(2.4) and (2.4.5), pp.~169--170]{BO83}; for the proper curve it is
the comparison through which $\Phi$ acts on $H^1_\dR(C_{d,e}/\Q_p)$ \cite[Corollary~(2.5)]{BO83}.
Applying the functoriality to the open immersion of $\operatorname{Spf}\hat A$ into the $p$-adic completion of the smooth proper model of $C_{d,e}$ over $\Z_p$, which contains
$\operatorname{Spec}A$ as the open subscheme $y\ne0$ of its affine part, and to $\varphi$, we find that restriction
$H^1_\dR(C_{d,e}/\Q_p)\to H^1(\hat\Omega^\bullet_{\hat A})\otimes\Q_p$ carries $\Phi$ to $\varphi^*$.
The forms $\omega$, $\eta$ and $\varphi^*\omega$ lie in $\hat\Omega^1_{\hat A}[1/p]$, and
$H^1(\hat\Omega^\bullet_{\hat A})=\hat\Omega^1_{\hat A}/d\hat A$ since the affine is a curve;
as $\Phi\omega=c_p\eta$, there are an integer $C$ and $g\in\hat A$ with
$p^C(\varphi^*\omega-c_p\eta)=dg$.  Expansion at the marked point ($x\mapsto x$, and $y$ to the
binomial series of $(1-x^d)^{1/e}$ with constant term $1$, which has coefficients in $\Z_p$ as $e$
is a unit) is a ring homomorphism $A\to\Z_p[[x]]$ compatible with $d$, and it extends to $\hat A$
because $\Z_p[[x]]$ is $p$-adically complete; so $g$ has an expansion in $\Z_p[[x]]$, and
differentiating its $M$-th coefficient contributes the factor $M$.
So the coefficient of $x^{M-1}dx$ in the difference has valuation at least $v_p(M)-C$.  With
\[
  n_k=\frac{p^{2k}-1}d,\qquad n'_k=\frac{p^{2k+1}-(d-1)}d,
\]
the comparison at $M=p^{2k+1}$ gives
\begin{equation}\label{eq:38.14}
  p\,b_{n_k}-c_p\,b'_{n'_k}=O(p^{2k+1-C}).
\end{equation}
Write $q=(p-(d-1))/d$, so that $n'_k=pn_k+q$.  For $h=1/e$, the first numerator index divisible by $p$ in $(h)_m$ is
$p(1-h)-h\ge q$, so the factors divisible by $p$ in the numerator of $b'_{n'_k}$, divided by $p$, are exactly the factors of
$(1-1/e)_{n_k}$, and those of the denominator are exactly those of $n_k!$.  Morita's unit recursion
$\Gamma_p(x+1)=-x\Gamma_p(x)$ for $x\in\Z_p^\times$, $\Gamma_p(x+1)=-\Gamma_p(x)$ for $x\in p\Z_p$, with $\Gamma_p(1)=-1$, therefore
gives
\begin{equation}\label{eq:38.15}
  \frac{b'_{n'_k}}{b_{n_k}}=-\frac{\Gamma_p(1/e+n'_k)}{\Gamma_p(1/e)\,\Gamma_p(1+n'_k)} .
\end{equation}
For the valuations, the reverse digit step is $n_k=pn'_{k-1}+((d-1)p-1)/d$; in reverse the first index is
$ph-(1-h)<((d-1)p-1)/d$, so the numerator of $b_{n_k}$ has one more factor divisible by $p$ than its denominator at this step, and
the remaining extra divided factor $n'_{k-1}+1/e\equiv-1/d\pmod p$ is a unit.  With~\eqref{eq:38.15} and the base $k=0$,
induction gives $v_p(b_{n_k})=v_p(b'_{n'_k})=k$.  Divide~\eqref{eq:38.14} by $b'_{n'_k}$, which leaves an error of valuation at
least $k+1-C$, and let $k\to\infty$; the arguments in~\eqref{eq:38.15} tend to $-1/d$ and $1/d$, by continuity of
$\Gamma_p$, and we obtain
\[
  c_p=-p\,\frac{\Gamma_p(1/e)\,\Gamma_p(1/d)}{\Gamma_p(-1/d)} .
\]
By Morita's recursion and reflection formula, $\Gamma_p(-1/d)\Gamma_p(1/d)\in k_0^\times$, and $\Gamma_p(1/2)^2$ is algebraic for odd
$p$ (the reflection formula gives an algebraic sign factor also for $p=2$).  Hence, up to nonzero algebraic factors,
$c_p\sim\Gamma_p(1/3)^3$ for $p\equiv2\pmod3$ and $c_p\sim\Gamma_p(1/4)^2$ for $p\equiv3\pmod4$, and the transcendence of $c_p$
gives the corollary.  The Fermat cubic, rather than a hyperelliptic model, allows the computation also at $p=2$.
\end{proof}

\section{A direct argument for abelian varieties with complex multiplication}
\label{sec:39}

This section gives, under explicitly stated hypotheses, a direct route to the genericity of the
crystalline comparison for an abelian variety with complex multiplication, ramified places included.  The
unconditional statements of the paper for abelian varieties are those of Part~\ref{part:V}; in particular,
for an abelian variety with complex multiplication, the genericity of the comparison point on the quotient of
its Mumford--Tate torus by the Frobenius torus, with a measure, is contained in Theorem~\ref{thm:13.2}.
The argument here is shorter in one respect: it compares only the labelled endomorphisms of the special fibre,
by invariant monomials, and lifts their ratios to the full diagonal algebra, so that a single trace average
suffices in place of a selection of coefficients; and it derives, rather than assumes, the spanning of the
Frobenius invariants by cycles on the special fibres in this setting.  The theorems of this section are
conditional, and their hypotheses are part of their statements.

\subsection{Setting and hypotheses}
\label{sec:39.1}

Let $A$ be an abelian variety over $k_0$ of positive dimension with complex multiplication, with good reduction
after a finite extension at the place determined by $k_0\hookrightarrow\Cp$, and with geometric special fibre
$C_A$.  Replacing $A$ by an isogenous variety we fix a principal polarization.  We use covariant conventions:
$V=H_1(A(\C),\Q)$, with its integral lattice, and the Lie algebras of universal vector extensions, as in
\S\ref{sec:3}.  Let $E_A\subset\End^0(A)$ be a commutative semisimple subalgebra with
$\dim_\Q E_A=\dim_\Q V$, so that $V$ has rank one over $E_A$.  Over a splitting field $E_A$ acts diagonally on
lines indexed by its embeddings $i$, with idempotents $e_i$.  The Mumford--Tate group $T$ of $A$ is a rational
subtorus of $E_A^\times$ containing the homotheties; write $\chi_i$ for its characters on the lines.  Let
$\mathcal B_A=\End^0(C_A)$, which contains $E_A$ by specialization, and put
\[
  i\sim j\iff e_i\,\mathcal B_{A,k_0}\,e_j\ne0,\qquad
  \Delta=\{t\in E_{A,k_0}^\times:t_i=t_j\text{ whenever }i\sim j\}.
\]

\begin{lemma}\label{lem:39.1}
The $e_i$ are primitive orthogonal idempotents of the split semisimple algebra $\mathcal B_{A,k_0}$; $i\sim j$
holds exactly when $e_i$ and $e_j$ lie in the same simple factor, in which case $e_i\mathcal B_{A,k_0}e_j$ is
one-dimensional; $\Delta$ is the centre of $\mathcal B_{A,k_0}^\times$ in these coordinates; and the relation
$\sim$ and the torus $\Delta$ are defined over $\Q$.
\end{lemma}

\begin{proof}
A faithful module over a product of number fields of total degree $\dim V$ has multiplicity one on each
factor, and generic endomorphisms commute with $T$, so $T$ lies in the diagonal units.  Over a splitting
field each $e_i$ acts with rank one on the faithful prime-to-$p$ realization, by smooth proper base change, so
a nontrivial orthogonal decomposition of $e_i$ would split a line; hence the $e_i$ are a complete set of
primitive idempotents.  (For the crystalline realization one may argue directly: the kernel after scalar
extension is an ideal, which, if nonzero, contains a simple factor and kills some $e_i$, impossible by
comparison with the rank-one generic lines.)  In a split semisimple algebra two primitive idempotents have a
nonzero corner exactly when they lie in the same simple factor, and the corner is then one-dimensional; a
central unit is a scalar on each factor.  Galois permutes the idempotents and preserves the nonzero-corner
test, which gives the descent.
\end{proof}

Write $L_A=\sum_{i\sim j}\Z(\chi_i-\chi_j)\subset X^*(T_{k_0})$.  A \emph{reading} of a tuple of matrices is
one of its entries in fixed algebraic bases of the lines.  We use absolute logarithmic heights of
coefficients.  The hypotheses are the following.

\begin{enumerate}[label=\textup{(H\arabic*)}]
\item \emph{CM Hodge classes.}  Every rational Hodge class on every power of $A$ (and, for
  Theorem~\ref{thm:39.3}, of the enlarged product $\widetilde A$ below) is the class of a rational
  algebraic cycle.
\item \emph{Compatibility.}  Specialization of cycles at the good model is compatible with the cycle classes in
  the prime-to-$p$ \'etale and the rational crystalline realizations, with the smooth proper comparisons, with
  tensor operations, K\"unneth projectors and traces of correspondences, and gives the usual rational
  intersection numbers.
\item \emph{The complex orbit test.}  For every input tensor $u$ and its complex direction $h_\infty$ of
  \S\textup{\ref{sec:39.4}} in the distinguished marking, every integral row $f$ on the ambient tensor
  lattice with $f(h_\infty)=0$ satisfies $f(\rho_k(t)u)=0$ for all $t\in T$.
\item \emph{A subspace theorem for curve periods.}  For every $s>1$ and every $s$ linearly independent real
  linear forms $L_1,\dots,L_s$ on $\R^s$ whose coefficients are real or imaginary parts of elements of the field $\mathcal K$ of
  \S\textup{\ref{sec:2.5}}, the nonzero $c\in\Z^s$ of sup norm $B>1$ with
  $\prod_i|L_i(c)|<B^{-1}$ lie in finitely many proper rational subspaces; and the entries of the period matrix of
  $A$ and of its inverse lie in $\mathcal K$.
\end{enumerate}

The one-prime exclusion used in the proof of Theorem~\ref{thm:39.2} is not a hypothesis: it is
Theorem~\ref{thm:3.1}, applied through Lemma~\ref{lem:39.5} below.  We fix once, before any test and any auxiliary prime
$\ell$ is chosen, a number field $F$ as in the lemma; it contains $\sqrt{-1}$, as \S\ref{sec:3.1} requires.
(This $F$ is the field of \S\ref{sec:3.1}, and it is used only in that lemma and its proof; it is unrelated
to the torsion maps written $F$ in Lemma~\ref{lem:39.4} and in~\eqref{eq:39.10}.)

\begin{theorem}\label{thm:39.2}
Let $A$ be as above and assume \textup{(H1)}--\textup{(H4)}.  Let $z$ be the tuple of readings, in a compatible
algebraic de Rham frame, of the crystalline actions of a rational basis of $\mathcal B_A$.  Then $z$ is generic
over $k_0$ on its $T$-orbit through an algebraic tuple, and the character lattice of this orbit, based at that
tuple, is $L_A$; in particular $\trdeg_{k_0}k_0(z)=\operatorname{rank}L_A$.  Moreover, for every fixed list of
readings of $z$, or of fixed tensor expressions in them, every fixed degree and every fixed bound for the degrees
of algebraic coefficients, there are $C_0,A_0>0$ such that
\begin{equation}\label{eq:39.1}
  -\log|P(z)|_p\le C_0(1+h)^{A_0}
\end{equation}
for every polynomial $P$ in that list within those bounds, with coefficients of height at most $h$, whose
pull-back to the orbit is not zero; in particular $P(z)\ne0$.
\end{theorem}

For the full system we enlarge $A$.  Choose a finite Galois CM field $F_0$ containing the normal closures of the
fields of a CM description of $A$ (after decomposition up to isogeny, with the type repeated on isogenous
copies), and let $\widetilde A$ be the product of $A$ with one abelian variety of each CM type on $F_0$.  Let $H$
be the connected Zariski closure of a common residue Frobenius in the special model, weight included.

\begin{theorem}\label{thm:39.3}
Let $A$ be as above.  Assume \textup{(H1)}--\textup{(H4)} for $\widetilde A$ (with its own pairs and tensor orders),
that the auxiliary CM varieties have good reduction at the place, and the filtered comparison with weak
admissibility and compatibility with Frobenius for their special fibres.  Then, for the joint groups of
$\widetilde A$,
\begin{equation}\label{eq:39.2}
  \ker\bigl[X^*(T_{k_0})\to X^*(H)\bigr]=\sum_{i\sim j}\Z(\chi_i-\chi_j),
\end{equation}
so $T\cap\Delta=H$; for every tensor word in $V$ and its dual, with Tate twists, finite sums and the algebraic
projectors used, the specializations of algebraic cycle classes span its $H$-invariants simultaneously in the
specified realizations; and the comparison is generic on $H\backslash T$.  These conclusions project to $A$: the
field of all special readings of $A$ over $k_0$ has transcendence degree $\dim T_A-\dim H_A$, and for every fixed
list $z$ of readings of labelled cycle tensors of $\langle h^1(A)\rangle$ the estimate~\eqref{eq:39.1}
holds for all $P$ within fixed degree bounds whose pull-back to the orbit is nonzero.
\end{theorem}

The conclusion concerns labelled cycle tensors and their algebraic combinations in the generated system; it
asserts nothing for arbitrary scalar multiples, integral lattices of cycles or unrelated motives.

\subsection{Common frames by invariant monomials}
\label{sec:39.2}

\begin{lemma}\label{lem:39.4}
Assume \textup{(H1)}--\textup{(H2)}.  There is a tuple $a=(a_u)$ of matrices with entries in $k_0$, in split
coordinates on the lines, representing a rational basis $(a_u)$ of $\mathcal B_A$, such that the true readings in a
compatible algebraic de Rham frame are $x^{-1}ax$ with $x\in T(\Cp)$; every coefficient conjugate satisfies
\begin{equation}\label{eq:39.3}
  \gamma a=R_\gamma\,a\,R_\gamma^{-1},\qquad R_\gamma\in T(k_0);
\end{equation}
at all but finitely many completely split primes $\ell$ the reduced tuple in any actual marking is $C_\ell aC_\ell^{-1}$
with $C_\ell\in T(\overline{\mathbb F}_\ell)$; and for each complex marking $\sigma$ there is $J_\sigma$, algebraic, with
$F^{-1}\beta J_\sigma\in T$ after reduction for every actual intervening torsion map $F$ and every coefficient conjugate
$\beta$, the complex inverse period at $\sigma$ lying in $J_\sigma T(\C)$.
\end{lemma}

\begin{proof}
Fix a finite family of labelled rational Hodge tensors defining $T$, and the finitely many further representatives a
given test needs, and enlarge the field for these labels.  By (H1), on each fixed power, spread each finite list of
rational combinations of complex algebraic cycles in the constant variety to flat families over a smooth connected
parameter space over $k_0$; the classes are locally constant, and a $k_0$-point gives representatives over $k_0$ with
the same classes.  The polarization identifies duals up to Tate twist, and the K\"unneth projectors are polynomials in
multiplication by a fixed integer $>1$.  So every rational $T$-fixed tensor has compatible algebraic representatives.
Specialize them at the good model; by (H2) only the intersection numbers of the resulting rational cycles are needed
to compare scalar contractions.  The generic de Rham frame matching the labelled rational Betti tensors exists over
$k_0$: the comparison equations have a complex solution, are algebraic over $k_0$ with the inverse determinant
allowed, and finitely many suffice.

In this frame write the transported rational basis $a_u$ of $\mathcal B_A$ by its split entries $m_{u,ij}$, in fixed
algebraic bases of the lines; in the prime-to-$p$ realization the frame is the Betti one with comparison and
specialization.  For a monomial in these entries of total conjugation character zero, the corresponding tensor row is
$T$-invariant, hence a $k_0$-linear combination of rational invariant tensors, each of which evaluates on the special
endomorphisms by an intersection number; so its value is one algebraic number, independent of the realization (also
for the empty monomial and with repetitions).  In each corner $i\sim j$ some entry is nonzero in every realization
(the representation is faithful and the corner is one-dimensional), and so is some reverse entry; the products of
opposite entries are nonzero invariants, so the supports of all labelled entries agree in all realizations, and every
Laurent monomial of weight zero on this support has a common algebraic value (a negative exponent is removed by
multiplying numerator and denominator by opposite products).  On the support $S_A$, the entry in row $i$ and column $j$
has adjoint weight $\chi_i-\chi_j$; the map $\Z^{S_A}\to X^*(T)$ sending exponents to weights has image exactly $L_A$,
its kernel prescribes the image torus, and the common invariant Laurent values prescribe one translate.  Finitely
many kernel equations suffice; they have a solution over an extension, hence over $k_0$.  Take it, with the omitted
coordinates zero, as $a$; it is a representation of $\mathcal B_A$ agreeing with $E_A$, since the identities hold on the
orbit.  In the de Rham frame the true tuple is $x^{-1}ax$ with $x\in T(\Cp)$; the exponent on $x$ of an entry is the
negative of its adjoint weight, both directions occur, and the coordinate algebra of the orbit contains the inverse of
every supported coordinate by the opposite product, so it is $k_0[L_A]$ after the choice of base point (also if $L_A$
is not primitive in $X^*(T)$).

For~\eqref{eq:39.3}, first conjugate the coefficients in the rational Betti frame with the rational labels fixed:
the rational invariant rows have rational values, so the conjugates have the same labelled invariant polynomials,
including the opposite products after scalar extension; then extend to $k_0$ and pass to split coordinates, where the
opposite products recover the support and the kernel equations the orbit.  (Conjugating split entries while holding
the split idempotents fixed would forget the permutation of the lines.)  At large completely split $\ell$ the entries of
the true tuple are integral away from fixed denominators, the chosen opposite products are units, the absent entries
vanish already in the prime-to-$p$ model, and the finitely many kernel equations reduce; the monomial argument over
$\overline{\mathbb F}_\ell$ gives $C_\ell$, without an integral conjugator in characteristic zero.  For $J_\sigma$: the
finite labelled tensor equations have a solution by \'etale comparison with the conjugate variety, their targets in
Betti coordinates are rational, every $\beta J_\sigma$ satisfies them, and the actual torsion map $F$ carries the same
labels after localization; so $F^{-1}\beta J_\sigma$ stabilizes the labels, and the stabilizer is $T$ outside finitely
many auxiliary primes.  The complex inverse period lies in $J_\sigma T(\C)$, the extra scalar being a homothety.
\end{proof}

\subsection{Polarized arrows, a weighted input space and a projection by averaging}
\label{sec:39.3}

\emph{Arrows.}  The polarization induces an involution on the blocks of $\mathcal B_{A,k_0}$.  Take a residue
Frobenius power $\pi_A$ large enough to centralize the geometric endomorphisms and to kill all roots of unity among
eigenvalue ratios and the signs of self-dual eigenvalues (squaring again if necessary); by Tate's isogeny theorem its
centralizer is $\mathcal B_{A,k_0}$, and the blocks are its eigenspaces.  A self-paired eigenvalue then equals the
positive square root of the residue cardinality, so at most one self-paired block occurs.  The polarization pairs
distinct reciprocal blocks perfectly and is alternating nondegenerate on a self-paired block, so the group of
isometries in the split algebra is a product of general linear groups, acting on each pair of blocks by the standard
module and its dual, and at most one symplectic group; on $V$ these constituents are inequivalent irreducibles (even
in dimension one the characters $t$ and $t^{-1}$ differ).  The skew lattice in $p\End(C_A)$ spans the skew space and is
Zariski dense there; for $Y$ in it, $1\pm Y$ act invertibly on the $p$-divisible group, hence are isogenies of degree
prime to $p$, and the Cayley transforms $(1-Y)(1+Y)^{-1}$, cleared by the degree, are prime-to-$p$ arrows $a_j$ of
multiplier $n_j^2$ with $p\nmid n_j$, whose conjugation operators are those of a Zariski-dense subset of the isometry
group (in characteristic zero, also for $p=2$).  The span of these conjugation operators is the image of the group
algebra; by semisimplicity it contains the projection onto the trivial isotypic component, and the fixed part of
$\End(V)$ consists exactly of the block scalars.  So there are fixed coefficients $\theta_j$, over a fixed number
field, for a finite list of arrows including the identity, with
\begin{equation}\label{eq:39.4}
  \sum_j\theta_j=1,\qquad \sum_j\theta_j\,a_j^{-1}Ma_j=\sum_O\frac{\operatorname{tr}(M_{OO})}{|O|}\,I_O=:\mathcal A(M),
\end{equation}
where $O$ runs over the classes of $\sim$ and $I_O=\sum_{i\in O}e_i$; the identity holds after reduction away from
finitely many primes.  For $M\in T$, $\mathcal A(M)$ is a diagonal matrix constant on the blocks, possibly singular; it
need not lie in the special Frobenius torus.

\emph{Lifts.}  With $q_j=\deg a_j$, lift the kernel of $q_ja_j^{-1}$ by prime-to-$p$ torsion, take the quotient and factor
$[q_j]$; this gives $\phi_j:A_j\to A$ reducing to $a_j$ in the fixed marking.  Its pull-back polarization vanishes on
$A_j[n_j^2]$, by the special multiplier and finite \'etaleness, and factoring through $[n_j^2]$ gives a principal
polarization reducing to the given one.  A common full level at least three and prime to $p$ lifts from this marking,
and the two sections meet on the smooth fine chart; these are the pairs of Lemma~\ref{lem:39.5}, ordered $(A,A_j)$.  For the derivatives $D_j$ on universal
vector extensions, the true local marked transports satisfy, by crystalline functoriality,
\begin{equation}\label{eq:39.5}
  D_jK_{j,*}=x^{-1}a_jx .
\end{equation}

\emph{The test polynomial.}  On $T$, a reading is a combination with algebraic coefficients of the ratios $X_i/X_j$,
$i\sim j$; these expressions define Laurent polynomials on $E_{A,k_0}^\times$, invariant under $\Delta$ and not only
under $T\cap\Delta$.  For a test $P_0$, substitute them and multiply by $(\det X)^e$ for a fixed large $e$; all
monomials then have degree $e\dim V$ and degree $e|O|$ on each block $O$, and these conditions define a rational
subspace of the homogeneous polynomials, the partition being rational.  Clear denominators by an integer of logarithmic
size $O(1+h)$ (the coefficients are boundedly many, of bounded degree, so their compositum with the fixed field has
bounded degree), and take the product over the embeddings of the coefficient field in rational coordinates, the
distinguished one included; it is integral, of logarithmic house $O(1+h)$, still of the required block degrees (with
$e$ scaled by the bounded number of factors; we keep the name $e$ and put $d_P=e\dim V$; only finitely many $d_P$ occur),
and it restricts nontrivially to $T$, since $T$ is geometrically integral.  In this rational subspace choose integral
polynomials $Q_i$ whose restrictions to $T$ form a basis of the image; with a fixed integer $D_0>0$ write
$D_0P_{\rm N}|_T=\sum_ic_iQ_i|_T$ with $c_i\in\Z$, $g=\gcd_i|c_i|$, and $P=\sum_i(c_i/g)Q_i$.  The sizes of the $c_i$ and of $g$
are $O(1+h)$, and $|g|_p^{-1}\le g$; so at the true $x$
\begin{equation}\label{eq:39.6}
  |P(x)|_p\le2^{O(1+h)}|P_0(z)|_p ,
\end{equation}
the other factors being bounded at the fixed $x$.  Choose algebraic points of $T$ with an invertible evaluation matrix for
the $Q_i$, and exclude the finitely many primes dividing its determinant and the denominators; then for every other
$\ell$ some $c_i/g$ is a unit and the restriction $\bar P$ to the torus is nonzero.

\emph{The representation.}  Let $I\subset\Sym^{d_P}E_A$ be spanned, over the splitting field, by the symmetrizations of the
words in the idempotents with the given block degrees, descended to $\Q$, embedded by matrix columns in the ordered tensor
power of a direct sum of copies of $V$; write $\rho$ for left multiplication.  The rational row $\lambda(X^{\otimes d_P})=
(\operatorname{tr}X)^{d_P}$ gives an isomorphism of $I$ onto the polynomial subspace above by $v\mapsto[X\mapsto\lambda\rho(X)v]$:
the average of a word with $\alpha_i$ letters $e_i$ maps to $\prod_iX_i^{\alpha_i}$, since $\operatorname{tr}(Xe_i)=X_i$.  For
every block-constant diagonal $B$,
\[
  \rho(B)|_I=s(B)\cdot1,\qquad s(B)=\prod_OB_O^{e|O|},
\]
a polynomial identity, valid also for singular $B$.  Let $v_P\in I$ be the rational preimage of $P$, $M_P>0$ the largest
absolute value of an integral coefficient of $P$, and $v=v_P/M_P$; then $\|v\|_\infty\asymp1$, and the numerators,
denominators and positive local logarithms cost $O(1+h)$.  At an auxiliary prime we reduce only a fixed multiple of
$v_P^{\otimes r}$; a prime dividing $M_P$ is allowed.

\subsection{The one-prime index}
\label{sec:39.4}

Use $n=\dim V$ column copies for each arrow $j$, with the input duplicated diagonally over $j$, on the actual lattice of
$A$.  Choose $r\ge2$ at least the number of distinct coefficient conjugates of the fixed labelled special model (not of the
test), put $k=rd_P$ (the tensor order), $u=\iota(v^{\otimes r})$ in $J=I^{\otimes r}$ with the diagonal duplication $\iota$,
and let $d$ be the total rank of the direct sum of the lattices used, so that the ambient lattice has rank $b=d^k$.  Let
$h_\infty$ be the complex direction of Theorem~\ref{thm:3.1}(i), a fixed invertible complex transformation of $u$ (the
inverse period map times $\tau$ in each slot), so $\|h_\infty\|\asymp1$.  Put $h_0\asymp1+h$.

\emph{Separation.}  By (H4), for each fixed list of period monomials: if $f(h_\infty)\ne0$ for an integral row $f$, then
\begin{equation}\label{eq:39.7}
  -\log_2|f(h_\infty)|\le c\,\bigl(h_0+\log_2(2+\|f\|_\infty)\bigr),
\end{equation}
uniformly in $u$ and $f$.  Indeed, clear the denominator of $u$ (size $2^{O(h_0)}$); then $f(h_\infty)$ is an integral combination
of a fixed list of monomials in the periods, with coefficients bounded by $2^{O(h_0)}(1+\|f\|_\infty)$; take the two fixed lists
of real and imaginary parts in advance, one combination being nonzero with modulus at most the original one; in each list
choose a rational basis of its span, clear fixed denominators, and obtain a real linear form $L_1$ with rationally independent
coefficients, a nonzero value giving a nonzero integer vector.  Complete $L_1$ by all coordinate forms but one with nonzero
coefficient in $L_1$.  If $|L_1(c)|<B^{-s-1}$, the product is below $B^{-2}$, so by (H4) $c$ lies in finitely many proper rational
subspaces; in an integral basis of each, the restricted form has zero rational kernel, and the new coordinates have norm $O(B)$;
repeat in smaller dimension.  Dimension one follows from $|ac|\ge|a|$ for $c\ne0$.  Taking the maximum over the finitely many
branches gives a fixed power lower bound in $2+B$, and restoring denominators gives~\eqref{eq:39.7}.  All exceptional spaces
depend only on the fixed periods and rational coordinates.

\emph{Stopping.}  For $Y_0\ge2$ let $W(Y_0)\subset J$ be defined by the coefficient equations of $f(\rho_k(t)Y)\equiv0$ for every
integral row $f$ of size at most $Y_0$ satisfying this identity at $u$; it is rational, $T$-stable and contains $u\ne0$, and in a
fixed rational basis of the restrictions of the monomials of degree $k$ its equations have integral size $O(Y_0)$, at most $b$ of them
being independent; so its saturated basis has size $Y_0^{O(1)}$.  All further variable subspaces below arise by a bounded number of
fixed operations on these equations (unduplication, the slot kernels, coefficient images, projection by a pivot, conjugate sums,
undoing the isogenies), with coefficients in a fixed number field expanded by a fixed trace-dual basis; their saturated bases, the
conjugates of pivots and the cleared nonzero minors are $O(Y_0^{c'})$, and the same bound controls the $p$-adic inverse pivots.  The
moving height $h$ does not enter these bounds.  With $\alpha_0=1/(100bk)$, $0<\eta\le\alpha_0/20$, $0<\delta\le1/(100b)$ as in
\S\ref{sec:3.2}, fix $L_0$ larger than the exponents above and their ratios to $\delta$, and put $Y_{i+1}=Y_i^{L_0}$, starting
at $Y_0=\max(Y_{\min},h_0^{2/\eta})$.  Among the first $b$ inclusions $W(Y_{i+1})\subset W(Y_i)$ there is an equality, the dimensions
being positive and at most $b$; at such a $j<b$ take
\[
  W=W(Y_j)=W(Y_{j+1}),\qquad Y_{j+1}/2<\ell\le Y_{j+1},\qquad w=\dim W,\quad m=\ell^w,\quad N=m^k ,
\]
with $\ell$ completely split in the fixed splitting field.
For large cutoff every required nonzero minor has cleared norm below $\ell$, so the saturated spaces reduce with the stated ranks,
inclusions, kernels and spans, $\bar W$ is $T$-stable, and every rational receiving basis below has entries at most $\ell^\delta$.  Then
$h_0=O(\ell^\eta)$ and $\log Y_j=O(\log m)$.

\emph{Condition (i) of Theorem~\textup{\ref{thm:3.1}}.}  For any complement $C^{\rm in}_\ell$ of $\bar W$, let $S$ be its full
preimage at level $N$, of index $m$.  In a common character block on $S$, two distinct frequencies in $[0,N)^b$ differ by $(N/\ell)f$
with $0<\|f\|_\infty<\ell$ and $f\bmod\ell$ killing the complement.  If $f(h_\infty)=0$, then by (H3) and the larger cutoff $f(W)=0$,
which forces $f\equiv0\pmod\ell$, impossible in the box.  So~\eqref{eq:39.7} separates the complex nodes by at least
$2^{-O(h_0+\log m)}$.  Restriction of characters is onto with kernel of order $m$; the Fourier transform on $S$ leaves square blocks of
$m$ powers of nodes divided by factorials, the nodes of size $O(N)$; a Lagrange coefficient has denominator a product of $m-1$ differences
and numerator at most $(1+O(N))^{m-1}$; the factorials cost $O(m\log m)$ bits and the finite Fourier transform $O(\log m)$.  This gives the
log norm and inverse log norm $O(m(h_0+\log m))$ required in Theorem~\ref{thm:3.1}(i), for \emph{every} complement.

\emph{Distance and condition (ii).}  The intersection of the $r$ kernels obtained by applying $\lambda$ in one slot at a time is
$(\ker\lambda|_I)^{\otimes r}$; put $Z=W\cap(\ker\lambda|_I)^{\otimes r}$, rational (in unduplicated coordinates).  With $y=\rho(x)v$,
$y^{\otimes r}\in W_{\Cp}$, each single-slot contraction gives $P(x)/M_P$ times a tensor of norm $2^{O(h_0)}$, and correcting the pivot
coordinates of the row system on $W$ (inverse of norm $Y_j^{O(1)}$) gives, with~\eqref{eq:39.6},
\begin{equation}\label{eq:39.8}
  \operatorname{dist}_p\bigl(y^{\otimes r},Z\bigr)\le2^{O(h_0+\log Y_j)}|P_0(z)|_p .
\end{equation}
A nonzero rational coordinate of $u$ has $p$-adic norm at least $2^{-O(h_0)}$ and $y^{\otimes r}$ is the image of $v^{\otimes r}$ under the
fixed invertible map $\rho(x)^{\otimes r}$, so if $Z=0$, \eqref{eq:39.8} already bounds the small
value.  Otherwise let $\mathcal B_D(Y)=(Da_jY)_j$ on matrix columns and
\[
  U=\sum_{D\in T(k_0)}\mathcal B_D^{\otimes k}Z ;
\]
the maps $\mathcal B_D^{\otimes k}$ are a finite sum of fixed linear maps times characters of one $D$, so $U$ is the sum of the coefficient
images, it is nonzero because the identity arrow gives a left inverse, and the same holds after reduction.  Undo $D_j$ on the output rows
to get $U_{\rm ref}$; by~\eqref{eq:39.5} with $D=x^{-1}$, the composite on a single true input is
$D_j^{-1}x^{-1}a_j(xY)=K_{j,*}Y$, and~\eqref{eq:39.8} gives the distance of the transported $u$ to $U_{\rm ref}$ with fixed extra factors.  Let
$\mathbf K$ be the full variable block transport and $\Pi$ a pivot projector onto $U_{\rm ref}$, and put
$Q(\mathbf K,y_e)=y_e\operatorname{adj}(\mathbf K)^{\otimes k}\Pi\mathbf K^{\otimes k}u$.  Then
\[
  Q\bigl(K_*,(\det K_*)^{-k}\bigr)-u=(K_*^{-1})^{\otimes k}(\Pi-1)K_*^{\otimes k}u,\qquad
  \mathbf K^{\otimes k}Q(\mathbf K,y_e)=y_e(\det\mathbf K)^k\,\Pi\,\mathbf K^{\otimes k}u .
\]
The first identity gives an error $2^{O(h_0+\log Y_j)}|P_0(z)|_p$, since $\Pi-1$ kills $U_{\rm ref}$; this is the polynomial replacement of
Theorem~\ref{thm:3.1}(ii) once the precision below is imposed.  The second, a polynomial identity, gives the receiving inclusion at
every integral tuple, including $y_e=0$; no variable scalar is inverted.  The coefficients lie in one fixed number field; their denominators,
heights and local logarithms are $O(h_0+\log m)$, and their archimedean magnitudes are $Y_j^{O(1)}=m^{O(1)}$, because the unscaled
coefficients of $P$ no longer occur and the projector has the small minor bounds; the degree is fixed.

\emph{Condition (iii).}  Postcompose with the Betti maps of $\phi_j^\sigma$; comparison functoriality cancels the conjugated $D_j^{-1}$
block by block, and the remaining inverse period is $J_\sigma t$, $t\in T(\C)$, absorbed into $D$.  The rational receiving space at the
marking $\sigma$ is the sum over coefficient embeddings $\beta,\gamma$ of
\begin{equation}\label{eq:39.9}
  (\beta J_\sigma)^{\otimes k}\sum_{D\in T(k_0)}\bigl[Y\mapsto(D\,\gamma(a_j)Y)_j\bigr]^{\otimes k}Z ,
\end{equation}
rational because conjugating the coefficients permutes the summands and preserves the torus; it is nonzero, and its saturated basis is
small.  At the receiving place, in common coordinates, the actual one-slot map is $G_j=FC_\ell a_jC_\ell^{-1}$, with $C_\ell$ simultaneous for
the original arrows and $F$ common to all columns and arrows.  For a constituent of~\eqref{eq:39.9}, before tensoring,
\begin{equation}\label{eq:39.10}
  G_j^{-1}(\beta J_\sigma)D\,\gamma(a_j)Y=C_\ell\,a_j^{-1}Ma_j\,R_\gamma^{-1}Y,\qquad
  M=C_\ell^{-1}F^{-1}(\beta J_\sigma)DR_\gamma\in T,
\end{equation}
by~\eqref{eq:39.3}; $M$ is common to all arrows and letters.  Let $A_1((Y_j)_j)=\sum_j\theta_jY_j$ and $\mathscr A=A_1^{\otimes k}$.  By
\eqref{eq:39.4} and the block degrees, on $\bar Z\subset\bar I^{\otimes r}$ the tensor map of~\eqref{eq:39.10} composed with
$\mathscr A$ is
\[
  s(\mathcal A(M))^r\,\rho_k(C_\ell R_\gamma^{-1}),
\]
an operator identity on the whole space (zero block traces give zero); so the image of the $\gamma$-constituent lies in
$\rho_k(C_\ell R_\gamma^{-1})\bar Z\subset\bar W$.  Since $\mathscr A\iota=1$, choose a retraction $q$ over $\mathbb F_\ell$ of the
unduplicated ambient space onto $\bar W$; then $C^{\rm in}_\ell=\ker(q\mathscr A)$ is a complement to $\iota\bar W$ in the input, chosen
before any marking, node or conjugate is used; it is the complement used in condition (i).  For a given actual marking assign a slot to each
distinct labelled conjugate (padding to $r$) and put $\Lambda=\bigotimes_{i=1}^r\lambda\rho(R_{\gamma_i}C_\ell^{-1})$.  On the
$\gamma$-constituent the assigned row is exactly $\lambda$ in that slot, which kills $\bar Z$; so $\Lambda$ annihilates the projected
receiving sum for all $\beta$ and $D$.  Let $D_*$ clear the fixed lattice denominators of $\iota(v_P^{\otimes r})$; this multiple lies in the
saturated lattice of $W$, and its geometric $T$-orbit lies in $\bar W$; on it $\Lambda$ evaluates to $\bar D_*\prod_{i=1}^r\bar P(R_{\gamma_i}
C_\ell^{-1}t)$, a nonzero function on the geometric torus, each translate being nonzero and the coordinate ring a domain.  So the image of the
pulled-back receiving space under $q\mathscr A$ is proper; adding the complement does not change it; and since the level subgroup contains the
kernel of reduction modulo $\ell$, the index in Theorem~\ref{thm:3.1}(iii) is at least $\ell$, for every relabelling and every node of the
grid.

\begin{lemma}\label{lem:39.5}
Assume \textup{(H1)}--\textup{(H4)}.  Let $F\subset k_0$ be a number field containing $\sqrt{-1}$, over which $A$ has
good reduction at the place $v_0$ induced by $k_0\hookrightarrow\Cp$, over which the lifts $\phi_j\colon A_j\to A$ of
\S\ref{sec:39.3}, their principal polarizations and a common full level structure of level at least three
and prime to $p$ are defined, and which contains the field of definition of the de Rham frame of
Lemma~\ref{lem:39.4} (one frame for all tests: a frame matching the tensors defining $T$ matches every rational $T$-invariant
tensor) and the fixed number field of \S\ref{sec:39.4} containing the coefficients of
the replacement $Q$.  Let $\sigma_0$ be the complex embedding of $F$ induced by $k_0\hookrightarrow\C$ (the
distinguished marking).  The ordered pairs $(A,A_j)$, with $A$ the original and $A_j$ the central member, each
repeated $\dim V$ times, satisfy \textup{(D1)} and \textup{(D2)} of \S\ref{sec:3.1}, with the frame of
Lemma~\ref{lem:39.4} for $A$, and their true transports satisfy \eqref{eq:39.5}.  There is a cutoff, depending only on the fixed data and the implied constants and not on the test, such that for
every test and every larger cutoff, if $-\log_2|P_0(z)|_p\ge m^3$, then $Z\ne0$, and the data constructed in
\S\ref{sec:39.4} satisfy conditions \textup{(i)}--\textup{(iii)} of Theorem~\ref{thm:3.1}, with the
exponents of \S\ref{sec:3.2}.
\end{lemma}

\begin{proof}
Write $\lambda_A$ for the principal polarization of $A$.  Each $A_j$ is defined over $F$ and has good reduction at $v_0$, being $F$-isogenous to $A$.  The polarization $\phi_j^*\lambda_A/n_j^2$ of $A_j$ reduces
to $a_j^*\lambda_A/n_j^2=\lambda_A$, since $a_j$ has multiplier $n_j^2$, and the level structure lifted from $C_A$
matches under reduction; so (D1) holds by the remark after (D1), and the markings of (D1) are the given
identifications with $C_A$, an isomorphism of polarized abelian varieties respecting a level structure of level at
least three being unique; in particular $\phi_j$ has special action $a_j$ in the markings.  For (D2) take the frame of
Lemma~\ref{lem:39.4} for $A$ and any algebraic frames over $F$ for the $A_j$ (the identity below does not
depend on the latter).  Lemma~\ref{lem:4.1}(5), with $s_1$ the original $A$, $s_0$ the central $A_j$ and
$\phi=\phi_j$ (its hypotheses are (H1)--(H7) of \S\ref{sec:4.1}, not those of this section: $K=F_{v_0}$ and the
family and sections of (D1), with \'etale coordinates and a step chosen as in Remark~\ref{rem:4.2}; and
$\phi_j$ extends to a homomorphism of abelian schemes over $\cO_{F,(v_0)}$ by the N\'eron mapping property), gives $c_A\circ D_j=a_j\circ c_{A_j}$ and $D_jK_{j,*}=c_A^{-1}a_jc_A$.  The right side is the true
reading of $a_j$ in the frame of Lemma~\ref{lem:39.4}, which that lemma writes as $x^{-1}a_jx$; this
is~\eqref{eq:39.5}.

Condition (i): $u$ is rational in the frame of Lemma~\ref{lem:39.4}, with $|u|=O(1)$, and its numerators,
common denominator and individual sizes at the receiving places are $O(h_0+\log m)$ (\S\ref{sec:39.3}, the
representation); $S$ has index $m$; the basis property with the stated norms is the paragraph on condition (i) in
\S\ref{sec:39.4}.  If $Z=0$, the hypothesis contradicts~\eqref{eq:39.8} for large cutoff, since a nonzero
rational coordinate of $u$ has $p$-adic norm at least $2^{-O(h_0)}$ and $y^{\otimes r}$ is the
image of $v^{\otimes r}$ under the fixed invertible map $\rho(x)^{\otimes r}$; so $Z\ne0$.  Condition (ii) is the replacement
$Q$ with $y_*=(\det K_*)^{-k}$: its degree is fixed, its coefficients lie in $F$, their sizes are $O(h_0+\log m)$ and
their archimedean magnitudes $m^{O(1)}$ (the paragraph on condition (ii)), and its error is at most
$2^{-m^3+O(h_0+\log m)}\le2^{-m^2}$ for large cutoff.  Condition (iii) is the paragraph on condition (iii): the
receiving inclusion holds at every integral tuple, in particular at every tuple with strictly diagonally dominant
blocks, the space~\eqref{eq:39.9} is nonzero with a saturated basis of entries at most $\ell^\delta$, and the
index is at least $\ell$ at every receiving place and outgoing embedding.  Finally $h_0=O(\ell^\eta)$, $1\le w\le b$,
$k\ge2$ and $\ell\ne p$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:39.2}}]
If $-\log_2|P_0(z)|_p\ge m^3$, Lemma~\ref{lem:39.5} gives conditions (i)--(iii) of Theorem~\ref{thm:3.1} with the same
budgets.  The
exclusion is asymptotic: an exact zero gives an unbounded sequence by increasing $Y_0$ with the test fixed, and a failure of a polynomial bound
(with the common power dominating $m^3$ over the finitely many degrees; $m^3$ is at most a fixed power of $2+h$) gives violations with heights
tending to infinity, after exact zeros are excluded, by finiteness at bounded height and degree; passing to a subsequence with fixed tensor
order and geometry, $\ell\to\infty$, which Theorem~\ref{thm:3.1} excludes, by Lemma~\ref{lem:39.5}.  This proves~\eqref{eq:39.1}.  Every nonzero corner reading on the orbit is a
fixed nonzero algebraic multiple of a line ratio, and all linked orientations occur, so the algebra of the supported entries is the group
algebra of $L_A$; distinct characters are linearly independent; a nonzero relation over $k_0$ at $z$ would violate~\eqref{eq:39.1}.  This
gives genericity and $\trdeg k_0(z)=\operatorname{rank}L_A$.  If $L_A=0$ the tuple is algebraic and the bound for nonzero values follows from
the product formula.
\end{proof}

\subsection{Full CM systems and the integral character kernel}
\label{sec:39.5}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:39.3}}]
\emph{Types.}  Work on a product of rank-one CM descriptions, transported by the fixed isogeny.  Let $G=\Gal(F_0/\Q)$ with complex conjugation
$c$, and for a line $i$ given by an embedding $\iota_i$ put $h_i(s)=\langle\chi_i,s^{-1}\mu\rangle=\mathbf 1_\Phi(s\iota_i)$, with $\mu$ the Hodge
cocharacter (signed so that the value is one on the homology lines dual to the holomorphic forms); then $h_i(cs)=1-h_i(s)$, and on $\widetilde A$
every zero-one function with this property occurs.  The pairings with the conjugates of $\mu$ inject $X^*(T)$ into integer functions (the
conjugates generate a dense subgroup), and the line characters generate $X^*(T)$ integrally, the diagonal representation being a closed
immersion.  Choose a reference type $h_*$, orient the pairs $(a,ca)$ so that $h_*(a)=0$, and put $\epsilon_a=\mathbf 1_a-\mathbf 1_{ca}$; every type
is $h_*$ plus a subset sum of the $\epsilon_a$, and in $nh_*+\sum_an_a\epsilon_a$ the sum of the values on a pair is $n$ while the values at the
selected positions give the $n_a$; so $h_*$ and the single flips $h_*+\epsilon_a$ form an integral basis.

\emph{Slopes.}  Fix one good field with residue field $\mathbb F_Q$, $Q=p^f$, large enough for all actions, projections, fixed isogenies and a
basis of the geometric endomorphisms.  On a rank-one factor with CM field $F$, the centralizer of $F\otimes\Q_\ell$ on the prime-to-$p$ module is
that algebra, so the commuting $Q$-Frobenius endomorphism is an element $\pi\in F$.  For $w\mid p$ in $F$, the summand $M_w$ of the filtered
Frobenius module cut out by $F\otimes\Q_p$ has dimension $d_w=[F_w:\Q_p]$ over the maximal unramified subfield $K_0$ of the good field (counting
ramification as well as residue degree), Hodge number $|\Phi_w|$, and, by weak admissibility of $M_w$ and of its complement (whose sum is an
equality),
\[
  |\Phi_w|=t_N(M_w)=\tfrac1f\,v_p\bigl(\det\nolimits_{K_0}(\varphi^f|M_w)\bigr)=d_w\,\frac{w(\pi)}{w(Q)} ,
\]
$\varphi^f$ being $K_0$-linear and realizing pull-back by the $Q$-Frobenius.  For a prime $\mathfrak p$ of $F_0$ with decomposition group $D_{\mathfrak p}$
and $\alpha_i=\iota_i(\pi)$, this gives $v_{\mathfrak p}(s\alpha_i)/v_{\mathfrak p}(Q)=|D_{\mathfrak p}|^{-1}\sum_{g\in D_{\mathfrak p}}h_i(gs)$: the
embeddings inducing $(s\iota_i)^{-1}\mathfrak p$ form the orbit of $s\iota_i$ under $D_{\mathfrak p}$, with common multiplicity when $F\ne F_0$; all
embeddings over $w$ enter, inertia included.  A monomial in the $\alpha_i$ is a root of unity exactly when its character kills the identity
component of the closure of the cyclic group: torsion forces equal lengths by the complex absolute values; at equal lengths all archimedean
absolute values of the quotient are one and the other finite places give units; so the quotient is a root of unity exactly when the averaged
functions agree, by Kronecker's theorem.  After passing to a common power, the finite-field isogeny theorem identifies the centralizer, so two
lines are linked exactly when their averaged functions agree.  The specialized generic tensors are fixed by a Frobenius power, so $H\subset T$.

\emph{The kernel.}  Every element of the kernel has $n=0$, by the lengths.  If $c\in D_{\mathfrak p}$, every orbit meets both members of each pair it
meets, all types have average $1/2$, and each $\epsilon_a$ is a difference of two linked types; the kernel has rank $|G|/2$.  Otherwise $c$ acts freely
on the $D_{\mathfrak p}$-orbits ($cs\in D_{\mathfrak p}s$ would give $c\in D_{\mathfrak p}$, $c$ being central); select one orbit of each pair and take
$h_*$ zero on the selected union; the remaining equations are $\sum_{a\in O}n_a=0$ for each selected orbit $O$, and with a fixed $a_O\in O$ the
contribution of $O$ is $\sum_{a\ne a_O}n_a(\epsilon_a-\epsilon_{a_O})$, a sum of differences of single-flip types with the same averages.  All linked
differences lie in the kernel, by the slope computation.  This proves~\eqref{eq:39.2} integrally; the quotient embeds in the torsion-free group
$X^*(H)$, so the kernel is saturated, and character duality gives $T\cap\Delta=H$, any finite part included.

\emph{Spanning cycles.}  Let $\mathcal W$ be a tensor word, with Tate factors realized by the polarization and its dual, and let $w_0$ be a coordinate
tensor of $T$-weight $\eta_0$ trivial on $H$.  By~\eqref{eq:39.2}, $\eta_0=\sum_{\nu=1}^{m_0}(\chi_{i_\nu}-\chi_{j_\nu})$ with $i_\nu\sim j_\nu$
(reverse a corner for each negative sign, repeat for multiplicities).  In the algebraic model of Lemma~\ref{lem:39.4} the matrix unit from $j$
to $i$ is $b_{ij}=e_ia_ue_j/(a_u)_{ij}$ for one supported entry; its denominator belongs to the algebraic base tuple, so $b_{ij}$ is a $k_0$-linear
combination of rational special endomorphisms.  Put $\mathcal C=\End(V)^{\otimes m_0}$, $b=\bigotimes_\nu b_{i_\nu j_\nu}$, and let $f_b\in\mathcal C^\vee$ be
the dual coordinate functional; $b$ has weight $\eta_0$ and $f_b$ weight $-\eta_0$, so $q_0=w_0\otimes f_b\in\Hom_T(\mathcal C,\mathcal W)_{k_0}$.  Its
rational invariant constituents have algebraic representatives by (H1); specialize them and evaluate on $b$.  In any realization, writing the tuple in
the generic comparison frame as $g^{-1}ag$ with $g\in T$, the same labels realize $b$ as $\rho_{\mathcal C}(g^{-1})b$, and by (H2)
\[
  q_0\bigl(\rho_{\mathcal C}(g^{-1})b\bigr)=\rho_{\mathcal W}(g^{-1})\,q_0(b)=\rho_{\mathcal W}(g^{-1})\,w_0 ;
\]
for $g=x$ this is the de Rham reading, and different $g$ differ by $H$, which fixes $w_0$ (for $m_0=0$ use the unit object and $f_b(1)=1$).  The
constructed vectors are $k_0$-combinations of rational cycle tensors; expanding them into rational constituents, each fixed by a Frobenius power after
the twists (a geometric cycle descends to a finite field), and using that the invariant pairing is perfect (only opposite weights pair), the rational
intersection matrix of these lists has rank $\dim\mathcal W^H$; a nonzero maximal minor selects common rational cycle bases, and the coordinates of any
further labelled rational cycle follow by pairing with the dual list and inverting the same minor.  So the specialized cycles span $\mathcal W^H$ in
every realization, with common rational cycle spaces and a split model over $k_0$ (not a rational matrix model, which may not exist), and every
labelled cycle tensor reading is a fixed polynomial in the endomorphism tuple, with algebraic constants.

\emph{Conclusion.}  Every character of $H\backslash T$ is, by~\eqref{eq:39.2}, a sum of linked differences, and opposite supported entries realize
both signs; so the regular functions of $H\backslash T$ pull back to polynomials in the tuple.  Theorem~\ref{thm:39.2} for $\widetilde A$ gives
injectivity and~\eqref{eq:39.1}, and substitution of a fixed polynomial list preserves bounded degree, bounded coefficient degree and heights
$O(1+h)$.  The projection from the joint generic group has image the group of $A$ (by the defining cocharacters), and the image of the joint connected
Frobenius group is that of $A$ (density of a Frobenius power); the induced map of quotients is surjective, so a nonzero equation on the quotient for $A$
stays nonzero on pull-back, and a fixed rational projector onto the factors of $A$, transported across the fixed isogeny, projects the spanning cycles.
Every character of the quotient for $A$ is an integral word in its line characters trivial on its own $H$, whose coordinate tensor is obtained from the
projected span; this gives the full dimension for $A$.  A zero-dimensional quotient has constant readings and the usual height bound.
\end{proof}

\begin{corollary}\label{cor:39.6}
Let $N\ge3$ be prime to $p$, let $J_N$ be the Jacobian of the Fermat curve of degree $N$, and assume \textup{(H1)}--\textup{(H4)} for $J_N$.  Let $F$ be
the base change of the $p$-power Frobenius endomorphism of the $\mathbb F_p$-model, acting linearly on crystalline cohomology after scalar extension.  In the
basis of eigenlines indexed by the pairs $(a,b)\in(\Z/N)^2$ with $a,b,a+b\not\equiv0$, the pull-back $F^*$ maps the line $(a,b)$ to the line $(pa,pb)$, and every Laurent monomial in the nonzero
matrix coefficients of $F^*$ is a character of the orbit of Theorem~\textup{\ref{thm:39.2}}, up to an algebraic factor; in particular these monomials
satisfy~\eqref{eq:39.1}.
\end{corollary}

\begin{proof}
For $\zeta\in\mu_N^2$ one has $F\zeta=\zeta^pF$, hence $\zeta^*F^*=F^*(\zeta^p)^*$, so $F^*$ maps the line $(a,b)$ to $(pa,pb)$; it is invertible after
rationalization, so each indicated coefficient is nonzero, and the lines $(a,b)$ and $(pa,pb)$ are linked.  Pull-back is the transpose of the covariant
action, so the corresponding homology entry has row $i$ and column $pi$, with multiplier $\chi_{pi}(x)/\chi_i(x)$ at $x^{-1}ax$, that is, the character
$\chi_i-\chi_{pi}$ of the parameter $x^{-1}$; these lie in $L_{J_N}$, and so do their Laurent products.  Theorem~\ref{thm:39.2} applies.  (The
Frobenius endomorphism must be used itself; a power that fixes the lines would erase the permutation.)
\end{proof}

\part{\texorpdfstring{$1$}{1}-motives over an elliptic curve without complex multiplication at a supersingular prime}\label{part:IX}
This part proves Theorem~\ref{thm:G} and Corollary~\ref{cor:1.3}, by an exclusion theorem
for marked registers whose endgame is Proposition~\ref{prop:86.1}.

\emph{Notation for this part.}  Throughout this part $E$ is an elliptic curve over $\Q$ without complex
multiplication, with good supersingular reduction $C$ at $p$, and $P_1,\dots,P_r\in E(\Q)$, $r\ge1$, are independent
modulo torsion; $k_0=\Qbar$, the algebra $\cB$ and the frame $z$ are as in \S\ref{sec:1.1}.  The tensor order of
the exclusion theorem for marked registers is written $\mathsf k$; it is the integer $k$ of
Theorem~\ref{thm:3.1} and of \S\ref{sec:86.0}.  In the proof of that theorem $k$, $k_p$ and the depth $\kdepth$
of the normalization \textup{(SD)} are integers; elsewhere in this part a letter $k$ denotes a field, as stated where it
occurs.  The constant $\delta_E=(a_1^2+4a_2)/12$ belongs to the Weierstrass model; $\delta$ alone is the exponent of
Theorem~\ref{thm:3.1}.  In Sections~\ref{sec:45} and~\ref{sec:47}, $\psi$ also denotes the
contraction $\psi_\xi^{\otimes s}$ and, in \S\ref{sec:47.3}, $\lambda$ the product of traces, as defined there.
Sections~\ref{sec:50} and~\ref{sec:51} study the path torsor of a punctured elliptic curve; they fix their own notation at the start of Section~\ref{sec:50}, which replaces the notation above in those two sections.

\section{The \texorpdfstring{$1$}{1}-motive and the numbers}
\label{sec:40}

\subsection{Logarithms}
\label{sec:40.1}

Let $K$ be a finite extension of $\Q_p$ with ring of integers $\cO_K$, and let $\mathcal H$ be
a smooth commutative group scheme over $\cO_K$ with generic fibre $H$.  The formal logarithm
of $\mathcal H$ converges on an open subgroup $\mathcal U_0$ of the compact $p$-adic Lie
group $\mathcal H(\cO_K)$, on which it is an injective homomorphism to $\Lie H\otimes K$ with
inverse the exponential.  Every $x\in\mathcal H(\cO_K)$ has a multiple $Nx\in\mathcal U_0$,
$N\ge1$, because $\mathcal H(\cO_K)/\mathcal U_0$ is finite, and we put
$\log_Hx=\log_H(Nx)/N$.  This does not depend on $N$, is a homomorphism, and is natural for
homomorphisms of group schemes.  If $H$ is an extension of an abelian scheme by a vector group
$\Ga^m$, every point of $H(K)$ lying over an $\cO_K$-point of the abelian scheme differs from an
$\cO_K$-point by a vector, and a power of $p$ times a vector is integral; so $\log_H$ extends
uniquely to a homomorphism on such points, and on the vector group it is the identity.  We use
this for the universal vector extension of $E$, and for the semiabelian group $G$ below at
points that are integral, where the torus coordinates are units; no logarithm of a non-unit is
used.

\subsection{The curve and its frame}
\label{sec:40.2}

Let $E$ be an elliptic curve over $\Q$ without complex multiplication, with good supersingular
reduction $C$ at $p$; fix a Weierstrass model with good reduction at $p$.  As in
\cite[\S2.1]{FW26} put $X=x_E+(a_1^2+4a_2)/12$ and $Y=2y_E+a_1x_E+a_3$, and
\[
  \omega=dX/Y,\qquad \eta=-X\omega,
\]
a basis of $H^1_\dR(E/\Q)$.  Let $\cB=\End^0_{\Fpbar}(C)^{\rm op}$, which acts on
$H^1_\crys(C)$ by pull-back, and fix a $\Q$-basis $b_1,\dots,b_4$ of $\cB$.  Through the
comparison isomorphism of Berthelot and Ogus
\[
  \sigma_E\colon H^1_\dR(E)\otimes\Cp\xrightarrow{\ \sim\ }H^1_\crys(C)\otimes\Cp
\]
\cite[(2.4) and Corollary~2.5]{BO83}, each $b_s$ acts on $H^1_\dR(E)\otimes\Cp$; the
\emph{frame} $z\in\Cp^{16}$ lists the entries of the four matrices of $b_1,\dots,b_4$ in the
basis $(\omega,\eta)$.  These are the numbers of \S\ref{sec:1.1} for the de Rham basis
$(\omega,\eta)$.
Let $\Rep(\cB)\subset\A^{16}$ be the affine scheme over $\Q$, defined by the unit equation and
the multiplication table of $b_1,\dots,b_4$, of unital representations of $\cB$ on a free
module of rank two; the point $z$ lies on it.

Let $E^\nat$ be the universal vector extension of $E$, an extension of $E$ by the vector group
$H^1(E,\cO_E)^\vee$.  Its Lie algebra is canonically dual to $H^1_\dR(E)$
\cite[Ch.~I]{MM74}, \cite[Propositions~2.4 and~2.7]{FM22}; we use the basis
$(\omega^\vee,\eta^\vee)$ of $\Lie E^\nat$ dual to $(\omega,\eta)$, in which the Lie algebra of the vector
group is the line of $\eta^\vee$.  This is the covariant
convention of \S\ref{sec:4.1}, (H6): over $\C$ the period lattice of $E$ is the kernel of
the exponential of $E^\nat(\C)$.

\subsection{The \texorpdfstring{$1$}{1}-motive}
\label{sec:40.3}

Let $\mathcal L=\cO_E([O])$ and let $\lambda=\varphi_{\mathcal L}\colon E\to E^\vee$ be the
principal polarization.  The line bundle
\[
  \Lambda(\mathcal L)=m^*\mathcal L\otimes\pr_1^*\mathcal L^{-1}\otimes\pr_2^*\mathcal L^{-1}
  \otimes\mathcal L_O
\]
on $E\times E$, with $\mathcal L_O$ the fibre of $\mathcal L$ at $O$, is the pull-back
$(1\times\lambda)^*\cP$ of the Poincar\'e bundle $\cP$ of $E\times E^\vee$
\cite[I, \S8, pp.~39--40]{Mil08}, and its $\Gm$-torsor $\cP_\lambda$ is a biextension of $(E,E)$ by
$\Gm$ \cite[\S10.2]{Del74}.
The formula for $\Lambda(\mathcal L)$ is invariant under the exchange of the two factors, and
this gives a canonical isomorphism $s$ from the fibre of $\cP_\lambda$ over $(x,y)$ to its fibre
over $(y,x)$, compatible with the two partial group laws; on the diagonal it is the identity.
For $y\in E$, the restriction $G_y=\cP_\lambda|_{E\times\{y\}}$ is an extension of $E$ by
$\Gm$ with class $\lambda(y)$ \cite[10.2.11]{Del74}.

Let $P_1,\dots,P_r\in E(\Q)$, $r\ge1$, be independent modulo torsion.  Put
\[
  G=G_{P_1}\times_E\cdots\times_EG_{P_r},
\]
an extension of $E$ by $T=\Gm^r$ whose $j$-th coordinate extension has class $\lambda(P_j)$.  A
point of $G$ over $P_i$ is a tuple $(R_{ij})_j$ with $R_{ij}$ in the fibre of $\cP_\lambda$
over $(P_i,P_j)$.  Choose such points $R_{ij}\in\cP_\lambda(\Q)$ and put
\[
  M=[u\colon Y=\Z^r\to G],\qquad u(e_i)=R_i=(R_{i1},\dots,R_{ir}).
\]
We impose:
\begin{enumerate}[label=(\roman*)]
\item \emph{Symmetry:} $R_{ji}=s(R_{ij})$ for all $i,j$.
\item \emph{Integrality at $p$:} each $R_{ij}$ extends to a section over $\Z_p$ of the
  $\Gm$-torsor of $\Lambda(\mathcal L)$ for the model of $E$ over $\Z_p$, at the integral point
  $(P_i,P_j)$; that is, $R_{ij}$ is a unit section at $p$.
\end{enumerate}
Such marks exist: a $\Gm$-torsor over $\Q$ or over $\Z_p$ is trivial, so one may choose $R_{ij}$
for $i\le j$ generating the fibre over $\Z_p$, and put $R_{ji}=s(R_{ij})$, which is again a unit
section since $s$ is defined over $\Z_p$.  Condition (i) is what makes the count of
Theorem~\ref{thm:G} correct; with non-symmetric marks the weight $-2$ part of the
Mumford--Tate group can be larger (\S\ref{sec:41.3}).

\subsection{The universal vector extension and the coordinates}
\label{sec:40.4}

Choose lifts $P_i^\nat\in E^\nat(\Q)$ of $P_i$; they exist because the fibre of $E^\nat\to E$
over a rational point is a torsor under a vector group over $\Q$.  Let
$\lambda^\nat\colon E^\nat\to(E^\vee)^\nat$ be the map induced by $\lambda$ and put
$Q_j^\nat=\lambda^\nat(P_j^\nat)$.  A point of $(E^\vee)^\nat$ is a line bundle in $\mathrm{Pic}^0$
with a connection \cite[Ch.~I, \S4]{MM74}, \cite[Theorem~5.1]{Ber09}.
So $Q_j^\nat$ is a connection on the line bundle of class $\lambda(P_j)$; on the extension
$G_{P_j}$ it is an invariant differential form $\theta_j$ that restricts to $d\log$ on the fibres
of $G_{P_j}\to E$, and we also write $\theta_j$ for its pull-back to $G$.  The forms
$\theta_1,\dots,\theta_r$ split the Lie algebra of $G$ as $\Lie T\oplus\Lie E$.

The universal vector extension of $M$ is
\[
  M^\nat=\bigl[\,Y\to(G\times_EE^\nat)\times\Ga^r,\quad e_i\mapsto(R_i,P_i^\nat,e_i)\,\bigr]
\]
\cite[\S\S2.3--2.4]{ABV05}, \cite[\S2.2, Lemma~2.4]{Ber09}.
In the coordinates $w=(\theta_j)_j$ on $\Lie T$, $v\in\Lie E^\nat$ and $y\in\Ga^r$, the Lie
algebra of $M^\nat$ is
\[
  \Lie M^\nat=T_\dR\oplus V_\dR\oplus Y_\dR,\qquad T_\dR=\Qbar^r,\quad V_\dR=\Lie E^\nat,\quad
  Y_\dR=\Qbar^r,
\]
with weight filtration $W_{-2}=T_\dR\subset W_{-1}=T_\dR\oplus V_\dR\subset\Lie M^\nat$.  Let
$\Theta$ be the canonical connection form on the Poincar\'e torsor pulled back to
$E^\nat\times(E^\vee)^\nat$, normalized to be $d\log$ on the fibres, and let
\[
  \psi(v,v')=d\Theta\bigl((v,0),(0,v')\bigr)\qquad(v\in\Lie E^\nat,\ v'\in\Lie(E^\vee)^\nat)
\]
be its mixed curvature \cite[10.2.7]{Del74}, \cite[\S3]{Ber09}.
It is a perfect pairing with values in $\Qbar$, and $\psi(v,\lambda v')$ is a nondegenerate
alternating form on $\Lie E^\nat$, where $\lambda$ also denotes $\Lie\lambda^\nat$
(\S\ref{sec:41.3}).

All the data are defined over $\Q$ and integral at $p$, so the logarithms of
\S\ref{sec:40.1} apply over $K=\Q_p$.  Put
\[
  L_i=\log_{E^\nat}(P_i^\nat)\in V_\dR\otimes\Q_p,\qquad
  L_i=q_i\,\omega^\vee+t_i\,\eta^\vee .
\]
Thus $q_i$ is the value at $P_i$ of the logarithm of the formal group of $E$ normalized by
$\omega$, and $t_i$ is the corresponding $p$-adic integral of the second kind of $\eta$,
normalized by the algebraic lift $P_i^\nat$ \cite[\S1.2]{FW26}.
By \S\ref{sec:40.1}, the points $R_i\in G(\Q_p)$ are integral by (ii), and we put
\[
  \mathsf Y_{ji}=\theta_j\bigl(\log_G R_i\bigr),\qquad
  g_{ij}=\mathsf Y_{ji}+\tfrac12\,\psi(L_i,\lambda L_j)\qquad(1\le i,j\le r).
\]
We show in Corollary~\ref{cor:43.2} that $g_{ij}=g_{ji}$; the theorem uses $g_{ij}$ for
$i\le j$.  The entries $\mathsf Y_{ji}$ are the $p$-adic logarithms of the marks in the
torus coordinates fixed by the connections $\theta_j$; the term $\frac12\psi$ symmetrizes them.

\begin{remark}\label{rem:40.1}
The numbers depend on the algebraic choices made: the basis $(\omega,\eta)$, the basis of $\cB$
and the lifts $P_i^\nat$.  Another algebraic basis of $H^1_\dR(E)$ conjugates the four matrices
by a matrix in $\GL_2(\Qbar)$ and changes $(q_i,t_i)$ by a fixed algebraic linear map, leaving
$\mathsf Y$, $\psi$ and $g$ unchanged; another basis of $\cB$ replaces the matrices by rational
combinations.  Another lift $P_i^\nat+a_i$, with $a_i$ an algebraic vector, replaces $L_i$ by
$L_i+a_i$, since the logarithm is the identity on the vector group, and replaces $\theta_j$ by
$\theta_j+c_j\omega$ for an algebraic $c_j$, since two connections on one line bundle differ by a
global differential; so $\mathsf Y_{ji}$ changes by $c_jq_i$ and $\psi(L_i,\lambda L_j)$ by a
polynomial of degree at most one in each of $L_i$ and $L_j$ with algebraic coefficients.  In all
cases $z$ changes by an automorphism of $\A^{16}$ over $\Qbar$ that preserves $\Rep(\cB)$, and
$(q,t,g)$ by an invertible polynomial map over $\Qbar$ that does not involve $z$.  Such changes
preserve the field $\Qbar(z,q,t,g)$, the ideal generated by the ideal of $\Rep(\cB)$, and, after
a change of the constants, the inequality of Theorem~\ref{thm:G}(c).  So
Theorem~\ref{thm:G} does not depend on the choices.
\end{remark}

\section{The Mumford--Tate group of the \texorpdfstring{$1$}{1}-motive}
\label{sec:41}

\subsection{Realizations and the group}
\label{sec:41.1}

For a $1$-motive $N=[u_N\colon Y_N\to G_N]$ over $k_0$, with $G_N$ an extension of an abelian
variety $A_N$ by a torus $T_N$, we use covariant realizations.  The Betti realization
$H_B(N)$ is the group of pairs $(w,a)$ with $a\in Y_N$, $w\in\Lie G_N(\C)$ and $\exp w=u_N(a)$;
it carries a mixed Hodge structure with weights $-2,-1,0$ and graded pieces
$H_1(T_N)$, $H_1(A_N)$ and $Y_N$ \cite[10.1.3 and~10.1.8]{Del74}.  The de Rham realization is
$\Lie N^\nat$, and integration gives the comparison $H_B(N)\otimes\C\cong\Lie N^\nat\otimes\C$;
its matrix in a rational Betti basis and an algebraic de Rham basis is the \emph{period matrix}
$\Omega_N$.  The Hodge realization is fully faithful on $1$-motives up to isogeny
\cite[10.1.3]{Del74}.

For a finite sum $N$ of $1$-motives let $\MT(N)$ be the Mumford--Tate group of $H_B(N)\otimes\Q$
together with the unit object and the Tate object $\Q(1)$, that is, the Tannakian group of the
tensor category of mixed Hodge structures they generate \cite[\S1.3 and \S5]{Jos14}.  It is the
subgroup of $\GL(H_B(N)_\Q)\times\GL(\Q(1))$ that stabilizes every Hodge subobject of every tensor
construction, and it fixes every morphism of mixed Hodge structures between tensor
constructions.  Its image in the group of the graded object is the Mumford--Tate group of
$\gr^W N$, which is connected and reductive, and the kernel is the unipotent radical
\cite[Introduction]{Jos14}.
A rational Levi subgroup lifts the graded group, and the lift of the weight cocharacter splits
$H_B(N)_\Q$ rationally into its three weights; we fix such a splitting.

\subsection{The graded group and the unipotent coordinates}

For $M$ write $T_B=H_1(T)_\Q=\Q(1)^r$, $V=H_1(E,\Q)$ and $Y_\Q=Y\otimes\Q$, so that
$H_B(M)_\Q=T_B\oplus V\oplus Y_\Q$ in the chosen splitting.  Put $D=\MT(M)$ and $R=\MT(\gr^WM)$.

\begin{lemma}\label{lem:41.1}
The group $R$ is $\GL(V)\cong\GL_2$, acting on $(T_B,V,Y_\Q)$ by $(\det g,g,1)$.
\end{lemma}

\begin{proof}
The Hodge group of $E$, the connected reductive group obtained from the Mumford--Tate group by
removing the weight, lies in $\SL(V)$.  A proper connected reductive subgroup of $\SL_2$ is a torus
or trivial, and then its commutant in $\End(V)$ has dimension at least two after extension of
scalars, hence over $\Q$.  By the full faithfulness of rational first homology on complex abelian
varieties up to isogeny \cite[I, Theorem~2.9]{Mil08} that commutant is $\End^0(E)=\Q$.  So the Hodge group is
$\SL(V)$ and $\MT(h_1(E))=\GL(V)$.  The Weil pairing identifies $\Q(1)$ with $\wedge^2V$, on which
$g$ acts by $\det g$, and $\MT$ acts trivially on the unit object $Y_\Q$.
\end{proof}

The unipotent radical $U$ of $D$ has Lie algebra $\fu=X\oplus Z$, with
\[
  X\subset X_{\rm amb}=\Hom(Y_\Q,V)\oplus\Hom(V,T_B),\qquad Z\subset Z_{\rm amb}=\Hom(Y_\Q,T_B),
\]
the parts of weight $-1$ and $-2$.  For $x=(a,b)\in X_{\rm amb}$ and $w\in Z_{\rm amb}$ put, in the
order $(T_B,V,Y_\Q)$,
\begin{equation}\label{eq:41.1}
  n(x,w)=\begin{pmatrix}1&b&w+\tfrac12ba\\0&1&a\\0&0&1\end{pmatrix},\qquad
  n(x,w)\,n(x',w')=n\bigl(x+x',\,w+w'+\tfrac12(ba'-b'a)\bigr),
\end{equation}
which is checked by multiplying out.  These are polynomial identities over $\Z[1/2]$, and
$n(x,w)=\exp$ of the strictly upper triangular matrix with blocks $a,b,w$.  Hence
$U=\{n(x,w):x\in X,\ w\in Z\}$, and $[X,X]\subset Z$, where the bracket of $x=(a,b)$ and
$x'=(a',b')$ is $ba'-b'a$.

\subsection{Lemma S}
\label{sec:41.3}

The Cartier dual of $M$ is a $1$-motive $M^\vee=[X^*(T)\to G^\vee]$, where $G^\vee$ is an
extension of $E^\vee$ by $\Hom(Y,\Gm)$ whose classes are the points $P_i$, with marks the
transposed fibre points \cite[10.2.11--10.2.13]{Del74}.
Identify $E^\vee$ with $E$ by $\lambda$ and the torus and lattice bases with each other.  By the
symmetry (i) of the marks, this gives an isomorphism $f\colon M\to M^\vee$ extending $\lambda$,
with $f^\vee=f$.  Cartier duality gives a perfect pairing $\cD$ of $H_B(M)$ with $H_B(M^\vee)$
into $\Z(1)$ that is a morphism of mixed Hodge structures \cite[10.2.3 and~10.2.10]{Del74}.  Put
\[
  \mathbb B(c,c')=\cD\bigl(c,f(c')\bigr).
\]
In the split rational frames it reads
\begin{equation}\label{eq:41.2}
  \mathbb B\bigl((w,v,y),(w',v',y')\bigr)=\psi_B(v,v')+y'^{t}w-y^{t}w',
\end{equation}
where $\psi_B$ is the Weil pairing of $V$; it is nondegenerate, and it is alternating because the
transpose of the biextension pairing carries a minus sign \cite[10.2.4]{Del74} and $f^\vee=f$.

\begin{lemma}[Lemma S]\label{lem:41.2}
Let $M$ be as in \S\textup{\ref{sec:40.3}}, with symmetric marks.  Then $D\subset\GSp(\mathbb
B)$, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X$ is the graph $\{(a,b_a):a\in\Hom(Y_\Q,V)\}$, where $b_a(v)_j=\psi_B(a(e_j),v)$;
\item $Z$ is the space $\Sym_r$ of symmetric matrices in $\Hom(Y_\Q,T_B)\cong M_r(\Q)$;
\item $\dim U=2r+r(r+1)/2$, and $\dim D=4+2r+r(r+1)/2$.
\end{enumerate}
Moreover $D$ equals the group $D^{\rm ex}$ of all $T\in\GSp(\mathbb B)$ that preserve the weight
filtration and act trivially on $\gr^W_0=Y_\Q$.
\end{lemma}

\begin{proof}
\emph{The symplectic bound.}  Since $\mathbb B$ is a morphism of mixed Hodge structures to
$\Q(1)$, $D$ preserves it up to the multiplier by which it acts on $\Q(1)$, so
$D\subset\GSp(\mathbb B)$; it preserves the weight filtration and acts trivially on the unit
object $Y_\Q$.  So $D\subset D^{\rm ex}$.  An element $T$ of $D^{\rm ex}$ with multiplier $\mu$
acts on $\gr^W$ by $(\mu,g,1)$ with $\det g=\mu$, since $\psi_B(gv,gv')=\det(g)\psi_B(v,v')$ and
$y'^tT_Tw=\mu\,y'^tw$; so the Levi quotient of $D^{\rm ex}$ is $\GL(V)$.  Its unipotent radical
consists of the $n(x,w)$ preserving $\mathbb B$.  For $c=(w_c,v,y)$ and $c'=(w'_c,v',y')$,
\[
  \mathbb B(nc,nc')-\mathbb B(c,c')=\psi_B(v,ay')+\psi_B(ay,v')+\psi_B(ay,ay')
  +y'^tbv-y^tbv'+y'^t(N-N^t)y,
\]
with $n=n(x,w)$ and $N=w+\frac12ba$.  The terms linear in $(v,y')$ vanish for all arguments if
and only if $(bv)_j=\psi_B(ae_j,v)$, that is, $b=b_a$, and then the terms in $(y,v')$ vanish too.
With $b=b_a$, $(ba)_{kj}=\psi_B(ae_k,ae_j)$ is antisymmetric, and the quadratic terms are
$y'^t(-ba+N-N^t)y=y'^t(w-w^t)y$; so they vanish if and only if $w$ is symmetric.  Hence the
unipotent radical of $D^{\rm ex}$ is $\{n((a,b_a),w):w\in\Sym_r\}$, of dimension $2r+r(r+1)/2$,
and $D^{\rm ex}$ is connected of dimension $4+2r+r(r+1)/2$.  So $X$ lies in the graph and
$Z\subset\Sym_r$.

\emph{The weight $-1$ part.}  Let $X_1\subset\Hom(Y_\Q,V)$ be the projection of $X$; it is the Lie
algebra of the unipotent radical of the Mumford--Tate group of $M/T=[Y\to E]$, onto which $D$
maps.  Let $\mathcal E$ be the extension of $\Q$ by $V^r$ obtained by pulling back $r$ copies of
$H_B(M/T)$ along the tuple $(e_1,\dots,e_r)$; it is the Betti realization of the $1$-motive
$[\Z\to E^r]$ with mark $(P_1,\dots,P_r)$.  Let $e_0\in\mathcal E$ be the Levi lift of the unit.  The unipotent radical acts trivially on
$V^r$ and sends $e_0$ to $e_0+J(a)$, where $J\colon a\mapsto(a(e_i))_i$ is injective on
$\Hom(Y_\Q,V)$; and $J(X_1)$ is stable under $R$.  So $\Q e_0\oplus J(X_1)$ is stable under $D$,
hence a Hodge subobject, and $J(X_1)=(\Q e_0\oplus J(X_1))\cap V^r$ is a Hodge substructure, the homology of an abelian subvariety $B'\subset E^r$ up to isogeny.  On the
quotient extension of $\Q$ by $V^r/J(X_1)$ the group $D$ acts through its graded quotient, so the
image of the Levi lift of the unit is fixed by $D$, hence a Hodge class, and the quotient
extension splits as a mixed Hodge structure.  It is the Betti realization of $[\Z\to E^r/B']$
with the image of the mark, so by full faithfulness \cite[10.1.3]{Del74} this $1$-motive is
isogenous to a split one, and a nonzero multiple of $(P_1,\dots,P_r)$ lies in $B'$.  As the $P_i$
are independent modulo torsion and $\End(E)=\Z$, no proper abelian subvariety of $E^r$ contains a
nonzero multiple of $(P_1,\dots,P_r)$: it would be killed by a nonzero row of integers, giving a
relation.  So $B'=E^r$, $J(X_1)=V^r$ and $X_1=\Hom(Y_\Q,V)$.  Since $X$ lies in the graph and
projects onto $\Hom(Y_\Q,V)$, $X$ is the graph.

\emph{The weight $-2$ part.}  For $a=v\,e_k^*$ and $a'=v'e_l^*$ (so $a(e_i)=\delta_{ik}v$), the
bracket of $(a,b_a)$ and $(a',b_{a'})$ is
\[
  b_aa'-b_{a'}a=\psi_B(v,v')\,(E_{kl}+E_{lk}),
\]
because $(b_aa')_{mi}=\delta_{mk}\delta_{il}\psi_B(v,v')$ and
$(b_{a'}a)_{mi}=\delta_{ml}\delta_{ik}\psi_B(v',v)$.  Choosing $v,v'$ with $\psi_B(v,v')\ne0$ shows
$\Sym_r\subset[X,X]\subset Z$.  So $Z=\Sym_r$, $\dim U=2r+r(r+1)/2$, and $D$ is a connected
subgroup (it is an extension of the connected group $R$ by the unipotent group $U$)
of the connected group $D^{\rm ex}$ of the same dimension, since its graded quotient is
all of $\GL(V)$ by Lemma~\ref{lem:41.1}.  Hence $D=D^{\rm ex}$.
\end{proof}

With non-symmetric marks there is no such $f$, and the weight $-2$ part can be larger; the count
of Theorem~\ref{thm:G} then fails.  The same proof shows that the de Rham form of $\mathbb B$,
which in the coordinates of \S\ref{sec:40.4} is
$\psi(v,\lambda v')+y'^tw-y^tw'$ up to the fixed comparison of the Tate objects, is alternating, so
$\psi(v,\lambda v')$ is a nondegenerate alternating form on $\Lie E^\nat$.

\section{The enlarged packet}
\label{sec:42}

\subsection{An auxiliary CM curve}
\label{sec:42.1}

\begin{lemma}\label{lem:42.1}
There is an imaginary quadratic field $K'\notin\{\Q(i),\Q(\sqrt{-3})\}$ in which $p$ is inert.
For such $K'$ there are a number field $H'\subset\Qbar$, Galois over $\Q$, containing $K'$, in which $p$ is
unramified, and an elliptic curve $E'$ over $H'$ with $\End_{\Qbar}(E')=\End_{H'}(E')=\cO_{K'}$ such that, at
the place $v'$ of $H'$ induced by $k_0\hookrightarrow\Cp$, $E'$ has good reduction with supersingular
special fibre $C'$; in particular the completion $H'_{v'}$ is unramified over $\Q_p$.  The residue field
of $H'$ at $v'$ may be taken to contain any given finite field.
\end{lemma}

\begin{proof}
\emph{The field.}  Take $K'=\Q(\sqrt{-d})$ with $d>3$ a prime, $d\equiv3\pmod4$, and
$\bigl(\frac{-d}{p}\bigr)=-1$; for $p=2$ require $-d\equiv5\pmod8$.  By quadratic reciprocity these
are conditions on $d$ modulo $4p$ (modulo $8$ if $p=2$) satisfied by some invertible class, and
Dirichlet's theorem gives such primes.  Then $p$ is inert in $K'$ and $\cO_{K'}^\times=\{\pm1\}$.

\emph{Supersingularity.}  An elliptic curve with complex multiplication by an order of $K'$ with
good reduction at a place above $p$ has supersingular reduction when $p$ does not split in $K'$
(Deuring's criterion, \cite[Ch.~13, Theorem~12]{Lan87}).

\emph{An unramified model.}  Let $C'$ over $\Fpbar$ be supersingular with an embedding
$\cO_{K'}\subset\End(C')$; it exists because $K'$ embeds in the quaternion algebra ramified at
$p$ and $\infty$, as $p$ does not split \cite{Deu41}.  Since $p$ is inert, $\cO_{K'}\otimes\Z_p$ is
the unramified quadratic extension $\Z_{p^2}$, and $C'[p^\infty]$ is a formal $\Z_{p^2}$-module of
height one.  By Lubin--Tate theory it lifts, with its $\Z_{p^2}$-action, over $W=W(\Fpbar)$; by
the Serre--Tate theorem $C'$ lifts with its $\cO_{K'}$-action, and by Grothendieck's existence
theorem the lift is algebraic: this is the canonical lift $\mathcal E'$ over $W$ \cite{Gro86}.
Choosing $C'$ and its $\cO_{K'}$-action over a finite field $\F$, the canonical lift is defined
over $W(\F)$, since it is unique.  Its $j$-invariant is a root of the Hilbert class polynomial of
$\cO_{K'}$, so it lies in the Hilbert class field $H_{K'}$ of $K'$, the maximal abelian extension of $K'$
that is unramified at every prime.  The field $H_{K'}$ is Galois over $\Q$: an automorphism $\tau$ of
$\Qbar$ maps $K'$ onto itself, so $\tau(H_{K'})$ is again an abelian extension of $K'$ unramified at every
prime; hence $\tau(H_{K'})\subseteq H_{K'}$, with equality because the degrees are equal.  The prime $p$ is
unramified in $K'$, hence in $H_{K'}$.  Let $f\ge1$ be such that $\F_{p^f}$ contains $\F$ and the given
finite field, and put $H'=H_{K'}(\zeta_{p^f-1})$, the compositum of $H_{K'}$ and $\Q(\zeta_{p^f-1})$.  Both
fields are Galois over $\Q$ and unramified at $p$; so $H'$ is Galois over $\Q$, $p$ is unramified in $H'$,
and the residue field of $H'$ at $v'$ contains that of $\Q(\zeta_{p^f-1})$ at the place below $v'$, which
is $\F_p(\zeta_{p^f-1})=\F_{p^f}$.  So $\mathcal E'$ is defined over $\cO_{H'_{v'}}$.  Take any $E'_0$ over $H'$ with $j(E'_0)=j(\mathcal E')$.  Since the automorphism
group is $\{\pm1\}$, $E'_0\otimes H'_{v'}$ is the quadratic twist of $\mathcal E'\otimes H'_{v'}$ by
some $d_v\in H'^\times_{v'}$; the coset $d_v(H'^\times_{v'})^2$ is open, so by weak approximation it
contains some $d\in H'^\times$, and $E'=E_0'^{(d)}$ satisfies $E'\otimes H'_{v'}\cong\mathcal
E'\otimes H'_{v'}$.  It has good reduction, with special fibre $C'$, and $\End_{\Qbar}(E')=\cO_{K'}$.
Every endomorphism of $E'$ is defined over $H'$: for $\tau\in\Gal(\Qbar/H')$ and
$\varphi\in\End_{\Qbar}(E')$, with $\varphi^*\omega=a\,\omega$ on an invariant differential $\omega$ of $E'$ over
$H'$, one has $(\tau\varphi)^*\omega=\tau(a)\,\omega$; the numbers $a$ form a subring of $\Qbar$ isomorphic to
$\cO_{K'}$, hence equal to $\cO_{K'}\subset K'\subseteq H'$, so $\tau(a)=a$, and $\tau\varphi=\varphi$ because
an endomorphism is determined by its action on $\omega$.
\end{proof}

\begin{example}\label{ex:42.2}
For $p=17$, take $K'=\Q(\sqrt{-7})$, in which $17$ is inert, and $E'$ the curve
$y^2+xy=x^3-x^2-2x-1$ over $\Q$, of discriminant $-7^3$ and $j$-invariant $-3375$, with complex
multiplication by the maximal order of $K'$; point counting gives $a_{17}=0$, so it has good
supersingular reduction over $\Z_{17}$.  For $p=2$ take $K'=\Q(\sqrt{-11})$, in which $2$ is
inert since $-11\equiv5\pmod8$, and $E'$ the curve $y^2+y=x^3-x^2-7x+10$, of discriminant $-11^3$
and $j$-invariant $-32768$, with $a_2=0$.  In both cases the packet below is taken over $K'$,
which is unramified at $p$.
\end{example}

\subsection{The packet and its groups}
\label{sec:42.2}

Fix $K'$ and $E'$ as in Lemma~\ref{lem:42.1}, and write $\kappa\colon K'\to\End^0(E')$ for the
complex multiplication.  Put
\[
  \fM_1=M\oplus[0\to E']=[Y\to G\times E'],\qquad\fM=\fM_1\oplus\fM_1,
\]
the marks of $\fM_1$ lying in $G\times\{0\}$.  All data, including $\kappa$, are defined over a
number field containing $K'$ and unramified at the place above $p$, and everything has good
reduction there: $E$ and $E'$ by assumption and Lemma~\ref{lem:42.1}, and the marks by (ii).
The Betti realization is
\[
  \mathbb V=(T_B\oplus V\oplus Y_\Q)^{\oplus2},\qquad V=V_E\oplus V_{E'},\qquad \dim\mathbb
  V=2(2r+4),
\]
with $V_E=H_1(E,\Q)$ and $V_{E'}=H_1(E',\Q)$.  The abelian part is $B=(E\times E')^2$ with its
product principal polarization.  On $\mathbb V$ we use the pairing $\mathbb B_\fM$, the orthogonal
sum over the two copies of the form $\mathbb B$ of~\eqref{eq:41.2} on the $M$-part and the Weil
pairing on $V_{E'}$.  The \emph{copy maps} $P_{ij}$, $i,j\in\{1,2\}$, act on all three weights and
send copy $j$ to copy $i$ by the identity; $P_i=P_{ii}$.

\begin{lemma}\label{lem:42.3}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Mumford--Tate group $R_\fM$ of $\gr^W\fM$ is
  $\{(g,t)\in\GL(V_E)\times T_{K'}:\det g=\Nm t\}$, where $T_{K'}=\mathrm{Res}_{K'/\Q}\Gm$ acts on
  $V_{E'}$ through $\kappa$; it acts on $(T_B,V,Y_\Q)$ by $(\det g,(g,t),1)$, diagonally on the two
  copies.  It is connected of dimension $5$.
\item The Mumford--Tate group $D_\fM$ of $\fM$ is the group of all $T\in\GL(\mathbb V)$ that
  preserve the weight filtration and act trivially on $\gr^W_0$, commute with the copy maps and
  with the projections of each copy onto its $M$- and $E'$-summands, commute with $\kappa$, and
  preserve $\mathbb B_\fM$ up to a scalar.  Equivalently, $D_\fM$ consists of the pairs
  $(T_1,t)$, acting diagonally on the two copies, with $T_1\in D$, $t\in T_{K'}$ and the
  multiplier of $T_1$ equal to $\Nm t$.  Its unipotent radical is that of $D$, acting trivially on
  $V_{E'}$, and $\dim D_\fM=5+2r+r(r+1)/2$.  The projection $D_\fM\to D$ is surjective.
\item Let $h(t)$ act on $(T_B,V,Y_\Q)$ by $(t^2,t\cdot1_V,1)$, on both copies, and put
  $H_\fM=\{h(t)\}\cong\Gm$.  Then $H_\fM$ is the identity component of the Zariski closure of the
  powers of the graded Frobenius of the reduction of $\fM$ over a finite field over which all
  endomorphisms of $C\times C'$ are defined.
\item $H_\fM$ is central in $R_\fM$, and the projection of $H_\fM$ to the group of $M$ is an
  isomorphism onto its image.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  The Hodge group of $E\times E'$ lies in $\SL(V_E)\times U^1_{K'}$, where $U^1_{K'}$ is the
norm-one torus, and projects onto both factors: onto $\SL(V_E)$ by Lemma~\ref{lem:41.1}, and onto
$U^1_{K'}$ because the Hodge group of a CM elliptic curve is the norm-one torus of its CM field.
For its Lie algebra $\mathfrak h\subset\mathfrak{sl}_2\times\mathfrak u^1$, $[\mathfrak h,\mathfrak
h]$ projects onto $[\mathfrak{sl}_2,\mathfrak{sl}_2]=\mathfrak{sl}_2$ and onto $0$, so
$\mathfrak{sl}_2\times0\subset\mathfrak h$, and then $\mathfrak h=\mathfrak{sl}_2\times\mathfrak u^1$.
So the Hodge group is $\SL(V_E)\times U^1_{K'}$, and with the weight torus, which acts by
$(s\cdot1,s)$ with $\det=s^2=\Nm s$, the Mumford--Tate group is the connected group
$\{(g,t):\det g=\Nm t\}$, of dimension $3+1+1$.  The Tate object is $\wedge^2V_E$, with action
$\det g$, and the unit is fixed.

(b)  Let $D^{\rm ex}_\fM$ be the group described.  An element of it commutes with the copy maps
and the projections, so it is a pair $(T_1,t')$ acting diagonally, with $T_1$ on $H_B(M)$ and $t'$
on $V_{E'}$.  On $H_B(M)$ it preserves the weight filtration, is trivial on $\gr_0$ and lies in
$\GSp(\mathbb B)$, so $T_1\in D$ by Lemma~\ref{lem:41.2}; on $V_{E'}$, which is free of rank one over
$K'$, it commutes with $\kappa$, so $t'\in T_{K'}$; and the common multiplier is $\Nm t'$.  So
$D^{\rm ex}_\fM$ is the fibre product of $D$ and $T_{K'}$ over the multiplier and the norm.  Its
Levi quotient is $R_\fM$ and its unipotent radical is that of $D$; so it is connected, of dimension
$5+2r+r(r+1)/2$.  The copy maps, the projections and $\kappa$ are realizations of endomorphisms of
$\fM$, and $\mathbb B_\fM$ is a morphism of mixed Hodge structures to $\Q(1)$, so
$\MT(\fM)\subset D^{\rm ex}_\fM$.  The group $\MT(\fM)$ maps onto $\MT(M)=D$ and onto $R_\fM$;
its unipotent radical maps onto that of $D$ and acts trivially on $V_{E'}$, since the image of
$\MT(\fM)$ in $\GL(V_{E'})$ is the torus $\MT(E')$; and it meets the kernel of the projection to
$\GL(H_B(M))$, a subgroup of a torus, trivially.  So the unipotent radical of $\MT(\fM)$ is that
of $D$, $\dim\MT(\fM)=5+2r+r(r+1)/2$, and $\MT(\fM)=D^{\rm ex}_\fM$ by connectedness.  Duplication
does not change the group, which acts diagonally.

(c)  Choose a finite field $\F_Q$ over which $C$, $C'$ and all their endomorphisms are defined.
Both curves are supersingular, so a power of each Frobenius is a rational integer; enlarging $Q$
we may assume $\pi_C=\pi_{C'}=Q^{1/2}\in\Z$.  The graded Frobenius then acts on $(T_B,V,Y)$ by
$(Q,Q^{1/2},1)=h(Q^{1/2})$, and the identity component of the Zariski closure of its powers is
$h(\Gm)$.

(d)  $h(t)$ is the element $g=t\cdot1$, $t\in\Q^\times\subset T_{K'}$ of $R_\fM$, with
$\det g=t^2=\Nm t$, and it is central.  Its image in the group of $M$ is $(t^2,t,1)$, which is
injective in $t$.
\end{proof}

So $\dim D_\fM-\dim H_\fM=4+2r+r(r+1)/2$, one more than the count of Theorem~\ref{thm:G}; the
extra dimension belongs to $E'$ (Remark~\ref{rem:48.2}).

\subsection{The special algebra and its unitary group}
\label{sec:42.3}

Let $C_B=(C\times C')^2$ over $\Fpbar$.  By Deuring, $\End^0(C)$ and $\End^0(C')$ are both the
quaternion algebra $B_{p,\infty}$ ramified at $p$ and $\infty$, and all supersingular curves are
isogenous over $\Fpbar$ \cite{Deu41}; so
\[
  \mathscr S=\End^0(C_B)\cong M_4(B_{p,\infty}),\qquad\dim_\Q\mathscr S=64 .
\]
Let $V_{\rm sp}$ be the rational covariant crystalline homology of $C_B$ over $W(k_{v_0})$, where
$k_{v_0}$ is the residue field at $v_0$ of the field $F$ of \S\ref{sec:42.4}, after the extension
made there, and $C_B$ is taken over $k_{v_0}$ as the special fibre of $B$ at $v_0$; all endomorphisms of
$C_B$ are defined over $k_{v_0}$, by the choice of $F$ there.  It has dimension $8$; we also use the
$\ell$-adic Tate modules.  $\mathscr S$ acts faithfully on $V_{\rm sp}$, and since
$64=8^2$, $\mathscr S\otimes k\to\End(V_{\rm sp}\otimes k)$ is an isomorphism for every field $k$
over which both sides are defined and $\mathscr S$ splits.  No Tate conjecture is used here.

Let $\dagger$ be the Rosati involution of the product principal polarization; it is positive.
Put $\mathbf U=\{a\in\mathscr S^\times:a^\dagger a=1\}$.  The polarization is an alternating form
$\Omega_{\rm sp}$ on $V_{\rm sp}$ with adjoint $\dagger$, so $\mathbf U_k=\Sp(V_{\rm
sp},\Omega_{\rm sp})\cong\Sp_8$, which is connected.  Under conjugation,
\begin{equation}\label{eq:42.1}
  \End(V_{\rm sp}\otimes k)=k\cdot1\oplus\fsp(\Omega_{\rm sp})\oplus\Lambda^2_0,
\end{equation}
where $\fsp$, the skew-adjoint endomorphisms, is isomorphic to $\Sym^2V_{\rm sp}$, of dimension
$36$, and $\Lambda^2_0$, the traceless self-adjoint endomorphisms, is the primitive part of
$\wedge^2V_{\rm sp}$, of dimension $27$; they are irreducible for $\Sp_8$ by Lemma~\ref{lem:42.4}
below (cf.\ \cite[\S17.3]{FH91}), and inequivalent, having dimensions $1$, $36$ and $27$.  So the
decomposition is multiplicity free.

\begin{lemma}\label{lem:42.4}
Let $k$ be a field of characteristic $0$, $V$ a $k$-vector space of dimension $2n\ge4$ with a
nondegenerate alternating form $\Omega$, $T\mapsto T^\dagger$ the adjoint involution of $\End(V)$,
and $G=\Sp(V,\Omega)(k)$, acting on $\End(V)$ by conjugation.  Then
$\fsp=\{T:T^\dagger=-T\}$ and $\Lambda^2_0=\{T:T^\dagger=T,\ \tr T=0\}$ are irreducible
$G$-modules, of dimensions $n(2n+1)$ and $2n^2-n-1$, and
$\End(V)=k\cdot1\oplus\fsp\oplus\Lambda^2_0$ is a decomposition into $G$-submodules.
\end{lemma}

\begin{proof}
\emph{Coordinates.}  A symplectic basis $e_1,\dots,e_n,f_1,\dots,f_n$ exists, with
$\Omega(e_i,f_j)=\delta_{ij}$ and $\Omega(e_i,e_j)=\Omega(f_i,f_j)=0$.  To see this, choose
$\Omega(e_1,f_1)=1$ and induct on the $\Omega$-orthogonal of $ke_1+kf_1$, which is nondegenerate.
Then $\Omega(x,y)=x^tJy$ with $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ in
$n\times n$ blocks, and $T^\dagger=J^{-1}T^tJ$, so
\[
  T=\begin{pmatrix}A&B\\C&D\end{pmatrix}\ \Longrightarrow\
  T^\dagger=\begin{pmatrix}D^t&-B^t\\-C^t&A^t\end{pmatrix}.
\]
Fix $\varepsilon\in\{\pm1\}$ and let $\mathfrak E_\varepsilon=\{T:T^\dagger=\varepsilon T\}$, intersected with
$\{\tr T=0\}$ when $\varepsilon=1$; so $\mathfrak E_{-1}=\fsp$ and $\mathfrak E_1=\Lambda^2_0$.  Let $Q$ be the
space of $n\times n$ matrices $B$ with $B^t=-\varepsilon B$: symmetric if $\varepsilon=-1$,
alternating if $\varepsilon=1$.  Then $\mathfrak E_\varepsilon$ consists of the matrices with $D=\varepsilon
A^t$ and $B,C\in Q$, and with $\tr A=0$ when $\varepsilon=1$.  This gives the two dimensions,
$n^2+n(n+1)$ and $n^2-1+n(n-1)$.  For $g\in G$ we have $g^\dagger=g^{-1}$, so
$(gTg^{-1})^\dagger=gT^\dagger g^{-1}$.  Since moreover $\tr T^\dagger=\tr T$, the three summands of
$T=\frac{\tr T}{2n}+\frac{T-T^\dagger}2+\bigl(\frac{T+T^\dagger}2-\frac{\tr T}{2n}\bigr)$ are
$G$-submodules.  The sum is direct, since $1+n(2n+1)+(2n^2-n-1)=4n^2$.

\emph{Elements of $G$.}  For $g\in\GL_n(k)$ and symmetric $s$, the matrices
\[
  m(g)=\begin{pmatrix}g&0\\0&g^{-t}\end{pmatrix},\qquad
  u(s)=\begin{pmatrix}1&s\\0&1\end{pmatrix},\qquad
  v(s)=\begin{pmatrix}1&0\\s&1\end{pmatrix}
\]
satisfy $x^\dagger=x^{-1}$, so they lie in $G$.  Writing $\beta(B)=\left(\begin{smallmatrix}0&B\\0&0\end{smallmatrix}\right)$, one has
$m(g)\beta(B)m(g)^{-1}=\beta(gBg^t)$, and
\[
  u(s)\,T\,u(s)^{-1}=\begin{pmatrix}A+sC&B+sD-As-sCs\\C&D-Cs\end{pmatrix},\qquad
  v(s)\,\beta(B)\,v(s)^{-1}=\begin{pmatrix}-Bs&B\\-sBs&sB\end{pmatrix}.
\]

Let $W\subset\mathfrak E_\varepsilon$ be a nonzero $G$-submodule.  We show $W=\mathfrak E_\varepsilon$.

\emph{(a) $W$ meets $\beta(Q)$.}  The operators $N_s=\Ad(u(s))-1$ on $W$ commute, since
$u(s)u(s')=u(s+s')$.  They are nilpotent: $\Ad(u(s))$ is the product of the commuting operators of
left multiplication by $u(s)$ and right multiplication by $u(-s)$, both of the form $1+$(square-zero).
Their common kernel is nonzero: choose finitely many $N_{s_1},\dots,N_{s_r}$ spanning the span of
all $N_s$; $\ker N_{s_1}\neq0$ is stable under the others, and we induct.  A vector $T$ of this
kernel satisfies $sC=0$ for all $s$, so $C=0$, and then $As=s\,\varepsilon A^t$ for all symmetric
$s$.  Taking $s=1$ gives $A=\varepsilon A^t$, so $A$ commutes with every symmetric matrix, in
particular with the $E_{ii}$ and the $E_{ij}+E_{ji}$; hence $A=c\cdot1$.  Then $c=0$: if
$\varepsilon=-1$ because $A=-A^t$, and if $\varepsilon=1$ because $\tr A=0$.  So
$0\neq T\in W\cap\beta(Q)$.

\emph{(b) $W\supset\beta(Q)$.}  The space $U=\{B:\beta(B)\in W\}$ is nonzero and stable under
$B\mapsto gBg^t$ for $g\in\GL_n(k)$.  Its natural basis vectors are $q_{ij}=E_{ij}-\varepsilon E_{ji}$
for $i<j$, together with $q_{ii}=E_{ii}$ when $\varepsilon=-1$.  For $g=\mathrm{diag}(t_1,\dots,t_n)$
they are eigenvectors with eigenvalues $t_it_j$.  Choosing $t_i=2^{2^i}$ makes these eigenvalues
distinct for distinct pairs, so $U$ is spanned by the $q_{ij}$ it contains, and it contains one.
Permutation matrices carry $q_{ij}$ to $\pm q_{\sigma(i)\sigma(j)}$.  This gives $U=Q$ if
$\varepsilon=1$.  If $\varepsilon=-1$, there are two cases, with $i\neq j$:
\begin{itemize}
\item If $U\ni E_{ii}$, then $g=1+E_{ji}$ gives $gE_{ii}g^t=E_{ii}+E_{ij}+E_{ji}+E_{jj}$; so
  $q_{ij}\in U$ by the eigenvalue argument, and $U=Q$.
\item If $U\ni q_{ij}$, then $g=1+E_{ij}$ gives $gq_{ij}g^t=q_{ij}+2E_{ii}$, so $E_{ii}\in U$, and we
  are in the first case.
\end{itemize}

\emph{(c) $W=\mathfrak E_\varepsilon$.}  For $B\in Q$, symmetric $s$ and $c\in k$, the matrix
$v(cs)\beta(B)v(cs)^{-1}$ lies in $W$.  It is a polynomial in $c$; since $k$ is infinite, its
coefficients lie in $W$:
\[
  \begin{pmatrix}-Bs&0\\0&sB\end{pmatrix}\in W,\qquad\begin{pmatrix}0&0\\-sBs&0\end{pmatrix}\in W .
\]
The products $Bs$ span the admissible $A$-blocks:
\begin{itemize}
\item for $\varepsilon=-1$, $(E_{ij}+E_{ji})E_{jj}=E_{ij}$ ($i\neq j$) and $E_{ii}E_{ii}=E_{ii}$, which
  give all of $M_n(k)$;
\item for $\varepsilon=1$, $(E_{ij}-E_{ji})E_{jj}=E_{ij}$ and $(E_{ij}-E_{ji})(E_{ij}+E_{ji})=E_{ii}-E_{jj}$,
  which give all traceless matrices.
\end{itemize}
Taking $s=1$, the products $sBs$ give all of $Q$.  So $W$ contains the $A$-, $B$- and $C$-parts of
$\mathfrak E_\varepsilon$, and $W=\mathfrak E_\varepsilon$.
\end{proof}

\subsection{Arrows and polarized lifts}
\label{sec:42.4}

\emph{Cayley arrows.}  Let $Y_0\in p\End(C_B)$ with $Y_0^\dagger=-Y_0$.  Then $1+Y_0$ is invertible
in $\mathscr S$: $(1+Y_0)^\dagger(1+Y_0)=1+Y_0^\dagger Y_0$, and if $(1+Y_0^\dagger Y_0)z=0$ then
$\tr(z^\dagger z)+\tr((Y_0z)^\dagger Y_0z)=0$, so $z=0$ by positivity.  The series
$\sum(\mp Y_0)^n$ converges on $C_B[p^\infty]$, so $1\pm Y_0$ is invertible there and
$c=\deg(1+Y_0)$ is prime to $p$; since $\ker(1+Y_0)$ has order $c$, $c(1+Y_0)^{-1}\in\End(C_B)$.
Put
\[
  a=(1-Y_0)\cdot c(1+Y_0)^{-1}\in\End(C_B).
\]
Then $u=(1-Y_0)(1+Y_0)^{-1}$ satisfies $u^\dagger u=1$, so $a^\dagger a=c^2$, conjugation by $a$
equals conjugation by $u\in\mathbf U(\Q)$, and $\deg a=c^8$, prime to $p$: indeed
$\deg(1-Y_0)=\deg(1+Y_0^\dagger)=c$ and $\deg c(1+Y_0)^{-1}=c^8/c$.  The skew elements of
$p\End(C_B)$ form a lattice in $\Lie\mathbf U$, which is Zariski dense, and the Cayley map
$Y_0\mapsto(1-Y_0)(1+Y_0)^{-1}$ is a birational isomorphism from $\Lie\mathbf U$ onto the open
subset $\{1+u\ \text{invertible}\}$ of $\mathbf U$, with inverse $u\mapsto(1-u)(1+u)^{-1}$.  So the
conjugation operators of such $a$ are Zariski dense in $\Ad(\mathbf U_k)$.

\emph{The finite list.}  Let $\fA\subset\End(\End(V_{\rm sp}\otimes k))$ be the span of
$\Ad(\mathbf U_k)$; it is finite dimensional, so we may fix finitely many arrows $a_1=1,
a_2,\dots,a_n$ of this form whose conjugations $T\mapsto a_j^{-1}Ta_j$ span $\fA$.

\emph{Lifts.}  Fix a number field $F$, Galois over $\Q$ and unramified at the place $v_0$ above $p$
induced by $k_0\hookrightarrow\Cp$, over which $\fM$, $\kappa$ and all models are defined, and whose
residue field at $v_0$ contains a finite field over which all endomorphisms of $C\times C'$ are defined.
Such a field exists.  Let $H'$ be the field of Lemma~\ref{lem:42.1}, which is Galois over $\Q$ and in which $p$
is unramified, let $g\ge1$ be such that all endomorphisms of $C\times C'$ are defined over $\F_{p^g}$, and put
$F=H'(\zeta_{p^g-1})$, the compositum of $H'$ and $\Q(\zeta_{p^g-1})$.  Both fields are Galois over $\Q$ and
unramified at $p$, so $F$ is Galois over $\Q$ and $p$ is unramified in $F$; in particular $F$ is unramified at
$v_0$.  The residue field of $F$ at $v_0$ contains that of $\Q(\zeta_{p^g-1})$ at the place below $v_0$, which
is $\F_p(\zeta_{p^g-1})=\F_{p^g}$.  The $1$-motive $M$, its marks and the model of $E$ are defined over $\Q$
and over $\Z_{(p)}$ (\S\S\ref{sec:40.2}--\ref{sec:40.4}), and $E'$, its good model at $v'$ and $\kappa$ are
defined over $H'\subseteq F$ (Lemma~\ref{lem:42.1}); so $\fM$, $\kappa$ and all models are defined over $F$.  For
each $j$ let $n_j=\deg a_j$ and $\widehat a_j=n_ja_j^{-1}\in\End(C_B)$, with kernel in
$C_B[n_j]$, of order prime to $p$.  Lift $\ker\widehat a_j$ to a finite \'etale subgroup
$\widehat G_j\subset B[n_j]$ over the local ring, which is possible since prime-to-$p$ torsion
reduces isomorphically; put $B_j=B/\widehat G_j$ and let $\phi_j\colon B_j\to B$ be the isogeny with
$\phi_j\circ(B\to B_j)=[n_j]$.  Identify the special fibre of $B_j$ with $C_B$ through
$\widehat a_j$; this is the \emph{marking} of $B_j$.  The reduction $\bar\phi_j$ satisfies
$\bar\phi_j\widehat a_j=n_j=a_j\widehat a_j$, so $\bar\phi_j=a_j$.  The abelian varieties $B_j$ have
good reduction, being isogenous to $B$ \cite[\S1, Corollary~2]{ST68}, and $\phi_j$ extends over the
local ring by the N\'eron property \cite[\S1.2]{BLR90}.  The polarization
$\mu_j=\phi_j^\vee\lambda_B\phi_j$ reduces to $a_j^\vee\lambda_{C_B}a_j=\lambda_{C_B}a_j^\dagger
a_j=c_j^2\lambda_{C_B}$, so its restriction to the finite \'etale group $B_j[c_j^2]$ vanishes on
the special fibre, hence vanishes, and $\mu_j=\lambda_j\circ[c_j^2]$ for a polarization $\lambda_j$.
Since $\deg\mu_j=(\deg\phi_j)^2=c_j^{16}=\deg[c_j^2]$ on a fourfold, $\lambda_j$ is principal, and
under the marking it reduces to $\lambda_{C_B}$.  Choose a full level structure of level at least
three and prime to $p$ on $B$, and give $B_j$ the level structure whose reduction is the
reduction of that of $B$ transported through the marking; it exists and is unique because
prime-to-$p$ torsion is finite \'etale.  Then $(B,\lambda_B)$ and $(B_j,\lambda_j)$ with these
level structures are two sections of the smooth fine moduli scheme of principally polarized
abelian fourfolds with level \cite[Theorems~2.4 and~2.6]{Kar24} through one closed point of its
special fibre; an affine open neighbourhood of that point contains both sections, since open sets
are stable under generization, and provides, after a finite extension of $F$ unramified at $v_0$,
a smooth affine family containing both, with the marking as the canonical identification of the
special fibres.  We fix the algebraic Lie frames of the $B_j$ over $F$, after this extension; so the
matrices $D_j$ of \S\ref{sec:43.6} have entries in $F$.

\begin{remark}\label{rem:42.5}
Arrows that preserve the decomposition of $C_B$ into the factors $C$ and $C'$ do not suffice.
Their conjugations fix the projection $e\in\mathscr S$ onto the $C$-factors, so every element of
their span sends $e$ to a multiple of $e$, while the trivial projection $T\mapsto(\tr T/8)\cdot1$
used below sends $e$ to $\tfrac12\cdot1$.  This is why the lifts $B_j$ are principally polarized
abelian fourfolds and not products of elliptic curves.
\end{remark}

\subsection{The pure inputs}
\label{sec:42.5}

The following tensors of the graded packet are realizations of algebraic morphisms: the
projections onto the factors $E$, $E'$ and onto the two copies; the copy maps; $\kappa$; the
product polarization; and, on the blocks $T_B$ and $Y_\Q$, the identification
$T_B\cong(\wedge^2V_E)^r$ by the Weil pairing and the basis vectors of $Y_\Q$, as morphisms from the unit
object.
We call them the \emph{generic tensors}.  Their common stabilizer in the group of the graded
object is $R_\fM$: commuting with the projections and $\kappa$ forces a duplicated pair $(g,t)$,
and preserving the pairing up to a common multiplier forces $\det g=\Nm t$.  No Hodge-theoretic
input beyond these morphisms is needed.

\emph{Frames.}  The conditions that a frame give the generic tensors prescribed rational matrices
define a torsor under $R_\fM$ over the field of definition of the realization.  For the rational
Betti realization we fix such a frame; the torsors for the algebraic de Rham realization and for
the special realization have points over $\C$, respectively over finite extensions of $\Q_p$, by
the comparison isomorphisms, hence over $k_0$, since $R_\fM$ is connected and smooth and
$k_0$ is algebraically closed.  In fact each of these torsors has a point over its field of definition:
the map $(g,t)\mapsto t$ is a surjection of $R_\fM$ onto $T_{K'}$ with kernel $\SL_2$, and
$H^1(k,\SL_2)$ and $H^1(k,T_{K'})=H^1(k\otimes_\Q K',\Gm)$ are trivial for every field $k$ of
characteristic $0$, by Hilbert's Theorem~90 and Shapiro's lemma, so $H^1(k,R_\fM)$ is trivial.  We take
the de Rham frame over the Galois field $F$ fixed in the paragraph \emph{Lifts} of
\S\ref{sec:42.4}, over which $\fM$ is defined (every later extension of $F$ contains it), and $F_s=K'$, which splits $\mathscr S$ because $K'$ is a maximal subfield of
$B_{p,\infty}$; the special frame is then over $K'$.  For the special realization we use, over a finite extension of
the base containing a field $F_s\subset k_0$ that splits $\mathscr S$, the identification of
$V_{\rm sp}$ with the simple module of $\mathscr S\otimes F_s\cong M_8(F_s)$, unique up to a
scalar, so that every $a\in\mathscr S$ has an algebraic matrix.  The comparison of Berthelot and
Ogus is natural for homomorphisms of abelian schemes over the ring of integers of a $p$-adic field
\cite{BO83}, \cite[proof of Corollary~11.6]{IIK21}, and it multiplies the product polarization by a
scalar $\mu_B\in\Cp^\times$ (Lemma~\ref{lem:42.6} below), so in these frames the graded
comparison
\[
  x_\gr\colon\gr^W\Lie\fM^\nat\otimes\Cp\to\gr^W V^{\rm sp}_\fM\otimes\Cp
\]
lies in $R_\fM(\Cp)$; on $V$ it is the covariant comparison $c_B$ of $B$ over $W(k_{v_0})$, the ring
of integers of $F_{v_0}$, on $T_B$ the scalar by which that comparison multiplies the polarization, and on $Y$ the
identity.
Indeed, by naturality the $V$-block commutes with the rational matrices of the projections, the copy
maps and $\kappa$, so it is a duplicated pair $(g,t)$ with $t\in T_{K'}(\Cp)$.  The de Rham realization
of the product polarization is $\Omega_\dR$ up to the fixed comparison of the Tate objects
(\S\ref{sec:41.3}), on the $E$- and the $E'$-blocks alike; so by Lemma~\ref{lem:42.6} the
$V$-block multiplies the matrix of the polarization by one scalar $\mu_x$, a fixed multiple of $\mu_B$,
and the $T_B$-block is $\mu_x$.  Every $2\times2$ block $M$ satisfies $M^{t}JM=(\det M)J$, and
$\det t=\Nm t$ on the rank-one $K'$-module $V_{E'}$; so $\det g=\mu_x=\Nm t$ and $x_\gr\in R_\fM(\Cp)$.

\begin{lemma}\label{lem:42.6}
Write $B=X_1\times X_2\times X_3\times X_4$ with factors $E,E',E,E'$, each with the principal
polarization $\lambda_{X_i}=\phi_{\cO_{X_i}(O)}$ of \S\ref{sec:40.3}.  Let
$c_B\colon\Lie B^\nat\otimes\Cp\to V_{\rm sp}\otimes\Cp$ be the covariant comparison of Berthelot and
Ogus of $B$ over $W(k_{v_0})$, the ring of integers of $F_{v_0}$.  Let $\Omega_\dR$ be the de Rham form of the product polarization: on
$\Lie B^\nat=\bigoplus_i\Lie X_i^\nat$, the orthogonal sum of the forms $\psi_{X_i}(v,\lambda_{X_i}v')$,
where $\psi_X$ is the mixed curvature of \S\ref{sec:40.4} for the elliptic curve $X$.  Let
$\Omega_{\rm sp}$ be as in \S\ref{sec:42.3}.  Then there is $\mu_B\in\Cp^\times$ with
\[
  \Omega_{\rm sp}(c_Bv,c_Bv')=\mu_B\,\Omega_\dR(v,v')\qquad(v,v'\in\Lie B^\nat\otimes\Cp).
\]
\end{lemma}

\begin{proof}
\emph{Set-up.}  Let $W=W(k_{v_0})$, which is the ring of integers of $F_{v_0}$ since $v_0$ is
unramified, and $\breve K=W[1/p]=F_{v_0}$; $c_B$ is the comparison of $B$ over $W$, extended to $\Cp$.
  For a smooth projective $W$-scheme $\cX$, put
$H^n_\dR(\cX)=H^n_\dR(\cX_{\breve K}/\breve K)$ and
$H^n_{\rm cr}(\cX)=H^n_\crys(\cX_{k_{v_0}}/W)\otimes_W\breve K$, and let
$\beta_\cX\colon H^n_{\rm cr}(\cX)\to H^n_\dR(\cX)$ be the isomorphism of Berthelot and Ogus.  By
\cite[\S11 and proof of Corollary~11.6, p.~62]{IIK21} (there $k=k_{v_0}$, which is perfect, and $K=\breve K$), $\beta$ has
three properties:
\begin{itemize}
\item it is functorial for pull-back by morphisms of $W$-schemes;
\item it is compatible with cup products;
\item it maps $c_1^\crys(\cL_{k_{v_0}})$ to $c_1^\dR(\cL_{\breve K})$ for every line bundle $\cL$ on
  $\cX$.
\end{itemize}
Here $c_1^\crys$ is the crystalline first Chern class of Berthelot--Illusie, the boundary of
$1\to1+\mathcal J_{X/W}\to\cO^*_{X/W}\to u^{-1}\cO_X^*\to1$ followed by the logarithm
\cite[\S5.2 with $m=0$]{Pet03}, and $c_1^\dR$ is the $d\log$ class \cite[Tag~0FLE]{Stacks}, which is the
class $\mathrm{ch}_\dR$ of \cite[Proposition~11.2]{IIK21}.
Put $H_1=(H^1)^\vee$, and write $\langle\ ,\ \rangle$ for the evaluation of $H_1\otimes H_1$ on
$H^1\otimes H^1$.  The covariant comparison is the transpose $\beta^t\colon H_1^\dR\to H_1^{\rm cr}$,
extended to $\Cp$.  Here $H_1^{\rm cr}(B)=V_{\rm sp}$, and
$\Lie X^\nat=H^1_\dR(X)^\vee$ by \cite[Proposition~2.7]{FM22}, which is
\cite[Theorem~2.2(i)]{Col98} (\S\ref{sec:40.2}).

\emph{Chern forms.}  Let $\cA$ be $B$ or one of the $X_i$.  Put $\cL_{X_i}=\cO_{X_i}(O)$ and
$\cL_B=\bigotimes_ip_i^*\cL_{X_i}$, where $p_i\colon B\to X_i$ is the projection; then
$\phi_{\cL_B}=\prod_i\lambda_{X_i}$ is the product principal polarization.  On $\cA\times\cA$ put
\[
  \cL_\cA^\Delta=m^*\cL_\cA\otimes\pr_1^*\cL_\cA^{-1}\otimes\pr_2^*\cL_\cA^{-1}.
\]
The K\"unneth map $x\otimes y\mapsto\pr_1^*x\cup\pr_2^*y$, from $\bigoplus_{a+b=n}H^a(\cA)\otimes
H^b(\cA)$ to $H^n(\cA\times\cA)$, is an isomorphism in both theories:
\begin{itemize}
\item for $H_\dR$ by \cite[Tag~0FMB]{Stacks};
\item for $H_{\rm cr}$ because $\beta_{\cA\times\cA}$ carries it to the de Rham K\"unneth map,
  $\beta$ being compatible with $\pr_1^*$, $\pr_2^*$ and cup products.
\end{itemize}
For $H\in\{H_\dR,H_{\rm cr}\}$ let $\tau_H(\cA)\in H^1(\cA)\otimes H^1(\cA)$ be the $(1,1)$-component
of $c_1^H(\cL^\Delta_\cA)$, and put $\langle v,v'\rangle^H_\cA=\langle v\otimes v',\tau_H(\cA)\rangle$
for $v,v'\in H_1(\cA)$.  Pull-back along a product $f\times g$ carries $\pr_1^*x\cup\pr_2^*y$ to
$\pr_1^*f^*x\cup\pr_2^*g^*y$, since pull-back is a ring map \cite[Tags~0FPJ and~0FPN]{Stacks}; so
it acts on $(1,1)$-components as $f^*\otimes g^*$.

\emph{Step 1: the comparison preserves the Chern form.}  The formation of $\cL^\Delta_B$ commutes
with restriction to the fibres.  So $\beta_{B\times B}$ maps $c_1^\crys(\cL^\Delta_{C_B})$ to
$c_1^\dR(\cL^\Delta_{B_{\breve K}})$, and the crystalline K\"unneth decomposition to the de Rham one.
Hence $(\beta_B\otimes\beta_B)\,\tau_{\rm cr}(B)=\tau_\dR(B)$, that is,
\begin{equation}\label{eq:42.2}
  \langle c_Bv,c_Bv'\rangle^{\rm cr}_B=\langle v,v'\rangle^\dR_B\qquad(v,v'\in\Lie B^\nat\otimes\Cp).
\end{equation}

\emph{Step 2: the de Rham Chern form is $\pm\Omega_\dR$.}  The group law and the projections of $B$
are those of its factors, so $\cL^\Delta_B\cong\bigotimes_i\pi_i^*\cL^\Delta_{X_i}$ with
$\pi_i=p_i\times p_i$.  The class $c_1^\dR$ is additive and commutes with pull-back
\cite[Tag~0FLE and Lemma~0FMD]{Stacks}, so $\tau_\dR(B)=\sum_i(p_i^*\otimes p_i^*)\,\tau_\dR(X_i)$ and
\[
  \langle v,v'\rangle^\dR_B=\sum_i\langle p_{i*}v,p_{i*}v'\rangle^\dR_{X_i},
\]
an orthogonal sum.  Now let $X$ be one of the $X_i$, put $\lambda=\lambda_X$, and let $\cP$ be the
Poincar\'e bundle on $X\times X^\vee$.  Extend scalars to an algebraic closure of $\breve K$; this
does not change the forms, by \cite[Tags~0FM0 and~0FMD]{Stacks}, and $\cP$ stays the
Poincar\'e bundle \cite[I, Remark~8.7(b)]{Mil08}.  There
$(1\times\lambda)^*\cP\cong\cL^\Delta_X$ \cite[I, \S8, pp.~39--40]{Mil08}.  So
$\tau_\dR(X)=(1\otimes\lambda^*)\,\tau_\dR(\cP)$, where $\tau_\dR(\cP)\in H^1_\dR(X)\otimes
H^1_\dR(X^\vee)$ is the $(1,1)$-component of $c_1^\dR(\cP)$, and
$\langle v,v'\rangle^\dR_X=\langle v\otimes\lambda v',\tau_\dR(\cP)\rangle$, where $\lambda$ also
denotes $\Lie\lambda^\nat$ (the identification $\Lie X^\nat=H^1_\dR(X)^\vee$ is natural for homomorphisms
\cite[Proposition~2.7]{FM22}).
By Coleman's theorem \cite[Theorem~1.1]{Col98}, valid over every base flat
over $\Z$, the pairing of $\Lie X^\nat$ with $\Lie(X^\vee)^\nat$ defined by $\tau_\dR(\cP)$ is the
pairing defined by the curvature of the canonical connection of \cite[10.2.7]{Del74} on the
pull-back of $\cP$ to $X^\nat\times(X^\vee)^\nat$.  Up to a sign, that curvature pairing is $\psi_X$.
Apply \cite[Theorem~1.1]{Col98} with $A=X^\vee$, so that $\hat A=X$ and the Poincar\'e bundle of
$\hat A\times A$ is $\cP$ \cite[I, Theorem~8.9]{Mil08}.  The remaining sign $\epsilon\in\{\pm1\}$
compares fixed constructions, each applied in the same way to every abelian scheme and compatible with
base change: the $d\log$ Chern class, Deligne's canonical connection normalized as in
\S\ref{sec:40.4}, and the identification of $\Lie X^\nat$ with $H^1_\dR(X)^\vee$.  All the $X_i$
are elliptic curves, fibres of one family of elliptic curves over a connected base over
$\overline{\breve K}$, so $\epsilon$ is the same for every $X_i$.  So $\langle v,v'\rangle^\dR_X=\epsilon\,\psi_X(v,\lambda_Xv')$, and summing over
the factors,
\begin{equation}\label{eq:42.3}
  \langle v,v'\rangle^\dR_B=\epsilon\,\Omega_\dR(v,v') .
\end{equation}

\emph{Step 3: the crystalline Chern form has adjoint $\dagger$.}  Put
$\Omega^0(x,y)=\langle x,y\rangle^{\rm cr}_B$ for $x,y\in V_{\rm sp}\otimes\breve K$.  Let
$\cL_0=\cL_B|_{C_B}$; then $\lambda_0=\phi_{\cL_0}$ is the product principal polarization of $C_B$.  Let
$\cP_0$ be the Poincar\'e bundle on $C_B\times C_B^\vee$.  For $a\in\End(C_B)$ the Rosati image is
$a^\dagger=\lambda_0^{-1}a^\vee\lambda_0\in\End(C_B)$ \cite[I, \S14, p.~61]{Mil08}, which lies in
$\End(C_B)$ because $\lambda_0$ is an isomorphism; so $a^\vee\lambda_0=\lambda_0a^\dagger$.  We use two
facts over $k_{v_0}$:
\begin{itemize}
\item $(1\times\lambda_0)^*\cP_0\cong\cL^\Delta_{C_B}$ \cite[I, \S8, p.~40]{Mil08};
\item $(a\times1)^*\cP_0\cong(1\times a^\vee)^*\cP_0$ on $C_B\times C_B^\vee$, the definition of
  $a^\vee$ \cite[I, \S9, p.~41]{Mil08}.
\end{itemize}
They give
\[
  (a\times1)^*\cL^\Delta_{C_B}\cong(1\times\lambda_0)^*(a\times1)^*\cP_0
  \cong(1\times a^\vee\lambda_0)^*\cP_0=(1\times a^\dagger)^*(1\times\lambda_0)^*\cP_0
  \cong(1\times a^\dagger)^*\cL^\Delta_{C_B}.
\]
The crystalline first Chern class commutes with pull-back by morphisms of $k_{v_0}$-schemes
\cite[Proposition~5.10, with $m=0$; Remarque~5.6]{Pet03}.  Hence
$(a^*\otimes1)\,\tau_{\rm cr}(B)=(1\otimes a^{\dagger*})\,\tau_{\rm cr}(B)$.  Evaluating at $x\otimes y$
gives $\Omega^0(ax,y)=\Omega^0(x,a^\dagger y)$ for $a\in\End(C_B)$, and by linearity for all
$a\in\mathscr S$.

\emph{Step 4: comparison with $\Omega_{\rm sp}$.}  The form $\Omega_{\rm sp}$ is nondegenerate, so
$\Omega^0(x,y)=\Omega_{\rm sp}(x,Ty)$ for a unique $T\in\End(V_{\rm sp}\otimes\Cp)$.  Since
$\Omega_{\rm sp}$ has adjoint $\dagger$, Step 3 gives, for $a\in\mathscr S$,
\[
  \Omega_{\rm sp}(x,Ta^\dagger y)=\Omega^0(x,a^\dagger y)=\Omega^0(ax,y)=\Omega_{\rm sp}(ax,Ty)
  =\Omega_{\rm sp}(x,a^\dagger Ty).
\]
So $T$ commutes with $\mathscr S\otimes\Cp=\End(V_{\rm sp}\otimes\Cp)$ (\S\ref{sec:42.3}) and is
a scalar $\nu$.  By \eqref{eq:42.2} and \eqref{eq:42.3},
$\nu\,\Omega_{\rm sp}(c_Bv,c_Bv')=\Omega^0(c_Bv,c_Bv')=\epsilon\,\Omega_\dR(v,v')$.  The right side
is not identically zero, so $\nu\neq0$, and $\mu_B=\epsilon/\nu$.
\end{proof}

\emph{Conjugators.}  Let $F_0\subset F$ be the Galois closure over $\Q$ of the field generated by $K'$
and the entries of the de Rham frame; it contains the entries of the matrices of $a_1,\dots,a_n$ in the
special frame, of the eigenvectors $\xi,\xi'$ of \S\ref{sec:45.1} and of the coefficients
$\theta$ of Lemma~\ref{lem:45.1}, all of which lie in $K'$ (the $\theta$ solve a linear system over
$K'$).  Let $\Gamma=\Gal(F_0/\Q)$ and $r_\Gamma=|\Gamma|$.  For $\gamma\in\Gamma$,
applying $\gamma$ to the matrices of $\mathscr S\otimes F_0$ is a second unital representation of
$\mathscr S\otimes F_0\cong M_8(F_0)$ on $F_0^8$, so by the Skolem--Noether theorem there is
$R\in\GL_8(F_0)$, unique up to $F_0^\times$, with $\gamma(\bar a)=R\bar aR^{-1}$ for all $a$.  The
generic endomorphisms have rational matrices, so $R$ commutes with them; hence $R$ is a duplicated
pair $(r_E,r_{E'})$ with $r_{E'}\in T_{K'}(F_0)$.  The form $\Omega_{\rm sp}$ has rational matrix and
adjoint $\dagger$ in both representations, so $\Omega_{\rm sp}(R\cdot,R\cdot)$ defines the same
involution of $M_8(F_0)$ as $\Omega_{\rm sp}$, hence equals $\mu\Omega_{\rm sp}$, and $\det r_E=\mu=\Nm
r_{E'}$.  Put $R_\gamma=(\mu,R,1)\in R_\fM(F_0)$.  Then $\gamma(\bar a)=R_\gamma\bar aR_\gamma^{-1}$
for every $\bar a=\mathrm{diag}(1,a,1)$, and $\gamma H_\fM=H_\fM=R_\gamma H_\fM R_\gamma^{-1}$, since
$H_\fM$ is defined over $\Q$ and central.  The conjugators satisfy $R_{\gamma\delta}\in
F_0^\times\gamma(R_\delta)R_\gamma$, by uniqueness.

\emph{Simultaneous conjugacy modulo $\ell$.}  Let $\ell$ be a large prime that splits completely in
$F_0$, and $v$ a place of a division field above $v_0$.  The algebra $\End(C_B)\otimes\Flbar\cong
M_8(\Flbar)$ acts on $C_B[\ell]$, which reduction at $v$ identifies with $B[\ell]$, and through the
integral Betti marking with $\F_\ell^8$; the reduction of the special model is a second unital
homomorphism.  Both are isomorphisms of the simple algebra $M_8(\Flbar)$, so by Skolem--Noether
they are conjugate by some $C\in\GL_8(\Flbar)$.  The generic endomorphisms act on $B[\ell]$ by
their integral Betti matrices modulo $\ell$, which equal their model matrices, so $C$ commutes with
them; the Weil pairing is the reduction of $\Omega_{\rm sp}$, so the argument of the previous
paragraph modulo $\ell$ gives $C\in R_\fM(\Flbar)|_V$.  Put $C_\gr=(\mu_C,C,1)\in R_\fM(\Flbar)$; it
depends on $v$.

\emph{Other embeddings.}  For a complex embedding $\sigma$ of $F$, the transporter from the
labelled generic Betti tensors of $B$ to those of $B^\sigma$ is an $R_\fM$-torsor with a
$\overline{\Q}_\ell$-point, because $\sigma$ carries the cycle classes of the generic morphisms to
those of their conjugates in \'etale cohomology; so it has a point $J_\sigma$ over $\Q$, since
$H^1(\Q,R_\fM)$ is trivial.  All these
choices are fixed before the auxiliary prime and the levels.

\section{The comparison of the marked packet}
\label{sec:43}

\subsection{The special splitting}
\label{sec:43.1}

Over $\Fpbar$ the reduction $\fM_s$ of $\fM$ splits.  The classes of the torus extensions and the
marks are points over finite fields, hence torsion: a pushout by $[m]$ on the torus kills the
extension classes, and then a multiplication $[n]$ on the lattice kills the marks.  Inverting these
two arrows up to isogeny and composing with the identity of the split target gives an isomorphism
up to isogeny
\[
  \epsilon\colon\fM_s\xrightarrow{\ \sim\ }\gr^W\fM_s
\]
inducing the identity on the graded pieces.  Between the pure pieces of distinct weights of these
$1$-motives there are no nonzero homomorphisms (a homomorphism from an abelian variety to a torus,
or from a torus or a lattice to an abelian variety, over $\Fpbar$, is zero), so $\epsilon$ is
unique and natural for all morphisms, and compatible with Cartier duality.  The integers $m,n$ may
be divisible by $p$; they are fixed.

\subsection{The logarithmic splitting}
\label{sec:43.2}

We work with $M$; on the summands $[0\to E']$ everything below is the identity.  Let
$\check M=M^\vee$, with the lifts $Q_j^\nat$ of its abelian points and the lifts $P_i^\nat$ that
determine its torus forms $\theta'_i$, as in \S\ref{sec:40.4}.  On the universal extensions
of $M$ and $\check M$, with coordinates $(w,v,y)$ and $(w',v',y')$, the canonical connection of the
Poincar\'e biextension of the two $1$-motives is
\begin{equation}\label{eq:43.1}
  \widetilde\Theta=\Theta-\sum_jy'_j\theta_j-\sum_iy_i\theta'_i ,
\end{equation}
because the two partial addition laws are horizontal for it, the added terms being biadditive,
and on restriction to a marked lattice vector in one variable the tautological rigidification
pulls $\Theta$ back to exactly the corresponding form $\theta_j$ or $\theta'_i$, which the added
term cancels; by the uniqueness statement \cite[10.2.7.4]{Del74} this is the canonical connection.
The forms $\theta$ are closed, so its curvature is
\begin{equation}\label{eq:43.2}
  \cD\bigl((w,v,y),(w',v',y')\bigr)=\psi(v,v')+y'^tw-y^tw' ,
\end{equation}
the opposite of the de Rham form of the Cartier pairing in Deligne's normalization, which is defined
as the opposite of the curvature \cite[10.2.7.4--10.2.9]{Del74}, \cite[Proposition~3.9 and
Remark~4.5]{Ber09}.

\emph{Horizontal sections.}  For $l\in\Lie E^\nat\otimes\Q_p$ and $l'\in\Lie(E^\vee)^\nat\otimes\Q_p$
in a small disc, let $s_{12}(l,l')$ be the section of the Poincar\'e torsor over
$(\exp l,\exp l')$ obtained by moving first along the first factor with $l'=0$ and then
horizontally in the second variable, and $s_{21}(l,l')$ the section obtained in the opposite
order.  The horizontal lift at fixed first point is the group exponential, in the extension of the
second variable, of the projected Lie vector with invariant torus coordinate zero
\cite[(12.1)--(12.3)]{FW26}; these are analytic germs in both arguments, and in characteristic
zero a power series with zero derivative and given initial value is unique, at every prime,
including $p=2$.  The curvature is constant in logarithmic coordinates, and
\begin{equation}\label{eq:43.3}
  s_{12}^*\Theta=-\psi(dl,l'),\qquad s_{21}^*\Theta=\psi(l,dl'),\qquad
  \log\bigl(s_{21}/s_{12}\bigr)=\psi(l,l'),
\end{equation}
the last by differentiating the scalar ratio and using its value $1$ on the axes.

\begin{lemma}\label{lem:43.1}
If the $L_i$ and $L'_j$ lie in the disc on which $s_{12}$ and $s_{21}$ are defined, then for all $i,j$,
\[
  \mathsf Y_{ji}=\log\bigl(R_{ij}/s_{21}(L_i,L'_j)\bigr),\qquad
  \mathsf Y'_{ij}:=\theta'_i\bigl(\log\check u(e'_j)\bigr)=\log\bigl(R_{ij}/s_{12}(L_i,L'_j)\bigr)
  =\mathsf Y_{ji}+\psi(L_i,L'_j),
\]
where $L'_j=\log Q_j^\nat=\lambda L_j$.  The identity $\mathsf Y'_{ij}=\mathsf Y_{ji}+\psi(L_i,L'_j)$ holds
for all data, since both sides are biadditive under the substitution of the proof.
With symmetric marks, $\mathsf Y'_{ij}=\mathsf Y_{ij}$, and
hence
\[
  \mathsf Y_{ij}-\mathsf Y_{ji}=\psi(L_i,\lambda L_j).
\]
\end{lemma}

\begin{proof}
By naturality of the logarithm for isogenies (\S\ref{sec:40.1}) and of the universal extension and
Cartier duality, we may replace the torus classes and then the marks by multiples, which scales
the data in the Poincar\'e variables, and compute in a small disc where the logarithms are
inverse to the exponentials.  There $\theta_j$ measures the torus coordinate of a point of $G$
relative to the section that is horizontal in the first variable at $Q_j^\nat$, which is
$s_{21}(\cdot,L'_j)$, so $\mathsf Y_{ji}=\log(R_{ij}/s_{21}(L_i,L'_j))$; in the same way the dual form
$\theta'_i$ measures the dual mark relative to $s_{12}(L_i,\cdot)$.  The last equality is
\eqref{eq:43.3}.  Under the identification $f\colon M\cong\check M$ given by $\lambda$ and the
symmetry of the marks, the dual mark over $(Q_j,P_i)$ is $s(R_{ij})=R_{ji}$, the form $\theta'_i$
corresponds to $\theta_i$ and $L'_j$ to $\lambda L_j$; so $\mathsf Y'_{ij}=\mathsf Y_{ij}$.
\end{proof}

\begin{corollary}\label{cor:43.2}
$g_{ij}=g_{ji}$ for all $i,j$.
\end{corollary}

\begin{proof}
$g_{ij}-g_{ji}=\mathsf Y_{ji}-\mathsf Y_{ij}+\frac12\psi(L_i,\lambda L_j)-\frac12\psi(L_j,\lambda
L_i)=\mathsf Y_{ji}-\mathsf Y_{ij}+\psi(L_i,\lambda L_j)=0$, since $\psi(\cdot,\lambda\cdot)$ is
alternating.
\end{proof}

\emph{The splitting.}  Put $\Psi(v)_j=\psi(v,\lambda L_j)$, let $L$ be the matrix with columns
$L_i$ and $\gamma=\mathsf Y+\Psi L$.  The intrinsic source section of $M$ is
$\delta_M(y)=\log u^\nat(y)$, extended linearly, and the middle section is the unique complement in
weight $\le-1$ orthogonal, for~\eqref{eq:43.2}, to the source section of $\check M$; it exists
because the torus pairs perfectly with the dual source, and it is natural.  In the coordinates of
\S\ref{sec:40.4} the resulting isomorphism from the split to the original Lie algebra and its
inverse are
\begin{equation}\label{eq:43.4}
  S(w,v,y)=\bigl(w-\Psi(v)+\mathsf Yy,\ v+Ly,\ y\bigr),\qquad
  S^{-1}(w,v,y)=\bigl(w+\Psi(v)-\gamma y,\ v-Ly,\ y\bigr),
\end{equation}
as one checks by composing, using $\gamma=\mathsf Y+\Psi L$.  In the order $(T,V,Y)$, $S^{-1}$ is
the matrix~\eqref{eq:41.1} with $a=-L$, $b=\Psi$ and $w+\frac12ba=-\gamma$; so its weight $-2$
coordinate is $-\mathsf Y-\frac12\Psi L$, whose $(j,i)$ entry is $-g_{ij}$.  In particular
$S^{-1}e_i=(-\gamma_{\bullet i},-L_i,e_i)$ and
\begin{equation}\label{eq:43.5}
  S\,e_i=\bigl(\mathsf Y_{\bullet i},\,L_i,\,e_i\bigr).
\end{equation}

\subsection{The point}
\label{sec:43.3}

Extend the de Rham frame of \S\ref{sec:42.5} to $\Lie\fM^\nat$ by the coordinates $(w,v,y)$ of
\S\ref{sec:40.4} on each copy, and define
\[
  x=x_\gr\,S^{-1}\colon\Lie\fM^\nat\otimes\Cp\longrightarrow V^{\rm sp}_\fM\otimes\Cp ,
\]
with $S^{-1}$ acting on the $M$-part of each copy and as the identity on the $E'$-part.

\begin{lemma}\label{lem:43.3}
In these frames, $x\in D_\fM(\Cp)$, and the complex comparison $\Omega_\fM$ of the Betti and de Rham
realizations of $\fM$ lies in $D_\fM(\C)$.
\end{lemma}

\begin{proof}
We check the conditions of Lemma~\ref{lem:42.3}(b).  The map $S^{-1}$ is unipotent upper triangular for
the weight filtration with identity graded part, and $x_\gr\in R_\fM(\Cp)$ acts trivially on
$\gr_0$; both commute with the copy maps, the projections and $\kappa$, since $S^{-1}$ is built
diagonally on the two copies, is the identity on the $E'$-part, and the comparison of Berthelot and
Ogus is natural.  The map $x_\gr$ multiplies the pairing by its multiplier.  By the description of
$D^{\rm ex}$ in the proof of Lemma~\ref{lem:41.2}, an element $n(x,w)$ preserves the de Rham form of
$\mathbb B$ exactly when its weight $-1$ part is a graph and its weight $-2$ part is symmetric; for
$S^{-1}$ the first holds since $b_{-L}(v)_j=\psi(-L_j,\lambda v)=\psi(v,\lambda L_j)=\Psi(v)_j$, and
the second is Corollary~\ref{cor:43.2}.  So $x\in D_\fM(\Cp)$.  For $\Omega_\fM$, Deligne's
comparison is natural for morphisms of $1$-motives, compatible with the Cartier pairing up to the
Tate scalar, respects the weight filtration and is the identity on the lattice
\cite[10.1.8 and~10.2.8]{Del74}; the de Rham frame was chosen so that the generic tensors have the
same matrices as in the Betti frame.  So $\Omega_\fM\in D_\fM(\C)$.
\end{proof}

\emph{The readings.}  By~\eqref{eq:43.5} and $x_\gr e_i=e_i$, $x^{-1}e_i=Sx_\gr^{-1}e_i
=(\mathsf Y_{\bullet i},L_i,e_i)$ in the first copy.  For $a\in\End^0(C)$ let $\bar a^{(1)}$ act as
$a$ on the $C$-factor of the first copy and as the identity elsewhere.  Since $S$ is unipotent
upper triangular, the $V_E$-diagonal block of $x^{-1}\bar a^{(1)}x$ equals that of
$x_\gr^{-1}\bar a^{(1)}x_\gr$, which is $c_E^{-1}ac_E$, the covariant matrix of $a$; it is the
transpose of the de Rham matrix of $a$ in the dual basis, as in \S\ref{sec:5.2}, and
transposition permutes the sixteen entries and carries $\Rep(\cB)$ to $\Rep(\End^0(C))$.
For $T\in D_\fM$ define $\zeta(T)$ to consist of the $V_E$-diagonal blocks of $T^{-1}\bar
b_s^{(1)}T$, transposed, for the basis $b_1,\dots,b_4$; the coordinates of
$T^{-1}e_i=(\mathsf Y(T)_{\bullet i},L(T)_i,e_i)$, written as
$L(T)_i=q(T)_i\,\omega^\vee+t(T)_i\,\eta^\vee$; and
$g(T)_{ij}=\mathsf Y(T)_{ji}+\frac12\psi(L(T)_i,\lambda L(T)_j)$ for $i\le j$.  Then
\[
  \zeta(x)=(z,q,t,g)
\]
if the de Rham frame on $V_E$ is $(\omega^\vee,\eta^\vee)$; for another algebraic frame $\zeta(x)$ differs
from $(z,q,t,g)$ by a change as in Remark~\ref{rem:40.1}, which does not affect
Theorem~\ref{thm:G}.
The map $\zeta$ is regular in the entries of $T$ and in $\det(T)^{-1}$, with fixed algebraic
coefficients.  For $h\in H_\fM$, $\zeta(hT)=\zeta(T)$, because $h$ is central in $R_\fM$, commutes
with every $\bar a^{(1)}$, and fixes $e_i$.

\subsection{Finite labels}
\label{sec:43.4}

Let $N$ be a positive integer prime to $p$ and to a fixed integer $d_0$, divisible by all the fixed
denominators and degrees.  For a $1$-motive $\mathfrak N=[u\colon Y_0\to G_0]$ with good model, its
finite realization is
\begin{equation}\label{eq:43.6}
  \cT_N(\mathfrak N)=\{(a,Q)\in Y_0\times G_0:[N]Q=u(a)\}/\{(Nb,u(b)):b\in Y_0\},
\end{equation}
an extension of $Y_0/NY_0$ by $G_0[N]$; it is finite \'etale over the good model, since $[N]$ is
an \'etale surjection with kernel $G_0[N]$, an extension of the $N$-torsion of the abelian
part by that of the torus.  In integral Betti coordinates a vector $(a,v)$ with $\exp v=u(a)$ maps
to $(a,\exp(v/N))$; this is onto with kernel $N$ times the Betti lattice, compatible with morphisms
and level transitions \cite[10.1.5--10.1.6 and~10.1.10]{Del74}; on the Tate line the Betti
generator corresponds to $\exp(2\pi i/N)$.  The finite pairing is the Weil pairing of the
biextension, which exists over the good model and reduces to the same pairing on the special
fibre \cite[10.2.5--10.2.6]{Del74}.

Fix a place $v$ above $v_0$ of the field generated by the $N$-division points.  Reduction induces
isomorphisms $s_{\fM,v}$ and $s_{\gr,v}$ on~\eqref{eq:43.6} for $\fM$ and for $\gr^W\fM$, since
finite \'etale points specialize bijectively.  Write $\alpha_\fM$ and $\alpha_\gr$ for the Betti
markings, and put
\begin{equation}\label{eq:43.7}
  x_{N,v}=\alpha_\gr^{-1}s_{\gr,v}^{-1}\,\cT_N(\epsilon)\,s_{\fM,v}\,\alpha_\fM ,
\end{equation}
where the rational isogenies in $\epsilon$ act modulo $N$ after clearing their fixed denominators.

\begin{lemma}\label{lem:43.4}
$x_{N,v}$ lies in the unipotent radical of $D_\fM$ over $\Z/N$.
\end{lemma}

\begin{proof}
On each graded quotient $x_{N,v}$ is the identity, by the normalization of $\epsilon$.  It commutes
with the copy maps, the projections and $\kappa$, by naturality of $\epsilon$, of reduction and of
the Betti markings, and it preserves the Weil pairing, since $\epsilon$ is compatible with Cartier
duality and the pairing reduces.  The conditions of Lemma~\ref{lem:42.3}(b) are polynomial equations
with coefficients in $\Z[1/d_0]$, and the computation of $D^{\rm ex}$ in the proof of
Lemma~\ref{lem:41.2} uses only division by $2$; so over $\Z[1/d_0]$ these equations define the group
scheme whose points with identity graded part are the matrices $n(x,w)$ with $x$ in the graph and $w$
symmetric, duplicated and trivial on the $E'$-part.  Hence $x_{N,v}$ is such a matrix over
$\Z/N$.
\end{proof}

\subsection{The central references and the label formula}
\label{sec:43.5}

For each arrow $a_j$ of \S\ref{sec:42.4} let
\[
  \fM_j^\cen=\bigl[\,Y^2\xrightarrow{\ 0\ }B_j\times T^2\,\bigr],
\]
the split $1$-motive on the lift $B_j$, with the torus and the lattice of $\fM$ and zero marks;
its special fibre is identified with $\gr^W\fM_s$ through the marking of $B_j$.  Write
$\bar a_j=\mathrm{diag}(1,a_j,1)$, the identity on the torus and the lattice.  Let
$A_{j,N,v}=\alpha_\gr^{-1}s_{\gr,v}^{-1}\cT_N(\bar a_j)s_{\gr,v}\alpha_\gr$, and let $F_{\gr,N}$ be the
common change from the graded torsion labels of $\fM$ at the distinguished complex embedding to
those at an outgoing embedding $\sigma$, including its action on the $N$-th roots of unity; the
output labels of $\fM_j^\cen$ are read through the integral homology maps of $\phi_j^\sigma$ and the
identity on the other blocks.

\begin{lemma}\label{lem:43.5}
The torsion matching from the labels of $\fM$ at the distinguished embedding to those of $\fM_j^\cen$
at $\sigma$, through reduction at $v$, is
\begin{equation}\label{eq:43.8}
  F_{\gr,N}\,A_{j,N,v}\,x_{N,v}
\end{equation}
on the $j$-th block, after the common output marking.  For $\ell\mid N$ and all large $\ell$
splitting completely in $F_0$, its reduction modulo $\ell$ is
\begin{equation}\label{eq:43.9}
  F_\gr\,C_\gr\,\bar a_j\,C_\gr^{-1}\,x_\ell ,
\end{equation}
with $x_\ell$ the reduction of $x_{N,v}$ and $C_\gr=C_\gr(v)$ as in \S\ref{sec:42.5}.  All
factors except $\bar a_j$ are common to all $j$.
\end{lemma}

\begin{proof}
Reduce an original label at $v$ and apply $\epsilon$; this gives $s_{\gr,v}\alpha_\gr x_{N,v}$.  To
find the central point with the same reduction, invert the reduction of $\fM_j^\cen$; applying
$\phi_j$ to this point is the same as applying $a_j$ in the residue and inverting the reduction of
$\gr^W\fM$, by compatibility with specialization and bijectivity on prime-to-$p$ torsion.  Reading
the result through the integral homology maps at $\sigma$ commutes with these integral maps by
functoriality of the Betti marking.  This gives~\eqref{eq:43.8}; no lift of $a_j$ to the marked
packet is involved.  Modulo $\ell$ the action of $\bar a_j$ on the graded torsion, read in the
labels, is $C_\gr\bar a_jC_\gr^{-1}$ by \S\ref{sec:42.5}, which gives~\eqref{eq:43.9}.  The
entering packet, the embeddings and the graded marking are fixed for one relabelling; in
particular the same divisions are used on both copies, and duplication respects~\eqref{eq:43.7}.
\end{proof}

\subsection{The transport identity}
\label{sec:43.6}

For each $j$ the pair $(B,B_j)$ lies in a common smooth family (\S\ref{sec:42.4}).  Let
$K^B_{j,*}$ be the true transport from $B$ (original) to $B_j$ (central) of
Lemma~\ref{lem:4.1}(3), and $D_j$ the matrix of $\Lie(\phi_j^\nat)$ in the algebraic Lie frames;
extend both by the identity on the torus and the lattice.  Define the \emph{true transport} of the
marked pair $(\fM,\fM_j^\cen)$ by
\begin{equation}\label{eq:43.10}
  K_{j,*}=\mathrm{diag}(1,K^B_{j,*},1)\,S^{-1},\qquad
  K_{j,*}(w,v,y)=\bigl(w+\Psi(v)-\gamma y,\ K^B_{j,*}(v-Ly),\ y\bigr).
\end{equation}
By Lemma~\ref{lem:4.1}(3) and~(5), applied with central $B_j$, original $B$,
$\phi=\phi_j$ and special action $a_j$, $D_jK^B_{j,*}=c_B^{-1}a_jc_B$, where $c_B$ is the $V$-block
of $x_\gr$, which is the comparison $c_1$ of Lemma~\ref{lem:4.1} for $B$, since $K=F_{v_0}$ has
residue field $k_{v_0}$ and $V_{\rm sp}$ is the crystalline homology over $W(k_{v_0})$
(\S\ref{sec:42.3}).
  As $x_\gr$ and $\bar a_j$ are block diagonal and $\bar a_j$ is the identity on the outer
blocks,
\begin{equation}\label{eq:43.11}
  D_jK_{j,*}=x_\gr^{-1}\,\bar a_j\,x .
\end{equation}

\section{The complex input}
\label{sec:44}

\subsection{A presentation}
\label{sec:44.1}

Let $D_0\subset G\times E'$ be the reduced finite set consisting of the origin and the marks
$R_1,\dots,R_r$, which are distinct and different from the origin because the $P_i$ are distinct
and nonzero.  The variety $Z=G\times E'$ is smooth and quasi-projective of dimension $r+2\ge2$; let
$\widetilde Z$ be its blow-up along $D_0$ and $\mathrm{Exc}$ the exceptional divisor, a disjoint
union of projective spaces, which is a smooth divisor.

\begin{lemma}\label{lem:44.1}
The relative cohomology $U=H^1(\widetilde Z,\mathrm{Exc})$, in its Betti, algebraic de Rham and
$2$-adic realizations, is a compatibly presented system in the sense of \cite[\S8.1]{MON}, and it
is dual to the realizations of $\fM_1$.
\end{lemma}

\begin{proof}
Pull-back from $(Z,D_0)$ to $(\widetilde Z,\mathrm{Exc})$ is an isomorphism on relative $H^1$:
it is an isomorphism on $H^0$ of both terms and on $H^1(Z)\to H^1(\widetilde Z)$, and the boundary
has zero $H^1$ in both cases; this can be checked in the Betti realization by the blow-up formula
and transferred by the comparisons, the maps being algebraic.  So $U$ is the first cohomology of a
smooth pair with smooth divisor, which is of the kind admitted in \cite[\S8.1]{MON}.  On Betti
homology, a path in $Z(\C)$ from the origin to a mark gives its logarithm lift and a loop gives a
period; recording the lattice coefficient of a path identifies $H_1(Z,D_0)$ with the Betti lattice
of $\fM_1$, by the exact sequence $0\to H_1(Z)\to H_1(Z,D_0)\to\widetilde H_0(D_0)=\Z^r\to0$.  In de
Rham cohomology replace $G$ by $G\times_EE^\nat$ and the marks by the lifted marks $(R_i,P_i^\nat)$;
the vector torsor has contractible complex fibres, so this changes nothing, and the invariant forms
with zero boundary functions, together with the functions on the boundary modulo constants, give a
basis whose pairing with relative homology is the period matrix of $\fM_1$.  For the $2$-adic
realization at level $n=2^b$, the cover $[n]\colon Z\to Z$ is a torsor under $Z[n]$, and a choice
of divisions of the marks and of $0$ over $0$ trivializes it over the boundary; the resulting class
of a relative path is the division point of the corresponding mark, independently of the choices,
and Galois compatibly.  These three identifications are compatible with the comparison maps.
\end{proof}

\subsection{The orbit}

\begin{lemma}\label{lem:44.2}
Let $F$ be a polynomial over $\Qbar$ in the entries of a square matrix of the size of
$\Omega_\fM$.  If $F(\Omega_\fM^{-1})=0$, then $F$ vanishes on $D_\fM(\C)$.
\end{lemma}

\begin{proof}
First let $F$ be a polynomial in the entries of $\Omega_1^{-1}$, where $\Omega_1$ is the period
matrix of $\fM_1$.  In dual bases the comparison $c_U$ of the system $U$ of
Lemma~\ref{lem:44.1} satisfies $\Omega_1^{-1}=B_0^{-1}c_U^{t}A_0^{-1}$ for fixed invertible
matrices $A_0$ over $\Qbar$ and $B_0$ over $\Q$, the changes between our frames and the bases of
the presentation.  For $n$ large, $F'(W)=\det(W)^nF(B_0^{-1}(W^{-1})^tA_0^{-1})$ is a polynomial
vanishing at $W=c_U^{-1}$.  By \cite[Theorem~1.2]{MT}, applied to the finite sum $\fM_1$ of
$1$-motives over a number field at $\ell=2$, the identity component of the Zariski closure of the
$2$-adic Galois image of $U$ is the Mumford--Tate group acting on cohomology, the contragredient of
$D_{\fM_1}$; so by \cite[Theorem~7.3]{MON}, $F'$ vanishes at $gc_U^{-1}$ for every $g$ in it.
For such $g$, $(gc_U^{-1})^{-t}=g^{-t}c_U^t$, and $B_0^{-1}g^{-t}B_0$ runs through
$D_{\fM_1}(\C)$ in our Betti basis; so $F$ vanishes on $D_{\fM_1}(\C)\Omega_1^{-1}$, which is
$D_{\fM_1}(\C)$ by Lemma~\ref{lem:43.3}.  For $\fM=\fM_1^{\oplus2}$ the period matrix is
$\mathrm{diag}(\Omega_1,\Omega_1)$ in the duplicated frames and $D_\fM$ is $D_{\fM_1}$ acting
diagonally, so a polynomial in the entries of $\Omega_\fM^{-1}$ is a polynomial in those of
$\Omega_1^{-1}$, and its vanishing on $D_{\fM_1}(\C)\Omega_1^{-1}$ is vanishing on
$D_\fM(\C)\Omega_\fM^{-1}=D_\fM(\C)$.
\end{proof}

The same holds with $\tau\Omega_\fM^{-1}$ in place of $\Omega_\fM^{-1}$ for homogeneous $F$.
The absence of complex multiplication on $E$ enters here, through the group $D_\fM$ of
Lemma~\ref{lem:42.3} and Lemma~\ref{lem:41.1}.

\subsection{Periods in the curve-period field}

\begin{lemma}\label{lem:44.3}
The entries of $\Omega_\fM$, of $\Omega_\fM^{-1}$ and $\tau$ lie in the field $\cK$ of
\S\textup{\ref{sec:2.5}}.
\end{lemma}

\begin{proof}
The entries of $\Omega_\fM$ are integrals of invariant forms of $G\times_EE^\nat$ and of $E'$, with
algebraic coefficients, along loops and along paths from the origin to the lifted marks.  The
$\Gm^r$-torsor $G\to E$ and the vector torsor $E^\nat\to E$ are trivial over an affine open subset
of $E$, so loops on a smooth affine open curve of $E$, of $E'$, and the fibre circles of $\Gm$,
which give $\tau=\oint dz/z$, lift to loops on smooth affine curves over $\Qbar$, and these loops
span rational first homology; on such curves the invariant forms are finite sums $f\,dg$ of
regular functions.  For the marks, an affine neighbourhood of the origin and of a lifted mark in the
smooth variety $G\times_EE^\nat$ contains a smooth affine curve over $\Qbar$ through both points, by
Bertini's theorem, and the restrictions of the invariant forms are again of the form $f\,dg$; another
path changes the integral by a period already included.  So the entries of $\Omega_\fM$ and $\tau$
lie in $\cK$, and since $\cK$ is a field, so do those of $\Omega_\fM^{-1}$.
\end{proof}

\section{The selection}
\label{sec:45}

Throughout this section $k$ is $k_0$, or $\Flbar$ for a large prime $\ell$ that splits completely
in $F_0$, the identities being reduced at a fixed prime above $\ell$.  A \emph{slot} is a copy of
$\End(\mathbb V\otimes k)$.  For an arrow $a_j$ let $\bar a_j=\mathrm{diag}(1_{T_B^2},a_j,1_{Y^2})$
act on $\mathbb V\otimes k$ in the special frame; the \emph{letter} of
$C_*\in D_\fM(k)$, $M_0\in R_\fM(k)$ and $X\in\End(\mathbb V\otimes k)$ is the tuple
\[
  \cL_{C_*,M_0}(X)=\bigl(C_*\,\bar a_j^{-1}M_0\,\bar a_j\,X\bigr)_{j=1,\dots,n}\in\bigoplus_j
  \End(\mathbb V\otimes k).
\]
An \emph{allowed one-slot operation} is a map $(Z_j)_j\mapsto\sum_k\Pi^{(k)}\sum_j\theta_{jk}Z_j$
with fixed algebraic $\theta_{jk}$ and $\Pi^{(k)}\in\{1,P_{12},P_{21}\}$, the whole-copy maps.  A
\emph{diagonal tuple} is $(Y,\dots,Y)$.

Fix an embedding $\iota\colon K'\to k$.  Let $\xi$ be the $\iota$-eigenline of $\kappa$ in the
$V_{E'}$-block of the first copy and $\xi^*$ its coordinate row in the splitting of $\mathbb V$ into
the two copies of $H_B(M)$, the line $\xi$, and the other three $\kappa$-eigenlines of
$V_{E'}^{\oplus2}$; this splitting is stable under $D_\fM$.  Let $\xi'$ be the $\bar\iota$-eigenline
in the same copy.  For $M_0=(\chi,(g,t),1)\in R_\fM$ put
\[
  L(M_0)=\xi^*M_0\xi=\iota(t),\qquad L'(M_0)=\bar\iota(t),\qquad
  L(M_0)L'(M_0)=\Nm t=\chi(M_0)=\det g .
\]
For $C_*\in D_\fM$, $\xi^*C_*=c_\xi(C_*)\xi^*$, with $c_\xi$ a character, because $D_\fM$ acts on
$V_{E'}^{\oplus2}$ through $T_{K'}$, diagonally in the CM eigenbasis, and preserves the splitting
(Lemma~\ref{lem:42.3}(b)).

\subsection{One-slot selection}
\label{sec:45.1}

\begin{lemma}\label{lem:45.1}
There are allowed one-slot operations $\fS_L$ and $\fS_{L'}$ such that, for all $C_*\in D_\fM(k)$,
$M_0\in R_\fM(k)$ and $X\in\End(\mathbb V\otimes k)$,
\begin{gather*}
  \fS_L\bigl(\cL_{C_*,M_0}(X)\bigr)=C_*\,\mathrm{diag}\bigl(\chi(M_0),L(M_0)\cdot1_V,1\bigr)X,\\
  \fS_{L'}\bigl(\cL_{C_*,M_0}(X)\bigr)=C_*\,\mathrm{diag}\bigl(\chi(M_0),L'(M_0)\cdot1_V,1\bigr)X,
\end{gather*}
and both return $Y$ on a diagonal tuple $(Y,\dots,Y)$.  Hence $\fD=\fS_{L'}-\fS_L$ returns
$C_*\,\mathrm{diag}(0,(L'-L)(M_0)\cdot1_V,0)X$ on letters and $0$ on diagonal tuples.
\end{lemma}

\begin{proof}
\emph{The algebra.}  Let $\fA$ be the span of the operators $T\mapsto a_j^{-1}Ta_j$ on
$\End(V_{\rm sp}\otimes k)$.  By \S\ref{sec:42.4} it is the span of $\Ad(\Sp(\Omega_{\rm sp}))$,
since a linear condition on operators that holds on a Zariski dense set holds on the closure.  The
decomposition~\eqref{eq:42.1} is multiplicity free into irreducible summands, so by Schur's
lemma and the double commutant theorem, in characteristic $0$ over an algebraically closed field,
\[
  \fA=\End(k\cdot1)\oplus\End(\fsp)\oplus\End(\Lambda^2_0).
\]
Over $\Flbar$ we use the same coefficients, reduced, below.  An operator in $\fA$ written as
$\sum_j\theta_j\Ad(a_j^{-1})$ has coefficient sum $\sum_j\theta_j$ equal to its value at $1$
divided by $1$.

\emph{The trivial projection.}  $\Pi_0(T)=(\tr T/8)\cdot1$ preserves the three summands, so
$\Pi_0\in\fA$, with coefficient sum $1$.

\emph{The corrections.}  Put $f(T)=\xi^*T\xi-\tr T/8$, so $f(1)=0$.  For $i\in\{1,2\}$ let $i'$ be
the other index and $Y^{(i)}=P_{i'i}|_V$, which maps copy $i$ to copy $i'$; it is traceless, and
$Y^{(i)\dagger}=P_{ii'}|_V$ because the copy maps are adjoint for the product polarization.  With
$T_s=(T-T^\dagger)/2\in\fsp$ and $T_a=(T+T^\dagger)/2-(\tr T/8)\cdot1\in\Lambda^2_0$, put
\[
  \Phi^{(i)}(T)=f(T_s)\bigl(Y^{(i)}-Y^{(i)\dagger}\bigr)+f(T_a)\bigl(Y^{(i)}+Y^{(i)\dagger}\bigr).
\]
Its two terms are rank-one maps $\fsp\to\fsp$ and $\Lambda^2_0\to\Lambda^2_0$, and it kills $1$; so
$\Phi^{(i)}\in\fA$, with coefficient sum $0$.  Since $\xi^*\xi=1$ and $T_s,T_a$ are traceless,
$f(T_s)+f(T_a)=f(T)$, so
\[
  \Phi^{(i)}(T)=f(T)\,Y^{(i)}+\bigl(f(T_a)-f(T_s)\bigr)Y^{(i)\dagger}.
\]
Now $P_{ii'}Y^{(i)}=P_{ii'}P_{i'i}=P_i$ and $P_{ii'}Y^{(i)\dagger}=P_{ii'}P_{ii'}=0$, so
$\sum_iP_{ii'}\Phi^{(i)}(T)=f(T)\cdot1_V$.

\emph{On letters.}  For any coefficients $\theta_j$,
$\sum_j\theta_jC_*\bar a_j^{-1}M_0\bar a_jX=C_*\,\mathrm{diag}\bigl((\textstyle\sum\theta)\chi,\
\sum_j\theta_ja_j^{-1}ga_j,\ \sum\theta\bigr)X$, because $\bar a_j$ is the identity on $T_B^2$ and
$Y^2$.  The whole-copy maps commute with $C_*$, since $D_\fM$ acts by one matrix on both copies, and
they are block diagonal for the weights.  Let $\fS_L$ be the $\Pi_0$-combination plus
$\sum_iP_{ii'}$ composed with the $\Phi^{(i)}$-combination.  It returns
$C_*\,\mathrm{diag}(\chi,(\tr g/8+f(g))\cdot1_V,1)X=C_*\,\mathrm{diag}(\chi,L\cdot1_V,1)X$, since
$\xi^*g\xi=L(M_0)$.  The operation $\fS_{L'}$ is the same construction with $\xi'$.

\emph{Diagonal tuples.}  $\fS_L(Y,\dots,Y)=(\sum\theta^{\Pi_0})Y+\sum_i(\sum\theta^{\Phi^{(i)}})P_{ii'}Y
=Y$.

\emph{Reduction modulo $\ell$.}  All the identities are polynomial identities in $(C_*,M_0,X)$
with fixed algebraic coefficients, the $\theta$, $1/8$ and the frames, so after excluding finitely
many primes they hold modulo every prime above a split $\ell$.  The eigenrow property of $\xi^*$
survives reduction.  No semisimplicity in characteristic $\ell$ is used.
\end{proof}

The copy maps are used exactly in the corrections: without them, $T\mapsto f(T)\cdot1_V$ maps
$\fsp\oplus\Lambda^2_0$ to $k\cdot1$ and is not in $\fA$.  Put
\[
  \fa_L(Z)=\xi^*\fS_L(Z)\xi,\qquad\fa_{L'}(Z)=\xi^*\fS_{L'}(Z)\xi,\qquad \psi_\xi(X)=\xi^*X\xi .
\]
On letters $\fa_L=c_\xi(C_*)L(M_0)\psi_\xi(X)$ and $\fa_{L'}=c_\xi(C_*)L'(M_0)\psi_\xi(X)$, since
$\xi^*C_*=c_\xi\xi^*$ and $\xi^*\mathrm{diag}(\chi,L\cdot1_V,1)=L\xi^*$; on diagonal tuples both give
$\psi_\xi(Y)$; and $\psi_\xi(TY)=c_\xi(T)\psi_\xi(Y)$ for $T\in D_\fM$, $\psi_\xi(1)=1$.

\subsection{A binomial retraction}

Let $\mathsf A=\Q[\mathsf z]$ and $\mathsf A[\alpha]=\mathsf A[\alpha]/(\alpha^2-\mathsf z)$, free over
$\mathsf A$ with basis $\{1,\alpha\}$.  For $q\ge1$ put
\[
  B_q(\mathsf z)=\sum_{a=0}^{q-1}\binom{1/2}{a}(\mathsf z-1)^a,
\]
let $\cE_q\colon\mathsf A[\alpha]\to\mathsf A$ be the $\mathsf A$-linear map with $\cE_q(1)=1$ and
$\cE_q(\alpha)=B_q$, and put $c_h(\mathsf z)=\cE_q((\alpha-1)^h)/(\mathsf z-1)^h$ for $0\le h\le q$.

\begin{lemma}\label{lem:45.2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cE_q$ is a ring homomorphism modulo $(\mathsf z-1)^q$.
\item $c_h\in\Z[1/2][\mathsf z]$, $c_0=1$ and $\deg c_h\le q-1$.
\item For integers $n,t\ge0$ with $n\le q$ and $w=n+2t$,
\[
  \sum_{h=0}^n\binom nh(\mathsf z-1)^hc_h(\mathsf z)\,\mathsf z^t=\cE_q(\alpha^w)=\mathsf
  z^{\lfloor w/2\rfloor}B_q(\mathsf z)^{w\bmod2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  As power series, $(\sum_a\binom{1/2}au^a)^2=1+u$, so $B_q^2\equiv\mathsf z\pmod{(\mathsf
z-1)^q}$, and $\alpha\mapsto B_q$ defines an $\mathsf A$-algebra map $\mathsf A[\alpha]\to\mathsf
A/(\mathsf z-1)^q$ that agrees with $\cE_q$ modulo $(\mathsf z-1)^q$ on the basis $\{1,\alpha\}$.

(b)  By (a), $\cE_q((\alpha-1)^h)\equiv(B_q-1)^h\pmod{(\mathsf z-1)^q}$, and $B_q-1\in(\mathsf
z-1)\mathsf A$, so for $h\le q$ the polynomial $\cE_q((\alpha-1)^h)$ is divisible by $(\mathsf
z-1)^h$.  Write $(\alpha-1)^h=P_h(\mathsf z)+Q_h(\mathsf z)\alpha$ with $P_h,Q_h\in\Z[\mathsf z]$,
$\deg P_h\le h/2$ and $\deg Q_h\le(h-1)/2$; then $\cE_q((\alpha-1)^h)=P_h+Q_hB_q$ has coefficients in
$\Z[1/2]$, since $\binom{1/2}a\in\Z[1/2]$, and degree at most $h+q-1$, and division by the monic
$(\mathsf z-1)^h$ keeps coefficients in $\Z[1/2]$ and gives degree at most $q-1$.  Clearly $c_0=1$.

(c)  By the binomial theorem $\alpha^n=\sum_h\binom nh(\alpha-1)^h$, and $\alpha^{2t}=\mathsf z^t$;
apply the $\mathsf A$-linear map $\cE_q$.  Also $\alpha^w=\mathsf z^{\lfloor w/2\rfloor}\alpha^{w\bmod
2}$.  Multiplicativity is not used.
\end{proof}

\subsection{The ordered-slot operation}

Fix $q\ge1$, put $s=\max_h\deg c_h\le q-1$, and write $c_h=\sum_ec_{h,e}\mathsf z^e$.  Define
$\cP_q\colon(\bigoplus_j\End\mathbb V)^{\otimes(q+s)}\to\End(\mathbb V)^{\otimes q}$ by
\[
  \cP_q=\sum_{S\subseteq\{1,\dots,q\}}\Bigl(\bigotimes_{i\in S}\fD\otimes\bigotimes_{i\notin S,\,i\le
  q}\fS_L\Bigr)\otimes\Bigl(\sum_ec_{|S|,e}\,\fa_{L'}^{\otimes e}\otimes\fa_L^{\otimes(s-e)}\Bigr),
\]
with the slots in their fixed order and the auxiliary functionals on the slots $q+1,\dots,q+s$.  For
every $q$, $\cP_q$ has coefficients in $\Q(\theta,\xi,\xi')\subset F_0$.  For a block pattern
$b\in\{T,V,Y\}^q$ of the main slots, saying that slot $i$ has image in the block $b_i$ (the blocks
being $T_B^2$, $V$ and $Y^2$), put $w(b)=\#V+2\#T$.

\begin{proposition}\label{prop:45.3}
For every $C_*\in D_\fM(k)$, every $M_0\in R_\fM(k)$ and all $X_1,\dots,X_{q+s}\in\End(\mathbb
V\otimes k)$,
\[
  \cP_q\Bigl(\bigotimes_i\cL_{C_*,M_0}(X_i)\Bigr)=\Lambda\cdot\rho_q(C_*)\,A_q(M_0)\,(X_1\otimes\cdots
  \otimes X_q)\cdot\psi(X_{q+1}\otimes\cdots\otimes X_{q+s}),
\]
where $\rho_q$ is slotwise left multiplication, $\Lambda=c_\xi(C_*)^sL(M_0)^s$,
$\psi=\psi_\xi^{\otimes s}$, which satisfies $\psi(\rho_s(T)Y)=\nu(T)\psi(Y)$ with $\nu=c_\xi^s$ and
$\psi(1^{\otimes s})=1$, and $A_q(M_0)$ acts on the component of pattern $b$ by the scalar
\[
  L^{w(b)}\,\mathsf z^{\lfloor w(b)/2\rfloor}\,B_q(\mathsf z)^{w(b)\bmod2},\qquad\mathsf z=L'(M_0)/L(M_0).
\]
In particular, for $\ell>2q+1$, $A_q(M_0)$ lies in the span of $\{\rho_q(h(t)):t\}$, $h(t)\in
H_\fM$.  On diagonal input, $\cP_q(\iota^{\otimes(q+s)}(Y_1\otimes\cdots\otimes
Y_{q+s}))=Y_1\otimes\cdots\otimes Y_q\cdot\psi(Y_{q+1}\otimes\cdots\otimes Y_{q+s})$, where $\iota$
is the diagonal map.  The operation $\cP_q$ is fixed before $C_*$ and $M_0$.
\end{proposition}

\begin{proof}
\emph{Main slots.}  By Lemma~\ref{lem:45.1}, on letters $\bigotimes_{i\in S}\fD\otimes
\bigotimes_{i\notin S}\fS_L=\rho_q(C_*)\circ\bigl(\bigotimes_{i\in S}\mathrm{diag}(0,L(\mathsf
z-1)\cdot1_V,0)\otimes\bigotimes_{i\notin S}\mathrm{diag}(L^2\mathsf z,L\cdot1_V,1)\bigr)$, acting
slotwise by left multiplication, since $\chi=LL'=L^2\mathsf z$.

\emph{Auxiliary slots.}  The auxiliary factor gives
$\sum_ec_{h,e}(c_\xi L')^e(c_\xi L)^{s-e}\psi=c_\xi^sL^sc_h(\mathsf z)\psi$ for $h=|S|$.

\emph{Pattern coefficients.}  Left multiplication by $\mathrm{diag}(c_T,c_V,c_Y)$ acts on a slot
component with image in block $\beta$ by $c_\beta$.  Terms with $S\not\subseteq V(b)$ vanish, since
$\fD$ is zero on the $T$- and $Y$-rows.  So on pattern $b$ the coefficient is
\[
  \sum_{S\subseteq V(b)}c_{|S|}(\mathsf z)(L(\mathsf z-1))^{|S|}L^{\#V-|S|}(L^2\mathsf z)^{\#T}
  =L^{w}\mathsf z^{\#T}\sum_h\binom{\#V}h(\mathsf z-1)^hc_h(\mathsf z),
\]
and by Lemma~\ref{lem:45.2}(c), with $n=\#V\le q$ and $t=\#T$, this is
$L^w\mathsf z^{\lfloor w/2\rfloor}B_q^{w\bmod2}$.

\emph{Membership in the span.}  $\rho_q(h(t))$ acts on pattern $b$ by $t^{w(b)}$, with
$w\in\{0,\dots,2q\}$.  By the Vandermonde determinant for $2q+1$ distinct values of $t$, which exist
in $k$ when $\ell>2q+1$, every operator that is scalar on each pattern with value depending only on
$w(b)$ is a combination of the $\rho_q(h(t))$.

\emph{Diagonal input.}  $\fD$ vanishes on diagonal tuples, so only $S=\emptyset$ survives, with
$c_0=1$; $\fS_L$ returns $Y_i$ and each $\fa$ returns $\psi_\xi(Y)$.

\emph{Modulo $\ell$.}  All coefficients lie in $\Z[1/2]$ and in fixed algebraic data, so they reduce
at large $\ell$.
\end{proof}

For $w$ even $A_q$ acts by $L^w\mathsf z^{w/2}=\chi^{w/2}$, and for $w$ odd by $L^w\mathsf
z^{(w-1)/2}B_q(\mathsf z)$, a square root of $\chi^w$ with $\sqrt{\mathsf z}$ truncated at order $q$.
The construction uses two features together: the value on the middle block is the CM value $L$,
with $LL'=\chi$, and the auxiliary slots supply the coefficients $L^sc_h(L'/L)$.

\section{The one-prime exclusion theorem for marked registers}
\label{sec:46}

\subsection{Data}
\label{sec:46.1}

Let $F$, $v_0$ and the lifts $B_j$, $j=1,\dots,n$, be as in \S\ref{sec:42.4}, and fix a
complex embedding $\sigma_0$ of $F$.  The field $F$ contains the imaginary quadratic field $K'$ of
Lemma~\ref{lem:42.1}, which is unramified at $p$; it plays the part of the field $F_{\rm im}$ of
\S\ref{sec:3.1}.  The list of pairs consists, for each $j$,
of $\dim\mathbb V$ copies of the pair $(\fM,\fM_j^\cen)$, the \emph{original} and the \emph{central}
member, regarded as the columns of a square matrix: so the direct sum $V_\orig$ of the integral
Betti lattices of the originals satisfies $V_\orig\otimes\Q=\bigoplus_j\End(\mathbb V)$, of rank
$d=n(\dim\mathbb V)^2$, and the original period matrix acts by common left multiplication by
$\Omega_\fM$.  The abelian parts $(B,B_j)$ of each pair lie in a common smooth affine family with the
marking of \S\ref{sec:42.4}; the torus and lattice of the central member are those of $\fM$,
and its marks are zero.  The frames are the algebraic Lie frames of \S\ref{sec:43.3} for $\fM$
and their split analogues for $\fM_j^\cen$, and at each complex embedding the integral Betti bases;
$\Omega_\orig$ and $\Omega_\cen$ are the block-diagonal period matrices.  The true transports are
the $K_{j,*}$ of~\eqref{eq:43.10}, and $K_*$ is their block-diagonal matrix.  The data satisfy the
normalization \textup{(SD)} of \S\ref{sec:46.4.1}, which we may assume by Remark~\ref{rem:40.1} and
Lemmas~\ref{lem:46.2} and~\ref{lem:46.3}.

For $N\ge1$ prime to $pd_0$ let $F_N$ be generated over $F$ by the points of the finite
realizations~\eqref{eq:43.6} of the originals and centrals and the $N$-th roots of unity; it is a
finite Galois extension.  For a receiving place $v$ of $F_N$ above $v_0$ and an outgoing embedding
$\sigma$, the \emph{matching} $G_0(v,\sigma)$ sends the original labels at $\sigma_0$, through the
points of $\cT_N(\fM)$ they label, reduction at $v$, $\epsilon$ and the inverse of reduction from
$\cT_N(\fM_j^\cen)$, to the central labels at $\sigma$; by Lemma~\ref{lem:43.5} it is an
isomorphism $V_\orig/NV_\orig\to V_\cen/NV_\cen$, given on the $j$-th block by~\eqref{eq:43.8}.

\subsection{Sizes}
\label{sec:46.2}

Fix $\mathsf k\ge2$.  Put $L=V_\orig^{\otimes\mathsf k}$, $L_\cen=V_\cen^{\otimes\mathsf k}$ and $b=d^{\mathsf k}$, with ordered tensor
powers.  For a prime $\ell\ne p$, an integer $1\le w\le b$ and a real $h_0\ge1$ put $m=\ell^w$ and
$N=m^{\mathsf k}$, and fix
\[
  \alpha_0=\frac1{100b\mathsf k},\qquad0<\eta\le\frac{\alpha_0}{20},\qquad0<\delta\le\frac1{100b}.
\]
A row $f\in\Z^b$ in the coordinates dual to a fixed basis of $L$ acts on $L/NL$, and
$\exp(\tau f(\lambda)/N)$ is well defined for $\lambda\in L/NL$.

\subsection{The theorem}

\begin{theorem}\label{thm:46.1}
Let the data of \S\textup{\ref{sec:46.1}} and the exponents of
\S\textup{\ref{sec:46.2}} be fixed, and fix the implied constants below.  There is
$\ell_0$ such that the following three conditions cannot hold together for any prime $\ell>\ell_0$,
any $1\le w\le b$, any real $h_0\ge1$ with $h_0=O(\ell^\eta)$, and any subgroup $S\subset L/NL$ of
index $m$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Conditioning.)}  There is a tensor $u$ in the $\mathsf k$-th ordered tensor power of the
  direct sum of the original Lie frames, with rational coordinates, $|u|=O(1)$, numerators and a
  common denominator of logarithmic size $O(h_0+\log m)$, and $L_v(u)=O(h_0+\log m)$ at every
  receiving place, such that, with $h=(\tau\Omega_\orig^{-1})^{\otimes\mathsf k}u$ at $\sigma_0$, the $N^b$
  functions
  \[
    \lambda\longmapsto\exp(\tau f(\lambda)/N)\exp\bigl(t\,f(h)\bigr)\qquad(f\in[0,N)^b\cap\Z^b)
  \]
  of $\lambda\in S$ with values in $\C[t]/t^m$ form a basis of that space of functions, with log norm
  and inverse log norm $O(m(h_0+\log m))$ in the basis of delta functions times monomials $t^j$.
\item \textup{(A polynomial replacement.)}  There is a polynomial $H(K,y)$ of fixed degree with
  coefficients in $F$, in variable block transports $K=(K_j)_j$ with independent entries (identical
  pairs may share a block) and a fixed number of extra scalar variables $y$, whose coefficient tuple
  has joint size, common-denominator size and individual sizes at the receiving places
  $O(h_0+\log m)$ and archimedean magnitudes at most $m^{O(1)}$, and there are $y_*$ in $\Cp$ with
  $|H(K_*,y_*)-u|_{v_0}\le2^{-m^2}$.
\item \textup{(Receiving spaces of large index.)}  For every receiving place $v$, every outgoing
  embedding $\sigma$ and every tuple $(K,y)$ of integers in which every block $K_j$ is strictly
  diagonally dominant, the vector $h'=(\tau\Omega_\cen^{-1}K)^{\otimes\mathsf k}H(K,y)$, computed at $\sigma$,
  lies in $W'\otimes\C$ for a nonzero subspace $W'\subset L_\cen\otimes\Q$ whose saturated lattice has
  a basis with entries of absolute value at most $\ell^\delta$, and
  $[L_\cen/NL_\cen:S'+W'_N]\ge\ell$, where $S'=G_0(v,\sigma)^{\otimes\mathsf k}S$ and $W'_N$ is the reduction
  modulo $N$ of the saturated lattice of $W'$.  The space $W'$ may depend on $(v,\sigma,K,y)$.
\end{enumerate}
\end{theorem}

The theorem has the shape of the one-prime exclusion theorem, Theorem~\ref{thm:3.1}, whose
pairs are pairs of abelian varieties; here the originals are the marked packet and the centrals
are split.  A common scalar unit acting on the tensor labels does not change $S'$.  The theorem is a
non-existence statement for each large $\ell$, and all bounds are uniform in $\ell$, $w$, $h_0$ and
$S$.

\subsection{The proof}
\label{sec:46.4}

This subsection proves Theorem~\ref{thm:46.1}.  The proof is that of the exclusion theorem,
Theorem~\ref{thm:3.1}, which follows \cite[\S\S3--5, 19 and Appendix~A]{FW26} and
\cite{LGK}; we write out every step that the marks change, and
for each step that does not change we cite the stated result of Sections~\ref{sec:3},
\ref{sec:4} and~\ref{sec:84}--\ref{sec:87} that it is, after
checking its hypotheses.
The marks enter through one explicit object, the analytic homomorphism of \S\ref{sec:46.4.2} from
the split to the marked $1$-motive.  Before it can be defined the points, the classes and the marks
must lie in a fixed $p$-adic disc; \S\ref{sec:46.4.1} shows that this costs nothing.

\subsubsection{A normalization}
\label{sec:46.4.1}

Let $K$ be a finite unramified extension of $\Q_p$ with ring of integers $\cO$.  For a smooth commutative
group scheme $\mathcal G$ over $\cO$ (or over $\Z_p$, by base change) and $k\ge1$, put
$U_k(\mathcal G,\cO)=\ker\bigl(\mathcal G(\cO)\to\mathcal G(\cO/p^k)\bigr)$, and let
$\Lie(\mathcal G)_\cO$ be its $\cO$-lattice of integral Lie vectors.  Put $k_p=1$ for $p$
odd and $k_2=2$.  We use the following classical fact about the formal group of $\mathcal G$ along
its unit section, whose logarithm has coefficients of degree $a$ in $a^{-1}\cO$ and whose
exponential has coefficients of degree $a$ in $(a!)^{-1}\cO$, together with
$v_p(a!)\le(a-1)/(p-1)$:
\begin{itemize}
\item[(FG)] for $k\ge k_p$, the logarithm of \S\ref{sec:40.1} restricts to an isomorphism of groups
  $U_k(\mathcal G,\cO)\to p^k\Lie(\mathcal G)_\cO$, whose inverse is given by the exponential series,
  which converges there.
\end{itemize}
\emph{Proof of \textup{(FG)}.}  Let $x=(x_1,\dots,x_g)$ be coordinates at the unit section adapted to
an $\cO$-basis of the cotangent space, and $\mathcal F$ the formal group law, so that
$U_k(\mathcal G,\cO)=\mathcal F(p^k\cO)$ for $k\ge1$ by Hensel's lemma for the smooth $\mathcal G$.
The invariant differentials of $\mathcal F$ have coefficients in $\cO$; since the
$\partial\log/\partial x_i$ are among their coefficients, the coefficient $c_\alpha$ of $x^\alpha$ in
$\log$ satisfies $\alpha_ic_\alpha\in\cO$ for all $i$, so $v_p(c_\alpha)\ge-v_p(|\alpha|)$.  The
exponential is the Taylor expansion at the unit of the flow of the commuting invariant derivations,
which have coefficients in $\cO$, so its coefficients $c'_\alpha$ lie in
$(\alpha!)^{-1}\cO\subseteq(|\alpha|!)^{-1}\cO$.  For $x\in p^k\cO^g$ and $|\alpha|=a\ge2$ we get
$v_p(c_\alpha x^\alpha)\ge ka-v_p(a)\ge k$ and, using $v_p(a!)\le(a-1)/(p-1)$,
$v_p(c'_\alpha x^\alpha)\ge k+(a-1)\bigl(k-\tfrac1{p-1}\bigr)>k$ when $k>1/(p-1)$, that is, $k\ge k_p$.
So both series map $p^k\cO^g$ into itself; they are inverse to each other and $\log$ is a
homomorphism, these being identities of formal series that converge there.
Write $\mathbb G=G\times_EE^\nat$, a smooth group scheme over $\Z_p$, an extension of $E^\nat$ by
$T$; its points over $P_i^\nat$ include $(R_i,P_i^\nat)$.  Fix an integer $\kdepth\ge k_p+2$, enlarged twice below (\S\S\ref{sec:46.4.2} and~\ref{sec:46.4.7}) by
conditions depending only on fixed data.  We say that the data $(P_i,P_i^\nat,R_{ij})$ of \S\S\ref{sec:40.3}--\ref{sec:40.4}
satisfy \textup{(SD)} if
\[
  (R_i,P_i^\nat)\in U_{\kdepth}(\mathbb G,\Z_p)\quad(1\le i\le r),\qquad
  Q_j^\nat\in U_{\kdepth}\bigl((E^\vee)^\nat,\Z_p\bigr)\quad(1\le j\le r).
\]

\begin{lemma}\label{lem:46.2}
Let $n\ge1$.  For $x,y\in E$ let $\mu_n\colon\cP_{\lambda,(x,y)}\to\cP_{\lambda,(nx,ny)}$ be the
$n$-th power for the second partial composition law followed by the $n$-th power for the first.
Replace $P_i$ by $nP_i$, $P_i^\nat$ by $nP_i^\nat$ and $R_{ij}$ by $R_{ij}^{[n]}=\mu_n(R_{ij})$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The new data are as in \S\S\ref{sec:40.3}--\ref{sec:40.4} for the points
  $nP_i$: the marks are symmetric and integral at $p$.
\item The numbers of \S\ref{sec:40} for the new data are $(z,nq,nt,n^2g)$.
\item The conclusions \textup{(a)}--\textup{(c)} of Theorem~\textup{\ref{thm:G}} hold for the old
  data if and only if they hold for the new data.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  The two partial composition laws of $\cP_\lambda$ are defined over $\Z_p$ and commute with
each other, by the compatibility axiom of a biextension (\cite[\S10.2]{Del74}, which uses the notion
of SGA~7, VII, 2.1), so $\mu_n$ is defined over $\Z_p$, takes unit sections to unit
sections, and does not depend on the order of the two powers.  The symmetry $s$ exchanges the two
partial laws, so $s\circ\mu_n=\mu_n\circ s$ and $R_{ji}^{[n]}=s(R_{ij}^{[n]})$.  The point
$\mu_n(R_{ij})$ lies over $(nP_i,nP_j)$.

(b)  The frame $z$ depends only on $E$.  The logarithm is a homomorphism, so
$\log_{E^\nat}(nP_i^\nat)=nL_i$, which gives $nq$ and $nt$; and $\lambda^\nat(nP_j^\nat)=nQ_j^\nat$.
For each $j$ the map $R\mapsto\mu_n(R)$ is, on $G_{P_j}=\cP_\lambda|_{E\times\{P_j\}}$, the composite of
the second partial power $\pi_n\colon G_{P_j}\to G_{nP_j}$, which covers the identity of $E$, and of
the endomorphism $[n]$ of $G_{nP_j}$.  The second partial power is the $n$-th tensor power of the
line bundle of class $\lambda(P_j)$, and the $n$-th tensor power of a line bundle with connection
corresponds to $n$ times the point of $(E^\vee)^\nat$ \cite[Theorem~5.1]{Ber09} (see also \cite[Ch.~I, \S4]{MM74}); so
$\pi_n^*\theta'_j=n\theta_j$, where $\theta'_j$ is the form of $nQ_j^\nat$ on $G_{nP_j}$.  The
endomorphism $[n]$ pulls back every invariant differential to $n$ times itself.  So the
homomorphism $m_n=[n]\circ\pi_n\colon G\to G'$, where $G'$ is the extension for the points $nP_j$,
satisfies $m_n^*\theta'_j=n^2\theta_j$, and it sends $R_i$ to the new mark $R'_i$.  By naturality of
the logarithm (\S\ref{sec:40.1}),
\[
  \mathsf Y'_{ji}=\theta'_j\bigl(\log_{G'}m_n(R_i)\bigr)=\theta'_j\bigl(\Lie(m_n)\log_GR_i\bigr)
  =(m_n^*\theta'_j)(\log_GR_i)=n^2\mathsf Y_{ji},
\]
and $\psi(nL_i,\lambda nL_j)=n^2\psi(L_i,\lambda L_j)$; so $g'_{ij}=n^2g_{ij}$.

(c)  The map $A\colon(z,q,t,g)\mapsto(z,nq,nt,n^2g)$ is linear, invertible over $\Q$, and does not
involve $z$.  So the two fields of (a) coincide; $P\mapsto P\circ A$ is an automorphism of the
polynomial ring that preserves the ideal generated by the ideal of $\Rep(\cB)$ in the variables of
$z$, which gives (b); and it preserves degrees and changes the logarithmic height of a polynomial of
degree at most $D$ by at most $2D\log n$, which changes $C_0$ in (c) by a factor depending only on
$n$ and $D$.
\end{proof}

\begin{lemma}\label{lem:46.3}
Put $c_0=\#\mathbb G(\Z/p^{\kdepth})\cdot\#(E^\vee)^\nat(\Z/p^{\kdepth})$.  This integer depends only on
$E$, $p$, $r$ and $\kdepth$, not on the points or the marks.  If the lifts $P_i^\nat$ lie in
$E^\nat(\Z_{(p)})$ and $c_0\mid n$, the data of Lemma~\textup{\ref{lem:46.2}} for $n$ satisfy
\textup{(SD)}.
\end{lemma}

\begin{proof}
The group $\mathbb G(\Z/p^k)$ is an extension of $E^\nat(\Z/p^k)$ by $((\Z/p^k)^\times)^r$, and
$E^\nat(\Z/p^k)$ an extension of $E(\Z/p^k)$ by $\Z/p^k$: the fibres of $G\to E$ and of
$E^\nat\to E$ over a $\Z/p^k$-point are torsors under $\Gm^r$ and under $\Ga$ over a local ring,
hence trivial, so the maps on points are onto.  Hence
$\#\mathbb G(\Z/p^k)=\#E(\Z/p^k)\,p^k\,((p-1)p^{k-1})^r$, which does not depend on the classes of
the extension, and the same holds for $\mathbb G'=G'\times_EE^\nat$.  In the notation of the proof of
Lemma~\ref{lem:46.2}, since $P_i^\nat\in E^\nat(\Z_p)$, the point $(\pi_n(R_i),P_i^\nat)$ lies in
$\mathbb G'(\Z_p)$, and $(R'_i,nP_i^\nat)=n\cdot(\pi_n(R_i),P_i^\nat)$ there; $n$ is a multiple of the order of $\mathbb G'(\Z/p^{\kdepth})$, so this point lies in
$U_{\kdepth}(\mathbb G',\Z_p)$.  Likewise $nQ_j^\nat\in U_{\kdepth}((E^\vee)^\nat,\Z_p)$.
\end{proof}

By Remark~\ref{rem:40.1} we may take the lifts $P_i^\nat$ integral at $p$: the fibre of the
$\Z_{(p)}$-model of $E^\nat$ over the $\Z_{(p)}$-point $P_i$ is a torsor under a vector group over a
local ring, hence has a $\Z_{(p)}$-point.  Then, by Lemma~\ref{lem:46.3}, Lemma~\ref{lem:46.2}(c)
and Remark~\ref{rem:40.1}, in proving Theorem~\ref{thm:G} we may and do assume that the data
satisfy \textup{(SD)}; then so does the
$M$-part of each copy of $\fM$, the summands $[0\to E']$ carrying no classes and no marks.  From
now on \textup{(SD)} is part of the data of \S\ref{sec:46.1}.  Under \textup{(SD)}, by
\textup{(FG)},
\begin{equation}\label{eq:46.1}
  L_i\in p^{\kdepth}\Lie(E^\nat)_{\Z_p},\qquad L'_j=\lambda L_j\in p^{\kdepth}\Lie((E^\vee)^\nat)_{\Z_p},\qquad
  \mathsf Y_{ji}\in p^{\kdepth}\Z_p ,
\end{equation}
the last because $\theta_j$ is an integral invariant differential on $\mathbb G$ restricting to
$d\log$ on the $j$-th torus factor, so that $\log_{\mathbb G}$ maps $U_{\kdepth}$ into the lattice of
integral coordinates $(\theta_j)_j$, $v$.

\subsubsection{The analytic homomorphism}
\label{sec:46.4.2}

Let $\cO$ be the ring of integers of a finite unramified extension of $\Q_p$, and let $\cP$ be the
Poincar\'e biextension of $(E,E^\vee)$ by $\Gm$ over $\Z_p$, so that $\cP_\lambda=(1\times\lambda)^*\cP$
and $G=\prod_j\cP|_{E\times\{Q_j\}}$, $Q_j=\lambda(P_j)$.  For $W\in E^\nat(\cO)$ let
$G_W=\cP|_{\{\pi W\}\times E^\vee}$, with its second partial law: a smooth group scheme over $\cO$,
an extension of $E^\vee_\cO$ by $\Gm$.  Since $E^\nat$ is the moduli of rigidified line bundles with
connection on $E^\vee$ \cite[Ch.~I, \S4]{MM74}, \cite[Theorem~5.1]{Ber09}, $W$ gives an integral invariant differential
$\theta_W$ on $G_W$ restricting to $d\log$ on $\Gm$, and $(d\pi,\theta_W)\colon\Lie(G_W)_\cO\to
\Lie(E^\vee)_\cO\oplus\cO$ is an isomorphism.  For $q\in p^{k_p}\Lie(E^\vee)_\cO$ put, following
\cite[(12.1)]{FW26},
\begin{equation}\label{eq:46.2}
  s(W,q)=\exp_{G_W}\bigl((d\pi,\theta_W)^{-1}(q,0)\bigr)\in G_W(\cO),
\end{equation}
which is defined by \textup{(FG)}.

\begin{lemma}\label{lem:46.4}
Let $k\ge k_p$ and $q,q_1,q_2\in p^k\Lie(E^\vee)_\cO$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $s(W,q)\in U_k(G_W,\cO)$ lies over $\exp_{E^\vee}(q)$, and $s(W,q_1+q_2)$ is the product of
  $s(W,q_1)$ and $s(W,q_2)$ for the second partial law.
\item For all $W_1,W_2\in E^\nat(\cO)$, $s(W_1+W_2,q)$ is the product of $s(W_1,q)$ and $s(W_2,q)$
  for the first partial law.
\item Put $Q=\exp_{E^\vee}(q)$ and $G_Q=\cP|_{E\times\{Q\}}$.  The map $\sigma_q\colon W\mapsto s(W,q)$
  is a homomorphism $E^\nat(\cO)\to G_Q(\cO)$ lifting $E^\nat\to E$, and modulo $p^k$ the point
  $\sigma_q(W)$ is the rigidification point of $\cP$ over $(\pi W,0)$.
\item Let $Q^\nat\in U_k((E^\vee)^\nat,\cO)$ lie over $Q$, with logarithm $l'$, and let $\theta$ be its
  form on $G_Q$.  In the coordinates $(\theta,v)$ of $\Lie(G_Q\times_EE^\nat)$ the Lie map of the
  homomorphism $W\mapsto(\sigma_q(W),W)$ is $v\mapsto(-\psi(v,l'),v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  By (FG) for $G_W$, the exponential maps $p^k\Lie(G_W)_\cO$ isomorphically onto $U_k(G_W,\cO)$, it
is a homomorphism there, and it commutes with the homomorphism $G_W\to E^\vee$, whose Lie map is
$d\pi$.  (b)  The first partial law is a homomorphism of extensions of $E^\vee$ by $\Gm$,
$m_1\colon G_{W_1}\times_{E^\vee}G_{W_2}\to G_{W_1+W_2}$, inducing multiplication on the two tori, by
the same compatibility axiom (\cite[\S10.2]{Del74}, which uses the notion of SGA~7, VII, 2.1).  The group law of $E^\nat$ is the tensor product of rigidified line bundles with
connection on $E^\vee$, so $m_1^*\theta_{W_1+W_2}=\pr_1^*\theta_{W_1}+\pr_2^*\theta_{W_2}$.  Hence
$\Lie(m_1)$ sends the pair of vectors $(d\pi,\theta_{W_i})^{-1}(q,0)$, $i=1,2$, which is a vector of
the fibre product since both have projection $q$, to $(d\pi,\theta_{W_1+W_2})^{-1}(q,0)$.  The
exponential of the fibre product is the pair of exponentials, and exponentials commute with
homomorphisms of smooth group schemes over $\cO$ on $p^k$ times the Lie lattice, by (FG).  So
$m_1(s(W_1,q),s(W_2,q))=s(W_1+W_2,q)$.  (c)  The first assertion is (b) with (a); the second is (a),
since the unit of $G_W$ is the rigidification point over $(\pi W,0)$ and $U_k$ is the kernel of
reduction modulo $p^k$.  (d)  A homomorphism of $p$-adic Lie groups satisfies $\log\circ f=\Lie(f)\circ\log$
near $1$, and $\Lie(f)$ is read off from the derivative at $0$.  At $W=\exp(l)$, $l$ small, the point
$\sigma_q(W)$ is $s_{12}(l,l')$ of \S\ref{sec:43.2}, and by~\eqref{eq:43.3} the
$\theta$-coordinate of its derivative in $l$, at fixed $l'$, is $-\psi(dl,l')$.
\end{proof}

\emph{The map.}  Assume \textup{(SD)}, write $q_j=d\pi(L'_j)$ and $q=(q_j)_j$, and put
$\gamma=\mathsf Y+\Psi L$ as in \S\ref{sec:43.2}.  By~\eqref{eq:46.1}, and since $\psi$ has a
fixed denominator $d_\psi$ in the integral bases, $\gamma\in p^{\min(\kdepth,\,2\kdepth-v_p(d_\psi))}\Z_p$; we choose
$\kdepth\ge k_p+2+v_p(d_\psi)$, so that $\gamma\in p^{\kdepth}M_r(\Z_p)$.  Let
$\fM^{\rm sp}=[Y\xrightarrow{0}E\times T]$ be the split $1$-motive on the same abelian variety, with
$\Lie$ coordinates $(w,v,y)$.  For $Z\in T(\cO)$, $X\in E^\nat(\cO)$ and $y\in\cO^r$ put
\begin{equation}\label{eq:46.3}
  \Phi(Z,X,y)=\bigl(Z\cdot\exp(\gamma y)\cdot\sigma_q(W),\ W,\ y\bigr),\qquad
  W=X+\exp_{E^\nat}(Ly),
\end{equation}
where $\sigma_q(W)=(s(W,q_j))_j\in G(\cO)$ lies over $\pi W$ and $T$ acts on the torsor $G\to E$.  This
is the map of \cite[\S\S12, 15 and 19]{FW26}, written for the present $1$-motive; we prove its
properties.

\begin{lemma}\label{lem:46.5}
Assume \textup{(SD)}.  The map $\Phi$ is defined on all of $T(\cO)\times E^\nat(\cO)\times\cO^r$ and is a
homomorphism of groups to $\mathbb G(\cO)\times\cO^r$.  It sends the split mark $(1,0,e_i)$ to the
mark $(R_i,P_i^\nat,e_i)$.  It reduces modulo $p^{\kdepth}$ to the canonical identification of the split
special fibre with the special fibre of $M$.  In the $\Lie$ coordinates of
\S\ref{sec:40.4}, $\Phi(\exp\zeta)=\exp(S\zeta)$ for $\zeta\in p^{\kdepth}\Lie$, with $S$
of~\eqref{eq:43.4}.
\end{lemma}

\begin{proof}
\emph{Domain and homomorphism.}  $Ly\in p^{\kdepth}\Lie(E^\nat)_\cO$ and $\gamma y\in p^{\kdepth}\cO^r$, so the two
exponentials converge by (FG) and are homomorphisms in $y$; $\sigma_q$ is defined on all of
$E^\nat(\cO)$ and is a homomorphism by Lemma~\ref{lem:46.4}(c), applied to each $q_j\in p^{\kdepth}$; the
action of $T$ on $G$ is by the group law.  A product of homomorphisms into a commutative group is a
homomorphism.

\emph{Marks.}  $\Phi(1,0,e_i)=(\exp(\gamma_{\bullet i})\sigma_q(\exp L_i),\exp L_i,e_i)$.  By (SD) and
(FG), $\exp L_i=P_i^\nat$.  By Lemma~\ref{lem:43.1}, $\gamma_{ji}=\mathsf Y_{ji}+\psi(L_i,L'_j)=\mathsf
Y'_{ij}=\log(R_{ij}/s_{12}(L_i,L'_j))$, and $s_{12}(L_i,L'_j)=s(P_i^\nat,q_j)$; the quotient
$R_{ij}/s(P_i^\nat,q_j)$ of two points of the fibre of $\cP$ over $(P_i,Q_j)$ lies in $U_{\kdepth}(\Gm,\Z_p)$,
because both points reduce modulo $p^{\kdepth}$ to the rigidification point over $(0,0)$: $R_{ij}$ by (SD),
the unit of $G$ being the rigidification over $(0,Q_j)$, and $s(P_i^\nat,q_j)$ by Lemma~\ref{lem:46.4}(a),
the unit of $G_{P_i^\nat}$ being the rigidification over $(P_i,0)$, the two rigidifications agreeing at $(0,0)$;
so by (FG) the quotient equals $\exp(\gamma_{ji})$.

\emph{Reduction.}  Modulo $p^{\kdepth}$: $\exp(\gamma y)\equiv1$, $\exp(Ly)\equiv0$, $Q_j\equiv0$, and
$\sigma_q(W)$ is the rigidification point over $\pi W$ (Lemma~\ref{lem:46.4}(c)).  By (SD) the special fibre of
$M$ has classes $0$ and marks equal to the rigidification, so it is the split $1$-motive, and
$\Phi$ reduces to the identity in this identification.

\emph{Tangent map.}  For $\zeta=(\zeta_w,\zeta_v,\zeta_y)$ small, $\Phi(\exp\zeta)$ has $y$-coordinate
$\zeta_y$, $E^\nat$-coordinate $\exp(l)$ with $l=\zeta_v+L\zeta_y$, and torus coordinate
$\exp(\zeta_w+\gamma\zeta_y)\sigma_q(\exp l)$, whose logarithm in the coordinates $(\theta_j)_j$ is
$\zeta_w+\gamma\zeta_y-\Psi(l)$ by Lemma~\ref{lem:46.4}(d) with $l'=L'_j$.  As
$\gamma-\Psi L=\mathsf Y$, this is $(\zeta_w-\Psi(\zeta_v)+\mathsf Y\zeta_y,\ \zeta_v+L\zeta_y,\ \zeta_y)=S\zeta$.
\end{proof}

For the packet $\fM=(M\oplus[0\to E'])^{\oplus2}$ we use $\Phi_\fM=(\Phi\times\mathrm{id}_{E'^\nat})^{\times2}$
from $\fM^{\rm sp}=[Y^2\xrightarrow0B\times T^2]$, the split $1$-motive on the original abelian
variety $B$; Lemma~\ref{lem:46.5} holds for it with $S$ acting on the $M$-part of each copy.  Under
(SD) the special fibre of $\fM$ is split, and $\epsilon$ of \S\ref{sec:43.1} is the identity: it is
the unique isomorphism up to isogeny inducing the identity on the graded pieces, and the identity of the
split special fibre is one.

\begin{lemma}\label{lem:46.6}
Assume \textup{(SD)}.  Let $N$ be prime to $p$, $v$ a receiving place, and $\cO_v$ the ring of integers of
$(F_N)_v$, which is unramified over $\Q_p$.  For every $\lambda\in\cT_N(\fM)$ let $Q_\lambda\in\mathbb
G_\fM(\cO_v)\times\cO_v^{2r}$ be its point, with additive coordinate $a/N$, $a\in[0,N)^{2r}$, and let
$Q^{\rm sp}_\lambda$ be the point of $\cT_N(\fM^{\rm sp})$ with the same reduction at $v$.  Then
$\Phi_\fM(Q^{\rm sp}_\lambda)=Q_\lambda$, and the composite of the matching of $Q^{\rm sp}_\lambda$ with
the central point of $\cT_N(\fM_j^\cen)$ by reduction at $v$ \textup{(}on the abelian part through the
marking of $B_j$, and the identity on the torus and lattice coordinates\textup{)} with this identity
is the matching $G_0(v,\sigma)$ of \S\textup{\ref{sec:46.1}}, read in the labels.
\end{lemma}

\begin{proof}
The point $Q_\lambda=(Q,a/N)$ satisfies $NQ=\widetilde u(a)$, and $Q^{\rm sp}_\lambda=(Z_\lambda,X_\lambda,a/N)$
with $X_\lambda\in B^\nat[N]$ and $Z_\lambda\in\mu_N^{2r}$, since $N$ is prime to $p$ and the split
marks are zero.  As $\Phi_\fM$ is a homomorphism sending the split marks to the marks,
$N\Phi_\fM(Q^{\rm sp}_\lambda)=\Phi_\fM(\widetilde u_{\rm sp}(a))=\widetilde u(a)$, so $\Phi_\fM(Q^{\rm
sp}_\lambda)$ is a point of $\cT_N(\fM)$ over $\cO_v$; it has the reduction of $Q^{\rm sp}_\lambda$,
which is that of $Q_\lambda$, because $\Phi_\fM$ reduces to the identity.  Points of the finite
\'etale scheme $\cT_N(\fM)$ over the complete local ring $\cO_v$ are determined by their reductions,
since an \'etale algebra is formally \'etale \cite[17.3.1]{EGA4}, \cite[Tag~00UR]{Stacks}, so a map to
$\cO_v/p^{a-1}$ lifts uniquely to $\cO_v/p^a$ for every $a$; so the two points agree.  For the matching, $\epsilon$ is the identity, so the
matching of \S\ref{sec:46.1} is: reduce, then lift to the central
member; this is the composite described.
\end{proof}

\subsubsection{Plan, and the scales}
\label{sec:46.4.3}

Suppose, for a contradiction, that (i)--(iii) of Theorem~\ref{thm:46.1} hold at some large
prime $\ell$, with fixed implied constants.  All estimates below are uniform in $\ell$, $w$, $h_0$ and
$S$, and ``large'' means larger than a bound depending only on the fixed data and the implied
constants.  One \emph{register} is the whole fixed list; its label module is $V_\orig/NV_\orig$,
$V_\orig\cong\Z^d$ with $d=n(\dim\mathbb V)^2$, and its jets are in the coordinates
$\xi\in\C^d$ of the algebraic Lie frames of the whole list.  We use the scales of
\S\ref{sec:84.1} with $k=\mathsf k$:
\begin{gather*}
  U=\lceil(\log m)^{10\mathsf k}\rceil,\quad R=2^{(\log\log m)^2},\quad l=\lceil(\log m)^3\rceil,\\
  M_{\rm j}=\lceil mR^{40}\rceil,\quad M'_{\rm j}=\lceil mR^{20}\rceil,\quad t=U^{100},\\
  B_i=m\ell^{i\eta}\ (i=1,2,3),\qquad q_{\rm tr}=\lceil m\ell^{\alpha_0/2}\rceil,\qquad P=m\ell^{2\alpha_0},
\end{gather*}
and the relations, valid for all fixed $a,c>0$,
\begin{gather*}
  U^a=o(R),\quad R^a=o(\ell^c),\quad B_1R^a=o(B_2),\quad B_2R^a=o(B_3),\\
  B_3R^a=o(q_{\rm tr}),\quad q_{\rm tr}R^a=o(P),\quad PR^a=o(\min(N,m^2)),
\end{gather*}
which hold because $R=m^{o(1)}$, $\ell\ge m^{1/b}$, $B_{i+1}/B_i=\ell^\eta$,
$q_{\rm tr}/B_3=\ell^{\alpha_0/2-3\eta}$ with $3\eta<\alpha_0/2$, $P/q_{\rm tr}\asymp\ell^{3\alpha_0/2}$, and
$P\le m^{1+2\alpha_0}$ with $2\alpha_0<1$ and $N\ge m^2$.  (We write $q_{\rm tr}$ for the $q$ of
\S\ref{sec:84.1}, which here denotes the Lie classes.)  These definitions and relations involve only $m$, $\ell$,
$\mathsf k$, $b$ and the exponents, so they are unchanged by the marks.

The proof constructs, for the marked list, the same objects as the proof of Theorem~\ref{thm:3.1}:
a division field with the same bounds (\S\ref{sec:46.4.4}); a chart (\S\ref{sec:46.4.5}); a
polynomial approximation of the character jets of the \emph{mixed} period lattice at $\sigma_0$
(\S\ref{sec:46.4.6}); their transport to the receiving places through
Lemma~\ref{lem:46.5} and the jet identity of Lemma~\ref{lem:85.1} (\S\ref{sec:46.4.7}); one right correction
for all rows (\S\ref{sec:46.4.8}); and complete shifts and their localization
(\S\ref{sec:46.4.9}).  These are the four changes: labels and fields
(\S\S\ref{sec:46.4.2}, \ref{sec:46.4.4}), complex jets (\S\ref{sec:46.4.6}), heights and the
right correction (\S\ref{sec:46.4.8}), and the local polynomial (\S\ref{sec:46.4.7}).  The
algebraic part that follows (\S\ref{sec:46.4.10}) uses these objects only through the hypotheses of the
endgame, Proposition~\ref{prop:86.1}.

\subsubsection{The division field}
\label{sec:46.4.4}

Let $F_N$ be as in \S\ref{sec:46.1}: generated over $F$ by the points of $\cT_N(\fM)$, of the
$\cT_N(\fM_j^\cen)$ and the $N$-th roots of unity.  \emph{Galois and degree.}  These finite sets of
$\Qbar$-points are stable under $\Gal(\Qbar/F)$, so $F_N/F$ is Galois, and $\Gal(F_N/F)$ embeds in
$\mathrm{Aut}(\cT_N(\fM))\times\prod_j\mathrm{Aut}(\cT_N(\fM_j^\cen))\times(\Z/N)^\times$.  Each $\cT_N$ is a
free $\Z/N$-module of rank $\dim\mathbb V$ (\S\ref{sec:43.4}), so
$[F_N:F]\le N^{1+(n+1)(\dim\mathbb V)^2}=m^{O(1)}$.  \emph{Ramification.}  There is a finite set
$S_{\rm bad}$ of places of $F$ outside which $\fM$, its marks and the $B_j$ have good models: a
semiabelian scheme with abelian quotient and torus kernel, and integral marks.  At a finite place
$w\notin S_{\rm bad}$ with $w\nmid N$, multiplication by $N$ on the semiabelian scheme is finite
\'etale, being so on the torus and on the abelian scheme, so $\cT_N$ of~\eqref{eq:43.6} is a torsor under
a finite \'etale group scheme over a finite \'etale base and is finite \'etale over the local ring at
$w$; its points are therefore unramified at $w$, as are those of $\cT_N(\fM_j^\cen)$ and the $N$-th
roots of unity.  So $F_N/F$ is unramified outside $S_{\rm bad}$, the places above $\ell$, and the
infinite places.  \emph{Root discriminant.}  Let $P_0$ be the primes below $S_{\rm bad}$ and
$n'=[F_N:F]$.  By \cite[\S1.3, (3)]{Ser81}, $\log d_{F_N}=n'\log d_F+\log N_{F/\Q}(\mathfrak d_{F_N/F})$,
and by \cite[\S1.3, Proposition~5, (6)]{Ser81}, for the Galois extension $F_N/F$,
$\log N_{F/\Q}(\mathfrak d_{F_N/F})\le[F_N:\Q]\bigl(\sum_{q'}\log q'+\log n'\bigr)$, the sum over the
rational primes below the ramified places, which lie in $P_0\cup\{\ell\}$.  Dividing by
$[F_N:\Q]=n'[F:\Q]$,
\[
  \log{\rm rd}(F_N)\le\log{\rm rd}(F)+\sum_{q'\in P_0}\log q'+\log\ell+\log[F_N:F]=O(\log m),
\]
as $\ell\le m$.
\emph{The places above $v_0$.}  $\sum_{v\mid v_0}[(F_N)_v:F_{v_0}]=[F_N:F]$, so
$\sum_{v\mid v_0}\omega_v=\omega_{v_0}$, independent of $N$; and $(F_N)_v$ is unramified over $\Q_p$,
since $F_{v_0}$ is and $w=v_0$ is not in $S_{\rm bad}$ (\S\ref{sec:42.2}) and $p\nmid N$.  The
field $F_N$ contains the imaginary quadratic field $K'$, so it is totally imaginary, and the covering lemma,
Lemma~\ref{lem:84.1}, applies to it: \emph{if $F'$ is a totally imaginary number field of degree
$D'$ and root discriminant ${\rm rd}$, and at every place $v$ a centre and a radius $r_v$ are given,
with $r_v$ in the value group at finite places and the ball equal to the local integers at almost all
places, and $\sum_v\omega_v\log r_v\ge\log(10D'{\rm rd})$, then some element of $F'$ lies in all the
balls.}

\subsubsection{Charts}
\label{sec:46.4.5}

Fix $j$ and the pair $(B,B_j)$ in its smooth affine family $\cA\to S$ over $R_{v_0}=\cO_{F,(v_0)}$ of
\S\ref{sec:42.4}, with sections $s_1$ (original $B$) and $s_0$ (central $B_j$) through one closed
point $\bar x$ of the special fibre; write $A=B$, $A^\cen=B_j$ and $A_{\bar x}=C_B$ for the three
fibres.  This is the setting (D1) of \S\ref{sec:3.1}, so the one-chart lemma,
Lemma~\ref{lem:84.2}, applies: \emph{after shrinking $S$ around $\bar x$ and a finite extension of $F$
unramified at $v_0$, there are a closed immersion $\cA\hookrightarrow\mathbb P^{n_\cA}_S$, linear forms
$h,h_1,\dots,h_4$ over $R_{v_0}$, a polynomial $\Delta\in F[t_1,\dots,t_4]$, an integer $d_\Delta\ge\max(1,\deg\Delta)$, the form
$\Phi_\Delta=X_0^{d_\Delta}c\Delta(X_1/X_0,\dots)$ and $\varsigma=h\Phi_\Delta(h,h_1,\dots,h_4)$, such that
\textup{(1)} $\pi=[h:h_1:\cdots:h_4]$ is finite onto $\mathbb P^4$ on each of the three fibres;
\textup{(2)} with $U_h=A\cap\{h\ne0\}$ and $t_i=h_i/h$, there are $b'_1,\dots,b'_e\in\cO(U_h)$, a basis of
$F(A)/F(t)$, with Gram matrix $G=(\operatorname{Tr}(b'_ib'_k))\in M_e(F[t])$, $\det G=\Delta\ne0$, and a nonzero $\beta\in F[t]$
such that over $\{\beta\ne0\}$ the fibres of $\pi$ have $e$ distinct points and $G_{ik}(t)=\sum_xb'_i(x)b'_k(x)$;
\textup{(3)} $\mathcal U=\cA\cap\{\varsigma\ne0\}$ is affine, $\cA^\nat|_{\mathcal U}\cong\mathcal U\times\A^4$,
and its ring is generated over $\cO(S)$ by the $y_k/h$, $h^{d_\Delta}/\Phi_\Delta$ and four vector coordinates;
\textup{(4)} the zero scheme of $\varsigma$ on each fibre is an ample hypersurface section, proper on
$A_{\bar x}$; \textup{(5)} on $A$, $\mathcal U\cap A=U_h\cap\{\Delta(t)\ne0\}$, and $t_i$, $b'_i$,
$\Delta(t)^{-1}$ are polynomials in the generators.}  Its hypotheses are (D1) for the pair, which
\S\ref{sec:42.4} provides.  The enlargement of $F$ does not change hypotheses (i)--(iii) of
Theorem~\ref{thm:46.1}: the receiving places and outgoing embeddings of the larger division field
restrict to those of $F_N$, the matchings are defined over $F_N$, the normalized sizes do not change,
$H$ keeps its coefficients in $F$, and $K_{j,*}$ is unchanged, its abelian block by
Lemma~\ref{lem:4.1}(3) and its outer blocks being the fixed matrix $S^{-1}$.

For the marks we need, in addition, a frame of the Poincar\'e bundle.  Let $\mathcal E$ be the
N\'eron model of $E$ over $\Z_{(p)}$ and $\cP$ the Poincar\'e bundle on $\mathcal E\times\mathcal E^\vee$.
For a copy $c\in\{1,2\}$ let $\pr_c\colon B\to E$ be the projection onto the $E$-factor of that copy; the
torus torsor of $\fM$ over $B$ is $\prod_{c,j}\pr_c^*\bigl(\cP|_{E\times\{Q_j\}}\bigr)^\times$.

\begin{lemma}\label{lem:46.7}
There are an open $\mathcal V\subset\mathcal E\times\mathcal E^\vee$ containing the generic point of
$\mathcal E_{\F_p}\times\{0\}$, a frame $\sigma_\cP$ of $\cP$ over $\mathcal V$ defined over $\Z_{(p)}$ and
equal to the rigidification on $\mathcal V\cap(\mathcal E\times\{0\})$, and a form $h'$ of some degree $e'$ on
$\mathbb P^{n_\cA}$ with coefficients in $R_{v_0}$, not identically zero on $A_{\bar x}$, with the following
properties, where $\mathcal U'=\cA\cap\{\varsigma h'\ne0\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every field or every unramified ring of integers $\cO$, every $x\in(\mathcal U'\cap\cA_{s_1})(\cO)$, with
  $\cA_{s_1}=s_1^*\cA$ the original abelian scheme, and all $c,j$: $(\pr_cx,Q_j)\in\mathcal V$; and if $\cO$ is an
  unramified ring of integers, $(\pr_cx,Q')\in\mathcal V$ for every $Q'\in U_1(\mathcal E^\vee,\cO)$.
  So $\sigma_T(x)=(\sigma_\cP(\pr_cx,Q_j))_{c,j}$ trivializes the torus torsor of $\fM$ over $\mathcal U'\cap A$.
\item $\mathcal U'$ is affine, $\cA^\nat|_{\mathcal U'}$ is trivial, and the ring of $\mathcal U'^\nat$ is
  generated over $\cO(S)$ by the generators of \textup{(3)} and $h^{e'}/h'$.  On each of the three fibres
  the zero scheme of $\varsigma h'$ is an ample hypersurface section, proper on $A_{\bar x}$.
\item Let $\theta$ run over the invariant vertical vector fields of $\cA^\nat_F$ with values in the frame
  of \textup{(H6)}, the lift $\partial$ of the base derivation of \S\ref{sec:46.4.7}, the invariant
  vector fields of $\fM$ (in the torus coordinates $Z$ relative to $\sigma_T$, the abelian and vector
  coordinates, and the additive coordinates), and the vector fields $D_a$ of
  Lemma~\textup{\ref{lem:46.11}}.  Each is a derivation of the ring of its chart, represented by
  polynomials of degree at most $\delta_0$ in the generators with a common denominator $d_\partial$.  A
  word of length $a$ in them maps a polynomial of degree $b_0$ and coefficient sum $\Sigma$ at an
  embedding to one of degree at most $b_0+a\delta_0$ and coefficient sum at most $\Sigma(C(1+a+b_0))^a$,
  and multiplies the common denominator by at most $d_\partial^a$.  The abelian vertical fields, $\partial$
  and the $D_a$ have a common denominator $d_\partial^{\rm ab}$, dividing $d_\partial$, which depends only on
  the chart of Lemma~\ref{lem:84.2} and on $(\mathcal V,\sigma_\cP)$, not on $h'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The frame.}  $\cP$ is a line bundle on the integral scheme $\mathcal E\times\mathcal E^\vee$, so it is
trivial on an open neighbourhood $\mathcal V$ of the generic point $\xi$ of $\mathcal E_{\F_p}\times\{0\}$,
which we may take affine and defined over $\Z_{(p)}$; the restriction of $\cP$ to $\mathcal E\times\{0\}$
is trivialized by the rigidification, and a frame of a line bundle on an affine open which is given on
a closed subscheme extends after shrinking $\mathcal V$ (multiply any frame by a unit that is a lift
of the given ratio, and remove the zeros of the lift).  \emph{The form.}  Let $Z\subset\cA_{s_1}$ be the union of
the closed sets $\{x:(\pr_cx,Q_j)\notin\mathcal V\}$ and $\{x:(\pr_cx,0)\notin\mathcal V\}$ over all $c,j$.  By
(SD) each $Q_j$ reduces to $0$, so the special fibre of each of these sets misses the generic point of
$(\cA_{s_1})_{\bar x}=A_{\bar x}$, which maps to $\xi$ under $x\mapsto(\pr_cx,0)$.  Hence some form $h'$ with
coefficients in $R_{v_0}$ in the homogeneous ideal of $Z\subset\mathbb P^{n_\cA}_{R_{v_0}}$ does not vanish at that generic
point.  On $\{h'\ne0\}\cap\cA_{s_1}$ the first assertion of (a) holds, over fields and over rings of
integers; for the second, an $\cO$-point of $\mathcal E\times\mathcal E^\vee$ lies in the open $\mathcal V$ as
soon as its closed point does, and $(\pr_c\bar x,\bar Q')=(\pr_c\bar x,0)\in\mathcal V$.
(b)  $\mathcal U'$ is the principal open set of the affine $\mathcal U$ defined by $h'/h^{e'}$, which is
regular on $\{h\ne0\}\supseteq\mathcal U$.  The zero scheme of $\varsigma h'$ on a fibre is the sum of two
effective divisors, each a hypersurface section not containing the special fibre, by
Lemma~\ref{lem:84.2}(4) and the choice of $h'$; it is ample and proper on $A_{\bar x}$.
(c)  Each derivation $\theta$ of the ring $F[x_1,\dots,x_{r_0}]/\mathcal I$ of a chart is induced by
$\tilde\theta=\sum_iP_{\theta,i}\partial/\partial x_i$ for polynomials $P_{\theta,i}$ representing
$\theta(\bar x_i)$: for $q\in\mathcal I$, the image of $\tilde\theta q$ is $\theta(\bar q)=0$.  For the new generator,
$\theta(h^{e'}/h')=-(h^{e'}/h')^2\,\theta(h'/h^{e'})$, and $h'/h^{e'}$ is a polynomial with coefficients in $R_{v_0}$ in
the $y_k/h$; so its representative has the denominator of the $\theta(y_k/h)$, which is why $d_\partial^{\rm ab}$ does
not depend on $h'$ (the degree $\delta_0$ does).  Fix such
representatives, of degree at most $\delta_0$, with $d_\partial P_{\theta,i}$ integral, and let $c_\Sigma$ bound their
coefficient sums at every embedding.  For a monomial $x^\mu$ of degree $b\le b_0$,
$\tilde\theta x^\mu=\sum_i\mu_ix^{\mu-e_i}P_{\theta,i}$ has degree at most $b-1+\delta_0$ and coefficient sum
at most $bc_\Sigma$; by induction a word of length $a$ gives degree at most $b_0+a\delta_0$ and coefficient
sum at most $\Sigma\prod_{s<a}c_\Sigma(b_0+s\delta_0)\le\Sigma(C(1+a+b_0))^a$, and multiplies the denominator
by $d_\partial^a$.  The vector fields listed are regular on the charts: the first two are derivations of the
structure sheaf of $\cA^\nat_F$ (the invariant vertical fields because $\cA^\nat_F$ is a smooth group scheme
over $S$, the lift $\partial$ by \cite[\S3.1 and Theorem~3.4]{FM22}) and restrict to the open chart; the torus fields $Z_k\partial/\partial Z_k$ and the additive fields
$\partial/\partial y_i$ by definition, the lift to $\mathbb G_\fM$ of an invariant field of $\cA^\nat$ in the
coordinates $(Z,X)$ because it differs from the field on $X$ by $\sum_k\rho_k(X)Z_k\partial/\partial Z_k$
with $\rho_k$ the logarithmic derivative of $\sigma_T$, a regular function on $\mathcal U'$; and the
$D_a$ by Lemma~\ref{lem:46.11}.
\end{proof}

\subsubsection{Complex approximation of the mixed characters}
\label{sec:46.4.6}

We work at $\sigma_0$ with one factor of the list, an original $\fM$ with abelian part $B$ of dimension
$g=4$, torus of rank $s=2r$ and lattice of rank $r'=2r$; the character of the list is the product of
the characters of its factors, the approximant below is the product of the approximants, and the
jet of a product is the product of the jets.  Fix an integral basis of $H_1(\fM)$ adapted to the weight
filtration: the first $s$ vectors a basis of $T_B$, mapped by $\Omega=\Omega_\fM$ to $\tau e_k$ in the
coordinates $w=(\theta_k)$ (\S\ref{sec:43.4}); the next $2g$ lifting a basis of $H_1(B)$; the last
$r'$ lifting the basis of $Y$.  The basis of \S\ref{sec:46.1} differs from it by a fixed matrix in
$\GL(\Z)$, which changes $\|r\|_\infty$ by a fixed factor and $\Omega$ by a fixed right factor, so we may
use it.  In it $\Omega$ is block upper triangular for $(T,V,Y)$, with diagonal blocks $\tau\cdot1$,
the period matrix $\Omega_B$ of $B^\nat$ in the induced basis, and $1$; so is $\Omega^{-1}$, with diagonal
blocks $\tau^{-1}$, $\Omega_B^{-1}$, $1$.  Write $r=(r_T,r_B,r_Y)$ for a row.  The exponential of $\fM^\nat$
is $\zeta=(\zeta_w,\zeta_v,\zeta_y)\mapsto(\exp_{\mathbb G}(\zeta_w,\zeta_v),\zeta_y)\in\mathbb G(\C)\times\C^{r'}$,
and its kernel modulo the periods of $\mathbb G$ is the lattice $Y$ acting by
$a\cdot(Q,y)=(Q\cdot\widetilde u(a),y+a)$.  A label $\theta\in N^{-1}\Z^{\dim\mathbb V}/\Z^{\dim\mathbb V}$ is
represented by the point $(Q,a/N)$ with $a\in[0,N)^{r'}$ and $NQ=\widetilde u(a)$, as in
\S\ref{sec:46.4} (Lemma~\ref{lem:46.6}); at $\sigma_0$ it is the image of $\Omega\theta'$ for the
lift $\theta'$ of $\theta$ with additive coordinates in $[0,1)^{r'}$.

\begin{lemma}\label{lem:46.8}
For a row $r$ there is a holomorphic function $\widehat\chi_r$ on $\mathbb G(\C)\times\C^{r'}$ with
$\widehat\chi_r(\exp\zeta)=\exp(\tau r\Omega^{-1}\zeta)$, so that $\exp(\tau r(\theta+\Omega^{-1}\xi))=\widehat\chi_r$
at the point of $\theta$ translated by $\exp\xi$.  Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\widehat\chi_r(Q,y)=\chi^{(0)}_r(Q)\exp(\tau c_ry)$, where $c_r=(r\Omega^{-1})|_{Y_\dR}$,
  $\|c_r\|=O(\|r\|_\infty)$, and $\chi^{(0)}_r$ is a holomorphic homomorphism $\mathbb G(\C)\to\C^\times$;
\item $\chi^{(0)}_r(ZQ)=Z^{r_T}\chi^{(0)}_r(Q)$ for $Z\in T(\C)=(\C^\times)^s$;
\item $\chi^{(0)}_r=\prod_{k\le s}(\chi^{(0)}_{e_k})^{(r_T)_k}\cdot(\chi^B_{r_B}\circ\pr)$, where $\pr\colon\mathbb
  G\to B^\nat$ and $\chi^B_{r_B}(\exp\zeta_v)=\exp(\tau r_B\Omega_B^{-1}\zeta_v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
$r\Omega^{-1}$ is integral on the Betti lattice, so $\zeta\mapsto\exp(\tau r\Omega^{-1}\zeta)$ is invariant under
the periods of $\mathbb G$ and descends to $\mathbb G(\C)\times\C^{r'}$; it is holomorphic, and it is a
character of the additive group of $\zeta$.  (a) Split $\zeta=(\zeta_w,\zeta_v,0)+(0,0,\zeta_y)$; the first
summand gives a character of $\mathbb G(\C)$.  (b) $Z=\exp(w)$ and $\Omega^{-1}(w,0,0)=\tau^{-1}(w,0,0)$ by the
block form, so $\chi^{(0)}_r(Z)=\exp(r_T\cdot w)=Z^{r_T}$.  (c) Characters multiply when rows add.  The
row $(0,r_B,0)$ gives, by (b), a character trivial on $T(\C)$, hence one of $B^\nat(\C)=\mathbb G(\C)/T(\C)$;
on $\exp(\zeta_w,\zeta_v)$ its value is $\exp(\tau r_B(\Omega^{-1}(\zeta_w,\zeta_v,0))_V)=\exp(\tau r_B\Omega_B^{-1}\zeta_v)$
by the block form.
\end{proof}

\emph{On the chart.}  Let $\sigma_{\rm vec}$ be the trivialization of the vector torsor of $B^\nat$ over
$\{h\ne0\}$ of Lemma~\ref{lem:84.2}(3), so that a point of $B^\nat$ over $x\in U_h$ is
$\sigma_{\rm vec}(x)+b$ with vector coordinates $b\in\C^g$, and let $\sigma_T$ be the trivialization of
Lemma~\ref{lem:46.7}(a) over $U_h\cap\{h'\ne0\}$; a point of $\mathbb G$ over $\sigma_{\rm vec}(x)+b$ is
$Z\cdot(\sigma_T(x),\sigma_{\rm vec}(x)+b)$ with torus coordinates $Z$.  Since $(\sigma_T(x),\sigma_{\rm vec}(x)+b)$ is
the product of $(\sigma_T(x),\sigma_{\rm vec}(x))$ and the point $(1,b)$ of the vector kernel, and the
characters of $(\C^g,+)$ are exponentials of linear forms, Lemma~\ref{lem:46.8} gives
\begin{equation}\label{eq:46.4}
  \widehat\chi_r\bigl(Z(\sigma_T(x),\sigma_{\rm vec}(x)+b),y\bigr)
  =Z^{r_T}\exp\bigl(L'_r(b)+\tau c_ry\bigr)\prod_{k\le s}\varphi_k(x)^{(r_T)_k}\,f^B_{r_B}(x),
\end{equation}
where $\varphi_k(x)=\chi^{(0)}_{e_k}(\sigma_T(x),\sigma_{\rm vec}(x))$ is holomorphic and nowhere zero on
$U_h\cap\{h'\ne0\}$, $f^B_{r_B}(x)=\chi^B_{r_B}(\sigma_{\rm vec}(x))$ is holomorphic on $U_h$, and $L'_r$ is a linear
form of norm $O(\|r\|_\infty)$.  The functions $f^B_{r_B}$ are those of the pure case for $B$
(\S\ref{sec:84.4}).

\begin{lemma}\label{lem:46.9}
\textup{(a)} There is $c_*\ge1$ such that $H_k^\pm=(h'/h^{e'})^{c_*}\varphi_k^{\pm1}$ extends to a holomorphic
function on $U_h(\C)$, for every $k$ and both signs.
\textup{(b)} There is $C$ with $\log^+|H_k^\pm(x)|\le Ca^{-C}$ for all $0<a<1$ and $x\in U_h(\C)$ with
$\|h\|(x)\ge a$.
\textup{(c)} For a row $r$ with $\|r\|_\infty\le m$ put
$\Psi_r=\prod_k(H_k^{\operatorname{sgn}(r_T)_k})^{|(r_T)_k|}f^B_{r_B}$.  It is holomorphic on $U_h(\C)$, equals
$(h'/h^{e'})^{c_*|r_T|_1}\prod_k\varphi_k^{(r_T)_k}f^B_{r_B}$ on $U_h\cap\{h'\ne0\}$, and
$\log^+|\Psi_r(x)|\le Cma^{-C}$ where $\|h\|(x)\ge a$.
\end{lemma}

\begin{proof}
(a)  The $k$-th component $\sigma_{T,k}$ of $\sigma_T$ is a rational section of a line bundle $\mathcal L_k$ on
$A$, regular and nowhere zero on $A\cap\{h'\ne0\}$, so its divisor is $\sum_ia_{k,i}D_i$ with $D_i$ the prime
divisors in $A\cap\{h'=0\}$; let $m_i\ge1$ be the order of $h'$ along $D_i$ and $c_*=\max\lceil|a_{k,i}|/m_i\rceil$.
Near $x_0\in U_h(\C)$ choose an algebraic frame $\tau_0$ of $\mathcal L_k$; then $\sigma_{T,k}=u\tau_0$ with $u$
rational and $\operatorname{div}u=\sum_ia_{k,i}D_i$ near $x_0$, and by Lemma~\ref{lem:46.8}(b)
$\varphi_k=u\cdot\chi^{(0)}_{e_k}(\sigma'_T,\sigma_{\rm vec})$ with $\sigma'_T$ the section with $k$-th component $\tau_0$,
the other components being local algebraic frames; by Lemma~\ref{lem:46.8}(b) the value of
$\chi^{(0)}_{e_k}$ does not depend on them; the last factor is holomorphic and nowhere zero near $x_0$.  As $h\ne0$ on $U_h$, the divisor of $H_k^\pm$
near $x_0$ is $\ge\sum_i(c_*m_i\mp a_{k,i})D_i\ge0$, so $H_k^\pm$ is holomorphic there.
(b)  Cover $A(\C)$ by finitely many compact sets $K_\alpha$, each inside an affine $W_\alpha=A\cap D_+(H_\alpha)$
carrying an algebraic frame $\tau_\alpha$ of $\mathcal L_k$, the other torus components being local algebraic
frames on which, by Lemma~\ref{lem:46.8}(b), the value of $\chi^{(0)}_{e_k}$ does not depend, and a section
$\sigma_\alpha$ of the vector torsor, with
$\|H_\alpha\|\ge c_H>0$ on $K_\alpha$.  On $K_\alpha$ the function $g_\alpha=\chi^{(0)}_{e_k}(\tau_\alpha,\sigma_\alpha)$, continuous
and nowhere zero, satisfies $|\log|g_\alpha||\le C$.  On $K_\alpha\cap U_h$,
$H_k^\pm=\bigl[(h'/h^{e'})^{c_*}(\sigma_{T,k}/\tau_\alpha)^{\pm1}\bigr]g_\alpha^{\pm1}\exp\bigl(\pm\ell_k(\sigma_{\rm vec}-\sigma_\alpha)\bigr)$,
with $\ell_k$ the linear form of $\chi^{(0)}_{e_k}$ on the vector kernel.  The bracket is a rational
function regular on $W_\alpha\cap U_h=A\cap D_+(H_\alpha h)$, by the divisor count in (a), and
$\sigma_{\rm vec}-\sigma_\alpha$ is a regular map to $\C^g$ there; this set is closed in the affine space
$D_+(H_\alpha h)$, so both are quotients $Q(y)/(H_\alpha(y)h(y))^\kappa$ with forms $Q$ and a fixed $\kappa$, hence
bounded by $C\|h\|(x)^{-\kappa}$ on $K_\alpha$.  So $\log^+|H_k^\pm|\le C+\kappa\log(1/a)+Ca^{-\kappa}$.
(c)  Holomorphy and the identity follow from (a).  For $f^B_{r_B}$, write $r_B$ as a sum of at most a
fixed number of rows of sup norm at most $m$; $f^B$ is multiplicative in the row, and for each summand
the pure bound of Lemma~\ref{lem:84.3}, \emph{$\sup\{\log^+|f_r(x)|:x\in U_h(\C),\ \|h\|(x)\ge a\}\le Cma^{-C}$
for $\|r\|_\infty\le m$}, applies to $B$ and its chart.  Add the bound of (b) times $|r_T|_1\le sm$.
\end{proof}

\begin{lemma}\label{lem:46.10}
Let $F$ be holomorphic on $U_h(\C)$ with $\log^+|F(x)|\le C_Fm\|h\|(x)^{-C_F}$.  For $t\in\C^4$ with
$\beta(t)\ne0$ put $p^F_i(t)=\sum_{\pi x=t}b'_i(x)F(x)$.  Then each $p^F_i$ extends to an entire function,
$\log\sup_{\|t\|_\infty\le T}|p^F_i(t)|\le Cm(1+T)^C$ for $T\ge1$, with $C$ depending only on $C_F$ and the
chart, and for $x\in U_h(\C)$ with $\Delta(\pi x)\ne0$,
\begin{equation}\label{eq:46.5}
  F(x)=\Delta(t)^{-1}\sum_{i,k}b'_i(x)(\adj G)_{ik}(t)\,p^F_k(t),\qquad t=\pi(x).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Holomorphy off $\{\beta=0\}$.}  Over $\{\beta\ne0\}$ the map $\pi$ is \'etale with $e$ points in each fibre,
so by the inverse function theorem and properness the fibre points are locally $e$ holomorphic
functions of $t$, and $p^F_i$ is holomorphic there.  \emph{Bounds.}  The forms $h,h_1,\dots,h_4$ have no
common zero on $A$, so $\max(|h(y)|,|h_i(y)|)\ge c_1\|y\|$ on $A(\C)$ by compactness; if $\pi(x)=t$ with
$\|t\|_\infty\le T$ then $|h_i(y)|\le T|h(y)|$, so $\|h\|(x)\ge c_1(1+T)^{-1}$.  Each $b'_i$ is regular on
$U_h$, which is closed in the affine space $\{h\ne0\}$, so $b'_i=Q_i(y)/h(y)^{\kappa}$ and
$|b'_i(x)|\le C\|h\|(x)^{-\kappa}$.  With the hypothesis,
$|p^F_i(t)|\le eC(1+T)^{\kappa}\exp(C_Fm(c_1^{-1}(1+T))^{C_F})$ on $\{\beta\ne0,\ \|t\|_\infty\le T\}$.
\emph{Removability.}  Let $\beta(t_0)=0$.  Choose linear coordinates $(t',t_4)$ in which the top homogeneous part of
$\beta$ does not vanish at $e_4$, so that $z\mapsto\beta(t',z)$ is a nonzero polynomial for every $t'$, and
$r_0>0$ and a neighbourhood $N'$ of $t'_0$ with $\beta(t',t_{0,4}+z)\ne0$ for $t'\in N'$, $|z|=r_0$.  For
$t'\in N'$, $|t_4-t_{0,4}|<r_0$, the Cauchy integral $P(t',t_4)=\frac1{2\pi i}\oint_{|\zeta-t_{0,4}|=r_0}
p^F_i(t',\zeta)(\zeta-t_4)^{-1}d\zeta$ is holomorphic; for fixed $t'$ the function $p^F_i(t',\cdot)$ is
holomorphic and bounded on the disc minus finitely many points, so it extends across them and equals
$P(t',\cdot)$.  These local extensions agree on the dense set $\{\beta\ne0\}$, so $p^F_i$ is entire, with the
same bound by continuity.  \emph{Inversion.}  For $\beta(t)\Delta(t)\ne0$ with fibre $x_1,\dots,x_e$ and
$B_t=(b'_i(x_l))_{i,l}$, $G(t)=B_tB_t^{\mathsf T}$ and $p^F(t)=B_t(F(x_l))_l$, so $B_t$ is invertible,
$B_t^{-1}=B_t^{\mathsf T}G(t)^{-1}$, and $(F(x_l))_l=B_t^{\mathsf T}\Delta(t)^{-1}(\adj G)(t)p^F(t)$.  The
identity $\Delta(\pi x)F(x)=\sum b'_i(x)(\adj G)_{ik}(\pi x)p^F_k(\pi x)$ holds on a dense open set of $U_h(\C)$
and both sides are holomorphic, so it holds everywhere.
\end{proof}

\emph{Polynomial approximation.}  Put $\rho=R^{-a_\rho}$ with $a_\rho$ fixed below, $M_{\rm T}=\lceil B_2R\rceil$,
and call \emph{tubes at threshold $\epsilon$} the sets where $\|h\|<\epsilon$, $\|\Phi_\Delta(h,h_1,\dots,h_4)\|<\epsilon$ or
$\|h'\|<\epsilon$.  Outside the tubes at threshold $2\rho$, and on complex neighbourhoods of size $c\rho$ in the
torus parameters of real points outside the tubes at threshold $3\rho$ (with $c$ fixed so small that
these stay outside the tubes at threshold $2\rho$, the norms being Lipschitz on the compact models):
$|t_i|\le C/\rho$; $|b'_i|$, $|\adj G(t)|$, $|\Delta(t)^{-1}|$, $|h^{e'}/h'|$ and the vector coordinates $|b|$
are at most $\rho^{-C}$, the last because the points with real parameters, and their neighbourhoods of size $c\rho$, have
$B^\nat$-components in a fixed compact set, so on each $K_\alpha$ of Lemma~\ref{lem:46.9}(b) the difference from
the local section $\sigma_\alpha$ is bounded and $|\sigma_\alpha-\sigma_{\rm vec}|\le C\|h\|^{-\kappa}$; for the torus
coordinates, $Z_k=\chi^{(0)}_{e_k}(Q)/\bigl(\varphi_k(x)\exp(L'_{e_k}(b))\bigr)$ (Lemma~\ref{lem:46.8}(b)
and~\eqref{eq:46.4}), with $|L'_{e_k}(b)|\le C\rho^{-C}$, and $|\chi^{(0)}_{e_k}(Q)|^{\pm1}$ is
bounded on these neighbourhoods, because $\widehat\chi_{e_k}$ has modulus $1$ at real parameters and
$|\exp(\tau c_{e_k}y)|^{\pm1}$ is bounded for $|y|\le3$; so $\log|Z_k^{\pm1}|\le C\rho^{-C}$ by
Lemma~\ref{lem:46.9}(b), $\varphi_k^{\mp1}=H_k^\mp(h^{e'}/h')^{c_*}$; and $|\mathrm{Re}\,y|\le2$.  Apply Lemma~\ref{lem:46.10} to $F=\Psi_r$ (Lemma~\ref{lem:46.9}(c)), write
$p_k=\sum_\alpha c_{k\alpha}t^\alpha$ and let $p_k^{\le M}$ be its part of degree at most $M=M_{\rm T}$.  On
$\|t\|_\infty\le2C/\rho$, Cauchy's inequalities on the polydisc of twice this radius give
$|c_{k\alpha}|\le2^{O(m\rho^{-C})}(4C/\rho)^{-|\alpha|}$, so $|p_k-p_k^{\le M}|\le2^{O(m\rho^{-C})}O((1+M)^42^{-M})$.  The
exponential $\exp(L'_r(b)+\tau c_ry)$, of exponent at most $W_0=Cm\rho^{-C}$, differs from its Taylor
polynomial $E_M$ of degree $M$ by at most $2^{-M}e^{2W_0}$.  By~\eqref{eq:46.4} and
Lemma~\ref{lem:46.9}(c), on $U_h\cap\{h'\ne0\}$
\[
  \widehat\chi_r=Z^{r_T}\bigl(h^{e'}/h'\bigr)^{c_*|r_T|_1}\exp\bigl(L'_r(b)+\tau c_ry\bigr)\Psi_r ,
\]
and we take the \emph{approximant}
\[
  f_r=Z^{r_T}\bigl(h^{e'}/h'\bigr)^{c_*|r_T|_1}\,E_M\cdot\Delta(t)^{-1}\sum_{i,k}b'_i(\adj G)_{ik}(t)\,p_k^{\le M}(t),
\]
a polynomial in the generators of Lemma~\ref{lem:46.7}(b), in $Z^{\pm1}$ and in $y$, once $t_i$, $b'_i$ and
$\Delta(t)^{-1}$ are written through the generators (Lemma~\ref{lem:84.2}(5)).  The prefactor has
$\log|\cdot|\le Cm\rho^{-C}$ on the neighbourhoods, so by~\eqref{eq:46.5} the distance from $\widehat\chi_r$
is at most $2^{-M+O(m\rho^{-C})+O(\log(1/\rho))}\le2^{-M_{\rm T}/2}$, because
$m\rho^{-C}+M_{\rm j}\log(m/\rho)+B_2=o(M_{\rm T})$.  Its degree is $O(M_{\rm T})$: the torus and $h^{e'}/h'$
exponents are $O(m)$.  Its coefficients sum, at every embedding, to at most $2^{O(M_{\rm T}\log(2m))}$:
the Taylor coefficients of $p_k$ give $2^{O(m\rho^{-C})}$, those of $E_M$ at most $(Cm)^s/s!$ in degree $s$,
and the fixed polynomials $C^{O(M_{\rm T})}$.  Round every coefficient to a number
$(u+u'\omega_{\rm im})2^{-\lceil M_{\rm T}(\log(2m))^2\rceil}$ with $u,u'\in\Z$ and $\omega_{\rm im}$ an integral generator of
$\cO_{K'}$ (the generator of \S\ref{sec:3.1}, for $F_{\rm im}=K'$); such a number has the same absolute
value at both complex embeddings of $K'$, and the rounding error is at most
$(1+|\omega_{\rm im}|)2^{-\lceil M_{\rm T}(\log(2m))^2\rceil}$; there are $2^{O(\log M_{\rm T})}$ monomials, each at most
$\rho^{-O(M_{\rm T})}$ on the neighbourhoods, so the rounding costs $o(2^{-M_{\rm T}})$, and the rounded
coefficients have joint size and individual sizes above $v_0$ at most $B_2R^{O(1)}$, being integral
outside $2$.

\emph{Jets.}  At a retained grid point, outside the tubes at threshold $8\rho$ (the additive coordinate
$a/N\in[0,1)^{r'}$ needs no restriction on the original side, as $|\mathrm{Re}\,y|\le2$ on the
neighbourhoods), the approximation holds on the polydisc of radius $c\rho$ in the $\Lie$ variables
$\xi$, so by Cauchy the coefficients of $\xi^\alpha$, $|\alpha|<M_{\rm j}$, of the two jets differ by at most
$2^{-M_{\rm T}/2}(c\rho)^{-|\alpha|}$, and the multiplication operators by the approximant and by the
character differ, on the retained jets in the delta-times-monomial basis, by at most
$2^{-M_{\rm T}/2+O(M_{\rm j}\log(m/\rho))}\le2^{-B_2}$.

\emph{Tubes.}  For fixed $a\in[0,N)^{r'}$ the abelian projections of the labels with additive coordinate
$a/N$ are a translate of $B[N]$, since $N\pi(Q)$ is the abelian projection of $\widetilde u(a)$.  The tube
lemma, Lemma~\ref{lem:84.5}, applies to the forms $h$, $\Phi_\Delta(h,\dots)$ and $h'$, none of which vanishes
identically on the original, central or conjugate models (Lemma~\ref{lem:46.7}(b)): \emph{for a form $\phi$
not vanishing identically on a fixed compact model $Y$, $\mathrm{vol}\{\|\phi\|\le\epsilon\}\le C\epsilon^c$, and for
every translate $\Theta$ of the grid $N^{-1}\Z^{2g}/\Z^{2g}$ and $\epsilon\ge1/N$ the proportion of $\theta\in\Theta$
with $\|\phi\|(\theta)\le\epsilon$, or in its $C''\epsilon$-neighbourhood, is at most $C'\epsilon^c$.}  Applied to each
slice, with $\epsilon=8\rho$, the rows in the tubes on every original, central and conjugate model form a
fraction $O(\rho^c)$, which is $O(R^{-100})$ once $a_\rho\ge100/c$.  We fix $a_\rho\ge\max(100,100/c)$, so that also
$\rho=O(R^{-100})$, as \S\ref{sec:46.4.9} uses.

\subsubsection{Transport of the marked jets}
\label{sec:46.4.7}

\emph{The pure transport.}  For each pair take \'etale coordinates $z_i$ on $S$ at $\bar x$, for $u_*\in F$ a uniformizer of $\cO_{F,(v_0)}$, which divides
every $z_i(s_1)-z_i(s_0)$ since these lie in the maximal ideal, the slopes $a_i\in F$, the derivation $\sum_ia_i\partial_{z_i}$ of $S$ and its lift $\partial$ to $\cA^\nat_F$ given by
the canonical $D$-group structure \cite[Theorem~3.4]{FM22}, one $\lambda_*$ with $|u_*|<|\lambda_*|<1$ for the whole
list, and the product path (Remark~\ref{rem:4.2}).  By Lemma~\ref{lem:4.1}(2)--(4), whose
hypotheses (H1)--(H7) hold for these data, the horizontal transport $L(u)$ and $L(u)^{-1}$ have entries in
the Tate algebra of the disc $|u|\le|\lambda_*|$, with a bound $C_L$, and $K^B_{j,*}=L(u_*)^{-1}$; and \emph{for
every $G(u)=\sum_hG_hu^h$ with $G(\lambda_*t)$ in the Tate algebra, $|G(u_*)-\sum_{h\le H}G_hu_*^h|\le
\|G\|_{|\lambda_*|}(|u_*|/|\lambda_*|)^{H+1}$}.  For a matched $N$-torsion point of $C_B$ avoiding the special polar
divisor of $\mathcal U'$, Lemma~\ref{lem:4.4} gives the horizontal $N$-torsion section $T(u)$ of
$\cA^\nat$ over the disc, with fibres the central and the original torsion points, along which every
regular function of $\mathcal U'^\nat$ has Gauss norm at most $1$; its hypotheses are (H1)--(H6) and
$\bar Q\notin\mathcal D_{\bar x}$ for $\mathcal D$ the complement of the affine $\mathcal U'$
(Lemma~\ref{lem:46.7}(b)).  For a polynomial $g$ in the generators of the original chart, lifted
termwise to $\tilde g$ with constant coefficients, the jet identity, Lemma~\ref{lem:85.1}(2), reads
\begin{equation}\label{eq:46.6}
  \sum_{a\ge0}\frac{u^a}{a!}\mathscr J_{T(0)}\bigl((\partial^a\tilde g)|_{s_0}\bigr)(\xi)=\mathscr J_{T(u)}\tilde g\bigl(L(u)\xi\bigr)
  \quad\text{in }K''[[u]][\xi]/(\xi)^{M_{\rm j}},
\end{equation}
where $\mathscr J_Tg(\xi)=\sum_{|\alpha|<M_{\rm j}}\xi^\alpha(X^\alpha g)(T)/\alpha!$ is the jet along the invariant
vertical vector fields $X_k$ of the frame (H6).  Put $\cT_{n_\partial}g=\sum_{a\le n_\partial}u_*^a(\partial^a\tilde g)|_{s_0}/a!$.

\begin{lemma}\label{lem:46.11}
Let $\mathcal G=\cP\times_{\mathcal E}\mathcal E^\nat$ over $\mathcal E^\nat\times\mathcal E^\vee$, a group over
$\mathcal E^\nat$ for the second law, with fibres $G_W$; let $D_a$ be its vertical invariant vector fields with
values $(d\pi,\theta_W)^{-1}(e_a,0)$, and $\varsigma_0(P)=P/\sigma_\cP(P)$ on the preimage of $\mathcal V$.
Let $d_\partial^{\rm ab}$ be the denominator of Lemma~\textup{\ref{lem:46.7}(c)} and
$k_1=k_p+v_p(d_\partial^{\rm ab})+1$.
For $W\in\mathcal E^\nat(\cO)$ over a point of the chart and $q'\in p^{k_1}\Lie(E^\vee)_\cO$,
\[
  \varsigma(W,q'):=\varsigma_0\bigl(s(W,q')\bigr)=\sum_\alpha c_\alpha(W)q'^\alpha,\qquad
  c_\alpha=\frac1{\alpha!}\,(D^\alpha\varsigma_0)\circ e,
\]
where $e$ is the unit section, the constant coefficient ($\alpha=0$) is $1$, each $c_\alpha$ is a polynomial in the generators of the chart of
$\mathcal E^\nat$ of degree $O(1+|\alpha|)$, coefficient sum $(C(1+|\alpha|))^{|\alpha|}$ and denominator dividing
$(d_\partial^{\rm ab})^{|\alpha|}\alpha!$, and $|c_\alpha(W)q'^\alpha|_p\le p^{-|\alpha|}$.
\end{lemma}

\begin{proof}
The $D_a$ commute, being invariant vector fields on the commutative fibres, and they are algebraic in $W$
because $\theta_W$ depends algebraically on $W$ (Lemma~\ref{lem:46.7}(c)).  For a function $\phi$ regular near
the unit of $G_W$, $\phi(\exp_{G_W}(\sum_aq'_av_a))=\sum_\alpha q'^\alpha(D^\alpha\phi)(e_W)/\alpha!$ as formal series, since
both sides are the expansion of the flow of the commuting invariant fields; with $v_a=(d\pi,\theta_W)^{-1}(e_a,0)$
this is the formula.  The unit $e_W$ lies over $(\pi W,0)\in\mathcal V$ (Lemma~\ref{lem:46.7}(a)), so
$\varsigma_0$ and the generators are regular there, and composing with $e$ is a fixed polynomial
substitution; the degree, coefficient and denominator bounds are Lemma~\ref{lem:46.7}(c).  At an
integral $W$ the generators are integral, so $|c_\alpha(W)|\le|d_\partial^{\rm ab}|^{-|\alpha|}|\alpha!|^{-1}\le
p^{|\alpha|(v_p(d_\partial^{\rm ab})+1/(p-1))}$, and $|q'^\alpha|\le p^{-k_1|\alpha|}$.  Both sides are analytic on this disc, the
left by (FG) and Lemma~\ref{lem:46.4}(a), and they have the same expansion.
\end{proof}

We fix $\kdepth\ge k_1+1$ in (SD), besides the condition of \S\ref{sec:46.4.2}.  The order of choices is
not circular: $\kdepth$ depends only on $p$, on $d_\psi$ and on the denominator $d_\partial^{\rm ab}$ of
Lemma~\ref{lem:46.7}(c), which depend only on $E$, the charts of the pairs and $(\mathcal V,\sigma_\cP)$, none of
which involves the points or the marks; then $n$ is a multiple of $c_0(\kdepth)$ (Lemma~\ref{lem:46.3}); then the
classes $Q_j$, the form $h'$ and the trivialization $\sigma_T$ are fixed.

\emph{The local polynomial.}  Let $f$ be the rounded approximant of \S\ref{sec:46.4.6} for one
factor, written as $f=\sum_{\mu}a_\mu Z^{\mu_T}x^{\mu_B}y^{\mu_Y}$ in the torus coordinates, the generators $x$
of $\mathcal U'^\nat\cap A$ and the additive coordinates; let $D_f$ bound its degree and the joint and local
logarithmic sizes of its coefficients, so $D_f=B_2R^{O(1)}=o(P)$.  Introduce independent variables
$\Lambda'=(L'',\gamma'',q'')$ of the shapes of $(L,\gamma,q)$.  Let $\mathsf F(Z,X,y;\Lambda')$ be the part of total
degree at most $A_1=\lceil C_1P\rceil$ in $\Lambda'$ of the formal series obtained from
$f\bigl(Z\exp(\gamma''y)\varsigma(W,q''),W,y\bigr)$, with $W=X+\exp(L''y)$, by the expansions
\[
  g\bigl(X+\exp(L''y)\bigr)=\sum_\beta\frac{(L''y)^\beta}{\beta!}(X^\beta g)(X),\qquad
  \exp(\gamma''y)=\sum_a\frac{(\gamma''y)^a}{a!},
\]
applied to each generator and to each $c_\alpha$ of Lemma~\ref{lem:46.11}, and the expansion of
Lemma~\ref{lem:46.11} in $q''$, followed, for negative torus exponents, by the geometric series of
$\varsigma(W,q'')^{-1}=\bigl(1+\sum_{\alpha\ne0}c_\alpha q''^\alpha\bigr)^{-1}$, which exists since its constant term is $1$.  So $\mathsf F=\sum Z^ky^e\Lambda'^c\,\mathsf g_{k,e,c}(X)$ with $\mathsf
g_{k,e,c}$ polynomials in the generators of the original chart of $B^\nat$.

\begin{lemma}\label{lem:46.12}
\textup{(a)} $\mathsf F$ has degree $O(D_f+A_1)$, its coefficients have a common denominator dividing
$((d_\partial^{\rm ab})^{A_1}A_1!)^{O(1)}$ times that of $f$, joint size $O((D_f+A_1)\log(D_f+A_1))$ and local sizes above
$v_0$ of $O(D_f+A_1)$.  \textup{(b)} At every receiving place, at every point $(Z,X,y)$ with $Z\in T(\cO_v)$, $X$
integral over a point of the chart reducing outside its special polar divisor, and $y\in\cO_v^{r'}$, and
for $\Lambda'=\Lambda_*=(L,\gamma,q)$,
\[
  \bigl|(f\circ\Phi)(Z,X,y)-\mathsf F(Z,X,y;\Lambda_*)\bigr|_v\le2^{D_f}p^{-A_1};
\]
more precisely, the part $\mathsf F_n$ of the full series of total degree $n$ in $\Lambda'$ satisfies
$|\mathsf F_n(Z,X,y;\Lambda_*)|_v\le2^{D_f}p^{-n}$, and the full series sums to $(f\circ\Phi)(Z,X,y)$.
\end{lemma}

\begin{proof}
(a)  A term of degree $b$ in the second argument expansion and $a$ first-variable derivatives has degree
$O(1+a+b)$ in the generators and denominator dividing $(a+b)!\,(d_\partial^{\rm ab})^{O(a+b)}$, by
Lemma~\ref{lem:46.7}(c) and Lemma~\ref{lem:46.11}; a monomial $Z^k$ contributes
$k^a(\gamma''y)^a/a!$ with $|k|\le D_f$; products are truncated at total degree $A_1$, so one common factorial
$A_1!$ to a bounded power suffices, and the multinomial bound gives the archimedean estimate.  At places
above $v_0$ the factorials cost $v_p(a!)\log p\le a\log p/(p-1)$.  (b)  At $\Lambda_*$ every series converges and
the sum is $f\circ\Phi$: by (SD), $|L|,|\gamma|,|q|\le p^{-\kdepth}$; $|(X^\beta g)(X)|\le|d_\partial^{\rm ab}|^{-|\beta|}$ at integral $X$
for a generator $g$; $|k^a/a!|\le p^{a/(p-1)}$; and Lemma~\ref{lem:46.11} for $\varsigma$, which also bounds by $p^{-n}$ the terms
of degree $n$ in $q''$ of the geometric series of $\varsigma^{-1}$, since the constant term of $\varsigma$ is $1$.  Since
$\kdepth\ge v_p(d_\partial^{\rm ab})+k_p+2$, every term of total degree $n$ in $\Lambda_*$ has $|\cdot|_v\le p^{-n}$ times the
coefficient of $f$, which is at most $2^{D_f}$; the ultrametric inequality bounds the tail of degree
$>A_1$.
\end{proof}

\begin{lemma}\label{lem:46.13}
Let $v$ be a receiving place, $\lambda$ a retained original row of the $j$-th block, $Q_\lambda$ its point,
$Q^{\rm sp}_\lambda=(Z_\lambda,X_\lambda,a/N)$ as in Lemma~\textup{\ref{lem:46.6}}, and
$Q^\cen_\lambda=(Z_\lambda,X'_\lambda,a/N)$ the matched point of $\fM_j^\cen$.  Then, in coefficient norm at $v$,
\[
  \Bigl|\mathscr J_{Q_\lambda}f(\xi)-\mathscr J_{Q^\cen_\lambda}\bigl(\cT_{n_\partial}\mathsf F\bigr)\bigl(K_{j,*}\xi;\Lambda_*\bigr)\Bigr|_v
  \le2^{-60P},
\]
for $n_\partial=\lceil C_2P\rceil$, $C_1$ and then $C_2$ fixed large; here $\cT_{n_\partial}$ acts on the
$\mathsf g_{k,e,c}$, and the jets on the left and right are along the invariant vector fields of $\fM^\nat$
and of $(\fM_j^\cen)^\nat$ in the algebraic Lie frames.
\end{lemma}

\begin{proof}
\emph{Step 1 (the homomorphism).}  By Lemma~\ref{lem:46.5} and Lemma~\ref{lem:46.6},
$\Phi(Q^{\rm sp}_\lambda\exp\zeta)=Q_\lambda\exp(S\zeta)$ for small $\zeta$.  The jet of a regular function along the
invariant vector fields is the Taylor expansion of its translate by the exponential, so
$\mathscr J_{Q^{\rm sp}_\lambda}(f\circ\Phi)(\zeta)=\mathscr J_{Q_\lambda}f(S\zeta)$; put $\zeta=S^{-1}\xi$.
\emph{Step 2 (truncation).}  Write the full series of Lemma~\ref{lem:46.12} as $\sum_n\mathsf F_n$, with
$\mathsf F_n$ homogeneous of degree $n$ in $\Lambda'$, so $\mathsf F=\sum_{n\le A_1}\mathsf F_n$.  Each $\mathsf F_n$ is a
polynomial in the coordinates of the split chart, and the proof of Lemma~\ref{lem:46.12}(b) bounds every
coefficient of $\mathsf F_n(\cdot;\Lambda_*)$, as a polynomial in the generators, by $2^{D_f}p^{-n}$; so the jet
coefficients $(X^\alpha\mathsf F_n)(Q^{\rm sp}_\lambda;\Lambda_*)/\alpha!$, $|\alpha|<M_{\rm j}$, are at most
$2^{D_f}p^{-n+|\alpha|(v_p(d_\partial)+1)}$, by Lemma~\ref{lem:46.7}(c) and $v_p(\alpha!)\le|\alpha|$.  At the points
$Q^{\rm sp}_\lambda\exp\zeta$, $|\zeta|\le p^{-\kdepth}$, which satisfy those hypotheses, $(f\circ\Phi)=\sum_n\mathsf F_n(\cdot;\Lambda_*)$
with terms tending to $0$ uniformly, so the Taylor coefficients in $\zeta$ of $f\circ\Phi$ are the sums of those of
the $\mathsf F_n$.  Hence the jets of $f\circ\Phi$ and of $\mathsf F(\cdot;\Lambda_*)$ at $Q^{\rm sp}_\lambda$ differ, coefficientwise,
by at most $2^{D_f}p^{-A_1+M_{\rm j}(v_p(d_\partial)+1)}$.  The change of variables by $S^{-1}$ costs $O(M_{\rm j})$ bits.
\emph{Step 3 (the pure transfer).}  The frame $e$ of (H6) restricts at $s_1$ and $s_0$ to frames that
differ from the algebraic Lie frames of $B$ and $B_j$ by fixed matrices $E_1,E_0\in\GL_8(F)$; in the algebraic
frames the jets are the $e$-jets after the substitutions $\xi\mapsto E_1\xi$, $\xi\mapsto E_0\xi$, and the transport
is $E_0^{-1}K^{B,e}_{j,*}E_1$, which is the $K^B_{j,*}$ of \S\ref{sec:43.6} read in the algebraic frames, as
Theorem~\ref{thm:46.1} requires.  We compute in the frame $e$ and change frames at the end.  In $\mathsf F=\sum Z^ky^e\Lambda'^c\mathsf g_{k,e,c}(X)$ the torus, additive and
parameter coordinates are constant on the family, and the jet of $\mathsf F$ at $Q^{\rm sp}_\lambda$ is
$\sum Z_\lambda^k\exp(k\zeta_w)(a/N+\zeta_y)^e\Lambda'^c\mathscr J_{X_\lambda}\mathsf g_{k,e,c}(\zeta_v)$, truncated below degree
$M_{\rm j}$; the same holds at $Q^\cen_\lambda$ with $X'_\lambda$.  Apply~\eqref{eq:46.6} to each $\mathsf g_{k,e,c}$,
with $T(u)$ through $X'_\lambda=T(0)$ and $X_\lambda=T(u_*)$, and substitute $\xi\mapsto K^B_{j,*}\zeta_v$.  After
$u=\lambda_*t$ the right side has Tate-algebra coefficients, with logarithmic Gauss norm at most
$M_0+C(\deg\mathsf F+M_{\rm j}+1)+M_{\rm j}\log C_L$, where $M_0=O(D_f+A_1)$ bounds the local sizes of the
coefficients (Lemma~\ref{lem:46.12}(a)): the generators along $T$ have Gauss norm at most $1$, invariant
derivatives add one fixed denominator per step, divided derivatives cost $O(M_{\rm j})$, and each
$\xi$-monomial of degree $<M_{\rm j}$ uses fewer than $M_{\rm j}$ entries of $L$ or of $K^B_{j,*}$.  Evaluation at $u_*$ is a
ring homomorphism and $L(u_*)K^B_{j,*}=1$; so the tail bound of Lemma~\ref{lem:4.1}(4) gives
$|\mathscr J_{X_\lambda}\mathsf g(\zeta_v)-\mathscr J_{X'_\lambda}(\cT_{n_\partial}\mathsf g)(K^B_{j,*}\zeta_v)|\le
2^{-c(n_\partial+1)+O(D_f+A_1+M_{\rm j})}$ with $c=\log(|\lambda_*|/|u_*|)>0$.  The torus, additive and parameter
factors are bounded by $1$ at $v$ ($|Z_\lambda|=1$, $|a/N|_v\le1$, $|\Lambda_*|\le1$).  As
$\mathrm{diag}(1,K^B_{j,*},1)S^{-1}=K_{j,*}$ by~\eqref{eq:43.10}, the central jet of $\cT_{n_\partial}\mathsf F$ in the increment
$\mathrm{diag}(1,K^B_{j,*},1)\zeta$, $\zeta=S^{-1}\xi$, is the right side of the claim.
\emph{Sizes.}  The total error is at most $2^{D_f-A_1\log p+O(M_{\rm j})}+2^{-c\,n_\partial+O(D_f+A_1+M_{\rm j})}$.  Since
$D_f+M_{\rm j}=o(P)$, choosing $C_1$ and then $C_2$ large makes it at most $2^{-60P}$, uniformly in the
retained rows and at all places above $v_0$.
\end{proof}

\emph{The raw samples.}  The \emph{raw sample} at a receiving place $v$ is the multiplication jet of
$\cT_{n_\partial}\mathsf F$ at the central points $Q^\cen_\lambda$, with increment $K_{\rm var}\xi$, for a variable
full matrix $K_{\rm var}$ per pair $(\fM,\fM_j^\cen)$, shared by its $\dim\mathbb V$ copies, and with
$\Lambda'$ variable.  It is a polynomial in
$\Gamma=(K_{\rm var},\Lambda')$ with coefficients in $F_N$; its degree, the joint size of its coefficients before
evaluation at the points, and their local sizes above $v_0$ are $PR^{O(1)}$, by Lemma~\ref{lem:46.12}(a)
and Lemma~\ref{lem:46.7}(c) applied to the $n_\partial=O(P)$ derivations $\partial$.  Its label is given by the
matching of Lemma~\ref{lem:46.6}, extended linearly on the list.  Rows whose abelian projection meets
the special polar divisor at $v$ are set to zero, in this array and in its raw original comparison; in
each slice of fixed additive coordinate they are a translate of $B[N]$ meeting a proper closed subset of
$C_B$, so by Lemma~\ref{lem:85.3}(3) (\emph{for an abelian variety of dimension $G'$ over an algebraically
closed field and a proper closed $Z$, $\#(Z\cap(y+B[N]))\le C_ZN^{2G'-2}$}) their proportion is $O(N^{-2})$.  The
parameters $\Lambda'$ are among the scalar variables of $\Gamma$; their true values $\Lambda_*$ lie in $p^{\kdepth}$
times the integers of a fixed local field.

\subsubsection{Heights and one right correction}
\label{sec:46.4.8}

The correction is that of \S\ref{sec:85.2}, applied with budget $Q_{\rm b}=B_2$ to the original arrays
and $Q_{\rm b}=P$ to the central arrays, for all shifts, jet coefficients and parameter coefficients at
once.  Its inputs are: the factors $A_i$ (the abelian parts of the originals, resp.\ the centrals), each
in $\mathbb P^{n_i}$ with polar divisor $D_i=A_i\cap\{\varsigma'_i=0\}$, where $\varsigma'_i=\varsigma_ih'$ has
coefficients in $R_{v_0}$, one of them a unit (the contents of $\varsigma_i$ and $h'$ are units, by Gauss's lemma),
and has the properties of Lemma~\ref{lem:84.2}(4) by Lemma~\ref{lem:46.7}(b); the proximities
$\lambda_{i,w}(x)=\log(\|\varsigma'_i\|_w\|y\|_w^{\delta_i}/|\varsigma'_i(y)|_w)$ and the projective height $h(x)$; and a
bound for every generator of the chart at every row.  The rows now carry torus and additive coordinates,
and the original abelian projections are division points, not torsion points; we prove the two inputs
that change and then run the correction.  Write $C_w\ge1$ for constants depending only on the place $w_0$
of $F$ below $w$ and equal to $1$ outside a fixed finite set of places.

\begin{lemma}\label{lem:46.14}
The projective height of the abelian projection of every original label, and of every central label, is
bounded independently of $N$ and of the label.  Hence, by Lemma~\ref{lem:85.2}(1) \textup{(}\emph{for
$x\notin D_i$, $\sum_w\omega_w\lambda_{i,w}(x)=\delta_ih(x)+\sum_w\omega_w\log\|\varsigma'_i\|_w$}\textup{)}, the weighted sum of
the proximities of each such point outside $D_i$ is at most a constant $C_\lambda$.
\end{lemma}

\begin{proof}
By \cite[Th\'eor\`eme~3]{Lan64} there are a quadratic form $q_A$ and a linear form $\ell_A$ on the group $A_i(\Qbar)$
with $h-q_A-\ell_A$ bounded.  An original label with additive coordinate $a/N$, $a\in[0,N)^{r'}$, has abelian
projection $x$ with $Nx=\sum_ia_iP'_i$, where the $P'_i$ are the abelian projections of the marks; so
$x=x_0+t$ with $t\in A_i[N]$ and $x_0$ any fixed $N$-th part.  A bilinear form on a group vanishes against
torsion, so $q_A(x)=q_A(\sum_ia_iP'_i)/N^2$ and $\ell_A(x)=\ell_A(\sum_ia_iP'_i)/N$, which are bounded since the
coefficients $a_i/N$ lie in $[0,1)$ and $q_A,\ell_A$ extend to the real span of the $P'_i$.  Central labels
have torsion abelian projections, with $q_A=\ell_A=0$.
\end{proof}

\begin{lemma}\label{lem:46.15}
There are $C$ and $c_{w_0}\ge0$, zero outside a fixed finite set, such that for every number field
$F'\supseteq F$, every place $w$ of $F'$ above $w_0$, and every original or central label whose abelian
projection $\bar Y=(\bar Y_i)_i$ avoids every $D_i$, every generator $x_\nu$ of the chart \textup{(}abelian,
vector, torus coordinates $Z^{\pm1}$, and additive coordinates\textup{)} satisfies
\[
  \log^+|x_\nu|_w\le c_{w_0}+C\Bigl(\log^+|N|_w^{-1}+\sum_i\lambda_{i,w}(\bar Y_i)\Bigr).
\]
\end{lemma}

\begin{proof}
It suffices to treat one factor $A\subseteq\mathbb P^n$ with $\varsigma'$, $\delta$, $\lambda$.  \emph{Abelian generators}
$y_k/h$, $h^{d_\Delta}/\Phi_\Delta$, $h^{e'}/h'$: as $\varsigma'=h\Phi_\Delta h'$, each of $|h(y)|_w$, $|\Phi_\Delta(y)|_w$, $|h'(y)|_w$ is at
least $|\varsigma'(y)|_w$ divided by $C_w$ times the complementary power of $\|y\|_w$, which gives
$\log C_w+(\deg\varsigma')\lambda(x)$.  \emph{Normalized local frames.}  Fix finitely many forms $H_\kappa$ with no
common zero on $A$, each $W_\kappa=A\cap D_+(H_\kappa)$ affine and carrying a section $\sigma_\kappa$ of the vector
torsor and frames $\tau_\kappa$ of the line bundles of the torus torsor.  By the Nullstellensatz there are
forms $A_{\kappa,k}$ with fixed coefficients and $y_k^E=\sum_\kappa A_{\kappa,k}H_\kappa^{E_\kappa}$ modulo the ideal of $A$, so for
every $x$ some $\kappa(x)$ has $|H_{\kappa(x)}(y)|_w\ge C_w^{-1}\|y\|_w^{\deg H_\kappa}$; a regular function on $W_\kappa$
is a polynomial in the $y^\mu/H_\kappa^\nu$ with fixed coefficients, so at such $x$ it is at most $C_w$.  For
indices $\kappa,\kappa',\kappa''$ the set of $(P,P')\in W_\kappa\times W_{\kappa'}$ with $P+P'\in W_{\kappa''}$ is affine, and on it
the vector cocycle $\sigma_\kappa(P)+\sigma_{\kappa'}(P')-\sigma_{\kappa''}(P+P')$ and the torus cocycle
$\tau_\kappa(P)\tau_{\kappa'}(P')/\tau_{\kappa''}(P+P')$ and its inverse are regular, hence at most $C_w$ at normalized
points.  \emph{Division points.}  Let $Y=(Z,X)$ be the point of $\mathbb G$ of a label, $NY=\widetilde u(a)$
(original) or $NY=0$ (central), over $x$; put $x_j=jx$ and $\beta_j$, $\varpi_j$ for the vector and torus
coordinates of $jY$ relative to $\sigma_{\kappa(x_j)}$, $\tau_{\kappa(x_j)}$.  From $(j+1)Y=jY+Y$,
$\beta_{j+1}=\beta_j+\beta_1+c_j$ and $\varpi_{j+1}=\varpi_j\varpi_1e_j$ with cocycle values $|c_j|_w,|e_j^{\pm1}|_w\le C_w$.
Computing $\widetilde u(a)$ by at most $r'N$ additions of the fixed marks, whose coordinates relative to the
normalized frames are at most $C_w$ with inverses, the vector and torus coordinates of $NY$ satisfy
$|\beta_N|_w\le C_w(r'N+1)$ at infinite places, $|\beta_N|_w\le C_w$ at finite places, and
$|\log|\varpi_N|_w|\le(r'N+1)\log C_w$.  So $|N\beta_1|_w\le C_w(r'+2)N$ at infinite and $\le C_w$ at finite places,
and $N|\log|\varpi_1|_w|\le(r'+2)N\log C_w$; hence $\log^+|\beta_1|_w\le\log C_w+\log^+|N|_w^{-1}$ and
$|\log|\varpi_1|_w|\le(r'+2)\log C_w$.  \emph{The chart frames.}  The chart coordinates of $Y$ are
$\beta_1+\phi_\kappa(x)$ and $\varpi_1\psi_\kappa(x)$, with $\phi_\kappa=\sigma_\kappa-\sigma_{\rm vec}$ and
$\psi_\kappa=\tau_\kappa/\sigma_T$ regular, the latter with regular inverse, on $W_\kappa\cap\{\varsigma'\ne0\}$; this set is
closed in the affine space $\{H_\kappa\varsigma'\ne0\}$, so they are polynomials of fixed degree in the
$y^\mu/H_\kappa^\nu$ and $y^{\deg\varsigma'}/\varsigma'$, and at $x$ with $\kappa(x)=\kappa$ they are bounded by
$\log C_w+e_\kappa\lambda(x)$ in logarithm.  \emph{Additive coordinates.}  $|a/N|_w\le|N|_w^{-1}$ at finite places and
$\le1$ at infinite ones.  Adding the bounds gives the claim.
\end{proof}

\emph{One row.}  Each row multiplier is, entry by entry, the value at the row of a polynomial in the
generators of degree and coefficient joint size $Q_{\rm b}R^{O(1)}$ (\S\S\ref{sec:46.4.6}--\ref{sec:46.4.7}).
Its logarithm at $w$ is at most the coefficient term, plus the logarithm of the number of monomials at infinite
places, plus the degree times the bound of Lemma~\ref{lem:46.15}.  Summing with the weights, and using
$\sum_w\omega_w\log^+|N|_w^{-1}=\log N$, $\sum_w\omega_wc_{w_0}=O(1)$ and Lemma~\ref{lem:46.14}, the weighted sum over
all places of the logarithms of the coefficient maxima of one row is at most $H_{\rm row}=Q_{\rm b}R^{O(1)}$.

\emph{The shifts.}  Put $A_*=100$, $L_*=\lceil R^{2A_*+5}\rceil$, and choose $L_*$ shifts $T_1,\dots,T_{L_*}$
independently and uniformly in the $N$-torsion of the semiabelian groups of the list.  A shift preserves the
additive coordinate, so it acts inside each slice of fixed $a$; and the $N$-torsion of a semiabelian group maps
onto that of its abelian quotient with fibres of equal size, so the abelian projections of the shifts are
independent and uniform in the $N$-torsion of each factor.  With $\mathrm{Bad}_i\subseteq A_i^{g_i+1}$ the set of
tuples whose translates of $D_i$ have a common point, closed of dimension $<g_i(g_i+1)$ as in
\S\ref{sec:85.2} (the incidence variety has fibres $\prod_s(D_i-x)$), we require: (S1) the shifts are pairwise
distinct; (S2) no $g_i+1$ of them have $i$-th abelian projections in $\mathrm{Bad}_i$; (S3) for every row $x$, factor
$i$ and infinite place $w$ of $F_N$, fewer than $a_0$ indices $j$ have $\|\varsigma'_i\|(\bar x_i+T_{j,i})<1/N$; (S4) for
every row, factor and $w\mid v_0$, fewer than $a_0$ indices have $\bar x_i+T_{j,i}$ reducing into the special
polar divisor; for a fixed $a_0$.  Failure of (S1) has probability at most $L_*^2N^{-2}$; of (S2),
$O(\sum_iL_*^{g_i+1}N^{-c})$ by the torsion count, Lemma~\ref{lem:85.3}(1), for $A_i^{g_i+1}$ and $\mathrm{Bad}_i$;
a single shift is bad for (S3) with probability $O(N^{-c})$ by Lemma~\ref{lem:84.5}(2) on the translated
grid, and for (S4) by Lemma~\ref{lem:85.3}(3) on the special fibre.  So $a_0$ or more bad shifts occur
with probability at most $(CL_*N^{-c'})^{a_0}$; there are $N^{O(1)}$ triples (row, factor, place), since the
rows are $N^{O(1)}$ and $[F_N:\Q]=m^{O(1)}$, and $L_*=N^{o(1)}$, so a fixed $a_0$ makes the total failure
probability tend to $0$, and for large $\ell$ we fix shifts with (S1)--(S4).  A good index has
$\lambda_{i,w}\le\log N+\log\|\varsigma'_i\|_w+O(1)$ at infinite places and $\lambda_{i,w}=0$ at $w\mid v_0$.

\emph{Other finite places, blocks, and the right factor.}  The certificate lemma,
Lemma~\ref{lem:85.5}, applies to each factor with the form $\varsigma'_i$ (its hypotheses are the embedding,
the form with the properties of Lemma~\ref{lem:84.2}(4), and tuples of torsion points outside
$\mathrm{Bad}_i$): \emph{for every tuple $T=(T_0,\dots,T_{g_i})\notin\mathrm{Bad}_i$ of torsion points there are
$a_w(T)\ge0$ with $\sum_w\omega_wa_w(T)\le C_0$ and $\min_s\lambda_{i,w}(x+T_s)\le a_w(T)$ for every $w$ and every point
$x$}; we apply it to the abelian projections $x$ of the rows, which are arbitrary points.  At a finite place
$w\nmid v_0$ put $b^{\rm prox}_w=\sum_i\sum_{\{j_0,\dots,j_{g_i}\}}a_w(T_{j_0,i},\dots,T_{j_{g_i},i})$; by (S2) it is
defined, and $\sum_w\omega_wb^{\rm prox}_w\le C_0\sum_iL_*^{g_i+1}=R^{O(1)}$; on every translate at most $g_i$ indices
exceed it in factor $i$.  At infinite places and above $v_0$ put $b^{\rm prox}_w=C(1+\log N)$, exceeded at fewer
than $a_0$ indices.  So at every place at most $c_1=\sum_i\max(a_0,g_i)$ indices of a translate are
exceptional.  Each row lies in exactly $L_*$ translates, by (S1); while the unused rows are a fraction at
least $\epsilon=R^{-A_*-2}$, some translate contains at least $\epsilon L_*\ge R^{A_*+3}$ of them, which we make a
block; the final fraction below $\epsilon$ is discarded.  By Lemma~\ref{lem:46.15} and the coefficient bounds,
at every place and outside at most $c_1$ rows per block, the logarithms of the coefficient maxima are at most
$b_w=L_w(\text{coefficients})+[w\mid\infty]O(\log Q_{\rm b}R)+Q_{\rm b}R^{O(1)}(c_{w_0}+C\log^+|N|_w^{-1}+Cb^{\rm prox}_w)$,
and $\max_{w\mid\infty}b_w+\sum_{w\nmid\infty}\omega_wb_w+\max_{w\mid v_0}b_w\le Q_{\rm b}R^{O(1)}$.  The block correction
lemma, Lemma~\ref{lem:85.6}, a statement about block-diagonal matrices over $F_N$ with these row bounds, its
hypotheses being exactly the above with $B_\star\ge\max l_0H_{\rm row}+\log(10[F_N:\Q]\,{\rm rd}(F_N))$, gives for each
block a correction $I-\mathsf U\mathsf V$ of rank defect at most $c_1$ times the jet dimension and the local bounds
stated there.  The right factor $\mathsf C$, tensored with the jet identity and zero on discarded rows, differs
from the identity by normalized rank $O(R^{-100})$; the corrected arrays have joint size $Q_{\rm b}R^{O(1)}$ and
individual size $Q_{\rm b}R^{O(1)}$ at every place above $v_0$, also when $p=2$; and $\mathsf C$ is the same for all
parameter coefficients.  For a list with no abelian part there would be no poles; here every factor has one.

\subsubsection{Complete shifts and their localization}
\label{sec:46.4.9}

\emph{Original shifts.}  For each required character take the original algebraic shift $L_r$ to be the jet
multiplier of the approximant of \S\ref{sec:46.4.6} on the original register, zero on exact pole
rows, with the right correction of \S\ref{sec:46.4.8}.  At $\sigma_0$ it differs from multiplication by
the ideal character jet by a matrix of norm at most $2^{-B_2}$, by the jet estimate of
\S\ref{sec:46.4.6} on the retained rows, plus a matrix of normalized rank $O(R^{-100})$, from the rows
in the tubes (\S\ref{sec:46.4.6}), the pole rows and the right correction; the log norm of this rank
error is $B_2R^{O(1)}$ by subtraction of bounded arrays.  Its coefficients have joint size and sizes above $v_0$
at most $B_2R^{O(1)}$.

\emph{Complete samples.}  At a receiving place $v$, let $D_{v,*}$ be the uncorrected original multiplier on the
good special rows, zero on the others, $D_v(\Gamma)$ the raw sample of \S\ref{sec:46.4.7} with the same
omissions and the order of rows given by the matching, and $C_v$ the central right factor; put
$\Gamma_*=(K_*,\Lambda_*)$.  By Lemma~\ref{lem:46.13}, $|D_{v,*}-D_v(\Gamma_*)|_v\le2^{-60P}$.  The matrix
$E_v=(L_r-D_{v,*})+D_v(\Gamma_*)(I-C_v)$ has normalized rank $O(R^{-100})$ and $v$-adic log norm $PR^{O(1)}$:
$L_r-D_{v,*}$ is the right correction and the omitted rows, $I-C_v$ has small rank, and the corrected central
array obeys the coefficient bound of \S\ref{sec:46.4.8} at the fixed local matrices.  Its entries lie in
$(F_N)_v$, because the labels are $F_N$-rational, the coefficients lie in $F$, and $K_*$ and $\Lambda_*$ have entries
in $F_{v_0}$: the abelian block of $K_*$ by Lemma~\ref{lem:4.1}(3), and $S^{-1}$ and $\Lambda_*$ because $L$,
$\mathsf Y$ and $\psi$ are defined over $F_{v_0}$ (\S\ref{sec:40.4}).  The lifting lemma,
Lemma~\ref{lem:85.7} (\emph{a matrix $E$ over $(F_N)_v$ of rank $r_E$ with $\log|E|_v\le H$ has, for every
$\epsilon_0\ge1$, an approximation $\widehat E$ over $F_N$ of rank at most $r_E$ with $|\widehat E-E|_v\le2^{-\epsilon_0}$ and
entries of joint size and sizes above $v_0$ at most $C(H+\epsilon_0+\log(2+n_1n_2))+2\log(10[F_N:\Q]{\rm rd}(F_N))$}),
with $H=PR^{O(1)}$, $\epsilon_0=50P$, the $N^{O(1)}$ rows and columns and ${\rm rd}(F_N)=m^{O(1)}$
(\S\ref{sec:46.4.4}), gives $\widehat E_v$ of joint and local size $PR^{O(1)}$.  The \emph{complete polynomial
sample} is $L_{r,v}(\Gamma)=D_v(\Gamma)C_v+\widehat E_v$; it has degree and joint coefficient and sample size
$PR^{O(1)}$ at nodes of polynomial size, and
\[
  L_r-L_{r,v}(\Gamma_*)=D_{v,*}-D_v(\Gamma_*)+E_v-\widehat E_v,\qquad |L_r-L_{r,v}(\Gamma_*)|_v\le2^{-50P}.
\]
Nothing here depends on the scalar variables of $H$.

\emph{Central samples at a complex embedding.}  At an outgoing embedding $\sigma$ and a node
(an integral $\Gamma$ with entries of absolute value at most $m^{O(1)}$ and strictly diagonally dominant
blocks of $K_{\rm var}$), take the actual
central labels in the integral Betti bases of the split centrals: an abelian torsion label of $B_j$, a torus
label $\theta_T\in N^{-1}\Z^{s}/\Z^s$ with point $\exp(\tau\theta_T)$, and an additive label $a/N\in[0,1)^{r'}$;
the period matrix $\Omega_\cen$ is block diagonal for $(T,V,Y)$, the centrals being split.  The increment in
real parameters is $M_\xi^{-1}\xi$ with $M_\xi^{-1}=\Omega_\cen^{-1}K_{\rm var}$, of norm and inverse norm
$m^{O(1)}$, since strictly diagonally dominant integer blocks have $|\det|\ge1$.  The sample, read at $\sigma$, is
a polynomial in the central chart generators, the torus coordinates $Z^{\pm1}$ and the additive coordinates
$y$; let $G(\theta)$ be its multiplier before jets are taken, as a function of the real parameters
$\theta=(\theta_B,\theta_T,\theta_Y)$ with $\theta_Y\in[0,1)^{r'}$.  On the complex neighbourhood of size $c\rho$ of the set
where the section norms of $h$, $\Phi_\Delta$, $h'$ on the central model are at least $3\rho$ and $|\mathrm{Re}\,y|\le2$, $G$ is
holomorphic with $\log\sup|G|\le H_1=PR^{O(1)}$, by the degree, the coefficient bounds and
$|Z^{\pm1}|\le e^{2\pi c\rho}$ there.  It is not periodic in $\theta_Y$: the polynomial takes different values at
$y=0$ and $y=1$.  This is the only change in the localization.

\emph{Cutoff with additive strips.}  Let $Y_{\rm cut}$ be the set of real parameters where the three section
norms are at least $5\rho$ \emph{and} every coordinate of $\theta_Y$ has distance at least $5\rho$ from $\Z$.  Put
$Q_{\rm c}=\lceil PR^{C_3}\rceil$, $s_{\rm c}=c'\rho/Q_{\rm c}$ with $c'$ so small that a displacement of $c'\rho$ changes each
section norm by at most $\rho$, and $\chi=\mathbf 1_{Y_{\rm cut}}*\psi_{s_{\rm c}}^{*Q_{\rm c}}$ for a fixed smooth probability
density $\psi$ in the unit ball.  By the smooth cutoff lemma, Lemma~\ref{lem:85.9} (\emph{$0\le\chi\le1$, $\chi=1$ where
the ball of radius $Q_{\rm c}s_{\rm c}$ lies in $Y_{\rm cut}$, $\chi=0$ where it misses $Y_{\rm cut}$, and $|\partial^\alpha\chi|\le
(C_\psi/s_{\rm c})^{|\alpha|}$ for $|\alpha|\le Q_{\rm c}$}), $\chi=1$ where the norms are at least $6\rho$ and $\theta_Y$ is at
distance at least $6\rho$ from $\Z^{r'}$, and $\chi=0$ near $\theta_Y\in\Z^{r'}$; so $g=\chi G$ is smooth and periodic on
the real torus $\R^{d}/\Z^{d}$, $G$ being evaluated with the representative $\theta_Y\in[0,1)$ on the support of
$\chi$.  The rows where $\chi\ne1$ near the row are those in the tubes at threshold $6\rho$, a fraction
$O(R^{-100})$ (\S\ref{sec:46.4.6}), and those with some $a_i/N$ within $6\rho$ of $\{0,1\}$, a fraction at most
$r'(12\rho+2/N)=O(R^{-100})$ in each slice.  Extend the good analytic jets by zero on all these rows; their
difference from the complete sample has normalized rank $O(R^{-100})$ and log norm $PR^{O(1)}$.

\emph{Fourier bounds.}  For $|\alpha|\le Q_{\rm c}$, by Leibniz, the cutoff bound, and Cauchy's estimates
$|\partial^\gamma G|\le2^{H_1}\gamma!(c\rho)^{-|\gamma|}$ on the support of $\chi$,
$|\partial^\alpha g|\le2^{H_1}(C_4Q_{\rm c}/\rho)^{|\alpha|}$ with $C_4=C_\psi/c'+1/c$; integrating by parts $Q_{\rm c}$ times in a
coordinate where $|z_k|=\|z\|_\infty$, with no boundary terms on the torus,
$|\hat g(z)|\le2^{H_1}(C_4Q_{\rm c}/(2\pi\rho\|z\|_\infty))^{Q_{\rm c}}$ for $z\ne0$.  Multiplication by
$\exp(\tau z(\theta+M_\xi^{-1}\xi))$ on the register has norm at most $2^{O((M_{\rm j}+d)\log m)+M_{\rm j}\log(1+\|z\|_\infty)}$ in
the delta-times-monomial basis.  With $L_{\rm F}=\lceil C_5Q_{\rm c}/\rho\rceil$, $C_5\ge4C_4$, the frequencies with
$\|z\|_\infty>L_{\rm F}$ contribute at most $2^{H_1+O(M_{\rm j}\log m)-Q_{\rm c}}$, summing over dyadic shells of
$(2^{a+3}L_{\rm F})^d$ points; choosing $C_3$ so large that $H_1+M_{\rm j}\log m+PR^{T_{\rm loc}}=o(Q_{\rm c})$, this is at most
$2^{-PR^{T_{\rm loc}}}$.  The Fourier series of $g$ converges absolutely with its derivatives of order $<M_{\rm j}$, and
at a retained row $g=G$ near the row, so the jet multiplier of $G$ there is $\sum_z\hat g(z)\mathrm{Mult}(\chi'_z)$,
$\chi'_z=\exp(\tau z(\theta+M_\xi^{-1}\xi))$; the retained part $\mathfrak B_0=\sum_{\|z\|_\infty\le L_{\rm F}}\hat g(z)\mathrm{Mult}(\chi'_z)$
differs from it by norm at most $2^{-PR^{T_{\rm loc}}}$ on the retained rows plus a matrix on the excluded rows.  By
the character jet basis lemma, Lemma~\ref{lem:85.8} (\emph{for a matrix with norm and inverse norm $m^{O(1)}$
in place of $M_\xi^{-1}$, the $\chi'_r$, $r=q_0+Ni$, $q_0\in[0,N)^d$, $|i|<M_{\rm j}$, form a basis of the register with both
changes of basis of log norm $O(M_{\rm j}\log m)$}), the pieces have log norm $PR^{O(1)}$ in the character basis.

\emph{Boxes.}  Put $s_{\rm F}=\lceil L_{\rm F}R^{40}\rceil\le N$, which uses $PR^C=o(N)$; partition each cube
$Ni+[0,N)^d$ into boxes with integer sides in $[s_{\rm F},3s_{\rm F}]$, the partition depending only on $N$, $d$,
$s_{\rm F}$.  $\mathrm{Mult}(\chi'_z)$ sends $\chi'_{r'}$ to $\chi'_{r'+z}$, so for $\|z\|_\infty\le L_{\rm F}$ it preserves a box except
on the indices within $L_{\rm F}$ of a face, a fraction $2d(L_{\rm F}+1)/s_{\rm F}=O(R^{-40})$.  So, for every fixed $T_{\rm loc}$,
\emph{each complete shift can be changed by an error of operator norm at most $2^{-PR^{T_{\rm loc}}}$ in the original jet
basis so as to preserve the common Fourier boxes, of side $PR^{O(1)}$, up to normalized rank $O(R^{-40})$, the two
parts having log norm $PR^{O(1)}$ in the character basis.}

\subsubsection{The algebraic part, and the end of the proof}
\label{sec:46.4.10}

The remaining part of the proof of Theorem~\ref{thm:3.1}, Sections~\ref{sec:86}
and~\ref{sec:87}, uses the data of the pairs only through an \emph{exclusion datum}
(\S\ref{sec:86.0}, \textup{(X1)--(X7)}), and the endgame, Proposition~\ref{prop:86.1}, shows
that, for fixed parameters, no exclusion datum exists at a large prime $\ell$ with $h_0=O(\ell^\eta)$.  If
\textup{(i)--(iii)} held at such a prime, the objects constructed above would form one
(Proposition~\ref{prop:46.16}).

\begin{proposition}\label{prop:46.16}
Suppose that \textup{(i)--(iii)} of Theorem~\textup{\ref{thm:46.1}} hold at a prime $\ell$, large as in
\S\textup{\ref{sec:46.4.3}}.  Then the data of \S\textup{\ref{sec:46.1}} and
\S\S\textup{\ref{sec:46.4.2}--\ref{sec:46.4.9}} at $\ell$ form an exclusion datum at $(\ell,w,h_0,S)$ in
the sense of \S\textup{\ref{sec:86.0}}, \textup{(X1)--(X7)}, with $k=\mathsf k$,
$d=n(\dim\mathbb V)^2$, one block of size $\dim\mathbb V$ for each pair, two pairs being related by $\sim$
when they are copies of the same pair $(\fM,\fM_j^\cen)$, $s_\lambda$ the number of entries of $\Lambda'$,
$\lambda=\Lambda'$ and $\Gamma_*=(K_*,\Lambda_*)$.
\end{proposition}

\begin{proof}
\textup{(X1)} is \S\ref{sec:46.1} and \S\ref{sec:46.4.3}.  The matrix $\Omega_\orig$ and the
matrices $\Omega_\cen^\sigma$ of the centrals at the outgoing embeddings $\sigma$ are fixed, the latter depending
only on $\sigma|_F$, so their norms and inverse norms are $O(1)$, within the bound $m^{O(1)}$ of
\textup{(X1)}; and $\Omega_\cen^\sigma$ is block diagonal, with one block for each pair.  \textup{(X2)} is
\S\ref{sec:46.4.4}: the field contains $\mu_N$ by definition.  \textup{(X3)}, \textup{(X4)} and
\textup{(X6)} are \S\S\ref{sec:46.4.8}--\ref{sec:46.4.9}, and \textup{(X5)} is
Lemma~\ref{lem:46.6}.  In \textup{(X4)} the variables are $\Gamma=(K_{\rm var},\Lambda')$ of
\S\ref{sec:46.4.7}, with one matrix $K_{\rm var}$ for all the copies of a pair $(\fM,\fM_j^\cen)$, so
that the blocks of pairs related by $\sim$ coincide; and $\Gamma_*=(K_*,\Lambda_*)$ is a point of these variables,
because the copies of $(\fM,\fM_j^\cen)$ have the same true transport $K_{j,*}$ of~\eqref{eq:43.10}.  The
localization of \S\ref{sec:46.4.9} holds at every integral $\Gamma$ with entries of absolute value at
most $m^{O(1)}$ and strictly diagonally dominant blocks; with the exponent $2$, this is every $\Gamma$ of
\textup{(X6)}, whose entries are at most $m^2$.  \textup{(X7)} holds because hypotheses (i)--(iii) of
Theorem~\ref{thm:46.1} are those of Theorem~\ref{thm:3.1} for these data.  If the
polynomial $H$ of (ii) has independent blocks for the copies of a pair, substitute one matrix for all of
them: this does not raise its degree; it keeps its sizes within the bounds of (ii), since each new
coefficient is the sum of a bounded number of old ones; and it does not change $H(K_*,y_*)$, since the
copies have the same $K_{j,*}$.  Condition (iii) for the new polynomial is (iii) for $H$ at the tuples in
which the copies of a pair carry the same matrix, so it holds.  So the block transports $K$ of (ii) and
(iii) are the $K$-part of the
variables of \textup{(X4)}, whose blocks coincide for pairs related by $\sim$; and the $K_*$ of (ii) is the
$K$-part of $\Gamma_*$,
both being~\eqref{eq:43.10}.  Neither (ii) nor (iii) involves $\lambda=\Lambda'$: their scalar variables are
the variables $y$ of $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:46.1}}]
If (i)--(iii) held at a large prime $\ell$, Proposition~\ref{prop:46.16} would give an exclusion datum there,
contradicting Proposition~\ref{prop:86.1}.
\end{proof}

\section{The theorem for the enlarged packet}
\label{sec:47}

\begin{theorem}\label{thm:47.1}
Let $\fM$, $D_\fM$, $x\in D_\fM(\Cp)$ and the reading map $\zeta$ be as in
\S\textup{\ref{sec:43.3}}, for data satisfying the normalization \textup{(SD)} of
\S\textup{\ref{sec:46.4.1}}, so that $\zeta(x)=(z,q,t,g)$.  Fix integers $D,e\ge1$.  There are
constants $C_0,A_0>0$, not necessarily effective, such that for every real $h\ge0$ and every
polynomial $P_0$ over $\Qbar$ in the variables of $(z,q,t,g)$, of degree at most $D$, with
coefficients of degree at most $e$ over $\Q$ and logarithmic height at most $h$, whose pull-back
$P_0\circ\zeta$ to $D_\fM$ is not identically zero,
\[
  -\log|P_0(z,q,t,g)|_p\le C_0\,(1+h)^{A_0}.
\]
\end{theorem}

The theorem concerns only the readings $\zeta$, which see $M$ and not the coordinates of $E'$; we
prove it in this section, and in \S\ref{sec:48} we compute the image of $\zeta$.

\subsection{Fixed data}
\label{sec:47.1}

The following are fixed before any test or level: $\fM$, $E'$ and $B$
(\S\S\ref{sec:42.1}--\ref{sec:42.2}); the arrows $a_1=1,\dots,a_n$, their lifts $B_j$ and
the level structures (\S\ref{sec:42.4}); the frames, the field $F_0$, the set
$\Gamma=\Gal(F_0/\Q)$ with $r_\Gamma=|\Gamma|$, the conjugators $R_\gamma$ and the $J_\sigma$
(\S\ref{sec:42.5}); and the integer $d_0$ of \S\ref{sec:43.4}.  For every $q$, the operation
$\cP_q$ has coefficients in $\Q(\theta,\xi,\xi')\subset F_0$, so the field and $\Gamma$ do not depend
on $q$.  Let $y_0$ be the first basis vector of the lattice of the first copy; since $D_\fM$ acts
trivially on $\gr^W_0$, the matrix entry $T_{y_0y_0}$ is identically $1$ on $D_\fM$.

\subsection{The moving test}
\label{sec:47.2}

Let $P_0$ be as in Theorem~\ref{thm:47.1}.  The map $\zeta$ is regular in the entries of $T$ and in
$\det(T)^{-1}$, so for an integer $e_1$ depending only on $D$, $\det(T)^{e_1}P_0(\zeta(T))$ is a
polynomial in the entries of $T$, of degree at most some $d_1(D)$.  Let $P_1$ be obtained from it by
multiplying each monomial $\mathfrak m$ by $T_{y_0y_0}^{d_1-\deg\mathfrak m}$; then $P_1$ is
homogeneous of degree $d_1$ and agrees with $\det(T)^{e_1}P_0(\zeta(T))$ on $D_\fM$, so it is not
zero on $D_\fM$.  For $h'\in H_\fM$ we have $\zeta(h'x)=\zeta(x)$ and $(h'x)_{y_0y_0}=1$, so
$P_1(h'x)=\det(h'x)^{e_1}P_0(z,q,t,g)$.

Clear a fixed denominator and multiply the conjugates of $P_1$ over $\Q$ of its coefficients, which
lie in a field of degree bounded in terms of $e$ and the fixed data.  Each conjugate is nonzero on
$D_\fM$, which is defined over $\Q$, and $D_\fM$ is integral, so the product is nonzero on $D_\fM$.
Fix a $\Q$-basis of the restrictions to $D_\fM$ of the homogeneous polynomials of the resulting
degree, consisting of monomials, and a finite set of algebraic points of $D_\fM$ at which
evaluation is injective on their span, with a nonzero square evaluation minor; such points exist
because $D_\fM$ is reduced.  Replace the product by its representative in this basis and divide by
the content.  The result $P$ is an integral homogeneous polynomial of a degree $d_P$ from a finite
set depending only on $D$, $e$ and the fixed data; its coefficients have logarithmic size
$O(1+h)$; it has the same values on $D_\fM$ as the product up to the content; and it is nonzero
modulo every sufficiently large prime $\ell$ as a function on $D_\fM$, because its coefficients in
the basis are coprime and the evaluation minor is a unit modulo large $\ell$.  Put $h_0=c(2+h)$,
with $c$ fixed.  Since the conjugate factors other than $P_1$ are bounded at the fixed points
$h'x$, and the content costs at most its size, we get, for $h'$ in a fixed finite set
$\cT\subset H_\fM(\Q)$ chosen below,
\begin{equation}\label{eq:47.1}
  |P(h'x)|_p\le2^{O(h_0)}\,|P_0(z,q,t,g)|_p .
\end{equation}
Write $d=d_P$; we treat one value of $d$ at a time.

\subsection{The tensor}
\label{sec:47.3}

Let $\mathsf E=\End(\mathbb V)$, the full matrix space, $\cI=\Sym^d\mathsf E$ in ordered tensor
coordinates, $\lambda$ the product of the $d$ traces, $\lambda(Y_1\otimes\cdots\otimes
Y_d)=\prod_s\tr Y_s$, and $\rho$ slotwise left multiplication.  The map from $\cI$ to the forms of
degree $d$ on $\mathsf E$, $Y\mapsto(T\mapsto\lambda\rho(T)Y)$, is an isomorphism over $\Q$: both sides
have the same dimension, and it is onto because $\lambda\rho(T)(Y^{\otimes d})=\tr(TY)^d$ and the
$d$-th powers of linear forms span all forms of degree $d$ in characteristic $0$; its inverse has
denominators bounded in terms of $d$.  Let $\mathbf v_P\in\cI$ satisfy $\lambda\rho(T)\mathbf v_P=P(T)$,
let $c_{\max}\ge1$ be the largest absolute value of a coefficient of $P$, and $\mathbf v=\mathbf
v_P/c_{\max}$.  Put
\[
  q=r_\Gamma d,\qquad s=s(q),\qquad\mathsf k=q+s,
\]
with $s(q)$ as in Proposition~\ref{prop:45.3}, and let $\iota\colon\mathsf E\to\bigoplus_j\mathsf E$
be the diagonal map.  Put
\[
  J=\iota^{\otimes\mathsf k}\bigl(\cI^{\otimes r_\Gamma}\otimes\mathsf E^{\otimes s}\bigr),\qquad
  u=\iota^{\otimes\mathsf k}\bigl(\mathbf v^{\otimes r_\Gamma}\otimes1^{\otimes s}\bigr),
\]
inside $L\otimes\Q$, $L=V_\orig^{\otimes\mathsf k}$, $b=d_{\rm reg}^{\mathsf k}$, $d_{\rm reg}=n(\dim\mathbb
V)^2$.  The $r_\Gamma$ groups of $d$ main slots are labelled by $\Gamma$.  The coefficients and the
common denominator of $u$ have logarithmic size $O(h_0)$, and $\psi(u)=\mathbf v^{\otimes r_\Gamma}$,
identifying diagonal tensors with their preimages.  For an integral row $f$ on $L$ put
\[
  P_f(T)=f\bigl(\rho_{\mathsf k}(T)u\bigr),\qquad h=(\tau\Omega_\fM^{-1})^{\otimes\mathsf k}u
  =\rho_{\mathsf k}(\tau\Omega_\fM^{-1})u ,
\]
where $\rho_{\mathsf k}(T)$ is left multiplication by $T$ in every slot and every block.

\begin{lemma}\label{lem:47.2}
If $P_f$ is not identically zero on $D_\fM$, then $f(h)\ne0$ and $|f(h)|\ge2^{-C(h_0+\log(2+\|f\|_\infty))}$,
with $C$ depending only on $d$ and the fixed data.
\end{lemma}

\begin{proof}
$P_f$ is homogeneous of degree $\mathsf k$ with rational coefficients and $f(h)=\tau^{\mathsf
k}P_f(\Omega_\fM^{-1})$; by Lemma~\ref{lem:44.2}, $P_f(\Omega_\fM^{-1})\ne0$.  Write $u=
D_v^{-1}\sum_\mu v'_\mu e_\mu$ in a basis of $J$ with integers $D_v,v'_\mu$ of logarithmic size
$O(h_0)$; then $f(h)=D_v^{-1}\sum_{i,\mu}f_iv'_\mu c_{i\mu}$ with fixed complex numbers $c_{i\mu}$,
products of entries of $\tau\Omega_\fM^{-1}$ and fixed rationals, which lie in $\cK$ by
Lemma~\ref{lem:44.3}.  Choose a $\Q$-basis $\omega_1,\dots,\omega_{n'}$ of their $\Q$-span and
write $c_{i\mu}=\sum_s\gamma_{i\mu s}\omega_s$; after a fixed denominator $D_\gamma$, the vector
$b_s=D_\gamma\sum_{i,\mu}f_iv'_\mu\gamma_{i\mu s}$ is integral, $\|b\|\le\|f\|_\infty2^{O(h_0)}$, and
$f(h)=(D_vD_\gamma)^{-1}\sum_s\omega_sb_s$.  As $f(h)\ne0$, $b\ne0$, and Lemma~\ref{lem:2.2}
gives the bound; the linear form depends only on $d$.
\end{proof}

\begin{lemma}\label{lem:47.3}
Let $F'$ be a field of characteristic $0$, $V_1,V_2$ finite-dimensional $F'$-spaces, $Z'\subseteq V_1$
a subspace, and $\Delta\mapsto\phi(\Delta)\in\Hom(V_1,V_2)$ a polynomial map on an affine variety $X'$
over $F'$ with $X'(F')$ Zariski dense.  The span $U$ of $\phi(\Delta)Y$, $\Delta\in X'(F')$, $Y\in Z'$,
is spanned by the coefficient vectors of $\Delta\mapsto\phi(\Delta)Y_s$, in a basis of the restricted
monomials on $X'$, for a basis $Y_s$ of $Z'$; and for every field $K'\supseteq F'$ the span over $K'$
of the values at $K'$-points and $Y\in Z'\otimes K'$ is $U\otimes K'$.
\end{lemma}

\begin{proof}
Write $\phi(\Delta)Y_s=\sum_\mu\mathfrak m_\mu(\Delta)\phi_\mu Y_s$ over a basis $\mathfrak m_\mu$ of the
span of the restricted monomials that occur.  The values lie in the span of the coefficient vectors,
and conversely each coefficient vector is a combination of values at finitely many points of
$X'(F')$ at which the $\mathfrak m_\mu$ have an invertible evaluation matrix, which exist by density.
The same holds over $K'$ with the same coefficient vectors.
\end{proof}

\subsection{A small rational space}
\label{sec:47.4}

For $X\ge2$ let $W(X)\subset J$ be the space of all $Y$ such that $f(\rho_{\mathsf k}(T)Y)=0$
identically in $T\in D_\fM$, for every integral row $f$ with $\|f\|_\infty\le X$ and $P_f\equiv0$ on
$D_\fM$.  These are rational spaces containing $u$, decreasing in $X$, and stable under
$\rho_{\mathsf k}(D_\fM(\Q))$, hence, as $D_\fM(\Q)$ is Zariski dense in the connected group $D_\fM$,
under $\rho_{\mathsf k}(D_\fM)$ over every field of characteristic $0$.  After extraction of the
coefficients in a fixed basis of the restricted monomials of degree $\mathsf k$ on $D_\fM$, their
defining systems have integral entries $O(X)$ with fixed denominators; taking maximal independent
subfamilies and determinants, $W(X)$ has integral spanning vectors with entries $O(X^C)$, and its
saturated lattice has a basis of the same form with another fixed exponent (project to an invertible
minor of a spanning matrix, take a Hermite basis of the image lattice, bounded by its index, and
lift).  The same bounds hold for intersections with fixed kernels, images and sums under finitely
many fixed algebraic linear maps, for sums of coefficient conjugates, for coefficient spans of maps
polynomial in a matrix of fixed size and degree, as in Lemma~\ref{lem:47.3}, and for descent to
rational coordinates through a fixed field basis; pivot denominators and the norms of nonzero pivot
minors are bounded by fixed powers of $X$.  None of these bounds involves $h_0$.

Put $\alpha_0=1/(100b\mathsf k)$, $\eta=\alpha_0/20$ and $\delta=1/(100b)$.  Choose an integer $L_0$ so
large that every bound $O(X^C)$ above, including those after the finitely many fixed operations of
\S\S\ref{sec:47.5}--\ref{sec:47.6}, is $o(X^{\delta L_0})$.  Let $X_0\ge h_0^{2/\eta}$ and
$X_{i+1}=X_i^{L_0}$.  Since $\dim J<b$ and every $W(X_i)$ contains $u\ne0$, there is $0\le i<b$ with
\[
  W(X_i)=W(X_{i+1})=:W .
\]
By Chebotarev's theorem choose a prime $\ell\in(X_{i+1}/2,X_{i+1}]$ that splits completely in $F_0$
and in $F$.  If $X_0$ is large this excludes $2$, $p$, the primes at most $2q+1$, the prime divisors
of $d_0$, of the degrees of the arrows and of all fixed denominators, and the primes at which the
fixed evaluation minors or the identities of \S\S\ref{sec:42}--\ref{sec:45} fail; and the
moving pivot norms are less than $\ell$.  Put $w=\dim W$, $m=\ell^w$ and $N=m^{\mathsf k}$.  Then
$1\le w<b$ and $h_0\le\ell^\eta$ for large $\ell$.  Let $W_\ell$ be the reduction modulo $\ell$ of the
saturated lattice of $W$ in $L/\ell L$, of dimension $w$, and let $S$ be the preimage in $L/NL$ of a
complement $S_\ell$ of $W_\ell$; it has index $m$.  The complement is fixed in
\S\ref{sec:47.6}.

\begin{lemma}\label{lem:47.4}
Hypothesis~\textup{(i)} of Theorem~\textup{\ref{thm:46.1}} holds for $u$, $h$ and $S$, for every
choice of $S_\ell$, with implied constants depending only on $d$ and the fixed data.
\end{lemma}

\begin{proof}
The tensor $u$ is rational, of complex norm $O(1)$, with numerators and a common denominator of
logarithmic size $O(h_0)$, and $|u|_v\le2^{O(h_0)}$ at receiving places.  Let $f\ne f'$ in $[0,N)^b$
give the same character on $S$.  Since $S\supseteq\ell L/NL$, $f-f'=(N/\ell)g$ with $g$ integral,
$0<\|g\|_\infty<\ell$, and $g$ vanishes on $S_\ell$.  If $P_g\equiv0$ on $D_\fM$, then, as
$\|g\|_\infty<\ell\le X_{i+1}$ and $W(X_{i+1})=W$, $g$ kills $\rho_{\mathsf k}(T)Y$ for every $Y\in W$
and $T\in D_\fM$, in particular, at $T=1$, the space $W$, hence its saturated lattice and $W_\ell$;
then $g$ kills $S_\ell+W_\ell=L/\ell L$, so $\ell\mid g$, which is impossible.  So $P_g\not\equiv0$, and
Lemma~\ref{lem:47.2} gives $|f(h)-f'(h)|\ge2^{-O(h_0+\log m)}$.  The nodes $f(h)$ are bounded by
$m^{O(1)}$.  Finite Fourier transformation on $S$ separates the characters, each with exactly $m$
lifts, at a cost of $O(\log m)$ bits, and within the block of one character the columns are that
character times $\exp(t\,f(h))$ modulo $t^m$, with coordinates $f(h)^j/j!$: a Vandermonde matrix of
$m$ nodes, separated by $2^{-O(h_0+\log m)}$ and bounded by $m^{O(1)}$, times the diagonal of the
$1/j!$.  Lagrange interpolation bounds its log norm and inverse log norm by $O(m(h_0+\log m))$.
\end{proof}

\subsection{The small correction and the receiving spaces}
\label{sec:47.5}

Put
\[
  \cI_0=\bigcap_{t\in H_\fM}\ker\lambda\rho(t)\subset\cI,\qquad
  Z_0=W\cap\iota^{\otimes\mathsf k}\bigl(\cI_0^{\otimes r_\Gamma}\otimes\mathsf E^{\otimes s}\bigr).
\]
Both are rational: $H_\fM$ is defined over $\Q$, $H_\fM(\Q)$ is Zariski dense in it, and $\lambda$ is
rational; $\cI_0$ is cut out by the finitely many rows $\lambda\rho(t)$, $t\in\cT$, for a fixed finite
$\cT\subset H_\fM(\Q)$.  Here, unlike the case $r=0$, $H_\fM$ does not consist of scalars on
$\mathbb V$, and all these rows are needed.  By Lemma~\ref{lem:43.3}, $\rho_{\mathsf k}(x)u\in
W\otimes\Cp$.  A row $\lambda\rho(t)$ on one group of $d$ slots, applied to $\rho_{\mathsf k}(x)u$, gives
$\lambda\rho(tx)\mathbf v=P(tx)/c_{\max}$ times bounded factors.  By~\eqref{eq:47.1}, and solving on $W$
through a minor of inverse cost $X_i^{O(1)}$,
\begin{equation}\label{eq:47.2}
  \dist_p\bigl(\rho_{\mathsf k}(x)u,\ Z_0\otimes\Cp\bigr)\le2^{O(h_0+\log X_i)}|P_0(z,q,t,g)|_p .
\end{equation}
If $Z_0=0$, the left side is at least $2^{-O(h_0)}$, by a nonzero rational coordinate of $u$ and the
fixed inverse of $\rho_{\mathsf k}(x)$, and~\eqref{eq:47.2} already gives the bound of
Theorem~\ref{thm:47.1} (\S\ref{sec:47.7}).  Assume $Z_0\ne0$.

For $D'\in R_\fM$ let $\beta_{D'}\colon\mathsf E\to\bigoplus_j\mathsf E$ be $X\mapsto(D'\bar a_jX)_j$, and put
\[
  U_{\rm com}=\spn\bigl\{\beta_{D'}^{\otimes\mathsf k}Y:D'\in R_\fM(k_0),\ Y\in Z_0\bigr\},\qquad
  U_{\rm ref}=\Bigl(\bigoplus_jD_j\Bigr)^{-\otimes\mathsf k}U_{\rm com}.
\]
By Lemma~\ref{lem:47.3}, $U_{\rm com}$ is a coefficient span over a basis of the restricted monomials on
$R_\fM$, defined over $F_0$, with the bounds of \S\ref{sec:47.4}, and $U_{\rm com}\otimes K'$
contains $\beta_{D'}^{\otimes\mathsf k}Y$ for $D'\in R_\fM(K')$ and $Y\in Z_0\otimes K'$, for every
field $K'\supseteq F_0$, including $\Cp$ and $\C$.  For $G\in R_\fM$, $(\oplus_jG)^{\otimes\mathsf
k}\beta_{D'}^{\otimes\mathsf k}=\beta_{GD'}^{\otimes\mathsf k}$, so $U_{\rm com}\otimes K'$ is stable under
common left multiplication by $R_\fM(K')$; the identity arrow shows $U_{\rm com}\ne0$.  By the
transport identity~\eqref{eq:43.11}, $K_{j,*}X=D_j^{-1}x_\gr^{-1}\bar a_jxX$, so
\[
  K_*^{\otimes\mathsf k}u=\Bigl(\bigoplus_jD_j^{-1}\Bigr)^{\otimes\mathsf k}\beta_{x_\gr^{-1}}^{\otimes\mathsf
  k}\rho_{\mathsf k}(x)u ,
\]
and since $x_\gr^{-1}\in R_\fM(\Cp)$, $K_*^{\otimes\mathsf k}u$ lies within a fixed multiple of the
right side of~\eqref{eq:47.2} of $U_{\rm ref}\otimes\Cp$.  Choose a projector $\Pi$ onto $U_{\rm ref}$
through a nonzero pivot minor of a small basis; its archimedean conjugates, its local norms and a
common denominator are bounded by $X_i^{O(1)}$.  In variable block transports $K$ and one scalar $y$
put
\begin{equation}\label{eq:47.3}
  H(K,y)=y\,(\adj K)^{\otimes\mathsf k}\,\Pi\,K^{\otimes\mathsf k}u .
\end{equation}

\begin{lemma}\label{lem:47.5}
Hypothesis~\textup{(ii)} of Theorem~\textup{\ref{thm:46.1}} holds for $H$, with
$y_*=\det(K_*)^{-\mathsf k}$, provided $-\log_2|P_0(z,q,t,g)|_p\ge m^3$ and $\ell$ is large.
\end{lemma}

\begin{proof}
The coefficients of $H$ lie in $F$, since $F_0\subset F$ and the $D_j$ have entries in $F$;
its degree is fixed, and its coefficients are products of
entries of $\Pi$, of $u$ and of the integer coefficients of the adjugate; so their archimedean
magnitudes are $X_i^{O(1)}\le m^{O(1)}$, and their joint size, common-denominator size and individual
sizes at the receiving places are $O(h_0+\log m)$.  Since $\adj K=\det(K)K^{-1}$,
$H(K_*,y_*)-u=(K_*^{-1})^{\otimes\mathsf k}(\Pi-1)K_*^{\otimes\mathsf k}u$, and $\Pi-1$ kills $U_{\rm ref}$, so
\[
  |H(K_*,y_*)-u|_{v_0}\le2^{O(h_0+\log X_i)}|P_0(z,q,t,g)|_p\le2^{O(h_0+\log m)-m^3}\le2^{-m^2}
\]
for large $\ell$, using $h_0\le\ell^\eta$ and the bound $|K_*^{\pm1}|=O(1)$ from
Lemma~\ref{lem:4.1}(3).
\end{proof}

\begin{lemma}\label{lem:47.6}
For every outgoing embedding $\sigma$ there is a nonzero rational subspace $W'_\sigma\subset
L_\cen\otimes\Q$, whose saturated lattice has a basis with entries at most $\ell^\delta$, such that
$h'=(\tau\Omega_\cen^{-1}K)^{\otimes\mathsf k}H(K,y)$, computed at $\sigma$, lies in $W'_\sigma\otimes\C$ for
every tuple $(K,y)$.  It may be taken to be the rational hull, after undoing the integral homology
maps $P_{j,\sigma}$ of the $\phi_j^\sigma$ by their rational inverses, of the spaces
\begin{equation}\label{eq:47.4}
  (\beta J_\sigma)^{\otimes\mathsf k}\,\spn\bigl\{\beta_{D',\gamma}^{\otimes\mathsf k}Y:D'\in R_\fM,\
  Y\in Z_0\bigr\},\qquad\beta_{D',\gamma}(X)=(D'\gamma(\bar a_j)X)_j,
\end{equation}
for independent $\beta,\gamma\in\Gamma$.
\end{lemma}

\begin{proof}
Since $K\adj K=\det(K)\cdot1$, $h'=y\det(K)^{\mathsf k}(\tau\Omega_\cen^{-1})^{\otimes\mathsf k}\Pi
K^{\otimes\mathsf k}u\in(\tau\Omega_\cen^{-1})^{\otimes\mathsf k}U_{\rm ref}^\sigma\otimes\C$ for every
$(K,y)$, invertible or not.  The central $1$-motives are split, so their period matrices are graded.
Functoriality of the comparison for $\phi_j^\sigma$, which is the identity on the outer blocks, gives
$P_{j,\sigma}(\Omega_{j}^\sigma)^{-1}=(\Omega^\sigma)^{-1}\sigma(D_j)$, where $\Omega_j^\sigma$ and
$\Omega^\sigma$ are the period matrices of $\fM_j^\cen$ and of $\gr^W\fM$ at $\sigma$ in the
conjugated algebraic frames; no action of a field automorphism on a complex number is used.  So
\[
  (\tau\Omega_\cen^{-1})^{\otimes\mathsf k}U_{\rm ref}^\sigma=\Bigl(\bigoplus_jP_{j,\sigma}^{-1}\Bigr)^{\otimes\mathsf
  k}\bigl(\tau(\Omega^\sigma)^{-1}\bigr)^{\otimes\mathsf k}U_{\rm com}^\sigma .
\]
The unscaled $(\Omega^\sigma)^{-1}$ lies in $J_\sigma R_\fM(\C)$, because conjugating the de Rham frame
preserves its labelled rational tensor equations; the factor $\tau^{\mathsf k}$ is one common
scalar; and the coefficient span over $R_\fM$ absorbs the factor in $R_\fM(\C)$.  The space $U_{\rm
com}^\sigma$ is built from the conjugate data $\gamma(\bar a_j)$, $\gamma Z_0=Z_0$ ($Z_0$ is rational)
for the restriction $\gamma$ of $\sigma$ to $F_0$, and $J_\sigma$ is conjugated by the coefficient
conjugations $\beta$.  So $h'$ lies in the complex span of the spaces~\eqref{eq:47.4}, undone by the
$P_{j,\sigma}^{-1}$, whose rational hull is stable under $\Gal(\Qbar/\Q)$ and descends to $\Q$.  The
denominators of the $P_{j,\sigma}^{-1}$ are fixed and prime to $\ell$.  By \S\ref{sec:47.4} its
saturated lattice has a basis of size $X_i^{O(1)}\le\ell^\delta$ by the choice of $L_0$, since
$\ell>X_i^{L_0}/2$.  The list does not depend on $(K,y)$.
\end{proof}

\subsection{One congruence for every labelling}
\label{sec:47.6}

Reduce at a fixed prime of $F_0$ above the completely split $\ell$, with residue field $\F_\ell$.  Let
$\mathcal B_0=\psi(W_\ell)$, the image of $W_\ell$ under the contraction $\psi$ of the auxiliary slots; it is
stable under $D_\fM$ by $\psi(\rho_{\mathsf k}(T)Y)=\nu(T)\rho_q(T)\psi(Y)$.  Put $\cP=\cP_q$.  By the
diagonal rule of Proposition~\ref{prop:45.3}, $\cP=\psi$ on $W$, identifying diagonal tensors with
their preimages, so $\cP(W_\ell)=\mathcal B_0$.  Choose a retraction $r_0$ of the target onto
$\mathcal B_0$.  Since $r_0\cP(W_\ell)=\mathcal B_0=r_0\cP(L/\ell L)$, we have $L/\ell L=W_\ell+\ker(r_0\cP)$;
let $S_\ell$ be a complement of $W_\ell\cap\ker(r_0\cP)$ in $\ker(r_0\cP)$.  Then $S_\ell$ is a
complement of $W_\ell$ in $L/\ell L$ contained in $\ker(r_0\cP)$, so Lemma~\ref{lem:47.4} applies, and
$S$ is fixed before any labelling.

\begin{lemma}\label{lem:47.7}
For every receiving place $v$ and outgoing embedding $\sigma$,
$[L_\cen/NL_\cen:S'+W'_{\sigma,N}]\ge\ell$, with the same $S$.
\end{lemma}

\begin{proof}
Pull back by $G_0^{\otimes\mathsf k}$; since $S\supseteq\ell L/NL$ it suffices to show that
$S_\ell+G_0^{-\otimes\mathsf k}W'_{\sigma,\ell}$ is a proper subspace of $L/\ell L$.  By
Lemma~\ref{lem:47.3} and the fixed evaluation minors, $W'_{\sigma,\ell}$ is spanned by the reductions of
the vectors~\eqref{eq:47.4} with $D'$ among finitely many fixed algebraic points of $R_\fM$ and $Y$ in
a basis of $Z_0$, undone by the $P_{j,\sigma}^{-1}$; their maximal pivot minors are nonzero modulo
$\ell$, being of size $X_i^{O(1)}<\ell$.  Take one such constituent, with $\gamma(\bar
a_j)=R_\gamma\bar a_jR_\gamma^{-1}$.  By Lemma~\ref{lem:43.5} the inverse of the matching on the
$j$-th block is $x_\ell^{-1}C_\gr\bar a_j^{-1}C_\gr^{-1}F_\gr^{-1}$ after the common output marking, so on
each slot the pulled-back constituent is
\[
  X\longmapsto\bigl(C_*\,\bar a_j^{-1}M_0\,\bar a_j\,R_\gamma^{-1}X\bigr)_j,\qquad
  C_*=x_\ell^{-1}C_\gr\in D_\fM(\Flbar),\quad M_0=C_\gr^{-1}F_\gr^{-1}(\beta J_\sigma)D'R_\gamma\in R_\fM(\Flbar),
\]
with the same $C_*$ and $M_0$ in all $\mathsf k$ slots, since $D'$ is common to all slots.  Here
$x_\ell\in U(\F_\ell)$ by Lemma~\ref{lem:43.4}, and $F_\gr^{-1}(\beta J_\sigma)\in R_\fM(\Flbar)$ because
both $F_\gr$ and $\beta J_\sigma$ carry the labelled generic tensors to the same labels, so their
composite preserves the generic tensors modulo $\ell$, whose stabilizer is $R_\fM$ for large $\ell$.
Apply Proposition~\ref{prop:45.3} to the input $\rho_{\mathsf k}(R_\gamma^{-1})\gamma Y$:
\[
  \cP(\cdots)=\Lambda\,\nu(R_\gamma^{-1})\,\rho_q(C_*)\,A_q(M_0)\,\rho_q(R_\gamma^{-1})\,\psi(\gamma Y).
\]
\emph{It lies in $\mathcal B_0$:} $\rho_{\mathsf k}(R_\gamma^{-1})\gamma Z_0\subset W$, since $W$ is rational
and $D_\fM$-stable and $R_\gamma\in R_\fM\subset D_\fM$; $\psi$ maps it into $\psi(W)$, and
$\rho_q(C_*)A_q(M_0)$ preserves $\mathcal B_0$, because $A_q(M_0)$ lies in the span of $\rho_q(H_\fM)$ and
$H_\fM\subset D_\fM$.

\emph{The product row.}  Let $\cR=\bigotimes_{\gamma'\in\Gamma}\lambda\rho(R_{\gamma'}C_*^{-1})$, with the
factor for $\gamma'$ on the $\gamma'$-th group of $d$ slots.  On the $\gamma$-constituent the $\gamma$-th
group of $\psi(\gamma Y)$ lies in $\gamma\cI_0=\cI_0$, and $A_q(M_0)=\sum_tc_t\rho_q(h(t))$ acts on that
group by $\rho_d(h(t))$.  Since $h(t)$ is central in $R_\fM$,
\[
  \lambda\rho(R_\gamma C_*^{-1})\,\rho\bigl(C_*h(t)R_\gamma^{-1}\bigr)\,\cI_0
  =\lambda\rho\bigl(R_\gamma h(t)R_\gamma^{-1}\bigr)\,\cI_0=\lambda\rho(h(t))\,\cI_0=0,
\]
the last over $\Flbar$ because the vanishing of $\lambda\rho(h(t))$ on an integral basis of $\cI_0$ is a
polynomial identity in $t$.  So $\cR$ kills every constituent, hence the whole projected space.

\emph{$\cR$ is not zero on $\mathcal B_0$.}  After clearing fixed denominators, $\mathbf
v_P^{\otimes r_\Gamma}\otimes1^{\otimes s}$ lies in the saturated lattice of $W$, and its projected orbit
is $\nu(T)\rho_q(T)\mathbf v_P^{\otimes r_\Gamma}\subset\mathcal B_0$ for $T\in D_\fM(\Flbar)$; on it $\cR$
takes the value
\begin{equation}\label{eq:47.5}
  \nu(T)\prod_{\gamma'\in\Gamma}P\bigl(R_{\gamma'}C_*^{-1}T\bigr).
\end{equation}
Each factor is a nonzero regular function on $D_{\fM,\Flbar}$: $P$ is nonzero on $D_\fM$ modulo $\ell$
(\S\ref{sec:47.2}), and left translation by an element of $D_\fM(\Flbar)$ is an automorphism of
the variety.  The group $D_\fM$ spreads out to a smooth group scheme with connected fibres over
$\Z[1/N_0]$ for a fixed $N_0$: $R_\fM$ has a connected reductive model, and the unipotent radical is
the image of the exponential of a nilpotent Lie algebra of class two, which is polynomial once $2$ is
inverted~\eqref{eq:41.1}.  So $D_{\fM,\Flbar}$ is integral and~\eqref{eq:47.5} is a nonzero function.

\emph{Index.}  Hence $r_0\cP(S_\ell+G_0^{-\otimes\mathsf k}W'_{\sigma,\ell})=r_0\cP(G_0^{-\otimes\mathsf
k}W'_{\sigma,\ell})\subset\mathcal B_0\cap\ker\cR\subsetneq\mathcal B_0=r_0\cP(L/\ell L)$, so the index is at
least $\ell$, with the same $S$ for every $(v,\sigma)$.  A rank deficiency over $\Flbar$ of a matrix
defined over $\F_\ell$ is one over $\F_\ell$, by minors.  The scalar unit by which the Fourier
relabelling acts on the tensor labels preserves the subgroup.
\end{proof}

In the case $r=0$, \S\ref{sec:5.5} symmetrizes the test as $P(T)P(JT)$ with an eigencondition, which
works because there $\Gamma$ has two elements with conjugators $1$ and $J$, $J^2$ scalar.  Here the
conjugators satisfy $R_{\gamma\delta}\in F_0^\times\gamma(R_\delta)R_\gamma$ only up to scalars and need
not close up modulo scalars, and the product over $\Gamma$ on separate groups of slots needs no symmetry
of $\mathbf v$; it costs the factor $r_\Gamma$ in the tensor degree, which is fixed before $d$.

\subsection{Proof of Theorem~\ref{thm:47.1}}
\label{sec:47.7}

Let $P_0$ be as in Theorem~\ref{thm:47.1}; there are finitely many values of $d$, and we treat one at a
time.  If $Z_0=0$, \eqref{eq:47.2} gives $-\log|P_0(z,q,t,g)|_p\le O(h_0+\log X_i)$.  Otherwise, if
$-\log_2|P_0(z,q,t,g)|_p\ge m^3$, the data of \S\S\ref{sec:47.2}--\ref{sec:47.6} satisfy
(i)--(iii) of Theorem~\ref{thm:46.1} at $\ell$, by Lemmas~\ref{lem:47.4}, \ref{lem:47.5},
\ref{lem:47.6} and~\ref{lem:47.7}, with implied constants depending only on $d$ and the fixed
data; this is impossible once $\ell>\ell_0$.  Take $X_0=\max(X_{00},h_0^{2/\eta})$ with $X_{00}$ so large
that $X_0/2>\ell_0$ and all requirements that $\ell$ be large hold.  Then
$-\log_2|P_0(z,q,t,g)|_p<m^3$, and $m\le X_{i+1}^w\le X_b^b=X_0^{bL_0^b}$, so
\[
  -\log_2|P_0(z,q,t,g)|_p<X_0^{3bL_0^b}\le\max\bigl(X_{00}^{3bL_0^b},\ h_0^{6bL_0^b/\eta}\bigr).
\]
As $h_0=c(2+h)\le3c(1+h)$, this is the bound of Theorem~\ref{thm:47.1} with $A_0=6bL_0^b/\eta$ for this
$d$; take the maximum over the finitely many $d$.  The same argument shows $P_0(z,q,t,g)\ne0$: if it
vanished, the hypothesis $-\log|P_0|_p\ge m^3$ would hold for every choice of $X_0$, and a large $X_0$
gives a contradiction; when $Z_0=0$, \eqref{eq:47.2} gives one directly.  The constants depend only on
$D$, $e$ and the fixed data, as required.  This proves Theorem~\ref{thm:47.1}. \qed

\section{Projection to the \texorpdfstring{$1$}{1}-motive and the proof of Theorem~\ref{thm:G}}
\label{sec:48}

\begin{lemma}\label{lem:48.1}
The image $\cX=\zeta(D_\fM)$ is the closed subvariety $\Rep(\cB)\times\A^{2r+r(r+1)/2}$ of the space of
the variables $(z,q,t,g)$.  Its ideal over $\Qbar$ is generated by the ideal of $\Rep(\cB)$ in the
variables of $z$, and $\dim\cX=3+2r+r(r+1)/2$.
\end{lemma}

\begin{proof}
Write $T\in D_\fM$ uniquely as $T=r_Tn_T$ with $r_T$ in the rational Levi lift of $R_\fM$ and $n_T$ in
the unipotent radical; $T\mapsto(r_T,n_T)$ is an isomorphism of varieties $D_\fM\cong R_\fM\times U$.
Conjugation by the unipotent upper triangular $n_T$ does not change the diagonal blocks, so the $z$-part
of $\zeta(T)$ depends only on the $V_E$-block $g$ of $r_T$: it is the transpose of the frame of the
representation $b\mapsto g^{-1}\iota_s(b)g$ of $\End^0(C)$, for the fixed splitting $\iota_s$ of the
special frame.  Since $R_\fM$ maps onto $\GL(V_E)$ over $k_0$ (for every $g$ there is $t$ with $\Nm
t=\det g$), the $z$-part of the image is $\Rep(\cB)$, by Lemma~\ref{lem:5.1} and the transposition of
\S\ref{sec:43.3}.  The other coordinates depend only on $n_T$, since $r_T$ acts trivially on $Y$:
$T^{-1}e_i=n_T^{-1}e_i$.  By Lemma~\ref{lem:41.2} and Lemma~\ref{lem:42.3}(b), $n_T=n((a,b_a),w)$ with
$a\in\Hom(Y,V_E)$ arbitrary and $w$ symmetric, and $n_T^{-1}=n((-a,-b_a),-w)$ by~\eqref{eq:41.1}.  Its
$i$-th lattice column is $n_T^{-1}e_i=\bigl(-w_{\bullet i}+\tfrac12(b_aa)_{\bullet i},\ -a(e_i),\
e_i\bigr)$, so $L(T)_i=-a(e_i)$ and, using $(b_aa)_{ji}=\psi(ae_j,\lambda ae_i)=-\psi(ae_i,\lambda ae_j)$
in the de Rham form,
\[
  g(T)_{ij}=-w_{ji}+\tfrac12(b_aa)_{ji}+\tfrac12\psi(ae_i,\lambda ae_j)=-w_{ji}.
\]
So $(a,w)\mapsto(L(T),g(T))$ is a linear isomorphism of $\Hom(Y,V_E)\times\Sym_r$ onto the affine space of
$(q,t,g)$, after the fixed change from the frame to $(\omega^\vee,\eta^\vee)$.  Hence
$\cX=\Rep(\cB)\times\A^{2r+r(r+1)/2}$, which is closed, and its ideal is generated by that of $\Rep(\cB)$,
which is prime of dimension $3$ by Lemma~\ref{lem:5.1}.
\end{proof}

The stabilizer in $D$ of the readings is the group of $M$-components of $H_\fM$, consistently with
$\dim D-1=\dim\cX$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:G}}]
By Lemma~\ref{lem:46.2}(c), Theorem~\ref{thm:G} for the data
$(P_i,P_i^\nat,R_{ij})$ is equivalent to Theorem~\ref{thm:G} for $(nP_i,nP_i^\nat,R_{ij}^{[n]})$, for any
$n\ge1$; by Remark~\ref{rem:40.1} we may first take the lifts $P_i^\nat$ integral at $p$; the points
$nP_i$ are independent modulo torsion.  Take $n$ a multiple of the integer $c_0$ of Lemma~\ref{lem:46.3};
the new data satisfy \textup{(SD)}.  We apply the construction of
\S\S\ref{sec:40}--\ref{sec:47} to them, which we have called $(P_i,P_i^\nat,R_{ij})$.  Let $P$ be as in
Theorem~\ref{thm:G}(c).  It does not lie in the ideal of $\cX$, by Lemma~\ref{lem:48.1}, so
$P\circ\zeta$ is not identically zero on $D_\fM$, and Theorem~\ref{thm:47.1} gives~(c).  The point
$\zeta(x)=(z,q,t,g)$ lies on $\cX$.  If $P(z,q,t,g)=0$ for some $P$ outside the ideal of $\cX$, then (c)
gives a contradiction after clearing denominators; so the ideal of the point is the ideal of $\cX$, which
is~(b).  Then $\Qbar(z,q,t,g)$ is the function field of $\cX$, and~(a) follows from
Lemma~\ref{lem:48.1}.
\end{proof}

\begin{remark}\label{rem:48.2}
The quotient $H_\fM\backslash D_\fM$ has dimension $\dim\cX+1$.  The extra coordinate belongs to $E'$:
let $u'\in\End(C')$ be an isogeny with $u'\bar\kappa(a)=\bar\kappa(\bar a)u'$ for $a\in K'$, which exists
by the Skolem--Noether theorem in $\End^0(C')=B_{p,\infty}\supset\bar\kappa(K')$.  It is a
$K'$-linear isogeny of the special fibres of $E'$ with the actions $\kappa$ and $\kappa\circ c$, which
are of the two different CM types, and its coefficients $b_\iota,b_{\bar\iota}$ on the CM eigenlines of
de Rham cohomology through the comparison of Berthelot and Ogus generate a field of transcendence degree
at least $1$ over $\Qbar$ by \cite[Theorem~2]{Bak26b}, applied with $F=K'$ and $d=h=1$.  This is not
used in the proof of Theorem~\ref{thm:47.1}, whose readings do not involve $E'$.
\end{remark}

\section{\texorpdfstring{$p$}{p}-adic heights}
\label{sec:49}

In this section $p$ is any prime at which $E$ has good reduction.  Supersingularity is used only in
Remark~\ref{rem:49.3} and in the proof of Corollary~\ref{cor:1.3}, through
Theorem~\ref{thm:G}.  The constructions of \S\S\ref{sec:40.1}--\ref{sec:40.4} other than the frame
$z$, and Lemma~\ref{lem:43.1} with its proof, use neither supersingularity nor the absence of complex
multiplication; here we use them for every prime of good reduction.

\subsection{The height}
\label{sec:49.1}

Take the Weierstrass model of \S\ref{sec:40.2} to be a global minimal model, with long
coordinates $x_E,y_E$; then $\omega=dX/Y=dx_E/(2y_E+a_1x_E+a_3)$ is a N\'eron differential.  Let
$\mathcal W$ be the smooth locus of this model over $\Z$, a smooth commutative group scheme with
connected fibres and generic fibre $E$.  Let $\log_p\colon\Cp^\times\to\Cp$ be the logarithm with
$\log_pp=0$.  For $P\in E(\Q)$, $P\ne O$, let $d(P)\ge1$ be the integer whose square is the
denominator of $x_E(P)$.

Let $x$ be the formal logarithm of $E$ normalized by $\omega$, and let $\wp\in x^{-2}+x^2\Q[[x]]$
be the expansion of $X$ in $x$.  Put
\[
  \zeta_\wp(x)=x^{-1}-\int_0^x\bigl(\wp(y)-y^{-2}\bigr)\,dy,\qquad
  \sigma_\wp(x)=x\exp\int_0^x\bigl(\zeta_\wp(y)-y^{-1}\bigr)\,dy ,
\]
so that $\sigma_\wp\in x+x^5\Q[[x]]$ is odd, $\sigma_\wp'=\zeta_\wp\sigma_\wp$ and
$\zeta_\wp'=-\wp$.  Over $\C$ these are the Weierstrass functions of the period lattice
$\Lambda_\omega$ of $\omega$.  Fix an integer $m_p\ge1$ such that on the disc
$\mathbb D=\{x\in\Cp:|x|_p\le p^{-m_p}\}$ the formal exponential $\exp_E$ and the series
$\sigma_\wp(x)/x$, $\zeta_\wp(x)-x^{-1}$ and $x^2\wp(x)$ converge, $|\sigma_\wp(x)/x-1|_p<1$,
$|x^2\wp(x)-1|_p<1$, and $|x|_p=|t_E(\exp_Ex)|_p$, where $t_E=-x_E/y_E$.  Such $m_p$ exists:
$X(\exp_Ex)$ is a Laurent series convergent for $0<|x|_p<p^{-1/(p-1)}$, so $\wp-x^{-2}$ and
$\zeta_\wp-x^{-1}$ converge there and $\int_0^x(\zeta_\wp(y)-y^{-1})\,dy=O(x^4)$ is small near $0$; each
condition is open and holds as $x\to0$.

A point $P\in E(\Q)$ is \emph{good} if it reduces into $\mathcal W$ modulo every prime and
$P=\exp_E(q(P))$ with $q(P)\in\mathbb D$.  The good points form a subgroup of finite index in
$E(\Q)$, since $\mathcal W(\Z_\ell)$ has finite index in $E(\Q_\ell)$ for every $\ell$ and equals $E(\Q_\ell)$ when $E$
has good reduction at $\ell$, and $\exp_E(\mathbb D\cap\Q_p)$ is open in the compact group $E(\Q_p)$.  Fix an integer $n_0\ge1$, for
instance the index of this subgroup, such that $nP$ is good for every $P\in E(\Q)$ and every multiple $n$
of $n_0$.

For $c\in\Cp$ and a good point $P\ne O$ put, as in \cite[(2.1)]{FW26},
\[
  Q_c(P)=\log_p\bigl(\sigma_\wp(q(P))/d(P)\bigr)+\tfrac12\,c\,q(P)^2 ,
\]
and for good points $P,P'$ with $P,P',P+P'\ne O$ put
\begin{equation}\label{eq:49.1}
  h_c(P,P')=Q_c(P)+Q_c(P')-Q_c(P+P') .
\end{equation}
By Lemma~\ref{lem:49.1}(c), $h_c$ is the restriction of a symmetric bilinear form on the group of good
points, which we also call $h_c$ and extend to $E(\Q)\otimes\Q$.  Let $W_c\subset
H^1_\dR(E)\otimes\Cp$ be the line spanned by the class of $\eta+c\,\omega=(c-X)\,\omega$.  Every
complement of the line spanned by $\omega$ is $W_c$ for exactly one $c$, and for $c\in\Q_p$ the form $h_c$
is the height of Coleman and Gross attached to $W_c$ (Remark~\ref{rem:49.2}).

The marks are normalized by the following condition, for good points $P_1,\dots,P_r$.
\begin{enumerate}[label=(\roman*),start=3]
\item \emph{Integrality at every prime:} for $i\le j$, $R_{ij}$ generates over $\Z$ the pull-back
  along $(P_i,P_j)\in\mathcal W(\Z)^2$ of the line bundle $\Lambda(\mathcal L)$ on
  $\mathcal W\times_\Z\mathcal W$, defined by the formula of \S\ref{sec:40.3} with
  $\mathcal L=\cO_{\mathcal W}([O])$, $[O]$ the closure of the origin.
\end{enumerate}
Such marks exist and are unique up to sign, since a line bundle on $\Spec\Z$ is trivial and
$\Z^\times=\{\pm1\}$.  The marks $R_{ji}=s(R_{ij})$ are again generators, since $s$ is given over
$\Z$ by the same formula.  Condition (iii) implies (ii), and the sign does not affect $g_{ij}$, as
$\log_p(-1)=0$.

\subsection{Lemma H}
\label{sec:49.2}

For good points $P,P'$ with $P,P',P+P'\ne O$ put $d(P,P')=d(P)d(P')/d(P+P')$, and write
$d_{ij}=d(P_i,P_j)$.

\begin{lemma}[Lemma H]\label{lem:49.1}
Let $P_1,\dots,P_r\in E(\Q)$ be good and independent modulo torsion, let the marks satisfy \textup{(i)}
and \textup{(iii)}, and let the lifts $P_i^\nat$ be any algebraic lifts.  Put
\[
  \varrho_{ij}=d_{ij}\,\frac{\sigma_\wp(q_i+q_j)}{\sigma_\wp(q_i)\,\sigma_\wp(q_j)} .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $i,j$, $\varrho_{ij}=\varrho_{ji}$ is a unit of $\Cp$, and
  $\mathsf Y_{ji}=\log_p\varrho_{ij}-t_jq_i$.  Hence $\mathsf Y_{ij}-\mathsf Y_{ji}=q_it_j-q_jt_i$,
  and $\psi(L_i,\lambda L_j)=q_it_j-q_jt_i$.
\item For every $c\in\Cp$ and all $i,j$,
  \begin{equation}\label{eq:49.2}
    h_c(P_i,P_j)=-g_{ij}-\tfrac12\,(q_it_j+q_jt_i)-c\,q_iq_j .
  \end{equation}
\item The function $h_c$ of~\eqref{eq:49.1} is the restriction of a symmetric bilinear form on the
  group of good points.
\item If $t_i=\zeta_\wp(q_i)+Y(P_i)/(2X(P_i))$ for each $i$, which is the lift of
  \cite[(2.2)]{FW26}, then the number $g^{\rm FW}_{ij}$ given by the second line of \cite[(2.3)]{FW26}
  for the same points is $g^{\rm FW}_{ij}=-\mathsf Y_{ij}=-g_{ij}-\tfrac12\psi(L_i,\lambda L_j)$.
\end{enumerate}
\end{lemma}

The sign in (d) matches the two conventions for the extension classes.  The polarization
$\lambda=\varphi_{\mathcal L}$ sends $y$ to the class of $\cO([-y]-[O])$.  That is the inverse of the
class of $\cO([y]-[O])$, by which \cite[\S2.2]{FW26} label their extensions.

\begin{proof}
\emph{Conventions.}  All identities below between the series $\wp$, $\zeta_\wp$, $\sigma_\wp$, the
formal exponential of $E$, and rational functions on powers of $E$ or on $E^\nat$ expanded in formal
logarithms are identities in fraction fields of power series rings over $\Q$.  Over $\C$ the series
converge near $0$ and agree with the classical functions.  So an identity proved over $\C$ holds
formally, and hence over $\Cp$ wherever the series converge; we use this without further comment.
Put $F(x,y)=\sigma_\wp(x+y)/(\sigma_\wp(x)\sigma_\wp(y))$.  For $\mu\in\Lambda_\omega$ let $\eta_\mu$ be
the quasi-period, $\zeta_\wp(x+\mu)=\zeta_\wp(x)+\eta_\mu$; then
$\sigma_\wp(x+\mu)=\pm e^{\eta_\mu(x+\mu/2)}\sigma_\wp(x)$.  Since $\eta=-\wp(x)\,dx$, the periods of
$(\omega,\eta)$ are the pairs $(\mu,\eta_\mu)$, which by \S\ref{sec:40.2} form the kernel of the
exponential of $E^\nat(\C)$ in the coordinates of $(\omega^\vee,\eta^\vee)$.

\emph{Step 1: the second-kind coordinate.}  Over $\C$, the function $t-\zeta_\wp(x)$ of the
logarithm $(x,t)$ of a point of $E^\nat$ is invariant under the periods and is translated by $w$
under a vector of $\eta^\vee$-coordinate $w$.  Over the affine curve $E\smallsetminus\{O\}$ the
vector-group torsor $E^\nat\to E$ has an algebraic coordinate with the same translation property.
The two differ by a holomorphic function on $E\smallsetminus\{O\}$, which is meromorphic at $O$
because $t$ is a holomorphic coordinate near the fibre over $O$ and $\zeta_\wp$ has a simple pole.
So $t-\zeta_\wp(x)$ is a rational function $b$ on $E^\nat$.  It is odd, it has the translation
property above, and $db=dt+\pi^*(X\omega)$, where $dt$ is the invariant differential of $E^\nat$ corresponding to $\eta$
and $\pi\colon E^\nat\to E$.  These properties determine $b$ and are defined over $\Q$, so $b$ is
defined over $\Q$.  The formal functions $x$ and $b+\zeta_\wp(x)$ at the origin of $E^\nat$ are
additive coordinates, since they are the coordinates of the logarithm over $\C$; so they form the
formal logarithm of $E^\nat$.  The logarithm of \S\ref{sec:40.1} is the identity on the vector
group, and $b$ is translated by it.  Both sides of~\eqref{eq:49.3} below are homomorphisms on the
points of $E^\nat(\Cp)$ over $\exp_E(\mathbb D\cap\Q_p)$: the right side because
$\zeta_\wp(x+y)-\zeta_\wp(x)-\zeta_\wp(y)=A(x,y)$ formally and $b(P+P')-b(P)-b(P')=-A(P,P')$, with $A$ as in
Step~3, both identities holding over $\C$.  They agree near the origin, and the quotient of this group by
any neighbourhood of the origin is torsion.  Hence
\begin{equation}\label{eq:49.3}
  \log_{E^\nat}(P^\nat)=\bigl(q(P),\ \zeta_\wp(q(P))+b(P^\nat)\bigr)
\end{equation}
for every $P^\nat\in E^\nat(\Cp)$ over a good point $P\ne O$.  In particular
$t_i=\zeta_\wp(q_i)+b(P_i^\nat)$, with $b(P_i^\nat)$ algebraic.

\emph{Step 2: the $\sigma$-trivialization.}  Let $\mathsf S$ be the rational section
$1(x+y)\otimes1(x)^{-1}\otimes1(y)^{-1}\otimes e_O$ of $\Lambda(\mathcal L)$.  Here $1$ is the
canonical section of $\mathcal L=\cO([O])$, and $e_O\in\mathcal L_O$ is the value at $O$ of $x^{-1}$
for any uniformizer $x$ at $O$ with $dx=\omega$ at $O$.  The divisor of $\mathsf S$ is
$m^*[O]-\pr_1^*[O]-\pr_2^*[O]$, and $s(\mathsf S(x,y))=\mathsf S(y,x)$.  Put
\[
  \mathsf T(x,y)=F(x,y)^{-1}\,\mathsf S(\exp_Ex,\exp_Ey).
\]
Over $\C$, $1/\sigma_\wp$ is a nowhere vanishing section of the pull-back of $\mathcal L$ to $\C$, equal
to $e_O$ at $0$, and $1=\sigma_\wp\cdot(1/\sigma_\wp)$.  So $\mathsf T$ is the tensor product of
$(1/\sigma_\wp)(x+y)$, $(1/\sigma_\wp)(x)^{-1}$, $(1/\sigma_\wp)(y)^{-1}$ and $e_O$.  It is holomorphic
and nowhere zero on $\C^2$, symmetric, equal to the rigidifications on the axes, and
\[
  \mathsf T(x+\mu,y)=e^{-\eta_\mu y}\,\mathsf T(x,y),\qquad \mathsf T(x,y+\mu)=e^{-\eta_\mu x}\,\mathsf
  T(x,y)\qquad(\mu\in\Lambda_\omega).
\]
The partial group laws of $\Lambda(\mathcal L)$ are those of the biextension structure \cite[\S10.2]{Del74}
given by the canonical trivialization, equal to $1$ at the origin, of the cube line bundle
$\Theta(\mathcal L)=\bigotimes_{\emptyset\ne I\subseteq\{1,2,3\}}m_I^*\mathcal L^{(-1)^{|I|+1}}\otimes\mathcal L_O^{-1}$
on $E^3$, by the identity
$\Theta(\mathcal L)_{(x,y,z)}=\Lambda(\mathcal L)_{(x+y,z)}\otimes\Lambda(\mathcal L)_{(x,z)}^{-1}\otimes
\Lambda(\mathcal L)_{(y,z)}^{-1}$ and its symmetric form in $(x,y)$; the associativity, commutativity and
compatibility of the two laws hold because a trivialization of a line bundle on $E^n$ equal to $1$ at the
origin is unique, $E^n$ being proper and geometrically connected.  In particular the partial laws are
unique: two of them differ by an invertible function on $E^3$, which is constant, and equal to $1$ by
compatibility with the rigidification.  The tensor of
the eight sections $(1/\sigma_\wp)^{\pm1}$ at the vertices $\sum_{i\in I}x_i$, $I\subset\{1,2,3\}$, of
the cube trivializes its pull-back.  It is invariant under the periods in each variable, because in
each variable the exponents of the multipliers cancel.  So it descends to the trivialization that is
$1$ at the origin, and $\mathsf T$ is multiplicative in each variable.  Over $\Cp$, write
$\mathsf S=\frac{x+y}{xy}\,\mathsf S_0$ on $\mathbb D^2$ in the formal logarithms; by the divisor of
$\mathsf S$, the section $\mathsf S_0$ is analytic and nowhere zero there.  Then
$\mathsf T=\frac{\sigma_\wp(x)}{x}\,\frac{\sigma_\wp(y)}{y}\,\frac{x+y}{\sigma_\wp(x+y)}\,\mathsf S_0$ is
analytic and nowhere zero on $\mathbb D^2$, and by the transfer it is symmetric, equal to the
rigidifications on the axes, and multiplicative in each variable.

\emph{Step 3: the connection forms.}  Let $y^\nat$ be a point of $E^\nat$ over $y$, with logarithm
$(y,t)$, where, over $\Cp$, $y=q(P)$ for a good point $P\ne O$ (any $y$ over $\C$).  On the extension $G_y$ of
\S\ref{sec:40.3} write points as $u\,\mathsf T(x,y)$.  The invariant forms on $G_y$ that
restrict to $d\log$ on the fibres are $du/u+a\,dx$ with $a$ constant.  We claim that
\begin{equation}\label{eq:49.4}
  \theta_{y^\nat}=du/u-t\,dx .
\end{equation}
Over $\C$, replacing the logarithm $y$ by $y+\mu$ replaces $u$ by $ue^{\eta_\mu x}$ and $a$ by
$a-\eta_\mu$.  The map $y^\nat\mapsto\theta_{y^\nat}$ is a homomorphism of complex Lie groups lifting
the identity of $E$.  This holds because $\lambda^\nat$ and the description of $(E^\vee)^\nat$ by
connections are homomorphisms, and $\mathsf T$ is multiplicative in $y$.  Its source is
$E^\nat(\C)=\C^2/\{(\mu,\eta_\mu)\}$, and its target is the group of pairs $(y,a)$ under addition,
modulo the pairs $(\mu,-\eta_\mu)$.  So $a=\alpha y+\beta t$ for constants $\alpha,\beta$ with
$\alpha\mu+\beta\eta_\mu=-\eta_\mu$ for all $\mu\in\Lambda_\omega$.  By Legendre's relation the
vectors $(\mu,\eta_\mu)$ for a basis of $\Lambda_\omega$ are linearly independent, so $\alpha=0$ and
$\beta=-1$.  Write a point as $\Phi\,\mathsf S(x,y)$, so that $u=\Phi F(x,y)$.  Then~\eqref{eq:49.4}
becomes
\[
  \theta_{y^\nat}=\frac{d\Phi}{\Phi}+\bigl(A(x,y)-b(y^\nat)\bigr)\,\omega,\qquad
  A(x,y)=\zeta_\wp(x+y)-\zeta_\wp(x)-\zeta_\wp(y)=\frac{Y(x)-Y(y)}{2(X(x)-X(y))} .
\]
This is an identity between algebraic forms, so it holds over $\Cp$.  Reading it back with the
$p$-adic $F$ and~\eqref{eq:49.3} gives~\eqref{eq:49.4} over $\Cp$ for such $y$.

\emph{Step 4: the marks.}  Let $P\ne O$ be good and let $\ell$ be a prime.  If $P$ reduces to the origin
modulo $\ell$, then near the origin of $\mathcal W\otimes\Z_\ell$ the divisor $[O]$ is cut out by $t_E$, the
section $1$ of $\mathcal L$ is $t_E$ times the local generator $t_E^{-1}$, and $v_\ell(t_E(P))=v_\ell(d(P))$.
Otherwise $P$ does not meet $[O]$ modulo $\ell$, the section $1$ generates the pull-back there, and
$v_\ell(d(P))=0$.  So the section $1$ of $\mathcal L$ at $P$ is $\pm d(P)$ times a generator of the pull-back
of $\mathcal L$ along $P$.  The value $e_O$ equals the value at $O$ of $t_E^{-1}$, since
$\omega=(1+O(t_E))\,dt_E$ and so $x/t_E\to1$ at $O$; hence it generates the pull-back along $O$.  The points $P_i$, $P_j$ and
$P_i+P_j$ are not $O$, by independence.  Hence $\mathsf S(P_i,P_j)$ is
$\pm d(P_i+P_j)/(d(P_i)d(P_j))$ times a generator, and by~(iii)
$R_{ij}=\pm d_{ij}\,\mathsf S(P_i,P_j)=\pm\varrho_{ij}\,\mathsf T(q_i,q_j)$.  By the symmetry of
$\mathsf S$ and $\mathsf T$ and by~(i), $\varrho_{ji}=\varrho_{ij}$.  By the choice of $m_p$,
$|d(P)|_p=|t_E(P)|_p=|q(P)|_p=|\sigma_\wp(q(P))|_p$ for good $P\ne O$, so $\varrho_{ij}$ is a unit.

\emph{Step 5: the torus logarithms, and \textup{(a)}.}  Fix $j$.  By Step~2 the points
$u\,\mathsf T(x,q_j)$ of $G_{P_j}$ with $x\in\mathbb D$ and $|u|_p=1$ form a subgroup $\mathcal U$,
which contains $R_{ij}$ by Step~4.  On $\mathcal U$ the map $u\,\mathsf T(x,q_j)\mapsto\log_pu-t_jx$ is
an analytic homomorphism with differential $\theta_j$, by~\eqref{eq:49.4}.  So is
$\theta_j\circ\log_{G_{P_j}}$.  Their difference is a homomorphism to $\Cp$ with zero differential.
It therefore vanishes near the identity, hence on $\mathcal U$, since $\mathcal U$ modulo any
neighbourhood of the identity is a torsion group.  By the naturality of the logarithm,
$\mathsf Y_{ji}=\theta_j(\log_GR_i)=\theta_j(\log_{G_{P_j}}R_{ij})$, and so
$\mathsf Y_{ji}=\log_p\varrho_{ij}-t_jq_i$.  With $\varrho_{ji}=\varrho_{ij}$ this gives
$\mathsf Y_{ij}-\mathsf Y_{ji}=q_it_j-q_jt_i$.  By Lemma~\ref{lem:43.1} the left side is
$\psi(L_i,\lambda L_j)$.

\emph{Step 6: \textup{(b)}.}  By Lemma~\ref{lem:43.1} and (a),
\[
  g_{ij}=\mathsf Y_{ji}+\tfrac12\bigl(\mathsf Y_{ij}-\mathsf Y_{ji}\bigr)=\tfrac12\bigl(\mathsf
  Y_{ij}+\mathsf Y_{ji}\bigr)=\log_p\varrho_{ij}-\tfrac12\,(q_it_j+q_jt_i).
\]
By the definitions, $\log_p\varrho_{ij}=Q_0(P_i+P_j)-Q_0(P_i)-Q_0(P_j)=-h_0(P_i,P_j)$.  Since
$q(P+P')=q(P)+q(P')$, $h_c(P,P')=h_0(P,P')-c\,q(P)q(P')$.  This is~\eqref{eq:49.2}.

\emph{\textup{(c)}.}  For good $P,P'$ let $R(P,P')$ generate over $\Z$ the pull-back of
$\Lambda(\mathcal L)$ along $(P,P')$, the rigidification if $P$ or $P'$ is $O$.  Put
$\varrho(P,P')=R(P,P')/\mathsf T(q(P),q(P'))$, a unit: on $\mathbb D^2$, $\mathsf T$ is a unit multiple
of the $\Z_p$-generator $(t_E^{-1})(x+y)\otimes(t_E^{-1})(x)^{-1}\otimes(t_E^{-1})(y)^{-1}\otimes e_O$, by Step~2
and the choice of $m_p$.  The partial group laws of $\Lambda(\mathcal L)$
carry generators to generators, up to sign.  Indeed, the trivialization of the cube bundle that
defines them is a generator over $\Z$: a trivialization over $\Q$ of a line bundle on the regular
scheme $\mathcal W^3$, whose fibres are irreducible, differs from a generator by a rational number,
and that number is $\pm1$ because both are $1$ at the origin.  As $\mathsf T$ is multiplicative in
each variable, $\log_p\varrho$ is biadditive, and it is symmetric as in Step~4.  By Step~4,
$-\log_p\varrho(P,P')-c\,q(P)q(P')$ is the right side of~\eqref{eq:49.1} when $P,P',P+P'\ne O$.  In particular
$Q_c(P)=-\tfrac12h_c(P,P)$ for good $P\ne O$: the function $Q_c+\tfrac12h_c(\cdot,\cdot)$ is even and additive on
the torsion-free group of good points, so its value $f(P)$ satisfies $f(P)=f(2P)+f(-P)=3f(P)$.

\emph{\textup{(d)}.}  By~\eqref{eq:49.3}, $t_i=\zeta_\wp(q_i)+Y(P_i)/(2X(P_i))=\zeta_\wp(q_i)-1/s(q_i)$
with $s(q)=-2X(q)/Y(q)$, as in \cite[(2.2)]{FW26}.  The second line of \cite[(2.3)]{FW26} is
\[
  g^{\rm FW}_{ij}=\log_p\frac{d(P_i+P_j)\,\sigma_\wp(q_i)\,\sigma_\wp(q_j)}{d(P_i)\,d(P_j)\,\sigma_\wp(q_i+q_j)}
  +t_iq_j=-\log_p\varrho_{ij}+t_iq_j=-\mathsf Y_{ij},
\]
by (a) with $i$ and $j$ exchanged.  Finally $\mathsf Y_{ij}=g_{ij}+\frac12\psi(L_i,\lambda L_j)$ by
Lemma~\ref{lem:43.1}.
\end{proof}

Part~(d) compares numbers only; it does not identify the marked point of \cite[(2.2)]{FW26} with $R_{ij}$.
For $c=\delta_E$, where $\delta_E=(a_1^2+4a_2)/12$ is the constant of \S\ref{sec:40.2}, an identity of the same form as (b) and (d) is \cite[\S2.3, (2.6) and (2.7)]{Ste26}.  It is
written for multiples of the points that lie in a small disc at $p$ and in the identity components at the
primes of bad reduction, with the lifts of \cite[(2.2)]{FW26}, at good primes $p\ge5$ and at a
supersingular prime $p=3$.

\begin{remark}\label{rem:49.2}
For $c\in\Q_p$, $h_c$ is the height pairing of Coleman and Gross attached to the complement $W_c$, with
the cyclotomic id\`ele class character normalized by $\log_pp=0$ and the sign of Balakrishnan and
Besser.  The local height at $p$ is the double Coleman integral of \cite[Theorem~4.1]{BB15} for the
class $\eta+c\,\omega$ dual to $\omega$, which at $P$ equals $-2\log_p\sigma_\wp(q)-c\,q^2$ by the argument of
the proof of \cite[Corollary~4.2]{BB15}, written out for this class in \cite[\S2.1]{FW26}, which also
records the case of a small disc at $p=2$ and $p=3$.  The local heights away from $p$ contribute
$2\log_pd(P)$ \cite[Corollary~4.3]{BB15}.  So the height of $(P,P)$ is $-2Q_c(P)$ for good $P\ne O$
\cite[\S2.1]{FW26}.  Polarizing this symmetric bilinear form gives $Q_c(P)+Q_c(P')-Q_c(P+P')$ at
$(P,P')$, which is~\eqref{eq:49.1}; so the two forms agree on good points, and $Q_c(2P)=4Q_c(P)$, which also
follows from Lemma~\ref{lem:49.1}(c).  At an ordinary prime, the unit-root complement gives the cyclotomic
$p$-adic height of Mazur and Tate, up to a nonzero rational factor depending on the normalization
(\cite[Corollary~4.3 and its proof]{BB15}), and Lemma~\ref{lem:49.1} recovers \cite[(2.4)]{FW26}.  Since
$h_c(P,P')=h_0(P,P')-c\,q(P)q(P')$, every height attached to a complement of $\Q_p\omega$ is determined by
$h_0$ and the products $q(P)q(P')$.  So, at a supersingular prime, is the $D_p$-valued height of Bernardi
and Perrin-Riou \cite[\S4]{SW13}.
\end{remark}

\begin{remark}\label{rem:49.3}
Let $p$ be supersingular.  The reduction of the model is a curve $C_0$ over $\F_p$ with
$C=C_0\otimes\Fpbar$.  Its $p$-power Frobenius endomorphism $\pi$ lies in $\End(C)$, and the
crystalline Frobenius $\varphi$ of $H^1_\crys(C_0/\Z_p)$ is $\pi^*$.  Through the comparison of Berthelot and Ogus, $\varphi$ acts on
$H^1_\dR(E/\Q_p)$.  Its matrix in the basis $(\omega,\eta)$ is $\sum_sa_s$ times the matrix of
$b_s$, where $\pi=\sum_sa_sb_s$ with $a_s\in\Q$; so its entries are $\Q$-linear combinations of the
entries of $z$.  Write $\varphi(\omega)=\alpha\omega+\beta\eta$.  Then $\beta\ne0$: otherwise $\varphi(\omega)=\alpha\omega$
with $\alpha\in\Q_p$, since $\varphi$ is $\Q_p$-linear on $H^1_\dR(E/\Q_p)$, and $\alpha$ would be a root of
$T^2-a_pT+p$, because $\pi^2-a_p\pi+p=0$ in $\End(C_0)$; but both roots have valuation $1/2$, since
$p\mid a_p$, and no element of $\Q_p$ has valuation $1/2$.  Hence the line $\Q_p\varphi(\omega)$ is
$W_{c_\varphi}$ with $c_\varphi=\alpha/\beta\in\Q(z)$.  The eigenlines of $\varphi$, spanned by
$(\varphi-\alpha_\mp)(\omega)$ where $\alpha_\pm$ are the roots, are $W_{c_\pm}$ with
$c_\pm=(\alpha-\alpha_\mp)/\beta\in\Qbar(z)$.  These parameters are algebraic over $\Qbar(z)$, so
Corollary~\ref{cor:1.3}(b) applies to them.
\end{remark}

\begin{remark}\label{rem:49.4}
By Step~6 of the proof, $g_{ij}=\log_p\varrho_{ij}-\frac12(q_it_j+q_jt_i)$, and $\varrho_{ij}$ does not
depend on the lifts.  Replace $t_i$ by $t_i+a_i$ for every $i$, with $a_i=-(t_i+c\,q_i)$.  This
replaces each $L_i$ by $L_i^{(c)}=q_i(\omega^\vee-c\,\eta^\vee)$, the lift of $\log_EP_i$ into the
annihilator of $W_c$, which is not algebraic in general.  The proof of Lemma~\ref{lem:49.1} nowhere uses
that the lifts are algebraic, so it applies to these lifts.  The right side then becomes
$\log_p\varrho_{ij}+c\,q_iq_j=-h_c(P_i,P_j)$.  In words, $-h_c$ is the symmetric biextension logarithm
of the integral marks, computed with the lifts of the points into the annihilator of the complement.
\end{remark}

\begin{remark}\label{rem:49.5}
Let the marks satisfy only (i) and (ii), and let the points be good.  Then $R_{ij}=\kappa_{ij}R^{\rm
int}_{ij}$, where $R^{\rm int}_{ij}$ satisfies (iii) and $\kappa_{ij}=\kappa_{ji}\in\Q^\times$ is a unit
at $p$.  The numbers $\mathsf Y_{ji}$, and hence $g_{ij}$, change by $\log_p\kappa_{ij}$, so
\[
  h_c(P_i,P_j)=-g_{ij}+\log_p\kappa_{ij}-\tfrac12\,(q_it_j+q_jt_i)-c\,q_iq_j .
\]
In general $\log_p\kappa_{ij}$ is the logarithm of a rational number and need not be a polynomial in
$q$ and $t$ with algebraic coefficients.  This is why part~(a) of the corollary asks for~(iii).
\end{remark}

\subsection{Proof of Corollary~\ref{cor:1.3}}
\label{sec:49.3}

Part~(a) is Lemma~\ref{lem:49.1}(b) for the points $nP_i$.  These are good by the choice of $n_0$,
independent modulo torsion, and their marks satisfy (i) and (iii).

For (b), let $K\subset\Cp$ be the algebraic closure of $\Qbar(z)$ in $\Cp$.  By
Theorem~\ref{thm:G}(b), the numbers $q,t,g$ are algebraically independent over $\Qbar(z)$, and
hence over $K$.  Let $A\in M_{s\times r}(\Q)$ have rank $s$.  Let $\mathbf g$ be the symmetric
matrix of variables with entries $g_{ij}=g_{ji}$, and let $\mathbf q,\mathbf t$ be the columns of
variables $q_i,t_i$.  Let $P_A$ be the polynomial
\[
  P_A=\det\Bigl(A\bigl(-\mathbf g-\tfrac12(\mathbf q\mathbf t^{t}+\mathbf t\mathbf q^{t})
  -c\,\mathbf q\mathbf q^{t}\bigr)A^{t}\Bigr)
\]
in these variables, with coefficients in $K$.  By (a), $\det(A\,\mathbf h_cA^t)$ is its value at
$(q,t,g)$.  Choose $B\in M_{r\times s}(\Q)$ with $AB=1_s$.  At $\mathbf q=\mathbf t=0$ and $\mathbf
g=-BB^t$ the polynomial $P_A$ takes the value $\det(ABB^tA^t)=1$.  So $P_A\ne0$, and therefore
$\det(A\,\mathbf h_cA^t)\ne0$.  For the second statement, let $V$ be a nonzero subspace of the span
of the $P_i$ in $E(\Q)\otimes\Q$.  Take a basis $\sum_kA_{lk}P_k$ of $V$, $1\le l\le s$; then $A$ has
rank $s$.  By the bilinearity of $h_c$ (Lemma~\ref{lem:49.1}(c)), the Gram matrix of $h_c$ on this
basis is $A\,\mathbf h_cA^t$, which is invertible.

For (c), let $c\in\Qbar$ and $A\in M_{s\times r}(\Z)$ of rank $s$.  The coefficients of $P_A$ lie
in $\Q(c)$.  Each is a sum of at most $N_r$ products of $2s$ entries of $A$ and at most $s$ numbers
from $\{\pm1,\pm\frac12,-c\}$, where $N_r$ depends only on $r$.  So $P_A$ has degree at most
$2s\le2r$, and coefficients of logarithmic height at most $C_3\log\|A\|+C_2$, where $C_2$ and $C_3$
depend only on $r$ and $c$.  It is a nonzero polynomial in $(q,t,g)$ alone, so it does not lie in the
ideal of Theorem~\ref{thm:G}(b).  That ideal is generated by polynomials in $z$, and it contains no
nonzero polynomial in $(q,t,g)$, since $\Rep(\cB)$ has a $\Qbar$-point.  Apply
Theorem~\ref{thm:G}(c) with $D=2r$, $e=[\Q(c):\Q]$ and $h=C_3\log\|A\|+C_2$, and use
$\log\|A\|\ge0$.  Since $1+h\le(1+C_2+C_3)(1+\log\|A\|)$, this gives (c) with $C_1=C_0(1+C_2+C_3)^{A_0}$.\qed

\section{The path torsor of a punctured elliptic curve}
\label{sec:50}

This section and the next study an iterated extension whose graded pieces are the tensor
powers of the first homology of an elliptic curve $E$: the unipotent path torsor of
$U=E\smallsetminus\{0\}$ from a point $T$ of order two to a point $P$, truncated at level three.
The object attached to one point $P$ is this torsor, which has weights $0,-1,-2,-3$; the tensor category it
generates contains, when $P$ has infinite order, no nonsplit extension of $\Q(0)$ by $H_1(E)(1)$
(Proposition~\ref{prop:50.11}).  Its weight $-3$ part has dimension two, and on the
$p$-adic side it carries two Coleman integrals of length three, $D_\omega(P)$ and $D_\eta(P)$
(Definition~\ref{def:51.1}).

We determine the unipotent group of the torsor at every point of infinite order: the part that
depends on $P$ is the free nilpotent group of class three on $H_1(E)$, of dimension five
(Theorem~\ref{thm:50.10}).  The torsor does not lie in the tensor category generated by the
Hodge realizations of $1$-motives, and the centre of the free nilpotent group is realized, in the
Mumford--Tate group of the torsor together with any $1$-motive, by elements acting trivially on the
$1$-motive (Corollary~\ref{cor:50.13}).  We compute the dimension of the orbit of the
comparison vector (Proposition~\ref{prop:50.15}), and of its analogue for the metabelian quotient
at every level (Corollary~\ref{cor:50.17}), and, on a hypothesis on the comparison of
two mixed Hodge structures, the transcendence degree of the complex periods
(Corollary~\ref{cor:50.18}).  In \S\ref{sec:51} we prove that the five Coleman
functions of length at most three are algebraically independent over the function field of $E$
over $\Cp$ (Theorem~\ref{thm:51.6}), so that their values are algebraically independent over
any countable subfield of $\Cp$ at every point
outside a countable set and outside the residue disc of the origin (Corollary~\ref{cor:51.8}),
and that at a
rational point of an elliptic curve over $\Q$ without complex multiplication, supersingular at $p$, the
frame and the five Coleman values generate a field of transcendence degree at least five
(Proposition~\ref{prop:51.14}).

\emph{Notation for this section and the next.}  $E$ is an elliptic curve given by an equation
$Y^2=f(X)$, with $f$ a cubic polynomial without repeated roots, over a field that is specified
in each statement; $\omega=dX/Y$ and $\eta=X\,dX/Y=X\omega$, so that $\omega$ is regular and
nowhere zero on $E$ and $\eta$ is regular on $U=E\smallsetminus\{0\}$ with a double pole and
zero residue at $0$.  We fix a point $T\in E[2]\smallsetminus\{0\}$; thus $T=(e,0)$ with
$f(e)=0$, and $T=-T$.  Over $\C$ we write $H_E=H_1(E(\C),\Q)$ with its Hodge structure, pure
of weight $-1$ (homological weights; $\Q(1)$ has weight $-2$).  Poincar\'e duality on $E$
identifies $\Lambda^2H_E$ with $\Q(1)$, and $H_E^\vee$ with $H_E(-1)$.  The letter $c\ge1$
denotes a level of truncation; complex conjugation occurs only in Step~3 of the proof of Lemma~\ref{lem:50.2}.
Words in the two letters $\omega,\eta$ are written in bold ($\mathbf u,\mathbf v,\mathbf w$);
$|\mathbf w|$ is the length and $\varnothing$ the empty word.  The global symbols $k$, $d$,
$L$, $S$, $u$, $h$, $m$, $N$, $\delta$, $w$, $\ell$, $F$ of Theorem~\ref{thm:3.1} are not
used in these two sections; the frame $z$ occurs only in the paragraph after the table of \S\ref{sec:50.4}, in
Corollary~\ref{cor:51.8}(b) and in Proposition~\ref{prop:51.14}.

\subsection{Mixed Hodge structures on path torsors}
\label{sec:50.1}

Let $E$ be an elliptic curve over $\C$ and $U=E\smallsetminus\{0\}$.  For $x,y\in U(\C)$ let
$\pi(x,y)$ be the set of homotopy classes of paths in $U(\C)$ from $x$ to $y$; we compose a path
from $x$ to $y$ with a path from $y$ to $z$, in this order, to a path from $x$ to $z$.  Let
$\Q\pi(x,y)$ be the $\Q$-vector space on $\pi(x,y)$ and $J_x\subset\Q\pi(x,x)$ the augmentation
ideal of the group ring of $\pi_1(U(\C),x)$.  For a path $\gamma$ from $x$ to $y$ one has
$J_x\gamma=\gamma J_y$, so for $c\ge1$
\[
  \Pi^{(c)}_{x,y}=\Q\pi(x,y)\big/J_x^{c+1}\Q\pi(x,y)=\Q\pi(x,y)\big/\Q\pi(x,y)J_y^{c+1},
  \qquad \Pi^{(c)}_x=\Pi^{(c)}_{x,x}
\]
is well defined, $\Pi^{(c)}_x$ is an algebra, and composition makes $\Pi^{(c)}_{x,y}$ a left
$\Pi^{(c)}_x$-module and a right $\Pi^{(c)}_y$-module.  It is free of rank one on either side,
on any path $\gamma_0$: the group $\pi_1(U(\C),x)$ acts simply transitively on $\pi(x,y)$ by
composition on the left, so $\Q\pi(x,y)=\Q\pi(x,x)\gamma_0$ freely, and
$J_x^{c+1}\Q\pi(x,y)=J_x^{c+1}\gamma_0$; the same holds on the right.  The coproduct
$\Delta(\gamma)=\gamma\otimes\gamma$ on paths and the augmentation $\varepsilon(\gamma)=1$
extend linearly; $\Delta$ is multiplicative for composition, and it induces
$\Delta\colon\Pi^{(c)}_{x,y}\to(\Pi^{(c)}_{x,y}\otimes\Pi^{(c)}_{x,y})/F^{c+1}$, where $F^{c+1}$
is the image of $\sum_{i+j=c+1}J_x^i\Q\pi(x,y)\otimes J_x^j\Q\pi(x,y)$.  An element $n$ is
\emph{group-like} if $\Delta n=n\otimes n$, and \emph{primitive} if $\Delta n=n\otimes1+1\otimes n$
(for $\Pi^{(c)}_x$, with its unit $1$).

We use the following properties of Hain's mixed Hodge structures on these spaces.  The base
points are points of $U$; no limit mixed Hodge structure occurs.
\begin{enumerate}[label=(H\arabic*)]
\item\label{item:(H1)} Each $\Pi^{(c)}_{x,y}$ carries a graded-polarizable mixed Hodge structure
  over $\Q$, natural in the triple $(U,x,y)$; in particular an automorphism of $U$ that fixes
  $x$ acts on $\Pi^{(c)}_x$ by an automorphism of mixed Hodge structures
  \cite[(3.21) Proposition, p.~93, and (3.22)(ii), p.~94]{HZ87},
  \cite[Theorem~10.6, p.~32]{Hai20}, \cite[(5.1) Theorem, p.~263]{Hai87}.
\item\label{item:(H2)} Composition $\Pi^{(c)}_{x,y}\otimes\Pi^{(c)}_{y,z}\to\Pi^{(c)}_{x,z}$, the
  coproduct $\Delta$, and the unit $\Q(0)\to\Pi^{(c)}_x$ are morphisms of mixed Hodge structures
  \cite[(3.25), p.~94, and (3.27) Remark, pp.~94--95]{HZ87}, \cite[Theorem~10.6, p.~32]{Hai20}.
\item\label{item:(H3)} $W_{-j}\Pi^{(c)}_{x,y}$ is the image of $J_x^j\Q\pi(x,y)$ for $0\le j\le c+1$,
  and the product of paths induces isomorphisms of mixed Hodge structures
  $H_E^{\otimes j}\cong\gr^W_{-j}\Pi^{(c)}_{x,y}$ for $0\le j\le c$
  \cite[(3.22)(iii), p.~94]{HZ87}, \cite[\S1, p.~2]{Kae99}.  In particular
  $\gr^W_0\Pi^{(c)}_{x,y}=\Q(0)$, and the augmentation $\varepsilon$ is a morphism of mixed
  Hodge structures to $\Q(0)$.
\item\label{item:(H4)} The mixed Hodge structure $\Pi^{(1)}_{x,y}$ is an extension of $\Q(0)$ by
  $H_E$ whose class is the image of the divisor $(y)-(x)$ under the Albanese map of $U$, whose
  Albanese variety is $E$ \cite[(5.33)--(5.40), pp.~106--108]{HZ87}; more precisely, under the
  isomorphism (5.38) of mixed Hodge structures $\Pi^{(1)}_{x,y}\cong H_1(U(\C),\{x,y\};\Q)$
  \cite[(5.39) Proposition, p.~107]{HZ87}, which sends the class of a path to its relative homology
  class, for a path $\gamma$ from $x$ to $y$ there is $e_{\rm F}\in\mathrm F^0\Pi^{(1)}_{x,y}\otimes\C$ with
  $\varepsilon(e_{\rm F})=1$ and $\int_{e_{\rm F}-\gamma}\omega=\pm\int_\gamma\omega$, with a sign fixed by the
  convention for dual filtrations \cite[(5.37) and footnote~14, p.~107]{HZ87}.  It splits if and only if $y-x$ is a torsion point of $E(\C)$
  (Lemma~\ref{lem:50.2}).
\end{enumerate}

\begin{lemma}\label{lem:50.1}
Let $x\in U(\C)$ and $\pi_1=\pi_1(U(\C),x)$.  The group $\pi_1$ is free on two generators $\alpha,\beta$.  Let
$V=J_x/J_x^2$, let $a,b\in V$ be the classes of $\alpha-1,\beta-1$, let $T(V)$ be the tensor algebra, graded by
degree, $T^{\ge l}$ its ideal of tensors of degree at least $l$ and $T^{>c}=T^{\ge c+1}$, with the coproduct
$\Delta$, the algebra homomorphism $T(V)\to T(V)\otimes T(V)$ with $\Delta v=v\otimes1+1\otimes v$ for $v\in V$,
and the augmentation $\varepsilon$, zero on $V$.  For $c\ge1$ let $\mu\colon\Q\pi_1\to T(V)/T^{>c}$ be the algebra
homomorphism with $\mu(\alpha)=\exp(a)$, $\mu(\beta)=\exp(b)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $a,b$ is a basis of $V$; for $l\ge1$ the map $V^{\otimes l}\to J_x^l/J_x^{l+1}$,
  $v_1\otimes\cdots\otimes v_l\mapsto\tilde v_1\cdots\tilde v_l$ (with $\tilde v_i\in J_x$ lifting $v_i$), is an
  isomorphism, so $\dim J_x^l/J_x^{l+1}=2^l$.
\item $\mu^{-1}(T^{\ge l}/T^{>c})=J_x^l$ for $0\le l\le c+1$, and $\mu$ induces an isomorphism of algebras
  $\Pi^{(c)}_x\to T(V)/T^{>c}$ carrying $J_x^l/J_x^{c+1}$ onto $T^{\ge l}/T^{>c}$.
\item $\varepsilon\circ\mu=\varepsilon$, and $\Delta\circ\mu=(\mu\otimes\mu)\circ\Delta$ as maps to
  $(T(V)\otimes T(V))/\bigoplus_{i+j>c}T^i\otimes T^j$; the map $\mu\otimes\mu$ induces an isomorphism from
  $(\Pi^{(c)}_x\otimes\Pi^{(c)}_x)/F^{c+1}$ onto this quotient.  So $\mu$ carries the group-like and the primitive
  elements of $\Pi^{(c)}_x$ (\S\ref{sec:50.1}) onto those of $T(V)/T^{>c}$ for the truncated coproduct.
\item In $T(V)/T^{>c}$, $\exp$ and $\log$ are inverse bijections between the primitive elements lying in
  $T^{\ge1}/T^{>c}$ and the group-like elements lying in $1+T^{\ge1}/T^{>c}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The space $E(\C)$ is a torus, and $U(\C)$, a torus minus a point, deformation retracts onto a wedge of two
circles, so $\pi_1$ is free on two generators.  As $\pi_1$ is free and $\exp(a)$, $\exp(b)$ are units of
$T(V)/T^{>c}$ (with inverses $\exp(-a)$, $\exp(-b)$; $a,b$ are nilpotent there), $\mu$ is well defined.

(a) The identities $gg'-1=(g-1)(g'-1)+(g-1)+(g'-1)$ and $g^{-1}-1=-(g-1)-(g^{-1}-1)(g-1)$ show, by induction
on the length of a word, that $g-1\equiv e_\alpha(g)(\alpha-1)+e_\beta(g)(\beta-1)\bmod J_x^2$, where $e_\alpha,e_\beta\colon\pi_1\to\Z$ are
the exponent sums (homomorphisms, $\pi_1$ being free).  So $a,b$ span $V$.  The linear extension
$\Q\pi_1\to\Q$ of $e_\alpha$ kills $(g-1)(g'-1)$, hence $J_x^2$, and sends $a\mapsto1$, $b\mapsto0$; with $e_\beta$, this
shows that $a,b$ are independent.  The space $J_x^l/J_x^{l+1}$ is spanned by products $(g_1-1)\cdots(g_l-1)$, and
the product of $l$ elements of $J_x$ modulo $J_x^{l+1}$ depends only on their classes modulo $J_x^2$; so the map
$\phi_l\colon V^{\otimes l}\to J_x^l/J_x^{l+1}$ of~(a) is well defined and surjective.  Every $\mu(g)$ has constant term
$1$, so $\mu(J_x)\subset T^{\ge1}$ and $\mu(J_x^l)\subset T^{\ge l}$ (modulo $T^{>c}$).  For $l\le c$ let
$\gr\mu\colon J_x^l/J_x^{l+1}\to T^l=V^{\otimes l}$ be the induced map.  The linear map $J_x\to V$,
$j\mapsto\mu(j)\bmod T^{\ge2}$, kills $J_x^2$ and sends $\alpha-1\mapsto\exp(a)-1\equiv a$ and $\beta-1\mapsto b$, so it is the
quotient map $J_x\to V$; hence $\mu(\tilde v_1\cdots\tilde v_l)\equiv v_1\otimes\cdots\otimes v_l\bmod T^{\ge l+1}$, that is,
$\gr\mu\circ\phi_l$ is the identity.  So $\phi_l$ is injective, hence an isomorphism, for $l\le c$; as $c$ is arbitrary,
for every $l\ge1$.

(b) Let $g\in\Q\pi_1$ with $\mu(g)\in T^{\ge l}$, $l\le c+1$.  If $g\in J_x^j$ with $j<l$, then the class of $g$ in
$J_x^j/J_x^{j+1}$ is sent by the injective map $\gr\mu=\phi_j^{-1}$ to the class of $\mu(g)$ in $T^j$, which is $0$; so
$g\in J_x^{j+1}$.  By induction from $j=0$ (for $j=0$: the constant term of $\mu(g)$ is
$\varepsilon(g)$, every $\mu(g')$ with $g'\in\pi_1$ having constant term $1$, so $\mu(g)\in T^{\ge1}$ gives $g\in J_x$), $g\in J_x^l$.  For $l=c+1$ this gives $\ker\mu=J_x^{c+1}$, so $\mu$ induces
an injective map $\Pi^{(c)}_x\to T(V)/T^{>c}$; both sides have dimension $\sum_{l\le c}2^l$, by~(a), so it is
bijective.  Given $t\in T^{\ge l}/T^{>c}$, $t=\mu(g)$ for some $g$, and $g\in J_x^l$ by the first assertion.

(c) The truncated coproduct $\Delta$ of $T(V)/T^{>c}$ is a well-defined algebra homomorphism, since $\Delta$ is
graded.  Since $a\otimes1$ and $1\otimes a$ commute and are nilpotent,
$\Delta\exp(a)=\exp(a\otimes1+1\otimes a)=\exp(a)\otimes\exp(a)$, and likewise for $b$.  So $\Delta\circ\mu$ and
$(\mu\otimes\mu)\circ\Delta$ are algebra homomorphisms on $\Q\pi_1$ that agree on $\alpha^{\pm1}$, $\beta^{\pm1}$; they are
equal.  Likewise $\varepsilon\circ\mu=\varepsilon$.  By~(b), $\mu\otimes\mu$ is an isomorphism
$\Pi^{(c)}_x\otimes\Pi^{(c)}_x\to(T/T^{>c})^{\otimes2}$ carrying the image of $J_x^i\otimes J_x^j$ onto that of
$T^{\ge i}\otimes T^{\ge j}$; so it carries $F^{c+1}$ onto the image of $\bigoplus_{i+j>c}T^i\otimes T^j$.

(d) The ideal $I=T^{\ge1}/T^{>c}$ satisfies $I^{c+1}=0$, so $\exp\colon I\to1+I$ and $\log\colon1+I\to I$ are
polynomial maps, inverse to each other by the identities $\exp(\log(1+t))=1+t$ and $\log(\exp t)=t$ in $\Q[[t]]$;
$\exp(y+z)=\exp(y)\exp(z)$ when $y,z\in I$ commute, and the same holds in the nilpotent augmentation ideal of
the quotient of $T(V)\otimes T(V)$ in~(c), whose $c+1$-st power is zero.  The homomorphism $\Delta$ commutes
with $\exp$ and $\log$.  If $y\in I$ is primitive, then
$\Delta\exp(y)=\exp(y\otimes1+1\otimes y)=\exp(y)\otimes\exp(y)$.  If $g\in1+I$ is group-like, then
$\exp\Delta(\log g)=\Delta g=(g\otimes1)(1\otimes g)=\exp(\log g\otimes1+1\otimes\log g)$, the two terms commuting,
so $\Delta\log g=\log g\otimes1+1\otimes\log g$.
\end{proof}

\emph{The isomorphisms of~\ref{item:(H3)}.}  Let $x,y\in U(\C)$ and $1\le l\le c$.  By~\ref{item:(H2)} composition
$\Pi^{(c)}_x\otimes\Pi^{(c)}_{x,y}\to\Pi^{(c)}_{x,y}$ and multiplication in $\Pi^{(c)}_x$ are morphisms, so the product map
$(\gr^W_{-1}\Pi^{(c)}_x)^{\otimes l}\otimes\gr^W_0\Pi^{(c)}_{x,y}\to\gr^W_{-l}\Pi^{(c)}_{x,y}$ is a morphism, with
$\gr^W_{-1}\Pi^{(c)}_x=J_x/J_x^2=H_E$ and $\gr^W_0\Pi^{(c)}_{x,y}=\Q(0)$, spanned by the class of any path $\gamma_0$.  It is
surjective by Lemma~\ref{lem:50.1}(a), since $J_x^l\Q\pi(x,y)=J_x^l\gamma_0$.  Right composition with $\gamma_0$
is a linear isomorphism $\Q\pi(x,x)\to\Q\pi(x,y)$ carrying $J_x^j$ onto $J_x^j\Q\pi(x,y)$ for every $j$
(\S\ref{sec:50.1}), so $\dim\gr^W_{-l}\Pi^{(c)}_{x,y}=\dim J_x^l/J_x^{l+1}=2^l=\dim H_E^{\otimes l}$ by
Lemma~\ref{lem:50.1}(a).  So the product map $H_E^{\otimes l}\to\gr^W_{-l}\Pi^{(c)}_{x,y}$ is a bijective morphism of
mixed Hodge structures, hence an isomorphism, morphisms being strict.
For $l=0$, $\gr^W_0\Pi^{(c)}_{x,y}$ is one-dimensional, spanned by the class of $\gamma_0$, and pure of weight $0$,
hence of type $(0,0)$; so $1\mapsto[\gamma_0]$ is an isomorphism $\Q(0)\to\gr^W_0\Pi^{(c)}_{x,y}$.

\begin{lemma}\label{lem:50.2}
Let $x,y\in U(\C)$.  The extension $\Pi^{(1)}_{x,y}$ of~\ref{item:(H4)} splits if and only if $y-x$ is a
torsion point of $E(\C)$.
\end{lemma}

\begin{proof}
Write $V=\Pi^{(1)}_{x,y}$, $\mathrm F^\bullet$ for Hodge filtrations, and identify $W_{-1}V$ with $H_E$ and
$V/W_{-1}V$ with $\Q(0)$ through $\varepsilon$, by~\ref{item:(H3)}.  As usual $H_E$ is the dual of $H^1(E(\C),\Q)$, so
$\mathrm F^0H_{E,\C}$ is the annihilator of $\mathrm F^1H^1(E(\C),\C)=H^0(E,\Omega^1)=\C\omega$: it is the kernel of the
linear form $c\mapsto\int_c\omega$ on $H_{E,\C}$, which is nonzero, $\mathrm F^0H_{E,\C}$ being a line.  The
inclusion $U\subset E$ induces an isomorphism on $H_1$ (the loop around the puncture is a commutator), so
integrals of $\omega$ over cycles in $U(\C)$ are integrals over their classes in $H_E$.  Under the isomorphism
(5.38) of~\ref{item:(H4)} the class of $(g-1)\gamma$, for a loop $g$
at $x$ and a path $\gamma$ from $x$ to $y$, is the class of $g$ in $H_1(U(\C),\Q)$; so this identification of
$W_{-1}V$ with $H_E$ is the one of~\ref{item:(H3)}, and $\int_c\omega$ for $c\in W_{-1}V_\C$ is the integral over the
corresponding cycle.

\emph{Step 1: a splitting criterion.}  We claim that $V$ splits if and only if some $e_{\rm B}\in V$ (a rational
vector) with $\varepsilon(e_{\rm B})=1$ lies in $\mathrm F^0V_\C$.  If $s\colon\Q(0)\to V$ is a morphism with $\varepsilon s=\mathrm{id}$,
then $e_{\rm B}=s(1)$ is rational, and it lies in $\mathrm F^0V_\C$ because $s$ preserves Hodge filtrations and
$\mathrm F^0\Q(0)_\C=\Q(0)_\C$.  Conversely, given $e_{\rm B}$, the $\Q$-linear map $s\colon\Q(0)\to V$, $1\mapsto e_{\rm B}$, is
compatible with $W$ ($V=W_0V$) and with $\mathrm F$ ($s(\mathrm F^0\Q(0)_\C)=\C e_{\rm B}\subset\mathrm F^0V_\C$ and $\mathrm F^1\Q(0)_\C=0$),
so it is a morphism of mixed Hodge structures with $\varepsilon s=\mathrm{id}$, and $V$ splits.

\emph{Step 2: the criterion in terms of periods.}  Let $\mathrm{Per}=\{\int_c\omega:c\in H_1(E(\C),\Z)\}\subset\C$.  Fix a
path $\gamma$ from $x$ to $y$ and $e_{\rm F}$ as in~\ref{item:(H4)}, so that
$\int_{e_{\rm F}-\gamma}\omega=\pm\int_\gamma\omega$; here $e_{\rm F}-\gamma\in H_{E,\C}$, since $\varepsilon(e_{\rm F})=\varepsilon(\gamma)=1$.  The inclusion
$H_E\to V$ is a morphism, hence strict, so $\mathrm F^0V_\C\cap H_{E,\C}=\mathrm F^0H_{E,\C}$.  The rational vectors of
augmentation one are the $\gamma+c$ with $c\in H_E$, and $\gamma+c-e_{\rm F}\in H_{E,\C}$; so $\gamma+c\in\mathrm F^0V_\C$ if and only
if $\gamma+c-e_{\rm F}\in\mathrm F^0H_{E,\C}$, that is, $\int_{\gamma+c-e_{\rm F}}\omega=0$, that is,
$\int_c\omega=\int_{e_{\rm F}-\gamma}\omega=\pm\int_\gamma\omega$.  By Step~1, $V$ splits if and only if
$\pm\int_\gamma\omega\in\{\int_c\omega:c\in H_E\}=\Q\cdot\mathrm{Per}$, that is, $\int_\gamma\omega\in\Q\cdot\mathrm{Per}$; the sign plays no
role.

\emph{Step 3: $\mathrm{Per}$ is a lattice.}  The $\R$-linear map $H_1(E(\C),\R)\to\C$, $c\mapsto\int_c\omega$, is injective: its
kernel is $H_{E,\R}\cap\mathrm F^0H_{E,\C}$, which is stable under complex conjugation and so lies in
$\mathrm F^0H_{E,\C}\cap\overline{\mathrm F^0H_{E,\C}}=H^{0,-1}\cap H^{-1,0}=0$.  Both sides have real dimension two, so it is an
isomorphism, and $\mathrm{Per}$, the image of the lattice $H_1(E(\C),\Z)$, is a lattice in $\C$.

\emph{Step 4: the Abel--Jacobi homomorphism.}  The differential $\omega$ is invariant under translations: the
invariant differential $\omega'$ of $E$ with the same value as $\omega$ at $0$ is a regular differential, so
$\omega'/\omega$ is a regular function on $E$ ($\omega$ is nowhere zero), hence constant ($E$ is proper and
connected), equal to $1$ at $0$.  Integrals of the closed form $\omega$ along paths in $E(\C)$ depend only on
the homotopy class with fixed ends, and two paths with the same ends differ by a loop, whose integral lies in
$\mathrm{Per}$.  So $\mathrm{aj}(Q)=\int_0^Q\omega\bmod\mathrm{Per}$, along any path from $0$ to $Q$, is a well-defined map
$\mathrm{aj}\colon E(\C)\to\C/\mathrm{Per}$.  It is a homomorphism: if $\lambda_Q,\lambda_R$ are paths from $0$ to $Q,R$, then
$\lambda_Q$ followed by $\tau_Q\circ\lambda_R$ is a path from $0$ to $Q+R$, and
$\int_{\tau_Q\circ\lambda_R}\omega=\int_{\lambda_R}\tau_Q^*\omega=\int_{\lambda_R}\omega$.  Its kernel is finite: in a holomorphic
coordinate $t$ at $0$ with $t(0)=0$, $\omega=g(t)\,dt$ with $g(0)\neq0$, and for $Q$ near $0$,
$\mathrm{aj}(Q)\equiv\Omega(t(Q))$ with $\Omega(t)=\int_0^tg$, $\Omega'(0)\neq0$; on a small disc $\Omega$ is
injective with values in a disc
around $0$ that meets the lattice $\mathrm{Per}$ only in $0$, so $0$ is isolated in $\ker\mathrm{aj}$.  So there is an open neighbourhood $B_0$ of $0$ with $B_0\cap\ker\mathrm{aj}=\{0\}$; choose an open $B_0'\ni0$ with
$B_0'-B_0'\subset B_0$.  Finitely many translates $Q_i+B_0'$ cover the compact space $E(\C)$, and each contains at most one
point of the subgroup $\ker\mathrm{aj}$, since the difference of two such points lies in $B_0\cap\ker\mathrm{aj}$.  So
$\ker\mathrm{aj}$ is finite.

\emph{Step 5: conclusion.}  Composing a path from $0$ to $x$ with $\gamma$ gives
$\int_\gamma\omega\equiv\mathrm{aj}(y)-\mathrm{aj}(x)=\mathrm{aj}(y-x)$ modulo $\mathrm{Per}$.  An element $z+\mathrm{Per}$ of $\C/\mathrm{Per}$ is
torsion if and only if $nz\in\mathrm{Per}$ for some $n\ge1$, that is, $z\in\Q\cdot\mathrm{Per}$.  So by Step~2, $V$ splits if and
only if $\mathrm{aj}(y-x)$ is torsion.  If $n(y-x)=0$ then $n\,\mathrm{aj}(y-x)=0$; if $n\,\mathrm{aj}(y-x)=0$ then $n(y-x)$ lies
in the finite group $\ker\mathrm{aj}$, so $y-x$ is torsion.
\end{proof}

From now on $c\ge1$ is fixed, $P\in U(\C)$, and
\[
  \Pi=\Pi^{(c)}_{T,P},\qquad \Pi_T=\Pi^{(c)}_T,\qquad \Pi_P=\Pi^{(c)}_P .
\]
For an object $V$ of the category of graded-polarizable mixed Hodge structures over $\Q$ we
write $\langle V\rangle$ for the Tannakian subcategory it generates, and $\MT(V)$ for its
Tannakian group with the Betti fibre functor, the Mumford--Tate group of $V$; it acts on every
object of $\langle V\rangle$ and commutes with every morphism of $\langle V\rangle$ \cite[\S1.3, p.~6, and \S5, p.~18]{Jos14}; since
$\langle V\rangle$ is equivalent to the category of representations of $\MT(V)$, an object of $\langle V\rangle$ on which
$\MT(V)$ acts through a reductive quotient is semisimple.  We write $\MT(E)=\MT(H_E)$.

\begin{lemma}\label{lem:50.3}
Left multiplication $\Pi_T\to\End(\Pi)$, $a\mapsto(\gamma\mapsto a\gamma)$, and right
multiplication $\Pi_P\to\End(\Pi)^{\rm op}$, $m\mapsto(\gamma\mapsto\gamma m)$, are injective
morphisms of mixed Hodge structures.  In particular $\Pi_T$ and $\Pi_P$ are objects of
$\langle\Pi\rangle$, and $\langle\Pi_T\oplus\Pi\rangle=\langle\Pi\rangle$.
\end{lemma}

\begin{proof}
The maps are adjoint to the compositions $\Pi_T\otimes\Pi\to\Pi$ and $\Pi\otimes\Pi_P\to\Pi$,
which are morphisms by~\ref{item:(H2)}; so they are morphisms into $\End(\Pi)=\Pi\otimes\Pi^\vee$.
They are injective because $\Pi$ is free of rank one over $\Pi_T$ on the left and over $\Pi_P$ on
the right.  A sub-object of $\Pi\otimes\Pi^\vee$ lies in $\langle\Pi\rangle$.
\end{proof}

Put
\[
  G=\MT(\Pi),
\]
let $\mathcal U\subset G$ be the kernel of the action on $\gr^W\Pi$, let $\mathcal U_P\subset\mathcal U$
be the kernel of the action on $\Pi_T$, and let $\mathcal U_T$ be the image of $\mathcal U$ in
$\GL(\Pi_T)$.  So $\mathcal U/\mathcal U_P\cong\mathcal U_T$.  The group $\mathcal U$ is unipotent, since it acts trivially on
the graded pieces of a faithful filtered representation, and normal in $G$.

\begin{lemma}\label{lem:50.4}
Let $M$ be a graded-polarizable mixed Hodge structure over $\Q$.  Then $\Lie\MT(M)$ is a
sub-mixed Hodge structure of $\End(M)$, and for every object $V$ of $\langle M\rangle$ the action
$\Lie\MT(M)\to\End(V)$ is a morphism of mixed Hodge structures.  The kernel of
$\MT(M)\to\GL(\gr^WM)$ is the unipotent radical of $\MT(M)$, and its Lie algebra is
$\Lie\MT(M)\cap W_{-1}\End(M)$.  For $M=\Pi$: $\Lie\mathcal U=\Lie G\cap W_{-1}\End(\Pi)$, $\Lie\mathcal U_P$ and
$\Lie\mathcal U_T$ carry mixed Hodge structures for which
\[
  0\to\Lie\mathcal U_P\to\Lie\mathcal U\to\Lie\mathcal U_T\to0
\]
is an exact sequence of mixed Hodge structures, and it remains exact after applying $\gr^W$.
\end{lemma}

\begin{proof}
We write the proof for $M=\Pi$ and $G=\MT(\Pi)$; it is the same for every $M$.  The group $G$ is
the stabilizer in $\GL(\Pi)$ of the sub-mixed Hodge structures of the tensor constructions on
$\Pi$ \cite[\S1.3]{Jos14} and Chevalley's theorem \cite[Theorem~4.19]{Mil15}, and in characteristic $0$ its Lie algebra is the subspace of
$\End(\Pi)$ of endomorphisms whose derived action preserves these subspaces \cite[Proposition~12.25 and Remark~12.26, p.~191]{Mil15}.
For a tensor construction $T(\Pi)$ the derived action $\End(\Pi)\otimes T(\Pi)\to T(\Pi)$ is a
morphism of mixed Hodge structures, being built from the evaluation $\End(\Pi)\otimes\Pi\to\Pi$, its
dual and tensor products of identities.  So for a sub-object $B\subset T(\Pi)$ the map
$\End(\Pi)\to\Hom(B,T(\Pi)/B)$ induced by the derived action is a morphism, and $\Lie G$, the
intersection of the kernels of these maps, is a sub-mixed Hodge structure.  An object $V$ of
$\langle\Pi\rangle$ is a quotient $B/B'$ of sub-objects $B'\subset B$ of a tensor construction
$T(\Pi)$; $\Lie G$ preserves $B$ and $B'$, and its action on $V$ is the restriction to $\Lie G$ of
the morphism $\End(\Pi)\to\End(T(\Pi))$, so it is a morphism.  The kernel of $G\to\GL(\gr^W\Pi)$
acts trivially on the graded pieces of the filtered faithful representation $\Pi$, so it is
unipotent; it is normal, and the quotient, the image of $G$ in $\GL(\gr^W\Pi)$, is the Tannakian
group of the semisimple category $\langle\gr^W\Pi\rangle$ (its objects are polarizable), hence
reductive; so the kernel is the unipotent radical.  Its Lie algebra is the set of elements of
$\Lie G$ acting by zero on $\gr^W\Pi$ (elements of $\Lie G$ preserve each $W_k\Pi$, a sub-object), that is, $\Lie G\cap W_{-1}\End(\Pi)$, an intersection of
sub-objects.  By Lemma~\ref{lem:50.3} the action $\Lie\mathcal U\to\End(\Pi_T)$ is a morphism; $\Lie\mathcal U_P$
is its kernel and $\Lie\mathcal U_T$ its image, since $\mathcal U\to\mathcal U_T$ is a surjection of unipotent groups in
characteristic $0$.  The functor $\gr^W$ is exact on mixed Hodge structures, because morphisms are
strict for $W$.
\end{proof}

\subsection{The free nilpotent group of a point of infinite order}
\label{sec:50.2}

Let $\mathrm L(H_E)$ be the free Lie algebra on $H_E$, graded by degree, $\mathrm L_j(H_E)$ its
part of degree $j$, and $\mathrm L_{\le c}(H_E)=\mathrm L(H_E)/\bigoplus_{j>c}\mathrm L_j(H_E)$ the free
nilpotent Lie algebra of class $c$ on $H_E$.
\begin{lemma}\label{lem:50.5}
Let $A$ be a field of characteristic $0$, $V$ an $A$-vector space, $\mathrm L(V)=\bigoplus_{n\ge1}\mathrm L_n(V)$ the free Lie
algebra on $V$, graded by degree (so $\mathrm L_1(V)=V$ and $\mathrm L_n(V)=\sum_{p+q=n}[\mathrm L_p(V),\mathrm L_q(V)]$ for
$n\ge2$), and $T(V)$ the tensor algebra with the coproduct $\Delta$ and augmentation $\varepsilon$ of
Lemma~\textup{\ref{lem:50.1}}.  Let $\varrho\colon\mathrm L(V)\to T(V)$ be the homomorphism of Lie algebras, for the
commutator on $T(V)$, that is the identity on $V$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\varrho$ is injective, $\varrho(\mathrm L_n(V))\subset T^n$, and its image is the Lie subalgebra of $T(V)$ generated by
  $V$ (the Lie polynomials).
\item An element $y$ of $T(V)$ satisfies $\Delta y=y\otimes1+1\otimes y$ if and only if $y\in\varrho(\mathrm L(V))$.  For
  $c\ge1$, the elements of $T^{\ge1}/T^{>c}$ that are primitive for the truncated coproduct of
  Lemma~\textup{\ref{lem:50.1}(c)} are the images of $\varrho\bigl(\bigoplus_{1\le n\le c}\mathrm L_n(V)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The image of $\mathrm L_n(V)$ lies in $T^n$, by induction on $n$, as the commutator of elements of $T^p$ and
$T^q$ lies in $T^{p+q}$; and the image of a Lie algebra generated by $V$ is the Lie algebra generated by $V$.  Let
$\widetilde{\operatorname{ad}}\colon T(V)\to\End_A(\mathrm L(V))$ be the algebra homomorphism with
$\widetilde{\operatorname{ad}}(v)=\operatorname{ad}v$ for $v\in V$; then $\widetilde{\operatorname{ad}}\circ\varrho$ and $\operatorname{ad}$ are
homomorphisms of Lie algebras $\mathrm L(V)\to\End_A(\mathrm L(V))$ (the second by the Jacobi identity) that agree on
$V$, so they are equal.  Let $\operatorname{dyn}\colon T(V)\to\mathrm L(V)$ be the linear map with $\operatorname{dyn}(1)=0$ and
$\operatorname{dyn}(v_1\otimes\cdots\otimes v_n)=[v_1,[v_2,\dots,[v_{n-1},v_n]\dots]]$ ($\operatorname{dyn}(v)=v$), well defined because
the right side is multilinear.  On words one checks $\operatorname{dyn}(uw)=\widetilde{\operatorname{ad}}(u)\operatorname{dyn}(w)$ for
$u\in T(V)$ and $w\in T^{\ge1}$.  We show $\operatorname{dyn}(\varrho(y))=ny$ for $y\in\mathrm L_n(V)$.  For $n=1$ this is
$\operatorname{dyn}(v)=v$.  For $n\ge2$ it suffices to take $y=[y_1,y_2]$ with $y_i\in\mathrm L_{p_i}(V)$, $p_1+p_2=n$,
$p_i\ge1$; then $\varrho(y)=\varrho(y_1)\varrho(y_2)-\varrho(y_2)\varrho(y_1)$ with $\varrho(y_i)\in T^{p_i}\subset T^{\ge1}$, and by
induction
\[
  \operatorname{dyn}(\varrho(y))=\operatorname{ad}(y_1)(p_2y_2)-\operatorname{ad}(y_2)(p_1y_1)=(p_1+p_2)[y_1,y_2]=ny.
\]
Since $A$ has characteristic $0$, $\varrho$ is injective on each $\mathrm L_n(V)$, and so on $\mathrm L(V)$, the images of the
$\mathrm L_n(V)$ lying in the independent subspaces $T^n$.

(b) The primitive elements of $T(V)$ form a Lie subalgebra containing $V$: if $y,z$ are primitive, then
$\Delta[y,z]=[y\otimes1+1\otimes y,z\otimes1+1\otimes z]=[y,z]\otimes1+1\otimes[y,z]$, as $y\otimes1$ commutes with $1\otimes z$.  So
$\varrho(\mathrm L(V))$ consists of primitive elements.  Conversely, $\Delta$ maps $T^n$ into
$\bigoplus_{i+j=n}T^i\otimes T^j$, so the homogeneous components of a primitive element are primitive, and a primitive
scalar $y_0$ is $0$ ($y_0\,1\otimes1=2y_0\,1\otimes1$).  Write $\Delta w=\sum w'\otimes w''$.  Let $\chi$ be the algebra
anti-endomorphism of $T(V)$ with $\chi(v)=-v$ (it exists because $v\mapsto-v$ extends to a homomorphism
$T(V)\to T(V)^{\rm op}$), and $\vartheta$ the derivation with $\vartheta(w)=nw$ for $w\in T^n$.  The set of $w$ with
$\sum w'\chi(w'')=\varepsilon(w)$ contains $1$ and $V$ and is closed under products, as
$\sum a'b'\chi(b'')\chi(a'')=\varepsilon(b)\sum a'\chi(a'')$; so it is $T(V)$.  Put $\Phi(w)=\sum\vartheta(w')\chi(w'')$.  For
$v\in V$, $\Delta(vw)=\sum vw'\otimes w''+\sum w'\otimes vw''$, and $\vartheta(vw')=vw'+v\vartheta(w')$, $\chi(vw'')=-\chi(w'')v$, so
\[
  \Phi(vw)=v\,\varepsilon(w)+v\,\Phi(w)-\Phi(w)\,v .
\]
As $\Phi(1)=0$, induction on the length gives $\Phi(v_1\cdots v_n)=[v_1,[v_2,\dots,[v_{n-1},v_n]\dots]]$ in $T(V)$, an element
of $\varrho(\mathrm L(V))$.  If $y\in T^n$, $n\ge1$, is primitive, then $\Phi(y)=\vartheta(y)\chi(1)+\vartheta(1)\chi(y)=ny$, so
$y=\Phi(y)/n\in\varrho(\mathrm L(V))$.  For the truncated statement: $\Delta$ is graded and the ideal
$\bigoplus_{i+j>c}T^i\otimes T^j$ contains no component of total degree at most $c$, so $y=\sum_{1\le n\le c}y_n$ is
primitive for the truncated coproduct if and only if each $y_n$ is primitive in $T(V)$.
\end{proof}

Since $\dim H_E=2$, $\dim\mathrm L_1=2$,
$\dim\mathrm L_2=1$ and $\dim\mathrm L_3=2$: a basis $a,b$ of $H_E$ gives the bases $[a,b]$ of
$\mathrm L_2$ and $[a,[a,b]],[b,[a,b]]$ of $\mathrm L_3$ (by antisymmetry and the Jacobi identity
$\mathrm L_3$ is spanned by these two, and they are linearly independent in the tensor algebra, which contains $\mathrm L(H_E)$ by
Lemma~\ref{lem:50.5}(a), where $[a,[a,b]]=aab-2aba+baa$ and $[b,[a,b]]=2bab-bba-abb$).  So $\dim\mathrm L_{\le3}(H_E)=5$.
The maps $\Lambda^2H_E\to\mathrm L_2(H_E)$, $x\wedge y\mapsto[x,y]$, and
$H_E\otimes\Lambda^2H_E\to\mathrm L_3(H_E)$, $x\otimes(y\wedge z)\mapsto[x,[y,z]]$, are surjective,
equivariant for $\GL(H_E)$, and between spaces of the same dimension, so they are isomorphisms;
as Hodge structures (inside $H_E^{\otimes2}$ and $H_E^{\otimes3}$)
\[
  \mathrm L_2(H_E)\cong\Lambda^2H_E=\Q(1),\qquad \mathrm L_3(H_E)\cong H_E\otimes\Q(1)=H_E(1).
\]

\begin{lemma}\label{lem:50.6}
The image of $G$ in $\GL(\gr^W\Pi)$ is $G/\mathcal U\cong\MT(E)$, and $\mathcal U$ is the unipotent radical of
$G$.  If $E$ has no complex multiplication, $\MT(E)=\GL(H_E)\cong\GL_2$; if $E$ has complex
multiplication by an imaginary quadratic field $K$, $\MT(E)$ is the torus $\Res_{K/\Q}\Gm$
acting on $H_E$ through the action of $K$.  In both cases $H_E$ is an irreducible
representation of $\MT(E)$.
\end{lemma}

\begin{proof}
By~\ref{item:(H3)}, $\gr^W\Pi=\bigoplus_{j\le c}H_E^{\otimes j}$ is an object of $\langle H_E\rangle$
that contains $H_E$, so $\langle\gr^W\Pi\rangle=\langle H_E\rangle$ and the image of $G$ in
$\GL(\gr^W\Pi)$, which is the Tannakian group of $\langle\gr^W\Pi\rangle$, is $\MT(E)$.  The
category $\langle H_E\rangle$ is semisimple, $H_E$ being polarizable, so $\MT(E)$ is reductive;
being the kernel of $G\to\MT(E)$, the unipotent normal subgroup $\mathcal U$ is the unipotent radical.
The group $\MT(E)$ is connected, contains the homotheties (it contains the weight
cocharacter, $H_E$ being of weight $-1\neq0$), and its commutant in $\End(H_E)$ is
$\End_{\rm MHS}(H_E)=\End^0(E)$ \cite[10.1.3]{Del74}, \cite[\S1.2, pp.~5--6]{Jos14}.
If $E$ has no complex multiplication the commutant is $\Q$.  A torus containing the scalars has
commutant of dimension at least two after extension of scalars, hence over $\Q$; so $\MT(E)$ is
not a torus.  A connected reductive subgroup of $\GL_2$ that is not a torus contains $\SL_2$, and
with the homotheties it is $\GL_2$.  If $E$ has complex multiplication by $K$, $\MT(E)$ commutes
with $K$, so it lies in the centralizer $\Res_{K/\Q}\Gm$ of $K$, a torus of dimension two; it is
connected, and it is not $\Gm$: it contains the image of the Hodge cocharacter, which acts on
$H^{-1,0}$ and on $H^{0,-1}$ with two different weights and so is not scalar.  So $\MT(E)=\Res_{K/\Q}\Gm$.  Finally, a nonzero proper
$\MT(E)$-stable subspace of $H_E$ would be a sub-Hodge structure of dimension one and odd weight,
which does not exist, since $h^{p,q}=h^{q,p}$ and $p\neq q$ when $p+q$ is odd.
\end{proof}

Let $\mathfrak n_P$ be the space of primitive elements of $\Pi_P$ lying in $W_{-1}\Pi_P$.  Since
$\Delta$ and the unit are morphisms~\ref{item:(H2)}, $\mathfrak n_P$ is the kernel of a morphism, hence a
sub-mixed Hodge structure of $\Pi_P$, and it is a Lie subalgebra for the commutator.

\begin{lemma}\label{lem:50.7}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The exponential and the logarithm are inverse bijections between $\mathfrak n_P$ and the group
  of group-like elements $n\in\Pi_P$ with $n\equiv1\bmod W_{-1}\Pi_P$; this group is
  $\exp\mathfrak n_P$.  The filtration $W$ induces on $\mathfrak n_P$ the grading by degree:
  $\gr^W\mathfrak n_P\cong\mathrm L_{\le c}(H_E)$ as graded Lie algebras and as mixed Hodge structures,
  with $\mathrm L_j(H_E)$ in weight $-j$.
\item For $\kappa\in\mathcal U_P$ there is a unique $n_\kappa\in\Pi_P$ with $\kappa(\gamma)=\gamma n_\kappa$ for all
  $\gamma\in\Pi$; it lies in $\exp\mathfrak n_P$, and $\kappa\mapsto n_\kappa$ is an injective
  anti-homomorphism $\mathcal U_P\to\exp\mathfrak n_P$.
\item For every $g\in G$ and every group-like $e\in\Pi$ with $\varepsilon(e)=1$ one has
  $g(e)\in e\exp\mathfrak n_P$.  This applies to every path $\gamma_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:50.1}(b), (c) at the base point $P$, the map $\mu$ is an isomorphism of algebras
$\Pi_P\to T(V)/T^{>c}(V)$, with $V=J_P/J_P^2=H_E$ by~\ref{item:(H3)}, compatible with the augmentations and the
truncated coproducts and carrying $J_P^j/J_P^{c+1}$ onto $T^{\ge j}/T^{>c}$; it sends two free generators of
$\pi_1(U(\C),P)$ to $\exp$ of a basis of $H_E$.  So $\Pi_P\cong T(H_E)/T^{>c}(H_E)$ as filtered algebras with
coproducts, and the filtration by degree induces $W$ by~\ref{item:(H3)}.  By Lemma~\ref{lem:50.1}(c), (d),
$\exp$ and $\log$ are inverse bijections between the primitive elements of $\Pi_P$ lying in $W_{-1}\Pi_P$ and the
group-like elements $n$ with $n\equiv1\bmod W_{-1}\Pi_P$ (compare \cite[(2.11), p.~89]{HZ87}).  By
Lemma~\ref{lem:50.5}(b), the primitive elements of $T(H_E)/T^{>c}(H_E)$ of positive degree are the Lie
polynomials of degree at most $c$, the image of $\bigoplus_{j\le c}\mathrm L_j(H_E)$, embedded by
Lemma~\ref{lem:50.5}(a) (Friedrichs' criterion; compare \cite[Appendix~A]{Qui69}).  So $\mathfrak n_P$ is a filtered Lie algebra whose associated
graded is $\mathrm L_{\le c}(H_E)$, with $\mathrm L_j(H_E)$ inside $\gr^W_{-j}\Pi_P=H_E^{\otimes j}$, and~\ref{item:(H3)} identifies
these as mixed Hodge structures.

(ii) Let $\kappa\in\mathcal U_P$.  By~\ref{item:(H2)} composition $\Pi_T\otimes\Pi\to\Pi$ is a morphism, so
$\kappa(a\gamma)=\kappa(a)\kappa(\gamma)=a\kappa(\gamma)$ for $a\in\Pi_T$, $\gamma\in\Pi$: $\kappa$ is
left $\Pi_T$-linear.  Fix a path $\gamma_0$.  Since $\Pi=\Pi_T\gamma_0=\gamma_0\Pi_P$ freely on both
sides, the map $m\mapsto(\gamma\mapsto\gamma m)$ from $\Pi_P$ to the left $\Pi_T$-linear endomorphisms
of $\Pi$ is injective, and both spaces have dimension $\dim\Pi_P=\dim\Pi_T$; so it is bijective, and
$\kappa$ is right multiplication by a unique $n_\kappa$.  For $\kappa_1,\kappa_2\in\mathcal U_P$,
$\kappa_1\kappa_2(\gamma)=\kappa_1(\gamma n_{\kappa_2})$; since $\gamma n_{\kappa_2}\in\Pi$, this is
$\gamma n_{\kappa_2}n_{\kappa_1}$.  So $\kappa\mapsto n_\kappa$ is an anti-homomorphism, injective because
$\kappa$ is determined by its action on $\Pi$, on which it is right multiplication by $n_\kappa$.  That
$n_\kappa\in\exp\mathfrak n_P$ follows from (iii) with $e=\gamma_0$ and from (i).

(iii) Write $e=\gamma_0m_0$ with $m_0\in\Pi_P$; then $\Delta e=e\otimes e$ and $\Delta\gamma_0=\gamma_0\otimes\gamma_0$
give $(\gamma_0\otimes\gamma_0)\Delta(m_0)=(\gamma_0\otimes\gamma_0)(m_0\otimes m_0)$, and by the freeness of
$\Pi\otimes\Pi$ over $\Pi_P\otimes\Pi_P$ on $\gamma_0\otimes\gamma_0$ (compatibly with $F^{c+1}$),
$m_0$ is group-like; $\varepsilon(m_0)=\varepsilon(e)=1$, so $m_0$ is invertible and $\Pi=e\Pi_P$
freely.  Let $g\in G$.  Since $\Delta$ is a morphism~\ref{item:(H2)}, $\Delta(ge)=(g\otimes g)\Delta e=ge\otimes ge$.
Write $ge=em$ with $m\in\Pi_P$.  Then $(e\otimes e)\Delta(m)=\Delta(em)=(e\otimes e)(m\otimes m)$, so
$\Delta m=m\otimes m$.  The augmentation is a morphism to $\Q(0)$~\ref{item:(H3)}, on which $G$ acts
trivially, so $\varepsilon(m)=\varepsilon(ge)=\varepsilon(e)=1$, that is, $m\equiv1\bmod W_{-1}\Pi_P$.
By (i), $m\in\exp\mathfrak n_P$.
\end{proof}

\begin{lemma}\label{lem:50.8}
The mixed Hodge structure $\Lie\mathcal U_T$ has only even weights, all at most $-2$; in particular
$\gr^W_{-1}\Lie\mathcal U_T=0$ and $\gr^W_{-3}\Lie\mathcal U_T=0$.  For $c=3$ the group $\mathcal U_T$ is a vector
group, and $\xi\mapsto\xi|_{W_{-1}\Pi_T}$ embeds $\Lie\mathcal U_T$, equivariantly for the action of $G$
by conjugation (which factors through $\MT(E)$), into
$\Hom(H_E,\mathrm L_3(H_E))\cong\Hom(H_E,H_E\otimes\Lambda^2H_E)$; so $\dim\mathcal U_T\le4$.
\end{lemma}

\begin{proof}
The automorphism $[-1]$ of $E$ preserves $U$ and fixes $T$, since $T=-T$.  By~\ref{item:(H1)} it acts
on $\Pi_T$ by an automorphism $\iota$ of mixed Hodge structures, of order two, which acts on
$\gr^W_{-j}\Pi_T=H_E^{\otimes j}$ by $(-1)^j$, as $[-1]_*=-1$ on $H_E$.  The eigenspaces
$\Pi_T^\pm$ of $\iota$ are the images of the idempotent endomorphisms $(1\pm\iota)/2$, so
$\Pi_T=\Pi_T^+\oplus\Pi_T^-$ as mixed Hodge structures; $\gr^W\Pi_T^+$ is the $+1$-eigenspace of
$\iota$ on $\gr^W\Pi_T$, which is concentrated in even weights, and $\Pi_T^-$ has only odd
weights.  The group $G$ commutes with the morphism $\iota$ of $\langle\Pi\rangle$
(Lemma~\ref{lem:50.3}), so $\Lie\mathcal U_T\subset\End(\Pi_T^+)\oplus\End(\Pi_T^-)$, a sub-mixed Hodge
structure of $\End(\Pi_T)$ with only even weights.  Hence $\Lie\mathcal U_T$, a sub-object
(Lemma~\ref{lem:50.4}), has only even weights; it lies in $W_{-1}\End(\Pi_T)$, since $\mathcal U$
acts trivially on $\gr^W$, so its weights are at most $-2$, and by strictness
$\Lie\mathcal U_T\subset W_{-2}\End(\Pi_T)$.

Let $c=3$, so that $W_{-4}\Pi_T=0$, and let $\xi\in\Lie\mathcal U_T$.  The group $G$ acts on $\Pi_T$ by
automorphisms of algebras and of coalgebras (by~\ref{item:(H2)}), fixing the unit, so $\xi$ is a
derivation with $\xi(1)=0$ and a coderivation.  As $\xi\in W_{-2}\End(\Pi_T)$ it kills
$W_{-2}\Pi_T$ and maps $W_{-1}\Pi_T$ into $W_{-3}\Pi_T=H_E^{\otimes3}$; since
$\Pi_T=\Q1\oplus W_{-1}\Pi_T$, $\xi$ is determined by the induced map
$H_E=W_{-1}\Pi_T/W_{-2}\Pi_T\to H_E^{\otimes3}$.  For $x\in W_{-1}\Pi_T$,
$\Delta x-x\otimes1-1\otimes x$ lies in the image of $W_{-1}\otimes W_{-1}$, which
$\xi\otimes1+1\otimes\xi$ maps into weights at most $-4$, which vanish in
$(\Pi_T\otimes\Pi_T)/F^4$; so $\Delta(\xi x)=\xi x\otimes1+1\otimes\xi x$, and $\xi x$ is a primitive
element of degree three, an element of $\mathrm L_3(H_E)$ by Lemma~\ref{lem:50.7}(i)
(applied at the base point $T$).  This gives the embedding; it is equivariant because $\iota$,
the weight filtration and the identification of~\ref{item:(H3)} are preserved by $G$, and the action
of $G$ on $\Lie\mathcal U_T$ by conjugation factors through $G/\mathcal U=\MT(E)$, as $\mathcal U_T$ is commutative
by the next sentence.  For $\xi,\xi'\in\Lie\mathcal U_T$, $\xi\xi'$ kills $1$ and maps $W_{-1}\Pi_T$ into
$\xi(W_{-3}\Pi_T)=0$; so $\Lie\mathcal U_T$ is a commutative Lie algebra of operators with all products
zero, and $\mathcal U_T=1+\Lie\mathcal U_T$ is a vector group.  Finally $\dim\Hom(H_E,\mathrm L_3(H_E))=4$.
\end{proof}

\begin{remark}\label{rem:50.9}
If $E$ has no complex multiplication, then $\dim\mathcal U_T\in\{0,1,3,4\}$.  Indeed, as
representations of $\MT(E)=\GL(H_E)$,
$\Hom(H_E,H_E\otimes\Lambda^2H_E)=\End(H_E)\otimes\Lambda^2H_E\cong\Lambda^2H_E\oplus\Sym^2H_E$,
using $\End(H_E)=\Q\oplus\Sym^2H_E\otimes(\Lambda^2H_E)^{-1}$; the two summands are irreducible of
dimensions $1$ and $3$, and $\Lie\mathcal U_T$ is a subrepresentation by Lemma~\ref{lem:50.8}.
\end{remark}

\begin{theorem}\label{thm:50.10}
Let $E$ be an elliptic curve over $\C$, $T\in E[2]\smallsetminus\{0\}$, $c\ge1$, and let
$P\in U(\C)$ be a point of infinite order in $E(\C)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $\kappa\mapsto n_\kappa$ of Lemma~\textup{\ref{lem:50.7}} is bijective:
  $\mathcal U_P\cong\exp\mathfrak n_P$, the free nilpotent unipotent group of class $c$ on $H_E$, of dimension
  $\sum_{j\le c}\dim\mathrm L_j(H_E)$.  For $c=3$, $\dim\mathcal U_P=5$; the weights of $\mathfrak n_P$ are
  $-1,-2,-3$, with graded pieces $H_E$, $\Q(1)$ and $H_E(1)$ of dimensions $2,1,2$; $\mathcal U_P$ is
  nilpotent of class exactly $3$, and its centre is $\exp W_{-3}\mathfrak n_P$, with
  $W_{-3}\mathfrak n_P\cong H_E(1)$.
\item $\mathcal U/\mathcal U_P\cong\mathcal U_T$.  For $c=3$, $\dim\mathcal U=5+\dim\mathcal U_T$ with $0\le\dim\mathcal U_T\le4$, and
  $\dim G=\dim\MT(E)+5+\dim\mathcal U_T$.
\item For every path $\gamma_0$, $G\cdot\gamma_0=\gamma_0\exp\mathfrak n_P$, and $\mathcal U_P$ acts simply
  transitively on it.
\item If instead $P$ is a torsion point of $E(\C)$ with $P\notin\{0,T\}$, then
  $\mathcal U\cdot\gamma_0\subset\gamma_0\exp W_{-2}\mathfrak n_P$, which has dimension $3$ for $c=3$.
\end{enumerate}
\end{theorem}

The hypotheses that $E$ has no complex multiplication, or that $P$ is algebraic, are not used.

\begin{proof}
\emph{Step 1: the Kummer quotient.}  By~\ref{item:(H3)}, $\Pi^{(1)}_{T,P}=\Pi/W_{-2}\Pi$ is a quotient of $\Pi$
in $\langle\Pi\rangle$, and by~\ref{item:(H4)} it is the extension of $\Q(0)$ by $H_E$ with class
$(P)-(T)$, which is not torsion because $P$ has infinite order and $T$ has order two; so it does not split
(Lemma~\ref{lem:50.2}).  The
group $\mathcal U$ acts on $\Pi^{(1)}_{T,P}$ trivially on the graded pieces, so through
$\Hom(\Q(0),H_E)=H_E$; let $\mathfrak u_1\subset H_E$ be the image of $\Lie\mathcal U$.  It is stable under
$G$, which acts on it through $\MT(E)$.  If $\mathfrak u_1=0$, then $G$ acts on $\Pi^{(1)}_{T,P}$
through the reductive group $\MT(E)$, so $\Pi^{(1)}_{T,P}$ is semisimple and the extension splits, a
contradiction.  By the irreducibility in Lemma~\ref{lem:50.6}, $\mathfrak u_1=H_E$.

\emph{Step 2: the kernel sees the whole Kummer quotient.}  By Lemma~\ref{lem:50.4} the sequence
$0\to\Lie\mathcal U_P\to\Lie\mathcal U\to\Lie\mathcal U_T\to0$ stays exact on $\gr^W_{-1}$, and
$\gr^W_{-1}\Lie\mathcal U_T=0$ by Lemma~\ref{lem:50.8}, so $\gr^W_{-1}\Lie\mathcal U_P=\gr^W_{-1}\Lie\mathcal U$.
The surjection $\Lie\mathcal U\to\mathfrak u_1=H_E$ of Step~1 is a morphism of mixed Hodge structures
(Lemma~\ref{lem:50.4}, applied to $V=\Pi^{(1)}_{T,P}$) onto an object pure of weight $-1$.
Since $\Lie\mathcal U=W_{-1}\Lie\mathcal U$ and $W_{-2}\Lie\mathcal U$ maps to $W_{-2}H_E=0$, it factors through
$\gr^W_{-1}\Lie\mathcal U=\gr^W_{-1}\Lie\mathcal U_P$; so its restriction to $\Lie\mathcal U_P$ is surjective.

\emph{Step 3: the image is everything.}  The derivative of $\kappa\mapsto n_\kappa$ is the composite of
the inclusion $\Lie\mathcal U_P\subset\End(\Pi)$ with the inverse of the injective morphism
$\Pi_P\to\End(\Pi)^{\rm op}$ of Lemma~\ref{lem:50.3} (whose image contains the action of
$\mathcal U_P$, by Lemma~\ref{lem:50.7}(ii)); so it is an injective morphism of mixed Hodge structures
$\nu\colon\Lie\mathcal U_P\to\mathfrak n_P$, an anti-homomorphism of Lie algebras, and it is strict for $W$.  Let
$\mathfrak k=\nu(\Lie\mathcal U_P)$, a Lie subalgebra of $\mathfrak n_P$.  For $\xi\in\Lie\mathcal U_P$ and a path $\gamma_0$,
$\xi(\gamma_0)=\gamma_0\,\nu(\xi)$, and the class of $\gamma_0\,\nu(\xi)$ in
$W_{-1}\Pi^{(1)}_{T,P}=\gr^W_{-1}\Pi=H_E$ is the class of $\nu(\xi)$ in $\mathfrak n_P/W_{-2}\mathfrak n_P=H_E$
(by~\ref{item:(H3)}, $\gr^W_{-1}$ does not depend on the end points).  So the map of Step~2 is
$\xi\mapsto\nu(\xi)\bmod W_{-2}\mathfrak n_P$, and by Step~2, $\mathfrak k+W_{-2}\mathfrak n_P=\mathfrak n_P$.  By
Lemma~\ref{lem:50.7}(i), $\mathfrak n_P$ is nilpotent with $[\mathfrak n_P,\mathfrak n_P]=W_{-2}\mathfrak n_P$, the
free nilpotent algebra being generated by its degree-one part.  Let $\mathfrak n^{(j)}$ be the lower
central series, $\mathfrak n^{(1)}=\mathfrak n_P$, $\mathfrak n^{(j+1)}=[\mathfrak n_P,\mathfrak n^{(j)}]$, so that
$\mathfrak n^{(j)}=W_{-j}\mathfrak n_P$ and $\mathfrak n^{(c+1)}=0$.  Since $\mathfrak n_P=\mathfrak k+\mathfrak n^{(2)}$, the space
$\mathfrak n^{(j)}$ is spanned by $j$-fold brackets of elements of $\mathfrak k+\mathfrak n^{(2)}$, so
$\mathfrak n^{(j)}\subset\mathfrak k+\mathfrak n^{(j+1)}$.  Descending induction from $\mathfrak n^{(c+1)}=0$ gives
$\mathfrak n_P\subset\mathfrak k$.  So $\kappa\mapsto n_\kappa$ is an injective homomorphism (for the opposite
structure) of unipotent groups in characteristic $0$ that is surjective on Lie algebras; such a map
is an isomorphism.  The dimensions, weights and graded pieces are those of
$\mathrm L_{\le3}(H_E)$ (Lemma~\ref{lem:50.7}(i) and the isomorphisms before
Lemma~\ref{lem:50.6}).  The class is exactly $3$ because $[a,[a,b]]\neq0$ in $\mathrm L_3(H_E)$, and
the centre of $\mathrm L_{\le3}(H_E)$ is $\mathrm L_3(H_E)$: an element with nonzero component in degree
one or two has a nonzero bracket with a suitable element of degree one, since
$[\mathrm L_1,\mathrm L_1]=\mathrm L_2\neq0$ and $\mathrm L_2\otimes\mathrm L_1\to\mathrm L_3$ is
surjective with $\dim\mathrm L_2=1$.
The same holds for $\mathfrak n_P$: if $x\in\mathfrak n_P$ is central and $x\in W_{-j}\mathfrak n_P\smallsetminus W_{-j-1}\mathfrak n_P$
with $j\le2$, its image in $\gr^W_{-j}\mathfrak n_P$ is central in $\gr^W\mathfrak n_P\cong\mathrm L_{\le3}(H_E)$, which is
impossible; and $W_{-3}\mathfrak n_P$ is central because brackets add weights.  This proves~(a).

(b) The first assertion is the definition of $\mathcal U_P$ and $\mathcal U_T$; the dimensions follow from~(a),
Lemma~\ref{lem:50.8} and Lemma~\ref{lem:50.6}.

(c) By Lemma~\ref{lem:50.7}(iii), $G\cdot\gamma_0\subset\gamma_0\exp\mathfrak n_P$, and by~(a),
$\mathcal U_P\cdot\gamma_0=\{\gamma_0n_\kappa\}=\gamma_0\exp\mathfrak n_P$.  The action of $\mathcal U_P$ is simply transitive because
$\kappa\mapsto n_\kappa$ is injective and $\Pi$ is free over $\Pi_P$ on $\gamma_0$.

(d) If $P$ is torsion, $P\notin\{0,T\}$, the class $(P)-(T)$ is torsion, so
$\Pi^{(1)}_{T,P}\cong\Q(0)\oplus H_E$ splits by Lemma~\ref{lem:50.2}.  The image of $G$ in
$\GL(\Pi^{(1)}_{T,P})$ is $\MT(\Q(0)\oplus H_E)$, which is reductive, $\Q(0)\oplus H_E$ being
polarizable; the image of $\mathcal U$ is a normal unipotent subgroup of it, hence trivial, and $\mathcal U$ acts
trivially on $\Pi^{(1)}_{T,P}$.  For $u\in\mathcal U$, $u\gamma_0=\gamma_0m_u$ with
$m_u\in\exp\mathfrak n_P$ (Lemma~\ref{lem:50.7}(iii)), and $\gamma_0m_u\equiv\gamma_0$ in
$\Pi^{(1)}_{T,P}$ gives $\log m_u\in W_{-2}\mathfrak n_P$, which has dimension $\dim\mathrm L_2+\dim\mathrm L_3=3$
for $c=3$.
\end{proof}

\begin{proposition}\label{prop:50.11}
Let $E$, $T$ be as in Theorem~\textup{\ref{thm:50.10}}, let $c=3$, and let $P\in U(\C)$ have infinite
order.  Every extension $0\to H_E(1)\to V\to\Q(0)\to0$ of mixed Hodge structures that lies in
$\langle\Pi^{(3)}_{T,P}\rangle$ splits.
\end{proposition}

\begin{proof}
Write $\mathfrak u=\Lie\mathcal U$ and $\mathfrak u_P=\Lie\mathcal U_P$; by Lemma~\ref{lem:50.4},
$\mathfrak u=W_{-1}\mathfrak u$, and $\mathfrak u_P\subset\mathfrak u$ is a sub-mixed Hodge structure.

\emph{Step 1: $\mathfrak u$ acts on $V$ through $\Hom(\Q(0),H_E(1))$.}  The object $V$ is a quotient
$B/B'$ of sub-objects $B'\subset B$ of a tensor construction $T(\Pi)$ on $\Pi$.  The functor $\gr^W$
is exact and compatible with tensor products and duals, because morphisms of mixed Hodge structures
are strict for $W$; so $\gr^WT(\Pi)$ is the same tensor construction on $\gr^W\Pi$, and
$\gr^WV=\gr^WB/\gr^WB'$ is a subquotient of it.  The group $\mathcal U$ acts trivially on $\gr^W\Pi$, hence on
$\gr^WT(\Pi)$ and on $\gr^WV$.  The weights of $V$ are $0$ and $-3$, with $W_{-3}V=H_E(1)$ and
$V/W_{-3}V=\Q(0)$.  So every $\xi\in\mathfrak u$ acts on $V$ by an endomorphism that maps $V$ into
$W_{-3}V$ and kills $W_{-3}V$, that is, by an element of the subspace
$\Hom(V/W_{-3}V,W_{-3}V)=\Hom(\Q(0),H_E(1))$ of $\End(V)$, embedded by
$V\to\Q(0)\to H_E(1)\to V$.  Let $\phi\colon\mathfrak u\to\Hom(\Q(0),H_E(1))$ be the resulting map.

\emph{Step 2: properties of $\phi$.}  By Lemma~\ref{lem:50.4} the action
$\Lie G\to\End(V)$ is a morphism of mixed Hodge structures, so its restriction $\phi$ to the
sub-object $\mathfrak u$ is a morphism into $\Hom(\Q(0),H_E(1))$, a sub-object of $\End(V)$ pure of
weight $-3$.  Hence $\phi(W_{-4}\mathfrak u)=0$, and, since $\phi$ is strict for $W$ and its target
equals $W_{-3}$ of itself, $\phi(\mathfrak u)=\phi(W_{-3}\mathfrak u)$.  The action is the derivative of a
representation, so $\phi$ is a homomorphism of Lie algebras.  The product of two elements of
$\Hom(\Q(0),H_E(1))\subset\End(V)$ is zero, the second one killing $W_{-3}V$, which contains the
image of the first; so the commutator of two such elements is zero, and $\phi$ kills
$[\mathfrak u,\mathfrak u]$.

\emph{Step 3: $W_{-3}\mathfrak u\subset[\mathfrak u,\mathfrak u]+W_{-4}\mathfrak u$.}  The inclusion
$\mathfrak u_P\to\mathfrak u$ is a morphism, hence strict, so $\gr^W_{-3}\mathfrak u_P\to\gr^W_{-3}\mathfrak u$ is
injective; its cokernel is $\gr^W_{-3}\Lie\mathcal U_T$ (Lemma~\ref{lem:50.4}), which is zero by
Lemma~\ref{lem:50.8}.  So it is an isomorphism.  The bracket of $\mathfrak u$ is the commutator in
$\End(\Pi)$, and composition $\End(\Pi)\otimes\End(\Pi)\to\End(\Pi)$ is a morphism; so the bracket is a
morphism, $[W_i\mathfrak u_P,W_j\mathfrak u_P]\subset W_{i+j}\mathfrak u_P$, and $\gr^W\mathfrak u_P$ is a graded Lie
algebra.  The map $\nu\colon\mathfrak u_P\to\mathfrak n_P$ of Step~3 of the proof of
Theorem~\ref{thm:50.10} is an injective morphism, an anti-homomorphism of Lie algebras, and it is
bijective by Theorem~\ref{thm:50.10}(a); being strict, it induces an isomorphism
$\gr^W\mathfrak u_P\to\gr^W\mathfrak n_P$ of graded vector spaces with $\gr\nu([x,y])=-[\gr\nu(x),\gr\nu(y)]$.
By Lemma~\ref{lem:50.7}(i), $\gr^W\mathfrak n_P\cong\mathrm L_{\le3}(H_E)$ as graded Lie algebras, and
$\mathrm L_3(H_E)=[\mathrm L_1(H_E),\mathrm L_2(H_E)]$, since $\mathrm L_3(H_E)$ is spanned by
$[a,[a,b]]$ and $[b,[a,b]]$ (\S\ref{sec:50.2}).  Hence
$\gr^W_{-3}\mathfrak u_P=[\gr^W_{-1}\mathfrak u_P,\gr^W_{-2}\mathfrak u_P]$.  Let $w\in W_{-3}\mathfrak u$.  By the
isomorphism above there is $w'\in W_{-3}\mathfrak u_P$ with $w-w'\in W_{-4}\mathfrak u$, and there are
$x_i\in W_{-1}\mathfrak u_P$, $y_i\in W_{-2}\mathfrak u_P$ with $w'-\sum_i[x_i,y_i]\in W_{-4}\mathfrak u_P$.  So
$w\in[\mathfrak u,\mathfrak u]+W_{-4}\mathfrak u$.

\emph{Step 4: conclusion.}  By Steps~2 and~3,
$\phi(\mathfrak u)=\phi(W_{-3}\mathfrak u)\subset\phi([\mathfrak u,\mathfrak u])+\phi(W_{-4}\mathfrak u)=0$, so $\mathfrak u$ acts on
$V$ by zero.  The group $\mathcal U$ is unipotent, and in characteristic $0$ the exponential is an
isomorphism of varieties $\mathfrak u\to\mathcal U$ under which $\exp\xi$ acts on every representation as the
exponential of the derived action of $\xi$; so $\mathcal U$ acts trivially on $V$.  Hence $G$ acts on $V$
through $G/\mathcal U=\MT(E)$, which is reductive (Lemma~\ref{lem:50.6}), so $V$ is semisimple
(\S\ref{sec:50.1}, before Lemma~\ref{lem:50.3}) and the extension splits.
\end{proof}

\subsection{The torsor and the category generated by \texorpdfstring{$1$}{1}-motives}
\label{sec:50.3}

Let $\mathcal T_1$ be the Tannakian subcategory of the category of graded-polarizable mixed Hodge
structures over $\Q$ generated by the rational Hodge realizations $H_B(N)\otimes\Q$ of all
$1$-motives $N$ over $\C$.  For $N=[Y_N\to G_N]$, with $G_N$ an extension of an abelian variety by a
torus $T_N$, the mixed Hodge structure $H_B(N)$ has weights $0,-1,-2$, with $\gr^W_0=Y_N$ of type
$(0,0)$ and $\gr^W_{-2}=H_1(T_N)$, a sum of copies of $\Z(1)$ \cite[10.1.3 and~10.1.8]{Del74}, \cite[\S1.2, p.~5]{Jos14}.

\begin{lemma}\label{lem:50.12}
For every object $V$ of $\mathcal T_1$, the Lie algebra of the unipotent radical of $\MT(V)$ has
weights in $\{-1,-2\}$, so it is nilpotent of class at most two, and its part of weight $-2$ is a
sum of copies of $\Q(1)$.
\end{lemma}

\begin{proof}
The object $V$ lies in $\langle H_B(N)\otimes\Q\rangle$ for a single $1$-motive $N$, a finite sum
of $1$-motives being a $1$-motive.  So $\MT(V)$ is a quotient of $\MT(N):=\MT(H_B(N)\otimes\Q)$.
A surjection of linear algebraic groups in characteristic $0$ maps the unipotent radical onto the
unipotent radical, and by Lemma~\ref{lem:50.4} (applied to $M=H_B(N)\otimes\Q$ and its object
$V$) the induced map of Lie algebras is a surjective morphism of mixed Hodge structures.  By Lemma~\ref{lem:50.4} the Lie algebra of the unipotent radical of
$\MT(N)$ lies in $W_{-1}\End(H_B(N)\otimes\Q)$.  As $H_B(N)$ has weights $0,-1,-2$, the weights of
$W_{-1}\End(H_B(N)\otimes\Q)$ are $-1$ and $-2$, and its part of weight $-2$ is
$\Hom(\gr^W_0,\gr^W_{-2})=\Hom(Y_N\otimes\Q,H_1(T_N)\otimes\Q)$, a sum of copies of $\Q(1)$.
Brackets add weights and $W_{-3}\End(H_B(N)\otimes\Q)=0$, so a Lie algebra with these weights has
$[\mathfrak u,[\mathfrak u,\mathfrak u]]=0$.  These properties pass to the quotient.
\end{proof}

\begin{corollary}\label{cor:50.13}
Let $E$, $T$ be as in Theorem~\textup{\ref{thm:50.10}} and let $P\in U(\C)$ have infinite order.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $c\ge3$, $\Pi^{(c)}_{T,P}$ is not an object of $\mathcal T_1$.
\item Let $c=3$.  For every object $V$ of $\mathcal T_1$, the group $\MT(\Pi\oplus V)$ contains a
  subgroup that acts on $\Pi$ as the centre $\exp W_{-3}\mathfrak n_P$ of $\mathcal U_P$
  \textup{(}through $\kappa\mapsto n_\kappa$\textup{)} and trivially on $V$.  In particular this centre
  acts trivially on every object of $\langle\Pi\rangle$ that lies in $\mathcal T_1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Lemma~\ref{lem:50.6}, $\mathcal U$ is the unipotent radical of $\MT(\Pi^{(c)}_{T,P})$, and it
contains $\mathcal U_P\cong\exp\mathfrak n_P$ (Theorem~\ref{thm:50.10}(a)), whose Lie algebra has the nonzero
part $\mathrm L_3(H_E)=H_E(1)$ of weight $-3$; so $\Lie\mathcal U$ has the weight $-3$, which
Lemma~\ref{lem:50.12} excludes for objects of $\mathcal T_1$.

(b) Let $G'=\MT(\Pi\oplus V)$ and $\mathcal U'$ its unipotent radical.  The projection $G'\to G$ is
surjective and maps $\mathcal U'$ onto $\mathcal U$; by Lemma~\ref{lem:50.4} the map $\Lie\mathcal U'\to\Lie\mathcal U$ is a
surjective morphism of mixed Hodge structures, so it maps $W_{-3}\Lie\mathcal U'$ onto $W_{-3}\Lie\mathcal U$.  As
$\Pi$ has weights $0,\dots,-3$, $W_{-3}\Lie\mathcal U$ is pure of weight $-3$; by
Lemma~\ref{lem:50.8} and the exactness of $\gr^W$ (Lemma~\ref{lem:50.4}),
$W_{-3}\Lie\mathcal U=W_{-3}\Lie\mathcal U_P$, which $\nu$ maps onto $W_{-3}\mathfrak n_P$ (Theorem~\ref{thm:50.10}(a)).
The image of $W_{-3}\Lie\mathcal U'$ in the Lie algebra of the unipotent radical of $\MT(V)$ lies in its
part of weight at most $-3$, which is zero by Lemma~\ref{lem:50.12}; so $W_{-3}\Lie\mathcal U'$ acts
by zero on $V$.  Brackets add weights and the weights of $\Lie\mathcal U'$ are at least $-3$ on $\Pi$ and
at least $-2$ on $V$, so $W_{-3}\Lie\mathcal U'$ is a commutative Lie subalgebra, and
$\exp W_{-3}\Lie\mathcal U'\subset\mathcal U'$ is the required subgroup.  If $V$ lies in $\langle\Pi\rangle$, then
$G'=G$, and the subgroup is the centre itself.
\end{proof}

The coordinates on the group $\exp\mathrm L_{\le3}$ that the centre moves are the coefficients of the
words of length three.  For a field $A$ of characteristic $0$ and a two-dimensional $A$-vector space
$V$ with basis $a,b$, identify $T(V)/T^{>3}(V)$ with the noncommutative polynomials of degree at
most three in $a,b$, and for a word $\mathbf w$ of length at most three let $\chi_{\mathbf w}(n)$ be the
coefficient of $\mathbf w$ in $n$.  Put
\[
  \xi(x)=x_1a+x_2b+x_3[a,b]+x_4[a,[a,b]]+x_5[b,[a,b]]\qquad(x\in A^5),
\]
so that $x\mapsto\exp\xi(x)$ is a bijection $A^5\to\exp\mathrm L_{\le3}(V)$.

\begin{lemma}\label{lem:50.14}
\begin{enumerate}[label=\textup{(\roman*)}]
\item In these coordinates
  \[
    \bigl(\chi_a,\chi_b,\chi_{ba},\chi_{baa},\chi_{bab}\bigr)(\exp\xi(x))
    =\bigl(x_1,\ x_2,\ \tfrac12x_1x_2-x_3,\ x_4-\tfrac12x_1x_3+\tfrac16x_1^2x_2,\
    2x_5+\tfrac16x_1x_2^2\bigr),
  \]
  a polynomial automorphism of $\A^5$ over $\Q$.  So these five coefficients are coordinates on
  $\exp\mathrm L_{\le3}(V)\cong\A^5$.
\item For $\theta=c_1[a,[a,b]]+c_2[b,[a,b]]$ in the centre $\mathrm L_3(V)$ and every
  $n\in\exp\mathrm L_{\le3}(V)$, one has $\chi_{\mathbf w}(n\exp\theta)=\chi_{\mathbf w}(n)$ for
  $|\mathbf w|\le2$, $\chi_{\mathbf w}(n\exp\theta)=\chi_{\mathbf w}(n)+\chi_{\mathbf w}(\theta)$ for
  $|\mathbf w|=3$, and the five coordinates of~\textup{(i)} change by $(0,0,0,c_1,2c_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $\xi=\xi_1+\xi_2+\xi_3$ by degree, with $\xi_1=x_1a+x_2b$, $\xi_2=x_3(ab-ba)$ and
$\xi_3=x_4(aab-2aba+baa)+x_5(2bab-bba-abb)$.  Modulo degree four,
$\exp\xi=1+\xi+\tfrac12(\xi_1^2+\xi_1\xi_2+\xi_2\xi_1)+\tfrac16\xi_1^3$.  The coefficient of $ba$ is
$-x_3$ from $\xi$ and $\tfrac12x_1x_2$ from $\tfrac12\xi_1^2$.  The coefficient of $baa$ is $x_4$ from
$\xi$; from $\tfrac12(\xi_1\xi_2+\xi_2\xi_1)=\tfrac12x_1x_3(aab-baa)+\tfrac12x_2x_3(abb-bba)$ it is
$-\tfrac12x_1x_3$; and from $\tfrac16\xi_1^3$ it is $\tfrac16x_1^2x_2$.  The coefficient of $bab$ is
$2x_5$ from $\xi$, zero from the quadratic terms, and $\tfrac16x_1x_2^2$ from the cubic term.  The
map is triangular with diagonal $(1,1,-1,1,2)$, so it has a polynomial inverse.

(ii) $\theta$ is central of degree three, so $\exp(\xi+\theta)=\exp\xi\,\exp\theta$ and
$\exp\theta=1+\theta$ modulo degree four; hence $n\exp\theta=n+\theta$ modulo degree four for
$n\equiv1$ modulo positive degree.  The coefficient of $baa$ in $\theta$ is $c_1$ and that of
$bab$ is $2c_2$, by the expansions of $\xi_3$ above.
\end{proof}

By Theorem~\ref{thm:50.10}(a) and Lemma~\ref{lem:50.7}(i), for $c=3$ any identification of
$\Pi_P$ with $T(H_E)/T^{>3}(H_E)$ as in the proof of Lemma~\ref{lem:50.7} and any basis $a,b$
of $H_E\otimes A$ make Lemma~\ref{lem:50.14} apply to $\mathcal U_P\cong\exp\mathfrak n_P$ and to the orbit
$G\cdot\gamma_0=\gamma_0\exp\mathfrak n_P$ (Theorem~\ref{thm:50.10}(c)); the centre $\exp W_{-3}\mathfrak n_P$
corresponds to $\exp\mathrm L_3$, since the identification respects the filtrations, and it
translates exactly the coefficients of the two words $baa$ and $bab$ among the five coordinates.
In \S\ref{sec:51} the same five words, with $a=\omega$ and $b=\eta$, index the five Coleman
functions.

\subsection{The orbit of the comparison vector}
\label{sec:50.4}

Let $c=3$.  The group $G$ is connected, an extension of the connected group $\MT(E)$ by the unipotent, hence
connected, group $\mathcal U$; so by the theorem of Levi and Mostow it has a Levi decomposition
$G=R'\ltimes\mathcal U$ over $\Q$, with $R'\cong G/\mathcal U=\MT(E)$ \cite{Mos56}, \cite[22.161--22.163, p.~428]{Mil15}.
The homotheties $t\mapsto t\cdot\mathrm{id}_{H_E}$ form a central subgroup of $\MT(E)$
(Lemma~\ref{lem:50.6}); their lift $\mu\colon\Gm\to R'$ acts on $\Pi$ preserving $W$ and by $t^j$
on $\gr^W_{-j}\Pi=H_E^{\otimes j}$, so its eigenspaces split $W$:
$\Pi=\bigoplus_{0\le j\le3}\Pi_{(j)}$ with $\Pi_{(j)}\to\gr^W_{-j}\Pi$ an isomorphism.  Let $e_0$ be the
element of $\Pi_{(0)}$ with $\varepsilon(e_0)=1$.

\begin{proposition}\label{prop:50.15}
Let $E$, $T$ be as in Theorem~\textup{\ref{thm:50.10}}, $c=3$, and $P\in U(\C)$ of infinite order.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The vector $e_0$ is group-like and fixed by $R'$.
\item Let $A\supset\Q$ be an algebraically closed field, let $\cA\subset\End(H_E\otimes A)$ be an
  $A$-subalgebra with basis $a_1,\dots,a_s$, and let $Z_\cA$ be its centralizer in $\MT(E)_A$ and
  $Z'\subset R'_A$ the corresponding subgroup.  The morphism
  \[
    \zeta\colon G_A\to\End(H_E\otimes A)^s\times(\Pi\otimes A),\qquad
    g\mapsto\bigl((\bar g^{-1}a_i\bar g)_{i},\ g^{-1}e_0\bigr),
  \]
  with $\bar g$ the image of $g$ in $\MT(E)$, is constant on the cosets $Z'g$, and its image is the
  product of the orbit of $(a_i)_i$ under conjugation by $\MT(E)_A$, isomorphic to
  $Z_\cA\backslash\MT(E)_A$, with $e_0\exp\mathfrak n_P\otimes A$.  It has dimension
  $\dim\MT(E)-\dim Z_\cA+5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The coproduct is a morphism~\ref{item:(H2)}, so it commutes with $\mu$, and $\Delta e_0$ lies in the
$\mu$-weight-zero part of $(\Pi\otimes\Pi)/F^4$, which is spanned by $e_0\otimes e_0$; so
$\Delta e_0=\lambda e_0\otimes e_0$, and applying $\varepsilon\otimes1$ (the counit identity
$(\varepsilon\otimes1)\Delta=1$ holds on paths, hence on $\Pi$) gives $\lambda=1$.  The group $R'$ commutes
with $\mu$, which is central in $R'$, so it preserves $\Pi_{(0)}$, and it acts there as on
$\gr^W_0\Pi=\Q(0)$, trivially.

(ii) For $z\in Z'$, $\overline{zg}^{-1}a_i\overline{zg}=\bar g^{-1}a_i\bar g$ because $\bar z$ commutes
with $\cA$, and $(zg)^{-1}e_0=g^{-1}e_0$ by (i).  The first component depends only on $\bar g$, and
$\bar g\mapsto(\bar g^{-1}a_i\bar g)_i$ is the orbit map, with stabilizer $Z_\cA$.  The second component
lies in $e_0\exp\mathfrak n_P$ by (i) and Lemma~\ref{lem:50.7}(iii).  Given $r\in R'_A$ and
$n\in\exp\mathfrak n_P\otimes A$, Theorem~\ref{thm:50.10}(a) gives $\kappa\in\mathcal U_P$ with $n_{\kappa^{-1}}=n$; then
$g=r\kappa$ has $\bar g=\bar r$ and $g^{-1}e_0=\kappa^{-1}r^{-1}e_0=\kappa^{-1}e_0=e_0n$.  So the image is the
product, and its dimension is $(\dim\MT(E)-\dim Z_\cA)+\dim\mathfrak n_P$.
\end{proof}

For the following four types of $\cA$ the number $\dim\MT(E)-\dim Z_\cA$ is computed from
Lemma~\ref{lem:50.6}: if $\cA=\End(H_E\otimes A)$, then $Z_\cA$ is the group of scalars in
$\MT(E)_A$; if $\cA$ is a commutative semisimple subalgebra of dimension two, it is generated by two
orthogonal idempotents of rank one and its centralizer in $\GL(H_E\otimes A)$ is a maximal torus;
and if $E$ has complex multiplication by $K$ and $\cA=K\otimes A$, then $Z_\cA=\MT(E)_A$.

\medskip
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
$E$ & $\cA$ & $\dim\MT(E)-\dim Z_\cA$ & $\dim\mathfrak n_P$ & $\dim\operatorname{im}\zeta$\\
\midrule
no complex multiplication & $\End(H_E\otimes A)\cong M_2(A)$ & $4-1=3$ & $5$ & $8$\\
no complex multiplication & $A\times A$ & $4-2=2$ & $5$ & $7$\\
complex multiplication by $K$ & $\End(H_E\otimes A)\cong M_2(A)$ & $2-1=1$ & $5$ & $6$\\
complex multiplication by $K$ & $K\otimes A\cong A\times A$ & $2-2=0$ & $5$ & $5$\\
\bottomrule
\end{tabular}
\end{center}
\medskip

The four rows are the types of the algebra $\End^0_{\Fpbar}(C)$ of endomorphisms over $\Fpbar$ of the reduction $C$ of $E$
at a place above $p$, acting on the crystalline cohomology of $C$, in the following cases,
respectively: $E$ without complex multiplication and with supersingular reduction (a quaternion
algebra) or ordinary reduction (an imaginary quadratic field); $E$ with complex multiplication by $K$
and $p$ inert in $K$ (supersingular reduction), or $p$ split in $K$ (ordinary reduction, with
$\End^0_{\Fpbar}(C)=K$) \cite{Deu41} (see \cite[Theorem~15.3]{Sut13} and \cite[Theorem~1.1]{Zay12}).  We do not consider primes that ramify in $K$: the
framework of \S\ref{sec:2.10} is stated for motives unramified above $p$
\cite[Definition~7.6]{AF25}.  In the first row the first factor of the image is the variety
$\Rep(\cB)$ of dimension three on which the frame $z$ lies (Lemma~\ref{lem:5.1}).

The same count holds for the metabelian quotients at every level.  We first record the graded dimensions of
the free metabelian Lie algebra on two generators.

\begin{lemma}\label{lem:50.16}
Let $A$ be a field of characteristic $0$, $V$ an $A$-vector space with basis $a,b$, $\mathrm L=\mathrm L(V)$ the free
Lie algebra on $V$ graded by degree, $\mathrm L'=[\mathrm L,\mathrm L]$, $\mathrm L''=[\mathrm L',\mathrm L']$, and
$\mathrm M=\mathrm L/\mathrm L''$, graded by degree, with $\mathrm M'=[\mathrm M,\mathrm M]$.  Write
$\operatorname{ad}x=[x,\cdot\,]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathrm M_1=V$, and for $r\ge2$ the elements $(\operatorname{ad}a)^i(\operatorname{ad}b)^j[a,b]$ with
  $i+j=r-2$ form a basis of $\mathrm M_r$; so $\dim\mathrm M_r=r-1$.  For $j\ge0$ the map
  $\Sym^jV\otimes\Lambda^2V\to\mathrm M_{j+2}$,
  $x_1\cdots x_j\otimes(y\wedge y')\mapsto\operatorname{ad}x_1\cdots\operatorname{ad}x_j[y,y']$, is a well-defined
  isomorphism, equivariant for $\GL(V)$.
\item Let $c\ge2$, let $T(V)$ be the tensor algebra, containing $\mathrm L$ as the Lie polynomials
  (Lemma~\ref{lem:50.5}(a)), $T^{>c}$ its
  ideal of tensors of degree greater than $c$, and $\mathcal J$ the two-sided ideal generated by $\mathrm L''$.  Then
  $\mathrm L\cap(\mathcal J+T^{>c})=\mathrm L''+\bigoplus_{r>c}\mathrm L_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\mathrm L''$ lies in degrees at least four, $\mathrm M_r=\mathrm L_r$ for $r\le3$; in particular
$\mathrm M_1=V$.  The ideal $\mathrm M'$ is abelian, so $\operatorname{ad}[a,b]$ kills it, and as
$[\operatorname{ad}a,\operatorname{ad}b]=\operatorname{ad}[a,b]$, the operators $\operatorname{ad}a$ and
$\operatorname{ad}b$ commute on $\mathrm M'$; by bilinearity so do $\operatorname{ad}x$ and $\operatorname{ad}y$ for all
$x,y\in V$.  Let $\mathcal J_0=A[\operatorname{ad}a,\operatorname{ad}b]\,[a,b]\subset\mathrm M'$.  It is stable under
$\operatorname{ad}a$ and $\operatorname{ad}b$ and killed by $\operatorname{ad}\mathrm M'$.  The Lie algebra
$\mathrm M/\mathrm M'$ is abelian and generated by the images of $a,b$, so $\mathrm M=V+\mathrm M'$, and $\mathcal J_0$ is an
ideal of $\mathrm M$.  The quotient $\mathrm M/\mathcal J_0$ is generated by the images of $a$ and $b$, which commute, so
it is spanned by them: $\mathrm M=V+\mathcal J_0$.  Hence $\mathrm M'=[V+\mathcal J_0,V+\mathcal J_0]\subset A\,[a,b]+\mathcal J_0=\mathcal J_0$, and
$\mathrm M'=\mathcal J_0$.  For $r\ge2$, $\mathrm M_r\subset\mathrm M'$, since $\mathrm L_r$ is spanned by brackets; so the
$r-1$ elements of~(i) span $\mathrm M_r$.

For the lower bound let $\mathfrak q=V\oplus A[s,t]$ with the alternating bracket given by
$[a,b]=1$, $[a,g]=sg$, $[b,g]=tg$ and $[g,g']=0$ for $g,g'\in A[s,t]$.  The Jacobiator is trilinear and alternating,
so the Jacobi identity needs checking only on triples of distinct basis elements: for $(a,b,g)$,
$[a,[b,g]]+[b,[g,a]]+[g,[a,b]]=stg-tsg+0=0$; for $(a,g,g')$, $0+[g,-sg']+[g',sg]=0$, and likewise for
$(b,g,g')$; triples in $A[s,t]$ give $0$.  So $\mathfrak q$ is a Lie algebra, graded by $\deg a=\deg b=1$ and
$\deg s^it^j=i+j+2$.  Since $[\mathfrak q,\mathfrak q]\subset A[s,t]$ and $A[s,t]$ is abelian, $\mathfrak q''=0$, so the
homomorphism $\mathrm L\to\mathfrak q$ with $a\mapsto a$, $b\mapsto b$ factors through $\mathrm M$.  It maps
$(\operatorname{ad}a)^i(\operatorname{ad}b)^j[a,b]$ to $s^it^j$, so it is onto $\mathfrak q_r$, of dimension $r-1$,
for every $r\ge2$.  Hence $\dim\mathrm M_r=r-1$ and the spanning elements form a basis.

The map of~(i) is well defined because the operators $\operatorname{ad}x$ ($x\in V$) commute on $\mathrm M'$ and
$(y,y')\mapsto[y,y']$ is alternating; it is onto by the basis just found; and both sides have dimension $j+1$.
It is equivariant because $\GL(V)$ acts on $\mathrm L$ by Lie automorphisms, which preserve $\mathrm L''$.

(ii) The inclusion $\supset$ is clear.  Let $\mathrm M^{(c+1)}=\mathrm M/\bigoplus_{r>c+1}\mathrm M_r$, graded in degrees
$1,\dots,c+1$, and let $\rho\colon T(V)\to\End_A(\mathrm M^{(c+1)})$ be the algebra homomorphism with $\rho(v)=\operatorname{ad}v$
for $v\in V$.  Its restriction to $\mathrm L$ and the map $x\mapsto\operatorname{ad}\bar x$ (with $\bar x$ the image
of $x$ in $\mathrm M$) are Lie homomorphisms $\mathrm L\to\End_A(\mathrm M^{(c+1)})$ that agree on $V$, so they agree on $\mathrm L$.
Hence $\rho(\mathrm L'')=0$ and $\rho(\mathcal J)=0$.  Each $\operatorname{ad}v$ raises the degree by one, so a product of
$c+1$ of them kills $\mathrm M^{(c+1)}$, and $\rho(T^{>c})=0$.  Now let $x\in\mathrm L\cap(\mathcal J+T^{>c})$ and let $x_{\le c}$ be its
part of degree at most $c$; then $x-x_{\le c}\in T^{>c}$, so $\rho(x_{\le c})=0$, that is, $\operatorname{ad}y$
kills $\mathrm M^{(c+1)}$ for $y=\bar x_{\le c}$.  Suppose $y\neq0$, with top component $y_r\neq0$, $r\le c$.  If $r=1$, then
$y=\alpha a+\beta b$ and $[y,[a,b]]=\alpha\operatorname{ad}a[a,b]+\beta\operatorname{ad}b[a,b]$ is a nonzero element of
$\mathrm M_3$ by~(i), and $3\le c+1$.  If $r\ge2$, the component of degree $r+1\le c+1$ of $[a,y]$ is
$(\operatorname{ad}a)y_r$, which is nonzero since $\operatorname{ad}a$ maps the basis of $\mathrm M_r$ in~(i)
injectively into that of $\mathrm M_{r+1}$.  Both contradict $\rho(x_{\le c})=0$.  So $\bar x_{\le c}=0$, that is,
$x_{\le c}\in\mathrm L''$, and $x\in\mathrm L''+\bigoplus_{r>c}\mathrm L_r$.
\end{proof}
\begin{corollary}\label{cor:50.17}
Let $E$, $T$ be as in Theorem~\textup{\ref{thm:50.10}}, let $n\ge0$, $c=n+2$, and let $P\in U(\C)$ have
infinite order; let $\Pi=\Pi^{(c)}_{T,P}$, $\Pi_P$, $\mathfrak n_P$, $G$ and $\mathcal U_P$ be the objects of
\S\S\ref{sec:50.1}--\ref{sec:50.2} for this $c$.  Put $\mathfrak n_P'=[\mathfrak n_P,\mathfrak n_P]$,
$\mathfrak n_P''=[\mathfrak n_P',\mathfrak n_P']$, let $I''\subset\Pi_P$ be the two-sided ideal generated by $\mathfrak n_P''$,
and let $\Pi^{\rm dep}=\Pi/\Pi I''$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathfrak n_P''$, $I''$ and $\Pi I''$ are sub-mixed Hodge structures, so $\Pi^{\rm dep}$ is a quotient of $\Pi$
  in $\langle\Pi\rangle$; it is a free right $\Pi_P/I''$-module of rank one on the image of any path.
\item $\mathfrak n_P\cap I''=\mathfrak n_P''$.  The mixed Hodge structure $\mathfrak m_n=\mathfrak n_P/\mathfrak n_P''$ has
  $\gr^W_{-1}\mathfrak m_n\cong H_E$, $\gr^W_{-(j+2)}\mathfrak m_n\cong\Sym^jH_E(1)$ for $0\le j\le n$, and no other
  weights; $\gr^W\mathfrak m_n$ is the free metabelian nilpotent Lie algebra of class $c$ on $H_E$, and
  \[
    \dim\mathfrak m_n=2+\tfrac12(n+1)(n+2).
  \]
\item Every $\kappa\in\mathcal U_P$ acts on $\Pi^{\rm dep}$ by right multiplication by the image $\bar n_\kappa$ of $n_\kappa$ in
  $\Pi_P/I''$, and $\kappa\mapsto\bar n_\kappa$ maps $\mathcal U_P$ onto $\exp\bar{\mathfrak m}_n$, where $\bar{\mathfrak m}_n$ is the
  image of $\mathfrak n_P$ in $\Pi_P/I''$, isomorphic to $\mathfrak m_n$.  So the image of $\mathcal U_P$ in $\GL(\Pi^{\rm dep})$ is
  a unipotent group of dimension $2+\frac12(n+1)(n+2)$.
\item Let $R'$ and $e_0$ be constructed for this $c$ as before Proposition~\textup{\ref{prop:50.15}}, and let
  $\bar e_0$ be the image of $e_0$ in $\Pi^{\rm dep}$.  For $A$, $\cA$, $a_1,\dots,a_s$ and $Z_\cA$ as in
  Proposition~\textup{\ref{prop:50.15}(ii)}, the morphism
  \[
    \zeta^{\rm dep}\colon G_A\to\End(H_E\otimes A)^s\times(\Pi^{\rm dep}\otimes A),\qquad
    g\mapsto\bigl((\bar g^{-1}a_i\bar g)_i,\ g^{-1}\bar e_0\bigr),
  \]
  has as image the product of the orbit of $(a_i)_i$ under $\MT(E)_A$ with $\bar e_0\exp(\bar{\mathfrak m}_n\otimes A)$, of
  dimension $\dim\MT(E)-\dim Z_\cA+2+\frac12(n+1)(n+2)$.
\end{enumerate}
\end{corollary}

For $E$ without complex multiplication and $\cA=\End(H_E\otimes A)$, the dimension in~(d) is
$5+\frac12(n+1)(n+2)$, that is, $6,8,11,15,20$ for $n=0,1,2,3,4$.  For $n=1$, $\mathfrak n_P''=0$, since
$\mathrm L''$ lies in degrees at least four, so $\Pi^{\rm dep}=\Pi$ and~(d) is Proposition~\ref{prop:50.15}.

\begin{proof}
(a) The subspace $\mathfrak n_P$ is a sub-object of $\Pi_P$ (\S\ref{sec:50.2}), and the commutator
$\mathfrak n_P\otimes\mathfrak n_P\to\mathfrak n_P$ is a morphism, since multiplication on $\Pi_P$ is one by~\ref{item:(H2)}.  So
$\mathfrak n_P'$ and $\mathfrak n_P''$, images of morphisms, are sub-objects; $I''$ is the image of the multiplication
$\Pi_P\otimes\mathfrak n_P''\otimes\Pi_P\to\Pi_P$, and $\Pi I''$ that of the composition $\Pi\otimes I''\to\Pi$, both
morphisms by~\ref{item:(H2)}.  For a path $\gamma_0$, $\Pi=\gamma_0\Pi_P$ freely, so $\Pi I''=\gamma_0I''$ and
$\Pi^{\rm dep}=\gamma_0(\Pi_P/I'')$ freely.

(b) The identification $\Pi_P\cong T(H_E)/T^{>c}(H_E)$ of the proof of Lemma~\ref{lem:50.7}(i) is an
isomorphism of algebras that carries $\mathfrak n_P$ onto $\bigoplus_{1\le r\le c}\mathrm L_r(H_E)$.  It therefore carries
$\mathfrak n_P''$ onto the second derived algebra of $\mathrm L(H_E)/\bigoplus_{r>c}\mathrm L_r(H_E)$, which is the image of
$\mathrm L''$, and $I''$ onto $(\mathcal J+T^{>c})/T^{>c}$, with $\mathcal J$ as in Lemma~\ref{lem:50.16}(ii) for $V=H_E$.  By
that lemma, $\mathfrak n_P\cap I''=\mathfrak n_P''$.  Since morphisms are strict, $\gr^W$ is exact and carries images of
the commutator to images of the commutator, so $\gr^W\mathfrak n_P''=(\gr^W\mathfrak n_P)''$ and, by
Lemma~\ref{lem:50.7}(i), $\gr^W\mathfrak m_n\cong\mathrm L_{\le c}(H_E)/\mathrm L_{\le c}(H_E)''=\mathrm M/\bigoplus_{r>c}\mathrm M_r$
in the notation of Lemma~\ref{lem:50.16}, with $\mathrm M_r$ in weight $-r$.  For $j\ge0$ the map
$H_E^{\otimes j}\otimes\Lambda^2H_E\to\gr^W_{-(j+2)}\mathfrak m_n$, $x_1\otimes\cdots\otimes x_j\otimes(y\wedge y')\mapsto
\operatorname{ad}x_1\cdots\operatorname{ad}x_j[y,y']$, is a morphism of Hodge structures, being built from the
bracket; by Lemma~\ref{lem:50.16}(i) it factors through an isomorphism
$\Sym^jH_E\otimes\Lambda^2H_E\to\gr^W_{-(j+2)}\mathfrak m_n$, and $\Lambda^2H_E=\Q(1)$.  The dimension is
$2+\sum_{r=2}^{c}(r-1)=2+\frac12(c-1)c$.

(c) By Lemma~\ref{lem:50.7}(ii), $\kappa(\gamma)=\gamma n_\kappa$ for $\gamma\in\Pi$, so $\kappa$ preserves $\Pi I''$ and
acts on $\Pi^{\rm dep}=\gamma_0(\Pi_P/I'')$ by right multiplication by $\bar n_\kappa$, which is the identity only if
$\bar n_\kappa=1$.  By Theorem~\ref{thm:50.10}(a), $\kappa\mapsto n_\kappa$ is a bijection of $\mathcal U_P$ onto $\exp\mathfrak n_P$;
the algebra homomorphism $\Pi_P\to\Pi_P/I''$ commutes with the exponential, so it maps $\exp\mathfrak n_P$ onto
$\exp\bar{\mathfrak m}_n$, and $\bar{\mathfrak m}_n\cong\mathfrak n_P/(\mathfrak n_P\cap I'')=\mathfrak m_n$ by~(b).  The exponential is a
bijection from $\bar{\mathfrak m}_n$, which lies in the nilpotent ideal $W_{-1}(\Pi_P/I'')$, onto $\exp\bar{\mathfrak m}_n$.

(d) The proof of Proposition~\ref{prop:50.15}(i) does not use $c=3$, so $e_0$ is group-like with
$\varepsilon(e_0)=1$ and fixed by $R'$; by the proof of Lemma~\ref{lem:50.7}(iii), $e_0=\gamma_0m_0$ with
$m_0\in\Pi_P$ invertible, so $\Pi^{\rm dep}$ is free of rank one over $\Pi_P/I''$ on $\bar e_0$ as well, and
$\bar n\mapsto\bar e_0\bar n$ is injective on $\exp(\bar{\mathfrak m}_n\otimes A)$.  By Lemma~\ref{lem:50.7}(iii),
$g^{-1}e_0\in e_0\exp\mathfrak n_P$, hence $g^{-1}\bar e_0\in\bar e_0\exp\bar{\mathfrak m}_n$, for every $g$.  Now the proof of
Proposition~\ref{prop:50.15}(ii) applies with $\Pi^{\rm dep}$, $\bar e_0$ and $\exp\bar{\mathfrak m}_n$ in place of $\Pi$, $e_0$ and
$\exp\mathfrak n_P$: given $r\in R'_A$ and $\bar n\in\exp(\bar{\mathfrak m}_n\otimes A)$, part~(c) gives $\kappa\in\mathcal U_P(A)$ with
$\bar n_{\kappa^{-1}}=\bar n$, and $g=r\kappa$ has $\bar g=\bar r$ and $g^{-1}\bar e_0=\kappa^{-1}\bar e_0=\bar e_0\bar n$.  So the
image is the product, of dimension $(\dim\MT(E)-\dim Z_\cA)+\dim\mathfrak m_n$.
\end{proof}

\subsection{Complex periods}
\label{sec:50.5}

Let $E$ be defined over $k_0$ and $P\in U(k_0)$.  For a word $\mathbf w=\alpha_1\cdots\alpha_r$ in
$\omega,\eta$ with $r\le3$ and a path $\gamma$ in $U(\C)$, let $\int_\gamma\mathbf w$ be Chen's iterated
integral $\int_{0\le t_1\le\dots\le t_r\le1}\gamma^*\alpha_1(t_1)\cdots\gamma^*\alpha_r(t_r)$ \cite[(1.1), p.~251]{Hai87}; on a
curve these are homotopy invariant, the connection with the matrix (2.6) of \cite[p.~255]{Hai87} being flat
($\omega$ and $\eta$ are closed and the products $\alpha_i\wedge\alpha_{i+1}$ vanish, being holomorphic $2$-forms on a curve)
\cite[\S3, p.~258]{Hai87}, and, extended linearly, they vanish on $J_T^4\Q\pi(T,P)$
\cite[(2.9), p.~255, and (2.10)(a), p.~256]{Hai87}, so they are linear forms on $\Pi=\Pi^{(3)}_{T,P}$.
Let $\Lambda_\dR\subset\Hom(\Pi,\C)$ be their $k_0$-span.  The \emph{complex periods} of $\Pi$ are
the numbers $\int_\gamma\mathbf w$, for $\gamma\in\Pi$ and $|\mathbf w|\le3$.  Let $D=Y_0\cup\dots\cup Y_3\subset U^3$
be the divisor with $Y_0=\{t_1=P\}$, $Y_i=\{t_i=t_{i+1}\}$ for $i=1,2$, and $Y_3=\{t_3=T\}$.  After
Beilinson, Deligne and Goncharov prove that the dual of $\Pi$ is isomorphic, as a vector space and
compatibly with the local system in the end points, to $H^3(U^3,D;\Q)$, the cohomology of a pair of
finite type over $k_0$ \cite[\S3.3 and Proposition~3.4, pp.~27--28]{DG05}.

\begin{corollary}\label{cor:50.18}
Let $E$ be an elliptic curve over $k_0$, $T\in E[2]\smallsetminus\{0\}$, and $P\in U(k_0)$ a point of
infinite order.  Assume:
\begin{enumerate}[label=\textup{(B)}]
\item the isomorphism of~\cite[Proposition~3.4]{DG05} between the dual of $\Pi^{(3)}_{T,P}$ and
  $H^3(U^3,D;\Q)$ is an isomorphism of mixed Hodge structures, for Hain's mixed Hodge structure on
  $\Pi^{(3)}_{T,P}$ and Deligne's on $H^3(U^3,D)$, and, after extension of scalars to $\C$, it carries
  $\Lambda_\dR$ onto the algebraic de Rham cohomology $H^3_\dR(U^3,D)$ over $k_0$.
\end{enumerate}
Then the field generated over $k_0$ by the complex periods of $\Pi^{(3)}_{T,P}$ has transcendence
degree $\dim\MT(E)+5+\dim\mathcal U_T$, where $0\le\dim\mathcal U_T\le4$ \textup{(}Lemma~\ref{lem:50.8}\textup{)}:
that is, $9+\dim\mathcal U_T$ if $E$ has no complex multiplication, and $7+\dim\mathcal U_T$ if it has.
\end{corollary}

\begin{proof}
By~(B), the field generated over $k_0$ by the complex periods of $\Pi$ is the field generated by the
entries of the period matrix of $H^3(U^3,D)$ in a $\Q$-basis of its Betti realization and a $k_0$-basis
of its de Rham realization: the entries of the inverse transpose of a matrix lie in the field generated
by its entries, and conversely.  By Goel's theorem \cite[Theorem~1.5(3), p.~7]{Goe26d}, applied to the
pair $(U^3,D)$ over $k_0$ and $q=3$, this field has transcendence degree $\dim\MT(H^3(U^3,D))$, where
Goel's Mumford--Tate group is that of $H^3(U^3,D)$ with $\Q(1)$ adjoined
\cite[p.~19 and Theorem~5.2(4), p.~20]{Goe26d}.  Since $\Q(1)=\Lambda^2H_E$ is a subquotient of
$\gr^W_{-2}\Pi=H_E^{\otimes2}$, it lies in $\langle\Pi\rangle$, so adjoining it does not change the
Tannakian category.  By~(B) and the equality of the Mumford--Tate groups of a mixed Hodge structure and of
its dual, this dimension is $\dim\MT(\Pi)=\dim G$, and $\dim G=\dim\MT(E)+5+\dim\mathcal U_T$ by
Theorem~\ref{thm:50.10}(b).  Finally $\dim\MT(E)$ is $4$ or $2$ by Lemma~\ref{lem:50.6}.
\end{proof}

\section{Coleman iterated integrals on a punctured elliptic curve}
\label{sec:51}

In this section $p$ is an odd prime, $E$ is an elliptic curve over $k_0$ with good reduction at the
place of $k_0\hookrightarrow\Cp$, given by $Y^2=f(X)$ as in the notation of
\S\ref{sec:50}, and we regard $E$ and $U$ over $\Cp$.  Since $p$ is odd, the point $T$ of
order two does not reduce to the origin $\bar0$ of the reduction.  A \emph{residue disc} is the set of
points of $E(\Cp)$ with a given reduction $\bar x$; for $\bar x\neq\bar0$ it lies in $U(\Cp)$ and is an
open disc \cite[\S2.1, p.~244]{CdS88}.

\subsection{Coleman functions and the five integrals}
\label{sec:51.1}

We use Coleman integration in the form of Coleman and de Shalit \cite[\S\S2--3]{CdS88}, with a branch \cite[2.0, p.~243]{CdS88}
of the $p$-adic logarithm fixed throughout.  Let $\cA(U)=\bigcup_{n\ge0}\cA_n(U)$ be the ring of
Coleman functions on $U$ of \cite[2.5, p.~251]{CdS88}, with $\cA_0(U)$ the rigid analytic functions on
the wide open $U$ and $\cA_n(U)\cA_m(U)\subset\cA_{n+m}(U)$ \cite[2.5.3]{CdS88}; its elements are
locally analytic functions on $U(\Cp)$.  We use:
\begin{enumerate}[label=(C\arabic*)]
\item\label{item:(C1)-2} For every differential $\varpi\in\cA_n(U)\cdot\Omega^1(U)$ there is
  $F\in\cA_{n+1}(U)$ with $dF=\varpi$, unique up to an additive constant \cite[2.4.1
  Proposition, p.~248, 2.6(b), (29), pp.~252--253, and 3.1, p.~255]{CdS88}.
\item\label{item:(C2)-2} Every element of $\cA(U)$ is given on each residue disc $\bar x\neq\bar0$ by a power
  series convergent on the whole open disc \cite[2.3.1 Definition~(A), p.~247]{CdS88}.
\end{enumerate}

\begin{definition}\label{def:51.1}
Put $I_\varnothing=1$, and for a word $\mathbf w$ and a letter $\alpha\in\{\omega,\eta\}$ let
$I_{\mathbf w\alpha}\in\cA(U)$ be the function with
\[
  dI_{\mathbf w\alpha}=I_{\mathbf w}\,\alpha,\qquad I_{\mathbf w\alpha}(T)=0 .
\]
By~\ref{item:(C1)-2} and induction on the length these exist and are unique; the last letter is integrated
last.  We write
\[
  D_\omega=I_{\eta\omega\omega},\qquad D_\eta=I_{\eta\omega\eta},
\]
so that $dI_{\eta\omega}=I_\eta\,\omega$, $dD_\omega=I_{\eta\omega}\,\omega$ and $dD_\eta=I_{\eta\omega}\,\eta$, and for
$P\in U(\Cp)$ we call the pair $(D_\omega(P),D_\eta(P))$ the \emph{$p$-adic elliptic dilogarithm} of $P$ in
this section.  It depends on the basis $(\omega,\eta)$, on the base point $T$ and on the branch of the
logarithm.
\end{definition}

For words $\mathbf u$ of length $r$ and $\mathbf v$ of length $s$, the \emph{shuffle}
$\mathbf u\shuffle\mathbf v$ is the sum, over the subsets $I\subset\{1,\dots,r+s\}$ with $r$ elements,
of the word whose letters in the positions of $I$ are those of $\mathbf u$ and in the other positions
those of $\mathbf v$, each in order.  Extended bilinearly, it makes the $\Q$-vector space $\mathrm{Sh}$ on
the words a commutative and associative algebra with unit $\varnothing$ (both
$(\mathbf u\shuffle\mathbf v)\shuffle\mathbf w$ and $\mathbf u\shuffle(\mathbf v\shuffle\mathbf w)$ are the sum
over the ways of interleaving the three words).  Sorting the subsets $I$ by whether they contain $r+s$
gives
\begin{equation}\label{eq:51.1}
  (\mathbf u\alpha)\shuffle(\mathbf v\beta)=\bigl(\mathbf u\shuffle\mathbf v\beta\bigr)\alpha+
  \bigl(\mathbf u\alpha\shuffle\mathbf v\bigr)\beta .
\end{equation}
We extend $\mathbf w\mapsto I_{\mathbf w}$ linearly to $\mathrm{Sh}$.

\begin{lemma}\label{lem:51.2}
$I_{\mathbf u}I_{\mathbf v}=I_{\mathbf u\shuffle\mathbf v}$ for all words $\mathbf u,\mathbf v$.
\end{lemma}

\begin{proof}
By induction on $|\mathbf u|+|\mathbf v|$; if one word is empty there is nothing to prove.  Write
$\mathbf u=\mathbf u'\alpha$ and $\mathbf v=\mathbf v'\beta$.  By the Leibniz rule, the induction hypothesis
and~\eqref{eq:51.1},
\[
  d(I_{\mathbf u}I_{\mathbf v})=I_{\mathbf u'}I_{\mathbf v}\,\alpha+I_{\mathbf u}I_{\mathbf v'}\,\beta
  =I_{\mathbf u'\shuffle\mathbf v}\,\alpha+I_{\mathbf u\shuffle\mathbf v'}\,\beta=d\,I_{\mathbf u\shuffle\mathbf v}.
\]
Both sides lie in $\cA(U)$ \cite[2.5.3]{CdS88} and vanish at $T$, since every $I_{\mathbf w}$ with
$\mathbf w\neq\varnothing$ does; by~\ref{item:(C1)-2} they are equal.
\end{proof}

\begin{lemma}\label{lem:51.3}
Let $Q\in\Q[y_1,\dots,y_5]$ be nonzero.  Then $Q(\omega,\eta,\eta\omega,\eta\omega\omega,\eta\omega\eta)\neq0$ in
$\mathrm{Sh}$, the products being shuffles.
\end{lemma}

\begin{proof}
Let $V=\Q a\oplus\Q b$ and let $\widehat T(V)=\Q\langle\langle a,b\rangle\rangle$ be the completed tensor
algebra, with the continuous algebra homomorphism $\Delta\colon\widehat T(V)\to\widehat T(V)\widehat\otimes
\widehat T(V)$ for which $a$ and $b$ are primitive.  Identify a word in $\omega,\eta$ with the monomial in
$a,b$ obtained by $\omega\mapsto a$, $\eta\mapsto b$, and for $n\in\widehat T(V)$ let $\chi_n\colon\mathrm{Sh}\to\Q$
send a word to its coefficient in $n$.  For a word $\mathbf x=x_1\cdots x_m$,
$\Delta(\mathbf x)=\prod_i(x_i\otimes1+1\otimes x_i)=\sum_{I}\mathbf x_I\otimes\mathbf x_{I^c}$, the sum over the
subsets $I$ of $\{1,\dots,m\}$, with $\mathbf x_I$ the subword on $I$.  So the coefficient of
$\mathbf u\otimes\mathbf v$ in $\Delta(\mathbf x)$ is the coefficient of $\mathbf x$ in $\mathbf u\shuffle\mathbf v$, and
$\chi_n(\mathbf u\shuffle\mathbf v)$ is the coefficient of $\mathbf u\otimes\mathbf v$ in $\Delta(n)$.  Let $\xi$ be a Lie
polynomial in $a,b$.  It is primitive, since $a,b$ are and the commutator of two primitive elements is
primitive; so $\Delta\exp\xi=\exp(\xi\otimes1)\exp(1\otimes\xi)=\exp\xi\otimes\exp\xi$, the two terms commuting,
and $\chi_{\exp\xi}$ is a homomorphism of rings.  Take $\xi=\xi(x)$ as before
Lemma~\ref{lem:50.14}, $x\in\Q^5$.  The coefficients of the words of length at most three in
$\exp\xi(x)$ involve only the terms $\xi^k/k!$ with $k\le3$, so they are those of
Lemma~\ref{lem:50.14}(i).  If $Q(\omega,\eta,\eta\omega,\eta\omega\omega,\eta\omega\eta)=0$, applying
$\chi_{\exp\xi(x)}$ gives $Q(\varphi(x))=0$ for every $x\in\Q^5$, with $\varphi$ the polynomial
automorphism of Lemma~\ref{lem:50.14}(i); so $Q\circ\varphi=0$ and $Q=0$.
\end{proof}

\subsection{Functional independence}
\label{sec:51.2}

Let $D$ be a residue disc of $E$ with $\bar x\neq\bar0$, $\cO(D)$ the ring of rigid analytic functions on
$D$, given by power series in a parameter $t$ of $D$ convergent on the open unit disc, an integral
domain, and $\cM$ its field of fractions.

\begin{lemma}\label{lem:51.4}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\partial=d/\omega$ is a derivation of $\cO(D)$, and its field of constants in $\cM$ is $\Cp$.
\item Restriction to $D$ embeds $\Cp(E)$ into $\cM$ as a differential subfield, with
  $\partial X=Y$ and $\partial Y=f'(X)/2$.
\item If $c_1,c_2\in\Cp$ and $c_1+c_2X\in\partial\Cp(E)$, then $c_1=c_2=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The differential $\omega$ is a constant multiple of an invariant differential of the smooth model,
which reduces to a nowhere vanishing differential on the reduction.  So in a parameter $t$ of $D$,
$\omega=g(t)\,dt$ with $g$ a nonzero constant times a power series with integral coefficients and unit
constant term; such a power series has no zero on the open disc and its inverse has integral
coefficients, so $g$ is a unit of $\cO(D)$ and $\partial F=F'/g$ maps $\cO(D)$ to itself.  The field $\cM$
embeds into the field of Laurent series $\Cp((t))$, where an element with zero derivative is constant.

(b) The functions $X$ and $Y$ are regular on $U$, hence have no pole on $D$ and are rigid analytic on
it.  A nonzero regular function on $U$ has finitely many zeros, while $D$ is infinite, so restriction
$\Cp[U]\to\cO(D)$ is an injective homomorphism of domains and extends to $\Cp(E)\to\cM$.  From
$dX=Y\omega$ and $2Y\,dY=f'(X)\,dX$ we get $\partial X=Y$ and $\partial Y=f'(X)/2$.

(c) If $c_1+c_2X=\partial F$ with $F\in\Cp(E)$, then $dF=c_1\omega+c_2\eta$ as rational differentials on $E$.
The right side has no pole outside $0$ and a pole of order at most two at $0$.  A pole of $F$ of order
$m\ge1$ at a point gives a pole of $dF$ of order $m+1$ there; so $F$ is regular outside $0$ and has at
most a simple pole at $0$.  On a curve of genus one such a function is constant, by the Riemann--Roch
theorem.  Then $c_1\omega+c_2X\omega=0$, and since $X$ is not constant, $c_1=c_2=0$.
\end{proof}

\begin{lemma}\label{lem:51.5}
Let $(\cM,\partial)$ be a differential field of characteristic $0$ with field of constants $C$, let
$\mathcal L\subset\cM$ be a differential subfield containing $C$, and let $u_1,\dots,u_m\in\mathcal L$ be such that
$\sum_ic_iu_i\in\partial\mathcal L$ with $c_i\in C$ forces $c_1=\dots=c_m=0$.  Let $(F_{\mathbf w})$ be elements of
$\cM$ indexed by the words in the letters $1,\dots,m$, with $F_\varnothing=1$ and $\partial F_{\mathbf wi}=
F_{\mathbf w}u_i$.  Then the $F_{\mathbf w}$ are linearly independent over $\mathcal L$.
\end{lemma}

\begin{proof}
Suppose not.  Among the nontrivial relations $\sum_{\mathbf w}a_{\mathbf w}F_{\mathbf w}=0$, with $a_{\mathbf w}\in\mathcal L$
almost all zero, choose one whose top length $l=\max\{|\mathbf w|:a_{\mathbf w}\neq0\}$ is minimal, and among
those one with the fewest nonzero coefficients in length $l$.  Then $l\ge1$, because $F_\varnothing=1$.
Divide by one coefficient to get $a_{\mathbf w_0}=1$ for a word $\mathbf w_0=\mathbf v_0i_0$ of length $l$.
Applying $\partial$ gives
\[
  \sum_{\mathbf w}(\partial a_{\mathbf w})F_{\mathbf w}+\sum_{\mathbf v}\Bigl(\sum_ia_{\mathbf vi}u_i\Bigr)F_{\mathbf v}=0,
\]
a relation with coefficients in $\mathcal L$ whose coefficients in length $l$ are the $\partial a_{\mathbf w}$, with
$\partial a_{\mathbf w_0}=0$.  It has top length less than $l$, or top length $l$ and fewer nonzero
coefficients in length $l$; by the choice of the first relation it is trivial.  So $\partial a_{\mathbf w}=0$
for $|\mathbf w|=l$, that is $a_{\mathbf w}=:c_{\mathbf w}\in C$, and the coefficient of $F_{\mathbf v_0}$ gives
$\partial a_{\mathbf v_0}+\sum_ic_{\mathbf v_0i}u_i=0$.  Hence $\sum_ic_{\mathbf v_0i}u_i\in\partial\mathcal L$, and the hypothesis
gives $c_{\mathbf v_0i}=0$ for all $i$, against $c_{\mathbf v_0i_0}=1$.
\end{proof}

In this form the lemma is \cite[Theorem~1]{DDMS11}, with the letters added on the left there.

\begin{theorem}\label{thm:51.6}
Let $p$ be an odd prime, $E$ an elliptic curve over $k_0$ with good reduction at the place of
$k_0\hookrightarrow\Cp$, given by $Y^2=f(X)$, and $T\in E[2]\smallsetminus\{0\}$.  On every residue
disc $D$ of $E$ that does not contain $0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the restrictions of all the functions $I_{\mathbf w}$, for all words $\mathbf w$, are linearly
  independent over $\Cp(E)$;
\item the restrictions of $I_\omega$, $I_\eta$, $I_{\eta\omega}$, $D_\omega$ and $D_\eta$ are algebraically
  independent over $\Cp(E)$.
\end{enumerate}
\end{theorem}

No hypothesis on complex multiplication or on the reduction type beyond good reduction is used, and the
proof does not use that $E$ is defined over $k_0$.

\begin{proof}
(a) By~\ref{item:(C2)-2} the $I_{\mathbf w}$ restrict to elements of $\cO(D)$, and $\partial I_{\mathbf w\omega}=I_{\mathbf w}$,
$\partial I_{\mathbf w\eta}=XI_{\mathbf w}$ there.  Apply Lemma~\ref{lem:51.5} with $\mathcal L=\Cp(E)$, $C=\Cp$
(Lemma~\ref{lem:51.4}(a),(b)), $u_1=1$ and $u_2=X$; its hypothesis is
Lemma~\ref{lem:51.4}(c).

(b) Let $\Phi\colon\Cp(E)\otimes_\Q\mathrm{Sh}\to\cM$ be the $\Cp(E)$-linear map with
$\Phi(1\otimes\mathbf w)=I_{\mathbf w}|_D$.  By Lemma~\ref{lem:51.2} it is a homomorphism of
$\Cp(E)$-algebras, and by~(a) it is injective, the elements $1\otimes\mathbf w$ forming a $\Cp(E)$-basis.  By
Lemma~\ref{lem:51.3} the $\Q$-algebra homomorphism $\Q[y_1,\dots,y_5]\to\mathrm{Sh}$ sending the $y_i$
to $\omega,\eta,\eta\omega,\eta\omega\omega,\eta\omega\eta$ is injective, and it stays injective after the flat
extension of scalars to $\Cp(E)$.  Composing with $\Phi$, the map $\Cp(E)[y_1,\dots,y_5]\to\cM$ sending the
$y_i$ to the five functions is injective.
\end{proof}

Since a residue disc is an open disc, Theorem~\ref{thm:51.6}(b) gives algebraic independence at all
points outside a countable set.  We use the following form of Strassmann's theorem.

\begin{lemma}\label{lem:51.7}
Let $g=\sum_{q\ge0}g_qy^q\in\Cp[[y]]$ be a nonzero power series converging on the open unit disc of $\Cp$.  Then
$g$ has finitely many zeros in each disc $|y|_p\le\rho$ with $0<\rho<1$, and countably many zeros on the open
unit disc.
\end{lemma}

\begin{proof}
Let $0<\rho<1$ and choose $\pi\in\Cp$ with $\rho\le|\pi|_p<1$.  The series $h(y)=g(\pi y)=\sum_qh_qy^q$, with
$h_q=g_q\pi^q$, is nonzero, and $h_q\to0$ because $g$ converges at $\pi$.  Let $N$ be the largest index with
$|h_N|_p=\max_q|h_q|_p$.  We show by induction on $N$ that such an $h$ has at most $N$ zeros in $|y|_p\le1$,
which gives the first assertion.  If $N=0$, then $|h_0|_p>|h_qy^q|_p$ for $q\ge1$ and $|y|_p\le1$, so
$|h(y)|_p=|h_0|_p\neq0$.  Let $N\ge1$ and let $h(\alpha)=0$ with $|\alpha|_p\le1$.  Then
$h(y)=h(y)-h(\alpha)=\sum_qh_q(y^q-\alpha^q)=(y-\alpha)h_1(y)$ with $h_1(y)=\sum_jb_jy^j$,
$b_j=\sum_{q>j}h_q\alpha^{q-1-j}$, the rearrangement being legitimate because the double series converges
absolutely for $|y|_p\le1$.  We have $|b_j|_p\le\max_{q>j}|h_q|_p$, so $b_j\to0$, $|b_j|_p\le|h_N|_p$ for all $j$ and
$|b_j|_p<|h_N|_p$ for $j\ge N$; and $|b_{N-1}|_p=|h_N|_p$, since $|h_q\alpha^{q-N}|_p<|h_N|_p$ for $q>N$.  So the
largest index of a coefficient of $h_1$ of maximal absolute value is $N-1$, and by induction $h_1$ has at most
$N-1$ zeros in $|y|_p\le1$; the zeros of $h$ there are $\alpha$ and those of $h_1$.  Finally the open unit disc is
the union of the discs $|y|_p\le p^{-1/k}$, $k\ge1$.
\end{proof}

\begin{corollary}\label{cor:51.8}
Let $p$, $E$ and $T$ be as in Theorem~\textup{\ref{thm:51.6}}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every countable subfield $F_0\subset\Cp$ there is a countable set $\Sigma\subset U(\Cp)$ such that for every
  $P\in U(\Cp)$ outside $\Sigma$ and outside the residue disc of $0$, the five numbers $I_\omega(P)$, $I_\eta(P)$,
  $I_{\eta\omega}(P)$, $D_\omega(P)$, $D_\eta(P)$ are algebraically independent over $F_0$.
\item Suppose moreover that $E$ has no complex multiplication and good supersingular reduction at the place of
  $k_0\hookrightarrow\Cp$, and let $z\in\Cp^{16}$ be the crystalline frame of $E$ of \S\textup{\ref{sec:1.1}} for
  the de Rham basis $(\omega,\eta)$.  Let $\Sigma$ be the set of~\textup{(a)} for $F_0=k_0(z)$.  Then for every
  $P\in U(\Cp)$ outside $\Sigma$ and outside the residue disc of $0$,
  \[
    \trdeg_{k_0}k_0\bigl(z,\ I_\omega(P),\ I_\eta(P),\ I_{\eta\omega}(P),\ D_\omega(P),\ D_\eta(P)\bigr)=8 .
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The set of nonzero polynomials $Q\in F_0[y_1,\dots,y_5]$ is countable, and so is the set of residue discs,
which is indexed by $E(\Fpbar)$.  For such $Q$ and a residue disc $D$ not containing $0$, let $g_{Q,D}$ be the
restriction of $Q(I_\omega,I_\eta,I_{\eta\omega},D_\omega,D_\eta)$ to $D$.  By~\ref{item:(C2)-2} it is a power series in a
parameter $t$ of $D$ converging on the open unit disc, and it is not zero, by
Theorem~\ref{thm:51.6}(b), as $F_0\subset\Cp\subset\Cp(E)$.  By Lemma~\ref{lem:51.7} its zero set
$\Sigma_{Q,D}\subset D$ is countable.  Let $\Sigma$ be the union of the $\Sigma_{Q,D}$.  A point $P\in U(\Cp)$ outside the
residue disc of $0$ lies in some residue disc $D$ not containing $0$; if $P\notin\Sigma$, then
$Q(I_\omega(P),\dots,D_\eta(P))=g_{Q,D}(t(P))\neq0$ for every nonzero $Q$.

(b) The field $F_0=k_0(z)$ is countable, $k_0$ being countable.  By~(a) the five numbers are algebraically independent
over $k_0(z)$, so the transcendence degree is $\trdeg_{k_0}k_0(z)+5$, and $\trdeg_{k_0}k_0(z)=3$ by
Theorem~\ref{thm:B}(a).
\end{proof}

Since $E(k_0)$ is countable, Corollary~\ref{cor:51.8} gives no information at points of $E(k_0)$.

\subsection{Rational points}
\label{sec:51.3}

Let $E$ be an elliptic curve over $\Q$ without complex multiplication with good supersingular reduction at
the odd prime $p$, and take the Weierstrass model, the functions $X,Y$, the differential $\omega=dX/Y$,
the frame $z\in\Cp^{16}$, the universal vector extension $E^\nat$ and its logarithm as in
\S\S\ref{sec:40.1}--\ref{sec:40.2}.  Then $Y^2=f(X)$ with $f$ a cubic without repeated
roots, and we put $\eta=X\omega$, which is the negative of the second basis vector of
\S\ref{sec:40.2}; the frame $z$ in the basis $(\omega,X\omega)$ differs from that of
\S\ref{sec:40.2} by conjugation with $\mathrm{diag}(1,-1)$, so the field $\Qbar(z)$ is the same.  We use
the functions $I_{\mathbf w}$ of Definition~\ref{def:51.1} for this model and a point
$T\in E[2]\smallsetminus\{0\}$.

We also use functoriality of Coleman integration for morphisms of curves.
\begin{enumerate}[label=(C\arabic*),start=3]
\item\label{item:(C3)} Let $\psi\colon U'\to U''$ be a morphism between Zariski open subsets of $E$.  Then
  $\psi^*\cA_n(U'')\subset\cA_n(U')$ for every $n$, and $d(\psi^*F)=\psi^*dF$
  \cite[2.5.4 Lemma, p.~251, and 2.6.5 Proposition, p.~253]{CdS88}.  Property~\ref{item:(C1)-2} holds with
  $U$ replaced by any Zariski open subset of $E$ \cite[3.1, p.~255]{CdS88}.
\end{enumerate}

\begin{lemma}\label{lem:51.9}
Let $A$ be a field of characteristic $0$ and let $E$ be given over $A$ by $Y^2=f(X)$, with $f$ a cubic
without repeated roots.  Every regular differential $\theta$ on $U$ over $A$ can be written as
$\theta=c_\omega\,\omega+c_\eta\,\eta+d\varphi$ with $c_\omega,c_\eta\in A$ and $\varphi\in A[U]$.
\end{lemma}

\begin{proof}
The ring $A[U]=A[X,Y]/(Y^2-f(X))$ has the $A$-basis $X^i$, $X^iY$ ($i\ge0$), and $\omega$ is regular and
nowhere zero on $U$, so $\theta=(\alpha(X)+\beta(X)Y)\,\omega$ with polynomials $\alpha,\beta$.  From $dX=Y\omega$ and
$dY=\tfrac12f'(X)\,\omega$ we get $d(X^{i+1})=(i+1)X^iY\omega$ and
$d(X^iY)=\bigl(iX^{i-1}f(X)+\tfrac12X^if'(X)\bigr)\omega$.  The first identity shows that $\beta(X)Y\omega$ is
exact.  In the second, the polynomial in brackets has degree $i+2$ and leading coefficient
$(i+\tfrac32)$ times that of $f$, which is not zero; so by induction on the degree, $\alpha(X)\omega$ is congruent
modulo $d\,A[U]$ to a combination of $\omega$ and $X\omega=\eta$.
\end{proof}

\begin{lemma}\label{lem:51.10}
Let $H$ be a commutative algebraic group over a field $A$ of characteristic $0$, with group law $\mathrm{add}$, and let
$\tilde\upsilon$ be an invariant differential on $H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathrm{add}^*\tilde\upsilon=\pr_1^*\tilde\upsilon+\pr_2^*\tilde\upsilon$ on $H\times H$.
\item For morphisms $\beta_1,\beta_2$ from an $A$-scheme to $H$,
  $(\beta_1+\beta_2)^*\tilde\upsilon=\beta_1^*\tilde\upsilon+\beta_2^*\tilde\upsilon$; in particular
  $[n]^*\tilde\upsilon=n\tilde\upsilon$ for every integer $n\ge1$.
\item If $H$ is a vector group, then $\tilde\upsilon=d\upsilon_0$ for the linear form $\upsilon_0$ on $H$ whose value under the
  canonical identification $H=\Lie H$ is the value of $\tilde\upsilon$ at the identity.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\Upsilon=\mathrm{add}^*\tilde\upsilon-\pr_1^*\tilde\upsilon-\pr_2^*\tilde\upsilon$.  Since
$\Omega^1_{H\times H}=\pr_1^*\Omega^1_H\oplus\pr_2^*\Omega^1_H$, $\Upsilon$ is zero if its restrictions to all slices
$H\times\{y\}$ and $\{x\}\times H$, for points $x,y$ over extension fields of $A$, are zero.  On $H\times\{y\}$ the
map $\mathrm{add}$ is the translation $\tau_y$, and the restriction of $\Upsilon$ is $\tau_y^*\tilde\upsilon-\tilde\upsilon=0$ by
invariance; the other slices are the same.  (ii) $\beta_1+\beta_2=\mathrm{add}\circ(\beta_1,\beta_2)$, so (i) gives the first
assertion, and the second follows by induction from $[n]=[n-1]+\mathrm{id}$.  (iii) In a linear coordinate $v$ on
$H\cong\Ga^r$ the invariant differentials are the constant combinations of the $dv_i$, and such a form is the
differential of the linear form with the same value at $0$.
\end{proof}

\begin{lemma}\label{lem:51.11}
Let $K\subset\Cp$ be a finite extension of $\Qp$, with ring of integers $\cO_K$, a uniformizer $\pi_K$ and
residue field $k$.  Let $(A,\mathfrak m)$ be a Noetherian local $\cO_K$-algebra whose residue field is $k$
through the structure map, let $t_1,\dots,t_r\in\mathfrak m$ with $\mathfrak m=(\pi_K,t_1,\dots,t_r)$, and let
$\hat A$ be the $\mathfrak m$-adic completion of $A$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a unique continuous $\cO_K$-algebra homomorphism $\kappa\colon\cO_K[[T_1,\dots,T_r]]\to\hat A$
  with $\kappa(T_i)=t_i$, and it is surjective.  It is an isomorphism if there is a local
  $\cO_K$-algebra homomorphism $\lambda\colon A\to\cO_K[[T]]$ with $\lambda(t_i)=T_i$ for all $i$, and also if
  $\dim A\ge r+1$.
\item Suppose that $\kappa$ is an isomorphism, and for $g\in A$ let $\hat g\in\cO_K[[T]]$ be the
  preimage of the image of $g$ in $\hat A$, the \emph{expansion} of $g$.  Let $\cO$ be $\cO_L$ for a finite
  extension $L\subset\Cp$ of $K$, or $\cO_{\Cp}$, with maximal ideal $\mathfrak m_\cO$.  For every
  $a\in\mathfrak m_\cO^r$ the map $g\mapsto\hat g(a)$ is a local $\cO_K$-algebra homomorphism $A\to\cO$, and every
  local $\cO_K$-algebra homomorphism $\varphi\colon A\to\cO$ is of this form for exactly one $a$, namely
  $a=(\varphi(t_i))_i$.
\item Let $\cX$ be a locally Noetherian $\cO_K$-scheme, $\bar x$ a point of its special fibre with
  residue field $k$, and $A=\cO_{\cX,\bar x}$.  For $\cO$ as in~\textup{(b)}, the $\cO_K$-morphisms
  $Q\colon\Spec\cO\to\cX$ that map the closed point to $\bar x$ correspond bijectively to the local
  $\cO_K$-algebra homomorphisms $\varphi_Q\colon A\to\cO$, and $g(Q)=\varphi_Q(g)$ for every function $g$ regular
  near $\bar x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The ring $\hat A$ is a Noetherian local ring with maximal ideal $\hat{\mathfrak m}=\mathfrak m\hat A
=(\pi_K,t_1,\dots,t_r)\hat A$, complete and separated for the $\hat{\mathfrak m}$-adic topology, and
$\hat A/\hat{\mathfrak m}^n=A/\mathfrak m^n$.  For $f=\sum_Ic_IT^I$ put $\kappa(f)=\sum_Ic_It^I$; the series converges, since
$c_It^I\in\hat{\mathfrak m}^{|I|}$.  This is an $\cO_K$-algebra homomorphism with
$\kappa\bigl((\pi_K,T)^n\bigr)\subset\hat{\mathfrak m}^n$, so it is continuous, and it is the only continuous one with
$\kappa(T_i)=t_i$, because $\cO_K[T]$ is dense in $\cO_K[[T]]$.

\emph{Surjectivity.}  Fix a set $S\subset\cO_K$ of representatives of $k$.  Every $g\in A$ is congruent
modulo $\mathfrak m^n$, for every $n$, to a polynomial in $\pi_K,t_1,\dots,t_r$ with coefficients in $S$: for $n=1$
because $A/\mathfrak m=k$ through $\cO_K$; and if $g\equiv h$ modulo $\mathfrak m^n$, then $g-h=\sum_\mu\mu\, b_\mu$, the
sum over the monomials $\mu$ of degree $n$ in $\pi_K,t_1,\dots,t_r$, with $b_\mu\in A$, and choosing $s_\mu\in S$
with $b_\mu\equiv s_\mu$ modulo $\mathfrak m$ gives $g\equiv h+\sum_\mu s_\mu\mu$ modulo $\mathfrak m^{n+1}$.  Hence the image of
$\kappa$ meets every class of $\hat A/\hat{\mathfrak m}^n=A/\mathfrak m^n$, so it is dense.  The ring $\cO_K[[T]]$ is the
inverse limit of the finite rings $\cO_K[[T]]/(\pi_K,T)^n$, hence compact; so the image of $\kappa$ is compact,
hence closed in the Hausdorff space $\hat A$.  Being dense and closed, it is $\hat A$.

\emph{Injectivity.}  First let $\lambda$ be given.  Since $\lambda$ is local, $\lambda(\mathfrak m^n)\subset(\pi_K,T)^n$, so $\lambda$
extends to a continuous homomorphism $\hat\lambda\colon\hat A\to\cO_K[[T]]$.  Then $\hat\lambda\circ\kappa$ is a continuous
$\cO_K$-algebra endomorphism of $\cO_K[[T]]$ fixing every $T_i$, so it is the identity, and $\kappa$ is injective.
Next let $\dim A\ge r+1$.  Then $\dim\hat A=\dim A\ge r+1$ \cite[Tag~07NV]{Stacks}, while
$\dim\cO_K[[T]]\le r+1$, its maximal ideal $(\pi_K,T_1,\dots,T_r)$ having $r+1$ generators
\cite[Tag~00KQ]{Stacks}.  If the kernel $J$ of $\kappa$ were nonzero, every prime $\mathfrak q\supset J$ would
be nonzero, $\cO_K[[T]]$ being a domain, so a chain of primes of $\cO_K[[T]]/\mathfrak q$ would lengthen by
$0\subsetneq\mathfrak q$; then $\dim\hat A=\dim\cO_K[[T]]/J\le r$, a contradiction.

(b) Let $a\in\mathfrak m_\cO^r$ and $c=\max(|\pi_K|_p,|a_1|_p,\dots,|a_r|_p)<1$.  For $f=\sum_Ic_IT^I\in\cO_K[[T]]$ the terms
satisfy $|c_Ia^I|_p\le c^{|I|}$, so $f(a)$ converges in the complete ring $\cO$; evaluation at $a$ is an
$\cO_K$-algebra homomorphism $\mathrm{ev}_a$ with $|\mathrm{ev}_a(f)|_p\le c^n$ for $f\in(\pi_K,T)^n$, hence continuous.
Composing $A\to\hat A\xrightarrow{\kappa^{-1}}\cO_K[[T]]\xrightarrow{\mathrm{ev}_a}\cO$ gives $g\mapsto\hat g(a)$, a homomorphism
mapping $\mathfrak m=(\pi_K,t)$ into $\mathfrak m_\cO$, and $t_i\mapsto a_i$.  Conversely let $\varphi\colon A\to\cO$ be local and
$a=(\varphi(t_i))_i\in\mathfrak m_\cO^r$, with $c$ as before.  The ideal $\mathfrak m^n$ is generated by the monomials of
degree $n$ in $\pi_K,t_1,\dots,t_r$, so $|\varphi(\mathfrak m^n)|_p\le c^n$; thus $\varphi$ extends to a continuous homomorphism
$\hat\varphi\colon\hat A\to\cO$.  The continuous homomorphisms $\hat\varphi\circ\kappa$ and $\mathrm{ev}_a$ agree on $\cO_K[T]$, which
is dense, so they are equal, and $\varphi(g)=\hat\varphi(\kappa(\hat g))=\hat g(a)$.  The point $a$ is determined by $\varphi$,
being $(\varphi(t_i))_i$.

(c) The ring $\cO$ is a valuation ring of rank one, so $\Spec\cO$ has two points, the closed point and the
generic point.  Let $Q$ map the closed point to $\bar x$.  The closed point lies in the closure of the
generic point, so $\bar x$ lies in the closure of the image of the generic point, and that image lies in every open set containing $\bar x$.  So
$Q$ factors through an affine open $\Spec B\ni\bar x$; the homomorphism $B\to\cO$ pulls $\mathfrak m_\cO$ back to the
prime $\mathfrak p_{\bar x}$ of $\bar x$, hence maps $B\smallsetminus\mathfrak p_{\bar x}$ to units and factors uniquely through a
local homomorphism $\varphi_Q\colon B_{\mathfrak p_{\bar x}}=A\to\cO$, independent of the choice of $B$.  Conversely a local
homomorphism $A\to\cO$ gives $\Spec\cO\to\Spec A\to\cX$, which maps the closed point to $\bar x$.  The two
constructions are inverse to each other, and $g(Q)=\varphi_Q(g)$ by definition of the value of $g$ at $Q$.
\end{proof}

\begin{lemma}\label{lem:51.12}
Let $\cH$ be a smooth commutative group scheme over $\Zp$ of relative dimension $r$, with generic fibre
$H$, and let $x=(x_1,\dots,x_r)$ be functions on a neighbourhood of the identity section, vanishing on
it, whose differentials form a basis of the cotangent space of the special fibre at its identity $\bar0_\cH$.
The completed local ring of $\cH$ at $\bar0_\cH$ is then $\Zp[[x]]$, and the group law is a commutative
formal group law $\Gamma\in\Zp[[x,y]]^r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a unique $\log_\Gamma\in\Qp[[x]]^r$ with $\log_\Gamma\equiv x$ modulo terms of degree two and
  $\log_\Gamma(\Gamma(x,y))=\log_\Gamma(x)+\log_\Gamma(y)$.  Its partial derivatives $\partial\log_{\Gamma,i}/\partial x_j$ lie in
  $\Zp[[x]]$.  For every linear form $\upsilon$ on $\Qp^r$, $d(\upsilon\circ\log_\Gamma)$ is the expansion at $\bar0_\cH$
  of the invariant differential $\tilde\upsilon$ of $H$ whose value at the identity is $\upsilon$, in the basis
  $dx_1,\dots,dx_r$.
\item The coefficient $c$ of a monomial $x^I$ of degree $|I|\ge1$ in a component of $\log_\Gamma$ satisfies
  $|c|_p\le|I|$.  Hence, for $\sigma_1,\dots,\sigma_r\in t\Zp[[t]]$, each component of $\log_\Gamma(\sigma(t))$ is a
  power series in $\Qp[[t]]$ converging on the open unit disc of $\Cp$, and
  $d(\upsilon\circ\log_\Gamma\circ\sigma)=\sigma^*d(\upsilon\circ\log_\Gamma)$.
\item Let $\log_H$ be the logarithm of \S\textup{\ref{sec:40.1}}, with $\Lie H\otimes\Qp=\Qp^r$ through
  the basis dual to $dx_1,\dots,dx_r$ at the identity.  Then $\log_H(Q)=\log_\Gamma(x(Q))$ for every
  $Q\in\cH(\Zp)$ that reduces to $\bar0_\cH$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The dictionary.}  Let $A=\cO_{\cH,\bar0_\cH}$, with maximal ideal $\mathfrak m$; its residue field is $\F_p$.  The
special fibre $\cH_{\F_p}$ is smooth of relative dimension $r$ over $\F_p$, so its local ring $A/pA$ at the rational
point $\bar0_\cH$ is regular \cite[Tag~056S]{Stacks} of dimension $r$ \cite[Tags~02G2, 02G1 and~0A21]{Stacks}, and its
cotangent space $\bar{\mathfrak m}/\bar{\mathfrak m}^2$ is $\Omega^1_{\cH_{\F_p}/\F_p}\otimes\F_p$
\cite[Tag~0B2E]{Stacks}.  By hypothesis the classes of
$x_1,\dots,x_r$ form a basis of it, so $\bar{\mathfrak m}=(\bar x_1,\dots,\bar x_r)$ by Nakayama's lemma, and
$\mathfrak m=(p,x_1,\dots,x_r)$.  Since $\cH$ is flat over $\Zp$, $p$ is not a zero-divisor of $A$, so
$\dim A=\dim A/pA+1=r+1$ \cite[Tag~00KW]{Stacks}.  By Lemma~\ref{lem:51.11}(a) the completed local ring
of $\cH$ at $\bar0_\cH$ is $\Zp[[x]]$, and by Lemma~\ref{lem:51.11}(b), (c) with $\cO=\Zp$, $Q\mapsto x(Q)$ is a
bijection from the points of $\cH(\Zp)$ reducing to $\bar0_\cH$ onto $(p\Zp)^r$, with $g(Q)=\hat g(x(Q))$ for $g$
regular near $\bar0_\cH$.  The same argument applies to the smooth group schemes $\cH\times\cH$ and
$\cH\times\cH\times\cH$ at $(\bar0_\cH,\bar0_\cH)$ and $(\bar0_\cH,\bar0_\cH,\bar0_\cH)$, with the coordinates
$x\otimes1,1\otimes x$ and their analogues, since $\Omega^1$ of a product is the sum of the pull-backs; their
completed local rings are $\Zp[[x,y]]$ and $\Zp[[x,y,w]]$.  The addition maps $(\bar0_\cH,\bar0_\cH)$ to
$\bar0_\cH$, so it induces a continuous local homomorphism $\Zp[[x]]\to\Zp[[x,y]]$; let $\Gamma_i(x,y)$ be the image
of $x_i$.  The identities $\mathrm{add}\circ(\mathrm{id},0)=\mathrm{id}$, associativity and commutativity of the
addition become, on completed local rings, $\Gamma(x,0)=x=\Gamma(0,x)$, $\Gamma(\Gamma(x,y),w)=\Gamma(x,\Gamma(y,w))$ and
$\Gamma(x,y)=\Gamma(y,x)$; for the first, the morphism $(\mathrm{id},0)\colon\cH\to\cH\times\cH$ induces the continuous
homomorphism $\Zp[[x,y]]\to\Zp[[x]]$ with $x\mapsto x$ and $y\mapsto0$, because the $x_i$ vanish on the identity
section.  So $\Gamma$ is a commutative formal group law over $\Zp$.  Finally, the points of $\cH(\Zp)$ reducing to
$\bar0_\cH$ form a subgroup, reduction being a homomorphism, and for two of them, $Q_1$ and $Q_2$,
Lemma~\ref{lem:51.11}(b), (c) for $\cH\times\cH$ at $(\bar0_\cH,\bar0_\cH)$, applied to the point $(Q_1,Q_2)$ and
to $g=\mathrm{add}^*x_i$, gives
$x(Q_1+Q_2)=\Gamma(x(Q_1),x(Q_2))$.

(i) By \cite[Proposition~1.1 and its proof, pp.~216--217]{Hon70}, the invariant differentials of $\Gamma$ over $\Zp$ form a free
$\Zp$-module with a basis $\omega_i=\sum_j\psi_{ij}(x)\,dx_j$, where $(\psi_{ij})$ is the inverse of the matrix
$(\partial\Gamma_i/\partial x_j(0,x))$, so that $\psi_{ij}\in\Zp[[x]]$ and $(\psi_{ij}(0))$ is the identity matrix; and an invariant
differential is determined by its value at $0$.  The same matrix gives the basis over $\Qp$.  By
\cite[Theorem~1, p.~218]{Hon70} there is $\log_\Gamma\in\Qp[[x]]^r$ with $d\log_{\Gamma,i}=\omega_i$,
$\log_\Gamma\equiv x$ modulo degree two, and $\Gamma(x,y)=\log_\Gamma^{-1}(\log_\Gamma(x)+\log_\Gamma(y))$; it is unique with these
properties \cite[p.~219, after Lemma~1.5]{Hon70}.  So $\partial\log_{\Gamma,i}/\partial x_j=\psi_{ij}\in\Zp[[x]]$.  The
invariant differential $\tilde\upsilon$ satisfies $\mathrm{add}^*\tilde\upsilon=\pr_1^*\tilde\upsilon+\pr_2^*\tilde\upsilon$
(Lemma~\ref{lem:51.10}(i)), so its expansion at $\bar0_\cH$
is invariant under the translations $x\mapsto\Gamma(x,t)$, that is, an invariant differential of $\Gamma$ in Honda's
sense; its value at $0$ is $\upsilon=\sum_i\upsilon_i\,dx_i$, which is also the value at $0$ of
$\sum_i\upsilon_i\omega_i=d(\upsilon\circ\log_\Gamma)$.  So the two agree.

(ii) If $I_j\ge1$, the coefficient of $x^{I-e_j}$ in $\partial\log_{\Gamma,i}/\partial x_j\in\Zp[[x]]$ is $I_jc$, so
$|c|_p\le|I_j|_p^{-1}\le I_j\le|I|$.  The power series $\sigma^I=\prod_j\sigma_j^{I_j}$ has coefficients in $\Zp$ and
only terms of degree at least $|I|$ in $t$.  So the coefficient of $t^q$ in $\log_{\Gamma,i}(\sigma(t))$ is a finite
sum, over $|I|\le q$, of terms of absolute value at most $q$; hence it has absolute value at most $q$, and the
series converges for $|t|_p<1$.  The last identity is the chain rule for formal power series.

(iii) The points $Q\in\cH(\Zp)$ reducing to $\bar0_\cH$ form a subgroup, on which $x$ is a bijection onto
$(p\Zp)^r$ carrying the group law to $\Gamma$.  By the bound in~(ii), the series $\log_\Gamma$ and $\log_\Gamma\circ\Gamma$ converge
absolutely at points of $(p\Zp)^r$ and $(p\Zp)^{2r}$, so the identity $\log_\Gamma(\Gamma(x,y))=\log_\Gamma(x)+\log_\Gamma(y)$ of
power series holds at these points, absolutely convergent ultrametric series being summable in any
order.  So $Q\mapsto\log_\Gamma(x(Q))$ is a homomorphism on this subgroup, and it is the formal logarithm of
\S\ref{sec:40.1}, by the uniqueness in~(i)
(if the formal logarithm of \S\ref{sec:40.1} is written as $\log_{\Gamma'}\circ x'$ in other coordinates
$x'=u(x)$, with $u\in\Zp[[x]]^r$ invertible, then $du(0)^{-1}\circ\log_{\Gamma'}\circ u$ has the two
properties of~(i), so it equals $\log_\Gamma$, and the identifications of $\Lie H\otimes\Qp$ with $\Qp^r$
through $dx$ and $dx'$ differ by $du(0)$).  Given $Q$, choose $N\ge1$ with $NQ$ in the open subgroup
$\mathcal U_0$ of \S\ref{sec:40.1}; then $\log_H(Q)=\log_H(NQ)/N=\log_\Gamma(x(NQ))/N=\log_\Gamma(x(Q))$.
\end{proof}

Let $\cE$ be the Weierstrass model of $E$ over $\Z_{(p)}$ fixed in \S\ref{sec:40.2}, which has good
reduction (its coefficients lie in $\Z_{(p)}$ and its reduction modulo $p$ is nonsingular), $\mathscr U=\cE\smallsetminus\{0\}$, and let $\pi\colon\cE^\nat\to\cE$ be the universal vector extension of
$\cE$ \cite[\S2, pp.~1380--1381]{Col98}, \cite[\S2.2, p.~2]{FM22}, \cite[Ch.~I]{MM74}: a smooth commutative group scheme over $\Z_{(p)}$, an extension of
$\cE$ by a vector group $\mathcal V_0\cong\Ga$, with generic fibre $E^\nat$; its base change to $\Zp$ is the model used
for $\log_{E^\nat}$ in \S\ref{sec:40.1}.  Write $\jmath\colon V_0\to\Lie V_0\subset\Lie E^\nat$ for the canonical
identification of the vector group $V_0=\mathcal V_0\otimes\Q$ with its Lie algebra, so that
$\log_{E^\nat}=\jmath$ on $V_0(K)$ for every finite extension $K$ of $\Qp$ (\S\ref{sec:40.1}).  We use the fixed
embedding $\Qbar\subset\Cp$ to evaluate $\log_{E^\nat}$ at points of $E^\nat(\Qbar)$.

\begin{lemma}\label{lem:51.13}
Let $E$, $p$, $\omega$, $\eta$ and $T$ be as above, let $\upsilon\colon\Lie E^\nat\to\Q$ be a linear form, and let
$\tilde\upsilon$ be the invariant differential on $E^\nat$ whose value at the identity is $\upsilon$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a section $s\colon U\to E^\nat$ of $\pi$ over $U$, defined over $\Q$, that extends to a section
  $\mathscr U\to\cE^\nat$ over $\Z_{(p)}$.  For such an $s$ there are $c_\omega,c_\eta\in\Q$ and $\varphi\in\Q[U]$ with
  $s^*\tilde\upsilon=c_\omega\,\omega+c_\eta\,\eta+d\varphi$.
\item For every $P\in E(\Q)$ of infinite order whose reduction is not the origin,
  \[
    \upsilon\bigl(\log_{E^\nat}s(P)\bigr)=c_\omega I_\omega(P)+c_\eta I_\eta(P)+\varphi(P)-\varphi(T)
    +\tfrac12\,\upsilon\bigl(\jmath(2s(T))\bigr),
  \]
  and $\upsilon(\jmath(2s(T)))\in\Q(T)$.  Consequently
  $\upsilon(\log_{E^\nat}x)-c_\omega I_\omega(P)-c_\eta I_\eta(P)\in\Qbar$ for every $x\in E^\nat(\Q)$ with $\pi(x)=P$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the section.}  The scheme $\mathscr U$ is affine: it is the complement of the zero section, that is, of
the line at infinity, in the Weierstrass cubic, and so is given by the affine Weierstrass equation over
$\Z_{(p)}$.  Over $\mathscr U$, $\pi$ is a torsor under $\mathcal V_0\cong\Ga$, and torsors under $\Ga$ over an affine
scheme are trivial: their classes form $H^1_{\rm fppf}(\mathscr U,\cO)=H^1(\mathscr U,\cO)$
\cite[Tag~03AJ, Lemma~21.4.3, and Tag~03DW, Proposition~35.9.3]{Stacks}, which is zero
\cite[Tag~01XB, Lemma~30.2.2]{Stacks}.  This gives $s$.  The form $s^*\tilde\upsilon$ is a regular
differential on $U$ over $\Q$, and Lemma~\ref{lem:51.9} gives $c_\omega$, $c_\eta$ and $\varphi$.  This proves~(a).

\emph{Step 2: the two functions.}  Put $\theta=s^*\tilde\upsilon$ and $I_\theta=c_\omega I_\omega+c_\eta I_\eta+\varphi-\varphi(T)$.  Then
$I_\theta\in\cA_1(U)$, $dI_\theta=\theta$ and $I_\theta(T)=0$.  For $Q\in U(\Qbar)$ put $\Psi(Q)=\upsilon(\log_{E^\nat}s(Q))$ and
$\Xi(Q)=\Psi(Q)-I_\theta(Q)$.

\emph{Step 3: multiplication by $n$.}  Let $n\ge2$ be an integer prime to $p$ and $U_n=E\smallsetminus E[n]$, so
that $[n]$ maps $U_n$ to $U$.  The morphism $v_n=s\circ[n]-[n]\circ s\colon U_n\to E^\nat$ satisfies
$\pi\circ v_n=0$, so it takes values in $V_0$, and $r_n=\upsilon\circ\jmath\circ v_n$ lies in $\Q[U_n]$.  For
$Q\in U_n(\Qbar)$, since $\log_{E^\nat}$ is a homomorphism and is $\jmath$ on $V_0$,
\[
  \Psi(nQ)=n\,\Psi(Q)+r_n(Q).
\]
By Lemma~\ref{lem:51.10}(ii), (iii),
$[n]^*\theta=(s\circ[n])^*\tilde\upsilon=([n]\circ s)^*\tilde\upsilon+v_n^*\tilde\upsilon
=s^*[n]^*\tilde\upsilon+d(\upsilon\circ\jmath\circ v_n)=n\theta+dr_n$ on $U_n$.  By~\ref{item:(C3)}, applied to $[n]$
and to the inclusion $U_n\subset U$, and since the regular function $r_n$ lies in $\cA_0(U_n)$, the functions
$[n]^*I_\theta$ and $nI_\theta|_{U_n}+r_n$ lie in $\cA_1(U_n)$, and both have derivative $n\theta+dr_n$; by~\ref{item:(C1)-2} on $U_n$
(see~\ref{item:(C3)}) there is $c_n\in\Cp$ with $I_\theta(nQ)=nI_\theta(Q)+r_n(Q)+c_n$ for all $Q\in U_n(\Cp)$.  Hence
\[
  \Xi(nQ)=n\,\Xi(Q)-c_n\qquad(Q\in U_n(\Qbar)).
\]

\emph{Step 4: $\Xi$ is constant on the rational points of a residue disc.}  Let $P\in E(\Q)$ with reduction $\bar P\neq\bar0$, and let $D$ be the residue disc of $\bar P$.  Write
$F(x_E,y_E)=y_E^2+a_1x_Ey_E+a_3y_E-x_E^3-a_2x_E^2-a_4x_E-a_6$, with $a_i\in\Z_{(p)}$, for the integral
Weierstrass equation of \S\ref{sec:40.2}, whose reduction modulo $p$ is nonsingular (this is the
good reduction of the model).  A point $Q\in E(\Cp)\smallsetminus\{0\}$ with
$x_E(Q)$ or $y_E(Q)$ outside $\cO_{\Cp}$ reduces to $\bar0$: with $\operatorname{ord}_p$ the valuation of $\Cp$ with $\operatorname{ord}_p(p)=1$, if $\operatorname{ord}_p(y_E(Q))<0\le \operatorname{ord}_p(x_E(Q))$, the term
$y_E^2$ of $F$ has smaller valuation than all the others, which is impossible; if $\operatorname{ord}_p(x_E(Q))<0$, then
$\operatorname{ord}_p(y_E(Q))\ge \operatorname{ord}_p(x_E(Q))$ would give the left side $y_E^2+a_1x_Ey_E+a_3y_E$ valuation at least
$2\operatorname{ord}_p(x_E(Q))$ and the right side valuation $3\operatorname{ord}_p(x_E(Q))$; so $\operatorname{ord}_p(y_E(Q))<\min(0,\operatorname{ord}_p(x_E(Q)))$, and
$Q=(x_E(Q)/y_E(Q):1:1/y_E(Q))$ reduces to $(0:1:0)$.  Hence $D$ is the set of points of $\mathscr U(\cO_{\Cp})$
whose closed point maps to $\bar P$, and $P\in\mathscr U(\Z_{(p)})$; put $\alpha=x_E(P)$, $\beta=y_E(P)$ and
$u=x_E-\alpha$, $v=y_E-\beta$.  Then $F(\alpha+u,\beta+v)=F_x u+F_y v+G(u,v)$, where
$F_x=\partial F/\partial x_E(P)$ and $F_y=\partial F/\partial y_E(P)=(2y_E+a_1x_E+a_3)(P)$ lie in $\Z_{(p)}$ and
$G\in\Z_{(p)}[u,v]$ has only monomials of degree at least two.  The reduction of the model is
nonsingular, so $F_x$ and $F_y$ are not both in $p\Z_{(p)}$.  If $F_y$ is a unit put $t_D=u$; otherwise
$F_x$ is a unit, put $t_D=v$, and exchange the roles of $u$ and $v$, and of $F_x$ and $F_y$, below.

Let $A=\Zp[x_E,y_E]_M/(F)$, $M=(p,u,v)$, be the local ring of $\mathscr U\otimes\Zp$ at $\bar P$, with maximal
ideal $\mathfrak m=(p,u,v)A$ and residue field $\F_p$.  In $A$, $F_yv=-F_xu-G(u,v)\in(u)+\mathfrak m^2$, so
$\mathfrak m=(p,t_D)+\mathfrak m^2$ and $\mathfrak m=(p,t_D)$ by Nakayama's lemma; in particular the reduction of $t_D$ is a
uniformizer at $\bar P$.  The map $\Phi(w)=-F_y^{-1}\bigl(F_xt_D+G(t_D,w)\bigr)$ sends $t_D\Zp[[t_D]]$ into itself, and if
$w-w'\in t_D^n\Zp[[t_D]]$ with $n\ge1$, then $\Phi(w)-\Phi(w')\in t_D^{n+1}\Zp[[t_D]]$, since a monomial $u^jv^l$ of $G$
with $l\ge1$ gives $t_D^j(w^l-w'^l)\in t_D^{j+n+l-1}\Zp[[t_D]]$ and $j+l\ge2$.  So the iterates of $\Phi$ from $0$
converge $t_D$-adically to some $w\in t_D\Zp[[t_D]]$ with $w=\Phi(w)$, that is, $F(\alpha+t_D,\beta+w)=0$ (Hensel's lemma
in $\Zp[[t_D]]$).  The homomorphism $\Zp[x_E,y_E]\to\Zp[[t_D]]$ with $x_E\mapsto\alpha+t_D$, $y_E\mapsto\beta+w$ kills $F$, maps
$M$ into $(p,t_D)$, and maps every element $g\notin M$ to a series with unit constant term $g(\alpha,\beta)$; so it
induces a local homomorphism $\lambda\colon A\to\Zp[[t_D]]$ with $\lambda(t_D)=t_D$.  By Lemma~\ref{lem:51.11}(a) the
completed local ring of $\mathscr U\otimes\Zp$ at $\bar P$ is $\Zp[[t_D]]$, and every function $g$ regular on
$\mathscr U$ near $\bar P$ has an expansion $\hat g=\lambda(g)\in\Zp[[t_D]]$.  By Lemma~\ref{lem:51.11}(b), (c) with
$\cO=\cO_{\Cp}$, $Q\mapsto t_D(Q)$ is a bijection from $D$ onto the open unit disc of $\Cp$, with $g(Q)=\hat g(t_D(Q))$
for $Q\in D$; with $\cO=\Zp$, $t_D(Q)\in p\Zp$ for $Q\in D\cap E(\Q)$.  In particular $x_E$ and $y_E$ are, on $D$,
power series in $t_D$ with coefficients in $\Zp$, convergent on the open unit disc, while $t_D$ is a polynomial
in $x_E,y_E$; so $t_D$ is an isomorphism of rigid spaces from $D$ onto the open unit disc
\cite[\S2.1, p.~244]{CdS88}, and the power series of~\ref{item:(C2)-2} on $D$ may be taken in $t_D$.
Let $\sigma=\tau_{-s(P)}\circ s$, where
$\tau_{-s(P)}$ is the translation by the point $-s(P)\in\cE^\nat(\Zp)$; it is a morphism $\mathscr U\otimes\Zp\to
\cE^\nat\otimes\Zp$ with $\sigma(P)=0_{E^\nat}$.  Choose coordinates $x$ as in Lemma~\ref{lem:51.12} for $\cH=\cE^\nat\otimes\Zp$, at the reduction
$\bar0_\cH$ of its identity.  Since $\sigma(P)=0_{E^\nat}$, $\sigma$ maps $\bar P$ to $\bar0_\cH$, so $\sigma^*x_i$ is regular near $\bar P$; let
$\sigma_i(t_D)\in\Zp[[t_D]]$ be its expansion.  Then $\sigma_i(0)=(\sigma^*x_i)(P)=x_i(0_{E^\nat})=0$, since $t_D(P)=0$.  For
$Q\in D\cap E(\Q)$, the point $\sigma(Q)=s(Q)-s(P)\in\cE^\nat(\Zp)$ reduces to $\bar0_\cH$ and has coordinates
$x_i(\sigma(Q))=(\sigma^*x_i)(Q)=\sigma_i(t_D(Q))$ (Lemma~\ref{lem:51.11}(b), (c)), so by
Lemma~\ref{lem:51.12}(iii) and the homomorphism property of $\log_{E^\nat}$,
\[
  \Psi(Q)=\Psi(P)+\upsilon\bigl(\log_\Gamma(\sigma(t_D(Q)))\bigr).
\]
By~\ref{item:(C2)-2}, $I_\theta$ is given on $D$ by a power series $I_{\theta,D}(t_D)$ converging on the open unit disc, with
$dI_{\theta,D}=\theta$ there.  By Lemma~\ref{lem:51.12}(ii), $\Xi_D(t_D)=\Psi(P)+\upsilon(\log_\Gamma(\sigma(t_D)))-I_{\theta,D}(t_D)$
is a power series converging on the open unit disc, and by Lemma~\ref{lem:51.12}(i), (ii) and the
invariance of $\tilde\upsilon$,
$d\bigl(\upsilon\circ\log_\Gamma\circ\sigma\bigr)=\sigma^*\tilde\upsilon=s^*\tau_{-s(P)}^*\tilde\upsilon=s^*\tilde\upsilon=\theta$.
So $d\Xi_D=0$, and $\Xi_D$ is constant, the field being of characteristic $0$.
For $Q\in D\cap E(\Q)$ and $t_0=t_D(Q)\in p\Zp$, the double series $\sum_{I,q}c_I[\sigma^I]_qt_0^q$, where $c_I$
is the coefficient of $x^I$ in a component of $\log_\Gamma$ and $[\sigma^I]_q$ that of $t_D^q$ in $\sigma^I$, has terms
of absolute value at most $|I|\,|t_0|^q$ with $q\ge|I|$, so it may be summed in either order, and
$(\log_\Gamma\circ\sigma)(t_0)=\log_\Gamma(\sigma(t_0))$, as in the proof of
Lemma~\ref{lem:51.12}(iii).  Since
$\Xi(Q)=\Xi_D(t_D(Q))$ for $Q\in D\cap E(\Q)$, $\Xi$ is constant on $D\cap E(\Q)$.

\emph{Step 5: conclusion.}  Let $P$ be as in~(b), put $n=1+2p\ord(\bar P)$, where $\ord(\bar P)$ is the order of $\bar P$ in the finite group
$\cE(\F_p)$.  Then $n$ is odd, prime to $p$ and at least two.  Since $n$ is odd and $T$ has order two,
$T\in U_n$ and $nT=T$; since $P$ has infinite order, $P\in U_n$; and $n\bar P=\bar P$, so $nP\in D\cap E(\Q)$.
Step~3 at $Q=T$ gives $c_n=(n-1)\Xi(T)$; Step~3 at $Q=P$ and Step~4 give
$\Xi(P)=\Xi(nP)=n\Xi(P)-(n-1)\Xi(T)$.  So $\Xi(P)=\Xi(T)$.  Finally $I_\theta(T)=0$, and $2s(T)$ lies over
$2T=0$, so $2s(T)\in V_0(\Q(T))$ and $\Xi(T)=\Psi(T)=\tfrac12\upsilon(\log_{E^\nat}2s(T))
=\tfrac12\upsilon(\jmath(2s(T)))$, which lies in $\Q(T)$ because $\jmath$ and $\upsilon$ are defined over $\Q$.
This is the displayed identity.  If $\pi(x)=P$, then $x-s(P)\in V_0(\Q)$ and
$\upsilon(\log_{E^\nat}x)=\Psi(P)+\upsilon(\jmath(x-s(P)))$, which gives the last assertion.
\end{proof}

\begin{proposition}\label{prop:51.14}
Let $E$, $p$, $z$, $\omega$, $\eta$ and $T$ be as above, and let $P\in E(\Q)$ be a point of infinite order whose
reduction is not the origin.  Put
\[
  t(P)=\trdeg_{\Qbar}\Qbar\bigl(z,\ I_\omega(P),\ I_\eta(P),\ I_{\eta\omega}(P),\ D_\omega(P),\ D_\eta(P)\bigr).
\]
Then $5\le t(P)\le8$.
\end{proposition}

\begin{proof}
\emph{Upper bound.}  The point $z$ lies on $\Rep(\cB)$, a variety of dimension three over $\Q$
(Lemma~\ref{lem:5.1}), so $\trdeg_{\Qbar}\Qbar(z)\le3$, and five further numbers add at most five.

\emph{The numbers of Part~\textup{\ref{part:IX}}.}  Apply Theorem~\ref{thm:G} with $r=1$,
$P_1=P$, a lift $P^\nat\in E^\nat(\Q)$ and marks as in \S\ref{sec:40.3}, which exist.  By its
part~(b), the ideal of the point $(z,q_1,t_1,g_{11})$ over $\Qbar$ is generated by the ideal of $\Rep(\cB)$,
so the ideal of $(z,q_1,t_1)$ is generated by it as well, and
$\trdeg_{\Qbar}\Qbar(z,q_1,t_1)=\dim\Rep(\cB)+2=5$.  Here $L_1=\log_{E^\nat}(P^\nat)$ has the coordinates
$(q_1,t_1)$ in the basis of $\Lie E^\nat$ dual to $(\omega,-\eta)$ (\S\ref{sec:40.2}), so
$q_1=\langle L_1,\omega\rangle$ and $t_1=-\langle L_1,\eta\rangle$ for the duality between $\Lie E^\nat$ and
$H^1_\dR(E)$.  It suffices to show that $q_1=I_\omega(P)$ and that
$t_1\in\Qbar+\Qbar\,I_\omega(P)+\Qbar\,I_\eta(P)$; then $\Qbar(z,q_1,t_1)\subset\Qbar(z,I_\omega(P),I_\eta(P))$ and
$t(P)\ge5$.

\emph{$q_1=I_\omega(P)$.}  Let $\omega_0\in(\Lie E)^\vee$ be the value of $\omega$ at the origin and
$\upsilon_\omega=\omega_0\circ\Lie\pi\colon\Lie E^\nat\to\Q$, a linear form defined over $\Q$.  It vanishes on $\Lie V_0$,
since $\pi$ is zero on $V_0$.  The differential $\omega$ is invariant: the invariant differential of $E$ with
value $\omega_0$ at the origin, divided by the nowhere vanishing $\omega$, is a regular function on the proper
geometrically connected curve $E$, hence the constant $1$.  So $\pi^*\omega$, the pull-back of an invariant
differential by a homomorphism, is an invariant differential on $E^\nat$, with value $\upsilon_\omega$ at the
identity: it is $\tilde\upsilon_\omega$.  For the section $s$ of Lemma~\ref{lem:51.13}(a),
$s^*\tilde\upsilon_\omega=(\pi\circ s)^*\omega=\omega$, so in Lemma~\ref{lem:51.13} for $\upsilon=\upsilon_\omega$ one has
$c_\omega=1$, $c_\eta=0$ and $\varphi$ constant (the pair $(c_\omega,c_\eta)$ is unique by
Lemma~\ref{lem:51.4}(c), and $\varphi$ is then unique up to a constant, which cancels in $\varphi(P)-\varphi(T)$).
As $\jmath(2s(T))\in\Lie V_0$, Lemma~\ref{lem:51.13}(b) gives $\upsilon_\omega(\log_{E^\nat}s(P))=I_\omega(P)$; and
$P^\nat-s(P)\in V_0(\Q)$, so $\upsilon_\omega(L_1)=\upsilon_\omega(\log_{E^\nat}s(P))+\upsilon_\omega(\jmath(P^\nat-s(P)))=I_\omega(P)$.  On the
other hand $q_1$ is the value at $P$ of the logarithm of $E$ normalized by $\omega$ (\S\ref{sec:40.4}), which
is $\omega_0(\log_EP)$ by Lemma~\ref{lem:51.12}(i), (iii) for $\cH=\cE\otimes\Zp$, $\omega$ being the invariant
differential with value $\omega_0$; and the logarithm is natural for the homomorphism $\pi$
(\S\ref{sec:40.1}), also at the non-integral point $P^\nat$, which differs from a point of
$\cE^\nat(\Zp)$ by a vector killed by $\Lie\pi$.  So
$q_1=\omega_0\bigl(\log_E\pi(P^\nat)\bigr)=\omega_0\bigl(\Lie\pi(L_1)\bigr)=\upsilon_\omega(L_1)=I_\omega(P)$.

\emph{$t_1\in\Qbar+\Qbar\,I_\omega(P)+\Qbar\,I_\eta(P)$.}  Let $\upsilon\colon\Lie E^\nat\to\Q$ be the linear form
that takes the coordinate on $\eta^\vee$ in the basis $(\omega^\vee,\eta^\vee)$ of \S\ref{sec:40.2}; it is
defined over $\Q$, and $t_1=\upsilon(L_1)$ with $L_1=\log_{E^\nat}(P^\nat)$ and $P^\nat\in E^\nat(\Q)$ lying over
$P$.  By Lemma~\ref{lem:51.13}(b) there are $c_\omega,c_\eta\in\Q$ with
$t_1-c_\omega I_\omega(P)-c_\eta I_\eta(P)\in\Qbar$.  This proves $t(P)\ge5$.
\end{proof}

\begin{remark}\label{rem:51.15}
The identity $q_1=I_\omega(P)$ is the case $\upsilon=\omega_0\circ\Lie\pi$ of Lemma~\ref{lem:51.13}, in which
$c_\omega=1$, $c_\eta=0$ and the constant term vanishes; it uses no comparison of the functions $I_{\mathbf w}$ with
Coleman's integrals on the affinoid complement of the residue disc of $0$.  For comparison, the restriction of
$\log_\omega$ to that affinoid is a Coleman integral of $\omega$ \cite[Appendix~A, Proposition~A.1, p.~41]{LZZ15}.
The duality between
$\Lie E^\nat$ and $H^1_\dR(E)$ of \S\ref{sec:40.2} is the one given by Coleman's isomorphism
$\nu\mapsto\nu^\nat$ of $H^1_\dR(E)$ onto the invariant differentials of $E^\nat$, under which the class of
$\nu^\nat$ in $H^1_\dR(E^\nat)$ is $\pi^*[\nu]$ \cite[Theorem~2.2(i), p.~1381]{Col98}: both send $\nu$ to the invariant
form with class $\pi^*[\nu]$ \cite[Proposition~2.7]{FM22}, and invariant forms, which are determined by their values at the identity, inject into $H^1_\dR(E^\nat)$
\cite[(2.3) and Proposition~2.7]{FM22}.
For
$\upsilon=\langle\cdot,\eta\rangle$ the class of $s^*\tilde\upsilon$ in $H^1_\dR(U)$ is $s^*\pi^*[\eta]=[\eta]$, so
$c_\omega=0$ and $c_\eta=1$ in Lemma~\ref{lem:51.13}, the pair $(c_\omega,c_\eta)$ being unique by
Lemma~\ref{lem:51.4}(c); and then $t_1=-I_\eta(P)-\beta$ with $\beta\in\Qbar$.
This identification of the duality is used nowhere else.
\end{remark}

\part{Multiplicative reduction and Lubin--Tate logarithms}\label{part:X}\label{part:X-2}

In this part $p$ is a prime and $k_0=\Qbar$ is embedded in $\C$ and in $\Cp$ as in
Section~\ref{sec:1}.  We write $v_p$ for the valuation of $\Cp$ with $v_p(p)=1$, $|\cdot|_p$ for the
absolute value with $|p|_p=p^{-1}$, and $\log_p$ for the $p$-adic logarithm on $\Cp^\times$ with
$\log_pp=0$.  For an elliptic curve with nonintegral $j$-invariant at the place of $k_0$ above $p$ we
write $q$ for its Tate parameter, $E_2,E_4,E_6$ for the normalized Eisenstein series and $\Omega$ for the
scaling of~\eqref{eq:52.1}; these symbols, indexed by the curve, are local to this part.  The series
$E_2$ is the one of Part~\ref{part:II}.  Sections~\ref{sec:53}--\ref{sec:56} use the data, the sizes and
the exponents of the exclusion theorem (Theorem~\ref{thm:3.1}), the scales of
\S\ref{sec:84.1} and the interface (X1)--(X7) of \S\ref{sec:86.0}, with their notation: $k$
is the tensor order, $\ell$ the auxiliary prime, $m=\ell^w$, $N=m^k$, $b=d^k$, and $\alpha_0,\eta,\delta$
are the exponents of \S\ref{sec:3.2}.  In those sections we write $\nu$, not $\delta$, for the
common determinant of the group $\mathsf G$ of \S\ref{sec:55.2}, and sans-serif letters for its
block variables.  The tuple of numbers in Theorem~\ref{thm:52.1} is written $z_{\rm T}$; the letter
$z$ alone keeps its meaning from the rest of the paper only outside this part.

\section{Tate curves}
\label{sec:52}

\subsection{The numbers}
\label{sec:52.1}

Let $E$ be an elliptic curve over $k_0$ whose $j$-invariant is not integral at the place of $k_0$
above $p$, that is $v_p(j(E))<0$, and fix a model
\[
  y^2=4x^3-g_2x-g_3,\qquad g_2,g_3\in k_0 .
\]
Since $j(E)$ is not integral, $j(E)\ne0,1728$, so $g_2g_3\ne0$; and $E$ has no complex multiplication,
because an elliptic curve with complex multiplication has potentially good reduction at every place \cite[\S5, Theorem~6(a)]{ST68}, hence integral $j$-invariant \cite[\S2]{ST68}.

The modular invariant $j(q)=q^{-1}+744+196884\,q+\cdots$ has integral coefficients, so its compositional
inverse $q=j^{-1}+\cdots$ has integral coefficients and converges at $j^{-1}$ when $|j^{-1}|_p<1$; hence
there is a unique $q\in\Cp$ with $0<|q|_p<1$ and $j(q)=j(E)$, the \emph{Tate parameter} of $E$, and it
lies in every complete subfield of $\Cp$ containing $j(E)$ \cite[(18), p.~5, and Corollary~2, p.~10]{Tat95}.
Put
\[
  E_2(q)=1-24\sum_{n\ge1}\sigma_1(n)q^n,\qquad
  E_4(q)=1+240\sum_{n\ge1}\sigma_3(n)q^n,\qquad
  E_6(q)=1-504\sum_{n\ge1}\sigma_5(n)q^n .
\]
These series converge at $q$, and $E_4(q),E_6(q)$ are $p$-adic units, since $|q|_p<1$.  Put
$a=E_4(q)/(12g_2)$ and $b=-E_6(q)/(216g_3)$.  The identity $j(q)=1728E_4(q)^3/(E_4(q)^3-E_6(q)^2)$ and
$j(E)=1728g_2^3/(g_2^3-27g_3^2)$ give $27E_4(q)^3g_3^2=E_6(q)^2g_2^3$, that is $a^3=b^2$; so the two
elements $\Omega\in\Cp$ with $\Omega^2=b/a$ satisfy
\begin{equation}\label{eq:52.1}
  \Omega^4g_2=E_4(q)/12,\qquad \Omega^6g_3=-E_6(q)/216 .
\end{equation}
The two choices differ by the sign of $\Omega$, which is the algebraic change of model $y\mapsto-y$; none
of the statements below depends on the choice.  By~\eqref{eq:52.1} the discriminant
$\Delta(q)=(E_4(q)^3-E_6(q)^2)/1728$ equals $\Omega^{12}(g_2^3-27g_3^2)$.

Let $E^\natural$ be the universal vector extension of $E$, with the algebraic coordinates $(X,Y,B)$ and
the algebraic Lie frame $(z,v)$ of \S\ref{sec:53.2}, dual to the invariant differentials $dX/Y$
and $-X\,dX/Y-dB$.  For a finite extension $K$ of $\Q_p$ in $\Cp$ the group $E^\natural(K)$ is a
commutative $p$-adic Lie group, and its logarithm $\log_{E^\natural}$, defined by the formal logarithm on a
small open subgroup, extends uniquely to a homomorphism $E^\natural(K)\to\Lie(E^\natural)\otimes K$: some
multiple $nP^\natural$ of a point $P^\natural$ lies in that subgroup, because $E(K)$ is
compact, so that the image of the small subgroup in $E(K)$, an open subgroup, has finite index, and the vector kernel
modulo its intersection with the small subgroup is a quotient of $K/p^r\cO_K$ for some $r$, hence a $p$-power torsion
group; and one puts $\log_{E^\natural}P^\natural=n^{-1}\log_{E^\natural}(nP^\natural)$.  For $P^\natural\in
E^\natural(k_0)$ we write $\mathsf L_1,\mathsf L_2$ for the coordinates of $\log_{E^\natural}P^\natural$ in
the frame $(z,v)$.  The first is the $p$-adic elliptic logarithm of the image $P\in E(k_0)$; changing the
lift $P^\natural$ of $P$ changes the second by an element of $k_0$.

\subsection{The theorem}
\label{sec:52.2}

\begin{theorem}\label{thm:52.1}
Let $E_1,\dots,E_n$, $n\ge0$, be elliptic curves over $k_0$, pairwise nonisogenous over $k_0$, with
$v_p(j(E_i))<0$ for every $i$, at the place of $k_0$ above $p$ fixed by $k_0\hookrightarrow\Cp$.  Fix models
$y^2=4x^3-g_{2,i}x-g_{3,i}$ over $k_0$, and let $q_i$ be the Tate parameter of $E_i$ and $\Omega_i$ a
solution of~\eqref{eq:52.1} for $E_i$.  For each $i$ let $P_{i1},\dots,P_{ir_i}\in E_i(k_0)$, $r_i\ge0$,
be linearly independent over $\Z$ modulo torsion, let $P_{ij}^\natural\in E_i^\natural(k_0)$ be lifts, and
let $\mathsf L_{ij,1},\mathsf L_{ij,2}$ be the coordinates of $\log_{E_i^\natural}P^\natural_{ij}$ in the frame
$(z,v)$.  Let $\beta_1,\dots,\beta_t\in k_0^\times$, $t\ge0$, satisfy $v_p(\beta_j)=0$ and be
multiplicatively independent modulo roots of unity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $3n+2\sum_ir_i+t$ numbers
\begin{equation}\label{eq:52.2}
\begin{gathered}
  \Omega_i,\quad E_2(q_i),\quad \log_pq_i\quad(1\le i\le n),\\
  \mathsf L_{ij,1},\quad\mathsf L_{ij,2}\quad(1\le i\le n,\ 1\le j\le r_i),\qquad
  \log_p\beta_j\quad(1\le j\le t)
\end{gathered}
\end{equation}
are algebraically independent over $k_0$.
\item Write $z_{\rm T}$ for the tuple~\eqref{eq:52.2}.  For all $D,e\ge1$ there are $C,A>0$, depending
on the curves, the models, the points and their lifts, the $\beta_j$, $p$, $D$ and $e$, such that
\begin{equation}\label{eq:52.3}
  -\log|P_0(z_{\rm T})|_p\le C(1+h)^A
\end{equation}
for every nonzero polynomial $P_0$ of degree at most $D$ whose coefficients are algebraic numbers of
degree at most $e$ and of absolute logarithmic height at most $h$.
\item Statement \textup{(a)} remains true when $\Omega_i$ is replaced by $E_4(q_i)$, or $\log_pq_i$ by
$\log_pq_i/v_p(q_i)$, for any of the $i$.
\end{enumerate}
\end{theorem}

The proof does not make $C$ and $A$ effective.  With no points and no units ($r_i=t=0$) the theorem
states that the $3n$ numbers $\Omega_i$, $E_2(q_i)$, $\log_pq_i$ are algebraically independent.  With $n=0$,
part (a) states that $\log_p\beta_1,\dots,\log_p\beta_t$ are algebraically independent over $k_0$ for units multiplicatively
independent modulo roots of unity.  Part~(c)
follows from (a): $E_4(q_i)=12g_{2,i}\Omega_i^4$ with $g_{2,i}\in k_0^\times$, so the field generated over $k_0$ by the
list with $E_4(q_i)$ in place of $\Omega_i$ has the same transcendence degree; and $v_p(q_i)=-v_p(j(E_i))$ is a
fixed positive rational number.  The proof of (a) and (b) is in
Section~\ref{sec:55}; it rests on the exclusion theorem for multiplicative grids of
Section~\ref{sec:53}.

Part~(a) in the case $n=0$ is \cite[Theorem~A]{OAI26a} applied to logarithms.  Let $p^f$ be the number of elements of the residue
field of the extension of $\Q_p$ in $\Cp$ generated by $\beta_1,\dots,\beta_t$, and let $N=(p^f-1)p^k$, with $k$ so large that
$v_p(\beta_j^N-1)>1/(p-1)$ for all $j$; this is possible because $\beta_j^{p^f-1}\equiv1$ modulo the maximal ideal and
$v_p(x^p-1)\ge\min(p\,v_p(x-1),1+v_p(x-1))$.  Then $z_j=\log_p(\beta_j^N)=N\log_p\beta_j$ lies in the disc $v_p>1/(p-1)$ on which
$\exp_p$ converges, and $\exp_p(z_j)=\beta_j^N$ is algebraic.  The $z_j$ are linearly independent over $\Q$: if
$\sum_jm_jz_j=0$ with $m_j\in\Z$, then $\log_p\prod_j\beta_j^{Nm_j}=0$; the kernel of $\log_p$ on the principal units of $\Cp$
consists of roots of unity, so $\prod_j\beta_j^{Nm_j}$ is a root of unity and all $m_j=0$.  By \cite[Theorem~A]{OAI26a},
$\trdeg_\Q\Q(z,\exp_pz)\ge t$; as the $\exp_p(z_j)$ are algebraic, $\trdeg_\Q\Q(z_1,\dots,z_t)=t$, so the
$\log_p\beta_j=z_j/N$ are algebraically independent over $\Qbar=k_0$.  For the logarithms of algebraic
lifts to the universal vector extension of a single algebraic point generating a Zariski-dense cyclic
subgroup of an abelian variety at every prime (including $p=2$ and primes of bad reduction), without the
Tate parameters $q_i$, $\Omega_i$, $E_2(q_i)$ or the measure~(b), see also He and Jian \cite{HJ26}.

\begin{corollary}\label{cor:52.2}
Theorem~\textup{\ref{thm:52.1}(a)--(b)} holds, with the same list~\eqref{eq:52.2}, for elements
$\beta_1,\dots,\beta_t\in k_0^\times$ of arbitrary valuation whose images in
$k_0^\times/\mu_\infty p^{\Q}$ are linearly independent over $\Z$, where $p^{\Q}$ is the subgroup of
$\gamma\in k_0^\times$ with $\gamma^a=p^{a'}$ for some integers $a\ge1$, $a'$.
\end{corollary}

\begin{proof}
Write $v_p(\beta_j)=a'_j/a_j$ with integers $a_j\ge1$, choose $\pi_j\in k_0$ with $\pi_j^{a_j}=p^{a'_j}$, and put
$\beta'_j=\beta_j/\pi_j$.  Then $v_p(\beta'_j)=0$, and $\log_p\pi_j=(a'_j/a_j)\log_pp=0$, so
$\log_p\beta'_j=\log_p\beta_j$.  If $\prod_j\beta_j'^{\,c_j}$ is a root of unity for integers $c_j$, then
$\prod_j\beta_j^{c_j}\in\mu_\infty p^{\Q}$, so all $c_j=0$.  The theorem applied to the $\beta'_j$ is the
assertion for the $\beta_j$, since the two lists~\eqref{eq:52.2} coincide.
\end{proof}

\begin{remark}\label{rem:52.3}
For one curve with no points and no units, the algebraic independence of $E_2(q_1)$ and $\Omega_1$ is
equivalent to that of $E_2(q_1)$ and $\Delta(q_1)=\Omega_1^{12}(g_{2,1}^3-27g_{3,1}^2)$, the field
$k_0(\Omega_1,E_2(q_1))$ being algebraic over $k_0(\Delta(q_1),E_2(q_1))$.  For $q\in\Cp$ with $0<|q|_p<1$
and $j(q)$ algebraic, the algebraic independence of $E_2(q)$ and $\Delta(q)$ is due to Bertrand \cite{Ber78,Ber79}; see \cite[Th\'eor\`eme~3, p.~116, and p.~117]{Wal97}, which also records a different approach by Andr\'e through $G$-functions \cite{And96b}.  A measure of
algebraic independence for the values at $q$ of $\theta J$ and $\theta^2J$, where $\theta=q\,d/dq$ and
$J=j/1728$, which generate the same field over $k_0$ as $\Omega^2$ and $E_2(q)$, is in
\cite[Th\'eor\`eme~3]{Ber79}.
\end{remark}

\section{The multiplicative grid}
\label{sec:53}

This section states the exclusion theorem for the grids attached to curves with multiplicative
reduction; Section~\ref{sec:54} proves it.  The good-reduction comparison of
Theorem~\ref{thm:3.1} is replaced by Tate's parametrization, and the common family (D1) by an
explicit analytic homomorphism from a split group to the marked universal vector extension.

\subsection{Identities on the Tate annulus}
\label{sec:53.1}

Let $q\in\Cp$ with $0<|q|_p<1$.  For $u\in\Cp^\times\smallsetminus q^{\Z}$ put $g(t)=t/(1-t)$ and
\begin{equation}\label{eq:53.1}
\begin{gathered}
  Z(u)=\tfrac12+\sum_{n\ge0}g(q^n/u)-\sum_{n\ge1}g(q^nu),\qquad
  X_T(u)=\frac{E_2(q)}{12}+\sum_{n\in\Z}\frac{q^nu}{(1-q^nu)^2},\\
  Y_T(u)=u\,\frac{dX_T}{du}(u).
\end{gathered}
\end{equation}
The series converge for every $u\notin q^{\Z}$, since their terms tend to $0$ (rewrite
$s/(1-s)^2=s^{-1}/(1-s^{-1})^2$ for the terms with $n<0$), and define analytic functions on
$\Cp^\times\smallsetminus q^{\Z}$; the same formulas define meromorphic functions on $\C^\times$ for complex
$0<|q|<1$.  Since $\tfrac12+g(1/u)=\frac{u+1}{2(u-1)}$, one has
$Z(u)=\frac{u+1}{2(u-1)}+\sum_{n\ge1}\bigl(g(q^n/u)-g(q^nu)\bigr)$.

On the open unit polydisc $|\varpi_1|,|\varpi_2|<1$ put $u=\varpi_1$, $q=\varpi_1\varpi_2$, so that
$|q|<|u|<1$, and the arguments of~\eqref{eq:53.1} become the two families
\begin{equation}\label{eq:53.2}
  q^nu=\varpi_1(\varpi_1\varpi_2)^n,\qquad q^{n+1}/u=\varpi_2(\varpi_1\varpi_2)^n\qquad(n\ge0).
\end{equation}
Expanding each term geometrically,
\begin{equation}\label{eq:53.3}
\begin{gathered}
  Z=-\tfrac12+\sum_{n\ge0}\Bigl(g\bigl(\varpi_2(\varpi_1\varpi_2)^n\bigr)-g\bigl(\varpi_1(\varpi_1\varpi_2)^n\bigr)\Bigr),\\
  X_T=\frac{E_2(\varpi_1\varpi_2)}{12}+\sum_{n\ge0}\Bigl(\frac{\varpi_1(\varpi_1\varpi_2)^n}{(1-\varpi_1(\varpi_1\varpi_2)^n)^2}
  +\frac{\varpi_2(\varpi_1\varpi_2)^n}{(1-\varpi_2(\varpi_1\varpi_2)^n)^2}\Bigr),\\
  Y_T=(\varpi_1\partial_{\varpi_1}-\varpi_2\partial_{\varpi_2})X_T
\end{gathered}
\end{equation}
are power series in $\varpi_1,\varpi_2$ whose coefficients lie in $\tfrac1{12}\Z$ and have absolute value
at most a polynomial in the total degree; the constant $-\tfrac12$ is $\tfrac12+g(1/u)+g(u)$, because
$g(t)+g(1/t)=-1$.  So they converge on the open unit polydisc of $\Cp^2$, and also of $\C^2$, with the
$p$-adic coefficient bound $|\cdot|_p\le|12|_p^{-1}$ independent of the degree.

\begin{lemma}[Transfer of identities]\label{lem:53.1}
Let $F_1,\dots,F_s$ be power series in $\varpi_1,\dots,\varpi_n$ with coefficients in a number field
$F'\subset\C$, each converging on the open unit polydisc of $\C^n$, and let $R$ be a polynomial over $F'$.
If $R(F_1,\dots,F_s)$ vanishes on a nonempty open subset of the complex polydisc, then it is zero as a
formal power series; hence $R(F_1,\dots,F_s)=0$ at every point of the open unit polydisc of $\Cp^n$ at
which, for an embedding $F'\hookrightarrow\Cp$, the series $F_k$ converge.
\end{lemma}

\begin{proof}
$R(F_1,\dots,F_s)$ is a power series converging on the connected open polydisc, so its vanishing on an
open subset forces all its coefficients to vanish, by the identity theorem; a formal identity remains
true after any convergent substitution.
\end{proof}

\begin{lemma}\label{lem:53.2}
\textup{(a)} For $u\notin q^{\Z}$, $X_T(qu)=X_T(u)$, $Y_T(qu)=Y_T(u)$, $Z(qu)=Z(u)-1$,
$Z(1/u)=-Z(u)$ and $u\,Z'(u)=E_2(q)/12-X_T(u)$.

\textup{(b)} $Y_T^2=4X_T^3-\tfrac{E_4(q)}{12}X_T+\tfrac{E_6(q)}{216}$.

\textup{(c)} If $u_1,u_2,u_1u_2\notin q^{\Z}$ and $X_T(u_1)\ne X_T(u_2)$, then
\[
  Z(u_1u_2)-Z(u_1)-Z(u_2)=\frac{Y_T(u_1)-Y_T(u_2)}{2\bigl(X_T(u_1)-X_T(u_2)\bigr)} .
\]

\textup{(d)} Near $u=1$ the functions $Z+Y_T/(2X_T)$ and $X_T^{-1}$ extend analytically, with value $0$
at $u=1$.

\textup{(e)} For complex $q$ with $0<|q|<1$, let $\Lambda_q=2\pi i\Z+\Z\log q$ for a choice of $\log q$,
and let $\wp,\zeta$ be the Weierstrass functions of $\Lambda_q$.  Then $X_T(e^z)=\wp(z)$ and
$Z(e^z)=\zeta(z)+\frac{E_2(q)}{12}z$.  The basis $(\log q,2\pi i)$ of $\Lambda_q$ has
$\det\begin{pmatrix}\log q&2\pi i\\ \eta(\log q)&\eta(2\pi i)\end{pmatrix}=2\pi i$, where
$\eta(\omega)=\zeta(z+\omega)-\zeta(z)$ is the quasi-period.
\end{lemma}

\begin{proof}
(a) Reindexing the absolutely convergent series gives the first two.  For the third,
$Z(qu)=\tfrac12+g(q^{-1}/u)+\sum_{n\ge0}g(q^n/u)-\sum_{n\ge2}g(q^nu)=Z(u)+g(q^{-1}/u)+g(qu)=Z(u)-1$, by
$g(1/t)=-1-g(t)$ with $t=qu$.  For the fourth, $Z(1/u)+Z(u)=1+g(u)+g(1/u)=0$, after cancelling the terms
with $n\ge1$.  For the last, $u\,\tfrac{d}{du}g(cu^{\pm1})=\pm cu^{\pm1}/(1-cu^{\pm1})^2$, and
$s/(1-s)^2=s^{-1}/(1-s^{-1})^2$ turns $\sum_{n\ge0}(q^n/u)/(1-q^n/u)^2$ into the part $n\le0$ of the sum in
$X_T$; so $uZ'(u)=-\sum_{n\in\Z}q^nu/(1-q^nu)^2=E_2(q)/12-X_T(u)$.

(e) Let $q$ be complex.  The function $X_T(e^z)$ is meromorphic in $z$, invariant under $z\mapsto z+2\pi i$
(it is a function of $e^z$) and under $z\mapsto z+\log q$ by (a), and its poles are the points of
$\Lambda_q$, where $e^z\in q^{\Z}$.  Near $z=0$, $e^z/(1-e^z)^2=1/(4\sinh^2(z/2))=z^{-2}-\tfrac1{12}+\tfrac1{240}z^2
-\tfrac1{6048}z^4+O(z^6)$, while the terms with $n\ne0$ give the even function
$\sum_{n,c\ge1}c\,q^{nc}(e^{cz}+e^{-cz})$; since $\sum_{n,c\ge1}c\,q^{nc}=\sum_{m\ge1}\sigma_1(m)q^m$ and
$E_2(q)/12=\tfrac1{12}-2\sum_m\sigma_1(m)q^m$, the constant term of $X_T(e^z)$ at $z=0$ is $0$, and its
coefficients of $z^2$ and $z^4$ are
\[
  \tfrac1{240}+\sum_{m\ge1}\sigma_3(m)q^m=\frac{E_4(q)}{240},\qquad
  -\tfrac1{6048}+\tfrac1{12}\sum_{m\ge1}\sigma_5(m)q^m=-\frac{E_6(q)}{6048}.
\]
So $X_T(e^z)-\wp(z)$ is an elliptic function without poles, vanishing at $0$, hence $X_T(e^z)=\wp(z)$.
Since $\wp(z)=z^{-2}+\tfrac{g_2}{20}z^2+\tfrac{g_3}{28}z^4+O(z^6)$ for $\wp'^2=4\wp^3-g_2\wp-g_3$, the
invariants of $\Lambda_q$ are $g_2=E_4(q)/12$ and $g_3=-E_6(q)/216$.  By (a),
$\tfrac{d}{dz}Z(e^z)=E_2(q)/12-\wp(z)$, so $Z(e^z)-\tfrac{E_2(q)}{12}z$ and $\zeta(z)$ have the same derivative
$-\wp$; both are odd, by the fourth identity of (a), so they are equal.  Then
$\eta(2\pi i)=-2\pi i\,E_2(q)/12$ and $\eta(\log q)=-1-E_2(q)\log q/12$, by the third identity of (a), and
the determinant is $\log q\cdot(-2\pi iE_2/12)-2\pi i(-1-E_2\log q/12)=2\pi i$.

(b) and (c).  Over $\C$, (b) is the differential equation of $\wp$ with the invariants just computed, and
(c) is the addition formula $\zeta(z_1+z_2)-\zeta(z_1)-\zeta(z_2)=\tfrac12(\wp'(z_1)-\wp'(z_2))/(\wp(z_1)-\wp(z_2))$
\cite[23.10.2]{DLMF}, the linear terms $\tfrac{E_2}{12}z$ cancelling.
For (b), multiply out and apply Lemma~\ref{lem:53.1} to the power series~\eqref{eq:53.3}, together with
$E_4(\varpi_1\varpi_2)$ and $E_6(\varpi_1\varpi_2)$; this proves (b) for $|q|<|u|<1$.  By (a) this gives (b) for
$|u|\notin|q|^{\Z}$; on the circles $|u|\in|q|^{\Z}$ it follows from Tate's theorem
\cite[Theorem~1 and its proof, p.~6]{Tat95}, or from the Laurent argument given below for (c), applied to
$\vartheta^6(Y_T^2-4X_T^3+\tfrac{E_4}{12}X_T-\tfrac{E_6}{216})$.  For (c), put $\varpi_1=u_1$, $\varpi_2=u_2$,
$\varpi_3=q/(u_1u_2)$; on the open unit polydisc in $(\varpi_1,\varpi_2,\varpi_3)$ the functions $Z(u_1u_2)$,
$Z(u_i)$, $X_T(u_i)$, $Y_T(u_i)$ are power series, by~\eqref{eq:53.3} with $(u,q/u)$ equal to
$(\varpi_1\varpi_2,\varpi_3)$, $(\varpi_1,\varpi_2\varpi_3)$ and $(\varpi_2,\varpi_1\varpi_3)$; multiply (c) by
$2(X_T(u_1)-X_T(u_2))$ and apply Lemma~\ref{lem:53.1}.  This proves (c) when
$|u_1|,|u_2|<1$ and $|u_1u_2|>|q|$.

For the general case let $\vartheta(u)=(1-u)\prod_{n\ge1}(1-q^nu)(1-q^n/u)$.  The product converges uniformly
on every closed annulus $r\le|u|\le R$ of $\Cp^\times$, so $\vartheta$ is the sum of a Laurent series converging
on $\Cp^\times$, with zeros exactly on $q^{\Z}$.  The same holds for $\vartheta Z$, $\vartheta^2X_T$ and
$\vartheta^3Y_T$: in each term of~\eqref{eq:53.1} a factor of $\vartheta$ (to the power one, two or three)
cancels the pole of that term, and the resulting series converge uniformly on closed annuli.  Fix
$u_2\notin q^{\Z}$ and put
\[
  G(u_1)=\vartheta(u_1)^3\vartheta(u_1u_2)\Bigl[2\bigl(X_T(u_1)-X_T(u_2)\bigr)\bigl(Z(u_1u_2)-Z(u_1)-Z(u_2)\bigr)
  -\bigl(Y_T(u_1)-Y_T(u_2)\bigr)\Bigr],
\]
which is therefore also the sum of a Laurent series converging on $\Cp^\times$.  Such a series
$\sum_nc_nu^n$ vanishing on a nonempty open subannulus is zero: if not, choose $\rho$ in the value group of
$\Cp^\times$ inside the subannulus and $\rho_0$ with $|\rho_0|=\rho$, scale so that $\max_n|c_n|\rho^n=1$, and
reduce $\sum_nc_n\rho_0^nu'^n$ modulo the maximal ideal; the result is a nonzero Laurent polynomial over
$\Fpbar$, nonzero at some $\bar u'\in\Fpbar^\times$, and $u=\rho_0u'$ for a lift $u'$ of $\bar u'$ lies in the
subannulus with $|\sum_nc_nu^n|=1$.  If $|q|^{1/2}<|u_2|<1$, then $G$ vanishes on the annulus
$|q|^{1/2}<|u_1|<1$ outside a discrete set, by the case already proved, hence on the whole annulus by
continuity, so $G=0$; this is (c) for all $u_1$ and these $u_2$.  For fixed arbitrary $u_1$ the same
argument in the variable $u_2$ gives (c) for all $u_2$.

(d) Over $\C$, $\wp(t)=t^{-2}+O(t^2)$, $\wp'(t)=-2t^{-3}+O(t)$ and $\zeta(t)=t^{-1}+O(t^3)$ near $t=0$, so by (e)
$Z(e^t)+Y_T(e^t)/(2X_T(e^t))=\tfrac{E_2(q)}{12}t+O(t^3)$ and $X_T(e^t)^{-1}=t^2+O(t^6)$.  In the variable
$u-1$ the Laurent coefficients of these functions at $u=1$ are power series in $q$ with rational
coefficients, so the vanishing of their principal parts and constant terms over $\C$ transfers, by the
argument of Lemma~\ref{lem:53.1}, to $\Cp$.
\end{proof}

We use Tate's uniformization \cite[Theorem~1, p.~6, with (1)--(18)]{Tat95} in the following form.  The curve
$E_q\colon Y^2=4X^3-\tfrac{E_4(q)}{12}X+\tfrac{E_6(q)}{216}$ is an elliptic curve over $\Q_p(q)$, with
$j(E_q)=j(q)$, and the map
\begin{equation}\label{eq:53.4}
  \phi_q\colon\Cp^\times/q^{\Z}\longrightarrow E_q(\Cp),\qquad u\longmapsto\bigl(X_T(u),Y_T(u)\bigr)\ (u\notin q^{\Z}),
  \qquad q^{\Z}\longmapsto O,
\end{equation}
is an isomorphism of groups, equivariant for the automorphisms of $\Cp$ over $\Q_p(q)$; it pulls the
invariant differential $dX/Y$ back to $du/u$, since $Y_T=u\,dX_T/du$.  (Tate writes the curve as $y^2+xy=x^3-b_2x-b_3$ \cite[(13)--(14)]{Tat95},
with coordinate functions $x(w),y(w)$ and parameter $t$; our coordinates are $X_T=x+\tfrac1{12}$ and $Y_T=2y+x$
\cite[(5), (9)]{Tat95}.)  The map $u\mapsto u^s$, $s\ge1$, induces an isogeny $E_q\to E_{q^s}$ with kernel
$\phi_q(\mu_s)$ \cite[pp.~16--17]{Tat95}.

If $E\colon y^2=4x^3-g_2x-g_3$ is defined over a subfield of $\Cp$ and has Tate parameter $q$, and $\Omega$
satisfies~\eqref{eq:52.1}, then $(X,Y)\mapsto(\Omega^{-2}X,\Omega^{-3}Y)$ is an isomorphism $E_q\to E$, by
Lemma~\ref{lem:53.2}(b); so
\begin{equation}\label{eq:53.5}
  \phi_E\colon\Cp^\times/q^{\Z}\xrightarrow{\ \sim\ }E(\Cp),\qquad u\longmapsto\bigl(\Omega^{-2}X_T(u),\Omega^{-3}Y_T(u)\bigr),
  \qquad \phi_E^*\Bigl(\frac{dx}{y}\Bigr)=\Omega\,\frac{du}{u} .
\end{equation}
In particular $E(K)$ is compact for every finite extension $K\supseteq\Q_p(q,\Omega)$ of $\Q_p$ in
$\Cp$, as a quotient of $K^\times/q^{\Z}$, which is compact because $q^{\Z}$ has finite index in
$K^\times$ modulo the units.

\subsection{The universal vector extension}
\label{sec:53.2}

Let $E\colon y^2=4x^3-g_2x-g_3$ be an elliptic curve over a field $F'$ of characteristic $0$; we write
$X=x$, $Y=y$.  Its universal vector extension $E^\natural$ is the extension of $E$ by $\Ga$ described as
follows \cite[\S4.1]{FM20}, \cite{MM74}.  Over $E\smallsetminus\{O\}$ the $\Ga$-torsor is trivialized by a
coordinate $B$, the vector group acting by $B\mapsto B-c$; over the open set $X\ne0$ of a neighbourhood of
$O$ it is trivialized by $B'=B+Y/(2X)$, which extends over $O$, the identity being the point $B'=0$ over $O$.
On the dense open set of pairs with $X_1\ne X_2$ the group law is
\begin{equation}\label{eq:53.6}
  B(P_1+P_2)=B(P_1)+B(P_2)+\frac{Y_1-Y_2}{2(X_1-X_2)},
\end{equation}
with the group law of $E$ on the base.  Over $\C$ the exponential of $E^\natural$ is
$(z,v)\mapsto\bigl(\wp(z),\wp'(z),\zeta(z)-v\bigr)$, with kernel the lattice of pairs $(\omega,\eta(\omega))$,
$\omega$ in the period lattice; \eqref{eq:53.6} is then the addition formula for $\zeta$.  The
invariant vector fields and the invariant differentials dual to them are
\begin{equation}\label{eq:53.7}
  D_z=Y\partial_X+\bigl(6X^2-\tfrac{g_2}2\bigr)\partial_Y-X\partial_B,\quad D_v=-\partial_B;\qquad
  dz=\frac{dX}{Y},\quad dv=-X\frac{dX}{Y}-dB,
\end{equation}
on the chart with coordinates $(X,Y,B)$; they commute, they are polynomial in $X,Y,B$ with coefficients in
$F'$, and $(D_z,D_v)$ is the \emph{algebraic Lie frame}, whose dual coordinates on $\Lie E^\natural$ we
call $(z,v)$.  These formulas are those of the chart $(\wp,\wp',\zeta-v)$ of \cite[\S4.1, (4.1)]{FM20}:
$\partial_z$ of $(\wp,\wp',\zeta-v)$ is $(\wp',6\wp^2-g_2/2,-\wp)$ and $\partial_v$ is $(0,0,-1)$.  The
invariant differentials $dz,dv$ correspond to the classes of $dX/Y$ and $-X\,dX/Y$ in $H^1_{\dR}(E)$.

Suppose now that $F'\subseteq\Cp$, that $E$ has Tate parameter $q$, and that $\Omega$
satisfies~\eqref{eq:52.1}.  For $(s,u)\in\Cp\times\Cp^\times$ with $u\notin q^{\Z}$ put
\begin{equation}\label{eq:53.8}
  \Psi(s,u)=\Bigl(\Omega^{-2}X_T(u),\ \Omega^{-3}Y_T(u),\ \Omega^{-1}\bigl(Z(u)+s\bigr)\Bigr)\in E^\natural(\Cp),
\end{equation}
in the coordinates $(X,Y,B)$, and for $u=q^n$ let $\Psi(s,q^n)$ be the point over $O$ with
$B'=\Omega^{-1}(s-n)$.

\begin{lemma}\label{lem:53.3}
\textup{(a)} $\Psi$ is a homomorphism of groups $\Cp\times\Cp^\times\to E^\natural(\Cp)$, analytic in the
coordinates of both charts, lifting $\phi_E$; its kernel is $\Z(1,q)$.

\textup{(b)} $\Psi^*(dz)=\Omega\,du/u$ and $\Psi^*(dv)=-\Omega^{-1}\bigl(ds+\tfrac{E_2(q)}{12}\,du/u\bigr)$.  So the
Lie map of $\Psi$, from the coordinates $(s,\log u)$ to $(z,v)$, has the matrix
$\begin{pmatrix}0&\Omega\\-\Omega^{-1}&-E_2(q)/(12\Omega)\end{pmatrix}$, and
$\Psi(c\cdot\exp\zeta)=\Psi(c)+\exp_{E^\natural}(\Lie(\Psi)\zeta)$ for small $\zeta$.

\textup{(c)} For $N\ge1$ and a choice of $q^{1/N}$, the $N$-torsion of $E^\natural(\Cp)$ consists of the
$N^2$ distinct points $\Psi(a/N,\epsilon q^{a/N})$, $0\le a<N$, $\epsilon\in\mu_N$, the \emph{torsion lifts}.
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:53.2}(d), with the periodicity of Lemma~\ref{lem:53.2}(a), $\Psi$ is analytic
near $u\in q^{\Z}$ in the chart $B'$, and $\Psi(s,q^n)$ is its value there.  Let $(s_1,u_1),(s_2,u_2)$ be such
that $u_1,u_2,u_1u_2\notin q^{\Z}$ and $X_T(u_1)\ne X_T(u_2)$.  The base points add, $\phi_E$ being a
homomorphism, and by~\eqref{eq:53.6} the $B$-coordinates add if and only if
\[
  \Omega^{-1}\bigl(Z(u_1u_2)+s_1+s_2\bigr)=\Omega^{-1}(Z(u_1)+s_1)+\Omega^{-1}(Z(u_2)+s_2)
  +\frac{\Omega^{-3}(Y_T(u_1)-Y_T(u_2))}{2\Omega^{-2}(X_T(u_1)-X_T(u_2))},
\]
which is Lemma~\ref{lem:53.2}(c).  For fixed $(s_2,u_2)$ the excluded $u_1$ form a discrete subset of
$\Cp^\times$, the zeros of the nonzero meromorphic function $X_T(u_1)-X_T(u_2)$ and the cosets $q^{\Z}$,
$u_2^{-1}q^{\Z}$; both sides of the homomorphism identity are continuous, so it holds for all $u_1$, and then,
by the same argument in $u_2$, for all pairs.  The kernel: $\Psi(s,u)=0$ forces $\phi_E(u)=O$, that is
$u=q^n$, and then $B'=\Omega^{-1}(s-n)=0$.

(b) By~\eqref{eq:53.5}, $\Psi^*(dX/Y)=\Omega\,du/u$.  With~\eqref{eq:53.7} and
Lemma~\ref{lem:53.2}(a),
$\Psi^*(dv)=-\Omega^{-2}X_T\cdot\Omega\,\tfrac{du}{u}-\Omega^{-1}\bigl(uZ'(u)\tfrac{du}{u}+ds\bigr)
=-\Omega^{-1}\bigl(ds+\tfrac{E_2(q)}{12}\tfrac{du}{u}\bigr)$.  A homomorphism of commutative $p$-adic analytic groups
commutes with the exponentials near $0$, and its Lie map is read off from the pull-back of invariant
differentials.

(c) $N\Psi(s,u)=\Psi(Ns,u^N)$ vanishes if and only if $Ns=a\in\Z$ and $u^N=q^a$, so the listed points are
$N$-torsion, and they are distinct modulo the kernel.  The $N$-torsion of $E^\natural$ maps
isomorphically to $E[N]$, of order $N^2$, because multiplication by $N$ is invertible on the vector
kernel in characteristic $0$.
\end{proof}

\subsection{Orientation}
\label{sec:53.3}

Let $e_N$ be the Weil pairing on $N$-torsion, a bilinear alternating nondegenerate pairing with values in
$\mu_N$, compatible with isomorphisms of elliptic curves and with field embeddings.

\begin{lemma}\label{lem:53.4}
Let $N\ge2$.  There is $s_0=s_0(N)\in(\Z/N)^\times$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every complex elliptic curve with Weierstrass model and every basis $(\omega_1,\omega_2)$ of its
  period lattice with $\det\begin{pmatrix}\omega_1&\omega_2\\\eta(\omega_1)&\eta(\omega_2)\end{pmatrix}=2\pi i$,
  $e_N\bigl(\exp(\omega_1/N),\exp(\omega_2/N)\bigr)=e^{2\pi is_0/N}$, the points being taken in $E(\C)$.
\item For $q\in\Cp$ with $0<|q|_p<1$, every choice of $q^{1/N}$ and every primitive $\epsilon\in\mu_N(\Cp)$,
  $e_N\bigl(\phi_q(q^{1/N}),\phi_q(\epsilon)\bigr)=\epsilon^{s_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Over $\C$, two bases of one lattice with determinant $2\pi i$ in the frame $(z,v)$ differ by a matrix in
$\SL_2(\Z)$, and the pairing of the $N$-th parts of a basis changes by its determinant; a change of
Weierstrass model scales the frame by $\mathrm{diag}(\lambda,\lambda^{-1})$, of determinant one.  Every
complex elliptic curve is isomorphic to the curve $E_q$ of a complex $q$ with $0<|q|<1$, and for it the
basis $(\log q,2\pi i)$ has determinant $2\pi i$, by Lemma~\ref{lem:53.2}(e); there
$\exp(\log q/N)$ and $\exp(2\pi i/N)$ are $\phi_q(q^{1/N})$ and $\phi_q(e^{2\pi i/N})$, with
$q^{1/N}=e^{\log q/N}$.  The value $e_N(\phi_q(q^{1/N}),\phi_q(e^{2\pi i/N}))$ is an $N$-th root of unity
depending continuously on $q$ in the connected punctured disc and on the choice of $\log q$ (which changes
the basis by a unipotent matrix); so it is $e^{2\pi is_0/N}$ for one $s_0$, which gives (a).

For (b), put $t=q^{1/N}$ and work over the field $\Q(\mu_N)((t))$.  By~\eqref{eq:53.3} and
Lemma~\ref{lem:53.2}(b), the coordinates of $Q_1=\phi(t)$ and $Q_2=\phi(\epsilon)$ on the curve
$Y^2=4X^3-\tfrac{E_4(t^N)}{12}X+\tfrac{E_6(t^N)}{216}$ are power series in $t$ with coefficients in
$\Q(\mu_N)$, the second because $|\epsilon|=1$ and $1-\epsilon$ is invertible.  Over the open subscheme of the
Weierstrass parameter space where the discriminant and $N$ are invertible, with $\mu_N$ adjoined, the
locus of pairs of $N$-torsion points on which $e_N$ takes a prescribed value $\epsilon^{s}$ is open and
closed, hence cut out by polynomial equations in the coordinates.  For complex $t$ near $0$ and each
embedding of $\Q(\mu_N)$, the pair $(Q_1,Q_2)$ satisfies the equations for $s=s_0$, by the first part and
bilinearity; after multiplying the equations by a power of $\Delta(t^N)$, by Lemma~\ref{lem:53.1}, in
the one variable $t$, they hold formally, hence at the
$p$-adic $t=q^{1/N}$.
\end{proof}

\subsection{Data}
\label{sec:53.4}

Fix a number field $F\subset k_0$ containing $i$, a complex embedding $\sigma_0$ of $F$ and a finite place
$v_0$ of $F$ above $p$, with completion $K_0=F_{v_0}\subset\Cp$.  Fix the following data.
\begin{enumerate}[label=(M\arabic*)]
\item \emph{Curves and marks.}  Elliptic curves $E_1,\dots,E_n$ over $F$, $n\ge0$, with $v_p(j(E_i))<0$ at
  $v_0$, models $y^2=4x^3-g_{2,i}x-g_{3,i}$ over $F$, and points $P^\natural_{ij}\in E_i^\natural(F)$,
  $1\le j\le r_i$.
\item \emph{Units.}  Elements $\beta_1,\dots,\beta_t\in F^\times$ with $|\beta_j|_{v_0}=1$.
\item \emph{Additive slots.}  An integer $t_0\ge0$.
\item \emph{Normalization at $v_0$.}  For every $i$: the Tate parameter is $q_i=p^{c_i}e^{\vartheta_i}$ with an
  integer $c_i\ge1$ and $\vartheta_i\in K_0$, $v_p(\vartheta_i)\ge2$; a solution $\Omega_i$
  of~\eqref{eq:52.1} lies in $K_0$; and $P^\natural_{ij}=\Psi_i(s_{ij},e^{t_{ij}})$ with $s_{ij},t_{ij}\in K_0$
  of valuation at least $2$, where $\Psi_i$ is the homomorphism~\eqref{eq:53.8} of $E_i$.  For every $j$:
  $\beta_j=e^{l_j}$ with $l_j\in K_0$, $v_p(l_j)\ge2$.
\end{enumerate}
The exponential series converges on $\{v_p>1/(p-1)\}$, so (M4) makes sense; $q_i$, $E_2(q_i)$ and $\vartheta_i$
lie in $K_0$ because $j(E_i)\in F$.  We write $\Psi_i$, $\phi_{E_i}$ and $\mathsf L_{ij}=\Lie(\Psi_i)(s_{ij},t_{ij})$,
the $p$-adic logarithm of $P^\natural_{ij}$ in the frame $(z,v)$, by Lemma~\ref{lem:53.3}(b).

\emph{The pairs.}  The list consists of the following pairs, each of which may be repeated finitely many
times with identical data.  For an object we give its group, a lattice of $F$-points, and its period
matrix at $\sigma_0$ in a fixed lattice basis and the algebraic Lie frame.
\begin{itemize}
\item For each curve $i$: the original $\mathsf M_i=\Ga^{r_i}\times E_i^\natural$ with the lattice of the points
  $(b,\mathcal R_i(b))$, $b\in\Z^{r_i}$, $\mathcal R_i(b)=\sum_jb_jP^\natural_{ij}$; and the central
  $\mathsf M_i^\cen=\Ga^{r_i}\times\Ga\times\Gm$ with the lattice $\Z^{r_i}\times\Z(1,p^{c_i})$.  At $\sigma_0$
  their period matrices are
  \[
    \Omega_{\mathsf M_i}=\begin{pmatrix}1_{r_i}&0\\ \Xi_i&\Omega_{E_i}\end{pmatrix},\qquad
    \Omega_{\mathsf M_i^\cen}=\begin{pmatrix}1_{r_i}&0&0\\0&1&0\\0&c_i\log p&2\pi i\end{pmatrix},
  \]
  where $\Omega_{E_i}=\begin{pmatrix}\omega_1&\omega_2\\\eta(\omega_1)&\eta(\omega_2)\end{pmatrix}$ for a basis of
  the period lattice of $\sigma_0(E_i)$ with determinant $2\pi i$, $\Xi_i$ has as columns complex
  logarithms of the $\sigma_0(P^\natural_{ij})$, and $\log p$ is real.
\item The \emph{helper}: original and central both equal to $\mathsf D_1=\Ga\times\Gm$ with the lattice
  $\Z(1,p)$, period matrix $\begin{pmatrix}1&0\\\log p&2\pi i\end{pmatrix}$.
\item For each unit $j$: the original $\Ga\times\Gm$ with the lattice $\Z(1,\beta_j)$, period matrix
  $\begin{pmatrix}1&0\\\log\beta_j&2\pi i\end{pmatrix}$ for a choice of the complex logarithm; and the central
  $\mathsf D_0=\Ga\times\Gm$ with the lattice $\Z(1,1)$, period matrix $\begin{pmatrix}1&0\\0&2\pi i\end{pmatrix}$.
\item $t_0$ \emph{additive slots}: original and central $\Ga$ with the lattice $\Z$ and period $1$.
\end{itemize}
The lattice of the helper's central $\mathsf D_1$ and of $\mathsf M_i^\cen$ are defined over $\Q$, so their
complex period matrices are the same at every complex embedding.  Write $\Omega_\orig$ and $\Omega_\cen$
for the block-diagonal period matrices of the whole list, $V_\orig\cong\Z^d$ and $V_\cen\cong\Z^d$ for the
direct sums of the lattices, in the fixed bases, and $d$ for their common rank.  For an object with group
$\mathsf G$ and lattice $\Lambda$, its \emph{$N$-division points} are the classes of the points $g\in\mathsf G(k_0)$ with
$Ng\in\Lambda$, modulo $\Lambda$; at a complex embedding the label $\theta\in N^{-1}\Z^{d}/\Z^{d}$ corresponds to
the point $\exp(\Omega\theta)$, which is algebraic, being an $N$-division point.

\emph{The analytic homomorphisms and the true transport.}  For $|y|_p\le1$, $|x|_p\le1$ and $w\in\Cp^\times$ put
\begin{equation}\label{eq:53.9}
  \Phi_i(y,x,w)=\Bigl(y,\ \Psi_i\bigl(x+s_i\cdot y,\ w\exp(\vartheta_ix+t_i\cdot y)\bigr)\Bigr),\qquad
  \Phi_{\beta_j}(x,w)=\bigl(x,\ w\,e^{l_jx}\bigr),
\end{equation}
where $s_i\cdot y=\sum_js_{ij}y_j$ and $t_i\cdot y=\sum_jt_{ij}y_j$, and let the helper and the additive slots
carry the identity.  Put
\begin{equation}\label{eq:53.10}
  \mathsf K_i=\begin{pmatrix}-E_2(q_i)/(12\Omega_i)&-\Omega_i\\
  \Omega_i^{-1}\bigl(1+\vartheta_iE_2(q_i)/12\bigr)&\vartheta_i\Omega_i\end{pmatrix},\qquad \det\mathsf K_i=1,
\end{equation}
and let the \emph{true transport} $K_*$ be the block-diagonal matrix, from the original to the central Lie
coordinates, given by $(y,\xi)\mapsto(y,\mathsf K_i(\xi-\mathsf L_iy))$ on the $i$-th marked block, where
$\mathsf L_i$ has the columns $\mathsf L_{ij}$; by $(x,z)\mapsto(x,z-l_jx)$ on the $j$-th unit block; and by the
identity on the helper and the additive slots.  Its entries lie in $K_0$.

\begin{lemma}\label{lem:53.5}
Let $N\ge1$ be prime to $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Phi_i$ is a homomorphism from $\cO_{\Cp}^{r_i}\times\cO_{\Cp}\times\Cp^\times$ to
  $(\Ga^{r_i}\times E_i^\natural)(\Cp)$, sending $(b,0,1)$ to $(b,\mathcal R_i(b))$ and $(0,1,p^{c_i})$ to $0$;
  likewise $\Phi_{\beta_j}$ is a homomorphism sending $(1,1)$ to $(1,\beta_j)$.
\item The maps of \textup{(a)} induce bijections, compatible with the group laws, from the $N$-division
  points of each central object onto those of the corresponding original.  On the $i$-th marked block the
  central $N$-division points are represented by $(b/N,a/N,\epsilon\pi^{c_ia})$ with $b\in[0,N)^{r_i}$,
  $0\le a<N$, $\epsilon\in\mu_N$, where $\pi$ is any fixed $N$-th root of $p$.
\item The Lie map of $\Phi_i$ at every point, from $(\Delta y,\Delta x,\Delta\log w)$ to $(\Delta y,\xi)$, is
  $(\Delta y,\Delta x,z_w)\mapsto\bigl(\Delta y,\ \mathsf K_i^{-1}(\Delta x,z_w)+\mathsf L_i\Delta y\bigr)$, and
  that of $\Phi_{\beta_j}$ is $(\Delta x,z_w)\mapsto(\Delta x,z_w+l_j\Delta x)$; so $K_*$ is the inverse of the
  Lie map of the product of these homomorphisms.  For $c$ in the domain and small $\zeta$,
  $\Phi(c\cdot\exp\zeta)=\Phi(c)\cdot\exp(K_*^{-1}\zeta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $|x|_p,|y|_p\le1$ and $v_p(\vartheta_i),v_p(t_{ij})\ge2$, the exponential converges and is a
homomorphism in $(x,y)$; $\Psi_i$ is a homomorphism by Lemma~\ref{lem:53.3}(a); so $\Phi_i$ is one.  Next
$\Phi_i(b,0,1)=(b,\Psi_i(s_i\cdot b,e^{t_i\cdot b}))=(b,\sum_jb_j\Psi_i(s_{ij},e^{t_{ij}}))=(b,\mathcal R_i(b))$ by
(M4), and $\Phi_i(0,1,p^{c_i})=(0,\Psi_i(1,p^{c_i}e^{\vartheta_i}))=(0,\Psi_i(1,q_i))=0$.  The unit case is the same
computation.

(b) The central $N$-division points of the $i$-th block are the classes of $(y,x,w)$ with $Ny\in\Z^{r_i}$ and
$(Nx,w^N)\in\Z(1,p^{c_i})$; the listed representatives give each class once, because $N$ is prime to $p$,
so $|b/N|_p,|a/N|_p\le1$ and they lie in the domain of $\Phi_i$.  By (a), $\Phi_i$ maps them to points $Q$ with
$NQ$ in the original lattice, that is to $N$-division points of $\mathsf M_i$.  It is injective on classes: if
$\Phi_i(y,x,w)=(b',\mathcal R_i(b'))$ with $b'\in\Z^{r_i}$, then $y=b'$, so
$\Psi_i(x+s_i\cdot b',we^{\vartheta_ix+t_i\cdot b'})=\mathcal R_i(b')=\Psi_i(s_i\cdot b',e^{t_i\cdot b'})$ and
$\Psi_i(x,we^{\vartheta_ix})=0$, whence $x=a'\in\Z$ and $we^{\vartheta_ia'}=q_i^{a'}$, that is $w=p^{c_ia'}$, by
Lemma~\ref{lem:53.3}(a).  Both sets have $N^{r_i+2}$ elements: an original class has a unique
representative $(b/N,Q)$ with $b\in[0,N)^{r_i}$, and $Q$ then runs over the $N^2$ solutions of $NQ=\mathcal R_i(b)$,
a coset of $E_i^\natural[N]$ (Lemma~\ref{lem:53.3}(c)).  The unit blocks are treated in the same way.  With these
representatives and the lifts of \S\ref{sec:54.3}, $\Phi$ maps the representative of each central class to
the original division point itself, not only to its class: once the source coordinate $b/N$ is fixed, the point is
determined by its class.

(c) By Lemma~\ref{lem:53.3}(b), the Lie map of $\Psi_i$ from $(\Delta s,\Delta\log u)$ to $(z,v)$ is
\[
  M_{\Psi_i}=\begin{pmatrix}0&\Omega_i\\-\Omega_i^{-1}&-E_2(q_i)/(12\Omega_i)\end{pmatrix}.
\]
The arguments of $\Psi_i$
in~\eqref{eq:53.9} have increments $(\Delta x+s_i\cdot\Delta y,\ z_w+\vartheta_i\Delta x+t_i\cdot\Delta y)$, so the Lie
map is $(\Delta y,\xi)$ with $\xi=M_{\Psi_i}\begin{pmatrix}1&0\\\vartheta_i&1\end{pmatrix}(\Delta x,z_w)+\mathsf L_i\Delta y$, and
\[
  M_{\Psi_i}\begin{pmatrix}1&0\\\vartheta_i&1\end{pmatrix}=\begin{pmatrix}\Omega_i\vartheta_i&\Omega_i\\
  -\Omega_i^{-1}(1+\vartheta_iE_2/12)&-E_2/(12\Omega_i)\end{pmatrix},
\]
whose inverse is $\mathsf K_i$, both having determinant $1$.  A homomorphism of $p$-adic analytic groups commutes with the exponentials near $0$.
\end{proof}

\emph{Division field and matchings.}  For $N\ge1$ prime to $p$ let $F_N$ be the field generated over $F$ by
the $N$-division points of all originals and centrals and the $N$-th roots of unity; it contains an
$N$-th root of $p$, from the helper.  Fix an extension of $\sigma_0$ to $F_N$.  For a \emph{receiving place}
$v$ of $F_N$ above $v_0$ (with the embedding $(F_N)_v\subset\Cp$ extending $K_0\subset\Cp$) and an
\emph{outgoing embedding} $\sigma$ of $F_N$ into $\C$, the \emph{matching} $G_0(v,\sigma)$ is the composite:
original labels at $\sigma_0$; the $N$-division points of the originals they label; the inverse of the
bijections of Lemma~\ref{lem:53.5}(b), computed through $F_N\subset(F_N)_v$; and central labels at
$\sigma$.  The division points on both sides lie in $F_N$, so this is well defined, and by
Lemma~\ref{lem:53.5}(b) it is an isomorphism of groups $V_\orig/NV_\orig\to V_\cen/NV_\cen$, block
diagonal for the pairs.

\subsection{The theorem}
\label{sec:53.5}

Fix $k\ge2$, put $L=V_\orig^{\otimes k}$, $L_\cen=V_\cen^{\otimes k}$ and $b=d^k$, and take the exponents
$\alpha_0,\eta,\delta$ of \S\ref{sec:3.2}; for a prime $\ell\ne p$, $1\le w\le b$ and real $h_0\ge1$ put
$m=\ell^w$ and $N=m^k$, which is prime to $p$.  A row $f\in\Z^b$ acts on $L/NL$ as in
\S\ref{sec:3.2}.

\begin{theorem}\label{thm:53.6}
Let the data \textup{(M1)--(M4)} and the exponents be fixed, and fix the implied constants in the conditions
below.  There is $\ell_0$ such that the following three conditions cannot hold together for any prime
$\ell>\ell_0$, any $1\le w\le b$, any real number $h_0\ge1$ with $h_0=O(\ell^\eta)$, and any subgroup
$S\subset L/NL$ of index $m$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Conditioning.)}  There is a tensor $u$ in the $k$-th ordered tensor power of the direct sum of
  the original Lie frames, with rational coordinates, with $|u|=O(1)$, numerators and a common denominator of
  logarithmic size $O(h_0+\log m)$, and $L_v(u)=O(h_0+\log m)$ at every receiving place, such that, with
  $h=(\tau\Omega_\orig^{-1})^{\otimes k}u$ at $\sigma_0$, the $N^b$ functions
  \[
    \lambda\longmapsto\exp(\tau f(\lambda)/N)\exp\bigl(t\,f(h)\bigr)\qquad(f\in[0,N)^b\cap\Z^b)
  \]
  of $\lambda\in S$ with values in $\C[t]/t^m$ form a basis of that space of functions, with log norm and
  inverse log norm $O(m(h_0+\log m))$ in the basis of delta functions times monomials $t^j$.
\item \textup{(A polynomial replacement.)}  There is a polynomial $H(K,y)$ of fixed degree with coefficients
  in $F$, in variable block transports $K=(K_j)_j$ with independent entries (identical pairs may share a
  block) and in a fixed number of extra scalar variables $y$, whose coefficient tuple has joint size,
  common-denominator size and individual sizes at the receiving places $O(h_0+\log m)$ and archimedean
  magnitudes at most $m^{O(1)}$ at every embedding, and there are $y_*$ in $\Cp$ such that
  $|H(K_*,y_*)-u|_{v_0}\le2^{-m^2}$.
\item \textup{(Receiving spaces of large index.)}  For every receiving place $v$, every outgoing embedding
  $\sigma$, and every tuple $(K,y)$ of integers in which every block $K_j$ is strictly diagonally dominant, the
  vector $h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,y)\in L_\cen\otimes\C$, computed at $\sigma$, lies in
  $W'\otimes\C$ for a nonzero subspace $W'\subset L_\cen\otimes\Q$ whose saturated lattice has a basis with
  entries of absolute value at most $\ell^\delta$, and $[L_\cen/NL_\cen:S'+W'_N]\ge\ell$, where
  $S'=G_0(v,\sigma)^{\otimes k}S$ and $W'_N$ is the reduction modulo $N$ of the saturated lattice of $W'$.  The
  space $W'$ may depend on $(v,\sigma,K,y)$.
\end{enumerate}
\end{theorem}

As for Theorem~\ref{thm:3.1}, the conditions use the actual matchings and the actual transports, a
common scalar unit acting on the tensor labels does not change $S'$, and all bounds are uniform in $\ell$,
$w$, $h_0$ and $S$, the field $F$ and all fixed data being chosen before $\ell$.  The data may be empty in
any of their four kinds; the helper is always present.  The proof is in Section~\ref{sec:54}.  It
uses \cite[Theorem~1.1]{ATG} through Proposition~\ref{prop:86.1}, Tate's uniformization, and the
elementary and analytic arguments written there.

\section{Proof of Theorem~\ref{thm:53.6}}
\label{sec:54}

Suppose, for a contradiction, that (i)--(iii) of Theorem~\ref{thm:53.6} hold at a large prime $\ell$,
with fixed implied constants; ``large'' means larger than a bound depending only on the fixed data and the
implied constants, and all estimates are uniform in $\ell$, $w$, $h_0$ and $S$.  We construct an exclusion
datum (X1)--(X7) of \S\ref{sec:86.0} at $(\ell,w,h_0,S)$; Proposition~\ref{prop:86.1} then gives the
contradiction.  We use the scales of \S\ref{sec:84.1} without change, and put $\rho=R^{-a_\rho}$ with a fixed
$a_\rho\ge110$ chosen in \S\ref{sec:54.3}.  One \emph{register} is the whole list; its label module is
$V_\orig/NV_\orig\cong(\Z/N)^d$, and its jets are in the coordinates $\xi\in\C^d$ of the algebraic Lie frames of
the whole list: the source coordinates $y$ and the frame $(z,v)$ on each marked block, the coordinates
$(x,\log w)$ on each toric block, and the slot coordinates.

The steps are those of Sections~\ref{sec:84}--\ref{sec:85} with three changes.  The complex
approximation of the elliptic characters uses the even and odd parts in place of a trace form
(\S\ref{sec:54.3}); the right correction is needed on the original side only, the centrals having
no abelian part (\S\ref{sec:54.4}); and the transport of the jets to the receiving places is replaced
by an annular expansion through the homomorphisms $\Phi$ of~\eqref{eq:53.9} (\S\ref{sec:54.5}).

\subsection{The division field}
\label{sec:54.1}

\emph{Galois and degree.}  The set of all $N$-division points of the originals and the centrals and of the
$N$-th roots of unity is a finite set of $k_0$-points stable under $\Gal(k_0/F)$, so $F_N/F$ is Galois.  An
element of $\Gal(F_N/F)$ is determined by its action on these points, and it acts on the division points of
each object by an automorphism of the group of $N$-division points (the lattices consist of $F$-points), a
free $\Z/N$-module of rank $\rho_j$, the size of the object's period matrix ($r_i+2$ for a marked object, $2$ for
a toric one, $1$ for a slot).  So $[F_N:F]\le N^{1+\sum\rho_j^2}=m^{O(1)}$, the sum over the objects of the list.

\emph{Ramification.}  Let $S_{\rm bad}$ be the finite set of places of $F$ consisting of the places above $2$,
$3$ and $p$, the places at which some $E_i$ has bad reduction for its model, and the places at which some
$P^\natural_{ij}$ fails to extend to an integral point of the universal vector extension of the smooth model,
or some $\beta_j$ is not a unit.  Let $w$ be a finite place of $F$ outside $S_{\rm bad}$ with $w\nmid N$.  Over the
local ring at $w$ each $E_i$ extends to an abelian scheme, its universal vector extension to a smooth group
scheme extending $E_i^\natural$, and the points $P^\natural_{ij}$, $\beta_j$, $p$ to integral points; multiplication
by $N$ is finite \'etale on the abelian scheme and on $\Gm$ and an isomorphism on the vector kernel.  So the
$N$-division points of each object over an integral point of its lattice form a finite \'etale scheme over
the local ring, and they, and $\mu_N$, are unramified at $w$.  Hence $F_N/F$ is unramified outside $S_{\rm bad}$,
the places above $\ell$ and the infinite places.

\emph{Root discriminant and receiving weights.}  The argument of \S\ref{sec:84.2}, which uses only
the degree bound, the set of ramified primes and \cite[\S\S1.2--1.3]{Ser81}, gives
$\log{\rm rd}(F_N)=O(\log m)$; and $\sum_{v\mid v_0}\omega_v=\omega_{v_0}$, independently of $N$, whatever the
ramification of $F_N$ above $v_0$.  As $i\in F$, the field $F_N$ is totally imaginary, and the covering lemma,
Lemma~\ref{lem:84.1}, applies to it.  The field contains $\zeta_N=\sigma_0^{-1}(e^{\tau/N})$.  This is
\textup{(X2)}.

\subsection{Generators and derivations}
\label{sec:54.2}

The \emph{original generators} are, on the $i$-th marked block, the source coordinates $y_1,\dots,y_{r_i}$ and
the coordinates $X,Y,B$ of $E_i^\natural$ over $E_i\smallsetminus\{O\}$ (\S\ref{sec:53.2}); on each toric block
(the helper and the units) the coordinates $x,w,w^{-1}$ of $\Ga\times\Gm$; and the slot coordinates.  The
\emph{central generators} are the source coordinates, the coordinates $x,w,w^{-1}$ of the toric blocks
(including the $\Ga\times\Gm$ factor of each $\mathsf M_i^\cen$) and the slot coordinates.  We embed $E_i$ in
$\mathbb P^2$ by $(1:X:Y)$; the form $\varsigma_i=Z_0$ cuts out the \emph{polar divisor} $3[O]$, an ample
hypersurface section, and $\{Z_0\ne0\}=E_i\smallsetminus\{O\}$ is affine with $E_i^\natural$ trivialized there by $B$.

The invariant vector fields of the original groups in the algebraic Lie frames are $\partial_{y_j}$, the
fields $D_z,D_v$ of~\eqref{eq:53.7}, $\partial_x$, $w\partial_w$ and $\partial_{y_0}$; those of the central groups are
$\partial_{y_j}$, $\partial_x$, $w\partial_w$ and $\partial_{y_0}$.  Each is a derivation of the ring of its chart, given by
polynomials of degree at most $2$ in the generators with a fixed common denominator $d_0$.  As in the
paragraph on derivatives of \S\ref{sec:84.3}, a word of length $a$ in them maps a polynomial of degree
$b_0$ whose coefficients have absolute values summing to $\Sigma$ at an embedding to one of degree at most
$b_0+a$ and coefficient sum at most $\Sigma(C(1+a+b_0))^a$, and multiplies the common denominator by at most
$d_0^a$.  For a point $Q$ and a regular function $f$ the jet $\mathscr J_Qf(\xi)$ is
$\sum_{|\alpha|<M_{\rm j}}\xi^\alpha(D^\alpha f)(Q)/\alpha!$, the Taylor polynomial of $\xi\mapsto f(Q\exp\xi)$, over $\C$ and
over $\Cp$.

\subsection{Complex approximation at the distinguished embedding}
\label{sec:54.3}

At $\sigma_0$ the label $\theta\in N^{-1}\Z^d/\Z^d$ corresponds to the point $\exp(\Omega_\orig\theta')$ for a lift
$\theta'$ of $\theta$; we take the lift with source, toric additive and slot coordinates in $[0,1)$.  For a row
$r\in\Z^d$ with $\|r\|_\infty\le m$ the character is $\exp(\tau r(\theta+\Omega_\orig^{-1}\xi))$.

\begin{lemma}\label{lem:54.1}
There is a holomorphic function $\widehat\chi_r$ on the product of the complex groups of the blocks, with
$\widehat\chi_r(\exp\zeta)=\exp(\tau r\Omega_\orig^{-1}\zeta)$, which is the product over the blocks of the
following factors.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On the $i$-th marked block, with $r=(r_s,r_E)$:
  $\exp\bigl(\tau(r_s-r_E\Omega_{E_i}^{-1}\Xi_i)\cdot y\bigr)\,\chi^{E}_{r_E}(P)$ at $(y,P)$, where $\chi^E_{r_E}$ is a
  holomorphic character of $E_i^\natural(\C)$; on the chart, $\chi^E_{r_E}(X,Y,B)=\exp(-\tau c_rB)F_r(X,Y)$ with
  $c_r$ the second coordinate of $r_E\Omega_{E_i}^{-1}$, $|c_r|=O(m)$, and $F_r$ holomorphic on
  $E_i(\C)\smallsetminus\{O\}$.
\item On a toric block with period matrix $\begin{pmatrix}1&0\\\lambda&\tau\end{pmatrix}$:
  $\exp\bigl((\tau r_1-r_2\lambda)x\bigr)w^{r_2}$ at $(x,w)$.
\item On a slot: $\exp(\tau ry_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
$r\Omega_\orig^{-1}$ is integral on the lattice, so $\zeta\mapsto\exp(\tau r\Omega_\orig^{-1}\zeta)$ descends.  The
inverse of the marked period matrix is $\begin{pmatrix}1&0\\-\Omega_{E_i}^{-1}\Xi_i&\Omega_{E_i}^{-1}\end{pmatrix}$, which gives
(a): the factor in $P$ is a character of $E_i^\natural(\C)$, the vector kernel acts on it through the second Lie
coordinate, and $B\mapsto B-c$ is $v\mapsto v+c$.  The inverse of the toric period matrix is
$\begin{pmatrix}1&0\\-\lambda/\tau&1/\tau\end{pmatrix}$, and $\tau r(x,(\log w-\lambda x)/\tau)=\tau r_1x+r_2\log w-r_2\lambda x$.
\end{proof}

\begin{lemma}\label{lem:54.2}
Write $\iota(X,Y)=(X,-Y)$.  There are entire functions $F_{r,0},F_{r,1}$ of $X\in\C$ with
$F_r=F_{r,0}(X)+YF_{r,1}(X)$ on $E_i(\C)\smallsetminus\{O\}$, and a constant $C$ with
$\log\sup_{|X|\le T}|F_{r,\kappa}|\le Cm(1+T)^{1/2}$ for $\kappa=0,1$ and $T\ge1$.
\end{lemma}

\begin{proof}
Let $e_1,e_2,e_3$ be the roots of $4X^3-g_2X-g_3$, distinct since the discriminant is nonzero.  The function
$(F_r+F_r\circ\iota)/2$ is invariant under $\iota$, hence a continuous function of $X\in\C$, holomorphic off
$\{e_1,e_2,e_3\}$ and so entire; call it $F_{r,0}$.  The function $(F_r-F_r\circ\iota)/(2Y)$ is $\iota$-invariant and
holomorphic where $Y\ne0$; at a branch point $Y$ is a local coordinate of $E_i$, and the odd function
$F_r-F_r\circ\iota$ vanishes there, so the quotient is bounded near it; so it is an entire function $F_{r,1}$ of
$X$, and $F_r=F_{r,0}+YF_{r,1}$.  For the bound, at a point $x=(X,Y)$ the value $F_r(x)$ is $\chi^E_{r_E}$ at the
point of $E_i^\natural(\C)$ over $x$ with $B=0$, whose logarithm is $(z,\zeta_W(z))$ for $z$ with $\wp(z)=X$ in a fixed
fundamental domain, $\zeta_W$ the Weierstrass zeta function; so
$\log|F_r(x)|=-2\pi\,r_E\cdot\mathrm{Im}\bigl(\Omega_{E_i}^{-1}(z,\zeta_W(z))\bigr)$, which does not depend on the choice of
the logarithm, and $|\zeta_W(z)|\le C(1+|z|^{-1})\le C(1+|X|)^{1/2}$.  Hence $\log^+|F_r(x)|\le Cm(1+|X|)^{1/2}$, which
bounds $F_{r,0}$ on $|X|\le T$.  On the circle $|X|=2T+C_0$, $C_0=1+\max_k|e_k|$, one has $|Y|^2=4\prod_k|X-e_k|\ge4$, so
$|F_{r,1}|\le|F_r(x)|+|F_r(\iota x)|$ there; the maximum principle on the disc $|X|\le2T+C_0$ gives the bound for
$F_{r,1}$ on $|X|\le T$.
\end{proof}

\emph{Tubes and neighbourhoods.}  For a point $x$ of $E_i(\C)$ with coordinates $(Z_0:Z_1:Z_2)$ put
$\|Z_0\|(x)=|Z_0|/\|(Z_0,Z_1,Z_2)\|$; the \emph{tube} at threshold $\epsilon$ is the set of labels whose projection to some
$E_i$ has $\|Z_0\|<\epsilon$.  Outside the tubes at threshold $2\rho$ one has $|X|,|Y|\le1/(2\rho)$, and the vector
coordinate is at most $\rho^{-C}$: at a point with real parameters $\theta'$, the logarithm is
$\Omega_{E_i}\theta'_E+\Xi_i\theta'_s=(z,v)$, so $B=\zeta_W(z)-v$ with $|z|\ge c\rho^{1/2}$ modulo the lattice.  The source,
toric additive and slot coordinates are at most $1$, and $|w^{\pm1}|\le e^{C}$ on the toric blocks.  For a fixed
small $c$ the complex neighbourhood of size $c\rho$ in the parameters of a real point outside the tubes at
threshold $3\rho$ stays outside those at threshold $2\rho$, and the same bounds hold there with other
constants.  For a fixed source label $b/N$ on the $i$-th marked block the elliptic projections of the
labels form a translate of $E_i[N]$, since $N$ times the projection is the projection of $\mathcal R_i(b)$; so
Lemma~\ref{lem:84.5}, applied to the form $Z_0$ on each $E_i$ and to each slice, shows that the labels in the
tubes at threshold $8\rho$ form a fraction $O(\rho^c)$.  We fix $a_\rho\ge\max(110,100/c)$, so that this fraction
and $\rho$ itself are $O(R^{-100})$.  The labels whose projection to some $E_i$ is $O$, the \emph{exact pole rows},
form a fraction at most $n/N^2$ of each slice.

\emph{The approximant.}  Let $M_{\rm T}=\lceil B_2R\rceil$.  Let $\Lambda_r$ be the sum of the linear forms in the
exponents of Lemma~\ref{lem:54.1} (in $y$, $B$, the toric $x$ and the slots), of size at most
$W_0=Cm\rho^{-C}$ on the neighbourhoods, and $E_M$ the Taylor polynomial of degree $M_{\rm T}$ of
$\exp(\Lambda_r)$.  Write $F_{r,\kappa}=\sum_nc_{\kappa,n}X^n$ for each marked block; by Lemma~\ref{lem:54.2} and Cauchy's
inequality on the disc of radius $2/\rho$, $|c_{\kappa,n}|\le2^{O(m\rho^{-1/2})}(\rho/2)^n$, so the part
$F_{r,\kappa}^{\le M}$ of degree at most $M_{\rm T}$ differs from $F_{r,\kappa}$ by at most
$2^{O(m\rho^{-1/2})}2^{-M_{\rm T}}$ on $|X|\le1/\rho$.  Take
\[
  f_r=E_M\cdot\prod_{\text{toric}}w^{r_2}\cdot\prod_{i}\bigl(F^{\le M}_{r,0}(X)+YF^{\le M}_{r,1}(X)\bigr),
\]
the last product over the marked blocks, each factor in that block's coordinates.  It is a polynomial in the
original generators.  On the neighbourhoods its distance from $\widehat\chi_r$ is at most
$2^{-M_{\rm T}+O(m\rho^{-C})+O(\log(1/\rho))}\le2^{-M_{\rm T}/2}$, because $|\exp\Lambda_r-E_M|\le2^{-M_{\rm T}}e^{2W_0}$ and
$m\rho^{-C}+M_{\rm j}\log(m/\rho)+B_2=o(M_{\rm T})$.  Its degree is $O(M_{\rm T})$, and its coefficients have absolute values
summing to $2^{O(M_{\rm T}\log(2m))}$ at every embedding.  Round every coefficient to a Gaussian dyadic number with
$\lceil M_{\rm T}(\log2m)^2\rceil$ binary places; since there are $2^{O(\log M_{\rm T})}$ monomials, each at most
$\rho^{-O(M_{\rm T})}$ on the neighbourhoods, this costs $o(2^{-M_{\rm T}})$, and the rounded coefficients have joint
size and individual sizes above $v_0$ at most $B_2R^{O(1)}$, being integral outside $2$; we keep the name
$f_r$.  As in the paragraph on jets of \S\ref{sec:84.4}, Cauchy's estimates on the polydisc of
radius $c\rho$ in $\xi$ give, at every label outside the tubes at threshold $8\rho$, a jet difference of operator
norm at most $2^{-M_{\rm T}/2+O(M_{\rm j}\log(m/\rho))}\le2^{-B_2}$ in the original jet basis.

\subsection{Heights and the original right correction}
\label{sec:54.4}

The right correction of \S\ref{sec:85.2} is applied to the original arrays, with budget $Q_{\rm b}=B_2$,
for all shifts, jet coefficients and parameter coefficients at once.  Its factors are the curves
$E_i\subset\mathbb P^2$, with $\varsigma_i=Z_0$, $\delta_i=1$, $g_i=1$, polar divisor $D_i=\{O\}$ and proximity
$\lambda_{i,w}(x)=\log\bigl(\|Z_0\|_w\|(Z_0,Z_1,Z_2)\|_w/|Z_0|_w\bigr)$.  Write $C_w\ge1$ for constants depending only on the
place of $F$ below $w$ and equal to $1$ outside a fixed finite set of places.

\begin{lemma}\label{lem:54.3}
The projective height of the projection to $E_i$ of every original label is bounded independently of $N$
and of the label; so, by Lemma~\textup{\ref{lem:85.2}(1)}, $\sum_w\omega_w\lambda_{i,w}(\bar x)\le C_\lambda$ for every
such projection $\bar x\ne O$.
\end{lemma}

\begin{proof}
By \cite[Th\'eor\`eme~3]{Lan64} there are a quadratic form $q_E$ and a linear form $\ell_E$ on $E_i(\Qbar)$ with $h-q_E-\ell_E$
bounded.  A label with source coordinate $b/N$, $b\in[0,N)^{r_i}$, has projection $\bar x$ with
$N\bar x=\sum_jb_j\bar P_{ij}$, $\bar P_{ij}$ the image of $P^\natural_{ij}$; so $q_E(\bar x)=q_E(\sum_jb_j\bar P_{ij})/N^2$ and
$\ell_E(\bar x)=\ell_E(\sum_jb_j\bar P_{ij})/N$, which are bounded because $b_j/N\in[0,1)$ and $q_E,\ell_E$ extend to the real
span of the $\bar P_{ij}$.
\end{proof}

\begin{lemma}\label{lem:54.4}
There are $C$ and $c_{w_0}\ge0$, zero outside a fixed finite set of places $w_0$ of $F$, such that for every
number field $F'\supseteq F$, every place $w$ of $F'$ above $w_0$, and every original label whose projections
$\bar x_i$ avoid $O$, every original generator $g$ satisfies
\[
  \log^+|g|_w\le c_{w_0}+C\Bigl(\log^+|N|_w^{-1}+\sum_i\lambda_{i,w}(\bar x_i)\Bigr).
\]
\end{lemma}

\begin{proof}
For $X$ and $Y$, $\log^+|X|_w,\log^+|Y|_w\le\lambda_{i,w}(\bar x_i)+\log C_w$.  For the vector coordinate, cover
$E_i$ by finitely many affine opens $W_\kappa=E_i\cap D_+(H_\kappa)$ with forms $H_\kappa$ having no common zero, and fix
sections $\sigma_\kappa$ of the vector torsor over $W_\kappa$.  As in the proof of Lemma~\ref{lem:85.4}, for every point
some $\kappa$ has $|H_\kappa(y)|_w\ge C_w^{-1}\|y\|_w^{\deg H_\kappa}$; regular functions on $W_\kappa$ are at most $C_w$ at such points; and
the cocycles $\sigma_\kappa(P)+\sigma_{\kappa'}(P')-\sigma_{\kappa''}(P+P')$ are at most $C_w$ at normalized points.  Let $Q$ be the point of
$E_i^\natural$ of the label, with $NQ=\mathcal R_i(b)$, $b\in[0,N)^{r_i}$, over $\bar x$; put $x_s=s\bar x$ and let $\beta_s$ be
the vector coordinate of $sQ$ relative to $\sigma_{\kappa(x_s)}$.  From $(s+1)Q=sQ+Q$,
$\beta_{s+1}=\beta_s+\beta_1+c_s$ with $|c_s|_w\le C_w$.  Computing $\mathcal R_i(b)$ by at most $r_iN$ additions of the fixed
points $P^\natural_{ij}$, whose coordinates relative to the normalized sections are at most $C_w$, gives
$|\beta_N|_w\le C_w(r_iN+1)$ at infinite places and $|\beta_N|_w\le C_w$ at finite places.  So $|N\beta_1|_w\le C_w(r_i+2)N$ at
infinite places and $\le C_w$ at finite ones, and $\log^+|\beta_1|_w\le\log C_w+\log^+|N|_w^{-1}$.  The chart coordinate is
$B=\beta_1+\phi_\kappa(\bar x)$ with $\phi_\kappa=\sigma_\kappa-\sigma_B$ regular on $W_\kappa\cap\{Z_0\ne0\}$, which is closed in the affine space
$\{H_\kappa Z_0\ne0\}$; so $\log^+|\phi_\kappa(\bar x)|_w\le\log C_w+e_\kappa\lambda_{i,w}(\bar x)$ for a fixed $e_\kappa$.  The source and toric
additive coordinates and the slot coordinates are $a/N$ with $0\le a<N$, so their $\log^+|\cdot|_w$ is at most
$\log^+|N|_w^{-1}$.  A toric coordinate $w_t$ of a label of the unit block of $\beta_j$ satisfies $w_t^N=\beta_j^a\epsilon$ for a
root of unity $\epsilon$ and $0\le a<N$, so $|\log|w_t^{\pm1}|_w|\le|\log|\beta_j|_w|$; for the helper replace $\beta_j$ by $p$.  Take
$c_{w_0}$ to dominate these fixed quantities.
\end{proof}

For each original label $Q$ and each curve $i$, the \emph{Tate label} $\tau_i(Q)=(a,\epsilon)\in\{0,\dots,N-1\}\times\mu_N$ is
read from the central label $(b/N,a/N,\epsilon\pi^{c_ia})$ matched with the $i$-th component of $Q$ by
Lemma~\ref{lem:53.5}(b).  The Tate labels of the $i$-th block form a group isomorphic to $(\Z/N)\times\mu_N$,
the addition of central labels being followed by the subtraction of $(1,p^{c_i})$ at a carry; the group law does
not depend on the receiving place.  The labels themselves do in general: the subgroup of $E_i[N]$ with $a=0$ at $v$ is
carried by $g\in\Gal(F_N/F)$ to the one at $gv$.  We write $\tau_{i,v}(Q)$ for the label read at $v$, and every use below
is at one place at a time.

\begin{lemma}\label{lem:54.5}
There is $C_{v_0}$ such that at every place $w$ above $v_0$ of every finite extension $F'\supseteq F_N$, and for
every original label $Q$ and curve $i$ with $\tau_{i,w}(Q)\ne(0,1)$, where $\tau_{i,w}=\tau_{i,w|F_N}$, the coordinates $X,Y,B$ of the $i$-th component of $Q$
have $|\cdot|_w\le C_{v_0}$; so $\lambda_{i,w}(\bar x_i)\le\log C_{v_0}$.
\end{lemma}

\begin{proof}
By~\eqref{eq:53.9} the $i$-th component of $Q$ is $\Psi_i(x',u')$ with $x'=a/N+s_i\cdot b/N$ and
$u'=\epsilon\pi^{c_ia}\exp(\vartheta_ia/N+t_i\cdot b/N)$, so $|x'|_w\le1$ and $|u'|_w=p^{-c_ia/N}$.  If $0<a<N$, then $|u'|<1$ and
$|q_i/u'|<1$, and the power series~\eqref{eq:53.3} at $(\varpi_1,\varpi_2)=(u',q_i/u')$ have absolute value at most
$|12|_p^{-1}$; so $|X|\le|\Omega_i|^{-2}|12|_p^{-1}$, $|Y|\le|\Omega_i|^{-3}|12|_p^{-1}$ and
$|B|=|\Omega_i|^{-1}|Z(u')+x'|\le|\Omega_i|^{-1}|12|_p^{-1}$.  If $a=0$ and $\epsilon\ne1$, then $|u'-1|=1$, since $\epsilon$ has order
prime to $p$ and $|\exp(t_i\cdot b/N)-1|\le p^{-2}$; in~\eqref{eq:53.1} the terms with $n=0$ are
$\tfrac12+g(1/u')$ and $u'/(1-u')^2$, of absolute value at most $|2|_p^{-1}$ and $1$, the other terms have absolute value
less than $1$, except $E_2(q_i)/12$, of absolute value at most $|12|_p^{-1}$, and the same holds for $Y_T=u\,dX_T/du$; so the coordinates are again bounded.
\end{proof}

\emph{The shifts.}  Put $A_*=100$ and $L_*=\lceil R^{2A_*+5}\rceil$, and choose $L_*$ shifts $T_1,\dots,T_{L_*}$
independently and uniformly in $\prod_iE_i^\natural[N]$, regarded as points of the original groups with zero source,
toric and slot components.  A shift translates the labels within each slice of fixed source, toric and slot
labels, and its projections to the $E_i$ are independent and uniform in $E_i[N]$.  We require: (S1) for every
$i$ the $i$-th projections of the shifts are pairwise distinct; (S3) for every label, every $i$ and every infinite
place $w$ of $F_N$, fewer than $a_0$ indices $j$ have $\|Z_0\|(\bar x_i+T_{j,i})<1/N$ at $w$, for a fixed $a_0$.  Failure of
(S1) has probability at most $nL_*^2N^{-2}$; a single shift fails (S3) for a given triple with probability
$O(N^{-c})$, by Lemma~\ref{lem:84.5}(2) with $\epsilon=1/N$ on the translated grid, so $a_0$ failures occur with
probability at most $(CL_*N^{-c})^{a_0}$; the triples number $N^{O(1)}$, and $L_*=N^{o(1)}$, so a fixed $a_0$ makes
the total probability of failure tend to $0$, and for large $\ell$ we fix shifts with (S1) and (S3).  For
$g_i=1$ and $D_i=\{O\}$ the set $\mathrm{Bad}_i$ of \S\ref{sec:85.2} is the diagonal of $E_i^2$, so condition
(S2) there is (S1).  Condition (S4) there is replaced by the following consequence of (S1) and
Lemma~\ref{lem:54.5}: at a place $w\mid v_0$, on every translate $Q+\{T_1,\dots,T_{L_*}\}$ at most one index
$j$ has $\tau_{i,w}(Q+T_j)=(0,1)$, because $\tau_{i,w}(Q+T_j)=\tau_{i,w}(Q)+\tau_{i,w}(T_j)$ and the $\tau_{i,w}(T_j)$ are pairwise
distinct; every other index has $\lambda_{i,w}\le\log C_{v_0}$.

\emph{The other places, blocks and the right factor.}  At an infinite place a good index has
$\lambda_{i,w}\le\log N+O(1)$.  At a finite place $w\nmid v_0$ put
$b^{\rm prox}_w=\sum_i\sum_{\{j_0,j_1\}}a_w(T_{j_0,i},T_{j_1,i})$, with $a_w$ from Lemma~\ref{lem:85.5}, applied to
$E_i\subset\mathbb P^2$ and the form $Z_0$ (its hypotheses are the embedding, the form and a pair of distinct
torsion points, which is a tuple outside $\mathrm{Bad}_i$); then $\sum_w\omega_wb^{\rm prox}_w\le C_0nL_*^2=R^{O(1)}$, and on
every translate at most one index exceeds $b^{\rm prox}_w$ in factor $i$.  At infinite places put
$b^{\rm prox}_w=C(1+\log N)$ and above $v_0$ put $b^{\rm prox}_w=\log C_{v_0}$.  So at every place at most
$c_1=n\max(a_0,1)$ indices of a translate are exceptional.  By Lemmas~\ref{lem:54.3}
and~\ref{lem:54.4}, the weighted sum over all places of the logarithms of the coefficient maxima of one row
is at most $H_{\rm row}=B_2R^{O(1)}$.  The blocks, the bounds $b_w$ and their sum, the block correction
Lemma~\ref{lem:85.6} and the right factor are then exactly as in \S\ref{sec:85.2}: the right
factor $\mathsf C_0$, tensored with the jet identity and zero on the discarded rows, differs from the identity
by normalized rank $O(R^{-100})$; the corrected original arrays have joint size $B_2R^{O(1)}$ and individual size
$B_2R^{O(1)}$ at every place above $v_0$, also when $p=2$; and $\mathsf C_0$ is the same for all parameter
coefficients.

\emph{The centrals need no correction.}  A central generator at a central label is a source, toric additive
or slot coordinate $a/N$, a coordinate $w=\epsilon\pi^{c_ia}$ of an $\mathsf M_i^\cen$ or of the helper (with $c_i=1$), or a
root of unity; so $\log^+|g^{\pm1}|_w\le\log^+|N|_w^{-1}+c\,|\log|p|_w|$ at every place $w$, with $c=\max_ic_i$, and
$\sum_w\omega_w(\log^+|N|_w^{-1}+c|\log|p|_w|)=O(\log m)$.  Hence the value at the central labels of a polynomial of degree
$D$ in the central generators whose coefficients have joint size $H$ has joint size at most
$H+O(D\log m)+\log(\#\text{monomials})$, simultaneously for all labels, with no right correction.

\subsection{The local polynomial at a receiving place}
\label{sec:54.5}

Introduce formal indeterminates $\Lambda'$, one for each of the fixed local numbers
\[
  \Lambda_*=\bigl(\Omega_i^{-1},\ \vartheta_i,\ s_{ij},\ t_{ij},\ l_j\bigr);
\]
the true values $\Lambda_*$ lie in $K_0$, and none of them is assumed algebraic.  Let $f$ be the rounded approximant
of a character (\S\ref{sec:54.3}), a polynomial in the original generators with coefficients in $F$,
and let $D_f=B_2R^{O(1)}$ bound its degree and the joint and $v_0$-adic sizes of its coefficients; so $D_f=o(P)$.

\emph{The construction.}  Substitute in $f$, on the $i$-th marked block,
\[
  X=\omega_i'^2X_T,\qquad Y=\omega_i'^3Y_T,\qquad B=\omega'_i\bigl(Z+x+s'_i\cdot y\bigr),
\]
with $X_T,Y_T,Z$ the power series~\eqref{eq:53.3} in two disc variables
$(\varpi_{1,i},\varpi_{2,i})$; on the unit block of $\beta_j$ replace the original toric coordinate by $w\cdot\exp(l'_jx)$; and
leave the helper and the slots unchanged.  This gives a power series in the disc variables whose coefficients
are polynomials in the central generators and in $\Lambda'$ times exponentials $\exp(l_j'kx)$.  Truncate it at total
degree $\mathsf n_1=\lceil C_1P/\rho\rceil$ in all the disc variables together.  Then replace every retained monomial
$\prod_i\varpi_{1,i}^{\alpha_i}\varpi_{2,i}^{\beta_i}$ by
\begin{equation}\label{eq:54.1}
  \prod_ip^{c_i\beta_i}w_i^{\alpha_i-\beta_i}\exp\Bigl(\vartheta'_i\bigl((\alpha_i-\beta_i)x_i+\beta_i\bigr)+(\alpha_i-\beta_i)\,t'_i\cdot y_i\Bigr),
\end{equation}
where $x_i,w_i$ are the coordinates of the $\Ga\times\Gm$ factor of $\mathsf M_i^\cen$ and $y_i$ its source coordinates;
and replace the product of all the exponentials in a term by its Taylor polynomial of total degree $\mathsf n_2=\lceil
C_2P\rceil$ in the indeterminates $(\vartheta',t',l')$.  Call the result $\widetilde F=\widetilde F_f$; it is a polynomial in the
central generators (Laurent in each $w$) and in $\Lambda'$, with coefficients in $F$, and it does not depend on the
label or on the receiving place.

\begin{lemma}\label{lem:54.6}
\textup{(a)} $\widetilde F$ has degree $PR^{O(1)}$, and its coefficients have joint size and $v_0$-adic size
$PR^{O(1)}$.

\textup{(b)} Let $v$ be a receiving place and $Q$ an original label whose Tate labels $\tau_{i,v}(Q)=(a_i,\epsilon_i)$ all satisfy
$\rho\le a_i/N\le1-\rho$, with matched central label $Q^\cen$.  If $C_1$ and then $C_2$ are large, then, coefficientwise
at $v$,
\[
  \bigl|\mathscr J_Qf(\xi)-\mathscr J_{Q^\cen}\widetilde F\bigl(K_*\xi;\Lambda_*\bigr)\bigr|_v\le2^{-60P},
\]
the jets on the left and on the right being along the invariant fields of the original and of the central
groups in the algebraic Lie frames.
\end{lemma}

\begin{proof}
(a) The substitution multiplies degrees by at most $3$ in $\omega'$ and adds the linear terms in $x$ and $s'\cdot y$; the
power series have coefficients in $\tfrac1{12}\Z$ of absolute value polynomial in the degree, so after the truncation at
$\mathsf n_1$ the coefficients have archimedean size $O(D_f\log(2+\mathsf n_1))+D_f$.  In~\eqref{eq:54.1} the factor
$p^{c_i\beta_i}$ has archimedean size $O(\mathsf n_1)$ and $p$-adic absolute value at most $1$, the Laurent exponents are
at most $\mathsf n_1$ in absolute value, and the Taylor polynomials of degree $\mathsf n_2$ of exponentials of linear forms
with integer coefficients at most $\mathsf n_1+D_f$ have coefficients $\prod\kappa^{e}/e!$ of archimedean size
$O(\mathsf n_2\log(2+\mathsf n_1+D_f))$, with $\mathsf n_2!$ as a common denominator, of $p$-adic size $\mathsf n_2/(p-1)$.  Since
$\mathsf n_1=PR^{O(1)}$, all sizes are $PR^{O(1)}$.

(b) Let $c'=Q^\cen\exp\eta$ with $|\eta|_v\le p^{-2}$ in the central Lie coordinates, so that $c'$ has coordinates
$y'=y_c+\eta_y$, $x'=x_c+\eta_x$, $w'=w_ce^{\eta_w}$ on each block; here $|x'|_v,|y'|_v\le1$, the coordinates of $Q^\cen$ being
$a/N$ with $p\nmid N$.  Put $G=f\circ\Phi$, with $\Phi$ the product of the homomorphisms~\eqref{eq:53.9}.  On the $i$-th
marked block, $\Phi_i(y',x',w')$ has $E_i^\natural$-component $\Psi_i(x'+s_i\cdot y',u')$ with
$u'=w'\exp(\vartheta_ix'+t_i\cdot y')$, so $G(c')$ is $f$ evaluated at $X=\Omega_i^{-2}X_T(u')$, $Y=\Omega_i^{-3}Y_T(u')$,
$B=\Omega_i^{-1}(Z(u')+x'+s_i\cdot y')$.  With $\varpi_{1,i}=u'$ and $\varpi_{2,i}=q_i/u'$ one has
$|\varpi_{1,i}|_v=p^{-c_ia_i/N}$ and $|\varpi_{2,i}|_v=p^{-c_i(1-a_i/N)}$, both at most $p^{-c_i\rho}\le p^{-\rho}$, since
$|e^{\eta_w}|=|\exp(\cdot)|=1$; and the identity
\[
  \varpi_{1,i}^{\alpha}\varpi_{2,i}^{\beta}=p^{c_i\beta}w'^{\,\alpha-\beta}\exp\Bigl(\vartheta_i\bigl((\alpha-\beta)x'+\beta\bigr)+(\alpha-\beta)t_i\cdot y'\Bigr)
\]
holds, because $q_i=p^{c_i}e^{\vartheta_i}$.  On the unit block of $\beta_j$, $\Phi_{\beta_j}$ multiplies $w'$ by $e^{l_jx'}$.

\emph{First truncation.}  The composite of $f$, a polynomial of degree at most $D_f$ whose coefficients have $v$-adic
absolute value at most $2^{D_f}$, with the power series~\eqref{eq:53.3}, whose coefficients have $p$-adic
absolute value at most $|12|_p^{-1}$, and with the bounded quantities $\Omega_i^{-1},x',y',s_{ij}$, is a power series in the
disc variables each of whose coefficients is at most $2^{O(D_f)}$ at the true values, independently of its degree, by
the ultrametric inequality.  Every monomial of total degree $n$ in the disc variables is at most $p^{-\rho n}$ at $c'$.  So
discarding the degrees above $\mathsf n_1$ changes the value at $c'$ by at most $2^{O(D_f)-\rho\mathsf n_1}$.

\emph{Second truncation.}  In~\eqref{eq:54.1} at the true values, $|p^{c_i\beta}w'^{\,\alpha-\beta}|_v=p^{-c_i(\alpha a_i/N+\beta(1-a_i/N))}\le1$;
this is the point where the two disc variables control the inverse powers of $w'$.  The exponent of the exponential is
a sum of terms $\vartheta_i\kappa$, $t_{ij}\kappa'$ and $l_j\kappa''$ with $|\kappa|_v,|\kappa'|_v,|\kappa''|_v\le1$, because the integers
$\alpha-\beta$, $\beta$, $k$ are $p$-adic integers and $|x'|,|y'|\le1$; as $v_p(\vartheta_i),v_p(t_{ij}),v_p(l_j)\ge2$, its terms of
total degree $e$ in the true values of $(\vartheta',t',l')$ have absolute value at most $p^{-2e+e/(p-1)}\le p^{-e}$.  So
the Taylor truncation at $\mathsf n_2$ costs at most $2^{O(D_f)}p^{-\mathsf n_2}$, with no loss depending on $\mathsf n_1$.

Hence $|G(c')-\widetilde F(c';\Lambda_*)|_v\le2^{O(D_f)}\bigl(2^{-\rho\mathsf n_1}+2^{-\mathsf n_2}\bigr)\le2^{-80P}$ on the polydisc
$|\eta|\le p^{-2}$, for $C_1$ and then $C_2$ large, since $D_f=o(P)$.  Both $\eta\mapsto G(Q^\cen\exp\eta)$ and
$\eta\mapsto\widetilde F(Q^\cen\exp\eta;\Lambda_*)$ are given by power series converging on this closed polydisc, on which the
Gauss norm is the supremum; so their Taylor coefficients of degree $|\alpha|<M_{\rm j}$ differ by at most
$2^{-80P}p^{2M_{\rm j}}$.  By Lemma~\ref{lem:53.5}(c), $G(Q^\cen\exp\eta)=f(Q\exp(K_*^{-1}\eta))$, so
$\mathscr J_Qf(\xi)=\mathscr J_{Q^\cen}G(K_*\xi)$, and the substitution $\eta=K_*\xi$, with $|K_*|_v\le C$, costs $O(M_{\rm j})$ bits.
As $M_{\rm j}=o(P)$ the claim follows.
\end{proof}

\emph{The raw samples.}  The \emph{raw sample} at a receiving place $v$ is the matrix $D_v(\Gamma)$, $\Gamma=(K,\lambda)$, whose
row at an original label $Q$ satisfying the hypothesis of Lemma~\ref{lem:54.6}(b) is multiplication by
$\mathscr J_{Q^\cen}\widetilde F(K\xi;\lambda)$, the variables $\lambda$ standing for $\Lambda'$ and $K=(K_j)_j$ for variable blocks,
identical pairs sharing a block; and whose other rows are zero.  In the jet, a power $(w\,e^{(K\xi)_w})^{\kappa}$ with
$|\kappa|\le\mathsf n_1+D_f$ contributes the coefficients $\kappa^e/e!$, $e<M_{\rm j}$.  So $D_v(\Gamma)$ is a polynomial in
$\Gamma$ with coefficients in $F_N$, of degree $PR^{O(1)}$, whose coefficients, as a whole array, have joint size and
$v$-adic size $PR^{O(1)}$, by Lemma~\ref{lem:54.6}(a) and the bound for central generators.  Its rows are placed in
the order of the original labels, through the matching.  The omitted rows, those with some $a_i/N$ within $\rho$ of
$\{0,1\}$, where $\tau_{i,v}(Q)=(a_i,\epsilon_i)$, form a fraction at most $n(2\rho+2/N)=O(R^{-100})$, and they include the exact pole rows and the rows
excluded in Lemma~\ref{lem:54.5}.

\subsection{Complete samples and localization}
\label{sec:54.6}

\emph{Original shifts.}  For each required row $r$ let $L_r$ be the jet multiplier of the rounded approximant $f_r$ on the
original register, zero on the exact pole rows, followed by the right factor $\mathsf C_0$.  At $\sigma_0$ it differs from
multiplication by the character jet by a matrix of norm at most $2^{-B_2}$, by the jet estimate of
\S\ref{sec:54.3} on the rows outside the tubes, plus a matrix of normalized rank $O(R^{-100})$, from the rows
in the tubes, the exact pole rows and $\mathsf C_0-I$; the log norm of this rank error is $B_2R^{O(1)}$, by subtraction
of bounded arrays.  Its coefficients have joint size and sizes above $v_0$ at most $B_2R^{O(1)}$.  This is
\textup{(X3)}.

\emph{Complete samples.}  At a receiving place $v$ let $D_{v,*}$ be the uncorrected original multiplier on the rows
retained in Lemma~\ref{lem:54.6}(b), zero on the others, and $\Gamma_*=(K_*,\Lambda_*)$.  By that lemma,
$|D_{v,*}-D_v(\Gamma_*)|_v\le2^{-60P}$.  Put
\[
  E_v=L_r-D_{v,*}=D^\orig(\mathsf C_0-I)+(D^\orig-D_{v,*}),
\]
$D^\orig$ the uncorrected original multiplier; it has normalized rank $O(R^{-100})$, by the two supports, and $v$-adic log
norm $PR^{O(1)}$, because $L_r$ has individual size $B_2R^{O(1)}$ at $v$ and the entries of $D_{v,*}$ are bounded on the
retained rows by Lemma~\ref{lem:54.5} and the jet costs.  Its entries lie in $F_N$.  Lemma~\ref{lem:85.7}, with
$H=PR^{O(1)}$, $\epsilon_0=50P$, the $N^{O(1)}$ rows and columns and ${\rm rd}(F_N)=m^{O(1)}$, gives $\widehat E_v$ over $F_N$ of rank at most
that of $E_v$, with $|\widehat E_v-E_v|_v\le2^{-50P}$ and joint and local sizes $PR^{O(1)}$.  The \emph{complete polynomial
sample} is
\[
  L_{r,v}(\Gamma)=D_v(\Gamma)+\widehat E_v,\qquad
  L_r-L_{r,v}(\Gamma_*)=\bigl(D_{v,*}-D_v(\Gamma_*)\bigr)+\bigl(E_v-\widehat E_v\bigr),
\]
so $|L_r-L_{r,v}(\Gamma_*)|_v\le2^{-50P}$.  It has degree and joint coefficient and sample size $PR^{O(1)}$ at nodes of
polynomial size.  This is \textup{(X4)}, with $\lambda=\Lambda'$ and $s_\lambda$ the number of entries of $\Lambda'$.  Nothing here depends on
the scalar variables of $H(K,y)$.

\emph{Central samples at a complex embedding.}  Fix an outgoing embedding $\sigma$ and an integral $\Gamma=(K,\lambda)$ with
entries of absolute value at most $m^2$ and strictly diagonally dominant blocks; put $M_\xi^{-1}=\Omega_\cen^{-1}K$, of norm
and inverse norm $m^{O(1)}$, since a strictly diagonally dominant integral block has determinant of absolute value at
least one.  The central labels at $\sigma$ are the points $\exp(\Omega_\cen\theta)$, $\theta=G_0(v,\sigma)\theta_\orig$, with coordinates
$y=\theta_y$, $x=\theta_x$, $w=\exp(c_i\log p\,\theta_x+\tau\theta_t)$ on the factor of $\mathsf M_i^\cen$ (with $c_i=1$ for the helper
and $c_i=0$ for $\mathsf D_0$) and $y_0=\theta_0$ on the slots.  Let $G(\theta)$ be the multiplier of $\sigma(D_v(\Gamma))$ before jets are
taken, as a function of the real parameters with the additive ones in $[0,1)$.  It is a polynomial in $y,x,y_0$ and a
Laurent polynomial in the $w$, with the coefficients of $\sigma(\widetilde F)$ at the integer values $\lambda$; on the complex
neighbourhood $\{|\mathrm{Re}\,\theta|\le2,\ |\mathrm{Im}\,\theta|\le1\}$ it is holomorphic with $\log\sup|G|\le H_1=PR^{O(1)}$, because
$|w^{\pm1}|\le p^{2c}e^{2\pi}$ there.  There are no pole tubes on the central side.  It is not periodic in the additive
parameters $\theta_y,\theta_x,\theta_0$.

\emph{Cutoff with additive strips.}  Let $Y_{\rm cut}$ be the set of real parameters every additive coordinate of
which has distance at least $5\rho$ from $\Z$.  Put $Q_{\rm c}=\lceil PR^{C_3}\rceil$, $s_{\rm c}=c'\rho/Q_{\rm c}$ with a fixed $0<c'\le1$,
and
$\chi=\mathbf 1_{Y_{\rm cut}}*\psi_{s_{\rm c}}^{*Q_{\rm c}}$ for a fixed smooth probability density $\psi$ in the unit ball.  By
Lemma~\ref{lem:85.9}, $0\le\chi\le1$, $\chi=1$ where every additive coordinate has distance at least $6\rho$ from $\Z$,
$\chi=0$ where one has distance less than $4\rho$, and $|\partial^\alpha\chi|\le(C_\psi/s_{\rm c})^{|\alpha|}$ for $|\alpha|\le Q_{\rm c}$; so
$g=\chi G$, with $G$ evaluated at the representatives in $[0,1)$, is smooth and periodic on $\R^d/\Z^d$.  The rows near
which $\chi\ne1$ have an additive coordinate within $6\rho$ of $\Z$, a fraction at most $d(12\rho+2/N)=O(R^{-100})$ in
each slice; extend the good analytic jets by zero there.  Their difference from the complete sample has normalized
rank $O(R^{-100})$, by these omissions, the omitted rows of $D_v$ and the lifted rank term $\sigma(\widehat E_v)$, and log
norm $PR^{O(1)}$, by subtraction of bounded matrices.

\emph{Fourier bounds and boxes.}  With these $G$, $\chi$, $Q_{\rm c}$ and $s_{\rm c}$, the estimates~\eqref{eq:85.5},
\eqref{eq:85.6}, \eqref{eq:85.7} and~\eqref{eq:85.8} of \S\ref{sec:85.3} hold with the same proofs: by
Leibniz, Lemma~\ref{lem:85.9} and Cauchy's estimates on the support of $\chi$,
$|\partial^\alpha g|\le2^{H_1}(C_4Q_{\rm c}/\rho)^{|\alpha|}$ for $|\alpha|\le Q_{\rm c}$, so
$|\hat g(z)|\le2^{H_1}(C_4Q_{\rm c}/(2\pi\rho\|z\|_\infty))^{Q_{\rm c}}$ for $z\ne0$; with $L_{\rm F}=\lceil C_5Q_{\rm c}/\rho\rceil$, $C_5\ge4C_4$, the
frequencies with $\|z\|_\infty>L_{\rm F}$ contribute at most $2^{H_1+O(M_{\rm j}\log m)-Q_{\rm c}}\le2^{-PR^{T_{\rm loc}}}$ in operator norm,
for $C_3$ chosen so large that $H_1+M_{\rm j}\log m+PR^{T_{\rm loc}}=o(Q_{\rm c})$; at a retained row $g=G$ near the row, so the
jet multiplier of $G$ is $\sum_z\hat g(z)\mathrm{Mult}(\chi'_z)$ with $\chi'_z=\exp(\tau z(\theta+M_\xi^{-1}\xi))$; and, with
$s_{\rm F}=\lceil L_{\rm F}R^{40}\rceil\le N$ (which uses $PR^C=o(N)$) and the partition of each cube $Ni+[0,N)^d$ into boxes with
sides in $[s_{\rm F},3s_{\rm F}]$, the box-diagonal part of the retained Fourier sum differs from it on a fraction
$O_d(R^{-40})$ of the columns.  By Lemma~\ref{lem:85.8}, applied to $M_\xi^{-1}$, both parts have log norm $PR^{O(1)}$ in
the character basis.  So, for every fixed $T_{\rm loc}$, each complete shift can be changed by an error of operator norm at
most $2^{-PR^{T_{\rm loc}}}$ in the original jet basis so as to preserve the common Fourier boxes, of side $PR^{O(1)}$, up to
normalized rank $O(R^{-40})$, the two parts having log norm $PR^{O(1)}$ in the character basis.  This is \textup{(X6)}.

\subsection{The exclusion datum}
\label{sec:54.7}

\begin{proposition}\label{prop:54.7}
Suppose that \textup{(i)--(iii)} of Theorem~\textup{\ref{thm:53.6}} hold at a large prime $\ell$.  Then the objects
of \S\S\textup{\ref{sec:53.4}} and~\textup{\ref{sec:54.1}--\ref{sec:54.6}} form an exclusion datum at
$(\ell,w,h_0,S)$ in the sense of \S\textup{\ref{sec:86.0}}, with the tensor order $k$, the rank $d$, one block for
each pair of sizes $r_i+2$, $2$, $2$ and $1$ for the marked, helper, unit and slot pairs, $j\sim j'$ when the pairs $j$
and $j'$ are identical, $s_\lambda$ the number of entries of $\Lambda'$, and $\Gamma_*=(K_*,\Lambda_*)$.
\end{proposition}

\begin{proof}
\textup{(X1)}: the jet register is that of \S\ref{sec:86.1} for the labels $N^{-1}\Z^d/\Z^d$; the matrix $\Omega_\orig$ is fixed,
and $\Omega_\cen^\sigma=\Omega_\cen$ is the same fixed matrix at every outgoing embedding, block diagonal for the pairs, so all
four norms are $O(1)$.  \textup{(X2)} is \S\ref{sec:54.1}.  \textup{(X3)}, \textup{(X4)} and \textup{(X6)} are
\S\S\ref{sec:54.4}--\ref{sec:54.6}; identical pairs carry identical data, so the true blocks
$K_{j,*}$ of identical pairs agree and $\Gamma_*$ is a point of the variables of \textup{(X4)}.  \textup{(X5)} is the matching of
\S\ref{sec:53.4}, a group isomorphism by Lemma~\ref{lem:53.5}(b).  \textup{(X7)} holds because hypotheses
\textup{(i)--(iii)} of Theorem~\ref{thm:53.6} are those of Theorem~\ref{thm:3.1} read with these
$\Omega_\orig$, $\Omega_\cen^\sigma$, $G_0(v,\sigma)$, receiving places and outgoing embeddings, and the $K_*$ of (ii) is the $K$-part of
$\Gamma_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:53.6}}]
If (i)--(iii) held at a large prime $\ell$, Proposition~\ref{prop:54.7} would give an exclusion datum there with
$h_0=O(\ell^\eta)$ and fixed parameters, contradicting Proposition~\ref{prop:86.1}.
\end{proof}

\section{Proof of Theorem~\ref{thm:52.1}}
\label{sec:55}

\subsection{Preparation}
\label{sec:55.1}

\begin{lemma}\label{lem:55.1}
Given the data of Theorem~\textup{\ref{thm:52.1}}, there are a number field $F\subset k_0$ and data
\textup{(M1)--(M4)} over $F$, with $t_0=0$, satisfying the hypotheses of Theorem~\textup{\ref{thm:52.1}}, and an
invertible polynomial map $\Theta$ with coefficients in $k_0$, whose inverse is polynomial, such that the tuple
$z'_{\rm T}$ of~\eqref{eq:52.2} for the new data is $\Theta(z_{\rm T})$.  Consequently
Theorem~\textup{\ref{thm:52.1}(a)--(b)} for the new data implies it for the given data.
\end{lemma}

\begin{proof}
\emph{The curves.}  Let $K$ be a finite extension of $\Q_p$ in $\Cp$ containing $q_i$ and $\Omega_i$ for all $i$.  Write
$v_p(q_i)=c/e'$ with integers $c,e'\ge1$.  Then $q_i^{e'}/p^c$ is a unit of $K$; its power to the order $f_K$ of
the multiplicative group of the residue field is a principal unit, and a further power to $p^{n}$, $n$ large, lies
in $1+p^3\cO_K$, where $\exp$ and $\log_p$ are inverse to each other.  So for $s_i=e'f_Kp^n$ one has
$q_i^{s_i}=p^{c'_i}e^{\vartheta'_i}$ with $c'_i=cf_Kp^n$ and $\vartheta'_i=\log_p(q_i^{s_i})=s_i\log_pq_i$, of valuation at least
$2$.  The subgroup $\phi_{E_i}(\mu_{s_i})$ consists of $k_0$-points of $E_i$; let $\alpha_i\colon E_i\to E'_i$ be the
quotient isogeny over $k_0$.  By Tate's isogeny theorem (\S\ref{sec:53.1}), $E'_i$ is isomorphic to
$E_{q_i^{s_i}}$, so $v_p(j(E'_i))<0$ and its Tate parameter is $q'_i=q_i^{s_i}$.  Fix a model of $E'_i$ over $k_0$ and
a solution $\Omega'_i$ of~\eqref{eq:52.1}.  Pulling back invariant differentials,
$\alpha_i^*(dx'/y')=\kappa_i\,dx/y$ with $\kappa_i\in k_0^\times$; through the parametrizations~\eqref{eq:53.5}, $\alpha_i$ becomes an isogeny $E_{q_i}\to E_{q_i^{s_i}}$ with kernel
$\phi_{q_i}(\mu_{s_i})$; by Tate's classification of isogenies between Tate curves \cite[``Isogenies'', Theorem,
p.~16, and its proof, p.~17]{Tat95} it is induced by $u\mapsto u^{n}$ with $q_i^{s_im}=q_i^{n}$ for some $m\ne0$, so $n=s_im$ and its
degree is $s_im^2$, which equals $s_i$, whence $m=\pm1$.  So $\alpha_i\circ\phi_{E_i}=\pm\,\phi_{E'_i}\circ(u\mapsto u^{s_i})$,
and this reads $\kappa_i\Omega_i=\pm s_i\Omega'_i$; so $\Omega'_i=\pm(\kappa_i/s_i)\Omega_i$.

\emph{The Eisenstein series.}  For $s\ge1$, with $X_{T,q^s}$ the function~\eqref{eq:53.1} for the parameter
$q^s$,
\begin{equation}\label{eq:55.1}
  s^2X_{T,q^s}(u^s)=X_T(u)+\sum_{\xi^s=1,\ \xi\ne1}\bigl(X_T(u\xi)-X_T(\xi)\bigr).
\end{equation}
Over $\C$ both sides are elliptic for $\Lambda_q$; they have double poles exactly at the points of $\mu_sq^{\Z}$ in
the variable $u$, with the same principal part $(z-z_0)^{-2}$ in $z=\log u$, by Lemma~\ref{lem:53.2}(e)
(on the left $X_{T,q^s}(e^{sz})=\wp_{\Lambda_{q^s}}(sz)$); and both are $z^{-2}+O(z)$ at $z=0$.  So their difference is
constant and zero.  As power series in $(\varpi_1,\varpi_2)=(u,q/u)$ with coefficients in $\Q(\mu_s)$, the terms
being power series in $(\xi\varpi_1,\xi^{-1}\varpi_2)$, in $(\varpi_1^s,\varpi_2^s)$ and in $q=\varpi_1\varpi_2$,
identity~\eqref{eq:55.1} transfers to $\Cp$ by Lemma~\ref{lem:53.1}, also when $p\mid s$.  Take the
part of each side made of the monomials $\varpi_1^a\varpi_2^b$ with $a=b$, the constant term in $u$ for fixed $q$:
by~\eqref{eq:53.3} it is $E_2(q)/12$ for $X_T(u)$ and $X_T(u\xi)$, and $E_2(q^s)/12$ for $X_{T,q^s}(u^s)$.  So
\begin{equation}\label{eq:55.2}
  E_2(q^s)=\frac{E_2(q)}s-\frac{12\,S}{s^2},\qquad S=\sum_{\xi^s=1,\ \xi\ne1}X_T(\xi).
\end{equation}
For $\xi\ne1$, $X_T(\xi)=\Omega^2X(\phi_E(\xi))$ with $\phi_E(\xi)\in E[s]\subset E(k_0)$, so $S=\varsigma\Omega^2$ with
$\varsigma\in k_0$.

\emph{The points and units.}  The isogeny induces $\alpha_i^\natural\colon E_i^\natural\to E_i'^\natural$ over $k_0$, and
$\Lie(\alpha_i^\natural)$ is invertible, because composing with the map induced by the dual isogeny gives
multiplication by $s_i$; by naturality of the logarithm,
$\log_{E_i'^\natural}\alpha_i^\natural(P^\natural)=\Lie(\alpha_i^\natural)\log_{E_i^\natural}P^\natural$.  The points $\alpha_i(P_{ij})$ are
independent modulo torsion, $\alpha_i$ having finite kernel.  Every point of $E_i'^\natural(K')$, $K'$ a finite extension
of $K$, is $\Psi'_i(s,u)$ with $s\in K''$, $u\in K''^\times$ for a finite extension $K''$, by Lemma~\ref{lem:53.3} and the
equivariance of $\phi_{E'_i}$.  For such a point a multiple has $u$ of valuation in $v_p(q'_i)\Z$, hence, after the
change $(s,u)\mapsto(s-a,uq_i'^{-a})$ by an element of the kernel, $u$ a unit; a further multiple makes $u$ lie in
$1+p^3\cO$, so $u=e^{t}$ with $v_p(t)\ge2$; and a further power of $p$ makes $v_p(s)\ge2$.  So there is a positive
integer $M$ with $M\alpha_i^\natural(P^\natural_{ij})=\Psi'_i(s_{ij},e^{t_{ij}})$ and $v_p(s_{ij}),v_p(t_{ij})\ge2$ for all $i,j$.
Likewise there is $M'$ with $\beta_j^{M'}=e^{l_j}$, $v_p(l_j)\ge2$; the $\beta_j^{M'}$ are still multiplicatively
independent modulo roots of unity, with $v_p=0$.  The curves $E'_i$ are pairwise nonisogenous.

\emph{The field.}  By Krasner's lemma the finite extension of $K$ generated by the $\Omega'_i$, $s_{ij}$, $t_{ij}$, $l_j$
and the completions of the fields of definition is generated over $\Q_p$ by an element of $k_0$; let $F$ be a
number field containing it, $i$, the models of the $E'_i$, the points $M\alpha_i^\natural(P^\natural_{ij})$ and the
$\beta_j^{M'}$, and $v_0$ the place of $F$ below the place of $k_0$ fixed by $k_0\hookrightarrow\Cp$; then
$F_{v_0}$ contains all of these local numbers, and the new data satisfy (M1)--(M4).

\emph{The map $\Theta$.}  By the above, the new tuple is
\begin{gather*}
  \Omega'_i=\pm\tfrac{\kappa_i}{s_i}\Omega_i,\qquad E_2(q'_i)=\tfrac{E_2(q_i)}{s_i}-\tfrac{12\varsigma_i}{s_i^2}\Omega_i^2,\qquad
  \log_pq'_i=s_i\log_pq_i,\\
  \mathsf L'_{ij}=M\Lie(\alpha_i^\natural)\mathsf L_{ij},\qquad \log_p\beta_j^{M'}=M'\log_p\beta_j ,
\end{gather*}
a triangular polynomial map over $k_0$ with invertible diagonal, whose inverse is polynomial.  A nonzero polynomial
$P_0$ of degree at most $D$ with coefficients of degree at most $e$ and height at most $h$ gives the nonzero
polynomial $P_0\circ\Theta^{-1}$, of degree at most $2D$, with coefficients in a field of degree bounded in terms of
$e$, $D$ and the fixed data and of height $O(1+h)$; and $P_0(z_{\rm T})=(P_0\circ\Theta^{-1})(z'_{\rm T})$.
\end{proof}

From now on the data are those of Lemma~\ref{lem:55.1}: (M1)--(M4) over $F$, with the hypotheses of
Theorem~\ref{thm:52.1}, and no additive slots.  Let $d$ be the rank of the list of \S\ref{sec:53.4},
each pair taken once: $d=\sum_i(r_i+2)+2+2t$.

\subsection{The group}
\label{sec:55.2}

In the fixed lattice bases (equivalently, the algebraic Lie frames) let $\mathsf G\subset\GL_d$ be the group of the
block-diagonal matrices with blocks
\begin{equation}\label{eq:55.3}
  \begin{pmatrix}1_{r_i}&0\\\mathsf B_i&\mathsf A_i\end{pmatrix}\ (1\le i\le n),\qquad
  M(\mathsf s,\nu)=\begin{pmatrix}1&0\\\mathsf s&\nu\end{pmatrix},\qquad
  \begin{pmatrix}1&0\\\mathsf g_j&\nu\end{pmatrix}\ (1\le j\le t),
\end{equation}
for the marked, helper and unit pairs, where $\mathsf A_i\in\GL_2$ with $\det\mathsf A_i=\nu$, the entries of $\mathsf B_i$,
$\mathsf s$ and $\mathsf g_j$ are free, and $\nu\ne0$ is common.  Let $\mathsf H\subset\mathsf G$ be the subgroup with $\mathsf B_i=0$,
$\mathsf A_i=M(c_i\mathsf s,\nu)$ and $\mathsf g_j=0$.  These are linear algebraic groups over $\Q$; $(\mathsf s,\nu)\mapsto M(c\mathsf s,\nu)$ is a
homomorphism, by $M(\mathsf s,\nu)M(\mathsf s',\nu')=M(\mathsf s+\nu\mathsf s',\nu\nu')$, so $\mathsf H\cong\{M(\mathsf s,\nu)\}$.

\begin{lemma}\label{lem:55.2}
\textup{(a)} The map sending $T\in\mathsf G$ to
\begin{equation}\label{eq:55.4}
  C_i=M(c_i\mathsf s,\nu)^{-1}\mathsf A_i,\qquad D_i=M(c_i\mathsf s,\nu)^{-1}\mathsf B_i,\qquad \gamma_j=\mathsf g_j/\nu
\end{equation}
is invariant under left multiplication by $\mathsf H$ and identifies $\mathsf H\backslash\mathsf G$ with
$\prod_i(\SL_2\times\mathrm M_{2\times r_i})\times\A^t$; every $T\in\mathsf G$ is uniquely $hT_0$ with $h\in\mathsf H$ and $T_0$ of helper
block $1$.  So $\mathsf G\cong\mathsf H\times\prod_i(\SL_2\times\A^{2r_i})\times\A^t$ as varieties, and $\mathsf G$ is geometrically
irreducible of dimension $2+\sum_i(3+2r_i)+t$.

\textup{(b)} $\Omega_\orig\in\mathsf G(\C)$, with $\nu=\tau$, $\mathsf s=\log p$, $\mathsf A_i=\Omega_{E_i}$, $\mathsf B_i=\Xi_i$, $\mathsf g_j=\log\beta_j$;
$\Omega_\cen\in\mathsf H(\C)$, with $\nu=\tau$, $\mathsf s=\log p$; and $K_*\in\mathsf G(K_0)$, with $\nu=1$, $\mathsf s=0$,
$\mathsf A_i=\mathsf K_i$, $\mathsf B_i=-\mathsf K_i\mathsf L_i$, $\mathsf g_j=-l_j$.

\textup{(c)} On the open set $\mathsf G^\circ$ where every $(C_i)_{12}\ne0$, the \emph{reading map}
\[
  \mathcal R(T)=\Bigl(-(C_i)_{12},\ 12(C_i)_{11}(C_i)_{12},\ -\tfrac{(C_i)_{22}}{(C_i)_{12}},\ -\adj(C_i)D_i,\ -\gamma_j\Bigr)
\]
is regular, left $\mathsf H$-invariant, and its restriction to the elements of $\mathsf G^\circ$ of helper block $1$ is an
isomorphism onto the open subset of $\A^{3n+2\sum r_i+t}$ where the first coordinates of the curves are nonzero.  It
satisfies $\mathcal R(K_*)=z_{\rm T}$, ordered as in~\eqref{eq:52.2}.
\end{lemma}

\begin{proof}
(a) For $h\in\mathsf H$ with helper block $M(\mathsf s_h,\nu_h)$, the blocks of $hT$ are $M(c_i\mathsf s_h,\nu_h)\mathsf A_i$,
$M(c_i\mathsf s_h,\nu_h)\mathsf B_i$, $M(\mathsf s_h,\nu_h)M(\mathsf s,\nu)$ and $\nu_h\mathsf g_j$, and the helper block of $hT$ gives
$M(c_i\mathsf s(hT),\nu(hT))=M(c_i\mathsf s_h,\nu_h)M(c_i\mathsf s,\nu)$; so~\eqref{eq:55.4} is invariant.  Taking $h$ with
$M(\mathsf s_h,\nu_h)=M(\mathsf s,\nu)^{-1}$ gives the unique $T_0$ of helper block $1$, whose blocks are $C_i$, $D_i$,
$\gamma_j$, with $\det C_i=1$ and no other condition.  (b) The marked period matrix has the block form, with
$\det\Omega_{E_i}=\tau$; the helper and unit period matrices are $M(\log p,\tau)$ and $M(\log\beta_j,\tau)$; the central ones
are $M(c_i\log p,\tau)$, the identity on sources, $M(\log p,\tau)$ and $M(0,\tau)$.  The blocks of $K_*$ are
$\begin{pmatrix}1&0\\-\mathsf K_i\mathsf L_i&\mathsf K_i\end{pmatrix}$ with $\det\mathsf K_i=1$, the identity, and
$\begin{pmatrix}1&0\\-l_j&1\end{pmatrix}$.  (c) At $K_*$, $C_i=\mathsf K_i$, $D_i=-\mathsf K_i\mathsf L_i$ and $\gamma_j=-l_j$, and
by~\eqref{eq:53.10} $\Omega_i=-(\mathsf K_i)_{12}$, $E_2(q_i)=-12\Omega_i(\mathsf K_i)_{11}$, $\log_pq_i=\vartheta_i=(\mathsf K_i)_{22}/\Omega_i$, and
$\mathsf L_i=-\mathsf K_i^{-1}D_i=-\adj(\mathsf K_i)D_i$.  Conversely $(\Omega,E_2,\vartheta)\mapsto\mathsf K$ of~\eqref{eq:53.10} is an isomorphism from
$\{\Omega\ne0\}\times\A^2$ onto $\{C\in\SL_2:C_{12}\ne0\}$, the entry $C_{21}=(C_{11}C_{22}-1)/C_{12}$ being forced; and $D_i$,
$\gamma_j$ are free.
\end{proof}

\subsection{Relabellings}
\label{sec:55.3}

\begin{lemma}\label{lem:55.3}
Let $N\ge2$ be prime to $p$, $v$ a receiving place and $\sigma$ an outgoing embedding, and define $\nu\in(\Z/N)^\times$ by
$\zeta_{\rm in}=\zeta_{\rm out}^{\,\nu}$, where $\zeta_{\rm in}=\sigma_0^{-1}(e^{\tau/N})$ and $\zeta_{\rm out}=\sigma^{-1}(e^{\tau/N})$ in
$F_N$.  In the lattice bases, the matching $G_0(v,\sigma)$ lies in $\mathsf G(\Z/N)$, with this $\nu$.
\end{lemma}

\begin{proof}
The maps of Lemma~\ref{lem:53.5} are the identity on the source coordinates and on the additive coordinates of
the toric blocks, so in each block the source rows of $G_0(v,\sigma)$ are those of the identity, and the columns of the
source basis vectors have $1$ in their own source coordinate and arbitrary entries below.  It remains to compute the
blocks on the pure parts.  Let $\pi_0=\sigma_0^{-1}(p^{1/N})$ and $\pi_\sigma=\sigma^{-1}(p^{1/N})$, for the real positive root;
then $\pi_0=\pi_\sigma\zeta_{\rm out}^{a_0}$ for some $a_0$.

\emph{The helper.}  The original basis of its $N$-division points at $\sigma_0$ is $e_1=(1/N,\pi_0)$, $e_2=(0,\zeta_{\rm in})$, the
labels of $(1/N,0)$ and $(0,1/N)$; the central basis at $\sigma$ is $f_1=(1/N,\pi_\sigma)$, $f_2=(0,\zeta_{\rm out})$; the matching
is the identity on points.  So $e_1=f_1+a_0f_2$, $e_2=\nu f_2$, a matrix $M(a_0,\nu)$.

\emph{A unit.}  The original basis is $e_1=(1/N,\beta_{j,0})$, $\beta_{j,0}=\sigma_0^{-1}(e^{\log\beta_j/N})$, and $e_2=(0,\zeta_{\rm in})$;
the central basis is $f_1=(1/N,1)$, $f_2=(0,\zeta_{\rm out})$.  At $v$, $\Phi_{\beta_j}^{-1}$ sends $e_1$ to
$(1/N,\beta_{j,0}e^{-l_j/N})$, and $(\beta_{j,0}e^{-l_j/N})^N=\beta_je^{-l_j}=1$, so this is $f_1+g f_2$ for some $g$; and $e_2$ goes to $\nu f_2$.

\emph{A curve.}  On the pure elliptic part of the $i$-th block (source labels $0$) the original basis at $\sigma_0$ is
$Q_k=\exp(\omega_k/N)$, $k=1,2$, for the basis of $\Omega_{E_i}$ of determinant $\tau$, so by
Lemma~\ref{lem:53.4}(a) $e_N(\bar Q_1,\bar Q_2)=\zeta_{\rm in}^{s_0}$ for the images $\bar Q_k\in E_i[N]$.  The central
basis at $\sigma$ is $f_1=(0,1/N,\pi_\sigma^{c_i})$, $f_2=(0,0,\zeta_{\rm out})$, whose images under $\Phi_i$ project to
$\phi_{E_i}(q_i^{1/N})$ and $\phi_{E_i}(\zeta_{\rm out})$ for the root $q_i^{1/N}=\pi_\sigma^{c_i}e^{\vartheta_i/N}$; by
Lemma~\ref{lem:53.4}(b), transported to $E_i$ by the isomorphism~\eqref{eq:53.5}, their pairing is
$\zeta_{\rm out}^{s_0}$.  The pairing is algebraic, so these identities hold in $F_N$.  If $A$ is the matrix of $G_0(v,\sigma)$ on
these bases, bilinearity gives $\zeta_{\rm in}^{s_0}=\zeta_{\rm out}^{s_0\det A}$, so $\det A\equiv\nu\pmod N$.  The same $\nu$
occurs in all blocks, which is the definition of $\mathsf G(\Z/N)$.
\end{proof}

\subsection{The complex inputs}
\label{sec:55.4}

Let $\mathsf M$ be the $1$-motive over $F$
\[
  \mathsf M=\bigoplus_i\bigl[\Z^{r_i}\to E_i,\ e_j\mapsto P_{ij}\bigr]\oplus\bigl[\Z\to\Gm,\ 1\mapsto p\bigr]\oplus\bigoplus_j\bigl[\Z\to\Gm,\ 1\mapsto\beta_j\bigr],
\]
$P_{ij}$ the image of $P^\natural_{ij}$.  Its Hodge realization $T_\Z(\mathsf M)$ is the lattice $V_\orig$, with its weight
filtration, and its de Rham realization is the Lie algebra of the universal vector extension with the algebraic
frames; the comparison between them is $\Omega_\orig$ \cite[(10.1.3), (10.1.7)--(10.1.9)]{Del74}.  Concretely, on the $i$-th block $T_\Z$ is
$H_1(E_i(\C),D_i;\Z)$ for $D_i=\{O,P_{i1},\dots,P_{ir_i}\}$, which consists of $r_i+1$ distinct points as the $P_{ij}$ are
independent modulo torsion; a path from $O$ to $P_{ij}$ lifted to $E_i^\natural(\C)$ from the identity to
$P^\natural_{ij}$ gives the column $(e_j,\xi_{ij})$, and loops give the columns $(0,\omega_k)$; on a toric block the path from
$1$ to $p$ or $\beta_j$ and the loop give the columns of $M(\log p,\tau)$ or $M(\log\beta_j,\tau)$.

\begin{lemma}\label{lem:55.4}
The Mumford--Tate group of $\mathsf M$ in the basis of $V_\orig$ is $\mathsf G$.
\end{lemma}

\begin{proof}
\emph{$\MT(\mathsf M)\subseteq\mathsf G$.}  The Mumford--Tate group respects the decomposition into summands and the weight
filtration of each, acts trivially on the weight-$0$ quotients $\Q^{r_i}$ and $\Q$, by one character $\nu$ on every
$\Q(1)$, and on $\Lambda^2H_1(E_i)\cong\Q(1)$, a morphism of Hodge structures, by the same character; so it lies in the
group~\eqref{eq:55.3}.

\emph{The graded part.}  Let $\MT_{\rm gr}$ be the image of $\MT(\mathsf M)$ in $\prod_i\GL(H_1(E_i))\times\Gm$.  It is connected
reductive and projects onto each $\MT(H_1(E_i))$, which is $\GL_2$: it is a connected reductive subgroup containing the
scalars whose commutant is $\End^0(E_i)=\Q$, since $E_i$ has no complex multiplication, and the connected reductive
subgroups of $\GL_2$ containing the scalars are the scalars, the maximal tori and $\GL_2$.  The Lie algebra of the
derived group of $\MT_{\rm gr}$ is a semisimple subalgebra of $\bigoplus_i\mathfrak{sl}_2$ projecting onto every factor.  If it
were proper, by Goursat's lemma there would be $i\ne i'$ and an isomorphism of the two factors through which it is
contained in the graph; every automorphism of $\mathfrak{sl}_2$ over $\Qbar$ is inner, so $H_1(E_i)$ and $H_1(E_{i'})$ would be
isomorphic representations of the derived group over $\Qbar$, hence over $\Q$, the intertwiners being the solutions of
rational linear equations.  The connected centre acts on them by characters whose squares are both $\nu$, hence equal,
so the intertwiner would be $\MT$-equivariant, that is a nonzero morphism of Hodge structures $H_1(E_i)\to H_1(E_{i'})$,
and $E_i$, $E_{i'}$ would be isogenous over $\C$, hence over $k_0$ \cite[Chapter~I, Theorem~2.9 and Corollary~16.4]{Mil08}.
So the derived group is $\prod_i\SL_2$, and $\MT_{\rm gr}$, which contains it and the scalars, is
$\{(\mathsf A_i,\nu):\det\mathsf A_i=\nu\}$; with no curves it is the Tate character.

\emph{The unipotent part.}  The kernel $U$ of $\MT(\mathsf M)\to\MT_{\rm gr}$ lies in the vector group of the matrices
of~\eqref{eq:55.3} with $\mathsf A_i=1$, $\nu=1$, which is $\bigoplus_iH_1(E_i)^{\oplus r_i}\oplus\Q(1)^{\oplus(1+t)}$ as a
representation of $\MT_{\rm gr}$ by conjugation; an algebraic subgroup of a vector group in characteristic $0$ is a
subspace, and $U$ is stable.  The constituents $H_1(E_1),\dots,H_1(E_n),\Q(1)$ are pairwise nonisomorphic with commutant
$\Q$, so $U=\bigoplus_iH_1(E_i)\otimes U_i\oplus\Q(1)\otimes U_0$ for subspaces $U_i$ of the multiplicity spaces.  If $U$ were
proper, there would be a nonzero $a\in\Z^{r_i}$ with $\mathsf B_ia=0$ on $U$, or a nonzero $a\in\Z^{1+t}$ with the corresponding
combination of $\mathsf s,\mathsf g_1,\dots,\mathsf g_t$ zero on $U$.  The $1$-motive $[\Z\to E_i,1\mapsto\sum_ja_jP_{ij}]$, respectively
$[\Z\to\Gm,1\mapsto p^{a_0}\prod_j\beta_j^{a_j}]$, has a realization which is a subquotient of that of $\mathsf M$, whose
Mumford--Tate group is the image of $\MT(\mathsf M)$, with trivial unipotent radical.  So its weight filtration splits
as mixed Hodge structures, and by the full faithfulness of the Hodge realization of $1$-motives \cite[(10.1.3)]{Del74}
a nonzero multiple of the point $\sum_ja_jP_{ij}$, respectively of $p^{a_0}\prod_j\beta_j^{a_j}$, is trivial.  The first contradicts
the independence of the points.  In the second, $v_p$ gives $a_0=0$, since $v_p(\beta_j)=0$, and then the $\beta_j$ would be
dependent modulo roots of unity.  So $U$ is the whole vector group, and $\MT(\mathsf M)=\mathsf G$.
\end{proof}

\begin{lemma}\label{lem:55.5}
Every polynomial with coefficients in $k_0$ in the entries of a $d\times d$ matrix that vanishes at $\Omega_\orig^{-1}$
vanishes on $\mathsf G(\C)$; every homogeneous one that vanishes at $\tau\Omega_\orig^{-1}$ vanishes on $\mathsf G(\C)$.
\end{lemma}

\begin{proof}
Let $U$ be the first cohomology of the disjoint union of the pairs $(E_i,D_i)$, $(\Gm,\{1,p\})$ and $(\Gm,\{1,\beta_j\})$, each a
smooth curve with a divisor consisting of finitely many points.  Pairs $(Z,D)$ with $D$ a smooth divisor, possibly
disconnected, and finite sums of their systems are admitted in \cite[\S8.1]{MON}, with a presentation in all three
realizations; here it is as follows, and no blow-up is needed, the varieties being curves.  In the Betti realization,
the paths and loops of \S\ref{sec:55.4} give the relative homology of the pairs, which is the lattice
$V_\orig$.  In the de Rham realization, replace $E_i$ by $E_i^\natural$ and the marks by their lifts $P^\natural_{ij}$, which changes
nothing (algebraic de Rham cohomology is invariant under the torsor $E_i^\natural\to E_i$ under a vector group; over $\C$
its fibres are contractible); the invariant forms dual to the frame $(z,v)$ and the form $dw/w$ on $\Gm$, with
zero boundary functions, together with the functions on the divisors modulo constants, give a basis whose pairing with
relative homology is $\Omega_\orig$ \cite[(10.1.3), (10.1.7)--(10.1.9)]{Del74}.  In the $2$-adic realization, the covers $[2^b]$ of $E_i$ and of $\Gm$,
trivialized over the divisors by choices of division points of the marks, identify the relative classes with the
division points of the marks, Galois compatibly, so that the realization is the $2$-adic Tate module of $\mathsf M$.  So
$U$ is a compatibly presented system at the number field point given by the data, with Betti-to-de Rham comparison
$c_U$, and $T_\Z(\mathsf M)$ is its dual, so that $\Omega_\orig=(c_U^{\sf
T})^{-1}$ in dual bases.  Let $R$ vanish at $\Omega_\orig^{-1}=c_U^{\sf T}$.  For $n$ large,
$R'(Y)=\det(Y)^nR((Y^{-1})^{\sf T})$ is a polynomial over $k_0$ vanishing at $c_U^{-1}$, so by \cite[Theorem~7.3]{MON} it
vanishes on $G_U(\C)c_U^{-1}$, $G_U$ the identity component of the Zariski closure of the $2$-adic Galois image on the Betti
realization of $U$; hence $R$ vanishes on $G^\vee(\C)\Omega_\orig^{-1}$, where $G^\vee=\{(g^{-1})^{\sf T}\}$ is the corresponding group for
$T_\Z(\mathsf M)$.  By \cite[Theorem~1.2]{MT}, applied to $\mathsf M$ and $\ell=2$, $G^\vee=\MT(\mathsf M)_{\Q_2}$, so $G^\vee=\MT(\mathsf
M)=\mathsf G$ over $\Q$, two subgroups of $\GL_d$ over $\Q$ that agree over $\Q_2$ being equal.  As $\Omega_\orig^{-1}\in\mathsf G(\C)$,
by Lemma~\ref{lem:55.2}(b), $\mathsf G(\C)\Omega_\orig^{-1}=\mathsf G(\C)$.  For the second assertion,
$R(\tau\Omega_\orig^{-1})=\tau^{\deg R}R(\Omega_\orig^{-1})$.
\end{proof}

\begin{lemma}\label{lem:55.6}
The entries of $\Omega_\orig$ and of $\Omega_\orig^{-1}$, and $\tau$, lie in the field $\mathcal K$ of \S\textup{\ref{sec:2.5}}.
\end{lemma}

\begin{proof}
For $\Omega_{E_i}$ and $\tau$ this is Lemma~\ref{lem:2.3}, the frame $(z,v)$ being dual to the classes of $dX/Y$ and $-X\,dX/Y$.
For the toric blocks, $\log p$ and $\log\beta_j$ are integrals of $dw/w$ on $\Gm$ from $1$ to algebraic points.  For a mark,
$\xi_{ij}=(\int dz,\int dv)$ along a path in $E_i^\natural(\C)$ from the identity to $P^\natural_{ij}$ over a path $\gamma$ from $O$ to
$P_{ij}$.  Choose $a\in F$ different from the $X$-coordinates of the $P_{ij}$ and put $f=Y/(2(X-a))$.  Then
$dv=(-X\,dz+df)-d(B+f)$; near $O$, $f=-z^{-1}+O(z)$, so the double poles of $-X\,dz$ and $df$ cancel and $-X\,dz+df$ is regular on
the affine curve $E_i\smallsetminus\{X=a\}$, which contains $O$ and $P_{ij}$; and $B+f$ is regular at the identity, where
$B+f=B'+Y/(2(X-a))-Y/(2X)$ tends to $0$, and at $P^\natural_{ij}$, with algebraic values.  So $\int dv$ is an integral of a regular
differential, a finite sum $\sum f_k\,dg_k$, along $\gamma$ on a smooth affine curve, plus an algebraic number; likewise
$\int dz=\int_\gamma dX/Y$.  The path may be taken piecewise $C^1$ and avoiding the points $X=a$.  As $\mathcal K$ is a field, it
contains the entries of $\Omega_\orig^{-1}$.
\end{proof}

\begin{lemma}\label{lem:55.7}
Fix $k\ge1$.  There is $C$ such that for every homogeneous polynomial $R(T)=\sum_\mu c_\mu T^\mu$ of degree $k$ in the entries of a
$d\times d$ matrix, with rational coefficients whose numerators and common denominator have logarithmic size at most $H\ge1$, and
with $R|_{\mathsf G}\ne0$, one has $|R(\tau\Omega_\orig^{-1})|\ge2^{-C(H+1)}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:55.5}, $R(\tau\Omega_\orig^{-1})\ne0$.  The value is $D_R^{-1}\sum_\mu c'_\mu\,(\tau\Omega_\orig^{-1})^\mu$ with integers
$D_R,c'_\mu$ of logarithmic size at most $H$, and the monomials $(\tau\Omega_\orig^{-1})^\mu$ of degree $k$ are fixed elements of $\mathcal K$,
by Lemma~\ref{lem:55.6}.  Write them in a $\Q$-basis $\omega_1,\dots,\omega_s$ of their $\Q$-span with fixed rational
coefficients and clear a fixed denominator; the value is then $(D_RD')^{-1}\sum_s\omega_sb_s$ with $b\in\Z^s$ nonzero and
$\|b\|\le2^{H+O(1)}$, and Lemma~\ref{lem:2.2} gives the bound.
\end{proof}

\subsection{The moving test}
\label{sec:55.5}

Fix $D,e\ge1$ and a nonzero polynomial $P_0$ as in Theorem~\ref{thm:52.1}(b), of degree at most $D$ with coefficients of
degree at most $e$ and height at most $h$; put $h_0=2+h$.  Put $n_0=d$ and $V=\mathrm M_{n_0}(\Z)$, the lattice of the
\emph{repeated} list: the list of \S\ref{sec:53.4} taken $n_0$ times, with identical data, the $j$-th copy being the
$j$-th column.  The original period matrix of the repeated list acts on $V\otimes\C$ by left multiplication by $\Omega_\orig$,
the true transport by left multiplication by $K_*$, and the matching by left multiplication by $G_0(v,\sigma)$, on every
column.  For $T\in\mathrm M_{n_0}$ let $\rho(T)$ be left multiplication by $T$ in every slot of $V^{\otimes k}$, and
$\Trk(Y_1\otimes\cdots\otimes Y_k)=\prod_s\tr(Y_s)$.

\emph{The test polynomial.}  The coordinates of $\mathcal R(T)$ are quotients of polynomials in the entries of $T$ with integer
coefficients by $\nu^2\prod_id_i$, where $\nu$ is the $(2,2)$ entry of the helper block and
$d_i=(\adj M(c_i\mathsf s,\nu)\mathsf A_i)_{12}=\nu(C_i)_{12}$, because $C_i=\nu^{-1}\adj(M)\mathsf A_i$, $D_i=\nu^{-1}\adj(M)\mathsf B_i$ and
$\adj(C_i)=\nu^{-1}\adj(\adj(M)\mathsf A_i)$.  So
\[
  \widetilde P_0(T)=P_0(\mathcal R(T))\,\bigl(\nu^2\textstyle\prod_id_i\bigr)^{D}
\]
is a polynomial in the entries of $T$ with coefficients in the field of the coefficients of $P_0$.  It is not identically
zero on $\mathsf G$, by Lemma~\ref{lem:55.2}(c), as $\nu$ and the $d_i$ do not vanish on $\mathsf G^\circ$; and for $h'\in\mathsf H$ and $T\in\mathsf G$,
$\widetilde P_0(h'T)=\nu(h')^{(2+n)D}\widetilde P_0(T)$, because $\mathcal R$ is left $\mathsf H$-invariant, $\nu(h'T)=\nu(h')\nu(T)$ and
$d_i(h'T)=\nu(h')d_i(T)$.  At $K_*$, $\nu=1$ and $d_i=(\mathsf K_i)_{12}=-\Omega_i\ne0$.  Let $\widetilde P$ be the product of the conjugates of
$\widetilde P_0$ over the embeddings of the Galois closure of the coefficient field of $P_0$, which has degree bounded in terms of
$D$, $e$ and the number of variables; $\mathcal R$ is defined over $\Q$, so each conjugate is the same construction for a conjugate of
$P_0$, hence nonzero on $\mathsf G$, and, $\mathsf G$ being geometrically irreducible, $\widetilde P|_{\mathsf G}\ne0$.  Clear the denominators by
the leading coefficients of the primitive minimal polynomials of the coefficients, and divide by the content.  The result is
a primitive polynomial $P\in\Z[T]$, nonzero on $\mathsf G$, of degree in a finite set depending on $D$, $e$ and the data, with
coefficients of logarithmic size $O(h_0)$, with $P(h'T)=\nu(h')^jP(T)$ on $\mathsf G$ for an integer $j$ from a finite set, and
\[
  |P(K_*)|_p\le2^{O(h_0)}|P_0(z_{\rm T})|_p :
\]
the factor of the identity embedding is $P_0(z_{\rm T})$ times the fixed nonzero number $\prod_i(-\Omega_i)^D$, the other factors are
bounded at the fixed point $K_*$ by $2^{O(h_0)}$, and the content $c_P\ge1$ costs at most $|c_P|_p^{-1}\le c_P\le2^{O(h_0)}$.
Let $t_0$ be the $(1,1)$ entry of the helper block, which is $1$ on $\mathsf G$, let $k=\max(2,\deg P)$, and put
$Q(T)=t_0^{\,k}P(T/t_0)$, homogeneous of degree $k$, equal to $P$ on $\mathsf G$.  We treat one value of $k$ at a time.

\emph{The tensor.}  The map from $\Sym^k(\mathrm M_{n_0}(\Q))$ to the forms of degree $k$ on $\mathrm M_{n_0}$,
$Y\mapsto(T\mapsto\Trk\rho(T)Y)$, is an isomorphism, as in \S\ref{sec:5.5}: both sides have the same dimension, and it is onto
because $\Trk\rho(T)(Y^{\otimes k})=\tr(TY)^k$ and the $k$-th powers of linear forms span the forms of degree $k$; its inverse has
denominators bounded in terms of $k$.  Let $\mathbf v_Q$ satisfy $\Trk\rho(T)\mathbf v_Q=Q(T)$, let $c_{\max}\ge1$ be the largest absolute
value of a coefficient of $Q$, and put $\mathbf v=\mathbf v_Q/c_{\max}$, of archimedean norm comparable to $1$ and with numerators and
denominators of logarithmic size $O(h_0)$.  Put $L=V^{\otimes k}$, $b=n_0^{2k}$, and
\[
  h=\rho(\tau\Omega_\orig^{-1})\mathbf v=(\tau\Omega_\orig^{-1})^{\otimes k}\mathbf v ,
\]
of norm comparable to one.  For an integral row $f$ on $L$ put $P_f(T)=f(\rho(T)\mathbf v)$, a form of degree $k$ in $T$ with rational
coefficients, and note $f(h)=P_f(\tau\Omega_\orig^{-1})$.  By Lemma~\ref{lem:55.7}, if $P_f|_{\mathsf G}\ne0$ then
\begin{equation}\label{eq:55.5}
  |f(h)|\ge2^{-C(h_0+\log(2+\|f\|_\infty))}.
\end{equation}

\subsection{A small rational space and condition (i)}
\label{sec:55.6}

For $X\ge2$ let $W(X)\subseteq L\otimes\Q$ be the space of the $Y$ with $f(\rho(T)Y)=0$ for all $T\in\mathsf G$, for every integral row $f$ with
$\|f\|_\infty\le X$ and $P_f|_{\mathsf G}=0$.  These spaces contain $\mathbf v$, decrease in $X$, and are stable under $\rho(g)$ for
$g\in\mathsf G(\Q)$, since $\rho(T)\rho(g)=\rho(Tg)$; as $\mathsf G$ is a rational variety by Lemma~\ref{lem:55.2}(a), $\mathsf G(\Q)$ is Zariski
dense, and they are stable under $\mathsf G$ over every field of characteristic $0$.  Fix a $\Q$-basis $\phi_1,\dots,\phi_K$ of the span of the
restrictions to $\mathsf G$ of the coordinate functions of $T\mapsto\rho(T)e_s$, $e_s$ the basis of $L$, and write
$\rho(T)e_s|_{\mathsf G}=\sum_\kappa\phi_\kappa(T)R_{\kappa s}$ with fixed rational vectors $R_{\kappa s}$.  Then the condition on $Y=\sum_sy_se_s$ for one
row $f$ is the system $\sum_sy_sf(R_{\kappa s})=0$, $1\le\kappa\le K$, whose coefficients are, after a fixed denominator, integers of
absolute value $O(X)$; so by Lemma~\ref{lem:5.4}(a), (b) and~(e), over $\Q$, $W(X)$ is spanned by integral vectors with entries
$X^{O(1)}$ and its saturated lattice has a basis with entries $X^{O(1)}$, with no dependence on $P_0$.  The same lemma bounds the
finitely many further spaces, projectors and right inverses below by $X^{O(1)}$.

Choose the exponents $\alpha_0,\eta,\delta$ of \S\ref{sec:3.2} for $b$ and $k$, and an integer $L_0$ so large that every
bound $O(X^{O(1)})$ above and below is $o(X^{\delta L_0})$.  Let $X_0=\lceil c_0h_0^{2/\eta}\rceil$ with a fixed $c_0$ chosen below, and
$X_{i+1}=X_i^{L_0}$.  The dimensions are at most $b$ and $\mathbf v\ne0$ lies in every $W(X_i)$, so there is $0\le i<b$ with
\[
  W(X_i)=W(X_{i+1})=:W,\qquad w=\dim W\ge1 .
\]
Choose a prime $\ell\in(X_{i+1}/2,X_{i+1}]$; for $c_0$ large it exceeds $p$, the fixed denominators, the primes at which the
fixed reductions fail, and the pivot norms $X_i^{O(1)}$.  Put $m=\ell^w$ and $N=m^k$, prime to $p$.  Then $h_0=O(\ell^\eta)$
and $m\le X_{i+1}^b\le(c_0h_0^{2/\eta})^{bL_0^b}$.  Let $W_\ell$ be the reduction modulo $\ell$ of the saturated lattice of $W$,
of dimension $w$ by Lemma~\ref{lem:5.4}(g), let $S_\ell$ be any complement of $W_\ell$ in $L/\ell L$, and let $S$ be its preimage in
$L/NL$, of index $\ell^w=m$.

\begin{lemma}\label{lem:55.8}
Hypothesis~\textup{(i)} of Theorem~\textup{\ref{thm:53.6}}, for the repeated list and the tensor order $k$, holds with
$u=\mathbf v$, $h$ and $S$, for every choice of $S_\ell$, with implied constants depending only on $D$, $e$ and the data.
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{lem:5.6} with~\eqref{eq:55.5} in place of~\eqref{eq:5.5}.  The tensor $\mathbf v$ is rational
with $|\mathbf v|=O(1)$, numerators and common denominator of logarithmic size $O(h_0)$, and $L_v(\mathbf v)=O(h_0)$ at every
receiving place.  If $f\ne f'$ in $[0,N)^b$ give the same character on $S$, then $f-f'=(N/\ell)g$ with $g$ integral,
$0<\|g\|_\infty<\ell$ and $g$ vanishing on $S_\ell$.  If $P_g|_{\mathsf G}=0$, then, as $\|g\|_\infty<\ell\le X_{i+1}$ and $W(X_{i+1})=W$,
$g$ kills $\rho(T)Y$ for every $Y\in W$ and $T\in\mathsf G$, in particular the space $W$ (at $T=1$), hence its saturated lattice and
$W_\ell$; then $g$ kills $S_\ell+W_\ell=L/\ell L$, so $\ell\mid g$, which is impossible.  So $P_g|_{\mathsf G}\ne0$, and~\eqref{eq:55.5}
gives $|f(h)-f'(h)|=(N/\ell)|g(h)|\ge2^{-O(h_0+\log m)}$.  The nodes $f(h)$ are at most $m^{O(1)}$ in absolute value.  Finite
Fourier transformation on $S$ and the Vandermonde estimate of the proof of Lemma~\ref{lem:5.6} give log norm and inverse log
norm $O(m(h_0+\log m))$.
\end{proof}

\subsection{Conditions (ii) and (iii)}
\label{sec:55.7}

Let $Z\subseteq W$ be the subspace of the $Y\in W$ with $\Trk\rho(h')Y=0$ for every $h'\in\mathsf H$: expanding $\Trk\rho(h')Y$ as a polynomial
in the coordinates $(\mathsf s,\nu)$ of $\mathsf H$, this is a fixed finite set of rational linear equations on $W$, so $Z$ is rational, with
the bounds of Lemma~\ref{lem:5.4}.  It is stable under $\mathsf H$, by right translation, and it is a proper subspace of $W$: some
$g\in\mathsf G(\C)$ has $Q(g)\ne0$, and $\rho(g)\mathbf v\in W\otimes\C$ has $\Trk\rho(1)\rho(g)\mathbf v=c_{\max}^{-1}Q(g)\ne0$.

\begin{lemma}\label{lem:55.9}
Let $x_*=\rho(K_*)\mathbf v\in W\otimes K_0$.  There is $z_*\in Z\otimes K_0$ with
\begin{equation}\label{eq:55.6}
  |x_*-z_*|_p\le2^{O(h_0+\log X_i)}|P_0(z_{\rm T})|_p .
\end{equation}
If $Z=0$, then $-\log_2|P_0(z_{\rm T})|_p\le O(h_0)$.  If $Z\ne0$ and $|P_0(z_{\rm T})|_p\le2^{-C'(m^2+h_0+\log m)}$ for a sufficiently large
fixed $C'$, then hypothesis~\textup{(ii)} of Theorem~\textup{\ref{thm:53.6}} holds with
\[
  H(K,a)=a\,\rho(\adj K)\,\Pi\,\rho(K)\mathbf v,\qquad a_*=1,
\]
where $\Pi$ is a rational projector onto $Z$ given by Lemma~\textup{\ref{lem:5.4}(f)}, $K$ is a variable block-diagonal
$n_0\times n_0$ transport acting in the same way on every column, the identical copies sharing their blocks, and $a$ is one extra
scalar variable.
\end{lemma}

\begin{proof}
$K_*\in\mathsf G(K_0)$ and $W$ is $\mathsf G$-stable, so $x_*\in W\otimes K_0$.  Let $\mathcal L$ send $Y\in W$ to the coefficient vector of the
polynomial $h'\mapsto\Trk\rho(h')Y$ on $\mathsf H$; it is a fixed rational linear map with kernel $Z$.  By the semi-invariance of $Q=P$ on
$\mathsf G$ and $h'K_*\in\mathsf G$, $\Trk\rho(h')x_*=c_{\max}^{-1}Q(h'K_*)=c_{\max}^{-1}\nu(h')^jQ(K_*)$, so $\mathcal L(x_*)=c_{\max}^{-1}Q(K_*)\,c_j$ with $c_j$ the coefficient vector of $\nu^j$.
If $Q(K_*)=0$ take $z_*=x_*$.  Otherwise $c_j$ lies in the image of $\mathcal L$ over $K_0$, hence over $\Q$, and a rational right inverse $\mathcal M$
of $\mathcal L$ on its image, with entries $X_i^{O(1)}$, gives $z_*=x_*-c_{\max}^{-1}Q(K_*)\mathcal M(c_j)\in Z\otimes K_0$, and~\eqref{eq:55.6} follows from
$|c_{\max}^{-1}|_p\le2^{O(h_0)}$, $|Q(K_*)|_p\le2^{O(h_0)}|P_0(z_{\rm T})|_p$ and the bound $|\mathcal M(c_j)|_p\le X_i^{O(1)}$ for a rational vector of that size.  If $Z=0$,
then $z_*=0$; but $|x_*|_p\ge|\rho(K_*)^{-1}|_p^{-1}|\mathbf v|_p\ge2^{-O(h_0)}$, since $\mathbf v$ has a nonzero rational coordinate whose
numerator has absolute value at most $2^{O(h_0)}$; so~\eqref{eq:55.6} gives the bound, $X_i$ being at most a fixed power of $h_0$.
If $Z\ne0$: $\det K_*=1$, so $\adj K_*=K_*^{-1}$ and, with $a_*=1$,
$H(K_*,a_*)-\mathbf v=\rho(K_*)^{-1}(\Pi-I)\rho(K_*)\mathbf v=\rho(K_*)^{-1}(\Pi-I)(x_*-z_*)$, of $p$-adic norm at most
$C\,X_i^{O(1)}2^{O(h_0+\log X_i)}|P_0(z_{\rm T})|_p\le2^{-m^2}$ for $C'$ large.  The polynomial $H$ has fixed degree $1+kn_0$ and
rational coefficients, polynomials of bounded size in the entries of $\Pi$ and of $\mathbf v$; so its coefficient tuple has joint size,
common-denominator size and individual sizes at the receiving places $O(h_0+\log m)$, since $\log X_i=O(\log\ell)$, and archimedean
magnitudes $m^{O(1)}$, $\mathbf v$ being archimedean bounded.
\end{proof}

\begin{lemma}\label{lem:55.10}
If $Z\ne0$, hypothesis~\textup{(iii)} of Theorem~\textup{\ref{thm:53.6}} holds for the polynomial $H$ of
Lemma~\textup{\ref{lem:55.9}}, with $W'=Z$ for every $(v,\sigma,K,a)$.
\end{lemma}

\begin{proof}
For every integral $(K,a)$ and every outgoing embedding, $\rho(K)\rho(\adj K)=\rho(\det(K)\cdot1)=\det(K)^k$, so
\[
  h'=(\tau\Omega_\cen^{-1}K)^{\otimes k}H(K,a)=a\,\tau^k\det(K)^k\,\rho(\Omega_\cen^{-1})\,\Pi\,\rho(K)\mathbf v\in Z\otimes\C,
\]
because $\Pi\rho(K)\mathbf v\in Z\otimes\C$, $\Omega_\cen^{-1}\in\mathsf H(\C)$ by Lemma~\ref{lem:55.2}(b), and $Z$ is $\mathsf H$-stable; this holds also when
$\det K=0$ or $a=0$.  The saturated lattice of $Z$ has a basis with entries $X_i^{O(1)}\le\ell^\delta$, by the choice of $L_0$.  For the
index: by Lemma~\ref{lem:55.3}, $G_0(v,\sigma)$ reduces modulo $\ell$ to some $\bar g\in\mathsf G(\F_\ell)$.  Lift $\bar g$ to $\tilde g\in\mathsf G(\Z_\ell)$:
lift the common unit $\nu$ to $\Z_\ell^\times$, lift each block $\mathsf A_i$ to $\GL_2(\Z_\ell)$ and rescale one column by a unit congruent to $1$ to
make its determinant $\nu$, and lift the free entries.  Then $\rho(\tilde g)$ preserves $W\otimes\Q_\ell$ and $L\otimes\Z_\ell$, hence the saturated
lattice of $W$ tensored with $\Z_\ell$, so $\rho(\bar g)$ preserves $W_\ell$; as $\rho(\bar g)$ is invertible, $\rho(\bar g)S_\ell$ is again a
complement of $W_\ell$.  The subgroup $S'=\rho(G_0(v,\sigma))S$ contains $\ell L/NL$ and reduces to $\rho(\bar g)S_\ell$.  The reduction $Z_\ell$ of the
saturated lattice of $Z$ lies in $W_\ell$ and has dimension $\dim Z<w$, by Lemma~\ref{lem:5.4}(g).  So $\rho(\bar g)S_\ell+Z_\ell$ has
dimension at most $b-w+\dim Z<b$, and $[L/NL:S'+Z_N]\ge[L/\ell L:\rho(\bar g)S_\ell+Z_\ell]\ge\ell$.
\end{proof}

\subsection{Conclusion}
\label{sec:55.8}

Fix the implied constants of Lemmas~\ref{lem:55.8}--\ref{lem:55.10}; they depend only on $D$, $e$ and the data, through the finitely
many possible $k$.  Theorem~\ref{thm:53.6}, applied to the repeated list for each of these $k$, gives $\ell_0$.  Choose $c_0$ so large
that every prime $\ell>X_0/2$ exceeds $\ell_0$ and the requirements of \S\ref{sec:55.6} hold.  Suppose that
$|P_0(z_{\rm T})|_p\le2^{-C'(m^2+h_0+\log m)}$.  If $Z=0$, Lemma~\ref{lem:55.9} gives $-\log|P_0(z_{\rm T})|_p=O(h_0)$, which is false for $C'$
large.  If $Z\ne0$, Lemmas~\ref{lem:55.8}--\ref{lem:55.10} give (i)--(iii) of Theorem~\ref{thm:53.6} at $\ell>\ell_0$ with $h_0=O(\ell^\eta)$,
which is impossible.  Hence
\[
  -\log|P_0(z_{\rm T})|_p<C'(m^2+h_0+\log m)\le C(1+h)^A,
\]
because $m\le(c_0h_0^{2/\eta})^{bL_0^b}$ and $h_0=2+h$.  This is Theorem~\ref{thm:52.1}(b) for the prepared data; part (a) follows,
since every nonzero polynomial with algebraic coefficients falls under (b) for some $D,e,h$; and Lemma~\ref{lem:55.1} gives the
theorem for the given data.  \qed

\section{A transfer by dimensions}
\label{sec:56}

This section compares the rational structure of the complex comparisons with the $p$-adic
transport.  Its results are stated under two hypotheses \textup{(E)} and \textup{(CS)}; both hold
for the lists of pairs attached to the data of Theorem~\ref{thm:52.1}
(Proposition~\ref{prop:56.1}), and the remark after Proposition~\ref{prop:56.1} says what is and
is not proved for the lists of Theorem~\ref{thm:3.1}.

\subsection{Comparison systems}
\label{sec:56.1}

A \emph{comparison system} is the data of Theorem~\ref{thm:3.1} or of Theorem~\ref{thm:53.6}: a list of pairs
with its frames, the matrix $\Omega_\orig$ at $\sigma_0$, the matrices $\Omega^\sigma_\cen$, which depend only on the restriction of
$\sigma$ to $F$ and so form a finite family, the true transport $K_*$, and the matchings.  Write
\[
  X=\Omega_\orig^{-1},\qquad Y_\sigma=(\Omega^\sigma_\cen)^{-1},\qquad K=K_*,
\]
all invertible.  An \emph{enlargement} of the system repeats some of its pairs finitely many times with identical data
and adjoins finitely many \emph{additive slots}: pairs whose original and central are $\Ga$ with the lattice $\Z$, labels
$a/N$, period $1$ and true transport $1$.  For an enlargement, the conditions \textup{(i)--(iii)} of
Theorem~\ref{thm:3.1}, respectively Theorem~\ref{thm:53.6}, are read for the enlarged list: the lattices
$V_\orig$, $V_\cen$, the matrices $\Omega_\orig$, $\Omega^\sigma_\cen$, the transport and the matchings are the direct sums of
those of the system, of its repeated pairs and of the slots, the matching being the identity on the labels of a slot.
Each slot contributes one Lie coordinate, and one block of size $1$ to the variable transports of
\textup{(ii)} and \textup{(iii)}; the slots add nothing to the division field $F_N$.
We consider two hypotheses.
\begin{itemize}
\item[(E)] For every enlargement and every $k\ge2$, the conclusion of the exclusion theorem holds: for fixed implied
  constants there is $\ell_0$ such that \textup{(i)--(iii)}, read for the enlargement, cannot hold together at a prime
  $\ell>\ell_0$, for any $w$, $h_0=O(\ell^\eta)$ and $S$.
\item[(CS)] For every $D$ there is $C$ such that every nonzero value at $X$ of a polynomial of degree at most $D$ with
  integer coefficients of absolute value at most $M$ has absolute value at least $(2+M)^{-C}$.
\end{itemize}

\begin{proposition}\label{prop:56.1}
\textup{(a)} The data of Theorem~\textup{\ref{thm:53.6}} satisfy \textup{(E)}.  \textup{(b)} For the data of
Theorem~\textup{\ref{thm:3.1}}, the conclusion of the exclusion theorem holds for every enlargement without additive
slots and every $k\ge2$.  \textup{(c)} If the entries of $X$ lie in the field $\mathcal K$ of
\S\textup{\ref{sec:2.5}}, then \textup{(CS)} holds; this is the case for the data of Theorem~\textup{\ref{thm:52.1}}, by
Lemma~\textup{\ref{lem:55.6}}, and for lists of elliptic curves in Theorem~\textup{\ref{thm:3.1}}, by
Lemma~\textup{\ref{lem:2.3}}.
\end{proposition}

\begin{proof}
(a) An enlargement of data (M1)--(M4) is again such data, by (M1)--(M4), which allow repetitions and additive slots;
so Theorem~\ref{thm:53.6} applies to it.

(b) The list of \S\ref{sec:3.1} is ordered and a pair may be repeated; so an enlargement by repetitions is again a
list of pairs satisfying \textup{(D1)--(D2)}, and Theorem~\ref{thm:3.1} applies to it.

(c) Fix $D$ and a $\Q$-basis $\omega_1,\dots,\omega_s$ of the $\Q$-span of the finitely many monomials of degree at most $D$ in
the entries of $X$, which lie in $\mathcal K$; a polynomial of degree at most $D$ with integer coefficients of size at most $M$
takes the value $D'^{-1}\sum_s\omega_sb_s$ at $X$, with a fixed integer $D'$ and $b\in\Z^s$, $\|b\|\le C M$, and
Lemma~\ref{lem:2.2} gives the bound when the value is nonzero.
\end{proof}

\emph{Remark on additive slots.}  The proofs of Theorems~\ref{thm:56.2}--\ref{thm:56.4} use enlargements with additive slots: the vector $\mathbf a$
of the proof of Theorem~\ref{thm:56.2} and the padding vector $e$ of the proof of Theorem~\ref{thm:56.3} are carried
on slots.  By Proposition~\ref{prop:56.1}(a),(c) the data of Theorem~\ref{thm:52.1} satisfy \textup{(E)} and
\textup{(CS)}, so Theorems~\ref{thm:56.2}--\ref{thm:56.4} and Corollary~\ref{cor:56.5} hold for them without
further hypothesis.  For the data of Theorem~\ref{thm:3.1}, a list of pairs of abelian varieties enlarged by a slot
is not such a list, and \textup{(E)} is the statement of Theorem~\ref{thm:3.1} for lists of pairs of abelian varieties
together with additive slots.  We do not prove that statement here.  So for the data of Theorem~\ref{thm:3.1},
Theorems~\ref{thm:56.2}--\ref{thm:56.4} and Corollary~\ref{cor:56.5} are proved under the
hypotheses \textup{(E)} and \textup{(CS)}; Proposition~\ref{prop:56.1}\textup{(c)} gives
\textup{(CS)} for lists of elliptic curves.

\emph{Notation.}  For a set $S'$ of vectors over a field containing $\Q$, $[S']_\Q$ is the smallest rational subspace whose
scalar extension contains $S'$; for a single vector $x$, $\dim[x]_\Q$ is the rank over $\Q$ of the list of its entries.  For a
rational subspace $B$, $h(B)$ is the binary logarithm of the largest absolute value of a primitive integral Pl\"ucker
coordinate of $B$, with $h(0)=0$.  For a nonzero rational vector $u$, $h_{\rm aff}(u)$ is the binary logarithm of the largest of
$1$, the common positive denominator and the absolute values of the numerators, after reduction.  For a vector $z$ over $\Cp$
and a rational subspace $B$, ${\rm dist}_p(z,B)$ is the distance in the sup norm from $z$ to $B\otimes\Cp$.  Fix $r\ge1$, let $u$ be a
nonzero rational tensor in the $r$-th ordered tensor power of the original Lie space, in the algebraic frames, and put
\[
  x=X^{\otimes r}u,\qquad y_\sigma=Y_\sigma^{\otimes r},\qquad z=K^{\otimes r}u,\qquad d(u)=\dim[x]_\Q .
\]

\subsection{The linear bound}
\label{sec:56.2}

\begin{theorem}\label{thm:56.2}
Let a comparison system satisfy \textup{(E)} and \textup{(CS)}, and fix $r\ge1$.  There are $C,A>0$ such that, for every nonzero
rational $u$ and every rational subspace $B$ of the $r$-th ordered tensor power of the central Lie space,
\[
  \max_\sigma\dim[y_\sigma B]_\Q<d(u)\ \Longrightarrow\ {\rm dist}_p(z,B)\ge2^{-C(2+h(B)+h_{\rm aff}(u))^A}.
\]
In particular, for each fixed $u$, ${\rm dist}_p(z,B)\ge2^{-C_u(1+h(B))^A}$ under the same condition, and
\[
  d(u)\le\max_\sigma\dim\bigl[y_\sigma[z]_\Q\bigr]_\Q .
\]
\end{theorem}

\begin{proof}
Put $h_0=2+h(B)+h_{\rm aff}(u)$.  If $B=0$, then ${\rm dist}_p(z,0)=|z|_p\ge|(K^{\otimes r})^{-1}|_p^{-1}|u|_p\ge c\,2^{-h_0}$, a nonzero
coordinate $a'/q'$ of $u$ having $|a'/q'|_p\ge|a'|_p\ge1/|a'|$.  If $B\ne0$, then $\dim[y_\sigma B]_\Q\ge\dim B\ge1$, since $y_\sigma$ is
invertible; so a strict drop with $d(u)=1$ forces $B=0$.  Assume $B\ne0$ and $d=d(u)\ge2$.  Dividing $u$ by its largest
absolute coordinate, a positive rational number, changes all logarithmic sizes and the target bound by $O(h_0)$; we keep the
names $u$, $x$, $z$.

\emph{Encoding.}  Write $X^{\otimes r}=\sum_i\xi_iM_i$ with $\xi_i$ a $\Q$-basis of the $\Q$-span of its entries and $M_i$ fixed rational
matrices.  A rational row kills $x$ if and only if it kills every $M_iu$, the $\xi_i$ being linearly independent over $\Q$; so
$[x]_\Q$ is the span of the $M_iu$.  Choose $i_1,\dots,i_d$ with $M_{i_1}u,\dots,M_{i_d}u$ independent and, by a pivot minor, a rational
matrix $D$ with $DM_{i_j}u=e_j$, of logarithmic sizes $O(h_0)$.  Likewise write $y_\sigma=\sum_\beta\eta_{\sigma\beta}F_{\sigma\beta}$, so that
$R_\sigma=[y_\sigma B]_\Q$ is the span of the $F_{\sigma\beta}B$; a pivot basis of $B$ read off from its Pl\"ucker coordinates, of
logarithmic sizes $O(1+h(B))$, and the fixed matrices $F_{\sigma\beta}$ give a basis of each $R_\sigma$, of fewer than $d$ columns, of
logarithmic sizes $O(h_0)$.  Let $\mathbf a$ be the list of all the entries of $D$, of all these basis columns and of $1$, divided
by its largest absolute value and padded by zeros to a fixed length $n$, bounded in terms of the rank, $r$ and the number of
$\sigma$.  So $|\mathbf a|=1$, its logarithmic sizes are $O(h_0)$, and each of $D$ and the basis columns is recovered, up to one
common nonzero rational factor, by a fixed rational \emph{reader} on $\mathbf a$.  We carry $\mathbf a$ on $n$ additive slots of an
enlargement.

\emph{The spaces.}  Fix an integer $T\ge1$ with $\binom{2T+n'-1}{n'-1}<(d'/(d'-1))^T$ for all $1\le n'\le n$ and
$2\le d'\le\dim(\text{target of }X^{\otimes r})$.  For $L\ge2$ and a vector $v$ let $U(v,L)$ be the rational subspace cut out by all
integral rows of sup norm at most $L$ killing $v$, and put $A_j(L)=U(\mathbf a^{\otimes j},L)$ for $0\le j\le2T$ and
$W_t(L)=U(x\otimes\mathbf a^{\otimes t},L)$ for odd $1\le t\le2T-1$, in the corresponding ordered slots of the tensor powers of the
enlarged list, with $\mathbf a^{\otimes0}=1$.  These spaces have positive dimension and decrease in $L$.  Each has a saturated lattice
basis with entries $L^{O(1)}$: choose independent defining rows and a nonsingular pivot minor $\Delta$; the projection of the full
integral kernel to the free coordinates is a lattice between $\Delta\Z^f$ and $\Z^f$, with a Hermite basis of entries polynomial in
$\Delta$, and solving for the pivot coordinates keeps a polynomial bound.  The same holds, with fixed exponents, for the images,
annihilators, intersections, preimages and projectors under the finitely many fixed rational maps used below.  Choose $\eta,\delta$
valid for \S\ref{sec:3.2} for every order $k_1=r+t$ and the enlarged list, then a fixed $E>1$ such that every one of these
fixed polynomial bounds at a cutoff $L$ is less than $(L^E/2)^\delta$ and less than $L^E/2$, and then $L_0=M_0h_0^{2/\eta}$ with a
fixed multiplier $M_0$, and $L_{i+1}=L_i^E$.  The sum of the dimensions of all these spaces is bounded, and it drops whenever one of
them changes, so within a fixed number of steps all of them agree at two consecutive cutoffs $L_-=L_i$ and $L_+=L_{i+1}$; write
$A_j$ and $W_t$ for the common values.  Choose a prime $\ell\in(L_+/2,L_+]$, larger than $p$ for $M_0$ large; then
$h_0=O(\ell^\eta)$ and $\ell\le(M_0h_0^{2/\eta})^{E^{O(1)}}$.

\emph{The choice of $t$.}  Put $b_j=\dim A_j$.  The permutation rows of size $1$ put $A_j$ in the symmetric tensors, so
$1\le b_j\le\binom{j+n-1}{n-1}$, and $b_0=1$.  Some odd $t\le2T-1$ satisfies $(d-1)b_{t+1}<db_{t-1}$, for otherwise
$b_{2T}\ge(d/(d-1))^Tb_0$, against the choice of $T$.

\emph{The input space.}  Put $W=W_t$ and $w=\dim W$.  Every rational row killing $x\otimes\mathbf a^{\otimes t}$ kills each
$(M_iu)\otimes\mathbf a^{\otimes t}$, again by the rational independence of the $\xi_i$.  The fixed rational contraction
$v\otimes a'\otimes b'\mapsto D(a')v\otimes b'$, with $D(a')$ the matrix read from the first $\mathbf a$-slot, sends $W$ onto a space containing
each $e_j\otimes\mathbf a^{\otimes(t-1)}$ up to a common nonzero factor.  The annihilator of this image has an integral basis of size
$L_-^{O(1)}<L_+$, and each block of each of its rows kills $\mathbf a^{\otimes(t-1)}$, hence kills $A_{t-1}$, by the stabilization at $L_+$.
So the image contains $\Q^d\otimes A_{t-1}$, and $w\ge db_{t-1}$.

\emph{The output spaces.}  For each $\sigma$ let $W'_\sigma$ be the sum of the images of $A_{t+1}$ under the fixed maps
$a'\otimes b'\mapsto c(a')\otimes b'$, one for each basis column $c$ of $R_\sigma$, read from the first slot.  Then $W'_\sigma$ is a nonzero
rational space containing $R_\sigma\otimes\mathbf a^{\otimes t}$, with a saturated basis of size $L_-^{O(1)}$, and
$\dim W'_\sigma\le(d-1)b_{t+1}<db_{t-1}\le w$.  Let $Z$ be the intersection, over all $\sigma$ and $\beta$, of the preimages of $W'_\sigma$ under
$F_{\sigma\beta}\otimes1$, inside the designated slots.  It contains $B\otimes\mathbf a^{\otimes t}$, since $F_{\sigma\beta}B\subseteq R_\sigma$, and $(y_\sigma\otimes1)$
maps $Z\otimes\C$ into $W'_\sigma\otimes\C$ for every $\sigma$, $y_\sigma$ being a combination of the $F_{\sigma\beta}$.  Choose a rational projector $\Pi$
onto $Z$ by pivot minors, extended by zero on the other summands, with numerators and denominators $L_-^{O(1)}$.

\emph{The three hypotheses.}  Put $k_1=r+t\ge2$, $m=\ell^w$, $N=m^{k_1}$, and let $S$ be the preimage modulo $N$ of a complement of
the reduction modulo $\ell$ of the saturated lattice of $W$, in the full ordered lattice of order $k_1$ of the enlarged list; its
index is $m$.  Put $u'=u\otimes\mathbf a^{\otimes t}$, rational with logarithmic sizes $O(h_0)$ and bounded complex norm.

(i)  Two frequency representatives of one character of $S$ differ by $(N/\ell)f$ with $0<\|f\|_\infty<\ell$ and $f$ modulo $\ell$
killing the complement.  If $f$ killed $x\otimes\mathbf a^{\otimes t}$, it would be a defining row of $W$ at the cutoff $L_+\ge\ell$, hence
zero on the reduction of $W$ and on the complement, so zero modulo $\ell$, which is impossible.  So $f(x\otimes\mathbf a^{\otimes t})\ne0$; it
is a polynomial of degree at most $r$ in the entries of $X$ with rational coefficients of logarithmic size $O(h_0+\log m)$, and
(CS) bounds it below by $2^{-O(h_0+\log m)}$.  Since $h=(\tau\Omega_\orig^{-1})^{\otimes k_1}u'=\tau^{k_1}x\otimes\mathbf a^{\otimes t}$, the slots having
period $1$, the nodes $f(h)$ are separated by $2^{-O(h_0+\log m)}$ and bounded by $m^{O(1)}$, and the Fourier and Vandermonde
estimates of the proof of Lemma~\ref{lem:5.6} give (i).

(ii)  Let $\widehat K=K\oplus1_n$ be the true transport of the enlarged list and $V$ its variable transport.  Then
$\widehat K^{\otimes k_1}u'=z\otimes\mathbf a^{\otimes t}$, and for every $b'\in B\otimes\Cp$ the vector $b'\otimes\mathbf a^{\otimes t}$ lies in $Z\otimes\Cp$; so
$\|(1-\Pi)\widehat K^{\otimes k_1}u'\|_p\le2^{O(h_0+\log m)}{\rm dist}_p(z,B)$.  Put
\[
  H(V,c)=c\,(\adj V)^{\otimes k_1}\,\Pi\,V^{\otimes k_1}u',\qquad c_*=(\det\widehat K)^{-k_1}.
\]
It has fixed degree, rational coefficients whose numerators, denominators and individual receiving sizes are $O(h_0+\log m)$ and
whose archimedean sizes are $m^{O(1)}$; and $H(\widehat K,c_*)-u'=-(\widehat K^{-1})^{\otimes k_1}(1-\Pi)\widehat K^{\otimes k_1}u'$, of norm at most
$2^{-m^2}$ as soon as ${\rm dist}_p(z,B)\le2^{-C_1(m^2+h_0+\log m)}$ for a fixed large $C_1$.

(iii)  With $\widehat Y_\sigma=Y_\sigma\oplus1_n$, for every integral $(V,c)$,
\[
  (\tau\widehat Y_\sigma V)^{\otimes k_1}H(V,c)=\tau^{k_1}c\,(\det V)^{k_1}\,\widehat Y_\sigma^{\otimes k_1}\,\Pi\,V^{\otimes k_1}u'\in W'_\sigma\otimes\C .
\]
After any of the actual matchings, which are invertible linear maps modulo $N$, the subgroup $S'$ contains every multiple of $\ell$ and
its reduction modulo $\ell$ has codimension $w$; as $\dim W'_\sigma<w$,
$[L_\cen/NL_\cen:S'+(W'_\sigma)_N]\ge\ell^{\,w-\dim W'_\sigma}\ge\ell$.  The basis bound $L_-^{O(1)}<\ell^\delta$ holds by the choice of $E$.

\emph{Conclusion.}  By (E) for this enlargement and the finitely many orders $k_1$, the three hypotheses cannot hold together at
$\ell>\ell_0$.  If for every multiplier $M_0$ there were data with ${\rm dist}_p(z,B)\le2^{-C_1(m^2+h_0+\log m)}$, letting $M_0\to\infty$
would give $\ell\to\infty$, and a subsequence with fixed discrete choices would contradict (E).  So one fixed $M_0$ works; then
$m\le(Ch_0)^{O(1)}$ and ${\rm dist}_p(z,B)\ge2^{-C(2+h(B)+h_{\rm aff}(u))^A}$.  Undoing the normalization changes the logarithm by
$O(h_0)$.  For fixed $u$ the height of $u$ is absorbed in the constant.  Taking $B=[z]_\Q$, where the distance is $0$, excludes a
strict drop, which is the last assertion.
\end{proof}

\subsection{Algebraic loci}
\label{sec:56.3}

For a vector $v$ over $\C$ or over $\Cp$, with the fixed embeddings of $k_0$, let $\mathcal V_v$ be the zero set over $k_0$ of the ideal
$I_v=\{P\in\Q[T]:P(v)=0\}$.  It is the union of the $\Gal(k_0/\Q)$-conjugates of the locus of $v$ over $k_0$, it is reduced, and
$\dim\mathcal V_v=\trdeg_{k_0}k_0(v)$.  For a set $\mathcal U$ of matrices and a set $\mathcal V$ of vectors, $\mathcal U\mathcal V$ is the Zariski closure of
the products $Av$, $A\in\mathcal U$, $v\in\mathcal V$, varying independently.  The dimension of the empty set is $-\infty$.

\begin{theorem}\label{thm:56.3}
Let a comparison system satisfy \textup{(E)} and \textup{(CS)}.  Then
\[
  \dim\mathcal V_x\le\max_\sigma\dim\bigl(\mathcal V_{y_\sigma}\mathcal V_z\bigr)\le\max_\sigma\trdeg_{k_0}k_0(y_\sigma)+\trdeg_{k_0}k_0(z),
\]
and in the last bound $y_\sigma$ may be replaced by $y_\sigma C_z$ for a rational basis matrix $C_z$ of $[z]_\Q$.  In particular
\[
  \trdeg_{k_0}k_0(K)\ge\trdeg_{k_0}k_0(X)-\max_\sigma\trdeg_{k_0}k_0(Y_\sigma).
\]
\end{theorem}

\begin{proof}
\emph{The locus.}  $I_v$ is prime; a finite generating set of the ideal of the locus of $v$ over $k_0$ has coefficients in a finite
Galois extension, so that locus has finitely many conjugates, and the intersection of their ideals is $I_vk_0[T]$: an element of the
intersection, written in a $\Q$-basis of a Galois field containing its coefficients, has rational coordinates lying in the
intersection, by the invertibility of the embedding matrix, hence in $I_v$.  This gives the description, the reducedness, and the
dimension, the fraction field of $k_0[T]/(\text{ideal of the locus})$ being $k_0(v)$.

\emph{Padding.}  Enlarge the list by one additive slot with basis vector $e$ and replace $u$ by $u_e=e^{\otimes r}+u$, in the direct sum of the
old ordered slots and the pure slot power.  Then $X^{\otimes r}u_e$ and $K^{\otimes r}u_e$ have the coordinates $(1,x)$ and $(1,z)$ on
this summand and zero elsewhere, and the central operator is $1\oplus y_\sigma$ there.  For $s\ge1$ apply the last assertion of
Theorem~\ref{thm:56.2} at the order $rs$ to $u_e^{\otimes s}$.  The entries of $(1,x)^{\otimes s}$ are the monomials of degree at most $s$ in
the entries of $x$, with repetitions, so the left side is $\dim\Q[x]_{\le s}$, the dimension of the filtered piece of degree $\le s$ of
$\Q[x]=\Q[T]/I_x$.  Write $(1,z)^{\otimes s}=\sum_ib_iw_i$ and $(1\oplus y_\sigma)^{\otimes s}=\sum_jc_jM_j$ with $b_i\in\Q[z]$, $c_j\in\Q[y_\sigma]$ forming
$\Q$-bases of the finite spans involved and $w_i,M_j$ rational.  A rational row kills $(1,z)^{\otimes s}$ if and only if it kills every $w_i$,
so $[(1,z)^{\otimes s}]_\Q$ is the span of the $w_i$, and its image hull under the operator is the span of the $M_jw_i$.  In
$\Q[y_\sigma]\otimes_\Q\Q[z]$ one has $(1,y_\sigma z)^{\otimes s}=\sum_{j,i}(c_j\otimes b_i)M_jw_i$, with the $c_j\otimes b_i$ linearly independent over
$\Q$; so the rank of the columns $M_jw_i$ is the dimension of the span of the monomials of degree at most $s$ in the entries of $y_\sigma z$,
the formal product in this tensor product algebra.  After extension to $k_0$, the $k_0$-points of $\Q[y_\sigma]\otimes\Q[z]$ are the
independent pairs of points of $\mathcal V_{y_\sigma}$ and $\mathcal V_z$, and the radical of the kernel of the map from the polynomial ring
on the product coordinates is the ideal of $\mathcal V_{y_\sigma}\mathcal V_z$.

\emph{Growth.}  For a finitely generated $\Q$-algebra $R$ with fixed generators, $\dim_\Q R_{\le s}$ grows like a positive constant times
$s^{\dim}$, $\dim$ the dimension of its reduced locus: with a degree-compatible initial ideal, the standard monomials of degree $\le s$
form a basis; at most $q$ variables can occur with large exponent in a standard monomial, $q$ the largest size of a set of variables
supporting no monomial of the initial ideal, and $q$ is at most the dimension, since such variables are algebraically independent on some
irreducible component; conversely a transcendence basis of a component of top dimension extracted from the generators gives
$\binom{s+\dim}{\dim}$ independent monomials.  Since the operator algebra and the vector algebra are generated in bounded degree, and
there are finitely many $\sigma$, the inequality $\dim\Q[x]_{\le s}\le\max_\sigma\dim(\text{product})_{\le s}$ for all $s$ gives the first
inequality.  The second holds because the image of a product of two varieties has dimension at most the sum of their dimensions, and
because every point of $\mathcal V_z$ lies in $[z]_\Q\otimes k_0$, so the product factors through $y_\sigma C_z$.  For the last assertion, take
$r=1$, repeat the list as many times as its rank $a$, and put the $j$-th standard basis vector in the $j$-th copy; then the vectors
list the entries of $X$ and of $K$, and the repeated central operator has the entry field of $Y_\sigma$.
\end{proof}

\subsection{Systems of equations}
\label{sec:56.4}

\begin{theorem}\label{thm:56.4}
Let a comparison system satisfy \textup{(E)} and \textup{(CS)}, and fix $r\ge1$ and $D_*,e_*,n_*\ge1$.  There are $C,A>0$ with the following
property.  Let $u\ne0$ be rational, let $1\le n\le n_*$, and let $P_1,\dots,P_n$ be polynomials in the coordinates of $z$, of degree at
most $D_*$, whose coefficients are algebraic numbers of degree at most $e_*$ and absolute logarithmic height at most $h$; let $\mathcal B$ be
the union over the simultaneous conjugates of the coefficients of the common zero sets over $k_0$.  If
\begin{equation}\label{eq:56.1}
  \max_\sigma\dim\bigl(\mathcal V_{y_\sigma}\mathcal B\bigr)<\dim\mathcal V_x ,
\end{equation}
then
\[
  \max_i|P_i(z)|_p\ge2^{-C(2+h+h_{\rm aff}(u))^A}.
\]
Fixed polynomial equations with algebraic coefficients satisfied by $z$ may be appended to the list, their conjugates being taken
jointly with those of the moving ones; the constants then depend on them.  It suffices for~\eqref{eq:56.1} that
$\dim\mathcal B+\max_\sigma\trdeg_{k_0}k_0(y_\sigma)<\trdeg_{k_0}k_0(x)$.
\end{theorem}

\begin{proof}
\emph{Uniform algebra.}  All the systems in question have a bounded number of variables and of equations of bounded degree;
parameterize their coefficients, and those of the generators $X^{\otimes r}u$ of $\Q[x]$ inside the fixed presentation of $\Q[X]$, by
independent variables.  On an irreducible closed set of parameters, run Buchberger's algorithm over its function field, keeping the
expressions of each basis element in the given generators and conversely, and the division identities of the pair reductions;
inverting the finitely many denominators and nonzero leading coefficients involved gives an open set on which all these identities
specialize, so that the specialized list is a Gr\"obner basis with the same leading monomials.  Noetherian induction on the closed
complement gives a finite stratification.  Hence, with a degree-compatible order: (1) the filtered Hilbert functions
$s\mapsto\dim R_{\le s}$ of the quotient rings, and of their subalgebras generated by a bounded number of polynomials of bounded degree
(computed by eliminating the old variables in the graph presentation, with a degree-compatible order on the retained block), form a
finite list; and (2) for every $s$ there is a uniform bound on the degrees of the multipliers in an ideal membership identity for
elements of degree at most $s$, obtained by division, which does not raise degrees, and substitution of the kept expressions.  No height
bound for the stratification is used.

\emph{Descent with smallness.}  Let $\varepsilon=\max_i|P_i(z)|_p$.  The coefficients lie in a Galois field $F_c$ of degree bounded in terms
of $n_*$, $D_*$, $e_*$ and the number of variables.  For every map $\iota\colon\Gal(F_c/\Q)\to\{1,\dots,n\}$ put
$G_\iota=\prod_{\gamma}\gamma(P_{\iota(\gamma)})$, the product over all elements $\gamma$ of the group, repeated ideals included.  These generate
$\prod_\gamma\gamma(P_1,\dots,P_n)$, whose zero set is $\mathcal B$, and the group permutes them; every $G_\iota$ and every conjugate of it
contains a factor $P_i$ with the original coefficients.  Write $G_\iota=\sum_jb_jq_{\iota j}$ in a rational basis $(b_j)$ of $F_c$ made of
monomials of bounded exponents in the conjugates of the coefficients, of height $O(1+h)$; inverting the embedding matrix by minors, the
rational polynomials $q_{\iota j}$ are combinations with coefficients of height $O(1+h)$ of the conjugates of $G_\iota$, and conversely, so
they generate the same extended ideal.  Clearing denominators gives integral polynomials $Q_j$, of bounded number and degree and of
logarithmic size $O(1+h)$, with $\max_j|Q_j(z)|_p\le2^{O(1+h+h_{\rm aff}(u))}\varepsilon$: each product contains an original factor, of
absolute value at most $\varepsilon$, the other factors and the coordinate changes cost $2^{O(1+h+h_{\rm aff}(u))}$ by the bounded degree and
$\|z\|_p\le2^{O(1+h_{\rm aff}(u))}$, and the conjugation acts only on coefficients, never on $z$.

\emph{One degree.}  Put $R=\Q[Z]/(Q_j)$.  For each $\sigma$ let $C_\sigma$ be the subalgebra of $\Q[y_\sigma]\otimes_\Q R$ generated by $1$ and the
entries of $y_\sigma Z$; after extension to $k_0$ the radical of its defining ideal is that of $\mathcal V_{y_\sigma}\mathcal B$, so $\dim C_\sigma$ is the
dimension of~\eqref{eq:56.1}, and nilpotents in $R$ do not change it.  By (1) the filtered Hilbert functions of the $C_\sigma$ and of $\Q[x]$
range over finite lists, uniformly in $u$ and in the system, and their degrees of growth are the dimensions.  So~\eqref{eq:56.1} gives one
fixed $s\ge2$ with $\dim(C_\sigma)_{\le s}<\dim\Q[x]_{\le s}$ for every $\sigma$ and every system and $u$ in question.

\emph{Distance.}  With $v_s(Z)=(1,Z)^{\otimes s}$ in the padded slots of the proof of Theorem~\ref{thm:56.3}, let $B_s$ be the rational subspace
annihilated by the rows $f$ with $f(v_s(Z))=0$ in $R$; it is the span of the rational coefficient vectors of $v_s(Z)$ in a basis of $R_{\le s}$,
nilpotents included.  By the rank computation of that proof, applied with $R$ in place of $\Q[z]$, $\dim[y_\sigma B_s]_\Q=\dim(C_\sigma)_{\le s}$, while
the input rank for the padded tensor of order $rs$ is $\dim\Q[x]_{\le s}$; so Theorem~\ref{thm:56.2} applies to $B_s$, with input height
$O(1+h_{\rm aff}(u))$.  Impose $f(v_s(Z))=\sum_jA_j(Z)Q_j(Z)$ as coefficient equations, with the degrees of the $A_j$ bounded by (2); this is a
linear system of bounded size with coefficients of logarithmic size $O(1+h)$, whose solutions project onto the annihilator of $B_s$.  Minors give
a basis of the annihilator with multiplier witnesses of height $O(1+h)$, so $h(B_s)=O(1+h)$, and evaluating at $v_s(z)$ gives rows of absolute
value at most $2^{O(1+h+h_{\rm aff}(u))}\varepsilon$; inverting a full-rank pivot of these rows, at cost $2^{O(1+h)}$, gives
${\rm dist}_p(v_s(z),B_s)\le2^{O(1+h+h_{\rm aff}(u))}\varepsilon$.  Theorem~\ref{thm:56.2} bounds this distance below by
$2^{-C(2+h+h_{\rm aff}(u))^A}$, which proves the claim.  For the sufficient condition, $\dim(\mathcal V_{y_\sigma}\mathcal B)\le\dim\mathcal B+\trdeg_{k_0}k_0(y_\sigma)$.
\end{proof}

\begin{corollary}\label{cor:56.5}
In the setting of Theorem~\textup{\ref{thm:56.4}}, let $\mathcal W$ be a fixed irreducible affine variety over $k_0$, given by fixed equations,
whose base change contains $z$, and suppose $\dim\mathcal W+\max_\sigma\trdeg_{k_0}k_0(y_\sigma)\le\trdeg_{k_0}k_0(x)$.  Then $z$ is a generic point
of $\mathcal W$, and $|P(z)|_p\ge2^{-C(2+h+h_{\rm aff}(u))^A}$ for every polynomial $P$ of degree at most $D_*$ with algebraic coefficients of
degree at most $e_*$ and height at most $h$ that does not vanish identically on $\mathcal W$.  The same holds for $P\circ\phi$, for each fixed
rational map $\phi$ over $k_0$ regular at $z$ with $P\circ\phi$ not identically zero on $\mathcal W$, the constants depending on $\phi$.
\end{corollary}

\begin{proof}
Append the equations of $\mathcal W$.  For $P$ not identically zero on $\mathcal W$, each simultaneous conjugate of $\mathcal W\cap\{P=0\}$ is a proper closed
subset of the corresponding conjugate of $\mathcal W$, of dimension at most $\dim\mathcal W-1$, so~\eqref{eq:56.1} holds and
Theorem~\ref{thm:56.4} gives the bound; in particular $P(z)\ne0$, so $z$ is generic.  For $\phi=(\phi_1,\dots)/\beta_\phi$ with a fixed
common denominator $\beta_\phi$, $\beta_\phi(z)\ne0$, apply this to $\beta_\phi^{D_*}\,(P\circ\phi)$, a polynomial of bounded degree and coefficient
degree, of height $O(1+h)$ and not identically zero on $\mathcal W$, and divide by $|\beta_\phi(z)|_p^{D_*}\le2^{O(1+h_{\rm aff}(u))}$.
\end{proof}

\section{Lubin--Tate logarithms below a height bound}
\label{sec:57}

For a prime $p$ and $h\ge1$ put $Q=p^h$.  Let $L_{p,h}\in\Q[[X]]$ be the unique power series with
\[
  L_{p,h}(X)=X+O(X^2),\qquad L_{p,h}(pX+X^Q)=p\,L_{p,h}(X);
\]
it is the logarithm of the Lubin--Tate formal group of the unramified extension of $\Q_p$ of degree $h$ attached to the
polynomial $pX+X^Q$ \cite{LT65}, but we use only the functional equation.  Its values below lie in $\Q_p$.

\begin{theorem}\label{thm:57.1}
Let $a_1<\cdots<a_b$ be positive integers and $D\ge1$.  There are constants $C$ and $Q_0\ge2$, depending only on $D$ and the
$a_i$ and computed from them by an algorithm, such that for every prime power $Q=p^h>Q_0$ and every nonzero polynomial
$P\in\Z[Z,Y_1,\dots,Y_b]$ of total degree at most $D$ whose coefficients have absolute value less than $p^{\,Q-C(h+1)}$,
\[
  P\bigl(p^{Q-1},L_{p,h}(p^{a_1}),\dots,L_{p,h}(p^{a_b})\bigr)\ne0 .
\]
\end{theorem}

The algorithm is a terminating search; the proof gives no a priori bound for $C$ and $Q_0$.  The polynomial $Z-p^{Q-1}$, of
height $p^{Q-1}$, vanishes at the point, so the height bound cannot be raised to $p^{Q-1}$.  The condition $Q>Q_0$ cannot be
dropped: for $p=2$, $h=1$, $2X+X^2=(1+X)^2-1$, so $L_{2,1}(X)=\log(1+X)$ by uniqueness, and
$L_{2,1}(8)=\log_2 9=2\log_23=2L_{2,1}(2)$, a relation of degree one and height two among the values at $2^1$ and $2^3$.

\begin{remark}\label{rem:57.2}
For Carlitz logarithms in positive characteristic, the algebraic independence of values that are linearly independent
was proved by Papanikolas~\cite{Pap08}; earlier results in this direction are due to Denis~\cite{Den06}, and a proof by
Mahler's method is given by Estienne~\cite{Est26}.  Theorem~\ref{thm:57.1} is a statement of this kind in quantitative form for
the values of the Lubin--Tate logarithms $L_{p,h}$: it excludes polynomial relations of height below
$p^{Q-C(h+1)}$, with $Q=p^h$ varying, and asserts nothing at a single prime for unbounded height; its proof rests
on the algebraic independence of formal series in Lemma~\ref{lem:57.4}.  A nonprincipal ultraproduct of the fields
$\Cp$ over the primes, combined with the Ax--Schanuel theorem, is used by Bleybel~\cite[Theorem~1.1]{Ble18} for the
$p$-adic exponential function; for a fixed variety of dimension $n$ in affine $2n$-space and all primes outside a finite set depending only on it, it yields
finitely many rational linear dependences, with no height bound; Bleybel \cite{Ble26} subsequently
replaced \cite[Theorem~1.1]{Ble18} with varying-prime rigidity results for closed subvarieties $V$ of
dimension strictly less than $n$ (and boundary valuation bounds when $\dim V\le n$).  For the ordinary
$p$-adic logarithm at a fixed prime see Remark~\ref{rem:57.6}.
\end{remark}

\subsection{The functional equation}
\label{sec:57.1}

Write $L=L_{p,h}=\sum_{n\ge1}\ell_nX^n$ and $f(X)=pX+X^Q$.  Since $f(X)^{n'}=\sum_{i}\binom{n'}ip^{n'-i}X^{n'+i(Q-1)}$, comparing the
coefficients of $X^n$, $n\ge2$, in $L(f(X))=pL(X)$ gives
\begin{equation}\label{eq:57.1}
  \ell_n(p-p^n)=\sum_{i\ge1,\ n-i(Q-1)\ge i}\ell_{n-i(Q-1)}\binom{n-i(Q-1)}{i}p^{\,n-iQ},
\end{equation}
which determines $\ell_n\in\Q$ recursively, since $p-p^n\ne0$; this proves existence and uniqueness.  By induction
$v_p(\ell_n)\ge-\log_Qn$: for $n=1$ this is clear; in~\eqref{eq:57.1}, $v_p(p-p^n)=1$, and a term with $n'=n-i(Q-1)$ has valuation
at least $-\log_Qn'+(n-iQ)$, with $n-iQ=n'-i\ge0$; if $n-iQ\ge1$ this is at least $1-\log_Qn$, and if $n=iQ$ then $n'=i=n/Q$ and it is
at least $1-\log_Qn$ as well.  So $L(x)$ converges for $v_p(x)>0$, and $L(f(x))=pL(x)$ there, the double series being absolutely
convergent.  For $v_p(x)\ge1$,
\begin{equation}\label{eq:57.2}
  v_p\bigl(L(x)-x\bigr)\ge\min_{n'\ge2}\bigl(n'v_p(x)-\log_Qn'\bigr)\ge2v_p(x)-1,
\end{equation}
because $(n'-2)v_p(x)+1-\log_Qn'\ge n'-1-\log_2n'\ge0$ for $n'\ge2$.

\subsection{The response series}
\label{sec:57.2}

Let $X,B,Z$ be indeterminates and $a\ge1$.  Define $w_a=1$ and
\begin{equation}\label{eq:57.3}
  w_{j+1}=w_j+X^{-1}Z^jw_j^B\qquad(j\ge a),
\end{equation}
where for a series $w=1+O(Z)$ we put $w^B=\sum_{k\ge0}\binom Bk(w-1)^k$ with $\binom Bk=B(B-1)\cdots(B-k+1)/k!\in\Q[B]$.  The increment at
step $j$ is $O(Z^j)$, so the coefficient of $Z^m$ in $w_j$ is constant for $j>m$; let $U_a(X,B,Z)\in\Q[X^{-1},B][[Z]]$ be the limit.  Each
increment carries one factor $X^{-1}$ and raises the $Z$-degree by at least $a\ge1$, so by induction the coefficient of $Z^m$ in $U_a$ is a
polynomial of degree at most $m$ in $X^{-1}$ with coefficients in $\Q[B]$; when $B$ is a positive integer the binomial coefficients are
integers, so this coefficient lies in $\Z[X^{-1}]$, of degree at most $m$.

\begin{lemma}\label{lem:57.3}
Let $\mathcal A$ be the ring of series $\sum_md_mZ^m$ with $d_m\in\Q_p$ and $v_p(d_m)\ge-m$.  If $Q\ge3$, evaluation at $Z=p^{Q-1}$ converges on $\mathcal A$
and is a ring homomorphism $\mathcal A\to\Q_p$; $U_a(p,Q,Z)$ lies in $\mathcal A$; and
\[
  L_{p,h}(p^a)=p^a\,U_a(p,Q,p^{Q-1}).
\]
\end{lemma}

\begin{proof}
Products of elements of $\mathcal A$ lie in $\mathcal A$, and $v_p(d_mp^{m(Q-1)})\ge m(Q-2)\to\infty$ when $Q\ge3$, so evaluation converges absolutely and
is a ring homomorphism.  By the coefficient bound, $U_a(p,Q,Z)\in\mathcal A$, and so are the $w_j(p,Q,Z)$, which are polynomials in $Z$, $B=Q$
being an integer.  Put $x_0=p^a$ and $x_{n+1}=f(x_n)$, and write $x_n=p^{a+n}\bar w_{a+n}$.  Then
$p^{a+n+1}\bar w_{a+n+1}=p^{a+n+1}\bar w_{a+n}+p^{(a+n)Q}\bar w_{a+n}^Q$, that is
$\bar w_{j+1}=\bar w_j+p^{-1}(p^{Q-1})^j\bar w_j^Q$ with $\bar w_a=1$; so $\bar w_j$ is the value of $w_j(p,Q,Z)$ at $Z=p^{Q-1}$.  Since $U_a-w_j$ has
coefficients of $Z^m$ equal to $0$ for $m<j$ and in $p^{-m}\Z$ for $m\ge j$, its value has valuation at least $j(Q-2)$, so
$U_a(p,Q,p^{Q-1})=\lim_j\bar w_j$.  By the functional equation, $L(p^a)=p^{-n}L(x_n)$, and by~\eqref{eq:57.2},
$v_p(p^{-n}(L(x_n)-x_n))\ge2(a+n)-1-n\to\infty$; so $L(p^a)=\lim_np^{-n}x_n=p^a\lim_n\bar w_{a+n}$.
\end{proof}

\subsection{The separation lemma}
\label{sec:57.3}

\begin{lemma}\label{lem:57.4}
Let $a_1<\cdots<a_b$ be positive integers.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U_{a_1},\dots,U_{a_b}$ are algebraically independent over $\Q(X,B,Z)$.
\item For every $h\ge1$, the series $U_{a_i}(X,X^h,Z)\in\Q[X^{\pm1}][[Z]]$ are algebraically independent over $\Q(X,Z)$.
\item For every real $x_0>0$, the series $U_{a_i}(x_0,B,Z)$ are algebraically independent over $\Q(x_0)(B,Z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix real $x_0>0$ and $b_0>1$, put $c=1/x_0$, and consider real $z\in(0,1)$ and $s=z^{1/(b_0-1)}$.

\emph{Step 1: the real iteration.}  Let $w_j(z)>0$ be defined by~\eqref{eq:57.3} with real positive powers, and put
$r_j=c^{1/(b_0-1)}s^jw_j$.  Since $z^j=s^{j(b_0-1)}$, one has
$c^{1/(b_0-1)}s^j\cdot c\,z^jw_j^{b_0}=(c^{1/(b_0-1)}s^jw_j)^{b_0}=r_j^{b_0}$, so multiplying~\eqref{eq:57.3} by $c^{1/(b_0-1)}s^{j+1}$ turns
the recursion into
\begin{equation}\label{eq:57.4}
  r_{j+1}=g_s(r_j),\qquad g_s(r)=s(r+r^{b_0}),\qquad r_a=c^{1/(b_0-1)}s^a,
\end{equation}
with $w_{j+1}/w_j=1+r_j^{b_0-1}$.  The positive fixed point of $g_s$ is $R(s)=(s^{-1}-1)^{1/(b_0-1)}$, with multiplier
$g_s'(R(s))=s+b_0(1-s)=:\lambda(s)>1$.  For $0<r<R(s)$, $g_s(r)/r=s(1+r^{b_0-1})<1$, and for $r>R(s)$ it exceeds $1$.  The start is
below the fixed point if and only if $\varphi_a(s):=c\,s^{a(b_0-1)+1}-(1-s)<0$; $\varphi_a$ increases strictly from $-1$ to $c$ on $(0,1)$, so it
has a unique zero $s_a$, and $\varphi_{a+1}<\varphi_a$ on $(0,1)$ gives $s_{a+1}>s_a$.  Put $z_a=s_a^{b_0-1}<1$; the thresholds $z_a$ increase strictly
with $a$.  For $s<s_a$ the $r_j$ decrease to $0$, with ratio at most $s(1+r_a^{b_0-1})<1$, and $U_a(z)=\prod_{j\ge a}(1+r_j^{b_0-1})$ converges.

\emph{Step 2: analyticity, and the Taylor series.}  For complex $w$ with $\mathrm{Re}\,w>0$ use the principal branch of $w^{b_0}$.  Let
$z_*\in[0,z_a)$, put $\epsilon_j(z)=|c\,z^jw_j(z)^{b_0-1}|$, and choose $0<\eta<1/4$ and $\theta<1$ with
$\tfrac12(1+z_*)(1+\eta)^{b_0-1}\le\theta$.  At $z_*$ the real $\epsilon_j=r_j^{b_0-1}$ tend to $0$ (they vanish if $z_*=0$), so some $J\ge a$ has
$\epsilon_J(z_*)<\eta/2$.  On a small disc $\mathcal D$ about $z_*$ the finitely many $w_a,\dots,w_J$ are holomorphic with arguments of absolute value
less than $\pi/8$, $\epsilon_J<\eta$ and $|z|\le\tfrac12(1+z_*)$.  For $j\ge J$, $w_{j+1}=w_j(1+u_j)$ with $|u_j|=\epsilon_j$, so as long as
$\epsilon_j\le\eta$ the argument changes by at most $2\epsilon_j$ and $\epsilon_{j+1}\le|z|(1+\epsilon_j)^{b_0-1}\epsilon_j\le\theta\epsilon_j$; by induction
$\epsilon_j\le\eta\theta^{j-J}$, the total change of argument is at most $2\eta/(1-\theta)$, which is less than $\pi/8$ once $\eta$ is small, and the
product $\prod_j(1+u_j)$ converges uniformly on $\mathcal D$.  So $U_a$ extends to a holomorphic function on a connected open neighbourhood
$\mathcal N_a$ of $[0,z_a)$, equal to the real limit on $[0,z_a)$.  On the disc about $0$ one has $|w_j-1|<1$, so the principal power is the
binomial series there, and taking Taylor series at $0$ commutes with the operations of~\eqref{eq:57.3}; hence the Taylor series of
$w_j(z)$ at $0$ is the formal $w_j(x_0,b_0,Z)$, and, by uniform convergence, the Taylor series of $U_a(z)$ at $0$ is the formal series
$U_a(x_0,b_0,Z)$, whose coefficients are the stabilized ones.

\emph{Step 3: the exponent at the threshold.}  We show
\begin{equation}\label{eq:57.5}
  \lim_{z\uparrow z_a}\frac{\log U_a(z)}{-\log(z_a-z)}=\gamma_a:=\frac{-\log s_a}{\log\lambda(s_a)}\in(0,\infty).
\end{equation}
The deficit $\delta(s)=R(s)-r_a(s)$ is $C^1$, positive for $s<s_a$, zero at $s_a$, with $\delta'(s_a)<0$, since $R$ decreases and $r_a$
increases; so $\delta(s)\sim\kappa(s_a-s)$ with $\kappa>0$, and $z_a-z\sim(b_0-1)s_a^{b_0-2}(s_a-s)$.  Fix $\epsilon\in(0,\lambda(s_a)-1)$.  By continuity
there are $\eta_0,\eta_1>0$ such that for $s\in[s_a-\eta_1,s_a]$ and $r\in[R(s)-\eta_0,R(s)]$ one has
$g_s'(r)\in[\lambda(s_a)-\epsilon,\lambda(s_a)+\epsilon]$ and $|\log(1+r^{b_0-1})+\log s_a|\le\epsilon$, the latter because $1+R(s_a)^{b_0-1}=1/s_a$.
Let $s<s_a$ be close to $s_a$, with $\delta(s)<\eta_0$, and put $D_j=R(s)-r_j$.  While $D_j\le\eta_0$, $D_{j+1}=g_s(R)-g_s(r_j)=g_s'(\xi_j)D_j$
lies between $(\lambda(s_a)-\epsilon)D_j$ and $(\lambda(s_a)+\epsilon)D_j$; so the number $m(s)$ of steps $j\ge a$ before $D_j$ first exceeds $\eta_0$
satisfies $\log(\eta_0/\delta)/\log(\lambda(s_a)+\epsilon)\le m(s)\le1+\log(\eta_0/\delta)/\log(\lambda(s_a)-\epsilon)$.  After that, $r_j<R(s)-\eta_0$
and the ratio $r_{j+1}/r_j\le s(1+(R(s)-\eta_0)^{b_0-1})\le\theta_0<1$ uniformly in $s$ near $s_a$, so the remaining factors contribute at most
a constant $C_\epsilon$ to $\log U_a$.  Hence
$m(s)(-\log s_a-\epsilon)\le\log U_a\le m(s)(-\log s_a+\epsilon)+C_\epsilon$, and letting $s\uparrow s_a$ and then $\epsilon\to0$
gives~\eqref{eq:57.5}, since $\log(1/\delta(s))\sim-\log(z_a-z)$.

\emph{Step 4: dependence on the parameters.}  As $\partial_s\varphi_a>0$, the implicit function theorem shows that $s_a$, and so $\gamma_a$, is a
real-analytic function of $(c,b_0)$.  For fixed $c$, as $b_0\downarrow1$, $\varphi_a$ tends uniformly to $cs-(1-s)$, so $s_a\to1/(1+c)$,
$-\log s_a\to\log(1+c)>0$ and $\log\lambda(s_a)\to0^+$; so $\gamma_a\to+\infty$, and $b_0\mapsto\gamma_a$ is a nonconstant real-analytic function on
$(1,\infty)$.  On a diagonal, $c=1/x$ and $b_0=x^h$, the same argument as $x\downarrow1$ (where $s_a\to1/2$) shows that $x\mapsto\gamma_a$ is a
nonconstant real-analytic function on $(1,\infty)$.  Consequently each set $\{\gamma_a\in\Q\}$ is countable in these parameters.

\emph{Step 5: the dominant term.}  Suppose all $\gamma_{a_i}$ at $(x_0,b_0)$ are irrational, and let $R\in\R[Z][Y_1,\dots,Y_b]$ be nonzero with
$R(Z,U_{a_1}(x_0,b_0,Z),\dots,U_{a_b}(x_0,b_0,Z))=0$ formally.  By Step 2 the function $z\mapsto R(z,U_{a_1}(z),\dots,U_{a_b}(z))$ is
holomorphic on a connected neighbourhood of $[0,z_{a_1})$ with zero Taylor series at $0$, so it vanishes on $(0,z_{a_1})$.  Write
$R=\sum_k\phi_k(Z,Y_2,\dots,Y_b)Y_1^k$ and $\Phi_k(z)=\phi_k(z,U_{a_2}(z),\dots,U_{a_b}(z))$; as $z_{a_1}<z_{a_i}$ for $i\ge2$, the $\Phi_k$ are
analytic at $z_{a_1}$.  If some $\Phi_k$ is not identically zero near $z_{a_1}$, let $n_k$ be its order there; then for real $z\uparrow z_{a_1}$,
$\log|\Phi_k(z)U_{a_1}(z)^k|=(-\log(z_{a_1}-z))(k\gamma_{a_1}-n_k+o(1))$ by~\eqref{eq:57.5}.  The numbers $k\gamma_{a_1}-n_k$ are pairwise
distinct, $\gamma_{a_1}$ being irrational, so the term with the largest one dominates all others by a factor tending to infinity, and the sum
cannot vanish near $z_{a_1}$: a contradiction.  So every $\Phi_k$ vanishes near $z_{a_1}$, hence, by the identity theorem, on a connected
neighbourhood of $[0,z_{a_2})$; and the $\phi_k$ are relations of the same kind among $U_{a_2},\dots,U_{a_b}$.  By induction on $b$, with the
case $b=0$ a polynomial in $z$ vanishing on an interval, all $\phi_k$ vanish, so $R=0$: a contradiction.

\emph{Conclusion.}  (c): a relation over $\Q(x_0)(B,Z)$ may be taken with coefficients in $\Q(x_0)[B,Z]$, one of them nonzero; choose
$b_0>1$ outside the finite set where that coefficient vanishes identically in $Z$ and outside the countable set where some $\gamma_{a_i}$ is
rational, and specialize $B=b_0$, a ring homomorphism on coefficients; Step 5 gives a contradiction.  (a): a relation over $\Q(X,B,Z)$
may be taken with coefficients in $\Q[X^{\pm1},B,Z]$; choose real $x_0>0$ outside the finite set where a nonzero coefficient vanishes
identically in $(B,Z)$, specialize $X=x_0$, and apply (c).  (b): choose $x_0>1$ outside a finite set and with every $\gamma_{a_i}$ at
$(x_0,x_0^h)$ irrational, specialize $X=x_0$, and apply Step 5 with $b_0=x_0^h$.
\end{proof}

\subsection{Coefficient ranks}
\label{sec:57.4}

Fix $D\ge1$, let $\mu=(e_0,e_1,\dots,e_b)$ run over the $N_D$ exponents with $e_0+\cdots+e_b\le D$, and put
\[
  M_\mu(X,B,Z)=Z^{e_0}\prod_i\bigl(X^{a_i}U_{a_i}(X,B,Z)\bigr)^{e_i}\in\Q[X^{\pm1},B][[Z]].
\]

\begin{lemma}\label{lem:57.5}
There are $J\ge0$ and a finite set $\mathfrak E$ of pairs $(p,h)$, $p$ prime and $h\ge1$, computed from $D$ and the $a_i$ by an algorithm,
such that for every $(p,h)\notin\mathfrak E$ the matrix $\mathbb M_{p,h}$ of the coefficients of $Z^m$, $0\le m\le J$, of the series
$M_\mu(p,p^h,Z)$ has rank $N_D$.
\end{lemma}

\begin{proof}
A linear relation $\sum_\mu c_\mu M_\mu=0$ with $c_\mu\in\Q(X,B)$ is the polynomial relation
\[
  \textstyle\sum_\mu c_\mu Z^{e_0}\prod_iX^{a_ie_i}Y_i^{e_i}
\]
among the $U_{a_i}$, nonzero if some $c_\mu\ne0$; so by
Lemma~\ref{lem:57.4}(a) the columns of coefficients of the $M_\mu$ are linearly independent
over $\Q(X,B)$, and some $N_D\times N_D$ minor on finitely many rows is nonzero.  After multiplying by a power of $X$ and a constant it is a
nonzero $\Delta=\sum\delta_{ik}X^iB^k\in\Z[X,B]$.  Let $H_0=\deg_X\Delta$, let $k_{\min}$ be the least $k$ with some $\delta_{ik}\ne0$ and $i_{\min}$ the
least $i$ with $\delta_{i,k_{\min}}\ne0$, and let $p_0$ be the largest prime factor of $\delta_{i_{\min},k_{\min}}$, or $1$.

\emph{Region 3: $h>H_0$ and $p>p_0$.}  The exponents $i+hk$ of $\Delta(p,p^h)=\sum\delta_{ik}p^{i+hk}$ are distinct on the support, since
$0\le i\le H_0<h$, and the least is $i_{\min}+hk_{\min}$; its coefficient is prime to $p$, so $\Delta(p,p^h)\ne0$.

\emph{Region 1: $h\le H_0$.}  By Lemma~\ref{lem:57.4}(b), for each such $h$ the columns of the $M_\mu(X,X^h,Z)$ are independent over
$\Q(X)$; choose a nonzero minor $\Delta_h\in\Z[X]$; it vanishes at finitely many primes.

\emph{Region 2: $h>H_0$ and $p\le p_0$.}  By Lemma~\ref{lem:57.4}(c) with $x_0=p$, for each such $p$ the columns of the $M_\mu(p,B,Z)$ are
independent over $\Q(B)$; choose a nonzero minor $\Delta_p\in\Z[B]$; it vanishes at $B=p^h$ for finitely many $h$.  Region 2 contains every
prime $p\le p_0$, for every $h>H_0$.

Let $J$ be the largest row index of the finitely many minors chosen, and $\mathfrak E$ the finite set of pairs in regions 1 and 2 at which the
chosen minor vanishes.  For $(p,h)\notin\mathfrak E$ one of the minors is nonzero at $(p,p^h)$, so $\mathbb M_{p,h}$ has rank $N_D$.  The minors are
found by searching over finite sets of rows, which terminates because nonzero minors exist; the coefficients are explicit rational
polynomials, and the zeros of integer polynomials at primes and prime powers are computable.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:57.1}}
\label{sec:57.5}

Let $J$ and $\mathfrak E$ be as in Lemma~\ref{lem:57.5}, and $Q_0=\max(2,\max\{p^h:(p,h)\in\mathfrak E\})$.  Let $Q=p^h>Q_0$, so that $Q\ge3$ and
$(p,h)\notin\mathfrak E$, and let $P=\sum_\mu\pi_\mu Z^{e_0}Y^{e}$ be as in the theorem, with $H=\max_\mu|\pi_\mu|$.  Put
\[
  \mathsf F(Z)=P\bigl(Z,p^{a_1}U_{a_1}(p,Q,Z),\dots,p^{a_b}U_{a_b}(p,Q,Z)\bigr)=\sum_\mu\pi_\mu M_\mu(p,Q,Z)=\sum_{m\ge0}c_mZ^m .
\]
By Lemma~\ref{lem:57.5}, $(c_0,\dots,c_J)=\mathbb M_{p,h}\pi\ne0$.  By the coefficient bound of \S\ref{sec:57.2}, the coefficient of $Z^m$ in
each $p^{a_i}U_{a_i}(p,Q,Z)$, and hence in each $M_\mu(p,Q,Z)$, lies in $p^{-m}\Z$, so $b_m=p^mc_m\in\Z$.  For $m\le J$ the coefficients of
$Z^m$ in the $U_a(X,B,Z)$ are finitely many fixed polynomials in $X^{-1}$ and $B$, of $B$-degree at most some $B_J$; so
\[
  |b_m|\le C_1H\,p^{C_2}Q^{C_3}\qquad(m\le J),
\]
with $C_2=J+a_bD$, $C_3=DB_J$ and $C_1$ depending only on $D$ and the $a_i$.  Let $m_0\le J$ be the least index with $c_{m_0}\ne0$.  At $Z=p^{Q-1}$
the term of index $m_0$ has valuation $m_0(Q-2)+v_p(b_{m_0})$, and every term of index $m>m_0$ has valuation at least $m(Q-2)\ge(m_0+1)(Q-2)$.  As
$0<|b_{m_0}|\le C_1Hp^{C_2}Q^{C_3}$ and $H<p^{Q-C(h+1)}$, one has $v_p(b_{m_0})\le\log_p|b_{m_0}|<Q-2$ as soon as
$C\ge2+C_2+C_3+\log_2C_1$.  So the term of index $m_0$ has strictly the least valuation, and $\mathsf F(p^{Q-1})\ne0$.  Since $\mathsf F\in\mathcal A$ and
$Q\ge3$, Lemma~\ref{lem:57.3} gives $\mathsf F(p^{Q-1})=P(p^{Q-1},L_{p,h}(p^{a_1}),\dots,L_{p,h}(p^{a_b}))$.  \qed

\subsection{Uniformizers of ramified extensions}
\label{sec:57.6}

Theorem~\ref{thm:57.1} concerns the value $p$ of a uniformizer of an unramified extension.  This subsection concerns
uniformizers of arbitrary finite extensions of $\Q_p$.  Theorem~\ref{thm:57.9} bounds the number of ramification indices
at which a fixed polynomial relation among the values $L_\pi(\pi^{a_i})$ can hold; Proposition~\ref{prop:57.10} gives,
for every prime $p\ge11$, such a relation at a uniformizer of ramification index $p$; and Theorem~\ref{thm:57.12} treats a
deformation of the polynomial $\pi X+X^{p^h}$, in three ranges of the ramification index.

Throughout, $v_p$ is the valuation of an algebraic closure $\overline{\Q}_p$ of $\Q_p$ with $v_p(p)=1$, every finite extension
$K$ of $\Q_p$ is taken inside $\overline{\Q}_p$, $e(K)$ is its absolute ramification index, $\cO_K$ its ring of integers and
$v_K=e(K)\,v_p$ its normalized valuation.  A uniformizer $\pi$ of $K$ has $v_p(\pi)=1/e(K)$; we also write $v_\pi$ for $v_K$.
For $a\ge1$, $U_a(T,B,Z)$ denotes the series $U_a(X,B,Z)$ of~\eqref{eq:57.3} with $X$ renamed $T$.

\begin{remark}\label{rem:57.6}
At a fixed prime $p$, let $\alpha_1,\dots,\alpha_n\in\Cp$ be nonzero algebraic numbers whose $p$-adic logarithms
($\log_pp=0$) are linearly independent over $\Q$.  Then $\log_p\alpha_1,\dots,\log_p\alpha_n$ are algebraically
independent over $\Qbar$ \cite[Theorem~1.1]{LGK}; and for every $k\ge2$ there is $C>0$ such that, for every
sufficiently large $H$, every nonzero $A\in\Z[X_1,\dots,X_n]$ of total degree at most $k$ whose coefficients have
absolute value at most $H$ satisfies
\[
  -\log_2\bigl|A(\log_p\alpha_1,\dots,\log_p\alpha_n)\bigr|_p\le2^{(\log_2H)^C}
\]
\cite[Theorem~3.5]{LGK}, with $\log_2$ the real logarithm to base two; see also \cite[Theorem~A]{OAI26a} for the
exponential function on its disc of convergence.  There $C$ depends on $k$, $p$ and the $\alpha_i$, and the threshold
for $H$ is not effective.  The statements of this subsection concern instead the logarithms of the
polynomials $\pi X+X^{p^h}$ and of their deformations~\eqref{eq:57.6}, with the prime or the ramification index varying.
Logarithms attached to $p$-adic dynamical systems are studied by Lubin~\cite{Lub94}, and Lubin's conjecture on such systems
by Debaisieux~\cite{Deb26a,Deb26b}; the image of a Lubin--Tate logarithm on certain extensions, with the least valuations of
its values, is described by Harbor-Collins~\cite{HC26}.  These works are cited for context; nothing below depends on them.
\end{remark}

\subsubsection*{Evaluation at a uniformizer.}

\begin{lemma}\label{lem:57.7}
Let $p$ be a prime, $h\ge1$ and $Q=p^h\ge3$; let $K$ be a finite extension of $\Q_p$ and $\pi\in K$ with $v_p(\pi)>0$, and put
$f_\pi(X)=\pi X+X^Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a unique $L_\pi\in K[[X]]$ with $L_\pi(X)=X+O(X^2)$ and $L_\pi(f_\pi(X))=\pi L_\pi(X)$.  It converges at every
$x\in K$ with $v_p(x)>0$, and $v_p(L_\pi(x)-x)\ge2v_p(x)-v_p(\pi)$ when $v_p(x)\ge v_p(\pi)$.
\item Let $a\ge1$.  The series $U_a(\pi,Q,Z)$, obtained from $U_a(T,B,Z)$ by $T=\pi$, $B=Q$, converges at $Z=\pi^{Q-1}$, and
\[
  L_\pi(\pi^a)=\pi^a\,U_a(\pi,Q,\pi^{Q-1})=\lim_{r\to\infty}\pi^{-r}f_\pi^{\circ r}(\pi^a).
\]
\item Let $a_1,\dots,a_b\ge1$ and $P\in\Z[T,Y_1,\dots,Y_b]$; put
\[
  G_P(T,B,Z)=P\bigl(T,T^{a_1}U_{a_1}(T,B,Z),\dots,T^{a_b}U_{a_b}(T,B,Z)\bigr),
\]
and write
$G_P(T,Q,Z)=\sum_{m\ge0}G_{P,m}(T)Z^m$.  Then $G_{P,m}\in\Z[T^{\pm1}]$, its $T$-exponents are at least $-m$, the series
$g_P(T)=\sum_{m\ge0}G_{P,m}(T)\,T^{m(Q-1)}$ lies in $\Z[[T]]$, and
\[
  P\bigl(\pi,L_\pi(\pi^{a_1}),\dots,L_\pi(\pi^{a_b})\bigr)=g_P(\pi).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\lambda=v_p(\pi)$.  (a) Write $L_\pi=\sum_{n\ge1}\ell_nX^n$ with $\ell_1=1$.  Since
$f_\pi(X)^{n'}$ is the sum of the terms $\binom{n'}{i}\pi^{n'-i}X^{n'+i(Q-1)}$, comparing the coefficients of $X^n$, $n\ge2$, gives
\[
  \ell_n(\pi-\pi^n)=\sum_{i\ge1,\ n-i(Q-1)\ge i}\ell_{n-i(Q-1)}\binom{n-i(Q-1)}{i}\pi^{\,n-iQ},
\]
which determines $\ell_n$, since $v_p(\pi^n)>v_p(\pi)$ gives $\pi-\pi^n\ne0$; this proves existence and uniqueness.  We show
$v_p(\ell_n)\ge-\lambda\log_Qn$ by induction.  For $n=1$ it is clear.  In the display $v_p(\pi-\pi^n)=\lambda$, and the term with
$n'=n-i(Q-1)$ has valuation at least $-\lambda\log_Qn'+\lambda(n-iQ)$, where $n-iQ=n'-i\ge0$.  If $n-iQ\ge1$, this is at least
$\lambda-\lambda\log_Qn$; if $n=iQ$, then $n'=n/Q$ and it is at least $-\lambda\log_Q(n/Q)=\lambda-\lambda\log_Qn$.  Dividing by $\pi-\pi^n$
gives the claim.  Hence $v_p(\ell_nx^n)\ge nv_p(x)-\lambda\log_Qn\to\infty$ when $v_p(x)>0$, so $L_\pi(x)$ converges, and
$L_\pi(f_\pi(x))=\pi L_\pi(x)$ there, the double series being convergent.  If $v_p(x)\ge\lambda$, then for $n\ge2$,
$nv_p(x)-\lambda\log_Qn-(2v_p(x)-\lambda)\ge\lambda(n-1-\log_2n)\ge0$, which gives the last assertion of (a).

(b) Let $\mathcal A_\pi$ be the ring of series $\sum_md_mZ^m$ with $d_m\in K$ and $v_p(d_m)\ge-m\lambda$.  Evaluation at $Z=\pi^{Q-1}$
converges on $\mathcal A_\pi$, since $v_p(d_m\pi^{m(Q-1)})\ge m\lambda(Q-2)\to\infty$, and it is a ring homomorphism
$\mathcal A_\pi\to K$.  By \S\ref{sec:57.2}, the coefficient of $Z^m$ in $U_a(T,Q,Z)$, and in each $w_j(T,Q,Z)$ of~\eqref{eq:57.3}, lies
in $\Z[T^{-1}]$ and has degree at most $m$ in $T^{-1}$; so $U_a(\pi,Q,Z)$ and the $w_j(\pi,Q,Z)$ lie in $\mathcal A_\pi$.  Put
$x_0=\pi^a$, $x_{r+1}=f_\pi(x_r)$, and write $x_r=\pi^{a+r}\bar w_{a+r}$.  Then
$\pi^{a+r+1}\bar w_{a+r+1}=\pi^{a+r+1}\bar w_{a+r}+\pi^{(a+r)Q}\bar w_{a+r}^Q$, that is, $\bar w_{j+1}=\bar w_j+\pi^{-1}(\pi^{Q-1})^j\bar w_j^Q$ with
$\bar w_a=1$; as $w^B$ at $B=Q$ is the ordinary $Q$-th power, $\bar w_j$ is the value of $w_j(\pi,Q,Z)$ at $Z=\pi^{Q-1}$.  The coefficients
of $Z^m$ in $U_a-w_j$ vanish for $m<j$, so its value has valuation at least $j\lambda(Q-2)$, and $U_a(\pi,Q,\pi^{Q-1})=\lim_j\bar w_j$.
The coefficients of $Z^m$ in $w_j-1$ vanish for $m<a$, so $v_p(\bar w_j-1)>0$ and $v_p(x_r)=(a+r)\lambda\ge\lambda$.  By (a),
$L_\pi(x_r)=\pi^rL_\pi(\pi^a)$ and $v_p\bigl(\pi^{-r}(L_\pi(x_r)-x_r)\bigr)\ge(2a+r-1)\lambda\to\infty$; hence
$L_\pi(\pi^a)=\lim_r\pi^{-r}x_r=\pi^a\lim_r\bar w_{a+r}=\pi^aU_a(\pi,Q,\pi^{Q-1})$.

(c) The coefficient of $Z^m$ in a product of series $U_{a_i}(T,Q,Z)$ has $T$-exponents at least $-m$, by the degree bound just
used; the factors $T^{a_i}$ and the coefficients of $P$ only add nonnegative powers of $T$, and all coefficients are integers.
So $G_{P,m}\in\Z[T^{\pm1}]$ with $T$-exponents at least $-m$, the summand $G_{P,m}(T)T^{m(Q-1)}$ involves only $T$-degrees at least
$m(Q-2)\ge0$, and each $T$-degree receives finitely many contributions: $g_P\in\Z[[T]]$.  The element
$P(\pi,\pi^{a_1}U_{a_1}(\pi,Q,Z),\dots)$ of $\mathcal A_\pi$ has $Z^m$-coefficient $G_{P,m}(\pi)$, so by (b) and the homomorphism property,
$P(\pi,L_\pi(\pi^{a_1}),\dots)=\sum_mG_{P,m}(\pi)\pi^{m(Q-1)}$.  Writing $G_{P,m}=\sum_t\gamma_{m,t}T^t$, the terms $\gamma_{m,t}\pi^{t+m(Q-1)}$ have
valuation at least $m\lambda(Q-2)$ and are finitely many for each $m$; so the double sum may be regrouped by powers of $\pi$, and it
equals $g_P(\pi)$.
\end{proof}

\begin{lemma}\label{lem:57.8}
Let $g=\sum_{n\ge0}g_nT^n\in\Z_p[[T]]$ with $g_0\ne0$, and put $\nu=v_p(g_0)$.  The numbers $v_p(x)$, for $x$ in finite extensions
of $\Q_p$ with $v_p(x)>0$ and $g(x)=0$, take at most $\nu$ values, and each of them is the negative of the slope of an edge of the
lower convex hull of the points $(n,v_p(g_n))$.
\end{lemma}

\begin{proof}
For $\lambda>0$ put $\mu(\lambda)=\min_n\bigl(v_p(g_n)+n\lambda\bigr)$.  The minimum exists, because the values $v_p(g_n)$
are nonnegative integers or $\infty$ and $n\lambda\to\infty$; and $\mu(\lambda)\le v_p(g_0)=\nu$.  If $g(x)=0$ with $v_p(x)=\lambda$, the minimum is
attained at two indices at least, since otherwise $v_p(g(x))=\mu(\lambda)<\infty$.  Let $n^-(\lambda)<n^+(\lambda)$ be the least and the
largest index attaining it.  Then $v_p(g_{n^-})-v_p(g_{n^+})=\lambda(n^+-n^-)$ is a positive integer, and the line of slope $-\lambda$
through the two points supports all the points from below, so it contains an edge of their lower convex hull, of slope $-\lambda$.  If
$\lambda>\lambda'>0$ and $n$, $n'$ attain $\mu(\lambda)$, $\mu(\lambda')$, adding $v_p(g_n)+n\lambda\le v_p(g_{n'})+n'\lambda$ and
$v_p(g_{n'})+n'\lambda'\le v_p(g_n)+n\lambda'$ gives $(n-n')(\lambda-\lambda')\le0$, so $n\le n'$.  Let $\lambda_1>\cdots>\lambda_s$ be distinct values
$v_p(x)$ of zeros.  Then $n^+(\lambda_r)\le n^-(\lambda_{r+1})$, and minimality at $\lambda_{r+1}$ gives
$v_p(g_{n^-(\lambda_{r+1})})\le v_p(g_{n^+(\lambda_r)})$.  Also $v_p(g_{n^-(\lambda_1)})\le\mu(\lambda_1)\le\nu$.  So
\[
  \nu\ge v_p(g_{n^-(\lambda_1)})\ge v_p(g_{n^+(\lambda_1)})+1\ge v_p(g_{n^-(\lambda_2)})+1\ge\cdots\ge v_p(g_{n^+(\lambda_s)})+s\ge s.\qedhere
\]
\end{proof}

\subsubsection*{Boundedly many ramification indices.}

\begin{theorem}\label{thm:57.9}
Let $h\ge1$, let $a_1<\cdots<a_b$ be positive integers, and let $P\in\Z[T,Y_1,\dots,Y_b]$ be nonzero.  There are an integer
$M(P,h)\ge0$ and a prime $p_1$, depending on $P$, $h$ and the $a_i$, such that for every prime $p>p_1$ the following holds.  Put
$Q=p^h$, and for a uniformizer $\pi$ of a finite extension $K$ of $\Q_p$ let $L_\pi$ be the series of
Lemma~\ref{lem:57.7}, so that $L_\pi(\pi X+X^Q)=\pi L_\pi(X)$.  Then the absolute ramification indices $e(K)$ of the
pairs $(K,\pi)$ with
\[
  P\bigl(\pi,L_\pi(\pi^{a_1}),\dots,L_\pi(\pi^{a_b})\bigr)=0
\]
take at most $M(P,h)$ values.
\end{theorem}

The bound concerns the number of ramification indices at each prime $p>p_1$; the set of those indices may depend on $p$.  For
$h=1$, $(a_1,a_2,a_3)=(1,2,3)$ and the polynomial of Proposition~\ref{prop:57.10}, it contains $p$ for every prime
$p\ge11$.

\begin{proof}
Let $E=\deg_TP+a_b\deg_YP$, and write $G_P(T,B,Z)=\sum_mG_m(T,B)Z^m$ with $G_P$ as in Lemma~\ref{lem:57.7}(c).  By
\S\ref{sec:57.2}, $G_m\in\Q[T^{\pm1},B]$, and its $T$-exponents lie in $[-m,E]$.

\emph{$G_P\ne0$.}  The polynomial $R(Y)=P(T,T^{a_1}Y_1,\dots,T^{a_b}Y_b)\in\Q[T][Y_1,\dots,Y_b]$ is nonzero, and
$G_P=R(U_{a_1},\dots,U_{a_b})$.  By Lemma~\ref{lem:57.4}(a), with $X=T$, the series $U_{a_i}(T,B,Z)$ are algebraically
independent over $\Q(T,B,Z)$, so $G_P\ne0$.

\emph{The leading coefficient.}  Let $m_0$ be the least index with $G_{m_0}\ne0$, let $t_0\ge-m_0$ be the least $T$-exponent in
$G_{m_0}$, and let $\rho(B)\in\Q[B]$, $\rho\ne0$, be the coefficient of $T^{t_0}$ in $G_{m_0}$.  Write $\rho(B)=B^k\tilde\rho(B)$ with
$\tilde\rho(0)\ne0$, and $\tilde\rho=\tilde\rho_1/N$ with $\tilde\rho_1\in\Z[B]$ and $N\in\Z_{>0}$.  These data depend only on $P$ and the
$a_i$.  Put $M(P,h)=hk$, and let $p_1\ge3$ be such that every prime $p>p_1$ divides neither $N$ nor $\tilde\rho_1(0)$ and satisfies
$p^h-2-m_0>t_0$.

Let $p>p_1$ and $Q=p^h$.  Then $\tilde\rho_1(Q)\equiv\tilde\rho_1(0)\not\equiv0\bmod p$, so $\rho(Q)\ne0$ and
$v_p(\rho(Q))=hk+v_p(\tilde\rho_1(Q))-v_p(N)=hk$.

\emph{The integral series.}  Let $g_P\in\Z[[T]]$ be as in Lemma~\ref{lem:57.7}(c).  The block $G_m(T,Q)T^{m(Q-1)}$ involves only
$T$-degrees in $[m(Q-2),m(Q-1)+E]$.  The blocks $m<m_0$ vanish.  The block $m_0$ has lowest term $\rho(Q)T^{N_0}$, where
$N_0=m_0(Q-1)+t_0\ge0$.  The blocks $m\ge m_0+1$ begin at $T$-degree at least $(m_0+1)(Q-2)=m_0(Q-1)+(Q-2-m_0)>N_0$.  So
$g_P=T^{N_0}\tilde g$ with $\tilde g\in\Z[[T]]$ and $\tilde g(0)=\rho(Q)$, of valuation $hk$.

\emph{The count.}  If $\pi$ is a uniformizer of a finite extension $K$ of $\Q_p$ with
$P(\pi,L_\pi(\pi^{a_1}),\dots)=0$, then $g_P(\pi)=0$ by Lemma~\ref{lem:57.7}(c), as $Q\ge3$, hence $\tilde g(\pi)=0$, and
$v_p(\pi)=1/e(K)$.  By Lemma~\ref{lem:57.8}, applied to $\tilde g$, the numbers $1/e(K)$ take at most $hk=M(P,h)$ values; the
possible indices are the reciprocals of the negatives of the slopes of the lower convex hull of the points $(n,v_p(\tilde g_n))$.
\end{proof}

\subsubsection*{A relation at ramification index $p$.}

\begin{proposition}\label{prop:57.10}
Let $p\ge11$ be a prime.  There are a totally ramified extension $K$ of $\Q_p$ of degree $p$ and a uniformizer $\pi$ of $K$
such that, with $L_\pi$ the series of Lemma~\ref{lem:57.7} for $h=1$, so that $L_\pi(\pi X+X^p)=\pi L_\pi(X)$, and
\[
  v_a=\pi^{1-a}L_\pi(\pi^a)-\pi\qquad(a=1,2,3),
\]
one has $v_1v_3-v_2^2-v_1^7=0$.  Equivalently, $P_{\rm w}(\pi,L_\pi(\pi),L_\pi(\pi^2),L_\pi(\pi^3))=0$ for the nonzero polynomial
\[
  P_{\rm w}=(Y_1-T)(Y_3-T^3)-(Y_2-T^2)^2-T^2(Y_1-T)^7\in\Z[T,Y_1,Y_2,Y_3].
\]
\end{proposition}

\begin{proof}
The equivalence holds because $\pi^2(v_1v_3-v_2^2-v_1^7)=P_{\rm w}(\pi,L_\pi(\pi),L_\pi(\pi^2),L_\pi(\pi^3))$.  For $a=1,2,3$ put
$V_a=T\,(U_a(T,B,Z)-1)\in\Q[T^{-1},B][[Z]]$ and $G=V_1V_3-V_2^2-V_1^7$.  Then
$P_{\rm w}(T,TU_1,T^2U_2,T^3U_3)=T^4(U_1-1)(U_3-1)-T^4(U_2-1)^2-T^9(U_1-1)^7=T^2G$, so, in the notation of
Lemma~\ref{lem:57.7}(c) with $(a_1,a_2,a_3)=(1,2,3)$, $G_{P_{\rm w}}=T^2G$.  Write $\gamma_a=Z^a/(1-Z)$.

\emph{Step 1: the first terms.}  We claim $V_a=\gamma_a+BT^{-1}Z^{2a+1}+O(Z^{2a+2})$, and that the coefficient of $Z^m$ in $V_a$ has
$T$-exponents in $[1-m,0]$.  In~\eqref{eq:57.3} with $X=T$, $w_{a+1}-1=T^{-1}Z^a$ and the later increments are $O(Z^{a+1})$, so
$w_j-1=T^{-1}Z^a+O(Z^{a+1})$ for $j>a$.  Hence the increment at step $a$ is $T^{-1}Z^a$, and at step $j>a$ it is
$T^{-1}Z^jw_j^B=T^{-1}Z^j+BT^{-2}Z^{j+a}+O(Z^{j+a+1})$.  Summing over $j\ge a$ gives
$U_a-1=T^{-1}\gamma_a+BT^{-2}Z^{2a+1}+O(Z^{2a+2})$, which is the first claim.  Every increment carries a factor $T^{-1}$ and no
positive power of $T$ occurs, so the coefficients of $U_a-1$ have $T$-exponents in $[-m,-1]$ (\S\ref{sec:57.2}), which gives
the second claim.

\emph{Step 2: the first nonzero block.}  By Step 1, $V_1=\gamma_1+BT^{-1}Z^3+O(Z^4)$, $V_2=\gamma_2+O(Z^5)$ and $V_3=\gamma_3+O(Z^7)$.  As
$\gamma_1\gamma_3=\gamma_2^2=Z^4/(1-Z)^2$, $\gamma_3=O(Z^3)$ and $V_1^7=O(Z^7)$, one gets $G=BT^{-1}Z^6+O(Z^7)$.

\emph{Step 3: the next block modulo $p$.}  Put $B=p$.  The coefficients of $V_a(T,p,Z)$ lie in $\Z[T^{-1}]$.  We claim
$V_a(T,p,Z)\equiv\gamma_a$ modulo the ideal $(p,Z^{ap+a+1})$ of $\Z[T^{-1}][[Z]]$.  Indeed, let $\tilde w_j=1+T^{-1}(Z^a+\cdots+Z^{j-1})$.  If
$w_j\equiv\tilde w_j$ modulo $(p,Z^{ap+a+1})$, then, as $p$ divides $\binom pk$ for $0<k<p$, $w_j^p\equiv1+(w_j-1)^p$ modulo $p$, and
$Z^j(w_j-1)^p$ lies in $(Z^{ap+a+1})$, since $w_j-1=O(Z^a)$ and $w_j-1=0$ for $j=a$; so $w_{j+1}\equiv\tilde w_j+T^{-1}Z^j=\tilde w_{j+1}$.  By
induction, and passing to the limit, $U_a(T,p,Z)\equiv1+T^{-1}\gamma_a$, which is the claim.  Then $V_1V_3-\gamma_1\gamma_3$,
$V_2^2-\gamma_2^2$ and $V_1^7-\gamma_1^7$ lie in $(p,Z^{p+5})$, and so $G(T,p,Z)\equiv-Z^7/(1-Z)^7$ modulo $(p,Z^{p+5})$.  As
$p+5>7$, the coefficient of $Z^7$ in $G(T,p,Z)$ is congruent to $-1$ modulo $p\Z[T^{-1}]$.

\emph{Step 4: the integral series.}  Let $\mathfrak g(T)=\sum_mG_m(T)T^{m(p-1)}$, where $G_m$ is the coefficient of $Z^m$ in
$G(T,p,Z)$.  By Step 1, $G_m$ has $T$-exponents in $[2-m,0]$ (the products of two factors $V_a$ give at least $2-m$, and $V_1^7$ at
least $7-m$), so the block $m$ of $\mathfrak g$ involves only $T$-degrees in $[m(p-2)+2,m(p-1)]$.  By Step 2 the blocks $m\le5$
vanish and the block $6$ is $pT^{6(p-1)-1}$.  By Step 3 the block $7$ involves the degrees $7p-12,\dots,7p-7$, with coefficients
divisible by $p$ except the coefficient of $T^{7(p-1)}$, which is $\equiv-1\bmod p$.  The blocks $m\ge8$ begin at degree at least
$8(p-2)+2=8p-14>7p-7$, as $p>7$.  As $7p-12>6p-7$, writing $\mathfrak g=T^{6p-7}\tilde{\mathfrak g}$ with
$\tilde{\mathfrak g}=\sum_n\eta_nT^n\in\Z[[T]]$, we obtain $\eta_0=p$, $p\mid\eta_n$ for $1\le n\le p-1$, and $\eta_p\equiv-1\bmod p$.

\emph{Step 5: the root.}  Write $\tilde{\mathfrak g}=pB_0+T^pV$ with $B_0=\sum_{n<p}(\eta_n/p)T^n\in\Z[T]$ and
$V=\sum_{n\ge p}\eta_nT^{n-p}$, a unit of $\Z_p[[T]]$ as $p\nmid\eta_p$.  For $y\in\Z_p[[T]]$ define $\tau(y)$ by $y=y_{<p}+T^p\tau(y)$,
with $y_{<p}$ a polynomial of degree less than $p$.  The map $\Phi(y)=1-p\,\tau(B_0V^{-1}y)$ sends $y,y'$ with $y-y'\in p^k\Z_p[[T]]$ to
$\Phi(y)-\Phi(y')\in p^{k+1}\Z_p[[T]]$, so its iterates from $y=1$ converge coefficientwise to some $y\in1+p\Z_p[[T]]$ with
$y=\Phi(y)$.  Put $\kappa=yV^{-1}$, a unit.  Then $\tau(\kappa\tilde{\mathfrak g})=p\,\tau(B_0V^{-1}y)+y=(1-y)+y=1$, so
$\kappa\tilde{\mathfrak g}=T^p+W_0$ with $W_0\in\Z_p[T]$ of degree less than $p$; modulo $p$, where $\tilde{\mathfrak g}\equiv T^pV$, this
reads $\bar W_0=T^p(\bar\kappa\bar V-1)$, so $\bar W_0=0$.  Thus $\tilde{\mathfrak g}=\kappa^{-1}W$ with $W=T^p+W_0$ monic, its lower
coefficients divisible by $p$ and $W(0)=\kappa(0)p$ of valuation $1$.  Let $\pi\in\overline{\Q}_p$ be a root of $W$ and $\lambda=v_p(\pi)$.
If $\lambda<1/p$, the term $\pi^p$ of $W(\pi)$ alone has the least valuation, since the terms of degree $1\le n<p$ have valuation at
least $1+n\lambda>p\lambda$; if $\lambda>1/p$, the constant term alone does.  So $\lambda=1/p$, and $K=\Q_p(\pi)$ has ramification index at least
$p$ and degree at most $p$: it is totally ramified of degree $p$, with uniformizer $\pi$.  Evaluation at $\pi$ is a ring
homomorphism $\Z_p[[T]]\to\cO_K$, so $\tilde{\mathfrak g}(\pi)=\kappa(\pi)^{-1}W(\pi)=0$, and $\mathfrak g(\pi)=0$.

\emph{Step 6: conclusion.}  In the notation of Lemma~\ref{lem:57.7}(c), $g_{P_{\rm w}}=T^2\mathfrak g$, because $G_{P_{\rm w}}=T^2G$.  As
$Q=p\ge3$, the lemma gives $P_{\rm w}(\pi,L_\pi(\pi),L_\pi(\pi^2),L_\pi(\pi^3))=\pi^2\mathfrak g(\pi)=0$.
\end{proof}

The ancillary file \texttt{lt\_wall\_check.py} computes $\mathfrak g$ by integer arithmetic modulo $p^4$, exactly in
$T$-degrees below $7(p-1)+2p+10$, for the primes $5\le p\le23$.  In each case the first coefficient not divisible by $p^4$ is that of
$T^{6(p-1)-1}$, and it is $\equiv p\bmod p^4$; the first coefficient prime to $p$ is that of $T^{7(p-1)}$, and it is $\equiv-1\bmod p^4$.
For $11\le p\le23$ this agrees with the proof.  For $p=5$ and $p=7$, which the proposition does not cover, it is the output of a
computation only.

\subsubsection*{A deformation of $\pi X+X^{p^h}$.}

Fix $h\ge1$ and $1\le d\le h$, and, if $d<h$, integers $c_d,\dots,c_{h-1}$ with $c_d>0$.  For a prime $p$ and $\pi$ an element of a
finite extension of $\Q_p$, or $\pi=T$, put
\begin{equation}\label{eq:57.6}
  F_\pi(X)=\pi X+\sum_{j=d}^{h-1}\pi c_jX^{p^j}+X^{p^h};
\end{equation}
for $d=h$ the sum is empty and $F_\pi=\pi X+X^{p^h}$.  If $\pi$ is a uniformizer of a finite extension of $\Q_p$ whose residue
field has $p^h$ elements, then $F_\pi\equiv\pi X$ modulo $X^2$ and $F_\pi\equiv X^{p^h}$ modulo $\pi$, so $F_\pi$ is a Lubin--Tate
polynomial for $\pi$ \cite{LT65}.

Let $T^{-1},Z_d,\dots,Z_h$ be indeterminates, and let $\mathcal S$ be the set of series
$\sum s_{k,\mathbf m}\,T^{-k}Z_d^{m_d}\cdots Z_h^{m_h}$ with $s_{k,\mathbf m}\in\Z$ in which only exponents $0\le k\le m_h$ occur; it is a
subring of $\Z[T^{-1}][[Z_d,\dots,Z_h]]$.  Write $|\mathbf m|=m_d+\cdots+m_h$.  For $a\ge1$ let $w_a=1$ and
\begin{equation}\label{eq:57.7}
  w_{\nu+1}=w_\nu+\sum_{j=d}^{h-1}c_jZ_j^{\nu}w_\nu^{p^j}+T^{-1}Z_h^{\nu}w_\nu^{p^h}\qquad(\nu\ge a)
\end{equation}
in $\mathcal S$.  Every monomial of the increment at step $\nu$ has $|\mathbf m|\ge\nu$, so the $w_\nu$ converge to a series
$\mathbf U_a\in\mathcal S$.

\begin{lemma}\label{lem:57.11}
Assume $p^d\ge3$, let $K$ be a finite extension of $\Q_p$, and let $\pi\in K$ with $v_p(\pi)>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The substitution $\epsilon_\pi\colon T^{-1}\mapsto\pi^{-1}$, $Z_j\mapsto\pi^{p^j-1}$ converges on $\mathcal S$ and is a ring
homomorphism $\mathcal S\to\cO_K$.  The substitution $\epsilon_T\colon Z_j\mapsto T^{p^j-1}$ is a ring homomorphism
$\mathcal S\to\Z[[T]]$, and $\epsilon_\pi(s)$ is the value at $\pi$ of $\epsilon_T(s)$.
\item For $a\ge1$ and $r\ge0$, $F_\pi^{\circ r}(\pi^a)=\pi^{a+r}\epsilon_\pi(w_{a+r})$.  The limit
$L_\pi(\pi^a):=\lim_{r\to\infty}\pi^{-r}F_\pi^{\circ r}(\pi^a)$ exists and equals $\pi^a\epsilon_\pi(\mathbf U_a)$.  We put
$Y_a(\pi)=\pi^{-a}L_\pi(\pi^a)=\epsilon_\pi(\mathbf U_a)$ and $Y_a(T)=\epsilon_T(\mathbf U_a)\in\Z[[T]]$.
\item If $d<h$, setting $Z_j=0$ for $j>d$ is a ring homomorphism $\mathcal S\to\Z[[Z_d]]$, and it maps $\mathbf U_a$ to
$U_a(1/c_d,p^d,Z_d)$, the series of~\eqref{eq:57.3} at $X=1/c_d$, $B=p^d$, $Z=Z_d$.  If $d=h$, then
$\mathbf U_a=U_a(T,p^h,Z_h)$, and $Y_a(\pi)=\pi^{-a}L_\pi(\pi^a)$ for the series $L_\pi$ of Lemma~\ref{lem:57.7} with
$Q=p^h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Under $\epsilon_\pi$ a monomial $T^{-k}Z^{\mathbf m}$ becomes $\pi$ to the power
$\sum_jm_j(p^j-1)-k\ge\sum_{j<h}m_j(p^j-1)+m_h(p^h-2)\ge|\mathbf m|(p^d-2)$, as $k\le m_h$.  For each $\mathbf m$ only finitely many $k$
occur, and $p^d-2\ge1$, so the images of the terms of an element of $\mathcal S$ tend to $0$; the substitution therefore converges,
commutes with sums and products, and takes values in $\cO_K$.  The same estimate for $T$-degrees gives $\epsilon_T$, and regrouping
the terms by powers of $\pi$ gives the last assertion.

(b) For $w\in\cO_K$ and $\nu\ge1$,
$F_\pi(\pi^\nu w)=\pi^{\nu+1}\bigl(w+\sum_{j<h}c_j\pi^{\nu(p^j-1)}w^{p^j}+\pi^{\nu(p^h-1)-1}w^{p^h}\bigr)$, and
$\epsilon_\pi(Z_j^\nu)=\pi^{\nu(p^j-1)}$, $\epsilon_\pi(T^{-1}Z_h^\nu)=\pi^{\nu(p^h-1)-1}$.  As $\epsilon_\pi$ is a ring homomorphism, induction on
$r$ from $\pi^a=\pi^a\epsilon_\pi(w_a)$ gives the formula for $F_\pi^{\circ r}(\pi^a)$.  Every monomial of $\mathbf U_a-w_\nu$ has
$|\mathbf m|\ge\nu$, so $v_p(\epsilon_\pi(\mathbf U_a-w_\nu))\ge\nu(p^d-2)v_p(\pi)\to\infty$, and
$\pi^{-r}F_\pi^{\circ r}(\pi^a)=\pi^a\epsilon_\pi(w_{a+r})\to\pi^a\epsilon_\pi(\mathbf U_a)$.

(c) A monomial with $k\ge1$ has $m_h\ge1$, so setting $Z_j=0$ for $j>d$ maps $\mathcal S$ into $\Z[[Z_d]]$, and it is a ring
homomorphism.  It maps~\eqref{eq:57.7} to $w_{\nu+1}=w_\nu+c_dZ_d^\nu w_\nu^{p^d}$, which is~\eqref{eq:57.3} with $X^{-1}=c_d$,
$B=p^d$, $Z=Z_d$, since $w^B$ is the ordinary power when $B$ is a positive integer.  If $d=h$,~\eqref{eq:57.7}
is~\eqref{eq:57.3} with $X=T$, $B=p^h$, $Z=Z_h$, so $\mathbf U_a=U_a(T,p^h,Z_h)$, and
$\epsilon_\pi(\mathbf U_a)=U_a(\pi,p^h,\pi^{p^h-1})=\pi^{-a}L_\pi(\pi^a)$ by Lemma~\ref{lem:57.7}(b), as $p^h\ge3$.
\end{proof}

\begin{theorem}\label{thm:57.12}
Fix $h$, $d$ and the $c_j$ as above, positive integers $a_1<\cdots<a_b$, and $D\ge1$, and write $Y_i(\pi)=Y_{a_i}(\pi)$ and
$Y_i(T)=Y_{a_i}(T)$ (Lemma~\ref{lem:57.11}).  For $P\in\Z[Z,Y_1,\dots,Y_b]$ let $H(P)$ be the largest absolute value of its
coefficients, and let $\log_p$ be the real logarithm to base $p$.  There are constants $C,J\ge0$ and a prime $p_*$, computed from
$h$, $d$, the $c_j$, the $a_i$ and $D$ by an algorithm, with the following properties, for every prime $p>p_*$, every finite
extension $K$ of $\Q_p$, with $e=e(K)$, and every uniformizer $\pi$ of $K$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Small and moderate ramification.)}  Let $d<h$.  If $P\in\Z[Z,Y_1,\dots,Y_b]$ is nonzero, of total degree at most $D$,
and
\begin{equation}\label{eq:57.8}
  e\bigl(\log_pH(P)+C\bigr)+J<p^d-2,
\end{equation}
then $P(\pi^{p^d-1},Y_1(\pi),\dots,Y_b(\pi))\ne0$.
\item Let $d=h$.  The assertion of \textup{(1)} holds whenever moreover $e>J$.
\item \textup{(Large ramification.)}  Put $n=bd$ and
\begin{equation}\label{eq:57.9}
  \beta=D(2a_b+n+1)(1+p+\cdots+p^n).
\end{equation}
Let $k$ be a finite field of characteristic $p$, and suppose that $K$ contains the field of fractions of the ring $W(k)$ of Witt
vectors of $k$.  If $e>\beta$, then every $P\in W(k)[T,Y_1,\dots,Y_b]$ of total degree at most $D$ whose reduction
$\bar P\in k[T,Y_1,\dots,Y_b]$ is nonzero satisfies $P(\pi,Y_1(\pi),\dots,Y_b(\pi))\ne0$, and
\[
  v_\pi\bigl(P(\pi,Y_1(\pi),\dots,Y_b(\pi))\bigr)=\ord_T\bar P\bigl(T,\bar Y_1(T),\dots,\bar Y_b(T)\bigr),
\]
where $\bar Y_i(T)=T^{-a_i}\lim_{r\to\infty}T^{-r}\bar F_T^{\circ r}(T^{a_i})\in\F_p[[T]]$ and $\bar F_T\in\F_p[T][X]$ is the
reduction of $F_T$.
\item \textup{(Intermediate ramification.)}  For every nonzero $P\in\Z[T,Y_1,\dots,Y_b]$ there are an integer $M_P\ge0$ and a prime
$p_P$ such that, for every prime $p>p_P$ with, if $d<h$, $p^d-1>\deg_TP$, the absolute ramification indices $e(K)$ of the pairs
$(K,\pi)$ with $P(\pi,Y_1(\pi),\dots,Y_b(\pi))=0$ take at most $M_P$ values.
\end{enumerate}
\end{theorem}

The algorithm is a terminating search; the proof gives no a priori bound for $C$, $J$ and $p_*$.  For $d=h$ and the
unramified uniformizer $\pi=p$, Theorem~\ref{thm:57.1} applies to the values $L_{p,h}(p^{a_i})=p^{a_i}Y_i(p)$
(Lemmas~\ref{lem:57.7} and~\ref{lem:57.11}).

\begin{remark}\label{rem:57.13}
Theorem~\ref{thm:57.12} does not cover every ramification index.  For $d=h$, part (2) requires $e>J$ besides~\eqref{eq:57.8}; for
every $d$, an index $e$ for which~\eqref{eq:57.8} fails and $e\le\beta$ is covered only by part (4), which bounds the number of indices at
which a given polynomial vanishes.  Such zeros occur: for $d=h=1$ and $(a_1,a_2,a_3)=(1,2,3)$, $Y_a(\pi)=\pi^{-a}L_\pi(\pi^a)$ and
$v_a=\pi(Y_a(\pi)-1)$ in the notation of Proposition~\ref{prop:57.10}, and
$v_1v_3-v_2^2-v_1^7=\pi^2\bigl((Y_1-1)(Y_3-1)-(Y_2-1)^2-\pi^5(Y_1-1)^7\bigr)$; so the polynomial
$(Y_1-1)(Y_3-1)-(Y_2-1)^2-T^5(Y_1-1)^7$ vanishes, for every prime $p\ge11$, at a uniformizer of a totally ramified extension of
degree $p$, and $p\le\beta$.
\end{remark}

\subsubsection*{Two lemmas.}

\begin{lemma}\label{lem:57.14}
Let $k$ be a finite field of characteristic $p$, let $K$ be a finite extension of $\Q_p$ containing the field of fractions of
$W(k)$, with $e=e(K)$, and let $\pi$ be a uniformizer of $K$.  If $g=\sum_ng_nT^n\in W(k)[[T]]$ and its reduction
$\bar g\in k[[T]]$ has order $d_0<e$, then $v_\pi(g(\pi))=d_0$.
\end{lemma}

\begin{proof}
$W(k)$ is finite over $\Z_p$, so $W(k)\subset\cO_K$ and $W(k)^\times\subset\cO_K^\times$.  For $n<d_0$, $g_n\in pW(k)$ and
$v_\pi(g_n\pi^n)\ge e>d_0$; $g_{d_0}$ is a unit, so $v_\pi(g_{d_0}\pi^{d_0})=d_0$; and $v_\pi(g_n\pi^n)\ge n>d_0$ for $n>d_0$.
\end{proof}

\begin{lemma}\label{lem:57.15}
Let $k$ be a perfect field of characteristic $p$, and let $T,\Xi_1,\dots,\Xi_s$ be indeterminates.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Phi_1,\dots,\Phi_s\in k(T,\Xi_1,\dots,\Xi_s)$ and $\det(\partial\Phi_i/\partial\Xi_m)_{i,m\le s}\ne0$, then $\Phi_1,\dots,\Phi_s$
are algebraically independent over $k(T)$.
\item Let $\theta_1,\dots,\theta_s$ be nonzero, with $\theta_m\in k(T,\Xi_1,\dots,\Xi_{m-1})$; put $\Xi_0=T$, $\mu_0=1$ and
$\mu_m=\theta_m/(T-\Xi_m)$ for $m\ge1$.  If $\alpha_1<\cdots<\alpha_s$ are positive integers prime to $p$, the functions
$\Phi_i=\sum_{m=0}^s\mu_m\Xi_m^{\alpha_i}$, $1\le i\le s$, satisfy $\det(\partial\Phi_i/\partial\Xi_m)_{i,m\le s}\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose not, and choose a nonzero $R\in k(T)[Y_1,\dots,Y_s]$ with $R(\Phi)=0$, of least total degree, then with fewest
monomials, and with one coefficient equal to $1$.  Differentiating $R(\Phi)=0$ by $\Xi_m$ gives
$\sum_i(\partial R/\partial Y_i)(\Phi)\,\partial\Phi_i/\partial\Xi_m=0$ for all $m$, so $(\partial R/\partial Y_i)(\Phi)=0$, as the Jacobian matrix
is invertible; by minimality of the degree, $\partial R/\partial Y_i=0$ for all $i$, so every monomial of $R$ has all exponents divisible by
$p$.  Differentiating $R(\Phi)=0$ by $T$ now gives $R^{\partial}(\Phi)=0$, where $R^\partial$ is $R$ with each coefficient replaced by its
derivative in $T$; $R^\partial$ has degree at most that of $R$ and fewer monomials, the coefficient $1$ having become $0$, so
$R^\partial=0$.  The kernel of $d/dT$ on $k(T)$ is $k(T^p)$, since $k(T)=\bigoplus_{r<p}T^rk(T^p)$ and $d/dT$ is $k(T^p)$-linear with
$d(T^r)/dT=rT^{r-1}$.  As $k$ is perfect, every element of $k(T^p)$ is a $p$-th power in $k(T)$.  So $R=R_1^p$ with
$R_1\in k(T)[Y]$; then $R_1(\Phi)=0$, and $R_1\ne0$ has smaller degree, as $R$ is not constant: a contradiction.

(b) Induction on $s$.  For $s=1$,
$\partial\Phi_1/\partial\Xi_1=\theta_1\Xi_1^{\alpha_1-1}(\alpha_1T-(\alpha_1-1)\Xi_1)/(T-\Xi_1)^2\ne0$, as $p\nmid\alpha_1$.  Let $s\ge2$ and work in
$\mathcal R=k(T,\Xi_1,\dots,\Xi_{s-1})[[\Xi_s]]$, which contains all the entries, $T-\Xi_s$ being invertible there.  Let
$\Phi_i'=\sum_{m=0}^{s-1}\mu_m\Xi_m^{\alpha_i}$, which does not involve $\Xi_s$.  As $\theta_s$ does not involve $\Xi_s$,
\[
  \frac{\partial\Phi_i}{\partial\Xi_s}=\theta_s\frac{\alpha_i}{T}\Xi_s^{\alpha_i-1}+O(\Xi_s^{\alpha_i}),\qquad
  \frac{\partial\Phi_i}{\partial\Xi_m}=\frac{\partial\Phi_i'}{\partial\Xi_m}+\frac{\partial\theta_s}{\partial\Xi_m}\,\frac{\Xi_s^{\alpha_i}}{T-\Xi_s}
  =\frac{\partial\Phi_i'}{\partial\Xi_m}+O(\Xi_s^{\alpha_i})\quad(m<s).
\]
Expand the determinant along the column $m=s$.  The term of row $i\ge2$ is $O(\Xi_s^{\alpha_i-1})$, and $\alpha_i-1\ge\alpha_1$.  The term of
row $1$ is $\pm\theta_s(\alpha_1/T)\Xi_s^{\alpha_1-1}$ times the minor of the rows $2,\dots,s$ and the columns $1,\dots,s-1$, which is
$\det(\partial\Phi_i'/\partial\Xi_m)_{2\le i\le s,\,m<s}+O(\Xi_s^{\alpha_2})$.  So the coefficient of $\Xi_s^{\alpha_1-1}$ in the determinant is
$\pm\theta_s(\alpha_1/T)\det(\partial\Phi_i'/\partial\Xi_m)_{2\le i\le s,\,m<s}$, which is nonzero by the induction hypothesis for
$\alpha_2<\cdots<\alpha_s$ and $\theta_1,\dots,\theta_{s-1}$, and by $p\nmid\alpha_1$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:57.12}.}

\emph{Constants.}  Let $\mathbf t=(t_0,\dots,t_b)$ run over the $N_D$ vectors of nonnegative integers with $|\mathbf t|\le D$, and
put $M_{\mathbf t}(X,B,Z)=Z^{t_0}\prod_iU_{a_i}(X,B,Z)^{t_i}$.  If $d<h$, the series $M_{\mathbf t}(1/c_d,B,Z)$ are linearly independent
over $\Q(B)$: a linear relation over $\Q(B)$ is a polynomial relation over $\Q(B,Z)$ among the $U_{a_i}(1/c_d,B,Z)$, which is
trivial by Lemma~\ref{lem:57.4}(c) with $x_0=1/c_d$.  If $d=h$, the $M_{\mathbf t}(X,B,Z)$ are linearly independent over
$\Q(X,B)$ by Lemma~\ref{lem:57.4}(a), which the proof of that lemma derives from~(c) by specializing $X$.  By a finite search
choose $J$ and a nonzero $N_D\times N_D$ minor $\Delta$ of the matrix of the coefficients of $Z^m$, $m\le J$: $\Delta\in\Q[B]$ if $d<h$,
and $\Delta\in\Q[X^{-1},B]$ if $d=h$, in which case let $\delta\in\Q[B]$ be a nonzero coefficient of $\Delta$ as a polynomial in $X^{-1}$.
For $m\le J$ the coefficients of $Z^m$ in the $M_{\mathbf t}$ are finitely many polynomials in $X^{-1}$ and $B$ with rational
coefficients, and, at a positive integer $B$, they lie in $\Z[X^{-1}]$ (\S\ref{sec:57.2}).  Choose $C\ge0$ such that for every
prime $p$, every $m\le J$ and every $\mathbf t$, the integer $[Z^m]M_{\mathbf t}(1/c_d,p^d,Z)$ if $d<h$, and each coefficient of
$[Z^m]M_{\mathbf t}(X,p^h,Z)\in\Z[X^{-1}]$ if $d=h$, has absolute value at most $p^C/N_D$.  Put $L=D(2a_b+n+1)$.  Choose $p_*\ge\max(J+2,a_b,c_d,2L+1)$,
with $c_d:=0$ if $d=h$, such that $\Delta(p^d)\ne0$ if $d<h$, and $\delta(p^h)\ne0$ if $d=h$, for every prime $p>p_*$.  Let $p>p_*$; then
$p^d\ge3$, and Lemma~\ref{lem:57.11} applies.

For $P=\sum_{\mathbf t}\sigma_{\mathbf t}Z^{t_0}Y_1^{t_1}\cdots Y_b^{t_b}$ with $\sigma_{\mathbf t}\in\Z$ and $H=H(P)$, put
$\mathbf P=\sum_{\mathbf t}\sigma_{\mathbf t}Z_d^{t_0}\prod_i\mathbf U_{a_i}^{t_i}\in\mathcal S$.  By Lemma~\ref{lem:57.11},
$\epsilon_\pi(\mathbf P)=P(\pi^{p^d-1},Y_1(\pi),\dots,Y_b(\pi))$.  We use the valuation $v_\pi$, so that $v_\pi(\pi)=1$ and $v_\pi(p)=e$.

\emph{Part (1).}  Let $d<h$.  The monomials of $\mathbf P$ that involve no $Z_j$ with $j>d$ form, by Lemma~\ref{lem:57.11}(c),
the series $\sum_mb_mZ_d^m$ with $b_m=\sum_{\mathbf t}\sigma_{\mathbf t}[Z^m]M_{\mathbf t}(1/c_d,p^d,Z)\in\Z$.  As $\Delta(p^d)\ne0$, the
coefficient matrix at $B=p^d$ has rank $N_D$, so $(b_0,\dots,b_J)\ne0$; let $m_0\le J$ be the least index with $b_{m_0}\ne0$.  Then
$|b_{m_0}|\le Hp^C$, so
\[
  v_\pi\bigl(b_{m_0}\pi^{m_0(p^d-1)}\bigr)=m_0(p^d-1)+e\,v_p(b_{m_0})\le m_0(p^d-1)+e(\log_pH+C).
\]
For $m>m_0$, $v_\pi(b_m\pi^{m(p^d-1)})\ge(m_0+1)(p^d-1)$.  Every other monomial $T^{-k}Z^{\mathbf m}$ of $\mathbf P$ has some $m_j\ge1$ with
$j>d$; if $k=0$ its image has valuation at least $p^{d+1}-1$, and if $k\ge1$ then $m_h\ge k$ and its image has valuation at least
$m_h(p^h-1)-k\ge p^h-2\ge p^{d+1}-2$.  By~\eqref{eq:57.8}, $e(\log_pH+C)<p^d-2-J$.  Hence the term of index $m_0$ has valuation
less than $(m_0+1)(p^d-1)$, and less than $(J+1)(p^d-1)$, which is at most $p^{d+1}-2$ because
$p^{d+1}-2-(J+1)(p^d-1)=p^d(p-J-1)+J-1>0$ for $p\ge J+2$.  So it has strictly the least valuation, and
$\epsilon_\pi(\mathbf P)\ne0$.

\emph{Part (2).}  Let $d=h$, so that $\mathbf U_a=U_a(T,p^h,Z_h)$ and $\mathbf P=\sum_mb_m(T)Z_h^m$ with
$b_m(T)=\sum_{\mathbf t}\sigma_{\mathbf t}[Z^m]M_{\mathbf t}(T,p^h,Z)\in\Z[T^{-1}]$, of degree at most $m$ in $T^{-1}$.  As $\delta(p^h)\ne0$, the
polynomial $\Delta(X^{-1},p^h)$ is nonzero, so the coefficient matrix at $B=p^h$ has rank $N_D$ over $\Q(T)$, and
$(b_0(T),\dots,b_J(T))\ne0$.  Let $m_0\le J$ be the least index with $b_{m_0}\ne0$, and write $b_{m_0}(T)=T^{-m_0}R(T)$ with
$R=\sum_{t=0}^{m_0}r_tT^t\in\Z[T]$, $R\ne0$ and $|r_t|\le Hp^C$.  The numbers $e\,v_p(r_t)+t$, for the $t$ with $r_t\ne0$, are pairwise
distinct, because $0\le t\le m_0\le J<e$; so $v_\pi(R(\pi))=\min_t(e\,v_p(r_t)+t)\le e(\log_pH+C)+m_0$, and
\[
  v_\pi\bigl(b_{m_0}(\pi)\pi^{m_0(p^h-1)}\bigr)\le m_0(p^h-1)+e(\log_pH+C).
\]
For $m>m_0$ every monomial $T^{-k}Z_h^m$, $k\le m$, has image of valuation at least $m(p^h-2)\ge(m_0+1)(p^h-2)$, and
$(m_0+1)(p^h-2)-m_0(p^h-1)=p^h-2-m_0>e(\log_pH+C)$ by~\eqref{eq:57.8}.  So $\epsilon_\pi(\mathbf P)\ne0$.

\emph{Part (3), reduction.}  The computation in the proof of Lemma~\ref{lem:57.11}(b), with $T$ in place of $\pi$, gives
$F_T^{\circ r}(T^a)=T^{a+r}\epsilon_T(w_{a+r})$ in $\Z[[T]]$, and $\epsilon_T(w_\nu)\to Y_a(T)$ $T$-adically.  Reducing modulo $p$,
$\bar F_T^{\circ r}(T^a)=T^{a+r}\,\overline{\epsilon_T(w_{a+r})}$, so the limit defining $\bar Y_a(T)$ in the theorem exists and is the
reduction of $Y_a(T)$; it lies in $1+T\F_p[[T]]$.

\emph{Part (3), the logarithm in characteristic $p$.}  Put $u_j=c_jT$ for $d\le j<h$ and $u_h=1$ in $\F_p[T]$, let $\bar\ell_0=1$ and, for $n\ge1$,
\begin{equation}\label{eq:57.10}
  \bar\ell_n=\frac{1}{T-T^{p^n}}\sum_{j=d}^{\min(h,n)}\bar\ell_{n-j}\,u_j^{p^{n-j}}\in\F_p(T),
\end{equation}
so that $\bar\ell_n=0$ for $1\le n<d$, and let $\bar{\mathscr L}(X)=\sum_{n\ge0}\bar\ell_nX^{p^n}$.  As $T-T^{p^n}$ has $T$-order $1$,
$\ord_T\bar\ell_n\ge-n$.  In characteristic $p$, $(\sum y_j)^{p^n}=\sum y_j^{p^n}$ and $c^p=c$ for $c\in\F_p$; so the coefficient of $X^{p^N}$ in
$\bar{\mathscr L}(\bar F_T(X))$ is $\bar\ell_NT^{p^N}+\sum_{j\ge d}\bar\ell_{N-j}u_j^{p^{N-j}}$, and~\eqref{eq:57.10} says that
$\bar{\mathscr L}(\bar F_T(X))=T\bar{\mathscr L}(X)$.  For $x\in T\F_p[[T]]$ the series $\bar{\mathscr L}(x)$ converges, and
$\bar{\mathscr L}(\bar F_T(x))=T\bar{\mathscr L}(x)$.  With $x_r=\bar F_T^{\circ r}(T^a)$, of order $a+r$ by the reduction step,
$\bar{\mathscr L}(x_r)=T^r\bar{\mathscr L}(T^a)$, and $T^{-r}(\bar{\mathscr L}(x_r)-x_r)$ has order at least $p(a+r)-1-r\to\infty$.  Hence
\[
  \bar Y_a(T)=T^{-a}\bar{\mathscr L}(T^a)=\sum_{n\ge0}\bar\ell_nT^{a(p^n-1)}.
\]

\emph{Part (3), rational functions.}  Let $X_0=T,X_1,X_2,\dots$ be indeterminates, put $\lambda_0=1$ and
\[
  \lambda_n=\frac{1}{X_0-X_n}\sum_{j=d}^{\min(h,n)}\lambda_{n-j}\,\tilde u_{j,n},\qquad
  \tilde u_{j,n}=c_jX_{n-j}\ (j<h),\quad\tilde u_{h,n}=1 .
\]
Then $\lambda_n\in\F_p(X_0,\dots,X_n)$, and $\lambda_n(T,T^p,\dots,T^{p^n})=\bar\ell_n$, since $u_j^{p^{n-j}}=c_jT^{p^{n-j}}$.  Unfolding the
recursion, $\lambda_n$ is the sum, over the chains $0=k_0<k_1<\cdots<k_r=n$ with all steps $k_s-k_{s-1}$ in $[d,h]$, of
$\prod_{s=1}^r\tilde u_{k_s-k_{s-1},k_s}/(X_0-X_{k_s})$, and each numerator is $1$ or a constant times $X_{k_{s-1}}$.  Multiplying a chain
term by $\prod_{i=1}^n(X_0-X_i)$ cancels its denominators and leaves the factors $X_0-X_i$ with $i$ off the chain.  So
$\lambda_n\prod_{i=1}^n(X_0-X_i)$ is a polynomial of degree at most $1$ in each $X_i$ with $1\le i<n$, of degree $0$ in $X_n$, and of degree
at most $n$ in $X_0$.  Let $n=bd$ and $\Lambda_i=\sum_{k=0}^n\lambda_kX_k^{a_i}$.

\emph{Part (3), independence.}  Specialize $X_j=0$ for $1\le j\le n$ with $d\nmid j$, and put $\Xi_m=X_{md}$ for $1\le m\le b$; the
denominators become $T$ or $T-\Xi_m$, so the specialization is defined on the $\lambda_k$ and is a ring homomorphism on the ring they
generate over $\F_p[X_0,\dots,X_n]$.  Write $\mu_m=\lambda_{md}|=\theta_m/(T-\Xi_m)$, where
$\theta_m=\sum_{j=d}^{\min(h,md)}\lambda_{md-j}|\,\tilde u_{j,md}|$ involves only $X_i$ with $i<md$, hence lies in $\F_p(T,\Xi_1,\dots,\Xi_{m-1})$.
We show $\theta_m\ne0$.  For $m=1$, $\theta_1=c_dT$ if $d<h$ and $\theta_1=1$ if $d=h$; it is nonzero as $p\nmid c_d$.  For $m\ge2$, the
summand $j=d$ is $\theta_{m-1}c_d\Xi_{m-1}/(T-\Xi_{m-1})$, or $\theta_{m-1}/(T-\Xi_{m-1})$ if $d=h$; the summands with $j>d$ involve only $X_i$
with $i\le md-j<(m-1)d$, so not $\Xi_{m-1}$.  As $\theta_{m-1}\ne0$ does not involve $\Xi_{m-1}$, the summand $j=d$, as a function of
$\Xi_{m-1}$ over $\F_p(T,\Xi_1,\dots,\Xi_{m-2})$, has a pole at $\Xi_{m-1}=T$ and the others do not; so $\theta_m\ne0$.  The terms of
$\Lambda_i$ with $d\nmid k$ vanish, as $a_i\ge1$, so $\Lambda_i|=T^{a_i}+\sum_{m=1}^b\mu_m\Xi_m^{a_i}$.  By Lemma~\ref{lem:57.15}(b), as
$p>a_b$, and Lemma~\ref{lem:57.15}(a), over $k$, the $\Lambda_i|$ are algebraically independent over $k(T)$.  As
$\bar P(T,T^{-a_1}Y_1,\dots,T^{-a_b}Y_b)$ is a nonzero polynomial over $k(T)$, $\bar P(T,T^{-a_i}\Lambda_i|)\ne0$, and therefore
$\bar P(X_0,X_0^{-a_1}\Lambda_1,\dots,X_0^{-a_b}\Lambda_b)\ne0$.

\emph{Part (3), degrees.}  Let $\Delta_0=X_0^{a_b}\prod_{j=1}^n(X_0-X_j)$.  By the degree bounds above,
$\Psi_i=\Delta_0X_0^{-a_i}\Lambda_i=X_0^{a_b-a_i}\sum_{k=0}^n\bigl(\lambda_k\prod_{j\le k}(X_0-X_j)\bigr)\prod_{k<j\le n}(X_0-X_j)\,X_k^{a_i}$
is a polynomial of degree at most $a_b+n$ in $X_0$ and at most $a_b$ in each $X_j$, $j\ge1$; and $\Delta_0$ has degrees $a_b+n$ and
$1$.  Write $\bar P=\sum_{s,\mathbf t}\bar\sigma_{s,\mathbf t}T^sY^{\mathbf t}$ with $s+|\mathbf t|\le D$.  Then
$\mathcal N=\Delta_0^D\,\bar P(X_0,X_0^{-a_i}\Lambda_i)=\sum\bar\sigma_{s,\mathbf t}X_0^s\Delta_0^{D-|\mathbf t|}\prod_i\Psi_i^{t_i}$ is a nonzero polynomial
of degree at most $s+D(a_b+n)\le D(a_b+n+1)\le L$ in $X_0$ and at most $D\,a_b\le L$ in each $X_j$.  As $p>L$, distinct monomials
$\prod_{j=0}^nX_j^{s_j}$ with all $s_j\le L$ go to distinct powers $T^{\sum_js_jp^j}$ under $X_j\mapsto T^{p^j}$; so
$\mathcal N(T,T^p,\dots,T^{p^n})$ is a nonzero polynomial of degree at most $L(1+p+\cdots+p^n)=\beta$.  With
$\bar Y_i^{(n)}=\sum_{k\le n}\bar\ell_kT^{a_i(p^k-1)}\in k[[T]]$, it equals $\Delta_0(T,T^p,\dots)^D\,\bar P(T,\bar Y^{(n)}_1,\dots,\bar Y^{(n)}_b)$, and
$\Delta_0(T,T^p,\dots)$ has order $a_b+n$.  So $\ord_T\bar P(T,\bar Y^{(n)}_1,\dots,\bar Y^{(n)}_b)\le\beta$.

\emph{Part (3), conclusion.}  $\bar Y_i-\bar Y_i^{(n)}=\sum_{k>n}\bar\ell_kT^{a_i(p^k-1)}$ has order at least $p^{n+1}-n-2$, which exceeds
$\beta\le(p^{n+1}-1)/2$, as $p-1\ge2L$ and $p^{n+1}>2n+3$.  All the $\bar Y_i$, $\bar Y_i^{(n)}$ lie in $k[[T]]$, so
$d_0=\ord_T\bar P(T,\bar Y_1,\dots,\bar Y_b)=\ord_T\bar P(T,\bar Y^{(n)}_1,\dots,\bar Y^{(n)}_b)\le\beta<e$.  The series
$g(T)=P(T,Y_1(T),\dots,Y_b(T))\in W(k)[[T]]$ has reduction $\bar P(T,\bar Y_1,\dots,\bar Y_b)$, and $g(\pi)=P(\pi,Y_1(\pi),\dots,Y_b(\pi))$ by
Lemma~\ref{lem:57.11}(a).  Lemma~\ref{lem:57.14} gives $v_\pi(g(\pi))=d_0$.

\emph{Part (4).}  Let $P\in\Z[T,Y_1,\dots,Y_b]$ be nonzero, and put $g(T)=P(T,Y_1(T),\dots,Y_b(T))\in\Z[[T]]$; by
Lemma~\ref{lem:57.11}(a), $g(\pi)=P(\pi,Y_1(\pi),\dots,Y_b(\pi))$.  Let first $d<h$.  The series
$G^{\rm low}(T,B,Z)=P(T,U_{a_1}(1/c_d,B,Z),\dots,U_{a_b}(1/c_d,B,Z))\in\Q[T,B][[Z]]$ is nonzero: the $U_{a_i}(1/c_d,B,Z)$ do not involve
$T$ and are algebraically independent over $\Q(B,Z)$ by Lemma~\ref{lem:57.4}(c), so they are algebraically independent over
$\Q(T,B,Z)$.  Let $m_0$ be the least index of a nonzero coefficient of $Z^m$ in $G^{\rm low}$, $t_0\in[0,\deg_TP]$ the least $T$-exponent
in it, and $\rho(B)\in\Q[B]$, $\rho\ne0$, the coefficient of $T^{t_0}$; write $\rho=B^{k_\rho}\tilde\rho_1/N$ with $\tilde\rho_1\in\Z[B]$,
$\tilde\rho_1(0)\ne0$, $N\in\Z_{>0}$; put $M_P=d\,k_\rho$.  Choose $p_P\ge p_*$ such that every prime $p>p_P$ divides neither $N$ nor
$\tilde\rho_1(0)$ and satisfies $p^{d+1}-2>m_0(p^d-1)+\deg_TP$.  Let $p>p_P$ with $p^d-1>\deg_TP$.  The monomials of $P(T,\mathbf U_{a_i})$
involving no $Z_j$ with $j>d$ give $G^{\rm low}(T,p^d,Z_d)$ (Lemma~\ref{lem:57.11}(c)); after $Z_d\mapsto T^{p^d-1}$ its block $m$
involves only $T$-degrees in $[m(p^d-1),m(p^d-1)+\deg_TP]$, and these intervals are disjoint because $p^d-1>\deg_TP$.  The other
monomials go to $T$-degrees at least $p^{d+1}-2$, as in part (1).  So the first nonzero coefficient of $g$ is $\rho(p^d)$, at degree
$N_0=m_0(p^d-1)+t_0$, and $v_p(\rho(p^d))=dk_\rho$, as $\tilde\rho_1(p^d)\equiv\tilde\rho_1(0)\not\equiv0\bmod p$.  If $d=h$, then
$g(T)=G(T,p^h,T^{p^h-1})$ with $G(T,B,Z)=P(T,U_{a_1}(T,B,Z),\dots,U_{a_b}(T,B,Z))$, which is nonzero by Lemma~\ref{lem:57.4}(a), and
whose coefficient of $Z^m$ has $T$-exponents in $[-m,\deg_TP]$; the proof of Theorem~\ref{thm:57.9}, with $E=\deg_TP$ and
$Q=p^h$, gives $p_P\ge p_*$ and shows that the first nonzero coefficient of $g$ has valuation $M_P=hk_\rho$, for the analogous $\rho$.  In both
cases write $g=T^{N_0}\tilde g$.  If $P(\pi,Y_1(\pi),\dots)=0$ for a uniformizer $\pi$ of $K$, then $\tilde g(\pi)=0$ and
$v_p(\pi)=1/e(K)$, and Lemma~\ref{lem:57.8} shows that $e(K)$ takes at most $M_P$ values.  \qed

\part{Mixed Tate motives}\label{part:XI}
This part treats mixed Tate motives over $\Z$ and the fundamental group of the line with punctures: the
algebraic comparison data of a weight-eight block and the one Frobenius coefficient they leave free
(Theorem~\ref{thm:60.4}), its determination by multiple harmonic sums within a one-parameter
family (Theorem~\ref{thm:62.7}), the class-two tower of the line with several punctures
(Theorem~\ref{thm:65.2}) and the splitting of nilpotent covers of a punctured disc
(Theorem~\ref{thm:66.2}).  It uses nothing from Parts~\ref{part:I}--\ref{part:X}.

\section{Conventions and the results used in depth one}
\label{sec:58}

\subsection{Notation for this part}
\label{sec:58.1}

Throughout this part $p$ is a prime, $\Cp$ is the completion of an algebraic closure of
$\mathbb Q_p$, and $v_p$ is the valuation on $\Cp$ with $v_p(p)=1$.  We write $|x|_p=p^{-v_p(x)}$.
Sections~\ref{sec:59} and~\ref{sec:60} work with filtered Frobenius modules
over $\mathbb Q_p$ and with Fontaine's rings $A_{\mathrm{cris}}\subset B_{\mathrm{cris}}\subset
B_{\mathrm{dR}}$; Sections~\ref{sec:61}--\ref{sec:63} work with the de Rham
fundamental group of $\mathbb P^1\smallsetminus\{0,1,\infty\}$; Section~\ref{sec:64} is
about finite Heisenberg groups and their integral models.  Each section fixes its own letters,
and the dictionary between the two systems of letters used for the fundamental group is stated
in Section~\ref{sec:61}.  The symbols $k$, $d$, $L$, $N$, $R$, $h$, $m$, $\delta$ and
$\tau$ have the meanings given in this part only; none of them is the symbol of the same name in
Theorem~\ref{thm:3.1} or in its proof.

\subsubsection*{Mixed Tate motives over $\mathbb Z$}
Let $\mathrm{MT}(\mathbb Z)$ be the Tannakian category of mixed Tate motives over $\mathbb Z$ of
Deligne and Goncharov \cite{DG05}, with its canonical fibre functor $\omega$.  Its Tannakian
group is $\mathbb G_m\ltimes U$, where $U$ is pro-unipotent and its graded Lie algebra
$\operatorname{Lie}U$ is free on generators $\sigma_3,\sigma_5,\sigma_7,\dots$, with
$\sigma_{2k+1}$ of degree $2k+1$ \cite[Proposition~2.3 and (2.1.3)]{DG05}.  The group $U$ acts faithfully on the de
Rham fundamental groupoid of $\mathbb P^1\smallsetminus\{0,1,\infty\}$ with tangential base points
at $0$ and $1$: this is Conjecture~1 of \cite{Bro12}, which Brown deduces from \cite[Theorem~1.1]{Bro12}.

\subsubsection*{$p$-adic multiple zeta values}
Words in two letters $e_0,e_1$ are read with the convention that the composition
$(n_1,\dots,n_d)$ of positive integers corresponds to the word
$e_0^{n_d-1}e_1\cdots e_0^{n_1-1}e_1$, so that the outer index $n_d$ is on the left.  Let
$\Phi_{\mathrm{KZ}}$ be Furusho's $p$-adic Drinfeld associator, the coefficient series of the
Frobenius-invariant path between the tangential base points for the connection
$e_0\,dz/z+e_1\,dz/(z-1)$ \cite[Lemma~1.8, Theorem~2.5]{Fur07}, and put
\[
  \zeta_p(n_1,\dots,n_d)=(-1)^d\,\Phi_{\mathrm{KZ}}[e_0^{n_d-1}e_1\cdots e_0^{n_1-1}e_1]
  \qquad\text{\cite[p.~14]{Fur07}},
\]
where $f[w]$ denotes the coefficient of the word $w$ in the series $f$.  Let
$\Phi_{\mathrm{De}}$ be Deligne's $p$-adic associator \cite[Definition~2.7]{Fur07}, and let
$\Phi_{p,1}$ be the series obtained from $\Phi_{\mathrm{De}}$ by multiplying the coefficient of
every word of length $n$ by $p^n$; this is Jarossay's element $\Phi_{p,1}$ of
\cite[(1.1.6)]{Jar25}, and we put $\zeta_{p,1}(w)=(-1)^d\,\Phi_{p,1}[w]$
\cite[(1.1.7)]{Jar25}.  In depth one,
\begin{equation}\label{eq:58.1}
  \zeta_{p,1}(n)=(p^n-1)\,\zeta_p(n)=p^n\,L_p(n,\omega^{1-n})\qquad(n\ge2),
\end{equation}
where $L_p$ is the Kubota--Leopoldt $p$-adic $L$-function and $\omega$ the Teichm\"uller
character: the first equality is \cite[Example~2.10(1)]{Fur07}, and the second is
\cite[p.~24]{Jar18}, where it is derived from Coleman's formula \cite[(4), p.~173]{Col82}.

\subsection{Depth one}
\label{sec:58.2}

We use the following two outside results, stated as their authors state them.

\begin{citedthm}[Davidson {\cite[Theorems~1.1--1.3]{Dav26}}]
\label{sec:58.2-2}
Assume the comparison results of \cite{OAI26a} listed in \cite[\S1.1]{Dav26}.  Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every prime $p$ and every odd integer $n\ge3$, the number $L_p(n,\omega^{1-n})$ is
  transcendental over $\mathbb Q$ \textup{\cite[Theorem~1.1]{Dav26}};
\item the numbers $L_p(3,\omega^{-2}),L_p(5,\omega^{-4}),L_p(7,\omega^{-6}),\dots$ are
  algebraically independent over $\Qbar$, and so is the family $(L_p(n,\chi))$, $n\ge2$, $\chi$ running over the
  even characters of finite order of $\mathbb Z_p^\times$ (characters of $p$-power conductor)
  \textup{\cite[Theorem~1.2(i) and~(ii)]{Dav26}};
\item the family $(L_p(n,\chi))$, $n\ge2$, $\chi$ running over the primitive even Dirichlet characters (conductor
  one included), is algebraically independent over the field generated over $\Qbar$ by the $p$-adic logarithms of
  nonzero algebraic numbers, normalized by $\log_pp=0$ \textup{\cite[Theorem~1.3]{Dav26}}.
\end{enumerate}
\end{citedthm}

The comparison results of \cite{OAI26a} assumed in Davidson's theorem are, in the list of
\cite[\S1.1]{Dav26}, \cite[Proposition~7.5, Lemmas~7.6--7.7, Proposition~7.8, Corollary~7.9,
Theorem~8.1, Propositions~8.2, 8.5, 8.6, 9.1 and~9.2, Lemmas~9.3--9.5, Proposition~9.6,
Lemmas~10.1--10.2 and~11.5, Proposition~11.8, Appendix~A (for $p=2$), Theorem~5.1 and Proposition~10.4]{OAI26a}.
For the $p$-adic Schanuel inequality of \cite[Theorem~A]{OAI26a} itself, see
Section~\ref{sec:27}.

By \eqref{eq:58.1}, part~(i) of Davidson's theorem says that $\zeta_p(n)$ is
transcendental for every odd $n\ge3$, and part~(ii) says that $\zeta_p(3),\zeta_p(5),\dots$ are
algebraically independent over $\Qbar$.  Outside Section~\ref{sec:73}, this part uses only
\begin{equation}\label{eq:58.2}
  \zeta_p(3)\ne0,\qquad \zeta_p(5)\ne0,
\end{equation}
in Remark~\ref{rem:60.1}; at $p=17$, \eqref{eq:58.2} is also proved
directly in Theorem~\ref{thm:63.11}, under the hypotheses stated there, without Davidson's theorem.

\section{A tensor autoequivalence of weighted filtered Frobenius modules}
\label{sec:59}

In this section and the next, $K=\mathbb Q_p$.  The constructions apply to every prime $p$.

\subsection{The category}
\label{sec:59.1}

Let $\mathcal W$ be the category of weakly admissible filtered Frobenius modules over $K$ that
carry an increasing filtration $W$ by subobjects such that the eigenvalues of Frobenius on
$\operatorname{gr}^W_wV$ are Weil numbers of weight $w$ (algebraic numbers all of whose complex
conjugates have absolute value $p^{w/2}$).  An object is a finite-dimensional $K$-vector space
$V$ with an invertible $K$-linear Frobenius $\varphi$, a decreasing Hodge filtration $F$ and the
filtration $W$.  Tate objects are normalized so that $\mathbb Q_p(n)$ has weight $-2n$,
Frobenius $p^{-n}$ and Hodge index $-n$.  Weak admissibility is the condition
$t_H(V)=t_N(V)$ and $t_H(V')\le t_N(V')$ for every Frobenius-stable subspace $V'$ with the
induced filtration.  By the theorem of Colmez and Fontaine \cite[Th\'eor\`eme~A]{CF00} (see
\cite[Theorem~9.3.4 and pp.~148--149]{BC09}), weakly admissible
filtered Frobenius modules over $\mathbb Q_p$ are admissible, and $D_{\mathrm{cris}}$ is an
equivalence of tensor categories between crystalline representations of
$\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$ and weakly admissible filtered Frobenius modules;
in particular $\mathcal W$ is an exact rigid tensor category.  The weight condition is stable
under tensor products, duals and subquotients: on a subquotient, filtered by the induced
filtration, the eigenvalues on each graded piece form a submultiset of those on the graded pieces
of the original object.

For an object $V$ put $S(V)=\bigoplus_w\operatorname{gr}^W_wV$.  There is a canonical
Frobenius-equivariant splitting
\begin{equation}\label{eq:59.1}
  P_V\colon S(V)\longrightarrow V
\end{equation}
inducing the identity on the graded pieces, defined by the generalized Frobenius eigenspaces.
Indeed, Weil numbers of distinct weights are distinct, and the set of Weil numbers of a given
weight is stable under $\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$, since a conjugate of a Weil
number of weight $w$ is a Weil number of weight $w$.  So the primary decomposition of $V$ under
$\varphi$, grouped by weight, is defined over $K$, and $W_wV$ is the sum of the primary parts of
weight at most $w$.  The splitting $P_V$ is natural, because morphisms commute with $\varphi$, and
it is compatible with tensor products, because weights add under multiplication of eigenvalues
and the tensor product of two generalized eigenspaces lies in the generalized eigenspace of the
product eigenvalue.  In particular every morphism of $\mathcal W$ is strictly compatible with
$W$, and $S$ is an exact tensor functor.

In the mixed Tate application the graded objects carry the rational Tate structures of their
Tate generators, and $P_V$ is composed with nothing else.  In a geometric application with a
given marked special realization one composes $P_V$ with the given graded comparison; no rational
structure is constructed from a basis of the Frobenius-fixed vectors.

\begin{lemma}\label{lem:59.1}
Let $V$ be a filtered Frobenius module over $K$ with a filtration $W$ by Frobenius-stable
subspaces, each graded piece carrying the induced Hodge filtration.  If every
$\operatorname{gr}^W_wV$ is weakly admissible, then $V$ is weakly admissible.
\end{lemma}

\begin{proof}
The Hodge and Newton numbers are additive along $W$, so $t_H(V)=t_N(V)$ follows from the
equalities on the graded pieces.  Let $A\subseteq V$ be Frobenius-stable and filter it by
$A\cap W_w$.  Each $\operatorname{gr}_wA$ injects into $\operatorname{gr}_wV$, and the filtration
induced on $\operatorname{gr}_wA$ from $A$ is contained in the filtration induced on it from
$\operatorname{gr}_wV$ through this injection.  So $t_H(\operatorname{gr}_wA)$, computed with
the former, is at most $t_H$ computed with the latter, which is at most
$t_N(\operatorname{gr}_wA)$ by weak admissibility of $\operatorname{gr}_wV$.  Adding over $w$
gives $t_H(A)\le t_N(A)$.
\end{proof}

\subsection{A splitting of the Hodge filtration on the pure objects}
\label{sec:59.2}

Let $\mathcal P\subset\mathcal W$ be the full subcategory of weight-graded objects, that is,
direct sums of pure objects.

\begin{lemma}\label{lem:59.2}
There is a grading $\mu$ of the underlying vector spaces of the objects of $\mathcal P$,
\begin{equation}\label{eq:59.2}
  V=\bigoplus_aV_a,\qquad F^bV=\bigoplus_{a\ge b}V_a,
\end{equation}
defined over $K$, natural for the morphisms of $\mathcal P$ and compatible with tensor
products.  In the subcategory of mixed Tate objects the grading is unique.
\end{lemma}

\begin{proof}
The morphisms of weakly admissible filtered Frobenius modules are strictly compatible with the
Hodge filtration.  Here $t_H(V,F)=\sum_i i\dim\operatorname{gr}^i_FV$ and $t_N(V)=v_p(\det\varphi)$;
if $F^a=V$ and $F^b=0$ with $a<b$, then $t_H(V,F)=a\dim V+\sum_{a<i<b}\dim F^i$, so
$t_H$ is strictly increasing along proper inclusions of filtrations of a fixed space.  Let
$f\colon V_1\to V_2$ be a morphism, with kernel $V_0$ and image $I$, both Frobenius-stable.  Give $V_0$
the filtration induced from $V_1$, and give $I$ the quotient filtration $F_q^i=f(F^iV_1)$ and the
filtration $F_s^i=F^iV_2\cap I$ induced from $V_2$; then $F_q\subseteq F_s$.  Since
$0\to F^iV_0\to F^iV_1\to F_q^iI\to0$ is exact for every $i$ and $\det\varphi$ is multiplicative,
weak admissibility of $V_1$ and of $V_2$ gives
\[
  t_H(I,F_q)=t_H(V_1)-t_H(V_0)\ge t_N(V_1)-t_N(V_0)=t_N(I)\ge t_H(I,F_s)\ge t_H(I,F_q).
\]
So all are equalities: $F_q=F_s$, which is strictness, and $t_H(V_0)=t_N(V_0)$ and $t_H(I,F_s)=t_N(I)$, so
that $V_0$ and $I$ are weakly admissible (their Frobenius-stable subspaces are subspaces of $V_1$ and
of $V_2$, with the same induced filtrations).  The cokernel $C=V_2/I$ with the quotient filtration is
weakly admissible too: for a Frobenius-stable $C'\subseteq C$ with preimage $V_2'$, the filtration
induced on $C'$ is the quotient of the one induced on $V_2'$, because $(F^iV_2+I)\cap V_2'=F^iV_2\cap
V_2'+I$, and so $t_H(C')=t_H(V_2')-t_H(I)\le t_N(V_2')-t_N(I)=t_N(C')$, with equality for $C'=C$
\cite{CF00}.  A morphism of $\mathcal P$ commutes with $\varphi$, hence is the direct sum of its
components between pure parts of equal weight, and its kernel, image and cokernel, with the
filtrations above, are again direct sums of pure objects.  So $\mathcal P$ is abelian, and by
strictness, for every short exact sequence $0\to V'\to V\to V''\to0$ in $\mathcal P$ the sequences
$0\to F^iV'\to F^iV\to F^iV''\to0$ are exact; the Hodge filtration is an exact filtered fibre
functor on $\mathcal P$.
By Ziegler's theorem on filtered fibre functors
\cite[Main Theorem~1.2 $=$ Theorem~4.13]{Zie15}, the filtered fibre functor of a Tannakian category is fpqc-locally splittable.  We descend the splitting to $K$.  On a tensor
subcategory generated by finitely many objects, the filtration-preserving tensor automorphisms
acting trivially on the associated graded form a unipotent group $N$, and the gradings
splitting the given filtration form a torsor under $N$: two such gradings are identified by
the unique linear map inducing the identity on the associated graded and taking each summand of
the first to the corresponding summand of the second; this map is natural and tensor compatible
by uniqueness, and in adapted coordinates it is strictly triangular off the identity.  A torsor
under a unipotent group over a field of characteristic zero has a rational point: filter $N$ by a
central series with vector-group quotients and use additive Hilbert 90 on each quotient.

To extend a splitting from a finitely generated tensor subcategory to a larger one, note that
the map of Tannakian groups from the larger to the smaller is faithfully flat, so its map on Lie
algebras is surjective; the positive filtration-weight parts map surjectively too, since the map
respects the chosen grading; exponentiating lifts the required unipotent change of splitting.

To make the choice on all of $\mathcal P$ simultaneously, suppose a compatible splitting has been
chosen on a tensor subcategory $\mathcal P_0$, and let $X$ be an object.  For each finitely
generated tensor subcategory $\mathcal S\subset\mathcal P_0$, the splittings of the category
generated by $X$ that extend, together with the chosen splitting on $\mathcal S$, to a splitting
of the category generated by $\mathcal S$ and $X$, form a nonempty closed subset of the
finite-dimensional torsor of splittings of the category generated by $X$; it is a coset of a
closed unipotent subgroup, with a $K$-point by the lifting argument above.  These subsets
decrease as $\mathcal S$ grows, so by the descending chain condition on closed subsets they
stabilize, and a $K$-point of the stable subset is a common choice.  A splitting of a tensor
category generated by a set of objects is determined by its values on the generators, so these
choices are compatible.  Zorn's lemma gives a splitting on all of $\mathcal P$.

On mixed Tate objects each graded piece is a sum of copies of one $\mathbb Q_p(n)$, whose Hodge
filtration has a single jump, so the grading is forced.
\end{proof}

\subsection{The normalized relative coordinate}
\label{sec:59.3}

Fix $\mu$ as in Lemma~\ref{lem:59.2}.  For an object $V$ of $\mathcal W$, identify $V$ with
$S(V)$ by $P_V$.  Then $S(V)$ carries two Hodge filtrations: the direct sum $F_{\mathrm{gr}}$ of
the filtrations induced on the graded pieces, and $P_V^{-1}F$.  Through $\mu$, the space $S(V)$
is bigraded by weight and Hodge index.  Let $\mathfrak n$ be the algebra of endomorphisms of
$S(V)$ that strictly decrease the weight, and write $\mathfrak n=\mathfrak n^-\oplus\mathfrak n^+$,
where $\mathfrak n^-$ consists of the elements that also strictly decrease the Hodge index and
$\mathfrak n^+$ of those that preserve or increase it (in each bidegree).  Both are associative
subalgebras, since weight decreases and Hodge-index shifts add under composition; hence
$\exp\mathfrak n^\pm=1+\mathfrak n^\pm$.

\begin{lemma}\label{lem:59.3}
Every element of $1+\mathfrak n$ factors uniquely as $u_-u_+$ with $u_-\in\exp\mathfrak n^-$ and
$u_+\in\exp\mathfrak n^+$.
\end{lemma}

\begin{proof}
Write $1+x=(1+a)(1+b)=1+a+b+ab$ with $a\in\mathfrak n^-$, $b\in\mathfrak n^+$, and decompose
$x,a,b$ by the amount $j\ge1$ by which they decrease the weight.  The component of $ab$ of
weight decrease $j$ is $\sum_{i+i'=j}a_ib_{i'}$ with $i,i'\ge1$, which involves only components
of smaller weight decrease.  So, inductively in $j$, the required sum $a_j+b_j$ is determined,
and the direct sum $\mathfrak n_j=\mathfrak n_j^-\oplus\mathfrak n_j^+$ determines $a_j$ and $b_j$.
This gives existence and uniqueness.
\end{proof}

There is an element of $1+\mathfrak n$ taking $F_{\mathrm{gr}}$ to $P_V^{-1}F$.  Indeed, for each
weight $w$ choose a basis of $\operatorname{gr}_wV$ adapted to the induced filtration, and lift each
basis vector lying in $F^b\operatorname{gr}_wV$ to an element of $P_V^{-1}F^b\cap W_wS(V)$ with the
same image in $\operatorname{gr}_w$; the linear map sending each basis vector to its lift lies in
$1+\mathfrak n$ and maps $F^b_{\mathrm{gr}}$ into $P_V^{-1}F^b$, and both spaces have dimension
$\sum_w\dim F^b\operatorname{gr}_wV$, so it maps one onto the other.  By
Lemma~\ref{lem:59.3}, write this element as $u_-u_+$; since $u_+$ preserves $F_{\mathrm{gr}}$,
the factor $u_-$ also takes $F_{\mathrm{gr}}$ to $P_V^{-1}F$.  Such an element of $\exp\mathfrak n^-$
is unique: if $1+c$ with $c\in\mathfrak n^-$ preserves $F_{\mathrm{gr}}$, then for $v$ of Hodge index
$b$ the vector $cv$ lies in $F^b_{\mathrm{gr}}$ and in the sum of the summands of Hodge index $<b$,
so $cv=0$; and $\exp\mathfrak n^-$ is a group.  So there is a unique $u_V\in\exp\mathfrak n^-$ with
$P_V^{-1}F=u_VF_{\mathrm{gr}}$.  Define
\begin{equation}\label{eq:59.3}
  H_V=P_Vu_V,\qquad L_V=\log(H_V^{-1}P_V)=-\log u_V .
\end{equation}
Then $H_V$ is a filtered splitting ($H_VF_{\mathrm{gr}}=F$) and
\begin{equation}\label{eq:59.4}
  P_V=H_V\exp L_V .
\end{equation}
Write $L_V=\sum_{j>0}L_j$, where $L_j$ decreases the weight by $j$.  On mixed Tate objects
$L_{2n}$ has Tate degree $n$.

\begin{proposition}\label{prop:59.4}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $H$, $P$ and $L$ are natural: a morphism $f$ of $\mathcal W$, read in graded coordinates,
  intertwines the $L$'s.
\item Each $L_j$ is a tensor derivation:
  $L_j(V\otimes V')=L_j(V)\otimes1+1\otimes L_j(V')$.
\item The category $\mathcal W$ is equivalent to the category whose objects are the objects of
  $\mathcal P$ together with endomorphisms $L_j$ \textup{(}$j>0$\textup{)} that decrease the
  weight by $j$ and strictly decrease the Hodge index, and whose morphisms are the graded
  morphisms intertwining these endomorphisms; the equivalence sends $V$ to $(S(V),(L_j))$.
\end{enumerate}
\end{proposition}

\begin{proof}
A morphism $V\to V'$ is graded in the Frobenius splittings; its graded map $f$ respects the
gradings $\mu$, by naturality of $\mu$ on $\mathcal P$.  The condition that it respect the actual
filtrations says that $u_{V'}^{-1}fu_V$ preserves $F_{\mathrm{gr}}$.  Since $f$ is bigraded,
$u_{V'}^{-1}fu_V$ is $f$ plus maps that strictly decrease the Hodge index, and a nonzero map of the
latter kind cannot preserve $F_{\mathrm{gr}}$ (compare the bidegrees).  Hence $u_{V'}^{-1}fu_V=f$,
that is $fu_V=u_{V'}f$; taking logarithms gives~(1).

The tensor product $u_V\otimes u_{V'}$ has identity component of weight decrease zero, and all its
other components strictly decrease the Hodge index; it takes $F_{\mathrm{gr}}$ to the actual
filtration of $V\otimes V'$.  By uniqueness it is $u_{V\otimes V'}$.  The factors $u_V\otimes1$ and
$1\otimes u_{V'}$ commute, so the logarithm of their product is the sum of their logarithms; taking
homogeneous components gives~(2).

Conversely, given an object of $\mathcal P$ with its graded Frobenius $\varphi_{\mathrm{gr}}$ and
endomorphisms $L_j$ as in~(3), put the filtration $\exp(-L)F_{\mathrm{gr}}$ on the same space with
the same Frobenius.  The induced filtrations on the graded pieces are unchanged, so the object is
weakly admissible by Lemma~\ref{lem:59.1}; its weight splitting is the identity and its
$u$ is $\exp(-L)$ by uniqueness.  The argument with $u_{V'}^{-1}fu_V$ identifies the morphisms.
This is inverse to $V\mapsto(S(V),(L_j))$.
\end{proof}

In particular the $L_j$ are not required to satisfy any equation obtained by setting brackets of
them equal to zero.

\subsection{The central shear}
\label{sec:59.4}

For $s\in K$, replace the normal form of Proposition~\ref{prop:59.4} by
\begin{equation}\label{eq:59.5}
  L'_{16}=L_{16}+s\,[L_6,L_{10}],\qquad L'_j=L_j\quad(j\ne16),
\end{equation}
keep the graded objects, the Hodge filtration $F$, the underlying spaces and linear maps and
the filtered splitting $H$, and put
\begin{equation}\label{eq:59.6}
  P'=H\exp L',\qquad \varphi'=P'\varphi_{\mathrm{gr}}P'^{-1}.
\end{equation}

\begin{theorem}\label{thm:59.5}
For each choice of $\mu$ in Lemma~\ref{lem:59.2} and each $s\in K$, the rule
\eqref{eq:59.5}--\eqref{eq:59.6} defines an exact tensor autoequivalence
$\mathcal T_s$ of $\mathcal W$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathcal T_s$ is the identity on the underlying filtered vector spaces and on the pure graded
  realization $S$.
\item $\mathcal T_s$ fixes every object on which $[L_6,L_{10}]=0$; in particular it fixes the pure
  objects and the objects whose weight-unipotent tensor group is abelian.
\item For objects $V,V'$ and a linear map $h\colon S(V)\to S(V')$ commuting with the graded
  Frobenius, $P_{V'}hP_V^{-1}$ is a morphism $V\to V'$ if and only if
  $P'_{V'}hP_V'^{-1}$ is a morphism $\mathcal T_sV\to\mathcal T_sV'$, and then the two maps are
  equal.  The same holds for tensor constructions, duals, sums and maps from Tate objects.
\item Let $V$ be an object whose weight-unipotent group $U_V$ \textup{(}the unipotent radical of
  the Tannakian group of the tensor subcategory generated by $V$, for the fibre functor
  $S$; it contains the subgroup acting trivially on $\gr^W$\textup{)} has class at most two, and put $C=[L_6,L_{10}]$.  Then
  \begin{equation}\label{eq:59.7}
    P'=P\exp(sC),
  \end{equation}
  and $P'vP'^{-1}=PvP^{-1}$ for every $v\in U_V$.  In particular this holds for every ordered word
  in elements of $U_V$.
\end{enumerate}
\end{theorem}

\begin{proof}
The bracket $[L_6,L_{10}]$ decreases the weight by $16$ and strictly decreases the Hodge index,
and a commutator of tensor derivations is a tensor derivation, since in
$[L_6\otimes1+1\otimes L_6,\ L_{10}\otimes1+1\otimes L_{10}]$ the cross terms on the two factors
commute.  So $L'$ satisfies the conditions of Proposition~\ref{prop:59.4}(3), and defines
an object.  In \eqref{eq:59.6} the new Frobenius splitting is $P'$: it induces the identity
on the graded pieces and it is $\varphi'$-equivariant by construction.  The filtered splitting is
still $H$, since $P'^{-1}H=\exp(-L')$ is the unique normalized strictly Hodge-decreasing comparison.
The components $L_6$ and $L_{10}$ are not changed, so the same construction with $-s$ is an inverse.
The construction is compatible with tensor products by Proposition~\ref{prop:59.4}(2) and
because $H$ is tensor compatible, so that $P'_{V\otimes V'}=P'_V\otimes P'_{V'}$; it is exact because
the underlying exact sequences and filtrations are unchanged.  This gives (a) and (b).

For (c), let $f=P_{V'}hP_V^{-1}$ be a morphism.  Then $h$ intertwines $L$, hence $L'$, and since $H$
is natural, $f=H_{V'}hH_V^{-1}=P'_{V'}hP_V'^{-1}$; this is a morphism of the new objects, with the
same underlying map.  The converse follows by applying $\mathcal T_{-s}$.  The same argument applies
to tensor constructions, duals, sums and maps from a Tate object.

For (d), the logarithms $L_j$ are tensor derivations of $S$ on the subcategory generated by $V$
that strictly decrease the weight, so they lie in $\operatorname{Lie}U_V$, and so does $C$.  In
class two, $C$ is central in $\operatorname{Lie}U_V$.  Hence $C$ commutes with $L$, so
$\exp(L+sC)=\exp(L)\exp(sC)$, which is \eqref{eq:59.7}; and $\exp(sC)$ commutes with every
element of $U_V$.
\end{proof}

On the de Rham side the Frobenius does change.  In the situation of (d), $C$ maps the
$\mathbb Q_p(n)$-isotypic part to the $\mathbb Q_p(n+8)$-isotypic part, so
$\varphi_{\mathrm{gr}}^{-1}C\varphi_{\mathrm{gr}}=p^8C$ and
\[
  \varphi'=P\exp(sC)\varphi_{\mathrm{gr}}\exp(-sC)P^{-1}
  =P\varphi_{\mathrm{gr}}\exp\bigl(s(p^8-1)C\bigr)P^{-1}.
\]
Thus $\mathcal T_s$ changes the comparison of the graded object into the de Rham object, and with
it the de Rham Frobenius of a mixed object, while the Frobenius on the graded object is unchanged.

\subsection{The remaining freedom in class two}
\label{sec:59.5}

On the mixed Tate subcategory of $\mathcal W$ the grading $\mu$ is unique, and
Proposition~\ref{prop:59.4}(3) says that an object is a graded vector space with arbitrary
operators $L_{2n}$ of each positive Tate degree $n$, acting on tensor products as derivations.
Equivalently, the Lie algebra acting is the completed free graded Lie algebra $\mathfrak u_{\mathrm{loc}}$
on generators $e^{\mathrm{loc}}_1,e^{\mathrm{loc}}_2,\dots$ of degrees $1,2,\dots$: assigning the
operators $L_{2n}$ is the universal property of the free Lie algebra, and only finitely many degrees
act on a given object.

Let $\mathfrak h$ be a graded quotient of class two of a graded Lie algebra, and put
$A=\mathfrak h/[\mathfrak h,\mathfrak h]$ and $Z=[\mathfrak h,\mathfrak h]$.

\begin{theorem}\label{thm:59.6}
Fix a graded linear map $\bar f\colon\mathfrak u_{\mathrm{loc}}\to A$ that is a Lie algebra map
\textup{(}that is, kills $[\mathfrak u_{\mathrm{loc}},\mathfrak u_{\mathrm{loc}}]$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Any two graded Lie homomorphisms $f,f'\colon\mathfrak u_{\mathrm{loc}}\to\mathfrak h$ lifting
  $\bar f$ agree on $[\mathfrak u_{\mathrm{loc}},\mathfrak u_{\mathrm{loc}}]$.
\item The set of graded Lie homomorphisms lifting $\bar f$ is nonempty and is a torsor under
  \begin{equation}\label{eq:59.8}
    \Hom_{\mathrm{gr}}\Bigl(\,\bigoplus_{n\ge1}K\,e^{\mathrm{loc}}_n,\ Z\Bigr),
  \end{equation}
  acting by adding to the images of the generators; maps and groups are taken degree by degree.
\end{enumerate}
\end{theorem}

\begin{proof}
If $f,f'$ lift $\bar f$, their difference on each generator lies in $Z$.  Since $Z$ is central,
$[f'(a),f'(b)]=[f(a),f(b)]$ for all $a,b$, because $f'(a)-f(a)$ and $f'(b)-f(b)$ are central; so
$f$ and $f'$ agree on brackets of generators, and by induction on bracket length on
$[\mathfrak u_{\mathrm{loc}},\mathfrak u_{\mathrm{loc}}]$.  This is (a).  A lift exists: choose graded
lifts in $\mathfrak h$ of the elements $\bar f(e^{\mathrm{loc}}_n)$ and extend by freeness.  Adding
arbitrary graded elements of $Z$ to the images of the generators gives, by freeness, another
homomorphism, which again lifts $\bar f$ because $Z$ maps to $0$ in $A$.  The action is free and, by
the first part of the argument, transitive.
\end{proof}

For the Lie algebra of $U$ (Section~\ref{sec:58.1}) and its class-two quotient
$\mathfrak h$ in degrees at most eight, $\mathfrak h_3=KE_3$, $\mathfrak h_5=KE_5$,
$\mathfrak h_7=KE_7$, $\mathfrak h_8=K[E_3,E_5]$, and the other graded pieces of degree at most eight
are $0$ (in degree $6$ because $[E_3,E_3]=0$), where $E_3,E_5,E_7$ are the images of
$\sigma_3,\sigma_5,\sigma_7$; there is no abelian generator of degree eight: the generators have odd degree, so odd degrees contain only
generators and even degrees only brackets, and $8=3+5$ is the only way to write $8$ as a sum of two
odd integers $\ge3$.  Thus the value $f(e^{\mathrm{loc}}_8)=c\,[E_3,E_5]$ is not determined by
$f([e^{\mathrm{loc}}_3,e^{\mathrm{loc}}_5])=[f(e^{\mathrm{loc}}_3),f(e^{\mathrm{loc}}_5)]$: the
coefficient $c\in K$ is free.  More generally the changes
\begin{equation}\label{eq:59.9}
  L_{2(r+s)}\longmapsto L_{2(r+s)}+c_{rs}\,[L_{2r},L_{2s}],\qquad r<s\ \text{odd},
\end{equation}
can be made simultaneously; they have a simultaneous inverse, since they do not change the
components of odd Tate degree, and the construction is locally finite in the weights.  If the
class-two quotient is generated by the images of the odd generators and the coefficients of the
local-to-global map at those generators are nonzero, the changes \eqref{eq:59.9} span
the freedom \eqref{eq:59.8} on the whole derived Lie algebra of the quotient, because the
brackets of the images of the generators span it.

\section{The weight-eight block and its algebraic comparison ring}
\label{sec:60}

\subsection{The block}
\label{sec:60.1}

Consider the filtered Frobenius module of dimension three over $\mathbb Q_p$ with graded pieces
$\mathbb Q_p(8),\mathbb Q_p(5),\mathbb Q_p(0)$, in this order, with the identity as filtered
splitting.  Write $E_{ij}$ for the matrix units, and put
\begin{equation}\label{eq:60.1}
  U(a,b,z)=\begin{pmatrix}1&a&z\\0&1&b\\0&0&1\end{pmatrix},\qquad
  D_p=\operatorname{diag}(p^{-8},p^{-5},1),
\end{equation}
so that $U(a,b,z)U(a',b',z')=U(a+a',b+b',z+z'+ab')$.  For $a,b,z\in\mathbb Q_p$ let the weight
splitting be $P=U(a,b,z)$ and the Frobenius $\varphi_D=PD_pP^{-1}$.  The ordered central
coordinate is $z$, and the logarithmic central coordinate is $c=z-\tfrac12ab$, the coefficient of
$E_{13}$ in $\log U(a,b,z)$.  Write $d_j=p^{-j}$.  Since $U(a,b,z)^{-1}=U(-a,-b,ab-z)$, a direct
multiplication gives
\begin{equation}\label{eq:60.2}
  \varphi_D=\begin{pmatrix}
    d_8&(d_5-d_8)a&(1-d_8)z+(d_8-d_5)ab\\
    0&d_5&(1-d_5)b\\
    0&0&1\end{pmatrix}.
\end{equation}
A shift $z\mapsto z+\delta$ changes only the $(1,3)$ entry, by $(1-d_8)\delta$.  In the normalization
$L_6=aE_{12}$, $L_{10}=bE_{23}$, the shift is the shear of Theorem~\ref{thm:59.5} with
$\delta=sab$: indeed $\exp\bigl(L+sab\,E_{13}\bigr)=U(a,b,z+sab)$, since the $(1,3)$ entry of
$\log U(a,b,z)$ is $z-\tfrac12ab$.  The commutator of the two elementary matrices is $E_{13}$ and is
unchanged.  This object lies in $\mathcal W$ by Lemma~\ref{lem:59.1}.

\begin{remark}\label{rem:60.1}
The block arises from $\mathrm{MT}(\mathbb Z)$.  Since $\operatorname{Lie}U$ is free, there is a representation $\rho$ of
$\mathbb G_m\ltimes U$ on a three-dimensional $\mathbb Q$-vector space $V$ with $\mathbb G_m$-weights $8,5,0$ in which $\sigma_3$
and $\sigma_5$, normalized as in Section~\ref{sec:61.1}, act by $E_{12}$ and $E_{23}$, and all other
generators act by zero.  Indeed, a $\mathbb G_m$-equivariant representation of the graded Lie algebra on $V$ maps the part of
degree $n$ to maps raising the weight by $n$, so every element of degree at least nine acts by zero; the representation factors
through the finite-dimensional nilpotent quotient of $\operatorname{Lie}U$ by its part of degree at least nine and
exponentiates.  By Tannakian duality $V=\omega(M)$ for an object $M$ of $\mathrm{MT}(\mathbb Z)$.  In degrees at most eight
the elements of $\operatorname{Lie}U$ are the combinations of $\sigma_3,\sigma_5,\sigma_7,[\sigma_3,\sigma_5]$, so an element
$P'$ of $U(\mathbb Q_p)$ with $\log P'\equiv a\sigma_3+b\sigma_5+c_7\sigma_7+c\,[\sigma_3,\sigma_5]$ in degrees at most eight acts
by $\rho(P')=\exp(aE_{12}+bE_{23}+cE_{13})=U(a,b,c+\tfrac12ab)$.

We use the following two inputs.
\begin{enumerate}[label=\textup{(Y\arabic*)}]
\item\label{item:(Y1)} \emph{The Frobenius element.}  For each object $M$ of $\mathrm{MT}(\mathbb Z)$ the $p$-adic realization
  $M_p$ is crystalline at $p$, and there is a canonical isomorphism $D_{\mathrm{cris}}(M_p)\cong\omega(M)\otimes\mathbb Q_p$,
  functorial in $M$ and compatible with tensor products, so that it identifies the Tannakian groups; transporting the crystalline Frobenius gives an element $F_p$ of
  $(\mathbb G_m\ltimes U)(\mathbb Q_p)$ \cite[Theorem~4.2, Definition~4.4, Theorem~4.6 and Remark~4.8, pp.~709--712]{Yam10}; see
  also \cite[\S5.4, p.~30]{Bro17}.
\item\label{item:(Y2)} \emph{The Frobenius on paths.}  The element $F_p$ acts on the de Rham fundamental groupoid of
  $\mathbb P^1\smallsetminus\{0,1,\infty\}$ with the tangential base points of Section~\ref{sec:61.1}, through the
  motivic fundamental groupoid \cite[Proposition~5.11]{DG05}, as the crystalline Frobenius of Deligne \cite[\S19.6]{Del89} whose
  invariant path defines $\Phi_{\mathrm{KZ}}$ \cite[Theorem~2.5]{Fur07}.  This is the framework of \cite[\S\S3.2--3.3,
  pp.~699--704]{Yam10}, where it is used; it is not stated there as a numbered result.
\end{enumerate}

Let $D_p\in\mathbb G_m(\mathbb Q_p)$ act on the part of $\omega$ of Tate weight $n$ by $p^{-n}$; then $\rho(D_p)$ is the matrix $D_p$
of \eqref{eq:60.1}, and on the de Rham fundamental group $D_p$ is the Tate action $D$ of Section~\ref{sec:61.1}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{$F_p=D_pu$ with $u\in U(\mathbb Q_p)$.}  By \ref{item:(Y1)}, which is functorial and so respects the weight
  filtrations, $F_p$ acts on the graded pieces of every object as on the Tate objects $\mathbb Q(n)$, that is by $p^{-n}$, the
  Frobenius of $D_{\mathrm{cris}}(\mathbb Q_p(n))$; so $D_p^{-1}F_p$ acts trivially on all graded pieces and lies in $U(\mathbb Q_p)$.
\item \emph{There is a unique $P\in U(\mathbb Q_p)$ with $PD_pP^{-1}=F_p$.}  The equation is $P\cdot D_pP^{-1}D_p^{-1}=D_puD_p^{-1}$.
  Let $U_{\ge n}$ be the normal subgroup whose Lie algebra is the part of degree at least $n$.  If $P$ solves the equation modulo
  $U_{\ge n}$, then $P\exp(X)$ with $X$ of degree $n$ solves it modulo $U_{\ge n+1}$ if and only if $(1-p^{-n})X$ equals a given
  element of degree $n$, because $X$ is central modulo $U_{\ge n+1}$ and conjugation by $D_p$ multiplies it by $p^{-n}$; since
  $p^{-n}\ne1$ there is exactly one such $X$.  As $U=\varprojlim U/U_{\ge n}$, $P$ exists and is unique.
\item \emph{The path coordinate of $P$ is the path defining $\Phi_{\mathrm{KZ}}$.}  The canonical de Rham path $\gamma_0$ is fixed
  by $\mathbb G_m$, so by $D_p$, and $P(\gamma_0)$ is fixed by $F_p=PD_pP^{-1}$.  A Frobenius-invariant path is unique: two such
  paths differ by an element $h$ of the de Rham fundamental group at $0$ fixed by $F_p$, and $F_p$ acts on the part of degree
  $n$ of its graded Lie algebra by $p^{-n}\ne1$, so $\log h=0$ degree by degree.  By \ref{item:(Y2)} the $F_p$-invariant path is
  the one that defines $\Phi_{\mathrm{KZ}}$.  Hence $\Phi(P)=\Phi_{\mathrm{KZ}}$, in the letters of
  \eqref{eq:61.2}.  This $P$ is the element used in Section~\ref{sec:61.1}.
\end{enumerate}
Define $(a,b,z)$ by $\rho(P)=U(a,b,z)$.  By Proposition~\ref{prop:61.3},
\[
  a=\zeta_p(3),\qquad b=\zeta_p(5),\qquad \zeta_p(3,5)=5(z-ab),
\]
and by \eqref{eq:58.2}, $ab\ne0$.  The Frobenius of $D_{\mathrm{cris}}(M_p)\cong V\otimes\mathbb Q_p$ is
$\rho(F_p)=U(a,b,z)\,D_p\,U(a,b,z)^{-1}$, and $\rho(P)=U(a,b,z)$, which induces the identity on the graded pieces and carries the
eigenline of $D_p$ for $p^{-n}$ to that of $\rho(F_p)$, is its Frobenius-equivariant splitting \eqref{eq:59.1}.  So, as a
Frobenius module with its weight filtration, the crystalline realization of $M$ at $p$ is the block of
Section~\ref{sec:60.1} with these $(a,b,z)$.  The proofs below use only the representation, the element $P$ and
\ref{item:(Y1)}, \ref{item:(Y2)} through (a)--(c); no statement about the Hodge filtration of $D_{\mathrm{cris}}(M_p)$ is used.
\end{remark}

\subsection{The actual period matrix}
\label{sec:60.2}

Let $V_{\mathrm{et}}$ be the crystalline representation of $\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$
attached to the block, and let $t\in B_{\mathrm{cris}}$ be Fontaine's period, normalized by
$g(t)=\chi(g)t$ and $\varphi(t)=pt$, with $\chi$ the cyclotomic character.  In compatible bases of the
Tate graded pieces, write the $B_{\mathrm{cris}}$-valued comparison from the de Rham realization to the
\'etale realization as
\begin{equation}\label{eq:60.3}
  C=\begin{pmatrix}t^{-8}&X&Z\\0&t^{-5}&Y\\0&0&1\end{pmatrix}.
\end{equation}
In this convention the comparison identities are
\begin{equation}\label{eq:60.4}
  g(C)=\rho(g)^{-1}C,\qquad \varphi_B(C)=C\varphi_D ,
\end{equation}
where $\rho$ is the Galois representation, with its full extension cocycle, and $\varphi_B$ is the
Frobenius of $B_{\mathrm{cris}}$.  The $(1,3)$ entry of the second identity, with
\eqref{eq:60.2}, reads
\begin{equation}\label{eq:60.5}
  \varphi_B(Z)-Z=(1-d_5)\,bX+\bigl((1-d_8)z+(d_8-d_5)ab\bigr)t^{-8},
\end{equation}
which gives
\begin{equation}\label{eq:60.6}
  z=\frac{t^8\bigl(\varphi_B(Z)-Z-(1-d_5)bX\bigr)-(d_8-d_5)ab}{1-d_8}.
\end{equation}
The right side lies in $\mathbb Q_p$; this follows from the matrix identity, not from an evaluation of
$t$ in $\Cp$.

Let $\mathscr R$ be the $\mathbb Q_p$-subalgebra of $B_{\mathrm{cris}}$ generated by the entries of the
comparison matrices of a tensor category of crystalline representations and of their inverses.

\begin{lemma}\label{lem:60.2}
Let $G_{\mathrm{et}}$ be the Tannakian group of the category for the \'etale fibre functor, that is,
the Zariski closure of the image of Galois.  Evaluation at the actual comparison identifies the
coordinate ring of the comparison torsor between the de Rham and \'etale fibre functors with
$\mathscr R$.  In particular, right translation by a tensor automorphism $h$ of the de Rham fibre
functor defines a Galois-equivariant $\mathbb Q_p$-algebra automorphism of $\mathscr R$ with
$C\mapsto Ch$.
\end{lemma}

\begin{proof}
It suffices to treat a tensor subcategory generated by finitely many objects and take the union.
Map the coordinate ring of the torsor to the ring generated by the comparison entries; this map is
surjective by definition.  Let $f$ be a regular function on the torsor vanishing at $C$.  Applying
$g\in\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$ shows that $f$ vanishes at $\rho(g)^{-1}C$ for every
$g$.  After extension of scalars to the fraction field of $B_{\mathrm{cris}}$ these points are Zariski
dense in the torsor, because the trivialization of the torsor by $C$ identifies them with the image of
Galois in $G_{\mathrm{et}}$, which is dense by definition.  Density persists after the extension of
scalars: expand the finitely many coefficients of $f$ in a basis of their span over $\mathbb Q_p$; each
coefficient identity vanishes on the dense set.  Hence $f=0$.  Right translation by $h$ is an algebra
automorphism of the torsor's coordinate ring and commutes with the left Galois action.
\end{proof}

\begin{lemma}\label{lem:60.3}
Assume $ab\ne0$.  Then the Zariski closure of the image of Galois on $V_{\mathrm{et}}$ is
$\mathbb G_m\ltimes H$, where $H$ is the three-dimensional Heisenberg group of unipotent upper
triangular matrices and $\mathbb G_m$ acts through the weights, and
\begin{equation}\label{eq:60.7}
  \mathscr R=\mathbb Q_p[t,t^{-1},X,Y,Z],
\end{equation}
with $t,X,Y,Z$ algebraically independent over $\mathbb Q_p$.
\end{lemma}

\begin{proof}
The algebraic group $G$ is contained in the triangular group with diagonal given by the Tate
characters, because of the weight filtration and the Tate graded pieces, and its projection to
$\mathbb G_m$ is surjective, since the cyclotomic character has infinite image.  The two consecutive
two-dimensional subquotients are nonsplit as crystalline representations.  Indeed, by full
faithfulness of $D_{\mathrm{cris}}$ a splitting would split the corresponding filtered Frobenius
module; on the subquotient with graded pieces $\mathbb Q_p(8),\mathbb Q_p(5)$ the eigenline of
eigenvalue $d_5$ is spanned by $ae_1+e_2$, while the Hodge filtration step $F^{-5}$ is spanned by
$e_2$, so a splitting as filtered Frobenius modules forces $a=0$; similarly the other subquotient
forces $b=0$.  Let $N$ be the kernel of the grading character on $G$; it is a closed unipotent normal
subgroup, contained in $H$.  Its image in the vector group $H/Z(H)\cong\mathbb G_a^2$ is a linear
subspace, since in characteristic zero closed connected subgroups of vector groups are linear
subspaces.  Both its projections are nonzero: otherwise the image of Galois on one of the
two-dimensional subquotients would lie in a torus, and that subquotient would be semisimple, contrary
to nonsplitting.  The image is stable under a maximal torus of $G$, which acts on the two coordinates
of $H/Z(H)$ through the distinct characters of weights $3$ and $5$; a stable subspace with both
projections nonzero is the whole space.  Commutators of lifts of the two coordinate directions are
nontrivial elements of $Z(H)$, so $N\cap Z(H)$ is a nontrivial closed subgroup of
$Z(H)\cong\mathbb G_a$, hence all of $Z(H)$.  So $N=H$ and $G=\mathbb G_m\ltimes H$.

By Lemma~\ref{lem:60.2}, $\mathscr R$ is the coordinate ring of the comparison torsor, a
torsor under the four-dimensional connected group $G$, hence a domain of dimension four.  It is
generated by $t^{\pm8}$, $t^{\pm5}$, $X$, $Y$, $Z$ and their inverse-matrix entries, which are
polynomials in these; since $\gcd(8,5)=1$ it contains $t$ and $t^{-1}$.  A domain of dimension four
that is a quotient of $\mathbb Q_p[T^{\pm1},X,Y,Z]$ is that ring, so $t,X,Y,Z$ are algebraically
independent.
\end{proof}

Only the nonsplitting of the two consecutive extensions enters the proof; nothing is assumed about
$z$.  In the broader setting of mixed Tate motives over $\Z$, Dan-Cohen \cite{DC27} identifies Andr\'e's
$p$-adic periods of mixed Tate motives with the classical $p$-adic periods, and Asai \cite{Asa26}
constructs $p$-adic Hodge-theoretic multiple zeta values in $B_{\mathrm{cris}}^+$ for odd primes $p$ and
proves that the $B_{\mathrm{cris}}^+$ period-conjecture statement for $\mathrm{MT}(\Z)$ holds if and only
if $L_p(n,\omega^{1-n})\ne0$ for all odd $n\ge3$, generalizing the odd-$p$ weight-$8$ comparison setup
of Lemma~\ref{lem:60.3}.

\subsection{Algebraic Frobenius replacements}
\label{sec:60.3}

Let $\psi$ be the genuine Frobenius of $B_{\mathrm{cris}}$ restricted to $\mathscr R$.  It is an
automorphism of $\mathscr R$: by \eqref{eq:60.4} its inverse is given on generators by inverting
the numerical matrix $\varphi_D$ and the scaling of $t$.

\begin{theorem}\label{thm:60.4}
Let $\tilde\psi$ be a $\mathbb Q_p$-algebra automorphism of $\mathscr R$ that commutes with the action
of $\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$ and agrees with $\psi$ on $t,X,Y$.  Then there is
$q\in\mathbb Q_p$ with
\begin{equation}\label{eq:60.8}
  \tilde\psi(Z)=\psi(Z)+q\,t^{-8}.
\end{equation}
Conversely, if $ab\ne0$, then for every $q\in\mathbb Q_p$ there is a unique such automorphism
$\psi_q$, given by \eqref{eq:60.8} and $\psi_q=\psi$ on $t,X,Y$; it satisfies
$\psi_q(C)=C\varphi_D(z_q)$, where $\varphi_D(z_q)$ is the matrix \eqref{eq:60.2} with $z$
replaced by
\begin{equation}\label{eq:60.9}
  z_q=z+\frac{q}{1-d_8}.
\end{equation}
The Galois representation, the comparison matrix $C$, the filtered vector spaces and the filtration
induced on $\mathscr R\subset B_{\mathrm{dR}}$ are the same for every $q$.
\end{theorem}

\begin{proof}
Write $\rho(g)^{-1}=\bigl(\begin{smallmatrix}\chi^{-8}&\alpha'&\gamma'\\0&\chi^{-5}&\beta'\\0&0&1
\end{smallmatrix}\bigr)$ with $\chi=\chi(g)$ and $\alpha',\beta',\gamma'\in\mathbb Q_p$.  By
\eqref{eq:60.4}, $g(Z)=\chi^{-8}Z+\alpha'Y+\gamma'$.  Put $\Delta=\tilde\psi(Z)-\psi(Z)\in\mathscr R$.
Since $\tilde\psi$ and $\psi$ commute with $g$ and agree on $Y$ and on scalars,
\[
  g(\tilde\psi(Z))=\tilde\psi(gZ)=\chi^{-8}\tilde\psi(Z)+\alpha'\psi(Y)+\gamma',\qquad
  g(\psi(Z))=\chi^{-8}\psi(Z)+\alpha'\psi(Y)+\gamma' ,
\]
so $g(\Delta)=\chi(g)^{-8}\Delta$ for all $g$.  Hence $t^8\Delta$ is Galois invariant in
$B_{\mathrm{cris}}$, so lies in $B_{\mathrm{cris}}^{\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)}=\mathbb Q_p$;
that is, $\Delta=q\,t^{-8}$ with $q\in\mathbb Q_p$.  This part of the argument does not use $ab\ne0$.

Conversely, assume $ab\ne0$.  By Lemma~\ref{lem:60.3}, $\mathscr R$ is a polynomial ring in
$X,Y,Z$ over $\mathbb Q_p[t^{\pm1}]$, so the assignment $\psi_q=\psi$ on $t,X,Y$ and
\eqref{eq:60.8} on $Z$ extends to an algebra endomorphism.  It equals $\psi$ followed by the
substitution $\alpha_r\colon Z\mapsto Z+r\,t^{-8}$ ($t,X,Y$ fixed) with $r=p^8q$, since
$\psi(t^{-8})=p^{-8}t^{-8}$; as $\alpha_r$ has inverse $\alpha_{-r}$, $\psi_q$ is an automorphism.
The maps $g\psi_q$ and $\psi_qg$ are ring maps agreeing on $t,X,Y$ (as $\psi$ commutes with $g$) and on
$Z$, where both give $\psi(gZ)+q\chi(g)^{-8}t^{-8}$; so $\psi_q$ commutes with Galois.  Uniqueness
holds because $\psi_q$ is determined by its values on the generators, and $q\mapsto\psi_q$ is
injective because $t^{-8}\ne0$.  Next, $\psi_q(C)=C\varphi_D+q\,t^{-8}E_{13}=C(\varphi_D+qE_{13})$,
since $CE_{13}$ has the single nonzero entry $C_{11}=t^{-8}$ in position $(1,3)$; and by
\eqref{eq:60.2}, $\varphi_D+qE_{13}$ is the matrix \eqref{eq:60.2} at $z_q$ with
$(1-d_8)z_q=(1-d_8)z+q$, which is \eqref{eq:60.9} because $d_8\ne1$.  The modified matrix has the
shape \eqref{eq:60.2}, so the corresponding filtered Frobenius module is weakly admissible by
Lemma~\ref{lem:59.1}.  The ring, its elements and the Galois action are unchanged, so no change of
$C$ or of the induced filtration is needed.
\end{proof}

\subsection{Simultaneous replacement on the whole category}
\label{sec:60.4}

\begin{theorem}\label{thm:60.5}
Use the algebraic comparison ring $\mathscr R$ of the whole weighted crystalline category, with the
notation of Lemma~\ref{lem:60.2}.  Let $h=P'P^{-1}$, with $P'$ the splitting of
Theorem~\ref{thm:59.5} for a fixed $s$, let $\alpha_h$ be right translation by $h$, and put
\begin{equation}\label{eq:60.10}
  \psi'=\alpha_h\psi\alpha_h^{-1}.
\end{equation}
Then $\psi'(C)=C\varphi'_D$ on every comparison matrix, with $\varphi'_D$ the Frobenius
\eqref{eq:59.6}; $\psi'$ leaves the comparison matrices $C$ unchanged as elements of the
filtered Galois algebra; and $\psi'=\psi$ on the comparison subalgebra of every object fixed by
$\mathcal T_s$.  Moreover
\begin{equation}\label{eq:60.11}
  \mathscr R^{\psi'=1}\cap F^0\mathscr R=\mathbb Q_p,
\end{equation}
where $F^0\mathscr R=\mathscr R\cap F^0B_{\mathrm{dR}}$, and for every integer $j$,
$\mathscr R^{\psi'=p^j}\cap F^j\mathscr R=\mathbb Q_pt^j$.
\end{theorem}

\begin{proof}
The map $h$ is a tensor automorphism of the de Rham fibre functor: it is natural, because by
Theorem~\ref{thm:59.5}(c), for a morphism with graded map $h_{\mathrm{gr}}$ one has
$P_{V'}h_{\mathrm{gr}}P_V^{-1}=P'_{V'}h_{\mathrm{gr}}P_V'^{-1}$, whence $h_{V'}f=fh_V$; and it is tensor
compatible because $P$ and $P'$ are.  Lemma~\ref{lem:60.2} applies on the whole algebra, by
compatibility of the finite subcategories.  On a comparison matrix,
\[
  \psi'(C)=\alpha_h\psi(Ch^{-1})=\alpha_h\bigl(C\varphi_Dh^{-1}\bigr)=Ch\varphi_Dh^{-1}
  =CP'\varphi_{\mathrm{gr}}P'^{-1}=C\varphi'_D,
\]
using that $h$ and $\varphi_D$ have entries in $\mathbb Q_p$ and that $\alpha_h(CM)=\alpha_h(C)M$ for
such matrices $M$.  This proves the first assertions; on an object fixed by $\mathcal T_s$, $h=1$.

For \eqref{eq:60.11}, every element of $\mathscr R$ is a matrix coefficient $r=\ell(Cd)$ of
some object: products are realized by tensor products, sums by direct sums and inverse entries by
duals.  Suppose $r\in F^0\mathscr R$ and $\psi'(r)=r$.  Replace the \'etale realization by its quotient
by the annihilator of the span of the Galois translates of $\ell$, and $d$ by its image in the
corresponding de Rham quotient; this does not change $r$, and on the quotient the translates of $\ell$
span the dual.  Galois commutes with $\psi'$ and preserves $F^0B_{\mathrm{dR}}$, so every translate
satisfies the same two conditions, whence
\[
  C(\varphi'_Dd-d)=0,\qquad Cd\in V_{\mathrm{et}}\otimes F^0B_{\mathrm{dR}}.
\]
The first gives $\varphi'_Dd=d$ and the second gives $d\in F^0D$, by the definition of the de Rham
filtration.  So $d$ is a morphism from the unit object to the modified filtered Frobenius module.  By
Theorem~\ref{thm:59.5}(c) applied with $\mathcal T_{-s}$, which does not change the underlying
map, it is a morphism to the original module; by the crystalline comparison it comes from a
Galois-invariant vector, and its coefficient $\ell(Cd)$ lies in $\mathbb Q_p$.  The reverse inclusion is
clear.  For the twisted statement, $\psi'(t)=pt$ because $\mathbb Q_p(1)$ is pure, so $h=1$ on it;
multiplying by $t^{-j}$ reduces it to \eqref{eq:60.11}.
\end{proof}

\subsection{Norms along the Frobenius tower}
\label{sec:60.5}

Assume $ab\ne0$, and equip $\mathscr R=\mathbb Q_p[t^{\pm1},X,Y,Z]$ with its Gauss norm $\|\cdot\|$ in
the variables $t,X,Y,Z$ (the maximum of the absolute values of the coefficients); it exists because
$\mathscr R$ is free on the monomials, and it is not the topology of $B_{\mathrm{cris}}$.  For
$e\in\mathbb Q_p$ let $\alpha_e$ be the substitution $Z\mapsto Z+e\,t^{-8}$, fixing $t,X,Y$.  For
$|e|_p\le1$, $\alpha_e$ is an isometry, and
\begin{equation}\label{eq:60.12}
  \|(\alpha_e-1)f\|\le|e|_p\|f\|:
\end{equation}
expanding $(Z+et^{-8})^l$ by the binomial theorem, each monomial is sent to itself plus terms whose
coefficients are integral multiples of $e^i$, $i\ge1$; the same holds for $\alpha_{-e}=\alpha_e^{-1}$.
Let $\psi_\delta$ be the replacement of Theorem~\ref{thm:60.4} that changes $z$ by $\delta$,
that is, $q=(1-d_8)\delta$.

\begin{theorem}\label{thm:60.6}
For every integer $m$,
\begin{equation}\label{eq:60.13}
  \psi_\delta^m(C)-\psi^m(C)=(1-p^{-8m})\delta\,t^{-8}E_{13},\qquad
  \psi_\delta^m=\alpha_{(1-p^{-8m})\delta}\,\psi^m=\psi^m\,\alpha_{(p^{8m}-1)\delta}.
\end{equation}
If $v_p(\delta)\ge N\ge0$, then for every $m\ge0$ and every $f\in\mathscr R$,
\begin{equation}\label{eq:60.14}
  \|\psi_\delta^{-m}(f)\|=\|\psi^{-m}(f)\|,\qquad
  \|\psi_\delta^{-m}(f)-\psi^{-m}(f)\|\le p^{-N}\|\psi^{-m}(f)\|,
\end{equation}
and for $m>0$,
\begin{equation}\label{eq:60.15}
  \|(\psi_\delta^m-\psi^m)(Z)\|=p^{8m}|\delta|_p .
\end{equation}
\end{theorem}

\begin{proof}
By $\mathbb Q_p$-linearity, $\psi^m(C)=C\varphi_D^m$ with $\varphi_D^m=PD_p^mP^{-1}$, whose $(1,3)$
entry is $(1-p^{-8m})z+(p^{-8m}-p^{-5m})ab$; replacing $z$ by $z+\delta$ changes only this entry, by
$(1-p^{-8m})\delta$, and multiplying by $C$ gives the first identity.  Next,
$\alpha_e\psi^m(C)=(C+et^{-8}E_{13})\varphi_D^m=C\varphi_D^m+et^{-8}E_{13}$, since the third row of
$\varphi_D^m$ is $(0,0,1)$; and $\psi^m\alpha_{e'}(C)=C\varphi_D^m+e'p^{-8m}t^{-8}E_{13}$, since
$\psi^m(t^{-8})=p^{-8m}t^{-8}$.  Two ring maps that agree on $t$ and on the entries of $C$ agree on
$\mathscr R$; this gives the operator identities.  For $m\ge0$ the identity at $-m$ reads
$\psi_\delta^{-m}=\alpha_e\psi^{-m}$ with $e=(1-p^{8m})\delta$, and $|1-p^{8m}|_p=1$ for $m\ge1$ (and
$e=0$ for $m=0$), so $|e|_p\le p^{-N}\le1$; now use that $\alpha_e$ is an isometry and
\eqref{eq:60.12}.  For $m>0$, $|1-p^{-8m}|_p=p^{8m}$, which gives \eqref{eq:60.15}.
\end{proof}

\subsection{The divided-power completion}
\label{sec:60.6}

Let $A_{\inf}=W(\mathcal O_{\Cp^\flat})$ and let $A=A_{\mathrm{cris}}$ be the $p$-adic completion of the
divided-power envelope of the kernel of $\theta\colon A_{\inf}\to\mathcal O_{\Cp}$, compatible with the
divided powers of $p$ \cite{Fon94}; it is torsion-free and $p$-adically separated, and
$B_{\mathrm{cris}}=A[1/p,1/t]$ \cite[(9.1.1), Proposition~9.1.1, Definition~9.1.4]{BC09}.  For $b\in A$ and a positive integer $R$, let $d_b(R)$ be the least
integer $d\ge0$ for which there is $b_R\in A$ with
\begin{equation}\label{eq:60.16}
  b-b_R\in p^RA,\qquad p^db_R\in A_{\inf}.
\end{equation}
It exists: approximate $b$ modulo $p^R$ by a finite divided-power polynomial and clear its finitely many
factorial denominators.

\begin{theorem}\label{thm:60.7}
Let $L\ge1$ and let $h_L\colon A\to A/p^LA$ be a unital ring map with
\begin{equation}\label{eq:60.17}
  h_L([x])\equiv[x]^p\pmod p\qquad(x\in\mathcal O_{\Cp^\flat}).
\end{equation}
If $b\in A$ and $L\ge R+d_b(R)$, then $h_L(b)\equiv\varphi_B(b)\pmod{p^R}$.  No compatibility between
different $L$ is assumed.
\end{theorem}

\begin{proof}
Let $x\in\mathcal O_{\Cp^\flat}$ and $n\ge L-1$, and write $x=y^{p^n}$ in the perfect ring
$\mathcal O_{\Cp^\flat}$.  By \eqref{eq:60.17}, $h_L([y])$ and $\varphi_B([y])=[y]^p$ agree modulo
$p$.  In a commutative ring, two elements congruent modulo $p$ have $p^n$-th powers congruent modulo
$p^{n+1}$ (induction on $n$ by the binomial theorem); so, in $A/p^LA$, $h_L([x])=h_L([y])^{p^n}$ and
$\varphi_B([x])=\varphi_B([y])^{p^n}$ agree.  Hence $h_L$ and $\varphi_B$ agree modulo $p^L$ on all
Teichm\"uller representatives, and therefore on $A_{\inf}$: every element of $A_{\inf}$ is congruent
modulo $p^L$ to a finite sum $\sum_{i<L}p^i[x_i]$, and both maps are additive and send $p^LA_{\inf}$ to
$0$ in $A/p^LA$ because they are unital.  Take $b_R$ and $d=d_b(R)$ as in \eqref{eq:60.16}.  Applied
to $p^db_R\in A_{\inf}$, this shows that $p^d$ times the discrepancy of the two maps on $b_R$ vanishes
modulo $p^L$; since $A$ is torsion-free, the discrepancy on $b_R$ vanishes modulo $p^{L-d}$, hence modulo
$p^R$.  Finally $b-b_R\in p^RA$ does not affect the answer modulo $p^R$.
\end{proof}

Choose integers $m\ge8$ and $h\ge0$ with $b=p^ht^mZ\in A$, which exist by the definition of
$B_{\mathrm{cris}}$, and put $\nu_{m-8}=\max\{j:t^{m-8}\in p^jA\}$; it is finite since $A$ is separated
and torsion-free and $t^{m-8}\ne0$.

\begin{corollary}\label{cor:60.8}
Let $R\ge1$ and $L\ge R+d_b(R)$.  The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item some unital ring map $h_L\colon A\to A/p^LA$ satisfying \eqref{eq:60.17} has
  $h_L(b)\equiv\psi_\delta(b)\pmod{p^RA}$, the congruence being read in $A[1/p]$;
\item $v_p(\delta)\ge R-h-m+8-\nu_{m-8}$.
\end{enumerate}
In particular, if \textup{(i)} holds for every $R$, then $\delta=0$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:60.7}, every such $h_L$ agrees with $\varphi_B$ on $b$ modulo $p^R$, and
$\varphi_B$ modulo $p^L$ is such a map; so (i) is equivalent to $\psi_\delta(b)\equiv\psi(b)\pmod{p^R}$.
By \eqref{eq:60.13} at $m=1$ (with the letter $m$ now the power of $t$ in $b$), the discrepancy is
$\psi_\delta(b)-\psi(b)=p^h(pt)^m(1-p^{-8})\delta\,t^{-8}=p^{h+m-8}(p^8-1)\delta\,t^{m-8}$, and $p^8-1$
is a unit.  Write $k=h+m-8+v_p(\delta)$.  Since $A$ is torsion-free, a unit multiple of $p^kt^{m-8}$
lies in $p^RA$ if and only if $R\le k+\nu_{m-8}$, for either sign of $k$.  This is (ii).
\end{proof}

Corollary~\ref{cor:60.8} gives the precision at which the genuine Frobenius of
$A_{\mathrm{cris}}$ separates $\psi_\delta$ from $\psi$.  Its condition~(i) is a condition on
$\varphi_B(b)=p^h(pt)^m\varphi_B(Z)$ modulo $p^R$, and by \eqref{eq:60.6} the element
$\varphi_B(Z)$ determines $z$.

\section{The weight-eight block in the fundamental group of the thrice-punctured line}
\label{sec:61}

\subsection{Letters, paths and the Frobenius motion}
\label{sec:61.1}

In this section and in Section~\ref{sec:63} we use the completed free algebra
$T=\mathbb Q_p\langle\!\langle x,y\rangle\!\rangle$ and the connection form
\begin{equation}\label{eq:61.1}
  \omega=x\,\frac{dz}{z}+y\,\frac{dz}{1-z}
\end{equation}
on $\mathbb P^1\smallsetminus\{0,1,\infty\}$.  The weight of a word is its length and its
\emph{geometric depth} is its number of letters $y$; $[w]S$ denotes the coefficient of the word $w$ in
the series $S$.  Compared with Section~\ref{sec:58} and Section~\ref{sec:62},
\begin{equation}\label{eq:61.2}
  x=e_0,\qquad y=-e_1 ,
\end{equation}
so a word of geometric depth $d$ in $x,y$ has $(-1)^d$ times the coefficient of the corresponding word
in $e_0,e_1$.  The rational data are the tangent vector at $0$ pointing towards $1$ and the opposite
tangent vector at $1$, the rational forms in \eqref{eq:61.1}, their residue generators, the
canonical graded de Rham path between the two tangential points, and the generators $\sigma_{2k+1}$ of
$\operatorname{Lie}U$ normalized below.  No rational structure on a space of Frobenius-fixed vectors is
used.

For an element $P$ of the unipotent group $U(\mathbb Q_p)$, write $\Phi(P)\in T$ for its path
coordinate, the image under $P$ of the canonical de Rham path.  The action of $P$ on the de Rham
fundamental group based at $0$ is
\begin{equation}\label{eq:61.3}
  P(x)=x,\qquad P(y)=\Phi(P)^{-1}y\,\Phi(P),
\end{equation}
and the path coordinate is a cocycle:
\begin{equation}\label{eq:61.4}
  \Phi(PQ)=\Phi(P)\,P\bigl(\Phi(Q)\bigr).
\end{equation}
In the notation $g\circ f=g\cdot f(x,g^{-1}yg)$, \eqref{eq:61.4} reads
$\Phi(PQ)=\Phi(P)\circ\Phi(Q)$.  Let $P$ be the element of Remark~\ref{rem:60.1}, which exists by \ref{item:(Y1)}; by \ref{item:(Y2)} its path
coordinate is the Frobenius-invariant path.  From here to the end of Section~\ref{sec:63}, every statement that
involves this $P$, the Frobenius $F=PDP^{-1}$, or values $\zeta_p$ read off through \eqref{eq:61.5}, assumes
\ref{item:(Y1)} and \ref{item:(Y2)}.  With \eqref{eq:61.2},
\begin{equation}\label{eq:61.5}
  [x^{n_d-1}y\cdots x^{n_1-1}y]\,\Phi(P)=\zeta_p(n_1,\dots,n_d),
\end{equation}
by the definition of $\zeta_p$ in Section~\ref{sec:58}.  The Tate action $D$ is $D(x)=x/p$,
$D(y)=y/p$.  Put
\begin{equation}\label{eq:61.6}
  F=PDP^{-1},\qquad A=FD^{-1},\qquad B=pF(y)=A(y),
\end{equation}
so that $F$ is the Frobenius of the de Rham fundamental group transported by the comparison
(Remark~\ref{rem:60.1}: $F=F_p$ on the fundamental group).  The series $B$ has linear term
$y$; write $B_r$ for its homogeneous component of length $r$.  The group law \eqref{eq:61.4} is
\cite[Proposition~5.11 and (5.12.1)]{DG05}; the Frobenius-invariant path and its coefficient series $\Phi_{\mathrm{KZ}}$
are \cite[Lemma~1.8, Theorem~2.5]{Fur07}, and $F$ is the Frobenius element $F_p$ of \cite[Remark~4.8]{Yam10} acting on the fundamental group, which is the crystalline
Frobenius used in \cite[\S\S3.2--3.3]{Yam10}; these are the inputs \ref{item:(Y1)}, \ref{item:(Y2)}.

For a path Lie element $f$, its derivation of the fundamental group is
\begin{equation}\label{eq:61.7}
  D_f(x)=0,\qquad D_f(y)=[y,f],
\end{equation}
obtained by differentiating \eqref{eq:61.3}.  Let $f$ and $g$ be the images of $\sigma_3$
and $\sigma_5$, normalized so that their parts of geometric depth one are
\begin{equation}\label{eq:61.8}
  f^{[1]}=\operatorname{ad}_x^2y,\qquad g^{[1]}=\operatorname{ad}_x^4y;
\end{equation}
here a superscript $[d]$ denotes the part of geometric depth $d$.  In the letters $e_0,e_1$, $f$ and $g$
are the negatives of the images of $\sigma_3,\sigma_5$ normalized to have depth-one parts
$\operatorname{ad}_{e_0}^2e_1$ and $\operatorname{ad}_{e_0}^4e_1$; brackets of two of them are the
same in either normalization.  Derivations compose by
\begin{equation}\label{eq:61.9}
  [D_f,D_g]=D_h,\qquad h=[f,g]+D_f(g)-D_g(f),
\end{equation}
as one checks by evaluating both sides at $x$ and $y$: at $x$ both vanish, and at $y$ the left side is
$[[y,f],g]-[[y,g],f]+[y,D_f(g)-D_g(f)]=[y,[f,g]+D_f(g)-D_g(f)]$.

Represent $\mathbb G_m\ltimes U$ on the three-dimensional space of the block of
Section~\ref{sec:60} by $\sigma_3\mapsto E_{12}$, $\sigma_5\mapsto E_{23}$, and every other
generator to $0$ (Remark~\ref{rem:60.1}).  In degrees at most eight, $\log P$ is
\begin{equation}\label{eq:61.10}
  a\sigma_3+b\sigma_5+c_7\sigma_7+\bigl(z-\tfrac12ab\bigr)[\sigma_3,\sigma_5]
\end{equation}
for some $a,b,c_7,z\in\mathbb Q_p$, and in the three-dimensional representation $P$ acts by
$U(a,b,z)$.  Put $\alpha=(1-d_3)a$ and $\beta=(1-d_5)b$, with $d_i=p^{-i}$.

\begin{lemma}\label{lem:61.1}
In the completed enveloping algebra, the coefficients of $\sigma_3\sigma_5$ and $\sigma_5\sigma_3$ in
$A$ are
\begin{equation}\label{eq:61.11}
  \lambda=(1-d_8)z+(d_8-d_5)ab,\qquad \mu=(1-d_3)ab-(1-d_8)z,
\end{equation}
so that $\lambda+\mu=\alpha\beta$, and
\begin{equation}\label{eq:61.12}
  B_9=\lambda\,D_fD_g(y)+\mu\,D_gD_f(y).
\end{equation}
\end{lemma}

\begin{proof}
Through degree eight, $P=\exp(\log P)$ has coefficients $z$ at $\sigma_3\sigma_5$ and $ab-z$ at
$\sigma_5\sigma_3$, from $\tfrac12(a\sigma_3+b\sigma_5)^2+(z-\tfrac12ab)(\sigma_3\sigma_5-\sigma_5\sigma_3)$;
those of $P^{-1}$ are $ab-z$ and $z$.  Conjugation by $D$ multiplies the part of degree $i$ by $d_i$.
Multiplying $P$ by $DP^{-1}D^{-1}$, whose coefficients at $\sigma_3,\sigma_5,\sigma_3\sigma_5,\sigma_5\sigma_3$
are $-ad_3,-bd_5,(ab-z)d_8,zd_8$, gives at $\sigma_3\sigma_5$ the coefficient
$z-abd_5+(ab-z)d_8=\lambda$ and at $\sigma_5\sigma_3$ the coefficient $ab-z-abd_3+zd_8=\mu$.  Then
$\lambda+\mu=ab(1-d_3-d_5+d_8)=\alpha\beta$, since $d_8=d_3d_5$.  The only words of degree eight in the
odd generators are $\sigma_3\sigma_5$ and $\sigma_5\sigma_3$, and $\sigma_3\sigma_5$ acts on the
fundamental group as $D_fD_g$; since $y$ has degree one, the length-nine part of $A(y)$ is
\eqref{eq:61.12}.
\end{proof}

The part of geometric depth three of \eqref{eq:61.12} involves only the depth-one parts
\eqref{eq:61.8} of $f$ and $g$.

\subsection{A coefficient that reads the central coordinate}
\label{sec:61.2}

Put
\begin{equation}\label{eq:61.13}
  w_*=x^2yx^4yy .
\end{equation}

\begin{theorem}\label{thm:61.2}
$[w_*]B=6\lambda+\mu$.  Consequently the replacement $z\mapsto z+\delta$, that is, the replacement
$\psi_q$ of Theorem~\ref{thm:60.4} with $q=(1-d_8)\delta$, changes $[w_*]B$ by exactly $5q$.
\end{theorem}

\begin{proof}
By \eqref{eq:61.7}, $D_fD_g(y)=[[y,f],g]+[y,D_f(g)]$.  The word $w_*$ has geometric depth three, so
only the depth-one parts of $f,g$ enter $[[y,f],g]$ at $w_*$, and only the depth-two part
$D_{f^{[1]}}(g^{[1]})=\operatorname{ad}_x^4[y,\operatorname{ad}_x^2y]$ of $D_f(g)$ enters
$[y,D_f(g)]$ at $w_*$.  In $[[y,f],g]=yfg-fyg-gyf+gfy$ only $gfy$ contributes at a word beginning
with $x$ whose first $y$ is in position three and which ends in $yy$: the factorization
$w_*=(x^2yx^2)(x^2y)(y)$ gives $[x^2yx^2]g\cdot[x^2y]f=\binom42\cdot1=6$, since
$\operatorname{ad}_x^ky=\sum_a(-1)^a\binom ka x^{k-a}yx^a$.  In $[y,D_f(g)]=yD_f(g)-D_f(g)y$ only the
second term can contribute, through $[x^2yx^4y]D_f(g)$.  Encode $x^iyx^jyx^k$ as $U^iV^jW^k$; left and
right multiplication by $x$ become multiplication by $U$ and $W$, so $\operatorname{ad}_x$ becomes
multiplication by $U-W$, and $[y,\operatorname{ad}_x^2y]$ becomes $(V-W)^2-(U-V)^2$.  Thus
$(D_fg)^{[2]}=(U-W)^4\bigl((V-W)^2-(U-V)^2\bigr)$, whose coefficient at $U^2V^4W^0$ is the coefficient
of $U^2V^4$ in $U^4\bigl(V^2-(U-V)^2\bigr)=U^4(2UV-U^2)$, namely $0$.  So $[w_*]D_fD_g(y)=6$.

With $f$ and $g$ interchanged, the term $gfy$ is replaced by $fgy$, with factorization
$w_*=(x^2y)(x^4y)(y)$ and coefficient $1\cdot1=1$, and the second term involves
$(U-W)^2\bigl((V-W)^4-(U-V)^4\bigr)$ at $U^2V^4W^0$, that is, the coefficient of $U^2V^4$ in
$U^2\bigl(V^4-(U-V)^4\bigr)$, which is $1-1=0$.  So $[w_*]D_gD_f(y)=1$, and
\eqref{eq:61.12} gives $[w_*]B=6\lambda+\mu$.

Under $z\mapsto z+\delta$, \eqref{eq:61.11} gives $\lambda\mapsto\lambda+(1-d_8)\delta$ and
$\mu\mapsto\mu-(1-d_8)\delta$, so $[w_*]B$ changes by $5(1-d_8)\delta=5q$; the identification
$q=(1-d_8)\delta$ is \eqref{eq:60.9}.
\end{proof}

Infinitesimally, the term detected is $[[\sigma_3,\sigma_5],y]$, in the semidirect product of the
acting unipotent group with the fundamental group: it is the additional motion $y$ that makes the
central change visible.

\subsection{The double zeta values of weight eight}
\label{sec:61.3}

\begin{proposition}\label{prop:61.3}
Assume \ref{item:(Y1)} and \ref{item:(Y2)}.  In the conventions above,
\begin{equation}\label{eq:61.14}
  a=\zeta_p(3),\qquad b=\zeta_p(5),\qquad \zeta_p(3,5)=5(z-ab),\qquad \zeta_p(5,3)=6ab-5z,
\end{equation}
and
\begin{equation}\label{eq:61.15}
  [w_*]B=(1-p^{-8})\,\zeta_p(3,5)+\bigl(6-p^{-3}-6p^{-5}+p^{-8}\bigr)\,\zeta_p(3)\,\zeta_p(5).
\end{equation}
\end{proposition}

\begin{proof}
The path coordinate extends linearly to the completed enveloping algebra, and by
\eqref{eq:61.4} the enveloping words $\sigma_3$, $\sigma_3\sigma_5$, $\sigma_5\sigma_3$ have
path coordinates $f$, $fg+D_f(g)$ and $gf+D_g(f)$: differentiate
$\Phi(\exp(s\sigma)\exp(s'\sigma'))=\Phi(\exp s\sigma)\,\exp(s\sigma)\bigl(\Phi(\exp s'\sigma')\bigr)$
at $s=s'=0$.  The words of degree eight of $P$ have coefficients $z$ and $ab-z$
(proof of Lemma~\ref{lem:61.1}), so the weight-eight part of $\Phi(P)$ is
$z(fg+D_fg)+(ab-z)(gf+D_gf)$.  We evaluate at $x^4yx^2y$ and $x^2yx^4y$, which by
\eqref{eq:61.5} carry $\zeta_p(3,5)$ and $\zeta_p(5,3)$.  At geometric depth two only the
depth-one parts \eqref{eq:61.8} enter.  At $x^4yx^2y$: $fg$ gives $0$ (no word of $f$
begins with $x^3$), $gf$ gives $[x^4y]g\cdot[x^2y]f=1$, $D_f(g)$ gives the coefficient of $U^4V^2$ in
$U^4(V^2-(U-V)^2)$, which is $0$, and $D_g(f)$ gives the coefficient of $U^4V^2$ in
$U^2(V^4-(U-V)^4)$, which is $-\binom42=-6$.  So $(fg+D_fg,\ gf+D_gf)$ has coefficients $(0,-5)$ there.
At $x^2yx^4y$: $fg$ gives $[x^2y]f\cdot[x^4y]g=1$, $D_f(g)$ gives $0$, $gf$ gives
$[x^2yx^2]g\cdot[x^2y]f=6$ and $D_g(f)$ gives $1-1=0$; so the coefficients are $(1,6)$.  Hence
$\zeta_p(3,5)=-5(ab-z)=5(z-ab)$ and $\zeta_p(5,3)=z+6(ab-z)=6ab-5z$.  The single values follow from
the normalization: the depth-one part of $\Phi(P)$ in weight $3$ is $af^{[1]}$, and
$[x^2y]f^{[1]}=1$; similarly in weight $5$.  Finally, \eqref{eq:61.15} follows from
Theorem~\ref{thm:61.2}, \eqref{eq:61.11} and $z=ab+\tfrac15\zeta_p(3,5)$:
$6\lambda+\mu=5(1-d_8)z+(1-d_3+6d_8-6d_5)ab$, and the coefficient of $ab$ becomes
$5(1-d_8)+1-d_3+6d_8-6d_5=6-d_3-6d_5+d_8$.
\end{proof}

As a check, $\zeta_p(3,5)+\zeta_p(5,3)=ab=\zeta_p(3)\zeta_p(5)$, as the stuffle relation and the
vanishing of $\zeta_p(8)$ require.  By \eqref{eq:61.15}, determining $[w_*]B$ in the presence
of the fixed lower comparisons determines the double zeta value $\zeta_p(3,5)$.

\section{Multiple harmonic sums and the Frobenius of the thrice-punctured line}
\label{sec:62}

In this section $p$ is odd, and we use the letters $e_0,e_1$ of Section~\ref{sec:58}.

\subsection{Notation}
\label{sec:62.1}

Let $\mathcal A=\mathbb Q_p\langle\!\langle e_0,e_1\rangle\!\rangle$.  The weight of a word is its
length and its depth is its number of letters $e_1$.  For $\lambda\in\mathbb Q_p^\times$, $\tau(\lambda)$
multiplies the part of weight $n$ by $\lambda^n$.  Write $\operatorname{ad}(u)(v)=uv-vu$ and
$y_k=\operatorname{ad}(e_0)^k(e_1)$.  A series $f$ is group-like if $f[\varnothing]=1$ and $f$ satisfies
the shuffle relations $f[u\shuffle v]=f[u]f[v]$, and Lie-like if $f[u\shuffle v]=0$ for all nonempty
$u,v$.  Let $\Pi'$ be the set of group-like $f$ with $f[e_0]=f[e_1]=0$.  The Ihara product
$g\circ f=g\cdot f(e_0,g^{-1}e_1g)$ makes $(\Pi',\circ)$ a pro-unipotent group graded by the weight,
and $\tau(\lambda)$ is an automorphism of it.  For a composition $w=(n_1,\dots,n_d)$ write
$|w|=n_1+\dots+n_d$, and use the same letter for the word $e_0^{n_d-1}e_1\cdots e_0^{n_1-1}e_1$.
Harmonic sums are
\[
  H_m(w)=\sum_{0<k_1<\dots<k_d<m}k_1^{-n_1}\cdots k_d^{-n_d}\in\mathbb Q,\qquad H_m(\varnothing)=1 .
\]
Let $\mathrm{Li}(z)\in\mathbb Q\langle\!\langle e_0,e_1\rangle\!\rangle[[z]]$ be the solution of
\[
  z\,\frac{d\,\mathrm{Li}}{dz}=\Bigl(e_0+\frac{z}{z-1}\,e_1\Bigr)\mathrm{Li}-\mathrm{Li}\,e_0,\qquad
  \mathrm{Li}(0)=1,
\]
which is the solution of the Knizhnik--Zamolodchikov equation normalized at the tangential base point
$0$ with its factor $e^{e_0\log z}$ removed; write $\mathrm{Li}(z)=\sum_{n\ge0}\ell_nz^n$ and
$\mathbf H_n=\sum_{k<n}\ell_k$.  Let $\Phi=\Phi_{p,1}\in\Pi'(\mathbb Q_p)$ be the Frobenius datum of
Section~\ref{sec:58}, so that $\zeta_{p,1}(w)=(-1)^d\Phi[w]$, and put
\[
  G=\Phi^{-1}e_1\Phi ,
\]
Jarossay's $\operatorname{Ad}_\Phi(e_1)$ \cite[p.~6]{Jar25}.  It is Lie-like and $G=e_1+(\text{depth}\ge2)$;
$G_d$ denotes its part of depth $d$.  Let $\Phi_{\mathrm{KZ}}\in\Pi'(\mathbb Q_p)$ be Furusho's associator.
The path coordinate of Section~\ref{sec:61.1}, written in the letters $e_0,e_1$,
is a homomorphism from $U(\mathbb Q_p)$ to $(\Pi'(\mathbb Q_p),\circ)$ \cite[(5.10.3), Proposition~5.11, (5.12.1)]{DG05}, injective
by Brown's theorem \cite[Conjecture~1, deduced from Theorem~1.1]{Bro12}; on Lie algebras it carries the bracket of $\operatorname{Lie}U$ to the Ihara bracket
\cite[Proposition~5.13]{DG05}
\[
  \{A,B\}=[A,B]+D_A(B)-D_B(A),\qquad D_A(e_0)=0,\quad D_A(e_1)=[e_1,A],
\]
and we normalize the image $\hat\sigma_{2k+1}$ of $\sigma_{2k+1}$ to have depth-one part $y_{2k}$.
This is possible.  The image of $\operatorname{Lie}U$ lies in weights at least three, so it has no part
of depth zero, and its Lie elements of depth one and weight $2k+1$ are the multiples of $y_{2k}$.
The Ihara bracket of two elements of depth at least one has depth at least two, since $[A,B]$ does
and $D_A$ replaces a letter $e_1$ of $B$ by $[e_1,A]$.  The part of degree $2k+1$ of
$\operatorname{Lie}U$ is spanned by $\sigma_{2k+1}$ and brackets, and any free generator of degree
$2k+1$ is $\lambda\sigma_{2k+1}$ plus brackets with $\lambda\in\mathbb Q^\times$, so the depth-one
coefficient of $\hat\sigma_{2k+1}$ is nonzero for one choice of free generators exactly when it is
nonzero for all.  Brown's generators satisfy $\sigma_{2n+1}\equiv(-1)^n(\operatorname{ad}e_0)^{2n}e_1$
modulo terms of degree at least two in $e_1$ \cite[p.~3, and \S6.6]{Bro13dg}, for the image of
$\operatorname{Lie}U$ under the same map $g\mapsto g(1)$ to the de Rham path torsor
\cite[(2.3)]{Bro13dg}, whose action Brown obtains from \cite[\S\S5.9, 5.13]{DG05} by reversing all
words \cite[(2.4)]{Bro13dg}.  Word reversal, a change of sign of a letter and a change of sign of the
Lie map preserve depth and carry $y_{2k}$ to a nonzero multiple of $y_{2k}$, so the coefficient is
nonzero in our conventions too, and dividing $\sigma_{2k+1}$ by it, a nonzero rational number, gives
the normalization.
The
point $\Phi_{\mathrm{KZ}}$ lies in the image: it is the path coordinate of the element $P$ of
Remark~\ref{rem:60.1}, written in the letters $e_0,e_1$.  The point $\Phi$ lies in the image
too: by \ref{item:(I4)}, $\Phi=\tau(p)\Phi_{\mathrm{KZ}}\circ\Phi_{\mathrm{KZ}}^{\circ-1}$, and $\tau(p)$, which
is the action of an element of $\mathbb G_m(\mathbb Q_p)$, preserves the image.  These structural facts rest on \ref{item:(Y1)} and \ref{item:(Y2)}, and are used only for the comparison with
Section~\ref{sec:60} in Theorem~\ref{thm:62.7}(i) and in Corollary~\ref{cor:62.16};
Propositions~\ref{prop:62.1} and~\ref{prop:62.14}, Theorem~\ref{thm:62.4}(a),(b),
Theorem~\ref{thm:62.5}, Theorem~\ref{thm:62.7}(ii)--(v) and
Theorem~\ref{thm:62.9} are statements about series.

\subsection{Inputs}
\label{sec:62.2}

We use the following four statements.  The determination of $\Phi$ by multiple harmonic sums that
underlies this section is Jarossay's theorem \cite[Theorem~(i), (0.4.1)]{Jar25}.

\begin{enumerate}[label=\textup{(I\arabic*)}]
\item\label{item:(I1)} \emph{The Frobenius equation.}  There is
  $\mathrm{Li}^\dagger\in\mathcal A$, whose coefficients are rigid analytic functions on the affinoid
  $\mathcal U=\mathbb P^1\smallsetminus\{|z-1|<1\}$, with $\mathrm{Li}^\dagger(0)=1$ and
  \[
    \mathrm{Li}^\dagger(z)\cdot\mathrm{Li}(z^p)(e_0,G)=\mathrm{Li}(z)(pe_0,pe_1).
  \]
  This is \cite[(1.1.8)]{Jar25} at $N=\alpha=1$, after cancelling the factors $e^{pe_0\log z}$; it is
  \cite[Proposition~2.1.3, (2.1.4)]{Jar18}, and, after applying $\tau(p)$, \cite[Theorem~2.14]{Fur07}.
\item\label{item:(I2)} \emph{Vanishing of the remainder.}  For every composition $w$ and every $m\ge1$,
  the quantity $\rho_j$ of Proposition~\ref{prop:62.1} satisfies $m^{j+1}\rho_j\to0$ as
  $j\to\infty$ \cite[Corollary~2.1.3]{Jar25}; Jarossay's term \cite[(2.1.2)]{Jar25} is
  $m^{|w|}m^{j+1}\rho_j$.
\item\label{item:(I3)} \emph{Summability of $G$.}  For each $d$ there are positive constants
  $\kappa_d,\kappa'_d,\kappa''_d$ such that $v_p(G[w])\ge n-\kappa_d-\kappa'_d\log(n+\kappa''_d)$ for every
  word $w$ of weight $n$ and depth $d$ \cite[Corollary~4.3.2]{Jar18}.  In particular
  $\sup\{|G[w]|_p:\ w\text{ of weight }n\text{ and depth}\le d\}\to0$ as $n\to\infty$.
\item\label{item:(I4)} \emph{Furusho's comparison.}  $\Phi\circ\Phi_{\mathrm{KZ}}=\tau(p)\Phi_{\mathrm{KZ}}$ in
  $(\Pi',\circ)$; this is \cite[Theorem~2.8, (2.8)--(2.9)]{Fur07} after applying $\tau(p)$.
\end{enumerate}

Call a series $G'\in\mathcal A$ \emph{summable} if, for each $d$,
$\sup\{|G'[w]|_p:\ w\text{ of weight }n\text{ and depth}\le d\}\to0$ as $n\to\infty$; by \ref{item:(I3)},
$G$ is summable.

\subsection{The harmonic identity}
\label{sec:62.3}

\begin{proposition}\label{prop:62.1}
Let $w=(n_1,\dots,n_d)$ with $d\ge0$, let $m\ge1$, and for $i\ge0$ put
\[
  Q_i(w;m)=\bigl(G\cdot\mathbf H_m(e_0,G)\bigr)[e_0^ie_1w],
\]
where $\mathbf H_m(e_0,G)$ is $\mathbf H_m$ with $e_1$ replaced by $G$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $j\ge0$,
  \begin{equation}\label{eq:62.1}
    (-1)^dp^{|w|}H_{pm}(w)=\sum_{i=0}^jm^iQ_i(w;m)-m^{j+1}\rho_j,
  \end{equation}
  where $\rho_j=\ell^\dagger_{pm}[e_0^je_1w]+\sum\ell^\dagger_a[e_0^ju']\,\ell_b(e_0,G)[v']$, the sum
  running over the factorizations $e_1w=u'v'$ with $u',v'$ nonempty and over $a+pb=pm$, and
  $\ell^\dagger_a$ is the coefficient of $z^a$ in $\mathrm{Li}^\dagger$.
\item \textup{(H)} Assuming \ref{item:(I1)} and \ref{item:(I2)},
  \begin{equation}\label{eq:62.2}
    (-1)^dp^{|w|}H_{pm}(w)=\sum_{i\ge0}m^iQ_i(w;m),
  \end{equation}
  a convergent series.
\item $Q_i(w;m)=G[e_0^ie_1w]+\Sigma_i(w;m)$, where $\Sigma_i(w;m)$ is a polynomial, with rational
  coefficients depending on $m$, in the coefficients of $G$ on words of depth at most $d$.  So the part of
  $G$ of depth $d+1$ enters \eqref{eq:62.2} only through the linear term
  $\sum_im^iG_{d+1}[e_0^ie_1w]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Coefficients of $\mathrm{Li}$.}  Comparing coefficients of $z^n$, with
$z/(z-1)=-\sum_{k\ge1}z^k$, gives $(n-\operatorname{ad}e_0)\ell_n=-e_1\mathbf H_n$ for $n\ge1$.  On the
completed algebra $n-\operatorname{ad}e_0$ is invertible with inverse
$\sum_{s\ge0}n^{-s-1}\operatorname{ad}(e_0)^s$, and
$\operatorname{ad}(e_0)^s(X)=\sum_i\binom si e_0^iX(-e_0)^{s-i}$.  At a word ending in $e_1$ only the
term $e_0^sX$ survives.  Hence, for every word $v$ that is empty or ends in $e_1$,
\begin{equation}\label{eq:62.3}
  \ell_n[e_0^je_1v]=-n^{-j-1}\mathbf H_n[v]\qquad(n\ge1),
\end{equation}
and, by induction on the depth, $\mathbf H_n[w]=(-1)^dH_n(w)$: for $w=e_0^{n_d-1}e_1v$ with $v$ the word of
$(n_1,\dots,n_{d-1})$, $\mathbf H_n[w]=\sum_{0<k<n}\ell_k[w]=-\sum_{0<k<n}k^{-n_d}\mathbf H_k[v]$.  In
particular $\ell_n[e_0^i]=0$ for $n,i\ge1$.

(b) \emph{The two sides of \ref{item:(I1)} at the word $e_0^je_1w$ and at $z^{pm}$.}  The right side is
$p^{j+1+|w|}\ell_{pm}[e_0^je_1w]=(-1)^{d+1}m^{-j-1}p^{|w|}H_{pm}(w)$ by \eqref{eq:62.3}.  The left
side is the sum over factorizations $e_0^je_1w=uv$ and over $a+pb=pm$ of
$\ell^\dagger_a[u]\,\ell_b(e_0,G)[v]$.  By (a) and \ref{item:(I1)}, $\mathrm{Li}^\dagger[e_0^i]=0$ for
$i\ge1$, since $\mathrm{Li}(z)(pe_0,pe_1)$ and $\mathrm{Li}(z^p)(e_0,G)$ have no nonconstant pure-$e_0$
coefficient.  So $u$ is empty, or $u=e_0^ju'$ with $u'$ a nonempty prefix of $e_1w$.  The term $u=\varnothing$
is $\ell_m(e_0,G)[e_0^je_1w]$.  Substituting $e_1\mapsto G$ in (a), which commutes with
$\operatorname{ad}e_0$, gives $\ell_m(e_0,G)=-(m-\operatorname{ad}e_0)^{-1}\bigl(G\cdot\mathbf H_m(e_0,G)\bigr)$,
and since the word ends in $e_1$ this term is $-\sum_{i=0}^jm^{i-j-1}Q_i(w;m)$.  The remaining terms
($u'$ a proper nonempty prefix, and $u=e_0^je_1w$ with $v=\varnothing$, $a=pm$, $b=0$) are $\rho_j$.
Multiplying by $-m^{j+1}$ gives \eqref{eq:62.1}.

(c) Part~(2) follows from \eqref{eq:62.1} and \ref{item:(I2)}.

(d) \emph{Shape.}  $\bigl(G\cdot\mathbf H_m(e_0,G)\bigr)[e_0^ie_1w]$ is the sum, over factorizations
$e_0^ie_1w=u''v''$, of $G[u'']\cdot\mathbf H_m(e_0,G)[v'']$.  Since $G$ has no word without $e_1$,
$u''=e_0^iu'''$ with $u'''$ a nonempty prefix of $e_1w$.  The term $v''=\varnothing$ is $G[e_0^ie_1w]$.  In
every other term $v''$ is a nonempty suffix of $e_1w$, hence contains the last letter $e_1$ (if $d\ge1$) and
has depth at most $d$, and $u'''$ has depth at most $d$; and $\mathbf H_m(e_0,G)[v'']$ involves only parts of
$G$ of depth at most the depth of $v''$, with coefficients the rational numbers $\mathbf H_m[\,\cdot\,]$.
\end{proof}

For $w=(n)$ and $w=(n_1,n_2)$, Proposition~\ref{prop:62.1} reads as follows.  The depth-one part of
$G$ is $e_1$, so $G[e_0^ie_1]=\delta_{i0}$ and $G$ vanishes on the other words of depth one.  For $w=(n)$, the
only terms are $v''=\varnothing$ and $u'''=e_1$, $v''=e_0^{n-1}e_1$ (with $i=0$), the latter giving
$\mathbf H_m[e_0^{n-1}e_1]=-H_m(n)$; so
\begin{equation*}\label{eq:H1}
  p^nH_{pm}(n)=H_m(n)-\sum_{i\ge0}m^iG[e_0^ie_1e_0^{n-1}e_1].\tag{H1}
\end{equation*}
For $w=(n_1,n_2)$ the contributing factorizations of $e_0^ie_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1$ are:
$u'''=e_1$ with $i=0$, where $\mathbf H_m(e_0,G)[e_0^{n_2-1}e_1e_0^{n_1-1}e_1]$ equals
$H_m(n_1,n_2)-\sum_{r=0}^{n_2-1}H_m(n_2-r)\,G[e_0^re_1e_0^{n_1-1}e_1]$ (from the words of $\mathrm{Li}$ of
depth two, and from the words $e_0^{n_2-1-r}e_1$ of depth one with $e_1$ replaced by $G_2$);
$u'''=e_1e_0^{n_2-1}e_1e_0^c$ with $0\le c\le n_1-1$, giving
$G[e_0^ie_1e_0^{n_2-1}e_1e_0^c]\cdot(-H_m(n_1-c))$; and $v''=\varnothing$.  Hence
\begin{multline*}\label{eq:H2}
  p^{n_1+n_2}H_{pm}(n_1,n_2)=H_m(n_1,n_2)-\sum_{r=0}^{n_2-1}H_m(n_2-r)\,G[e_0^re_1e_0^{n_1-1}e_1]\\
  -\sum_{c=0}^{n_1-1}H_m(n_1-c)\sum_{i\ge0}m^iG[e_0^ie_1e_0^{n_2-1}e_1e_0^c]
  +\sum_{i\ge0}m^iG[e_0^ie_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1].\tag{H2}
\end{multline*}
Put
\begin{equation}\label{eq:62.4}
  g_i(n_1,n_2)=G_3[e_0^ie_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1].
\end{equation}
The ideal generated by $e_1$ modulo depth $\ge4$ is a nilpotent Lie algebra of class three; Frobenius acts on
its generator $e_1$ by conjugation with $\Phi$, and the depth-two coordinates of $\log\Phi$ enter the depth-three
part of this action linearly.  So \eqref{eq:H2} expresses this conjugation datum through harmonic sums.

\begin{remark}\label{rem:62.2}
Proposition~\ref{prop:62.1} is Jarossay's \cite[Proposition~2.1.2, Corollary~2.1.3, and Theorem~(i)]{Jar25},
written without his operation $\circ_{\mathrm{har}}$, and derived above so as to fix the signs.  Jarossay's
examples \cite[(2.2.1)--(2.2.2)]{Jar25} agree with \eqref{eq:H1} and \eqref{eq:H2} after each
harmonic sum is replaced by its signed version $(-1)^{\mathrm{depth}}\mathrm{har}$.  At $m=1$ the identity
\eqref{eq:62.2} is the conjecture of Akagi, Hirose and Yasuda, proved by Jarossay
\cite[(0.4.8), first line; \S2.3.1]{Jar25}; in depth one it goes back to Washington and Coleman, and in depth two
it was proved by Hirose, as Jarossay reports \cite[p.~4]{Jar25}.
\end{remark}

\subsection{Candidate points and the conjugation datum}
\label{sec:62.4}

\begin{definition}\label{def:62.3}
A \emph{model} is a point $\Psi_{\mathrm{KZ}}\in\Pi'(\mathbb Q_p)$.  Its Frobenius datum and its conjugation
datum are
\[
  \Psi=\tau(p)(\Psi_{\mathrm{KZ}})\circ\Psi_{\mathrm{KZ}}^{\circ-1},\qquad G^\Psi=\Psi^{-1}e_1\Psi .
\]
By \ref{item:(I4)} the genuine model $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}$ has $\Psi=\Phi$ and $G^\Psi=G$.  A
model is \emph{motivic} if $\Psi_{\mathrm{KZ}}$ lies in the image of $U(\mathbb Q_p)$; the motivic models are the
points $\Phi_{\mathrm{KZ}}\circ c$ with $c$ in that image, and they correspond to the comparisons $Pc$ of
Section~\ref{sec:61}.  A model is \emph{summable} if $G^\Psi$ is.  A model \emph{satisfies \textup{(H)} in
depth $\le D$} if \eqref{eq:62.2} holds, with $G^\Psi$ in place of $G$ and the series on the right convergent,
for every composition $w$ of depth at most $D$ and every $m\ge1$.  The left side of \eqref{eq:62.2} is a
rational number and does not depend on the model.
\end{definition}

\begin{theorem}\label{thm:62.4}
Assume \ref{item:(I1)}--\ref{item:(I4)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $\Psi_{\mathrm{KZ}}\mapsto G^\Psi$ is injective on $\Pi'(\mathbb Q_p)$.
\item Let $G'=e_1+(\text{depth}\ge2)$ be Lie-like and summable.  If $G'$ satisfies \eqref{eq:62.2} in depth at
  most $D$, then $G'$ and $G$ have the same parts of depth at most $D+1$.
\item A summable model satisfies \textup{(H)} in every depth if and only if $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}$.  In
  particular, among the motivic models $\Phi_{\mathrm{KZ}}\circ c$, exactly $c=1$ is summable and satisfies
  \textup{(H)} in every depth; this applies to the replacements of Theorem~\ref{thm:60.4}, to the shear of
  Theorem~\ref{thm:59.5}, to the family \eqref{eq:59.9}, and to every $c$.
\item If a model satisfies $\Psi_{\mathrm{KZ}}\equiv\Phi_{\mathrm{KZ}}$ modulo depth $\ge D$ but not modulo depth $\ge D+1$,
  then it satisfies \textup{(H)} in depth $<D$ and violates \textup{(H)} at some composition of depth exactly $D$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose $G^\Psi=G^{\Psi'}$ for two models with Frobenius data $\Psi,\Psi'$.  Then $\Psi'\Psi^{-1}$ commutes with
$e_1$.  It is group-like, so it is $\exp(\ell)$ with $\ell$ a Lie series commuting with $e_1$; the centralizer of
$e_1$ in the completed free Lie algebra is $\mathbb Q_pe_1$ (compare homogeneous components), so
$\Psi'=\exp(se_1)\Psi$.  Comparing coefficients at $e_1$, which vanish for $\Psi$ and $\Psi'$, gives $s=0$.  Now put
$y=\Psi_{\mathrm{KZ}}'^{\circ-1}\circ\Psi_{\mathrm{KZ}}$.  From $\tau(p)\Psi_{\mathrm{KZ}}\circ\Psi_{\mathrm{KZ}}^{\circ-1}
=\tau(p)\Psi'_{\mathrm{KZ}}\circ\Psi_{\mathrm{KZ}}'^{\circ-1}$ and the fact that $\tau(p)$ is an automorphism of
$(\Pi',\circ)$ we get $\tau(p)y=y$.  The logarithm of $y$ in the weight-graded pro-unipotent group $(\Pi',\circ)$ has
its part of weight $n$ multiplied by $p^n\ne1$ under $\tau(p)$, so it is $0$ and $y=1$.

(b) Induction on $D$; for $D=0$, $G'_1=e_1=G_1$.  Suppose the parts of depth at most $D$ agree and
\eqref{eq:62.2} holds for $G'$ and $G$ in depth $D$.  Let $w$ have depth $D$.  By
Proposition~\ref{prop:62.1}(3) the two instances of \eqref{eq:62.2} differ only in the linear term, so
\[
  \sum_{i\ge0}m^i(G'-G)[e_0^ie_1w]=0\qquad\text{for every integer }m\ge1.
\]
By summability the coefficients tend to $0$, so the left side is a power series converging on the closed unit
disc of $\mathbb Q_p$, with infinitely many zeros there; by Strassmann's theorem it vanishes identically, and
$(G'-G)[e_0^ie_1w]=0$ for all $i$.  Every word of depth $D+1$ ending in $e_1$ has the form $e_0^ie_1w$.  So the
part $X$ of $G'-G$ of depth $D+1$ vanishes on all words ending in $e_1$.  It is Lie-like, since the shuffle product
preserves the depth.  For a word $v$ ending in $e_1$ and $r\ge1$, $v\,e_0^{r-1}\shuffle e_0$ equals
$r\,ve_0^r$ plus words with exactly $r-1$ final letters $e_0$, so $X[ve_0^{r-1}\shuffle e_0]=0$ expresses
$rX[ve_0^r]$ through values of $X$ on words with $r-1$ final letters $e_0$; by induction on $r$, and since $X$ has
no word without $e_1$, $X=0$.

(c) "If" is Proposition~\ref{prop:62.1}(2) for $G$.  "Only if": by (b) for all $D$, $G^\Psi=G$, and by (a)
$\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}$.  A motivic model with $c\ne1$ is therefore either not summable, or summable and
in violation of \textup{(H)} in some depth.

(d) The product $\circ$ and the automorphism $\tau(p)$ respect the depth filtration, so
$\Psi\equiv\Phi$ modulo depth $\ge D$ and $G^\Psi\equiv G$ modulo depth $\ge D+1$.  A row of depth $d<D$ involves
$G^\Psi$ only in depth at most $d+1\le D$ (Proposition~\ref{prop:62.1}(3)), so \textup{(H)} holds in depth
$<D$.  Suppose it also holds at every composition of depth $D$.  Then at each such row both series in
\eqref{eq:62.2}, for $G^\Psi$ and for $G$, converge at $m=1$; so their terms tend to $0$, and by
Proposition~\ref{prop:62.1}(3) the differences $(G^\Psi-G)[e_0^ie_1w]$ of these terms tend to $0$ as
$i\to\infty$.  The argument of (b) at depth $D$, which uses only this convergence, gives $G^\Psi\equiv G$ modulo depth
$\ge D+2$.  Let $X$ be the part of depth $D$ of $\log\Psi-\log\Phi$.  Since
$G^\Psi=e^{-\log\Psi}e_1e^{\log\Psi}=e_1+[e_1,\log\Psi]+\tfrac12[[e_1,\log\Psi],\log\Psi]+\cdots$, the part of depth
$D+1$ of $G^\Psi-G$ is $[e_1,X]$, so $[e_1,X]=0$ and $X\in\mathbb Q_pe_1$.  If $D\ge2$ this gives $X=0$; if $D=1$,
$X=se_1$, and the coefficients of $\log\Psi$ and $\log\Phi$ at $e_1$ vanish because $\Psi,\Phi\in\Pi'$, so $s=0$.
Hence $\Psi\equiv\Phi$ modulo depth $\ge D+1$.  Write $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}\circ y$ with $y\equiv1$
modulo depth $\ge D$.  Then $\Psi=\Phi\circ\bigl(\Phi_{\mathrm{KZ}}\circ(\tau(p)y\circ y^{\circ-1})\circ
\Phi_{\mathrm{KZ}}^{\circ-1}\bigr)$, so $\tau(p)y\circ y^{\circ-1}\equiv1$ modulo depth $\ge D+1$.  The part of depth
$D$ of $\log y$ is then multiplied by $p^n-1\ne0$ in each weight $n$ and must vanish, so $y\equiv1$ modulo depth
$\ge D+1$, contrary to the hypothesis.
\end{proof}

The identity \eqref{eq:H2} reads the part of depth three of the conjugation datum, and by (d) with $D=2$ this is
where a change of the point in depth two is first seen.

\begin{theorem}\label{thm:62.5}
Assume \ref{item:(I1)}.  Let $G'\in\mathcal A$ be such that $G'-G$ has lowest weight $s\ge2$, and let $w$ be a word
of weight $s$.  Put $X'(z)=\mathrm{Li}(z)(pe_0,pe_1)\cdot\mathrm{Li}(z^p)(e_0,G')^{-1}\in\mathcal A[[z]]$.  Then for every
$k\ge1$,
\begin{equation}\label{eq:62.5}
  X'[w][z^{pk}]=\mathrm{Li}^\dagger[w][z^{pk}]+\frac{(G'-G)[w]}{k}.
\end{equation}
Consequently: \textup{(i)} $G$ is the only such $G'$ for which every coefficient function of $X'$ is bounded on the
open unit disc; \textup{(ii)} if $C_w$ is the supremum of the absolute values of the Taylor coefficients of
$\mathrm{Li}^\dagger[w]$ and $|X'[w][z^{p^{N+1}}]|_p\le C_w$, then $v_p((G'-G)[w])\ge N-\log_pC_w$.
\end{theorem}

\begin{proof}
By \ref{item:(I1)}, $X'=\mathrm{Li}^\dagger\cdot T(z^p)$ with $T(u)=\mathrm{Li}(u)(e_0,G)\cdot\mathrm{Li}(u)(e_0,G')^{-1}$.
In weights below $s$ the two factors of $T$ agree.  In weight $s$, $\mathrm{Li}(u)(e_0,G')-\mathrm{Li}(u)(e_0,G)$ is the
contribution of the one-letter word $e_1$, which is $\mathrm{Li}[e_1](u)\cdot(G'-G)_s=\log(1-u)(G'-G)_s$, by
\eqref{eq:62.3}.  So $T\equiv1-\log(1-u)(G'-G)_s$ modulo weight $>s$, and since $\mathrm{Li}^\dagger\equiv1$
modulo positive weight, $X'[w]=\mathrm{Li}^\dagger[w]-(G'-G)[w]\log(1-z^p)$.  The coefficient of $z^{pk}$ in
$-\log(1-z^p)$ is $1/k$.  For (i): the open unit disc lies in $\mathcal U$, so $\mathrm{Li}^\dagger[w]$ is bounded there and
its Taylor coefficients are bounded by $C_w$, which is finite because $\mathcal U$ is an affinoid; while $1/k$ is
unbounded.  For (ii) take $k=p^N$.
\end{proof}

By \ref{item:(I3)} and its counterpart for $\mathrm{Li}^\dagger$ \cite[Corollary~4.3.2]{Jar18}, $C_w$ is bounded by
$p^{-(n-\kappa_d-\kappa'_d\log(n+\kappa''_d))}$ for $w$ of weight $n$ and depth $d$.

\subsection{Weight eight}
\label{sec:62.5}

\begin{lemma}\label{lem:62.6}
Let $f(x)=\sum_{i\ge0}c_ix^i$ with $c_i\in\Cp$, $c_i\to0$, and $\lambda(k)=\min_{i\ge k}v_p(c_i)$.  Let
$x_1,\dots,x_k\in\mathbb Z_p$ be pairwise distinct and let $N(x)=\sum_{i<k}\nu_ix^i$ be the polynomial of degree
$<k$ with $N(x_s)=f(x_s)$ for all $s$.  Then $v_p(c_i-\nu_i)\ge\lambda(k)$ for every $i<k$.  If the values $f(x_s)$
are known only modulo $p^R$, the $\nu_i$ are known modulo $p^{R-V}$, where
$V=\max_s\sum_{t\ne s}v_p(x_s-x_t)$.  For the nodes $1,\dots,k$, $V\le v_p((k-1)!)<k/(p-1)$.
\end{lemma}

\begin{proof}
$N-\sum_{i<k}c_ix^i$ is the interpolant, at the same nodes, of $r(x)=\sum_{j\ge k}c_jx^j$.  The interpolant of $x^j$
is the remainder of $x^j$ on division by the monic polynomial $\prod_s(x-x_s)\in\mathbb Z_p[x]$, so it has coefficients
in $\mathbb Z_p$; hence the interpolant of $r$ has coefficients of valuation at least $\lambda(k)$.  The $s$-th
Lagrange basis polynomial is $\prod_{t\ne s}(x-x_t)$ divided by $\prod_{t\ne s}(x_s-x_t)$, which gives the second
assertion.  For the nodes $1,\dots,k$, $\prod_{t\ne s}|s-t|=(s-1)!\,(k-s)!$, which divides $(k-1)!$ with quotient
$\binom{k-1}{s-1}$, and $v_p((k-1)!)\le(k-1)/(p-1)$.
\end{proof}

For $a,b\ge1$ the Ihara bracket of $y_a$ and $y_b$ is homogeneous of depth two:
\begin{equation}\label{eq:62.6}
  \{y_a,y_b\}=[y_a,y_b]+\sum_j\Bigl(\binom bj-\binom aj\Bigr)[y_j,y_{a+b-j}],
\end{equation}
since $D_{y_a}(y_b)=\operatorname{ad}(e_0)^b[e_1,y_a]=\sum_j\binom bj[y_j,y_{a+b-j}]$, $\operatorname{ad}e_0$ being a
derivation.  In particular
\[
  \psi_8:=\{y_2,y_4\}=2[y_1,y_5]+5[y_2,y_4].
\]
For a Lie series $\xi$ of depth two write $\xi(n_1,n_2)=\xi[e_0^{n_2-1}e_1e_0^{n_1-1}e_1]$.  The coefficient of
$e_0^Ae_1e_0^Be_1$ in $[y_i,y_j]$ ($i+j=A+B$) is $(-1)^{i-A}\binom iA$ (if $A\le i$) minus $(-1)^{j-A}\binom jA$
(if $A\le j$), which gives
\begin{equation}\label{eq:62.7}
  \bigl(\psi_8(n_1,8-n_1)\bigr)_{n_1=1,\dots,7}=(0,-2,5,0,-5,2,0).
\end{equation}
Let $\hat\sigma_8$ be the image of $[\sigma_3,\sigma_5]$; since $\hat\sigma_3\equiv y_2$ and $\hat\sigma_5\equiv y_4$
modulo depth $\ge2$ and the Ihara bracket respects the depth filtration, $\hat\sigma_8\equiv\psi_8$ modulo depth $\ge3$.
For $\delta\in\mathbb Q_p$ let $M_\delta$ be the model $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}\circ\exp_\circ(\delta\hat\sigma_8)$,
and put $\varepsilon=(p^8-1)\delta$.  For $j+n_1+n_2=8$ put
\[
  \kappa_j(n_1,n_2)=[e_1,\psi_8][e_0^je_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1].
\]

\begin{theorem}\label{thm:62.7}
Assume \ref{item:(I1)}--\ref{item:(I4)}, and for part~\textup{(i)} also \ref{item:(Y1)} and \ref{item:(Y2)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Comparison with Section~\ref{sec:60}.)}  In the representation of
  Remark~\ref{rem:60.1}, the model $M_\delta$ corresponds to $U(a,b,z+\delta)$, that is, to the replacement
  $\psi_q$ of Theorem~\ref{thm:60.4} with $q=(1-p^{-8})\delta$; thus $\varepsilon=p^8q$.  In $M_\delta$ the
  depth-one values are unchanged, and for $n_1+n_2=8$ the value $\zeta_p(n_1,n_2)$ moves by $\delta\,\psi_8(n_1,n_2)$.  In
  particular $\zeta_p(3,5)-\zeta_p(5,3)$ moves by $10\delta$, while $\zeta_p(3)\zeta_p(5)$ and every sum
  $\zeta_p(a,b)+\zeta_p(b,a)$ do not move.
\item \textup{(The conjugation datum.)}  $G^\Psi$ has the same parts of depth at most two as $G$, and
  $G^\Psi_3=G_3+\varepsilon\,[e_1,\psi_8]$, exactly, in all weights.
\item \textup{(The residual.)}  For all $n_1,n_2,m\ge1$, the right side of \eqref{eq:H2} computed in $M_\delta$
  minus its left side equals $\varepsilon\,m^{8-n_1-n_2}\kappa_{8-n_1-n_2}(n_1,n_2)$ if $n_1+n_2\le8$, and $0$ if
  $n_1+n_2>8$.  On the rows of weight $8$ ($j=0$) all $\kappa_0$ vanish; on the rows of weight $7$ ($j=1$),
  $(\kappa_1(n_1,7-n_1))_{n_1=1,\dots,6}=(-2,0,20,-20,0,2)$.
\item \textup{(One rational number.)}  $M_\delta$ satisfies \eqref{eq:H2} at $(n_1,n_2)=(1,6)$ and $m=1$ modulo
  $p^R$ if and only if $v_p(\delta)\ge R$, if and only if $v_p(q)\ge R-8$.  The identity in question is
  $p^7H_p(1,6)=\sum_{i\ge0}g_i(1,6)$, whose left side is one rational number.  The rows $(3,4)$ and $(4,3)$ give the
  same with $R$ replaced by $R-v_p(20)$.  Every row of weight $8$, at every $m$, is satisfied by every $M_\delta$.
\item \textup{(All higher weights free.)}  Let $\Psi_{\mathrm{KZ}}$ be a summable model with the genuine depth-one part,
  fix a row $(n_1,n_2)$, and put $\Delta_i=(G^\Psi_3-G_3)[e_0^ie_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1]$.  If the model satisfies
  \eqref{eq:H2} at that row and at $k$ distinct positive integers $m_1,\dots,m_k$ modulo $p^R$, then for every $i<k$
  \[
    v_p(\Delta_i)\ge\min\Bigl(R-V,\ \min_{i'\ge k}v_p(\Delta_{i'})\Bigr),
  \]
  with $V$ as in Lemma~\ref{lem:62.6} \textup{(}$V=0$ if the nodes are distinct modulo $p$\textup{)}.  In
  particular, if $\Delta_i=0$ for every $i\ge k$, then $v_p(\Delta_i)\ge R-V$ for all $i$.
\end{enumerate}
\end{theorem}

\begin{proof}
(ii) Write $s=\hat\sigma_8=\psi_8+(\text{depth}\ge3)$, homogeneous of weight $8$.  By \ref{item:(I4)} and
Definition~\ref{def:62.3},
\[
  \Psi=\tau(p)\Phi_{\mathrm{KZ}}\circ\exp_\circ(p^8\delta s)\circ\exp_\circ(-\delta s)\circ\Phi_{\mathrm{KZ}}^{\circ-1}
  =\Phi\circ\bigl[\Phi_{\mathrm{KZ}}\circ\exp_\circ(\varepsilon s)\circ\Phi_{\mathrm{KZ}}^{\circ-1}\bigr]
  =\Phi\circ\exp_\circ(\varepsilon s'),
\]
where $s'$ is the conjugate of $s$ by $\Phi_{\mathrm{KZ}}$ in $(\Pi',\circ)$.  The product $\circ$, its exponential and
conjugation respect the depth filtration, and conjugation by $\Phi_{\mathrm{KZ}}$ in $(\Pi',\circ)$ changes an element of depth
two only in depth $\ge3$, because the Ihara bracket of an element of depth $\ge1$ with an element of depth two has depth
$\ge3$; so $s'\equiv s\equiv\psi_8$ and $\exp_\circ(\varepsilon s')\equiv1+\varepsilon\psi_8$ modulo depth $\ge3$.  In
$g\circ f=g\cdot f(e_0,g^{-1}e_1g)$ with $g=\Phi\equiv1$ modulo depth $\ge1$ and $g^{-1}e_1g\equiv e_1$ modulo depth
$\ge2$, this gives $\Psi\equiv\Phi+\varepsilon\psi_8$ modulo depth $\ge3$.  So $\log\Psi$ and $\log\Phi$ have the same
depth-one part $\Omega_1$, and depth-two parts differing by $\varepsilon\psi_8$.  Since
$G^\Psi=e_1+[e_1,\log\Psi]+\tfrac12[[e_1,\log\Psi],\log\Psi]+\cdots$, the parts of depth at most two agree, and the
depth-three parts differ by $\varepsilon[e_1,\psi_8]$.

(i) The same computation without $\tau(p)$ gives $\Psi_{\mathrm{KZ}}\equiv\Phi_{\mathrm{KZ}}+\delta\psi_8$ modulo depth
$\ge3$, which is the statement about the values, with \eqref{eq:62.7}; the sums
$\zeta_p(a,b)+\zeta_p(b,a)$ do not move because $\psi_8(n_1,n_2)+\psi_8(n_2,n_1)=0$.  The path coordinate is a
homomorphism from $U(\mathbb Q_p)$ to $(\Pi',\circ)$ whose differential carries $[\sigma_3,\sigma_5]$ to $\hat\sigma_8$
(with the normalization of Section~\ref{sec:61} the generators change sign, which does not affect the bracket).
So $M_\delta$ is the path coordinate of $P\exp(\delta[\sigma_3,\sigma_5])$, which in the representation of
Remark~\ref{rem:60.1} acts by $U(a,b,z)\exp(\delta E_{13})=U(a,b,z+\delta)$.  By \eqref{eq:60.9} this is
$\psi_q$ with $q=(1-d_8)\delta$, and $\varepsilon=p^8(1-p^{-8})\delta=p^8q$.

(iii) By (ii) and Proposition~\ref{prop:62.1}(3), the right sides of \eqref{eq:H2} for $M_\delta$ and for
the genuine point differ by $\sum_im^i\varepsilon[e_1,\psi_8][e_0^ie_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1]$, and the genuine point
satisfies \eqref{eq:H2} exactly.  Since $[e_1,\psi_8]$ is homogeneous of weight $9$, only $i=8-n_1-n_2$ contributes.
The vanishing of $\kappa_0$ and the values of $\kappa_1$ are Theorem~\ref{thm:62.9}(1) and~(2) applied to the
antisymmetric vector \eqref{eq:62.7}.

(iv) The genuine point satisfies \eqref{eq:H2} exactly, so $M_\delta$ satisfies it modulo $p^R$ if and only if the
residual $\kappa_1(1,6)\varepsilon=-2\varepsilon$ has valuation at least $R$; and $v_p(2(p^8-1))=0$ for odd $p$.  At $m=1$
all harmonic sums $H_1(\cdot)$ of positive depth vanish, which gives the displayed identity.  Since
$\delta=p^8q/(p^8-1)$, $v_p(\delta)=v_p(q)+8$.  The rows $(3,4)$ and $(4,3)$ carry $\kappa_1=\pm20$.  The rows of weight
$8$ have $\kappa_0=0$.

(v) By Proposition~\ref{prop:62.1}(3), the residual at the node $m$ is $D(m)=\sum_im^i\Delta_i$, a power series
whose coefficients tend to $0$ by summability.  By Lemma~\ref{lem:62.6}, its interpolant at the nodes has
coefficients of valuation at least $R-V$, and these differ from the $\Delta_i$, $i<k$, by elements of valuation at
least $\min_{i'\ge k}v_p(\Delta_{i'})$.
\end{proof}

\begin{remark}\label{rem:62.8}
The remaining rows of the residual in Theorem~\ref{thm:62.7}(iii) are, for $j\ge1$, given by
$\kappa_j(n_1,n_2)=-\psi_8[e_0^je_1e_0^{n_2-1}e_1e_0^{n_1-1}]$, since $e_1\psi_8$ contributes only to words beginning
with $e_1$.  A direct computation with noncommutative polynomials gives, for $n_1=1,\dots,n_1+n_2-1$,
\[
  \begin{array}{ll}
  \text{weight }6:&5,\ -20,\ 0,\ 20,\ -5;\\
  \text{weight }5:&0,\ 20,\ -20,\ 0;\\
  \text{weight }4:&-5,\ 0,\ 5;\\
  \text{weight }3:&2,\ -2;\\
  \text{weight }2:&0.
  \end{array}
\]
For $n_1=1$ the entries are $-\psi_8(n_2,j+1)$ and can be read off from \eqref{eq:62.7}; for instance
$\kappa_2(1,5)=-\psi_8(5,3)=5$.  In general, with $\psi_8=2[y_1,y_5]+5[y_2,y_4]$ and
$y_k=\sum_a(-1)^a\binom ka\,e_0^{k-a}e_1e_0^a$, each entry is a short hand computation; the table is also reproduced by the
ancillary scripts of this paper.
\end{remark}

The valuations in Theorem~\ref{thm:62.7}(iv) refer to the normalization of the block in
Remark~\ref{rem:60.1}, in which $[\sigma_3,\sigma_5]$ acts by $E_{13}$; if it acted by $\lambda E_{13}$ with
$\lambda\in\mathbb Q^\times$, they would shift by $v_p(\lambda)$.  In Theorem~\ref{thm:62.7}(iv) the other terms of the identity, namely the $g_i(1,6)$ with $i\ne1$ and the part
of $g_1(1,6)$ not along $\psi_8$, are those of the genuine point in every model $M_\delta$; the statement is one about the
one-parameter family $M_\delta$.  With all weights free, part~(v) and Lemma~\ref{lem:62.6} give the corresponding
statement from rational data at $k$ nodes: in the unweighted normalization, the $k$ rational numbers $H_{pm}(1,6)$,
$m=1,\dots,k$, known modulo $p^R$, together with the depth-one values, determine the coefficients $\Delta_i$, $i<k$,
modulo $p^{\min(R-V,\,\min_{i'\ge k}v_p(\Delta_{i'}))}$.

\subsection{Depth two in every even weight}
\label{sec:62.6}

\begin{theorem}\label{thm:62.9}
Let $W\ge4$ be even and let $\xi$ be a Lie series, homogeneous of weight $W$ and depth two.  Put $f(a)=\xi(a,W-a)$ for
$1\le a\le W-1$, and, for the change $G\mapsto G+[e_1,\xi]$ of the conjugation datum,
\begin{align*}
  \kappa_0(n_1,n_2)&=[e_1,\xi][e_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1]&&(n_1+n_2=W),\\
  \kappa_1(n_1,n_2)&=[e_1,\xi][e_0e_1e_0^{n_2-1}e_1e_0^{n_1-1}e_1]&&(n_1+n_2=W-1).
\end{align*}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\kappa_0(n_1,n_2)=\xi(n_1,n_2)+\xi(n_2,n_1)$.  So the rows of weight $W$ see exactly the symmetric part of $f$, and
  are blind to $\xi$ if and only if $f(W-a)=-f(a)$ for all $a$.
\item $\kappa_1(n_1,n_2)=-\bigl(n_1\,\xi(n_2,n_1+1)+n_2\,\xi(n_2+1,n_1)\bigr)$; with $a=n_2$,
  $\kappa_1=-\bigl((W-1-a)f(a)+af(a+1)\bigr)$ for $1\le a\le W-2$.
\item If $f$ is antisymmetric and $v_p(\kappa_1(n_1,n_2))\ge R$ for all rows of weight $W-1$, then
  $v_p(f(a))\ge R-\lfloor\log_p(W-2)\rfloor$ for all $a$.  In particular $\xi\mapsto\kappa_1$ is injective on
  antisymmetric directions, and the loss is $0$ for $W\le p+1$.  Without antisymmetry, $\kappa_0$ and $\kappa_1$ together
  determine $f$ with the same loss.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $[e_1,\xi]=e_1\xi-\xi e_1$.  At the word $e_1u$, $u=e_0^{n_2-1}e_1e_0^{n_1-1}e_1$, the first term gives
$\xi[u]=\xi(n_1,n_2)$ and the second gives $-\xi[e_1e_0^{n_2-1}e_1e_0^{n_1-1}]$.  A Lie series satisfies
$\xi[v]=(-1)^{|v|+1}\xi[\overline v]$, where $\overline v$ is the reversed word, because the antipode sends a word $v$ to
$(-1)^{|v|}\overline v$ and sends $\xi$ to $-\xi$.  Here $|v|=W$ is even, so the second term is
$+\xi[e_0^{n_1-1}e_1e_0^{n_2-1}e_1]=\xi(n_2,n_1)$.

(2) At the word $e_0e_1u$ only $-\xi e_1$ contributes:
$\kappa_1=-\xi[e_0e_1e_0^{n_2-1}e_1e_0^{n_1-1}]=-(-1)^{W+1}\xi[ve_0]=\xi[ve_0]$, with
$v=e_0^{n_1-1}e_1e_0^{n_2-1}e_1$.  The series $\xi$ vanishes on
$v\shuffle e_0=n_1\,e_0^{n_1}e_1e_0^{n_2-1}e_1+n_2\,e_0^{n_1-1}e_1e_0^{n_2}e_1+ve_0$, which gives the formula; and
$\xi(n_2,n_1+1)=f(a)$, $\xi(n_2+1,n_1)=f(a+1)$ for $a=n_2$, since $n_1+1=W-a$.

(3) Put $N=W-2$ and $\kappa(a)=(N+1-a)f(a)+af(a+1)=-\kappa_1$.  The homogeneous equation $\kappa=0$ has the solution
$f_{\mathrm{hom}}(a)=(-1)^{a-1}\binom N{a-1}$, because $a\binom Na=(N+1-a)\binom N{a-1}$.  Writing
$f=f_{\mathrm{hom}}\cdot c$ gives $\kappa(a)=af_{\mathrm{hom}}(a+1)\bigl(c(a+1)-c(a)\bigr)$, so
\[
  f(a)=f_{\mathrm{hom}}(a)\Bigl(c+\sum_{b=1}^{a-1}\frac{\kappa(b)}{b\,f_{\mathrm{hom}}(b+1)}\Bigr),
\]
and $f_{\mathrm{hom}}(a)/(bf_{\mathrm{hom}}(b+1))=\pm\binom N{a-1}/(b\binom Nb)$.  By Kummer's theorem,
$v_p\binom Nb$ is the number of carries in the base-$p$ addition of $b$ and $N-b$; no carry occurs in the digits below
$v_p(b)$, where $b$ has digit zero, and none out of the top digit, of index $\lfloor\log_pN\rfloor$; so
$v_p(b\binom Nb)\le\lfloor\log_pN\rfloor$.  Hence every coefficient of a $\kappa(b)$ in the formula has valuation at least
$-\lfloor\log_pN\rfloor$.  Since $W$ is even, $f_{\mathrm{hom}}(W-a)=f_{\mathrm{hom}}(a)$, and
$f_{\mathrm{hom}}(1)=f_{\mathrm{hom}}(W-1)=1$; so antisymmetry at $a=1$ gives
$2c=-\sum_{b=1}^N\kappa(b)/(bf_{\mathrm{hom}}(b+1))$, again with loss at most $\lfloor\log_pN\rfloor$, as $p$ is odd.  So
$\kappa\equiv0$ modulo $p^R$ forces $f\equiv0$ modulo $p^{R-\lfloor\log_pN\rfloor}$.  For $W\le p+1$, $N<p$ and the loss is
$0$.  Without antisymmetry, $c$ is fixed instead by $f(1)+f(W-1)=\kappa_0(1,W-1)$.
\end{proof}

\begin{remark}\label{rem:62.10}
For $W=8,10,12,14,16$ the largest elementary divisor of the integer matrix $f\mapsto\kappa_1$ on the lattice of
antisymmetric integer vectors $f$ is $60,840,2520,27720,360360$, that is $\operatorname{lcm}(1,\dots,W-2)$; so in this
range the bound $\lfloor\log_p(W-2)\rfloor$ of Theorem~\ref{thm:62.9}(3) is attained on that lattice for every
odd $p$.  This is a computation (a Smith normal form, given in the ancillary scripts of this paper).  The lattice is
that of all antisymmetric integer vectors $f$, not the lattice spanned by integral Lie elements of depth two.
\end{remark}

\begin{corollary}\label{cor:62.11}
Assume \ref{item:(I1)}--\ref{item:(I4)}.  Let $W\ge4$ be even, let $k\ge2$, and let $\Psi_{\mathrm{KZ}}$ be a summable model that
agrees with $\Phi_{\mathrm{KZ}}$ in depth one and differs from it in depth two by an antisymmetric $\xi$ of weight $W$ (for
example $\psi_8$, by \eqref{eq:62.7}), and arbitrarily in weights above $W$; in depth at least three it may differ arbitrarily in every weight.  If the rows of weight $W-1$ hold
modulo $p^R$ at the nodes $m=1,\dots,k$, then
\[
  v_p\bigl(\varepsilon_Wf(a)\bigr)\ge\min\bigl(R-k/(p-1),\ \mathrm{tail}\bigr)-\lfloor\log_p(W-2)\rfloor,
\]
where $\varepsilon_W=p^W-1$, $f(a)=\xi(a,W-a)$, and $\mathrm{tail}$ is the infimum, possibly $+\infty$, of the valuations of the
coefficients of the displacement of the model, in depth two, in the weights above $W+k-2$.  Since $\varepsilon_W$ is a $p$-adic
unit, this is a bound for $v_p(f(a))$.
\end{corollary}

\begin{proof}
Write $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}\circ y$; then $y-1$ has depth at least two, and its part of depth two is the displacement,
equal to $\xi$ in weight $W$, since $\Psi_{\mathrm{KZ}}=\Phi_{\mathrm{KZ}}\cdot y(e_0,\Phi_{\mathrm{KZ}}^{-1}e_1\Phi_{\mathrm{KZ}})\equiv\Phi_{\mathrm{KZ}}+(y-1)$
modulo depth $\ge3$, $\Phi_{\mathrm{KZ}}-1$ having depth at least one.  The part of depth two of $y-1$ equals that of $\log y$, since $(y-1)^2$ has depth at least four; so
the displacement is a Lie series, and in particular $\xi$ is one, as Theorem~\ref{thm:62.9} requires.  As in the proof of
Theorem~\ref{thm:62.7}(ii), by \ref{item:(I4)},
$\Psi=\Phi\circ\bigl(\Phi_{\mathrm{KZ}}\circ(\tau(p)y\circ y^{\circ-1})\circ\Phi_{\mathrm{KZ}}^{\circ-1}\bigr)$.  The product $\circ$ is
additive modulo depth $\ge3$ on elements congruent to $1$ modulo depth $\ge2$, since $g^{-1}e_1g\equiv e_1$ modulo depth $\ge3$ for such
$g$; so $\tau(p)y\circ y^{\circ-1}\equiv1+(\tau(p)-1)(y-1)$ modulo depth $\ge3$.  Conjugation by $\Phi_{\mathrm{KZ}}$ in $(\Pi',\circ)$
changes an element of depth two only in depth $\ge3$, because the Ihara bracket of an element of depth $\ge1$ with an element of depth
two has depth $\ge3$.  So $\log\Psi-\log\Phi$ has, in depth two, the part $(p^{W'}-1)$ times the displacement in each weight $W'$, and
the depth-three part of $G^\Psi-G$ is the bracket of $e_1$ with it.
On a row of weight $W-1$ the contribution of weight $W'$ enters at the index $i=W'-W+1$; the index $i=1$ carries
$\varepsilon_W\kappa_1(n_1,n_2)$, with $\kappa_1$ computed for $\xi$, and the indices $i\ge k$ carry the weights
$W'\ge W+k-1$, whose contributions have valuation at least $\mathrm{tail}$, the integer coefficients of $[e_1,\cdot\,]$ and the
unit $p^{W'}-1$ not lowering it.  The indices $i=2,\dots,k-1$ need no control, since Theorem~\ref{thm:62.7}(v)
interpolates them together with $i=1$; here $k\ge2$ is used.  By Theorem~\ref{thm:62.7}(v) with the nodes $1,\dots,k$, for
which $V<k/(p-1)$ by Lemma~\ref{lem:62.6}, $v_p(\varepsilon_W\kappa_1(n_1,n_2))\ge\min(R-k/(p-1),\mathrm{tail})$ on every row
of weight $W-1$.  Theorem~\ref{thm:62.9}(3), applied to the antisymmetric vector $\varepsilon_Wf$, gives the bound.
\end{proof}

For the motivic direction $\psi_8$ the vector $\kappa_1$ is $(-2,0,20,-20,0,2)$, of content $2$.  For the depth-two part of
$\{y_2,y_6\}$ at $W=10$ the values $f(1),\dots,f(9)$ are $(0,-4,14,-14,0,14,-14,4,0)$, and
Theorem~\ref{thm:62.9}(2) gives the vector $\kappa_1=(-4,0,42,-70,70,-42,0,4)$, for $n_1=1,\dots,8$, also of content $2$; so
for odd $p$ the offset in these two weights is $0$.

\begin{proposition}\label{prop:62.12}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\{y_2,y_8\}=3\{y_4,y_6\}$.
\item Consequently $s'=\{\sigma_3,\sigma_9\}-3\{\sigma_5,\sigma_7\}$, a nonzero element of $\operatorname{Lie}U$ of weight
  $12$ in the class-two part, has image in $\operatorname{Lie}\Pi'$ of depth at least three.  The models
  $\Phi_{\mathrm{KZ}}\circ\exp_\circ(\delta s')$ satisfy every identity \eqref{eq:H2}, in every weight and at every node,
  exactly.
\item These models are detected in depth $D$, the least depth of a nonzero component of the image of $s'$: by
  Theorem~\ref{thm:62.4}(d) they satisfy \textup{(H)} in depth $<D$ and violate it at some composition of depth
  $D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \eqref{eq:62.6}, in the basis $[y_i,y_{10-i}]$, $0\le i\le4$, of the part of weight $12$ and depth two
of the free Lie algebra on $y_0,y_1,\dots$ (which the $y_k$ generate freely, by Lazard elimination),
\begin{align*}
  \{y_2,y_8\}&=6[y_1,y_9]+27[y_2,y_8]+48[y_3,y_7]+42[y_4,y_6],\\
  \{y_4,y_6\}&=2[y_1,y_9]+9[y_2,y_8]+16[y_3,y_7]+14[y_4,y_6].
\end{align*}
For instance $\sum_j\binom8j[y_j,y_{10-j}]=[y_0,y_{10}]+8[y_1,y_9]+27[y_2,y_8]+48[y_3,y_7]+42[y_4,y_6]$, after
$[y_j,y_{10-j}]=-[y_{10-j},y_j]$ and $[y_5,y_5]=0$, and $\sum_j\binom2j[y_j,y_{10-j}]=[y_0,y_{10}]+2[y_1,y_9]+[y_2,y_8]$.
Both brackets are homogeneous of depth two.  This is the period-polynomial relation attached to the cusp form
$\Delta$, found by Ihara and Takao \cite[(1.7)]{Bro13dg}; see also \cite{Sch06,GKZ06}.

(b) $\operatorname{Lie}U$ is free, so $s'\ne0$, and it lies in the class-two part.  Its image is congruent modulo depth
$\ge3$ to $\{y_2,y_8\}-3\{y_4,y_6\}=0$.  As in Theorem~\ref{thm:62.7}(ii), $\Psi\equiv\Phi$ modulo depth
$\ge3$, so $G^\Psi\equiv G$ modulo depth $\ge4$, while \eqref{eq:H2} involves the conjugation datum only in depth at
most three (Proposition~\ref{prop:62.1}(3)).

(c) is Theorem~\ref{thm:62.4}(d).
\end{proof}

\begin{remark}\label{rem:62.13}
Assume \ref{item:(I2')} (stated in \S\ref{sec:63.5}) for $\sigma_3,\sigma_5,\sigma_7,\sigma_9$.  If $A$ and $B$ have no component of depth zero, the
component of depth $d$ of $\{A,B\}$ involves only the components of depth less than $d$ of $A$ and $B$, since $[\,\cdot\,,\cdot\,]$,
$D_A$ and $D_B$ add depths.  In each of the weights $3,5,7,9$ the Lie elements of depth at most three that satisfy the
linearized stuffle relations of the double shuffle Lie algebra that pair the element with a stuffle product $u\ast v$ of
words with $\operatorname{depth}u+\operatorname{depth}v\le3$ (these involve only coefficients of depth at most three) form a space
of dimension one; this is an exact linear computation, and at weight $3$ it holds already without the one relation that
involves a regularization term.  So the components of
depth at most three of $\hat\sigma_3,\dots,\hat\sigma_9$ are determined by \ref{item:(I2')} and the normalization of their
depth-one parts, and with them the components of depth at most four of the image of $s'$.  An exact computation from these gives
$D=4$ in Proposition~\ref{prop:62.12}(c): the image of $s'$ has zero components in depths one, two and three, and its
component in depth four is $\tfrac{691}{144}\,\mathfrak e_{12}$, where $\mathfrak e_{12}$ is a Lie element whose coefficients on the words in
$e_0,e_1$ are coprime integers.  For instance its coefficient at $e_0^7e_1e_0e_1^3$, the word of the composition $(1,1,2,8)$,
is $-691/144$, and at the word of $(2,2,4,4)$ it is $691/18$.  This content does not depend on the sign conventions: the
automorphism $e_1\mapsto-e_1$ commutes with the Ihara bracket, multiplies the component of depth $d$ by $(-1)^d$ and changes the
sign of each normalized generator, so it leaves the component of depth four of a bracket of two generators unchanged; and the
reversal of words multiplies a Lie element of weight $n$ by $(-1)^{n+1}$.  Another exact computation gives, in weights
$8,10,12,14,16$, the ranks $1,1,1,2,2$ for the parts of depth two of the brackets $\{y_{2a},y_{2b}\}$ with $2a+2b+2$ equal to the
weight and $1\le a<b$.  Both computations are given in the ancillary scripts of this paper.
\end{remark}

\subsection{The even values and the weight-eight interface}
\label{sec:62.7}

\begin{proposition}\label{prop:62.14}
Assume \ref{item:(I1)}--\ref{item:(I3)}.  The identity \eqref{eq:H1} at the nodes $m=p^N$, $N\ge1$, implies
$\zeta_{p,1}(n)=0$ for every even $n\ge2$.
\end{proposition}

\begin{proof}
Write $\log\Phi=\Omega$ and $\Omega_1=\sum_kc_ky_k$ for its depth-one part; since products in $\exp\Omega$ have depth at
least two, $c_k=\Phi[e_0^ke_1]=-\zeta_{p,1}(k+1)$.  The depth-two part of $G$ is $[e_1,\Omega_1]$, and
\[
  G[e_1e_0^{n-1}e_1]=\Omega_1[e_0^{n-1}e_1]-\Omega_1[e_1e_0^{n-1}]=c_{n-1}\bigl(1-(-1)^{n-1}\bigr)
  =-\bigl(1+(-1)^n\bigr)\zeta_{p,1}(n),
\]
since $y_k[e_1e_0^k]=(-1)^k$.  The left side of \eqref{eq:H1} minus $H_m(n)$ is, for $m=p^N$,
$p^nH_{p^{N+1}}(n)-H_{p^N}(n)=p^nS_N$ with $S_N=\sum_{0<k<p^{N+1},\,p\nmid k}k^{-n}$.  Modulo $p^{N+1}$, $S_N$ is the sum of
$x^{-n}$ over $(\mathbb Z/p^{N+1})^\times$; for a generator $g$ of this cyclic group, $(g^{-n}-1)S_N\equiv0$, and
$v_p(g^n-1)\le1+v_p(n)$ (it is $0$ if $(p-1)\nmid n$, and $1+v_p(n)$ otherwise), so $v_p(S_N)\ge N-v_p(n)$.  As
$N\to\infty$ the left side of \eqref{eq:H1} minus $H_m(n)$ tends to $0$; the terms $i\ge1$ on the right tend to $0$,
since their coefficients are bounded by \ref{item:(I3)} and $|m^i|_p=p^{-Ni}$; so the term $i=0$ vanishes, that is
$(1+(-1)^n)\zeta_{p,1}(n)=0$.
\end{proof}

The vanishing of $\zeta_{p,1}(n)$ for even $n$ is classical: by \eqref{eq:58.1} it is the vanishing of
$L_p(s,\chi)$ for the odd character $\chi=\omega^{1-n}$; Proposition~\ref{prop:62.14} recovers it from the harmonic
identity.

\begin{proposition}\label{prop:62.15}
Assume \ref{item:(I1)}--\ref{item:(I3)}.  For integers $m\ge1$ put
\[
  F(m)=p^7H_{pm}(1,6)-H_m(1,6)+H_m(1)\bigl(H_m(6)-p^6H_{pm}(6)\bigr)+H_m(4)\,\zeta_{p,1}(3)+H_m(2)\,\zeta_{p,1}(5).
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $F(m)=\sum_{i\ge0}g_i(1,6)\,m^i$.  So $F$ is the restriction to the positive integers of a $p$-adic analytic function
  on the closed unit disc, and $F(m)\in\mathbb Q+\mathbb Q\,\zeta_{p,1}(3)+\mathbb Q\,\zeta_{p,1}(5)$ for every positive
  integer $m$, with explicit rational coefficients.
\item $F(0)=g_0(1,6)=\zeta_{p,1}(1,6)-\zeta_{p,1}(6,1)$, and
  \[
    F'(0)=g_1(1,6)=-\zeta_{p,1}(6,2)-6\,\zeta_{p,1}(7,1)=:\mathfrak z .
  \]
  In the models $M_\delta$ of Theorem~\ref{thm:62.7}, $\mathfrak z$ moves by $-2\varepsilon$.
\item $\mathfrak z=\lim_{N\to\infty}\bigl(F(p^N)-F(0)\bigr)/p^N$.
\item Let $\Lambda_k$ be the coefficient of $x$ in the interpolation polynomial of $F$ at the nodes $1,\dots,k$.  Then
  $\Lambda_k\in\mathbb Q+\mathbb Q\zeta_{p,1}(3)+\mathbb Q\zeta_{p,1}(5)$ and
  $v_p(\mathfrak z-\Lambda_k)\ge\min_{i\ge k}v_p(g_i(1,6))$, which tends to infinity with $k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take \eqref{eq:H2} at $(n_1,n_2)=(1,6)$.  With $G_2=[e_1,\Omega_1]$ as in the proof of
Proposition~\ref{prop:62.14}, $G[e_0^re_1e_1]=-\Omega_1[e_0^re_1]=\zeta_{p,1}(r+1)$ for $r\ge1$ (only $-\Omega_1e_1$
contributes, as the word begins with $e_0$), and $G[e_1e_1]=\Omega_1[e_1]-\Omega_1[e_1]=0$.  So the first sum in
\eqref{eq:H2} is $\sum_{r=1}^5H_m(6-r)\zeta_{p,1}(r+1)=H_m(4)\zeta_{p,1}(3)+H_m(2)\zeta_{p,1}(5)$, by
Proposition~\ref{prop:62.14}.  The second sum has only $c=0$, and is
$H_m(1)\sum_im^iG[e_0^ie_1e_0^5e_1]=H_m(1)\bigl(H_m(6)-p^6H_{pm}(6)\bigr)$ by \eqref{eq:H1}.  Rearranging gives
$F(m)=\sum_im^ig_i(1,6)$.  Convergence on the closed disc is \ref{item:(I3)}.

(2) Expand $G=\Phi^{-1}e_1\Phi$ at the words, one term for each letter $e_1$, using $\Phi^{-1}[v]=(-1)^{|v|}\Phi[\overline v]$
and $\Phi[e_0]=\Phi[e_1]=0$.  At $e_1e_0^5e_1e_1$ the three positions give $\Phi[e_0^5e_1e_1]$, $0$ and
$-\Phi[e_1e_0^5e_1]$, that is $\zeta_{p,1}(1,6)-\zeta_{p,1}(6,1)$.  At $e_0e_1e_0^5e_1e_1$ only the last position contributes,
giving $\Phi[e_1e_0^5e_1e_0]$; the shuffle relation $\Phi[e_1e_0^5e_1\shuffle e_0]=\Phi[e_1e_0^5e_1]\Phi[e_0]=0$, with
$e_1e_0^5e_1\shuffle e_0=e_0e_1e_0^5e_1+6\,e_1e_0^6e_1+e_1e_0^5e_1e_0$, gives
$\Phi[e_1e_0^5e_1e_0]=-\Phi[e_0e_1e_0^5e_1]-6\Phi[e_1e_0^6e_1]=-\zeta_{p,1}(6,2)-6\zeta_{p,1}(7,1)$.  The displacement is
$\kappa_1(1,6)\varepsilon=-2\varepsilon$ by Theorem~\ref{thm:62.7}(iii).

(3) is the derivative at $0$ of a convergent power series, along $m=p^N\to0$.  (4) is Lemma~\ref{lem:62.6}; the
interpolation coefficients are rational combinations of the values $F(1),\dots,F(k)$.
\end{proof}

\begin{corollary}\label{cor:62.16}
Assume \ref{item:(I4)} and the inputs \ref{item:(Y1)}, \ref{item:(Y2)} of Remark~\ref{rem:60.1}.  The number $\mathfrak z$ of Proposition~\ref{prop:62.15}\textup{(2)} satisfies
\[
  \mathfrak z=-\tfrac25\,\zeta_{p,1}(3,5)-4\,\zeta_{p,1}(3)\,\zeta_{p,1}(5).
\]
\end{corollary}

\begin{proof}
The point $\Phi$ lies in the image of $U(\mathbb Q_p)$ (Section~\ref{sec:62.1}), say $\Phi=\Phi(P')$ with
$\log P'=a'\sigma_3+b'\sigma_5+c'_7\sigma_7+(z'-a'b'/2)[\sigma_3,\sigma_5]$ in degrees at most eight, in the normalization of
Section~\ref{sec:61.1}.  As in the proof of Proposition~\ref{prop:61.3}, the weight-eight part of $\Phi(P')$ is
$z'(fg+D_fg)+(a'b'-z')(gf+D_gf)$, and at words of geometric depth two only the depth-one parts
\eqref{eq:61.8} enter.  At $yx^6y$ the four terms $fg$, $D_fg$, $gf$, $D_gf$ have coefficients $1,0,1,0$ (for
instance $fg$ gives $[yx^2]f\cdot[x^4y]g=1$), and at $xyx^5y$ they have coefficients $-2,0,-4,0$.  By \eqref{eq:61.2} and $\zeta_{p,1}(w)=(-1)^d\Phi[w]$, a word $x^{n_2-1}yx^{n_1-1}y$ carries $\zeta_{p,1}(n_1,n_2)$ in
$\Phi=\Phi(P')$ (two signs $(-1)$ cancel), and $x^{n-1}y$ carries $\zeta_{p,1}(n)$; hence these words carry $\zeta_{p,1}(7,1)$ and $\zeta_{p,1}(6,2)$, and
\[
  \zeta_{p,1}(7,1)=z'+(a'b'-z')=a'b',\qquad \zeta_{p,1}(6,2)=-2z'-4(a'b'-z')=2z'-4a'b'.
\]
Proposition~\ref{prop:61.3}, applied at $P'$, gives $\zeta_{p,1}(3,5)=5(z'-a'b')$, $\zeta_{p,1}(3)=a'$ and
$\zeta_{p,1}(5)=b'$.  Substituting in Proposition~\ref{prop:62.15}(2),
$\mathfrak z=-(2z'-4a'b')-6a'b'=-2z'-2a'b'$, and $z'=\tfrac15\zeta_{p,1}(3,5)+a'b'$ gives the formula.  In the models
$M_\delta$, $z'$ moves by $\varepsilon$, so $\zeta_{p,1}(3,5)$ moves by $5\varepsilon$ and $\mathfrak z$ by $-2\varepsilon$, in
agreement with Theorem~\ref{thm:62.7}(iii).
\end{proof}

\section{Horizontal regularity and rational approximants}
\label{sec:63}

In this section we return to the letters $x,y$ and the conventions of Section~\ref{sec:61}; $p$ is odd except where
stated.  For a series with coefficients in $\Cp$, $\nu$ denotes the minimum of the valuations of its coefficients
($\nu(0)=+\infty$).

\subsection{The horizontal comparison}
\label{sec:63.1}

Work in each truncation $T_{\le R}$ by word length.  Let $\mathcal G(z;x,y)$ be the tangentially normalized solution of
$d\mathcal G=\omega\mathcal G$, written near $0$ as $\mathcal G=L(z)z^x$ with $L(0)=1$.  For a series $B=y+B_2+\cdots$ put
\begin{equation}\label{eq:63.1}
  K(z;B)=\mathcal G(z;x,y)\,\mathcal G(z^p;x/p,B/p)^{-1}=L(z)\,L(z^p;x/p,B/p)^{-1},
\end{equation}
a power series in $z$ with constant term $1$.  We use the following input.

\begin{enumerate}[label=\textup{(I\arabic*$'$)}]
\setcounter{enumi}{0}
\item\label{item:(I1')} For $B=pF(y)$ of \eqref{eq:61.6}, $K(z;B)$ is the horizontal Frobenius comparison, and its
  coefficients extend rigid analytically, indeed overconvergently, to $\mathcal D_0=\{|1-z|_p\ge1\}\subset\mathbb P^1(\Cp)$.
\end{enumerate}
This is the overconvergent comparison of Furusho \cite[Theorem~2.14]{Fur07}, with the second letter changed in sign, $F$ being
the crystalline Frobenius of Deligne by \ref{item:(Y2)}; in the
letters of Section~\ref{sec:62} it is \ref{item:(I1)} after $\tau(p^{-1})$, the set $\mathcal D_0$ being $\mathcal U$.

Differentiating \eqref{eq:63.1}, with $d\mathcal G(z^p;x/p,B/p)=\bigl(x\,dz/z+B\,z^{p-1}dz/(1-z^p)\bigr)\mathcal G(z^p;x/p,B/p)$,
gives
\begin{equation}\label{eq:63.2}
  dK=[x,K]\frac{dz}z+yK\frac{dz}{1-z}-KB\,\frac{z^{p-1}dz}{1-z^p}.
\end{equation}
Writing $K=\sum_{n\ge0}K_nz^n$ with $K_0=1$, and using $z/(1-z)=\sum_{k\ge1}z^k$ and $z^p/(1-z^p)=\sum_{l\ge1}z^{pl}$,
\begin{equation}\label{eq:63.3}
  nK_n=[x,K_n]+y\sum_{j=0}^{n-1}K_j-\sum_{l=1}^{\lfloor n/p\rfloor}K_{n-pl}B .
\end{equation}
The recursion is triangular in the word length: in length $r$, $[x,K_n]^{(r)}=[x,K_n^{(r-1)}]$.  So every finite part of
\eqref{eq:63.3} can be computed over $\mathbb Q$ once the required components of $B$ are given as rational numbers.

For positive integers $s_1,\dots,s_d$ put $h_N(s_1,\dots,s_d)=\sum_{0<j_1<\dots<j_d<N}j_1^{-s_1}\cdots j_d^{-s_d}$ and
$h_N(\varnothing)=1$.

\begin{lemma}\label{lem:63.1}
For $N\ge1$,
\[
  [z^Nx^{s_d-1}y\cdots x^{s_1-1}y]L(z)=\frac{h_N(s_1,\dots,s_{d-1})}{N^{s_d}} .
\]
\end{lemma}

\begin{proof}
From $d\mathcal G=\omega\mathcal G$ and $\mathcal G=Lz^x$ one gets $zL'=[x,L]+\frac z{1-z}\,yL$, so
$nL_n=[x,L_n]+y\sum_{j<n}L_j$.  Let $u$ be a word ending in $y$.  At the word $xu$ the commutator contributes $L_n[u]$ (the
term $L_nx$ contributes only to words ending in $x$) and the second term contributes nothing; so $L_n[x^ayv]=n^{-a}L_n[yv]$.
At the word $yv$, with $v$ empty or ending in $y$, only the second term contributes, so $nL_n[yv]=\sum_{j<n}L_j[v]$.  Since
$L_j[\varnothing]=\delta_{j0}$ and $L_0[v]=0$ for $v\ne\varnothing$, induction on $d$ gives the formula.
\end{proof}

Every coefficient of \eqref{eq:63.3} is obtained by rational arithmetic from such arrays and the given coefficients of $B$:
for words not ending in $y$ one uses the same recursion with its right-multiplication term, and the inverse series and products
in \eqref{eq:63.1} are triangular in each truncation.  The sums over $n-pl$ in \eqref{eq:63.3} reflect that $K$ is a
Frobenius comparison and not a path.

\begin{lemma}\label{lem:63.2}
Fix $B_1,\dots,B_{r-1}$ and change $B_r$ by $\Delta_r$, leaving the lower components fixed.  Then the degree-$r$ part of $K$
changes by
\[
  \Delta K^{(r)}(z)=\frac{\Delta_r}{p}\log(1-z^p),\qquad\text{so}\qquad
  [z^N]\Delta K^{(r)}=\begin{cases}-\Delta_r/N,&p\mid N,\\0,&p\nmid N.\end{cases}
\]
\end{lemma}

\begin{proof}
The parts of $K$ of degree below $r$ do not change.  In degree $r$, \eqref{eq:63.2} for the difference has
$[x,\Delta K^{(r-1)}]=0$ and $y\,\Delta K^{(r-1)}=0$, and $(KB)^{(r)}$ changes by $K^{(0)}\Delta_r=\Delta_r$.  So
$d\,\Delta K^{(r)}=-\Delta_rz^{p-1}dz/(1-z^p)$ with $\Delta K^{(r)}(0)=0$, which integrates to the formula.
\end{proof}

For the candidate $B'$ obtained from the replacement $z\mapsto z+\delta$ of Section~\ref{sec:61}, the lower components
are unchanged and, by Theorem~\ref{thm:61.2}, $[w_*](B'_9-B_9)=5q$; so
\begin{equation}\label{eq:63.4}
  [z^{p^k}w_*]\bigl(K(z;B')-K(z;B)\bigr)=-5q\,p^{-k}.
\end{equation}
A wrong value of $q$ thus produces a logarithmic singularity $\log(1-z^p)$ in a comparison whose other coefficients are
explicit.

\begin{theorem}\label{thm:63.3}
Assume \ref{item:(I1')}.  Consider the comparisons of Section~\ref{sec:61} with the lower comparisons fixed, and a
candidate $B'$ as above.  If
\begin{equation}\label{eq:63.5}
  \lim_{k\to\infty}p^k[z^{p^k}w_*]K(z;B')=0,
\end{equation}
then $q=0$.  The same conclusion holds if the Taylor coefficients $[z^{p^k}w_*]K(z;B')$, $k\ge1$, are bounded.
\end{theorem}

\begin{proof}
The genuine $K$ has bounded Taylor coefficients at the origin.  Indeed, $v=z/(1-z)$ maps $\mathcal D_0$ onto the closed disc
$|v|_p\le1$ (if $|z|_p\le1$ then $|1-z|_p=1$ and $|v|_p=|z|_p$; if $|z|_p>1$ then $|v|_p=1$; and conversely
$|1-z|_p=|1+v|_p^{-1}\ge1$ when $|v|_p\le1$), so the coefficients of $K$ are power series in $v$ converging on $|v|_p\le1$,
with bounded coefficients; and the substitution $v=\sum_{k\ge1}z^k$ has integral coefficients.  So the genuine comparison
satisfies \eqref{eq:63.5}, and by \eqref{eq:63.4} the limit for $B'$ is $-5q$; also $-5q/p^k$ is unbounded
unless $q=0$.
\end{proof}

\subsection{Analytic normalization at infinity}
\label{sec:63.2}

Put $u=1/(1-z)$ and $v=u-1=z/(1-z)$, and let $J(u)=K(z;B)$.  Since $dz/z=du\bigl(\tfrac1{u-1}-\tfrac1u\bigr)$,
$dz/(1-z)=du/u$ and $z^{p-1}dz/(1-z^p)=\lambda_p(u)\,du/u$ with
\[
  \lambda_p(u)=\frac{(u-1)^{p-1}}{u^p-(u-1)^p},
\]
equation \eqref{eq:63.2} becomes
\begin{equation}\label{eq:63.6}
  J'=\frac{[x,J]}{u-1}+\frac{-[x,J]+yJ-\lambda_p(u)JB}{u},
\end{equation}
where $'$ is $d/du$; here $\lambda_p(0)=1$ for odd $p$, and $J(1)=1$.  Suppose the homogeneous components through degree $r-1$
are known, and put
\[
  M_r(u)=-[x,J^{(r-1)}(u)]+yJ^{(r-1)}(u)-\lambda_p(u)\,(JB_{<r})^{(r)}(u),
\]
where $(JB_{<r})^{(r)}=\sum_{s=1}^{r-1}J^{(r-s)}B_s$.  Since $(JB)^{(r)}=(JB_{<r})^{(r)}+B_r$, regularity of $J^{(r)}$ at
$u=0$ forces
\begin{equation}\label{eq:63.7}
  B_r=M_r(0),
\end{equation}
and then
\begin{equation}\label{eq:63.8}
  \bigl(J^{(r)}\bigr)'=\frac{[x,J^{(r-1)}]}{u-1}+\frac{M_r(u)-M_r(0)}u+\frac{1-\lambda_p(u)}u\,B_r,
\end{equation}
whose primitive is normalized by $J^{(r)}(1)=0$.  So analyticity at $u=0$ and the normalization at $u=1$ determine the whole
series $B$; by \ref{item:(I1')} the genuine $B$ is the one so determined, since $u=0$ is the point $z=\infty$ of $\mathcal D_0$.

\begin{lemma}\label{lem:63.4}
Let $R\ge1$, $M=p^e>R(p-1)$, and $\beta_r=\tfrac1{p-1}-\tfrac rM$.  For the normalized solution through degree $R$ and
$1\le r\le R$,
\begin{equation}\label{eq:63.9}
  \nu\bigl([u^j]J^{(r)}\bigr)\ge\beta_rj-re\quad(j\ge0),\qquad \nu(B_r)\ge-(r-1)e .
\end{equation}
The same bounds hold for the coefficients of $J^{(r)}$ as a series in $v=u-1$.
\end{lemma}

\begin{proof}
We use the following elementary facts about a series $f=\sum_jf_ju^j$ with $\nu(f_j)\ge\beta j-c$ for all $j$, where
$0<\beta\le\tfrac1{p-1}$.
(a) The denominator of $\lambda_p$ is $u^p-(u-1)^p=1+p\,Q(u)$ with $Q\in\mathbb Z[u]$ of degree at most $p-1$, so
$\nu([u^j](1+pQ)^{-1})\ge\lceil j/(p-1)\rceil$; multiplying by $(u-1)^{p-1}$ gives $\nu([u^j]\lambda_p)\ge j/(p-1)-1$, and
$\nu(\lambda_p)\ge0$, $[u^0]\lambda_p=1$.  Hence $\nu([u^j](\lambda_pf))\ge\beta j-c-1$ and $[u^0](\lambda_pf)=f_0$.
(b) If moreover $f(1)=0$ (the series converges at $u=1$ since $\beta>0$), then $f/(u-1)=-f\sum_ku^k$ has $j$-th coefficient
$-\sum_{i\le j}f_i=\sum_{i\ge j+1}f_i$, of valuation at least $\beta(j+1)-c$.
(c) $(f-f(0))/u$ has $j$-th coefficient $f_{j+1}$.
(d) For $j\ge1$, $v_p(j)-j/M\le e-1$: this is clear if $v_p(j)\le e-1$, and if $v_p(j)=e+a$ with $a\ge0$ then
$j/M\ge p^a\ge a+1$.

Induct on $r$, starting with $J^{(0)}=1$ and $B_1=M_1(0)=y$.  Assume \eqref{eq:63.9} below $r$.  The terms
$-[x,J^{(r-1)}]+yJ^{(r-1)}$ satisfy $\nu([u^j])\ge\beta_{r-1}j-(r-1)e$, since the letters are integral.  For $1\le s<r$,
$J^{(r-s)}B_s$ satisfies $\nu([u^j])\ge\beta_{r-s}j-(r-s)e-(s-1)e\ge\beta_{r-1}j-(r-1)e$.  By (a),
$\nu([u^j]M_r)\ge\beta_{r-1}j-(r-1)e-1$ for all $j$, and $\nu([u^0]M_r)\ge-(r-1)e$.  So $\nu(B_r)=\nu(M_r(0))\ge-(r-1)e$.  Now
bound the coefficient of $u^{j-1}$, $j\ge1$, in \eqref{eq:63.8}: the first term, by (b) applied to
$[x,J^{(r-1)}]$, which vanishes at $u=1$ for $r\ge2$ and is $0$ for $r=1$, has valuation at least $\beta_{r-1}j-(r-1)e$; the second,
by (c), is $[u^j]M_r$; the third is $-[u^j]\lambda_p\cdot B_r$, of valuation at least $j/(p-1)-1-(r-1)e\ge\beta_{r-1}j-1-(r-1)e$.
So this coefficient has valuation at least $\beta_{r-1}j-(r-1)e-1$.  Integration divides it by $j$, so for $j\ge1$,
\[
  \nu([u^j]J^{(r)})\ge\beta_{r-1}j-(r-1)e-1-v_p(j)=\beta_rj-re+\bigl(e-1-(v_p(j)-j/M)\bigr)\ge\beta_rj-re,
\]
by (d), since $\beta_{r-1}-\beta_r=1/M$.  As $\beta_r>0$ the series converges on a disc of radius $>1$; its constant term, fixed by
$J^{(r)}(1)=0$, is $-\sum_{j\ge1}[u^j]J^{(r)}$, of valuation at least $-re$.  This completes the induction.  For the variable $v$, the
coefficient of $v^k$ is $\sum_{j\ge k}\binom jk[u^j]J^{(r)}$, of valuation at least $\beta_rk-re$.
\end{proof}

\subsection{An accelerated rational approximation}
\label{sec:63.3}

For positive integers $m$ define
\begin{equation}\label{eq:63.10}
  \Theta_m(B)=\sum_{n=1}^m(-1)^{n-1}\binom mn\,nK_n(B).
\end{equation}
Since $[v^m](v/(1+v))^n=(-1)^{m-n}\binom{m-1}{n-1}$ and $m\binom{m-1}{n-1}=n\binom mn$,
\begin{equation}\label{eq:63.11}
  \Theta_m(B)=(-1)^{m+1}m\,[v^m]K\Bigl(\frac v{1+v};B\Bigr),
\end{equation}
and $K(v/(1+v);B)=J$ written in $v$.  Put $S_m=\sum_{0\le n\le m,\ p\mid n}(-1)^n\binom mn$.  The root-of-unity filter gives
\begin{equation}\label{eq:63.12}
  S_m=\frac1p\sum_{\xi^p=1}(1-\xi)^m,\qquad v_p(S_m)\ge\Bigl\lceil\frac m{p-1}\Bigr\rceil-1,
\end{equation}
since $v_p(1-\xi)=1/(p-1)$ for $\xi\ne1$, the term $\xi=1$ vanishes, and $S_m\in\mathbb Z$.  By Lemma~\ref{lem:63.2}, in
degree $r$,
\begin{equation}\label{eq:63.13}
  \Theta_m(B)^{(r)}=\Theta_m(B_{<r})^{(r)}+(S_m-1)B_r,
\end{equation}
where $\Theta_m(B_{<r})$ is computed with $B_r$ (and the higher components) replaced by $0$: changing $B_r$ from $0$ changes
$nK_n^{(r)}$ by $-B_r$ when $p\mid n$ and by $0$ otherwise, and $\sum_{1\le n\le m,\,p\mid n}(-1)^n\binom mn=S_m-1$.  Define a table of
rational numbers by
\begin{equation}\label{eq:63.14}
  \widehat B_1(m)=y,\qquad \widehat B_r(m)=\Theta_m\bigl(\widehat B_{<r}(m)\bigr)^{(r)}\quad(r\ge2).
\end{equation}

\begin{theorem}\label{thm:63.5}
Let $R\ge1$, $m>R(p-1)$, $e=\lceil\log_pm\rceil$, and
\begin{equation}\label{eq:63.15}
  E_r(m)=\Bigl\lceil\frac m{p-1}\Bigr\rceil-r-re+v_p(m).
\end{equation}
Then, for the series $B$ of Lemma~\textup{\ref{lem:63.4}}, $\nu\bigl(\widehat B_r(m)-B_r\bigr)\ge E_r(m)$ for
every $r\le R$.  If $m=p^e$ the bound is
$\lceil m/(p-1)\rceil-r-(r-1)e$.
\end{theorem}

\begin{proof}
Put $M=p^e$; then $m\le M$ and $M>R(p-1)$.  By \eqref{eq:63.11} and Lemma~\ref{lem:63.4} in the variable $v$,
\[
  \nu\bigl(\Theta_m(B)^{(r)}\bigr)\ge v_p(m)+\beta_rm-re\ge v_p(m)+\frac m{p-1}-r-re,
\]
since $rm/M\le r$; as the left side is an integer or $+\infty$, it is at least $E_r(m)$.  By \eqref{eq:63.12} and
\eqref{eq:63.9}, $\nu(S_mB_r)\ge\lceil m/(p-1)\rceil-1-(r-1)e\ge E_r(m)$, because $r-1+e-v_p(m)\ge0$.

We compare the rational table with the genuine one.  Two estimates for the recursion \eqref{eq:63.3}, for $1\le n\le m$:

(A) If $\nu(B_s)\ge-(s-1)e$ for all $s$, then $\nu(nK_n^{(j)})\ge-(j-1)e$ and $\nu(K_n^{(j)})\ge-je$ for $j\ge1$.  Indeed, in degree $j$
the right side of \eqref{eq:63.3} is $[x,K_n^{(j-1)}]+y\sum_{i<n}K_i^{(j-1)}-\sum_l\sum_{s=1}^jK_{n-pl}^{(j-s)}B_s$; by
induction on $j$ (and $K_i^{(0)}=\delta_{i0}$), each term has valuation at least $-(j-1)e$; dividing by $n$ costs
$v_p(n)\le e$.

(B) If $B,B'$ both satisfy the bounds of (A) and $\nu(B_s-B'_s)\ge N_s$ for all $s$, then
\[
  \nu\bigl(n(K_n-K'_n)^{(r)}\bigr)\ge T_r:=\min_{s\le r}\bigl\{N_s-(r-s)e\bigr\}\qquad(1\le n\le m).
\]
Indeed, let $\Delta_n^{(j)}=K_n^{(j)}-K_n'^{(j)}$ and assume $\nu(n\Delta_n^{(j)})\ge T_j$ for $j<r$, so $\nu(\Delta_n^{(j)})\ge T_j-e$.  In
degree $r$, the terms $[x,\Delta_n^{(r-1)}]$ and $y\sum_{i<n}\Delta_i^{(r-1)}$ have valuation at least $T_{r-1}-e\ge T_r$; and changing
one factor at a time,
$K_i^{(r-s)}B_s-K_i'^{(r-s)}B'_s=\Delta_i^{(r-s)}B_s+K_i'^{(r-s)}(B_s-B'_s)$, of valuation at least
$\min\bigl(T_{r-s}-e-(s-1)e,\ N_s-(r-s)e\bigr)\ge T_r$ (for $r-s\ge1$; for $s=r$ only the second term occurs).

The rational table satisfies the bounds of (A): $\widehat B_r(m)$ is an integral combination of the $nK_n^{(r)}$ computed from
$\widehat B_{<r}(m)$, whose valuations are at least $-(r-1)e$ by (A).  This $B$ satisfies them by
Lemma~\ref{lem:63.4}.  Now induct on $r$.  By \eqref{eq:63.13} for this $B$,
\[
  \widehat B_r(m)-B_r=\bigl[\Theta_m(\widehat B_{<r})^{(r)}-\Theta_m(B_{<r})^{(r)}\bigr]+\Theta_m(B)^{(r)}-S_mB_r .
\]
The last two terms have valuation at least $E_r(m)$.  For the bracket, apply (B) with $N_s=E_s(m)$ for $s<r$ and $N_r=+\infty$;
since $E_s(m)-(r-s)e=E_r(m)+(r-s)$, $T_r\ge E_r(m)$, and $\Theta_m$ is an integral combination of the $nK_n$.  For $m=p^e$,
$v_p(m)=e$.
\end{proof}

The same $m$ serves for the whole table: there is no nested choice of levels.

\begin{theorem}\label{thm:63.6}
Assume \ref{item:(I1')}.  Fix the genuine lower comparison, let $B'$ be the candidate obtained from $z\mapsto z+\delta$, with
$q=(1-p^{-8})\delta$, and let $m>9(p-1)$.  Then
\begin{equation}\label{eq:63.16}
  v_p\bigl([w_*]\Theta_m(B')\bigr)\ge E_9(m)\iff v_p(q)\ge E_9(m)-v_p(5),
\end{equation}
and also
\begin{equation}\label{eq:63.17}
  v_p\bigl([w_*]B'-[w_*]\widehat B_9(m)\bigr)\ge E_9(m)\iff v_p(q)\ge E_9(m)-v_p(5).
\end{equation}
\end{theorem}

\begin{proof}
The genuine comparison satisfies $\nu(\Theta_m(B)^{(9)})\ge E_9(m)$ (proof of Theorem~\ref{thm:63.5}).  By
\eqref{eq:63.13}, since the lower components agree, $[w_*]\bigl(\Theta_m(B')-\Theta_m(B)\bigr)=(S_m-1)\,5q$, and $S_m-1$ is a
$p$-adic unit by \eqref{eq:63.12}, as $m>p-1$.  The ultrametric inequality, in both directions, gives \eqref{eq:63.16}.
For \eqref{eq:63.17}, $[w_*]B'-[w_*]\widehat B_9(m)=5q+[w_*](B_9-\widehat B_9(m))$, and the second term has valuation at least
$E_9(m)$ by Theorem~\ref{thm:63.5} with $R=9$.
\end{proof}

The center $[w_*]\widehat B_9(m)$ in \eqref{eq:63.17} is a rational number computed by \eqref{eq:63.14}; it does not use
the genuine comparison coefficient.  At $p=17$ and $m=17^3=4913$, $E_9(m)=308-9-24=275$, and the corresponding precision on $z$ is
$275+8=283$, since $v_{17}(1-17^{-8})=-8$.  At $p=11$ and $m=11^3=1331$, $E_9(m)=134-9-24=101$, and the precision on $z$ is $109$.  The
quantity controlled is the coefficient of $t^{-8}$ in the possible discrepancy of $\psi(Z)$ in Theorem~\ref{thm:60.4}; no
evaluation of $t^{-8}$ in $\Cp$ is meant.

\subsection{Two Frobenius lifts and an integral bound}
\label{sec:63.4}

Use $v=z/(1-z)$ and $w=1/v$, so that the two chart discs are $|v|_p\le1$ and $|w|_p\le1$, and the Frobenius lifts
$F_0(z)=z^p$ and $F_1(z)=1-(1-z)^p$.  On the overlap $|v|_p=1$ put $P(v)=(1+v)^p-1$ and $\Delta(v)=v^p-P(v)\in p\mathbb Z_p[v]$, so that
\[
  F_1=\frac{P(v)}{(1+v)^p},\qquad F_0-F_1=\frac{\Delta(v)}{(1+v)^p}.
\]
On the overlap $P(v)=v^p\bigl(1+\sum_{k=1}^{p-1}\binom pkv^{k-p}\bigr)$ is $v^p$ times a $1$-unit, so $P^{-1}$ has integral coefficients.
Let $T(v)$ be the transport from $F_1$ to $F_0$ for the connection with letters $x/p,B/p$, along $F_1+t(F_0-F_1)$.  With
$\varpi=F_1+t(F_0-F_1)=(P+t\Delta)/(1+v)^p$ and $1-\varpi=(1-t\Delta)/(1+v)^p$, the connection in the variable $t$ is
\begin{equation}\label{eq:63.18}
  \Bigl(\frac xp\,\frac{\Delta}{P+t\Delta}+\frac Bp\,\frac{\Delta}{1-t\Delta}\Bigr)dt .
\end{equation}
Let $K_0$ be $K$ written in $v$, and $K_1=K_0T$.  Writing $\Omega_i$ for the pulled-back connection with letters $x/p,B/p$ along
$F_i$, one has $dT=\Omega_0T-T\Omega_1$: differentiating the transport equation in $t$ with respect to $v$, the difference of the two
sides satisfies the homogeneous transport equation and has zero initial value.  Together with $dK_0=\omega K_0-K_0\Omega_0$ this gives
$dK_1=\omega K_1-K_1\Omega_1$, so $K_1$ is the horizontal comparison for $F_1$ on the overlap.

\begin{lemma}\label{lem:63.7}
Assume \ref{item:(I1')}.  The coefficients of $K_1$ extend analytically to $|w|_p\le1$.
\end{lemma}

\begin{proof}
Induct on the word length; degree $0$ is clear.  In degree $r$, $dK_1^{(r)}$ is determined by the lower components through
$dK_1=\omega K_1-K_1\Omega_1$.  On the $w$-chart, $z=1/(1+w)$, $1-z=w/(1+w)$ and $F_1=((1+w)^p-w^p)/(1+w)^p$, whose numerator
$1+p(\cdots)$ is a unit on $|w|_p\le1$; so $\omega$ and $\Omega_1$ have at most simple poles at $w=0$ and $w=-1$, and $dK_1^{(r)}$ is
a differential, analytic on $|w|_p\le1$ apart from possible simple poles at $w=0,-1$.  The point $w=-1$ ($v=-1$, $z=\infty$) lies on the
overlap, where $K_1=K_0T$ is analytic by \ref{item:(I1')}; so there is no pole there.  On the annulus $K_1^{(r)}$ is a Laurent series in
$w$, and the Laurent expansion of $dK_1^{(r)}$ has no powers below $w^{-1}dw$; but the derivative of a Laurent series has zero
coefficient at $w^{-1}dw$, so $dK_1^{(r)}$ has no negative powers, and therefore neither has $K_1^{(r)}$ (the coefficient of $w^k$, $k<0$,
appears in the derivative multiplied by $k\ne0$).  So $K_1^{(r)}$ extends to the disc.
\end{proof}

For $r\ge1$ put $a_r=\lfloor(r-1)/(p-1)\rfloor$; note $a_i+a_j\le a_{i+j}$.  Integrality of $p$-adic iterated integrals has been studied by
Chatzistamatiou \cite{Cha}; we prove the particular bound needed, in the present normalization.

\begin{theorem}\label{thm:63.8}
Assume \ref{item:(I1')}.  For the genuine comparison and every $r\ge1$,
\begin{equation}\label{eq:63.19}
  \nu(B_r)\ge-a_r,\qquad \inf_j\nu\bigl([v^j]K_0^{(r)}\bigr)\ge-a_r .
\end{equation}
In particular all components through degree $p-1$ are integral, and the same bound holds for the Taylor coefficients in $z$.
\end{theorem}

\begin{proof}
Simultaneous induction on $r$.  The residue formula \eqref{eq:63.7}, at $u=0$, that is $v=-1$, gives
$B_r=-[x,K_0^{(r-1)}(-1)]+yK_0^{(r-1)}(-1)-\sum_{s<r}K_0^{(r-s)}(-1)B_s$, with $\lambda_p(0)=1$; the value at $v=-1$ of a series with
coefficients of valuation $\ge-a$ converging on $|v|_p\le1$ has valuation $\ge-a$.  By induction and $a_{r-s}+a_s\le a_r$,
$\nu(B_r)\ge-a_r$.

Next, the transport $T$.  In \eqref{eq:63.18}, $\Delta/(P+t\Delta)=\sum_k(-1)^k\Delta^{k+1}P^{-k-1}t^k$ and
$\Delta/(1-t\Delta)=\sum_k\Delta^{k+1}t^k$, so the coefficient of $t^k$, apart from the letter $x$ or the component of $B$, is a Laurent
series on the annulus of Gauss valuation at least $k+1-1=k$ (the $-1$ from the factor $1/p$).  An iterated integral with $i$ letters of
monomials $t^{k_1},\dots,t^{k_i}$ over the simplex equals $1/\prod_{l=1}^i(k_1+\dots+k_l+l)$, a product of $i$ distinct integers in
$\{1,\dots,K'+i\}$, $K'=\sum k_l$, so its denominator has valuation at most $v_p((K'+i)!)\le(K'+i-1)/(p-1)$.  Against the numerator
valuation $K'$, the loss is at most $(K'+i-1)/(p-1)-K'\le(i-1)/(p-1)$, hence at most $\lfloor(i-1)/(p-1)\rfloor$.  (For convergence one
may also use the bound $i\log_p(K'+i)$ on the denominator, which works at $p=2$ as well.)  If the letters have lengths $s_1,\dots,s_i$
with $\sum s_l=r$, their own losses are at most $\sum_la_{s_l}$, by induction and the bound on $B_r$ just proved; since
$\lfloor(i-1)/(p-1)\rfloor+\sum_l\lfloor(s_l-1)/(p-1)\rfloor\le\lfloor(r-1)/(p-1)\rfloor$, the transport satisfies $\nu(T^{(r)})\ge-a_r$.

By Lemma~\ref{lem:63.7}, $K_1^{(r)}$ has only nonpositive powers of $v$ on the annulus, and $K_0^{(r)}(0)=0$ for $r\ge1$.
Taking the part of positive powers of $K_1^{(r)}=\sum_{s=0}^rK_0^{(s)}T^{(r-s)}$, with $T^{(0)}=1$,
\begin{equation}\label{eq:63.20}
  K_0^{(r)}=-\operatorname{pr}_{v>0}\sum_{s=0}^{r-1}K_0^{(s)}T^{(r-s)} .
\end{equation}
Every term on the right has Gauss valuation at least $-a_s-a_{r-s}\ge-a_r$, and the projection does not lower it.  Finally,
$v=z/(1-z)$ has integral Taylor coefficients.
\end{proof}

\begin{corollary}\label{cor:63.9}
Assume \ref{item:(I1')}.  At every odd prime $p$ and for the candidate $B'$ of Theorem~\ref{thm:63.6},
\[
  v_p\bigl([z^{p^k}w_*]K(z;B')\bigr)\ge-\Bigl\lfloor\frac8{p-1}\Bigr\rfloor\iff
  v_p(q)\ge k-\Bigl\lfloor\frac8{p-1}\Bigr\rfloor-v_p(5).
\]
At $p=11$ and $p=17$ the left side is the integrality of one Taylor coefficient, and the condition is $v_p(q)\ge k$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:63.8} bounds the genuine coefficient by $-a_9=-\lfloor8/(p-1)\rfloor$, and \eqref{eq:63.4} gives the
difference $-5q/p^k$; apply the ultrametric inequality in both directions.
\end{proof}

\subsection{A computation at \texorpdfstring{$p=17$}{p=17}}
\label{sec:63.5}

For a word $u$ with $r=|u|+2<p$, apply \eqref{eq:63.3} at $n=p$ to the word $yuy$.  The commutator with $x$ has zero coefficient
at a word beginning and ending with $y$; the last sum in \eqref{eq:63.3} is $K_0B=B$; $pK_p^{(r)}\equiv0\pmod p$ by
Theorem~\ref{thm:63.8}, since $a_r=0$; and $K_j=L_j$ for $j<p$, by \eqref{eq:63.1}.  Hence
\begin{equation}\label{eq:63.21}
  [yuy]B\equiv[uy]\sum_{j=0}^{p-1}L_j\pmod p,
\end{equation}
and Lemma~\ref{lem:63.1} gives
\begin{equation}\label{eq:63.22}
  [yxyy]B\equiv h_p(1,2),\qquad [yx^3yy]B\equiv h_p(1,4),\qquad [yx^5yyy]B\equiv h_p(1,1,6)\pmod p .
\end{equation}
To interpret these we need some coefficients of geometric depth two of $f$ and $g$.  We use the following input.

\begin{enumerate}[label=\textup{(I\arabic*$'$)}]
\setcounter{enumi}{1}
\item\label{item:(I2')} The images of the generators of $\operatorname{Lie}U$ lie in the double shuffle Lie algebra; in particular,
  for $\psi\in\{f,g\}$ of weight $n$ and with $\psi(a,b)=[x^{a-1}yx^{b-1}y]\psi$ and $\psi(n)=[x^{n-1}y]\psi$, the linearized stuffle
  relation $\psi(a,b)+\psi(b,a)+\psi(a+b)=0$ holds for $a+b=n$.
\end{enumerate}
This holds because $\operatorname{Lie}U$ lies in Racinet's double shuffle Lie algebra
\cite{Rac02}, \cite[\S1.4.2]{Bro13dg} (see also \cite{Fur11}), and in depth two the linearized stuffle relation
is the depth-two part of $\mathfrak{dg}^{\mathfrak m}\subset\mathfrak{ls}$ \cite[\S1.4.2]{Bro13dg}.

\begin{lemma}\label{lem:63.10}
Assume \ref{item:(I2')}.  Then
\begin{equation}\label{eq:63.23}
  [xyy]f=1,\quad [yxy]f=-2,\qquad [x^3yy]g=2,\quad [yx^3y]g=-3 .
\end{equation}
More precisely $f^{[2]}=-[y,[x,y]]$ and $g^{[2]}=-2\,[y,\operatorname{ad}_x^3y]-\tfrac12\,[\operatorname{ad}_xy,\operatorname{ad}_x^2y]$.
\end{lemma}

\begin{proof}
The Lie elements of weight $3$ and geometric depth two are the multiples of $[y,[x,y]]=2yxy-yyx-xyy$; write $f^{[2]}=c[y,[x,y]]$, so
$f(2,1)=[xyy]f=-c$ and $f(1,2)=[yxy]f=2c$, while $f(3)=[x^2y]f^{[1]}=1$.  The relation $f(2,1)+f(1,2)+f(3)=0$ gives $c=-1$.  In weight $5$
the Lie elements of geometric depth two are spanned by $B_1=[y,\operatorname{ad}_x^3y]$ and $B_2=[\operatorname{ad}_xy,\operatorname{ad}_x^2y]$.
Their coefficients at the words $x^{a-1}yx^{b-1}y$ ending in $y$ are, for $(a,b)=(4,1),(1,4),(3,2),(2,3)$: $(-1,2,3,-3)$ for $B_1$ and
$(0,-2,-1,3)$ for $B_2$ (expand $y\operatorname{ad}_x^3y-\operatorname{ad}_x^3y\,y$ and
$\operatorname{ad}_xy\operatorname{ad}_x^2y-\operatorname{ad}_x^2y\operatorname{ad}_xy$ and keep the words ending in $y$).  With
$g^{[2]}=c_1B_1+c_2B_2$ and $g(5)=[x^4y]g^{[1]}=1$, the relations at $(4,1)$ and $(2,3)$ read $c_1-2c_2=-1$ and $2c_2=-1$, so $c_2=-\tfrac12$,
$c_1=-2$, and $g(4,1)=[x^3yy]g=-c_1=2$, $g(1,4)=[yx^3y]g=2c_1-2c_2=-3$.
\end{proof}

By \eqref{eq:61.7} and Lemma~\ref{lem:63.10}: the degree-three part of $A$ is $\alpha\sigma_3$ and the degree-five part is
$\beta\sigma_5$, so $B_4=\alpha[y,f]$ and $B_6=\beta[y,g]$, and
\begin{equation}\label{eq:63.24}
  [yxyy]B=\alpha\bigl([xyy]f-[yxy]f\bigr)=3\alpha,\qquad [yx^3yy]B=\beta\bigl([x^3yy]g-[yx^3y]g\bigr)=5\beta .
\end{equation}
For the third word,
\begin{equation}\label{eq:63.25}
  [yx^5yyy]B=-5\lambda-3\mu .
\end{equation}
To see this, put $\mathcal E=\Phi(A)$, so that $B=\mathcal E^{-1}y\,\mathcal E$ by \eqref{eq:61.3}.  Its weight-eight part is
$\lambda(fg+D_fg)+\mu(gf+D_gf)$, as in the proof of Proposition~\ref{prop:61.3}.  In $\mathcal E^{-1}y\,\mathcal E$ at $yx^5yyy$, the
splittings around the inserted $y$ that do not vanish are the first and the last letter: the others leave a factor $\mathcal E[y]$ or
$\mathcal E[yy]$, and nonconstant pure-$y$ coefficients of a path vanish.  They give $\mathcal E[x^5yyy]+\mathcal E^{-1}[yx^5yy]$, and
$\mathcal E^{-1}[yx^5yy]=\mathcal E[yyx^5y]$ by reversal at even length.  Using \eqref{eq:61.8} and
Lemma~\ref{lem:63.10}, and computing $D_h$ by replacing one letter $y$ by $yh-hy$, one finds
\[
  \begin{array}{c|rrrr}
    &fg&D_fg&gf&D_gf\\\hline
    x^5yyy&0&-3&0&-3\\
    yyx^5y&1&-3&2&-2
  \end{array}
\]
(for example, $D_fg$ at $x^5yyy$ receives $-[xyy]f=-1$ from replacing the $y$ of $x^4y\in g^{[1]}$ by $-f^{[2]}y$, and
$-[x^3yy]g=-2$ from replacing the first $y$ of $x^3yy\in g^{[2]}$ by $-f^{[1]}y$; and $gf$ at $yyx^5y$ is
$[yyx^3]g\cdot[x^2y]f=2\cdot1$).  Summing the two rows gives \eqref{eq:63.25}.

\begin{theorem}\label{thm:63.11}
Assume \ref{item:(I1')}, \ref{item:(I2')}, \ref{item:(Y1)} and \ref{item:(Y2)}, and let $p=17$.  Then $\alpha\equiv7$, $\beta\equiv11$, $\lambda\equiv4$ and $\mu\equiv5$
modulo $17$, and
\[
  \frac{\zeta_{17}(3)}{17^3}\equiv10,\quad \frac{\zeta_{17}(5)}{17^5}\equiv6,\quad \frac z{17^8}\equiv5,\quad
  \frac{\zeta_{17}(3,5)}{17^8}\equiv14,\quad \frac{\zeta_{17}(5,3)}{17^8}\equiv12\pmod{17}.
\]
In particular these coordinates are nonzero, and so is the logarithmic central coordinate: $(z-ab/2)/17^8\equiv9$.
\end{theorem}

\begin{proof}
Let $A_j=h_j(1)$ and $C_j=h_j(1,1)$ in $\mathbb F_{17}$, so $A_{j+1}=A_j+j^{-1}$, $C_{j+1}=C_j+A_jj^{-1}$, $A_1=C_1=0$.  The values are
\[
  \begin{array}{c|rrrrrrrrrrrrrrrr}
  j&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\\hline
  j^{-1}&1&9&6&13&7&3&5&15&2&12&14&10&4&11&8&16\\
  A_j&0&1&10&16&12&2&5&10&8&10&5&2&12&16&10&1\\
  C_j&0&0&9&1&5&4&10&1&15&14&15&0&3&0&6&1
  \end{array}
\]
and they give $h_{17}(1,2)=\sum_jA_jj^{-2}=4$, $h_{17}(1,4)=\sum_jA_jj^{-4}=4$, $h_{17}(1,1,6)=\sum_jC_jj^{-6}=16$ in $\mathbb F_{17}$.  By
\eqref{eq:63.22} and \eqref{eq:63.24}, $3\alpha\equiv4$ and $5\beta\equiv4$, so $\alpha\equiv7$ and $\beta\equiv11$, and
$\alpha\beta\equiv9$.  By Lemma~\ref{lem:61.1} and \eqref{eq:63.25}, $\lambda+\mu\equiv9$ and $-5\lambda-3\mu\equiv16$, so
$\lambda\equiv4$ and $\mu\equiv5$; $\lambda$ and $\mu$ are integral because $[yx^5yyy]B$ and $\alpha\beta$ are, and $p$ is odd.  Since
$\alpha=(17^3-1)a/17^3$ and $\beta=(17^5-1)b/17^5$ are integral, $a/17^3$ and $b/17^5$ are integral with residues $-\alpha\equiv10$ and
$-\beta\equiv6$, and $ab/17^8\equiv9$.  From $\lambda=(1-d_8)z+(d_8-d_5)ab$, with $(d_8-d_5)ab=(1-17^3)ab/17^8$ integral and congruent to
$9$, the number $(1-d_8)z=(17^8-1)z/17^8$ is integral, so $z/17^8$ is integral and $-z/17^8+9\equiv4$, that is $z/17^8\equiv5$.  Now apply
Proposition~\ref{prop:61.3}: $\zeta_{17}(3,5)/17^8\equiv5(5-9)\equiv14$ and $\zeta_{17}(5,3)/17^8\equiv6\cdot9-5\cdot5\equiv12$.  Finally
$(z-ab/2)/17^8\equiv5-9\cdot9\equiv9$, as $2^{-1}\equiv9$.
\end{proof}

The nonzero extensions needed in Lemma~\ref{lem:60.3} for the block of $\mathrm{MT}(\mathbb Z)$ at $p=17$ follow from this
computation, independently of Davidson's theorem.

\subsection{Through every weight}
\label{sec:63.6}

Put $Y=P(y)$.  Since $F=PDP^{-1}$, $pF(Y)=Y$.  With $Y_1=y$, $F(x)=x/p$ and $F(y)=B/p$, taking the part of length $r$ of
$Y=p\sum_jp^{-j}Y_j(x,B)$ gives the triangular equation
\begin{equation}\label{eq:63.26}
  (1-p^{1-r})\,Y_r=B_r+\sum_{j=2}^{r-1}p^{1-j}\bigl[Y_j(x,B)\bigr]_r\qquad(r\ge2),
\end{equation}
where $[\,\cdot\,]_r$ is the homogeneous projection.  The path is recovered from $y\,\Phi=\Phi\,Y$, $\Phi=\Phi(P)$, with constant term $1$ and
vanishing nonconstant pure-$y$ coefficients: for a word $a$ of length $l$, the coefficient of $ay$ gives
\begin{equation}\label{eq:63.27}
  \Phi_a=\mathbf 1_{a=yb}\,\Phi_{by}-\sum_{\substack{ay=us\\|s|\ge2}}\Phi_uY_s .
\end{equation}
For a word that does not consist only of $y$'s, the first term moves an initial $y$ to the end, and after the initial run of $y$'s it
vanishes; every term of the sum involves a strictly shorter path coefficient.  This gives uniqueness and a finite algorithm.  Define
$\widehat Y(m)$ by \eqref{eq:63.26} with $\widehat B(m)$ in place of $B$, and $\widehat\Phi(m)$ by \eqref{eq:63.27}; they are
rational.

\begin{theorem}\label{thm:63.12}
Assume \ref{item:(I1')}.  Let $e,m,R$ be as in Theorem~\ref{thm:63.5}.  For $2\le r\le R$,
\begin{equation}\label{eq:63.28}
  \nu(Y_r),\ \nu(\widehat Y_r)\ge-(r-1)(e-1),\qquad \nu(\widehat Y_r-Y_r)\ge E_r(m)+r-1,
\end{equation}
and for every word $a$ of length $l\le R-1$,
\begin{equation}\label{eq:63.29}
  v_p(\widehat\Phi_a-\Phi_a)\ge\Bigl\lceil\frac m{p-1}\Bigr\rceil-1-(l+1)e+v_p(m),
\end{equation}
which is $\lceil m/(p-1)\rceil-1-le$ when $m=p^e$.  These are bounds for the coefficients of words in the rational de Rham realization.
\end{theorem}

\begin{proof}
In \eqref{eq:63.26}, $v_p\bigl(p^{1-j}/(1-p^{1-r})\bigr)=r-j$ for $1\le j<r$.  A word of $Y_j$ with $k$ letters $y$ becomes, after
substituting $B$ for $y$ and taking the part of length $r$, a sum of products of $k$ components $B_{s_1},\dots,B_{s_k}$ with
$\sum(s_i-1)=r-j$; since $\nu(B_s),\nu(\widehat B_s)\ge-(s-1)e$ (Lemma~\ref{lem:63.4} and the proof of
Theorem~\ref{thm:63.5}), by induction its valuation is at least $-(j-1)(e-1)-(r-j)e$, and after the factor of valuation $r-j$, at
least $-(r-1)(e-1)$.  The term $B_r$, with the factor of valuation $r-1$, has the same bound.  This gives the first bounds.

Put $H_s=\lceil m/(p-1)\rceil-s-e+v_p(m)$, so that $E_s(m)=H_s-(s-1)e$ and $H_s$ decreases with $s$.  So
$\nu(\widehat B_s-B_s)\ge H_s-(s-1)e\ge H_r-(s-1)e$ for $s\le r$: the difference exceeds the bound of $B_s$ by at least $H_r$.  Assume
$\nu(\widehat Y_j-Y_j)\ge H_j-(j-1)(e-1)\ge H_r-(j-1)(e-1)$ for $j<r$.  In the difference of a term of \eqref{eq:63.26}, change one
factor at a time: each resulting term has one factor replaced by a difference whose valuation exceeds that factor's bound by at least $H_r$,
and the others satisfy their bounds.  So the difference has valuation at least $H_r-(r-1)(e-1)=E_r(m)+r-1$.

In \eqref{eq:63.27}, by induction on $l$, $\nu(\Phi_a)\ge-l(e-1)$ for $|a|=l$: the terms with $|u|+|s|=l+1$, $|s|\ge2$, have
valuation at least $-|u|(e-1)-(|s|-1)(e-1)=-l(e-1)$, and moving an initial $y$ is integral.  The same holds for $\widehat\Phi$.  For the
differences, assume $\nu(\widehat\Phi_u-\Phi_u)\ge H_{|u|+1}-|u|(e-1)$ for shorter $u$.  In
$\widehat\Phi_u\widehat Y_s-\Phi_uY_s=(\widehat\Phi_u-\Phi_u)\widehat Y_s+\Phi_u(\widehat Y_s-Y_s)$, the first term has valuation at least
$H_{|u|+1}-|u|(e-1)-(|s|-1)(e-1)$ and the second at least $-|u|(e-1)+H_{|s|}-(|s|-1)(e-1)$; both are at least $H_{l+1}-l(e-1)$, as
$|u|+1,|s|\le l+1$ and $H$ decreases.  Moving an initial $y$ entails no loss.  So
$\nu(\widehat\Phi_a-\Phi_a)\ge H_{l+1}-l(e-1)$, which is \eqref{eq:63.29}.
\end{proof}

For a fixed prime and a required precision $h\ge0$ at a word of length $l$, one may take $m=O_p\bigl((h+l+2)^2\bigr)$.  Indeed, let $m$ be
the least power $p^e$ with $p^e\ge8(p-1)X^2$, $X=h+l+2$.  Then $m/(p-1)\ge8X^2$, and $m<8p(p-1)X^2\le8p^2X^2$, so
$e<\log_p8+2+2\log_pX\le5+2\log_2X$.  By \eqref{eq:63.29} at $m=p^e$ the precision is at least
$8X^2-1-l(5+2\log_2X)\ge8X^2-1-5X-2X^2\ge X\ge h$, using $l\le X$, $\log_2X\le X$ and $X\ge2$; and $m>(l+1)(p-1)$, as
Theorem~\ref{thm:63.5} requires with $R=l+1$.  The required table length thus does not involve a recursion of precision losses
indexed by the depth.

\begin{proposition}\label{prop:63.13}
Let $D_m=\operatorname{lcm}(1,\dots,m)$.  Every coefficient of $\widehat B_r(m)$ has denominator dividing $D_m^{r-1}$, and its logarithmic
height is $O\bigl(r(m+\log(m+1))\bigr)$ with an absolute implied constant.
\end{proposition}

\begin{proof}
If the degree-$s$ coefficients already computed have denominators dividing $D_m^{s-1}$, then \eqref{eq:63.3} gives denominators
dividing $D_m^j$ for $K_n^{(j)}$ and $D_m^{j-1}$ for $nK_n^{(j)}$, $n\le m$, each division by $n$ costing one factor $D_m$ at most; the
latter is what occurs in \eqref{eq:63.10}.

For the absolute size, write $|S|$ for the sum of the absolute values of the coefficients of a polynomial $S$; it is
submultiplicative.  Treat $x$, $y$ and $B=\sum_sB_s$ in \eqref{eq:63.3} as formal letters, and let $K_n^{[k]}$ be the part of
$K_n$ with $k$ letters.  Then $nK_n^{[k]}=[x,K_n^{[k-1]}]+y\sum_{i<n}K_i^{[k-1]}-\sum_lK_{n-pl}^{[k-1]}B$, so, since $|K_n|\le|nK_n|$ for
$n\ge1$ and $K_0=1$, induction gives $|nK_n^{[k]}|\le(2+2m)^k$ for $n\le m$.  Put $u=2^m$, $c=2+2m$ and $b_r=|\widehat B_r(m)|$, so
$b_1=1$.  By \eqref{eq:63.10}, the part of $\Theta_m$ with $k$ letters has $|\cdot|\le uc^k$.  In
$\widehat B_r(m)=\Theta_m(\widehat B_{<r})^{(r)}$, a formal monomial with $k$ letters, $q$ of them $B$, contributes after the substitution
$B=\sum_{s<r}\widehat B_s$ at most its coefficient times $[T^r]\,T^{k-q}\beta(T)^q\le[T^r]\,\beta(T)^k$, where
$\beta(T)=\sum_sb_sT^s$, which is $\ge T$ coefficientwise; a monomial with $k=1$ contributes nothing in length $r\ge2$, because the term
$B_r$ is excluded.  Hence
\[
  b_r\le u\sum_{k\ge2}c^k\,[T^r]\,\beta^k\qquad(r\ge2).
\]
The right side involves only $b_1,\dots,b_{r-1}$ and increases with them, so by induction $\beta$ is majorized coefficientwise by
the power series $\gamma/c$, where $\gamma(0)=0$ and
\[
  \gamma=cT+cu\,\frac{\gamma^2}{1-\gamma},
\]
that is, $\gamma/c=T+u\sum_{k\ge2}c^k(\gamma/c)^k$.  Put $U=cu$, $\eta=1/(8U)$ and $\rho=\eta/(2c)$.  The map
$\gamma\mapsto cT+U\gamma^2/(1-\gamma)$ sends the functions analytic on $|T|\le\rho$ with supremum at most $\eta$ into themselves, since
$c\rho=\eta/2$ and $U\eta^2/(1-\eta)\le\eta/7$, and it is a contraction there, its derivative in $\gamma$ being at most
$U(2\eta+\eta^2)/(1-\eta)^2\le17/49$.  Its fixed point vanishes at $T=0$, because the other root of $\gamma=U\gamma^2/(1-\gamma)$ is
$1/(1+U)>\eta$; so the fixed point has Taylor series $\gamma$, whose coefficients are determined recursively, and
$[T^r]\gamma\le\eta\rho^{-r}$ by Cauchy's estimate.  Thus
\[
  b_r\le\frac\eta c\,\rho^{-r}\le(16cU)^r=(16c^2u)^r,\qquad\text{that is}\qquad
  \log b_r\le r\bigl(m\log2+\log\bigl(64(1+m)^2\bigr)\bigr).
\]
A coefficient of $\widehat B_r(m)$ is a rational number of absolute value at most $b_r$ with denominator dividing $D_m^{r-1}$; and
$D_m\le4^m$, by induction on $m$, since $D_{2n}/D_n$ divides $\binom{2n}n$ and $D_{2n+1}/D_{n+1}$ divides $\binom{2n+1}n$, both at most
$4^n$.  So its logarithmic height is at most $\log\max(1,b_r)+(r-1)m\log4=O\bigl(r(m+\log(m+1))\bigr)$.
\end{proof}

\begin{theorem}\label{thm:63.14}
Suppose two unipotent comparisons agree through weight $l-1$, and let $d_l$, a homogeneous Lie polynomial of weight $l>1$, be their first
path difference.  Then the first change in the series $B$ is $(1-p^{-l})[y,d_l]$, and $\nu([y,d_l])=\nu(d_l)$.
\end{theorem}

\begin{proof}
At the first degree of difference the group product and the path cocycle reduce to addition, and the normalized Frobenius
$A=PDP^{-1}D^{-1}$ multiplies a path difference of weight $l$ by $1-p^{-l}$, as in Lemma~\ref{lem:61.1}; the action
\eqref{eq:61.7} then gives $(1-p^{-l})[y,d_l]$.  The inequality $\nu([y,d_l])\ge\nu(d_l)$ is clear.  Conversely, for a word $a$
beginning with $x$, the coefficient of $ay$ in $[y,d_l]$ is $-[a]d_l$; for a word beginning with $y$, move the initial $y$ to the end
and use the corresponding bracket coefficient, which involves only integral additions.  A homogeneous Lie polynomial of weight $l>1$ has no
pure-$y$ component, so all coefficients of $d_l$ are recovered without loss.
\end{proof}

In the free Lie algebra on the odd generators, a nonzero homogeneous Lie element $u$ of bracket length $d\ge2$ does not commute with
$\sigma_3$: two elements of a free Lie algebra commute only if they are linearly dependent (the subalgebra they generate is free, by the
Shirshov--Witt theorem, and a free Lie algebra of rank two is not abelian), and $u$ is not a multiple of $\sigma_3$.  Moreover
$\nu([\sigma_3,u])=\nu(u)$ for the coefficients in the free associative algebra on the odd generators.  Indeed, for a word $a$ that does
not begin with $\sigma_3$, the coefficient of $a\sigma_3$ in $[\sigma_3,u]=\sigma_3u-u\sigma_3$ is $-u[a]$; for $a=\sigma_3^jb$ with
$j\ge1$ and $b$ nonempty and not beginning with $\sigma_3$, the coefficient of $a\sigma_3$ gives
$u[\sigma_3^jb]=u[\sigma_3^{j-1}b\sigma_3]-[\sigma_3,u][\sigma_3^jb\sigma_3]$, and induction on $j$ expresses $u[a]$ as an integral
combination of coefficients of $[\sigma_3,u]$; and $u$ has no coefficient on $\sigma_3^d$, since $d\ge2$ (the map killing the other
generators sends $u$ into the free Lie algebra on $\sigma_3$, which is zero in bracket length $d\ge2$).  So the coefficients of $u$ are
recovered from those of $[\sigma_3,u]$ by integral additions; in particular $[\sigma_3,u]\ne0$, which gives the first assertion again.
The full word-length truncation, and not only the part of least
geometric depth, enters Theorem~\ref{thm:63.14}: by Proposition~\ref{prop:62.12}(a), the nonzero element
$[\sigma_3,\sigma_9]-3[\sigma_5,\sigma_7]$ of the free motivic Lie algebra has zero part of geometric depth two, and the faithfulness of the
motivic action \cite[Conjecture~1, deduced from Theorem~1.1]{Bro12} ensures that a nonzero Lie direction is not lost in all word coefficients.

\subsection{The order of the rational approximants}
\label{sec:63.7}

For $n\ge2$ define the rational numbers
\begin{equation}\label{eq:63.30}
  c_n(m)=[x^{n-1}yy]\,\widehat B_{n+1}(m),\qquad c_*(m)=[w_*]\,\widehat B_9(m),
\end{equation}
of weight $n$ and $8$ respectively.  By Theorem~\ref{thm:63.5} they converge, as $m\to\infty$, to the corresponding coefficients of $B$, the genuine $B=pF(y)$ under \ref{item:(I1')}
(\S\ref{sec:63.2}), which by
\ref{item:(Y1)}, \ref{item:(Y2)} and Proposition~\ref{prop:61.3} are
\begin{equation}\label{eq:63.31}
  c_n=-(1-p^{-n})\zeta_p(n),\qquad c_*=(1-p^{-8})\zeta_p(3,5)+\bigl(6-p^{-3}-6p^{-5}+p^{-8}\bigr)ab .
\end{equation}
The second limit is \eqref{eq:61.15}.  For the first, in $B=\mathcal E^{-1}y\,\mathcal E$, $\mathcal E=\Phi(A)$, at
$x^{n-1}yy$ only the splitting at the last letter contributes (the other leaves $\mathcal E[y]=0$), giving
$\mathcal E^{-1}[x^{n-1}y]=(-1)^n\mathcal E[yx^{n-1}]$; the depth-one coefficients of $\mathcal E$ are those of the depth-one part
$\sum_kc'_k\operatorname{ad}_x^ky$ of $\log\mathcal E$, so $\mathcal E[yx^{n-1}]=(-1)^{n-1}\mathcal E[x^{n-1}y]$ and
$\mathcal E^{-1}[x^{n-1}y]=-\mathcal E[x^{n-1}y]$; finally $\mathcal E[x^{n-1}y]=(1-p^{-n})\Phi(P)[x^{n-1}y]=(1-p^{-n})\zeta_p(n)$, since in
depth one the cocycle is additive and $D$ multiplies weight $n$ by $p^{-n}$.

Fix a finite list of these coordinates of distinct weights, which may contain the coordinate $*$ of weight $8$ in place of $c_8$, and write
$\mathbf c(m)$ and $\mathbf c$ for the vectors.

\begin{theorem}\label{thm:63.15}
Assume \ref{item:(I1')}.  Let $Q\in\Cp[X_1,\dots,X_s]$ be a nonzero polynomial in the listed coordinates, and let $t=\operatorname{ord}_{\mathbf c}Q$
be its order of vanishing at $\mathbf c$ \textup{(}$t=0$ if $Q(\mathbf c)\ne0$\textup{)}.  There is an integer $J_Q\ge0$ such that for all
sufficiently large $M$,
\begin{equation}\label{eq:63.32}
  \min_{M\le m\le M+J_Q}v_p\bigl(Q(\mathbf c(m))\bigr)=\frac t{p-1}\,M+O_Q\bigl(\log(M+1)\bigr),
\end{equation}
and the error in the upper bound can be taken $O_Q(1)$.  In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the sequences $\mathbf c(m)$ of distinct weights are algebraically independent over $\Cp$ as eventual sequences;
\item every nonconstant linear combination of their errors has exact lower exponential rate $1/(p-1)$ on bounded windows;
\item under \ref{item:(Y1)} and \ref{item:(Y2)}, the same order formula holds after the invertible polynomial change of coordinates \eqref{eq:63.31} to the single and
  double zeta values and their approximants.
\end{enumerate}
\end{theorem}

The order $t$ in \eqref{eq:63.32} is the order of vanishing at the limit point.  The proof occupies the rest of this
subsection.

\subsubsection*{Colored harmonic sums}
For a string of letters $(b_i,s_i)$ with $b_i\in\Cp^\times$ and $s_i\ge1$, put
\begin{equation}\label{eq:63.33}
  S_{(b_1,s_1)\cdots(b_d,s_d)}(m)=\sum_{0<j_1<\dots<j_d<m}\ \prod_{i=1}^d\frac{b_i^{j_i}}{j_i^{s_i}},
\end{equation}
with the empty sum equal to $1$.  The product of two such sums has a quasi-shuffle expansion: the two chains of indices are interlaced, and
at equal indices letters multiply by $(b,s)(b',s')=(bb',s+s')$; in maximal number of letters the product is the shuffle product.  Let
$\Gamma\subset\Cp^\times$ be a finitely generated group containing the colors used, and $L$ the order of its torsion subgroup; on the
progression $m\equiv0\pmod L$ we identify exponential bases that differ by a torsion factor.  Consider finite formal combinations, with
coefficients in $\Cp(m)$, of the symbols $e_{c,w}=c^mS_w(m)$; the length of $e_{c,w}$ is the number of letters of $w$.  The shift
$E\colon m\mapsto m+L$ acts on symbols by expanding \eqref{eq:63.33} on the added interval; its action is triangular in length:
for $w=u(b,s)$,
\[
  E\,e_{c,w}=c^Le_{c,w}+c^L\Bigl(\sum_{j=0}^{L-1}\frac{b^j}{(m+j)^s}\Bigr)e_{cb,u}+(\text{symbols of length}\le|w|-2),
\]
because $S_w(m+L)=S_w(m)+\sum_{j=0}^{L-1}\frac{b^{m+j}}{(m+j)^s}S_u(m+j)$ and $S_u(m+j)=S_u(m)+(\text{shorter})$.

The following lemma is in the spirit of the difference-field methods of Karr \cite{Kar81} and Schneider \cite{Sch01} for nested sums; the assertion needed
here concerns a single shift orbit, and we prove it.

\begin{lemma}\label{lem:63.16}
Let $f$ be a formal combination of maximum length $d$ with a nonzero coefficient on a symbol $e_{c,w}$ of length $d$, where $w$ has colors
$b_1,\dots,b_d$.  Then there are polynomials $P_0(m),\dots,P_J(m)$ and a nonzero polynomial $Q_0(m)$ over $\Cp$ with
\begin{equation}\label{eq:63.34}
  \sum_{i=0}^JP_i(m)\,f(m+iL)=Q_0(m)\,(cb_1\cdots b_d)^m
\end{equation}
on the progression $m\equiv0\pmod L$.  In particular the evaluations of the formal symbols are linearly independent over $\Cp(m)$, with the
stated identification of torsion exponentials.
\end{lemma}

\begin{proof}
Let $V$ be the $\Cp(m)$-span of the shifts $E^if$.  It is finite-dimensional, since a shift only removes terminal blocks of the finitely many
words present and multiplies the exponential bases by products of their colors.  Let $\operatorname{pr}$ be the projection to the symbols of
the top length of a vector.

\emph{Step 1 (constant rows).}  Let $X$ be the space of combinations of symbols of a fixed length $\ell$, and $W\subset X$ a subspace stable
under $E$, which acts on $X$ (modulo shorter symbols) diagonally and semilinearly: $E(\sum g_ke_k)=\sum g_k(m+L)c_k^Le_k$.  Then the reduced
row-echelon basis of $W$ consists of rows with constant coefficients, each supported on symbols of one character class.  Indeed, if
$r=e_{k_0}+\sum g_ke_k$ is such a basis row, then $c_{k_0}^{-L}Er$ lies in $W$ and has the same pivot entries, so it equals $r$; hence
$g_k(m+L)=(c_{k_0}/c_k)^Lg_k(m)$.  A nonzero rational function with $g(m+L)=\kappa g(m)$ has $\kappa=1$, by its behaviour at infinity, and is
then periodic, hence constant; and $\kappa=1$ means that $c_k/c_{k_0}$ is torsion.

\emph{Step 2 (lowering the length).}  Suppose a subspace $V'\subseteq V$, stable under $E$, contains a vector whose top length is $\ell$ and
whose coefficient on a symbol $e_{c',w'}$ of length $\ell$, with $w'=u'(b',s')$, is nonzero.  The top-length projections of the vectors of $V'$
of top length $\ell$ form an $E$-stable space; by Step~1 some basis row has a nonzero entry on $e_{c',w'}$ and is constant and supported on the
class of $c'$; let $v\in V'$ project to it.  Since the top part of $v$ is a constant combination of symbols with the character $c'$ (up to
torsion), $(E-c'^L)v$ has length at most $\ell-1$.  Its coefficient on $e_{c'b',u'}$ is
\[
  c'^L\Bigl(b'^Lg(m+L)-g(m)+\sum_{\xi,s}\kappa_{\xi,s}\sum_{j=0}^{L-1}\frac{(b'\xi)^j}{(m+j)^s}\Bigr),
\]
where $g$ is the coefficient of $v$ on $e_{c'b',u'}$ and $\kappa_{\xi,s}$ is the constant coefficient of $v$ on the top symbol
$e_{c',u'(b'\xi,s)}$, $\xi$ running over the $L$-th roots of unity in $\Gamma$; no other symbol contributes to this coefficient, since drops of
two or more letters land in length $\le\ell-2$ and the top of $v$ is supported on the character $c'$.  Suppose this coefficient vanished.  The
sum over $\xi,s$ has at most one pole in each orbit of $\mathbb Z$ acting on $\Cp$ by translation by $L$, namely at some $-j$, $0\le j<L$.  If
$g$ had a pole in such an orbit, its pole furthest in the positive direction would be a pole of $g(m)$ but not of $g(m+L)$, and the point $L$
below its pole furthest in the negative direction would be a pole of $g(m+L)$ but not of $g(m)$: two poles of $b'^Lg(m+L)-g(m)$ in one orbit,
which is impossible.  So $g$ is a polynomial.  The right side tends to $0$ at infinity, and $b'^Lg(m+L)-g(m)$ is a polynomial, so both vanish
identically.  Taking principal parts at $m=-j$ gives $\sum_\xi\kappa_{\xi,s}(b'\xi)^j=0$ for $0\le j<L$ and each $s$; as the matrix
$(\xi^j)$ is invertible in characteristic zero, all $\kappa_{\xi,s}=0$, contradicting $\kappa_{1,s'}\ne0$.  So $(E-c'^L)v\in V'$ has top length
$\ell-1$ with a nonzero coefficient on $e_{c'b',u'}$.

\emph{Step 3.}  Start with $V'=V$, $\ell=d$ and the symbol $e_{c,w}$.  Applying Step~2 $d$ times, each time to the $E$-stable span of the
vector just obtained, produces a vector of $V$ of length $0$ with a nonzero coefficient on the length-zero symbol of character
$c^*=cb_1\cdots b_d$.  Step~1 in length $0$ gives a vector of $V$ equal to $\kappa\,(c^*)^m$ with $\kappa\in\Cp^\times$.  Writing it as a
combination of the $E^if$ with coefficients in $\Cp(m)$ and clearing denominators gives \eqref{eq:63.34}.

All the shift rules are identities of actual sequences.  So a formally nonzero combination does not vanish as a sequence on the progression,
by \eqref{eq:63.34}; this is the linear independence.
\end{proof}

If $Q_0$ has degree $a$, at least one of $Q_0(m),Q_0(m+L),\dots,Q_0(m+aL)$ has valuation bounded above independently of $m$, since their
$a$-th finite difference is the nonzero constant $a!\,L^a$ times the leading coefficient.  The $P_i$ are bounded at integers.  So, if
$v_p(c^*)\ge0$, then on every window $[M,M+J']$ of a fixed length $J'$ some value satisfies
\begin{equation}\label{eq:63.35}
  v_p\bigl(f(m)\bigr)\le v_p(c^*)\,M+O_f(1);
\end{equation}
the use of a whole window allows passage to the progression.

\subsubsection*{The top symbols of the approximants}
In the variable $v=z/(1-z)$, with $\varpi(v)=(1+v)^p-v^p=\prod_{\xi^p=1,\ \xi\ne1}\bigl(1-(\xi-1)v\bigr)$, equation \eqref{eq:63.2} becomes
\begin{equation}\label{eq:63.36}
  dK=[x,K]\,d\log v+\bigl((y-x)K+Kx-KB\bigr)\,d\log(1+v)+\tfrac1pKB\,d\log\varpi(v),
\end{equation}
because $dz/z=d\log v-d\log(1+v)$, $dz/(1-z)=d\log(1+v)$ and $z^{p-1}dz/(1-z^p)=d\log(1+v)-\tfrac1pd\log\varpi(v)$.  The forms
$d\log(1-av)$ that occur have parameters in $\mathcal A_p=\{-1\}\cup\{\xi-1:\ \xi^p=1,\ \xi\ne1\}$.  For a chain of $k$ such forms, with
parameters $a_1,\dots,a_k$, the outer form first, the iterated integral $I_{a_1,\dots,a_k}$ from $v=0$ satisfies
\begin{equation}\label{eq:63.37}
  m\,[v^m]I_{a_1,\dots,a_k}=(-1)^ka_1^m\,S_{(a_k/a_{k-1},1)\cdots(a_2/a_1,1)}(m),
\end{equation}
by expanding $d\log(1-at)=-\sum_{n\ge1}a^nt^{n-1}dt$ successively.  Letters $d\log v$ raise exponents $s$ or introduce factors rational in $m$,
but do not produce colored letters; and a terminal $d\log v$ acting on the constant term is $0$, since $[x,1]=0$.  So every coordinate of
\eqref{eq:63.14} has a finite formal expansion of the kind in Lemma~\ref{lem:63.16}.

\begin{lemma}\label{lem:63.17}
The colored length of $\widehat B_r(m)$ is at most $r-1$.  Modulo shuffle products of two symbols of positive length, its part of length
$r-1$ is the part obtained from \eqref{eq:63.36} with $B=y$ and all $r$ forms of nonzero parameter.
\end{lemma}

\begin{proof}
In an iterated term with $k$ operator slots, carrying letters $x$, $y$ or substituted components $\widehat B_{s_i}$ of lengths $s_i$, the word
length is $r=k+\sum_i(s_i-1)$.  By \eqref{eq:63.37} and induction on $r$ in \eqref{eq:63.14}, its colored length is at most
$k-1+\sum_i(s_i-1)=r-1$, with equality only if all $k$ forms have nonzero parameter.  A term with $k=1$ in length $r\ge2$ would carry the
excluded $B_r$.  If a substitution $\widehat B_{s_i}$ with $s_i\ge2$ occurs in a term of maximal length, the term is a product of the outer
iterated integral, of positive colored length since $k\ge2$, and of colored sums of positive length; its top part is their shuffle product.
\end{proof}

Fix a $p$-th root of unity $\xi\ne1$, put $a=\xi-1$, and use the two letters $\mathsf b=(-a,1)$ and $\mathsf e=(1,1)$.  For $n\ge1$ let
\begin{equation}\label{eq:63.38}
  Q_n=[\cdots[[\mathsf b,\mathsf e],\mathsf e],\dots,\mathsf e]=\sum_{t=0}^{n-1}(-1)^t\binom{n-1}t\,\mathsf e^t\mathsf b\,\mathsf e^{n-1-t},
\end{equation}
with $n-1$ letters $\mathsf e$.  Pair words with words by the dual basis.  A Lie word pairs to zero with a shuffle product of two nonempty
words, because Lie words are primitive for the coproduct dual to the shuffle product.  In \eqref{eq:63.37}, a word contributing to $Q_n$
has exactly one ratio $-a$ and all others $1$.  The parameter $-1$ has valuation $0$ and the parameters $\xi'-1$ have valuation $1/(p-1)$; a
ratio $a_{i+1}/a_i=-a$, of valuation $1/(p-1)$, forces $a_i=-1$ and $a_{i+1}=a$.  So the parameter string is
$(-1,\dots,-1,a,\dots,a)$ with both runs nonempty, and its outer exponential base $(-1)^m$ cancels against the sign $(-1)^{m+1}$ of
\eqref{eq:63.11}: the outer base is $1$.  With $B=y$ the operators attached in \eqref{eq:63.36} to the parameters $-1$ and $a$ are
$(y-x)K+Kx-Ky=\operatorname{ad}_{y-x}K$ and $\tfrac1pKy$, that is $\operatorname{ad}_{y-x}$ and $R_y/p$, with $R_y$ right multiplication by
$y$.  The inner forms are the ones with parameter $a$.  So, up to the common nonzero sign $(-1)^{r+1}$, the pairing of the top symbol of
$\widehat B_r(m)$ in length $n=r-1$ with $Q_n$ is the word coefficient of
\begin{equation}\label{eq:63.39}
  \sum_{j=1}^{r-1}(-1)^{j-1}\binom{r-2}{j-1}p^{-j}\operatorname{ad}_{y-x}^{\,r-j}(y^j),
\end{equation}
where $j$ is the number of parameters equal to $a$: the colored word of the string $(-1)^{r-j}a^j$, read as in \eqref{eq:63.37}, is
$\mathsf e^{j-1}\mathsf b\,\mathsf e^{r-j-1}$, whose coefficient in $Q_{r-1}$ is $(-1)^{j-1}\binom{r-2}{j-1}$.

\begin{lemma}\label{lem:63.18}
The pairing \eqref{eq:63.39} is nonzero for every coordinate $c_n(m)$, $n\ge2$, and for $c_*(m)$.
\end{lemma}

\begin{proof}
At $x^{r-2}yy$ ($r=n+1$) only $j=1,2$ contribute.  For $j=1$, in
\[
  \operatorname{ad}_{y-x}^{r-1}(y)=\sum_i\binom{r-1}i(-1)^{r-1-i}(y-x)^iy(y-x)^{r-1-i}
\]
the word $x^{r-2}yy$ arises with the original $y$
in position $r-1$ ($i=r-2$, coefficient $(r-1)(-1)^{1}(-1)^{r-2}$) or in position $r$ ($i=r-1$, coefficient $(-1)^{r-2}$); the sum is
$-(r-2)(-1)^{r-2}$.  For $j=2$ only the term in which every factor contributes $-x$ on the left survives, with coefficient $(-1)^{r-2}$.  So
\eqref{eq:63.39} at $x^{r-2}yy$ is
\[
  -(r-2)(-1)^{r-2}p^{-1}-(r-2)(-1)^{r-2}p^{-2}=-(r-2)(-1)^{r-2}(p^{-1}+p^{-2})\ne0 .
\]

At $w_*=x^2yx^4yy$ ($r=9$), the coefficient of $\operatorname{ad}_{y-x}^8(y)$ is $\binom82-\binom87+1=28-8+1=21$, from the three positions
$3,8,9$ of the original $y$ (in each case the remaining factors contribute $-x$ six times and $y$ twice); the coefficient of
$\operatorname{ad}_{y-x}^7(y^2)$ is $1$, since the only consecutive pair of letters $y$ is the terminal one; and the terms with $j\ge3$ vanish,
as $w_*$ has no three consecutive letters $y$.  So the pairing is $21/p-7/p^2\ne0$.  By Lemma~\ref{lem:63.17} the substitutions of the
lower components contribute only shuffle products of positive length, which pair to zero with $Q_n$.
\end{proof}

The first computation applies to even $n$ as well.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:63.15}}]
Write $\boldsymbol\epsilon(m)=\mathbf c(m)-\mathbf c$.  By Theorem~\ref{thm:63.5}, each component satisfies
\begin{equation}\label{eq:63.40}
  v_p\,\epsilon_i(m)\ge\frac m{p-1}-O\bigl(\log(m+1)\bigr).
\end{equation}
First let $U$ be a nonzero homogeneous polynomial of degree $t\ge1$ in the errors.  Its monomials also have weighted degrees, with the distinct
weights of the coordinates; choose a monomial of maximal weighted degree $d$ with nonzero coefficient.  By Lemma~\ref{lem:63.17} the
maximal colored length of a term of $U(\boldsymbol\epsilon(m))$ is at most $d$, and subtracting the constants $\mathbf c$ does not change the top
symbols.  Pair the part of length $d$ with the concatenation of $t$ Lie words $Q_{n_1}\cdots Q_{n_t}$ of the lengths prescribed by the chosen
monomial, with repetition.  For the coproduct dual to the shuffle product, each $Q_{n_i}$ is primitive, so the pairing of $Q_{n_1}\cdots Q_{n_t}$
with a shuffle of $t$ symbols of positive length is $\sum_\sigma\prod_i\langle Q_{n_{\sigma(i)}},s_i\rangle$, and it is zero against a shuffle of
more than $t$ such symbols.  The weights are distinct, so only the chosen monomial contributes, and its pairing is its coefficient times the
product of the nonzero scalars of Lemma~\ref{lem:63.18} and the factorials of the multiplicities.  All the words concerned have outer
exponential base $1$, exactly $t$ letters $\mathsf b$, and otherwise letters $\mathsf e$; as the pairing is nonzero, at least one such word of length
$d$ has nonzero coefficient, and its terminal exponential $(-a)^t$ has valuation $t/(p-1)$.  By Lemma~\ref{lem:63.16} and
\eqref{eq:63.35}, on every sufficiently long window of fixed length,
\begin{equation}\label{eq:63.41}
  \min v_p\,U(\boldsymbol\epsilon(m))\le\frac{tM}{p-1}+O_U(1),
\end{equation}
while \eqref{eq:63.40} gives the lower bound $tM/(p-1)-O_U(\log(M+1))$ on the window.  For a general $Q$, expand at $\mathbf c$.  If
$t=0$ the result follows from the convergence $\mathbf c(m)\to\mathbf c$.  Otherwise the first nonzero homogeneous Taylor part is a $U$ of degree
$t$, and the remaining parts have valuation at least $(t+1)M/(p-1)-O_Q(\log(M+1))$ on the window, so for large $M$ they cannot cancel the member
of the window furnished by \eqref{eq:63.41}.  This gives \eqref{eq:63.32}.  A nonzero polynomial therefore does not vanish on a tail
of the sequences, which is (1); (2) is the case of a linear $Q$; and (3) follows because a polynomial change of variables with polynomial inverse
preserves the order of vanishing at corresponding points.
\end{proof}

For a rational polynomial $Q$ of order $t\ge1$ at $\mathbf c$, the values $Q(\mathbf c(m))$ are rational, nonzero at some member of every
sufficiently long window, and at such members
\begin{equation}\label{eq:63.42}
  h\bigl(Q(\mathbf c(m))\bigr)\ge\frac{t\log p}{p-1}\,m-O_Q\bigl(\log(m+1)\bigr),
\end{equation}
since the numerator of a nonzero reduced rational number of valuation $v\ge0$ has absolute value at least $p^v$.

Theorem~\ref{thm:63.15} applies to lists containing the even weight $2$, by Lemma~\ref{lem:63.18}; since $c_2=0$ by
\eqref{eq:63.31} and Proposition~\ref{prop:62.14}, the case $Q=X_2$ shows that $c_2(m)$ is a nonzero sequence whose valuations on
bounded windows are exactly $M/(p-1)+O(\log(M+1))$.

\begin{proposition}\label{prop:63.19}
Let $c_i(m)$ be one of the coordinates \eqref{eq:63.30}, with limit $c_i$, and let $\mathcal L_mf=\sum_{j=0}^Ja_j(m)f(m+j)$ with $J$ fixed and
$a_j(m)\in\Cp$.  If $\mathcal L_m1\to0$ and $\mathcal L_mc_i\to1$, then $\max_j|a_j(m)|_p\ge p^{m/(p-1)-O(\log(m+1))}$ for all large $m$.
\end{proposition}

\begin{proof}
$\mathcal L_mc_i-c_i\mathcal L_m1=\sum_ja_j(m)\bigl(c_i(m+j)-c_i\bigr)$ tends to $1$, and each $|c_i(m+j)-c_i|_p\le p^{-m/(p-1)+O(\log m)}$ by
\eqref{eq:63.40}; the ultrametric inequality gives the bound.
\end{proof}

\section{Finite Heisenberg interactions}
\label{sec:64}

In this section $p$ is odd, $k\ge1$ and $h\ge0$ are integers, $n=p^k$, $N=p^{k+h}$ and $R=N/n=p^h$.  Fix compatible roots of unity
$q=\zeta_N$ and $\xi=q^R=\zeta_n$ in $\Cp$, normalize $v(p)=1$, $|x|=p^{-v(x)}$, and put $E_p=1/(p-1)$.  The letters $n,N,R,q,\xi,d$ have
these meanings in this section only.

\subsection{The setting}
\label{sec:64.1}

The finite Kummer label algebra in $s$ variables is
$\mathcal K_{N,s}=\Cp[X_1,\dots,X_s]/(X_1^N-1,\dots,X_s^N-1)$, with the coefficient norm
$\bigl\|\sum_{\mathbf j}c_{\mathbf j}X^{\mathbf j}\bigr\|_{\mathrm K}=\max_{\mathbf j}|c_{\mathbf j}|$, $0\le j_i<N$.  Its unit ball is the integral
coordinate algebra of $\mu_N^s$, and evaluation at $X_i=q^{a_i}$ identifies it with the algebra of functions on the labels
$\mathbf a\in(\mathbb Z/N)^s$; the coefficient norm is not the supremum norm on labels.  The Heisenberg group of level $n$ is
$H_n=(\mathbb Z/n)^3$ with
\[
  (x,y,z)(x',y',z')=(x+x',\,y+y',\,z+z'+xy'),
\]
whose commutator is $[(x,y,0),(x',y',0)]=(0,0,xy'-x'y)$; a primitive central character reads the commutator as $\xi^{xy'-x'y}$, which
does not depend on the choice of section, while the ordered factor $\xi^{xy'}$ does.

For $r\ge1$ the primitive interaction table is $F_{k,r}(\mathbf a,\mathbf b)=\xi^{a_1b_1+\dots+a_rb_r}$ on $(\mathbb Z/N)^{2r}$, the indices being
reduced modulo $n$ in the exponent.  For $d>0$, or $d=\infty$ meaning exact equality, let $\beta_r(k,h,d)$ be the least $b$ for which some
$P\in\mathcal K_{N,2r}$ has $\|P\|_{\mathrm K}\le p^b$ and $|P(q^{\mathbf a},q^{\mathbf b})-F_{k,r}(\mathbf a,\mathbf b)|\le p^{-d}$ at every label.

\begin{theorem}\label{thm:64.1}
For odd $p$,
\begin{equation}\label{eq:64.1}
  \min\Bigl(rk,\frac{kd}{k+2h}\Bigr)-(r+1)E_p\ \le\ \beta_r(k,h,d)\ \le\ \min\Bigl(rk,\frac{kd}{k+2h}+rE_p\Bigr),
\end{equation}
and for exact comparison, at every refinement $h$,
\begin{equation}\label{eq:64.2}
  \beta_r(k,h,\infty)=rk .
\end{equation}
For a single interaction,
\begin{equation}\label{eq:64.3}
  \beta_1(k,h,d)=0\iff d\le\frac1{\varphi(p^k)}+\frac h{p^k}.
\end{equation}
\end{theorem}

The constants in \eqref{eq:64.1} are not optimal.  Consequences:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $h=O(k)$ and $d\ge k+2h$, then $\beta_1(k,h,d)\ge k-2E_p$, which tends to infinity with $k$;
\item if $\beta_1(k,h,k)\le C$, then $k^2\le(C+2E_p)(k+2h)$, so $h=\Omega_p(k^2)$ for bounded $C$;
\item at $h=k^2$, $\beta_1(k,k^2,k)\le k^2/(k+2k^2)+E_p<\tfrac12+E_p$;
\item $\beta_1(k,h,k)=0$ requires $h\ge n\bigl(k-1/\varphi(n)\bigr)$, of order $kp^k$, by \eqref{eq:64.3};
\item no refinement reduces the exact cost, by \eqref{eq:64.2}.
\end{enumerate}

\subsection{Newton diagonalization of the finite Fourier matrix}
\label{sec:64.2}

Put $D_N=(q^{ab})_{0\le a,b<N}$ and $Q_i^{(N)}(X)=\prod_{j=0}^{i-1}(X-q^j)$, $Q_0^{(N)}=1$.  Let $U_N$ be the matrix whose $i$-th row lists the
coefficients of $Q_i^{(N)}$ in increasing monomial order; it is lower triangular unipotent, and it and its inverse are integral, since the
$Q_i^{(N)}$ are monic with integral coefficients.  Put $s_i^{(N)}=Q_i^{(N)}(q^i)$ and $\sigma_i^{(N)}=v(s_i^{(N)})$.

\begin{lemma}\label{lem:64.2}
$U_ND_NU_N^t=\operatorname{diag}\bigl(s_i^{(N)}\bigr)$.
\end{lemma}

\begin{proof}
The $(i,b)$ entry of $U_ND_N$ is $Q_i^{(N)}(q^b)$, which vanishes for $b<i$.  Since $U_N^t$ is upper triangular, $U_ND_NU_N^t$ is upper
triangular; it is symmetric because $D_N$ is, so it is diagonal, with $(i,i)$ entry $Q_i^{(N)}(q^i)=s_i^{(N)}$.
\end{proof}

For $N=p^L$ and $0<j<N$, $q^j$ is a primitive $p^{L-v_p(j)}$-th root of unity, so $v(1-q^j)=p^{v_p(j)}/\varphi(N)$.  Hence
\begin{equation}\label{eq:64.4}
  \sigma_i^{(N)}=\sum_{j=1}^i\frac{p^{v_p(j)}}{\varphi(N)}=\frac i{\varphi(N)}+\sum_{a=1}^{L-1}p^{a-L}\Bigl\lfloor\frac i{p^a}\Bigr\rfloor,
\end{equation}
using $p^{v_p(j)}=1+\sum_{a=1}^{v_p(j)}(p^a-p^{a-1})$.  Replacing the floors by their arguments gives
$(L+E_p)i/N-E_p<\sigma_i^{(N)}\le(L+E_p)i/N$, so
\begin{equation}\label{eq:64.5}
  \Bigl|\sigma_i^{(N)}-\frac{Li}N\Bigr|\le E_p,\qquad \sigma_{N-1}^{(N)}=L,
\end{equation}
the last because $\prod_{t=1}^{N-1}(1-q^t)=N$.  The increments $\sigma_{i+1}-\sigma_i=p^{v_p(i+1)}/\varphi(N)$ lie in $(0,E_p]$, and at level $n$
they are at least $1/\varphi(n)$.  Moreover
\begin{equation}\label{eq:64.6}
  \sigma_{Rt}^{(N)}=\sigma_t^{(n)}+\frac{ht}n\qquad(0\le t<n):
\end{equation}
in \eqref{eq:64.4}, the multiples $j=Rj'$ of $R$ contribute $p^{v_p(j')}/\varphi(n)$ each, that is $\sigma_t^{(n)}$ in total, and for each
$c\in\{0,\dots,h-1\}$ the $t\,p^{h-c-1}(p-1)$ integers $j\le Rt$ with $v_p(j)=c$ contribute $t/n$.

For a two-variable table $F$ put $C=U_NFU_N^t$.  A polynomial $P$ with coefficient matrix $A$ has value matrix $D_NAD_N^t$, and by
Lemma~\ref{lem:64.2} its transformed value matrix is $SU_N^{-t}AU_N^{-1}S$ with $S=\operatorname{diag}(s_i^{(N)})$.  All the unipotent
integral changes of basis are isometries for the entrywise maximum norm.  So the conditions decouple entry by entry: an entry with
$v(C_{ij})\ge d$ may be replaced by $0$, and an entry with $v(C_{ij})<d$ must be reproduced to valuation $v(C_{ij})$.  Hence the least
logarithmic cost at precision $d$ is exactly
\begin{equation}\label{eq:64.7}
  \max_{i,j:\ v(C_{ij})<d}\bigl(\sigma_i^{(N)}+\sigma_j^{(N)}-v(C_{ij})\bigr),
\end{equation}
attained by keeping exactly those entries, dividing by the two diagonal factors and undoing the changes of basis.  The same holds in any number
of variables, tensoring the matrices $U_N$.  At $h=0$ and $r=1$, Lemma~\ref{lem:64.2} gives
\begin{equation}\label{eq:64.8}
  \beta_1(k,0,d)=\max_{\sigma_i^{(n)}<d}\sigma_i^{(n)} .
\end{equation}

\subsection{The refined level}
\label{sec:64.3}

Reduce $Q_i^{(N)}$ modulo $X^n-1$ and write $Q_i^{(N)}(X)\equiv\sum_{\ell=0}^{n-1}c_{i\ell}Q_\ell^{(n)}(X)$.  Put $t=\lfloor i/R\rfloor$.

\begin{lemma}\label{lem:64.3}
$c_{i\ell}=0$ for $\ell<\lceil i/R\rceil$, and otherwise
\begin{equation}\label{eq:64.9}
  v(c_{i\ell})\ge\sigma_i^{(N)}-\sigma_t^{(n)}-\frac{\ell-t}{p\varphi(n)} .
\end{equation}
\end{lemma}

\begin{proof}
The points $1,\xi,\dots,\xi^{\lceil i/R\rceil-1}$ are among the roots $q^0,\dots,q^{i-1}$ of $Q_i^{(N)}$, and Newton interpolation at
$1,\xi,\xi^2,\dots$ is triangular; this gives the vanishing.  For \eqref{eq:64.9} put $Y=X-1$; the factors of $Q_i^{(N)}$ are
$Y+(1-q^j)$, $0\le j<i$.  For $i>0$, a term contributing to the coefficient of $Y^a$ takes $Y$ from the factor $j=0$; relative to
$\sigma_i^{(N)}=\sum_{t'=1}^iv(1-q^{t'})$, its missing valuation is that of a subset of size $a$ of $\{1,\dots,i\}$ containing $i$.  Among these
indices the multiples of $R$ have total valuation $\sigma_t^{(n)}$ and each other index has valuation at most $p^{h-1}/\varphi(N)=1/(p\varphi(n))$,
which is less than the valuation of any multiple of $R$; so for $a\ge t$ the missing valuation is at most $\sigma_t^{(n)}+(a-t)/(p\varphi(n))$.  To
expand $Y^a$ in the basis $Q_\ell^{(n)}$, use $YQ_j^{(n)}=Q_{j+1}^{(n)}+(\xi^j-1)Q_j^{(n)}$ and $Q_n^{(n)}=X^n-1$: the coefficient of
$Q_\ell^{(n)}$ in $Y^a$ has valuation at least $(a-\ell)/\varphi(n)$, since every step that does not raise the index contributes a factor
$\xi^j-1$.  Combining, for $a\ge\ell\ge t$ the bound $\sigma_i^{(N)}-\sigma_t^{(n)}-(a-t)/(p\varphi(n))+(a-\ell)/\varphi(n)$ is weakest at $a=\ell$, which
gives \eqref{eq:64.9}.  The case $i=0$ is clear.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:64.1}}]
Take $F(a,b)=\xi^{ab}$ on the grid of level $N$.  As a bilinear pairing $\langle X^a,X^b\rangle=\xi^{ab}$ on monomials it factors through
$X^n-1$ in each variable, so Lemma~\ref{lem:64.2} at level $n$ gives
\begin{equation}\label{eq:64.10}
  C_{ij}=\sum_{\ell=0}^{n-1}c_{i\ell}c_{j\ell}\,s_\ell^{(n)} .
\end{equation}
Put $u=\lfloor j/R\rfloor$ and $g_{ij}=\sigma_i^{(N)}+\sigma_j^{(N)}-v(C_{ij})$ for $C_{ij}\ne0$.  By \eqref{eq:64.9},
\[
  g_{ij}\le\max_{\ell\ge\max(t,u)}\Bigl(\sigma_t^{(n)}+\sigma_u^{(n)}-\sigma_\ell^{(n)}+\frac{2\ell-t-u}{p\varphi(n)}\Bigr).
\]
By symmetry assume $t\le u$ and write $\ell=u+x$.  Since $\sigma_\ell^{(n)}\ge\sigma_u^{(n)}+x/\varphi(n)$, the bracket is at most
$\sigma_t^{(n)}+(u-t)/(p\varphi(n))+x(2/p-1)/\varphi(n)\le\sigma_t^{(n)}+(u-t)/(p\varphi(n))$, and $\sigma_u^{(n)}-\sigma_t^{(n)}\ge(u-t)/\varphi(n)$ gives
\begin{equation}\label{eq:64.11}
  g_{ij}\le\tfrac12\bigl(\sigma_t^{(n)}+\sigma_u^{(n)}\bigr).
\end{equation}
With \eqref{eq:64.6} and \eqref{eq:64.5}, since $\sigma_i^{(N)}\ge\sigma_{Rt}^{(N)}$ and $\sigma_j^{(N)}\ge\sigma_{Ru}^{(N)}$,
\begin{equation}\label{eq:64.12}
  v(C_{ij})\ge g_{ij}+\frac{h(t+u)}n,\qquad g_{ij}\le\frac{k(t+u)}{2n}+E_p .
\end{equation}
For the tensor product of $r$ copies the gains and valuations add; with $T$ the sum of the $2r$ floor indices,
$v(C)\ge g+hT/n$ and $g\le kT/(2n)+rE_p$.  For an entry used in \eqref{eq:64.7}, $v(C)<d$; eliminating $T$ gives
$g<kd/(k+2h)+rE_p\cdot2h/(k+2h)$, and \eqref{eq:64.11} gives $g\le rk$.  This is the upper bound.

For the lower bound we use diagonal entries that cannot cancel.  Take $i=j=Rt$.  By the vanishing in Lemma~\ref{lem:64.3} there are no
indices $\ell<t$, and evaluation at $\xi^t=q^{Rt}$ gives $c_{Rt,t}=s_{Rt}^{(N)}/s_t^{(n)}$, of valuation $ht/n$.  For $\ell>t$, by
\eqref{eq:64.9} and $\sigma_\ell^{(n)}\ge\sigma_t^{(n)}+(\ell-t)/\varphi(n)$, the $\ell$-term of \eqref{eq:64.10} exceeds the $t$-term in valuation by at
least $(1-2/p)(\ell-t)/\varphi(n)>0$; here $p$ odd is used.  So
\begin{equation}\label{eq:64.13}
  v(C_{Rt,Rt})=\sigma_t^{(n)}+\frac{2ht}n,\qquad g_{Rt,Rt}=\sigma_t^{(n)} .
\end{equation}
For $r$ variables take tensor products of these entries: the entry with indices $(Rt_1,\dots,Rt_r)$ has gain $G=\sum\sigma_{t_l}^{(n)}$ and
valuation $V=G+2hT/n$, $T=\sum t_l$.  Increase the $t_l$ one at a time from $0$ to $n-1$.  The gain starts at $0$, ends at $rk$, and increases
by at most $E_p$ at each step.  If some entry has $V\ge d$, consider the first one: there $G\ge kT/n-rE_p$ by \eqref{eq:64.5}, so
$d\le G+2h(G+rE_p)/k$ and $G\ge kd/(k+2h)-rE_p$; the preceding entry has $V<d$, is usable in \eqref{eq:64.7}, and has gain at
least $G-E_p$.  If no entry has $V\ge d$, the last one is usable, with gain $rk$.  This gives the lower bound in \eqref{eq:64.1}.  For
$d=\infty$ the last tensor diagonal entry is usable and has gain $rk$, which with the upper bound gives \eqref{eq:64.2}; equivalently,
the exact native Fourier coefficients of one interaction all have absolute value $|1/n|=p^k$, and passing to a finer grid only inserts zero
coefficients.

For \eqref{eq:64.3}: an entry with $i,j<R$ has $t=u=0$ and gain at most $0$ by \eqref{eq:64.11}.  If one index is at least $R$,
the entry has valuation at least $\sigma_R^{(N)}$: every column of $F$ is a column of $D_N$, and row $i$ of $U_ND_N$, $Q_i^{(N)}(q^b)$, is divisible
by $s_i^{(N)}$, since $\prod_{j<i}(q^b-q^j)=s_i^{(N)}\binom bi_q$ with an integral $q$-binomial coefficient (and $0$ for $b<i$); similarly for
columns.  So for $d\le\sigma_R^{(N)}$ only entries with $i,j<R$ are used, and $\beta_1=0$, the entry $(0,0)$ having gain $0$.  The entry with indices
$(1,R)$ is exactly $s_R^{(N)}$: the first argument polynomial is $X-1$, so the pairing evaluates $Q_R^{(N)}$ at $\xi$ minus its value at $1$, that
is $s_R^{(N)}-0$.  Its gain is $\sigma_1^{(N)}>0$; so for $d>\sigma_R^{(N)}$, $\beta_1>0$.  Finally
$\sigma_R^{(N)}=\sigma_1^{(n)}+h/n=1/\varphi(n)+h/n$ by \eqref{eq:64.6}.

The consequences: (i) at $d\ge k+2h$ the lower bound is at least $k-2E_p$; (ii) is the lower bound at $d=k$; (iii) is the upper bound at $h=k^2$,
$d=k$; (iv) and (v) are \eqref{eq:64.3} and \eqref{eq:64.2}.
\end{proof}

\subsection{Arithmetic construction, separation rank and sections}
\label{sec:64.4}

At $h=k^2$, $d=k$ and $r=1$, Theorem~\ref{thm:64.1} gives $\beta_1<1$ for $p\ge3$, and the truncation construction of
\eqref{eq:64.7} gives a polynomial of Kummer norm less than $p$.  The construction is arithmetic: all entries before truncation lie
in $\mathbb Q(\zeta_N)$, which has a unique place above $p$, and the decisions to keep an entry are decisions about its valuation there.  If the
norm bound is $p^B$ with $B$ a nonnegative integer, write each $p^Bc$, $c$ a coefficient, in the integral power basis of $\mathbb Z_p[\zeta_N]$,
replace each coordinate by its integer representative in $[0,p^{B+\lceil d\rceil})$ and divide by $p^B$.  Each coefficient changes by at most
$p^{-\lceil d\rceil}$, so the polynomial changes by at most $p^{-d}$ at every label, no place away from $p$ acquires a denominator, and at every
archimedean embedding the coefficients have absolute value at most $\varphi(N)p^{\lceil d\rceil}$.  So the affine logarithmic height of the
coefficient vector, including the coordinate $1$, satisfies
\begin{equation}\label{eq:64.14}
  h_{\mathrm{aff}}\le\log\varphi(N)+(B+\lceil d\rceil)\log p .
\end{equation}
Under a change of marking $q\mapsto q^a$ one transports the power basis and the polynomial by that automorphism.  At precision $p^{-k}$ this gives
an approximate bounded-denominator interpolant of coefficient height $O_p(k^2)$.

\begin{theorem}\label{thm:64.4}
The least $m$ for which $\xi^{ab}$ \textup{(}$0\le a,b<n$\textup{)} is approximated to pointwise error at most $p^{-d}$ by
$\sum_{i=1}^mf_i(a)g_i(b)$, with arbitrary functions $f_i,g_i$, is
\begin{equation}\label{eq:64.15}
  m=\#\{0\le i<n:\ \sigma_i^{(n)}<d\}.
\end{equation}
In particular the exact rank is $n$, and at $d=k$ the rank is at least $n(1-E_p/k)-1$.
\end{theorem}

\begin{proof}
Multiplication by $U_n$ on the left and $U_n^t$ on the right preserves rank and the error bound, and turns the target into
$\operatorname{diag}(s_i^{(n)})$.  On the principal block of the indices with $\sigma_i^{(n)}<d$, divide each row by $s_i^{(n)}$: the approximating matrix
becomes the identity plus a matrix whose entries have absolute value less than $1$, which is invertible.  So the block size is a lower bound;
keeping exactly those diagonal entries and undoing the changes of basis attains it.  The estimate at $d=k$ follows from
$\sigma_i^{(n)}\le(k+E_p)i/n$.
\end{proof}

The bound persists with arbitrary additional labels, if the separated form is required: restrict the approximant to one set of representatives of
the original labels.

\emph{Sections.}  Let $s(v)$ be any section of $H_n\to(\mathbb Z/n)^2$ and $f(v,w)$ its central multiplication factor, read by a primitive central
character.  Then $f(v,w)/f(w,v)=\xi^{v_1w_2-v_2w_1}$, an interaction of rank two in the sense of Theorem~\ref{thm:64.1} up to a
permutation and an inversion of variables, which are isometries of the Kummer norm.  The Kummer norm is submultiplicative, so if the ordered
factors and their inverses have norm at most $p^b$, the commutator has norm at most $p^{2b}$, and for exact comparison $b\ge k$ by
\eqref{eq:64.2}.  The triangular section attains this bound; no central change of section improves it.  The same reasoning applies to
approximate factors of unit pointwise size, with the same precision.

\emph{Matrices.}  Let $X,Y$ be linear operators with $XY=\xi YX$ on a central eigenspace on which $X^n=Y^n=1$, $\xi$ primitive.  Put
$E_i=\frac1n\sum_a\xi^{-ia}X^a$ and $G_j=\frac1n\sum_b\xi^{-jb}Y^b$.  Since $Y$ maps the $\lambda$-eigenspace of $X$ to the $\xi\lambda$-eigenspace,
$E_iY^bE_i=0$ for $b\not\equiv0$, so $E_iG_jE_i=\frac1nE_i$; where $E_i\ne0$, $E_iG_j$ has the eigenvalue $1/n$ on the image of $E_i$, so in every
nonarchimedean operator norm
\begin{equation}\label{eq:64.16}
  \|E_iG_j\|\ge p^k .
\end{equation}
The $E_iG_j$ are the Fourier coefficients of the ordered table $X^aY^b$.  The bound is attained in the basis with $Xe_i=\xi^ie_i$,
$Ye_i=e_{i+1}$, and the same argument forces dimension at least $n$ on a primitive central sector.  If the space carries a norm with an orthonormal
basis containing an $X$-eigenvector $e$, of eigenvalue $\lambda$, in the primitive central sector, then $\lambda^{-a}Y^{-b}X^aY^be=\xi^{ab}e$; so an
approximation of the operator table with norm cost $p^b$ and precision $p^{-d}$ produces, on the $e$-coordinate, an approximation of $\xi^{ab}$ of
cost at most $p^{2b}$ and precision $p^{-d}$, and
\begin{equation}\label{eq:64.17}
  2b\ge\beta_1(k,h,d).
\end{equation}

\emph{Exact compatibility.}  Suppose approximate central values $P_k$ on compatible label systems satisfy $|P_k-F_k|\to0$ uniformly and
$P_{k+1}^p=P_k$ exactly, where $F_k$ are the actual central phases, which satisfy the same compatibility.  For large levels $|P_j|\le1$, and for
$j>k$, $|P_k-F_k|=|P_j^{p^{j-k}}-F_j^{p^{j-k}}|\le|P_j-F_j|$; letting $j\to\infty$ gives $P_k=F_k$.  So an exactly compatible approximation of this
kind is the exact interaction, and \eqref{eq:64.2} applies to it at every refinement.

\subsection{Integral models}
\label{sec:64.5}

Let $K$ be a finite extension of $\mathbb Q_p$ with valuation ring $\mathcal O$, uniformizer $\pi_K$ and absolute ramification index $e$.  Let
$G_K$ be a finite group scheme over $K$ of class two with a central subgroup $Z_K$ such that $G_K/Z_K\cong\mu_{p^k}^d$, no section being
prescribed, and suppose the geometric commutator pairing has an element of order $p^k$ in its image.

\begin{theorem}\label{thm:64.5}
If $G_K$ admits a finite flat group model over $\mathcal O$, then $e\ge\varphi\bigl(p^{\lceil k/2\rceil}\bigr)$.  In particular, over a fixed finite
extension of $\mathbb Q_p$ the commutator orders of such models are bounded, and over an unramified $K$ no such model exists already for a primitive
commutator of order $p$.
\end{theorem}

\begin{proof}
\emph{Fact 1.}  In the coordinate algebra of a finite flat group scheme over a discrete valuation ring, the schematic closure of a generic subgroup
is finite flat, and for a generic quotient the intersection of the generic quotient algebra with the integral algebra is a saturated direct summand
of the underlying free module, preserved by the Hopf operations because they preserve it generically and the relevant tensor intersections are
saturated; it is a finite flat model of the quotient.  So a finite flat model of $G_K$ induces a commutative finite flat model $\mathcal V$ of
$V_K=G_K/Z_K$, and the integral central commutator tests descend to $\mathcal V\times\mathcal V$, since their generic functions depend only on the
horizontal coordinates.

\emph{Fact 2.}  After a splitting extension, a character of a finite flat commutative group extends integrally: a generic group-like element of the
finite free Hopf algebra defines an algebra homomorphism on the dual finite algebra whose values are integral over the base, hence lie in the
valuation ring of the extension.

\emph{Fact 3.}  An integral bicharacter $b$ on the product of two $p$-primary Kummer groups with values in a finite central group is trivial.  After
splitting, compose with a central character; an integral function on Kummer groups has integral Fourier coefficients, and the constant Fourier
coefficient of a bicharacter is its mean $1/|V/\operatorname{rad}_{\mathrm{left}}(b)|$, since $\sum_yb(x,y)$ vanishes unless $b(x,-)$ is trivial.  For a
nontrivial pairing of $p$-groups this is not integral.

Let $\mathcal D=\mathcal V^\vee$ be the Cartier dual.  Its generic fibre is the constant group $D=(\mathbb Z/p^k)^d$, so all its generic points extend to
integral sections, $\mathcal D$ being finite over $\mathcal O$.  Let $J\subset D$ be the kernel of reduction of these sections, and
$a(e)=\max\bigl(\{0\}\cup\{a\ge1:\varphi(p^a)\le e\}\bigr)$.  Then $p^{a(e)}J=0$: if $j\in J$ has order $p^a$, some geometric character of the generic
dual takes $j$ to a primitive $p^a$-th root of unity; it extends integrally by Fact~2; since $j$ and $0$ are integral sections with the same reduction,
the value differs from $1$ by an element of $\pi_K\mathcal O'$ in the extension, so $1/\varphi(p^a)=v(\zeta_{p^a}-1)\ge1/e$.  The quotient $D/J$ of the
sections by their reductions is the constant quotient in the connected-\'etale sequence of $\mathcal D$ over the henselian base: the coordinate
ring is semi-local, the identity component is cut out by the idempotent of the local factor through which the counit factors, and the \'etale
quotient is $\mathcal D/\mathcal D^0$ \cite{Tat97}.
By duality $\mathcal V$ contains the Kummer subgroup dual to $D/J$, whose geometric points are $W=J^\perp\supseteq p^{a(e)}V$.  By Fact~3 the commutator
is trivial on $W\times W$, so $[p^{a(e)}x,p^{a(e)}y]=[x,y]^{p^{2a(e)}}=1$ for all geometric horizontal points.  A primitive commutator of order $p^k$ forces
$k\le2a(e)$, that is $\varphi(p^{\lceil k/2\rceil})\le\varphi(p^{a(e)})\le e$.  For $K$ unramified and $k=1$, $e=1<p-1=\varphi(p)$.
\end{proof}

If the horizontal Cartier dual becomes constant only after an extension, the proof applies with the ramification index of that extension.

\begin{proposition}\label{prop:64.6}
Put $m=p^{\lceil k/2\rceil}$, $l=p^{\lfloor k/2\rfloor}$, so $ml=n$, and $K=\mathbb Q_p(\zeta_m)$, of ramification index $\varphi(m)$.  The group $H_n$ with
the Galois action $\sigma(x,y,z)=(\chi(\sigma)x,\chi(\sigma)y,\chi(\sigma)^2z)$, $\chi$ the cyclotomic character modulo $n$, has a finite flat group model
over the valuation ring of $K$.
\end{proposition}

\begin{proof}
Over $K$, $\chi\equiv1\pmod m$.  For the first horizontal coordinate take components indexed by $i=x\bmod m$ and on component $i$ the coordinate
$U=\zeta_n^x$, with $U^l=\zeta_m^i$; for the second, components $j=y\bmod l$ and $V=\zeta_n^y$, with $V^m=\zeta_l^j$; for the central coordinate,
components $c=z\bmod l$ and $W=\zeta_n^{z+c}$, with $W^m=\zeta_l^{2c}$.  These are monic finite free algebras on the components.  They carry the Galois
action: with $a=\chi(\sigma)$, the components are preserved because $a\equiv1\pmod m$ and $l\mid m$, and for the central coordinate
$a^2z+c-a(z+c)=(a-1)(az-c)\equiv0\pmod n$, the two factors being divisible by $m$ and by $l$.  Addition on the horizontal coordinates is multiplication of
$U$ and of $V$, with discrete carries on the component indices; central addition with carry $c+c'=c''+lb$ is $W''=WW'\zeta_m^{-b}$.  The bilinear map
$z=xy$ has component $c=ij\bmod l$ and coordinate
\begin{equation}\label{eq:64.18}
  W=U^jV^i\zeta_m^{(c-ij)/l},
\end{equation}
because $x=i+ma$, $y=j+lb$ and $ml=n$ give $xy\equiv xj+yi-ij\pmod n$.  These integral formulas give the multiplication
$(x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy')$ and the inverse, through central addition and the bilinear map; the group identities hold on the generic fibre,
which is schematically dense by flatness.
\end{proof}

The ramification index $\varphi(m)$ equals the bound of Theorem~\ref{thm:64.5}; the model is an integral model
different from the Kummer model.

\subsection{Horizontal loss and \texorpdfstring{$p$}{p}-divisible groups}
\label{sec:64.6}

Let $\mathcal O$ be a valuation ring over which everything splits, for instance $\mathcal O_{\Cp}$.  Let $V$ be a finite abelian $p$-group and $L$ the
coordinate algebra of a finite flat model of $V$, viewed inside the functions $\mathcal O^V$ on the generic points.  With $A=\mathcal O[\widehat V]$ the Kummer
lattice of characters, Fact~2 gives $A\subset L\subset\mathcal O^V$.  Define the horizontal loss $b(L)=\log_p\sup_{f\in L}\|f\|_{\mathrm K}$, so $b(A)=0$ and
the constant model has loss $\log_p|V|$.  With $I_V(f)=|V|^{-1}\sum_xf(x)$,
\begin{equation}\label{eq:64.19}
  b(L)=-\min_{f\in L}v\bigl(I_V(f)\bigr),
\end{equation}
since each Fourier coefficient of $f$ is $I_V(f\chi^{-1})$ with $\chi^{-1}\in A\subset L$.

\begin{lemma}\label{lem:64.7}
For a generic subgroup $S$ and the quotient $Q=V/S$, with the induced closure and saturated quotient models, $b(V)=b(S)+b(Q)$.
\end{lemma}

\begin{proof}
The quotient algebra $L_Q$, the intersection of $L$ with the functions pulled back from $Q$, is a finite flat Hopf subalgebra of $L$, as in Fact~1 of
the proof of Theorem~\ref{thm:64.5}: over a valuation ring a saturated submodule of a finite free module is a direct summand (the
quotient is finitely generated and torsion-free, hence free), and then $(L\otimes L)\cap(W\otimes W)=L_Q\otimes L_Q$ for
$W=L_Q\otimes\operatorname{Frac}\mathcal O$, so $\Delta(L_Q)\subset L_Q\otimes L_Q$.
Let $P(f)(x)=|S|^{-1}\sum_{s\in S}f(x+s)$ and choose $\alpha$ of valuation $b(S)$.  Applying the mean over $S$ to the second tensor factor of the
comultiplication shows that $\alpha P(L)$ lies in the quotient algebra $L_Q$.  It is an ideal $J$ of $L_Q$, since averaging commutes with multiplication by
functions pulled back from $Q$; it is finitely generated, as the image of $L$, and torsion-free, hence free, so that $J\otimes L$ is a submodule of
$L\otimes L$; and it is a subcomodule, since the translate of an average is the average of the translate (apply $\alpha P$ to the first factor of
the comultiplication and use the saturated quotient in the second; saturated intersections of finite free lattices with generic subspaces are direct
summands over a valuation ring, by elimination with a pivot of maximal absolute value).  Some element of $J$ has unit augmentation, since restriction
$L\to L_S$ is surjective and the minimum in \eqref{eq:64.19} for $S$ is attained.  An ideal $J$ with $\Delta(J)\subset J\otimes L_Q$ and an element
of unit augmentation is the whole algebra: apply multiplication after the antipode on the second factor, using $\sum j_{(1)}\mathcal S(j_{(2)})=\epsilon(j)1$.
So $\alpha P(L)=L_Q$, and as $I_V=I_QP$, comparing the extremal valuations gives the formula.
\end{proof}

\begin{lemma}\label{lem:64.8}
Let $C$ be an algebraically closed complete extension of $\mathbb Q_p$.  If $\mathcal G$ is a $p$-divisible group over $\mathcal O_C$ of
height $d$ and dimension $s$, then $b(\mathcal G[p^k])=k(d-s)$.
\end{lemma}

\begin{proof}
For a split finite flat commutative group with algebra $A$ and augmentation ideal $I$, we first show that the valuation of the ideal of traces
$\sum_xf(x)$, $f\in A$, is the valuation of the zeroth Fitting ideal of $I/I^2$.  Work over the complete valuation ring with algebraically closed residue
field, and separate the component of the identity by lifted idempotents.  On the special fibre the coordinate algebra of the connected finite group is a
truncated polynomial algebra $\kappa[X_1,\dots,X_t]/(X_i^{p^{e_i}})$; this is the classical structure theorem for finite connected group schemes over a
perfect field \cite[Theorem~14.4]{Wat79}, and we recall the argument: induct on the dimension using the subalgebra of $p$-th powers, lift a minimal set of
its generators to $p$-th roots, complete to a minimal set of generators of the augmentation ideal, and adjust the additional generators by elements of the
square of that ideal so that their $p$-th powers vanish; the monomials with exponents below $p$ are independent over the subalgebra of $p$-th powers, by
applying a maximal multi-index of the invariant derivations dual to the chosen generators.  Lift these generators to augmentation elements of the integral
identity component and the relations to $f_i$ reducing to $X_i^{p^{e_i}}$; by flatness and Nakayama's lemma they generate the localized ideal of relations.
Write $f_i=\sum_jM_{ij}X_j$ with $M$ reducing to $\operatorname{diag}(X_i^{p^{e_i}-1})$.  The adjugate relation shows that $u=\det M$, extended by zero on the
other components, annihilates $I$; it is primitive in the integral lattice since its reduction is the nonzero top monomial, and its augmentation $c=\epsilon(u)$
generates the zeroth Fitting ideal of $I/I^2$.  Generically $u=c\,1_{\{0\}}$.  The tensor $\Delta u$ induces an isomorphism $A^*\to A$,
$\lambda\mapsto(\lambda\otimes\mathrm{id})(\Delta u)$; as both are free of the same finite rank, by Nakayama's lemma it suffices that this map be onto
modulo the maximal ideal.  Let $N$ be the span of the $(\lambda\otimes\mathrm{id})(\Delta u)$ modulo the maximal ideal, a subspace of the special-fibre
algebra $A_\kappa$.  It is nonzero, since $(\epsilon\otimes\mathrm{id})(\Delta u)=u$ is nonzero modulo the maximal ideal.  It is an ideal, by the identity
$(f\otimes1)\Delta u=(1\otimes\mathcal Sf)\Delta u$, applied to $\mathcal Sf$ (note $\mathcal S^2=\mathrm{id}$, $A$ being commutative), which gives
$f\cdot(\lambda\otimes\mathrm{id})(\Delta u)=(\lambda'\otimes\mathrm{id})(\Delta u)$ with $\lambda'(a)=\lambda(\mathcal S(f)\,a)$; the identity holds because both sides agree on the generic fibre, where $u=c\,1_{\{0\}}$ and
$\Delta u=c\sum_x1_x\otimes1_{-x}$, and $A\otimes A$ is torsion-free.  By coassociativity, $\Delta(N)\subset A_\kappa\otimes N$: for a basis $(a_j)$ with
dual basis $(a_j^*)$, the coefficient of $a_j$ in $\Delta\bigl((\lambda\otimes\mathrm{id})\Delta u\bigr)$ is $\bigl((\lambda*a_j^*)\otimes\mathrm{id}\bigr)(\Delta u)$,
with $*$ the convolution of functionals.  So the closed subscheme $Z=V(N)$ of the special fibre satisfies $G_\kappa\cdot Z\subset Z$.  If $Z$ had a
$\kappa$-point $z$ ($\kappa$ is algebraically closed), then $Z$ would contain $G_\kappa\cdot z=G_\kappa$, because translation by $z$ is an automorphism of the scheme $G_\kappa$ that factors through $Z$, and $N=0$.  Hence $Z$ is empty and $N=A_\kappa$.
Generically the inverse applied to $1$ is $f\mapsto\sum_xf(x)/c$, which is therefore integral, and the trace of $u$ is $c$.  This proves the claim.

Let $A_k$ be the algebra of $\mathcal G[p^k]$ and $l_k$ the Fitting valuation just computed.  By \eqref{eq:64.19}, $b_k=kd-l_k$.  The exact sequences of
the $p$-divisible group and Lemma~\ref{lem:64.7} give $l_{k+j}=l_k+l_j$; the quotient model in that sequence is the saturated one, by faithfully flat
descent of regular functions.  With $\omega_k=I_k/I_k^2$, the fact that $\mathcal G[p^k]$ is the kernel of $p^k$ on $\mathcal G[p^{2k}]$ gives
$\omega_k=\omega_{2k}/p^k\omega_{2k}$.  Each positive elementary-divisor valuation $a\le2k$ of $\omega_{2k}$ contributes $\min(a,k)$ to that of $\omega_k$, and
$l_{2k}=2l_k$ forces $a=2k$ for each, because $2\min(a,k)\ge a$ with equality only at $a=2k$.  So $\omega_k$ is free over $\mathcal O_C/p^k$; its rank
is $s=\dim\mathcal G$, by the definition of the dimension of a $p$-divisible group, and $l_k=ks$.
\end{proof}

\begin{remark}\label{rem:64.9}
In terms of Fargues' degree $\deg$ of finite flat group schemes \cite[D\'efinition~4]{Far10}, the first part of the proof
says $b(H)=\operatorname{ht}H-\deg H$, which is $\deg H^D$ by \cite[Lemme~4]{Far10}; and $\deg\mathcal G[p^k]=k\dim\mathcal G$ is
\cite[Exemple~2]{Far10}.  The proofs above are self-contained.
\end{remark}

Let $C$ be an algebraically closed complete extension of $\mathbb Q_p$.  By the theorem of Scholze and Weinstein
\cite[Theorem~B $=$ Theorem~5.2.1]{ScW13}, $p$-divisible groups over $\mathcal O_C$ are equivalent to pairs $(T,W)$ with $T$ a finite free $\mathbb Z_p$-module and
$W$ a $C$-subspace of $T\otimes C(-1)$, via $\mathcal G\mapsto(T_p\mathcal G,\operatorname{Lie}\mathcal G\otimes C)$; morphisms correspond to linear maps of the
modules carrying the subspaces into each other.  The Hodge--Tate sequence
$0\to\operatorname{Lie}\mathcal G\otimes C(1)\to T_p\mathcal G\otimes C\to(\operatorname{Lie}\mathcal G^\vee\otimes C)^\vee\to0$ is exact
\cite[Proposition~5.1.6(iii)]{ScW13}, which attributes it to Fargues \cite[Appendix~C to Chapter~2]{FGL08}, and it is compatible with Cartier duality
\cite[p.~50]{ScW13}, so that the subspace of the dual group is the annihilator of that of $\mathcal G$.  We write $F$ for the subspace; only inclusions and
orthogonality are used, so a simultaneous trivialization of the Tate twists is harmless.

Let $T=\mathbb Z_p^d$ and let $B_1,\dots,B_c\colon T\times T\to\mathbb Z_p(1)$ be alternating forms; at level $p^k$ the corresponding central character tests are
the bicharacters $\zeta_{p^k}^{B_j(x,y)}$ on $T/p^kT$.

\begin{theorem}\label{thm:64.10}
Let $\mathcal G$ be a $p$-divisible group over $\mathcal O_C$ of height $d$ with $T_p\mathcal G=T$, and Hodge--Tate subspace $F$.  All the tests
$\zeta_{p^k}^{B_j}$ extend to regular functions on $\mathcal G[p^k]\times\mathcal G[p^k]$ for every $k$ if and only if
\begin{equation}\label{eq:64.20}
  B_j(F,F)=0\qquad\text{for every }j.
\end{equation}
For odd $p$ this condition also gives compatible class-two group models: the central extensions of $\mathcal G[p^k]$ by $\mu_{p^k}^c$ defined by the
bicharacters of $B_j/2$, with the transition maps $(\text{multiplication by }p)\times(z\mapsto z^p)$, whose commutators are the given tests.  For a prescribed
ordered bilinear cocycle $Q_j$ in place of $B_j/2$, the criterion is $Q_j(F,F)=0$.
\end{theorem}

\begin{proof}
Let $f$ be a regular function on $\mathcal G[p^k]\times\mathcal G[p^k]$ whose generic fibre is the bicharacter $\zeta_{p^k}^{B(x,y)}$.  Then $f$ is a unit, since
$f^{p^k}=1$, and the identities expressing bilinearity hold generically and therefore integrally, the finite flat algebras over $\mathcal O_C$ being
torsion-free.  So $f$ is a bilinear morphism to $\mu_{p^k}$, that is, by Cartier duality, a homomorphism $\mathcal G[p^k]\to\mathcal G^\vee[p^k]$; the converse
is clear.  Writing $\mathcal G[p^k](\mathcal O_C)=p^{-k}T/T$, the bicharacters at levels $k$ and $k+1$ satisfy
$e_{k+1}(\iota a,b')=e_k(a,pb')$ for the inclusion $\iota\colon\mathcal G[p^k]\to\mathcal G[p^{k+1}]$, since
$\zeta_{p^{k+1}}^{B(pt,t')}=\zeta_{p^k}^{B(t,t')}$; so the homomorphisms $\mathcal G[p^k]\to\mathcal G^\vee[p^k]$ they define are compatible, and the morphisms
at the finite levels are unique by schematic density.  Hence integrality at every level is equivalent to a morphism $\mathcal G\to\mathcal G^\vee$ of $p$-divisible
groups whose Tate-module map is $b_j\colon T\to T^*(1)$, $x\mapsto B_j(x,-)$.  By the theorem of Scholze and Weinstein, $b_j$ extends if and only if $b_j(F)$ lies in
the subspace of $\mathcal G^\vee$, which is $F^\perp$; that is, $B_j(F,F)=0$ after $C$-linear extension, the twists not affecting vanishing.

For odd $p$, $B_j/2$ is alternating with $(B_j/2)(F,F)=0$, so its bicharacters $c_j$ are integral by the first part.  A bilinear $c_j$ is a $2$-cocycle, so
the extension of $\mathcal G[p^k]$ by $\mu_{p^k}^c$ with this cocycle is associative; the inverse of $(x,z)$ is $(-x,z^{-1})$ because $c_j(x,x)=1$; and the
commutator is $c_j(x,y)/c_j(y,x)=\zeta_{p^k}^{B_j(x,y)}$.  The maps $(\text{multiplication by }p)\times(z\mapsto z^p)$ from level $k+1$ to level $k$ are
homomorphisms of extensions, because $c_{k+1}^p=c_k\circ(p,p)$; the plain inclusion is not, since $c_{k+1}$ restricted to level $k$ is $c_k^p$.  For a
bilinear $Q_j$ the same proof applies.
\end{proof}

For a graph $\Gamma$ on the coordinate labels of $V=(\mathbb Z/p^k)^d$, let each edge $ij$ specify the central commutator
$C_{ij}(x,y)=\xi^{x_iy_j-x_jy_i}$, $\xi=\zeta_{p^k}$; for the complete graph this is the free class-two shear quotient.  Let $\tau(\Gamma)$ be the vertex-cover
number and $\alpha(\Gamma)=d-\tau(\Gamma)$ the independence number.

\begin{corollary}\label{cor:64.11}
Among the $p$-divisible groups $\mathcal G$ over $\mathcal O_C$ with $T_p\mathcal G=\mathbb Z_p^d$ on which every edge commutator is integral at every level,
the least loss $b(\mathcal G[p^k])$ is $k\,\tau(\Gamma)$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:64.10}, $F$ is isotropic for every form $e_i^*\wedge e_j^*$ with $ij$ an edge.  Choose $\dim F$ coordinate functionals whose restrictions
to $F$ form a basis; two of the chosen indices joined by an edge would give $u,w\in F$ with $(e_i^*\wedge e_j^*)(u,w)=1$, so the chosen set is independent and
$\dim F\le\alpha(\Gamma)$.  The coordinate subspace on a maximum independent set $S$ is isotropic and is realized by
$\mu_{p^\infty}^S\times(\mathbb Q_p/\mathbb Z_p)^{S^c}$, whose triangular cocycles are integral because every edge has an endpoint in $S^c$.  Since
$\dim\mathcal G=\dim F$, Lemma~\ref{lem:64.8} gives the loss $k(d-\dim F)\ge k(d-\alpha(\Gamma))=k\tau(\Gamma)$, with equality for this model.
\end{proof}

\begin{corollary}\label{cor:64.12}
Let $\mathcal G$ be a $p$-divisible group over $\mathcal O_C$ of height $2$ on which the commutator of a primitive Heisenberg pair is integral at every level, and
suppose the action of $\GL_2(\mathbb Z_p)$ on $T=\mathbb Z_p^2$ extends to automorphisms of $\mathcal G$ over $\mathcal O_C$.  Then its Hodge--Tate subspace is $0$
and its loss is $2k$.
\end{corollary}

\begin{proof}
By the theorem of Scholze and Weinstein every $g\in\GL_2(\mathbb Z_p)$ preserves $F$.  The two elementary shears have distinct eigenlines, so the only invariant
subspaces of $C^2$ are $0$ and $C^2$, and $C^2$ is not isotropic for the nonzero alternating form.  So $F=0$, and Lemma~\ref{lem:64.8} gives the loss
$2k$.
\end{proof}

\subsection{A Taylor coefficient bound}
\label{sec:64.7}

Let $\mathcal R_n(u)=\prod_{j=0}^{n-1}(1-\xi^ju)^j$ and let $w(u)=\sum_{s\ge0}b_su^s$ be the power series with $w(0)=1$ and $w^n=\mathcal R_n$, that is
$w(u)=\prod_j(1-\xi^ju)^{j/n}$.  The radicand $\mathcal R_n$ is the one of the radical covers $u^n=t$, $v^n=1-t$, $w^n=\mathcal R_n(u)$ of
$\mathbb P^1\smallsetminus\{0,1,\infty\}$; for $n=l$ prime they are the dilogarithmic mod~$l$ Heisenberg coverings of
Hirano and Morishita \cite[\S2.1, (2.1.2) with $c=1$]{HM19}.  Only the power series $w$ is used here.
Its logarithmic derivative is
\begin{equation}\label{eq:64.21}
  \frac{u\,w'(u)}{w(u)}=\sum_{j\ge1}d_ju^j,\qquad d_j=\begin{cases}\dfrac1{1-\xi^j},&n\nmid j,\\[6pt]-\dfrac{n-1}2,&n\mid j:\end{cases}
\end{equation}
indeed it equals $-\frac1n\sum_{j\ge1}\bigl(\sum_{i=0}^{n-1}i\,\xi^{ij}\bigr)u^j$, and for an $n$-th root of unity $z\ne1$,
$\sum_{i=0}^{n-1}iz^i=-n/(1-z)$, while $\sum_ii=n(n-1)/2$.

\begin{proposition}\label{prop:64.13}
For $n=p^k$, $|b_s|_p\le p^{2s/(p-1)}$ for all $s$, and the same bound holds for the coefficients of $w^{-1}$.
\end{proposition}

\begin{proof}
For $n\nmid j$, $\xi^j$ is a primitive $p^a$-th root of unity with $a\ge1$, so $v(1-\xi^j)=1/\varphi(p^a)\le1/(p-1)$ and $|d_j|_p\le p^{1/(p-1)}$; for
$n\mid j$, $(n-1)/2$ is integral.  From $uw'=w\sum_jd_ju^j$, $sb_s=\sum_{j=1}^sd_jb_{s-j}$, and by induction
$|b_s|_p\le p^{s/(p-1)}|s!|_p^{-1}\le p^{2s/(p-1)}$, since $v_p(s!)\le s/(p-1)$.  For $w^{-1}$ the logarithmic derivative changes sign.
\end{proof}

\subsection*{Notation for the remaining sections of this part}
In Sections~\ref{sec:65}--\ref{sec:72} the following
symbols are local.  $N$ is an integer exponent: odd in
Section~\ref{sec:65}, a power $N=l^{\nu}$ of a prime $l$ in
Sections~\ref{sec:66}--\ref{sec:70}, and any integer prime
to $p$ in Section~\ref{sec:71}; $l$ is an auxiliary prime, distinct in general from the prime
$p$ of the $p$-adic periods.  For $N=l^{\nu}$ we write
\[
  \mu(N)=\nu+\frac1{l-1},\qquad \alpha=\frac1{l-1},\qquad
  \delta=\frac1{\varphi(N)},
\]
and $v_l$ is the valuation with $v_l(l)=1$.  A primitive $N$-th root of
unity is written $\zeta$.  For a power series $f=\sum_j f_jv^j$ with
$f_0=1$ over a field with a valuation $v_l$ we write
$s(f)=\limsup_{j\to\infty}(-v_l(f_j)/j)$; the radius of convergence of $f$
is then $l^{-s(f)}$.  We use the same notation $s(f)$ for any power series
$f$.

\section{The class-two tower of the line with several punctures}
\label{sec:65}

\subsection{Setting}\label{sec:65.1}
Let $N\ge3$ be an odd integer and let $\mathbf k$ be a field of
characteristic $0$ containing a primitive $N$-th root of unity $\zeta$.
Let $n\ge1$ and let $p_1,\dots,p_n\in\mathbf k$ be distinct.  Put
$K=\mathbf k(u)$ and $x_i=u-p_i$.  For $a<b$ put $\lambda_{ab}=p_b-p_a$, and
assume
\begin{equation}\label{eq:65.1}
  \text{for every } a<b \text{ there is } \rho_{ab}\in\mathbf k
  \text{ with } \rho_{ab}^N=\lambda_{ab}.
\end{equation}
Let $L_1=K(X_1,\dots,X_n)$ with $X_i^N=x_i$, and for $a<b$ put
\[
  \Theta_{ab}=\prod_{j=0}^{N-1}\bigl(X_a-\zeta^{j}\rho_{ab}\bigr)^{j}\in L_1,
  \qquad L_2=L_1(\theta_{ab}:a<b),\quad \theta_{ab}^N=\Theta_{ab}.
\]
Since the roots of $Y^N-\rho_{ab}^N$ are the $\zeta^j\rho_{ab}$,
\begin{equation}\label{eq:65.2}
  \prod_{j=0}^{N-1}\bigl(X_a-\zeta^{j}\rho_{ab}\bigr)
  =X_a^N-\rho_{ab}^N=x_a-\lambda_{ab}=x_b .
\end{equation}

For $n\ge3$ hypothesis \eqref{eq:65.1} asks, for $a<b<c$, that
$(\rho_{ab},\rho_{bc},\rho_{ac})$ be a point of the Fermat curve
$A^N+B^N=C^N$ with nonzero coordinates in $\mathbf k$.  It is satisfied,
for example, by $N=3$, $\mathbf k=\mathbf Q(\zeta_3,2^{1/3})$ and the
punctures $0,1,2$: the three differences are $1,2,1$, all cubes in
$\mathbf k$.

\begin{lemma}\label{lem:65.1}
Let $\rho\in\mathbf k$, $c\in\mathbf k$, and put
$\Theta(Y)=\prod_{j=0}^{N-1}(Y-\zeta^j\rho)^j\in\mathbf k[Y]$.  In
$\mathbf k[Y]$, for $N$ odd,
\begin{align}
  \Theta(\zeta Y)\,(Y-\zeta^{-1}\rho)^N&=\Theta(Y)\,(Y^N-\rho^N),
  \label{eq:65.3}\\
  \prod_{i=0}^{N-1}(\zeta^iY-c)&=Y^N-c^N .\label{eq:65.4}
\end{align}
\end{lemma}

\begin{proof}
Since $(\zeta Y-\zeta^j\rho)^j=\zeta^j(Y-\zeta^{j-1}\rho)^j$ and
$\prod_{j=0}^{N-1}\zeta^j=\zeta^{N(N-1)/2}=1$ for $N$ odd,
\[
  \Theta(\zeta Y)=\prod_{j=0}^{N-1}(Y-\zeta^{j-1}\rho)^{j}
  =\prod_{i=-1}^{N-2}(Y-\zeta^{i}\rho)^{i+1}
  =\prod_{i=0}^{N-2}(Y-\zeta^{i}\rho)^{i}\cdot
   \prod_{i=0}^{N-2}(Y-\zeta^{i}\rho),
\]
the factor $i=-1$ having exponent $0$.  The first product is
$\Theta(Y)(Y-\zeta^{N-1}\rho)^{-(N-1)}$ and the second is
$(Y^N-\rho^N)(Y-\zeta^{N-1}\rho)^{-1}$; since $\zeta^{N-1}=\zeta^{-1}$ this
is \eqref{eq:65.3}.  For \eqref{eq:65.4},
$\prod_i(\zeta^iY-c)=\prod_i\zeta^i\prod_i(Y-\zeta^{-i}c)
=\zeta^{N(N-1)/2}(Y^N-c^N)=Y^N-c^N$.
\end{proof}

\subsection{The tower}

\begin{theorem}\label{thm:65.2}
In the setting of \S\ref{sec:65.1}:
\begin{enumerate}
\item The group $\mathrm{Gal}(L_1/K)$ is isomorphic to $(\mathbf Z/N)^n$
  and is generated by the automorphisms $\sigma_a$ with
  $\sigma_a(X_a)=\zeta X_a$ and $\sigma_a(X_c)=X_c$ for $c\ne a$.
\item For $c\ne a$, $\sigma_c(\Theta_{ab})=\Theta_{ab}$, and
  \[
    \sigma_a(\Theta_{ab})=\Theta_{ab}\cdot
    \Bigl(\frac{X_b}{X_a-\zeta^{-1}\rho_{ab}}\Bigr)^N .
  \]
\item $L_2/K$ is Galois; $\mathrm{Gal}(L_2/L_1)$ is central in
  $G=\mathrm{Gal}(L_2/K)$ and isomorphic to $(\mathbf Z/N)^{n(n-1)/2}$.  For
  any lifts $s_a\in G$ of the $\sigma_a$, the commutator
  $c_{ab}=s_bs_as_b^{-1}s_a^{-1}$ $(a<b)$ multiplies $\theta_{ab}$ by $\zeta$
  and fixes every $\theta_{a'b'}$ with $(a',b')\ne(a,b)$.  Hence
  $[L_2:K]=N^{n+n(n-1)/2}$.
\item $L_2/K$ is unramified outside $p_1,\dots,p_n,\infty$; $G$ has
  nilpotency class at most $2$ and exponent $N$, and is generated by inertia
  elements of order $N$ at the $p_a$.
\item $L_2\bar{\mathbf k}$ is the maximal extension of
  $\bar{\mathbf k}(u)$ unramified outside $p_1,\dots,p_n,\infty$ whose Galois
  group has class at most $2$ and exponent dividing $N$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The $x_i$ are pairwise non-associate irreducibles of $\mathbf k[u]$.  If
$\prod_ix_i^{m_i}=cf^N$ with $c\in\mathbf k^\times$ and $f\in K$, comparing
orders at $x_i$ gives $N\mid m_i$.  So the classes of the $x_i$ are
independent in $K^\times/K^{\times N}$, and Kummer theory ($\zeta\in\mathbf k$,
$\operatorname{char}\mathbf k\nmid N$) gives (1).

(2) For $c\ne a$ nothing in $\Theta_{ab}$ moves.  For $c=a$ apply
\eqref{eq:65.3} with $Y=X_a$, $\rho=\rho_{ab}$: since
$\sigma_a(\Theta_{ab})=\Theta(\zeta X_a)$ and $X_a^N-\rho_{ab}^N=x_b=X_b^N$ by
\eqref{eq:65.2}, we get (2).

(3) By (2), $\sigma(\Theta_{ab})/\Theta_{ab}\in L_1^{\times N}$ for the
generators $\sigma_a$, hence for every $\sigma\in\mathrm{Gal}(L_1/K)$, since
$\sigma\mapsto\sigma(\Theta_{ab})/\Theta_{ab}$ is a cocycle with values in
$L_1^\times$ and $L_1^{\times N}$ is Galois stable.  So the subgroup of
$L_1^\times/L_1^{\times N}$ generated by the $\Theta_{ab}$ is stable, with
trivial action, and $L_2/K$ is Galois by Kummer theory.  Centrality: let
$t\in\mathrm{Gal}(L_2/L_1)$ with $t(\theta_{ab})=\zeta^{m}\theta_{ab}$ and let
$s\in G$.  By what was just shown, $s^{-1}(\theta_{ab})=\theta_{ab}h$ with
$h\in L_1$, so
$sts^{-1}(\theta_{ab})=s(\zeta^m\theta_{ab}h)=\zeta^m s(s^{-1}\theta_{ab})
=\zeta^m\theta_{ab}$, and $sts^{-1}=t$.

Commutators.  By (2) there are integers $i,j$ with
$s_a(\theta_{ab})=\zeta^i\theta_{ab}X_b/(X_a-\zeta^{-1}\rho_{ab})$ and
$s_b(\theta_{ab})=\zeta^j\theta_{ab}$.  Since $s_b$ fixes $X_a$ and sends $X_b$
to $\zeta X_b$,
\[
  s_bs_a(\theta_{ab})=\zeta^{i+j+1}\theta_{ab}\frac{X_b}{X_a-\zeta^{-1}\rho_{ab}},
  \qquad
  s_as_b(\theta_{ab})=\zeta^{i+j}\theta_{ab}\frac{X_b}{X_a-\zeta^{-1}\rho_{ab}},
\]
and $c_{ab}$, which fixes $L_1$, multiplies $\theta_{ab}$ by $\zeta$.  For a
pair $(a',b')\ne(a,b)$, $a'<b'$, there are three cases, each by (2).  If
$a'\notin\{a,b\}$, both $s_a$ and $s_b$ multiply $\theta_{a'b'}$ by roots of
unity, which commute.  If $a'=a$ and $b'\ne b$, then
$s_a(\theta_{ab'})=\zeta^{i'}\theta_{ab'}X_{b'}/(X_a-\zeta^{-1}\rho_{ab'})$,
while $s_b$ fixes $X_a$ and $X_{b'}$ and multiplies $\theta_{ab'}$ by a root of
unity; the two orders agree.  If $a'=b$ (so $b'>b>a$), then
$s_b(\theta_{bb'})=\zeta^{i''}\theta_{bb'}X_{b'}/(X_b-\zeta^{-1}\rho_{bb'})$,
while $s_a$ fixes $X_b$, $X_{b'}$ and multiplies $\theta_{bb'}$ by a root of
unity; again the orders agree.  So $c_{ab}$ fixes $\theta_{a'b'}$.  The map
$\mathrm{Gal}(L_2/L_1)\to\mu_N^{n(n-1)/2}$,
$t\mapsto(t(\theta_{ab})/\theta_{ab})_{a<b}$, is injective because the
$\theta_{ab}$ generate $L_2$ over $L_1$, and surjective because the $c_{ab}$
map to the standard basis.  This proves (3).

(4) $L_1/K$ is unramified outside the $p_i$ and $\infty$.  Let $w$ be a place
of $L_1$ not over any $p_i$ or $\infty$.  By \eqref{eq:65.2} a factor
$X_a-\zeta^j\rho_{ab}$ is integral at $w$ and the product of these factors is
the unit $x_b$, so each factor is a unit at $w$; hence each $\Theta_{ab}$ is a
unit at $w$ and $L_2/L_1$ is unramified at $w$ (residue characteristic $0$).
Now let $w$ lie over $p_a$.  Then $e(w\mid p_a)=N$, because $x_c$ is a unit at
$p_a$ for $c\ne a$.  The residue $\bar X_{a'}$ of $X_{a'}$ ($a'\ne a$)
satisfies $\bar X_{a'}^N=p_a-p_{a'}$; a factor $X_{a'}-\zeta^j\rho_{a'b'}$
vanishes at $w$ only if $b'=a$, and then for exactly one $j=j(w)$, because
$\zeta$ is primitive and $\rho_{a'a}\ne0$.  That factor has order $N$ at $w$
(the product over $j$ is $x_a$, of order $N$) and the others are units, so
$\operatorname{ord}_w\Theta_{a'b'}\in\{0,\,j(w)N\}$ is a multiple of $N$ and
$L_2/L_1$ is unramified at $w$.  Hence the inertia groups of $L_2/K$ over
$p_a$ are cyclic of order $N$ (tame ramification) and map isomorphically onto
$\langle\sigma_a\rangle$.  Take $s_a$ to generate one of them.  The $c_{ab}$
lie in the subgroup generated by the $s_a$ and generate
$\mathrm{Gal}(L_2/L_1)$ by (3), and the $s_a$ generate the quotient
$\mathrm{Gal}(L_1/K)$; so $G=\langle s_1,\dots,s_n\rangle$.  Class at most $2$
is (3).  Exponent: in a group of class $2$,
$(xy)^N=x^Ny^N[y,x]^{N(N-1)/2}$ and $[y,x]^N=[y,x^N]$; for $N$ odd,
$N\mid N(N-1)/2$, so if $x^N=y^N=1$ then $(xy)^N=1$.  The elements of order
dividing $N$ therefore form a subgroup containing the generators, which is
$G$.

(5) Let $\bar{\mathbf k}$ be an algebraic closure of $\mathbf k$.  The
fundamental group of $\mathbf P^1_{\bar{\mathbf k}}$ minus the $n+1$ points
$p_1,\dots,p_n,\infty$ is generated by elements $\sigma_1,\dots,\sigma_{n+1}$,
$\sigma_j$ a generator of an inertia group at the $j$-th point, subject to the
single relation $\sigma_1\cdots\sigma_{n+1}=1$
\cite[Exp.~XIII, Cor.~2.12]{SGA1} (genus $0$, $n+1$ points; in characteristic
$0$ the prime-to-characteristic fundamental group of loc.\ cit.\ is the whole
fundamental group).
Eliminating $\sigma_{n+1}=(\sigma_1\cdots\sigma_n)^{-1}$, it is the free
profinite group on $\sigma_1,\dots,\sigma_n$.  By \cite[Exp.~V,
Prop.~8.2]{SGA1} it is the Galois group of the maximal extension $\Omega$ of
$\bar{\mathbf k}(u)$ unramified outside $p_1,\dots,p_n,\infty$.  Let $B$ be its
largest quotient of class at most $2$ and exponent dividing $N$.  Then
$B/[B,B]$ is generated by $n$ elements of order dividing $N$, and $[B,B]$ is
generated by the $n(n-1)/2$ commutators $[\bar\sigma_b,\bar\sigma_a]$, $a<b$
(in class $2$ the commutator map is bimultiplicative), each of order dividing
$N$ because $[g,h]^N=[g^N,h]$.  So $|B|\le N^{n+n(n-1)/2}$.  The proofs of
(1)--(4) hold verbatim over $\bar{\mathbf k}$, so $L_2\bar{\mathbf k}$ is an
extension of $\bar{\mathbf k}(u)$ of degree $N^{n+n(n-1)/2}$, unramified
outside $p_1,\dots,p_n,\infty$, with group of class at most $2$ and exponent
$N$.  The surjections $\pi_1\to B\to\mathrm{Gal}(L_2\bar{\mathbf
k}/\bar{\mathbf k}(u))$ and the order count show that the second is an
isomorphism, which is (5).  (The compositum of two extensions of this type is
again of this type, because class $\le2$ and exponent dividing $N$ are
preserved by subdirect products; so the maximal one exists.)
\end{proof}

\begin{remark}\label{rem:65.3}
For $n=2$ Theorem~\ref{thm:65.2} is known.  For $N=l$ prime, over a
number field containing $\zeta_l$, items (1)--(3) and the ramification in (4)
are \cite[Thm.~2.1.4]{HM19}: with $p_1=0$ and $p_2=c^l$ their radicand
$\varepsilon_l=\prod_{i=1}^{l-1}(c-\zeta_l^iX_1)^i$ satisfies
\[
  \varepsilon_l=(-1)^{l(l-1)/2}\,\zeta_l^{\,l(l-1)(2l-1)/6}\,F^{\,l}\,
  \Theta_{12}^{-1},\qquad F=\frac{x_2}{X_1-c}\in L_1,
\]
where $\rho_{12}=c$.  Indeed $c-\zeta^iX_1=-\zeta^i(X_1-\zeta^{-i}c)$; writing
$j=l-i$ gives $\prod_{i}(X_1-\zeta^{-i}c)^i=\prod_{j=1}^{l-1}(X_1-\zeta^jc)^{l-j}$,
which is $\bigl(\prod_{j=1}^{l-1}(X_1-\zeta^jc)\bigr)^l\Theta_{12}^{-1}$, and
$\prod_{j=1}^{l-1}(X_1-\zeta^jc)=(X_1^l-c^l)/(X_1-c)=x_2/(X_1-c)$.  For $l\ge5$
the constant is $\pm1$, an $l$-th power, so their field is $L_2$; for $l=3$
the constant is $-\zeta_3^2$, and their field equals $L_2$ exactly when
$\zeta_9\in\mathbf k$ (a cube root of $\zeta_3^{2}$ would have to lie in $L_2$,
whose field of constants is $\mathbf k$ by the degree count of (5)).  Hirano
and Morishita note that their extension is a special case of the elementary
extensions of Anderson and Ihara \cite{AI88} and of Wojtkowiak's
polylogarithmic extensions \cite{Woj07} \cite[Rem.~2.1.8(1)]{HM19}.
For every odd $N$
the three-point cover over $\mathbf C$ with group the full mod-$N$ Heisenberg
quotient of the fundamental group, so including the maximality (5) for $n=2$,
is the Heisenberg covering of the Fermat curve in the model of Banerjee and
Merel \cite[Thm.~1, \S2.1, Cors.~33--35]{BM25}, whose radicand is
$\Theta_{12}$ up to $N$-th powers; the exponent of the mod-$N$ Heisenberg group
for $N$ odd is \cite[Prop.~4]{BM25}.
The maximality (5) for every $n$ is a consequence of \cite[Exp.~XIII,
Cor.~2.12]{SGA1} and the order bound in the proof.  What
Theorem~\ref{thm:65.2} adds to these sources is the description over
$\mathbf k$, by the nested radicals $\theta_{ab}$, for $n\ge3$ punctures.
\end{remark}

\subsection{An explicit frame and its inverse}
Index the monomials
\[
  M_{i,e}=\prod_aX_a^{i_a}\prod_{a<b}\theta_{ab}^{e_{ab}},\qquad
  0\le i_a,\,e_{ab}<N,
\]
by their exponent vectors.  Let $\Phi$ be the $|G|\times|G|$ matrix with rows
indexed by $\gamma\in G$, columns by $(i,e)$, and entries
$\Phi_{\gamma,(i,e)}=\gamma(M_{i,e})$.

\begin{theorem}\label{thm:65.4}
In the setting of \S\ref{sec:65.1}:
\begin{enumerate}
\item The $M_{i,e}$ form a $K$-basis of $L_2$.
\item For $\sigma\in G$ let $P(\sigma)$ be the permutation matrix with
  $P(\sigma)_{\gamma,\delta}=1$ if $\delta=\sigma\gamma$ and $0$ otherwise.
  Then $\sigma$ applied to the entries of $\Phi$ gives $P(\sigma)\Phi$, and
  $P(\sigma\tau)=P(\tau)P(\sigma)$.  Equivalently, if $L(\sigma)$ denotes the
  permutation matrix of left translation,
  $L(\sigma)_{\gamma,\delta}=1$ if $\gamma=\sigma\delta$, then
  $\sigma(\Phi)=L(\sigma)^{-1}\Phi$.  If $\mathbf k\subset\mathbf C$ and $s_a$
  is the image of a loop $\gamma_a$ around $p_a$ (for a fixed base point and
  fixed paths), analytic continuation of $\Phi$ along $\gamma_a$ multiplies it
  on the left by $P(s_a)$.
\item $\Phi$ is invertible, and
  $(\Phi^{-1})_{(i,e),\gamma}=|G|^{-1}\gamma(M_{i,e}^{-1})$.
\item Every entry of $\Phi$ is a root of unity times a monomial in the
  $X_c^{\pm1}$, the $\theta_{ab}^{\pm1}$ and the functions
  $(\zeta^iX_a-\zeta^{-1}\rho_{ab})^{\pm1}$; every entry of $\Phi^{-1}$ is
  $|G|^{-1}$ times such an expression.  All of them are regular and
  nonvanishing at every place of $L_2$ not over a puncture or $\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The $X$-monomials with $0\le i_a<N$ are a Kummer basis of $L_1/K$
(Theorem~\ref{thm:65.2}(1)), and the $\theta$-monomials with
$0\le e_{ab}<N$ are a Kummer basis of $L_2/L_1$
(Theorem~\ref{thm:65.2}(3)).

(2) $\sigma(\gamma(M))=(\sigma\gamma)(M)$, so the entrywise action sends row
$\gamma$ to row $\sigma\gamma$, which is $P(\sigma)\Phi$ with the matrix of the
statement.  Since $P(\tau)$ is constant,
$\sigma(\tau(\Phi))=P(\tau)P(\sigma)\Phi$, and $\Phi$ is invertible by (3),
so $P(\sigma\tau)=P(\tau)P(\sigma)$.  Also $P(\sigma)=L(\sigma)^{T}
=L(\sigma^{-1})=L(\sigma)^{-1}$.  If $\mathbf k\subset\mathbf C$, analytic
continuation along $\gamma_a$ acts on germs at the base point by a field
automorphism of $L_2$ over $K$, namely $s_a$; applied to the entries it gives
$P(s_a)\Phi$.

(3) The $(j,j')$ entry of the proposed product is
$|G|^{-1}\operatorname{Tr}_{L_2/K}(M_j^{-1}M_{j'})$.  Write
$M_j^{-1}M_{j'}=X^{i'-i}\theta^{e'-e}$.  If $e'\ne e$, some $e'_{ab}-e_{ab}$
lies in $(-N,N)\smallsetminus\{0\}$, and $c_{ab}$, which fixes $L_1$ and every
other $\theta$, multiplies $M_j^{-1}M_{j'}$ by a nontrivial root of unity; so
its trace to $L_1$ is $0$.  If $e'=e$ its trace to $L_1$ is
$N^{n(n-1)/2}X^{i'-i}$, and the same argument with the $\sigma_a$ shows that
the trace of this to $K$ is $N^n$ if $i'=i$ and $0$ otherwise.  Since
$|G|$ is invertible in characteristic $0$ and $\Phi$ is square, the one-sided
inverse is two-sided.

(4) The multiplicative group generated by the roots of unity, the
$X_c^{\pm1}$, the $\theta_{ab}^{\pm1}$ and the
$(\zeta^iX_a-\zeta^{-1}\rho_{ab})^{\pm1}$ ($i$ modulo $N$) is stable under
every $s_c$: by Theorem~\ref{thm:65.2}(2), $s_c$ sends $\theta_{ab}$
to a root of unity times $\theta_{ab}$ times $1$ or
$X_b/(X_a-\zeta^{-1}\rho_{ab})$, and $s_a$ sends
$\zeta^iX_a-\zeta^{-1}\rho_{ab}$ to $\zeta^{i+1}X_a-\zeta^{-1}\rho_{ab}$, the
index wrapping modulo $N$.  So it is stable under $G$.  Each
$\zeta^iX_a-\zeta^{-1}\rho_{ab}=\zeta^i(X_a-\zeta^{-1-i}\rho_{ab})$ is one of
the factors of \eqref{eq:65.2}, so it is a unit away from the punctures
and $\infty$, as are the $X_c$ and (Theorem~\ref{thm:65.2}(4)) the
$\theta_{ab}$.  The constant $|G|^{-1}$ in $\Phi^{-1}$ is (3).
\end{proof}

\subsection{The Galois action on a fibre}

\begin{proposition}\label{prop:65.5}
Let $E$ be a field of characteristic $0$ containing $\zeta$, the $p_i$ and the
$\rho_{ab}$, and let $u_0\in E$, $u_0\ne p_i$ for all $i$.  Fix $a<b$ and
write $\rho=\rho_{ab}$.  Choose $\xi_a,\xi_b\in\bar E$ with
$\xi_c^N=u_0-p_c$, and $t\in\bar E$ with
$t^N=\Theta_{ab}(\xi_a)=\prod_{j}(\xi_a-\zeta^j\rho)^j$.  For
$\sigma\in\mathrm{Gal}(\bar E/E)$ define $\kappa_c(\sigma)\in\mathbf Z/N$ by
$\sigma(\xi_c)=\zeta^{\kappa_c(\sigma)}\xi_c$, and $s(\sigma)\in\mathbf Z/N$ by
\begin{equation}\label{eq:65.5}
  \sigma(t)=\zeta^{s(\sigma)}\,t\,\frac{\xi_b^{\kappa}}
  {\prod_{i=0}^{\kappa-1}(\zeta^i\xi_a-\zeta^{-1}\rho)},
\end{equation}
where $\kappa\ge0$ is any integer representing $\kappa_a(\sigma)$.  Then $s$ is
well defined, and for all $\sigma,\tau$
\[
  s(\sigma\tau)=s(\sigma)+s(\tau)+\kappa_b(\sigma)\kappa_a(\tau).
\]
So $\sigma\mapsto(\kappa_a(\sigma),\kappa_b(\sigma),s(\sigma))$ is a
homomorphism into the Heisenberg group modulo $N$, that is
$(\mathbf Z/N)^3$ with the law
$(x,y,z)(x',y',z')=(x+x',y+y',z+z'+yx')$.  On the subgroup where
$\kappa_a=0$, $s$ is the Kummer character of $\Theta_{ab}(\xi_a)$.
\end{proposition}

\begin{proof}
The factors $\zeta^i\xi_a-\zeta^{-1}\rho=\zeta^i(\xi_a-\zeta^{-1-i}\rho)$ and
$\Theta_{ab}(\xi_a)$ are nonzero, because by \eqref{eq:65.2} at $u_0$ the
product of the $\xi_a-\zeta^j\rho$ is $u_0-p_b\ne0$.  Applying
\eqref{eq:65.3} at $Y=\zeta^i\xi_a$ for $i=0,\dots,\kappa-1$, and using
$(\zeta^i\xi_a)^N-\rho^N=u_0-p_a-\lambda_{ab}=u_0-p_b=\xi_b^N$, gives
\[
  \Theta(\zeta^{\kappa}\xi_a)=\Theta(\xi_a)\prod_{i<\kappa}
  \frac{\xi_b^N}{(\zeta^i\xi_a-\zeta^{-1}\rho)^N}.
\]
Since $\zeta,\rho\in E$, $\sigma(t)^N=\sigma(\Theta(\xi_a))=\Theta(\sigma\xi_a)
=\Theta(\zeta^\kappa\xi_a)$, which is the $N$-th power of
$t\xi_b^{\kappa}/\prod_{i<\kappa}(\zeta^i\xi_a-\zeta^{-1}\rho)$.  So $s(\sigma)$
exists.  Replacing $\kappa$ by $\kappa+N$ multiplies the right side of
\eqref{eq:65.5} by
$\xi_b^N/\prod_{i=0}^{N-1}(\zeta^i\xi'_a-\zeta^{-1}\rho)$ with
$\xi'_a=\zeta^\kappa\xi_a$, and by \eqref{eq:65.4} the denominator is
$\xi_a'^N-\rho^N=u_0-p_b=\xi_b^N$; so $s$ is well defined.  For the product
let $\kappa=\kappa_a(\sigma)$, $\kappa'=\kappa_a(\tau)$.  Then
\[
\begin{split}
 \sigma(\tau(t))
 &=\sigma\Bigl(\zeta^{s(\tau)}t\,\xi_b^{\kappa'}\Big/
     \prod_{i<\kappa'}(\zeta^i\xi_a-\zeta^{-1}\rho)\Bigr)\\
 &=\zeta^{s(\tau)}\cdot\zeta^{s(\sigma)}\frac{t\,\xi_b^{\kappa}}
   {\prod_{i<\kappa}(\zeta^i\xi_a-\zeta^{-1}\rho)}\cdot
   \frac{\zeta^{\kappa_b(\sigma)\kappa'}\xi_b^{\kappa'}}
   {\prod_{i<\kappa'}(\zeta^{i+\kappa}\xi_a-\zeta^{-1}\rho)}\\
 &=\zeta^{s(\sigma)+s(\tau)+\kappa_b(\sigma)\kappa'}\,
   \frac{t\,\xi_b^{\kappa+\kappa'}}{\prod_{i<\kappa+\kappa'}
   (\zeta^i\xi_a-\zeta^{-1}\rho)},
\end{split}
\]
and $\kappa+\kappa'$ represents $\kappa_a(\sigma\tau)$, since $\kappa_a$ is a
homomorphism ($\zeta\in E$).  This is the cocycle identity.  The law displayed
is associative, and the identity says exactly that the map is a homomorphism.
If $\kappa_a(\sigma)=0$ take $\kappa=0$.
\end{proof}

In the conventions of Theorem~\ref{thm:65.2}(3) the two lifts
$s_a,s_b$ map to $(1,0,\ast)$ and $(0,1,\ast)$, and the commutator in the law
above is $[g,h]=ghg^{-1}h^{-1}=(0,0,yx'-xy')$ for $g=(x,y,z)$, $h=(x',y',z')$;
so $c_{ab}=s_bs_as_b^{-1}s_a^{-1}\mapsto(0,0,1)$, in agreement with
Theorem~\ref{thm:65.2}(3).

\begin{remark}\label{rem:65.6}
For $n=2$ an explicit Galois action on the Heisenberg function field, with a
carry exponent and the cyclotomic part, is \cite[Prop.~36]{BM25}, in another
form.  The degree-one Kummer characters of the Galois action on fundamental
groups and path torsors of $\mathbf P^1$ minus several points, at a general
base point, are \cite[17.10, 17.12]{Woj09}.
\end{remark}

\subsection{Integrality away from $N$}

\begin{proposition}\label{prop:65.7}
In the setting of Proposition~\ref{prop:65.5} take
$\mathbf k=E$ a number field and choose $\xi_c$ for every $c$ and $t_{ab}$ for
every pair $a<b$, with $t_{ab}^N=\Theta_{ab}(\xi_a)$.  Let
$F=E(\xi_c,t_{ab}:\text{all }c,\ a<b)$, let $q$ be a finite place of $F$ with
$q\nmid N$, and let $\mathcal O_q$ be the ring of $q$-integral elements of
$F$.  Assume that $u_0$, the $p_i$ and the $\rho_{ab}$ are $q$-integral and that
every $u_0-p_i$ is a $q$-unit.  Put $T=u-u_0$.  There is a $K$-embedding
$\iota\colon L_2\hookrightarrow F[[T]]$ with
\[
  \iota(X_a)=\xi_a\Bigl(1+\frac{T}{u_0-p_a}\Bigr)^{1/N},\qquad
  \iota(\theta_{ab})=t_{ab}\prod_{j=0}^{N-1}\bigl(1+Tg_{abj}\bigr)^{j/N},
\]
where $\iota(X_a)-\zeta^j\rho_{ab}=(\xi_a-\zeta^j\rho_{ab})(1+Tg_{abj})$ defines
$g_{abj}\in F[[T]]$, and the fractional powers are binomial series.  For every
such $\iota$, every monomial $M_{i,e}^{\pm1}$ and each of its $G$-conjugates has
image $c\,(1+T\mathcal O_q[[T]])$ with $c$ a $q$-unit.  Hence $\iota(\Phi)$ and
$\iota(\Phi)^{-1}$ have $q$-integral Taylor coefficients in $T$.
\end{proposition}

\begin{proof}
Embedding: $u\mapsto u_0+T$ embeds $K=E(u)$ in $E((T))$.  The displayed series
satisfy $\iota(X_a)^N=u_0-p_a+T=x_a$, and $L_1=K[X]/(X_a^N-x_a)_a$ is a field
of degree $N^n$ (Theorem~\ref{thm:65.2}(1)), so the assignment extends
to an embedding of $L_1$.  Then $\iota(\theta_{ab})^N=t_{ab}^N\prod_j(1+Tg_{abj})^j
=\prod_j(\iota(X_a)-\zeta^j\rho_{ab})^j=\iota(\Theta_{ab})$, and $L_2$ is
obtained from $L_1$ by adjoining $N$-th roots of the $\Theta_{ab}$ with
$[L_2:L_1]=N^{n(n-1)/2}$ (Theorem~\ref{thm:65.2}(3)), so $\iota$
extends to $L_2$.

Integrality: $1/(u_0-p_a)$ is $q$-integral and the binomial coefficients
$\binom{1/N}{h}$ lie in $\mathbf Z[1/N]\subset\mathcal O_q$, so
$\iota(X_a)\in\xi_a(1+T\mathcal O_q[[T]])$, and $\xi_a$ is a $q$-unit.  Each
$\xi_a-\zeta^j\rho_{ab}$ is $q$-integral and their product over $j$ is the
$q$-unit $u_0-p_b$, so each is a $q$-unit; hence $g_{abj}\in\mathcal O_q[[T]]$
and $(1+Tg_{abj})^{j/N}\in1+T\mathcal O_q[[T]]$.  Since
$t_{ab}^N=\prod_j(\xi_a-\zeta^j\rho_{ab})^j$ is a $q$-unit, so is $t_{ab}$, and
$\iota(\theta_{ab})\in t_{ab}(1+T\mathcal O_q[[T]])$.  By
Theorem~\ref{thm:65.4}(4) a $G$-conjugate of $M_{i,e}^{\pm1}$ is a root
of unity times a monomial in these quantities and in the
$(\zeta^iX_a-\zeta^{-1}\rho_{ab})^{\pm1}=\zeta^{\pm i}(X_a-\zeta^{-1-i}\rho_{ab})^{\pm1}$,
each of which has the required shape.  The entries of $\Phi^{-1}$ carry the
constant $|G|^{-1}$, a power of $N$, which is a $q$-unit.
\end{proof}

\begin{remark}\label{rem:65.8}
By \cite[Thm.~17.7]{Woj09}, which generalizes \cite[Thm.~1]{Iha86} and, for
the fundamental group, is a special case of \cite[Thm.~5.3]{Tam97}
\cite[Rem.~17.8.1]{Woj09}, the Galois
action on the pro-$l$ torsor of paths between two points of $\mathbf P^1$
minus $n+1$ points is unramified at every finite place $\mathfrak p\nmid l$ at
which the configuration has good reduction in the sense of
\cite[Defs.~17.4--17.5]{Woj09}; by \cite[Prop.~17.14, Thm.~17.16]{Woj09} its
class-two quotient is ramified at the places $\mathfrak p\nmid l$ of bad
reduction.
Proposition~\ref{prop:65.7} is a different statement.  It concerns
the Taylor coefficients, in $T=u-u_0$, of the whole frame $\Phi$ and of its
inverse on the disc $|u-u_0|_q<1$, not the Galois action on one fibre; and its
hypotheses concern only the $q$-units $u_0-p_i$, the $\rho_{ab}$ being in the
base field, with no condition on the differences $p_b-p_a$ modulo $q$, and at the single
exponent $N$ rather than pro-$l$, whereas
good reduction in \cite[Defs.~17.4--17.5, Lemma~17.15]{Woj09} is a condition on
the reduction of the punctures and of the base points.  At the single point
$T=0$ the proposition gives only that $F/E$ is unramified at $q$, which is
elementary Kummer theory under its hypotheses.
\end{remark}

\subsection{When the Heisenberg lift exists}

Drop hypothesis \eqref{eq:65.1} and keep the rest of
\S\ref{sec:65.1}.  Fix $a<b$, write $\lambda=\lambda_{ab}$, fix
$N$-th roots $x_a^{1/N},x_b^{1/N}$ in an algebraic closure $\bar K$, and let
$\kappa_c\colon\mathrm{Gal}(\bar K/K)\to\mathbf Z/N$ be the Kummer characters,
$\sigma(x_c^{1/N})=\zeta^{\kappa_c(\sigma)}x_c^{1/N}$.  Let $\mathcal H_N$ be the
Heisenberg group modulo $N$ with the law of
Proposition~\ref{prop:65.5}, and
$\mathrm{pr}\colon\mathcal H_N\to(\mathbf Z/N)^2$, $(x,y,z)\mapsto(x,y)$.  A
\emph{Heisenberg lift of the Kummer pair $(x_a,x_b)$} is a finite Galois
extension $M/K$ together with an isomorphism
$\psi\colon\mathrm{Gal}(M/K)\to\mathcal H_N$ such that
$\mathrm{pr}\circ\psi$ is induced by $(\kappa_a,\kappa_b)$.

\begin{proposition}\label{prop:65.9}
A Heisenberg lift of the Kummer pair $(x_a,x_b)$ exists if and only if
$\lambda=p_b-p_a$ is an $N$-th power in $\mathbf k$.  More precisely, if
$\lambda\notin\mathbf k^{\times N}$ there is not even a homomorphism
$\psi\colon\mathrm{Gal}(\bar K/K)\to\mathcal H_N$ with
$\mathrm{pr}\circ\psi=(\kappa_a,\kappa_b)$.
\end{proposition}

\begin{proof}
\emph{If.}  Let $\rho\in\mathbf k$ with $\rho^N=\lambda$.  Apply
Theorem~\ref{thm:65.2} to the two punctures $p_a,p_b$: the field
$L=K(X_a,X_b,\theta_{ab})$ is Galois over $K$ of degree $N^3$.
Proposition~\ref{prop:65.5} with $E=K$, $u_0=u$, $\xi_c=X_c$ and
$t=\theta_{ab}$ gives a homomorphism
$\mathrm{Gal}(L/K)\to\mathcal H_N$, $\sigma\mapsto(\kappa_a,\kappa_b,s)$.  It is
injective, since $\sigma$ is determined by its values on $X_a$, $X_b$ and
$\theta_{ab}$, and the orders agree, so it is an isomorphism lifting
$(\kappa_a,\kappa_b)$.

\emph{Only if.}  Suppose $\psi\colon\mathrm{Gal}(\bar K/K)\to\mathcal H_N$ is a
homomorphism with $\mathrm{pr}\circ\psi=(\kappa_a,\kappa_b)$ (a Heisenberg lift
gives one by composition), and let $M$ be the fixed field of its kernel.  Let
$v$ be the place $u=p_a$ of $K$, with completion $K_v=\mathbf k((T))$,
$T=u-p_a$, and residue field $\mathbf k$.  Let $w$ be a place of $M$ over $v$,
with decomposition group $D$ and inertia group $I\subset D$ in
$\mathrm{Gal}(M/K)$.

\emph{Step 1 (the tame character).}  Let $M_0=M_w^I$.  The residue
characteristic is $0$, so $M_w/M_0$ is totally ramified of degree $e=|I|$ and
has the same residue field $\kappa(w)$ as $M_0$.  Let $\pi$ be a uniformizer of
$M_w$ and $\pi_0$ one of $M_0$; then $\pi^e=\pi_0\varepsilon$ with $\varepsilon$
a unit of $M_w$.  Choose a unit $\tilde\varepsilon$ of $M_0$ with the same
residue as $\varepsilon$; then $\varepsilon/\tilde\varepsilon$ is a principal
unit and has an $e$-th root in $M_w$ (Hensel's lemma; $e$ is invertible in the
residue field).  So $\pi'=\pi(\varepsilon/\tilde\varepsilon)^{-1/e}$ is a
uniformizer with $\pi'^e=\pi_0\tilde\varepsilon\in M_0$, and
$M_w=M_0(\pi')$.  Every $s\in I$ satisfies $s(\pi')=\omega_s\pi'$ with
$\omega_s^e=1$, and $s$ is determined by $\omega_s$.  Define
$\vartheta(s)=s(\pi_1)/\pi_1\bmod w$ for any uniformizer $\pi_1$; this does not
depend on $\pi_1$, because $s$ acts trivially on $\kappa(w)$, and
$\vartheta(s)=\bar\omega_s$.  It is a homomorphism, since for $s,t\in I$
we have $st(\pi_1)/\pi_1=\bigl(s(t\pi_1)/t\pi_1\bigr)\bigl(t\pi_1/\pi_1\bigr)$
and $t(\pi_1)$ is again a uniformizer.  Since reduction is injective on roots of unity in
residue characteristic $0$, $\vartheta\colon I\to\kappa(w)^\times$ is an
injective homomorphism.  For $t\in D$ and $s\in I$,
$\vartheta(tst^{-1})=\bar t(\vartheta(s))$: put $\pi_2=t^{-1}(\pi_1)$ and
$s(\pi_2)=\pi_2u_s$; then $tst^{-1}(\pi_1)=\pi_1t(u_s)$, and $u_s$ reduces to
$\vartheta(s)$.

\emph{Step 2 ($I$ is central in $D$).}  $\mathcal H_N$ has exponent $N$ ($N$
odd), so $\vartheta(s)\in\mu_N\subset\mathbf k$.  Since $\bar t$ fixes the
residue field $\mathbf k$ of $v$, $\vartheta(tst^{-1})=\vartheta(s)$, and
injectivity gives $tst^{-1}=s$.

\emph{Step 3.}  $K(X_a)/K$ is totally ramified of degree $N$ at $v$ ($x_a=T$
is a uniformizer), so there is $s\in I$ with $\kappa_a(s)$ a unit modulo $N$;
$K(X_b)/K$ is unramified at $v$ ($x_b$ is a unit there), so $\kappa_b(s)=0$.

\emph{Step 4.}  For $t\in D$, the commutator in $\mathcal H_N$ is
$\psi([t,s])=(0,0,\kappa_b(t)\kappa_a(s)-\kappa_a(t)\kappa_b(s))
=(0,0,\kappa_b(t)\kappa_a(s))$.  By Step 2 it is trivial, so $\kappa_b(t)=0$
for every $t\in D$.

\emph{Step 5.}  Hence $x_b$ is an $N$-th power in $K_v=\mathbf k((T))$: write
$x_b=-\lambda+T=f^N$.  Then $f$ has order $0$, and its constant term $f_0$
satisfies $f_0^N=-\lambda$; so $\lambda=(-f_0)^N\in\mathbf k^{\times N}$, $N$
being odd.

Finally, a homomorphism $\psi$ as in the statement is onto: $\mathcal H_N$ is
nilpotent, so $[\mathcal H_N,\mathcal H_N]$ lies in its Frattini subgroup, and
a subgroup mapping onto $\mathcal H_N/[\mathcal H_N,\mathcal H_N]\cong(\mathbf
Z/N)^2$ is the whole group; and $\mathrm{pr}\circ\psi=(\kappa_a,\kappa_b)$ is
onto $(\mathbf Z/N)^2$ by Theorem~\ref{thm:65.2}(1), whose proof does
not use \eqref{eq:65.1}.  So the two formulations agree.
\end{proof}

For $n=2$ the direction ``if'' is contained in \cite[Thm.~2.1.4]{HM19} (for
$N=l$ prime) and in \cite[Thm.~1, Cors.~33--35]{BM25} (for every odd $N$, over
$\mathbf C$); see Remark~\ref{rem:65.3}.  The Heisenberg group
cannot be replaced by an arbitrary group of class two: for $N=9$ the group
$(\mathbf Z/9)^2\times\mathbf Z/3$ with the law
$(x,y,z)(x',y',z')=(x+x',y+y',z+z'+yx'\bmod 3)$ has class two and exponent $9$
(since $(x,y,z)^9=(9x,9y,9z+36yx)$), and it is the fibre product of
$(\mathbf Z/9)^2$ and $\mathcal H_3$ over $(\mathbf Z/3)^2$.  If $\lambda$ is a
cube in $\mathbf k$, the pair consisting of $(\kappa_a,\kappa_b)$ modulo $9$ and
the Heisenberg lift modulo $3$ given by Proposition~\ref{prop:65.9}
(for the cube roots $(x_c^{1/9})^3$) is a homomorphism into this group, onto by
the Frattini argument above; if moreover $\lambda$ is not a ninth power, no
Heisenberg lift modulo $9$ exists.

\section{Splitting of nilpotent covers of a punctured disc}
\label{sec:66}

\subsection{Conventions}\label{sec:66.1}
Let $l$ be a prime and $\Omega$ a complete, algebraically closed,
non-archimedean field of characteristic $0$ with residue characteristic $q$.
If $q=l$ we normalize $|l|=l^{-1}$ and $v_l=-\log_l|\cdot|$.  For an integer
$a\ge0$ put
\[
  \beta(a)=a+\frac1{l-1}\ \text{ if } q=l \text{ and } a\ge1,\qquad
  \beta(a)=0\ \text{ if } q\ne l \text{ or } a=0 ;
\]
so $\beta(\nu)=\mu(N)$ for $N=l^\nu$, $\nu\ge1$, when $q=l$.  $D(r)$ and
$D^*(r)$ are the open disc $\{|m|<r\}$ and the punctured open disc
$\{0<|m|<r\}$, as rigid analytic spaces over $\Omega$; for
$h=\sum_ih_im^i$ and $\rho>0$, $|h|_\rho=\sup_i|h_i|\rho^i$.  A \emph{Kummer
cover} of $D^*(r)$ of degree $e$ is the map $D^*(r^{1/e})\to D^*(r)$,
$u\mapsto u^e$; its deck group is $\mu_e$.  A \emph{central series of length
$c$ with exponents $(\nu_0,\dots,\nu_{c-1})$} of a finite group $\Gamma$ is a
chain $\Gamma=\Gamma_0\supseteq\Gamma_1\supseteq\cdots\supseteq\Gamma_c=1$ of
normal subgroups of $\Gamma$ such that $\Gamma_i/\Gamma_{i+1}$ is central in
$\Gamma/\Gamma_{i+1}$ and has exponent dividing $l^{\nu_i}$.  A group of
nilpotency class at most $c$ and exponent dividing $l^\nu$ has one, its lower
central series, with all $\nu_i\le\nu$.

\begin{lemma}\label{lem:66.1}
\begin{enumerate}
\item If $g$ is analytic and without zeros on $D(r)$, then $g=g(0)(1+h)$ with
  $h(0)=0$ and $|h_i|\le r^{-i}$ for all $i\ge1$; hence $|h|_\rho\le\rho/r$ for
  $\rho<r$.
\item Let $a\ge1$ and let $h$ be analytic on the closed disc of radius $\rho$
  with $|h|_\rho<l^{-\beta(a)}$.  Then
  $(1+h)^{1/l^a}=\sum_k\binom{l^{-a}}{k}h^k$ converges there, is a unit, and
  its $l^a$-th power is $1+h$.
\item Every connected finite \'etale cover of
  $\mathbf G_{m,\Omega}=\operatorname{Spec}\Omega[u,u^{-1}]$ is isomorphic to
  $\mathbf G_m$ with the map $u'\mapsto c\,u'^d$ for some $d\ge1$, $c\in\Omega^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $g/g(0)=1+h$.  If $\sup_{i\ge1}|h_i|\rho^i\ge1$ for some $\rho<r$,
then, the function $\rho\mapsto\sup_{i\ge1}|h_i|\rho^i$ being continuous and
nondecreasing on $[0,r)$ and vanishing at $0$, let $\rho_0\le\rho$ be the
least such radius.  Then
$\max_{i\ge1}|h_i|\rho_0^i=1=|1|$, and by the Weierstrass preparation theorem
on the closed disc of radius $\rho_0$ (the Newton polygon of $1+h$ has a
segment of slope $\log\rho_0$), $g$ has a zero of absolute value $\rho_0$, a
contradiction.  So $|h_i|\rho^i<1$ for all $\rho<r$ and $i\ge1$, which gives
$|h_i|\le r^{-i}$.

(2) If $q=l$, $v_l\binom{l^{-a}}{k}=-ak-v_l(k!)\ge-k\bigl(a+\frac1{l-1}\bigr)$;
if $q\ne l$, the binomial coefficients are $q$-integral.  In both cases the
$k$-th term has norm at most $(|h|_\rho l^{\beta(a)})^k\to0$, and the identity
of formal series gives the rest.

(3) By \cite[Exp.~XIII, Cor.~2.12]{SGA1} (genus $0$, two points) the
fundamental group of $\mathbf G_{m,\Omega}$ is procyclic, topologically
generated by an inertia generator at $0$; its open subgroup of index $d$
corresponds, by \cite[Exp.~V, Prop.~8.2]{SGA1}, to the field
$\Omega(u^{1/d})$, whose integral closure over $\Omega[u,u^{-1}]$ is
$\Omega[u',u'^{-1}]$ with $u=u'^d$.  A cover $u'\mapsto cu'^d$ is of this form
after rescaling $u'$.
\end{proof}

\subsection{The splitting radius}

\begin{theorem}\label{thm:66.2}
Let $T$ be a smooth, projective, connected curve over $\Omega$, and let a
finite group $\Gamma$ act faithfully on $T$ with $T/\Gamma\cong\mathbf P^1$
(coordinate $m$); let $\pi\colon T\to\mathbf P^1$ be the quotient map.  Assume
\begin{enumerate}
\item[(H1)] $\pi$ is unramified over $D^*(1)$;
\item[(H2)] $\Gamma$ has a central series of length $c$ with exponents
  $(\nu_0,\dots,\nu_{c-1})$.
\end{enumerate}
Put $R=\prod_{i=0}^{c-1}l^{-\beta(\nu_i)}$.  Then $\pi^{-1}(D^*(R))\to D^*(R)$
is a disjoint union of Kummer covers: every connected component is isomorphic
to $D^*(R^{1/e})$, with coordinate $u$ and $\pi=u^e$, where $e$ is the order of
the inertia groups of $\pi$ over $m=0$.
\end{theorem}

If $q\ne l$ the cover is therefore Kummer over the whole punctured unit disc.
If $q=l$ it is Kummer over the punctured disc of radius
$l^{-\sum_i(\nu_i+1/(l-1))}$; for class at most $c$ and exponent dividing
$N=l^\nu$ this radius is at least $l^{-c\mu(N)}$.  If $\pi$ is also unramified
over $m=0$ ($e=1$), the cover is completely split over $D(R)$.

\begin{proof}
Put $R_0=1$ and $R_{i+1}=R_il^{-\beta(\nu_i)}$, so $R=R_c$.  Let
$T_i=T/\Gamma_i$, a smooth projective connected curve with a faithful action of
$\Gamma/\Gamma_i$ and quotient $\mathbf P^1$.  We prove by induction on $i$:

\smallskip\noindent$(P_i)$ the restriction of $T_i$ to $D^*(R_i)$ is a disjoint
union of Kummer covers of $D^*(R_i)$.

\smallskip
$(P_0)$ holds since $T_0=\mathbf P^1$.  Assume $(P_i)$.  Write
$\Gamma'=\Gamma/\Gamma_{i+1}$, $A=\Gamma_i/\Gamma_{i+1}$ (central in $\Gamma'$,
of exponent dividing $l^a$ with $a=\nu_i$), $T'=T_{i+1}$, $\bar T=T_i=T'/A$ and
$r_1=R_i$.

\emph{Step 1.}  Let $C$ be a connected component of $\bar T$ over $D^*(r_1)$.
By $(P_i)$, $C\cong D^*(r_1^{1/e})$ with coordinate $u$, $u^e=m$.  By (H1) the
group $\Gamma'/A$ acts simply transitively on the fibres of $\bar T$ over
$D^*(r_1)$, so the stabilizer $I$ of $C$ acts simply transitively on the fibres
of $C\to D^*(r_1)$; hence $I$ is the deck group $\mu_e$ of $C$, cyclic of order
$e$, generated by an element acting by $u\mapsto\xi u$ with $\xi$ a primitive
$e$-th root of unity.  Let $T'_C$ be the preimage of $C$ in $T'$ and
$\tilde I\subseteq\Gamma'$ the preimage of $I$.  Then $T'_C\to C$ is an
$A$-torsor, $T'_C\to D^*(r_1)$ is an $\tilde I$-torsor, and $\tilde I$ is
abelian, being generated by the central subgroup $A$ and one more element.  Let
$\psi\colon\tilde I\to\mu_e$ be the character with $\sigma(u)=\psi(\sigma)u$;
its kernel is $A$, and the characters of $\tilde I$ trivial on $A$ are the
powers of $\psi$.

\emph{Step 2.}  The dual group $A^\vee$ is a direct sum of cyclic groups
generated by characters $\psi_1,\dots,\psi_t$ of orders $l^{a_s}$, $a_s\le a$.
Each $\psi_s$ extends to a character $\chi_s$ of $\tilde I$.  Let $\mathbb F$
be the function field of $T'$.  The extension $\mathbb F/\mathbb F^{\tilde I}$
is Galois with abelian group $\tilde I$, and $\Omega$ contains all roots of
unity, so there is $F_s\in\mathbb F^\times$ with $\sigma(F_s)=\chi_s(\sigma)F_s$
for all $\sigma\in\tilde I$ (the $\chi_s$-isotypic part of $\mathbb F$ is
nonzero by the normal basis theorem).  Its restriction to $T'_C$ is meromorphic
with finitely many zeros and poles and is not identically zero on any
component.

\emph{Step 3.}  The character $\chi_s^{l^{a_s}}$ is trivial on $A$, so it equals
$\psi^{j_s}$ for an integer $j_s$, and $\alpha_s=F_s^{l^{a_s}}/u^{j_s}$ is
$\tilde I$-invariant on $T'_C$.  It descends to a meromorphic function
$\alpha_s(m)$ on $D^*(r_1)$, with: (i) finitely many zeros and poles in
$D^*(r_1)$ (those of $F_s$; $u$ is a unit); (ii) at every $x\in D^*(r_1)$,
$\operatorname{ord}_x\alpha_s=l^{a_s}\operatorname{ord}_y F_s$ for any $y$ over
$x$, since $T'_C\to D^*(r_1)$ is \'etale and $u$ is a unit; (iii) $\alpha_s$ is
meromorphic at $m=0$.  For (iii): $\pi'\colon T'\to\mathbf P^1$ is finite; at a
point $t_0$ over $m=0$ with ramification index $e'$ and local parameter $s$,
$m=s^{e'}\cdot(\text{unit})$ near $t_0$, $F_s$ is meromorphic in $s$, and
$|u|=|m|^{1/e}$; so $|\alpha_s|\le C|m|^{-K}$ near $t_0$.  By properness, for
small $\varepsilon$ the preimage of $D^*(\varepsilon)$ lies near the finitely
many points over $0$, so $|\alpha_s(m)|\le C|m|^{-K}$ on $D^*(\varepsilon)$,
and the Cauchy estimates kill the Laurent coefficients of index below $-K$.

\emph{Step 4.}  By (i)--(iii) there are $k_s\in\mathbf Z$, a constant
$c_s\ne0$ and a rational function $P_s(m)$ with zeros and poles in $D^*(r_1)$
only, such that
\[
  \alpha_s=c_s\,m^{k_s}\,P_s(m)^{l^{a_s}}\,(1+h_s(m)),
\]
where $1+h_s$ is analytic without zeros on $D(r_1)$ and $h_s(0)=0$.  By
Lemma~\ref{lem:66.1}(1), $|h_s|_\rho\le\rho/r_1$ for $\rho<r_1$.

\emph{Step 5.}  Put $r_2=r_1l^{-\beta(a)}=R_{i+1}$.  For $\rho<r_2$,
$|h_s|_\rho\le\rho/r_1<l^{-\beta(a)}\le l^{-\beta(a_s)}$, so by
Lemma~\ref{lem:66.1}(2) $g_s=(1+h_s)^{1/l^{a_s}}$ is an analytic unit on
$D(r_2)$.  On the part of $T'_C$ over $D^*(r_2)$ put
$E_s=F_s/(P_s(m)g_s(m))$.  It is an eigenfunction for $\chi_s$, and
$E_s^{l^{a_s}}=c_su^{j_s}m^{k_s}=c_su^{J_s}$ with $J_s=j_s+ek_s$; in particular
$E_s$ has no zeros or poles.

\emph{Step 6.}  Let $\mathcal P\to\mathbf G_m=\operatorname{Spec}\Omega[u,u^{-1}]$
be the finite \'etale cover $y_s^{l^{a_s}}=c_su^{J_s}$ $(s=1,\dots,t)$.  The
group $\prod_s\mu_{l^{a_s}}$ acts simply transitively on its fibres, and
$A\cong\prod_s\mu_{l^{a_s}}$ through $(\psi_1,\dots,\psi_t)$, so $\mathcal P$ is
an $A$-torsor.  The map $(u,E_1,\dots,E_t)$ sends the part of $T'_C$ over
$D^*(r_2)$ to the restriction of $\mathcal P$ to $\{0<|u|<r_2^{1/e}\}$, over
that punctured disc and $A$-equivariantly; a morphism of torsors is an
isomorphism.  By Lemma~\ref{lem:66.1}(3) the components of $\mathcal P$ are
tori $u'\mapsto cu'^d=u$, so the components of its restriction are punctured
discs in $u'$, with $m=u^e=c^eu'^{de}$; after rescaling $u'$ each is a Kummer
cover of $D^*(r_2)$.

\emph{Step 7.}  The components of $\bar T$ over $D^*(r_1)$ are permuted
transitively by $\Gamma'/A$, and $T'$ over $D^*(r_2)$ is the union of the
$\Gamma'$-translates of $T'_C$.  So $(P_{i+1})$ holds.  At $i=c$ the
stabilizer of a component is its deck group, which is the inertia group of the
point of $T$ over $0$ to which the component converges; so the degree is $e$.
\end{proof}

\begin{remark}\label{rem:66.3}
For $c=1$ the radius is sharp.  Let $q=l$, $N=l^\nu$, and $T\colon y^N=1-m$.
Then $R=l^{-\mu(N)}$, and the branch
$(1-m)^{1/N}=\sum_k\binom{1/N}{k}(-m)^k$ has radius of convergence exactly
$l^{-\mu(N)}$: the numerator of $\binom{1/N}{k}$ is a product of $l$-units, so
$v_l\binom{1/N}{k}=-k\nu-v_l(k!)\ge-k\mu(N)$, with equality up to
$1/(l-1)$ at $k=l^n$.  So the cover is split over $D(R)$ and over no larger
disc.  The radius $R$ need not be sharp when the top layer is pure inertia: for
the Kummer cover $y^N=m$ itself ($c=1$, $e=N$) the conclusion holds over the
whole punctured disc.
\end{remark}

\subsection{The same theorem with a rotation}

Let $D$ be the open unit disc over $K=\mathbf C_l$ with parameter $v$, and let
$Y\to D$ be a finite \'etale Galois cover with group $H$.  Assume a chosen point
$y_0$ over $v=0$ and a lift $\tau$ of the rotation $v\mapsto\zeta v$, of order
$N=l^\nu$, fixing $y_0$; it acts on $H$ by conjugation.  Put
$G=H\rtimes\langle\tau\rangle$, and suppose
\begin{equation}\label{eq:66.1}
  H=H_1\supset H_2\supset\cdots\supset H_{L+1}=1,\qquad
  [G,H_i]\subset H_{i+1},\qquad \exp(H_i/H_{i+1})\mid N .
\end{equation}
We call such an $L$ a \emph{rotation-central length} of $(Y,\tau)$.

\begin{theorem}\label{thm:66.4}
Under \eqref{eq:66.1}, $Y$ is completely split over
$|v|<l^{-L\mu(N)/N}$, equivalently over the collar $|m|<l^{-L\mu(N)}$ in
$m=v^N$, and the splitting containing $y_0$ is $\tau$-equivariant.  If the
factors $H_i/H_{i+1}$ have exponents dividing $l^{\nu_i}$, the numerator
$L\mu(N)$ may be replaced by $\sum_i(\nu_i+1/(l-1))$.
\end{theorem}

\begin{proof}
We work on closed discs.  For $r<1$ let $\mathcal T_r=K\langle v/r\rangle$ be
the algebra of the closed disc of radius $r$.  It is a principal ideal domain,
and a function in it is a unit if and only if it has no zero on the disc (the
one-variable Weierstrass division theorem).  Start with an arbitrary radius
$r<1$.

Assume that the quotient $Y/H_i$ is split over the closed disc of radius $r$,
and choose its section through the image of $y_0$.  It is invariant under the
lifted rotation, in the sense that rotating the disc and then taking the
section agrees with taking the section and then rotating, because a section of
a split cover of a connected disc is determined by one point.  Pull back the
next layer $Y/H_{i+1}$ to this section: it is a torsor under $C=H_i/H_{i+1}$
over the disc, with algebra $\mathcal A$ finite \'etale over $\mathcal T_r$.  By
\eqref{eq:66.1} the rotation commutes with $C$; it fixes every
point of the fibre over $0$, because it fixes one and commutes with the
transitive action of $C$.

For a character $\chi$ of $C$ the eigenspace $\mathcal A_\chi$ is an invertible
$\mathcal T_r$-module, hence free; let $g$ be a generator.  Multiplication
$\mathcal A_\chi\otimes\mathcal A_{\chi^{-1}}\to\mathcal A_1=\mathcal T_r$ is an
isomorphism for a torsor, so $g$ is a unit of $\mathcal A$.

Descent to $m$.  Put $\mathcal B=K\langle v^N/r^N\rangle=\mathcal T_r^{\tau}$.
The rotation acts $\mathcal B$-linearly on $\mathcal A_\chi$, and the invariant
part $\mathcal A_\chi^\tau$ is a finitely generated torsion-free
$\mathcal B$-module of rank one: rank at most one because the quotient of two
nonzero invariant elements lies in the invariant part of the fraction field of
$\mathcal T_r$, which is that of $\mathcal B$; and nonzero because the average
$\sum_{j<N}\tau^j(g)$ takes at every point $y$ over $0$ the value $Ng(y)\ne0$
($\tau$ fixes $y$).  So $\mathcal A_\chi^\tau=\mathcal Bh$ for some $h$.  The
element $h$ has no zero: at points over $0$ the average just used is a multiple
of $h$ and does not vanish; at a point over $v_1\ne0$ choose a polynomial $P$
with $P(v_1)=1$ and $P(\zeta^jv_1)=0$ for $0<j<N$; then
$\sum_j\tau^j(Pg)$ is invariant and, at the points over $v_1$, equals
$P(v_1)g\ne0$.  If $\chi$ has order $d$, then $h^d\in\mathcal A_1=\mathcal
T_r$ is invariant and without zeros, so
\[
  h^d=f(v^N),
\]
with $f$ a unit of the closed $m$-disc of radius $r^N$.  Write $f=f(0)(1+Q)$;
since $f$ is a unit, $|Q|_{r^N}<1$, and $Q(0)=0$, so $|Q|_\rho<\rho/r^N$ for
$\rho<r^N$.  As $d\mid\exp C\mid N$, $v_l\binom{1/d}{j}\ge-j\mu(N)$, and
$(1+Q)^{1/d}$ converges on the closed $m$-disc of radius $r^Nl^{-\mu(N)}$.
Taking the constant $d$-th root of $f(0)$ by means of $y_0$, the function
$h/(f(0)^{1/d}(1+Q(v^N))^{1/d})$ has $d$-th power $1$ on the $v$-disc of radius
$rl^{-\mu(N)/N}$.  Doing this for characters generating $C^\vee$ along a cyclic
decomposition of $C$ trivializes the torsor there, and the section through the
point over $y_0$ is again rotation-equivariant, $h$ and $f(v^N)$ being
invariant.

Repeating over the $L$ layers gives the splitting over the closed disc of
radius $rl^{-L\mu(N)/N}$, and letting $r\to1$ gives the open disc; the
sections over different $r$ agree, being determined by their value at $0$.
With exponents $l^{\nu_i}$ the binomial estimate is
$v_l\binom{1/d}{j}\ge-j(\nu_i+1/(l-1))$.
\end{proof}

In the coordinate $m=v^N$ the radii of Theorems~\ref{thm:66.2}
and~\ref{thm:66.4} are both $\prod_il^{-(\nu_i+1/(l-1))}$.  The first
theorem allows residue characteristic $q\ne l$ and needs an algebraic cover;
the second allows any finite \'etale Galois cover of the disc, over
$\mathbf C_l$, and needs a rotation lift fixing a point.

\begin{remark}\label{rem:66.5}
That a finite \'etale cover of a punctured non-archimedean disc with finite
monodromy becomes, after restriction to a smaller disc, a disjoint union of
covers of Kummer type is known: see Ramero \cite[Introduction,
\S0.3]{Ram03}, who credits the $p$-adic Riemann existence theorem to Gabber and
L\"utkebohmert.  For a cyclic cover of order $l$ the exponent
$l/(l-1)=1+1/(l-1)$ occurs as a threshold in the work of Obus and Wewers
\cite[Prop.~3.1(i), Lemma~2.22, Cor.~2.25]{OW16}.  What
Theorems~\ref{thm:66.2} and~\ref{thm:66.4} add is the explicit
radius $\prod_il^{-(\nu_i+1/(l-1))}$ in terms of a central series, and, below,
the slope bound it gives.
\end{remark}

\section{Coefficient bounds on covers of the three-punctured line}
\label{sec:67}

\subsection{Setting}\label{sec:67.1}
Let $\bar{\mathbf Q}$ be an algebraic closure of $\mathbf Q$, and let
$Z\to\mathbf P^1$ (coordinate $m$) be a connected Galois cover over
$\bar{\mathbf Q}$ with group $\Gamma$, unramified outside $\{0,1,\infty\}$.
Assume $\Gamma$ has a central series with exponents $(\nu_i)$ as in
\S\ref{sec:66.1}, and put
\[
  M_\Gamma=\sum_{i:\,\nu_i\ge1}\Bigl(\nu_i+\frac1{l-1}\Bigr).
\]
If $\Gamma$ has class at most $c$ and exponent dividing $N=l^\nu$, then
$M_\Gamma\le c\mu(N)$.  Let $e_0$ be the order of inertia over $m=0$, let $N$
be a power of $l$ divisible by $e_0$, and let $v$ be an $N$-th root of $m$.  A
\emph{place} is an embedding $\bar{\mathbf Q}\hookrightarrow\Omega$ with
$\Omega=\mathbf C_l$ (a place over $l$) or $\Omega=\mathbf C_q$, $q\ne l$
prime.  Hypothesis (H1) of Theorem~\ref{thm:66.2} holds at every place,
since $|1|=1$.  A \emph{branch} of $Z$ at $v=0$ is a connected component of the
preimage of a small punctured disc around $m=0$; by
Theorem~\ref{thm:66.2} (at a complex place, by the local structure of a
finite map of Riemann surfaces) it is a punctured disc with coordinate $u$,
$u^{e_0}=m$, and a rational function on $Z$ expands on it as a Laurent series
in $v$ via $u=\beta v^{N/e_0}$, $\beta^{e_0}=1$.

\begin{corollary}\label{cor:67.1}
At every place over $l$, $Z$ is a disjoint union of Kummer covers over
$0<|m|<l^{-M_\Gamma}$; after the pull-back $m=v^N$ it is completely split over
$0<|v|<l^{-M_\Gamma/N}$.  For class at most $c$ and exponent dividing
$N=l^\nu$ this collar contains $|m|<|N|^{C}$ with
$C=c\bigl(1+\frac1{\nu(l-1)}\bigr)\le\frac{cl}{l-1}$.  At every place over
$q\ne l$ the same holds over the whole punctured unit disc.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:66.2} with $R=l^{-M_\Gamma}$ (resp.\ $R=1$).  After
$m=v^N$ with $e_0\mid N$ each Kummer component $u^{e_0}=m$ becomes $e_0$
copies of the punctured $v$-disc, $u=\beta v^{N/e_0}$ with $\beta^{e_0}=1$,
i.e.\ it is split.  Finally
$l^{-c\mu(N)}=|N|^{c(1+1/(\nu(l-1)))}$.
\end{proof}

\begin{corollary}\label{cor:67.2}
Let $f$ be a rational function on $Z$.  Fix a place and a branch at $v=0$, and
let $R=l^{-M_\Gamma}$ at a place over $l$, $R=1$ otherwise.
\begin{enumerate}
\item[(a)] If $f$ has no zeros and no poles over $0<|m|<R$ (for example if
  its divisor lies over $\{0,1,\infty\}$), then on the branch
  $f=c_fv^k(1+\sum_{h\ge1}a_hv^h)$ with $|a_h|\le R^{-h/N}$: at a place over
  $l$, $v_l(a_h)\ge-hM_\Gamma/N$; at a place over $q\ne l$, $|a_h|_q\le1$.
  The same holds for $1/f$.
\item[(b)] If $f$ has no poles over $0<|m|<R$ and $|f|\le B$ there, then on
  the branch $f=\sum_{h\ge0}c_hv^h$ with $|c_h|\le BR^{-h/N}$.  This applies
  with $B=1$ to every $f$ integral over $\mathcal O[v,(1-v^N)^{-1}]$, $\mathcal
  O$ the valuation ring of the place.
\end{enumerate}
\end{corollary}

\begin{proof}
On the branch, a punctured disc in $u$ of radius $R^{1/e_0}$, $f$ is
meromorphic at $u=0$, as in Step~3(iii) of the proof of
Theorem~\ref{thm:66.2}.  In (a), $f=c\,u^kg$ with $g$ analytic and
zero-free on the disc, and Lemma~\ref{lem:66.1}(1) gives
$g=g(0)(1+h)$ with $|h_j|\le R^{-j/e_0}$; substitute $u=\beta v^{N/e_0}$.  In
(b), the Cauchy estimates on $|u|=\rho<R^{1/e_0}$ give $|c_j|\rho^j\le B$;
letting $\rho\to0$ kills the negative indices and $\rho\to R^{1/e_0}$ gives the
bound.  If $f$ is integral over $\mathcal O[v,(1-v^N)^{-1}]$, it satisfies a
monic equation whose coefficients have norm at most $1$ wherever $|v|<1$
(there $|1-v^N|=1$), so $|f|\le1$ there.
\end{proof}

For class at most $c$ and exponent dividing $N$ the slope is therefore at most
$c\mu(N)/N$ per degree of $v$ at $l$, and $0$ at every other finite place; per
degree of $m$ the $l$-adic factor is at most
$l^{c\mu(N)}=(N\,l^{1/(l-1)})^c$.

\begin{corollary}\label{cor:67.3}
For $k\ge1$ and $N=l^\nu$ put
\[
  W_k(u)=\prod_{j=0}^{N-1}(1-\xi^ju)^{j^{k-1}/N}=\sum_{h\ge0}b_hu^h,
  \qquad\xi=\zeta_N,\ b_0=1,
\]
with $0^0=1$.  Then for every prime $l$ and every $h\ge1$,
\[
  v_l(b_h)\ge-k\mu(N)\,h/N,\qquad\text{and}\qquad |b_h|_q\le1\ \ (q\ne l).
\]
\end{corollary}

$W_1=(1-m)^{1/N}$ with $m=u^N$, and $W_2^N=\prod_j(1-\xi^ju)^j$; the proof
below shows that $\bar{\mathbf Q}(u,W_1,W_2)$ has a central series of length
two over $\bar{\mathbf Q}(m)$.

\begin{proof}
The field $\bar{\mathbf Q}(u,W_1,\dots,W_k)$ is Galois over
$\bar{\mathbf Q}(m)$, $m=u^N$, and unramified outside $\{0,1,\infty\}$: the
$W_i^N$ are functions of $u$ with divisors on $\mu_N\cup\{\infty\}$, and
$u\mapsto\xi u$ sends $\prod_j(1-\xi^ju)^{f(j)}$ to
$\prod_j(1-\xi^ju)^{f(j-1)}$, so the group $\mathcal K$ of Kummer classes, the
products $\prod_j(1-\xi^ju)^{f(j)}$ with $f$ in the span of the shifts of the
functions $j\mapsto j^{i-1}$ $(i\le k)$ on $\mathbf Z/N$, is stable.  These
$f$ are polynomial functions of degree $<k$ on $\mathbf Z/N$, so the $k$-th
power of $(\text{shift}-1)$ kills them.  The group $\Gamma$ is generated by the
Kummer group $\mathfrak M=\mathrm{Gal}(\cdot/\bar{\mathbf Q}(u))$, abelian of
exponent dividing $N$, and an inertia generator $\gamma_0$ at $0$, of order $N$
(the $W_i$ are units at $u=0$, so inertia over $m=0$ maps isomorphically onto
$\mathrm{Gal}(\bar{\mathbf Q}(u)/\bar{\mathbf Q}(m))$).  By the Kummer duality
between $\mathfrak M$ and $\mathcal K$, which is $\gamma_0$-equivariant,
$(\gamma_0-1)^k\mathfrak M=1$.  So
$\Gamma\supseteq(\gamma_0-1)\mathfrak M\supseteq\cdots\supseteq(\gamma_0-1)^k\mathfrak M=1$
is a central series of length $k$: $\Gamma/(\gamma_0-1)\mathfrak M$ is abelian,
generated by $\gamma_0$ and $\mathfrak M/(\gamma_0-1)\mathfrak M$, and the
commutator of $\gamma_0$ with $(\gamma_0-1)^i\mathfrak M$ lies in
$(\gamma_0-1)^{i+1}\mathfrak M$.  All exponents divide $N$, so
$M_\Gamma\le k\mu(N)$.  $W_k$ is a unit over $0<|m|<1$ (its zeros and poles lie
over $m=1$ and $\infty$).  Apply Corollary~\ref{cor:67.2}(a) with
$e_0=N$ and $v=u$.
\end{proof}

In particular $W_2$ has slope at most $2\mu(N)/N$ per degree of $u$.  The hypotheses of
Theorems~\ref{thm:66.2}, \ref{thm:66.4} and of
Corollaries~\ref{cor:67.1}--\ref{cor:67.3} involve only the
central series; the constant $M_\Gamma$ is linear in its length, and
Corollary~\ref{cor:67.3} holds for every $k\ge1$, even or odd.

\begin{corollary}\label{cor:67.4}
In the setting of \S\ref{sec:67.1} assume
$v\in\bar{\mathbf Q}(Z)$ (replace $Z$ by its compositum with the $v$-line,
whose group over the $m$-line is a subgroup of $\Gamma\times\mathbf Z/N$; if
$\Gamma$ has class at most $c$ and exponent dividing $N$, so does this group, and
below $M_\Gamma$ refers to it, so that $M_\Gamma\le c\mu(N)$ in that case).  Let
$\bar G=\mathrm{Gal}(\bar{\mathbf Q}(Z)/\bar{\mathbf Q}(v))$,
$A=\bar{\mathbf Q}[v,(1-v^N)^{-1}]$, and $B$ the integral closure of $A$ in
$\bar{\mathbf Q}(Z)$.  Then $\operatorname{Spec}B\to\operatorname{Spec}A$ is a
$\bar G$-torsor.  Let $\rho\colon\bar G\to\mathrm{GL}(V)$ be a representation
on $V=\bar{\mathbf Q}^d$ and
$\mathfrak M_\rho=(V\otimes B)^{\bar G}$, with
$\sigma(x\otimes b)=\rho(\sigma)x\otimes\sigma(b)$.
\begin{enumerate}
\item $\mathfrak M_\rho$ is a free $A$-module of rank $d$ and
  $\mathfrak M_\rho\otimes_AB\to V\otimes B$ is an isomorphism.  So a basis of
  $\mathfrak M_\rho$ is a matrix $E\in\mathrm{GL}_d(B)$ with
  $\sigma(E)=\rho(\sigma)^{-1}E$, whose entries and inverse entries are regular
  on $Z$ away from the points over $m\in\{1,\infty\}$.
\item If $l$ is odd and $\bar{\mathbf Q}(Z)\subseteq L_2$, the field of
  Theorem~\ref{thm:65.2} for $\mathbf k=\bar{\mathbf Q}$, $u=v$ and the
  punctures $\zeta^b$ $(b\bmod N)$, then $\mathfrak M_\rho$ is generated over
  $A$ by the elements $\sum_{g}\rho(g)x\otimes g(M_{i,e})$, with $x$ in a basis
  of $V$ and $g$ in $\mathrm{Gal}(L_2/\bar{\mathbf Q}(v))$ (acting on $V$
  through $\bar G$).
\item At a place over $l$ let $\delta_+(E),\delta_-(E)$ be the base-$l$
  logarithms of the sup norms of the entries of $E$ and of $E^{-1}$ over
  $\{|v|<1\}$; both are finite.  On every branch at $v=0$,
  \[
    v_l(\mathrm{coeff}_h(E))\ge-\delta_+(E)-hM_\Gamma/N,\qquad
    v_l(\mathrm{coeff}_h(E^{-1}))\ge-\delta_-(E)-hM_\Gamma/N .
  \]
  At a place over $q\ne l$ the same holds with $M_\Gamma$ replaced by $0$.
\item If $Z$, $\rho$ and $E$ are defined over a number field $K_1$, then
  $\mathrm{Gal}(\bar{\mathbf Q}/K_1)$ acts on the Taylor expansions of $E$
  coefficientwise and permutes the branches at $v=0$ as it permutes the fibre
  of $Z$ over $v=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
The cover $Z\to v$-line is unramified outside $\mu_N\cup\{\infty\}$: over
$v=0$ it is unramified by Abhyankar's lemma, since $e_0\mid N$.  So
$\operatorname{Spec}B\to\operatorname{Spec}A$ is finite \'etale and Galois with
group $\bar G$, i.e.\ $B\otimes_AB\cong\prod_{\bar G}B$.

(1) Galois descent along this torsor gives that $\mathfrak M_\rho$ is a finitely
generated projective $A$-module of rank $d$ with
$\mathfrak M_\rho\otimes_AB\cong V\otimes B$; $A$ is a principal ideal domain
(a localization of $\bar{\mathbf Q}[v]$), so $\mathfrak M_\rho$ is free.
Writing a basis as the columns of $E\in M_d(B)$, invariance reads
$\rho(\sigma)\sigma(E)=E$, and $E\in\mathrm{GL}_d(B)$ by the isomorphism.

(2) Let $\Lambda$ be the $A$-span of the $M_{i,e}$, a subring of the integral
closure $B_2$ of $A$ in $L_2$.  The $M_{i,e}^{-1}$ lie in $\Lambda$: the
$x_a=v-\zeta^a$ are units of $A$, $X_a^{-i}=X_a^{N-i}/x_a$, and
$\Theta_{ab}^{-1}=x_b^{-N}\prod_j(X_a-\zeta^j\rho_{ab})^{N-j}$ by
\eqref{eq:65.2}, so $\theta_{ab}^{-e}=\theta_{ab}^{N-e}\Theta_{ab}^{-1}$ lies in
$\Lambda$.  By Theorem~\ref{thm:65.4}(3) the trace dual of $\Lambda$ is
the $A$-span of the $|G|^{-1}M_{i,e}^{-1}$, which is contained in $\Lambda$.
Since $A$ is integrally closed, $B_2$ lies in the trace dual of $\Lambda$; so
$B_2=\Lambda$.  As $\rho$ is trivial on the kernel of
$\mathrm{Gal}(L_2/\bar{\mathbf Q}(v))\to\bar G$, $\mathfrak M_\rho=(V\otimes
B_2)^{\mathrm{Gal}(L_2/\bar{\mathbf Q}(v))}$.  The averaging map
$x\otimes b\mapsto\sum_g\rho(g)x\otimes g(b)$ is $A$-linear and onto the
invariants (it is $|\mathrm{Gal}(L_2/\bar{\mathbf Q}(v))|$ times the
projection), and $V\otimes B_2$ is spanned over $A$ by the $x\otimes M_{i,e}$.

(3) The entries of $E$ and $E^{-1}$ lie in $B$, so they are integral over $A$,
whose elements are bounded on $\{|v|<1\}$; so the sup norms are finite.
Apply Corollary~\ref{cor:67.2}(b) to the entries divided by their sup
norms.

(4) This is transport of structure: $\sigma\in\mathrm{Gal}(\bar{\mathbf
Q}/K_1)$ maps the expansion of a function defined over $K_1$ on the branch
through a point $y$ over $v=0$ to its expansion on the branch through
$\sigma(y)$.
\end{proof}

\begin{corollary}\label{cor:67.5}
Let $N=l^\nu$.
\begin{enumerate}
\item Let $\pi$ be the fundamental group of
  $\mathbf P^1_{\bar{\mathbf Q}}\smallsetminus\{0,1,\infty\}$ and, for $w\ge1$,
  $\Gamma_{w,N}=\pi/\gamma_{w+1}(\pi)\pi^N$, where $\gamma_i$ is the lower
  central series and $\pi^N$ the closed subgroup generated by $N$-th powers.
  The lower central series of $\Gamma_{w,N}$ is a central series of length
  $w$ whose factors have exponent dividing $N$.  If a finite quotient $\Gamma$
  of $\pi$ has nontrivial image of $\gamma_w(\pi)$, every central series of
  $\Gamma$ has length at least $w$.
\item For a cover as in \S\ref{sec:67.1} with a central
  series of length $c$ and exponents dividing $N$, and for $f$ as in
  Corollary~\ref{cor:67.2}: at a place over $l$ the cost per degree of
  $v$ is at most $c\mu(N)/N$ in $v_l$, and per degree of $m$ the $l$-adic
  factor is at most $N^cl^{c/(l-1)}\le(2N)^c$, a polynomial in $N$ of degree
  $c$; at a finite place over $q\ne l$ the coefficients are integral; at an
  archimedean place, if $f$ is regular away from the points over
  $m\in\{1,\infty\}$, its expansion on every branch at $v=0$ converges on
  $|v|<1$.  For $\Gamma=\Gamma_{w,N}$ one may take $c=w$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) $\Gamma_{w,N}$ is generated by the images $x_0,x_1$ of two inertia
generators.  For $i\ge1$, $\gamma_i/\gamma_{i+1}$ is generated by the images of
iterated commutators of length $i$ in $x_0,x_1$, and the commutator map is
multilinear modulo $\gamma_{i+1}$; so the $N$-th power of such a commutator is
congruent to the commutator with one entry replaced by its $N$-th power, which
is trivial.  For the second assertion: if
$\Gamma=\Gamma_0\supseteq\cdots\supseteq\Gamma_c=1$ is a central series, then
$\gamma_{i+1}(\Gamma)\subseteq\Gamma_i$ by induction, so $c<w$ would force the
image of $\gamma_w(\pi)$ to be trivial.

(2) The $l$-adic and $q$-adic statements are
Corollary~\ref{cor:67.2}, with $l^{c\mu(N)}=N^cl^{c/(l-1)}$ and
$l^{1/(l-1)}\le2$.  At an archimedean place, the compositum of $Z$ with the
$v$-line is unramified over the open unit disc in $v$ (its branch points are
over $v\in\mu_N\cup\{\infty\}$, and over $v=0$ it is unramified because
$e_0\mid N$), so over this simply connected disc it is a disjoint union of
sections; $f$ composed with the section through the given branch is holomorphic
on $|v|<1$.  For $\Gamma_{w,N}$, part (1) gives $c=w$.
\end{proof}

\begin{corollary}\label{cor:67.6}
Let $N=l^\nu$.  The cover $y^N=1-m$ is split over $|m|<l^{-\mu(N)}$ and over
no larger disc, and on a cover of central length $c$ over the $m$-line with
exponents dividing $N$ every function as in
Corollary~\ref{cor:67.2} has $l$-adic slope at most $c\mu(N)/N$ per
degree of $v$.  For $N=l=p$ prime, $\mu(p)/p=1/(p-1)$, so the bound is
$c/(p-1)$ per degree of the Kummer coordinate $v=m^{1/p}$.
\end{corollary}

\begin{proof}
Remark~\ref{rem:66.3} and Corollary~\ref{cor:67.2}; and
$\mu(p)=1+\frac1{p-1}=\frac p{p-1}$.
\end{proof}

\section{The nested radicals and their products}\label{sec:68}

In this section $N=l^\nu$ with $l$ odd, $\mu=\mu(N)$, $\alpha=1/(l-1)$,
$\delta=1/\varphi(N)$, and $\delta_c=v_l(1-\zeta^c)$, so that
$\delta_c=l^{v_l(c)}\delta$ for $0<c<N$.  We use the cyclotomic normalization on
the $v$-line with punctures $\zeta^b$, $b\bmod N$: for $0\le a<b<N$ and
$c=b-a$,
\[
  x_a=1-\zeta^{-a}v,\quad X_a=x_a^{1/N}\in1+v\bar{\mathbf Q}[[v]],\quad
  \rho_c^N=1-\zeta^c,\quad
  \theta_{ab}=\prod_{k=0}^{N-1}\Bigl(\frac{X_a-\zeta^k\rho_c}{1-\zeta^k\rho_c}\Bigr)^{k/N}
  \in1+v\bar{\mathbf Q}[[v]] .
\]
Here $x_b=\zeta^{a-b}(x_a-(1-\zeta^c))$.  With $\varepsilon_a^N=-\zeta^{-a}$ one has
$X_a=\varepsilon_a(v-\zeta^a)^{1/N}$ and $(\rho_c/\varepsilon_a)^N=\zeta^b-\zeta^a$, so
$\theta_{ab}$ is a constant multiple of the generator of
Theorem~\ref{thm:65.2} for $\mathbf k=\bar{\mathbf Q}$, $u=v$,
$p_a=\zeta^a$ and $\rho_{ab}=\rho_c/\varepsilon_a$; in particular the $X_a$ and
$\theta_{ab}$ generate the field $L_2$ of that theorem over
$\bar{\mathbf Q}(v)$.

\begin{lemma}\label{lem:68.1}
With $c=b-a$,
\begin{equation}\label{eq:68.1}
  \frac{d}{dv}\log\theta_{ab}=-\frac{\zeta^{-b}}{Nx_b}
  \Bigl(\frac{N-1}2+\sum_{r=1}^{N-1}\frac{\rho_c^rX_a^{-r}}{\zeta^r-1}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put $g(X)=\frac1N\sum_kk\log(X-\zeta^k\rho_c)$ and $Y=\rho_c/X$.  Then
$Xg'(X)=\frac1N\sum_kk/(1-\zeta^kY)$.  For $z^N=1$, $\sum_{k=0}^{N-1}kz^k$
equals $N/(z-1)$ if $z\ne1$ (multiply by $z-1$ and use
$\sum_{k=1}^{N-1}z^k=-1$) and $N(N-1)/2$ if $z=1$.  Expanding $1/(1-\zeta^kY)$
in powers of $Y$ and summing gives, as an identity of rational functions,
\[
  Xg'(X)=\Bigl(\sum_{r=1}^{N-1}\frac{Y^r}{\zeta^r-1}+\frac{N-1}2\Bigr)\Big/
  (1-Y^N).
\]
Here $1-Y^N=(x_a-(1-\zeta^c))/x_a=\zeta^cx_b/x_a$, and
$dX_a/X_a=-\zeta^{-a}dv/(Nx_a)$.  Since
$\frac d{dv}\log\theta_{ab}=X_ag'(X_a)\cdot\frac{dX_a/dv}{X_a}$, we obtain
\eqref{eq:68.1}, using $\zeta^{-a-c}=\zeta^{-b}$.
\end{proof}

\begin{theorem}\label{thm:68.2}
For $c=b-a\not\equiv0\pmod N$ put $\sigma_c=\alpha-\delta_c/l$.  Then for every
$j\ge1$
\begin{equation}\label{eq:68.2}
  v_l\bigl([v^j]\theta_{ab}^{\pm1}\bigr)=-(\nu+\sigma_c)j-v_l(j!),
\end{equation}
so $s(\theta_{ab}^{\pm1})=\mu+\sigma_c$.  The same holds for the conjugates of
$\theta_{ab}$ normalized to constant term $1$, and for powers of
$\theta_{ab}$ with exponent an $l$-adic unit.
\end{theorem}

\begin{proof}
Write $b(v)$ for the right side of \eqref{eq:68.1}.  At $v=0$ the
$r$-th term of the bracket has valuation
$\frac rN\delta_c-l^{v_l(r)}\delta$, because $v_l(\rho_c)=\delta_c/N$ and
$v_l(\zeta^r-1)=l^{v_l(r)}\delta$ for $0<r<N$.  The least of these is attained
only at $r=N/l$, where it equals $\delta_c/l-\alpha=-\sigma_c$: the other
indices with $v_l(r)=\nu-1$ have a larger first term, and the indices with
$v_l(r)\le\nu-2$ have second term at most $l^{\nu-2}\delta=\alpha/l$, while
$\sigma_c\ge\alpha-\alpha/l=1/l>\alpha/l$ (as $\delta_c\le\alpha$); the term
$(N-1)/2$ is a unit.  So $v_l(b(0))=-\nu-\sigma_c$.  Expanding $1/x_b$ and
$X_a^{-r}=\sum_i\binom{-r/N}{i}(-\zeta^{-a}v)^i$, with
$v_l\binom{-r/N}{i}\ge-i\nu-v_l(i!)$, gives
$v_l([v^{j-1}]b)\ge-\nu j-v_l((j-1)!)-\sigma_c$ for $j\ge1$.  Writing
$\log\theta_{ab}=\sum_{j\ge1}q_jv^j$, $jq_j=[v^{j-1}]b$, so
\[
  v_l(q_j)\ge-\nu j-v_l(j!)-\sigma_c,\qquad v_l(q_1)=-\nu-\sigma_c .
\]
The contribution to $[v^h]\exp(\sum_jq_jv^j)$ of the multiplicities $m_j$ with
$\sum_jjm_j=h$ is $\prod_jq_j^{m_j}/m_j!$, of valuation at least
$-\nu h-\sigma_c\sum_jm_j-v_l(\prod_j(j!)^{m_j}m_j!)$.  Since
$h!/\prod_j(j!)^{m_j}m_j!$ is an integer (it counts set partitions with these
block sizes), this is at least $-\nu h-\sigma_c\sum_jm_j-v_l(h!)$.  As
$\sigma_c>0$, the partition $m_1=h$ gives the unique least value, exactly
$-(\nu+\sigma_c)h-v_l(h!)$.  This is \eqref{eq:68.2}; changing the
sign of the logarithm, or multiplying it by an $l$-adic unit, changes nothing.
A normalized conjugate replaces $\rho_c$ in \eqref{eq:68.1} by a
root-of-unity multiple, leaving the unique least valuation unchanged.  Finally
$v_l(j!)\le j/(l-1)$ with equality up to $O(\log j)$ along $j=l^n$, so
$s=\nu+\sigma_c+\alpha=\mu+\sigma_c$.
\end{proof}

For $l\nmid c$ this reads
$s(\theta_{ab})=\nu+\frac2{l-1}-\frac1{l\varphi(N)}$.

\begin{corollary}\label{cor:68.3}
\begin{enumerate}
\item At every place over $l$ the cover $L_2$ of the $v$-line is unramified
  over the open unit disc, its group has the central series
  $G\supseteq\mathrm{Gal}(L_2/L_1)\supseteq1$ with both exponents $N$, and
  $L_2$ is completely split over $|v|<l^{-2\mu}$, $L_1$ over $|v|<l^{-\mu}$.
  Hence every unit of $L_2$ over the disc normalized to constant term $1$ (in
  particular the $X_a^{\pm1}$, $\theta_{ab}^{\pm1}$ and the normalized entries
  of the frame $\Phi$ of Theorem~\ref{thm:65.4} and of $\Phi^{-1}$) has
  $v_l(c_h)\ge-2\mu h$, and every such unit of $L_1$ has $v_l(c_h)\ge-\mu h$.
\item For every $a<b$, $s(\theta_{ab}^{\pm1})=\mu+\sigma_{b-a}$ lies in
  $[\mu,2\mu]$.  Against the bound $c\mu/N$ of
  Corollary~\ref{cor:67.2} for a cover of central length $c$ over the
  $m$-line with exponents dividing $N$, the ratio is
  $\frac Nc\bigl(1+\frac{\sigma_{b-a}}{\mu}\bigr)$.
\item The Galois closure $Z'$ of $\bar{\mathbf Q}(v,\theta_{ab})$ over the
  $m$-line has no central series with $M_\Gamma<N\mu$.  If all factors of a
  central series of its group have exponent dividing $N$, its length is at
  least $N$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The punctures $\zeta^b$ lie on $|v|=1$, and $L_2$ is unramified over $v=0$
(Theorem~\ref{thm:65.2}(4)); the central series is
Theorem~\ref{thm:65.2}(3),(4).  Theorem~\ref{thm:66.2} with base
coordinate $v$ and $e=1$ gives the splitting radii, and
Corollary~\ref{cor:67.2}(a), with $v$ in place of $m$ and $N=e_0=1$,
gives the coefficient bounds (that corollary is stated over the $m$-line, and its proof uses only that the cover is unramified over the punctured disc on which the branch is taken, which holds here, the punctures $\zeta^b$ lying on $|v|=1$); the entries of $\Phi^{\pm1}$ are units over the
disc by Theorem~\ref{thm:65.4}(4).

(2) Theorem~\ref{thm:68.2}, and $0<\sigma_c\le\alpha\le\mu$.

(3) $Z'$ lies in $L_2$, which is stable under the rotations and so Galois over
the $m$-line; hence $Z'$ is unramified over $v=0$ and outside $\{0,1,\infty\}$
over the $m$-line, with $e_0=N$.  The function $\theta_{ab}$ is a unit over
$0<|m|<1$.  If its group had a central series with $M_\Gamma<N\mu$,
Corollary~\ref{cor:67.2}(a) would give
$s(\theta_{ab})\le M_\Gamma/N<\mu$, against (2).  If the exponents divide $N$,
then $M_\Gamma\le c\mu$, so $c\ge N$.
\end{proof}

\begin{lemma}\label{lem:68.4}
Let $\mathcal F$ be a field of characteristic $0$ with a derivation $D$ and
field of constants $\mathcal C$, and let $f_1,\dots,f_q\in\mathcal F$ be
linearly independent over $\mathcal C$.  Then their Wronskian
$\det(D^jf_i)_{0\le j<q,\,1\le i\le q}$ is nonzero.
\end{lemma}

\begin{proof}
Induction on $q$; $q=1$ is clear.  Suppose the Wronskian of $f_1,\dots,f_q$
vanishes; by induction that of $f_1,\dots,f_{q-1}$ does not.
Then there are $g_1,\dots,g_q\in\mathcal F$, not all zero, with
$\sum_ig_iD^jf_i=0$ for $0\le j<q$, and necessarily $g_q\ne0$; normalize
$g_q=1$.  Differentiating the equation for $j\le q-2$ and subtracting the
equation for $j+1$ gives $\sum_{i<q}D(g_i)D^jf_i=0$ for $0\le j\le q-2$, so all
$D(g_i)=0$, the $g_i$ are constants, and $\sum_ig_if_i=0$ is a nontrivial
relation over $\mathcal C$.
\end{proof}

\begin{lemma}\label{lem:68.5}
Let $K$ be an algebraically closed complete non-archimedean field of
characteristic $0$.  Let $y_1,\dots,y_q$ be germs at $v=0$ of algebraic
functions over $K(v)$, linearly independent over $K(v)$, with each
$y_i'/y_i\in K(v)$, and let $f=\sum_iR_iy_i$ with $R_i\in K(v)$, $R_i\ne0$.
If the germ $f$ extends meromorphically to a disc around $0$, so does every
$y_i$.
\end{lemma}

\begin{proof}
Only two properties of the $y_i$ are used: they are germs of meromorphic
functions at $0$, and their logarithmic derivatives are rational.
Work in the field of meromorphic germs at $0$ with $D=d/dv$; its constants are
$K$.  The $f_i=R_iy_i$ are linearly independent over $K$, so their Wronskian is
nonzero (Lemma~\ref{lem:68.4}).  Since $y_i'/y_i$ is rational,
$D^jf_i=S_{ij}y_i$ with $S_{ij}\in K(v)$, and $\det(S_{ij})$ is the Wronskian
divided by $\prod_iy_i$, so it is nonzero.  Inverting the rational matrix
$(S_{ij})$ in $D^jf=\sum_iS_{ij}y_i$ expresses each $y_i$ as a $K(v)$-linear
combination of $f,Df,\dots,D^{q-1}f$, which are meromorphic on the disc.
\end{proof}

\begin{theorem}\label{thm:68.6}
For integers $e_{ab}$ $(0\le a<b<N)$, not all zero, put
$W=\prod_{a<b}\theta_{ab}^{e_{ab}}$.  Then
\[
  s\Bigl(\frac d{dv}\log W\Bigr)=\mu,\qquad
  \mu\le s(W^{\pm1})\le\mu+\alpha-\delta/l .
\]
\end{theorem}

\begin{proof}
By \eqref{eq:68.1}, $d\log W/dv$ is a rational function plus
$\sum_{a,r}R_{a,r}X_a^{-r}$ $(1\le r<N)$ with
\[
  R_{a,r}=-\frac1{N(\zeta^r-1)}\sum_{b>a}\frac{e_{ab}\zeta^{-b}\rho_{b-a}^r}{x_b}
  \in K(v).
\]
The poles $v=\zeta^b$ of the summands are distinct, so if $e_{ab}\ne0$ for some
$b>a$, then $R_{a,r}\ne0$ for that $a$ and every $r$, whatever the arithmetic
relations among the $\rho_c$.  The characters $1$ and $X_a^{-r}$ are distinct
Kummer characters, linearly independent over $K(v)$ (Kummer basis of $L_1$).
Suppose $W$ or $W^{-1}$ converged on a disc of radius $>l^{-\mu}$ (and $<1$).
Then $d\log W/dv$ would be meromorphic there, and by
Lemma~\ref{lem:68.5} so would $X_a^{-1}$ for such an $a$.  Its
$N$-th power $x_a^{-1}$ is an analytic unit there, so $X_a^{-1}$ would be
analytic on that disc; but its coefficients
$\binom{-1/N}{j}(-\zeta^{-a})^j$ have valuation exactly $-\nu j-v_l(j!)$, so its
radius is $l^{-\mu}$.  The same argument bounds $s(d\log W/dv)$ from below by
$\mu$; it is at most $\mu$ by \eqref{eq:68.1}, where the rational
factors have radius at least $1$ and the $X_a^{-r}$ radius $l^{-\mu}$.  The
upper bound for $s(W^{\pm1})$ follows from Theorem~\ref{thm:68.2}: the
series with constant term $1$ and $v_l(f_j)\ge-Sj$ form a group under
multiplication, and $\mu+\sigma_c\le\mu+\alpha-\delta/l$.
\end{proof}

\begin{theorem}\label{thm:68.7}
For every odd prime power $N=l^\nu$,
\[
  s\Bigl(\prod_{a<b}\theta_{ab}^{\pm(b-a)}\Bigr)=\mu .
\]
If $l\ge5$, the upper bound $s(W_e^{\pm1})\le\mu$ holds for
$W_e=\prod_{a<b}\theta_{ab}^{e(a,b)}$ with $e$ any integer polynomial of total
degree at most $l-4$ (antisymmetry is not needed).
\end{theorem}

\begin{proof}
Throughout, congruences are modulo the ideal of elements of valuation at least
$\alpha$ in the ring of integers of a finite extension of $\mathbf Q_l$
containing all the quantities involved, unless stated otherwise; the quotient
ring has characteristic $l$.  Choose $\varpi$ with $\varpi^l=\zeta$, of order
$lN$.  Then $t=\varpi-1$ has $v_l(t)=\alpha/N$, so $t^N\equiv0$.  Put
$L(X)=\sum_{r=1}^{l-1}X^r/r$.

\emph{Step 1.}  For $e$ as in the theorem, every integer $M$ and every Laurent
polynomial $P$ with integer coefficients,
\begin{equation}\label{eq:68.3}
  \sum_{a+c<N}e(a,a+c)\,\varpi^{lMa}P(\varpi^{lc})L(\varpi^c)\equiv0,
\end{equation}
the sum over $a,c\ge0$; the term $c=0$ vanishes since $L(1)\equiv0$.  It
suffices to take $P(X)=X^j$.  Expanding $L$, the sum is
$\sum_{r=1}^{l-1}\frac1r\Sigma(X,Y)$ with
$\Sigma(X,Y)=\sum_{a+c<N}e(a,a+c)X^aY^c$, $X=\varpi^{lM}$,
$Y=\varpi^{lj+r}$.  In characteristic $l$, with $x=X-1$, $y=Y-1$,
\begin{equation}\label{eq:68.4}
  \sum_{a+c<N}X^aY^c=\sum_{i+k=N-2}x^iy^k+\sum_{i+k=N-1}x^iy^k ,
\end{equation}
because the coefficient of $x^iy^k$ before reduction is
$\sum_{a+c<N}\binom ai\binom ck=\binom{N+1}{i+k+2}$, and
$(1+z)^{N+1}\equiv(1+z^N)(1+z)$.  Write $e(a,a+c)=\tilde e(a,c)$, a polynomial of
total degree $d$; multiplying $X^aY^c$ by it amounts to applying the operator
$\tilde e(X\partial_X,Y\partial_Y)$, and $X\partial_X=(1+x)\partial_x$,
$Y\partial_Y=(1+y)\partial_y$ lower the total degree in $x,y$ by at most one.
So, for $d\le l-4$, every term of $\Sigma(X,Y)$ has total degree at least
$N-2-d$ in $x,y$.  Terms with a factor $x$ vanish modulo $t^N$:
$x=(1+t)^{lM}-1\equiv(1+t^l)^M-1$ is divisible by $t^l$, $y$ by $t$, so
$x^iy^k$ with $i\ge1$ and $i+k\ge N-2-d$ has $t$-order at least
$li+k\ge N-2-d+(l-1)\ge N+1$.  For a remaining $y^m$,
$N-2-d\le m\le N-1$, the coefficient of $t^{m+k}$, $k\le N-1-m\le d+1<l$, is
$r^m$ times a polynomial in $r$ of degree at most $k$: expand
$y=(1+t)^r(1+t^l)^j-1$, in which the factor $(1+t^l)^j$ does not contribute
below degree $l$.  After the weight $1/r$ the powers of $r$ range from
$N-3-d$ to $N-2$, which are $\equiv-(d+2),\dots,-1\pmod{l-1}$ as
$N\equiv1\pmod{l-1}$; none is a multiple of $l-1$ when $d\le l-4$, so their
sums over $r=1,\dots,l-1$ vanish modulo $l$.

For $l=3$ and $e(a,a+c)=c$ apply $Y\partial_Y=(1+y)\partial_y$ to
\eqref{eq:68.4}.  The pure powers of $y$ give
$(1+y)\bigl((N-2)y^{N-3}+(N-1)y^{N-2}\bigr)\equiv y^{N-3}-y^{N-1}$, as
$N\equiv0\pmod3$.  The only term with a factor $x$ of $t$-order below $N$ comes
from $xy^{N-3}$ and has coefficient $N-3\equiv0$.  Since $3\mid N-3$, the
expansion of $y^{N-3}$ has no further terms in $t$-degrees $N-2$ and $N-1$
(their coefficients carry the factors $N-3$ and $\binom{N-3}2$), so modulo
$t^N$ the expression is $r^{N-3}t^{N-3}-r^{N-1}t^{N-1}$; with the weights
$1/r$, $r=1,2$, the exponents $N-4$ and $N-2$ are odd and
$1+2^{\text{odd}}\equiv0\pmod3$.  This proves \eqref{eq:68.3}.

\emph{Step 2.}  Put $Y_c^l=1-\zeta^c$, $A_c=1-\varpi^c$ and $d_c=A_c-Y_c$, for
any choice of the root.  Since $A_c^l\equiv1-\varpi^{lc}=Y_c^l\pmod l$, some
$A_c-\zeta_l^iY_c$ has valuation at least $1/l$, and the choices differ by
$(1-\zeta_l^i)Y_c$, of valuation at least $1/(l-1)$; so $v_l(d_c)\ge1/l$ and
$d_c^2\equiv0$.  We claim that in \eqref{eq:68.3} one may replace
$L(\varpi^c)$ by $L(Y_c)$.  The polynomial identity
$\bigl(1-X^l-(1-X)^l\bigr)/l\equiv L(X)\pmod l$ gives $L(1-X)\equiv L(X)$, so
$L(\varpi^c)\equiv L(A_c)$, and
$L(A_c)-L(Y_c)\equiv L'(A_c)d_c$.  So the correction is a sum $\sum_cC_cd_c$
in which $C_c$ is, modulo our ideal, of the form
$\sum_{a<N-c}e(a,a+c)\varpi^{lMa}Q(\varpi^c)$ with $Q$ an integral Laurent
polynomial; by Frobenius, $C_c^l$ is again of the form occurring in
\eqref{eq:68.3} (with $lM$ in place of $M$), so
$\sum_cC_c^lL(\varpi^c)\equiv0$.  Expanding $Y_c^l=(A_c-d_c)^l$ and using the
identity above at $X=\varpi^c$,
\[
  d_c^l/l\equiv-L(\varpi^c)-A_c^{l-1}d_c .
\]
In $(\sum_cC_cd_c)^l/l$ the mixed terms vanish modulo our ideal (their
multinomial coefficients are divisible by $l$ and each contains $l$ factors of
valuation at least $1/l$).  Therefore
\begin{equation}\label{eq:68.5}
  \frac{(\sum_cC_cd_c)^l}{l}\equiv-\sum_cC_c^lA_c^{l-1}d_c ,
\end{equation}
and the new coefficients $C_c^lA_c^{l-1}$ are again of the same form.  Iterate
\eqref{eq:68.5}.  At each $c\ne0$ the valuations of the iterated
coefficients eventually exceed $\alpha$, because $v_l(A_c)>0$; so the iterated
sums are eventually $\equiv0$.  If the right side of \eqref{eq:68.5}
is $\equiv0$, then $l\,v_l(\sum C_cd_c)-1\ge\alpha$, i.e.\
$v_l(\sum C_cd_c)\ge(1+\alpha)/l=\alpha$.  Backward induction gives
$\sum_cC_cd_c\equiv0$, which proves the claim.

\emph{Step 3.}  Split the nonconstant terms of the bracket of
\eqref{eq:68.1}, summed against $e$, according to the exact order
$l^s$ of $\zeta^r$: for $1\le s\le\nu$ we claim that
\begin{equation}\label{eq:68.6}
  B_s=\sum_{a<b}e(a,b)\zeta^{-b}
  \sum_{\substack{1\le j<l^s\\ l\nmid j}}
  \frac{\rho_{b-a}^{\,l^{\nu-s}j}}{\zeta^{l^{\nu-s}j}-1}
  \quad\text{is integral.}
\end{equation}
Put $M=l^{s-1}$ and $\eta=\zeta^{l^{\nu-s}}$, of order $l^s$, with
$v_l(\eta-1)=\alpha/M$.  Since $(\eta^j-1)/(\eta-1)\equiv j\pmod{\eta-1}$, on
multiplying by $\eta-1$ the ratios of denominators may be replaced by $1/j$
modulo valuation $\alpha/M$, and it suffices to show that the resulting sum
$S'$ has valuation at least $\alpha/M$, i.e.\ that $S'^M$ has valuation at
least $\alpha$.  Modulo $l$, $S'^M$ is the sum of the $M$-th powers of its
terms, and $e^M\equiv e$, $j^M\equiv j$.  With $Y_c=\rho_c^{N/l}$, writing
$j=r+li$ ($1\le r<l$, $0\le i<M$), the inner sum becomes
\[
  \sum_{\substack{j<l^s\\ l\nmid j}}Y_c^j/j\equiv L(Y_c)\sum_{i=0}^{M-1}(1-\zeta^c)^i
  \equiv L(Y_c)\,\zeta^{c(M-1)},
\]
and the outer factor is $\zeta^{-M(a+c)}$.  We are left with
$\sum_{a+c<N}e(a,a+c)\zeta^{-Ma-c}L(Y_c)$, which is $\equiv0$ by Steps~1--2
($\zeta=\varpi^l$, $M$ replaced by $-M$, $P(X)=X^{-1}$).

\emph{Step 4.}  Let $W=W_e$ and
$B_j^*=-N^j(j-1)!\,[v^{j-1}]\frac d{dv}\log W$.  The constant term of the
bracket gives integral contributions, and by \eqref{eq:68.6}
$B_1^*=\sum_sB_s+(\text{integral})$ is integral.  For every $j$,
\eqref{eq:68.1} and the estimate in the proof of
Theorem~\ref{thm:68.2} give $v_l(B_j^*)\ge-\alpha$.  Let $j=l^k$,
$k\ge1$.  In the term of \eqref{eq:68.1} with $X_a^{-r}$, choose the
degree $h$ from $X_a^{-r}$; after multiplication by $-N^j(j-1)!$ the scalar
multiplier, apart from the factors displayed in \eqref{eq:68.6}, is
\[
  N^{j-1-h}\frac{(j-1)!}{h!}\prod_{i=0}^{h-1}(r+Ni)\;\zeta^{-ah-b(j-1-h)} .
\]
For $h<j-1$ the factor $N^{j-1-h}$ makes the term integral even after the
denominator $\zeta^r-1$.  For $h=j-1$, the terms with $l\mid r$ are integral,
the product of the $j-1\ge1$ factors $r+Ni$ being divisible by $l$.  For
$l\nmid r$ the product is $\equiv r^{j-1}=r^{l^k-1}\equiv1\pmod l$, and the
root of unity is $\equiv1$ modulo valuation $\delta$, which is exactly the
valuation of the denominators $\zeta^r-1$ for these $r$.  Up to integral terms
what remains is $B_\nu$ of \eqref{eq:68.6}.  So $v_l(B_j^*)\ge0$ for $j$ a
power of $l$.

Finally, with $q_j=[v^j]\log W$ and $s_l(j)$ the sum of the base-$l$ digits of
$j$, $v_l(q_j)+\mu j=v_l(B_j^*)+s_l(j)/(l-1)$, because
$v_l(j!)=(j-s_l(j))/(l-1)$.  If $s_l(j)=1$ the improved bound applies, and if
$s_l(j)\ge2$ the general one suffices; in all cases
$v_l(q_j)+\mu j\ge\alpha$.  On every disc strictly smaller than
$|v|<l^{-\mu}$ the series $\log W$ therefore has norm less than
$l^{-1/(l-1)}$, so the exponential converges to an analytic unit there, and so
does its inverse.  This gives $s(W^{\pm1})\le\mu$; for $e\ne0$
Theorem~\ref{thm:68.6} gives the opposite bound.
\end{proof}

For $N=9$ or $27$ and $e(a,b)=b-a$ this gives $s(W_e)=\nu+\frac12$.

\section{Bounded-rotation quotients and their regular frames}
\label{sec:69}

\subsection{The quotients}
Keep the cyclotomic normalization of \S\ref{sec:68}, and view
$L_2$ as a subfield of $\bar{\mathbf Q}((v))$ through the branches with
$X_a(0)=\theta_{ab}(0)=1$; this fixes a point $y_0$ over $v=0$.  Let
$H=H_{\rm full}=\mathrm{Gal}(L_2/\bar{\mathbf Q}(v))$.  The rotation
$v\mapsto\zeta v$ preserves $\mu_N\cup\{\infty\}$, so the substitution
$\tau(f)(v)=f(\zeta v)$ maps $L_2$, the maximal extension of
Theorem~\ref{thm:65.2}(5) for $\mathbf k=\bar{\mathbf Q}$, to itself; it
has order $N$, fixes $y_0$, and normalizes $H$.  Since
$X_a(\zeta v)=X_{a-1}(v)$, $\tau\sigma_a\tau^{-1}=\sigma_{a-1}$ on $L_1$.  Put
$G=G_{\rm full}=H\rtimes\langle\tau\rangle$ and, for $L\ge1$,
\[
  H^{[L]}=H/\gamma_{L+1}(G),
\]
where $\gamma_i$ is the lower central series; $\gamma_{L+1}(G)\subseteq H$
because $G/H$ is cyclic.  Choose a lift $s_0\in H$ of $\sigma_0$ and put
$s_a=\tau^{-a}s_0\tau^{a}$; these lift the $\sigma_a$, satisfy
$\tau s_a\tau^{-1}=s_{a-1}$ (indices mod $N$, as $\tau^N=1$), and generate $H$.
By Theorem~\ref{thm:65.2}(3),(5) and the order count in its proof, $H$
is the free group of class $2$ and exponent $N$ on $s_0,\dots,s_{N-1}$.

\begin{lemma}\label{lem:69.1}
\begin{enumerate}
\item $H^{[L]}$, with $H_1=H^{[L]}$ and $H_i$ the image of $\gamma_i(G)$ for
  $2\le i\le L+1$, satisfies \eqref{eq:66.1} with length $L$.
\item If $Q$ is a quotient of $H$ by a $\tau$-stable normal subgroup and $Q$,
  with the induced rotation, has a series as in \eqref{eq:66.1} of
  length $L$, then $H\to Q$ factors through $H^{[L]}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $[G,H_1]\subseteq\gamma_2(G)$ and $[G,\gamma_i(G)]=\gamma_{i+1}(G)$.
$H/\gamma_2(G)$ is an abelian quotient of $H$, of exponent dividing $N$.  For
$i\ge2$, $\gamma_i(G)/\gamma_{i+1}(G)$ is generated by the images of iterated
commutators of length $i$ in the generators $\tau,s_0$ of $G$, which have order
$N$, and the commutator map is multilinear modulo $\gamma_{i+1}(G)$; so these
factors have exponent dividing $N$.

(2) Let $G_Q=Q\rtimes\langle\tau\rangle$ and $Q=Q_1\supset\cdots\supset
Q_{L+1}=1$ the series.  $\gamma_2(G_Q)$ equals $[G_Q,Q]$ (modulo $[G_Q,Q]$ the
subgroup $Q=Q_1$ is central with cyclic quotient, so the quotient is
abelian), so it lies in $[G_Q,Q_1]\subseteq Q_2$, and inductively
$\gamma_i(G_Q)\subseteq Q_i$; so $\gamma_{L+1}(G_Q)=1$.  The image of
$\gamma_{L+1}(G)$ in $G_Q$ is $\gamma_{L+1}(G_Q)$.
\end{proof}

\begin{proposition}\label{prop:69.2}
Let $e(a,b)$ be an antisymmetric polynomial with integer coefficients of total degree $d$,
evaluated at integer representatives of $a,b\in\mathbf Z/N$ and read modulo
$N$, and let $\chi_e$ be the character of $\mathrm{Gal}(L_2/L_1)$ with
$\chi_e(c_{ab})=\zeta^{e(a,b)}$.  Then $\chi_e$ is trivial on the kernel of
$\mathrm{Gal}(L_2/L_1)\to H^{[d+2]}$.
\end{proposition}

\begin{proof}
Let $V_0=(\mathbf Z/N)^N$ with basis $u_0,\dots,u_{N-1}$ and the shift
$T(u_a)=u_{a-1}$, and $V=V_0/(T-1)^{d+1}V_0$.  The alternating form $B$ on
$V_0$ with $B(u_b,u_a)=e(a,b)$ descends to $V$: a finite difference of order
$d+1$ of $e$ in either variable vanishes, and an integer polynomial is
well defined on $\mathbf Z/N$ modulo $N$.  Let $Z$ be the quotient of
$\bigwedge^2V$ by the common kernel of $B$ and all its rotations
$B(T^j\cdot,T^j\cdot)$; $T$ acts on $Z$.  On $V\oplus Z$ use the law
$(x,z)(x',z')=(x+x',z+z'+\tfrac12x\wedge x')$ ($N$ odd); this group has class
at most $2$ and exponent dividing $N$, and its commutator is
$[(x,z),(x',z')]=(0,x\wedge x')$.  Since $H$ is free of class $2$ and exponent
$N$ on the $s_a$, there is a homomorphism $\phi\colon H\to V\oplus Z$ with
$\phi(s_a)=(\bar u_a,0)$; it is onto, and $\phi(\tau h\tau^{-1})=T\phi(h)$, as
both sides are homomorphisms agreeing on the $s_a$.  Since
$c_{ab}=s_bs_as_b^{-1}s_a^{-1}\mapsto(0,\bar u_b\wedge\bar u_a)$ and
$\zeta^{B}$ factors through $Z$, $\chi_e$ factors through $\phi$.

Put $V_j=(T-1)^{j-1}V$ and let $Z_j$ be the image of
$\sum_{r+s\ge j}V_r\wedge V_s$ in $Z$.  A finite difference of order $r-1$ in
the first variable followed by one of order $s-1$ in the second kills every
rotate of $e$ when $r+s-2>d$, so $Z_{d+3}=0$; also $V_{d+2}=0$.  The subsets
$V_j\oplus Z_j$ ($j\ge1$; $V_1=V$, $Z_1=Z_2=Z$) are normal subgroups; the
commutator of $(y,w)$ with an element of $V_j\oplus Z_j$ is $(0,y\wedge x)$ with
$x\in V_j$, which lies in $Z_{j+1}$; and
$T(x,z)\cdot(x,z)^{-1}=\bigl((T-1)x,(T-1)z-\tfrac12Tx\wedge x\bigr)$, where
$(T-1)x\in V_{j+1}$, $(T-1)(a\wedge b)=(T-1)a\wedge Tb+a\wedge(T-1)b$ raises
the filtration, and $Tx\wedge x=(T-1)x\wedge x\in Z_{2j+1}$.  So these
subgroups form a series as in \eqref{eq:66.1} of length $d+2$ on
$V\oplus Z$, and by Lemma~\ref{lem:69.1}(2) $\phi$ factors through
$H^{[d+2]}$.
\end{proof}

For $e(a,b)=b-a$ the length is at most $3$, although $H$ has $N$ independent
inertia generators.

\subsection{Regular frames}
Fix $L\ge1$, put $S=\mathbf Z[1/l]$, and let $Y$ be the cover of the $v$-line
with function field $\bar{\mathbf Q}(Y)=L_2^{\ker(H\to H^{[L]})}$, pointed by
$y_0$; let $r=|H^{[L]}|$.  Let $E=\mathbf Q(\mu_{N^2},\rho_1,\dots,\rho_{N-1})$,
$S_E=\mathcal O_E[1/l]$, $x=1-v^N$, and $A=S[v,1/x]$.  A \emph{regular frame}
for $Y$ is a square matrix whose rows are indexed by the $r$ points of $Y$ over
$v=0$ and whose columns are regular functions $g_1,\dots,g_r$ on $Y$ away from
the points over $\mu_N\cup\{\infty\}$, forming a basis of the integral closure
of $\bar{\mathbf Q}[v,x^{-1}]$; the $(y,i)$ entry is the expansion of $g_i$ on
the branch through $y$.

\begin{lemma}\label{lem:69.3}
Let $S=\mathbf Z[1/l]$ and $A_0=S[z,z^{-1}]$ (here $l$ may be any prime).
Every finitely generated projective $A_0$-module $P$ of constant rank $r$ is
free of rank $r$.
\end{lemma}

\begin{proof}
Throughout, $K=\mathbf Q(z)$ is the fraction field of the domain $A_0$, and
the rank of $P$ is $\dim_K(K\otimes_{A_0}P)$.  For $i\ne j$ and an element $x$
of a commutative ring $B$ let $e_{ij}(x)=I+xE_{ij}\in\mathrm{SL}_r(B)$, where
$E_{ij}$ is the matrix unit, and let $\mathrm E_r(B)$ be the subgroup of
$\mathrm{SL}_r(B)$ generated by these elementary matrices.  For a subset $J$ of
a ring we write $M_r(J)$ for the $r\times r$ matrices with entries in $J$.  We
first collect five elementary facts.

\emph{(F1) Nakayama.}  Let $\Lambda$ be a ring and $J$ an ideal with
$1+J\subseteq\Lambda^\times$.  (i) If $C$ is a finitely generated
$\Lambda$-module with $C=JC$, then $C=0$: if $c_1,\dots,c_k$ generate $C$,
write $c_i=\sum_ja_{ij}c_j$ with $a_{ij}\in J$; multiplying $(I-(a_{ij}))c=0$
by the adjugate matrix gives $\det(I-(a_{ij}))\,c_i=0$, and
$\det(I-(a_{ij}))\in1+J$ is a unit.  (ii) Let $W$ be a finitely generated
projective $\Lambda$-module and $F\colon\Lambda^s\to W$ a linear map whose
reduction $(\Lambda/J)^s\to W/JW$ is bijective.  Then $F$ is bijective.
Indeed, $\operatorname{coker}F$ is finitely generated and, by right
exactness of $\otimes\Lambda/J$, equal to $J\operatorname{coker}F$, so it is
$0$ by (i).  As $W$ is projective, $\Lambda^s\cong\ker F\oplus W$, so
$\ker F$ is finitely generated, and reducing the split exact sequence
$0\to\ker F\to\Lambda^s\to W\to0$ modulo $J$ shows $\ker F/J\ker F=0$; hence
$\ker F=0$ by (i).

\emph{(F2) Principal ideal domains.}  Let $D_0$ be a principal ideal domain
with fraction field $L_0$.  Every submodule $V$ of $D_0^n$ is free: for $n=1$,
$V$ is a principal ideal; for $n>1$ the image of $V$ under the last coordinate
is a principal ideal, hence free, so $V$ is the direct sum of a copy of that
image and of $V\cap D_0^{n-1}$, which is free by induction.  So every finitely
generated projective $D_0$-module $W$, being a direct summand of some
$D_0^n$, is free, of rank $\dim_{L_0}(L_0\otimes_{D_0}W)$.

\emph{(F3) Elimination over $k_0[z,z^{-1}]$, $k_0$ a field.}  For $0\ne f\in
k_0[z,z^{-1}]$ let $\|f\|$ be the largest minus the smallest exponent occurring
in $f$.  If $f,g\in k_0[z,z^{-1}]$ and $g\ne0$, there is $h$ with $f=hg$ or
$\|f-hg\|<\|g\|$: write $g=z^bg_1$ and $f=z^af_1$ with $f_1,g_1\in k_0[z]$ and
$g_1(0)\ne0$, so that $\deg g_1=\|g\|$; divide, $f_1=h_1g_1+\rho$ with $\rho=0$
or $\deg\rho<\deg g_1$; then $f-z^{a-b}h_1g=z^a\rho$, and
$\|z^a\rho\|\le\deg\rho$.  Consequently every $T\in M_r(k_0[z,z^{-1}])$ with
$\det T\ne0$ can be written $T=X\Delta Y$ with $X,Y\in\mathrm
E_r(k_0[z,z^{-1}])$ and $\Delta$ diagonal.  We argue by induction on $r$, the
case $r=1$ being trivial.  Among the nonzero entries of all matrices $X'TY'$
with $X',Y'\in\mathrm E_r(k_0[z,z^{-1}])$ choose one, $t$, with $\|t\|$ least.
Multiplying on the left and on the right by matrices
$w_{1i}=e_{1i}(1)e_{i1}(-1)e_{1i}(1)$ (which exchange two rows, respectively
columns, up to a sign) we may assume that $\pm t$ is the $(1,1)$ entry.  For $i\ge2$
divide the $(i,1)$ entry by $t$ and subtract the multiple $h$ of the first row,
that is, multiply on the left by $e_{i1}(-h)$; the new $(i,1)$ entry is $0$,
since otherwise its norm would be less than $\|t\|$.  Doing the same with the
first row, by right multiplication by matrices $e_{1j}(-h)$, gives a matrix
$\operatorname{diag}(t,T'')$ with $\det T''\ne0$, and the induction hypothesis
applied to $T''$, with $\mathrm E_{r-1}$ embedded in the lower right block,
finishes the proof.  Since elementary matrices have determinant $1$,
$\det\Delta=\det T$.

\emph{(F4) Diagonal matrices.}  Let $B$ be a ring.  If
$G=\operatorname{diag}(g_1,\dots,g_r)$ with all $g_i\in B^\times$, then
$G^{-1}e_{ij}(x)G=e_{ij}(g_i^{-1}xg_j)$, so $G$ normalizes $\mathrm E_r(B)$.
For $a\in B^\times$ and $i\ne j$ put $w_{ij}(a)=e_{ij}(a)e_{ji}(-a^{-1})
e_{ij}(a)$; in the rows and columns $i,j$ this is
$\left(\begin{smallmatrix}0&a\\-a^{-1}&0\end{smallmatrix}\right)$, and so
$w_{ij}(a)w_{ij}(-1)$ is the diagonal matrix with entries $a$ at $i$,
$a^{-1}$ at $j$ and $1$ elsewhere.  Hence such diagonal matrices lie in
$\mathrm E_r(B)$, and every diagonal matrix with unit entries
$\delta_1,\dots,\delta_r$ lies in
$\operatorname{diag}(\delta_1\cdots\delta_r,1,\dots,1)\,\mathrm E_r(B)$.

\emph{(F5) The rank of the fibres.}  $P\to K\otimes_{A_0}P$ is injective,
since $P$ is a direct summand of a free module over the domain $A_0$.  For a
multiplicative subset $\Lambda\subseteq A_0\smallsetminus\{0\}$ we identify
$\Lambda^{-1}P=\Lambda^{-1}A_0\otimes_{A_0}P$ with the submodule
$\Lambda^{-1}A_0\cdot P$ of $K\otimes_{A_0}P$; localization is exact, so
these identifications are compatible with all the maps below.  Now let $q\ne l$
be a prime.  Then $\mathfrak p=qA_0$ is a prime ideal, since $A_0/qA_0=\mathbf
F_q[z,z^{-1}]$ is a domain.  The local ring $A_{0,\mathfrak p}$ has maximal
ideal $\mathfrak m=qA_{0,\mathfrak p}$, every element of $1+\mathfrak m$ is a
unit, and the residue field is $\mathbf F_q(z)$; lifting a basis of
$P_{\mathfrak p}/\mathfrak mP_{\mathfrak p}$ and applying (F1)(ii) shows that
$P_{\mathfrak p}$ is free, of rank $r$ (tensor with $K$).  By (F2) the projective $\mathbf F_q[z,z^{-1}]$-module $P/qP$ is free,
and its rank is $\dim_{\mathbf F_q(z)}\bigl(\mathbf F_q(z)\otimes_{\mathbf
F_q[z,z^{-1}]}P/qP\bigr)=\dim_{\mathbf F_q(z)}P_{\mathfrak p}/\mathfrak mP_{\mathfrak p}=r$.
Likewise, by (F2), $\mathbf Q[z,z^{-1}]\otimes_{A_0}P$ is free of rank $r$.

\emph{Step 1: a rational basis.}  By (F5) choose a basis of
$\mathbf Q[z,z^{-1}]\otimes_{A_0}P=\mathbf Q[z,z^{-1}]\cdot P$; multiplying it
by a common positive integer we may assume that its elements lie in $P$.  Let
$F_0\colon A_0^r\to P$ send the standard basis to them.  Then $F_0$ becomes
bijective after $\mathbf Q[z,z^{-1}]\otimes_{A_0}-$, and $F_0$ is injective,
because $A_0^r\to\mathbf Q[z,z^{-1}]^r$ is injective.  Its cokernel $C_0$ is
finitely generated and $\mathbf Q[z,z^{-1}]\otimes_{A_0}C_0=0$, so each
generator of $C_0$, hence $C_0$, is killed by a positive integer; since $l$ is
a unit of $A_0$, we may remove the factors $l$ from it and obtain an integer
$c\ge1$, prime to $l$, with $cC_0=0$.  Let $\Sigma$ be the set of primes
dividing $c$, and put $S'=S[1/c]$.  If $\Sigma=\emptyset$, then $F_0$ is
bijective and there is nothing more to prove.  In general
$F_0\colon A_0[1/c]^r\to A_0[1/c]\cdot P$ is bijective (localization is
exact).

\emph{Step 2: a basis near $q$.}  Let $q\in\Sigma$.  The set
$\Lambda_q=1+qA_0$ is multiplicative and does not contain $0$ (as
$A_0/qA_0\ne0$).  Put $R_q=\Lambda_q^{-1}A_0$ and $B_q=R_q[1/q]$, both
subrings of $K$.  They have the following properties.
\begin{enumerate}
\item[(a)] $1+qR_q\subseteq R_q^\times$: for $x\in A_0$ and $\lambda\in\Lambda_q$,
  $1+qx/\lambda=(\lambda+qx)/\lambda$ and $\lambda+qx\in\Lambda_q$.
\item[(b)] If an $A_0$-module $Y$ is killed by $q^k$ for some $k\ge1$, then
  every $\lambda=1+qa\in\Lambda_q$ acts bijectively on $Y$ (with inverse
  $\sum_{i<k}(-qa)^i$), so $Y\to\Lambda_q^{-1}Y$ is bijective.  In particular
  $A_0/q^kA_0\to R_q/q^kR_q$ is bijective, and $R_q/qR_q=\mathbf
  F_q[z,z^{-1}]$ is a domain.
\item[(c)] Every integer $u$ prime to $q$ is a unit of $R_q$: if $uu'=1-qt$
  with $u',t\in\mathbf Z$, then $u^{-1}=u'/(1-qt)$.  Hence $\mathbf
  Q[z,z^{-1}]\subseteq B_q$, and $c$ is a unit of $B_q$, so that $B_q$ is a
  localization of $A_0[1/c]$.
\end{enumerate}
By (F5) the $\mathbf F_q[z,z^{-1}]$-module $P/qP$ is free of rank $r$; lift a
basis to $F_q\colon A_0^r\to P$.  By (b) the reduction modulo $q$ of the
induced map $F_q\colon R_q^r\to R_q\cdot P$ is the bijection
$(A_0/qA_0)^r\to P/qP$, and $R_q\cdot P=R_q\otimes_{A_0}P$ is finitely
generated projective over $R_q$; by (a) and (F1)(ii), with $J=qR_q$,
$F_q\colon R_q^r\to R_q\cdot P$ is bijective, and so is
$F_q\colon B_q^r\to B_q\cdot P$.

\emph{Step 3: the transition matrix.}  Over $K$ both $F_0$ and $F_q$ are maps
$K^r\to K\otimes_{A_0}P$, and $F_0$ is bijective there.  Let
$T_q\in M_r(K)$ be the matrix with $F_q=F_0\circ T_q$.  Its entries lie in
$\mathbf Q[z,z^{-1}]$, because the $F_q(e_j)$ lie in
$P\subseteq\mathbf Q[z,z^{-1}]\cdot P=F_0(\mathbf Q[z,z^{-1}]^r)$.  Over $B_q$
both $F_0$ (Step 1 and (c)) and $F_q$ (Step 2) are bijections
$B_q^r\to B_q\cdot P$, so $T_q=F_0^{-1}F_q$ is a bijection of $B_q^r$, that is,
$T_q\in\mathrm{GL}_r(B_q)$.  By (F3) with $k_0=\mathbf Q$, $T_q=X\Delta Y$ with
$X,Y\in\mathrm E_r(\mathbf Q[z,z^{-1}])$ and $\Delta=\operatorname{diag}
(\delta_1,\dots,\delta_r)$, $\delta_i\in\mathbf Q[z,z^{-1}]$ and
$\prod_i\delta_i=\det T_q$.  As $\det T_q\in B_q^\times$, every $\delta_i$ is a
unit of $B_q$.  By (F4) over $B_q$, $\Delta\in\operatorname{diag}(\det
T_q,1,\dots,1)\,\mathrm E_r(B_q)$, and $\operatorname{diag}(\det
T_q,1,\dots,1)$ normalizes $\mathrm E_r(B_q)$; since $\mathbf
Q[z,z^{-1}]\subseteq B_q$, $X,Y\in\mathrm E_r(B_q)$.  Hence
\[
  T_q=\operatorname{diag}(\det T_q,1,\dots,1)\,\Pi_q,\qquad
  \Pi_q\in\mathrm E_r(B_q).
\]
Write $\det T_q=\kappa g$ with $\kappa\in\mathbf Q^\times$ and
$g\in\mathbf Z[z,z^{-1}]$ a Laurent polynomial whose coefficients have no
common prime factor.  By (c), $\kappa\in B_q^\times$, so $g\in B_q^\times$.  We
claim $g\in R_q^\times$.  Write $g^{-1}=q^{-k}h$ with $h\in R_q$ and $k\ge0$
least.  If $k\ge1$, then $gh=q^k\in qR_q$; the image of $g$ in the domain
$R_q/qR_q=\mathbf F_q[z,z^{-1}]$ (by (b)) is nonzero, because some coefficient
of $g$ is prime to $q$; so $h\in qR_q$, contradicting the minimality of $k$.
So $k=0$ and $g\in R_q^\times$.  Let $a_q=v_q(\kappa)\in\mathbf Z$ and
$w_q=q^{-a_q}\kappa g$, a unit of $R_q$ by (c).  Then $\det
T_q=q^{a_q}w_q$.

\emph{Step 4: one global correction.}  Put $\delta=\prod_{q\in\Sigma}q^{a_q}$,
a unit of $S'$, and $D=\operatorname{diag}(\delta,1,\dots,1)$.  For
$q\in\Sigma$ the number $u_q=\delta q^{-a_q}$ is a product of powers of primes
other than $q$, so $u_q\in R_q^\times$ by (c), and
\[
  D^{-1}T_q=\Delta'_q\Pi_q=\Pi'_q\Delta'_q,
\]
where $\Delta'_q=\operatorname{diag}(u_q^{-1}w_q,1,\dots,1)\in
\mathrm{GL}_r(R_q)$ and $\Pi'_q=\Delta'_q\Pi_q\Delta_q'^{-1}$, which lies in
$\mathrm E_r(B_q)$ by (F4).  Write $\Pi'_q=\prod_{k=1}^{m_q}e_{i_kj_k}(b_{q,k})$ with
$b_{q,k}\in B_q$.  Fix $n\ge0$ such that, for every $q\in\Sigma$, all
$b_{q,k}$ and all entries of $\Pi_q'^{-1}$ lie in $q^{-n}R_q$; let
$m=\sum_{q\in\Sigma}m_q$ and $\mu=nm+1$.

We use the following approximation property: \emph{for $q\in\Sigma$ and
$b\in q^{-n}R_q$ there is $s\in S'[z,z^{-1}]$ with $s-b\in q^\mu R_q$ and
$s\in q'^\mu R_{q'}$ for every $q'\in\Sigma\smallsetminus\{q\}$.}  Indeed,
write $b=q^{-n}x/\lambda$ with $x\in A_0$ and $\lambda=1+qa\in\Lambda_q$, and
put $g=x\sum_{i<\mu+n}(-qa)^i\in A_0$, so that
$x/\lambda-g=x(-qa)^{\mu+n}/\lambda\in q^{\mu+n}R_q$.  By the Chinese
remainder theorem choose $e\in\mathbf Z$ with $e\equiv1\bmod q^{\mu+n}$ and
$e\equiv0\bmod q'^{\mu}$ for $q'\in\Sigma\smallsetminus\{q\}$, and put
$s=eq^{-n}g\in S'[z,z^{-1}]$.  Then
$s-b=q^{-n}\bigl((e-1)g+(g-x/\lambda)\bigr)\in q^\mu R_q$; and for
$q'\ne q$ in $\Sigma$, $q^{-n}\in R_{q'}$ by (c), so $s\in q'^\mu R_{q'}$.

For each $q\in\Sigma$ and each $k$ choose $s_{q,k}$ in this way for
$b=b_{q,k}$, put $U_q=\prod_{k=1}^{m_q}e_{i_kj_k}(s_{q,k})$, and, listing
$\Sigma=\{q_1,\dots,q_t\}$, put $U=U_{q_1}\cdots U_{q_t}\in\mathrm
E_r(S'[z,z^{-1}])$.  Fix $q\in\Sigma$ and write $U=E'_1\cdots E'_m$ as the
product of its $m$ elementary factors in order.  Let $E_k$ be
$e_{i_kj_k}(b_{q,k})$ if $E'_k=e_{i_kj_k}(s_{q,k})$ is a factor of $U_q$, and
$E_k=I$ otherwise; then $E_1\cdots E_m=\Pi'_q$.  Every $E'_k-E_k$ lies in
$M_r(q^\mu R_q)$, and every $E_k$ and $E'_k$ lies in $M_r(q^{-n}R_q)$.  From
\[
  U-\Pi'_q=\sum_{k=1}^mE'_1\cdots E'_{k-1}(E'_k-E_k)E_{k+1}\cdots E_m
\]
we get $U-\Pi'_q\in M_r(q^{\mu-n(m-1)}R_q)$, hence
\[
  G_q:=\Pi_q'^{-1}U=I+\Pi_q'^{-1}(U-\Pi'_q)\in I+M_r(q^{\mu-nm}R_q)
  =I+M_r(qR_q).
\]
So $\det G_q\in1+qR_q$ is a unit of $R_q$ by (a), and $G_q\in\mathrm{GL}_r(R_q)$.

\emph{Step 5: conclusion.}  Let $F=F_0\circ D\circ U\colon A_0^r\to
A_0[1/c]\cdot P$.  Since $D,U\in\mathrm{GL}_r(A_0[1/c])$ and $F_0$ is
bijective over $A_0[1/c]$ (Step 1), $F$ extends to a bijection
$A_0[1/c]^r\to A_0[1/c]\cdot P$.  Hence $F$ is injective, its image
$P'=F(A_0^r)$ is free of rank $r$, and $A_0[1/c]\cdot P'=A_0[1/c]\cdot P$.  As
$P$ and $P'$ are finitely generated, there is $j_0\ge1$ with $c^{j_0}P\subseteq P'$
and $c^{j_0}P'\subseteq P$.  So the $A_0$-modules $X=(P+P')/P$ and
$X'=(P+P')/P'$ are killed by $c^{j_0}$.

Let $q\in\Sigma$.  Over $B_q$, Step 3 gives $F_0=F_q\circ T_q^{-1}$, so
\[
  F=F_q\circ T_q^{-1}D\,U=F_q\circ\Delta_q'^{-1}\Pi_q'^{-1}U
  =F_q\circ\Delta_q'^{-1}G_q ,
\]
with $\Delta_q'^{-1}G_q\in\mathrm{GL}_r(R_q)$.  Therefore, inside $B_q\cdot P$,
\[
  R_q\cdot P'=F(R_q^r)=F_q(R_q^r)=R_q\cdot P,
\]
the last equality by Step 2.  By exactness of localization,
$\Lambda_q^{-1}X=R_q\cdot(P+P')/R_q\cdot P=0$, and likewise
$\Lambda_q^{-1}X'=0$.

Write $c^{j_0}=\prod_{q\in\Sigma}q^{f_q}$ and choose integers $\varepsilon_q$ with
$\varepsilon_q\equiv1\bmod q^{f_q}$ and $\varepsilon_q\equiv0\bmod
q'^{f_{q'}}$ for $q'\ne q$.  Then $\sum_q\varepsilon_q\equiv1\bmod c^{j_0}$ and
$q^{f_q}\varepsilon_q\equiv0\bmod c^{j_0}$, so $X=\bigoplus_{q\in\Sigma}
\varepsilon_qX$ as $A_0$-modules, with $\varepsilon_qX$ killed by $q^{f_q}$.
By (b), $\varepsilon_qX=\Lambda_q^{-1}(\varepsilon_qX)$, which embeds in
$\Lambda_q^{-1}X=0$ by exactness of localization.  Hence $X=0$, and in the same way $X'=0$.  So
$P=P+P'=P'$, and $F\colon A_0^r\to P$ is an isomorphism.
\end{proof}

The lemma is classical; we include a proof to keep the paper self-contained.

\begin{theorem}\label{thm:69.4}
There is a regular frame $\Psi(v)$ for $Y$ such that:
\begin{enumerate}
\item $\Psi(0)=I$; analytic continuation (at a complex place) along a loop
  based at $0$ multiplies $\Psi$ on the left by the permutation matrix of the
  permutation of the fibre over $0$ induced by the loop.
\item $\Psi(\zeta v)=T\Psi(v)T^{-1}$, where $T$ is the permutation matrix of
  $\tau$ on the fibre over $0$; and for $\sigma\in\mathrm{Gal}(\bar{\mathbf
  Q}/\mathbf Q)$, $\sigma(\Psi)=P_\sigma\Psi P_\sigma^{-1}$, where $\sigma$ acts
  on the coefficients and $P_\sigma$ is the permutation matrix of $\sigma$ on
  the fibre over $0$.
\item For every Taylor coefficient $c_j$ of $\Psi$ or $\Psi^{-1}$, at every
  place over $l$,
  \[
    v_l(c_j)\ge-\frac{L\mu(N)+\nu}{N}\,j ,
  \]
  and at every other finite place all Taylor coefficients of $\Psi$ and
  $\Psi^{-1}$ are integral.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a) A model over $S$.}  Coefficientwise action makes
$\mathrm{Gal}(\bar{\mathbf Q}/\mathbf Q)$ act on $\bar{\mathbf Q}((v))$.  It maps
$L_2$ to itself, since $L_2$ is the compositum of all finite subextensions of
$\bar{\mathbf Q}((v))/\bar{\mathbf Q}(v)$ that are Galois with group of class at
most $2$ and exponent dividing $N$ and unramified outside the Galois-stable set
$\mu_N\cup\{\infty\}$.  Conjugation by $\sigma$ is an automorphism of $H$, and
$\sigma\tau\sigma^{-1}=\tau^{\chi(\sigma)}$ with $\chi$ the cyclotomic
character; so it is an automorphism of $G$ preserving $\gamma_{L+1}(G)$, and
$\bar{\mathbf Q}(Y)$ is stable.  Let $\mathbf Q(Y)$ be its subfield of
coefficientwise invariants; by Galois descent for vector spaces (the action
is continuous: an algebraic power series over $\bar{\mathbf Q}$ has
coefficients in a number field),
$\bar{\mathbf Q}(Y)=\bar{\mathbf Q}\otimes\mathbf Q(Y)$, and $y_0$ is
$\mathbf Q$-rational.  The decomposition by degree modulo $N$,
$f_k=\frac1N\sum_j\zeta^{-jk}\tau^j(f)$, preserves $\mathbf Q(Y)$, so
$\mathbf Q(Y)$ is $\mathbf Z/N$-graded compatibly with
$\mathbf Q(v)=\bigoplus_kv^k\mathbf Q(v^N)$.  Let $M$ be the integral closure
of $A$ in $\mathbf Q(Y)$; it is graded, since the homogeneous components of an
integral element are integral ($1/N\in S$, $\tau$ preserves
$A\otimes_SS_E$).  Over $A_E=S_E[v,1/x]$, the $x_a$ are units (their product
is $x$), the factors $X_a-\zeta^k\rho_c$ and the constants $1-\zeta^k\rho_c$
are units (their products over $k$ are $\zeta^cx_b$ and $\zeta^c$), and $N$ is
invertible; so the Kummer equations of $L_2$ define a finite \'etale
$A_E$-algebra, the integral closure of $A_E$ in $L_2\cap E((v))$ is a factor
of it (the $X_a,\theta_{ab}$ have coefficients in $E$, $H$ preserves
$E(v)(X_a,\theta_{ab})$ because the ratios $s_c(\theta_{ab})/\theta_{ab}$ for
the generators $s_c$ of $H$, computed from Theorem~\ref{thm:65.2}(2)
in the proof of Theorem~\ref{thm:65.2}(3), have coefficients in $E$,
and
$[E(v)(X_a,\theta_{ab}):E(v)]=|H|$, so this field is $L_2\cap E((v))$), and so is finite \'etale, and so is its subalgebra of invariants under
the kernel of $H\to H^{[L]}$.  Since $S_E$ is finite \'etale over $S$ (the field
$E$ is unramified outside $l$), $M\otimes_SS_E$ is this integral closure, and
$M$ is finite \'etale of rank $r$ over $A$ by faithfully flat descent.

\emph{(b) A homogeneous basis.}  Write $A=\bigoplus_{k<N}v^kA_0$ with
$A_0=S[m,1/(1-m)]$, $m=v^N$, and $M=\bigoplus_kM_k$.  $M$ is finitely generated
projective over $A$, hence over $A_0$, and $M_0$ is a direct summand; over
$A_0[1/m]$ multiplication by $v^k$ identifies $M_0$ and $M_k$, so $M_0$ has rank
$r$.  Now $A_0=S[z,z^{-1}]$ with $z=1-m$, so $M_0$ is free by
Lemma~\ref{lem:69.3}; let $g_1,\dots,g_r$ be a basis of $M_0$.
For $0\le k\le N$ let $V_k=\{\lambda\in S^r:\sum_i\lambda_ig_i\in v^kM\}$.
Then $V_N=0$, because $M_0\cap v^NM=mM_0$ and $mA_0\cap S=0$.  Division by
$v^k$ embeds $V_k/V_{k+1}$ into the degree $-k$ part of $M/vM$, and onto it: a
homogeneous element of degree $-k$ of $M/vM$ lifts to $f\in M_{-k}$; write
$v^kf=\sum_ia_ig_i$ with $a_i\in A_0$ and $a_i=\lambda_i+mb_i$,
$\lambda_i\in S$; then $\sum_i\lambda_ig_i=v^k(f-v^{N-k}\sum_ib_ig_i)$, so
$\lambda\in V_k$ and its image is the class of $f$.  The
$V_k$ are saturated, because $S^r/V_k$ embeds in the $S$-module $M/v^kM$,
which is projective over $A/v^kA=S[v]/(v^k)$ and hence torsion-free; so there is a basis of $S^r$ adapted to the flag ($S$ is
a principal ideal domain).  After this constant change of basis let $k_i$ be the
largest $k$ with $g_i\in v^kM$, and put $f_i=v^{-k_i}g_i\in M$, homogeneous.
The images of the $f_i$ form a basis of $M/vM$, by the graded identification
just made; and over $A[1/v]$ the $f_i$ form a basis, since there
$M=\bigoplus_kv^kM_0[1/m]$.  So $A^r\to M$ is onto at every prime containing
$v$ (Nakayama) and an isomorphism after inverting $v$, hence onto; a surjection
of projective modules of the same rank is an isomorphism, so $f_1,\dots,f_r$ is
a homogeneous basis of $M$ over $A$.  Let $d_i$
be defined by $\tau^*f_i=\zeta^{-d_i}f_i$, $0\le d_i<N$, and
$D=\operatorname{diag}(\zeta^{d_i})$.

\emph{(c) Expansions.}  By Theorem~\ref{thm:65.4}(4) every point of $Y$
over $v=0$ is defined over $E$ (its coordinates are values at $y_0$ of
conjugates of monomials).  So the fibre $M\otimes_A S_E$ at $v=0$ is
$S_E^r$, and since $M\otimes_AS_E[[v]]$ is finite \'etale over the complete
ring $S_E[[v]]$ the splitting lifts: $M\otimes_AS_E[[v]]\cong\prod_yS_E[[v]]$,
the factor at $y$ being the expansion on the branch through $y$.  Let $M(v)$
be the matrix with entries $f_i$ expanded at $y$, and $M_*=M(0)$.  Since the
$f_i$ form a basis, $M(v)\in\mathrm{GL}_r(S_E[[v]])$ and
$M_*\in\mathrm{GL}_r(S_E)$.  At a place over $l$, $Y$ restricted to the open
unit disc is a finite \'etale Galois cover with group $H^{[L]}$, $\tau$ lifts the
rotation, has order $N$ and fixes $y_0$, and Lemma~\ref{lem:69.1}(1) gives
\eqref{eq:66.1} with length $L$; by
Theorem~\ref{thm:66.4}, $Y$ is split over $|v|<R=l^{-L\mu(N)/N}$, so
the entries of $M(v)$ converge on $D(R)$.  From $\tau(s_{y}(v))=s_{\tau y}(\zeta
v)$ for the branches $s_y$, $M(\zeta v)=TM(v)D^{-1}$, hence
$T=M_*DM_*^{-1}$; and $\sigma(M(v))=P_\sigma M(v)$ for
$\sigma\in\mathrm{Gal}(\bar{\mathbf Q}/\mathbf Q)$, the $f_i$ being defined
over $\mathbf Q$.

\emph{(d) Normalization.}  Put $F(v)=M_*^{-1}M(v)$.  Then
$\sigma(F)=F$ for all $\sigma$, and its coefficients are integral away from
$l$, so $F\in M_r(S[[v]])$; $F(0)=I$ and $F(\zeta v)=DF(v)D^{-1}$.  Let
$f=\det F$.  Then $f^2=\det(M(v)^TM(v))/\det(M_*)^2$ and
$\det(M^TM)=\det(\operatorname{Tr}(f_if_j))$ is a unit of $A$ (the
discriminant of a basis of a finite \'etale algebra), so $f$ has no zero on
$D(R)$; by Lemma~\ref{lem:66.1}(1), $f$ and $f^{-1}$ have Gauss norm $1$ on
every disc of radius $<R$.  Let $E_0$ be the rank-one coordinate projection onto
the row $y_0$, which is fixed by $\tau$ and by every $\sigma$, and
$J=I+(f-1)M_*^{-1}E_0M_*$.  Then $\det J=f$; $M_*^{-1}E_0M_*$ is rational (it
is fixed by every $\sigma$ because $P_\sigma$ fixes $y_0$) and integral away
from $l$; and it commutes with $D$ because $T=M_*DM_*^{-1}$ fixes $y_0$.  So
$U=F^{-1}J$ lies in $\mathrm{SL}_r(S[[v]])$, converges on $D(R)$, and satisfies
$U(0)=I$, $U(\zeta v)=DU(v)D^{-1}$.  The latter says that $U_{ij}$ contains
only powers $v^n$ with $n\equiv d_i-d_j\pmod N$.  Put
$D_v=\operatorname{diag}(v^{d_i})$ and $V=D_v^{-1}UD_v$.  Its entries
$v^{d_j-d_i}U_{ij}$ contain only exponents $\equiv0\pmod N$ and $\ge0$, and the
exponent $0$ occurs only for $d_i\ge d_j$; so $V$ is a power series in $m$ with
coefficients in $S$, convergent for $|m|<R^N=l^{-L\mu(N)}$, with $\det V=1$ and
$V(0)$ unipotent and block triangular for the order of the $d_i$.

\emph{(e) Polynomial approximation.}  Let $t$ be the integer with
$L\mu(N)<t\le L\mu(N)+1$; then $t\le L\mu(N)+\nu$.  The ring
$\mathcal T_t=\mathbf Q_l\langle l^tm\rangle$ of series converging on
$|m|\le l^{-t}$ is a Tate algebra in $w=l^tm$, hence a Euclidean domain
(Weierstrass division), so $\mathrm{SL}_r(\mathcal T_t)$ is generated by
elementary matrices, and $V\in\mathrm{SL}_r(\mathcal T_t)$ is a finite product
of them.  Approximating the finitely many entries of these factors in the Gauss
norm by polynomials in $w$ with coefficients in $S$ (dense in $\mathbf Q_l$),
and using the ultrametric inequality on the telescoped difference of the
products (and of their inverses), we get $Q'\in\mathrm{SL}_r(S[m])$ with
$|Q'-V|_{l^{-t}}$ and $|Q'^{-1}-V^{-1}|_{l^{-t}}$ as small as we wish.  Put
$Q=Q'\,Q'(0)^{-1}V(0)\in\mathrm{SL}_r(S[m])$; then $Q(0)=V(0)$, and $Q$ is
still as close to $V$ as we wish.  Let
\[
  W(v)=D_vQ(v^N)D_v^{-1},\qquad \Psi(v)=M(v)W(v)M_*^{-1}.
\]
The entries of $W$ are $v^{d_i-d_j}Q_{ij}(v^N)$; when $d_i<d_j$,
$Q_{ij}(0)=V_{ij}(0)=0$, so no negative power occurs, $W$ and $W^{-1}$ (built
the same way from $Q^{-1}$) are polynomial matrices with coefficients in $S$,
and $W(0)=I$.

\emph{(f) The estimate.}  Since $MUM_*^{-1}=M_*JM_*^{-1}=I+(f-1)E_0$,
\[
  \Psi-(I+(f-1)E_0)=M(v)\,D_v(Q-V)(v^N)D_v^{-1}\,M_*^{-1}.
\]
Let $\rho_v=l^{-(L\mu(N)+\nu)/N}$.  For $|v|<\rho_v$ we have
$|m|<l^{-L\mu(N)-\nu}\le l^{-t}$, and, $(Q-V)(0)$ being $0$, each entry
$v^{d_i-d_j}(Q-V)_{ij}(m)$ has absolute value at most
$|v|^{N+d_i-d_j}l^t|Q-V|_{l^{-t}}\le l^t|Q-V|_{l^{-t}}$.  The sup norms of $M(v)$
on $|v|<\rho_v$ and of $M_*^{-1}$ are finite, since $\rho_v<R$; choosing the
precision (for the finitely many places of $E$ over $l$ at once) so that $l^t|Q-V|_{l^{-t}}$ times these norms is less than $1$, we get
$|\Psi-(I+(f-1)E_0)|<1$ on $|v|<\rho_v$.  The matrix $I+(f-1)E_0$ and its
inverse $I+(f^{-1}-1)E_0$ have norm at most $1$ there, so the geometric series
gives $|\Psi|\le1$ and $|\Psi^{-1}|\le1$ on $|v|<\rho_v$, and Cauchy's
inequality gives the bound of (3) at $l$.  Away from $l$, the entries of $M(v)$
and $M(v)^{-1}$ lie in $S_E[[v]]$, $W^{\pm1}$ in $M_r(S[v])$ and
$M_*^{\pm1}$ in $\mathrm{GL}_r(S_E)$.

\emph{(g) The symmetries.}  $\Psi(0)=M_*W(0)M_*^{-1}=I$.  The columns of
$\Psi$ are the expansions of the regular functions
$\sum_kf_k(W(v)M_*^{-1})_{ki}$, a basis because $WM_*^{-1}$ is invertible over
$S_E[v]$.  Analytic continuation along a loop maps the branch through $y$ to
the branch through the image of $y$, which is (1).  With
$D_{\zeta v}=DD_v$ one gets $W(\zeta v)=DW(v)D^{-1}$, so
$\Psi(\zeta v)=TM(v)D^{-1}\cdot DW(v)D^{-1}\cdot M_*^{-1}
=T\Psi(v)T^{-1}$, using $D^{-1}M_*^{-1}=M_*^{-1}T^{-1}$.  Finally
$\sigma(\Psi)=P_\sigma M(v)W(v)M_*^{-1}P_\sigma^{-1}=P_\sigma\Psi P_\sigma^{-1}$.
\end{proof}

\begin{corollary}\label{cor:69.5}
Let $e$ be as in Proposition~\ref{prop:69.2}, $L=d+2$, and
$W_e=\prod_{a<b}\theta_{ab}^{e(a,b)}$.  There is $h_0\in L_1^\times$ such that
$F=W_eh_0$ has constant term $1$ at $y_0$ and, at every place over $l$,
\[
  v_l\bigl([v^j]F^{\pm1}\bigr)\ge-\frac{(d+2)\mu(N)+\nu}{N}\,j .
\]
For $e(a,b)=b-a$ the bound is $(3\mu(N)+\nu)/N$ per degree of $v$, while
$s(W_e)=\mu(N)$ by Theorem~\ref{thm:68.7}.
\end{corollary}

\begin{proof}
Let $\Psi$ be the frame of Theorem~\ref{thm:69.4} for $L=d+2$ and
$g$ its column with $g(y_0)=1$ and $g(y)=0$ at the other points over $0$
($\Psi(0)=I$).  Let $Z_c$ be the image of $\mathrm{Gal}(L_2/L_1)$ in
$H^{[L]}$; by Proposition~\ref{prop:69.2}, $\chi_e$ induces a
character of $Z_c$, still written $\chi_e$.  Put
$F=\sum_{z\in Z_c}\chi_e(z)^{-1}z(g)$.  Then $z'(F)=\chi_e(z')F$ for $z'\in Z_c$,
and the expansion of $z(g)$ at $y_0$ is that of $g$ at another point over $0$,
i.e.\ an entry of $\Psi$; so $F$ satisfies the bound of
Theorem~\ref{thm:69.4}(3).  Its value at $y_0$ is $1$, because
$Z_c$ acts freely on the fibre.  A series with constant term $1$ and
$v_l(c_j)\ge-Sj$ has an inverse with the same property.  Viewed in $L_2$, $F$
and $W_e$ are eigenfunctions of $\mathrm{Gal}(L_2/L_1)$ with the same character
$\chi_e$, so $h_0=F/W_e$ is fixed by $\mathrm{Gal}(L_2/L_1)$, i.e.\
$h_0\in L_1^\times$.
\end{proof}

\section{The Galois action on a fibre at a cyclotomic point}
\label{sec:70}

Let $N=3$, let $\zeta$ be a primitive cube root of unity and $\eta$ a
primitive $25$-th root of unity.  Put
\[
  F_0=\mathbf Q(\eta,\zeta),\qquad
  E_1=F_0\bigl(\mu_9,(1-\zeta)^{1/3},(1-\zeta^2)^{1/3}\bigr),
\]
so that $E_1$ contains $\rho_1,\rho_2$, the $\varepsilon_a$ and the numbers
$\prod_k(1-\zeta^k\rho_c)^k$.  Let $K=E_1(v)$, $L_1=K(X_0,X_1,X_2)$ and
$L_2=L_1(\theta_{01},\theta_{12},\theta_{02})$ with the series of
\S\ref{sec:68}; by Theorem~\ref{thm:65.2}(2),(3),(5) (the
radicands differ from those there by constants in $E_1$, and the $\Theta_{ab}$
are independent modulo cubes in $L_1\bar{\mathbf Q}$) $L_2/K$ is Galois and
$\mathrm{Gal}(L_2/L_1)\cong(\mathbf Z/3)^3$ is central, and
\[
  W=\theta_{01}\,\theta_{12}\,\theta_{02}^{\,2}=\prod_{a<b}\theta_{ab}^{\,b-a},
  \qquad Y_W=L_1(W).
\]
Evaluate at $v=\eta$, where $x_i(\eta)=1-\zeta^{-i}\eta$ $(0\le i<3)$, and put
\[
  U=x_0x_1x_2(\eta)=1-\eta^3,\qquad V=x_1x_2^2(\eta).
\]

\begin{theorem}\label{thm:70.1}
\begin{enumerate}
\item $U$ and $V$ are independent in $E_1^\times/E_1^{\times3}$.
\item $Y_W/K$ is Galois.  Its group $G_W$ is a central extension of
  $\mathrm{Gal}(L_1/K)$, which is isomorphic to $(\mathbf Z/3)^3$, by
  $\mathrm{Gal}(Y_W/L_1)$, which is cyclic of order $3$.  The fibre $\Phi_\eta$ of $Y_W$ over $v=\eta$ is a $G_W$-torsor with an
  action of $\mathrm{Gal}(\bar{\mathbf Q}/E_1)$ commuting with $G_W$, and there
  are $\sigma,\sigma'\in\mathrm{Gal}(\bar{\mathbf Q}/E_1)$ whose commutator
  fixes every point of the fibre of $L_1$ over $\eta$ and acts on
  $\Phi_\eta$ as a central element of order $3$ of $G_W$, hence without fixed
  points.
\item Consequently, if $\Omega$ is a nonempty
  $\mathrm{Gal}(\bar{\mathbf Q}/E_1)$-set on which the commutator subgroup acts
  trivially, there is no $\mathrm{Gal}(\bar{\mathbf Q}/E_1)$-equivariant map
  $\Omega\to\Phi_\eta$.
\end{enumerate}
\end{theorem}

For instance $\Omega$ may be any Galois-stable set of elements of
$\mathbf Q^{\rm ab}$, or of $\mathbf Q_p\otimes_{\mathbf Q}\mathbf Q^{\rm ab}$
with the Galois action on the second factor.

\begin{proof}
(1) Since $\prod_i(1-\zeta^{-i}y)=1-y^3$, $U=1-\eta^3$, and $\eta^3$ is a
primitive $25$-th root of unity, so $U$ is a uniformizer at the prime of
$\mathbf Q(\eta)$ over $5$; it stays one in $F_0$, which is unramified over
$\mathbf Q(\eta)$ at $5$.  The extension $E_1/F_0$ is unramified over $5$
($\mu_9$, and cube roots of the $5$-units $1-\zeta$, $1-\zeta^2$).  So $U$ has
order $1$ at a prime of $E_1$ over $5$, and $V$, a product of numbers $1-\xi$
with $\xi$ of order $75$, is a unit there.  Hence $U^aV^b$ is not a cube if
$a\not\equiv0\pmod3$, and it suffices to show that $V$ is not a cube in $E_1$.
Since $\mu_9=\langle\zeta^{1/3}\rangle$, $E_1$ is the Kummer extension of $F_0$
generated by the cube roots of $\Delta=\langle\zeta,1-\zeta,1-\zeta^2\rangle$, so
the kernel of $F_0^\times/F_0^{\times3}\to E_1^\times/E_1^{\times3}$ is the
image of $\Delta$.  The automorphism $u$ of $F_0$ with $u(\eta)=\eta^2$,
$u(\zeta)=\zeta$ fixes $\Delta$ pointwise; so if $V=\delta w^3$ with
$\delta\in\Delta$, $w\in F_0^\times$, then $u(V)/V=(u(w)/w)^3$ is a cube in
$F_0$.  Since $151\equiv1\pmod{75}$ there is a prime of $F_0$ over $151$ with
residue field $\mathbf F_{151}$ at which $\eta\mapsto125$ and
$\zeta^{-1}\mapsto32$ (of orders $25$ and $3$ in $\mathbf F_{151}^\times$).  The
images of $x_1,x_2,u(x_1),u(x_2)$ are $78,49,113,112$, all nonzero, and their
$50$-th powers are $1,118,32,118$.  So $(u(V)/V)^{50}\equiv32\not\equiv1$, while
a cube in the cyclic group $\mathbf F_{151}^\times$ of order $150$ has $50$-th
power $1$.  So $V$ is not a cube in $E_1$.

(2) By Theorem~\ref{thm:65.2}(2), applied to the normalized model,
$\sigma(W^3)/W^3\in L_1^{\times3}$ for $\sigma\in\mathrm{Gal}(L_1/K)$, so $Y_W/K$
is Galois; $W^3$ is not a cube in $L_1$, since by
Theorem~\ref{thm:65.2}(3),(5) the $\Theta_{ab}$ are independent modulo
cubes even in $L_1\bar{\mathbf Q}$, and $Y_W\subseteq L_2$, so $G_W$ is a quotient of $G=\mathrm{Gal}(L_2/K)$ with
the stated central subgroup.  In $G$, which has class $2$, the commutator
$[x,y]=xyx^{-1}y^{-1}$ is bimultiplicative and depends only on the images in
$\mathrm{Gal}(L_1/K)$; if $s,s'$ map to the Kummer exponent vectors
$\kappa,\kappa'\in(\mathbf Z/3)^3$, then, with
$c_{ab}=[s_b,s_a]$,
\[
  [s,s']=\prod_{a<b}c_{ab}^{\,\kappa_b\kappa'_a-\kappa_a\kappa'_b},\qquad
  [s,s'](W)=\zeta^{\epsilon}W,\quad
  \epsilon=\sum_{a<b}(b-a)(\kappa_b\kappa'_a-\kappa_a\kappa'_b).
\]
The summand is symmetric in $(a,b)$ and vanishes for $a=b$, so expanding the
full double sum gives
$\epsilon=\bigl(\sum_ii\kappa_i\bigr)\bigl(\sum_j\kappa'_j\bigr)
-\bigl(\sum_i\kappa_i\bigr)\bigl(\sum_jj\kappa'_j\bigr)$.

The point $\eta$ is not a puncture, so $Y_W$ is \'etale over it and
$\Phi_\eta$ is a $G_W$-torsor; let $G_W$ act on points by $f(g\cdot y)=
(g^{-1}f)(y)$.  The cover is defined over $E_1$, so
$\mathrm{Gal}(\bar{\mathbf Q}/E_1)$ acts on $\Phi_\eta$ with
$f(\sigma y)=\sigma(f(y))$, commuting with $G_W$.  Fix $y\in\Phi_\eta$ and
define $\psi(\sigma)\in G_W$ by $\sigma(y)=\psi(\sigma)^{-1}\cdot y$; then
$\psi$ is a homomorphism, and $\sigma(X_i(y))=(\psi(\sigma)X_i)(y)$ shows that
$\psi(\sigma)$ maps to the vector $\kappa(\sigma)$ of Kummer exponents of the
cube roots $\xi_i=X_i(y)$ of $x_i(\eta)$.  Let
$\kappa_U=\sum_i\kappa_i$ and $\kappa_V=\sum_ii\kappa_i$, the Kummer characters
of $U$ and $V$ for the roots $\xi_0\xi_1\xi_2$ and $\xi_1\xi_2^2$.  By (1) and
Kummer theory, $(\kappa_U,\kappa_V)$ maps
$\mathrm{Gal}(\bar{\mathbf Q}/E_1)$ onto $(\mathbf Z/3)^2$; choose $\sigma$,
$\sigma'$ with images $(1,0)$ and $(0,1)$.  Then
$\epsilon=\kappa_V(\sigma)\kappa_U(\sigma')-\kappa_U(\sigma)\kappa_V(\sigma')=-1$,
so $c=\psi([\sigma,\sigma'])=[\psi(\sigma),\psi(\sigma')]$ is central of order $3$
in $G_W$.  For $g\in G_W$,
$[\sigma,\sigma'](g\cdot y)=g\cdot[\sigma,\sigma'](y)=g c^{-1}\cdot y
=c^{-1}\cdot(g\cdot y)$, so the commutator acts on $\Phi_\eta$ as $c^{-1}$, which
has no fixed point on a torsor; and it fixes the $\xi_i$, its image in
$\mathrm{Gal}(L_1/K)$ being trivial.

(3) If $\phi\colon\Omega\to\Phi_\eta$ were equivariant and $\omega\in\Omega$,
then $\phi(\omega)=\phi([\sigma,\sigma']\omega)=[\sigma,\sigma']\phi(\omega)$,
a fixed point.
\end{proof}

\section{Automorphisms of the cyclotomic coefficient fields}
\label{sec:71}

\begin{proposition}\label{prop:71.1}
Let $p$ be a prime, $N\ge1$ with $p\nmid N$, $E_N=\mathbf Q_p(\mu_N)$ and
$\mathcal C_N=\mathbf Q_p\otimes_{\mathbf Q}\mathbf Q(\mu_N)$.
\begin{enumerate}
\item Every field automorphism of $E_N$ is continuous and fixes $\mathbf Q_p$
  pointwise; so the automorphisms of $E_N$ are the powers of
  $\xi\mapsto\xi^p$ on $\mu_N$.
\item For every $a\in(\mathbf Z/N)^\times$, $u_a=\mathrm{id}\otimes(\xi\mapsto\xi^a)$
  is a ring automorphism of $\mathcal C_N$, of finite order, fixing
  $\mathbf Q_p\otimes1$ pointwise.
\item The groups in (1) and (2) are finite; so none of their elements acts on
  a $\mathbf Q_p$-line, compatibly with its affine structure, as a translation
  $z\mapsto z+c$ with $c\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $E$ be a finite extension of $\mathbf Q_p$ with ramification index
$e$, and $v$ its valuation with $v(p)=1$.  Then $\mathcal O_E$ is the set of
$x\in E$ such that $1+px^n$ is an $n$-th power in $E$ for every $n$ prime to
$p$: if $v(x)\ge0$, Hensel's lemma gives the root; if $v(x)=-k/e<0$ and $n>e$
is prime to $p$, then $v(1+px^n)=1-nk/e$, which does not lie in
$n\cdot\frac1e\mathbf Z$ since $n\nmid e$.  This description uses only the field
structure and $p\in\mathbf Q$, so every field automorphism preserves
$\mathcal O_E$, hence the valuation; it is therefore continuous and fixes the
closure $\mathbf Q_p$ of $\mathbf Q$.  For $p\nmid N$, $E_N/\mathbf Q_p$ is
unramified and its Galois group is generated by the Frobenius, which acts on
$\mu_N$ (mapped injectively to the residue field) by $\xi\mapsto\xi^p$.

(2) $\xi\mapsto\xi^a$ is an automorphism of $\mathbf Q(\mu_N)$ of finite order,
and $\mathrm{id}\otimes(\cdot)$ is then a ring automorphism of $\mathcal C_N$
fixing $\mathbf Q_p\otimes1$.

(3) The groups are finite, while a translation by $c\ne0$ of a
$\mathbf Q_p$-line has infinite order.
\end{proof}

\section{Newton interpolants of a weight-eight harmonic row}
\label{sec:72}

In this section $p$ is an odd prime, $v_p$ is normalized by $v_p(p)=1$, and
$r$ denotes an auxiliary prime.  For integers $m\ge1$ and $s,s'\ge1$ put
\[
  H_m(s)=\sum_{1\le j<m}\frac1{j^s},\qquad
  H_m(s,s')=\sum_{1\le j<k<m}\frac1{j^sk^{s'}} .
\]

\subsection{The analytic row}
For a function $q$ on a disc write $(\Delta q)(x)=q(x+1)-q(x)$.

\begin{lemma}\label{lem:72.1}
If $f$ is analytic on a disc $|x|_p<R$ with $R>1$, there is a unique $q$,
analytic on $|x|_p<R'$ for every $1<R'<R$, with $\Delta q=f$ and $q(0)=0$.
\end{lemma}

\begin{proof}
Let $Q_n(x)=\sum_{j=0}^nj!\,\genfrac\{\}{0pt}{}{n}{j}\binom x{j+1}$, with Stirling numbers of
the second kind; then $Q_n(x+1)-Q_n(x)=\sum_jj!\genfrac\{\}{0pt}{}{n}{j}\binom xj=x^n$ and
$Q_n(0)=0$.  On the disc of radius $R'>1$,
$|\binom x{j+1}|\le R'^{j+1}/|(j+1)!|_p$ and $|j!/(j+1)!|_p\le j+1$, so
$|Q_n|_{R'}\le(n+1)R'^{n+1}$.  If $f=\sum f_nx^n$ and
$R'<R''<R$, then $|f_nQ_n|_{R'}\le(n+1)R'(|f_n|R''^n)(R'/R'')^n\to0$, so
$q=\sum_nf_nQ_n$ converges
and solves the equation.  If $\Delta q=0$ and $q(0)=0$, then $q$ vanishes on the
nonnegative integers, which accumulate in $\mathbf Z_p$, so $q=0$.
\end{proof}

Put
\[
  f_s(x)=\sum_{r'=1}^{p-1}\Bigl(x+\frac{r'}p\Bigr)^{-s},\qquad
  f_{12}(x)=\sum_{1\le r'<t'<p}\Bigl(x+\frac{r'}p\Bigr)^{-1}\Bigl(x+\frac{t'}p\Bigr)^{-6},
\]
analytic for $|x|_p<p$.  Let $\mathsf h,\mathsf g$ be the solutions of
Lemma~\ref{lem:72.1} for $f_1$ and $f_6$, with Taylor coefficients
$\mathsf h_j,\mathsf g_j$.  Summing $\Delta\mathsf h=f_1$ over
$0\le x<m$ gives, for $m\ge1$,
\begin{equation}\label{eq:72.1}
  D_s(m):=p^sH_{pm}(s)-H_m(s)=\sum_{i<m}f_s(i),\qquad
  D_1(m)=\mathsf h(m),\quad D_6(m)=\mathsf g(m),
\end{equation}
since $p^s\sum_{i<m}\sum_{r'}(pi+r')^{-s}$ is $p^s$ times the sum over the
integers below $pm$ prime to $p$.  Since $f_1(-1-x)=-f_1(x)$, the function
$x\mapsto\mathsf h(-x)$ also solves $\Delta q=f_1$, $q(0)=0$, so $\mathsf h$ is
even and $\mathsf h_0=\mathsf h_1=\mathsf h_3=\mathsf h_5=0$; also $\mathsf
g_0=0$.  Put $c_3=-\mathsf h_2$, $c_5=-\mathsf h_4$, and
\[
\begin{split}
  Q(m)&=p^7H_{pm}(1,6)-H_m(1,6)+H_m(1)\bigl(H_m(6)-p^6H_{pm}(6)\bigr),\\
  F(m)&=Q(m)+c_3H_m(4)+c_5H_m(2),\\
  J(x)&=\frac{\mathsf h(x)-\mathsf h_2x^2-\mathsf h_4x^4}{x^6}-\frac{\mathsf
  g(x)}x+\mathsf h(x)f_6(x)+f_{12}(x).
\end{split}
\]

\begin{lemma}\label{lem:72.2}
$J$ is analytic on a disc of radius $>1$; let $\mathsf k$ be the solution of
$\Delta\mathsf k=J$, $\mathsf k(0)=0$.  There is a constant $C$ with
$F(m)=C+\mathsf k(m)$ for every integer $m\ge1$.  Put
$\mathfrak z=\mathsf k'(0)$.
\end{lemma}

\begin{proof}
The apparent poles of $J$ at $0$ are removable, and $\mathsf h,\mathsf g$,
$f_6$, $f_{12}$ are analytic on a disc of radius $>1$.  Put $x_m=1/m$,
$y_m=1/m^6$, $e_m=f_6(m)$, $j_m=f_{12}(m)$, $U_m=H_m(1)$, $D_m=D_1(m)$,
$E_m=D_6(m)$, so that $Q(m)=p^7H_{pm}(1,6)-H_m(1,6)-U_mE_m$.  The increment
of $p^7H_{pm}(1,6)$ from $m$ to $m+1$ is $p^7\sum_{r'=0}^{p-1}
(pm+r')^{-6}H_{pm+r'}(1)$; writing $H_{pm+r'}(1)=H_{pm}(1)+\sum_{i<r'}(pm+i)^{-1}$
and using $pH_{pm}(1)=U_m+D_m$, $p^6\sum_{r'=0}^{p-1}(pm+r')^{-6}=y_m+e_m$, it is
$(U_m+D_m)(y_m+e_m)+x_me_m+j_m$.  The increment of $H_m(1,6)$ is $U_my_m$, and
that of $U_mE_m$ is $U_me_m+x_mE_m+x_me_m$.  So
\[
  \Delta Q(m)=D_my_m-x_mE_m+D_me_m+j_m
  =\frac{\mathsf h(m)}{m^6}-\frac{\mathsf g(m)}m+\mathsf h(m)f_6(m)+f_{12}(m)
\]
by \eqref{eq:72.1}.  The increment of $c_3H_m(4)+c_5H_m(2)$ is
$-(\mathsf h_2m^2+\mathsf h_4m^4)/m^6$, so $\Delta F(m)=J(m)$, and
$\Delta(F-\mathsf k)=0$ on the integers $m\ge1$.
\end{proof}

For a sequence $f(m)$ let $\mathcal I_n(f)$ be the coefficient of $x$ in the
polynomial of degree $<n$ interpolating $f(1),\dots,f(n)$, and put
\[
\begin{gathered}
  Y_n=\mathcal I_n(Q),\qquad U_n=\mathcal I_n(H_m(4)),\qquad
  V_n=\mathcal I_n(H_m(2)),\\
  \Lambda_n=Y_n+U_nc_3+V_nc_5,\qquad h_n=h(1:Y_n:U_n:V_n),
\end{gathered}
\]
the last being the logarithmic projective height of a rational vector.  Let
\[
  C_p=\frac{13p}2+1,\qquad
  S_p=\sum_{d\ge1}\Bigl(\frac1{d+1/p}-\frac1{d+1}\Bigr),\qquad
  A_p=\frac{13p}2-7+8S_p .
\]
Since $1-S_p=\sum_{d\ge1}\frac{1/p}{d(d+1/p)}\le\frac1p\sum_dd^{-2}$, we have
$0\le C_p-A_p=8(1-S_p)\le8\pi^2/(6p)$.

\begin{theorem}\label{thm:72.3}
For every odd prime $p$:
\begin{enumerate}
\item $h_n\le(C_p+o(1))n$ for all $n$, and $h_n\ge(A_p-o(1))n$ for all $n$
  outside a set of natural density $0$; the lower bound holds for the
  logarithmic height of $Y_n$ alone.
\item For all sufficiently large $n$,
  \[
    v_p(\mathfrak z-\Lambda_n)\ge v_p((n-1)!)+n+5-2\lfloor\log_p(n+5)\rfloor,
  \]
  and on a set of $n$ of positive lower density
  $v_p(\mathfrak z-\Lambda_n)=v_p((n-1)!)+n+O_p(\log n)$.
\item Consequently
  \[
    \frac{p\log p}{(p-1)C_p}\le
    \liminf_{n\to\infty}\frac{v_p(\mathfrak z-\Lambda_n)\log p}{\max(1,h_n)}
    \le\frac{p\log p}{(p-1)A_p},
  \]
  and both bounds are asymptotic to $\frac{2\log p}{13p}$ as $p\to\infty$.
\end{enumerate}
\end{theorem}

\subsection{Newton differences and the upper bound}
Newton's formula gives
\begin{equation}\label{eq:72.2}
  \mathcal I_{n+1}(f)-\mathcal I_n(f)=(-1)^{n+1}H_{n+1}(1)\,\Delta^nf(1),
\end{equation}
since the new Newton term is $\Delta^nf(1)\binom{x-1}n$, whose derivative at
$0$ is $(-1)^{n-1}\sum_{i=1}^n1/i$; and Lagrange's formula gives
\begin{equation}\label{eq:72.3}
  \mathcal I_n(f)=\sum_{m=1}^n(-1)^m\binom nm\Bigl(H_{n+1}(1)-\frac1m\Bigr)f(m).
\end{equation}

We claim $|\Delta^nQ(1)|_\infty=O_p(1)$.  For real $m>0$,
$(m+a)^{-s}=\frac1{(s-1)!}\int_0^1t^{m+a-1}(-\log t)^{s-1}\,dt$, so $f_s(m)$ and
$f_{12}(m)$ (a product of two such moments, pushed forward by multiplication)
are integrals of $t^m$ against positive finite measures on $[0,1]$.  Summing,
$D_s(m)/m=\int\frac{1-t^m}{m(1-t)}d\nu_s(t)=\iint(t+(1-t)u)^{m-1}\,du\,d\nu_s(t)$
is a positive moment in the index $m-1$.  By the formula for $\Delta Q$ in the
proof of Lemma~\ref{lem:72.2}, $\Delta Q(m)$ is a finite signed sum of
integrals of $t^{m-1}$ and of $mt^{m-1}$ against positive finite measures on
$[0,1]$.  The $k$-th differences at $m=1$ of $t^{m-1}$ and $mt^{m-1}$ are
$(t-1)^k$ and $(t-1)^k+kt(t-1)^{k-1}$, bounded by $2$ on $[0,1]$.  This proves
the claim; the same argument applies to $H_m(4)$ and $H_m(2)$, whose increments
are $m^{-4}$ and $m^{-2}$.  By \eqref{eq:72.2} all three coordinates
have archimedean size $O_p(n\log(2n))$.

By \eqref{eq:72.3} a common denominator of $Y_n,U_n,V_n$ divides
$\operatorname{lcm}(1,\dots,pn)^7\operatorname{lcm}(1,\dots,n)$.  For a prime
$r>pn/2$ at most one multiple of $r$ occurs among the indices of
$H_{pm}(1,6)$, $m\le n$, so the order of $r$ in the denominators is at most $6$,
the other terms being integral at $r$.  By the prime number theorem
($\sum_{r\le x}\log r=x+o(x)$ and
$\log\operatorname{lcm}(1,\dots,\lfloor x\rfloor)=x+o(x)$),
$h_n\le\bigl(8+7(\frac p2-1)+6\cdot\frac p2+o(1)\bigr)n=(C_p+o(1))n$.

\subsection{A zero count}

\begin{lemma}\label{lem:72.4}
Let $r$ be a prime and $k\ge1$ bounded as $r$ grows.  On an interval of integers
in $[1,r)$ let $Y(t)\in\mathbf F_r$ satisfy
\begin{equation}\label{eq:72.4}
  Y(t+1)-Y(t)=H_{t+1}(1)\sum_{i=1}^ka_i\binom{t-1}{l_i-1},
\end{equation}
with fixed distinct integers $1\le l_i\le t$ and fixed $a_i$, not all $0$.
Then $Y$ has $O_k(r^{1-\epsilon_k})$ zeros on the interval, for some
$\epsilon_k>0$, uniformly in the data.  The same holds without the factor
$H_{t+1}(1)$, and, for $k=1$, with an extra factor $K+1/t$ on the right, $K\in\mathbf
F_r$ fixed.
\end{lemma}

\begin{proof}
Write $c_i=l_i-1$ and, for $j\ge0$,
$R_i(x,j)=\prod_{a=0}^{j-1}\frac{x+a}{x+a-c_i}$ and
$S(x,j)=\sum_{a=1}^j\frac1{x+a}$, so that
$\binom{t+j-1}{c_i}=R_i(t,j)\binom{t-1}{c_i}$ and
$H_{t+j+1}(1)=H_{t+1}(1)+S(t,j)$.  If $Y(t)$ and $Y(t+h_1),\dots,Y(t+h_{2k})$
vanish for distinct offsets $0<h_\nu<B$, then summing \eqref{eq:72.4},
the $2k\times2k$ matrix with columns the functions
$\sum_{0\le j<h}R_i(x,j)$ and $\sum_{0\le j<h}R_i(x,j)S(x,j)$ $(1\le i\le k)$
evaluated at $h=h_1,\dots,h_{2k}$ is singular at $x=t$: the vector with entries
$a_i\binom{t-1}{c_i}H_{t+1}(1)$ and $a_i\binom{t-1}{c_i}$ is in its kernel and
is nonzero, as $\binom{t-1}{c_i}\not\equiv0$.

The determinant is a nonzero rational function of $x$.  Expand at
$x=\infty$: the coefficient of $x^{-m}$ in $R_i(x,j)$ is a polynomial in $j$
of degree at most $m$ with leading coefficient $\binom{c_i}m$ (take the formal
logarithm of the product: its terms of top degree in $j$ are those of
$c_i\log(1+j/x)$), and in $R_i(x,j)S(x,j)$ the corresponding leading coefficient
is the derivative of $\binom{c_i}m$ with respect to $c_i$, since the top terms
of $S$ are those of $\log(1+j/x)$.  Summing over $j<h$ turns $j^m$ into
$h^{m+1}/(m+1)$ plus lower terms.  Only $m\le2k-1$ is needed, so these identities
hold in characteristic $r$ for $r>2k$.  The first possibly nonzero term of the
expansion of the determinant uses $m=0,\dots,2k-1$, and its coefficient is, up
to nonzero factorials, the product of $\det(h_\nu^{\,j})_{1\le\nu,j\le2k}$, a
Vandermonde determinant times the nonzero $h_\nu$, and the determinant of the
values of $\binom xm$ $(0\le m<2k)$ and of their derivatives at the $k$ distinct
points $c_i$, which is nonzero because a polynomial of degree $<2k$ vanishing to
order $2$ at $k$ distinct points is $0$.  Clearing denominators gives a nonzero polynomial of degree $O_k(B)$, whose value at $t$ is a nonzero multiple of
the determinant except at the $O_k(B)$ indices $t$ of the interval at which a factor $x+a$ or $x+a-c_i$, $0\le
a<B$, vanishes modulo $r$; so each pattern of offsets admits $O_k(B)$ starting points $t$.

Cut the interval into pieces of length $B$.  Pieces with at most $2k$ zeros
contribute $O_k(r/B)$ zeros.  In the others every zero but the last $2k$ starts
a pattern of $2k$ later zeros in the piece, and there are at most $B^{2k}$
patterns, so these contribute $O_k(B^{2k+1})$.  Take $B$ of order
$r^{1/(2k+2)}$.  Without the harmonic factor one uses only the first $k$
columns and the ordinary instead of the confluent determinant.  For the factor
$K+1/(t+j)$ with $k=1$: if $K\ne0$ the normalized leading terms leave the
two-column determinant unchanged; if $K=0$, factoring out $1/t$, the series
multiplier $(1+j/t)^{-1}$ replaces $c_1$ by $c_1-1$ in the same computation.
\end{proof}

\subsection{The lower bound for the height}
Fix a large prime $r\ne p$ and put $l_a=\lfloor ar/p\rfloor$; a multiple $ar$
of $r$ occurs among the indices of $H_{p(j+1)}(1,6)$ exactly when $j\ge l_a$.

\emph{Primes between $pn/2$ and $pn$.}  If only one multiple of $r$ occurs,
then for $0\le j\le n$
\begin{equation}\label{eq:72.5}
  r^6Q(j+1)\equiv-p^6H_{j+1}(1)\,\mathbf 1_{j\ge l_1}\pmod r :
\end{equation}
the term with $k=r$ in the double sum contributes $H_r(1)\equiv0\pmod r$,
terms with $j=r$ have order at most one, and the rest is inspection.  The
identity
\begin{equation}\label{eq:72.6}
  \sum_{j=l}^n(-1)^j\binom njH_{j+1}(1)=(-1)^l\binom{n-1}{l-1}\Bigl(H_l(1)+\frac1n\Bigr)
\end{equation}
holds over $\mathbf Q$: split $H_{j+1}(1)=H_l(1)+\sum_{i=l}^j\frac1i$,
interchange the sums, and use $\binom{n-1}{i-1}/i=\binom ni/n$ together with
$\sum_{j\ge l}(-1)^j\binom nj=(-1)^l\binom{n-1}{l-1}$.  By
\eqref{eq:72.2}, \eqref{eq:72.5} and \eqref{eq:72.6},
the increments of $n\mapsto r^6Y_n$ have, modulo $r$, the last form of
Lemma~\ref{lem:72.4} with $K=H_{l_1}(1)$.  So $v_r(Y_n)=-6$ for all but
$O_p(r^{1-\epsilon})$ of the $n$ for which $r$ lies in this window (up to $O(1)$
at its ends).

\emph{Primes between $n$ and $pn/2$.}  Now the order-$7$ terms come only from
two distinct multiples of $r$ in the first double sum, and
\begin{equation}\label{eq:72.7}
  r^7Q(j+1)\equiv p^7\sum_{a=2}^{p-1}a^{-6}H_a(1)\,\mathbf 1_{j\ge l_a}\pmod r .
\end{equation}
For fixed $p$ these rational coefficients are nonzero modulo all large $r$.
The $n$-th difference of $\mathbf 1_{j\ge l}$ is $(-1)^{n-l}\binom{n-1}{l-1}$, and
in \eqref{eq:72.2} the sign depending on $n$ cancels; between
consecutive $l_a$ the set of active $a$ is constant, and
Lemma~\ref{lem:72.4} applies to $r^7Y_n$.  So $v_r(Y_n)=-7$ except
for $O_p(r^{1-\epsilon})$ values of $n$.

\emph{Primes below $n$.}  Fix $d\ge1$ and write $n=dr+t$, $0<t<r$.  For
$j=hr+j'$, $0\le j'<r$, keeping the multiples of $r$ in all sums shows that
$r^7Q(j+1)$ is congruent modulo $r$ to
\[
  q_{h,s}=p^7H_{ph+s+1}(1,6)-H_{h+1}(1,6)+H_{h+1}(1)\bigl(H_{h+1}(6)-p^6H_{ph+s+1}(6)\bigr),
\]
where $l_s\le j'<l_{s+1}$ (for large $r$ with $d$ fixed no multiple of $r^2$
occurs).  Lucas's congruence $\binom{dr+t}{hr+j'}\equiv\binom dh\binom t{j'}$ and
the oddness of $r$ show that $r^7\Delta^nQ(1)$ reduces to the $t$-th binomial
difference in $j'$ of the piecewise constant sequence
$s\mapsto(\Delta_h^dq_{\cdot,s})(0)$.  For $t>0$ only its jumps matter; the jump at
$l_s$ is
\begin{equation}\label{eq:72.8}
  C_{d,s}=\Delta_h^d\Bigl(\bigl(h+\tfrac sp\bigr)^{-6}\bigl(pH_{ph+s}(1)-H_{h+1}(1)\bigr)\Bigr)\Big|_{h=0}.
\end{equation}
For $s=1$ the differenced sequence is $(h+\frac1p)^{-6}D_1(h)$.  By the moment
representation above, $D_1(h)/h$ $(h\ge1)$ is a positive moment in $h-1$, and
so is its product with $(h+\frac1p)^{-6}$; so the sequence, with value $0$ at
$h=0$, is $h\int u^{h-1}d\mu(u)$ for a positive finite measure $\mu$ on $[0,1]$
not concentrated at $1$, and its $d$-th difference at $0$ is
$d\int(u-1)^{d-1}d\mu(u)\ne0$.  In \eqref{eq:72.2} the factor
$H_{n+1}(1)$ satisfies $rH_{n+1}(1)\equiv H_{d+1}(1)\pmod r$, a nonzero constant
for large $r$.  So on $l_1\le t<r$ the increments of $r^8Y_n$ have the form of
Lemma~\ref{lem:72.4} without the harmonic factor and with a nonzero
coefficient, and, splitting at the finitely many $l_s$, $v_r(Y_n)=-8$ outside
$O_{p,d}(r^{1-\epsilon})$ exceptions.  In terms of $n$ these primes are, up to
the ends, those with $\frac n{d+1}<r\le\frac n{d+1/p}$.

\emph{Density.}  For each finite set of $d$, the sum over $n\le X$ of the
logarithmic weights $\log r$ of the exceptional primes in these conclusions is
$O_{p,d}\bigl(\sum_{r\le p(X+1)}r^{1-\epsilon}\log r\bigr)=o(X^2)$; on dyadic
ranges this makes the omitted logarithmic mass $o(n)$ outside a set of density
$0$.  The prime number theorem gives the weights of the windows, and summing
over $1\le d\le D$ and letting $D\to\infty$,
\[
  h(1:Y_n)\ge\Bigl(6\cdot\frac p2+7\Bigl(\frac p2-1\Bigr)
  +8\sum_{d\ge1}\Bigl(\frac1{d+1/p}-\frac1{d+1}\Bigr)-o(1)\Bigr)n=(A_p-o(1))n
\]
outside a set of density $0$.  This proves part (1) of
Theorem~\ref{thm:72.3}.

\subsection{The precision}
Put $\mathsf H(y)=\mathsf h(y/p)$ and
$a_s(y)=\sum_{r'=1}^{p-1}(y+r')^{-s}$,
$a_{12}(y)=\sum_{1\le r'<t'<p}(y+r')^{-1}(y+t')^{-6}$.  We first show
\begin{equation}\label{eq:72.9}
  \mathsf H'(y)\in\mathbf Z_p[[y]],\qquad \mathsf H'(y)\equiv a_1(y)\pmod p .
\end{equation}
On series with integral coefficients let $D=d/dy$ and
$\mathcal A=\sum_{i\ge0}p^iD^i/(i+1)!$.  Since $D^i/i!$ acts integrally and
$i-v_p(i+1)\ge1$ for $i\ge1$ ($p$ odd), $\mathcal A-1$ has norm at most $p^{-1}$
and its terms tend to $0$, so $\mathcal A$ has an integral inverse $\equiv1$.
Let $\tilde{\mathsf H}$ be the primitive of $\mathcal A^{-1}a_1$ with
$\tilde{\mathsf H}(0)=0$; it converges for $|y|_p<1$, and Taylor's formula gives
$\tilde{\mathsf H}(y+p)-\tilde{\mathsf H}(y)=p\,\mathcal A(\tilde{\mathsf
H}')(y)=pa_1(y)$.  Then $x\mapsto\tilde{\mathsf H}(px)$ solves $\Delta q=f_1$,
$q(0)=0$, on $|x|_p<p$, so it is $\mathsf h$, and $\tilde{\mathsf H}=\mathsf H$.
With $\mathsf H_i=[y^i]\mathsf H$ this gives
\begin{equation}\label{eq:72.10}
  v_p(\mathsf H_i)\ge-v_p(i),\qquad
  i\mathsf H_i\equiv(-1)^{i-1}\sum_{r'=1}^{p-1}r'^{-i}\pmod p .
\end{equation}
Since $f_6=-f_1^{(5)}/5!$, uniqueness gives
$\mathsf g=-(\mathsf h^{(5)}-\mathsf h^{(5)}(0))/5!$, and the definition of $J$
becomes
\begin{equation}\label{eq:72.11}
  p^{-6}J(y/p)=\frac{\mathsf H(y)-\sum_{i\le5}\mathsf H_iy^i}{y^6}
  +\frac{\mathsf H^{(5)}(y)/5!-\mathsf H_5}{y}+\mathsf H(y)a_6(y)+p\,a_{12}(y).
\end{equation}
The coefficient of $y^j$ $(j\ge0)$ is
\begin{equation}\label{eq:72.12}
  \Bigl(1+\binom{j+6}5\Bigr)\mathsf H_{j+6}+\sum_{i=1}^j\mathsf
  H_i\,[y^{j-i}]a_6+p\,[y^j]a_{12},
\end{equation}
so $v_p([x^j]J)\ge j+6-\lfloor\log_p(j+6)\rfloor$.  With
$\Delta^kx^j|_{x=1}=k!\,\genfrac\{\}{0pt}{}{j+1}{k+1}$ and $\Delta^nF(1)=\Delta^{n-1}J(1)$
(Lemma~\ref{lem:72.2}),
\[
  v_p(\Delta^nF(1))\ge v_p((n-1)!)+n+5-\lfloor\log_p(n+5)\rfloor .
\]
The Newton series $\sum_k\Delta^kF(1)\binom{x-1}k$ therefore converges on a disc
of radius $>1$ and equals $C+\mathsf k$ there, both agreeing on the integers
$\ge1$; differentiating at $0$ and using \eqref{eq:72.2},
\[
  \mathfrak z-\Lambda_n=\sum_{k\ge n}(-1)^{k+1}H_{k+1}(1)\Delta^kF(1).
\]
With
$v_p(H_{k+1}(1))\ge-\lfloor\log_pk\rfloor$, the function
\[
  \phi(k)=v_p((k-1)!)+k+5-\lfloor\log_p(k+5)\rfloor-\lfloor\log_pk\rfloor
\]
bounds the valuation of the $k$-th term from below, and it is nondecreasing:
$\phi(k+1)-\phi(k)=v_p(k)+1$ minus the jumps of the two floors; the first
jumps only when $k+6$ is a power of $p$, the second only when $k+1$ is, these
never happen together ($p^a-p^b\ne5$), and each jump is at most $1$.  This gives
the first assertion of part (2).

For the second, take $b$ large, $M=(p-1)p^b$, and $n$ in the middle half of
\begin{equation}\label{eq:72.13}
  [M,M+p^{b-1}]\ (p=3),\qquad [M+p^{b-1},M+2p^{b-1}]\ (p\ge5);
\end{equation}
put $j=n-1$, $t=j-M$, and require
\begin{equation}\label{eq:72.14}
  t\equiv0\pmod{p^a},\qquad t+6\equiv0\pmod{p-1},\qquad p^a>5,
\end{equation}
with $a$ fixed.  The moduli are coprime, and these $n$ form a set of positive
lower density.  Among $1\le i\le j+6<p^{b+1}$, only $i=M$ has
$v_p(\mathsf H_i)=-b$: by \eqref{eq:72.10}, for $i=cp^b$ with $1\le c<p-1$
the power sum $\sum r'^{-i}\equiv\sum r'^{-c}$ vanishes modulo $p$, while for
$i=M$ it is $\equiv-1$.  In \eqref{eq:72.12} the term $\mathsf H_M$
occurs with coefficient
$[y^t]a_6=(-1)^t\binom{t+5}5\sum_{r'}r'^{-t-6}$, a unit by
\eqref{eq:72.14} and Lucas's congruence; so
\begin{equation}\label{eq:72.15}
  v_p([x^j]J)=j+6-b,
\end{equation}
and every later coefficient of $J$ has strictly larger valuation, the windows
\eqref{eq:72.13} being away from the next power of $p$.  Hence the
term $j'=j$ is the unique term of least valuation in the Stirling expansion of
$\Delta^{n-1}J(1)$.  For the same $n$,
\begin{equation}\label{eq:72.16}
  v_p(H_{n+1}(1))=1-b :
\end{equation}
multiply $\sum_{i\le n}1/i$ by $p^b$ and work modulo $p^2$; the terms with
$p^b\mid i$ contribute $\sum_{c=1}^{p-1}1/c$, and those with exactly
$p^{b-1}\Vert i$ contribute $p$ times the sum of the inverses of the
non-multiples of $p$ up to $\lfloor n/p^{b-1}\rfloor$, in which complete blocks
vanish modulo $p$.  For $p\ge5$ one term is left over and the first sum is
$\equiv0\pmod{p^2}$ (pair $c$ with $p-c$ and use $\sum c^{-2}\equiv0$); for
$p=3$ the first sum is $3/2$ and the second has no incomplete block in the
chosen window.  By \eqref{eq:72.2}, \eqref{eq:72.15},
\eqref{eq:72.16},
\[
  v_p(\Lambda_{n+1}-\Lambda_n)=v_p((n-1)!)+n+6-2b .
\]
The next increment has strictly larger valuation (the same bound, and
\eqref{eq:72.16} one step later inside the window), and the later ones
are larger by the general lower bound: before the next power of $p$ the linear
gain exceeds the possible additional loss, and from there on the linear gain
dominates the logarithmic jumps.  So this increment is the unique term of least
valuation of $\mathfrak z-\Lambda_n$, which proves the second assertion of part
(2) with the exact value $v_p((n-1)!)+n+6-2b$.

Finally $v_p((n-1)!)=n/(p-1)+O_p(\log n)$.  The upper bound for $h_n$ for all
$n$ and part (2) for all large $n$ give the lower bound in part (3).
Intersecting the set of positive lower density just constructed with the set of
density one in part (1), which leaves an infinite set, gives the upper bound.
As $p\to\infty$, $p/((p-1)(13p/2+1))\sim2/(13p)$, and the same holds for $A_p$.
\qed

\section{The Frobenius of mixed Tate motives over \texorpdfstring{$\mathbb Z$}{Z} in low weights}
\label{sec:73}

In this section we describe the crystalline Frobenius of $\mathrm{MT}(\mathbb Z)$ at $p$ through the Lie
algebra that governs mixed Tate filtered Frobenius modules over $\mathbb Q_p$.  That Lie algebra is free
with one generator in every degree (Theorem~\ref{thm:73.2}); the Frobenius gives a surjection from it
onto the graded Lie algebra of the unipotent radical of the motivic Galois group, which is free with generators
in odd degrees only, and
this surjection splits into an odd part and an even invariant (Theorem~\ref{thm:73.4}).  In weights at
most ten the Frobenius is determined by its depth-one coordinates and two numbers $c_8$, $c_{10}$, and
for $p$ odd and under \ref{item:(C1)}, $c_8$ is an affine function of the modulus of the restriction to
$\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$ of the representation, unique up to isomorphism, of the Galois group of
the maximal extension of $\mathbb Q$ unramified outside $p$ and $\infty$ with graded pieces $\mathbb Q_p(8)$,
$\mathbb Q_p(3)$, $\mathbb Q_p(0)$ and no split two-step subquotient (Theorem~\ref{thm:73.8}).  In weight eleven we give a one-parameter family of points with the
depth-one coordinates, the even invariants and the local representations of the Frobenius, one of which
satisfies a rational relation (Theorem~\ref{thm:73.10}); and we compare the Frobenius at $p$ with the
real Frobenius and with a rational point (Proposition~\ref{prop:73.11}).

\subsection{Notation and inputs}
\label{sec:73.1}

Throughout this section $p$ is a prime and $\Qbar\subset\Cp$ is the fixed algebraic closure.  The symbols
$E$, $k$, $u$, $x_n$, $y_n$, $c_n$, $h$, $r$, $s$, $H_k$, $T_k$, $Q_k$, $P$, $\Theta$, $V_s$ and $\mathcal M_E(q)$
have the meanings given in this section only.

\subsubsection*{The motivic Lie algebra}
As in \S\ref{sec:58.1}, $\mathbb G_m\ltimes U$ is the Tannakian group of $\mathrm{MT}(\mathbb Z)$
at its canonical fibre functor $\omega$, and we write $G=\mathbb G_m\ltimes U$.  Let $\mathfrak u=\bigoplus_{n\ge1}\mathfrak u_n$
be the graded Lie algebra of $U$, graded by the action of $\mathbb G_m$; it is free on generators
$\sigma_3,\sigma_5,\sigma_7,\dots$, with $\sigma_n$ of degree $n$ \cite[Proposition~2.3 and (2.1.3)]{DG05},
\cite[\S1.1]{Bro12}.  We fix the $\sigma_n$ once and for all, with $\sigma_3$ and $\sigma_5$ normalized as in
\eqref{eq:61.8}.  For $k\ge1$ let
$\mathfrak u_{\le k}=\mathfrak u/\bigoplus_{n>k}\mathfrak u_n$, let $U_{\le k}=U/U_{\ge k+1}$ be the corresponding
quotient of $U$ (in the notation $U_{\ge n}$ of Remark~\ref{rem:60.1}), a unipotent algebraic group
over $\mathbb Q$ with Lie algebra $\mathfrak u_{\le k}$, and let $G_{\le k}=\mathbb G_m\ltimes U_{\le k}$.  We
write $\tau(\lambda)\in\mathbb G_m(E)$, for $\lambda\in E^\times$ and a field $E\supseteq\mathbb Q$, for the element
acting on the part of Tate weight $n$ of a representation by $\lambda^n$, as in
\S\ref{sec:62.1}; by conjugation it acts on $\mathfrak u_n$ by $\lambda^n$.

For a field $E$ of characteristic zero, $u\in U_{\le k}(E)$ and $n\le k$, write $(\log u)_n\in\mathfrak u_n\otimes E$
for the component of degree $n$ of $\log u$, and for odd $n$ write $x_n(u)\in E$ for the coefficient of
$\sigma_n$ in $(\log u)_n$ modulo $[\mathfrak u,\mathfrak u]_n\otimes E$.  We say that $u$ satisfies
\textup{(NV)} if
\[
  x_n(u)\ne0\qquad\text{for every odd $n$ with $3\le n\le k$},
\]
and write $U_{\le k}^\circ\subset U_{\le k}$ for the open subvariety, defined over $\mathbb Q$, that this
condition defines.  Put
\[
  \varepsilon_{11}=[\sigma_3,[\sigma_3,\sigma_5]]\in\mathfrak u_{11}.
\]

\begin{lemma}\label{lem:73.1}
In degrees at most eleven,
$\mathfrak u_n=\mathbb Q\sigma_n$ for $n=3,5,7,9$, $\mathfrak u_8=\mathbb Q[\sigma_3,\sigma_5]$,
$\mathfrak u_{10}=\mathbb Q[\sigma_3,\sigma_7]$, $\mathfrak u_{11}=\mathbb Q\sigma_{11}\oplus\mathbb Q\varepsilon_{11}$, and
$\mathfrak u_n=0$ for $n\in\{1,2,4,6\}$.  Moreover $\dim\mathfrak u_{12}=2$, spanned by $[\sigma_3,\sigma_9]$ and
$[\sigma_5,\sigma_7]$.  In particular $[\mathfrak u,\mathfrak u]_n=0$ for every odd $n\le9$, and every
element of $\mathfrak u_n$ with $n$ even is a sum of brackets.
\end{lemma}

\begin{proof}
The free Lie algebra $\mathfrak u$ is graded by the multidegree in the generators, and its part of degree $n$ is
spanned by $\sigma_n$ (for $n$ odd) and by brackets of at least two generators whose degrees add up to
$n$.  The ways of writing $n\le12$ as a sum of at least two odd integers $\ge3$ are $6=3+3$, $8=3+5$,
$9=3+3+3$, $10=3+7=5+5$, $11=3+3+5$ and $12=3+9=5+7=3+3+3+3$.  A bracket of length at least two in a
single generator vanishes, since the free Lie algebra on one generator is one-dimensional; this disposes of
$6$, $9$, $5+5$ and $3+3+3+3$.  The part of multidegree $(1,1)$ of the free Lie algebra on two generators
$a,b$ is spanned by $[a,b]\ne0$, and its part of multidegree $(2,1)$ is spanned by $[a,[a,b]]\ne0$ (the
elements $[a,[a,b]]$ and $[b,[a,a]]=0$ span it).  Since parts of different multidegree are independent,
this gives the list.  The generators have odd degree, so every element of even degree is a sum of brackets.
\end{proof}

\subsubsection*{The local Lie algebra}
Let $\mathfrak f$ be the free graded Lie algebra over $\mathbb Q$ on generators $\nu_1,\nu_2,\nu_3,\dots$, one
in each degree $d\ge1$, with $\nu_d$ of degree $d$, and let $\mathfrak f^{\mathrm{odd}}$ be the free graded
Lie algebra on the $\nu_d$ with $d$ odd.

\subsubsection*{Galois representations}
Let $\mathcal G$ be the Galois group of the maximal algebraic extension of $\mathbb Q$ unramified outside
$p$ and $\infty$, let $\mathcal G_p=\Gal(\overline{\mathbb Q}_p/\mathbb Q_p)$, mapped to $\mathcal G$ as a
decomposition group at $p$, and let $\chi$ be the $p$-adic cyclotomic character.  Let $\mathcal C_p$ be the
category of finite-dimensional continuous $\mathbb Q_p$-linear representations $V$ of $\mathcal G$ that are
crystalline at $p$ and carry a $\mathcal G$-stable increasing filtration whose graded pieces are direct
sums of representations $\mathbb Q_p(n)$, $n\in\mathbb Z$.  Filtered Frobenius modules over $\mathbb Q_p$ and
the Tate normalization are those of \S\ref{sec:59.1}: $D_{\mathrm{cris}}(\mathbb Q_p(n))$ is
one-dimensional, with Frobenius $p^{-n}$ and Hodge index $-n$, and by the theorem of Colmez and Fontaine
\cite[Th\'eor\`eme~A]{CF00} (see \cite[Theorem~9.3.4 and pp.~148--149]{BC09}) the functor $D_{\mathrm{cris}}$
is an exact equivalence of tensor categories from crystalline representations of $\mathcal G_p$ onto weakly
admissible filtered Frobenius modules over $\mathbb Q_p$.  A weakly admissible filtered Frobenius module $D$
is \emph{mixed Tate} if it has a decreasing filtration $(W_{\ge j}D)_{j\in\mathbb Z}$ by subobjects, with
$W_{\ge j}D=D$ for $j\ll0$ and $W_{\ge j}D=0$ for $j\gg0$, with
$W_{\ge j}D/W_{\ge j+1}D$ isomorphic to a direct sum of copies of $D_{\mathrm{cris}}(\mathbb Q_p(j))$; a
crystalline representation of $\mathcal G_p$ is mixed Tate if it has a decreasing filtration by
subrepresentations $W_{\ge j}$, equal to the whole space for $j\ll0$ and to $0$ for $j\gg0$, with
$W_{\ge j}/W_{\ge j+1}$ a direct sum of copies of $\mathbb Q_p(j)$.

\subsubsection*{The Frobenius}
Let $F_p\in G(\mathbb Q_p)$ be the Frobenius element of \ref{item:(Y1)}, and write, as in
Remark~\ref{rem:60.1}(a),
\[
  F_p=\tau(p)^{-1}u_p,\qquad u_p\in U(\mathbb Q_p);
\]
here $\tau(p)^{-1}$ is the element $D_p$ of Remark~\ref{rem:60.1}, which acts on the part of
Tate weight $n$ by $p^{-n}$.  We write $u_p$ also for its image in $U_{\le k}(\mathbb Q_p)$.  We use the
following two inputs; the first is a hypothesis of every statement that names it, and the second, which
is cited, is used throughout.  Statements that name \ref{item:(Y2)} use the input \ref{item:(Y2)} of Remark~\ref{rem:60.1} through
Lemma~\ref{lem:73.7}; like the Hodge clause of \ref{item:(C1)}, it is an input and is not proved here.  The input \ref{item:(Y1)}, which defines $F_p$, is used throughout; it is named only in the statements that also use \ref{item:(Y2)} or in which it is the only input.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item\label{item:(C1)} \emph{The crystalline realization.}  After a choice of an isomorphism between
  $\omega\otimes\mathbb Q_p$ and the $p$-adic \'etale fibre functor, the $p$-adic \'etale realization of
  $\mathrm{MT}(\mathbb Z)$ is a continuous homomorphism $\rho_{\mathrm{et}}\colon\mathcal G\to G(\mathbb Q_p)$,
  and for every finite-dimensional representation $(V,\varrho)$ of $G\otimes\mathbb Q_p$, with its grading
  $V=\bigoplus_jV_j$ by the weights of $\mathbb G_m$, the representation $\varrho\circ\rho_{\mathrm{et}}$ is
  crystalline at $p$ and
  \[
    D_{\mathrm{cris}}\bigl((\varrho\circ\rho_{\mathrm{et}})|_{\mathcal G_p}\bigr)\cong
    \Bigl(V,\ \varrho(F_p),\ \mathrm{Fil}^{-m}=\textstyle\bigoplus_{j\le m}V_j\Bigr),
  \]
  functorially in $(V,\varrho)$ and compatibly with tensor products.  Without the filtration this is
  \cite[Theorem~2.2.3 and Lemma~2.1.7]{CU13}, \cite[Theorem~4.2, Definition~4.4, Theorem~4.6 and
  Remark~4.8, pp.~709--712]{Yam10}; on the de Rham side the filtration is the one of \cite[2.9 and
  Proposition~2.10]{DG05}.  That the isomorphism of \cite[Theorem~4.6]{Yam10} respects the Hodge
  filtrations is part of the input: it is used, but not stated, in \cite[pp.~717--719]{Yam10}.  For
  $\varrho$ defined over $\mathbb Q$ this is the crystalline realization of the corresponding object of
  $\mathrm{MT}(\mathbb Z)$, as in \ref{item:(Y1)}.  A general
  $(V,\varrho)$ is a subrepresentation of $W\otimes\mathbb Q_p$ for a representation $W$ of $G$ over
  $\mathbb Q$ (a finite-dimensional subrepresentation of a finite sum of copies of the regular
  representation is contained in one defined over $\mathbb Q$), and since $D_{\mathrm{cris}}$ is exact and
  the isomorphism above, an isomorphism of fibre functors, extends uniquely, and compatibly with
  subobjects, to representations of $G\otimes\mathbb Q_p$, the statement for $V$ follows from the statement for $W$, the subobject of
  $D_{\mathrm{cris}}$ attached to $V$ being the graded subspace $V$ with the induced Frobenius and filtration.
\item\label{item:(C2)} \emph{Depth one.}  For every odd $n\ge3$, $x_n(u_p)$ is a nonzero rational multiple of
  $Z_p(n)=L_p(n,\omega^{1-n})$ \cite[Example~2(3), p.~705]{Yam10} (see also \cite[Proposition~4.11 and Remark~4.12]{Yam10}); compare \cite[Example~2.10(1)]{Fur07} and
  \eqref{eq:58.1}.
\end{enumerate}

By \ref{item:(C2)} and part~(i) of the theorem of Davidson quoted in \S\ref{sec:58.2} (proved under the
comparison results
listed in \cite[\S1.1]{Dav26}), the numbers $x_n(u_p)$, $n$ odd, are nonzero, so
\begin{equation}\label{eq:73.1}
  u_p\in U_{\le k}^\circ(\mathbb Q_p)\qquad\text{for every }k\ge1 .
\end{equation}
Part~(ii) of that theorem is Davidson's theorem \cite[Theorem~1.2(i)]{Dav26}, again proved under the
comparison results listed in \cite[\S1.1]{Dav26}: the numbers $Z_p(3)$, $Z_p(5)$, $Z_p(7)$, \dots\ are
algebraically independent over $\Qbar$.  It is used in Theorem~\ref{thm:73.8}(c).

\subsubsection*{Deligne's values}
For a composition $(n_1,\dots,n_d)$ put $\zeta_p^{\mathrm{De}}(n_1,\dots,n_d)=p^{-(n_1+\dots+n_d)}\zeta_{p,1}(n_1,\dots,n_d)$,
with $\zeta_{p,1}$ as in \S\ref{sec:58.1}; this is $(-1)^d$ times the coefficient of the word
of $(n_1,\dots,n_d)$ in Deligne's associator $\Phi_{\mathrm{De}}$ \cite[Definition~2.7]{Fur07}.  By
\eqref{eq:58.1}, $\zeta_p^{\mathrm{De}}(n)=(1-p^{-n})\zeta_p(n)=Z_p(n)$ for $n\ge2$, and by
\cite[Example~2.10(2)]{Fur07},
\begin{equation}\label{eq:73.2}
  \zeta_p^{\mathrm{De}}(3,5)=(1-p^{-8})\,\zeta_p(3,5)+5\,(p^{-3}-p^{-8})\,\zeta_p(3)\,\zeta_p(5).
\end{equation}
Since $Z_p(3)Z_p(5)\ne0$, we may put
\begin{equation}\label{eq:73.3}
  \varkappa_p=\frac{\zeta_p^{\mathrm{De}}(3,5)}{\zeta_p^{\mathrm{De}}(3)\,\zeta_p^{\mathrm{De}}(5)}
  =\frac{\zeta_{p,1}(3,5)}{\zeta_{p,1}(3)\,\zeta_{p,1}(5)}\in\mathbb Q_p .
\end{equation}

\subsection{Mixed Tate Frobenius modules}
\label{sec:73.2}

Let $E$ be a field of characteristic zero and $q\in E^\times$.  Let $\mathcal M_E(q)$ be the category whose
objects are pairs $(V,F)$, where $V=\bigoplus_{n\in\mathbb Z}V_n$ is a finite-dimensional graded $E$-vector
space and $F\in\GL(V)$ satisfies
\[
  (F-q^{-n})\,V_n\subseteq\textstyle\bigoplus_{m>n}V_m\qquad\text{for every }n,
\]
and whose morphisms are the graded linear maps commuting with $F$.  On such a $V$, $\tau(q)$ acts on $V_n$
by $q^n$.

\begin{theorem}\label{thm:73.2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $(V,F)$ in $\mathcal M_E(q)$ put $N=\log(\tau(q)F)$ and write $N=\sum_{d\ge1}N_d$ with $N_d$ homogeneous
  of degree $d$.  Then $(V,F)\mapsto(V;\ \nu_d\mapsto N_d)$ is an isomorphism of categories from
  $\mathcal M_E(q)$ onto the category of finite-dimensional graded $\mathfrak f\otimes E$-modules, compatible
  with tensor products and duals.  Every family $(N_d)_{d\ge1}$ of operators on $V$ with $N_d$ of degree $d$
  occurs.
\item Let $q=-1$.  Then $F^2=1$ if and only if $N_d=0$ for every even $d$.  So the objects $(V,F)$ with
  $F^2=1$ correspond to the finite-dimensional graded modules of $\mathfrak f\otimes E$ on which every $\nu_d$
  with $d$ even acts by zero, that is, to the finite-dimensional graded $\mathfrak f^{\mathrm{odd}}\otimes E$-modules.
\item Let $E=\mathbb Q_p$ and $q=p$.  The functor
  \[
    (V,F)\longmapsto\Bigl(V,\ F,\ \mathrm{Fil}^{-m}=\textstyle\bigoplus_{j\le m}V_j\Bigr)
  \]
  is an equivalence from $\mathcal M_{\mathbb Q_p}(p)$ onto the category of mixed Tate weakly admissible
  filtered Frobenius modules over $\mathbb Q_p$, and hence, composed with the inverse of $D_{\mathrm{cris}}$,
  onto the category of mixed Tate crystalline representations of $\mathcal G_p$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $(V,F)$ be an object and $v\in V_n$.  Then $Fv=q^{-n}v+w$ with $w\in\bigoplus_{m>n}V_m$, so
$\tau(q)Fv=v+\tau(q)w$.  Hence $\tau(q)F-1$ strictly raises the degree and is nilpotent, $N=\log(\tau(q)F)$ is a
polynomial in $\tau(q)F-1$ without constant term and also strictly raises the degree, and $N$ decomposes
uniquely as $\sum_{d\ge1}N_d$ with $N_d$ homogeneous of degree $d$.  Conversely, if $N_d$ ($d\ge1$) are
operators of degree $d$ on a finite-dimensional graded space $V$, then $N=\sum_dN_d$ is nilpotent, and
$F=\tau(q)^{-1}\exp(N)$ satisfies the defining condition, since $\exp(N)v\in v+\bigoplus_{m>n}V_m$ for
$v\in V_n$.  The two constructions are inverse to each other.

A graded linear map $f\colon V\to V'$ commutes with $\tau(q)$.  So it commutes with $F$ and $F'$ if and only
if it intertwines $\tau(q)F$ and $\tau(q)F'$, if and only if it intertwines $N$ and $N'$ (each is a polynomial
in the other: $N=\log(\tau(q)F)$ and $\tau(q)F=\exp N$), if and only if $fN_d=N'_df$ for every $d$ (compare
the homogeneous components of $fN=N'f$, $f$ being graded).  Since $\mathfrak f$ is free on the $\nu_d$, a
family $(N_d)_{d\ge1}$ of operators with $N_d$ of degree $d$ is the same thing as a structure of graded
$\mathfrak f\otimes E$-module on $V$; on a finite-dimensional $V$ only finitely many $N_d$ are nonzero.

\emph{Tensor products.}  On $V\otimes V'$, graded by total degree, $\tau(q)$ acts as $\tau(q)\otimes\tau(q)$, so
$\tau(q)(F\otimes F')=\tau(q)F\otimes\tau(q)F'$, and its logarithm is $N\otimes1+1\otimes N'$ because the two
factors commute.  Its component of degree $d$ is $N_d\otimes1+1\otimes N'_d$, which is the tensor product
of $\mathfrak f\otimes E$-modules.  \emph{Duals.}  Grade $V^\vee$ by $(V^\vee)_m=(V_{-m})^\vee$ and let $F^\vee$ be the
contragredient $(F^{-1})^{\mathrm t}$.  Then $\tau(q)$ acts on $(V^\vee)_m$ by $q^{m}$, that is by the
contragredient of $\tau(q)$, so $\tau(q)F^\vee=((\tau(q)F)^{-1})^{\mathrm t}$; thus $(V^\vee,F^\vee)$ is an
object, and its logarithm is $-N^{\mathrm t}$, the dual $\mathfrak f\otimes E$-module.

(b) Let $q=-1$, so that $\tau=\tau(-1)$ is an involution and $F=\tau\,(\tau F)=\tau\exp(N)$.  Then
\[
  F^2=\tau\exp(N)\,\tau\exp(N)=\exp(\tau N\tau^{-1})\exp(N),\qquad \tau N\tau^{-1}=\sum_d(-1)^dN_d .
\]
So $F^2=1$ if and only if $\exp(\tau N\tau^{-1})=\exp(-N)$, if and only if $\tau N\tau^{-1}=-N$ (the
exponential is injective on nilpotent operators), if and only if $N_d=0$ for every even $d$.  The
quotient of $\mathfrak f$ by the ideal generated by the $\nu_d$ with $d$ even is free on the images of the
$\nu_d$ with $d$ odd, that is, it is $\mathfrak f^{\mathrm{odd}}$.

(c) Let $(V,F)$ be an object of $\mathcal M_{\mathbb Q_p}(p)$ and put $W_{\ge j}V=\bigoplus_{i\ge j}V_i$; these
subspaces are $F$-stable.  With the filtration induced by $\mathrm{Fil}$, the graded piece
$W_{\ge j}V/W_{\ge j+1}V$ is $V_j$ with Frobenius the scalar $p^{-j}$ and with the filtration that jumps only at
$-j$, that is, a direct sum of copies of $D_{\mathrm{cris}}(\mathbb Q_p(j))$, which is weakly admissible.  By
Lemma~\ref{lem:59.1} (for the filtration $W_{\ge j}$, indexed increasingly by $-j$), applied to $V$ and to each $W_{\ge j}V$, these are weakly admissible, so the
$W_{\ge j}V$ are subobjects and $(V,F,\mathrm{Fil})$ is a mixed Tate weakly admissible module.

\emph{Full faithfulness.}  The eigenvalues $p^{-j}$ are distinct, and $W_{\ge j}V$ is the sum of the
generalized eigenspaces of $F$ for the eigenvalues $p^{-i}$, $i\ge j$ (it is $F$-stable, $F$ acts on its
graded pieces by these scalars, and the dimensions agree).  So $W_{\ge j}V$ is determined by the Frobenius,
and
\[
  W_{\ge j}V\cap\mathrm{Fil}^{-j}=\textstyle\bigoplus_{i\ge j}V_i\cap\bigoplus_{i\le j}V_i=V_j .
\]
A morphism of filtered Frobenius modules preserves generalized eigenspaces and $\mathrm{Fil}$, hence each
$V_j$; so it is graded, and it commutes with $F$.  Conversely the morphisms of $\mathcal M_{\mathbb Q_p}(p)$
preserve $\mathrm{Fil}$.

\emph{Essential surjectivity.}  Let $D$ be a mixed Tate weakly admissible module with filtration
$W_{\ge j}D$.  On each $W_{\ge j}D$ take the filtration induced from $D$, and on
$\operatorname{gr}_jD=W_{\ge j}D/W_{\ge j+1}D$ the quotient filtration; by hypothesis $\operatorname{gr}_jD$ is then a sum
of copies of $D_{\mathrm{cris}}(\mathbb Q_p(j))$, whose filtration jumps only at $-j$.  For every $b$ the
sequence $0\to\mathrm{Fil}^b\cap W_{\ge j+1}D\to\mathrm{Fil}^b\cap W_{\ge j}D\to\mathrm{Fil}^b\operatorname{gr}_jD\to0$
is exact, by the definition of the induced and the quotient filtrations, so
$\dim(\mathrm{Fil}^b\cap W_{\ge j}D)=\sum_{i\ge j}\dim\mathrm{Fil}^b\operatorname{gr}_iD$.  For $b=-j$ and
$i\ge j+1$ the summands vanish, so $\mathrm{Fil}^{-j}\cap W_{\ge j+1}D=0$, and
$V_j:=W_{\ge j}D\cap\mathrm{Fil}^{-j}$ maps injectively, and by the same exact sequence surjectively, onto
$\operatorname{gr}_jD$.  Hence $W_{\ge j}D=V_j\oplus W_{\ge j+1}D$, $D=\bigoplus_jV_j$ and
$W_{\ge j}D=\bigoplus_{i\ge j}V_i$.  The inclusion $\bigoplus_{j\le m}V_j\subseteq\mathrm{Fil}^{-m}$ holds since
$V_j\subseteq\mathrm{Fil}^{-j}\subseteq\mathrm{Fil}^{-m}$ for $j\le m$, and the dimensions agree:
$\dim\mathrm{Fil}^{-m}=\sum_i\dim\mathrm{Fil}^{-m}\operatorname{gr}_iD=\sum_{i\le m}\dim V_i$.  Finally the Frobenius
$F$ of $D$ acts on $\operatorname{gr}_jD$ by $p^{-j}$, so $(F-p^{-j})V_j\subseteq W_{\ge j+1}D=\bigoplus_{i>j}V_i$.
So $(\bigoplus_jV_j,F)$ is an object of $\mathcal M_{\mathbb Q_p}(p)$ with image $D$.

The last assertion follows from the theorem of Colmez and Fontaine recalled in \S\ref{sec:73.1}:
$D_{\mathrm{cris}}$ is an exact tensor equivalence, and it carries $\mathbb Q_p(j)$ to
$D_{\mathrm{cris}}(\mathbb Q_p(j))$, so it carries mixed Tate representations, with their filtrations by
subrepresentations, to mixed Tate modules, and conversely.
\end{proof}

\begin{remark}\label{rem:73.3}
For $E=\mathbb Q_p$, parts~(a) and~(c) of Theorem~\ref{thm:73.2} are contained in
\cite[Proposition~1.3.8 and Corollaries~1.4.5 and~1.4.6]{CU13}, where the category of mixed Tate filtered
Frobenius modules over a $p$-adic field $K$ is shown to be equivalent to the category of
finite-dimensional graded modules over a Lie algebra freely generated by the dual of $K$ in each positive
degree; there the generators measure the position of the Hodge filtration against the slope filtration.
Proposition~\ref{prop:59.4}(3) and \S\ref{sec:59.5} describe the mixed Tate objects
of $\mathcal W$ in the same way.  In Theorem~\ref{thm:73.2}(a) the Hodge grading is fixed and the
generators act through the logarithm of $\tau(q)F$.  The analogous elements of Drinfeld's Lie algebra $\mathfrak{grt}_1$ appear in \cite[Remark~3.4]{Fur07}, in the
letters $A$, $B$ used there: the image $\mathsf f(\infty)$ under the logarithm of the element
$(1,\Phi^-_{\mathrm{KZ}})$ of $\mathrm{GRT}_1(\mathbb R)$ of \cite[Lemma~3.3]{Fur07}, with components
$2\zeta(m)(\operatorname{ad}A)^{m-1}(B)+\cdots$ in odd degrees $m\ge3$ only, and the image $\mathsf f(p)$ of
$(1,\Phi^p_{\mathrm{KZ}})$, where $\Phi^p_{\mathrm{KZ}}$ is the series written $\Phi_{\mathrm{KZ}}$ in \ref{item:(Y2)},
with components $\zeta_p(m)(\operatorname{ad}A)^{m-1}(B)+\cdots$ in all degrees $m\ge3$; by
\cite[Remark~3.6 and the proof of Proposition~3.8]{Fur07}, $\mathsf f(\infty)$ is the image of the logarithm of
the real Frobenius normalized by $\tau(-1)$.
\end{remark}

\subsection{The odd part and the even invariant}
\label{sec:73.3}

Fix $k\ge1$.  Let $H_k=\operatorname{Aut}_{\mathrm{gr}}(\mathfrak u_{\le k})$ be the algebraic group over $\mathbb Q$
of graded Lie algebra automorphisms of $\mathfrak u_{\le k}$.  It acts on $U_{\le k}$ by
$\Theta(\exp X)=\exp(\Theta X)$, and $\tau(\mathbb G_m)$ acts on $\mathfrak u_{\le k}$ through $H_k$.  Let $T_k\subseteq H_k$ be the
subgroup of the automorphisms $\sigma_n\mapsto c_n\sigma_n$ ($n$ odd, $n\le k$), and $H^1_k$ the kernel of
the action of $H_k$ on $\mathfrak u_{\le k}/[\mathfrak u_{\le k},\mathfrak u_{\le k}]$.  Let
\[
  Q_k=\prod_{n\ \mathrm{even},\ n\le k}\mathfrak u_n ,
\]
an affine space over $\mathbb Q$.  For $u\in U_{\le k}(E)$ and an element $X$ of $\mathfrak u_{\le k}\otimes E$
we use the coordinates of $X$ in a $\mathbb Q$-basis of $\mathfrak u_{\le k}$, and $\Qbar(u)$ denotes, for
$E=\Cp$, the field generated over $\Qbar$ by the coordinates of $\log u$; likewise for points of $H_k$ and
$Q_k$.  A point $u\in U_{\le k}(\Cp)$ is \emph{$\Qbar$-generic} if it lies in no proper closed subvariety of
$U_{\le k}$ defined over $\Qbar$, that is, if $\trdeg_{\Qbar}\Qbar(u)=\dim U_{\le k}$.

\begin{theorem}\label{thm:73.4}
Let $E$ be a field of characteristic zero and $q\in E^\times$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $u\in U_{\le k}(E)$, the assignment $\nu_d\mapsto(\log u)_d$ \textup{(}with $(\log u)_d=0$ for $d>k$\textup{)}
  defines a graded Lie algebra homomorphism $\mathrm{loc}_u\colon\mathfrak f\otimes E\to\mathfrak u_{\le k}\otimes E$.
  Under the isomorphism of Theorem~\ref{thm:73.2}(a), pulling back along $\mathrm{loc}_u$ is the functor
  from finite-dimensional representations of $G_{\le k}\otimes E$ \textup{(}graded $\mathfrak u_{\le k}\otimes E$-modules\textup{)}
  to $\mathcal M_E(q)$ given by $V\mapsto(V,\tau(q)^{-1}u)$.  The map $\mathrm{loc}_u$ is surjective if and only
  if $u$ satisfies \textup{(NV)}.
\item For $u\in U^\circ_{\le k}(E)$ there is a unique $\Theta_u\in H_k(E)$ with $\Theta_u(\sigma_n)=(\log u)_n$ for
  every odd $n\le k$.  Put
  \[
    P(u)=\bigl(\Theta_u^{-1}((\log u)_n)\bigr)_{n\ \mathrm{even},\ n\le k}\in Q_k(E).
  \]
  Then $u\mapsto(\Theta_u,P(u))$ is an isomorphism of $\mathbb Q$-varieties $U^\circ_{\le k}\to H_k\times Q_k$, and it
  carries the action of $H_k$ on $U^\circ_{\le k}$ to left multiplication on the first factor.
\item $H_k$ acts freely on $U^\circ_{\le k}$, and for every $E$ the $H_k(E)$-orbits in $U^\circ_{\le k}(E)$ are the
  fibres of $P$.
\item For $u\in U^\circ_{\le k}(E)$, the kernel of $\mathrm{loc}_u$ is the ideal of $\mathfrak f\otimes E$ generated by
  $\nu_1$, by the elements $\nu_n-P_n(u)[\nu]$ for $n$ even, $n\le k$, and by the elements of degree $>k$;
  here $P_n(u)[\nu]$ is $P_n(u)$, written as a Lie polynomial in the $\sigma_m$, with every $\sigma_m$ replaced
  by $\nu_m$.  For $u,u'\in U^\circ_{\le k}(E)$ the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item $\ker\mathrm{loc}_u=\ker\mathrm{loc}_{u'}$;
  \item $P(u)=P(u')$;
  \item $u'\in H_k(E)\cdot u$;
  \item the functors of \textup{(a)} for $u$ and for $u'$ have the same essential image in $\mathcal M_E(q)$.
  \end{enumerate}
\item For $u\in U^\circ_{\le k}(\Cp)$ one has $\Qbar(u)=\Qbar(\Theta_u,P(u))$ and
  \[
    \trdeg_{\Qbar}\Qbar(u)=m_P(u)+\delta_\Theta(u),
  \]
  where $m_P(u)=\trdeg_{\Qbar}\Qbar(P(u))\le\dim Q_k$ and
  $\delta_\Theta(u)=\trdeg_{\Qbar(P(u))}\Qbar(P(u))(\Theta_u)\le\dim H_k$.  Since
  $\dim U_{\le k}=\dim H_k+\dim Q_k$, the point $u$ is $\Qbar$-generic in $U_{\le k}$ if and only if
  $m_P(u)=\dim Q_k$ and $\delta_\Theta(u)=\dim H_k$.
\item For every $P_0\in Q_k(\mathbb Q_p)$ the fibre $\{u\in U^\circ_{\le k}(\mathbb Q_p):P(u)=P_0\}$ contains a point
  with $\delta_\Theta=0$ and a point with $\delta_\Theta=\dim H_k$.
\item $H_k=H^1_k\rtimes T_k$, with $\dim T_k=\#\{n\ \text{odd}:3\le n\le k\}$ and
  $\dim H^1_k=\sum_{n\ \mathrm{odd},\ n\le k}(\dim\mathfrak u_n-1)$, which is $0$ for $k\le10$ and $1$ for
  $k=11,12$; and $\dim Q_k=\sum_{n\ \mathrm{even},\ n\le k}\dim\mathfrak u_n$, which is $0$ for $k\le7$, $1$
  for $k=8,9$ and $2$ for $k=10,11$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The group $H_k$; this also proves \textup{(g)}.}  Since $\mathfrak u$ is free on the $\sigma_n$, a graded Lie
algebra endomorphism of $\mathfrak u$ is a free choice of the images $\Theta(\sigma_n)\in\mathfrak u_n$; it
preserves the ideal $\bigoplus_{n>k}\mathfrak u_n$, and the induced endomorphism of $\mathfrak u_{\le k}$ depends
only on the $\Theta(\sigma_n)$ with $n\le k$.  Every graded endomorphism of $\mathfrak u_{\le k}$ arises in this
way, since its values on the $\sigma_n$, $n\le k$, which generate $\mathfrak u_{\le k}$, lie in
$\mathfrak u_n=(\mathfrak u_{\le k})_n$.  So the graded endomorphisms of $\mathfrak u_{\le k}$ are the families
$(\Theta(\sigma_n))_{n\ \mathrm{odd}\le k}$ with $\Theta(\sigma_n)\in\mathfrak u_n$.  Write
$\Theta(\sigma_n)=c_n\sigma_n+d_n$ with $d_n\in[\mathfrak u,\mathfrak u]_n$.  On
$\mathfrak u_{\le k}/[\mathfrak u_{\le k},\mathfrak u_{\le k}]$, which has the classes of the $\sigma_n$ as a basis,
$\Theta$ acts by the diagonal matrix $(c_n)$.  If some $c_n=0$, then $\Theta$ is not surjective.  If every
$c_n\ne0$, the image $\mathfrak h$ of $\Theta$ is a Lie subalgebra with
$\mathfrak h+[\mathfrak u_{\le k},\mathfrak u_{\le k}]=\mathfrak u_{\le k}$; then $\mathfrak h=\mathfrak u_{\le k}$,
because $\mathfrak u_{\le k}$ is nilpotent: if $\mathfrak g^i$ is its lower central series, expanding an iterated
bracket of $i$ elements of $\mathfrak g=\mathfrak h+\mathfrak g^2$ shows $\mathfrak g^i\subseteq\mathfrak h+\mathfrak g^{i+1}$,
and $\mathfrak g^i=0$ for $i$ large.  So $\Theta$ is surjective, hence bijective in each degree.  Therefore
$H_k\cong\prod_{n\ \mathrm{odd}\le k}(\mathbb G_m\times\mathbb A^{\dim\mathfrak u_n-1})$ as a variety, of dimension
$\sum_{n\ \mathrm{odd}\le k}\dim\mathfrak u_n$; $H^1_k$ is the closed normal subgroup $\{c_n=1\}$, $T_k$ is a
complement, and $H_k=H^1_k\rtimes T_k$.  Since every element of even degree is a sum of brackets
(Lemma~\ref{lem:73.1}), $\dim U_{\le k}=\sum_{n\le k}\dim\mathfrak u_n=\dim H_k+\dim Q_k$.  The values in (g)
follow from Lemma~\ref{lem:73.1}.

(a) Since $\mathfrak f$ is free, $\mathrm{loc}_u$ exists, is unique and is graded.  A representation $V$ of
$G_{\le k}\otimes E$ is a graded $\mathfrak u_{\le k}\otimes E$-module, and $u$ acts on it by
$\exp(\sum_d(\log u)_d)$; so the object $(V,\tau(q)^{-1}u)$ has $N=\log u=\sum_d(\log u)_d$, and it is the
$\mathfrak f\otimes E$-module on which $\nu_d$ acts through $(\log u)_d$.  The image of $\mathrm{loc}_u$ is the
Lie subalgebra generated by the $(\log u)_d$.  By the nilpotency argument above it is all of
$\mathfrak u_{\le k}\otimes E$ if and only if it spans $\mathfrak u_{\le k}\otimes E$ modulo brackets, that is, if
and only if, for each odd $n\le k$ with $\mathfrak u_n\ne0$, the class of $(\log u)_n$ is a nonzero multiple
of the class of $\sigma_n$; this is \textup{(NV)}.

(b) The element $\Theta_u$ exists and is unique by the description of $H_k$, with $c_n=x_n(u)\ne0$.  Define
\[
  \Psi\colon H_k\times Q_k\to U_{\le k},\qquad
  \Psi(\Theta,P)=\exp\Bigl(\sum_{n\ \mathrm{odd}\le k}\Theta(\sigma_n)+\sum_{n\ \mathrm{even}\le k}\Theta(P_n)\Bigr).
\]
It is a morphism of $\mathbb Q$-varieties with image in $U^\circ_{\le k}$.  If $u=\Psi(\Theta,P)$, then
$(\log u)_n=\Theta(\sigma_n)$ for odd $n$, so $\Theta_u=\Theta$, and $P(u)=(\Theta^{-1}\Theta(P_n))_n=P$.
Conversely $\Psi(\Theta_u,P(u))$ has the components $(\log u)_n$ in every degree, so it is $u$.  The map
$u\mapsto\Theta_u$ is a morphism (the coordinates of the $(\log u)_n$ are polynomials in those of $u$, $\exp$
and $\log$ being inverse polynomial isomorphisms between $\mathfrak u_{\le k}$ and $U_{\le k}$), and so are
inversion in $H_k$ and its action on $\mathfrak u_{\le k}$; hence $u\mapsto P(u)$ is a morphism.  So $\Psi$ is an
isomorphism $H_k\times Q_k\cong U^\circ_{\le k}$ over $\mathbb Q$.  For $\Theta'\in H_k(E)$,
$(\log\Theta'(u))_n=\Theta'((\log u)_n)$, because $\Theta'$ is graded and commutes with $\exp$; so
$\Theta_{\Theta'(u)}=\Theta'\Theta_u$ and $P(\Theta'(u))=((\Theta'\Theta_u)^{-1}\Theta'(\log u)_n)_n=P(u)$.

(c) Left multiplication of $H_k$ on $H_k\times Q_k$ is free, and its orbits on $E$-points are the sets
$H_k(E)\times\{P\}$.  Transport by $\Psi$.

(d) Let $J$ be the ideal of the statement.
\emph{$J\subseteq\ker\mathrm{loc}_u$.}  $\mathrm{loc}_u(\nu_1)=0$ since $\mathfrak u_1=0$, and elements of degree $>k$
map to $0$.  Evaluating a Lie polynomial in the $\sigma_m$ at $\sigma_m\mapsto\mathrm{loc}_u(\nu_m)=\Theta_u(\sigma_m)$
is applying $\Theta_u$; so $\mathrm{loc}_u(P_n(u)[\nu])=\Theta_u(P_n(u))=(\log u)_n=\mathrm{loc}_u(\nu_n)$.
\emph{$\ker\mathrm{loc}_u\subseteq J$.}  Let $\mathfrak f'\subseteq\mathfrak f\otimes E$ be the Lie subalgebra generated by the
$\nu_m$ with $m$ odd, $m\ge3$; it is free on them.  The restriction of $\mathrm{loc}_u$ to $\mathfrak f'$ is the
composite of the isomorphism $\mathfrak f'\cong\mathfrak u\otimes E$, $\nu_m\mapsto\sigma_m$, the projection
$\mathfrak u\otimes E\to\mathfrak u_{\le k}\otimes E$, which is bijective in degrees $\le k$, and $\Theta_u$; so it is
bijective in every degree $\le k$.  Modulo $J$ every generator of $\mathfrak f\otimes E$ is congruent to an
element of $\mathfrak f'$: $\nu_1$ to $0$, $\nu_n$ to $P_n(u)[\nu]$ for $n$ even, $n\le k$, and the $\nu_n$ with
$n>k$ to $0$.  So the image of $\mathfrak f'$ in $(\mathfrak f\otimes E)/J$, a Lie subalgebra containing the
images of all generators, is everything, and $(\mathfrak f\otimes E)/J$ vanishes in degrees $>k$.  Both $J$ and
$\ker\mathrm{loc}_u$ are graded.  A homogeneous element of the kernel of degree $\le k$ is congruent modulo $J$
to an element of $\mathfrak f'$ of the same degree that lies in the kernel (since $J$ does), and that element
is $0$.
\emph{The equivalences.}  (ii)$\Leftrightarrow$(iii) is (c).  If $u'=\Theta(u)$ with $\Theta\in H_k(E)$, then
$\mathrm{loc}_{u'}=\Theta\circ\mathrm{loc}_u$, so (iii)$\Rightarrow$(i).  If the kernels agree, $P_n(u)[\nu]$ and
$P_n(u')[\nu]$ are elements of $\mathfrak f'$ of degree $n\le k$ congruent to $\nu_n$ modulo the common kernel,
so their difference lies in $\mathfrak f'\cap\ker\mathrm{loc}_u$ in degree $n$ and is $0$; since $\nu_m\mapsto\sigma_m$
is injective, $P(u)=P(u')$, so (i)$\Rightarrow$(ii).  Since $\mathrm{loc}_u$ is surjective, pulling back along it
is fully faithful from graded $\mathfrak u_{\le k}\otimes E$-modules to graded $\mathfrak f\otimes E$-modules, and
its essential image consists of the modules killed by $\ker\mathrm{loc}_u$; so (i)$\Rightarrow$(iv).  Conversely
$\ker\mathrm{loc}_u$ is the common annihilator of the modules in this image: $\mathfrak u_{\le k}\otimes E$ has a
faithful finite-dimensional graded module, its enveloping algebra modulo the ideal of elements of degree
$>k$, acting by left multiplication.  By Theorem~\ref{thm:73.2}(a) equal essential images in
$\mathcal M_E(q)$ are equal classes of $\mathfrak f\otimes E$-modules, so (iv)$\Rightarrow$(i).

(e) Since $\Psi$ is an isomorphism of $\mathbb Q$-varieties, the coordinates of $u$ and those of
$(\Theta_u,P(u))$ generate the same field over $\mathbb Q$, hence over $\Qbar$.  Transcendence degree is additive
in the tower $\Qbar\subseteq\Qbar(P(u))\subseteq\Qbar(P(u),\Theta_u)$, and each term is at most the number of
coordinates, $\dim Q_k$ and $\dim H_k$, since $H_k$ is an open subset of an affine space of dimension
$\dim H_k$.  So $u$ is $\Qbar$-generic, that is $\trdeg=\dim U_{\le k}=\dim Q_k+\dim H_k$, if and only if both terms
are maximal.

(f) The point $\Psi(1,P_0)$ has coordinates in $\mathbb Q(P_0)$, so $\delta_\Theta=0$ there.  For the other
extreme choose the $\dim H_k$ coordinates $(c_n,d_n)$ of $\Theta$ in $\mathbb Q_p$ algebraically independent
over the countable field $\Qbar(P_0)$; this is possible because the algebraic closure in $\Cp$ of a countable
subfield of $\Cp$ is countable, while $\mathbb Q_p$ is uncountable, so the coordinates can be chosen one at a
time, and algebraically independent elements are nonzero, so
$\Theta\in H_k(\mathbb Q_p)$.  Then $\Psi(\Theta,P_0)$ has $\delta_\Theta=\dim H_k$.
\end{proof}

\begin{remark}\label{rem:73.5}
By the proof of Theorem~\ref{thm:73.4}(d), $P_n(u)[\nu]$ is the unique element of $\mathfrak f'$ of degree
$n$ congruent to $\nu_n$ modulo $\ker\mathrm{loc}_u$.  So the Lie polynomials $P_n(u)[\nu]$ do not depend on the
choice of the free generators $\sigma_m$.  The element $\Theta_u$ does: if $\sigma'_m=\Theta_0(\sigma_m)$ with
$\Theta_0\in H_k(\mathbb Q)$, the element defined by (b) for the generators $\sigma'_m$ is $\Theta_u\Theta_0^{-1}$.
\end{remark}

The next remark states, under an additional hypothesis, how the even invariant reads on Galois
representations.  Consider the following hypothesis.
\begin{enumerate}[label=\textup{(Gl)}]
\item\label{item:(Gl)} Every object of $\mathcal C_p$ is isomorphic to $\varrho\circ\rho_{\mathrm{et}}$ for some
  finite-dimensional representation $\varrho$ of $G\otimes\mathbb Q_p$.
\end{enumerate}

\begin{remark}\label{rem:73.6}
Assume \ref{item:(C1)} and \ref{item:(Gl)}, and let $E=\mathbb Q_p$, $q=p$.  A mixed Tate crystalline representation of
$\mathcal G_p$ is isomorphic to the restriction of an object of $\mathcal C_p$ if and only if its filtered Frobenius module,
read in $\mathcal M_{\mathbb Q_p}(p)$ by Theorem~\ref{thm:73.2}(c), lies in the essential image of the
functor of Theorem~\ref{thm:73.4}(a) for $u_p$ and some $k$.  Indeed, by \ref{item:(C1)} the image of
$\varrho$ is $D_{\mathrm{cris}}((\varrho\circ\rho_{\mathrm{et}})|_{\mathcal G_p})$, and $\varrho\circ\rho_{\mathrm{et}}$ lies
in $\mathcal C_p$; conversely, by \ref{item:(Gl)} every object of $\mathcal C_p$ is of this form, and $D_{\mathrm{cris}}$
is fully faithful.  By Theorem~\ref{thm:73.4}(d), for each $k$ this essential image is the same datum as
$P(u_p)\in Q_k(\mathbb Q_p)$.  In this sense, under these hypotheses and for $\mathbb Q_p$-linear
representations, the components of $P(u_p)$ in every even degree are determined by the class of
$\mathbb Q_p$-linear representations of $\mathcal G_p$ that are restrictions of objects of $\mathcal C_p$, and
determine it.  They do not determine which of these representations comes from a given object of
$\mathrm{MT}(\mathbb Z)$; see Theorem~\ref{thm:73.10}(iv).
\end{remark}

\subsection{Weights at most ten}
\label{sec:73.4}

For a field $E$ of characteristic zero and $u\in U_{\le10}(E)$ write, in degrees at most ten
(Lemma~\ref{lem:73.1}),
\begin{equation}\label{eq:73.4}
  \log u\equiv x_3\sigma_3+x_5\sigma_5+x_7\sigma_7+y_8[\sigma_3,\sigma_5]+x_9\sigma_9+y_{10}[\sigma_3,\sigma_7],
\end{equation}
with $x_n=x_n(u)$ and $y_n=y_n(u)$ in $E$, and put
\[
  c_8(u)=\frac{y_8(u)}{x_3(u)\,x_5(u)},\qquad c_{10}(u)=\frac{y_{10}(u)}{x_3(u)\,x_7(u)}
\]
whenever the denominators are nonzero; the same definitions apply to $u\in U_{\le k}(E)$ for $k\ge8$
(for $c_8$) and $k\ge10$ (for $c_{10}$).  Rescaling $\sigma_3$, $\sigma_5$, $\sigma_7$ by nonzero rational
numbers does not change $c_8$ and $c_{10}$.

For integers $a,b\ge3$ odd let $M_{a,b}$ be the object of $\mathrm{MT}(\mathbb Z)$ whose fibre $\omega(M_{a,b})$
has a basis $e_0,e_a,e_{a+b}$ of $\mathbb G_m$-weights $0,a,a+b$, on which $\sigma_a e_0=e_a$,
$\sigma_be_a=e_{a+b}$, and $\sigma_ne_i=0$ for every other generator $\sigma_n$ and basis vector $e_i$; it exists by the argument of Remark~\ref{rem:60.1}, since $\mathfrak u$ is free.  Let
$M_{a,b}^{\mathrm{et}}$ be its $p$-adic \'etale realization; under \ref{item:(C1)} it is an object of
$\mathcal C_p$.  We say that $V\in\mathcal C_p$ is \emph{of type $(a+b,a,0)$} if it has a $\mathcal G$-stable flag
$0\subset V_1\subset V_2\subset V$ with $V_1\cong\mathbb Q_p(a+b)$, $V_2/V_1\cong\mathbb Q_p(a)$ and
$V/V_2\cong\mathbb Q_p(0)$, such that neither $V_2$ nor $V/V_1$ is split; and that a filtered Frobenius module
over $\mathbb Q_p$ is of type $(a+b,a,0)$ if it is $D_{\mathrm{cris}}$ of a crystalline representation of
$\mathcal G_p$ with such a flag.  We use the cases $(a,b)=(3,5)$, $(5,3)$ and $(3,7)$.

For $g\in U(\mathbb Q_p)$ and a word $w=\sigma_{a_1}\cdots\sigma_{a_r}$ in the generators, write $[w]g$ for the
coefficient of $w$ in $g$, viewed in the completed enveloping algebra of $\mathfrak u\otimes\mathbb Q_p$.

\begin{lemma}\label{lem:73.7}
Assume \ref{item:(Y1)} and \ref{item:(Y2)}.  Then for every prime $p$
\[
  -\tfrac15\varkappa_p=\tfrac12-c_8(u_p).
\]
More precisely, let $\sigma_3,\sigma_5$ be normalized as in \eqref{eq:61.8} and put
$A=\tau(p)^{-1}u_p\tau(p)$.  Then $[\sigma_3]A=\zeta_p^{\mathrm{De}}(3)$, $[\sigma_5]A=\zeta_p^{\mathrm{De}}(5)$ and
$-5\,[\sigma_5\sigma_3]A=\zeta_p^{\mathrm{De}}(3,5)$.
\end{lemma}

\begin{proof}
Since $F_p=\tau(p)^{-1}u_p$, the element $A$ is $F_pD_p^{-1}$, the element $A$ of \eqref{eq:61.6}.  Let $P\in U(\mathbb Q_p)$ be the element of Remark~\ref{rem:60.1}(b) (not the invariant $P(u)$ of this section), and let $a$, $b$, $z$ and $\mu$ be as in \eqref{eq:61.10}
and \eqref{eq:61.11}.  The element $P$ has coefficients $a$, $b$ at $\sigma_3$, $\sigma_5$, and
$D_pP^{-1}D_p^{-1}$ has $-p^{-3}a$, $-p^{-5}b$ (proof of Lemma~\ref{lem:61.1}); so
$[\sigma_3]A=(1-p^{-3})a$ and $[\sigma_5]A=(1-p^{-5})b$, and by the same proof $[\sigma_5\sigma_3]A=\mu$.  By
Proposition~\ref{prop:61.3}, $a=\zeta_p(3)$, $b=\zeta_p(5)$ and $z=ab+\tfrac15\zeta_p(3,5)$.  So
$[\sigma_n]A=\zeta_p^{\mathrm{De}}(n)$ for $n=3,5$ by \eqref{eq:58.1}, and
$-5\mu=(1-p^{-8})\zeta_p(3,5)+5(p^{-3}-p^{-8})\zeta_p(3)\zeta_p(5)=\zeta_p^{\mathrm{De}}(3,5)$ by \eqref{eq:73.2}.  By
\eqref{eq:58.2} these depth-one values are nonzero, so $\varkappa_p=-5\mu/([\sigma_3]A\,[\sigma_5]A)$.  For
$g\in U(\mathbb Q_p)$ with $\log g\equiv x_3\sigma_3+x_5\sigma_5+x_7\sigma_7+y_8[\sigma_3,\sigma_5]$ in degrees at most eight,
expanding $g=\exp(\log g)$ gives $[\sigma_3]g=x_3$, $[\sigma_5]g=x_5$ and $[\sigma_5\sigma_3]g=\tfrac12x_3x_5-y_8$, since by
Lemma~\ref{lem:73.1} the only words of degree eight in which $\sigma_3$ and $\sigma_5$ occur are $\sigma_3\sigma_5$ and
$\sigma_5\sigma_3$.  At $g=A$ this gives $-\tfrac15\varkappa_p=\tfrac12-c_8(A)$; and $c_8(A)=c_8(u_p)$, since conjugation by
$\tau(p)^{-1}$ multiplies $x_3$, $x_5$, $y_8$ by $p^{-3}$, $p^{-5}$, $p^{-8}$.  Finally $c_8$ and $\varkappa_p$ do not change
when $\sigma_3,\sigma_5$ are rescaled by nonzero rational numbers, so the first display holds for every choice of the
generators.
\end{proof}

\begin{theorem}\label{thm:73.8}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_{10}=T_{10}\cong\mathbb G_m^4$, acting by $\sigma_n\mapsto c_n\sigma_n$ \textup{(}$n=3,5,7,9$\textup{)}.  For
  $u\in U^\circ_{\le10}(E)$, $\Theta_u$ is the element $\sigma_n\mapsto x_n(u)\sigma_n$ of $T_{10}(E)$, and
  \[
    P(u)=\bigl(c_8(u)\,[\sigma_3,\sigma_5],\ c_{10}(u)\,[\sigma_3,\sigma_7]\bigr).
  \]
\item \textup{(Rigidity.)}  If $u,u'\in U^\circ_{\le10}(E)$ satisfy $x_n(u)=x_n(u')$ for $n=3,5,7,9$ and $P(u)=P(u')$,
  then $u=u'$.  The same holds in $U^\circ_{\le k}$ for every $k\le9$.
\item The field generated over $\Qbar$ by the coordinates of $u_p$ in degrees at most ten is generated
  over $\Qbar$ by the numbers $x_n(u_p)$, $n=3,5,7,9$, and $c_8(u_p)$, $c_{10}(u_p)$.  By \ref{item:(C2)} and Davidson's theorem
  \cite[Theorem~1.2(i)]{Dav26} \textup{(}part~(ii) of the theorem quoted in \S\ref{sec:58.2}, proved under the comparison
  results listed in \cite[\S1.1]{Dav26}\textup{)}, $u_p$ is $\Qbar$-generic in $U_{\le10}$ if and only if
  $c_8(u_p)$ and $c_{10}(u_p)$ are algebraically independent over $\Qbar(Z_p(3),Z_p(5),Z_p(7),Z_p(9))$.  If
  \ref{item:(Y1)} and \ref{item:(Y2)} hold, then
  $\zeta_p^{\mathrm{De}}(3,5)\in\Qbar(\zeta_p^{\mathrm{De}}(3),\zeta_p^{\mathrm{De}}(5))$ if and only if
  $c_8(u_p)\in\Qbar(Z_p(3),Z_p(5))$, and the same holds with Furusho's values $\zeta_p(3,5)$, $\zeta_p(3)$,
  $\zeta_p(5)$; and $\zeta_p(3,5)$ is transcendental over $\Qbar(\zeta_p(3),\zeta_p(5),\zeta_p(7))$ if and only if
  $c_8(u_p)$ is transcendental over $\Qbar(Z_p(3),Z_p(5),Z_p(7))$.
\item Let $p$ be odd and assume \ref{item:(C1)}.
  \begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Uniqueness.)}  Any two objects of $\mathcal C_p$ of type $(8,3,0)$ are isomorphic, and
    $M_{3,5}^{\mathrm{et}}$ is one of them.
  \item \textup{(The modulus.)}  A filtered Frobenius module $D$ of type $(8,3,0)$ has a basis $e_0,e_3,e_8$
    adapted to its Hodge grading, unique up to scaling each vector, in which its Frobenius $F$ satisfies
    \[
      Fe_8=p^{-8}e_8,\qquad Fe_3=p^{-3}(e_3+b\,e_8),\qquad Fe_0=e_0+a\,e_3+c\,e_8,
    \]
    with $ab\ne0$.  The number $h(D)=c/(ab)$ does not depend on the basis, and two such modules are isomorphic
    if and only if they have the same $h$.
  \item \textup{(The number.)}  The number $h_p=h\bigl(D_{\mathrm{cris}}(V|_{\mathcal G_p})\bigr)$, for $V\in\mathcal C_p$
    of type $(8,3,0)$, depends only on $p$, and
    \[
      h_p=\tfrac12-c_8(u_p).
    \]
  \item \textup{(The criterion.)}  Let $u\in U_{\le8}(\mathbb Q_p)$ with $x_3(u)x_5(u)\ne0$, and let $M_u$ be the
    image of the representation $\omega(M_{3,5})\otimes\mathbb Q_p$ under the functor of
    Theorem~\ref{thm:73.4}(a) for $u$ and $q=p$, viewed as a filtered Frobenius module by
    Theorem~\ref{thm:73.2}(c).  Then $M_u\cong D_{\mathrm{cris}}(V|_{\mathcal G_p})$ for some $V\in\mathcal C_p$ if
    and only if $c_8(u)=c_8(u_p)$, and such a $V$ is then of type $(8,3,0)$.
  \end{enumerate}
  The same four statements hold for type $(10,3,0)$, with $M_{3,7}$, $\mathbb Q_p(10)$, $\mathbb Q_p(3)$,
  $e_{10}$, $p^{-10}$, $U_{\le10}$, $x_3x_7$ and $c_{10}$ in place of $M_{3,5}$, $\mathbb Q_p(8)$, $\mathbb Q_p(3)$,
  $e_8$, $p^{-8}$, $U_{\le8}$, $x_3x_5$ and $c_8$; and for type $(8,5,0)$, with $M_{5,3}$, $\mathbb Q_p(5)$ and $e_5$ in place of $M_{3,5}$,
  $\mathbb Q_p(3)$ and $e_3$, with $Fe_5=p^{-5}(e_5+be_8)$, and with $\tfrac12+c_8$ in place of
  $\tfrac12-c_8$ in \textup{(3)}.  In particular the number of \textup{(3)} for type $(8,5,0)$ is $1-h_p$.
\item \textup{(The value.)}  Assume \ref{item:(Y1)} and \ref{item:(Y2)}.  Then
  \[
    -\tfrac15\varkappa_p=\tfrac12-c_8(u_p),\qquad\text{that is,}\qquad c_8(u_p)=\tfrac12+\tfrac15\varkappa_p .
  \]
  If moreover $p$ is odd and \ref{item:(C1)} holds, then $h_p=-\tfrac15\varkappa_p$, and the number of
  \textup{(d)(3)} for type $(8,5,0)$ is $1+\tfrac15\varkappa_p$.
  In Furusho's values, by \eqref{eq:58.1} and \eqref{eq:73.2},
  \[
    \varkappa_p=\frac{(1-p^{-8})\,\zeta_p(3,5)+5\,(p^{-3}-p^{-8})\,\zeta_p(3)\,\zeta_p(5)}
      {(1-p^{-3})(1-p^{-5})\,\zeta_p(3)\,\zeta_p(5)} .
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Lemma~\ref{lem:73.1}, $[\mathfrak u,\mathfrak u]_n=0$ for odd $n\le9$, so by
Theorem~\ref{thm:73.4}(g) $H_{10}=T_{10}$, and $\Theta_u(\sigma_n)=(\log u)_n=x_n\sigma_n$.  Then
$P_8(u)=\Theta_u^{-1}(y_8[\sigma_3,\sigma_5])=y_8[x_3^{-1}\sigma_3,x_5^{-1}\sigma_5]=c_8(u)[\sigma_3,\sigma_5]$, and
likewise in degree ten.

(b) The elements $\Theta_u$ and $\Theta_{u'}$ are the same element $(x_n)$ of the torus, and $P(u)=P(u')$; so
$u=\Psi(\Theta_u,P(u))=u'$ by Theorem~\ref{thm:73.4}(b).  For $k\le9$ the same argument applies, since
$H_k=T_k$ by Theorem~\ref{thm:73.4}(g).

(c) The coordinates of $u_p$ in degrees at most ten are $x_3,x_5,x_7,y_8,x_9,y_{10}$, and $y_8=c_8x_3x_5$,
$y_{10}=c_{10}x_3x_7$, with $x_3x_5x_7\ne0$ by \eqref{eq:73.1}; this gives the field.  By \ref{item:(C2)} each
$x_n(u_p)$ is a nonzero rational multiple of $Z_p(n)$, so by Davidson's theorem
$\trdeg_{\Qbar}\Qbar(x_3,x_5,x_7,x_9)=4$ at $u_p$.  Since $\dim U_{\le10}=6$, $u_p$ is $\Qbar$-generic if and only
if $c_8(u_p)$ and $c_{10}(u_p)$ are algebraically independent over $\Qbar(Z_p(3),Z_p(5),Z_p(7),Z_p(9))$.

Assume \ref{item:(Y1)} and \ref{item:(Y2)}.  By Lemma~\ref{lem:73.7},
$\varkappa_p=5\bigl(c_8(u_p)-\tfrac12\bigr)$, and $\zeta_p^{\mathrm{De}}(3,5)=\varkappa_p\,Z_p(3)Z_p(5)$ with
$Z_p(3)Z_p(5)\ne0$.  Hence for every subfield $K$ of $\Cp$ containing $\Qbar(Z_p(3),Z_p(5))$,
\[
  K\bigl(\zeta_p^{\mathrm{De}}(3,5)\bigr)=K(\varkappa_p)=K\bigl(c_8(u_p)\bigr).
\]
By \eqref{eq:58.1} and \eqref{eq:73.2}, $\zeta_p(n)=(1-p^{-n})^{-1}Z_p(n)$ and
$K(\zeta_p(3,5))=K(\zeta_p^{\mathrm{De}}(3,5))$ for the same $K$.  With $K=\Qbar(Z_p(3),Z_p(5))
=\Qbar(\zeta_p^{\mathrm{De}}(3),\zeta_p^{\mathrm{De}}(5))=\Qbar(\zeta_p(3),\zeta_p(5))$, an element generating
the same extension of $K$ as $c_8(u_p)$ lies in $K$ if and only if $c_8(u_p)$ does; this gives the second
assertion, in both normalizations.  With $K=\Qbar(Z_p(3),Z_p(5),Z_p(7))=\Qbar(\zeta_p(3),\zeta_p(5),\zeta_p(7))$,
$K(\zeta_p(3,5))=K(c_8(u_p))$, so one is transcendental over $K$ if and only if the other is.

(d)(1) Write $h^i(V)=\dim H^i(\mathcal G,V)$.  For $p$ odd and $n\ge1$,
\[
  h^1(\mathbb Q_p(n))=1\ \text{for $n$ odd},\qquad h^1(\mathbb Q_p(n))=0\ \text{for $n$ even},
\]
by a theorem of Soulé, in the form stated in \cite[Theorem~1]{Sha19}.  For $n\ge2$ it follows from
$h^0(\mathbb Q_p(n))=0$, from $h^2(\mathbb Q_p(n))=0$ \cite[Th\'eor\`eme~5, \S IV.3.2, p.~286]{Sou79}, as stated
with $\mathbb Q_p$-coefficients in \cite[p.~222]{Sha19}, and from Tate's global Euler characteristic formula
$h^0(V)-h^1(V)+h^2(V)=\dim V^{c=1}-\dim V$, $c$ a complex conjugation (\cite[Theorem~I.5.1, p.~67]{MilADT},
for finite modules, applied to $T/p^mT$ for a $\mathcal G$-stable lattice $T$ and passed to ranks), since $c$
acts on $\mathbb Q_p(n)$ by $(-1)^n$.

Let $V$ be of type $(8,3,0)$, with a basis $e_8\in V_1$, $e_3\in V_2$ lifting a basis of $V_2/V_1$, and
$e_0$ lifting a basis of $V/V_2$.  For $g\in\mathcal G$ write
\[
  ge_8=\chi^8(g)e_8,\qquad ge_3=\chi^3(g)e_3+B(g)e_8,\qquad ge_0=e_0+A(g)e_3+C(g)e_8 ,
\]
with continuous functions $A,B,C$.  Comparing $(gh)e_3=g(he_3)$ and $(gh)e_0=g(he_0)$ gives
$A(gh)=A(g)+\chi^3(g)A(h)$, $B(gh)=\chi^3(h)B(g)+\chi^8(g)B(h)$ and
\begin{equation}\label{eq:73.5}
  C(gh)=C(g)+\chi^8(g)C(h)+B(g)A(h).
\end{equation}
So $A$ is a $1$-cocycle with values in $\mathbb Q_p(3)$, and $b=\chi^{-3}B$, which satisfies
$b(gh)=b(g)+\chi^5(g)b(h)$, is a $1$-cocycle with values in $\mathbb Q_p(5)$.  The quotient $V/V_1$ is the
extension of $\mathbb Q_p(0)$ by $\mathbb Q_p(3)$ with class $[A]$, and $V_2(-3)$ the extension of $\mathbb Q_p(0)$
by $\mathbb Q_p(5)$ with class $[b]$; so non-splitting of $V/V_1$ and of $V_2$ says $[A]\ne0$ and $[b]\ne0$.

Let $V'$ be another object of type $(8,3,0)$, with cochains $A',B',C'$ in a basis $e'_8,e'_3,e'_0$ chosen in the
same way.  Since $h^1(\mathbb Q_p(3))=h^1(\mathbb Q_p(5))=1$, $[A']=s[A]$ and $[b']=t[b]$ with $s,t\in\mathbb Q_p^\times$.
In the basis $(st\,e'_8,\ s\,e'_3,\ e'_0)$ the cochains become $(A'/s,\ B'/t,\ C'/(st))$, so we may assume
$s=t=1$.  Replacing $e'_0$ by $e'_0+\mu e'_3$ changes $A'$ by the coboundary $\mu(\chi^3-1)$, and replacing
$e'_3$ by $e'_3+\mu'e'_8$ changes $b'$ by the coboundary $\mu'(\chi^5-1)$ and leaves $A'$ unchanged; so we may
assume $A'=A$ and $B'=B$ as functions.  Then, by \eqref{eq:73.5} for $V$ and for $V'$, $C'-C$ satisfies
$(C'-C)(gh)=(C'-C)(g)+\chi^8(g)(C'-C)(h)$: it is a $1$-cocycle with values in $\mathbb Q_p(8)$, hence a
coboundary $m(\chi^8-1)$, because $h^1(\mathbb Q_p(8))=0$.  Replacing $e'_0$ by $e'_0-me'_8$ makes $C'=C$.  So
$V'\cong V$.

The representation $M_{3,5}^{\mathrm{et}}$ is in $\mathcal C_p$ by \ref{item:(C1)}.  The flag
$\langle e_8\rangle\subset\langle e_8,e_3\rangle$ of $\omega(M_{3,5})$ is stable under $G_{\le8}$, hence its image is
stable under $\mathcal G$, and its graded pieces are the realizations $\mathbb Q_p(8)$, $\mathbb Q_p(3)$,
$\mathbb Q_p(0)$ of $\mathbb Q(8)$, $\mathbb Q(3)$, $\mathbb Q(0)$.  By \ref{item:(C1)} and the computation in (3) below,
$D_{\mathrm{cris}}(M_{3,5}^{\mathrm{et}}|_{\mathcal G_p})$ has $a=p^{-3}x_3(u_p)$ and $b=p^{-5}x_5(u_p)$, both nonzero by
\eqref{eq:73.1}.  By the splitting criterion in (2) below, whose proof uses only the shape of the Frobenius and of the Hodge filtration in the basis $e_0,e_3,e_8$, and not the type, neither two-step piece splits over $\mathcal G_p$,
so neither splits over $\mathcal G$, and $M_{3,5}^{\mathrm{et}}$ is of type $(8,3,0)$.

(d)(2) Let $D$ be of type $(8,3,0)$.  By Theorem~\ref{thm:73.2}(c), $D=V_0\oplus V_3\oplus V_8$ with lines
$V_j=W_{\ge j}D\cap\mathrm{Fil}^{-j}$, and $\mathrm{Fil}^{-m}=\bigoplus_{j\le m}V_j$; in a basis $e_j\in V_j$ the
Frobenius has the stated shape, with $p^{-3}$ factored out of $Fe_3$.  The lines $V_j$ are determined by $D$, so the
basis is unique up to rescaling $e_j\mapsto s_je_j$, which changes $(a,b,c)$ to
$(as_0/s_3,\ bs_3/s_8,\ cs_0/s_8)$; so $c/(ab)$ is invariant once $ab\ne0$.

\emph{$ab\ne0$.}  The quotient $D/\langle e_8\rangle$ has the basis $\bar e_0,\bar e_3$, with
$F\bar e_0=\bar e_0+a\bar e_3$ and $\mathrm{Fil}^0=\langle\bar e_0\rangle$.  A splitting of it as a filtered
Frobenius module is a Frobenius-stable line $\Lambda$ mapping onto the graded piece of weight $0$ with
$\mathrm{Fil}^0\Lambda=\Lambda$; then $\Lambda\subseteq\mathrm{Fil}^0=\langle\bar e_0\rangle$, so $\Lambda=\langle\bar e_0\rangle$
and $a=0$; conversely if $a=0$ this line splits it.  Since $D_{\mathrm{cris}}$ is an exact and fully faithful
functor, an extension of crystalline representations splits if and only if its image does.  So
non-splitting of $V/V_1$ gives $a\ne0$.  In the same way, on $\langle e_3,e_8\rangle$ with
$\mathrm{Fil}^{-3}=\langle e_3\rangle$, non-splitting of $V_2$ gives $b\ne0$.

\emph{Completeness.}  An isomorphism of filtered Frobenius modules between two modules of type $(8,3,0)$
preserves the generalized eigenspaces of the Frobenius, hence the filtrations $W_{\ge j}$, and the Hodge
filtrations, hence the lines $V_j$; so it is diagonal in adapted bases.  Such a diagonal map is an
isomorphism if and only if the two triples $(a,b,c)$ differ by a rescaling as above.  Since $ab\ne0$ one can
match $a$ and $b$ by a rescaling, and then $c$ matches if and only if the values of $h$ agree.

(d)(3) By (1) and (2), $h_p$ is well defined.  By \ref{item:(C1)},
$D_{\mathrm{cris}}(M_{3,5}^{\mathrm{et}}|_{\mathcal G_p})\cong(\omega(M_{3,5})\otimes\mathbb Q_p,F_p,\mathrm{Fil})$.  Let
$S_3$ and $S_5$ be the actions of $\sigma_3$ and $\sigma_5$ on $\omega(M_{3,5})$, so $S_3e_0=e_3$, $S_5e_3=e_8$ and
$S_3S_5e_0=0$; then $[S_3,S_5]e_0=-e_8$.  Elements of $\mathfrak u$ of degree at least nine act by zero, and so
does $\sigma_7$, so by \eqref{eq:73.4} $\log u_p$ acts by $N=x_3S_3+x_5S_5+y_8[S_3,S_5]$, with $N^3=0$, and
\[
  u_pe_0=e_0+x_3e_3+\bigl(\tfrac12x_3x_5-y_8\bigr)e_8,\qquad u_pe_3=e_3+x_5e_8 .
\]
With $F_p=\tau(p)^{-1}u_p$, which multiplies $e_j$ by $p^{-j}$ after $u_p$, this gives
$a=p^{-3}x_3$, $b=p^{-5}x_5$, $c=p^{-8}(\tfrac12x_3x_5-y_8)$, and
$h_p=c/(ab)=\tfrac12-y_8/(x_3x_5)=\tfrac12-c_8(u_p)$.

(d)(4) For $u$ as in (4), the same computation gives an object $M_u$ of $\mathcal M_{\mathbb Q_p}(p)$ with
$a=p^{-3}x_3(u)$, $b=p^{-5}x_5(u)$, $ab\ne0$, and $h(M_u)=\tfrac12-c_8(u)$.  If $c_8(u)=c_8(u_p)$, then
$M_u\cong D_{\mathrm{cris}}(M_{3,5}^{\mathrm{et}}|_{\mathcal G_p})$ by (2) and (3).  Conversely let
$M_u\cong D_{\mathrm{cris}}(V|_{\mathcal G_p})$ with $V\in\mathcal C_p$.  First, the subobjects of $M_u$ are
$0\subset\langle e_8\rangle\subset\langle e_3,e_8\rangle\subset M_u$.  Indeed, a subobject $S$ of $M_u$, with the
filtrations induced from $M_u$, is mixed Tate (its graded pieces $(S\cap W_{\ge j})/(S\cap W_{\ge j+1})$ are
subobjects of the rank-one graded pieces of $M_u$, or zero), so by the proof of Theorem~\ref{thm:73.2}(c)
$S=\bigoplus_j(S\cap W_{\ge j}\cap\mathrm{Fil}^{-j})$ is spanned by some of the vectors $e_0,e_3,e_8$; since
$a\ne0$ and $b\ne0$, the only Frobenius-stable such spans are the four listed.  Now apply $D_{\mathrm{cris}}$,
which is exact, to the $\mathcal G$-stable filtration of $V$ with graded pieces sums of $\mathbb Q_p(n)$.  This
gives a chain of subobjects of $M_u$ whose successive quotients are direct sums of rank-one objects.  Neither
$\langle e_3,e_8\rangle$ nor $M_u/\langle e_8\rangle$ is such a sum, since they are nonsplit ($b\ne0$, $a\ne0$), and
neither is $M_u$; so the chain contains $\langle e_8\rangle$ and $\langle e_3,e_8\rangle$.  The corresponding
$\mathcal G$-stable subspaces $V_1\subset V_2$ of $V$ have graded pieces of rank one, which are representations
$\mathbb Q_p(n)$ whose $D_{\mathrm{cris}}$ is $D_{\mathrm{cris}}(\mathbb Q_p(8))$, $D_{\mathrm{cris}}(\mathbb Q_p(3))$,
$D_{\mathrm{cris}}(\mathbb Q_p(0))$, hence are $\mathbb Q_p(8)$, $\mathbb Q_p(3)$, $\mathbb Q_p(0)$; and $V_2$ and $V/V_1$ do
not split, since they do not split over $\mathcal G_p$.  So $V$ is of type $(8,3,0)$, $V\cong M_{3,5}^{\mathrm{et}}$ by
(1), and $h(M_u)=h_p$ by (3), that is, $c_8(u)=c_8(u_p)$.

\emph{The other two types.}  For type $(10,3,0)$ the proof is the same, with $h^1(\mathbb Q_p(7))=1$ and
$h^1(\mathbb Q_p(10))=0$, the object $M_{3,7}$ ($\sigma_3e_0=e_3$, $\sigma_7e_3=e_{10}$), on which $\log u$ acts by
$x_3S_3+x_7S_7+y_{10}[S_3,S_7]$ (every other element of degree at most ten acts by zero), and $c_{10}$ in place
of $c_8$.  For type $(8,5,0)$ it is the same, with $h^1(\mathbb Q_p(5))=h^1(\mathbb Q_p(3))=1$ and
$h^1(\mathbb Q_p(8))=0$, and the object $M_{5,3}$ ($\sigma_5e_0=e_5$, $\sigma_3e_5=e_8$).  There
$[S_3,S_5]e_0=S_3S_5e_0=e_8$, so $\log u$ acts by $N=x_5S_5+x_3S_3+y_8[S_3,S_5]$ with
$u e_0=e_0+x_5e_5+(\tfrac12x_3x_5+y_8)e_8$ and $ue_5=e_5+x_3e_8$; hence $a=p^{-5}x_5$, $b=p^{-3}x_3$,
$c=p^{-8}(\tfrac12x_3x_5+y_8)$ and $h=\tfrac12+c_8(u)$.  At $u_p$ this is $1-h_p$, by (3).

(e) The first assertion is Lemma~\ref{lem:73.7}.  If $p$ is odd and \ref{item:(C1)} holds, then
$h_p=\tfrac12-c_8(u_p)$ by (d)(3), so $h_p=-\tfrac15\varkappa_p$; and $1-h_p$ is the number for type $(8,5,0)$ by the
last paragraph of (d), so that number is $1+\tfrac15\varkappa_p$.  The formula in Furusho's values is \eqref{eq:73.3} with
\eqref{eq:58.1} and \eqref{eq:73.2}.
\end{proof}

In Theorem~\ref{thm:73.8}(d)(1) and (3), the Hodge clause of \ref{item:(C1)} identifies the Hodge-adapted basis of
$D_{\mathrm{cris}}(M_{3,5}^{\mathrm{et}}|_{\mathcal G_p})$ with the basis $e_0,e_3,e_8$ of $\omega(M_{3,5})$.  The next
proposition describes all the filtrations that the Frobenius module allows.

\begin{proposition}\label{prop:73.9}
Assume \ref{item:(Y1)}.  Let $V=\omega(M_{3,5})\otimes\mathbb Q_p$, with the basis $e_0,e_3,e_8$ above, let $F$ be the
action of $F_p$ on $V$, put $W_{\ge j}V=\bigoplus_{i\ge j}\mathbb Q_pe_i$, and let
\[
  (a,b,c)=\bigl(p^{-3}x_3(u_p),\ p^{-5}x_5(u_p),\ p^{-8}(\tfrac12x_3(u_p)x_5(u_p)-y_8(u_p))\bigr),
\]
so that $Fe_0=e_0+ae_3+ce_8$, $Fe_3=p^{-3}(e_3+be_8)$ and $Fe_8=p^{-8}e_8$; by \eqref{eq:73.1}, $ab\ne0$.  For
$(s,t,r)\in\mathbb Q_p^3$ put $e'_0=e_0+se_3+te_8$, $e'_3=e_3+re_8$, $e'_8=e_8$, and let $\mathrm{Fil}_{s,t,r}$ be the
filtration with $\mathrm{Fil}^b_{s,t,r}=V$ for $b\le-8$, $\langle e'_0,e'_3\rangle$ for $-8<b\le-3$,
$\langle e'_0\rangle$ for $-3<b\le0$, and $0$ for $b>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\mathrm{Fil}$ is a filtration of $V$ for which $(V,F,\mathrm{Fil})$ is a mixed Tate weakly admissible module
  with the filtration $W_{\ge j}V$, then $\mathrm{Fil}=\mathrm{Fil}_{s,t,r}$ for a unique $(s,t,r)$.
\item Each $(V,F,\mathrm{Fil}_{s,t,r})$ is a mixed Tate weakly admissible module with the filtration $W_{\ge j}V$.
\item In the basis $e'_0,e'_3,e'_8$ the Frobenius $F$ has the shape of Theorem~\ref{thm:73.8}(d)(2), with
  \[
    a'=a-(1-p^{-3})s,\qquad b'=b-(1-p^{-5})r,\qquad c'=c+p^{-3}bs-(1-p^{-8})t-ra' .
  \]
  If $a'b'\ne0$, the module $(V,F,\mathrm{Fil}_{s,t,r})$ is of type $(8,3,0)$, with $h=c'/(a'b')$.
\item $h(V,F,\mathrm{Fil}_{0,t,0})=\tfrac12-c_8(u_p)-(1-p^{-8})t/(ab)$, which takes every value in $\mathbb Q_p$ as $t$
  runs through $\mathbb Q_p$.
\item Let $\gamma=\exp\bigl(s\sigma_3+r\sigma_5+(\tfrac12sr-t)[\sigma_3,\sigma_5]\bigr)\in U_{\le8}(\mathbb Q_p)$.  Then
  $\gamma e_j=e'_j$ for $j=0,3,8$, and $\gamma$ is an isomorphism from $(V,\gamma^{-1}F_p\gamma,\mathrm{Fil}_{0,0,0})$ onto
  $(V,F,\mathrm{Fil}_{s,t,r})$.
\item A unipotent operator on $V$ that commutes with $F$ is the identity.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By the proof of Theorem~\ref{thm:73.2}(c) (essential surjectivity), $V'_j=W_{\ge j}V\cap\mathrm{Fil}^{-j}$ is a line
mapping isomorphically onto $W_{\ge j}V/W_{\ge j+1}V$ for $j=0,3,8$, and $\mathrm{Fil}^{-m}=\bigoplus_{j\le m}V'_j$.  So
$V'_8=\langle e_8\rangle$; $V'_3\subseteq\langle e_3,e_8\rangle$ maps onto $\langle e_3,e_8\rangle/\langle e_8\rangle$, so
$V'_3=\langle e_3+re_8\rangle$ for a unique $r$; and $V'_0$ maps onto $V/\langle e_3,e_8\rangle$, so
$V'_0=\langle e_0+se_3+te_8\rangle$ for a unique $(s,t)$.  Hence $\mathrm{Fil}=\mathrm{Fil}_{s,t,r}$.

(iii) Since $e_0=e'_0-se_3-te_8$,
\[
  Fe'_0=Fe_0+sFe_3+tFe_8=e'_0+\bigl(a-(1-p^{-3})s\bigr)e_3+\bigl(c+p^{-3}bs-(1-p^{-8})t\bigr)e_8,
\]
and $e_3=e'_3-re_8$ gives $Fe'_0=e'_0+a'e'_3+c'e'_8$.  Likewise
$Fe'_3=p^{-3}e_3+p^{-3}be_8+p^{-8}re_8=p^{-3}\bigl(e'_3+(b-(1-p^{-5})r)e'_8\bigr)$, and $Fe'_8=p^{-8}e'_8$.

(ii) By (iii), the graded space $\bigoplus_j\mathbb Q_pe'_j$ (with $e'_j$ in degree $j$) and $F$ form an object of
$\mathcal M_{\mathbb Q_p}(p)$, whose filtration in Theorem~\ref{thm:73.2}(c) is $\mathrm{Fil}_{s,t,r}$ and whose
filtration $\bigoplus_{i\ge j}\mathbb Q_pe'_i$ is $W_{\ge j}V$.  So the assertion is Theorem~\ref{thm:73.2}(c).  The
last sentence of (iii) follows from (ii), from the last assertion of Theorem~\ref{thm:73.2}(c), and from the
splitting criterion and the definition of $h$ in Theorem~\ref{thm:73.8}(d)(2).

(iv) Put $s=r=0$ in (iii): $a'=a$, $b'=b$ and $c'=c-(1-p^{-8})t$, so $h=c/(ab)-(1-p^{-8})t/(ab)$, and
$c/(ab)=\tfrac12-c_8(u_p)$ as in the proof of Theorem~\ref{thm:73.8}(d)(3).  Since $ab\ne0$ and $1-p^{-8}\ne0$,
this is an affine function of $t$ with nonzero slope.

(v) With $S_3$, $S_5$ as in the proof of Theorem~\ref{thm:73.8}(d)(3), $[S_3,S_5]e_0=-e_8$, and
$N=sS_3+rS_5+(\tfrac12sr-t)[S_3,S_5]$ satisfies $Ne_0=se_3-(\tfrac12sr-t)e_8$, $Ne_3=re_8$, $N^2e_0=sre_8$ and
$N^3=0$.  So $\gamma e_0=e_0+se_3+te_8$, $\gamma e_3=e_3+re_8$ and $\gamma e_8=e_8$.  Hence $\gamma$ carries
$\mathrm{Fil}_{0,0,0}$ to $\mathrm{Fil}_{s,t,r}$, and it intertwines $\gamma^{-1}F_p\gamma$ with $F_p$.

(vi) $F$ has the three distinct eigenvalues $1$, $p^{-3}$ and $p^{-8}$, so an operator commuting with $F$ preserves
each eigenline, and a unipotent one is the identity.
\end{proof}

\subsection{Weight eleven}
\label{sec:73.5}

Let $k\ge11$ and $r\in\mathbb Q_p$.  Let $\Theta_r\in H^1_k(\mathbb Q_p)$ be the automorphism with
$\Theta_r(\sigma_{11})=\sigma_{11}+r\varepsilon_{11}$ and $\Theta_r(\sigma_n)=\sigma_n$ for $n\ne11$, and put
\[
  u^{(r)}=\Theta_r(u_p),\qquad F^{(r)}=\tau(p)^{-1}u^{(r)} .
\]
By Lemma~\ref{lem:73.1} write $(\log u_p)_{11}=x_{11}\sigma_{11}+v\,\varepsilon_{11}$ with $x_{11},v\in\mathbb Q_p$;
$x_{11}=x_{11}(u_p)\ne0$ by \eqref{eq:73.1}.  For $s\in\mathbb Q_p$ let $V_s$ be the graded
$\mathfrak u\otimes\mathbb Q_p$-module with basis $e_0,e_3,e_6,e_{11}$ of degrees $0,3,6,11$ on which
\[
  \sigma_3e_0=e_3,\qquad \sigma_3e_3=e_6,\qquad \sigma_5e_6=e_{11},\qquad \sigma_{11}e_0=s\,e_{11},
\]
and $\sigma_ne_i=0$ in all other cases; it is a representation of $G_{\le k}\otimes\mathbb Q_p$, since
$\mathfrak u$ is free, and we write $V_s^{\mathrm{et}}=\varrho_s\circ\rho_{\mathrm{et}}$, where $\varrho_s$ is this
representation.

\begin{theorem}\label{thm:73.10}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(\log u^{(r)})_n=(\log u_p)_n$ for every $n\le10$; $x_n(u^{(r)})=x_n(u_p)$ for every odd $n\le k$; and
  $(\log u^{(r)})_{11}=x_{11}\sigma_{11}+(v+rx_{11})\,\varepsilon_{11}$.
\item $P(u^{(r)})=P(u_p)$, so $\ker\mathrm{loc}_{u^{(r)}}=\ker\mathrm{loc}_{u_p}$ and the functors of
  Theorem~\ref{thm:73.4}(a) for $u^{(r)}$ and for $u_p$, on representations of $G_{\le k}\otimes\mathbb Q_p$,
  have the same essential image in $\mathcal M_{\mathbb Q_p}(p)$.  Assume \ref{item:(C1)}.  Then for every
  representation $(V,\varrho)$ of $G_{\le k}\otimes\mathbb Q_p$, the filtered Frobenius module
  $(V,\varrho(F^{(r)}),\mathrm{Fil})$ is $D_{\mathrm{cris}}$ of the restriction to $\mathcal G_p$ of the object
  $(\varrho\circ\Theta_r)\circ\rho_{\mathrm{et}}$ of $\mathcal C_p$.
\item For $r_0=-v/x_{11}$, the point $u^{(r_0)}$ lies on the hypersurface of $U_{\le k}$ on which the coefficient of
  $\varepsilon_{11}$ in $(\log u)_{11}$ vanishes, which is defined over $\mathbb Q$.  So $u^{(r_0)}$ is not
  $\Qbar$-generic in $U_{\le k}$, for any $k\ge11$.
\item $\Theta_r\in H_k(\mathbb Q)$ if and only if $r\in\mathbb Q$; for $r\in\mathbb Q$ the coordinates of $u^{(r)}$ are those of
  $u_p$ with respect to the generators $\sigma_{11}-r\varepsilon_{11}$ and $\sigma_n$, $n\ne11$.  Moreover:
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item $\varepsilon_{11}e_0=e_{11}$ in $V_s$, and $V_s$ with its action composed with $\Theta_r$ is $V_{s+r}$;
  \item $V_s\cong V_{s'}$ as graded $\mathfrak u\otimes\mathbb Q_p$-modules only if $s=s'$;
  \item $V_s$ is isomorphic to $M\otimes\mathbb Q_p$ for an object $M$ of $\mathrm{MT}(\mathbb Z)$ if and only if
    $s\in\mathbb Q$;
  \item under \ref{item:(C1)}, every $V_s^{\mathrm{et}}$ is an object of $\mathcal C_p$, and the module that the
    point $u^{(r)}$ attaches to $V_s$ by \textup{(ii)} is $D_{\mathrm{cris}}(V_{s+r}^{\mathrm{et}}|_{\mathcal G_p})$;
  \item under \ref{item:(C1)}, the representations $V_s^{\mathrm{et}}|_{\mathcal G_p}$, $s\in\mathbb Q_p$, and hence the
    representations $V_s^{\mathrm{et}}$, are pairwise non-isomorphic.
  \end{enumerate}
  A change of the generator $\sigma_{11}$ to $\alpha\sigma_{11}+\beta\varepsilon_{11}$ with $\alpha\in\mathbb Q^\times$ and
  $\beta\in\mathbb Q$ replaces $s$ by $\alpha s+\beta$, so the subset $\mathbb Q\subset\mathbb Q_p$ of the parameters
  in \textup{(c)} does not depend on that choice.
\item For $k\le10$, every $u\in U^\circ_{\le k}(\mathbb Q_p)$ with $x_n(u)=x_n(u_p)$ for all odd $n\le k$ and
  $P(u)=P(u_p)$ is equal to $u_p$.  For every $k\ge11$, write $\Theta_{u_p}=\eta\,t$ with $\eta\in H^1_k(\mathbb Q_p)$ and
  $t\in T_k(\mathbb Q_p)$, and put $u^{\mathrm{diag}}=\eta^{-1}(u_p)$.  Then $u^{\mathrm{diag}}$ has the depth-one coordinates
  and the invariant $P$ of $u_p$, $(\log u^{\mathrm{diag}})_n=x_n(u_p)\sigma_n$ for every odd $n\le k$, and
  \[
    \trdeg_{\Qbar}\Qbar(u^{\mathrm{diag}})\le\dim T_k+\dim Q_k=\dim U_{\le k}-\dim H^1_k .
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $\Theta_r$ is the identity on the Lie subalgebra generated by the $\sigma_n$ with $n\ne11$, which contains
$\mathfrak u_n$ for every $n\le10$ and contains $\varepsilon_{11}$.  Since $(\log u^{(r)})_n=\Theta_r((\log u_p)_n)$,
the components of degree at most ten are unchanged, and
$(\log u^{(r)})_{11}=x_{11}(\sigma_{11}+r\varepsilon_{11})+v\varepsilon_{11}$.  Since $\Theta_r$ induces the identity
modulo $[\mathfrak u_{\le k},\mathfrak u_{\le k}]$, every $x_n$ is unchanged.

(ii) $P(\Theta_r(u_p))=P(u_p)$ by the equivariance in Theorem~\ref{thm:73.4}(b), and the rest of the first
sentence is Theorem~\ref{thm:73.4}(d).  The automorphism $\Theta_r$ is graded, so it commutes with the
action of $\tau(\mathbb G_m)$ on $\mathfrak u_{\le k}$ and extends to an automorphism of
$G_{\le k}\otimes\mathbb Q_p=\mathbb G_m\ltimes U_{\le k}$ that is the identity on $\mathbb G_m$.  Hence
$\varrho(F^{(r)})=\varrho(\tau(p)^{-1}\Theta_r(u_p))=(\varrho\circ\Theta_r)(F_p)$.  The grading of $V$ by the
weights of $\mathbb G_m$ is the same for $\varrho\circ\Theta_r$ as for $\varrho$, so the filtration $\mathrm{Fil}$ is
the same.  Now apply \ref{item:(C1)} to the representation $\varrho\circ\Theta_r$ of $G\otimes\mathbb Q_p$ (through
$G\to G_{\le k}$).

(iii) By (i), $(\log u^{(r_0)})_{11}=x_{11}\sigma_{11}$.  The coefficient of $\varepsilon_{11}$ in $(\log u)_{11}$, in the
basis $(\sigma_{11},\varepsilon_{11})$ of $\mathfrak u_{11}$, is a polynomial function on $U_{\le k}$ with rational
coefficients, and it is not identically zero (it is $1$ at $\exp\varepsilon_{11}$).  A $\Qbar$-generic point lies on
no proper closed subvariety defined over $\mathbb Q$.

(iv) The coefficient of $\varepsilon_{11}$ in $\Theta_r(\sigma_{11})$ is $r$, so $\Theta_r$ is defined over $\mathbb Q$ if
and only if $r\in\mathbb Q$.  The coordinates of $\Theta_r(u_p)$ in the basis built on the $\sigma_n$ are those of
$u_p$ in the basis built on the $\Theta_r^{-1}(\sigma_n)$, and $\Theta_r^{-1}(\sigma_{11})=\sigma_{11}-r\varepsilon_{11}$.

(a) As an operator, $\varepsilon_{11}=\sigma_3\sigma_3\sigma_5-2\sigma_3\sigma_5\sigma_3+\sigma_5\sigma_3\sigma_3$.  On $e_0$
the first two terms vanish, because $\sigma_5e_0=0$ and $\sigma_5e_3=0$, and the last gives
$\sigma_5\sigma_3\sigma_3e_0=\sigma_5e_6=e_{11}$.  So $(\sigma_{11}+r\varepsilon_{11})e_0=(s+r)e_{11}$, while
$\Theta_r$ fixes the other generators; this is $V_{s+r}$.

(b) A graded isomorphism $V_s\to V_{s'}$ sends $e_0$ to $\lambda e_0$ for some $\lambda\ne0$, hence, commuting with
$\sigma_3$ and $\sigma_5$, sends $e_3$, $e_6$ and $e_{11}=\sigma_5\sigma_3\sigma_3e_0$ to $\lambda$ times
themselves; applying it to $\sigma_{11}e_0=se_{11}$ gives $s\lambda=s'\lambda$, so $s=s'$.

(c) By Tannakian duality the objects of $\mathrm{MT}(\mathbb Z)$ are the finite-dimensional graded
$\mathfrak u$-modules over $\mathbb Q$ (Remark~\ref{rem:60.1}).  If $s\in\mathbb Q$, the formulas define
$V_s$ over $\mathbb Q$.  Conversely, if $V_s\cong M\otimes\mathbb Q_p$ for a graded $\mathfrak u$-module $M$ over
$\mathbb Q$, take $m_0$ spanning the line $M_0$; then $m_3=\sigma_3m_0$, $m_6=\sigma_3m_3$ and $m_{11}=\sigma_5m_6$
are nonzero, $m_{11}$ spans $M_{11}$, and $\sigma_{11}m_0=s''m_{11}$ with $s''\in\mathbb Q$.  So
$M\otimes\mathbb Q_p\cong V_{s''}$, and $s=s''$ by (b).

(d) The $V_s^{\mathrm{et}}$ are objects of $\mathcal C_p$ by \ref{item:(C1)}, and by (ii) and (a) the module attached to
$V_s$ by $u^{(r)}$ is $D_{\mathrm{cris}}$ of the restriction of $(\varrho_s\circ\Theta_r)\circ\rho_{\mathrm{et}}
=\varrho_{s+r}\circ\rho_{\mathrm{et}}=V_{s+r}^{\mathrm{et}}$.

(e) By \eqref{eq:73.1} and Theorem~\ref{thm:73.4}(a), $\mathrm{loc}_{u_p}$ is surjective, so pulling back along
it is fully faithful.  By \ref{item:(C1)} and Theorems~\ref{thm:73.2}(a), (c) and~\ref{thm:73.4}(a),
$D_{\mathrm{cris}}(V_s^{\mathrm{et}}|_{\mathcal G_p})$ corresponds to the pull-back of $V_s$ along $\mathrm{loc}_{u_p}$.  For
$s\ne s'$ the modules $V_s$ and $V_{s'}$ are not isomorphic by (b), so their pull-backs are not isomorphic, so the
filtered Frobenius modules are not isomorphic, and since $D_{\mathrm{cris}}$ is fully faithful the representations
$V_s^{\mathrm{et}}|_{\mathcal G_p}$ and $V_{s'}^{\mathrm{et}}|_{\mathcal G_p}$ are not isomorphic.

For the last sentence, $(\alpha\sigma_{11}+\beta\varepsilon_{11})e_0=(\alpha s+\beta)e_{11}$ by (a).

(v) For $k\le10$, $H_k=T_k$ by Theorem~\ref{thm:73.4}(g), so $\Theta_u=\Theta_{u_p}$ is the torus element with
entries $x_n(u_p)$, and $u=\Psi(\Theta_u,P(u))=u_p$ by Theorem~\ref{thm:73.4}(b).  For $k\ge11$, by
Theorem~\ref{thm:73.4}(b) and (g), $\Theta_{\eta^{-1}(u_p)}=\eta^{-1}\Theta_{u_p}=t$ and $P$ is unchanged; $x_n$ is
unchanged because $\eta\in H^1_k$; $(\log u^{\mathrm{diag}})_n=t(\sigma_n)=x_n(u_p)\sigma_n$ for odd $n$; and
$\Qbar(u^{\mathrm{diag}})=\Qbar(t,P(u_p))$ by Theorem~\ref{thm:73.4}(e), which has transcendence degree at most
$\dim T_k+\dim Q_k$.
\end{proof}

\subsection{The real Frobenius and a rational point}
\label{sec:73.6}

Let $F_\infty\in G(\mathbb C)$ be the real Frobenius of $\mathrm{MT}(\mathbb Z)$, carried to the fibre functor
$\omega$ by the comparison isomorphism \cite[Remark~3.6]{Fur07}; it is an involution \cite[2.11]{DG05}, and it
acts on the graded piece of Tate weight $n$ by $(-1)^n$, so
$F_\infty=\tau(-1)u_\infty$ with $u_\infty\in U(\mathbb C)$ \cite[Remark~3.6]{Fur07}, \cite[\S2.10]{Bro14sv}.  For
odd $n\ge3$, $x_n(u_\infty)$ is a nonzero rational multiple of $\zeta(n)$: up to sign and the normalization of
$\sigma_n$ it is Brown's single-valued zeta value $\zeta_{\mathrm{sv}}(n)=2\zeta(n)$, the single-valued map being
defined by the real Frobenius \cite[Definitions~3.1 and~3.3, and p.~2]{Bro14sv}, or
\cite[(3.5) and the proof of Proposition~3.8]{Fur07}, and it is nonzero because the
components of $\log(F_\infty\tau(-1))$ in odd degrees generate $\mathfrak u\otimes\mathbb C$ freely
\cite[Remark~3.6]{Fur07} (these components are the $-(\log u_\infty)_n$, since
$F_\infty\tau(-1)=\tau(-1)u_\infty\tau(-1)^{-1}$); in particular $u_\infty$ satisfies \textup{(NV)}.  Let
\[
  u'=\exp\Bigl(\sum_{n\ \mathrm{odd},\ 3\le n\le k}\sigma_n\Bigr)\in U_{\le k}(\mathbb Q),\qquad F'=\tau(p)^{-1}u' .
\]

\begin{proposition}\label{prop:73.11}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P(u')=0$ and $P(u_\infty)=0$.
\item For $u\in U^\circ_{\le k}(E)$: $u\in H_k(E)\cdot u'$ if and only if $P(u)=0$, if and only if $(\log u)_n=0$ for
  every even $n\le k$.
\item Let $k=8$ or $9$.  Then $u_p\in H_k(\mathbb Q_p)\cdot u'$ if and only if $c_8(u_p)=0$.  If
  \ref{item:(Y1)} and \ref{item:(Y2)} hold, these are also equivalent to $\varkappa_p=-\tfrac52$, and to
  \[
    \zeta_p^{\mathrm{De}}(3,5)-\zeta_p^{\mathrm{De}}(5,3)=-6\,\zeta_p^{\mathrm{De}}(3)\,\zeta_p^{\mathrm{De}}(5).
  \]
\item For $u''\in U^\circ_{\le8}(\mathbb Q)$: $u_p\in H_8(\mathbb Q_p)\cdot u''$ if and only if $c_8(u_p)=c_8(u'')$.  Every
  rational number is $c_8(u'')$ for some $u''\in U^\circ_{\le8}(\mathbb Q)$.  So $u_p$ lies in the $H_8(\mathbb Q_p)$-orbit
  of no point of $U^\circ_{\le8}(\mathbb Q)$ if and only if $c_8(u_p)\notin\mathbb Q$.
\item Let $p$ be odd and assume \ref{item:(C1)}, \ref{item:(Y1)} and \ref{item:(Y2)}.  The filtered Frobenius module
  $M_{u'}=(\omega(M_{3,5})\otimes\mathbb Q_p,\ F',\ \mathrm{Fil})$ of Theorem~\ref{thm:73.8}(d)(4) is isomorphic to
  $D_{\mathrm{cris}}(V|_{\mathcal G_p})$ for an object $V$ of $\mathcal C_p$ \textup{(}necessarily of type $(8,3,0)$\textup{)}
  if and only if $\varkappa_p=-\tfrac52$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $(\log u')_n=\sigma_n$ for odd $n$ and $0$ for even $n$, so $\Theta_{u'}=1$ and $P(u')=0$.  Since
$\tau(-1)^2=1$, $F_\infty^2=1$ reads $(\tau(-1)u_\infty\tau(-1)^{-1})\,u_\infty=1$, that is
$\exp\bigl(\sum_n(-1)^n(\log u_\infty)_n\bigr)=\exp(-\log u_\infty)$; as $\log$ is injective on $U_{\le k}(\mathbb C)$,
$(\log u_\infty)_n=0$ for every even $n$.  So $P(u_\infty)=0$.

(b) The first equivalence is Theorem~\ref{thm:73.4}(c), since $P(u')=0$.  For the second,
$P(u)=0$ if and only if $\Theta_u^{-1}((\log u)_n)=0$ for every even $n\le k$, if and only if $(\log u)_n=0$ for
these $n$.

(c) For $k=8,9$, $H_k=T_k$, $Q_k=\mathfrak u_8$ and $P(u)=c_8(u)[\sigma_3,\sigma_5]$, by the computation of
Theorem~\ref{thm:73.8}(a); so the first equivalence follows from (b).  Under \ref{item:(Y1)} and
\ref{item:(Y2)}, Theorem~\ref{thm:73.8}(e) gives $c_8(u_p)=\tfrac12+\tfrac15\varkappa_p$, so $c_8(u_p)=0$ if and only if
$\varkappa_p=-\tfrac52$.  For the
last condition we use the stuffle relation
\[
  \zeta_p^{\mathrm{De}}(3,5)+\zeta_p^{\mathrm{De}}(5,3)=\zeta_p^{\mathrm{De}}(3)\,\zeta_p^{\mathrm{De}}(5).
\]
It follows from the stuffle relation $\zeta_p(3,5)+\zeta_p(5,3)+\zeta_p(8)=\zeta_p(3)\zeta_p(5)$ for Furusho's
values \cite[Theorem~7.1 and Corollary~7.2]{BF06}; from $\zeta_p(8)=0$, which holds because, by
\eqref{eq:58.1}, $\zeta_p(8)$ is a multiple of $L_p(8,\omega^{-7})$, and the Kubota--Leopoldt function of an
odd character vanishes (as recalled after Proposition~\ref{prop:62.14}); and from
\cite[Example~2.10(2)]{Fur07} (with $\zeta_p(2m)=0$ as above and $\zeta_p(1)=0$, \cite[Note~2.6]{Fur07}), which
gives \eqref{eq:73.2} and
$\zeta_p^{\mathrm{De}}(5,3)=(1-p^{-8})\zeta_p(5,3)+(7p^{-8}-6p^{-3}-p^{-5})\zeta_p(3)\zeta_p(5)$: adding,
the coefficient of $\zeta_p(3)\zeta_p(5)$ is $(1-p^{-8})+5p^{-3}-5p^{-8}+7p^{-8}-6p^{-3}-p^{-5}=(1-p^{-3})(1-p^{-5})$.
Hence
\[
  \frac{\zeta_p^{\mathrm{De}}(3,5)-\zeta_p^{\mathrm{De}}(5,3)}{\zeta_p^{\mathrm{De}}(3)\,\zeta_p^{\mathrm{De}}(5)}=2\varkappa_p-1,
\]
which is $-6$ if and only if $\varkappa_p=-\tfrac52$.

(d) For $k=8$, $P(u)=c_8(u)[\sigma_3,\sigma_5]$, so the first statement is Theorem~\ref{thm:73.4}(c).  For
$c\in\mathbb Q$ the point $u''=\exp(\sigma_3+\sigma_5+\sigma_7+c[\sigma_3,\sigma_5])$ lies in $U^\circ_{\le8}(\mathbb Q)$ and
has $c_8(u'')=c$.

(e) Apply Theorem~\ref{thm:73.8}(d)(4) to the image of $u'$ in $U_{\le8}(\mathbb Q_p)$, for which $x_3=x_5=1$ and
$c_8(u')=0$, and then (c).
\end{proof}

\begin{remark}\label{rem:73.12}
At the real place the corresponding identity holds.  By \cite[p.~2 and Theorem~1.1]{Bro14sv},
$\zeta_{\mathrm{sv}}(3)=2\zeta(3)$, $\zeta_{\mathrm{sv}}(5)=2\zeta(5)$, $\zeta_{\mathrm{sv}}(5,3)=14\zeta(3)\zeta(5)$, and the
single-valued values satisfy the relations of the motivic multiple zeta values together with
$\zeta_{\mathrm{sv}}(2)=0$ (in particular the double shuffle relations, \cite[p.~2]{Bro14sv}), so that $\zeta_{\mathrm{sv}}(8)=0$ and the stuffle relation gives
$\zeta_{\mathrm{sv}}(3,5)=\zeta_{\mathrm{sv}}(3)\zeta_{\mathrm{sv}}(5)-\zeta_{\mathrm{sv}}(5,3)=-10\zeta(3)\zeta(5)$.  Hence
\[
  \zeta_{\mathrm{sv}}(3,5)-\zeta_{\mathrm{sv}}(5,3)=-24\,\zeta(3)\zeta(5)=-6\,\zeta_{\mathrm{sv}}(3)\,\zeta_{\mathrm{sv}}(5),
\]
and $\zeta_{\mathrm{sv}}(3,5)/(\zeta_{\mathrm{sv}}(3)\zeta_{\mathrm{sv}}(5))=-\tfrac52$.  The last condition of
Proposition~\ref{prop:73.11}(c) is this identity with Deligne's $p$-adic values in place of the
single-valued ones.
\end{remark}

\begin{remark}\label{rem:73.13}
\emph{A computation.}  The numbers $\zeta_p^{\mathrm{De}}(3)$, $\zeta_p^{\mathrm{De}}(5)$ and
$\zeta_p^{\mathrm{De}}(3,5)$ were computed for $p=5,7,11,13$: in depth one from \eqref{eq:58.1} and
Washington's formula for $L_p(n,\omega^{1-n})$ \cite[(1)]{KW21} (see also
\cite[Theorem~5.11]{Was97}), and in depth two from the
identities of Proposition~\ref{prop:62.1}, for several values of $m$, by exact $p$-adic linear algebra;
two computations from different sets of identities agree to $37$, $31$, $25$ and $24$ $p$-adic digits
respectively.  Their leading digits give
\[
  v_p(\varkappa_p)=2,\ 0,\ 0,\ 1\qquad\text{and}\qquad v_p(2\varkappa_p+5)=1,\ 0,\ 0,\ 0\qquad(p=5,\ 7,\ 11,\ 13),
\]
with $\varkappa_7\equiv3\pmod7$ and $\varkappa_{11}\equiv6\pmod{11}$.  So $\varkappa_p\ne-\tfrac52$ for these four
primes (for $p=5$ and $p=13$ already $v_p(\varkappa_p)\ne v_p(-\tfrac52)$ shows it).  By Proposition~\ref{prop:73.11}(c) and~(e), if
\ref{item:(Y1)} and \ref{item:(Y2)} hold, then for these primes $u_p\notin H_8(\mathbb Q_p)\cdot u'$, and, under
\ref{item:(C1)}, the module $M_{u'}$ is not $D_{\mathrm{cris}}$ of the restriction of an object of $\mathcal C_p$.  This
is the result of a computation, not a proof; the programs are in the ancillary files of this paper.
\end{remark}

\part{Sums of motives}\label{part:XII}

\section{Sums of motives: a dimension count and an exchange theorem}
\label{sec:74}

\noindent\textbf{Notation for this part.}  In this section and the next, $k_0=\Qbar$, and
$\iota\colon k_0\hookrightarrow\Cp$ is the fixed embedding; we identify $k_0$ with $\iota(k_0)$
where no confusion can arise.  For a subfield $K\subset\Cp$ we write $\overline K$ for its
algebraic closure in $\Cp$.  All transcendence degrees are over $k_0$ unless a subscript says
otherwise.  The \emph{decomposition group} $\fD_\iota\subset\Gal(\Qbar/\Q)$ is the set of $\sigma$
for which there is a continuous automorphism $\tilde\sigma$ of $\Cp$ with
$\tilde\sigma\circ\iota=\iota\circ\sigma$; then $\tilde\sigma$ is unique, it is an isometry, it
fixes $\Qp$, and $\sigma\mapsto\tilde\sigma|_{\overline{\Q}_p}$ identifies $\fD_\iota$ with
$\Gal(\overline{\Q}_p/\Qp)$.  In this part $\sigma$ always denotes an element of $\fD_\iota$.
Two subfields $K,K'\subset\Cp$ containing an algebraically closed field $\Bbbk$, both of
finite transcendence degree over $\Bbbk$, are \emph{free over $\Bbbk$} if
$\trdeg_{\Bbbk}(KK')=\trdeg_{\Bbbk}K+\trdeg_{\Bbbk}K'$; their \emph{defect} is
\[
  \operatorname{def}(K;K')=\trdeg_{\Bbbk}K+\trdeg_{\Bbbk}K'-\trdeg_{\Bbbk}(KK')\ \ge0 .
\]

\emph{Groups and comparison points.}  For the motives $M$ considered in these two sections
(abelian varieties over $k_0$ with potential good reduction at the place of $\iota$, the
$1$-motives over them, the mixed Tate extensions $Z_n$ recalled in
\S\ref{sec:74.2}, and finite direct sums of these) we use the following data: the group
$G_M$ of $M$ in the common frames, a connected linear algebraic group; the connected special
group $H_M\subset G_{M,k_0}$, the identity component of the Zariski closure of the group
generated by the Frobenius of the reduction, transported into $G_M$ by the frames, which
contains the weight; and the normalized comparison point $x_M\in G_M(\Cp)$, for which the
reading of a special class $s$ is $x_M^{-1}(s)$.  For abelian varieties these are the data of
Part~\ref{part:V}.  Put
\[
  X_M=H_M\backslash G_{M,k_0},\qquad t(M)=\dim X_M,\qquad K_M=k_0([x_M]),
\]
where $[x_M]\in X_M(\Cp)$ is the image of $x_M$ and $K_M$ is the residue field of that point,
that is, the field generated over $k_0$ by all readings.  Since $G_M$ is connected, $X_M$ is
irreducible and $\trdeg K_M\le t(M)$.  We say that \emph{$M$ is generic} if $[x_M]$ is a
generic point of $X_M$ over $k_0$, that is, if $\trdeg K_M=t(M)$.

\subsection{The count for a direct sum}
\label{sec:74.1}

Let $M=M_1\oplus M_2$ with $G_M$ connected, and write $G_i=G_{M_i}$, $H_i=H_{M_i}$,
$X_i=X_{M_i}$, $K_i=K_{M_i}$.  The fibre functors give a closed embedding
$G_M\subset G_1\times G_2$ whose two projections are onto, and the comparison is functorial for
the projections $M\to M_i$, so $x_M$ maps to $(x_{M_1},x_{M_2})$.  Put
$\mathcal N_1=\{g\in G_1:(g,1)\in G_M\}$ and define $\mathcal N_2$ likewise.  These are normal
subgroups, and Goursat's lemma gives
\[
  Q:=G_1/\mathcal N_1\cong G_2/\mathcal N_2,\qquad G_M=G_1\times_Q G_2 .
\]
A representation of $G_M$ factors through both projections exactly when it is trivial on
$\mathcal N_1\times1$ and on $1\times\mathcal N_2$, that is, when it factors through $Q$; so
$\Rep(Q)=\langle M_1\rangle\cap\langle M_2\rangle$.

\medskip\noindent\textbf{Hypothesis (S).}  $H_M\subset(H_1\times H_2)\cap G_M$, and both
projections $H_M\to H_i$ are onto.

\medskip
For special groups defined as identity components of Zariski closures of the groups generated
by a Frobenius element, (S) holds, since the identity component of the Zariski closure of a
cyclic group maps onto that of its image.  Under (S) the images of $H_M$, $H_1$ and $H_2$ in $Q$
coincide; call this common image $H_Q$.  Put
\[
  t_Q=\dim Q-\dim H_Q,\qquad
  \varepsilon=\dim\bigl((H_1\times H_2)\cap G_M\bigr)-\dim H_M\ \ge0 ,
\]
the number of shared periods and the \emph{special excess}.

\begin{proposition}\label{prop:74.1}
Under \textup{(S)}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $t(M)=t(M_1)+t(M_2)-t_Q+\varepsilon$.
\item The image $Y$ of $X_M\to X_1\times X_2$ is the fibre product
  $X_1\times_{H_Q\backslash Q}X_2$.  It is irreducible of dimension $t(M_1)+t(M_2)-t_Q$.
\item $K_1K_2\subset K_M$ and $K_Q\subset K_1\cap K_2$, where $K_Q$ is the residue field of the
  image of $x_M$ in $H_Q\backslash Q$.  If $M$ is generic, then
  $\trdeg K_1K_2=t(M_1)+t(M_2)-t_Q$ and $\trdeg_{K_1K_2}K_M=\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\dim G_M=\dim G_1+\dim G_2-\dim Q$.  The group $(H_1\times H_2)\cap G_M=H_1\times_QH_2$ is
the fibre product of two surjections onto $H_Q$, so its dimension is
$\dim H_1+\dim H_2-\dim H_Q$.  Subtract, and add $\varepsilon$.

(b) Let $(H_1g_1,H_2g_2)$ be a pair with $H_Q\bar g_1=H_Q\bar g_2$ in $H_Q\backslash Q$.  Then
$\bar g_2=\bar h\bar g_1$ for some $\bar h\in H_Q$.  Lift $\bar h$ to $h_1\in H_1$, which is
possible since $H_1\to H_Q$ is onto.  Then $(h_1g_1,g_2)\in G_M$, and it maps to the given pair.
The converse inclusion is clear.  So $Y$ is the image of the connected group $G_M$, hence
irreducible.  Two elements of $G_M$ have the same image in $X_1\times X_2$ exactly when they
differ on the left by an element of $(H_1\times H_2)\cap G_M$, so
$\dim Y=\dim G_M-\dim(H_1\times_QH_2)$, which is $t(M_1)+t(M_2)-t_Q$ by the computation in (a).

(c) The first inclusion is the functoriality of the comparison for the projections
$M\to M_i$: the image of $[x_M]$ in $X_1\times X_2$ is $([x_{M_1}],[x_{M_2}])$, whose residue
field is $K_1K_2$.  The second holds because the image of $x_M$ in $H_Q\backslash Q$ is the image
of $[x_{M_i}]$ under $X_i\to H_Q\backslash Q$, for $i=1,2$.  If $M$ is generic, then $[x_M]$ is a generic point of $X_M$, so its image is
a generic point of $Y$, since a dominant $k_0$-morphism of irreducible varieties sends generic
points to generic points.  Hence $\trdeg K_1K_2=\dim Y$, and the last equality is (a) minus (b).
The fibres of $X_M\to Y$ are of the form $H_M\backslash(H_1\times_QH_2)$, of dimension
$\varepsilon$, so $\trdeg_{K_1K_2}K_M\le\varepsilon$ holds for every point, with equality when
$M$ is generic.
\end{proof}

\begin{corollary}\label{cor:74.2}
Assume \textup{(S)} and that $M_1$ and $M_2$ are generic.  The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\trdeg K_1K_2=t(M_1)+t(M_2)-t_Q$;
\item $\trdeg_{\overline{K_1}}(\overline{K_1}K_2)=t(M_2)-t_Q$;
\item $\trdeg_{\overline{K_2}}(\overline{K_2}K_1)=t(M_1)-t_Q$.
\end{enumerate}
$M$ is generic if and only if \textup{(i)} holds and $\trdeg_{K_1K_2}K_M=\varepsilon$.  When
$t_Q=0$ and $\varepsilon=0$, $M$ is generic if and only if $K_1$ and $K_2$ are free over
$k_0$.
\end{corollary}

\begin{proof}
$\trdeg K_1K_2=\trdeg K_1+\trdeg_{\overline{K_1}}(\overline{K_1}K_2)$ and
$\trdeg K_1=t(M_1)$, which gives (i)$\Leftrightarrow$(ii); (iii) is the same with the indices
exchanged.  By Proposition~\ref{prop:74.1}(a), $t(M)=\bigl(t(M_1)+t(M_2)-t_Q\bigr)+
\varepsilon$, while $\trdeg K_M=\trdeg K_1K_2+\trdeg_{K_1K_2}K_M$ with
$\trdeg K_1K_2\le t(M_1)+t(M_2)-t_Q$ (it is the residue field of a point of $Y$) and
$\trdeg_{K_1K_2}K_M\le\varepsilon$ (proof of Proposition~\ref{prop:74.1}(c)).  So
$\trdeg K_M=t(M)$ exactly when both bounds are equalities.  The last sentence is the case
$t_Q=\varepsilon=0$.
\end{proof}

\begin{example}\label{ex:74.3}
The special excess and the shared periods both occur.  In each case the groups are those of
Lemma~\ref{lem:75.5} and Remark~\ref{rem:75.6}, and the special groups are computed by
Lemma~\ref{lem:75.1}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Isogenous reductions.}  Let $E,E'$ be elliptic curves over $k_0$ without complex
  multiplication, not isogenous, with good ordinary reductions that are isogenous, and let
  $M=h^1(E)\oplus h^1(E')$.  Then $G_M=\GL_2\times_{\det}\GL_2$ has dimension~$7$; $H_1$ and
  $H_2$ are maximal tori; $Q=\Gm$ is the determinant quotient and $H_Q=Q$, so $t_Q=0$.  The
  Frobenius of $E$ and that of $E'$ have the same eigenvalues $\alpha,\beta$, so $H_M$ is the
  torus $\{(\mathrm{diag}(s,t),\mathrm{diag}(s,t))\}$ up to conjugation, of dimension~$2$,
  while $(H_1\times H_2)\cap G_M=\{(\mathrm{diag}(s_1,t_1),\mathrm{diag}(s_2,t_2)):s_1t_1=s_2t_2\}$
  has dimension~$3$.  So $\varepsilon=1$ and $t(M)=7-2=5$, while $t(M_1)+t(M_2)=4$.
\item \emph{A shared CM factor.}  Let $E'$ have complex multiplication by an imaginary
  quadratic field $K$ in which $p$ is inert, and let $E_1,E_2$ be elliptic curves without
  complex multiplication, not isogenous to each other, all three with good supersingular
  reduction.  Let $M_i=h^1(E'\times E_i)$ and $M=M_1\oplus M_2$, so that
  $\langle M\rangle=\langle h^1(E'\times E_1\times E_2)\rangle$.  Then
  $G_M=\{(t,g_1,g_2)\in T_K\times\GL_2\times\GL_2:\Nm t=\det g_1=\det g_2\}$ has dimension~$8$,
  where $T_K=\mathrm{Res}_{K/\Q}\Gm$, and $G_i=\{(t,g)\in T_K\times\GL_2:\Nm t=\det g\}$ has
  dimension~$5$.  Here $\mathcal N_1=\{(1,g):\det g=1\}$, $Q\cong T_K$ has dimension~$2$, and
  $H_M$, $H_1$, $H_2$ are the scalars, of dimension~$1$, with image $H_Q=\Gm\subset T_K$.  So
  $t_Q=1$; and $(H_1\times H_2)\cap G_M$ consists of pairs of scalars with equal $T_K$-component,
  so $\varepsilon=0$.  Hence $t(M_i)=4$ and $t(M)=8-1=7=4+4-1$, not the sum~$8$.
\end{enumerate}
\end{example}

\begin{proof}
(1) $G_M$ is given by Lemma~\ref{lem:75.5} with $r=2$.  By
Lemma~\ref{lem:75.1}(b) each $H_i$ is a maximal torus of $\GL_2$.  The determinant map
identifies $Q$ with $\Gm$, and it is onto on each maximal torus, so $H_Q=Q$.  The special fibres
are isogenous over a finite field over which they and an isogeny are defined, so their Frobenius
endomorphisms there have the same characteristic polynomial \cite[Theorem~1(c), p.~139]{Tat66}, and after conjugation
the Frobenius of $M$ is
$(\mathrm{diag}(\alpha,\beta),\mathrm{diag}(\alpha,\beta))$ in a common frame; by
Lemma~\ref{lem:75.1}(b) the integers $(a,b)$ with $\alpha^a\beta^b=1$ are $(0,0)$ only,
so the Zariski closure of the powers of this element is the two-dimensional torus displayed.
The remaining dimensions are read off.

(2) The Hodge group of $E'\times E_1\times E_2$ is contained in
$U_K\times\SL_2\times\SL_2$, where $U_K=\ker(\Nm\colon T_K\to\Gm)$ is the Hodge group of $E'$,
and it projects onto $\SL_2\times\SL_2$ (Lemma~\ref{lem:75.5}) and onto $U_K$.  Its Lie
algebra $\mathfrak g$ therefore satisfies: $[\mathfrak g,\mathfrak g]$ lies in
$0\oplus\mathfrak{sl}_2\oplus\mathfrak{sl}_2$, because $\Lie U_K$ is abelian, and projects onto
$[\mathfrak{sl}_2^2,\mathfrak{sl}_2^2]=\mathfrak{sl}_2^2$; so $\mathfrak g\supset
0\oplus\mathfrak{sl}_2^2$, and since $\mathfrak g$ projects onto $\Lie U_K$, $\mathfrak g$ is
everything.  Multiplying by the homotheties (Lemma~\ref{lem:75.5}, step~4) gives $G_M$, and
the same argument with one $\SL_2$ gives $G_i$.  The kernel of $G_1\to T_K$ is $\SL_2$, which is
$\mathcal N_1$.  All three reductions are supersingular, so by Lemma~\ref{lem:75.1}(a) a
common power of the Frobenius is a scalar $p^n$, $n\ge1$, on each $H^1$; the Zariski closure of
its powers is the group of scalars, which is $H_M$, $H_1$ and $H_2$.  The scalars of
$T_K\times\GL_2$ map onto the scalar subtorus $\Gm\subset T_K$, which is $H_Q$.  A pair of
scalars $(\lambda_1,\lambda_2)\in H_1\times H_2$ lies in $G_M$ exactly when its two
$T_K$-components agree, that is, $\lambda_1=\lambda_2$; so $(H_1\times H_2)\cap G_M=H_M$.
\end{proof}

\subsection{Depth-one mixed Tate summands}
\label{sec:74.2}

For an odd integer $n\ge3$ let $Z_n$ be the nonsplit extension of $\Q(0)$ by $\Q(n)$ in the category
of mixed Tate motives over $\Z$ ($\mathrm{Ext}^1$ over $\Z$ being one-dimensional for odd $n\ge3$),
whose $p$-adic period is, up to a nonzero rational factor, the $p$-adic zeta value
$\zeta_p(n)\in\Qp$ of Coleman and Furusho \cite[Definition~2.17, Theorem~2.25]{Fur04}; by Coleman's
formula $\zeta_p(n)=p^n(p^n-1)^{-1}L_p(n,\omega^{1-n})$ \cite[Examples~2.19, (2.3)]{Fur04}, with $L_p$ the
Kubota--Leopoldt function and $\omega$ the Teichm\"uller character, while the Frobenius-normalized value is
$p^nL_p(n,\omega^{1-n})$ \cite[p.~24]{Jar18}, \cite[Example~2.10(1)]{Fur07}; the factors are nonzero because
$p^n\ne1$; and for a finite set $J$
of odd integers $\ge3$ put $Z_J=\bigoplus_{n\in J}Z_n$.  Then $G_{Z_J}=\Gm\ltimes\Ga^J$, where
$\Gm$ acts on the $n$-th coordinate through the weight of $\Q(n)$: the motivic Galois group of mixed
Tate motives over $\Z$ is $\Gm\ltimes G_{\mathcal U}$, with $\Lie G_{\mathcal U}$ free on one generator
$\sigma_{2m+1}$ in each degree $-2m-1$, $m\ge1$ \cite{DG05}, \cite[\S1.1]{Bro12}; $G_{\mathcal U}$ acts on
$Z_J$ through $\Hom(\Q(0),\bigoplus_{n\in J}\Q(n))$, hence through its abelianization, on which
$\sigma_n$ acts nontrivially on the nonsplit $Z_n$ and trivially on $Z_{n'}$, $n'\ne n$, for weight reasons;
so its image is $\Ga^J$, and the Frobenius acts on $\Q(a)$
by $p^{-a}$; and since $p$ is not a root of unity the Zariski closure of its powers on
$\bigoplus_a\Q(a)$ is the weight torus, so $H_{Z_J}=\Gm$ and $t(Z_J)=|J|$.
Moreover $\zeta_p(n)\notin\Qbar$ for every odd $n\ge3$, in particular $\zeta_p(3)\notin\Qbar$: by
Davidson's theorem \cite[Theorem~1.2(i)]{Dav26}, proved under the comparison results of
\cite[Section~1.1]{Dav26}, which come from the proofs of \cite{OAI26a}, the numbers
$L_p(n,\omega^{1-n})$, $n$ odd, $n\ge3$, are algebraically independent over $\Qbar$, so each of them is
transcendental, and $\zeta_p(n)$ is the nonzero rational multiple $p^n(p^n-1)^{-1}L_p(n,\omega^{1-n})$ of
$L_p(n,\omega^{1-n})$.

\begin{lemma}\label{lem:74.4}
Let $M$ be a $1$-motive over $k_0$, or a direct sum of $1$-motives and of $h^1$ of abelian
varieties, and let $J$ be a finite set of odd integers $\ge3$.  For the sum $M\oplus Z_J$ the
common quotient $Q$ is a quotient of the weight torus $\Gm$, possibly trivial, and $t_Q=0$,
$\varepsilon=0$, and
\[
  t(M\oplus Z_J)=t(M)+|J| .
\]
\end{lemma}

\begin{proof}
$\Rep(Q)=\langle M\rangle\cap\langle Z_J\rangle$ consists of mixed Tate objects.  A nonsplit
object of $\langle Z_J\rangle$ contains a nonsplit extension of some $\Q(a)$ by $\Q(a+n)$ with
$n\ge3$.  In $\Rep(G_M)$ such an extension is given by a nonzero homomorphism, equivariant for the
reductive quotient of $G_M$, from the abelianized unipotent radical of $G_M$ to
$\Hom(\Q(a),\Q(a+n))=\Q(n)$: an extension on which the unipotent radical acts trivially is a
representation of the reductive quotient, and it splits.  The unipotent radical of the group of a
$1$-motive, or of a sum of $1$-motives and of $h^1$ of abelian varieties, has weights $-1$ and $-2$
only: it acts trivially on the pure graded pieces, which are semisimple representations, being
polarizable, so its Lie algebra lies in $\bigoplus_iW_{-1}\End(M_i)$, the $M_i$ being the summands,
each with weights in $\{0,-1,-2\}$ (compare \cite[Introduction and Proposition~3.4]{Jos14}), while $\Q(n)$ has weight $-2n\le-6$.  So there is no such homomorphism, and $\Rep(Q)$
is generated by Tate objects $\Q(a)$; hence $Q$ is a quotient of the weight torus.  The Frobenius
torus $H_{Z_J}=\Gm$ maps onto the weight torus, so $H_Q=Q$ and $t_Q=0$.  Finally, either $Q$ is
nontrivial and $H_{Z_J}$ maps onto $Q$ with finite kernel, or $Q$ is trivial; in the second case
$\langle M\rangle$ contains no nontrivial Tate object, so $M$ has weight $0$ only, its Frobenius
has finite order, and $H_M=1$.  In either case
$\dim\bigl((H_M\times H_{Z_J})\cap G_{M\oplus Z_J}\bigr)=\dim H_M+\dim\ker(H_{Z_J}\to Q)$, and
this equals $\dim H_{M\oplus Z_J}$, because $H_{M\oplus Z_J}$ maps onto $H_M$ by (S) and, when
$Q$ is trivial, onto $H_{Z_J}$ as well.  So $\varepsilon=0$, and
Proposition~\ref{prop:74.1}(a) gives the formula.
\end{proof}

\subsection{The exchange theorem}
\label{sec:74.3}

The following theorem is the argument of the proof of Theorem~\ref{thm:27.5} in
Section~\ref{sec:33}, the exponential predimension method of
\cite{Ax71,Hru93,Zil05,Kir10}, written for an arbitrary family in place of the exponential one
and an arbitrary field in place of the field of the gamma values.  Fix an algebraically closed
subfield $\Bbbk\subset\Cp$.

\begin{lemma}\label{lem:74.5}
Let $A,B\supset\Bbbk$ be algebraically closed subfields of $\Cp$ of finite transcendence degree
over $\Bbbk$.  Then $\trdeg_{\Bbbk}(AB)+\trdeg_{\Bbbk}(A\cap B)\le\trdeg_{\Bbbk}A+\trdeg_{\Bbbk}B$.
\end{lemma}

\begin{proof}
Extend a transcendence basis $T_0$ of $A\cap B$ over $\Bbbk$ to transcendence bases
$T_A\supset T_0$ of $A$ and $T_B\supset T_0$ of $B$.  Then $AB$ is algebraic over
$\Bbbk(T_A\cup T_B)$, and $|T_A\cup T_B|\le|T_A|+|T_B|-|T_0|$.
\end{proof}

\begin{definition}\label{def:74.6}
A \emph{predimension family over $\Bbbk$} consists of:
\begin{itemize}
\item a lattice $\mathcal L$ of one of two kinds: (B) the finite subsets of a set $I$; or (V)
  the finite-dimensional $\Q$-subspaces of a $\Q$-vector space.  We write $\vee$, $\wedge$, $0$,
  and call $a_1,\dots,a_r$ \emph{independent} if $a_j\wedge(a_1\vee\dots\vee a_{j-1})=0$ for
  each $j$;
\item a \emph{modular} rank $\rank\colon\mathcal L\to\Z_{\ge0}$, with $\rank(0)=0$ and
  $\rank(a\vee b)+\rank(a\wedge b)=\rank(a)+\rank(b)$;
\item for each $a\in\mathcal L$ an algebraically closed subfield $K(a)\subset\Cp$ containing
  $\Bbbk$, of finite transcendence degree over $\Bbbk$, with $K(0)=\Bbbk$, $K(a)\subset K(b)$ for
  $a\le b$, and $K(a\vee b)=\overline{K(a)K(b)}$;
\item the \emph{predimension inequality}: $\operatorname{def}(a):=\trdeg_{\Bbbk}K(a)-\rank(a)\ge0$ for
  every $a$.
\end{itemize}
The family is \emph{exact} if $\operatorname{def}\equiv0$.  A \emph{symmetry group} of the family
is a group $\Sigma$ acting on $\mathcal L$ by lattice automorphisms that preserve $\rank$,
together with field automorphisms $\tilde\gamma$ of $\Cp$, $\gamma\in\Sigma$, such that
$\tilde\gamma(\Bbbk)=\Bbbk$ and $K(\gamma a)=\tilde\gamma(K(a))$.
\end{definition}

\begin{theorem}\label{thm:74.7}
Let $(\mathcal L,\rank,K)$ be a predimension family over $\Bbbk$ with symmetry group $\Sigma$.
Let $\mathbb L\subset\Cp$ be any algebraically closed field containing $\Bbbk$ with
$n:=\trdeg_{\Bbbk}\mathbb L<\infty$.  Put
\[
  \Phi_{\mathbb L}(a)=\trdeg_{\Bbbk}\bigl(K(a)\mathbb L\bigr)-\rank(a),\qquad
  \Sigma_{\mathbb L}=\{\gamma\in\Sigma:\tilde\gamma(\mathbb L)=\mathbb L\}.
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\operatorname{def}(a)\le\Phi_{\mathbb L}(a)\le\operatorname{def}(a)+n$, and
  $\Phi_{\mathbb L}(0)=n$.  In the exact case
  $\Phi_{\mathbb L}(a)=n-\operatorname{def}(K(a);\mathbb L)$.
\item $\Phi_{\mathbb L}$ is submodular:
  $\Phi_{\mathbb L}(a\vee b)+\Phi_{\mathbb L}(a\wedge b)\le\Phi_{\mathbb L}(a)+\Phi_{\mathbb L}(b)$.
\item There is a least element $W_{\mathbb L}$ of $\mathcal L$ at which $\Phi_{\mathbb L}$ takes
  its minimum.  For every $a$, $\Phi_{\mathbb L}(a)\ge\Phi_{\mathbb L}(a\wedge W_{\mathbb L})$.
  In particular
  \[
    a\wedge W_{\mathbb L}=0\ \Longrightarrow\ \trdeg_{\Bbbk}\bigl(K(a)\mathbb L\bigr)\ge\rank(a)+n,
  \]
  and in the exact case $K(a)$ and $\mathbb L$ are then free over $\Bbbk$.
\item $W_{\mathbb L}$ is fixed by $\Sigma_{\mathbb L}$.
\item If $a$ has $r$ independent conjugates $\gamma_1a,\dots,\gamma_ra$ with
  $\gamma_i\in\Sigma_{\mathbb L}$, then $\Phi_{\mathbb L}(a)\ge n-\lfloor n/r\rfloor$.  In
  particular $r>n$ gives $\Phi_{\mathbb L}(a)\ge n$, and in the exact case $K(a)$ is then free
  from $\mathbb L$.
\item \textup{(Deletion.)}  In case (B), for every subset $I'\subset I$ there is
  $\mathcal E\subset I'$ with $|\mathcal E|\le n$ such that $\Phi_{\mathbb L}(J)\ge n$ for every
  finite $J\subset I'\smallsetminus\mathcal E$.  In case (V), the same holds for the span of any
  prescribed basis $\mathcal B$: at most $n$ vectors of $\mathcal B$ need to be deleted.
\item \textup{($n=1$, exact.)}  Either $\mathbb L$ is free from every $K(a)$, or there is a least
  $W_{\mathbb L}\ne0$ with $\mathbb L\subset K(a)\Longleftrightarrow a\ge W_{\mathbb L}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) $K(a)\subset K(a)\mathbb L$ gives $\Phi_{\mathbb L}\ge\operatorname{def}$, and
$\trdeg(K(a)\mathbb L)\le\trdeg K(a)+n$ gives the upper bound; $K(0)=\Bbbk$ gives
$\Phi_{\mathbb L}(0)=n$.  In the exact case $\trdeg K(a)=\rank(a)$, and the identity is the
definition of the defect.

(b) Put $A=\overline{K(a)\mathbb L}$ and $B=\overline{K(b)\mathbb L}$.  Then
$\overline{AB}=\overline{K(a\vee b)\mathbb L}$, because $K(a\vee b)=\overline{K(a)K(b)}$, and
$A\cap B\supset K(a\wedge b)\mathbb L$ by monotonicity.  Lemma~\ref{lem:74.5} gives
$\trdeg K(a\vee b)\mathbb L+\trdeg K(a\wedge b)\mathbb L\le\trdeg K(a)\mathbb L+
\trdeg K(b)\mathbb L$.  Subtract the modular identity for $\rank$.

(c) By (a), $\Phi_{\mathbb L}$ takes integer values in $[0,\infty)$, so it has a minimum $\nu$,
and $\nu\le n$.  If $a$ and $b$ are minimizers, (b) gives
$\Phi_{\mathbb L}(a\wedge b)\le2\nu-\Phi_{\mathbb L}(a\vee b)\le\nu$, so $a\wedge b$ is a
minimizer.  Take a minimizer $W_{\mathbb L}$ of least height (cardinality, or dimension).  For any
minimizer $b$, $W_{\mathbb L}\wedge b$ is a minimizer below $W_{\mathbb L}$ of no larger height, so
$W_{\mathbb L}\wedge b=W_{\mathbb L}$, that is, $W_{\mathbb L}\le b$.  For arbitrary $a$, (b) with
$b=W_{\mathbb L}$ and $\Phi_{\mathbb L}(a\vee W_{\mathbb L})\ge\nu$ gives
$\Phi_{\mathbb L}(a\wedge W_{\mathbb L})\le\Phi_{\mathbb L}(a)$.  If $a\wedge W_{\mathbb L}=0$ this
reads $\Phi_{\mathbb L}(a)\ge n$.  In the exact case $\Phi_{\mathbb L}(a)=
n-\operatorname{def}(K(a);\mathbb L)$, so the defect is $0$.

(d) For $\gamma\in\Sigma_{\mathbb L}$, $K(\gamma a)\mathbb L=\tilde\gamma(K(a)\mathbb L)$ and
$\rank(\gamma a)=\rank(a)$, and $\tilde\gamma$ preserves transcendence degree over $\Bbbk$ since
$\tilde\gamma(\Bbbk)=\Bbbk$.  So $\Phi_{\mathbb L}(\gamma a)=\Phi_{\mathbb L}(a)$.  A lattice
automorphism of either kind preserves height, so $\gamma W_{\mathbb L}$ is a minimizer of least
height, and $\gamma W_{\mathbb L}=W_{\mathbb L}$ by uniqueness.

(e) Put $b_j=\gamma_ja$.  By (b) and independence,
$\Phi_{\mathbb L}(b_1\vee\dots\vee b_j)+n\le\Phi_{\mathbb L}(b_1\vee\dots\vee b_{j-1})+
\Phi_{\mathbb L}(b_j)$, since the meet is $0$ and $\Phi_{\mathbb L}(0)=n$.  By the computation in
(d), $\Phi_{\mathbb L}(b_j)=\Phi_{\mathbb L}(a)$.  Induction gives
$0\le\Phi_{\mathbb L}(b_1\vee\dots\vee b_r)\le r\,\Phi_{\mathbb L}(a)-(r-1)n$.  So
$\Phi_{\mathbb L}(a)\ge n-n/r$, and $\Phi_{\mathbb L}(a)$ is an integer.

(f) Minimize $\Phi_{\mathbb L}$ over the finite subsets of $I'$, which form a sublattice.  If the
minimum $\nu'$ is $<n$, its least minimizer $J'$ is nonempty, since $\Phi_{\mathbb L}(\emptyset)=n$.
Delete one element $i_1\in J'$.  A finite $J\subset I'\smallsetminus\{i_1\}$ with
$\Phi_{\mathbb L}(J)=\nu'$ would be a minimizer in $I'$ not containing $J'$, which (c) forbids.  So
the minimum over $I'\smallsetminus\{i_1\}$ is $\ge\nu'+1$.  After at most $n-\nu'\le n$ deletions
the minimum is $n$.  In case (V) the least minimizer is a nonzero subspace; choose a vector of
$\mathcal B$ whose coordinate functional is nonzero on it and delete that vector.  No subspace of
the remaining span contains the least minimizer; continue in the same way.

(g) Here $\Phi_{\mathbb L}$ takes values in $\{0,1\}$, and $\Phi_{\mathbb L}(a)=0$ if and only if
$\trdeg K(a)\mathbb L=\trdeg K(a)$, if and only if $\mathbb L\subset K(a)$, as $K(a)$ is
algebraically closed.  If the minimum is $1$, $\mathbb L$ is free from every $K(a)$.  If it is
$0$, the minimizers are exactly the $a$ with $\mathbb L\subset K(a)$; every minimizer is
$\ge W_{\mathbb L}$ by (c); and $a\ge W_{\mathbb L}$ gives $K(a)\supset K(W_{\mathbb L})\supset
\mathbb L$.
\end{proof}

\section{Elliptic curves and \texorpdfstring{$p$}{p}-adic numbers fixed by a decomposition group}
\label{sec:75}

\subsection{Readings, genericity and a measure}
\label{sec:75.1}

Let $A$ be an abelian variety over $k_0$ with potential good reduction at the place of $\iota$.
Choose a number field $F_A\subset k_0$ over which $A$ has a model with good reduction at the
place $v$ induced by $\iota$; let $K_v$ be the completion, $\cO_v$ its ring of integers,
$\kappa_v$ its residue field, $W=W(\kappa_v)$, and let $C$ be the special fibre.  For $n\ge1$ the
comparison of Berthelot and Ogus \cite[(2.5)]{BO83} is an isomorphism
\[
  \sigma_\cris\colon H^*_\dR(A^n_{K_v}/K_v)\xrightarrow{\ \sim\ }H^*_\cris(C^n/W)\otimes_WK_v ,
\]
with no condition on the ramification of $K_v$.  A \emph{special class} is an algebraic cycle
class on a power $C^n$, for instance the class of the graph of an endomorphism of $C$; its
\emph{reading} is the vector $\sigma_\cris^{-1}(s)$ of $H^*_\dR(A^n_{K_v}/K_v)$, and its
coordinates in a basis of $H^*_\dR(A^n_{F_A}/F_A)$ lie in $K_v$.  In the frames of Part~\ref{part:V} the
reading of $s$ is $x_A^{-1}(s)$, and $K_A=k_0([x_A])$ is the field generated over $k_0$ by the
coordinates of all readings.

We use two hypotheses on $A$.  The first is the genericity of \S\ref{sec:74}; the second is
a measure.
\begin{itemize}
\item[$(\mathrm{Gen})_A$] The point $[x_A]$ is a generic point of $X_A$ over $k_0$; equivalently,
  $\trdeg K_A=t(A)$.
\item[$(\mathrm{Meas})_A$] For a fixed finite list $\mathbf r=\mathbf r(x_A)$ of readings of $A$,
  where $\mathbf r(g)$ denotes the corresponding coordinates of $g^{-1}(s)$ for $g\in G_A$, and
  for every pair of integers $D,e\ge1$ there are $C_1,C_2>0$, depending on $A$, the list, its
  frames, $D$ and $e$, such that
  \[
    -\log|P(\mathbf r)|_p\le C_1(1+\log\beta)^{C_2}
  \]
  for every polynomial $P$ of degree at most $D$ whose coefficients are algebraic integers in a
  number field of degree at most $e$ and of house at most $\beta$, $\beta\ge2$, and whose
  composite with $g\mapsto\mathbf r(g)$ is not identically zero on $G_A$.
\end{itemize}
Here the house of an algebraic integer is the largest absolute value of its conjugates, and
the house of a polynomial is the largest house of its coefficients.  $(\mathrm{Meas})_A$ for a
list implies that $\mathbf r$ is a generic point over $k_0$ of the Zariski closure of
$\{\mathbf r(g):g\in G_A\}$: a polynomial over $k_0$ that is not zero on that set has, after
multiplication by a nonzero integer, integral coefficients in some number field, and the bound
then forbids $P(\mathbf r)=0$.

\begin{lemma}\label{lem:75.1}
Let $E$ be an elliptic curve over $k_0$ with potential good reduction at the place of $\iota$, with
reduction $C$ over a finite field $\F_q$ over which $C$ and all its geometric endomorphisms are
defined, and let $\pi$ be the Frobenius endomorphism of $C$ over $\F_q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $C$ is supersingular, then $\pi^2=q$ in $\End(C)$, and $H_E$ is the group of scalars.
\item If $C$ is ordinary, the eigenvalues $\alpha,\beta$ of $\pi$ satisfy $\alpha^a\beta^b=1$ for
  integers $a,b$ only if $a=b=0$, and $H_E$ is a maximal torus.
\end{enumerate}
In both cases $H_E$ contains the scalars.  If $E$ has no complex multiplication, then
$G_E=\GL_2$ and $t(E)=3$ in case \textup{(a)}, $t(E)=2$ in case \textup{(b)}.  If $E$ has complex
multiplication by $K$ and $C$ is ordinary, then $H_E=G_{E,k_0}$, so $t(E)=0$ and $K_E=k_0$.
\end{lemma}

\begin{proof}
(a) $\End^0(C)$ is a quaternion algebra over $\Q$ \cite[Theorem~13.18]{Sut22} (Deuring \cite{Deu41}),
whose centre is $\Q$.  Since
$\pi$ commutes with every endomorphism defined over $\F_q$, it lies in the centre, so
$\pi\in\Q$; it is integral over $\Z$, so $\pi\in\Z$, and comparing degrees,
$\deg\pi=q$ and $\deg[\pi]=\pi^2$, gives $\pi^2=q=p^n$ with $n\ge1$.  The Zariski closure of the powers of $\pi$ therefore has the
group of scalars as identity component.
(b) Here $\alpha\beta=q$, $|\alpha|=|\beta|=q^{1/2}$ in $\C$, and, since $p\nmid\alpha+\beta$,
by \cite[Theorem~13.3]{Sut22}, exactly one of $\alpha,\beta$ is a unit at a place above $p$ of $\Q(\alpha)$.  If
$\alpha^a\beta^b=1$, taking absolute values gives $b=-a$, so $(\alpha/\beta)^a=1$; but
$\alpha/\beta$ has nonzero valuation at that place, so it is not a root of unity, and $a=0$.
Hence $\pi$ is semisimple with distinct eigenvalues, and the powers of
$\mathrm{diag}(\alpha,\beta)$ are Zariski dense in the diagonal torus, which is a maximal torus
containing the scalars.
If $E$ has no complex multiplication, $G_E=\GL_2$ by Lemma~\ref{lem:75.5} with $r=1$, so
$t(E)=4-1$ or $4-2$.  If $E$ has complex multiplication by $K$, then $G_E=\mathrm{Res}_{K/\Q}\Gm$ is
a torus of dimension $2$ (Remark~\ref{rem:75.6}); in the ordinary case $H_E$ is a
two-dimensional subtorus of $G_{E,k_0}$ by (b), so $H_E=G_{E,k_0}$, $X_E$ is a point, and
$K_E=k_0$.
\end{proof}

\subsection{Transport by the decomposition group}
\label{sec:75.2}

For an abelian variety $A$ over $k_0$ and $\sigma\in\Gal(\Qbar/\Q)$ put
$A^\sigma=A\times_{k_0,\sigma}k_0$.

\begin{lemma}\label{lem:75.2}
Let $A$ be an abelian variety over $k_0$ with potential good reduction at the place of $\iota$, and
let $\sigma\in\fD_\iota$.  Then $A^\sigma$ has potential good reduction at the place of $\iota$, and
\[
  K_{A^\sigma}=\tilde\sigma(K_A).
\]
In frames: if $\mathbf r$ is a list of readings of $A$ in a $k_0$-basis $\mathfrak b$ of its de
Rham spaces, then $\tilde\sigma(\mathbf r)$ is the corresponding list of readings of $A^\sigma$ in
the basis $\sigma(\mathfrak b)$.
\end{lemma}

\begin{proof}
\emph{Step 1: a reading is intrinsic.}  With the notation of \S\ref{sec:75.1}, the
reading of a special class $s$ on $C^n$ is the vector $\sigma_\cris^{-1}(s)$, written in a basis
of $H^*_\dR(A^n_{F_A}/F_A)$.  No choice of special frame enters.  We apply
\cite[(2.5) and (2.7)]{BO83} to each power $A^n$ separately, so no compatibility of the
comparison with K\"unneth decompositions is needed.

\emph{Step 2: the conjugate model.}  Since $\tilde\sigma\circ\iota=\iota\circ\sigma$ and
$\tilde\sigma$ is an isometry, $\tau:=\tilde\sigma|_{K_v}$ is an isomorphism of $K_v$ onto
$K_{v'}:=\tilde\sigma(K_v)$, the completion of $\sigma(F_A)$ at the place $v'$ induced by $\iota$.
It restricts to an isomorphism $\cO_v\to\cO_{v'}$, a local homomorphism of complete discrete
valuation rings with perfect residue fields, with residue map
$\bar\tau\colon\kappa_v\to\kappa_{v'}$.  The variety $A^\sigma$ has the model
$A_{F_A}\otimes_{F_A,\sigma}\sigma(F_A)$; over $K_{v'}$ it is $A_{K_v}\otimes_{K_v,\tau}K_{v'}$,
and the $\tau$-base change of the good model of $A$ over $\cO_v$ is a good model of $A^\sigma$
over $\cO_{v'}$, with special fibre $C^{\bar\tau}=C\otimes_{\kappa_v,\bar\tau}\kappa_{v'}$.  In
particular $A^\sigma$ has potential good reduction at the place of $\iota$.

\emph{Step 3: the comparison is transported.}  By \cite[(2.7)]{BO83}, applied to the local
homomorphism $\tau\colon\cO_v\to\cO_{v'}$ and to the formal completion of the good model of $A^n$,
the comparison $\sigma_\cris$ for $(A^\sigma)^n$ is the $\tau$-semilinear base change of the
comparison for $A^n$; the induced map $W(\kappa_v)\to W(\kappa_{v'})$ is $W(\bar\tau)$.  The cycle
class map is natural for isomorphisms of schemes, so it commutes with the base-change map of
\cite[(2.7)]{BO83} (transport of structure), and $s\mapsto s^{\bar\tau}$ is a bijection from the
special classes on $C^n$ onto those on $(C^{\bar\tau})^n$.

\emph{Step 4: coordinates.}  We have
$H^*_\dR((A^\sigma)^n_{K_{v'}})=\bigl(H^*_\dR(A^n_{F_A}/F_A)\otimes_{F_A,\iota}K_v\bigr)
\otimes_{K_v,\tau}K_{v'}$, so the $\tau$-semilinear transport of
$w=\sum_ia_i\mathfrak b_i$ is $\sum_i\tau(a_i)\sigma(\mathfrak b_i)$.  Hence the coordinates of
$\sigma_\cris^{-1}(s^{\bar\tau})$ in $\sigma(\mathfrak b)$ are $\tilde\sigma$ of the coordinates of
$\sigma_\cris^{-1}(s)$ in $\mathfrak b$.  As $s$ runs over all special classes, so does
$s^{\bar\tau}$; since $\tilde\sigma(k_0)=k_0$, this gives $K_{A^\sigma}=\tilde\sigma(K_A)$.
\end{proof}

\begin{lemma}\label{lem:75.3}
If $A$ and $A'$ are isogenous over $k_0$, then $K_A=K_{A'}$.  So $K_E$ depends only on the
isogeny class of $E$, and $\fD_\iota$ acts on isogeny classes by $[E]\mapsto[E^\sigma]$.
\end{lemma}

\begin{proof}
Choose a number field over which $A$, $A'$ and an isogeny $f\colon A\to A'$ are defined, with good
reduction at the place of $\iota$.  By the N\'eron mapping property $f$ extends to the good models
\cite[\S1]{ST68}, \cite{BLR90} and reduces to an isogeny $\bar f$ of special fibres.  By \cite[(2.4.5)]{BO83} the
comparison is compatible with $f^*$ on de Rham cohomology and with $\bar f^*$ on crystalline
cohomology, for every power $f^n$.  Here $f^*$ is an isomorphism defined over the number field, and
pull-back by $\bar f^n$ carries the $\Q$-span of the special classes on $(C')^n$ bijectively onto
that on $C^n$, with inverse $(\deg\bar f)^{-n}(\bar f^n)_*$.  So the readings of $A'$ are
$k_0$-linear combinations of those of $A$, and conversely.  The last sentence follows, since
$E\sim E'$ implies $E^\sigma\sim E'^\sigma$.
\end{proof}

\begin{lemma}\label{lem:75.4}
Two elliptic curves over $k_0$ whose endomorphism algebras are isomorphic imaginary quadratic
fields are isogenous.  In particular, if $E$ has complex multiplication, then $E^\sigma$ is
isogenous to $E$ for every $\sigma\in\Gal(\Qbar/\Q)$.
\end{lemma}

\begin{proof}
Let $E,E'$ be such curves.  Through the fixed embedding $k_0\hookrightarrow\C$ write
$E(\C)=\C/\Lambda$ and $E'(\C)=\C/\Lambda'$.  The action of $\End^0(E)$ on the tangent space
embeds it in $\C$, with image an imaginary quadratic field $K\subset\C$, and $\Lambda\otimes\Q$ is
a one-dimensional $K$-vector space, $\Lambda\otimes\Q=K\omega$.  Likewise
$\Lambda'\otimes\Q=K'\omega'$ with $K'\cong K$; an imaginary quadratic field has only one image in
$\C$ as a set, so $K'=K$.  Then $c=\omega'/\omega$ satisfies $c(\Lambda\otimes\Q)=\Lambda'\otimes\Q$,
so $nc\Lambda\subset\Lambda'$ for some integer $n\ge1$, and multiplication by $nc$ is a nonzero
homomorphism $\C/\Lambda\to\C/\Lambda'$, that is, an isogeny over $\C$ \cite[Chapter~I,
Theorem~2.9]{Mil08}.  It is defined over a finitely generated extension of $k_0$ in $\C$, which is
regular over the algebraically closed field $k_0$, so it is defined over $k_0$ \cite[Chapter~I,
Corollary~16.4(b)]{Mil08}.  For the second statement,
$f\mapsto f^\sigma$ is an isomorphism $\End^0(E)\cong\End^0(E^\sigma)$.
\end{proof}

\subsection{Products of elliptic curves}
\label{sec:75.3}

\begin{lemma}\label{lem:75.5}
Let $E_1,\dots,E_r$ be elliptic curves over $k_0$ without complex multiplication, pairwise not
isogenous.  Then the Mumford--Tate group of $E_1\times\dots\times E_r$ is
$\{(g_i)\in\GL_2^r:\det g_1=\dots=\det g_r\}$.
\end{lemma}

\begin{proof}
Write $V_i$ for the rational homology of $E_i$, a polarizable rational Hodge structure of weight
$-1$.  For a polarizable rational Hodge structure $V$ of weight $n=\pm1$ (below, a direct sum of
some of the $V_i$), let $G\subset\GL(V)\times\Gm$ be its Mumford--Tate group and
$G^0=\ker(G\to\Gm)$ its special Mumford--Tate group, in the conventions of
\cite[\S3, pp.~24--25]{Del82} ($h(z)$ acts on $V^{p,q}$ by $z^{-p}\bar z^{-q}$, and $\nu\in\Gm$
acts on $\Q(1)$ by $\nu^{-1}$).  The \emph{Mumford--Tate group} $\mathrm{MT}(V)$ and the
\emph{Hodge group} $\mathrm{Hg}(V)$ are the images of $G$ and $G^0$ in $\GL(V)$; for an abelian
variety we write $\mathrm{MT}$ and $\mathrm{Hg}$ of its rational homology.  We use six facts.

(i) \emph{The projection $G\to\GL(V)$ is a closed immersion, so $\mathrm{MT}(V)\cong G$ and
$\mathrm{Hg}(V)\cong G^0$; and $\mathrm{Hg}(V)\subset\mathrm{Sp}(\psi)$ for a polarization
$\psi$.}  Indeed $G$ fixes the tensor $\psi$, that is,
$\psi(g_1v,g_1v')=g_2^n\psi(v,v')$ for all points $(g_1,g_2)$ of $G$ \cite[p.~25]{Del82}.  If
$g_1=1$, then $g_2^n=1$, so $g_2=1$ as $n=\pm1$; a homomorphism with trivial kernel is a closed
immersion \cite[Corollary~3.35]{Mil17}.  On $G^0$, $g_2=1$, so $g_1$ preserves $\psi$.  When
$\dim V=2$, $\mathrm{Sp}(\psi)=\SL(V)$.

(ii) \emph{$\mathrm{Hg}(V)$ is connected and reductive}: in the proof of
\cite[Proposition~3.6]{Del82}, p.~25, $G^0$ is shown to be connected, to equal the smallest
$\Q$-subgroup $G^1$ of $\GL(V)\times\Gm$ with $h(U^1)\subset G^1(\mathbb R)$, where
$U^1(\mathbb R)=\{z\in\C^\times:z\bar z=1\}$, and to have a compact real form, so that it is
reductive.

(iii) \emph{$\mathrm{MT}(V)=\Gm\cdot\mathrm{Hg}(V)$, the product of the homotheties and the Hodge
group.}  The element $h(z)$ acts trivially on every tensor of type $(0,0)$, so $h(z)\in G(\mathbb R)$
for all $z\in\C^\times$.  For real $r$, $h(r)=w(r)$, where $w(\lambda)=(\lambda^{-n},\lambda^{-2})$
is a homomorphism $\Gm\to\GL(V)\times\Gm$ over $\Q$ with central image; since $\mathbb R^\times$ is
Zariski dense in $\Gm$, $w(\Gm)\subset G$.  The composite of $w$ with $G\to\Gm$ is
$\lambda\mapsto\lambda^{-2}$, which is onto on $\Qbar$-points; so every $g\in G(\Qbar)$ is
$w(\lambda)g'$ with $g'\in G^0(\Qbar)$.  The image of $w(\Gm)\times G^0\to G$ is a closed subgroup
\cite[Proposition~1.68]{Mil17} with the same $\Qbar$-points as the smooth group $G$
\cite[Theorem~3.23]{Mil17}, so $G=w(\Gm)\cdot G^0$.  Projecting to $\GL(V)$, and using $n=\pm1$,
gives $\mathrm{MT}(V)=\Gm\cdot\mathrm{Hg}(V)$.  In particular $\mathrm{MT}(V)$ is connected, by (ii).

(iv) \emph{Invariants.}  An element of a tensor space $T$ of \cite[p.~24]{Del82} fixed by $G$ is
fixed by every $h(z)$, so it is a rational class of type $(0,0)$; conversely $G$ fixes these by
definition.  On $\End(V)$ and on $\Hom(V_1,V_2)\subset\End(V_1\oplus V_2)$ the homotheties act
trivially, so by (iii) the elements fixed by $\mathrm{Hg}(V)$ are the rational classes of type
$(0,0)$.

(v) \emph{Hodge classes are homomorphisms.}  A rational class $f$ of type $(0,0)$ in
$\Hom(V_1,V_2)$ is a $\Q$-linear map whose complexification preserves the Hodge decompositions,
that is, whose real extension is $\C$-linear for the complex structures of the tangent spaces
$V_{i}\otimes\mathbb R$; an integer multiple $mf$ maps $H_1(E_1(\C),\Z)$ into $H_1(E_2(\C),\Z)$, so
$mf$ is a homomorphism of polarizable complex tori, hence of abelian varieties over $\C$
\cite[Chapter~I, Theorem~2.9]{Mil08}.  It is defined over a finitely generated extension of $k_0$
in $\C$, which is regular over the algebraically closed field $k_0$, so it is defined over $k_0$
\cite[Chapter~I, Corollary~16.4(b)]{Mil08}.  Hence the rational classes of type $(0,0)$ in
$\Hom(V_1,V_2)$ form $\Hom(E_1,E_2)\otimes\Q$, and those in $\End(V_i)$ form $\End^0(E_i)$.

(vi) \emph{Products.}  For $V=V_1\oplus V_2$, $\mathrm{Hg}(V)\subset\mathrm{Hg}(V_1)\times
\mathrm{Hg}(V_2)$, and the projections are onto: by (ii), $\mathrm{Hg}(V)$ is the smallest
$\Q$-subgroup of $\GL(V)$ whose real points contain $h(U^1)$ (the second component of $h(z)$ is
$(z\bar z)^{-1}$, trivial on $U^1$); $\mathrm{Hg}(V_1)\times\mathrm{Hg}(V_2)$ is such a subgroup,
and the image of $\mathrm{Hg}(V)$ in $\GL(V_i)$, closed by \cite[Proposition~1.68]{Mil17}, is a
$\Q$-subgroup whose real points contain $h_i(U^1)$.  The same holds for more than two factors.

\emph{Step 1: $\mathrm{Hg}(E_i)=\SL(V_i)$.}  $\mathrm{Hg}(E_i)$ is a connected reductive $\Q$-subgroup of $\SL(V_i)$, by (i) and (ii), whose
commutant in $\End(V_i)$ is the algebra of rational classes of type $(0,0)$ in $\End(V_i)$, by
(iv), which is $\End^0(E_i)=\Q$, by (v).  A proper connected reductive subgroup of $\SL_2$ is a torus of
dimension at most $1$.  The commutant of a one-dimensional $\Q$-torus in $M_2(\Q)$ is a quadratic
\'etale algebra, and that of the trivial group is $M_2(\Q)$; neither is $\Q$.

\emph{Step 2: $r=2$.}  $G:=\mathrm{Hg}(E_1\times E_2)\subset\SL(V_1)\times\SL(V_2)$ is connected
and projects onto both factors, by (ii), (vi) and Step~1.  $\mathcal N_1:=\{g:(g,1)\in G\}$ is a normal algebraic subgroup of
$\SL(V_1)$, so it is finite or everything.  If $\mathcal N_1=\SL(V_1)$, then $G$ contains
$\SL(V_1)\times1$ and projects onto $\SL(V_2)$, so $G$ is the product; likewise if
$\mathcal N_2=\SL(V_2)$.  Otherwise both are finite, and $\pr_1\colon G\to\SL(V_1)$ is an isogeny of
connected groups; $\SL_2$ is simply connected, so $\pr_1$ is an isomorphism and $G$ is the graph of
a $\Q$-homomorphism $\varphi\colon\SL(V_1)\to\SL(V_2)$, onto with finite kernel, hence an
isomorphism.  Then $\varphi^*V_2$ is a faithful two-dimensional representation of $\SL(V_1)$, so it
is isomorphic to $V_1$ over $\Qbar$, and $\Hom_{\SL(V_1)}(V_1,\varphi^*V_2)$ is a $\Q$-form of a
line; so there is a $\Q$-linear isomorphism $\psi\colon V_1\to V_2$ commuting with $G$.  A $G$-invariant element of $\Hom(V_1,V_2)$ is a rational class of type $(0,0)$, by (iv), so
$\psi\in\Hom(E_1,E_2)\otimes\Q$, by (v), against non-isogeny.

\emph{Step 3: $r\ge3$, by induction, on Lie algebras.}  Let
$\mathfrak g\subset\mathfrak s_1\oplus\dots\oplus\mathfrak s_r$, $\mathfrak s_i=\mathfrak{sl}(V_i)$
simple, project onto every $\mathfrak s_i\oplus\mathfrak s_j$ (Step~2).  By induction
$\mathfrak g$ projects onto $\mathfrak a:=\bigoplus_{i<r}\mathfrak s_i$.  The kernel
$\mathfrak n=\mathfrak g\cap\mathfrak s_r$ is an ideal of $\mathfrak s_r$, because $\mathfrak g$
projects onto $\mathfrak s_r$.  If $\mathfrak n=\mathfrak s_r$, then $\mathfrak g$ is everything.
If $\mathfrak n=0$, then $\mathfrak g$ is the graph of a surjection $\mathfrak a\to\mathfrak s_r$;
its kernel is an ideal with simple quotient, so it is $\bigoplus_{i\ne j,\,i<r}\mathfrak s_i$ for
one $j<r$, and the projection of $\mathfrak g$ to $\mathfrak s_j\oplus\mathfrak s_r$ is the graph of
an isomorphism, not onto.  This is a contradiction.

\emph{Step 4.}  The Mumford--Tate group is $\Gm\cdot\mathrm{Hg}$, the product of the homotheties and the Hodge
group, by (iii), and $\Gm\cdot\prod\SL_2$ is the stated group: both are connected
of the same dimension and one contains the other.
\end{proof}

\begin{remark}\label{rem:75.6}
For an elliptic curve $E$ with complex multiplication by $K$, the Mumford--Tate group is the
torus $T_K=\mathrm{Res}_{K/\Q}\Gm$ and the Hodge group is the norm-one torus
$U_K=\ker(\Nm\colon T_K\to\Gm)$, in the conventions of the proof of Lemma~\ref{lem:75.5}.
Indeed, let $V$ be the rational homology of $E$.  The field $K=\End^0(E)$ acts on $V$ by
endomorphisms of the Hodge structure, that is, by rational classes of type $(0,0)$ in $\End(V)$,
which $\mathrm{MT}(V)$ fixes by (iv); so $\mathrm{MT}(V)$ lies in the centralizer of $K$ in
$\GL(V)$, which is $T_K$, because $V$ is a one-dimensional $K$-vector space.  By (iii),
$\mathrm{MT}(V)$ is connected and contains the homotheties; it also contains the Weil operator
$h(i)$ \cite[p.~25]{Del82}, which acts on $V\otimes\C=V^{-1,0}\oplus V^{0,-1}$ by $i$ and $-i$ and
so is not a homothety.  So $\mathrm{MT}(V)$ properly contains the one-dimensional connected group
of homotheties, has dimension at least $2=\dim T_K$, and equals the connected group $T_K$.  Next,
$\mathrm{Hg}(V)\subset T_K\cap\SL(V)$ by (i), and $T_K\cap\SL(V)=U_K$, because multiplication by
$t\in K$ on the $K$-line $V$ has determinant $\Nm(t)$.  The torus $U_K$ is one-dimensional and
connected (over $\Qbar$, $T_K\cong\Gm^2$ and $\Nm(a,b)=ab$); $\mathrm{Hg}(V)$ is connected by (ii)
and nontrivial, since it contains $h(i)$, which lies in $G^0(\mathbb R)$ \cite[p.~25]{Del82} and is
not the identity.  Hence $\mathrm{Hg}(V)=U_K$.
For a pair
consisting of a curve without and a curve with complex multiplication, Goursat's lemma applies
directly: $\SL_2$ is perfect and $U_K$ is a torus, so they have no common nontrivial quotient.
For two curves with complex multiplication by different fields $K_1\ne K_2$, the tori $U_{K_1}$ and
$U_{K_2}$ have different splitting fields, so they are not isogenous over $\Q$, and again the Hodge
group of the product is the product.  By Lemma~\ref{lem:75.4}, non-isogenous curves with
complex multiplication have different fields.  Thus for \emph{any} two non-isogenous elliptic
curves $E_1,E_2$ over $k_0$, the Mumford--Tate group of $E_1\times E_2$ is
$\{(g_1,g_2)\in G_{E_1}\times G_{E_2}:\text{equal multipliers}\}$, the multiplier being the
determinant on $\GL_2$ and the norm on $T_K$.
\end{remark}

\begin{lemma}\label{lem:75.7}
Let $E_1,\dots,E_r$ be as in Lemma~\ref{lem:75.5}, or let $r=2$ and $E_1,E_2$ be any two
non-isogenous elliptic curves, each with potential good reduction at the place of $\iota$, and put
$A=\prod E_i$.  Assume $(\mathrm{Gen})_A$.  Then $([x_{E_1}],\dots,[x_{E_r}])$ is a generic point of
$X_{E_1}\times\dots\times X_{E_r}$ over $k_0$.  So the fields $K_{E_i}$ are jointly free over $k_0$:
$\trdeg(K_{E_1}\cdots K_{E_r})=\sum_it(E_i)$.  In particular each $E_i$ is generic.
\end{lemma}

\begin{proof}
$G_A$ is the equal-multiplier subgroup of $G_\Pi:=\prod G_{E_i}$ (Lemma~\ref{lem:75.5},
Remark~\ref{rem:75.6}), and $H_A\subset H_\Pi:=\prod H_{E_i}$.  The comparison is functorial
for the projections, so $x_A=(x_{E_i})_i$, and the map $f\colon X_A\to\prod X_{E_i}$ sends $[x_A]$ to
$([x_{E_i}])_i$.  Each $H_{E_i}$ contains the scalars (Lemma~\ref{lem:75.1}).  Given
$(g_i)\in G_\Pi(k_0)$, choose scalars $s_i\in k_0^\times$ with $s_i^{-2}\cdot\mathrm{mult}(g_i)$
independent of $i$, which is possible as $k_0$ is algebraically closed.  Then
$(s_i^{-1}g_i)_i\in G_A$, and it has the same image in $H_\Pi\backslash G_\Pi$.  So $f$ is onto on
$k_0$-points, hence dominant.  $[x_A]$ is generic by $(\mathrm{Gen})_A$, so its image is generic,
and the residue field of the image point is the compositum.
\end{proof}

\begin{lemma}\label{lem:75.8}
If $K_1,K_2\supset\Bbbk$ are free over the algebraically closed field $\Bbbk$, then
$\overline{K_1}\cap\overline{K_2}=\Bbbk$.
\end{lemma}

\begin{proof}
Let $\alpha\in\overline{K_1}\cap\overline{K_2}$ be transcendental over $\Bbbk$.  Then
$\trdeg_{\Bbbk(\alpha)}K_i(\alpha)=\trdeg_{\Bbbk}K_i-1$ for $i=1,2$, so
$\trdeg_{\Bbbk}(K_1K_2)\le1+(\trdeg K_1-1)+(\trdeg K_2-1)$, against freeness.
\end{proof}

\begin{corollary}\label{cor:75.9}
Let $I$ be a set of isogeny classes of elliptic curves over $k_0$ without complex multiplication,
with potential good reduction at the place of $\iota$, such that $(\mathrm{Gen})_A$ holds for every
product $A$ of finitely many pairwise non-isogenous members.  With $\mathcal L$ the finite subsets of
$I$, $\rank(J)=\sum_{[E]\in J}t(E)$ and $K(J)=\overline{\prod_{[E]\in J}K_E}$, this is an exact
predimension family over $k_0$.  If $I$ is stable under $\fD_\iota$, then $\fD_\iota$ is a symmetry
group, acting by $[E]\mapsto[E^\sigma]$ and $\tilde\sigma$.
\end{corollary}

\begin{proof}
$K(J)$ is well defined by Lemma~\ref{lem:75.3}; $K(\emptyset)=k_0$, monotonicity and
$K(J\cup J')=\overline{K(J)K(J')}$ hold by construction, and $\rank$ is additive on disjoint unions,
hence modular.  Exactness is Lemma~\ref{lem:75.7}.  For $\sigma\in\fD_\iota$, the class
$[E^\sigma]$ is well defined (Lemma~\ref{lem:75.3}); $E^\sigma$ has no complex multiplication,
as $\End^0(E^\sigma)\cong\End^0(E)$, and has potential good reduction at the place of $\iota$
(Lemma~\ref{lem:75.2}); its special fibre $C^{\bar\tau}$ is supersingular exactly when $C$
is, so $t(E^\sigma)=t(E)$ (Lemma~\ref{lem:75.1}); and
$K(\sigma J)=\tilde\sigma(K(J))$ by Lemma~\ref{lem:75.2}, with $\tilde\sigma(k_0)=k_0$.
\end{proof}

\begin{remark}\label{rem:75.10}
For $\sigma\in\fD_\iota$, the special fibre $C^{\bar\tau}$ of $E^\sigma$ is a Frobenius twist of
$C$, since $\bar\tau$ restricts to a power of the Frobenius on every finite field, so it is
isogenous to $C$ by a power of the relative Frobenius.  Hence, if $C$ is ordinary and $E^\sigma$ is
not isogenous to $E$, the pair $(E,E^\sigma)$ is in case~\textup{(1)} of
Example~\ref{ex:74.3}: the special excess is $1$, and under $(\mathrm{Gen})_{E\times E^\sigma}$
the field $K_{E\times E^\sigma}$ is strictly larger than $K_EK_{E^\sigma}$
(Proposition~\ref{prop:74.1}(c)).  This is why the family of Corollary~\ref{cor:75.9} is
built from composita.  If $C$ is supersingular the excess is $0$: by
Lemma~\ref{lem:75.1}(a) a common power of the two Frobenius endomorphisms is the same
scalar $p^n$, so $H_{E\times E^\sigma}$ is the group of pairs of equal scalars, while
$(H_E\times H_{E^\sigma})\cap G_{E\times E^\sigma}$ consists of the pairs of scalars
$(\lambda_1,\lambda_2)$ with $\lambda_1^2=\lambda_2^2$; both have dimension~$1$.
\end{remark}

\subsection{Curves moved by the decomposition group}
\label{sec:75.4}

In this subsection $\zeta_p(3)\in\Qp$ is the $p$-adic zeta value at $3$ of \S\ref{sec:74.2}
\cite[Theorem~2.25 and (2.3)]{Fur04}; every $\tilde\sigma$,
$\sigma\in\fD_\iota$, fixes it, since $\tilde\sigma$ is continuous and fixes $\Q$.

\begin{theorem}\label{thm:75.11}
Let $E$ be an elliptic curve over $k_0$ with potential good reduction at the place of $\iota$, and
let $\sigma\in\fD_\iota$ be such that $E^\sigma$ is not isogenous to $E$.  Assume
$(\mathrm{Gen})_{E\times E^\sigma}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\theta\in\Cp$ with $\tilde\sigma(\theta)=\theta$ and $\theta\notin k_0$, the number
  $\theta$ is transcendental over $K_E$:
  \[
    \trdeg_{k_0}K_E(\theta)=t(E)+1 .
  \]
\item If $E$ has supersingular reduction, then the
  field $K_E(\zeta_p(3))$, generated over $k_0$ by the readings of $E$ and by $\zeta_p(3)$, has
  \[
    \trdeg_{\Qbar}K_E(\zeta_p(3))=3+1=4;
  \]
  if $E$ has ordinary reduction, this transcendence degree is $2+1=3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Step 1.}  $E$ has no complex multiplication: by Lemma~\ref{lem:75.4} a curve with
complex multiplication is isogenous to its conjugates.  So $E^\sigma$ has none either.
\emph{Step 2.}  By Lemma~\ref{lem:75.7} with $r=2$ and $(\mathrm{Gen})_{E\times E^\sigma}$, the
fields $K_E$ and $K_{E^\sigma}$ are free over $k_0$, and $\trdeg K_E=t(E)$.
\emph{Step 3.}  By Lemma~\ref{lem:75.8},
$\overline{K_E}\cap\overline{K_{E^\sigma}}=k_0$.
\emph{Step 4.}  By Lemma~\ref{lem:75.2}, $K_{E^\sigma}=\tilde\sigma(K_E)$; since the
algebraic closure in $\Cp$ commutes with the automorphism $\tilde\sigma$,
$\overline{K_{E^\sigma}}=\tilde\sigma(\overline{K_E})$.
\emph{Step 5.}  Suppose $\theta\in\overline{K_E}$.  Then
$\theta=\tilde\sigma(\theta)\in\tilde\sigma(\overline{K_E})=\overline{K_{E^\sigma}}$, so
$\theta\in k_0$ by Step~3, a contradiction.
\emph{Step 6.}  So $\theta$ is transcendental over $K_E$, and
$\trdeg K_E(\theta)=t(E)+1$.

(b) Take $\theta=\zeta_p(3)$, which lies in $\Qp$ and so is fixed by $\tilde\sigma$, and is not in
$k_0$ (\S\ref{sec:74.2}).  By Step~1 and Lemma~\ref{lem:75.1}, $t(E)=3$ in the supersingular case
and $t(E)=2$ in the ordinary case.
\end{proof}

\begin{remark}\label{rem:75.12}
By Lemma~\ref{lem:74.4}, $t(h^1(E)\oplus Z_3)=t(E)+1$.  By Proposition~\ref{prop:74.1}(c),
the field $K_{h^1(E)\oplus Z_3}$ contains $K_E$ and the $p$-adic period of $Z_3$, which is
$\zeta_p(3)$ up to the nonzero factor recalled in \S\ref{sec:74.2}.  Since
$\trdeg K_M\le t(M)$ for every $M$, under the hypotheses of Theorem~\ref{thm:75.11}(b) that theorem, together
with this identification
of the period of $Z_3$, says that $h^1(E)\oplus Z_3$ is generic.  Part~(a) applies in the same way
to every $\theta\in\Qp$ that is not algebraic.
\end{remark}

\begin{proposition}\label{prop:75.13}
Let $p=5$, and let $\sigma\in\fD_\iota$ restrict to the nontrivial automorphism of $\Q(\sqrt2)$; such
$\sigma$ exist.  Let $E$ be an elliptic curve over $\Q(\sqrt2)$ with
$j(E)=5/(3+\sqrt2)=5(3-\sqrt2)/7$.  Let $E'$ be the curve
\[
  y^2=x^3-27c_4x-54c_6,\qquad c_4=5c,\quad c_6=c^2,\quad c=125-1728(3+\sqrt2),
\]
whose $j$-invariant is $125/(3+\sqrt2)$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $E$ and $E'$ have potential good reduction at the place of $\iota$, with supersingular
  reduction, and have no complex multiplication; $E^\sigma$ is not isogenous to $E$, and $E'^\sigma$
  is not isogenous to $E'$.
\item $E'$ has good reduction at the place of $\Q(\sqrt2)$ above $5$, whose completion $\Q_{25}$ is
  unramified over $\Q_5$.  The curve $E$ acquires good reduction only over finite extensions of
  $\Q_{25}$ whose ramification index is divisible by $3$.
\end{enumerate}
So $E$, $E'$ and $\sigma$ satisfy every hypothesis of Theorem~\ref{thm:75.11} except
$(\mathrm{Gen})_{E\times E^\sigma}$, respectively $(\mathrm{Gen})_{E'\times E'^\sigma}$.
\end{proposition}

\begin{proof}
\emph{The place above $5$.}  The squares modulo $5$ are $0,1,4$, so $x^2-2$ has no root modulo $5$
and $5$ is inert in $\Q(\sqrt2)$: there is one place above $5$, with completion $\Q_{25}$,
unramified of degree $2$ over $\Q_5$.  Its decomposition group is all of
$\Gal(\Q(\sqrt2)/\Q)$, so $\fD_\iota$ maps onto it and $\sigma$ exists.  Since
$\Nm(3+\sqrt2)=7$, the element $3+\sqrt2$ is a unit at $5$, and $v_5(j(E))=1$,
$v_5(j(E'))=3$, in the normalized valuation of $\Q_{25}$.

\emph{Potential good reduction at a place of residue characteristic at least $5$.}  Let $K$ be a
complete discretely valued field whose residue characteristic is at least $5$, and let $j\in\cO_K$.
Over $K'=K(j^{1/3},(j-1728)^{1/2})$ put $c_4=j^{1/3}$ and $c_6=(j-1728)^{1/2}$.  The curve
$y^2=x^3-27c_4x-54c_6$ has integral coefficients, $j$-invariant $c_4^3/\Delta=j$ with
$\Delta=(c_4^3-c_6^2)/1728=1$, and discriminant $2^{12}3^{12}\Delta$, a unit; so it has good
reduction over $K'$.  Every elliptic curve over $K$ with invariant $j$ becomes isomorphic to it over a
finite extension of $K'$.  Conversely, if an elliptic curve over $K$ has good reduction over some
finite extension, then its $j$-invariant is integral there, since $j=c_4^3/\Delta$ for an integral
model with unit discriminant.

\emph{(a), reduction at $5$.}  $j(E)$, $j(E')$ and their conjugates are integral at $5$, so the four
curves have potential good reduction at the place of $\iota$.  As $v_5(j)\ge1$, their reductions have
$j$-invariant $0$.  In characteristic $5$ a curve with $j=0$ is supersingular: over $\overline{\F}_5$
it is isomorphic to $y^2=x^3+1$, which has $6$ points over $\F_5$, so its trace of Frobenius is $0$.

\emph{(b).}  For $E'$: with $\Delta=c^3(3+\sqrt2)$ one has $c_4^3-c_6^2=c^3(125-c)=1728\,c^3(3+\sqrt2)
=1728\Delta$, so $j(E')=c_4^3/\Delta=125/(3+\sqrt2)$, and the discriminant of the displayed model is
$2^{12}3^{12}\Delta$.  Here $c=-5059-1728\sqrt2$ has norm $19621513$, prime to $5$, so $c$ and
$\Delta$ are units at $5$; the model has integral coefficients, so $E'$ has good reduction over
$\Q_{25}$.  For $E$: let $K'/\Q_{25}$ be finite with ramification index $e'$ and normalized valuation
$w$, so $w(j(E))=e'$.  For any integral model of $E$ over $K'$, $w(\Delta)=3w(c_4)-e'$; good reduction
needs a model with $w(\Delta)=0$, which gives $e'=3w(c_4)\equiv0\pmod3$.

\emph{(a), non-isogeny.}  Let $\lambda=(3+\sqrt2)$ and $\lambda^\sigma=(3-\sqrt2)$, the primes above
$7=(3+\sqrt2)(3-\sqrt2)$; they are distinct, since their difference $2\sqrt2$ has norm $-8$, prime to
$7$.  We have $v_\lambda(j(E))=v_\lambda(j(E'))=-1$, as $5$ and $125$ are prime to $7$, so by the
converse above neither $E$ nor $E'$ has potential good reduction at $\lambda$.  The conjugates
$\sigma j(E)=5/(3-\sqrt2)$ and $\sigma j(E')=125/(3-\sqrt2)$ are integral at $\lambda$, because
$3-\sqrt2\equiv6\pmod\lambda$ is a unit; so $E^\sigma$ and $E'^\sigma$ have potential good reduction
at $\lambda$, which has residue characteristic $7$.  If $E^\sigma$ were isogenous to $E$, then over a
finite extension over which an isogeny and a good model of $E^\sigma$ at a place above $\lambda$ are
defined, $E$ would have good reduction at that place, since isogenous abelian varieties have good
reduction together \cite[\S1, Corollary~2 of Theorem~1]{ST68}; this is impossible.  The same argument
applies to $E'$.

\emph{(a), complex multiplication.}  By Lemma~\ref{lem:75.4} a curve with complex multiplication
is isogenous to all its conjugates, so neither $E$ nor $E'$ has complex multiplication.
\end{proof}

\begin{remark}\label{rem:75.14}
The non-isogeny is also visible on traces of Frobenius.  Neither $E$ nor $E'$ has complex multiplication, independently
of it: $j(E)=5/(3+\sqrt2)$ and $j(E')=125/(3+\sqrt2)$ have valuation $-1$ at the prime $(3+\sqrt2)$, of norm $7$,
whereas singular moduli are algebraic integers.  Let $Y_1,Y_2$ be elliptic curves without
complex multiplication over a number field $F'$ that are isogenous over $k_0$.  Then
$\Hom_{k_0}(Y_1,Y_2)$ is free of rank one, $\Gal(\Qbar/F')$ acts on it through a character $\chi$
with values $\pm1$, and $Y_2$ is isogenous over $F'$ to the quadratic twist $Y_1^\chi$.  At a prime
$\mathfrak q\nmid6$ at which $Y_1$ and $Y_2$ have good reduction, $\chi$ is unramified, since the
twist of a curve with good reduction at $\mathfrak q$ by a character ramified at $\mathfrak q$ does not
have good reduction there while isogenous curves do have good reduction together
\cite[\S1, Theorem~1 and Corollary~2]{ST68}; hence $a_{\mathfrak q}(Y_2)=\pm a_{\mathfrak q}(Y_1)$.  Take for $Y_1,Y_2$ the curves
$y^2=x^3+3J(1728-J)x+2J(1728-J)^2$ with $J=j(E)$ and $J=\sigma j(E)$; they have $j$-invariant $J$
and discriminant $\pm2^{12}3^6J^2(1728-J)^3$, and they are isogenous over $k_0$ if $E^\sigma$ and $E$
are.  At the prime $\mathfrak q=(17,\sqrt2-6)$ one has $j(E)\equiv10$ and $\sigma j(E)\equiv4$, and a
direct count over $\F_{17}$ gives $a_{\mathfrak q}(Y_1)=6$ and $a_{\mathfrak q}(Y_2)=4$.  For $E'$ the
residues are $12$ and $15$, with traces $7$ and $5$.
\end{remark}

\subsection{Exceptional isogeny classes}
\label{sec:75.5}

\begin{corollary}\label{cor:75.15}
Let $\theta\in\Cp$, $\theta\notin k_0$.  Assume $(\mathrm{Gen})_{E_1\times E_2}$ for every pair of
non-isogenous elliptic curves $E_1,E_2$ over $k_0$ with potential good reduction at the place of
$\iota$.  Let $\operatorname{Exc}(\theta)$ be the set of isogeny classes $[E]$ of elliptic curves over
$k_0$ with potential good reduction at the place of $\iota$ such that $\theta\in\overline{K_E}$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\operatorname{Exc}(\theta)$ has at most one element.
\item If $\tilde\sigma(\theta)=\theta$ for all $\sigma$ in a subgroup $\Delta\subset\fD_\iota$, then
  $\operatorname{Exc}(\theta)$ is $\Delta$-stable: its member, if any, is isogenous to all its
  $\Delta$-conjugates.
\item The number $\zeta_p(3)$ is transcendental over $K_E$ for every
  isogeny class $[E]$ of elliptic curves over $k_0$ with potential good reduction at the place of
  $\iota$ except at most one, and that class, if it exists, is stable under $\fD_\iota$.  The classes
  of curves defined over $\Q$ and the classes of curves with complex multiplication are
  $\fD_\iota$-stable; a curve with complex multiplication and ordinary reduction has $K_E=k_0$ and is
  never exceptional.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $[E_1]\ne[E_2]$ both lie in $\operatorname{Exc}(\theta)$, then
$\theta\in\overline{K_{E_1}}\cap\overline{K_{E_2}}$, which is $k_0$ by Lemma~\ref{lem:75.7} (with
$r=2$, for any two non-isogenous curves) and Lemma~\ref{lem:75.8}; this contradicts
$\theta\notin k_0$.
(b) If $[E]\in\operatorname{Exc}(\theta)$ and $\sigma\in\Delta$, then by
Lemma~\ref{lem:75.2} $E^\sigma$ has potential good reduction at the place of $\iota$ and
$\theta=\tilde\sigma(\theta)\in\tilde\sigma(\overline{K_E})=\overline{K_{E^\sigma}}$, so
$[E^\sigma]\in\operatorname{Exc}(\theta)$, and $[E^\sigma]=[E]$ by (a).
(c) $\theta=\zeta_p(3)$ is not in $k_0$ (\S\ref{sec:74.2}) and lies in $\Qp$, so it is fixed by
every $\tilde\sigma$, and (a), (b) apply
with $\Delta=\fD_\iota$.  A curve defined over $\Q$ equals its conjugates; a curve with complex
multiplication is isogenous to its conjugates by Lemma~\ref{lem:75.4}; and in the ordinary
case $K_E=k_0$ by Lemma~\ref{lem:75.1}, which does not contain $\zeta_p(3)$.
\end{proof}

\begin{corollary}\label{cor:75.16}
Let $I$ be the set of isogeny classes of elliptic curves over $k_0$ without complex multiplication
and with potential good reduction at the place of $\iota$; it is $\fD_\iota$-stable.  Assume
$(\mathrm{Gen})_A$ for every product $A$ of finitely many pairwise non-isogenous members of $I$, and
write $K(J)=\overline{\prod_{[E]\in J}K_E}$ for finite $J\subset I$.  Let $\theta\in\Cp$,
$\theta\notin k_0$, let $\mathbb L_\theta=\overline{k_0(\theta)}$, and let
\[
  \Sigma_\theta=\{\sigma\in\fD_\iota:\tilde\sigma(\mathbb L_\theta)=\mathbb L_\theta\},
\]
which contains every $\sigma$ with $\tilde\sigma(\theta)=\theta$, and is all of $\fD_\iota$ if
$\theta\in\Qp$.  Then either $\theta$ is transcendental over $K(J)$ for every finite $J\subset I$, or
there is a unique least finite nonempty set $\mathcal S_\theta\subset I$, stable under
$\Sigma_\theta$, such that for every finite $J\subset I$,
\[
  \theta\in K(J)\ \Longleftrightarrow\ J\supseteq\mathcal S_\theta .
\]
\end{corollary}

\begin{proof}
$I$ is $\fD_\iota$-stable: conjugation preserves the absence of complex multiplication, potential
good reduction at the place of $\iota$ (Lemma~\ref{lem:75.2}) and isogeny classes
(Lemma~\ref{lem:75.3}).  By Corollary~\ref{cor:75.9} the family on $I$ is exact with
symmetry group $\fD_\iota$.  Apply Theorem~\ref{thm:74.7}(g) with
$\mathbb L=\mathbb L_\theta$, which has $n=1$ because $\theta$ is transcendental over $k_0$; since
$K(J)$ is algebraically closed and contains $k_0$, $\mathbb L_\theta\subset K(J)$ if and only if
$\theta\in K(J)$.  Theorem~\ref{thm:74.7}(d) gives the stability of
$\mathcal S_\theta=W_{\mathbb L_\theta}$ under $\Sigma_{\mathbb L_\theta}=\Sigma_\theta$.
\end{proof}

\begin{proposition}\label{prop:75.17}
Let $E_0$ be an elliptic curve over $\Q$ without complex multiplication, with good supersingular
reduction $C_0$ at $p$, and assume $(\mathrm{Gen})_{E_0}$.  Let $\Phi$ be the matrix of the
crystalline Frobenius on $H^1_\dR(E_0/\Qp)=H^1_\cris(C_0/\Zp)\otimes\Qp$ in a basis of
$H^1_\dR(E_0/\Q)$.  Then the entries of $\Phi$ lie in $\Qp\cap K_{E_0}$ and generate over $k_0$ a field
of transcendence degree $2$; in particular some entry $\zeta'$ of $\Phi$ is transcendental over
$\Qbar$.  Every such $\zeta'$ is fixed by $\tilde\sigma$ for all $\sigma\in\fD_\iota$, and
$[E_0]\in\operatorname{Exc}(\zeta')$.  Under the hypothesis of Corollary~\ref{cor:75.15},
$\operatorname{Exc}(\zeta')=\{[E_0]\}$: the bound of Corollary~\ref{cor:75.15}\textup{(a)} is attained
by a number in $\Qp\smallsetminus\Qbar$.
\end{proposition}

\begin{proof}
Here $F_A=\Q$, $K_v=\Qp$ and $W=\Zp$.  The absolute Frobenius of $C_0$ over $\F_p$ is the
$\F_p$-linear Frobenius endomorphism $\pi$, and the Frobenius of $W(\F_p)=\Zp$ is the identity, so
the crystalline Frobenius on $H^1_\cris(C_0/\Zp)$ is the $\Zp$-linear map induced by $\pi$.  Its matrix
in a basis of $H^1_\dR(E_0/\Q)$, through the comparison, is the reading of the special class $\pi$ (an
endomorphism of $C_0$; the comparison respects the K\"unneth decomposition and cup products
\cite[Tag~0FMB]{Stacks}, \cite[Corollary~11.6]{IIK21}, as in Part~\ref{part:V}); so its entries lie in $K_{E_0}$, and in $\Qp$ since the comparison and the
basis are defined over $\Qp$.  By Lemma~\ref{lem:75.1}(a), $H_{E_0}$ is the group of scalars
and $X_{E_0}=\Gm\backslash\GL_2=\PGL_2$; the reading of $\pi$ is the regular function
$g\mapsto g^{-1}\pi g$ on $\PGL_2$, whose image is the conjugacy class of $\pi$.  The characteristic
polynomial $x^2-ax+p$ of $\pi$ has discriminant $a^2-4p<0$, by Hasse's bound $|a|\le2\sqrt p$ \cite[Chapter~II, Theorem~1.1(b)]{Mil08} and since
$4p$ is not a square; so $\pi$ is regular semisimple, its centralizer is a maximal torus, and its
conjugacy class is closed of dimension $4-2=2$.  Under $(\mathrm{Gen})_{E_0}$ the point $[x_{E_0}]$ is
generic in $\PGL_2$, so its image is a generic point of the conjugacy class, whose residue field is
generated by the entries of $\Phi$; this field has transcendence degree $2$, so some entry is
transcendental.  Such an entry lies in $\Qp$, so it is fixed by every $\tilde\sigma$, and it lies in
$K_{E_0}$, so $[E_0]\in\operatorname{Exc}(\zeta')$.  The last statement is
Corollary~\ref{cor:75.15}(a).
\end{proof}

\subsection{A fixed abelian variety}
\label{sec:75.6}

For the next two corollaries, $A$ is an abelian variety over $k_0$ with potential good reduction at
the place of $\iota$, and $t_A=\trdeg K_A$; no genericity hypothesis on $A$ is made, and
$t_A\le t(A)$.  We use the theorem of OpenAI \cite[Theorem~A]{OAI26a} recalled in Part~\ref{part:VII}: for every
finite tuple $z$ in $D_p=\{z\in\Cp:|z|_p<p^{-1/(p-1)}\}$, $\trdeg_\Q\Q(z,\exp_pz)\ge\dim_\Q\Span_\Q(z)$;
and the following statement.
\begin{itemize}
\item[$(\mathrm{Z}_{\rm odd})$] The numbers $\zeta_p(n)$, $n$ odd, $n\ge3$, are algebraically
  independent over $\Qbar$.
\end{itemize}
This holds.  By Davidson's theorem \cite[Theorem~1.2(i)]{Dav26}, proved under the comparison results
of \cite[Section~1.1]{Dav26}, which come from the proofs of \cite{OAI26a}, the numbers
$L_p(n,\omega^{1-n})$, $n$ odd, $n\ge3$, are algebraically independent over $\Qbar$, and $\zeta_p(n)$ is
the nonzero rational multiple $p^n(p^n-1)^{-1}L_p(n,\omega^{1-n})$ of each of them
\cite[Examples~2.19, (2.3)]{Fur04} (see also the sentence after \cite[Theorem~1.2]{Dav26}).  The same holds
for the Frobenius-normalized values $p^nL_p(n,\omega^{1-n})$.

\begin{corollary}\label{cor:75.18}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a set $\mathcal E_A$ of odd integers $\ge3$ with $|\mathcal E_A|\le t_A$ such that for
  every finite set $J$ of odd integers $\ge3$ disjoint from $\mathcal E_A$,
  \[
    \trdeg K_A(\zeta_p(n):n\in J)=t_A+|J| .
  \]
\item $\zeta_p(3)$ is transcendental over $K_A$ if and only if $\mathcal E_A$ in \textup{(a)} can be
  chosen with $3\notin\mathcal E_A$.  If $\zeta_p(3)\in\overline{K_A}$, then $3\in\mathcal E_A$ for
  every set $\mathcal E_A$ as in \textup{(a)}.
\item If $A=E$ is an elliptic curve without complex multiplication with supersingular reduction (for
  instance $E_0$ of Proposition~\ref{prop:75.17}), then $|\mathcal E_E|\le t_E\le3$; if moreover $E$ is generic, then
  $t_E=3$ and $\trdeg K_E(\zeta_p(n):n\in J)=3+|J|=t(h^1(E)\oplus Z_J)$ for every finite $J$
  disjoint from $\mathcal E_E$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Take the family of type (B) on the set of odd integers $n\ge3$, with $\rank(J)=|J|$ and
$K(J)=\overline{k_0(\zeta_p(n):n\in J)}$.  It is a predimension family over $k_0$, exact by
$(\mathrm{Z}_{\rm odd})$.  Apply Theorem~\ref{thm:74.7}(f) with $\mathbb L=\overline{K_A}$,
$n=t_A$, and $I'$ the whole set: there is $\mathcal E_A$ with $|\mathcal E_A|\le t_A$ such that
$\trdeg\bigl(K(J)\overline{K_A}\bigr)\ge|J|+t_A$ for every finite $J$ disjoint from $\mathcal E_A$.
The left side is $\trdeg K_A(\zeta_p(n):n\in J)$, and the reverse inequality is clear.

(b) If $3\notin\mathcal E_A$, then (a) with $J=\{3\}$ gives $\trdeg K_A(\zeta_p(3))=t_A+1$, so
$\zeta_p(3)$ is transcendental over $K_A$.  This also proves the last sentence.  Conversely, suppose
$\zeta_p(3)\notin\overline{K_A}$, so that $\Phi_{\mathbb L}(\{3\})=t_A$.  Run the deletion of the
proof of Theorem~\ref{thm:74.7}(f).  At each stage whose minimum $\nu'$ is $<t_A$, the least
minimizer $J'$ satisfies $\Phi_{\mathbb L}(J')=\nu'<t_A=\Phi_{\mathbb L}(\{3\})$ and is nonempty, so
$J'\ne\{3\}$ and $J'$ has an element other than $3$; delete such an element.  The resulting
$\mathcal E_A$ satisfies (a) and does not contain $3$.

(c) By Lemma~\ref{lem:75.1}, $t(E)=3$, and $t_E\le t(E)$.  If $E$ is generic, $t_E=t(E)=3$,
and $t(h^1(E)\oplus Z_J)=3+|J|$ by Lemma~\ref{lem:74.4}.
\end{proof}

\begin{corollary}\label{cor:75.19}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a finite-dimensional $\Q$-subspace $W_A\subset\Cp$ such that for every finite tuple $z$
  in $D_p$ with $V=\Span_\Q(z)$,
  \[
    V\cap W_A=0\ \Longrightarrow\ \trdeg K_A(z,\exp_pz)\ge t_A+\dim_\Q V .
  \]
\item If $A$ is isogenous to all its conjugates $A^\sigma$, $\sigma\in\fD_\iota$ (for instance if $A$
  is defined over $\Q$), then $W_A$ is stable under $\tilde\sigma$ for every $\sigma\in\fD_\iota$; and
  if $V$ has $r$ conjugates $\tilde\sigma_1V,\dots,\tilde\sigma_rV$, $\sigma_i\in\fD_\iota$, in
  direct sum, then
  \[
    \trdeg K_A(z,\exp_pz)\ge t_A+\dim_\Q V-\lfloor t_A/r\rfloor .
  \]
\item For such $A$, and algebraic $p$-units $a_1,\dots,a_m$ of Kummer rank
  \[
    b=\dim_\Q\Span_\Q(\log_pa_1,\dots,\log_pa_m),
  \]
  one has
  \[
    \trdeg K_A(\log_pa_1,\dots,\log_pa_m)=t_A+b
  \]
  whenever the rational multiplicative span of the $a_i$ modulo torsion has $t_A+1$ conjugates under
  $\fD_\iota$ in direct sum; and there is a set of at most $t_A$ rational primes other than $p$ such
  that the same equality holds for every finite family of rational $p$-units whose prime support
  avoids this set.
\end{enumerate}
For an elliptic curve without complex multiplication and with supersingular reduction, $t_E\le3$: four
conjugates suffice in \textup{(c)}, or the deletion of at most three primes.
\end{corollary}
Here an algebraic $p$-unit is an $a\in k_0^\times$ with $|a|_p=1$, and $\log_pa=N_0^{-1}\log_p(a^{N_0})$
for any positive integer $N_0$ for which $a^{N_0}$ lies in the neighbourhood of $1$ on which $\log_p$ is
inverse to $\exp_p$, as in Part~\ref{part:VII}.

\begin{proof}
\emph{The family.}  Let $\mathcal L$ be the finite-dimensional $\Q$-subspaces of $\Cp$, with
$\rank=\dim_\Q$.  For $V\in\mathcal L$ choose a $\Q$-basis $z_1,\dots,z_r$ in $D_p$, by rescaling by
powers of $p$, and let $K(V)$ be the algebraic closure in $\Cp$ of
$k_0(z_1,\dots,z_r,\exp_pz_1,\dots,\exp_pz_r)$.  If $w\in V\cap D_p$ and $Nw=\sum_im_iz_i$ with
$N>0$ and $m_i\in\Z$, then $(\exp_pw)^N=\prod_i(\exp_pz_i)^{m_i}$, because $D_p$ is closed under
addition and negation and $\exp_p$ is a homomorphism there.  This proves that $K(V)$ does not depend on
the basis, that $K(V)\subset K(V')$ for $V\subset V'$, and that $K(V+V')=\overline{K(V)K(V')}$; and
$K(0)=k_0$.  By \cite[Theorem~A]{OAI26a}, and since extending scalars from $\Q$ to $\Qbar$ does not change
transcendence degree, $\operatorname{def}(V)=\trdeg K(V)-\dim V\ge0$.  For $\sigma\in\fD_\iota$, the
isometry $\tilde\sigma$ preserves $D_p$ and commutes with $\exp_p$, whose coefficients are rational, so
$K(\tilde\sigma V)=\tilde\sigma(K(V))$; thus $\fD_\iota$, acting by $V\mapsto\tilde\sigma V$, is a
symmetry group.  For a finite tuple $z$ in $D_p$ with $V=\Span_\Q(z)$, the field
$k_0(z,\exp_pz)$ is algebraic over $K(V)$ and conversely, by the power identity, so
$\trdeg K_A(z,\exp_pz)=\trdeg\bigl(K(V)\overline{K_A}\bigr)$.

(a) Apply Theorem~\ref{thm:74.7}(c) with $\mathbb L=\overline{K_A}$, $n=t_A$, and
$W_A=W_{\mathbb L}$.

(b) If $A$ is isogenous to $A^\sigma$, then $\tilde\sigma(K_A)=K_{A^\sigma}=K_A$ by
Lemmas~\ref{lem:75.2} and~\ref{lem:75.3}, so $\tilde\sigma(\mathbb L)=\mathbb L$ for every
$\sigma\in\fD_\iota$.  Apply Theorem~\ref{thm:74.7}(d) and~(e).

(c) Let $\mathcal K_p$ be the algebraic $p$-units modulo roots of unity, a $\Q$-vector space after
tensoring with $\Q$.  The map $a\mapsto\log_pa$ is well defined (use a common multiple of two admissible
exponents), additive, and vanishes exactly on roots of unity, by the inversion of $\exp_p$ on its disc;
it is $\fD_\iota$-equivariant by its power definition.  For a finite-dimensional subspace $V$ of the
span of logarithms, choose a basis $\log_p(a_i^{N})\in D_p$ whose exponentials $a_i^{N}$ are algebraic;
then $\trdeg K(V)\le\dim V$, and \cite[Theorem~A]{OAI26a} gives equality, so $\operatorname{def}(V)=0$.  By
equivariance, the direct-sum condition on the multiplicative span gives the same condition on the span
$V$ of $\log_pa_1,\dots,\log_pa_m$, and (e) with $r=t_A+1>t_A$ gives
$\trdeg\bigl(K(V)\overline{K_A}\bigr)\ge t_A+b$; since $K(V)$ is algebraic over
$k_0(\log_pa_1,\dots,\log_pa_m)$, this is the lower bound, and the upper bound holds because $b$ of the
logarithms generate the others up to rational multiples.  For rational $p$-units the logarithm space has
the basis $\{\log_pq:q\ne p\text{ a rational prime}\}$, by unique factorization and injectivity modulo
torsion; Theorem~\ref{thm:74.7}(f) in case (V) with this prescribed basis deletes at most $t_A$
primes, after which every finite-dimensional subspace $V$ of the remaining span has
$\Phi_{\mathbb L}(V)\ge t_A$, which is the equality for every family supported on the remaining primes.
The last sentence is the case $t_E\le t(E)=3$ (Lemma~\ref{lem:75.1}).
\end{proof}

\subsection{Morita's gamma function at \texorpdfstring{$1/3$}{1/3}}
\label{sec:75.7}

In this subsection $\Gamma_p\colon\Z_p\to\Z_p^\times$ is Morita's $p$-adic gamma function
\cite{Mor75}, $\log_p$ is the Iwasawa logarithm ($\log_pp=0$, so $\log_p(-1)=0$), and
$f:=\log_p\circ\Gamma_p$, $\psi_p:=f'$.  For a function $g$ on $\Z_p$ we write
$\int_{\Z_p}g(u)\,du:=\lim_hp^{-h}\sum_{0\le j<p^h}g(j)$ for the Volkenborn integral, and $1_\times$
for the indicator function of $\Z_p^\times$.  We use the following classical facts; general
references are \cite{Rob00} and \cite{Sch84}.
\begin{itemize}
\item[$(\Gamma)$] $\Gamma_p$ is continuous with values in $\Z_p^\times$, $\Gamma_p(0)=1$,
  $\Gamma_p(x+1)=-x\Gamma_p(x)$ for $x\in\Z_p^\times$ and $\Gamma_p(x+1)=-\Gamma_p(x)$ for $x\in p\Z_p$
  \cite{Mor75}, \cite[(1.13)]{CF08}; and $\log_p\Gamma_p(1-x)=-\log_p\Gamma_p(x)$ for $x\in\Z_p$
  \cite[Proposition~2.5, (2.13)]{CF08}.  (Indeed $h(x):=\Gamma_p(x)\Gamma_p(1-x)$ satisfies
  $h(x+1)=\pm h(x)$ by the difference relations at $x$ and $-x$, and $h(0)=-1$; so $h=\pm1$ on
  $\Z_{\ge0}$, hence on $\Z_p$ by continuity, and $\log_p(\pm1)=0$.)
\item[$(\mathrm V1)$] For $g$ strictly differentiable on $\Z_p$ the Volkenborn integral exists, and
  $\int g(u+1)\,du-\int g(u)\,du=g'(0)$ \cite[(1.6), (2.2)]{CF08}.  With
  $\|g\|_1:=\max\bigl(\sup|g|,\sup_{x\ne y}|(g(x)-g(y))/(x-y)|\bigr)$, every Volkenborn sum
  $p^{-h}\sum_{0\le j<p^h}g(j)$ has absolute value at most $p\|g\|_1$, so the integral is continuous for
  $\|\cdot\|_1$: the sum for $h=0$ is $g(0)$, and the difference of the sums at $h+1$ and $h$ is
  $p^{-h-1}\sum_{j<p^h}\sum_{0<b<p}bp^h\,\frac{g(j+bp^h)-g(j)}{bp^h}$.
\item[$(\mathrm V2)$] If $\mathcal G$ is twice strictly differentiable on $\Z_p$, for instance locally
  analytic, then $x\mapsto\int\mathcal G(x+u)\,du$ is strictly differentiable with derivative
  $\int\mathcal G'(x+u)\,du$ \cite[(2.3)--(2.4)]{CF08}; for locally analytic $\mathcal G$ this iterates
  to all derivatives.
\item[$(\mathrm W)$] For $n\ge2$,
  \[
    \int_{\Z_p}u^{1-n}\,1_\times(u)\,du=(n-1)\,L_p(n,\omega^{1-n})
  \]
  \cite[Theorems~2.6(1) and~2.12]{Asa23}.  Here $L_p(s,\chi)$ is the Kubota--Leopoldt function,
  given for a primitive character $\chi$ of conductor $f$ by
  \[
    L_p(s,\chi)=\frac1{s-1}\lim_h\frac1{fp^h}\sum_{0\le k<fp^h,\ p\nmid k}\chi(k)\langle k\rangle^{1-s},
    \qquad\langle k\rangle:=k/\omega(k),
  \]
  as recalled there.
\end{itemize}

\begin{lemma}\label{lem:75.20}
Let $p\ge5$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $x\in\Z_p$ and $r\ge1$,
  $f^{(r+1)}(x)=(-1)^{r-1}(r-1)!\int_{\Z_p}(x+u)^{-r}\,1_\times(x+u)\,du$.
\item For $x\in p\Z_p$,
  $\psi_p(x)-\psi_p(0)=\sum_{r\ge1}(-1)^{r-1}L_p(r+1,\omega^{-r})\,x^r$.  So
  $f^{(r+1)}(0)=(-1)^{r-1}r!\,L_p(r+1,\omega^{-r})$, and $f'''(0)=-2L_p(3,\omega^{-2})$.
\item $f'''(1/3)=f'''(2/3)=-26\,L_p(3,\omega^{-2})$.
\end{enumerate}
\end{lemma}

Parts (b) and (c) are instances of \cite[\S28, (28.1)--(28.2) and p.~74]{Dav26}: the Taylor
coefficients of order at least $2$ of $\log_p\Gamma_p$ at rational points are Kubota--Leopoldt
values.  There (b) is stated at $x=1$; the jets of $f$ at $0$ and at $1$ agree, because
$f(x+1)=f(x)$ for $x\in p\Z_p$ by $(\Gamma)$.

\begin{proof}
\emph{Step 0.}  For $n\ge2$,
\begin{equation}\label{eq:75.1}
  L_p(n,\omega^{1-n})=\frac1{n-1}\int_{\Z_p}u^{1-n}\,1_\times(u)\,du ;
\end{equation}
this is $(\mathrm W)$.

(a) Put $\mathcal G(y):=(y\log_py-y)\,1_\times(y)$.  It is locally analytic on $\Z_p$, and
$\mathcal G'(y)=\log_p(y)\,1_\times(y)$.  Put $S(x):=\int\mathcal G(x+u)\,du$.  By $(\mathrm V1)$,
applied to $u\mapsto\mathcal G(x+u)$, $S(x+1)-S(x)=\mathcal G'(x)=\log_p(x)\,1_\times(x)$.  By
$(\Gamma)$ and $\log_p(-1)=0$, $f(x+1)-f(x)=\log_p(x)\,1_\times(x)$.  So $f-S$ is continuous and
$1$-periodic; it is constant on $\Z_{\ge0}$, which is dense, so $f=S+C$ on $\Z_p$ for a constant
$C$.  By $(\mathrm V2)$, $f^{(j)}(x)=\int\mathcal G^{(j)}(x+u)\,du$ for $j\ge1$.  On units,
$\mathcal G^{(r+1)}(y)=(d/dy)^r\log_py=(-1)^{r-1}(r-1)!\,y^{-r}$; on $p\Z_p$, $\mathcal G=0$.

(b) This part does not use $(\mathrm V2)$.  Let $x\in p\Z_p$.  Then $x+u$ is a unit exactly when $u$
is, so $\mathcal G(x+u)=((u+x)\log_p(u+x)-(u+x))\,1_\times(u)$.  For a unit $u$,
\[
  (u+x)\log_p(u+x)-(u+x)=(u\log_pu-u)+x\log_pu+\sum_{r\ge1}\frac{(-1)^{r-1}x^{r+1}}{r(r+1)\,u^r}.
\]
As functions of $u$, the terms of the series have norm $\|\cdot\|_1$ at most $(r+1)|x|^{r+1}$, so the
series converges for $\|\cdot\|_1$ when $|x|\le p^{-1}$, and the Volkenborn integral is continuous for
that norm $(\mathrm V1)$.  Hence, by (a),
\[
  f(x)=f(0)+x\int\log_p(u)\,1_\times(u)\,du+\sum_{r\ge1}(-1)^{r-1}\frac{x^{r+1}}{r(r+1)}
  \int u^{-r}\,1_\times(u)\,du\qquad(x\in p\Z_p),
\]
a power series in $x$ that converges on $p\Z_p$, the integrals being bounded by $p$.  Differentiate
termwise, and use \eqref{eq:75.1} with $n=r+1$: $\int u^{-r}1_\times(u)\,du=r\,L_p(r+1,\omega^{-r})$.

(c) By (a) with $r=2$, $f'''(1/3)=-I$, where, since $3$ is a $p$-adic unit,
\[
  I:=\int(1/3+u)^{-2}\,1_\times(1/3+u)\,du=9\lim_hp^{-h}\sum_{0\le j<p^h}g(1+3j),\qquad
  g(w):=w^{-2}\,1_\times(w).
\]
Below, $O(p^m)$ stands for a $p$-adic number of absolute value at most $Cp^{-m}$, with $C$
independent of $h$.  The integers $1+3j$, $0\le j<p^h$, are the integers $w$ in $[0,3p^h)$ with
$w\equiv1\pmod3$.  For $w$ prime to $3$ the indicator of $w\equiv1\pmod3$ is
$\frac12(1+\chi_3(w))$, where $\chi_3$ is the nontrivial character modulo $3$.  So
\[
  \sum_jg(1+3j)=\tfrac12\sum_{w<3p^h,\,3\nmid w}g(w)+\tfrac12T_h,\qquad T_h:=\sum_{w<3p^h}\chi_3(w)g(w).
\]
\emph{The first sum.}  $\sum_{w<3p^h,\,3\nmid w}g(w)=\sum_{w<3p^h}g(w)-\sum_{w'<p^h}g(3w')$, and
$g(3w')=g(w')/9$.  Moreover $\sum_{w<3p^h}g(w)=\sum_{i<3}\sum_{w<p^h}g(w+ip^h)
=3\sum_{w<p^h}g(w)+3p^h\sum_{w<p^h}g'(w)+O(p^{2h})$, and $\sum_{w<p^h}g'(w)=O(p^h)$ by the
boundedness of Volkenborn sums.  Hence $p^{-h}$ times the first sum tends to
$3\int g-\frac19\int g=\frac{26}9\int g=\frac{26}9\cdot2L_p(3,\omega^{-2})$, by \eqref{eq:75.1}.
\emph{The second sum.}  The substitution $w\mapsto3p^h-w$ is a bijection of the range,
$\chi_3(3p^h-w)=-\chi_3(w)$, $g$ is even, and $g(w-3p^h)=g(w)-3p^hg'(w)+O(p^{2h})$ uniformly, $g$ being
analytic on each unit residue disc with Taylor coefficients of absolute value at most $1$.  So
$2T_h=3p^h\sum_w\chi_3(w)g'(w)+O(p^{2h})$.  The sum $\sum_{w<3p^h}\chi_3(w)g'(w)$ is, up to sign, the
difference of two sums of the form $\sum_{j<p^h}g'(c+3j)$, each $O(p^h)$.  Hence $T_h=O(p^{2h})$ and
$p^{-h}T_h\to0$.
So $I=9\cdot\frac12\cdot\frac{26}9\cdot2L_p(3,\omega^{-2})=26L_p(3,\omega^{-2})$.  For $2/3$ the
indicator is $\frac12(1-\chi_3(w))$ and the limit is the same; alternatively, $f(x)+f(1-x)$ is
locally constant by $(\Gamma)$, so $f'''(2/3)=f'''(1/3)$.
\end{proof}

Let $\mathcal L_p$ be the field generated over $k_0$ by the $p$-adic logarithms $\log_pa$ of all
$a\in k_0^\times$, with $\log_pp=0$.  We use the following theorem of Davidson
\cite[Theorem~1.3, p.~3]{Dav26}, proved under the comparison results of \cite[Section~1.1]{Dav26},
which come from the proofs of \cite{OAI26a}: \emph{the numbers $L_p(m,\chi)$, $m\ge2$, $\chi$ a
primitive even Dirichlet character (the character of conductor one included), are algebraically
independent over $\mathcal L_p$.}  For $m=3$ and $\chi=\omega^{-2}$, which is even, and primitive of
conductor $p$ for $p\ge5$ and of conductor one for $p=2,3$, this applies to $L_p(3,\omega^{-2})$.  We also
use, for $p\equiv2\pmod3$, that $\Gamma_p(1/3)$ is transcendental, and, for $p\equiv3\pmod4$, that
$\Gamma_p(1/4)$ is transcendental \cite[Theorem~1(a), (b)]{Bak26c}; and, for the elliptic curve
$E_\omega\colon y^2=x^3+1$ and $p\equiv2\pmod3$, that
\begin{equation}\label{eq:75.2}
  K_{E_\omega}\subset\overline{k_0(\Gamma_p(1/3))} .
\end{equation}
In fact $K_{E_\omega}=k_0(\xi)$, where $\xi\in k_0^\times\Gamma_p(1/3)^3$ is the number of
\cite[Proposition~5.6]{Bak26c}; this gives \eqref{eq:75.2}.  Indeed, by
Lemma~\ref{lem:75.3} we may replace $E_\omega$ by the curve $E\colon x^3+y^3=1$, which is
isomorphic to it over $k_0$.  Its reduction at $p$ is supersingular, $p$ being inert in
$\Q(\sqrt{-3})$, so $H_E$ is the group of scalars (Lemma~\ref{lem:75.1}\textup{(a)}), and
$X_E=H_E\backslash G_{E,k_0}$ is a closed subvariety of $\Gm\backslash\GL_2=\PGL_2$; hence $K_E$ is
the residue field of $[x_E]$ in $\PGL_2$.  The ring of regular functions on $\PGL_2$ is generated by
the matrix coefficients of the functions $g\mapsto g^{-1}\varphi g$, for $\varphi$ in a basis of the
$2\times2$ matrices, the adjoint representation being faithful on $\PGL_2$ and of determinant~$1$.
The realizations of the endomorphisms $1$, $\tilde\rho$, $\pi$, $\tilde\rho\pi$ of the reduction
\cite[\S5]{Bak26c} form such a basis: in the basis $(\omega,\eta)$ of \cite[Lemma~5.1]{Bak26c},
$\tilde\rho$ is diagonal with the distinct eigenvalues $\zeta,\zeta^{-1}$, $\zeta$ a primitive cube
root of unity, and $\pi$ is invertible and anti-diagonal, since $\pi\tilde\rho=\tilde\rho^{-1}\pi$
\cite[Lemma~5.2]{Bak26c}.  The graphs of these endomorphisms are special classes, and their readings
are the values at $x_E$ of the functions $g\mapsto g^{-1}\varphi g$, the comparison respecting the
K\"unneth decomposition and cup products, as in the proof of Proposition~\ref{prop:75.17}.
So $K_E$ is generated over $k_0$ by the coefficients of the matrices of these four endomorphisms in
the basis $(\omega,\eta)$, and these coefficients generate $k_0(\xi)$ \cite[Remark~5.19]{Bak26c}.

\begin{proposition}\label{prop:75.21}
Let $p\equiv2\pmod3$, $\gamma:=\Gamma_p(1/3)$, and $E_\omega\colon y^2=x^3+1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\gamma$ is algebraic over $\mathcal L_p$, then the numbers $L_p(m,\chi)$, $m\ge2$, $\chi$
  primitive even, are algebraically independent over $\mathcal L_p(\gamma)$, and also over the
  compositum $\mathcal L_pK_{E_\omega}$.  In particular $\gamma$ and $L_p(3,\omega^{-2})$ are
  algebraically independent over $k_0$.
\item If $\gamma$ and $L_p(3,\omega^{-2})$ are algebraically dependent over $k_0$, then $\gamma$ is
  transcendental over $\mathcal L_p$, $\overline{k_0(\gamma)}\cap\overline{\mathcal L_p}=k_0$, and for
  all algebraic $p$-units $a_1,\dots,a_m$ of multiplicative rank $b$ modulo torsion,
  \[
    \trdeg_\Q\Q(\gamma,\log_pa_1,\dots,\log_pa_m)=1+b .
  \]
\end{enumerate}
The same holds with $\Gamma_p(1/4)$ and $p\equiv3\pmod4$ in place of $\gamma$ and $p\equiv2\pmod3$,
except for the statement on $K_{E_\omega}$, and with any $L_p(m,\chi)$, $m\ge2$, $\chi$ primitive
even, in place of $L_p(3,\omega^{-2})$.
\end{proposition}

\begin{proof}
Put $k_1:=\overline{\mathcal L_p}$.
(i) Assume $\gamma\in k_1$.  A family that is algebraically independent over $\mathcal L_p$ is
algebraically independent over its algebraic closure $k_1$, the transcendence degree being unchanged
by an algebraic extension of the base, hence over every subfield of $k_1$ containing $\mathcal L_p$:
over $\mathcal L_p(\gamma)$, and, by \eqref{eq:75.2}, over $\mathcal L_pK_{E_\omega}$.  By the
theorem of Davidson recalled above this applies to the $L_p(m,\chi)$.  For the last sentence, suppose
that $R(\gamma,L_p(3,\omega^{-2}))=0$ with $R\in k_0[X,Y]$ nonzero.  Since $\gamma$ is transcendental
over $k_0$ \cite[Theorem~1(a)]{Bak26c}, $R(\gamma,Y)$ is a nonzero polynomial over $k_0(\gamma)$, so
$L_p(3,\omega^{-2})$ is algebraic over $k_0(\gamma)\subset k_1$, against Davidson's theorem.

(ii) By (i), $\gamma\notin k_1$; that is, $\gamma$ is transcendental over $\mathcal L_p$.  If
$\alpha\in\overline{k_0(\gamma)}\cap k_1$ and $\alpha\notin k_0$, then $\alpha$ is transcendental over
$k_0$, $k_0$ being algebraically closed, and $\gamma$ is algebraic over $k_0(\alpha)$, both lying in a
field of transcendence degree one over $k_0$; so $\gamma\in k_1$, a contradiction.  For the last claim
put $\ell_i:=\log_pa_i\in\mathcal L_p$.  The map $a\mapsto\log_pa$ on algebraic $p$-units is
additive and vanishes exactly on the roots of unity (proof of Corollary~\ref{cor:75.19}), so the
$\Q$-span of the $\ell_i$ has dimension $b$.  Replacing the $a_i$ by powers whose logarithms lie in
$D_p$, \cite[Theorem~A]{OAI26a}, applied to a $\Q$-basis of that span, whose exponentials are
algebraic, gives $\trdeg_{k_0}k_0(\ell_1,\dots,\ell_m)\ge b$, and the span gives $\le b$.  Since
$\gamma$ is transcendental over $\mathcal L_p\supset k_0(\ell_1,\dots,\ell_m)$, the transcendence
degree of $k_0(\gamma,\ell_1,\dots,\ell_m)$ over $k_0$ is $1+b$, and it equals the transcendence degree
over $\Q$ of $\Q(\gamma,\ell_1,\dots,\ell_m)$, since $k_0$ is algebraic over $\Q$.

For $\Gamma_p(1/4)$ and $p\equiv3\pmod4$ the same argument applies with \cite[Theorem~1(b)]{Bak26c};
and the argument uses of $L_p(3,\omega^{-2})$ only that it is one of the values in Davidson's theorem.
\end{proof}

\subsection{Joint Galois images}
\label{sec:75.8}

\begin{lemma}\label{lem:75.22}
Let $F\subset\Qbar$ be a number field, $\ell$ a prime, $\Gamma_F:=\Gal(\Qbar/F)$,
$\chi\colon\Gamma_F\to\Z_\ell^\times$ the $\ell$-adic cyclotomic character, and
$\Gamma_0:=\ker\chi=\Gal(\Qbar/F(\mu_{\ell^\infty}))$.  Let $n_1,\dots,n_r$ be nonzero integers and
$b=(b_i)\colon\Gamma_F\to\Z_\ell^r$ a continuous map with $b_i(gh)=b_i(g)+\chi(g)^{n_i}b_i(h)$.  Assume
that $b(\Gamma_0)$ is open in $\Z_\ell^r$.  Let $E$ be an elliptic curve over $F$, with or without
complex multiplication, and $\rho_E\colon\Gamma_F\to\GL(T_\ell E)$.  Then the image of
\[
  \Gamma_0\to\Z_\ell^r\times\GL(T_\ell E),\qquad\sigma\mapsto(b(\sigma),\rho_E(\sigma)),
\]
is open in $b(\Gamma_0)\times\rho_E(\Gamma_0)$.  In particular
$b\bigl(\Gal(\Qbar/F(\mu_{\ell^\infty},E[\ell^\infty]))\bigr)$ is open in $\Z_\ell^r$.
\end{lemma}

\begin{proof}
\emph{Step 1.}  For $g\in\Gamma_F$ and $\sigma\in\Gamma_0$, $b_i(g\sigma g^{-1})=\chi(g)^{n_i}b_i(\sigma)$.
Indeed the cocycle rule gives $b_i(1)=0$ and $b_i(g^{-1})=-\chi(g)^{-n_i}b_i(g)$, and then
$b_i(g\sigma g^{-1})=b_i(g)+\chi(g)^{n_i}\bigl[b_i(\sigma)+\chi(\sigma)^{n_i}b_i(g^{-1})\bigr]
=\chi(g)^{n_i}b_i(\sigma)$, because $\chi(\sigma)=1$.  In particular $b$ restricted to $\Gamma_0$ is a
homomorphism.

\emph{Step 2.}  Put $A:=b(\Gamma_0)$, an open subgroup of $\Z_\ell^r$, and $R:=\rho_E(\Gamma_0)$.  The
Weil pairing gives $\det\rho_E=\chi$, so $R\subset\SL(T_\ell E)$; in fact
$R=\rho_E(\Gamma_F)\cap\SL(T_\ell E)$.  Let $\widetilde\Gamma\subset A\times R$ be the image of
$\Gamma_0$; it is closed and projects onto both factors.  Put $N_A:=\{a:(a,1)\in\widetilde\Gamma\}$
and $N_R:=\{x:(0,x)\in\widetilde\Gamma\}$.  Then
$N_A=b\bigl(\Gal(\Qbar/F(\mu_{\ell^\infty},E[\ell^\infty]))\bigr)$, $\widetilde\Gamma\supset N_A\times N_R$,
and $\widetilde\Gamma$ defines an isomorphism of profinite groups $\mathcal Q:=A/N_A\cong R/N_R$
(Goursat).  It is enough to prove that $\mathcal Q$ is finite: then $N_A$ and $N_R$ are closed of
finite index, hence open, and $\widetilde\Gamma\supset N_A\times N_R$ is open in $A\times R$.

\emph{Step 3.}  $\Gamma_0$ is normal in $\Gamma_F$.  By Step~1, conjugation by $g\in\Gamma_F$ carries
$(b(\sigma),\rho_E(\sigma))$ to $(D_g\,b(\sigma),\rho_E(g)\rho_E(\sigma)\rho_E(g)^{-1})$, with
$D_g:=\operatorname{diag}(\chi(g)^{n_i})$.  So $\widetilde\Gamma$, $N_A$ and $N_R$ are stable, and the
isomorphism of Step~2 carries the action of $D_g$ on $\mathcal Q$ to the action of conjugation by
$\rho_E(g)$ on $R/N_R$.

\emph{Step 4: $E$ without complex multiplication.}  By Serre's open image theorem
\cite[\S4.4, Th\'eor\`eme~3, p.~299]{Ser72}, the image of $\Gamma_F$ in $\prod_\ell\GL(T_\ell E)$ is open, so
its projection $\rho_E(\Gamma_F)$ is open in $\GL(T_\ell E)$, and $R$ is open in $\SL_2(\Z_\ell)$.  Then $R$ contains the upper and lower unipotent matrices with entries in
$\ell^c\Z_\ell$ and the matrices $\operatorname{diag}(t,t^{-1})$, $t\in1+\ell^c\Z_\ell$, for some
$c\ge2$, and the commutator of $\operatorname{diag}(t,t^{-1})$ with the upper unipotent matrix of entry
$x$ is the upper unipotent matrix of entry $(t^2-1)x$.  So the commutator subgroup of $R$ contains the
unipotent matrices with entries in $\ell^{2c+1}\Z_\ell$, upper and lower.  The closed subgroup they
generate has Lie algebra $\mathfrak{sl}_2$, as it contains $e$, $f$ and $[e,f]$, so it is open in
$\SL_2(\Z_\ell)$.  The group $\mathcal Q$ is abelian, being a quotient of $A$, and a continuous
quotient of $R$; the kernel of $R\to\mathcal Q$ is closed and contains the commutators, so it is open,
and $\mathcal Q$ is finite.

\emph{Step 5: $E$ with complex multiplication.}  Replace $F$ by a finite extension $F'$ over which all
endomorphisms of $E$ are defined.  This is harmless: $\Gamma_0':=\Gamma_0\cap\Gamma_{F'}$ has finite
index in $\Gamma_0$, so $b(\Gamma_0')$ is open; the image of $\Gamma_0'$ is contained in that of
$\Gamma_0$, and $b(\Gamma_0')\times\rho_E(\Gamma_0')$ is open in $b(\Gamma_0)\times\rho_E(\Gamma_0)$.
Over $F'$, $\End(E)\otimes\Q_\ell=K\otimes\Q_\ell$, $K$ the field of complex multiplication, is
commutative semisimple of rank $2$ and acts faithfully on the two-dimensional $V_\ell E$, so $V_\ell E$
is free of rank one over it, and its commutant in $\End(V_\ell E)$ is $K\otimes\Q_\ell$ itself.  Hence
$\rho_E(\Gamma_{F'})\subset(K\otimes\Q_\ell)^\times$ is abelian.  Then conjugation by $\rho_E(g)$ is
trivial on $R$, and by Step~3, $(D_g-1)A\subset N_A$ for every $g\in\Gamma_{F'}$.  The image
$\chi(\Gamma_{F'})$ is open in $\Z_\ell^\times$, so there is $g$ with $u:=\chi(g)\in1+\ell^2\Z_\ell$,
$u\ne1$.  Such a $u$ is not a root of unity, so $u^{n_i}\ne1$ for every $i$, the $n_i$ being nonzero,
and $D_g-1$ is a diagonal matrix with nonzero entries.  Since $A$ contains $\ell^e\Z_\ell^r$ for some
$e$, $(D_g-1)A$ is open.  So $N_A$ is open in $A$, and $\mathcal Q$ is finite.
\end{proof}

\begin{remark}\label{rem:75.23}
The hypothesis that every $n_i$ is nonzero is needed when $E$ has complex multiplication.  Let $K$ be
an imaginary quadratic field of class number one (for instance $\Q(i)$), $E$ an elliptic curve over
$K$ with complex multiplication by $\mathcal O_K$, and $b\colon\Gamma_K\to\Z_\ell$ the homomorphism of the anticyclotomic
$\Z_\ell$-extension of $K$, a cocycle with $n=0$.  Then $b(\Gamma_0)$ is open, but
$K(E[\ell^\infty])$ contains the anticyclotomic $\Z_\ell$-extension, so $b$ vanishes on
$\Gal(\Qbar/K(\mu_{\ell^\infty},E[\ell^\infty]))$.
\end{remark}

\begin{proof}
Let $\widetilde K$ be the anticyclotomic $\Z_\ell$-extension, $L:=K(E[\ell^\infty])$, and $c$ a
complex conjugation.  The fields $\widetilde K$ and $K(\mu_{\ell^\infty})$ are Galois over $\Q$.

\emph{$b(\Gamma_0)$ is open.}  It is $\Gal(\widetilde K/\widetilde K\cap K(\mu_{\ell^\infty}))$.
Conjugation by $c$ acts by $-1$ on $\Gal(\widetilde K/K)$, by the definition of the anticyclotomic
extension, and trivially on $\Gal(K(\mu_{\ell^\infty})/K)$, since $K(\mu_{\ell^\infty})$ is abelian over
$\Q$.  So it acts by both $-1$ and $+1$ on $\Gal(\widetilde K\cap K(\mu_{\ell^\infty})/K)$, a quotient of
each; that group is killed by $2$, and, being a quotient of $\Z_\ell$, it has order at most $2$.

\emph{$\widetilde K\subset L$.}  The endomorphisms of $E$ are defined over $K$: for $\tau\in\Gamma_K$
and an endomorphism $\varphi$ with $\varphi^*\omega=a\omega$ on an invariant differential $\omega$
over $K$, one has $(\tau\varphi)^*\omega=\tau(a)\omega$; the numbers $a$ form a subring of $\Qbar$
isomorphic to $\cO_K$, hence equal to $\cO_K\subset K$, so $\tau(a)=a$, and $\varphi$ is determined by
$a$, so $\tau\varphi=\varphi$.
Hence $\Gamma_K$ acts on $T_\ell E$ through the commutant $(\cO_K\otimes\Z_\ell)^\times$ of
$\cO_K\otimes\Z_\ell$, and $\Gal(L/K)$ is abelian.  Its image is open in
$(\cO_K\otimes\Z_\ell)^\times$.  Indeed $K$ has class number one, so $j(E)\in\Q$, and $E$ is the twist
by a character of finite order of an elliptic curve $E_0$ over $\Q$ with $j(E_0)=j(E)$; the image of
$\Gamma_\Q$ under the adelic representation of $E_0$ has finite index in the group
$\mathcal N_{\delta,\phi}$ of \cite[Theorem~1.2(1)]{LR22}, which contains the Cartan group
$\mathcal C_{\delta,\phi}\cong\varprojlim_N(\cO_K/N\cO_K)^\times$ with index $2$
\cite[Theorem~1.1(1)]{LR22}; the image of $\Gamma_K$ lies in $\mathcal C_{\delta,\phi}$ with finite
index, a twist of finite order changes it only up to finite index, and the projection to the
$\ell$-component is open.  So $\Gal(L/K)$ has $\Z_\ell$-rank $2$.

Let $M:=L\widetilde K$, abelian over $K$.  It is unramified outside $\ell$ and the primes of bad
reduction of $E$: at a prime $v\nmid\ell$ of good reduction, reduction is injective on $E[\ell^n]$,
so inertia acts trivially; and $\widetilde K$, a $\Z_\ell$-extension, is unramified outside $\ell$.  By class field theory the Galois group of the maximal abelian extension
of $K$ unramified outside a finite set $S$ of primes is an extension of the class group, which is
finite, by a quotient of $\prod_{v\in S}\cO_v^\times$; for $v\nmid\ell$ the pro-$\ell$ part of
$\cO_v^\times$ is finite, and $\prod_{v\mid\ell}\cO_v^\times$ has $\Z_\ell$-rank $[K:\Q]=2$.  So
$\Gal(M/K)$ has $\Z_\ell$-rank at most $2$, and $\Gal(M/L)$ has $\Z_\ell$-rank $0$.
Restriction embeds $\Gal(M/L)$ into $\Gal(\widetilde K/K)\cong\Z_\ell$, and a closed subgroup of $\Z_\ell$ of
$\Z_\ell$-rank $0$ is trivial, so $\Gal(M/L)$ is trivial and $\widetilde K\subset L$.  Hence $b$ vanishes on
$\Gal(\Qbar/L)\supset\Gal(\Qbar/K(\mu_{\ell^\infty},E[\ell^\infty]))$.
\end{proof}

\subsection{A joint measure}
\label{sec:75.9}

\begin{theorem}\label{thm:75.24}
Let $E$ and $\sigma$ be as in Theorem~\ref{thm:75.11}.  Let $\mathbf r$ be a finite list of readings of
$E$, let $X$ be its Zariski closure over $k_0$, and let $\mathbf r''=\tilde\sigma(\mathbf r)$, the
corresponding list of readings of $E^\sigma$ (Lemma~\ref{lem:75.2}).  Assume
$(\mathrm{Meas})_{E\times E^\sigma}$ for the list $(\mathbf r,\mathbf r'')$.  Fix $D\ge1$ and $e\ge1$.
There are $C_1,C_2>0$, depending only on $E$, $\sigma$, $\mathbf r$, $D$ and $e$, such that the
following holds.  Let $F_P\subset k_0$ be a number field with $[F_P:\Q]\le e$, and let
$P\in\cO_{F_P}[Z,T]$, where $Z$ is a vector of variables of the length of $\mathbf r$ and $T$ is one
variable, have total degree at most $D$ and house at most $\beta$, $\beta\ge2$, with
\begin{equation}\label{eq:75.3}
  \text{for no } c\in k_0 \text{ does } P(\cdot,c) \text{ vanish identically on } X.
\end{equation}
Then for \emph{every} $\theta\in\Cp$ with $\tilde\sigma(\theta)=\theta$,
\[
  -\log|P(\mathbf r,\theta)|_p\le C_1(1+\log\beta)^{C_2}+2D^2\log^+\max(|\mathbf r|_p,|\theta|_p),
\]
where $|\mathbf r|_p$ is the largest absolute value of an entry of $\mathbf r$ and
$\log^+y=\max(0,\log y)$.
\end{theorem}

\begin{proof}
\emph{Step 1.}  Write $P=\sum_jc_j(Z)T^j$ and let $d$ be the largest $j$ with $c_j\notin I(X)$, the
ideal of $X$; it exists by \eqref{eq:75.3}.  If $d=0$, then $P(\mathbf r,\theta)=c_0(\mathbf r)$, and
$(\mathrm{Meas})_{E\times E^\sigma}$ gives the bound (by Step~3, $X$ is the Zariski closure of the
orbit of $\mathbf r$, so $c_0$ is not zero on it).  Let $d\ge1$.  Put
$P_1=\sum_{j\le d}c_jT^j$ and $P_2=\sum_{j\le d}\sigma(c_j)(Z'')T^j$, where $\sigma$ acts on the
coefficients and $Z''$ is a second vector of variables.  Then $P_1(\mathbf r,T)=P(\mathbf r,T)$, and
$P_2(\mathbf r'',\theta)=\tilde\sigma(P(\mathbf r,\theta))$, because
$\tilde\sigma\circ\iota=\iota\circ\sigma$ on the coefficients and $\tilde\sigma(\theta)=\theta$; so
$|P_2(\mathbf r'',\theta)|_p=|P(\mathbf r,\theta)|_p$, as $\tilde\sigma$ is an isometry.

\emph{Step 2.}  Let $R(Z,Z'')=\Res_T(P_1,P_2)$, the Sylvester determinant for the formal degrees
$(d,d)$.  Then $R=UP_1+VP_2$ with $U,V$ polynomials in $(Z,Z'',T)$ with integral algebraic coefficients,
obtained from the adjugate, of total degree at most $(2d-1)D+d-1\le2D^2$.  Evaluating at
$(\mathbf r,\mathbf r'',\theta)$, and using that integral coefficients have $p$-adic absolute value at
most $1$ and that $|\mathbf r''|_p=|\mathbf r|_p$,
\[
  |R(\mathbf r,\mathbf r'')|_p\le\max(1,|\mathbf r|_p,|\theta|_p)^{2D^2}\,|P(\mathbf r,\theta)|_p .
\]

\emph{Step 3: $R(\mathbf r,\mathbf r'')\ne0$.}  The readings are regular functions on $X_E$, resp.\
$X_{E^\sigma}$, since the special classes are fixed by the special groups, and these contain the
scalars.  By the proof of Lemma~\ref{lem:75.7}, the map from the orbit of $(\mathbf r,\mathbf r'')$
under $G_{E\times E^\sigma}$ to the product of the orbits of $\mathbf r$ under $G_E$ and of
$\mathbf r''$ under $G_{E^\sigma}$ is onto on $k_0$-points, so the Zariski closure of the joint orbit is
the product of the two closures.  By $(\mathrm{Meas})_{E\times E^\sigma}$ the point
$(\mathbf r,\mathbf r'')$ is generic in that closure (\S\ref{sec:75.1}).  Hence $\mathbf r$ is
generic in the closure of its orbit, which is therefore $X$, and the fields $k_0(\mathbf r)$ and
$k_0(\mathbf r'')$ are free over $k_0$; by Lemma~\ref{lem:75.8},
$\overline{k_0(\mathbf r)}\cap\overline{k_0(\mathbf r'')}=k_0$.  The leading coefficients
$c_d(\mathbf r)$ and $\tilde\sigma(c_d(\mathbf r))$ are nonzero, because $c_d\notin I(X)$.  So
$R(\mathbf r,\mathbf r'')=0$ would give a common root $\rho\in\Cp$ of $P(\mathbf r,T)$ and
$P_2(\mathbf r'',T)$, algebraic over $k_0(\mathbf r)$ and over $k_0(\mathbf r'')$, hence $\rho\in k_0$.
Then $P(\cdot,\rho)\in k_0[Z]$ vanishes at $\mathbf r$, hence on $X$, against \eqref{eq:75.3}.

\emph{Step 4.}  $R$ has integral coefficients in $F_P\sigma(F_P)$, a field of degree at most $e^2$, total
degree at most $2dD\le2D^2$, and house at most $(2d)!\,(N_D\beta)^{2d}$, where $N_D$ is the number of
monomials of degree at most $D$ in $(Z,T)$.  By Step~3 its composite with the orbit map is not
identically zero.  $(\mathrm{Meas})_{E\times E^\sigma}$ for the list $(\mathbf r,\mathbf r'')$, with the
bounds $(2D^2,e^2)$, gives $-\log|R(\mathbf r,\mathbf r'')|_p\le C_1(1+\log\beta)^{C_2}$ after
enlarging the constants, since $d\le D$ is bounded.

\emph{Step 5.}  Steps 2 and 4 give the claim.
\end{proof}

\part{The Dwork pencil, Calabi--Yau discs, modular forms and Honda logarithms}\label{part:XIII}
This part treats the invariant part of the cohomology of the Dwork pencil of quintic threefolds: its
Mumford--Tate groups at the points $p/(p+1)$ and on the orbit of $11/12$ (Theorem~\ref{thm:K}), the
comparison of filtered Frobenius modules over the residue disc of the Fermat point, and lower bounds for
polynomials in the values of the transport.  It does not use the exclusion theorem.  The sections that
follow it treat the pencil near its point of maximal unipotent monodromy (Section~\ref{sec:80}),
ordinary discs of Calabi--Yau type, motives of modular forms and the values of Honda
logarithms.

\section{The invariant part of the Dwork pencil}
\label{sec:76}

This part treats the rank-four variation of Hodge structure cut out of the cohomology of the
Dwork pencil of quintic threefolds by the invariants of its standard symmetry group.  Its
Mumford--Tate group is computed at the rational points $p/(p+1)$ and on the forward orbit of
$11/12$ under $\psi\mapsto\psi^{11}$ (\S\ref{sec:77}); at a prime $p\equiv1\pmod5$ the
filtered Frobenius modules of the fibres over the whole residue disc of the Fermat point are
compared with that of $p/(p+1)$ (\S\ref{sec:78}); and lower bounds are proved for
polynomials in the values of the horizontal transport at $p/(p+1)$, for $p$ large, and on the
forward orbit of $11/12$ at the prime $11$ (\S\ref{sec:79}).  Its fibres at the points
$p/(p+1)$, $p\ne5$ a prime, are not of abelian type (Proposition~\ref{prop:77.4}(3)).
Nothing in this part uses the
exclusion theorem of Part~\ref{part:I}.

\subsection{Notation for this part}
\label{sec:76.1}

The symbols of Theorem~\ref{thm:3.1} and of the frame of \S\ref{sec:1.1} do not occur
in this part.  The parameter of the pencil is written $\psi$ (not $z$), and the letters $\eta$,
$N$, $d$, $L$, $\ell$, $m$, $h$, $u$, $v$, $w$, $k$, $S$ have the local meanings fixed below.
Throughout, $k_0=\Qbar$ is the algebraic closure of $\Q$ in $\C$; when a prime $p$ is fixed we
also fix an embedding $k_0\hookrightarrow\Cp$, write $v$ for the valuation of $\Cp$ with
$v(p)=1$, and $\cO_{\Cp}$, $\mathfrak m$ for the ring of integers of $\Cp$ and its maximal
ideal.  For an algebraic number $a$ (or a finite vector of algebraic numbers) $h(a)$ is the
absolute logarithmic (projective) Weil height.  For a polynomial $P$ with algebraic
coefficients $P_\nu$, $h(P)$ is the height of its coefficient vector, $\Q(P)$ is the field
generated by the ratios of its coefficients, and $B_P=[\Q(P):\Q]$.  We write $\xi$ for a fifth
root of unity, $\zeta_5$ for a primitive one in $k_0$, and $\theta=\psi\,d/d\psi$.

\subsection{The family and its invariant part}
\label{sec:76.2}

Let $X\to S=\A^1\smallsetminus\mu_5$ be the family of quintic threefolds
\begin{equation}\label{eq:76.1}
  X_\psi:\quad \sum_{j=1}^5X_j^5-5\psi\,X_1X_2X_3X_4X_5=0\qquad\text{in }\mathbb P^4,
\end{equation}
over $\Z[1/5]$; the fibre $X_\psi$ is smooth over a field of characteristic $\ne5$ exactly when
$\psi^5\ne1$.  Write $M=X_1\cdots X_5$, $F_\psi=\sum_jX_j^5-5\psi M$, and let
\[
  \mathfrak G=\Bigl\{(\xi_1,\dots,\xi_5)\in\mu_5^5:\ \prod_j\xi_j=1\Bigr\}\big/\mu_5
\]
(the diagonal $\mu_5$ acting trivially on $\mathbb P^4$), acting on each $X_\psi$ by
$X_j\mapsto\xi_jX_j$.  The projector $e_{\mathfrak G}=|\mathfrak G|^{-1}\sum_{g\in\mathfrak
G}g^*$ is stable under $\Gal(k_0/\Q)$, which permutes $\mathfrak G$, so it is an algebraic
correspondence defined over $\Q$ with denominator a power of $5$; it acts compatibly on the
Betti, algebraic de Rham, $\ell$-adic and crystalline realizations.  We put
\[
  V_\psi=e_{\mathfrak G}H^3(X_\psi)
\]
in each realization, and $V$ for the corresponding summand of $H^3_\dR(X/S)$ with its
Gauss--Manin connection $\nabla$ \cite{KO68}.  The cup product and the trace map
$H^6(X_\psi)\to\Q(-3)$ define an alternating pairing $\langle\ ,\ \rangle$ on $V_\psi$, which
is horizontal and perfect.

Let $\Omega=\sum_j(-1)^{j-1}X_j\,dX_1\wedge\cdots\wedge\widehat{dX_j}\wedge\cdots\wedge dX_5$
and let $\eta_\psi\in H^3_\dR(X_\psi)$ be the Griffiths residue of $\Omega/F_\psi$
\cite{Gri69}.  Each $g\in\mathfrak G$ multiplies $\Omega$ by $\prod_j\xi_j=1$ and fixes
$F_\psi$, so $\eta_\psi\in V_\psi$.  For $\xi\in\mu_5$ the map
$(X_1:\cdots:X_5)\mapsto(\xi^{-1}X_1:X_2:\cdots:X_5)$ is an isomorphism
$\phi_\xi\colon X_\psi\to X_{\xi\psi}$ commuting with $\mathfrak G$; let
$R_\xi(\psi)=(\phi_\xi^{-1})^*\colon V_\psi\to V_{\xi\psi}$.  Pulling $\Omega/F_\psi$ back by
$\phi_\xi^{-1}$ gives $\xi\,\Omega/F_{\xi\psi}$, so
\begin{equation}\label{eq:76.2}
  R_\xi(\psi)\,\eta_\psi=\xi\,\eta_{\xi\psi},\qquad
  R_\xi(\psi)\,(\nabla^i_{d/d\psi}\eta)_\psi=\xi^{i+1}(\nabla^i_{d/d\psi}\eta)_{\xi\psi},
\end{equation}
the second identity by differentiating the first $i$ times, since $\phi_\xi$ covers
$\psi\mapsto\xi\psi$.  Put $U=V_0$, the invariant part of the cohomology of the Fermat
quintic, and
\begin{equation}\label{eq:76.3}
  e_i=\frac1{i!}\,(\nabla^i_{d/d\psi}\eta)_{\psi=0}\in U\qquad(0\le i\le3).
\end{equation}
By \eqref{eq:76.2}, $R_\xi(0)e_i=\xi^{i+1}e_i$.  By Griffiths' description of the
primitive cohomology of a smooth hypersurface by residues and the Jacobian ring
\cite{Gri69}, the $\mathfrak G$-invariant part of the Jacobian ring
$\C[X_1,\dots,X_5]/(X_1^4,\dots,X_5^4)$ of the Fermat quintic in the degrees $5q$, $0\le q\le
3$, is spanned by $M^q$, and $e_q$ is a nonzero multiple of the residue of
$M^q\Omega/F_0^{q+1}$; so $e_0,\dots,e_3$ is a basis of $U$, the Hodge numbers of $V_\psi$ are
$(1,1,1,1)$, and $e_q$ spans the $(3-q,q)$-part of $U$.
The four characters $\xi\mapsto\xi^{i+1}$ of $R_\xi(0)$ on the lines $k_0e_i$ are distinct, and
the pairing is invariant under $R_\xi(0)$ (an automorphism of $X_0$); so the only nonzero
pairings among the $e_i$ are $\langle e_0,e_3\rangle$ and $\langle e_1,e_2\rangle$ (and their
negatives).  We write
\[
  T=\{\mathrm{diag}(t_0,t_1,t_2,t_3):t_0t_3=t_1t_2\},\qquad
  T^1=\{\mathrm{diag}(a,b,b^{-1},a^{-1})\}=T\cap\Sp(U)
\]
for the diagonal similitude torus of the de Rham realization $U$ in the basis $e_i$ (a split
torus over $\Q$ of dimension three) and its symplectic part.

For $\psi$ in a disc around $0$ on which the transport is defined (complex, or $p$-adic as in
Lemma~\ref{lem:76.2}), let $A_\psi\colon U\to V_\psi$ be the horizontal transport of
$(V,\nabla)$ from $0$ to $\psi$.  Since $\phi_\xi$ is an isomorphism of families covering
$\psi\mapsto\xi\psi$, transport commutes with it:
\begin{equation}\label{eq:76.4}
  A_{\xi\psi}=R_\xi(\psi)\,A_\psi\,R_\xi(0)^{-1}.
\end{equation}
Define the four coordinate functions $f_i$ by
\begin{equation}\label{eq:76.5}
  A_\psi^{-1}\eta_\psi=\sum_{i=0}^3f_i(\psi)\,e_i,\qquad f=(f_0,f_1,f_2,f_3)^t .
\end{equation}

\begin{lemma}\label{lem:76.1}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Each $f_i$, and every period of $\eta_\psi$, satisfies
\begin{equation}\label{eq:76.6}
  \bigl[\theta(\theta-1)(\theta-2)(\theta-3)-\psi^5(\theta+1)^4\bigr]f=0 .
\end{equation}
\item $f_i(\psi)=\sum_{N\ge0,\ N\equiv i\ (5)}c_{i,N}\psi^N$ with
\begin{equation}\label{eq:76.7}
  c_{i,N}=\frac{i!}{N!}\Bigl(\prod_{\substack{1\le j\le N\\ j\equiv i+1\ (5)}}j\Bigr)^5 ;
\end{equation}
in particular $f_i(\psi)=\psi^i(1+b_i\psi^5+O(\psi^{10}))$ with
\begin{equation}\label{eq:76.8}
  b_0=\tfrac1{120},\quad b_1=\tfrac2{45},\quad b_2=\tfrac{27}{280},\quad b_3=\tfrac{16}{105}.
\end{equation}
\item The Wronskian $W$ of $f_0,\dots,f_3$ is $W(\psi)=12\,(1-\psi^5)^{-2}$.  In particular
  the vectors $f,f',f'',f'''$ are linearly independent at every $\psi$ with $\psi^5\ne1$ at
  which the series converge, and they are the transports $A_\psi^{-1}(\nabla^k\eta)_\psi$,
  $0\le k\le3$.
\item For $\psi^5\ne1$ the Hodge filtration of $V_\psi$ satisfies
  $F^3V_\psi=\langle\eta_\psi\rangle$ and $F^2V_\psi=\langle\eta_\psi,(\nabla\eta)_\psi\rangle$;
  hence $A_\psi^{-1}F^3V_\psi=\langle f(\psi)\rangle$ and, for $\psi\ne0$,
  $A_\psi^{-1}F^2V_\psi=\langle f(\psi),\theta f(\psi)\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\Pi(a,b)$ be a local period of the residue of $\Omega/F_{a,b}$, where
$F_{a,b}=\sum_ja_jX_j^5-5bM$, and put $f(\psi)=\Pi(1,\psi)$.  Differentiating under the
integral (equivalently, in algebraic de Rham cohomology before taking the residue),
$\partial_b(M^k\Omega/F^{k+1})=5(k+1)M^{k+1}\Omega/F^{k+2}$ and
$\partial_{a_j}(\Omega/F)=-X_j^5\Omega/F^2$, so
\[
  \partial_b^5\,\frac{\Omega}{F}=5^5\,5!\,\frac{M^5\Omega}{F^6},\qquad
  \prod_{j=1}^5\partial_{a_j}\,\frac{\Omega}{F}=-5!\,\frac{\prod_jX_j^5\,\Omega}{F^6}
  =-5!\,\frac{M^5\Omega}{F^6},
\]
whence $\partial_b^5\Pi=-5^5\,\partial_{a_1}\cdots\partial_{a_5}\Pi$.  The substitution
$X_j=a_j^{-1/5}Y_j$ multiplies $\Omega$ and $M$ by $A^{-1/5}$, $A=\prod_ja_j$, and carries
$\sum a_jX_j^5$ to $\sum Y_j^5$, so $\Pi(a,b)=A^{-1/5}f(bA^{-1/5})$.  Hence
$a_j\partial_{a_j}\Pi=-\tfrac15(\theta_b+1)\Pi$ with $\theta_b=b\,\partial_b$, and these
operators preserve the form $A^{-1/5}g(bA^{-1/5})$; since
$\prod_j\partial_{a_j}=(\prod_ja_j)^{-1}\prod_j(a_j\partial_{a_j})$ for distinct variables, at
$a=(1,\dots,1)$ we get $f^{(5)}=-5^5(-\tfrac15)^5(\theta+1)^5f=(\theta+1)^5f$.  Multiplying by
$\psi^5$ and using $\psi^5\partial^5=\theta(\theta-1)\cdots(\theta-4)$ and
$(\theta-4)\psi^5=\psi^5(\theta+1)$,
\[
  (\theta-4)\,\bigl[\theta(\theta-1)(\theta-2)(\theta-3)-\psi^5(\theta+1)^4\bigr]f=0 .
\]
The same computation holds for the class $\eta$ with $\nabla$ in place of $d/d\psi$, so
$g=L(\nabla)\eta$, where $L$ is the operator in \eqref{eq:76.6}, satisfies
$(\theta-4)g=0$; its transport $G(\psi)=A_\psi^{-1}g_\psi\in U[[\psi]]$ then satisfies
$\psi G'=4G$, so $G=c\,\psi^4$ with $c\in U$.  Since
$A_\psi^{-1}\eta_\psi=\sum_N\psi^N(\nabla^N\eta)_0/N!$ (Taylor's formula for horizontal
transport), the coefficient of $\psi^4$ in $G$ is
$4!\,(\nabla^4\eta)_0/4!=(\nabla^4\eta)_0$, the $\psi^5$-term contributing nothing in degree
four.  By \eqref{eq:76.2}, $(\nabla^4\eta)_0$ lies in the eigenspace of $R_\xi(0)$ for the
character $\xi^5=1$, which does not occur in $U$; so $c=0$, $L(\nabla)\eta=0$, and (1) follows
for $f$ and for every period.

(2) Again by \eqref{eq:76.2}, $(\nabla^N\eta)_0$ lies in the line of character
$\xi^{N+1}$, which is $k_0e_i$ if $N\equiv i\pmod5$ with $0\le i\le3$ and is zero if
$N\equiv4\pmod5$; so $f_i$ is supported on exponents $N\equiv i\pmod5$, and $c_{i,i}=1$ by
\eqref{eq:76.3}.  Inserting $\sum_Nc_N\psi^N$ in \eqref{eq:76.6} gives
$N(N-1)(N-2)(N-3)\,c_N=(N-4)^4c_{N-5}$.  The right side of \eqref{eq:76.7} is $1$ at
$N=i$ (the product is empty, as $i+1-5<1$) and its ratio at $N$ and $N-5$ is
$\frac{(N-5)!}{N!}(N-4)^5=\frac{(N-4)^4}{N(N-1)(N-2)(N-3)}$, the one new factor being
$j=N-4\equiv i+1$.  The values \eqref{eq:76.8} are
$c_{i,i+5}=(i+1)^4/((i+2)(i+3)(i+4)(i+5))$.

(3) In ordinary derivatives, $\theta(\theta-1)(\theta-2)(\theta-3)=\psi^4D^4$ and
$\psi^5(\theta+1)^4=\psi^9D^4+10\psi^8D^3+\cdots$ ($D=d/d\psi$), so \eqref{eq:76.6} reads
$\psi^4[(1-\psi^5)D^4-10\psi^4D^3+\cdots]f=0$ and Abel's identity gives
$W'/W=10\psi^4/(1-\psi^5)$, that is $W=W(0)(1-\psi^5)^{-2}$, an identity of power series.  At
$\psi=0$ the Wronskian matrix of $f_i=\psi^i(1+O(\psi^5))$ is $\mathrm{diag}(0!,1!,2!,3!)$, so
$W(0)=12$.  Finally $A_\psi^{-1}(\nabla^k\eta)_\psi=D^k(A_\psi^{-1}\eta_\psi)$ because $A_\psi$
is horizontal.

(4) The residue $\eta_\psi$ spans $F^3V_\psi$, which is one-dimensional, and
$(\nabla\eta)_\psi\in F^2V_\psi$ by Griffiths transversality; $F^2V_\psi$ is two-dimensional,
and $\eta_\psi$, $(\nabla\eta)_\psi$ are independent by (3).  Transport and $\theta f=\psi f'$
give the rest.
\end{proof}

\subsection{The crystalline transport on the residue disc of the Fermat point}
\label{sec:76.3}

Fix a prime $p\ne5$.  The Fermat quintic $X_0$ has good reduction at $p$, and for
$\psi\in\Cp$ with $v(\psi)>0$ algebraic over $\Q_p$ the fibre $X_\psi$ is smooth over the ring
of integers of $\Q_p(\psi)$ with special fibre $X_0\otimes\bar\F_p$ (as $\psi\equiv0$).  The
comparison of Berthelot and Ogus \cite[(2.4) and Corollary~2.5]{BO83} identifies
$H^3_\dR(X_\psi/\Q_p(\psi))$ with the crystalline cohomology of the common special fibre,
hence with $H^3_\dR(X_0/\Q_p)\otimes\Q_p(\psi)$, compatibly with the $\mathfrak G$-action; we
write $\sigma_\psi\colon V_\psi\otimes\Cp\to U\otimes\Cp$ for the induced isomorphism, with
$\sigma_0=1$.

For $\psi\in\Cp$ at which the series below converge we define $A_\psi$ $p$-adically by Taylor's
formula, $A_\psi^{-1}(\nabla^k\eta)_\psi=f^{(k)}(\psi)$ in the basis $(e_i)$ ($0\le k\le3$),
which by Lemma~\ref{lem:76.1}(3) determines $A_\psi$ when $\psi^5\ne1$.

\begin{lemma}\label{lem:76.2}
Let $\psi\in\Cp$ be algebraic over $\Q_p$ with $v(\psi)>0$, and assume that $v(\psi)>1/(p-1)$ or
that $p\equiv1\pmod5$.  Then the series $f_i$ and their derivatives converge at $\psi$, and
\[
  \sigma_\psi=A_\psi^{-1}\otimes\Cp ,\qquad\text{that is,}\qquad
  \sigma_\psi\bigl((\nabla^k\eta)_\psi\bigr)=\sum_{i=0}^3f_i^{(k)}(\psi)\,e_i\quad(0\le k\le3).
\]
In particular $\sigma_\psi F^3V_\psi=\langle f(\psi)\rangle$ and, for $\psi\ne0$,
$\sigma_\psi F^2V_\psi=\langle f(\psi),\theta f(\psi)\rangle$.  If moreover the basis $u$ of
\eqref{eq:76.9} below has entries whose power series at $0$ converge at $\psi$ to their
values, and $Y$ converges at $\psi$, then $Y(\psi)$ is the matrix of $\sigma_\psi^{-1}$ in the
bases $u(0)$ and $u(\psi)$.
\end{lemma}

\begin{proof}
Convergence: by \eqref{eq:76.7} the numerator of $c_{i,N}$ is an integer, so
$v(c_{i,N})\ge-v(N!)>-N/(p-1)$ and $c_{i,N}\psi^N\to0$ when $v(\psi)>1/(p-1)$; when
$p\equiv1\pmod5$, \eqref{eq:78.6} below gives $v(c_{i,N})\ge-3\log_pN$, so the series
converge on the whole open disc.  Derivatives are handled in the same way.

For the identification, the case $\psi=0$ is trivial ($\sigma_0=1$, and $f^{(k)}(0)$ is the
coordinate vector of $(\nabla^k\eta)_0=k!\,e_k$), so let $\psi\ne0$.  Put
$K=\Q_p(\psi,\zeta_5)$, a finite extension of $\Q_p$ with residue field $\kappa$, and let
$S_{\cO_K}=S\otimes_{\Z[1/5]}\cO_K=\Spec\cO_K[\psi,(1-\psi^5)^{-1}]$ and
$X_{\cO_K}=X\times_SS_{\cO_K}$.  We apply the construction of \S\ref{sec:4} with the
smooth projective morphism $X_{\cO_K}\to S_{\cO_K}$ in place of the abelian scheme of (H2).  The
base $S_{\cO_K}$ is smooth and affine over $\cO_K$, with \'etale coordinate $\psi$; the sections
$s_0,s_1\in S_{\cO_K}(\cO_K)$ with $\psi(s_0)=0$ and $\psi(s_1)=\psi$ have the same reduction, as
$v(\psi)>0$, and $1-\psi^5$ is a unit at both; we take $u_*=\psi$, so that the slope is $a=1$,
and $\lambda$ a square root of $\psi$, so that $|\psi|<|\lambda|<1$, with $K'=K(\lambda)$.
Steps~1--4 of the proof of Lemma~\ref{lem:4.1} then hold verbatim with $H^3_\dR$ in place
of $H^1_\dR$, with $H_K=H^3_\crys(X_0\otimes\kappa/W(\kappa))\otimes_{W(\kappa)}K$ and with the
comparisons of (H7) taken on $H^3$, except at two points of Step~2.  First, the base-change
isomorphisms for de~Rham cohomology, there taken from \cite[Propositions~2.4 and~2.7]{FM22},
hold here by the following theorem of Deligne \cite[Th\'eor\`eme~(5.5)(i), (ii), p.~123]{Del68}:
for a proper smooth morphism $f\colon Y\to B$, $B$ a scheme of characteristic zero, the sheaves
$R^bf_*\Omega^a_{Y/B}$ are locally free of finite type and their formation commutes with every
base change, and the Hodge--de~Rham spectral sequence
$R^bf_*\Omega^a_{Y/B}\Rightarrow R^{a+b}f_*\Omega^\bullet_{Y/B}$ degenerates.  So
$H^q_\dR(Y/B)=R^qf_*\Omega^\bullet_{Y/B}$ has a finite filtration, induced by the truncations
$\Omega^{\ge a}_{Y/B}$, with graded pieces $R^{q-a}f_*\Omega^a_{Y/B}$; it is therefore locally
free, the filtration stays exact under every base change, and the base-change map respects the
filtrations and is an isomorphism on the graded pieces (the spectral sequence degenerates over
the new base too, by (ii) for the base-changed morphism), hence an isomorphism, by induction on
the length of the filtration.  Second, the frame $g^*e^\vee$ of Step~2 is replaced by the pull-back
of a basis of $H^3_\dR(X_K/S_K)$, which is free over the principal ideal domain
$\cO(S_K)=K[\psi,(1-\psi^5)^{-1}]$ because it is locally free.  (Steps~1, 3 and~4 use only that
the family is smooth and proper over the base; Step~5, the passage to the universal vector
extension, is not used.)  They give a horizontal isomorphism
\[
  \Xi\colon\bigl(H_K\otimes_KK'\langle t\rangle,\ 1\otimes d\bigr)\xrightarrow{\ \sim\ }
  \bigl(H^3_\dR(\mathfrak X/\mathfrak T)\otimes K',\nabla_\GM\bigr)
  =\bigl(g^*H^3_\dR(X_K/S_K)\otimes K'\langle t\rangle,\ g^*\nabla\bigr),
\]
where $g\colon\Spec\cO'\langle t\rangle\to S_{\cO_K}$ is the morphism of Step~1, with
$g^*\psi=\lambda t$, $g(0)=s_0$ and $g(t_*)=s_1$ for $t_*=\psi/\lambda$, and $\mathfrak X$,
$\mathfrak T$ are as in Step~2; its fibre at each $t_1\in\cO'$ is the inverse of the comparison
of Berthelot and Ogus of $X_{g(t_1)}$, as in \eqref{eq:4.4}.

Each $\gamma\in\mathfrak G$ is an automorphism of $X_{\cO_K}$ over $S_{\cO_K}$, defined over
$\cO_K$ because $\zeta_5\in K$.  It induces automorphisms of $\mathfrak X$ and of the constant
family $\mathfrak C$ of Step~3 over $\mathfrak T$, and of their fibres, compatible with the
identification $j$ of their special fibres and with $\mathrm{pr}_1$; so, by the naturality
\cite[(2.4.5)]{BO83} of the isomorphisms used in Step~3, $\Xi$ commutes with the actions of
$\gamma$, hence with $e_{\mathfrak G}$, and it restricts to a horizontal isomorphism from
$e_{\mathfrak G}H_K\otimes_KK'\langle t\rangle$ onto $g^*V\otimes K'\langle t\rangle$.  On $V$,
$\Xi_0\,\Xi_{t_*}^{-1}$ is therefore the comparison $\sigma_\psi$ of $V_\psi$ with $U$, over $K'$.

Let $w=(\eta,\nabla\eta,\nabla^2\eta,\nabla^3\eta)$, where $\nabla=\nabla_{d/d\psi}$.  The proof
of Lemma~\ref{lem:76.1}(1) gives $L(\nabla)\eta=0$ for the operator $L$ of \eqref{eq:76.6}.
Since each $\theta^j$ is a combination of the $\psi^kD^k$ ($D=d/d\psi$) with integer
coefficients, $L=\psi^4\tilde L$ with $\tilde L=(1-\psi^5)D^4-\sum_{k\le3}n_k\psi^{k+1}D^k$ and
$n_k\in\Z$; as $H^3_\dR(X_K/S_K)$ is torsion free, $\tilde L(\nabla)\eta=0$, so
$\nabla w=w\mathcal A$, where $\mathcal A$ is the companion matrix of $\tilde L$, with entries in
$\Z[\psi,(1-\psi^5)^{-1}]$.  Put $\mathcal G(t)=\Xi_0\,\Xi(t)^{-1}g^*w$, the $4\times4$ matrix
over $K'\langle t\rangle$ whose columns are the coordinates of these four sections in the basis
$(e_i)$ of $U$.  As $\Xi$ is horizontal and $(g^*\nabla)_{d/dt}\,g^*m=\lambda\,g^*(\nabla m)$
(Step~2, with $D_a=d/d\psi$ since $a=1$), $d\mathcal G/dt=\lambda\,\mathcal G\,
\mathcal A(\lambda t)$; and $\mathcal G(0)=w(0)$, the matrix of the $(\nabla^k\eta)_0=k!\,e_k$, as
$g(0)=s_0$.  The matrix $\mathcal W=(f,f',f'',f''')$ satisfies $\mathcal W'=
\mathcal W\mathcal A$ and $\mathcal W(0)=w(0)$, by Lemma~\ref{lem:76.1}(3) and $\nabla w=w\mathcal A$; so
$\mathcal W(\lambda t)$ is a formal solution of the same system with the same initial value, and
$\mathcal W(\lambda t)=\mathcal G(t)$ in $K'[[t]]$, because in characteristic zero a formal
solution of $Z'=\lambda Z\mathcal A(\lambda t)$ with $Z(0)=0$ vanishes, by the coefficient
recursion.  Hence the entries of $\mathcal W(\lambda t)$ lie in $K'\langle t\rangle$, the series
$f_i^{(k)}$ converge at $\psi=\lambda t_*$ (as $|t_*|<1$), and, evaluation at $t_*$ being a ring
homomorphism on $K'\langle t\rangle$,
\[
  \mathcal W(\psi)=\mathcal G(t_*)=\Xi_0\,\Xi_{t_*}^{-1}\,w(\psi)=\sigma_\psi\,w(\psi),
\]
which is the identity asserted.  The statements on $F^3V_\psi$ and $F^2V_\psi$ follow by
Lemma~\ref{lem:76.1}(4), as $\theta f=\psi f'$.

For the statement about $Y$, write $u=w\,\mathcal M$, where $\mathcal M$ is the matrix of the
coordinates of $u$ in the frame $w$, with entries in $d_u^{-1}\Q[\psi]$.  In $U\otimes\Q[[\psi]]$
the matrix of $A_\psi^{-1}u(\psi)$ in the basis $(e_i)$ is $\mathcal W\mathcal M$, and its
derivative is the matrix of $A_\psi^{-1}(\nabla u)_\psi=-A_\psi^{-1}u(\psi)\,C$, that is
$-\mathcal W\mathcal MC$; with $Y'=CY$ this gives $(\mathcal W\mathcal MY)'=0$, so
$\mathcal W\mathcal MY$ is constant, equal to the matrix of $u(0)$ in $(e_i)$.  Under the hypotheses each
of the three factors converges at $\psi$, $\mathcal M$ to its value, and a product of convergent
series converges in $\Cp$ to the product of the values; so
$\mathcal W(\psi)\,\mathcal M(\psi)\,Y(\psi)$ is the matrix of $u(0)$.  As $\mathcal W(\psi)\,\mathcal M(\psi)$ is the matrix
of $\sigma_\psi(w(\psi))\,\mathcal M(\psi)=\sigma_\psi(u(\psi))$, this says
$\sigma_\psi^{-1}u(0)=u(\psi)\,Y(\psi)$: $Y(\psi)$ is the matrix of $\sigma_\psi^{-1}$ in the
bases $u(0)$ and $u(\psi)$.
\end{proof}

\subsection{Geometric monodromy}
\label{sec:76.4}

\begin{theorem}\label{thm:76.3}
The algebraic monodromy group of the local system of Betti realizations $V_\psi$ on the complex
$\psi$-line minus $\mu_5$ is $\Sp(V_{\psi_0},\langle\ ,\ \rangle)\cong\Sp_4$ (at any base point
$\psi_0$).  The local monodromy at $\infty$ is regular unipotent (one Jordan block of size
four), and the local monodromy at each fifth root of unity is a symplectic transvection
$\ne1$.
\end{theorem}

\begin{proof}
Put $t=\psi^5$.  Since $\theta_\psi=5\theta_t$, we have $\theta_\psi-k=5(\theta_t-\frac k5)$
and $\theta_\psi+1=5(\theta_t+\frac15)$, so the operator \eqref{eq:76.6} is
$5^4[P(\theta_t)-tQ(\theta_t)]$ with
\[
  P(\Theta)=\Theta(\Theta-\tfrac15)(\Theta-\tfrac25)(\Theta-\tfrac35),\qquad
  Q(\Theta)=(\Theta+\tfrac15)^4 ,
\]
a hypergeometric operator on the $t$-line with singular points $0,1,\infty$.  Let
$T_0,T_1,T_\infty$ be its local monodromies on the four-dimensional solution space (the
period space, which is dual to the Betti fibre) for loops with $T_0T_1T_\infty=1$, and put
$A=T_0$, $B=T_\infty^{-1}=T_0T_1$.  Write $\zeta=e^{2\pi i/5}$.

\emph{At $0$.}  The exponents are $0,\frac15,\frac25,\frac35$, so $A$ is semisimple with
eigenvalues $1,\zeta,\zeta^2,\zeta^3$.

\emph{At $\infty$.}  In $u=1/t$ we have $\theta_t=-\theta_u$, and the equation becomes
$[Q(-\theta_u)-uP(-\theta_u)]f=0$.  For the series $f_\alpha=u^\alpha\sum_{n\ge0}d_n(\alpha)u^n$
with $d_0=1$ and $Q(-\alpha-n)d_n=P(-\alpha-n+1)d_{n-1}$ ($n\ge1$), whose denominators
$Q(-\alpha-n)=(\frac15-\alpha-n)^4$ do not vanish for $\alpha$ near $\frac15$ and $n\ge1$, one
has $[Q(-\theta_u)-uP(-\theta_u)]f_\alpha=(\frac15-\alpha)^4u^\alpha$.  So
$\partial_\alpha^kf_\alpha|_{\alpha=1/5}$, $0\le k\le3$, are solutions, equal to $u^{1/5}$ times
polynomials of degree exactly $k$ in $\log u$ with power-series coefficients.  So $T_\infty$
(the loop being positively oriented in $u$) has the single eigenvalue $\zeta$ with one Jordan
block of size four, and $B$ has the single eigenvalue $\zeta^4$ with one Jordan block.

\emph{At $1$.}  In $D=d/dt$ the operator has leading coefficient $t^4(1-t)$, and the
coefficient of $D^3$ is $\frac{24}5t^3-\frac{34}5t^4$, which is $-2$ at $t=1$.  With $s=t-1$,
after division by the unit $-(1+s)^4$, the equation is
$sD^4f+(2+O(s))D^3f+(\text{lower terms})=0$, with indicial polynomial
$\rho(\rho-1)(\rho-2)(\rho-3)+2\rho(\rho-1)(\rho-2)=\rho(\rho-1)^2(\rho-2)$.  In the power
series recursion the coefficient of $c_{n+3}$ in degree $n\ge0$ is
$(n+3)(n+2)(n+1)n+2(n+3)(n+2)(n+1)=(n+3)(n+2)^2(n+1)\ne0$, and no term lowers degrees by more
than three; so $c_0,c_1,c_2$ are free and every choice extends to a formal
solution, convergent since $t=1$ is a regular singular point.  Thus $T_1$ fixes a
three-dimensional space, $\rank(T_1-1)\le1$, and $B-A=A(T_1-1)$ has rank at most one.  Since
$\det A=\zeta^{0+1+2+3}=\zeta$ and $\det B=\zeta^{16}=\zeta$, $\det T_1=1$; writing
$T_1=1+N$ with $\rank N\le1$, $1=\det(1+N)=1+\tr N$, so $N^2=(\tr N)N=0$: $T_1$ is a
transvection, and $T_1\ne1$ because $A$ and $B$ have disjoint spectra.

\emph{Irreducibility on the $t$-line.}  Let $W$ be a nonzero proper subspace invariant under
$A$ and $B$.  If the image of $B-A$ is not contained in $W$, then $B-A$ vanishes on $W$ (its
image is a line), so $A|_W=B|_W$, impossible as their spectra are disjoint; if it is, then
$A$ and $B$ induce the same map on the nonzero quotient by $W$, with the same contradiction.
So the monodromy group $\Gamma_t=\langle A,B\rangle$ is irreducible.  The unipotent radical of
the identity component of its Zariski closure is normal in the closure, so its (nonzero)
fixed space is invariant, hence everything; so that identity component is reductive.

\emph{The $\psi$-line.}  The monodromy group $\Gamma_\psi$ of the pull-back by $\psi\mapsto
t=\psi^5$ has finite index in $\Gamma_t$ (the map is finite \'etale away from $\psi=0$, which
is not a singular point), so the Zariski closures have the same identity component $G^\circ$,
reductive.  The pairing is horizontal, so $G^\circ\subset\Sp_4$.  The local monodromy of the
$\psi$-family at $\infty$ is $T_\infty^{\pm5}$, which has the single eigenvalue $1$ and one
Jordan block of size four (if $T_\infty=\zeta(1+N)$ with $N$ regular nilpotent, then
$(1+N)^5-1=5N+\cdots$ is regular nilpotent); at each fifth root of unity, where
$\psi\mapsto\psi^5$ is \'etale, it is a conjugate of $T_1$.  A unipotent element of an
algebraic group lies in its identity component (the closure of the group it generates is
connected), so $G^\circ$ contains a regular unipotent element and a transvection.  Being
reductive in characteristic zero, $G^\circ$ acts completely reducibly; a decomposition into
two nonzero invariant summands would split the single Jordan block, so $G^\circ$ is
irreducible.

\emph{Recognition.}  Let $H\subset\Sp(U)$ be connected and irreducible and contain a
transvection $x\mapsto x+c\langle v,x\rangle v$, $c\ne0$.  Identify $\fsp(U)$ with $\Sym^2U$ by
$a\odot b\mapsto(x\mapsto\langle a,x\rangle b+\langle b,x\rangle a)$; the logarithm of the
transvection is a multiple of $v\odot v$, so $v\odot v\in\Lie H$, and $(hv)\odot(hv)\in\Lie H$
for $h\in H$.  For $X_a\colon x\mapsto\langle a,x\rangle a$ (which lies in $\fsp(U)$, as the
pairing is alternating) one computes
$[X_v,X_w](x)=\langle v,w\rangle(\langle w,x\rangle v+\langle v,x\rangle w)$, and $v\odot v=2X_v$;
so $[v\odot v,w\odot w]=4\langle v,w\rangle\,v\odot w$.  The orbit $Hv$ is irreducible and spans
$U$ (its span is invariant); the set of $w\in Hv$ with $\langle v,w\rangle\ne0$ is open and
nonempty (otherwise $Hv\subset v^\perp$), hence dense, so it spans $U$, and $v\odot U\subset
\Lie H$.  Applying $\Ad(h)$ gives $(hv)\odot U\subset\Lie H$ for all $h$, hence
$\Sym^2U\subset\Lie H$ and $H=\Sp(U)$.  With $H=G^\circ$ we get $G^\circ=\Sp_4$, and the
Zariski closure of $\Gamma_\psi$, which lies in $\Sp_4$, is $\Sp_4$.  The local monodromy
statements were proved above.  (The solution space and the Betti fibre are dual, and every
statement made is invariant under passing to the contragredient.)
\end{proof}

\begin{proposition}\label{prop:76.4}
Let $e_1<\cdots<e_r$ be nonnegative integers and $N_j=11^{e_j}$.  The local system
$\bigoplus_{j=1}^r[\psi\mapsto\psi^{N_j}]^*V$ on the complex $\psi$-line minus
$\mu_{5N_r}$ has connected algebraic monodromy group $\prod_{j=1}^r\Sp_4$.
\end{proposition}

\begin{proof}
The singular points of the $j$-th pull-back are $\mu_{5N_j}$, where $\psi^{N_j}\in\mu_5$.  The
map $\psi\mapsto\psi^{N_j}$ is finite \'etale away from $\psi=0$, which is an ordinary point,
so the monodromy group of the $j$-th pull-back has finite index in that of $V$ (removing further
punctures does not change the image of the fundamental group), and its Zariski closure is
$\Sp_4$ by Theorem~\ref{thm:76.3}, since $\Sp_4$ is connected.  Let $G\subset\Sp_4^r$ be the
Zariski closure of the joint monodromy.  Let $\varepsilon$ be a primitive $5N_r$-th root of
unity.  For $j<r$, $\varepsilon^{N_j}$ has order $5N_r/N_j=5\cdot11^{e_r-e_j}>5$, so
$\varepsilon$ is an ordinary point of the $j$-th pull-back, while $\varepsilon^{N_r}\in\mu_5$
and $\psi\mapsto\psi^{N_r}$ is \'etale at $\varepsilon$: the local monodromy at $\varepsilon$
is $(1,\dots,1,\tau)$ with $\tau$ a nontrivial transvection.  The group
$G\cap(\{1\}^{r-1}\times\Sp_4)$ is normal in $G$; its image in the last factor is normal in the
projection of $G$, which is $\Sp_4$, and it contains the one-dimensional unipotent group
generated by $\tau$.  As $\Sp_4$ is almost simple, this image is $\Sp_4$, so
$\{1\}^{r-1}\times\Sp_4\subset G$, and $G=G'\times\Sp_4$ with $G'$ the projection to the
first $r-1$ factors, which is the monodromy closure of the first $r-1$ pull-backs.  Induction
on $r$ gives $G=\Sp_4^r$.
\end{proof}

Fix a basis of $V$ near $\psi=0$ by sections $u_0,\dots,u_3$ that are rational over $\Q$ in
$\psi$, regular at $\psi=0$, and have constant Gram matrix $J$ with $\langle u_0,u_3\rangle=
\langle u_1,u_2\rangle=1$ and the other pairings $0$ (up to sign); such a basis is obtained
from $(\nabla^k\eta)_{0\le k\le3}$ by symplectic Gram--Schmidt over $\Q(\psi)$, which needs no
square roots, because the pivots $\langle\eta,\nabla^3\eta\rangle$ and the corresponding
second pivot are rational functions that are nonzero at $\psi=0$ (at $\psi=0$ the basis is
$(i!\,e_i)$, whose only nonzero pairings are $\langle e_0,e_3\rangle$ and
$\langle e_1,e_2\rangle$).  Let $Y(\psi)\in\Sp(J)(\Q[[\psi]])$ be the matrix of the transport
$A_\psi$ in the bases $u(0)$ and $u(\psi)$: it is the solution of
\begin{equation}\label{eq:76.9}
  Y'=C(\psi)Y,\qquad Y(0)=1,\qquad C=B/q,
\end{equation}
where $-C$ is the matrix of $\nabla_{d/d\psi}$ in the basis $u$, and $B\in M_4(\Z[\psi])$,
$q\in\Z[\psi]$ with $q(0)\ne0$.  Let $d_u\in\Z[\psi]$, $d_u(0)\ne0$, be a common denominator of
the coordinates of $u$ in the basis $(\nabla^k\eta)$.

\begin{corollary}\label{cor:76.5}
Let $e_1<\cdots<e_r$ and $N_j=11^{e_j}$ be as in Proposition~\ref{prop:76.4} \textup{(}for
$r=1$ and $e_1=0$ this is $N_1=1$\textup{)}, and let $P$ be a polynomial over a field
$F\supset\Q$ in the entries of $r$ matrices of size $4\times4$ that does not vanish identically
on $\Sp(J)^r$.  Then $P\bigl(Y(\psi^{N_1}),\dots,Y(\psi^{N_r})\bigr)\ne0$ in $F[[\psi]]$.
\end{corollary}

\begin{proof}
For $F\subset\C$: a formal identity is an identity of convergent series near the ordinary
point $0$.  Continued along a loop $\gamma$ in the punctured line, the solution
$Y(\psi^{N_j})$ of the pulled-back system becomes $Y(\psi^{N_j})g_j(\gamma)$ with $g_j(\gamma)$
its monodromy matrix in the frame $u(0)$, and the continuation of the zero function is zero;
so $P(Y(\psi^{N_1})g_1,\dots,Y(\psi^{N_r})g_r)=0$ for $(g_j)$ in the joint monodromy group,
hence for $(g_j)$ in its Zariski closure, which is $\Sp(J)^r$ by
Proposition~\ref{prop:76.4}, and letting $\psi\to0$ gives $P=0$ on $\Sp(J)^r$.  For general
$F$: the statement concerns the substitution map from the finite-dimensional $\Q$-space of
restrictions to $\Sp(J)^r$ of polynomials of bounded degree to $\Q[[\psi]]$, which is injective
over $\Q$ by the first case, and injectivity of a $\Q$-linear map is preserved by extending
scalars to $F$.
\end{proof}

\section{Mumford--Tate groups of the fibres at \texorpdfstring{$p/(p+1)$}{p/(p+1)} and on the orbit
of \texorpdfstring{$11/12$}{11/12}}
\label{sec:77}

\subsection{Inertia at a crossed boundary}

\begin{lemma}\label{lem:77.1}
Let $R$ be a discrete valuation ring with residue characteristic $r$, let $\ell\ne r$ be a
prime, let $\mathcal C\to\Spec R$ be a smooth relative curve, $D\subset\mathcal C$ a horizontal
divisor smooth over $R$, and $\mathcal F$ a lisse $\Z_\ell$-sheaf on $\mathcal C\smallsetminus D$.
Let $c$ be a closed point of $D$ near which $D$ is the only boundary, and suppose that the
local monodromy $T$ of $\mathcal F$ at the generic point of $D$ \textup{(}a point of
characteristic zero\textup{)} is unipotent.  Let $s\colon\Spec R'\to\mathcal C$ be a section
over a finite extension $R'$ of $R$, passing through $c$, with $s^{-1}(D)$ of multiplicity
$e>0$.  Then the image of the inertia group of $\mathrm{Frac}(R')$ acting on the fibre of
$\mathcal F$ at the generic point of $s$ contains a conjugate of $T^{\,ea}$ for some
$a\in\Z_\ell^\times$; in particular it contains a unipotent element with the same Jordan type
as $T$.
\end{lemma}

\begin{proof}
We may replace $R'$ by its strict henselization and $\mathcal C$ by the strict henselization
$\mathcal O$ of $\mathcal C\otimes R'$ at the point over $c$, a regular local ring of
dimension two with a regular system of parameters $(\pi,u)$, where $\pi$ is a uniformizer of
$R'$ and $u=0$ defines $D$.  Fix $n\ge1$ and let $\mathcal F_n=\mathcal F/\ell^n$.  Since
$T-1$ is nilpotent and integral, $T$ has $\ell$-power order modulo $\ell^n$, say dividing
$\ell^k$.  Let $\mathcal O'=\mathcal O[w]/(w^{\ell^k}-u)$; it is regular local (with parameters
$\pi,w$) and strictly henselian, and finite \'etale over $\mathcal O[1/u]$ because
$\ell\ne r$.  The finite \'etale cover of $\Spec\mathcal O[1/u]$ trivializing $\mathcal F_n$,
pulled back to $\mathcal O'[1/w]$, is unramified at the generic point of $w=0$ (the inertia
there acts through $T^{\ell^k}\equiv1$) and at the generic point of $\pi=0$ (where $\mathcal F$
is lisse); so its normalization over $\mathcal O'$ is \'etale in codimension one, hence \'etale
by the purity theorem of Zariski and Nagata \cite[Exp.~X, Th\'eor\`eme~3.1]{SGA1}, hence
trivial over the strictly henselian $\mathcal O'$.
Thus the action of $\pi_1(\Spec\mathcal O[1/u])$ on $\mathcal F_n$ factors through the Kummer
group $\Gal(\mathcal O'[1/u]/\mathcal O[1/u])=\mu_{\ell^k}$, on which the inertia at the generic
point of $D$ acts through a generator with image $T$.  The section $s$ gives
$s^*u=\pi^e\epsilon$ with $\epsilon$ a unit of the strictly henselian $R'$, which has an
$\ell^k$-th root; so the inertia of $\mathrm{Frac}(R')$ acts on $\mathcal F_n$ through
multiplication by $e$ on the Kummer character, that is through $T^{e}$ up to a change of
generator.  Passing to the limit over $n$ gives $T^{ea}$ with $a\in\Z_\ell^\times$, up to
conjugation (the choice of base point).  For a unipotent $T$ in characteristic zero and
$ea\ne0$, $\log T^{ea}=ea\log T$, so $T^{ea}$ and $T$ have the same Jordan type.
\end{proof}

Let $\ell$ be any prime.  The local monodromy of the sheaf $e_{\mathfrak G}R^3\pi_*\Q_\ell$ at a
horizontal boundary divisor $\psi=\xi$ or $\psi=\infty$, in characteristic zero, is the
$\ell$-adic completion of the complex local monodromy: the comparison of the \'etale and the
topological fundamental groups of a punctured disc holds for the lisse sheaf $R^3\pi_*\Z_\ell$ for
every $\ell$, and $e_{\mathfrak G}$ is defined with $\Q_\ell$-coefficients.  So by
Theorem~\ref{thm:76.3} it is a nontrivial transvection at $\psi\in\mu_5$ and regular unipotent at
$\infty$.  For $\ell\ne5$ the projector $e_{\mathfrak G}$ is defined with $\Z_\ell$-coefficients, and we
write $V_\ell=e_{\mathfrak G}R^3\pi_*\Z_\ell$; the same holds for it.

\subsection{The Galois input}

We use the following theorem of the preprint \cite{Fu26}, deposited by Y.~Fu.  At $\ell=2$ and a
number field point, it is deduced there from Theorem~15.3 of OpenAI's preprint \cite{ZP}, applied
to an affine presentation of the cohomology \cite[\S10.1]{Fu26}; the passage to $K$ of positive transcendence degree is \cite[\S11]{Fu26}; at odd $\ell$ it rests in addition
on \cite[Appendix~A]{Fu26}.

\begin{citedthm}[{\cite[Theorem~B]{Fu26}}]
Let $K\subset\C$ be finitely generated over $\Q$, let $Y_i$ be smooth projective varieties over
$K$, and $V=\bigoplus_iH^{a_i}(Y_i(\C),\Q)(b_i)$, with the action $\rho_\ell$ of
$\Gal(\bar K/K)$ on $V\otimes\Q_\ell$ through the comparison isomorphism.  Let $G_{\ell,K}$ be
the Zariski closure of the image of $\rho_\ell$.  Then $G_{\ell,K}^\circ=\MT(V)_{\Q_\ell}$ for
every prime $\ell$.
\end{citedthm}

\begin{lemma}\label{lem:77.2}
Let $\psi_1,\dots,\psi_s\in\Qbar$ with $\psi_j^5\ne1$, let $W=V_0^{\varepsilon}\oplus
\bigoplus_jV_{\psi_j}$ with $\varepsilon\in\{0,1\}$ \textup{(}the summand $V_0$ present or
not\textup{)}, defined over a number field $K$ containing the $\psi_j$, and let $\ell$ be a
prime.  Then the identity component of the Zariski closure of the image of $\Gal(\bar K/K)$ on
$W\otimes\Q_\ell$ is $\MT(W)_{\Q_\ell}$.  In particular every unipotent element of the image of
an inertia group of a finite extension of $K$ lies in $\MT(W)(\Q_\ell)$.
\end{lemma}

\begin{proof}
$W$ is the image of the projector $e_{\mathfrak G}$, defined over $\Q$, on
$H=H^3(X_0)^{\varepsilon}\oplus\bigoplus_jH^3(X_{\psi_j})$; so $W\otimes\Q_\ell$ is a
Galois-stable summand and $W$ a sub-Hodge structure of $H$.  The Mumford--Tate group $\MT(W)$
is the image of $\MT(H)$ in $\GL(W)$, and the Galois image on $W\otimes\Q_\ell$ is the image of
the Galois image on $H\otimes\Q_\ell$; the identity component of the image of an algebraic group
under a homomorphism is the image of its identity component.  So the first assertion follows
from \cite[Theorem~B]{Fu26} for $H$.  The closure of the group generated by a unipotent
element is connected, so it lies in the identity component, which does not change under finite
extension of $K$.
\end{proof}

\subsection{The fibres at \texorpdfstring{$p/(p+1)$}{p/(p+1)}}

For a prime $p$ put $\psi_p=p/(p+1)$.  Recall that $T\subset\GL(U)$ is the diagonal
similitude torus (\S\ref{sec:76.2}).

\begin{theorem}\label{thm:77.3}
For every prime $p\ne5$,
\[
  \MT(V_{\psi_p})=\GSp\bigl(V_{\psi_p},\langle\ ,\ \rangle\bigr)\cong\GSp_4 .
\]
\end{theorem}

\begin{proof}
The family \eqref{eq:76.1} is smooth over $\Z[1/5]$ away from $\psi^5=1$ and
$\psi=\infty$, and $V_\ell$ is a lisse sheaf there for $\ell\ne5$.

Choose a prime $r_\infty\ne5$ dividing $p+1$ (one exists: if $p+1=5^b$, then $p=5^b-1$ would
be even and larger than $2$), and a prime $r_1$ dividing $\Delta=(p+1)^5-p^5>1$.  Since
$(p+1)^5\equiv p+1$ and $p^5\equiv p\pmod5$, $\Delta\equiv1\pmod5$, so $r_1\ne5$; and
$r_1\nmid p(p+1)$, since a common prime divisor of $\Delta$ and $p$ (or $p+1$) would divide $p+1$
(or $p$) as well.  Choose a prime
$\ell\notin\{5,r_\infty,r_1\}$.  If $p+1$ has a prime factor other than $2$ and $5$, take
$r_\infty$ to be one; then $\ell=2$ is allowed, because $\Delta$ is odd (one of $p$, $p+1$ is
even), and the proof uses \cite[Theorem~B]{Fu26} only for $\ell=2$, the case that rests on
\cite[Theorem~15.3]{ZP} and not on \cite[Appendix~A]{Fu26}.  Otherwise take $\ell$ odd.

\emph{A regular unipotent.}  In the coordinate $u=1/\psi$ the point
$\psi_p$ has $v_{r_\infty}(u)=v_{r_\infty}(p+1)>0$, so its section over $\Z_{(r_\infty)}$ meets
the divisor $u=0$ with positive multiplicity, at a point of the special fibre where no fifth
root of unity is (as $u^5=1$ there is not $\equiv0$).  By Lemma~\ref{lem:77.1} and the
regular unipotent local monodromy at $\infty$, the image of an inertia group at $r_\infty$ on
$V_{\psi_p}\otimes\Q_\ell$ contains a regular unipotent element.

\emph{A transvection.}  Modulo $r_1$, $\psi_p^5\equiv1$ and $\psi_p\not\equiv1$ (as
$p\not\equiv p+1$), so $\psi_p$ reduces to a primitive fifth root of unity $\bar\xi$ in
$\F_{r_1}$; the five sections $\psi=\xi$, $\xi\in\mu_5(\Z_{r_1})$, are disjoint modulo
$r_1\ne5$, and the section $\psi_p$ meets the one with $\xi\equiv\bar\xi$ with positive
multiplicity.  By Lemma~\ref{lem:77.1}, the inertia image at $r_1$ contains a nontrivial
transvection.

\emph{The group.}  By Lemma~\ref{lem:77.2} (with $W=V_{\psi_p}$), these two unipotent
elements lie in $\MT(V_{\psi_p})(\Q_\ell)$.  The Mumford--Tate group of a polarizable pure Hodge
structure is connected and reductive, so $V_{\psi_p}\otimes\bar\Q_\ell$ is completely reducible
under it; a decomposition into two nonzero invariant summands would split the Jordan block of
size four, so the representation is irreducible.  Unipotent elements of a connected reductive
group lie in its derived group, and the derived group $H$ of $\MT(V_{\psi_p})$, which is
contained in $\Sp(V_{\psi_p})$ by the polarization, is irreducible (the centre acts by scalars).
The recognition step of the proof of Theorem~\ref{thm:76.3} gives $H=\Sp(V_{\psi_p})$.  The
weight cocharacter puts the scalars in $\MT(V_{\psi_p})$, so
$\MT(V_{\psi_p})=\GSp(V_{\psi_p})$.
\end{proof}

\begin{proposition}\label{prop:77.4}
Let $p\ne5$ be a prime.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\MT(V_0)$ is a torus of dimension three, and under the comparison of Betti and de Rham
  cohomology its complexification is $T_\C$.
\item Let $\mu_0\colon T\to\Gm$ and $\mu\colon\GSp(V_{\psi_p})\to\Gm$ be the multipliers of the
  polarization.  Under the same comparison,
  \[
    \MT(V_0\oplus V_{\psi_p})_\C=\bigl(T\times_{\Gm}\GSp(V_{\psi_p})\bigr)_\C
    =\{(t,g):\mu_0(t)=\mu(g)\}_\C .
  \]
  In particular $\MT(V_0\oplus V_{\psi_p})$ contains $\{1\}\times\Sp(V_{\psi_p})$.
\item $V_{\psi_p}$ is not of abelian type: it is not isomorphic to a subquotient of a direct
  sum of Hodge structures $H^1(A)^{\otimes a}\otimes(H^1(A)^\vee)^{\otimes b}\otimes\Q(c)$, for
  any complex abelian variety $A$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The automorphisms $\phi_\xi$ of $X_0\otimes\C$ act on the Betti realization $U_B$ of $U$ by
automorphisms of Hodge structures, and make it a one-dimensional vector space over
$E=\Q(\zeta_5)$ (the character $\xi\mapsto1$ does not occur); over $\C$, the eigenline on which
$\zeta_5$ acts by $\xi^{i+1}$ is $\C e_i$ under the comparison.  So $\MT(V_0)$ lies in the
centralizer $\mathrm{Res}_{E/\Q}\Gm$ of $E$ and in $\GSp(U_B)$, a three-dimensional torus $T_E$
with $(T_E)_\C=T_\C$, and it is the smallest $\Q$-torus whose complexification contains the Hodge
cocharacter.  In the character coordinates $k=1,2,3,4$ (the line of
$\xi^k$ is $k_0e_{k-1}$) the Hodge cocharacter has weights $(3,2,1,0)$, and
$\sigma_a\in\Gal(E/\Q)$ ($\zeta_5\mapsto\zeta_5^a$) permutes the coordinates by $k\mapsto ak$.
The translates by $a=4$ and $a=3$ are $(0,1,2,3)$ and $(2,0,3,1)$; all three lie in the space
$u_1+u_4=u_2+u_3$ of cocharacters of $T$, and
$\det\begin{psmallmatrix}3&2&1\\0&1&2\\2&0&3\end{psmallmatrix}=15\ne0$, so they span it.  Hence
the cocharacters of $\MT(V_0)$ span those of $T_E$, and $\MT(V_0)=T_E$.

(2) $\MT(V_0\oplus V_{\psi_p})$ lies in $\MT(V_0)\times\MT(V_{\psi_p})=T_E\times\GSp(V_{\psi_p})$
and projects onto each factor; the Hodge cocharacter has the same multiplier (the weight) on
both, so it lies in the fibre product $T_E\times_{\Gm}\GSp(V_{\psi_p})$.  Its derived group
projects onto the derived group $\Sp(V_{\psi_p})$ of $\MT(V_{\psi_p})$
(Theorem~\ref{thm:77.3}) and trivially to the torus $T_E$, so it contains
$\{1\}\times\Sp(V_{\psi_p})$.  Given $t\in T_E$, some $(t,g)$ lies in the group, and then so does
$(t,g)\cdot(\{1\}\times\Sp)=\{t\}\times\mu^{-1}(\mu(g))$; so the group is the whole fibre product,
whose complexification is the displayed group, the comparison being compatible with the
polarizations up to a scalar.

(3) If $V_{\psi_p}$ were such a subquotient, $\MT(V_{\psi_p})$ would be the image of
$\MT(H^1(A)\oplus\Q(1))$ acting on it, and $\Lie\MT(V_{\psi_p})$ a quotient Hodge structure of
$\Lie\MT(H^1(A)\oplus\Q(1))\subset\End H^1(A)\oplus\Q$, whose Hodge types are among
$(-1,1),(0,0),(1,-1)$.  But $\Lie\MT(V_{\psi_p})=\mathfrak{gsp}(V_{\psi_p})$
(Theorem~\ref{thm:77.3}) contains the endomorphism $N$ that maps the line $V^{0,3}$ to
$V^{3,0}$ and kills $V^{3,0}\oplus V^{2,1}\oplus V^{1,2}$: it is of type $(3,-3)$, and it lies
in $\fsp$ because the polarization pairs $V^{3,0}$ only with $V^{0,3}$ and
$\langle Nx,x\rangle+\langle x,Nx\rangle=0$ for $x\in V^{0,3}$ by alternation.  This is a
contradiction.
\end{proof}

Let $A_p\in\GL_4(\Cp)$ be the matrix of the comparison $\sigma_{\psi_p}^{-1}\colon
U\otimes\Cp\to V_{\psi_p}\otimes\Cp$ of Berthelot and Ogus (\S\ref{sec:76.3}, for any fixed
embedding $k_0\hookrightarrow\Cp$) in bases of $U$ and of $V_{\psi_p}$ that are defined over
$k_0$ and have Gram matrix $J$.  The comparison respects cup products
\cite[\S11, p.~58, and proof of Corollary~11.6, p.~62]{IIK21} and first Chern classes of line
bundles \cite[(3.7), pp.~178--179]{BO83}, hence the trace maps (both normalized by the class of
a cubed hyperplane, of degree $5$; see also \cite[Corollary~11.6]{IIK21}), so
$A_p\in\Sp(J)(\Cp)$.  Let $G_p=T\times_{\Gm}\GSp(V_{\psi_p})$, a group over $\Q$
acting on the de Rham realizations, whose complexification is that of
$\MT(V_0\oplus V_{\psi_p})$ by Proposition~\ref{prop:77.4}(2).  It acts on $\Sp(J)$ by
$(g_0,g_1)\cdot M=g_1Mg_0^{-1}$ (in the chosen bases), since the two multipliers agree.

\begin{corollary}\label{cor:77.5}
Let $p\ne5$ be a prime.  The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the ideal of polynomials over $k_0$ in the sixteen entries that vanish at $A_p$ is
  stable under $G_p(k_0)$;
\item $\trdeg_{k_0}k_0(A_p)=10$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $Z\subset\Sp(J)$ be the Zariski closure of $A_p$ over $k_0$, an irreducible variety of
dimension $\trdeg_{k_0}k_0(A_p)$.  If (ii) holds, $Z=\Sp(J)$, which has dimension ten, and its
ideal is stable under $G_p$.  If (i) holds, $Z$ is stable under $G_p(k_0)$, which contains
$\{1\}\times\Sp(V_{\psi_p})(k_0)$, acting by left multiplication, transitively on $\Sp(J)(k_0)$; as $Z(k_0)\ne\emptyset$, $Z(k_0)=\Sp(J)(k_0)$ and
$Z=\Sp(J)$.
\end{proof}

\subsection{The forward orbit of \texorpdfstring{$11/12$}{11/12}}

Put $\psi_{11,i}=(11/12)^{11^i}$ for $i\ge0$, so $\psi_{11,0}=\psi_{11}$.

\begin{theorem}\label{thm:77.6}
For every finite set $I$ of nonnegative integers:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\MT(V_{\psi_{11,i}})=\GSp(V_{\psi_{11,i}})$ for each $i$;
\item $\MT\bigl(\bigoplus_{i\in I}V_{\psi_{11,i}}\bigr)^{\rm der}=
  \prod_{i\in I}\Sp(V_{\psi_{11,i}})$;
\item $\MT\bigl(V_0\oplus\bigoplus_{i\in I}V_{\psi_{11,i}}\bigr)^{\rm der}=
  \{1\}\times\prod_{i\in I}\Sp(V_{\psi_{11,i}})$.
\end{enumerate}
The proof uses \cite[Theorem~B]{Fu26} only for $\ell=2$, the case that rests on
\cite[Theorem~15.3]{ZP} and not on \cite[Appendix~A]{Fu26}.
\end{theorem}

\begin{proof}
Take $\ell=2$.  All residue characteristics below are odd and different from $5$, so
Lemma~\ref{lem:77.1} applies with $\ell=2$.

\emph{Infinity at $3$.}  $v_3(\psi_{11,i})=-11^i<0$, so in $u=1/\psi$ the section
$\psi_{11,i}$ meets $u=0$ at $3$ with multiplicity $11^i$, at a point where no fifth root of
unity is; Lemma~\ref{lem:77.1} gives a regular unipotent element in the inertia image at
$3$ on $V_{\psi_{11,i}}\otimes\Q_2$.

\emph{A conifold prime for $i=0$.}  $12^5-11^5=87781=41\cdot2141$.  For a prime $r$ dividing it,
$r\nmid 2\cdot3\cdot5\cdot11$, $(11/12)^5\equiv1$ and $11/12\not\equiv1\pmod r$, so
$\psi_{11,0}$ reduces to a primitive fifth root of unity and, as in the proof of
Theorem~\ref{thm:77.3}, the inertia image at $r$ contains a nontrivial transvection.

\emph{Conifold primes for $j\ge1$.}  Let $a=12^{11^{j-1}}$, $b=11^{11^{j-1}}$ and
\[
  \Delta_j=\frac{a^{11}-b^{11}}{a-b}=\sum_{k=0}^{10}a^kb^{10-k}>1 .
\]
Modulo $2$ and $3$, $a\equiv0$ and $\Delta_j\equiv b^{10}\equiv1$; modulo $11$, $b\equiv0$ and
$\Delta_j\equiv a^{10}\equiv1$.  Let $r_j$ be a prime dividing $\Delta_j$; then $r_j\nmid2\cdot3\cdot11$
and $(11/12)^{11^j}\equiv1\pmod{r_j}$.  If the order of $11/12$ modulo $r_j$ divided
$11^{j-1}$, then $a\equiv b$ and $\Delta_j\equiv11a^{10}\not\equiv0\pmod{r_j}$; so the order is
exactly $11^j$, and in particular $r_j\ne5$ (the multiplicative group of $\F_5$ has order $4$).
Hence $\psi_{11,j}\equiv1\pmod{r_j}$, and the inertia image at $r_j$ on $V_{\psi_{11,j}}$
contains a nontrivial transvection; while for $i<j$, $\psi_{11,i}$ has order $11^{j-i}$ modulo
$r_j$, so $\psi_{11,i}^5\not\equiv1$, $X_{\psi_{11,i}}$ has good reduction at $r_j$, and the
inertia at $r_j$ acts trivially on $V_{\psi_{11,i}}\otimes\Q_2$ by smooth proper base change.

(1) As in the proof of Theorem~\ref{thm:77.3}, with Lemma~\ref{lem:77.2} for
$W=V_{\psi_{11,i}}$ and the regular unipotent at $3$ and the transvection at $r$ (if $i=0$) or
$r_i$ (if $i\ge1$).

(2) Induction on $|I|$; let $j=\max I$, $I'=I\smallsetminus\{j\}$ and
$W=\bigoplus_{i\in I}V_{\psi_{11,i}}$.  The derived group $H$ of $\MT(W)$ lies in
$\prod_{i\in I}\Sp(V_{\psi_{11,i}})$ and projects onto each factor (by (1)) and onto
$\MT(\bigoplus_{I'})^{\rm der}=\prod_{I'}\Sp$ (by induction).  By the conifold paragraphs and
Lemma~\ref{lem:77.2} for $W$, $\MT(W)(\Q_2)$, hence $H(\Q_2)$, contains a nontrivial
unipotent element $(1,\dots,1,\tau)$ supported on the factor $j$.  The subgroup
$H\cap(\{1\}\times\Sp(V_{\psi_{11,j}}))$ is normal in $H$, its image in
$\Sp(V_{\psi_{11,j}})$ is normal in the projection $\Sp(V_{\psi_{11,j}})$ and has positive
dimension, so it is everything ($\Sp_4$ is almost simple).  Hence
$H\supset\{1\}\times\Sp(V_{\psi_{11,j}})$ and $H=\prod_{I'}\Sp\times\Sp(V_{\psi_{11,j}})$.

(3) $\MT(V_0)$ is a torus (Proposition~\ref{prop:77.4}(1)), so the derived group of
$\MT(V_0\oplus W)$ projects trivially to $\GL(V_0)$ and onto $\MT(W)^{\rm der}$; it is
contained in $\{1\}\times\MT(W)^{\rm der}$ and maps onto it, hence equals it by (2).
\end{proof}

For $p=11$ the point $\psi_{11}=11/12$ is $\psi_{11,0}$, and the two proofs of
$\MT(V_{11/12})=\GSp_4$ (Theorem~\ref{thm:77.3} at $p=11$ and Theorem~\ref{thm:77.6}(1)
at $i=0$) are the same: $r_\infty=3$ divides $p+1=12$, and $\Delta=12^5-11^5=87781$.
In independent work, Pineda Montoya \cite{PM26a} studies simultaneous arithmetic monodromy and Tate
classes for tuples of distinct rational mirror quintics (asserting joint $\GSp_4^r$ monodromy with
common multiplier), and in \cite{PM26b} studies exceptional Hodge groups and Yukawa values for mirror
quintics; our proofs of Theorems~\ref{thm:77.3} and~\ref{thm:77.6} are self-contained at $\ell=2$ and
feed into the $p$-adic crystalline period results of Theorem~K.

\section{The split Fermat disc}
\label{sec:78}

In this section $p\equiv1\pmod5$ is a prime (so $p\ge11$), and
$\mathcal D=\{\psi\in\Cp:v(\psi)>0\}$.  Then $\mu_5\subset\Q_p$, so the operators $R_\xi(0)$ are
defined over $\Q_p$, and we identify $\xi\in\mu_5(\Q_p)$ with the image of a root of unity of
$k_0$ under the fixed embedding.  The point of computing on the whole of $\mathcal D$ is that it
contains algebraic points of arbitrarily large ramification over $\Q_p$.

\subsection{The Frobenius of the Fermat fibre}
\label{sec:78.1}

Let $\Phi$ be the crystalline Frobenius of $X_0\otimes\F_p$ on
$U\otimes\Q_p=e_{\mathfrak G}H^3_\crys(X_0\otimes\F_p/\Z_p)\otimes\Q_p$, identified with
$e_{\mathfrak G}H^3_\dR(X_0/\Q_p)$ by \cite[Corollary~2.5]{BO83}; it is $\Q_p$-linear, the
residue field being $\F_p$.  The automorphisms $R_\xi(0)$ are induced by automorphisms of
$X_0\otimes\F_p$ defined over $\F_p$, so they commute with $\Phi$, and $\Phi$ preserves their
four eigenlines: $\Phi e_i=\alpha_ie_i$ with $\alpha_i\in\Q_p$.

\begin{lemma}\label{lem:78.1}
Let $\kappa$ be a field, $n\ge1$, and $Y\subset\mathbb P^{n+1}_\kappa$ a smooth hypersurface of
degree $d\ge1$.  If $0\le a,b\le n$ and $a+b\ne n$, then $H^b(Y,\Omega^a_{Y/\kappa})$ is one-dimensional when $a=b$
and zero otherwise.
\end{lemma}

\begin{proof}
Write $P=\mathbb P^{n+1}_\kappa$, $N=n+1$, $\Omega^a=\Omega^a_{P/\kappa}$,
$\Omega^a_Y=\Omega^a_{Y/\kappa}$, and $\mathcal F(m)$ for Serre twists.  The ideal sheaf of $Y$
is $\cO_P(-d)$, so its conormal sheaf is $\cO_Y(-d)$.  The scheme $Y$ is smooth and projective of
pure dimension $n$, hence Cohen--Macaulay and equidimensional; for such a scheme $X$ of
dimension $e$ (here $P$ or $Y$) and a finite locally free $\mathcal E$, Serre duality
\cite[Lemma~48.27.5(4) (Tag~0FVZ) and Lemma~48.27.1(7) (Tag~0FVV)]{Stacks} makes
$H^b(X,\mathcal E)$ dual to $H^{e-b}(X,\mathcal E^\vee\otimes\Omega^e_{X/\kappa})$, and the wedge
product identifies $(\Omega^a_{X/\kappa})^\vee\otimes\Omega^e_{X/\kappa}$ with
$\Omega^{e-a}_{X/\kappa}$.

(a) For $b<N$ and $m>0$, $H^b(P,\Omega^a(-m))=0$: it is dual to $H^{N-b}(P,\Omega^{N-a}(m))$,
which vanishes as $N-b>0$ and $m>0$ \cite[Lemma~50.11.2(3) (Tag~0FUK)]{Stacks}.

(b) The sequence $0\to\Omega^a(-m-d)\to\Omega^a(-m)\to\Omega^a|_Y(-m)\to0$ and (a) give
$H^b(Y,\Omega^a|_Y(-m))=0$ for $b<n$ and $m>0$, and show that restriction
$H^b(P,\Omega^a)\to H^b(Y,\Omega^a|_Y)$ is an isomorphism for $b<n$ (apply (a) to the twist
by $-d$ in degrees $b$ and $b+1$, both $<N$).

(c) The conormal sequence $0\to\cO_Y(-d)\to\Omega^1|_Y\to\Omega^1_Y\to0$ is exact
\cite[Lemma~29.35.17 (Tag~06AA)]{Stacks}, and it is locally split since $\Omega^1_Y$ is
locally free; computing locally in a splitting, its exterior powers give exact sequences
$0\to\Omega^{a-1}_Y(-d)\to\Omega^a|_Y\to\Omega^a_Y\to0$ for $a\ge1$.

We show by induction on $a$ that for $a+b<n$: $H^b(Y,\Omega^a_Y(-m))=0$ for every $m>0$, and
restriction $H^b(P,\Omega^a)\to H^b(Y,\Omega^a_Y)$ is an isomorphism.  For $a=0$ this is (b), as
$\Omega^0|_Y=\cO_Y$.  For $a\ge1$ and $m\ge0$, twisting (c) by $-m$ gives the exact sequence
\[
  H^b(Y,\Omega^{a-1}_Y(-d-m))\to H^b(Y,\Omega^a|_Y(-m))\to H^b(Y,\Omega^a_Y(-m))\to
  H^{b+1}(Y,\Omega^{a-1}_Y(-d-m)),
\]
whose outer terms vanish by induction, since $(a-1)+b<(a-1)+(b+1)=a+b<n$ and $d+m>0$.  So
$H^b(Y,\Omega^a_Y(-m))\cong H^b(Y,\Omega^a|_Y(-m))$, which is zero for $m>0$ and, for $m=0$,
is $H^b(P,\Omega^a)$ by (b).  By \cite[Lemma~50.11.2(1),(2) (Tag~0FUK)]{Stacks},
$H^b(P,\Omega^a)$ is one-dimensional if $a=b$ and zero otherwise.  This proves the lemma for
$a+b<n$.  If $a+b>n$, Serre duality on $Y$ makes $H^b(Y,\Omega^a_Y)$ dual to
$H^{n-b}(Y,\Omega^{n-a}_Y)$, and $(n-a)+(n-b)<n$.
\end{proof}

\begin{lemma}\label{lem:78.2}
Let $p\equiv1\pmod5$ be a prime.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $v(\alpha_i)=3-i$ and $\alpha_0\alpha_3=\alpha_1\alpha_2=p^3$.
\item The $\alpha_i$ are algebraic: there are $\beta_1,\dots,\beta_4\in\Q(\zeta_5)$ with
  $\sigma_a(\beta_k)=\beta_{ak}$ for $\sigma_a\colon\zeta_5\mapsto\zeta_5^a$, such that
  $\alpha_{k-1}$ is the image of $\beta_k$ under the fixed embedding.
\item For every $n\ge1$ the Zariski closure of $\{\Phi^{nm}:m\in\Z\}$ is the torus $T$.  The
  centralizer of $\Phi$ in $\Sp(U)$ is $T^1$.
\item Let $L$ be a finite extension of $\Q_p$, $L_0$ its maximal unramified subfield with
  Frobenius $\sigma$, and $g\in\GL(U\otimes L_0)$ with $g\,(\Phi\otimes\sigma)=(\Phi\otimes\sigma)\,
  g$.  Then $g$ is diagonal in the basis $(e_i)$ with entries in $\Q_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $X_{\Z_p}$ for the Fermat quintic over $\Z_p$, which is smooth and projective as
$p\ne5$, and $X_{\F_p}=X_0\otimes\F_p$, $X_{\Q_p}=X_0\otimes\Q_p$ for its two fibres; put
$h^{a,b}_\kappa=\dim_\kappa H^b(X_\kappa,\Omega^a_{X_\kappa/\kappa})$ for $\kappa=\F_p,\Q_p$.
Since $\mu_5\subset\Z_p$, the elements of $\mathfrak G$ and the $\phi_\xi$, $\xi\in\mu_5$, are
automorphisms of $X_{\Z_p}$, and $e_{\mathfrak G}$ acts on all the cohomology groups below,
exactly, because $|\mathfrak G|=125$ is a unit in $\Z_p$.

\emph{Step 1: Hodge and de~Rham cohomology of the model.}  By Lemma~\ref{lem:78.1} over
$\F_p$ and over $\Q_p$, $h^{a,b}_{\F_p}=h^{a,b}_{\Q_p}$ whenever $a+b\ne3$ (for $a$ or $b$ outside $\{0,\dots,3\}$ both sides are zero, $X_\kappa$ having dimension $3$).  Fix $a$.  The
complex $K=R\Gamma(X_{\Z_p},\Omega^a_{X_{\Z_p}/\Z_p})$ is perfect, and
$K\otimes^{\mathbf L}_{\Z_p}\F_p$ and $K\otimes_{\Z_p}\Q_p$ compute the Hodge cohomology of
$X_{\F_p}$ and of $X_{\Q_p}$ \cite[Lemma~50.3.5 (Tag~0FM0)]{Stacks}.  So the modules
$M^b=H^b(X_{\Z_p},\Omega^a_{X_{\Z_p}/\Z_p})$ are finite over $\Z_p$, of rank $h^{a,b}_{\Q_p}$,
and the triangle $K\xrightarrow{p}K\to K\otimes^{\mathbf L}\F_p$ gives exact sequences
\begin{equation}\label{eq:78.1}
  0\to M^b/pM^b\to H^b(X_{\F_p},\Omega^a_{X_{\F_p}/\F_p})\to M^{b+1}[p]\to0 .
\end{equation}
If $t_b$ is the number of cyclic summands of the torsion of $M^b$, this says
$h^{a,b}_{\F_p}=h^{a,b}_{\Q_p}+t_b+t_{b+1}$.  The alternating sum over $b$ of the $t_b+t_{b+1}$
is $t_0$, which is $0$ because $M^0$ is the module of global sections of a locally free sheaf on the flat $\Z_p$-scheme $X_{\Z_p}$, hence torsion-free; so $\sum_b(-1)^bh^{a,b}_{\F_p}=\sum_b(-1)^bh^{a,b}_{\Q_p}$; the terms with $b\ne3-a$
agree, hence so do those with $b=3-a$.  Thus $h^{a,b}_{\F_p}=h^{a,b}_{\Q_p}$ for all $a,b$, every
$t_b$ is zero, every $M^b$ is free, and $M^b\otimes\F_p\to
H^b(X_{\F_p},\Omega^a_{X_{\F_p}/\F_p})$ is an isomorphism compatible with the automorphisms of
$X_{\Z_p}$.

The same lemma applies to $R\Gamma(X_{\Z_p},\Omega^\bullet_{X_{\Z_p}/\Z_p})$.  The module
$N^m=H^m_\dR(X_{\Z_p}/\Z_p)$ is finite of rank $\dim H^m_\dR(X_{\Q_p}/\Q_p)=\sum_{a+b=m}
h^{a,b}_{\Q_p}$, the Hodge--de~Rham spectral sequence of $X_{\Q_p}$ being degenerate
\cite[Th\'eor\`eme~(5.5)(ii)]{Del68}.  The analogue of \eqref{eq:78.1} and the Hodge--de~Rham
spectral sequence of $X_{\F_p}$ \cite[Section~50.6 (Tag~0FM6)]{Stacks} give
\[
  \textstyle\sum_{a+b=m}h^{a,b}_{\Q_p}=\operatorname{rank}N^m\le\dim N^m/pN^m\le
  \dim H^m_\dR(X_{\F_p}/\F_p)\le\sum_{a+b=m}h^{a,b}_{\F_p},
\]
and the two ends are equal.  Hence, for every $m$: the Hodge--de~Rham spectral sequence of
$X_{\F_p}$ degenerates at $E_1$ (in each degree the abutment has the dimension of the $E_1$
terms, so no differential is nonzero); and $\dim N^m/pN^m=\operatorname{rank}N^m$, so $N^m$ is
free.  By the comparison isomorphism of Berthelot, in the form
$R\Gamma(\mathfrak X,\Omega^\bullet_{\mathfrak X/\Z_p})\cong R\Gamma_\crys(X_{\F_p}/\Z_p)$ for the
$p$-adic completion $\mathfrak X$ of $X_{\Z_p}$, of which the comparison of
\cite[Corollary~2.5]{BO83} is the tensor product with $\Q_p$ \cite[Remark~(2.6)(ii),
p.~171]{BO83}, together with the comparison of the de~Rham cohomology of $X_{\Z_p}$ with that of $\mathfrak X$ (the
theorem on formal functions applied to the finite $\Z_p$-modules $H^b(X_{\Z_p},\Omega^a)$, through the
stupid filtration), $H^m_\crys(X_{\F_p}/\Z_p)\cong N^m$.  So every $H^m_\crys(X_{\F_p}/\Z_p)$
is torsion free.

\emph{Step 2: the Hodge filtration of the special fibre.}  Let $U_{\F_p}=e_{\mathfrak
G}H^3_\dR(X_{\F_p}/\F_p)$, with the Hodge filtration $F^j$ \cite[Definition~50.7.1
(Tag~0FM8)]{Stacks}.  By Step~1, $\gr^jU_{\F_p}=e_{\mathfrak G}H^{3-j}(X_{\F_p},
\Omega^j_{X_{\F_p}/\F_p})=(e_{\mathfrak G}M_j)\otimes\F_p$ with
$M_j=H^{3-j}(X_{\Z_p},\Omega^j_{X_{\Z_p}/\Z_p})$, and $e_{\mathfrak G}M_j$ is free, a direct
summand of a free module, of rank $\dim\gr^jU\otimes\Q_p$.  By \S\ref{sec:76.2}, the
part of type $(j,3-j)$ of $U\otimes\C$ is $\C e_{3-j}$; so $F^jU$, which is defined over $\Q$
and has complexification $\bigoplus_{l\ge j}U^{l,3-l}$, is spanned by $e_0,\dots,e_{3-j}$, and
$\gr^jU$ is the line spanned by the class of $e_{3-j}$, on which $R_\xi(0)$ acts by $\xi^{4-j}$
($0\le j\le3$).  Hence $R_\xi(0)$ acts on the free module $e_{\mathfrak G}M_j$ of rank one by
$\xi^{4-j}$, and on $\gr^jU_{\F_p}$ by the reduction $\bar\xi^{4-j}$, while $\gr^jU_{\F_p}=0$
for $j\notin\{0,1,2,3\}$.  The order of $R_\xi(0)$ divides $5$, which is prime to $p$, and the
four characters $\xi\mapsto\bar\xi^{\,l}$, $1\le l\le4$, are distinct because
$\mu_5(\Z_p)\to\F_p^\times$ is injective.  So $U_{\F_p}$ is the direct sum of four eigenlines with
these characters, each occurring once, and
\begin{equation}\label{eq:78.2}
  F^jU_{\F_p}=\text{the sum of the eigenlines of }R_\xi(0)\text{ in }U_{\F_p}\text{ with
  characters }\xi\mapsto\bar\xi^{\,i+1},\ 0\le i\le3-j .
\end{equation}

\emph{Step 3: the valuations.}  Let $H=e_{\mathfrak G}H^3_\crys(X_{\F_p}/\Z_p)$, free by
Step~1.  By the functoriality of the comparison \cite[(2.4.5) and Corollary~(2.5)]{BO83}, $\Q_pe_i\subset
H\otimes\Q_p$ is the eigenline of $R_\xi(0)$ with character $\xi^{i+1}$; the eigenline
projectors $\frac15\sum_\xi\xi^{-(i+1)}R_\xi(0)$ are integral, so $H=\bigoplus_i\Z_pe_i'$ with
$e_i'$ a generator of $H\cap\Q_pe_i$, and $\Phi e_i'=\alpha_ie_i'$ with $\alpha_i\in\Z_p$, as
$\Phi(H)\subset H$.  Let $\pi\colon H^3_\crys(X_{\F_p}/\Z_p)\to H^3_\dR(X_{\F_p}/\F_p)$ be
reduction modulo $p$; it is functorial, so it commutes with $e_{\mathfrak G}$ and $R_\xi(0)$.
By Step~1 the hypotheses of Mazur's theorem in the form of \cite[Theorem~1.9, p.~15]{Liedtke}
hold (equivalently \cite[Corollary~3.4 with $n=1$, under the hypotheses of Theorem~3.1]{Nyg81}):
$H^\ast_\crys(X_{\F_p}/\Z_p)$ is torsion free and the Hodge--de~Rham spectral sequence of
$X_{\F_p}$ degenerates at $E_1$.  It gives, for every $j\ge0$,
\[
  \pi\bigl(\{x\in H^3_\crys(X_{\F_p}/\Z_p):\Phi x\in p^jH^3_\crys(X_{\F_p}/\Z_p)\}\bigr)
  =F^jH^3_\dR(X_{\F_p}/\F_p).
\]
The set on the left is stable under $e_{\mathfrak G}$, which commutes with $\Phi$ and is
integral, and its intersection with $H$ is its image under $e_{\mathfrak G}$; also
$p^jH^3_\crys\cap H=p^jH$.  Applying $e_{\mathfrak G}$ therefore gives
\[
  \pi\bigl(\{x\in H:\Phi x\in p^jH\}\bigr)=F^jU_{\F_p}\qquad(j\ge0).
\]
For $j=0$ this says $\pi(H)=U_{\F_p}$; as $\operatorname{rank}H=4=\dim U_{\F_p}$ (Step~2),
$\pi$ induces an isomorphism $H/pH\cong U_{\F_p}$, and $\pi(e_i')$ is a nonzero eigenvector of
$R_\xi(0)$ with character $\xi\mapsto\bar\xi^{\,i+1}$.  On the other hand
$\{x\in H:\Phi x\in p^jH\}=\bigoplus_ip^{\max(0,\,j-v(\alpha_i))}\Z_pe_i'$ (with
$v(0)=\infty$), whose image under $\pi$ is spanned by the $\pi(e_i')$ with $v(\alpha_i)\ge j$.
Comparing with \eqref{eq:78.2}: for every $j\ge0$, $v(\alpha_i)\ge j$ if and only if
$i\le3-j$.  Taking $j=3-i$ and $j=4-i$ gives $v(\alpha_i)=3-i$.

\emph{Step 4: the products.}  By Lemma~\ref{lem:78.1} and Step~1,
$H^6_\crys(X_{\F_p}/\Z_p)\otimes\Q_p$ is one-dimensional, and $X_{\F_p}$ is geometrically
irreducible (it is smooth, and connected over $\bar\F_p$ since $h^{0,0}=1$ there).  By \cite[Theorem~1, p.~74]{KM74}, $\det(1-T\Phi)$ on
it equals the characteristic polynomial of the geometric Frobenius on
$H^6(X_{\bar\F_p},\Q_\ell)\cong\Q_\ell(-3)$, which is $1-p^3T$; so $\Phi=p^3$ on $H^6$.  Fix a
$\Q_p$-linear isomorphism $t\colon H^6_\crys(X_{\F_p}/\Z_p)\otimes\Q_p\to\Q_p$ and put
$\langle x,y\rangle_\crys=t(x\cup y)$.  Pull-back by the absolute Frobenius respects cup
products, so $\langle\Phi x,\Phi y\rangle_\crys=p^3\langle x,y\rangle_\crys$.  The comparison
respects cup products \cite[\S11, p.~58, and proof of Corollary~11.6, p.~62]{IIK21} and
$H^6$ is one-dimensional, so on $U\otimes\Q_p$ the form $\langle\ ,\ \rangle_\crys$ is a nonzero
multiple of $\langle\ ,\ \rangle$; in particular $\langle e_0,e_3\rangle_\crys\ne0\ne\langle
e_1,e_2\rangle_\crys$ (\S\ref{sec:76.2}).  From
$\alpha_0\alpha_3\langle e_0,e_3\rangle_\crys=\langle\Phi e_0,\Phi e_3\rangle_\crys
=p^3\langle e_0,e_3\rangle_\crys$, and likewise for $e_1,e_2$,
$\alpha_0\alpha_3=\alpha_1\alpha_2=p^3$.

(2) Write $\rho=R_\zeta(0)$ for a primitive $\zeta\in\mu_5$; it acts on $e_{k-1}$ by $\zeta^k$.
For $0\le j\le4$ the number $c_j=\tr(\Phi\rho^j\mid U)$ is rational.  Indeed, put
$H^3_{\Q_p}=H^3_\crys(X_0\otimes\F_p/\Z_p)\otimes\Q_p$.  As $\Phi\rho^j$ commutes with
$e_{\mathfrak G}$, $c_j=|\mathfrak G|^{-1}\sum_{\gamma\in\mathfrak G}\tr(\Phi\rho^j\gamma\mid
H^3_{\Q_p})$, and each $\rho^j\gamma$ is induced by an automorphism $\alpha$ of $X_0\otimes\F_p$
that comes from a diagonal matrix $A\in\GL_5(\F_p)$ (here $\mu_5\subset\F_p$).  We show that
$\det(1-T\,\Phi\alpha^*\mid H^3_{\Q_p})$ has integer coefficients for every such $\alpha$.  Let
$N$ be the order of $A$, $k_N=\F_{p^N}$, $\tau$ the Frobenius of $k_N$ over $\F_p$, and $\sigma$
that of $W(k_N)$.  Since $A$ has entries in $\F_p$ and $A^N=1$, $\tau\mapsto A$ and
$\tau\mapsto A^{-1}$ are cocycles of $\Gal(k_N/\F_p)$ in $\GL_5(k_N)$.  They are coboundaries by
Hilbert's Theorem~90, so the corresponding twists of $X_0\otimes\F_p$ are again smooth quintic
threefolds in $\mathbb P^4$ over $\F_p$.  For one of the two, $X'$, the isomorphism
$X'\otimes k_N\cong X_0\otimes k_N$ makes $\tau$ act on
$H^3_\crys(X'\otimes k_N/W(k_N))[1/p]=H^3_{\Q_p}\otimes_{\Q_p}W(k_N)[1/p]$ by
$(\alpha^*)^{-1}(1\otimes\sigma)$, and $H^3_\crys(X'/\Z_p)\otimes\Q_p$ is the subspace of
$\tau$-invariants, a $\Q_p$-form of this space, by the base change of crystalline cohomology
along $W(\F_p)\to W(k_N)$ \cite[(2.7)]{BO83}.  The absolute Frobenius commutes with every
isomorphism of schemes, so on this space the Frobenius of $X'\otimes k_N$ is that of
$X_0\otimes k_N$, namely $\Phi\otimes\sigma$, and the Frobenius $\Phi'$ of $X'$ is its
restriction to the $\tau$-invariants.  For an invariant $v$, $(1\otimes\sigma)v=\alpha^*v$, so
$\Phi'v=(\Phi\otimes1)(1\otimes\sigma)v=(\Phi\alpha^*\otimes1)v$; hence
$\det(1-T\,\Phi'\mid H^3_\crys(X'/\Z_p)\otimes\Q_p)=\det(1-T\,\Phi\alpha^*\mid H^3_{\Q_p})$.  By
\cite[Theorem~1, p.~74]{KM74} the left side is the characteristic polynomial of Frobenius on the
$\ell$-adic $H^3$ of $X'$, which has integer coefficients \cite[p.~73]{KM74}.
Since $c_j=\sum_k\alpha_{k-1}\zeta^{kj}$, Fourier inversion gives
$\alpha_{k-1}=\frac15\sum_{j=0}^4\zeta^{-kj}c_j$.  Put
$\beta_k=\frac15\sum_j\zeta_5^{-kj}c_j\in\Q(\zeta_5)$; then $\alpha_{k-1}$ is the image of
$\beta_k$, and $\sigma_a(\beta_k)=\beta_{ak}$.

(3) The closure of $\{\Phi^{nm}\}$ is the diagonalizable group with character group
$\Z^4/\Lambda_n$, $\Lambda_n=\{(m_k):\prod_k\alpha_{k-1}^{nm_k}=1\}$.  If
$\prod_k\alpha_{k-1}^{m_k}$ is a root of unity, then applying $\sigma_a$ to the corresponding
relation among the $\beta_k$ and taking valuations at the fixed embedding gives
$\sum_km_k\,v(\alpha_{ak-1})=0$ for every $a\in(\Z/5)^\times$.  The vectors
$(v(\alpha_{ak-1}))_k$ are the translates of $(3,2,1,0)$ of Proposition~\ref{prop:77.4}(1),
which span the three-dimensional space $u_1+u_4=u_2+u_3$; so $(m_k)$ is a multiple of
$(1,-1,-1,1)$.  Conversely $\alpha_0\alpha_3/(\alpha_1\alpha_2)=1$.  So the closure is
$\{t_0t_3=t_1t_2\}=T$ for every $n$.  The $\alpha_i$ have distinct valuations, so the
centralizer of $\Phi$ in $\GL(U)$ is the diagonal torus, and its intersection with $\Sp(U)$ is
$T^1$.

(4) Write $g=(g_{ij})$.  The relation reads $g_{ij}\alpha_j=\alpha_i\sigma(g_{ij})$; if
$g_{ij}\ne0$, taking valuations gives $v(\alpha_i)=v(\alpha_j)$, so $i=j$.  Then
$\sigma(g_{ii})=g_{ii}$, so $g_{ii}\in L_0^{\sigma=1}=\Q_p$.
\end{proof}

\begin{remark}\label{rem:78.3}
The theorem of Mazur used in (1), a statement modulo $p$, has a local counterpart, for one of its two
inclusions and given a lift of Frobenius, that can be checked by hand.  Let $\tilde R$ be a $p$-adically complete flat $\Z_p$-algebra with $\tilde R/p$
smooth over $\F_p$, let $\hat\Omega^\bullet$ be its completed de~Rham complex, and let $\varphi$
be a lift of the Frobenius of $\tilde R/p$.  The subcomplex
\[
  N^j\hat\Omega^\bullet=\bigl(p^j\hat\Omega^0\to p^{j-1}\hat\Omega^1\to\cdots\to
  p\,\hat\Omega^{j-1}\to\hat\Omega^j\to\hat\Omega^{j+1}\to\cdots\bigr)
\]
contains $\hat\Omega^{\ge j}$, and $\varphi^*$ maps it into $p^j\hat\Omega^\bullet$, since
$\varphi^*$ is divisible by $p^i$ on $i$-forms \cite[\S8, (12) and property~(1), p.~99]{BLM18}.
After Nygaard and Illusie--Raynaud, the filtered complex $N^\bullet\hat\Omega^\bullet$ depends,
up to filtered quasi-isomorphism, only on $\tilde R/p$ (given a lift of Frobenius, as here)
\cite[\S8, p.~99]{BLM18}.
\end{remark}

\subsection{Two invariants of the flag near the centre}

Write $f_i(\psi)=\psi^iF_i(\psi^5)$ with $F_i(t)=\sum_{n\ge0}c_{i,5n+i}t^n$, and put
\begin{equation}\label{eq:78.3}
  \mathcal R(\psi)=\frac{f_0(\psi)f_3(\psi)}{f_1(\psi)f_2(\psi)},\qquad
  \mathcal J(\psi)=\frac{\theta\log(f_2/f_0)}{\theta\log(f_1/f_0)} ,
\end{equation}
where $\theta\log g$ means $\theta g/g$.  $\mathcal R$ is unchanged when $f$ is replaced by
$tf$ with $t\in T$, and $\mathcal J$ is unchanged when the vector of logarithmic derivatives
$(\theta f_i/f_i)_i$ undergoes a common affine change $x\mapsto a+bx$, $b\ne0$.  From
\eqref{eq:76.8},
\begin{equation}\label{eq:78.4}
  \mathcal R=1+\tfrac5{252}\psi^5+O(\psi^{10}),\qquad
  \mathcal J=2+\tfrac5{63}\psi^5+O(\psi^{10}),
\end{equation}
since $b_0+b_3-b_1-b_2=\frac5{252}$ and $5(b_2-b_0)-10(b_1-b_0)=5(b_2-2b_1+b_0)=\frac5{63}$.

\begin{lemma}\label{lem:78.4}
Let $p\equiv1\pmod5$ be a prime.  On $\{v(\psi)\ge1\}$: $F_i(\psi^5)\in1+p^4\cO_{\Cp}$, so $f_i(\psi)\ne0$ for $\psi\ne0$; and
$\mathcal R$, $\mathcal J$ are of the form $g(\psi^5)$ with $g$ injective on $\{v(t)\ge5\}$ and
$dg/dt$ a unit there.
\end{lemma}

\begin{proof}
For $n\ge1$, $v(c_{i,5n+i})\ge-v((5n+i)!)\ge-(5n+3)/(p-1)\ge-n$, since $p\ge11$.  So for
$v(t)\ge5$ the terms $c_{i,5n+i}t^n$, $n\ge1$, have valuation $\ge4n\ge4$.  Let $\mathcal A$ be
the set of series $\sum a_nt^n$ with $v(a_n)\ge-n$; it is closed under sums, products, $t\,d/dt$,
and inversion of series whose constant term is a unit (by the recursion for the inverse).  Write
$\tilde{\mathcal R}(t)=F_0F_3/(F_1F_2)$ and
$\tilde{\mathcal J}(t)=(2+5t\partial_t\log(F_2/F_0))/(1+5t\partial_t\log(F_1/F_0))$ (as
$\theta_\psi=5t\partial_t$ on functions of $t=\psi^5$); both lie in $\mathcal A$, and their
linear coefficients $\frac5{252}$, $\frac5{63}$ are units ($p\ge11$).  For $u\ne u'$ with
$v(u),v(u')\ge5$ and $g=\sum a_nt^n\in\mathcal A$,
\[
  \frac{g(u)-g(u')}{u-u'}=a_1+\sum_{n\ge2}a_n\sum_{k=0}^{n-1}u^ku'^{\,n-1-k},
\]
and the terms with $n\ge2$ have valuation $\ge5(n-1)-n>0$; so the divided difference is a unit
when $a_1$ is.  The same estimate gives the derivative.
\end{proof}

\subsection{Newton polygons of the four series}

For $0\le i\le3$ and an integer $m\ge0$ put
$d_i(m)=5\,\#\{1\le j\le m:j\equiv i+1\ (5)\}-m$.  If $a\in\{0,\dots,4\}$ is the residue of $m$,
then
\begin{equation}\label{eq:78.5}
  d_i(m)=-a+5\cdot\mathbf 1_{a>i},
\end{equation}
so $d_i(m)\ge-i$, with equality exactly when $m\equiv i\pmod5$; and $d_i(m)\ge-m$.  Since
$p^r\equiv1\pmod5$, the multiples of $p^r$ up to $N$ in the class $i+1$ modulo $5$ are $p^r$
times the integers up to $\lfloor N/p^r\rfloor$ in that class, and Legendre's formula gives
\begin{equation}\label{eq:78.6}
  v(c_{i,N})=\sum_{r\ge1}d_i\bigl(\lfloor N/p^r\rfloor\bigr).
\end{equation}
In particular $v(c_{i,N})\ge-i\log_pN$, so the $f_i$ converge on $\mathcal D$, and $v(c_{0,N})\ge0$,
so
\begin{equation}\label{eq:78.7}
  f_0(\psi)\in1+\mathfrak m\qquad(\psi\in\mathcal D).
\end{equation}

\begin{lemma}\label{lem:78.5}
Let $p\equiv1\pmod5$ be a prime.  For $i=1,2,3$ the lower convex hull of the points $(N,v(c_{i,N}))$ has the vertices
$(ip^k,-ik)$, $k\ge0$, and the only further points on the segment from $(ip^h,-ih)$ to
$(ip^{h+1},-i(h+1))$ can be those with $N=(i-m)p^h+mp^{h+1}$, $0\le m\le i$.  Consequently,
unless $v(\psi)=1/(p^h(p-1))$ for some $h\ge0$, each $f_i(\psi)$, $i>0$, has a unique term of
least valuation, and $f_i(\psi)\ne0$.
\end{lemma}

\begin{proof}
At $N=ip^k$, $\lfloor N/p^r\rfloor=ip^{k-r}\equiv i\pmod5$ for $r\le k$ and $=0$ for $r>k$, so
$v(c_{i,N})=-ik$ by \eqref{eq:78.6}.  Let $ip^h\le N\le ip^{h+1}$, $N\equiv i\pmod5$, and
$m=\lfloor N/p^{h+1}\rfloor\in\{0,\dots,i\}$; the terms $r\ge h+2$ of \eqref{eq:78.6} vanish,
so $v(c_{i,N})=\sum_{r=1}^hd_i(\lfloor N/p^r\rfloor)+d_i(m)\ge-ih-m$, using
$d_i(m)=-m$ for $m\le i$.  The segment is the line
$\Lambda(N)=-ih-(N-ip^h)/(p^h(p-1))$.  If $v(c_{i,N})=-ih-m$, all the first $h$ summands equal
$-i$; for $r=h$ this says $\lfloor N/p^h\rfloor\equiv i\pmod5$, and writing
$\lfloor N/p^h\rfloor=mp+\delta$ with $0\le\delta<p$ gives $\delta\equiv i-m\pmod5$, so
$\delta\ge i-m$ and $N\ge N_m:=(i-m)p^h+mp^{h+1}$ (for $h=0$ the same follows from
$N\equiv i$); since $\Lambda(N_m)=-ih-m$ and $\Lambda$ decreases, $v(c_{i,N})\ge\Lambda(N)$, with
equality only at $N=N_m$.  Otherwise $v(c_{i,N})\ge-ih-m+1$, and for $N\ge\max(ip^h,mp^{h+1})$
one has $\Lambda(N)<-ih-m+1$: for $m=0$ trivially, and for $m\ge1$ because
$\Lambda(mp^{h+1})=-ih-(mp-i)/(p-1)$ and $(mp-i)/(p-1)>m-1$ is equivalent to $m+p-1>i$.  This
proves the description of the hull; its slopes are $-1/(p^h(p-1))$, and a point $\psi$ whose
valuation is not one of their negatives selects a single vertex as the unique term of least
valuation.
\end{proof}

\subsection{A congruence on the critical annuli}

For $j\in\{0,\dots,4\}$ let $g_j=\prod_{1\le r<p,\ r\equiv j+1\ (5)}r$, and put
\begin{equation}\label{eq:78.8}
  a_0=1,\qquad a_i=(-1)^i(g_1g_2\cdots g_i)^5\quad(1\le i\le3),
\end{equation}
$p$-adic units, and $P_i(Z)=\sum_{0\le d<p,\ d\equiv i\ (5)}c_{i,d}Z^d$, a polynomial with unit
coefficients (all factors in \eqref{eq:76.7} are smaller than $p$) and
$P_i(Z)=Z^i(1+b_iZ^5+\cdots)$.  Congruences modulo $p$ below are modulo $p\cO_{\Cp}$, that is up
to an error of valuation at least one.

\begin{lemma}\label{lem:78.6}
Let $p\equiv1\pmod5$ be a prime, $\psi\in\mathcal D$ and $h\ge0$ with $Z=\psi^{p^h}$ of valuation $t\in\{\frac1p,\frac1{p-1}\}$.
Put
\[
  G_i=a_i^{-h-1}p^{ih}\frac{f_i(\psi)}{f_0(\psi)},\qquad W=\frac{Z^p}p,\qquad
  B_i=\frac{P_i(Z)}{a_iP_0(Z)} .
\]
Then $G_i$, $W$, $B_i$ are integral, $B_0=1$, and
\begin{equation}\label{eq:78.9}
  G_i\equiv\sum_{m=0}^i\binom imW^mB_{i-m}\pmod p\qquad(0\le i\le3).
\end{equation}
Consequently
\begin{equation}\label{eq:78.10}
  G_2-G_1^2\equiv B_2-B_1^2,\qquad G_3-3G_1G_2+2G_1^3\equiv B_3-3B_1B_2+2B_1^3\pmod p .
\end{equation}
\end{lemma}

\begin{proof}
\emph{One digit.}  Write $S_i(N)=\prod_{j\le N,\ j\equiv i+1\ (5)}j$, so that
$c_{i,N}=i!\,S_i(N)^5/N!$.  Let $N=pM+\delta$ with $M\equiv i$, $\delta\equiv0\pmod5$,
$0\le\delta<p$.  The multiples of $p$ up to $N$ contribute $p^MM!$ to $N!$, and those in the
class $i+1$ contribute $p^qS_i(M)$ to $S_i(N)$, where $q=(M-i)/5$ is the number of
$m'\le M$ with $m'\equiv i+1$.  So $p^ic_{i,N}/c_{i,M}=S'_i(N)^5/\Pi'(N)$, where the primes
denote products over the $j\le N$ prime to $p$; this is a unit.  Write such $j$ as $pb+r$ with
$1\le r\le p-1$; then $j\equiv r\pmod p$, and $j\equiv i+1\pmod5$ means $r\equiv i+1-b$.  So
$\Pi'(N)\equiv((p-1)!)^M\delta!\equiv(-1)^M\delta!$ and
$S'_i(N)\equiv\prod_{b=0}^{M-1}g_{i-b}\cdot S_0(\delta)$ (indices of $g$ modulo $5$; for
$b=M$ the class is $r\equiv1$).  Five consecutive $b$ contribute
$g_0\cdots g_4=(p-1)!\equiv-1$, and the last $i$ values of $b$ contribute $g_i\cdots g_1$; so
\begin{equation}\label{eq:78.11}
  p^i\frac{c_{i,N}}{c_{i,M}}\equiv(-1)^{M+5q}(g_1\cdots g_i)^5\frac{S_0(\delta)^5}{\delta!}
  =a_i\,c_{0,\delta}\pmod p,
\end{equation}
as $M+5q=10q+i$.

\emph{The first $h$ digits.}  Write $N=p^hM+D_0$ with $0\le D_0<p^h$ and base-$p$ digits
$\delta_0,\dots,\delta_{h-1}$ of $D_0$.  By \eqref{eq:78.6},
$v(p^{ih}c_{i,N}\psi^N)=\sum_{r=1}^h(d_i(\lfloor N/p^r\rfloor)+i)+E+D_0v(\psi)$ with
$E=\sum_{r\ge1}d_i(\lfloor M/p^r\rfloor)+Mt$.  Each of the first $h$ summands is a nonnegative
integer, and all vanish exactly when $\lfloor N/p^r\rfloor\equiv i$ for $1\le r\le h$, that is
(using $N\equiv i$ and $p\equiv1$) when $M\equiv i$ and every $\delta_r\equiv0\pmod5$.  And
$E\ge0$: if $M<p^2$, $E\ge-\lfloor M/p\rfloor+M/p\ge0$ by $d_i(m)\ge-m$ and $t\ge1/p$; if
$p^k\le M<p^{k+1}$ with $k\ge2$, $E\ge-3k+p^{k-1}>0$.  So all terms are integral, the terms
with some positive first summand are $\equiv0$, and for the others \eqref{eq:78.11},
applied $h$ times (each time with a unit ratio and an error divisible by $p$), gives
$p^{ih}c_{i,N}\psi^N\equiv a_i^h\,c_{i,M}Z^M\prod_{r<h}c_{0,\delta_r}(\psi^{p^r})^{\delta_r}$.
Summing,
\begin{equation}\label{eq:78.12}
  a_i^{-h}p^{ih}f_i(\psi)\equiv\Bigl(\prod_{r=0}^{h-1}P_0(\psi^{p^r})\Bigr)f_i(Z)\pmod p .
\end{equation}

\emph{The last digit.}  Write $M=pm+\delta$, $0\le\delta<p$.  If $i<m<5$, then
$d_i(m)=5-m$ and $v(c_{i,M}Z^M)\ge5$; if $5\le m<p$, $v\ge d_i(m)+m\ge1$; if $M\ge p^2$, the
bound for $E$ gives $v\ge1$.  So modulo $p$ only $0\le m\le i$ remains, and then
$\delta\equiv i-m$.  For these, no multiple of $p$ up to $M$ lies in the class $i+1$ (as
$m\le i<i+1\le4$), $M!=p^mm!\,\Pi'(M)$ with $\Pi'(M)\equiv(-1)^m\delta!$, and
$S_i(M)\equiv g_i\cdots g_{i-m+1}\,S_{i-m}(\delta)$; hence
\begin{equation}\label{eq:78.13}
  p^mc_{i,pm+\delta}\equiv(-1)^m\frac{i!}{m!}(g_{i-m+1}\cdots g_i)^5\frac{S_{i-m}(\delta)^5}
  {\delta!}=\binom im\frac{a_i}{a_{i-m}}c_{i-m,\delta}\pmod p .
\end{equation}
With $Z^{pm+\delta}=p^mW^mZ^\delta$ and $W$, $Z$ integral this gives
$a_i^{-1}f_i(Z)\equiv\sum_{m=0}^i\binom imW^mP_{i-m}(Z)/a_{i-m}$, and for $i=0$,
$f_0(Z)\equiv P_0(Z)$.  Integrality: $v(W)=pt-1\ge0$, and $B_i$ is integral because $P_0(Z)$ is a
unit.  Dividing \eqref{eq:78.12} by its case $i=0$ (all factors divided by being units
by \eqref{eq:78.7}; if $x\equiv x'$, $y\equiv y'$ with $x$ integral and $y,y'$ units then
$x/y\equiv x'/y'$) gives \eqref{eq:78.9}.  Finally \eqref{eq:78.9} says that
$\sum_iG_is^i/i!\equiv e^{Ws}\sum_iB_is^i/i!$ up to degree three, so the second and third
cumulants of the two sequences agree modulo $p$, which is \eqref{eq:78.10}.
\end{proof}

\subsection{Support of the top Hodge line}

\microtypesetup{expansion=false}Note that $g_1\equiv g_3\pmod p$: the substitution $r\mapsto p-r$ exchanges the classes $2$ and
$4$ modulo $5$, and each has $(p-1)/5$ elements, an even number.  Hence
\begin{equation}\label{eq:78.14}
  a_3\equiv a_1a_2\pmod p .
\end{equation}
\microtypesetup{expansion=true}

\begin{theorem}\label{thm:78.7}
Let $p\equiv1\pmod5$ be a prime.  For every $\psi\in\mathcal D\smallsetminus\{0\}$, at least three of $f_0(\psi),\dots,f_3(\psi)$ are
nonzero.
\end{theorem}

\begin{proof}
$f_0(\psi)$ is a unit.  Off the critical valuations $1/(p^h(p-1))$ all $f_i(\psi)$ are nonzero
by Lemma~\ref{lem:78.5}.  Let $v(\psi)=1/(p^h(p-1))$ and apply Lemma~\ref{lem:78.6}
with this $h$, so $t=v(Z)=\frac1{p-1}\le\frac1{10}$ and $v(W)=t$; $G_i=0$ if and only if
$f_i(\psi)=0$.  Let $\bar T$ be the reduction of the unit $a_1W/Z$ and $\beta$ that of
$a_1^2/a_2$.  Modulo $\mathfrak m$, $(a_1/Z)^kB_k\equiv a_1^k/a_k$, which is $1,1,\beta,\beta$ for
$k=0,1,2,3$ by \eqref{eq:78.14}; multiplying \eqref{eq:78.9} by $(a_1/Z)^i$ (the error
$p(a_1/Z)^i$ has valuation $\ge1-3t>0$) gives that $G_i=0$ forces $Q_i(\bar T)=0$, where
\[
  Q_1=T+1,\qquad Q_2=T^2+2T+\beta,\qquad Q_3=T^3+3T^2+3\beta T+\beta .
\]
If $\beta\ne1$: $Q_2(-1)=\beta-1\ne0$, $Q_3(-1)=2(1-\beta)\ne0$, and
$Q_3-(T+1)Q_2=2(\beta-1)T$ does not vanish at $\bar T\ne0$; so no two of the $Q_i$ vanish at
$\bar T$, and at most one $G_i$ is zero.  If $\beta=1$: modulo $p$, $B_k\equiv(Z/a_1)^kR_k(Z^5)$
with $R_k=(P_k/Z^k)/P_0=1+(b_k-b_0)Z^5+\cdots$, a series with integral coefficients, the error
coming from $1/a_k-1/a_1^k$, of valuation $\ge1$.  So by \eqref{eq:78.10}
\[
  G_2-G_1^2\equiv\frac{Z^7}{a_1^2}\bigl(b_2-2b_1+b_0+O(Z^5)\bigr),\qquad
  G_3-3G_1G_2+2G_1^3\equiv\frac{Z^8}{a_1^3}\bigl(b_3-3b_2+3b_1-b_0+O(Z^5)\bigr),
\]
and $b_2-2b_1+b_0=\frac1{63}$, $b_3-3b_2+3b_1-b_0=-\frac1{84}$ are units; as $7t,8t<1$, the two
left sides have valuations exactly $7t$ and $8t$.  If $G_1=0$ this makes $G_2$ and $G_3$ nonzero.
If $G_2=G_3=0$, the two sides are $-G_1^2$ and $2G_1^3$, so $2v(G_1)=7t$ and $3v(G_1)=8t$, which
is impossible.  So again at most one $G_i$, $i>0$, vanishes.
\end{proof}

\subsection{Descent from the outer annuli}

Two nonzero elements $a,b\in\Cp$ \emph{agree to relative precision $p$} if
$a/b\in1+p\cO_{\Cp}$.

\begin{lemma}\label{lem:78.8}
Let $p\equiv1\pmod5$ be a prime and $\psi'\in\mathcal D\smallsetminus\{0\}$ be such that $f_1(\psi')/f_0(\psi')$ and
$f_2(\psi')/f_0(\psi')$ are nonzero and each agrees to relative precision $p$ with an element of
$\Q_p^\times$.  Then $v(\psi')\ge1$.
\end{lemma}

\begin{proof}
Let $w=v(\psi')$.  As $f_0(\psi')$ is a unit, $v(f_1(\psi'))\in\Z$.  If $w>1/(p-1)$, the unique
least term of $f_1(\psi')$ is $\psi'$ (Lemma~\ref{lem:78.5}), so $w\in\Z_{>0}$.  Let
$0<w\le1/(p-1)$.  If $w=1/(p^h(p-1))$, put $Z=\psi'^{p^h}$, of valuation $\frac1{p-1}$.
Otherwise the least term of $f_1(\psi')$ is the vertex $\psi'^{p^k}$ for some $k\ge1$, with
$\frac1{p-1}<p^kw<\frac p{p-1}$ and $p^kw-k\in\Z$; the only integer in that interval is $1$, so
$v(\psi'^{p^{k-1}})=\frac1p$, and we put $h=k-1$, $Z=\psi'^{p^h}$.  In both cases
Lemma~\ref{lem:78.6} applies.  The factors $a_i^{-h-1}p^{ih}$ lie in $\Q_p^\times$, so
$G_i=q_i(1+p\epsilon_i)$ with $q_i\in\Q_p^\times$ and $\epsilon_i$ integral; as $G_i$ is
integral, $q_i\in\Z_p$ and $G_i\equiv q_i\pmod p$ ($i=1,2$).  So $G_2-G_1^2$ is congruent modulo $p$
to an element of $\Z_p$ and has valuation $0$ or $\ge1$.  But by \eqref{eq:78.10} and the
computation in the proof of Theorem~\ref{thm:78.7} (valid for $t\in\{\frac1p,\frac1{p-1}\}$),
$v(G_2-G_1^2)=v(B_2-B_1^2)$ equals $2t$ if $a_1^2/a_2\not\equiv1\pmod p$ (then
$B_2-B_1^2\equiv Z^2(1/a_2-1/a_1^2)$ modulo terms of larger valuation, with $1/a_2-1/a_1^2$ a
unit) and $7t$ otherwise.  Both lie in $(0,1)$, a contradiction.
\end{proof}

\subsection{Rigidity of filtered comparisons on the whole disc}

Put
\begin{equation}\label{eq:78.15}
  \mathcal B=\bigcup_{\xi\in\mu_5}\{\psi\in\Cp:v(\psi-\xi\psi_p)\ge2\},\qquad\psi_p=\frac p{p+1}.
\end{equation}
For $\psi\in\mathcal D$ let $F^3_\psi=\langle f(\psi)\rangle$ and, for $\psi\ne0$,
$F^2_\psi=\langle f(\psi),\theta f(\psi)\rangle$, subspaces of $U\otimes\Cp$; by
Lemma~\ref{lem:76.2}, for $\psi$ algebraic over $\Q_p$ they are the images of the first two
steps of the Hodge filtration of $V_\psi$ under the comparison of Berthelot and Ogus.

\begin{theorem}\label{thm:78.9}
Let $p\equiv1\pmod5$ be a prime, let $\psi\in\mathcal B$ and $\psi'\in\mathcal D$, and let $g\in\GL_4(\Q_p)$ be diagonal in the
basis $(e_i)$ with $gF^3_\psi=F^3_{\psi'}$ and $gF^2_\psi=F^2_{\psi'}$.  Then $\psi'=\xi\psi$ for
some $\xi\in\mu_5$, and $g\in\Q_p^\times R_\xi(0)$.
\end{theorem}

\begin{proof}
Every $\psi\in\mathcal B$ has $v(\psi)=1$.  For $i=1,2$,
$f_i(\psi)/f_0(\psi)=(\xi\psi_p)^i(1+\delta)^iF_i(\psi^5)/F_0(\psi^5)$ with
$\delta=(\psi-\xi\psi_p)/(\xi\psi_p)$ of valuation $\ge1$, $(\xi\psi_p)^i\in\Q_p^\times$, and
$F_i/F_0\in1+p^4\cO$ (Lemma~\ref{lem:78.4}); so these ratios are nonzero and agree to relative
precision $p$ with elements of $\Q_p^\times$, and all four $f_i(\psi)$ are nonzero.  Write
$g=\mathrm{diag}(g_0,\dots,g_3)$.  From $gF^3_\psi=F^3_{\psi'}$, $g_if_i(\psi)=\lambda f_i(\psi')$
for some $\lambda\ne0$; so $f_i(\psi')/f_0(\psi')=(g_i/g_0)f_i(\psi)/f_0(\psi)$ has the same
property, and $\psi'\ne0$ since $F^3_0=\langle e_0\rangle$ while $gf(\psi)$ has four nonzero
coordinates.  By Lemma~\ref{lem:78.8}, $v(\psi')\ge1$.  From $gF^2_\psi=F^2_{\psi'}$,
$g\,\theta f(\psi)=\alpha f(\psi')+\beta\,\theta f(\psi')$, and $\beta\ne0$, for otherwise
$\theta f(\psi)\in\langle f(\psi)\rangle$, contradicting Lemma~\ref{lem:76.1}(3).  Dividing the
$i$-th coordinate by $g_if_i(\psi)=\lambda f_i(\psi')$,
\[
  \frac{\theta f_i}{f_i}(\psi)=\frac\alpha\lambda+\frac\beta\lambda\,\frac{\theta f_i}{f_i}(\psi'),
\]
a common affine change.  The denominators of $\mathcal J$ at $\psi$ and $\psi'$ are
$1+5t\partial_t\log(F_1/F_0)$ at $t=\psi^5,\psi'^5$, units on $v\ge1$; so
$\mathcal J(\psi)=\mathcal J(\psi')$, and Lemma~\ref{lem:78.4} gives $\psi'^5=\psi^5$, that is
$\psi'=\xi\psi$ for some $\xi\in\mu_5$.  Since $f_i$ is supported on exponents $\equiv
i\pmod5$ (Lemma~\ref{lem:76.1}(2)), $f(\xi\psi)=\xi^{-1}R_\xi(0)f(\psi)$ and
$\theta f(\xi\psi)=\xi^{-1}R_\xi(0)\,\theta f(\psi)$, so $R_\xi(0)F^q_\psi=F^q_{\xi\psi}$ for
$q=2,3$.  So $R_\xi(0)^{-1}g$ is diagonal over $\Q_p$ and
fixes the line $\langle f(\psi)\rangle$, whose four coordinates are nonzero; it is a scalar.
\end{proof}

\begin{corollary}\label{cor:78.10}
Let $p\equiv1\pmod5$ be a prime and $\psi'\in\mathcal D$ algebraic over $\Q_p$.  The filtered Frobenius modules
$e_{\mathfrak G}H^3_\crys$ of $X_{\psi'}$ and of $X_{\psi_p}$, with the Hodge filtrations of the
two lifts of the common special fibre, are isomorphic over a common finite extension of $\Q_p$
if and only if $\psi'\in\mu_5\psi_p$.
\end{corollary}

\begin{proof}
Both modules are $(U\otimes L_0,\Phi\otimes\sigma)$, for a finite extension $L$ of $\Q_p$
containing $\psi'$, with the filtrations $F^\bullet_{\psi'}$ and $F^\bullet_{\psi_p}$ on
$U\otimes L$ (Lemma~\ref{lem:76.2}).  An isomorphism is a $g$ as in Lemma~\ref{lem:78.2}(4),
hence diagonal over $\Q_p$, carrying the filtration of $\psi_p$ to that of $\psi'$; as
$\psi_p\in\mathcal B$, Theorem~\ref{thm:78.9} gives $\psi'\in\mu_5\psi_p$.  Conversely
$R_\xi(0)$ is diagonal over $\Q_p$, commutes with $\Phi$ (both are diagonal in $(e_i)$), and
carries every step $F^q_{\psi_p}$ to $F^q_{\xi\psi_p}$ by \eqref{eq:76.4}.
\end{proof}

\subsection{Transversality of the diagonal orbit}

Let $\mathcal F$ be the variety of flags $F^3\subset F^2\subset F^1$ in $U$ with $\dim F^q=4-q$,
$F^2$ Lagrangian and $F^1=(F^3)^\perp$, and $\mathcal H_F\subset T_F\mathcal F$ the
Griffiths-horizontal subspace (tangent vectors represented by $X\in\fsp(U)$ with
$XF^q\subset F^{q-1}$); it is $\Sp(U)$-equivariant.  For $\psi\ne0$ in $\mathcal D$ let
$F_\psi\in\mathcal F$ be the flag with first steps $F^3_\psi$, $F^2_\psi$.

\begin{proposition}\label{prop:78.11}
Let $p\equiv1\pmod5$ be a prime.  For every $\psi\ne0$ with $v(\psi)\ge1$, and every point $F$ of the orbit $T^1\cdot F_\psi$,
\[
  T_F(T^1\cdot F)\cap\mathcal H_F=0 .
\]
Consequently an analytic arc in $\mathcal F$ that is everywhere tangent to $\mathcal H$ and
lies in $T^1\cdot F_\psi$ is constant.
\end{proposition}

\begin{proof}
By equivariance it suffices to take $F=F_\psi$, and we may allow $X$ in the Lie algebra of the
similitude torus $T$, since scalars act trivially on $\mathcal F$; so
$X=\mathrm{diag}(x_0,\dots,x_3)$ with $x_0+x_3=x_1+x_2$.  If its tangent vector is horizontal,
then $Xf\in\langle f,\theta f\rangle$; as all $f_i(\psi)\ne0$ (Lemma~\ref{lem:78.4}),
$x_i=a+b\,\theta f_i/f_i$ for constants $a,b$.  Substituting gives $b\,\theta\log\mathcal R(\psi)=
0$, and $\theta\log\mathcal R(\psi)=5\psi^5\tilde{\mathcal R}'(\psi^5)/\tilde{\mathcal R}(\psi^5)\ne0$
by Lemma~\ref{lem:78.4}.  So $b=0$, $X$ is scalar, and its tangent vector is zero.  An arc as
in the statement has derivative in both spaces at every point, hence zero derivative, and is
constant.
\end{proof}

\section{Values of the transport in a rational frame}
\label{sec:79}

In this section $u$, $J$, $Y$, $C=B/q$ and $d_u$ are as in \eqref{eq:76.9}.  Put
\begin{gather*}
  D_0=\max\bigl(1,\deg q,\max_{a,b}\deg B_{ab}\bigr),\qquad Q=|q(0)|,\\
  r_d=\binom{d+16}{16},\qquad N_d=\frac{D_0\,r_d(r_d-1)}2+r_d-1
\end{gather*}
for $d\ge1$; $r_d$ is the number of monomials of degree at most $d$ in sixteen variables.
Polynomials $P$ below are polynomials over $k_0$ in the entries of one or several $4\times4$
matrices, and ``not identically zero on $\Sp(J)^r$'' refers to their restriction.

\subsection{An order bound and coefficient bounds}

\begin{lemma}\label{lem:79.1}
If $P$ has degree at most $d$ and does not vanish identically on $\Sp(J)$, then
$\ord_{\psi=0}P(Y(\psi))\le N_d$.
\end{lemma}

\begin{proof}
Work over a number field $F$ containing the coefficients of $P$.  Let $\mathbf Z$ be the
column of the $r_d$ monomials of degree at most $d$ in the entries of $Y$ (the constant $1$
included).  By the product rule and \eqref{eq:76.9}, $\mathbf Z'=C_d\mathbf Z$ with
$C_d=B_d/q$ and $B_d$ a matrix of polynomials of degree at most $D_0$ (repetitions among the
monomials do no harm).  Let $R_0$ be the constant row of coefficients of $P$, so that
$P(Y)=R_0\mathbf Z$, and $R_{j+1}=R_j'+R_jC_d$; then $(P(Y))^{(j)}=R_j\mathbf Z$, and
$R_j=S_j/q^j$ with $S_{j+1}=qS_j'-jq'S_j+S_jB_d$, so $\deg S_j\le jD_0$.  As $R_0\ne0$, let
$k\in\{1,\dots,r_d\}$ be the least index for which $R_0,\dots,R_k$ are linearly dependent over
$F(\psi)$; the span of $R_0,\dots,R_{k-1}$ is then stable under $R\mapsto R'+RC_d$.  Let $R$ be
the $k\times r_d$ matrix with these rows.  A nonzero maximal minor of $R$ is a polynomial of
degree at most $D_0\sum_{j<k}j$ divided by $q^{k(k-1)/2}$, and $q(0)\ne0$, so the least order at
$0$ of the nonzero maximal minors of $R$ is at most $D_0k(k-1)/2$.  Let $\mathscr Y\in
\GL_{r_d}(F[[\psi]])$ be the solution of $\mathscr Y'=C_d\mathscr Y$, $\mathscr Y(0)=1$.  The
vector of maximal minors of $R\mathscr Y$ is that of $R$ times $\wedge^k\mathscr Y$, which is
invertible over $F[[\psi]]$, so the least order of the nonzero minors is the same for $R$ and
$R\mathscr Y$, and likewise for $R\mathscr Yc$ with $c\in\GL_{r_d}(F)$.  By the stability of the
span, $(R\mathscr Y)'=H\,R\mathscr Y$ for a $k\times k$ matrix $H$ over $F(\psi)$, so every
maximal minor $m$ of $R\mathscr Y$ satisfies $m'=\tr(H)m$; the ratio of two nonzero ones has
zero derivative in $F((\psi))$, hence is constant, and all nonzero maximal minors of
$R\mathscr Y$ (and of $R\mathscr Yc$) have the same order, at most $D_0k(k-1)/2$.  Choose
$c\in\GL_{r_d}(F)$ with first column $\mathbf Z(0)\ne0$; as $\mathscr Y\mathbf Z(0)=\mathbf Z$, the
first column of $R\mathscr Yc$ is $(P(Y),P(Y)',\dots,P(Y)^{(k-1)})^t$, which is nonzero by
Corollary~\ref{cor:76.5}.  Since $R\mathscr Yc$ has rank $k$, this column belongs to a
nonzero maximal minor.  If $m=\ord_0P(Y)$, expanding that minor along its first column shows its
order is at least $m-(k-1)$.  So $m\le D_0k(k-1)/2+k-1\le N_d$.
\end{proof}

Write $Y(\psi)=\sum_{n\ge0}Y_n\psi^n$.

\begin{lemma}\label{lem:79.2}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $Q^nn!\,Y_n\in M_4(\Z)$ for all $n$, and there is a computable $C_\infty\ge1$ with
  $\|Y_n\|\le C_\infty^n$ for the maximum of the absolute values of the entries.
\item The coefficient of $\psi^n$ in a monomial of degree at most $d$ in the entries of $Y$ is a
  rational number $y$ with $Q^nn!\,y\in\Z$ and $|y|\le2^d(2C_\infty)^n$.
\item Let $P$ have degree at most $d$ and one coefficient equal to $1$, and let $a_n$ be the
  coefficient of $\psi^n$ in $P(Y(\psi))$.  If $a_n\ne0$, then
  \[
    h(a_n)\le h(P)+n\log Q+\log(n!)+n\log(2C_\infty)+d\log2+\log r_d .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Expanding $1/q$ at $0$ by $w_0=1/q(0)$, $w_j=-q(0)^{-1}\sum_{k\ge1}q_kw_{j-k}$ shows
$q(0)^{j+1}w_j\in\Z$, so $Q^{j+1}C_j\in M_4(\Z)$ for $C=\sum_jC_j\psi^j$.  The system gives
$nY_n=\sum_{j=0}^{n-1}C_jY_{n-1-j}$, so
$n!\,Q^nY_n=\sum_j\frac{(n-1)!}{(n-1-j)!}(Q^{j+1}C_j)\bigl((n-1-j)!\,Q^{n-1-j}Y_{n-1-j}\bigr)$ is
integral by induction.  As $C$ is analytic on a disc around $0$ in $\C$, $\|C_j\|\le C_1^{j+1}$
for a computable $C_1$, and the same recursion gives the geometric bound.

(2) The coefficient is a sum, over the at most $\binom{n+d-1}{d-1}\le2^{n+d}$ ways of writing $n$
as an ordered sum of at most $d$ terms $n_1+\dots$, of products of entries of the $Y_{n_s}$; each
product has denominator dividing $\prod_sQ^{n_s}n_s!$, which divides $Q^nn!$, and absolute value
at most $C_\infty^n$; so $|y|\le2^{n+d}C_\infty^n=2^d(2C_\infty)^n$.

\microtypesetup{expansion=false}(3) $a_n=\sum_\nu P_\nu y_{\nu,n}$ with $y_{\nu,n}$ as in (2).  At a finite place $w$,
$|a_n|_w\le\max_\nu|P_\nu|_w\,|Q^nn!|_w^{-1}$; at an infinite place,
$|a_n|_w\le r_d\,2^d(2C_\infty)^n\max_\nu|P_\nu|_w$.  Since some $P_\nu=1$, $\max_\nu|P_\nu|_w\ge1$,
and summing $\log\max(1,|a_n|_w)$ with the weights $[K_w:\Q_w]/[K:\Q]$ (for a number field $K$
containing everything) gives the bound, because
$\sum_{w\nmid\infty}\log|Q^nn!|_w^{-1}$ (weighted) is $\log(Q^nn!)$.
\end{proof}
\microtypesetup{expansion=true}

Put
\begin{equation}\label{eq:79.1}
  C^*_d=N_d\log Q+\log(N_d!)+N_d\log(2C_\infty)+d\log2+\log r_d ;
\end{equation}
the right side of Lemma~\ref{lem:79.2}(3) increases with $n$, so it is at most
$h(P)+C^*_d$ for $n\le N_d$.

\subsection{The values at \texorpdfstring{$p/(p+1)$}{p/(p+1)} for large \texorpdfstring{$p$}{p}}

Recall $\psi_p=p/(p+1)$, with $v(\psi_p)=1$.

\begin{theorem}\label{thm:79.3}
Let $d,B_0\ge1$, and let $p$ be a prime with $p\nmid q(0)$ and $p>N_d+3$, with an embedding
$k_0\hookrightarrow\Cp$.  Then $Y$ converges at $\psi_p$; put $Y_p=Y(\psi_p)$.  Let $P$ be a
polynomial over $k_0$ of degree at most $d$ in the sixteen entries, not identically zero on
$\Sp(J)$, with $B_P\le B_0$ and
\begin{equation}\label{eq:79.2}
  B_0\bigl(h(P)+C^*_d\bigr)<\log p .
\end{equation}
Then $P(Y_p)\ne0$, and
\begin{equation}\label{eq:79.3}
  v\bigl(P(Y_p)\bigr)-\min_\nu v(P_\nu)<N_d+1,\qquad\text{that is}\qquad
  \frac{|P(Y_p)|_p}{\max_\nu|P_\nu|_p}>p^{-(N_d+1)} .
\end{equation}
If moreover $p\nmid d_u(0)$, then $Y_p$ is the matrix of the comparison
$\sigma_{\psi_p}^{-1}\colon U\otimes\Cp\to V_{\psi_p}\otimes\Cp$ of Berthelot and Ogus in the
bases $u(0)$ and $u(\psi_p)$.
\end{theorem}

\begin{proof}
Since $p\nmid Q$, Lemma~\ref{lem:79.2}(1) gives $v(Y_n)\ge-v(n!)\ge-(n-1)/(p-1)$, so
$Y_n\psi_p^n\to0$.  Divide $P$ by a coefficient of least valuation: the new coefficients are
integral, one equals $1$, they lie in $\Q(P)$, and neither $h(P)$ nor the two sides of
\eqref{eq:79.3} change.  Write $P(Y(\psi))=\sum_{n\ge m}a_n\psi^n$ with $a_m\ne0$; by
Lemma~\ref{lem:79.1}, $m\le N_d$, and $a_n\in\Q(P)$.  As $p\nmid Q$ and $m<p$, the
$y_{\nu,m}$ of Lemma~\ref{lem:79.2}(2) are $p$-integral, so $v(a_m)\ge0$.  For
$a\in\Q(P)^\times$ with $v(a)>0$, the product formula gives
$h(a)=h(1/a)\ge\frac{[\Q(P)_w:\Q_p]}{[\Q(P):\Q]}v(a)\log p\ge v(a)\log p/B_0$, $w$ the place of
the embedding; with $h(a_m)\le h(P)+C^*_d$ and \eqref{eq:79.2} this gives $v(a_m)<1$.
So $v(a_m\psi_p^m)\in[m,m+1)$.  For $n>m$, $v(a_n\psi_p^n)\ge n-v(n!)$: if $n<p$ this is
$n\ge m+1$, and if $n\ge p$ it is at least $n-(n-1)/(p-1)\ge p-1\ge N_d+3>m+1$.  So $a_m\psi_p^m$
is the unique term of least valuation of the convergent series $P(Y(\psi_p))$, which is
therefore nonzero with valuation $v(a_m)+m<N_d+1$.  The last assertion is
Lemma~\ref{lem:76.2} ($v(\psi_p)=1>1/(p-1)$): if $p\nmid d_u(0)$ the polynomial $d_u$ has no
zero in $\mathcal D$ (its Newton polygon starts at $(0,0)$ with integral coefficients), so the
expansions of the entries of $u$ converge on $\mathcal D$ to their values, and $p\ne5$ as
$p>N_d+3$.
\end{proof}

\begin{corollary}\label{cor:79.4}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $d,B_0\ge1$ and $H_0\ge0$.  For every prime $p$ with $p\nmid q(0)$, $p>N_d+3$ and
  $\log p>B_0(H_0+C^*_d)$, every polynomial $P$ over $k_0$ of degree at most $d$ with
  $B_P\le B_0$ and $h(P)\le H_0$ that vanishes at $Y_p$ vanishes identically on $\Sp(J)$.  In
  particular every such $P$ lies in the ideal of $\Sp(J)$, which is stable under
  $M\mapsto g_1Mg_0^{-1}$ for every $(g_0,g_1)\in(\GSp(J)\times_{\Gm}\GSp(J))(k_0)$; so
  $M\mapsto P(g_1Mg_0^{-1})$ also vanishes at $Y_p$.
\item A polynomial over $k_0$ that does not vanish identically on $\Sp(J)$ vanishes at $Y_p$, for
  some embedding $k_0\hookrightarrow\Cp$, for at most finitely many primes $p$.
\item If $p\nmid q(0)$, $p>N_d+3$, and $P$ of degree at most $d$, not identically zero on
  $\Sp(J)$, satisfies $P(Y_p)=0$, then
  \[
    h(P)\ge\frac{\log p}{B_P}-C^*_d .
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) and (3) are Theorem~\ref{thm:79.3} and its contrapositive (with $B_0=B_P$); the
stability in (1) holds because $\Sp(J)$ is stable under these maps.  For (2), $d$, $B_P$ and
$h(P)$ are fixed, and Theorem~\ref{thm:79.3} applies to every sufficiently large $p$ and
every embedding.
\end{proof}

\subsection{The forward orbit of \texorpdfstring{$11/12$}{11/12} at the prime 11}

Fix an embedding $k_0\hookrightarrow\C_{11}$ and write $v=v_{11}$.  By
Lemma~\ref{lem:79.2}(1), $v(Y_l)\ge-l\,v(Q)-v(l!)\ge-C_0l$ with $C_0=v(Q)+1$; the same bound
holds for the coefficient of $T^l$ in any product of entries of the series $Y(T^{11^e})$, of
total degree $l$ in $T$.  As $v(\psi_{11,i})=11^i$, $Y$ converges at $\psi_{11,i}$ when
$11^i>C_0$, and we put
\[
  M_i=Y(\psi_{11,i})\in\Sp(J)(\C_{11}).
\]
For all $i$ with $11^i>C_0$ and $11^i$ larger than the valuations of the zeros of $d_u$, $M_i$
is the matrix of the comparison $\sigma_{\psi_{11,i}}^{-1}$ in the bases $u(0)$ and
$u(\psi_{11,i})$, by Lemma~\ref{lem:76.2}.

\begin{theorem}\label{thm:79.5}
For all integers $r,d\ge1$ there are constants $C_{r,d}$ and $L_{r,d}$, computable from $r$, $d$
and the system \eqref{eq:76.9}, with the following property.  Let $0\le n_1<\dots<n_r$ be
integers and $P$ a polynomial over $k_0$ of degree at most $d$ in the entries of $r$ matrices,
not identically zero on $\Sp(J)^r$, such that
\begin{equation}\label{eq:79.4}
  11^{n_1}>C_{r,d}\,B_P\bigl(1+h(P)\bigr).
\end{equation}
Then $P(M_{n_1},\dots,M_{n_r})\ne0$ and
\begin{equation}\label{eq:79.5}
  v\bigl(P(M_{n_1},\dots,M_{n_r})\bigr)-\min_\nu v(P_\nu)\le L_{r,d}\,11^{n_r}
  +C_{r,d}\,B_P\bigl(1+h(P)\bigr).
\end{equation}
The constants do not depend on $n_1,\dots,n_r$.
\end{theorem}

The proof uses Corollary~\ref{cor:76.5}, hence only the geometric monodromy of
Proposition~\ref{prop:76.4}; it does not use Theorem~\ref{thm:77.6}.

\begin{proof}
\emph{Clusters.}  A \emph{pattern} is a finite sequence $E=(0=e_1<\dots<e_s)$; its series in a
variable $T$ is the tuple $(Y(T^{11^{e_1}}),\dots,Y(T^{11^{e_s}}))$.  Let $V_{s,d}$ be the
finite-dimensional $\Q$-space of restrictions to $\Sp(J)^s$ of polynomials of degree at most $d$
in the entries of $s$ matrices.  By Corollary~\ref{cor:76.5}, substituting the series of $E$
is injective on $V_{s,d}$, and on $V_{s,d}\otimes F$ for every field $F\supset\Q$.  The kernels of
the truncations $V_{s,d}\to\Q[T]/(T^{l+1})$ decrease with $l$ and meet in zero, so there is a
least $l(E,d)$ for which the truncation is injective; it is computable, by computing the
coefficients from \eqref{eq:76.9} and the ranks of the truncations on a basis of $V_{s,d}$.
For patterns $E_1,\dots,E_q$ in independent variables $T_1,\dots,T_q$, substitution is injective on
$V_{s_1,d}\otimes\cdots\otimes V_{s_q,d}$ (a tensor product of injective maps, followed by the
injection $\Q[[T_1]]\otimes\cdots\otimes\Q[[T_q]]\to\Q[[T_1,\dots,T_q]]$), and the restriction of a
polynomial of total degree at most $d$ in all the matrices lies in this tensor product.  Order the
multi-indices $\beta\in\Z_{\ge0}^q$ by comparing $\beta_q$ first, then $\beta_{q-1}$, and so on,
smaller first.  We claim: the least $\alpha$ with nonzero coefficient satisfies
$0\le\alpha_j\le l(E_j,d)$, and all coefficients of smaller index vanish.  Indeed, write the
element as $\sum_bF_b\otimes w_b$ with $(w_b)$ a basis of $V_{s_q,d}$; the coefficient of
$T_q^n$ is $\sum_b\hat F_b\,[T_q^n]\hat w_b$, where hats denote substitution.  The matrix
$([T_q^n]\hat w_b)_{b,\,n\le l(E_q,d)}$ has independent rows, so if these coefficients vanished
for all $n\le l(E_q,d)$, comparing coefficients of each monomial in $T_1,\dots,T_{q-1}$ would give
$\hat F_b=0$, hence $F_b=0$ for all $b$.  So the first nonzero $T_q$-index is at most
$l(E_q,d)$, its coefficient is the substitution of the nonzero element
$\sum_bF_b[T_q^n]\hat w_b$ of $V_{s_1,d}\otimes\cdots\otimes V_{s_{q-1},d}$, and we continue with
$T_{q-1}$.

\emph{Merging.}  Start with the $r$ patterns $(0)$ at the first indices $b_j=n_j$; a pattern $E$
at first index $b$ stands for the points $\psi_{11,b+e}$, $e\in E$, and its series at
$T=\psi_{11,b}$ is $(M_{b+e})_{e\in E}$, since $\psi_{11,b}^{11^e}=\psi_{11,b+e}$.  Put
$L=\sum_jl(E_j,d)$ for the current patterns.  If $11^{b_{j+1}-b_j}\ge4(L+1)$ for all $j$, stop;
otherwise merge the leftmost pair violating this into the pattern
$E_j\cup(E_{j+1}+b_{j+1}-b_j)$ at $b_j$ (the indices of a pattern are smaller than the first index
of the next one, so the result is again a pattern), and repeat.  There are at most $r-1$ merges,
and each shift $b_{j+1}-b_j$ is less than $\log_{11}(4(L+1))$, a bound computed from the current
patterns; so the patterns that can occur form a finite, computable tree, depending only on $r$
and $d$.  Let $L_{r,d}$ be the largest $L$ occurring.  At the end we have patterns
$E_1,\dots,E_q$ at first indices $b_1=n_1<\dots<b_q\le n_r$, with
$U_j:=v(\psi_{11,b_j})=11^{b_j}$ and
\begin{equation}\label{eq:79.6}
  U_{j+1}\ge4(L+1)U_j .
\end{equation}

\emph{The least term.}  Substituting into $P$ gives $\sum_\beta c_\beta T^\beta$, and its value at
$T_j=\psi_{11,b_j}$ is $P(M_{n_1},\dots,M_{n_r})$ (products of convergent series converge to
the products).  Let $m_P=\min_\nu v(P_\nu)$.  Each $c_\beta$ is a linear form with rational
coefficients in the $P_\nu$, and the bound on the coefficients of products gives
\begin{equation}\label{eq:79.7}
  v(c_\beta)-m_P\ge-C_0|\beta|.
\end{equation}
For the least $\alpha$ of the cluster step, $c_\alpha=\lambda(P)$ for a nonzero rational linear
form $\lambda$ from a finite computable list (indexed by the terminal patterns and the
$\alpha$ with $\alpha_j\le l(E_j,d)$).  Normalize $P$ so that a coefficient of least valuation is
$1$; then the coefficients lie in $\Q(P)$, and for $w$ the place of the embedding the product
formula gives
$[\Q(P)_w:\Q_{11}]\,[\Q(P):\Q]^{-1}\,(v(\lambda(P))-m_P)\log11\le h(P)+H(\lambda)$, where $H(\lambda)$
bounds $\sum_w\log\max(1,|\lambda|_w)$ plus the logarithm of the number of terms at the infinite
places.  With $H_{r,d}$ the largest $H(\lambda)$ in the list,
\begin{equation}\label{eq:79.8}
  v(c_\alpha)-m_P\le\mathsf M:=\frac{B_P}{\log11}\bigl(h(P)+H_{r,d}\bigr).
\end{equation}
Let $\beta\ne\alpha$ with $c_\beta\ne0$, and let $j$ be the largest index with
$\beta_j\ne\alpha_j$; by the choice of the order, $\beta_j>\alpha_j$.  Then, if $U_1>C_0$,
\[
  v(c_\beta T^\beta)-v(c_\alpha T^\alpha)\ge\sum_i(\beta_i-\alpha_i)(U_i-C_0)-C_0|\alpha|-\mathsf M
  \ge U_j-C_0-\sum_{i<j}\alpha_iU_i-C_0L-\mathsf M,
\]
using \eqref{eq:79.7}, \eqref{eq:79.8}, $\beta_i\ge0$ and $|\alpha|\le L$.  By
\eqref{eq:79.6}, $\sum_{i<j}\alpha_iU_i\le LU_{j-1}<U_j/4$, so the difference exceeds
$\frac34U_j-C_0(L+1)-\mathsf M$, which is positive when
\begin{equation}\label{eq:79.9}
  U_1>4\bigl(C_0(L+1)+\mathsf M+1\bigr).
\end{equation}
The series converges at the point because $v(c_\beta T^\beta)\ge m_P+|\beta|(U_1-C_0)$.  Choose
$C_{r,d}\ge C_0$ so large that \eqref{eq:79.4} implies \eqref{eq:79.9} for every terminal
pattern (possible since $B_P\ge1$ and $U_1=11^{n_1}$).  Then $c_\alpha T^\alpha$ is the unique
term of least valuation, so
\[
  v\bigl(P(M_{n_1},\dots,M_{n_r})\bigr)=v(c_\alpha)+\sum_i\alpha_iU_i ,
\]
which is finite, and is at most $m_P+\mathsf M+L_{r,d}11^{n_r}$; enlarging $C_{r,d}$ so that
$\mathsf M\le C_{r,d}B_P(1+h(P))$ gives \eqref{eq:79.5}.
\end{proof}

\begin{corollary}\label{cor:79.6}
Let $r\ge1$ and let $P$ be a polynomial with coefficients in $\C_{11}$ in the entries of $r$
matrices, not identically zero on $\Sp(J)^r$.  Then there are only finitely many $n_1$ for which
$P(M_{n_1},\dots,M_{n_r})=0$ for some $n_2<\dots<n_r$ with $n_1<n_2$.
\end{corollary}

\begin{proof}
The cluster and merging steps of the proof of Theorem~\ref{thm:79.5} use only the
degree of $P$, and they apply to $\C_{11}$-coefficients (Corollary~\ref{cor:76.5}).  The
least coefficient $c_\alpha$ is $\lambda(P)\ne0$ for one of finitely many pairs (terminal pattern,
$\alpha$); replace $\mathsf M$ by the largest of the finitely many numbers $v(\lambda(P))-m_P$
with $\lambda(P)\ne0$.  The rest of the proof is unchanged, and \eqref{eq:79.9} holds for all
large $n_1$.
\end{proof}

Let $\Phi_u\in M_4(\Q_{11})$ be the matrix of the Frobenius $\Phi$ of
\S\ref{sec:78.1} (at $p=11$) in the basis $u(0)$; by Lemma~\ref{lem:78.2}(2) and since
$u(0)$ is a rational basis of $U$, it is the image of a matrix $\tilde\Phi$ with entries in
$\Q(\zeta_5)$.  Put $\mathcal F_i=M_{i+1}\Phi_uM_i^{-1}$.

\begin{corollary}\label{cor:79.7}
There is a computable $c>0$ such that for all sufficiently large $i$ and every position $(a,b)$:
if the entry $(\mathcal F_i)_{ab}$ is the image of an algebraic number $\alpha$, then
\[
  [\Q(\alpha):\Q]\,\bigl(1+h(\alpha)\bigr)\ge c\,11^i ;
\]
and the same holds for the entries of $M_i$.
\end{corollary}

\begin{proof}
On $\Sp(J)$, $M^{-1}=J^{-1}M^tJ$ is linear in the entries.  Let
$P(M,M')=(M'\tilde\Phi J^{-1}M^tJ)_{ab}-\alpha$, of degree two, with coefficients in
$\Q(\zeta_5,\alpha)$, so $B_P\le4[\Q(\alpha):\Q]$ and $h(P)\le h(\alpha)+H'$ with $H'$ the
height of the fixed coefficients coming from $\tilde\Phi$ and $J$.  It does not vanish
identically on $\Sp(J)^2$: at $M=1$ it is $e_a^tM'w-\alpha$ with $w=\tilde\Phi e_b\ne0$, and
$\Sp(J)$ is transitive on nonzero vectors, so the $a$-th coordinate of $M'w$ is not constant.  If
$(\mathcal F_i)_{ab}$ is the image of $\alpha$, then $P(M_i,M_{i+1})=0$, and
Theorem~\ref{thm:79.5} with $r=d=2$, $n_1=i$, $n_2=i+1$ gives
$11^i\le C_{2,2}B_P(1+h(P))\le4C_{2,2}(1+H')[\Q(\alpha):\Q](1+h(\alpha))$.  For the entries of
$M_i$ use $P(M)=M_{ab}-\alpha$ and $r=d=1$.
\end{proof}

\section{The Dwork pencil near the point of maximal unipotent monodromy}
\label{sec:80}

This section treats the invariant part $V$ of the Dwork pencil \eqref{eq:76.1} on $p$-adic
discs around $\psi=\infty$, where the local monodromy is regular unipotent
(Theorem~\ref{thm:76.3}).  An explicit semistable model of the pencil at $\psi=\infty$
(Lemma~\ref{lem:80.3}) gives the characteristic polynomial of Frobenius on the $\ell$-adic
realization of $V$ at every point of these discs, and the action of inertia there, for every
prime $p\ne5$ (Proposition~\ref{prop:80.6}).  With the Galois input of
Lemma~\ref{lem:77.2} this shows that no fibre over these discs has complex multiplication,
and that the Mumford--Tate group of the fibre at $\psi=11/12$ is $\GSp_4$
(Proposition~\ref{prop:80.8}).  In the canonical coordinate of the disc, the $p$-adic
Schanuel theorem of \S\ref{sec:2.7} gives a dichotomy for the numbers attached to
$\psi=11/12$ at $p=3$ (Corollary~\ref{cor:80.12}), and an integral change of coordinate
moves the value of $\log_3$ of the canonical coordinate at that point to a rational integer
(Proposition~\ref{prop:80.14}).  Finally, for the symmetric cube of the Legendre family,
which has the same local data at its point of maximal unipotent monodromy, the transport has
transcendence degree at most $3$ (Proposition~\ref{prop:80.15}).

\subsection{Notation for this section}
\label{sec:80.1}

We keep the notation of \S\ref{sec:76.2}: the pencil $X_\psi$ of
\eqref{eq:76.1}, $M=X_1\cdots X_5$, the group $\mathfrak G$ with its projector
$e_{\mathfrak G}$, and $V_\psi=e_{\mathfrak G}H^3(X_\psi)$ in each realization, of rank four with
Hodge numbers $(1,1,1,1)$.  We write $F_0=\sum_jX_j^5$ (the polynomial $F_\psi$ at $\psi=0$), and
\[
  s=\frac1{5\psi},\qquad t=s^5=(5\psi)^{-5}.
\]
In this section $t$ always denotes this coordinate at $\psi=\infty$ (the proof of
Theorem~\ref{thm:76.3} uses the letter for $\psi^5$).  For $s\ne0$ the equation
$F_\psi=0$ reads $M=s\,F_0$, so the pencil is the hypersurface
\[
  \cX_0:\quad M=s\,F_0\qquad\text{in }\mathbb P^4\times\A^1_s
\]
over $R_0=\Z[1/5]$, and the fibre at $s\ne0$ is $X_{1/(5s)}$.  The group $\mathfrak G$ acts on
$\cX_0$ over $\A^1_s$.  For $1\le i\le5$ and $i<j$ put
\[
  D_i=\{X_i=s=0\}\subset\cX_0,\qquad C_{ij}=\{X_i=X_j=F_0=s=0\}.
\]
Each $D_i$ is a copy of $\mathbb P^3$ over $R_0$, and each $C_{ij}$ is a Fermat quintic plane
curve; the fibre of $\cX_0$ at $s=0$ is $D_1\cup\dots\cup D_5$.  The $50$ points with three
coordinates zero and $F_0=0$ are the \emph{triple points}.

Fix a prime $p\ne5$ and a prime $\ell\ne p$.  The fibre $X_\psi$ is smooth over a field of
characteristic $\ne5$ exactly when $\psi^5\ne1$ (\S\ref{sec:76.2}), that is when
$(5s)^5\ne1$; for $s$ in the maximal ideal of a $p$-adic field this always holds, because
$|5s|_p<1$.  For a finite extension $K$ of $\Qp$ and $s_0$ in its maximal ideal $\mathfrak m_K$,
$s_0\ne0$, we write $X_{s_0}$ for the fibre $X_{1/(5s_0)}$ over $K$ and
$V_\ell(X_{s_0})=e_{\mathfrak G}H^3_{\rm et}(X_{s_0}\otimes\bar K,\Q_\ell)$.  The $p$-adic logarithm
is normalized by $\log_pp=0$.  The letters $r$, $I$, $h$, $u$, $w$, $y$, $T$ have the local
meanings fixed below; $T$ is a polynomial variable, and $T_s$ is the local monodromy defined in
\S\ref{sec:80.3}.  The letter $q$ denotes a power of $p$ in
\S\S\ref{sec:80.2}--\ref{sec:80.4} and the canonical coordinate from
\S\ref{sec:80.5} on.

\subsection{A semistable model at \texorpdfstring{$s=0$}{s = 0}}
\label{sec:80.2}

Throughout this subsection the base ring is $R_0=\Z[1/5]$ and \emph{smooth} means smooth over
$R_0$.  A \emph{coordinate system} at a point $x$ of a smooth $R_0$-scheme of relative dimension
$n$ is a set of $n$ functions on a Zariski neighbourhood of $x$ that define an \'etale map to
$\A^n_{R_0}$.

Let $x$ be a point of $\cX_0$ with $s(x)=0$.  Since $M=sF_0$, some coordinate vanishes at $x$.
Put $I=\{i:X_i(x)=0\}$ and $r=|I|$, so $1\le r\le4$; fix $m\notin I$ and write $x_i=X_i/X_m$ and
$f=F_0/X_m^5$.

\begin{lemma}\label{lem:80.1}
\begin{enumerate}[label=\textup{(\Alph*)}]
\item If $F_0(x)\ne0$, then near $x$ the scheme $\cX_0$ is the graph of
  $s=\varepsilon'\prod_{i\in I}x_i$ over $\mathbb P^4$, with
  $\varepsilon'=\prod_{j\notin I,\,j\ne m}x_j/f$ a unit.  So $\cX_0$ is smooth at $x$, and after
  replacing one $x_i$ \textup{(}$i\in I$\textup{)} by $\varepsilon'x_i$ the four affine coordinates
  of $\mathbb P^4$ form a coordinate system in which $s=\prod_{i\in I}x_i$.  Each $D_i$
  \textup{(}$i\in I$\textup{)} is the Cartier divisor $x_i=0$ near $x$.
\item If $F_0(x)=0$, then $r\le3$, and $(x_i)_{i\in I}$ together with $f$ are part of a coordinate
  system of $\mathbb P^4$ at $x$.  Complete it by $3-r$ functions $w$.  Let
  $\varepsilon=\prod_{j\notin I,\,j\ne m}x_j$, a unit at $x$, and replace $x_{i_1}$ by
  $\varepsilon x_{i_1}$ for $i_1=\min I$.  Then $(x_i)_{i\in I},f,w,s$ is a coordinate system of
  $\mathbb P^4\times\A^1$ at $x$, and in it
  \[
    \cX_0=\Bigl\{\prod_{i\in I}x_i=s\,f\Bigr\},\qquad D_i=\{x_i=s=0\}\quad(i\in I).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Dividing $M=sF_0$ by $X_m^5$ gives $\varepsilon\prod_{i\in I}x_i=s\,f$.  (A) Here $f$ is a unit
at $x$; solve for $s$.  The Jacobian of $(x_i)\mapsto(\varepsilon'x_{i_1},\text{the others})$ at
$x$ is $\varepsilon'(x)\ne0$, because $x_{i_1}(x)=0$.  (B) If $r=4$ then $F_0(x)=X_m(x)^5\ne0$, so
$r\le3$.  The restriction of $F_0$ to the linear space $Z_I=\{X_i=0,\ i\in I\}\cong\mathbb
P^{4-r}$ is the Fermat form in the remaining $5-r\ge2$ variables.  Its partial derivatives
$5X_j^4$ have no common zero on $Z_I$, and $5$ is invertible, so $\{F_0=0\}\cap Z_I$ is smooth
over $R_0$ of relative dimension $3-r$.  Hence $df$ is nonzero on the tangent space of $Z_I$ at
$x$, which is the common kernel of the $dx_i$ ($i\in I$): the differentials $dx_i$ ($i\in I$) and
$df$ are independent at $x$.  The rest is the displayed equation, with the same Jacobian remark
for $\varepsilon x_{i_1}$.
\end{proof}

For $r\ge2$ let
\[
  M_r=\Spec A_r,\qquad A_r=R_0[x_1,\dots,x_r,f,s,w]/(x_1\cdots x_r-s\,f),
\]
with $w$ a list of free variables.  $A_r$ is a domain.

\begin{lemma}\label{lem:80.2}
The blow-up of $M_r$ along the ideal $(x_1,s)$ is the union of two open charts:
\begin{itemize}
\item chart I, $\Spec R_0[x_1,\dots,x_r,f,\sigma,w]/(x_2\cdots x_r-\sigma f)$ with $s=x_1\sigma$;
  for $r\ge3$ it is $M_{r-1}$ \textup{(}in the variables $x_2,\dots,x_r$, $\sigma$, $f$\textup{)}
  times the $x_1$-line, and for $r=2$ it is smooth, with coordinates $(x_1,\sigma,f,w)$ and
  $x_2=\sigma f$;
\item chart II, $\Spec R_0[\xi,x_2,\dots,x_r,s,w]$ with $x_1=s\xi$ and $f=\xi\,x_2\cdots x_r$; it
  is smooth, and $s$ is one of its coordinates.
\end{itemize}
The ideal $(x_1,s)$ is prime.  For $j\ge2$ the strict transform of $\{x_j=s=0\}$ does not meet
chart II, and in chart I it is $\{x_j=\sigma=0\}$.  The preimage of the centre is $\{x_1=0\}$ in
chart I and $\{s=0\}$ in chart II.
\end{lemma}

\begin{proof}
The quotient $A_r/(x_1,s)=R_0[x_2,\dots,x_r,f,w]$ is a domain.  Since $A_r$ is a domain and
$x_1,s\ne0$, the blow-up is covered by $\Spec A_r[s/x_1]$ and $\Spec A_r[x_1/s]$, subrings of
$A_r[1/x_1]$ and $A_r[1/s]$.

\emph{Chart I.}  Let $A'$ be the ring displayed.  It is a domain, because $x_2\cdots
x_r-\sigma f$ is linear in $\sigma$ with coprime coefficients.  The map $A'\to A_r[1/x_1]$,
$\sigma\mapsto s/x_1$, is well defined, since $x_2\cdots x_r-(s/x_1)f=(x_1\cdots x_r-sf)/x_1=0$,
and its image is $A_r[s/x_1]$.  After inverting $x_1$ it is an isomorphism (with inverse
$s\mapsto x_1\sigma$), and $A'$ injects into $A'[1/x_1]$.  So $A'\cong A_r[s/x_1]$.

\emph{Chart II.}  Let $A''$ be the polynomial ring displayed.  The map $A_r\to A''$,
$x_1\mapsto s\xi$, $f\mapsto\xi x_2\cdots x_r$, is well defined, and
$A_r[1/s]=R_0[x_1,\dots,x_r,s^{\pm1},w]\cong A''[1/s]$.  So $A''\cong A_r[x_1/s]$.

\emph{Strict transforms.}  The strict transform $Z$ of $\{x_j=s=0\}$ is the closure of the
preimage $Z^\circ$ of $\{x_j=s=0,\ x_1\ne0\}$.  In chart II, $s=0$ forces $x_1=s\xi=0$, so
$Z^\circ$ does not meet chart II; chart II is open, so $Z$ does not meet it either.  In chart I,
$Z^\circ=\{x_j=0,\ x_1\sigma=0,\ x_1\ne0\}=\{x_j=\sigma=0,\ x_1\ne0\}$, whose closure in chart I
is the irreducible divisor $\{x_j=\sigma=0\}$ (on which $x_2\cdots x_r=\sigma f$ holds).  The
statement on the preimage of the centre is read off the two charts.
\end{proof}

Let $\cX$ be the scheme obtained from $\cX_0$ by blowing up $D_1$, then the strict transform of
$D_2$, then that of $D_3$, then that of $D_4$, and let $\tilde D_i\subset\cX$ be the strict
transform of $D_i$ ($1\le i\le5$), that is, the closure of the preimage of the dense open part of
$D_i$ over which $\cX\to\cX_0$ is an isomorphism (for $i\le4$, the strict transform of the
exceptional divisor of the blow-up along $D_i$).

\begin{lemma}[compare {\cite[Lemma~2.1]{Qia21}} and Remark~\ref{rem:80.4}]\label{lem:80.3}
Over $R_0=\Z[1/5]$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\cX\to\A^1_s$ is projective and $\mathfrak G$-equivariant, and it is an isomorphism over
  $s\ne0$.
\item On the open set where $1-(5s)^5$ is invertible, $\cX$ is smooth over $R_0$, and $s=0$ is a
  reduced strict normal crossings divisor relative to $R_0$: every point of it has a Zariski
  neighbourhood \'etale over $\Spec R_0[y_1,\dots,y_4]$ in which $s=y_1\cdots y_j$, each $y_i$
  cutting out one of the five components $\tilde D_1,\dots,\tilde D_5$, which are smooth.  Here
  $1\le j\le4$, and $j=4$ occurs only along the five coordinate sections \textup{(}all $X_i$ zero
  but one\textup{)}.
\item Let $\pi\colon\cX\to\cX_0$ be the map, and $x$ a point of $\cX_0$ with $s(x)=0$, with $I$,
  $r$ as above.  The fibre $\pi^{-1}(x)$, and the number of components $\tilde D_i$ through each
  of its points \textup{(}the depth\textup{)}, are:
  \begin{itemize}
  \item if $F_0(x)\ne0$, one point, of depth $r$;
  \item if $F_0(x)=0$ and $r=1$, one point, of depth $1$;
  \item if $F_0(x)=0$ and $r=2$, a projective line: an affine line of points of depth $1$ and one
    point of depth $2$;
  \item if $F_0(x)=0$ and $r=3$ \textup{(}a triple point\textup{)}, two projective lines meeting
    in one point: an affine line of points of depth $1$, an affine line of points of depth $2$
    which contains the meeting point, and one further point of depth $3$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Local structure.}  Fix $x$ as above and write $I=\{i_1<\dots<i_r\}$.  Shrink the
neighbourhood $U$ of $x$ so that it meets no $D_j$ with $j\notin I$; blowing up along (the strict
transform of) such a $D_j$ then changes nothing over $U$.  If $F_0(x)\ne0$, every centre is a
Cartier divisor over $U$ (Lemma~\ref{lem:80.1}(A)), so nothing changes over $U$ at all, and
$s=\prod_{i\in I}x_i$ there.  If $F_0(x)=0$ and $r=1$ the same holds: by
Lemma~\ref{lem:80.1}(B), $\cX_0$ is $\{x_{i_1}=sf\}$ near $x$, smooth with coordinates
$(f,w,s)$, and $D_{i_1}=\{x_{i_1}=s=0\}=\{s=0\}$ is Cartier.  If $F_0(x)=0$ and $r\ge2$, then
$U\cap\cX_0$ is the preimage of $M_r$ under an \'etale map (Lemma~\ref{lem:80.1}(B));
blow-ups and strict transforms commute with flat base change, and the centres met over $U$ are,
in order, the strict transforms of $D_{i_1},D_{i_2},\dots$ (as far as these indices are $\le4$).
Apply Lemma~\ref{lem:80.2} repeatedly.  By induction on $j$, after the $j$-th of these
blow-ups the scheme over $M_r$ is covered by:
\begin{itemize}
\item[($\alpha$)] open sets that are smooth, with a coordinate system in which $s$ is a product of
  distinct coordinates.  They come from the charts II: the chart II of the $j$-th step has
  coordinates $(x_{i_1},\dots,x_{i_{j-1}},\xi,x_{i_{j+1}},\dots,x_{i_r},\sigma_{j-1},w)$ and
  $s=x_{i_1}\cdots x_{i_{j-1}}\sigma_{j-1}$ (with $\sigma_0=s$).  No later centre meets them
  (Lemma~\ref{lem:80.2}, applied in the variables of that step).
\item[($\beta$)] the product of the chart $M_{r-j}(x_{i_{j+1}},\dots,x_{i_r};\sigma_j;f)$ with the
  affine space of $(x_{i_1},\dots,x_{i_j})$, in which $s=x_{i_1}\cdots x_{i_j}\sigma_j$.  In it the strict
  transform of $D_{i_l}$ is $\{x_{i_l}=0\}$ for $l\le j$ and $\{x_{i_l}=\sigma_j=0\}$ for $l>j$.
\end{itemize}
When $r-j=1$ the chart ($\beta$) is smooth: $x_{i_r}=\sigma_{r-1}f$, with coordinates
$(x_{i_1},\dots,x_{i_{r-1}},\sigma_{r-1},f,w)$ and $s=x_{i_1}\cdots x_{i_{r-1}}\sigma_{r-1}$.  The
strict transform of $D_{i_r}$ is then the Cartier divisor $\sigma_{r-1}=0$, so a further blow-up
along it changes nothing.  So the largest index of $I$ never needs its own blow-up, and four
blow-ups suffice.

So every point of $\cX$ over $s=0$ has a neighbourhood that is smooth, with a coordinate system in
which $s=y_1\cdots y_j$.  The $y$'s that occur are, in the notation above, the $x_{i_l}$ and one
$\sigma$.  Each of them cuts out the strict transform $\tilde D_i$ of one $D_i$ (for $\sigma_j$:
the strict transform of $D_{i_{j+1}}$), and different $y$'s give different $i$.  So $s=0$ is
reduced, its components are $\tilde D_1,\dots,\tilde D_5$, each smooth, and they cross normally.
The number of branches through a point over $x$ is at most $r$, and $r=4$ occurs only at points
with four coordinates zero, where $F_0\ne0$.  Away from $s=0$ the map $\cX\to\cX_0$ is an
isomorphism, and $\cX_0$ is smooth over $\A^1_s$ where $(5s)^5\ne1$, since it is flat there (a
relative hypersurface whose equation $M-sF_0$ vanishes on no fibre) with smooth fibres
$X_{1/(5s)}$; this proves (2).

\emph{Part \textup{(1)}.}  A blow-up of a projective scheme along a closed subscheme is
projective, and an isomorphism away from the centre; all centres lie over $s=0$.  The centres
$D_i$ are stable under $\mathfrak G$, which preserves each coordinate hyperplane and $M$, so are
their strict transforms, and a blow-up along a $\mathfrak G$-stable centre carries the action
(the action map $\mathfrak G\times\cX_0\to\cX_0$ is flat and pulls the ideal of the centre back
to the ideal of $\mathfrak G\times$ centre).

\emph{Part \textup{(3)}.}  For $F_0(x)\ne0$, and for $F_0(x)=0$ with $r=1$, nothing changes over
$U$, and the depth is $r$ by the local form.  Let $F_0(x)=0$ and $r=2$, and write
$(x,y)=(x_{i_1},x_{i_2})$, so $xy=sf$ near $x$.  Over the point $x$, chart II
($x=s\xi$, $f=\xi y$) gives the affine line of $\xi$, on which $s$ is the one coordinate
cutting $s=0$: depth $1$.  Chart I ($s=x\sigma$, $y=\sigma f$) adds the point $\sigma=0$, where
$s=x\sigma$ has two branches: depth $2$.  The two charts are glued by $\xi\sigma=1$.  Let
$F_0(x)=0$ and $r=3$, and write $(x,y,z)=(x_{i_1},x_{i_2},x_{i_3})$, so $xyz=sf$.  Chart II of
step~1 has $x=s\xi$, $f=\xi yz$; chart II of step~2 has coordinates $(x,\xi_2,z,\sigma_1)$ with
$y=\sigma_1\xi_2$, $f=\xi_2z$, $s=x\sigma_1$; the last chart has coordinates
$(x,y,\sigma_2,f)$ with $z=\sigma_2f$, $s=xy\sigma_2$.  Over the triple point: $\xi$ is free in
the first; $\{\sigma_1=0,\ \xi_2\text{ free}\}\cup\{\xi_2=0,\ \sigma_1\text{ free}\}$ in the
second; $\sigma_2$ is free in the third; they are glued by $\xi\sigma_1=1$ and $\xi_2\sigma_2=1$.
So the fibre is two projective lines, $L_a=\{\xi\}\cup\{\sigma_1,\ \xi_2=0\}$ and
$L_b=\{\sigma_1=0,\ \xi_2\}\cup\{\sigma_2\}$, meeting at $\sigma_1=\xi_2=0$.  The depth is $1$ on
$L_a$ minus the meeting point, $2$ on $L_b$ minus its end $\sigma_2=0$ (the meeting point
included), and $3$ at $\sigma_2=0$.
\end{proof}

\begin{remark}\label{rem:80.4}
Qian \cite[Lemma~2.1]{Qia21} constructs, over $W(k)$, $k$ the residue field of a $p$-adic field
containing $\mu_5$, of characteristic prime to $5$, a model of the same pencil that is equivariant
for the diagonal group and semistable, after the base change of $s$ to a uniformizer, in the sense of \cite[Definition~1.3]{Qia21}, of the local
form $(\text{unit})\cdot s=y_1\cdots y_j$, by successive blow-ups along
the divisors $E_j=\{X_j=F_0=0\}$; and \cite[Theorem~2.3]{Qia21} gives a semistable model at every
point of positive valuation after a totally ramified extension.  The model of
Lemma~\ref{lem:80.3} is an independent construction of the same kind, over $\Z[1/5]$ at once,
with the complementary centres $D_j$.  At a general point of $C_{ij}$, $i<j$, where the model is
$xy=sf$ with $x=x_i$, $y=x_j$, one has locally $\mathrm{Bl}_{E_j}=\mathrm{Bl}_{D_i}$, and
$\mathrm{Bl}_{E_i}$ is the other small resolution; and \cite[proof of Lemma~2.1]{Qia21} blows up $E_5,E_4,\dots,E_1$ in this order, so its first
centre through $C_{ij}$ is $E_j$; near a general point of $C_{ij}$ the two models therefore agree.  For a general quintic $\{G=0\}$ in place
of the Fermat quintic $\{F_0=0\}$, the pencil spanned by $\{M=0\}$ and $\{G=0\}$ is studied by
Ruddat \cite[Introduction, \S2 and \S3]{Rud17}: its total space is singular along
$Z=\{M=0\}^{\mathrm{sing}}\cap\{G=0\}$, ten smooth plane quintics meeting in fifty triple points,
as the curves $C_{ij}$ are here; in \cite{Rud17} they are the double curves of the surface
$\{M=0\}\cap\{G=0\}$, which has five components.  The construction of
Lemma~\ref{lem:80.3} is given in full only because the proof of
Proposition~\ref{prop:80.6} counts points on the strata of this particular model.
\end{remark}

\begin{lemma}\label{lem:80.5}
Let $q$ be a power of a prime $p\ne5$, let $Y=\cX\otimes_{s\mapsto0}\F_q$ be the fibre of $\cX$ at
$s=0$ over $\F_q$, let $\mathrm F$ be its $q$-Frobenius, and for a point $y\in Y(\bar\F_q)$ let
$r(y)$ be its depth.  Then
\[
  W^{\mathfrak G}(q):=\sum_O(1-q)^{r(O)-1}=0,
\]
the sum running over the $\mathfrak G$-orbits $O$ in $Y(\bar\F_q)$ with $\mathrm F(O)=O$, and
$r(O)$ the depth of any point of $O$.
\end{lemma}

\begin{proof}
The map $X\mapsto(X_1^5,\dots,X_5^5)$ sends the fibre $\{M=0\}$ of $\cX_0$ at $s=0$ onto
$D'=\{y_1\cdots y_5=0\}\subset\mathbb P^4$, and $F_0$ corresponds to $y_1+\dots+y_5$.  Its fibres
are the orbits of the full diagonal group $\mu_5^5/\mu_5$; on $\{M=0\}$ these are the
$\mathfrak G$-orbits, because a factor $\xi_i$ at a coordinate $X_i=0$ acts trivially, so the
product condition $\prod\xi_j=1$ can always be met.  The map commutes with Frobenius, so the
$\mathrm F$-stable $\mathfrak G$-orbits of $\{M=0\}$ correspond to the points of $D'(\F_q)$.

Fix such a point $z$, with exactly $r$ coordinates zero, let $O_z$ be its orbit, $x\in O_z$, and
$g_0\in\mathfrak G$ with $g_0\mathrm F(x)=x$.  The $\mathrm F$-stable $\mathfrak G$-orbits in
$\pi^{-1}(O_z)$ correspond to the orbits of the stabilizer $\mathfrak G_x$ in $\pi^{-1}(x)$ that
are stable under $g_0\mathrm F$.  By Lemma~\ref{lem:80.3}(3), if $\sum z_i\ne0$ the fibre
$\pi^{-1}(x)$ is one point of depth $r$, of weight $(1-q)^{r-1}$.  If $\sum z_i=0$, the fibre is
a union of affine lines and points, each stable under $\mathfrak G_x$, with the depths listed
there.  Each affine line $A$ in $\pi^{-1}(x)$ has an affine coordinate given by a rational
function on $\cX$ defined over $R_0$: the coordinate $\xi$, or $\xi_2$, of the proof of
Lemma~\ref{lem:80.3}, which depends only on $I$ and $m$ and so serves on
$\pi^{-1}(\mathrm Fx)$ as well.  It is a ratio of monomials in the $X_i$ divided by the
$\mathfrak G$-invariant $s$, so each $g\in\mathfrak G$ multiplies it by a fifth root of unity, and
$\mathrm F$ raises it to the $q$-th power.  Hence $\mathfrak G_x$ acts on $A$ through a group
$\mu_m$ of scalings ($m\mid5$), and $g_0\mathrm F$ acts by $\xi\mapsto\zeta\xi^q$ with
$\zeta\in\mu_5$.  In the coordinate $\eta=\xi^m$ of $A/\mu_m\cong\A^1$ it is
$\eta\mapsto\zeta^m\eta^q$, which has exactly $q$ fixed points (the polynomial
$\zeta^m\eta^q-\eta$ is separable).  So each affine line contributes $q$ stable orbits
and each isolated point one.  The total weight above $z$ is therefore $1$ if $r=1$;
$q+(1-q)=1$ if $r=2$; and $q+q(1-q)+(1-q)^2=1$ if $r=3$.

Put $P=q-1$.  The number of points of $D'(\F_q)$ with exactly $r$ coordinates zero is
$a_r=\binom5rP^{4-r}$, and the number of those with $\sum z_i=0$ is
$b_r=\binom5r\bigl(P^{5-r}+(-1)^{5-r}P\bigr)/(qP)$, since the number of $n$-tuples in
$(\F_q^\times)^n$ with sum $0$ is $(P^n+(-1)^nP)/q$ (by induction on $n$: such a tuple is
determined by its first $n-1$ entries, whose sum must be nonzero; for $n=1$ there is none); so $b_2=10(q-2)$, $b_3=10$, $b_4=0$.  Hence
\begin{align*}
  W^{\mathfrak G}(q)&=\sum_{r=1}^4(a_r-b_r)(-P)^{r-1}+\sum_{r=1}^4b_r
  =P^3\sum_{r=1}^4\binom5r(-1)^{r-1}+\sum_{r=1}^4b_r\bigl(1-(-P)^{r-1}\bigr)\\
  &=0+10(q-2)q+10q(2-q)=0,
\end{align*}
because $\sum_{r=1}^4\binom5r(-1)^{r-1}=5-10+10-5=0$ and $1-P^2=q(2-q)$.
\end{proof}

\subsection{The \texorpdfstring{$\ell$}{l}-adic Frobenius on the punctured disc}
\label{sec:80.3}

The local monodromy of the sheaf $e_{\mathfrak G}R^3\pi_*\Q_\ell$ at $\psi=\infty$ in
characteristic zero is the $\ell$-adic completion of the complex local monodromy, which is
regular unipotent (\S\ref{sec:77} and Theorem~\ref{thm:76.3}); since $s=1/(5\psi)$ is a
coordinate at $\psi=\infty$, we write $T_s$ for it, the local monodromy at $s=0$.  Here $\pi$ is the structure map of the pencil
\eqref{eq:76.1}, as in Part~XI, and not the map $\cX\to\cX_0$ of
Lemma~\ref{lem:80.3}(3).  For a finite
extension $K$ of $\Qp$ we write $t_\ell\colon I_K\to\Z_\ell(1)$ for the $\ell$-adic tame
character of its inertia group.

\begin{proposition}\label{prop:80.6}
Let $p\ne5$ be a prime, $K$ a finite extension of $\Qp$ with residue field $\F_q$,
$s_0\in\mathfrak m_K\smallsetminus\{0\}$, $\ell\ne p$ a prime, and $\tilde F\in\Gal(\bar K/K)$ a
lift of the geometric Frobenius.  Then
\[
  \det\bigl(T-\tilde F\mid V_\ell(X_{s_0})\bigr)=(T-1)(T-q)(T-q^2)(T-q^3),
\]
and inertia acts on $V_\ell(X_{s_0})$ through $\sigma\mapsto T_s^{\,v_K(s_0)\,t_\ell(\sigma)}$, with
$T_s$ regular unipotent \textup{(}for an identification of $V_\ell(X_{s_0})$ with the stalk of
$e_{\mathfrak G}R^3\pi_*\Q_\ell$ over $s_0$, unique up to conjugation\textup{)}.
\end{proposition}

We use three standard inputs.
\begin{itemize}
\item[(N1)] Let $\mathcal Z$ be a strictly semistable scheme over a henselian discrete valuation
  ring with residue characteristic $p$, all multiplicities $1$, and $\ell\ne p$.  At a geometric
  point of the special fibre lying on exactly $r$ components, the stalks of the nearby cycles are
  $R^1\Psi\Q_\ell=(\Q_\ell^r/\text{diagonal})(-1)$ and $R^b\Psi\Q_\ell=\bigwedge^bR^1\Psi\Q_\ell$,
  and inertia acts trivially on these sheaves \cite[Korollar~2.25, Satz~2.8 and~2.9]{RZ82},
  \cite[Proposition~1.5 and Corollary~1.6]{Sai01}.
\item[(N2)] Proper base change, $H^i(\mathcal Z_{\bar\eta},\Q_\ell)=H^i(Y_{\bar k},R\Psi\Q_\ell)$
  with its Galois action, and the Grothendieck--Lefschetz trace formula for the sheaves $R^b\Psi$
  on the special fibre $Y$ \cite[(1.12) and (1.12.1)]{DeW74}, with proper base change in the
  form \cite[Tags~0DDE and~0DDF]{Stacks}, also for a Frobenius twisted by an automorphism of
  finite order.  For $g\in\mathfrak G$ one has $\mathrm Fg=g^q\mathrm F$ as maps of $Y_{\bar\F_q}$, so
  $(g\mathrm F)^m=g^{1+q+\dots+q^{m-1}}\mathrm F^m=\mathrm F^m$ for $m=5d$, $d$ the order of $q$
  modulo $5$; hence $g\mathrm F$ is the Frobenius of an $\F_q$-structure on $Y_{\bar\F_q}$ and on
  the sheaves $R^b\Psi$ (Galois descent along $\F_{q^m}/\F_q$; $Y$ is projective), and the twisted
  trace formula is the trace formula for that structure.
\item[(N3)] Abhyankar's lemma \cite[Exp.~XIII, Proposition~5.2 and Corollaire~5.3,
  pp.~315--316]{SGA1}: for $X$
  regular local, $D$ a divisor with normal crossings and $V$ an \'etale cover of $X-D$ tame at the
  generic points of $D$, $V$ extends to an \'etale cover after adjoining roots $T_i^{n_i}=f_i$ of
  local equations of $D$, and the $n_i$ are prime to the residue characteristic of $X$.
\end{itemize}

\begin{proof}
\emph{The model point.}  Take first $K=W(\F_q)[1/p]$ unramified and $s_0=p$.  By
Lemma~\ref{lem:80.3} the base change $\mathcal Z$ of $\cX$ along $s\mapsto p$ is proper over
$W(\F_q)$, with generic fibre $X_{s_0}$, and strictly semistable: locally $y_1\cdots y_j=p$ with
an \'etale map to $\Spec W[y_1,\dots,y_4]$.  Its special fibre is $Y$ of
Lemma~\ref{lem:80.5}.  The components $\tilde D_i$ are defined over $R_0$, so Frobenius and
$\mathfrak G$ fix every branch at every point.  By (N1) the trace of $\tilde F$ on the stalk of
$R^b\Psi$ at a point of $Y(\F_q)$ of depth $r$ is $\binom{r-1}bq^b$, and the alternating sum over
$b$ is $(1-q)^{r-1}$; the same holds for $g\tilde F$ at a point fixed by $g\mathrm F$, $g\in
\mathfrak G$, since $g$ preserves every branch.  By (N2) and the spectral sequence
$H^a(Y_{\bar k},R^b\Psi)\Rightarrow H^{a+b}(X_{s_0,\bar K})$, whose alternating sum of traces is
the same on $E_2$ and on the abutment, $\sum_i(-1)^i\Tr(g\tilde F\mid
H^i(X_{s_0,\bar K},\Q_\ell))$ is the sum of $(1-q)^{r(y)-1}$ over the points $y$ fixed by
$g\mathrm F$.  Apply the projector $|\mathfrak G|^{-1}\sum_gg$.  For an $\mathrm F$-stable orbit
$O$ the pairs $(g,y)$ with $y\in O$ and $g\mathrm Fy=y$ number $|O|\cdot|\mathfrak G_y|=|\mathfrak
G|$, so by Lemma~\ref{lem:80.5}
\[
  \sum_i(-1)^i\Tr\bigl(\tilde F\mid H^i(X_{s_0,\bar K},\Q_\ell)^{\mathfrak G}\bigr)
  =W^{\mathfrak G}(q)=0.
\]
Let $X\subset\mathbb P^4$ be a smooth quintic threefold over a field $k$ of characteristic $\ne\ell$, and $U=\mathbb
P^4\smallsetminus X$, which is affine of dimension $4$.  By Artin's vanishing theorem and
Poincar\'e duality on the smooth $U$ \textup{(}\cite[Exp.~XIV, Corollaire~3.2, and Exp.~XVIII, Th\'eor\`eme~3.2.5 and (3.2.6.2)]{SGA4}, with $\Q_\ell$ coefficients by the passage to the limit of \cite[(2.14)\,A]{DeW74}\textup{)}, $H^i_c(U_{\bar k},\Q_\ell)=0$ for $i<4$, so the exact
sequence $H^i_c(U_{\bar k})\to H^i(\mathbb P^4_{\bar k})\to H^i(X_{\bar k})\to H^{i+1}_c(U_{\bar
k})$ gives $H^i(X_{\bar k})\cong H^i(\mathbb P^4_{\bar k})$ for $i\le2$, and Poincar\'e duality
on $X$ \cite[Th\'eor\`eme~(2.3)]{DeW74} gives the degrees $4,5,6$.  So $H^1=H^5=0$ and $H^0,H^2,H^4,H^6$ have rank one; $H^{2j}$
is spanned by the $j$-th power of the hyperplane class $h$, which is nonzero because
$h^3=5\,[\mathrm{pt}]$.  The class $h^j$ is the cycle class of a linear section defined over
$k$, so it is $\mathfrak G$-invariant ($\mathfrak G$ acts linearly on $\mathbb P^4$) and
Galois-invariant in $H^{2j}(X_{\bar k},\Q_\ell(j))$; hence $\tilde F$ acts on $H^{2j}$ by $q^j$
(see also \cite[proof of Th\'eor\`eme~8.1]{DeW74} for smooth complete intersections over
$\bar\F_q$, and \cite[Tag~0GKD]{Stacks} for the specialization isomorphism in a smooth proper
family).  So $\Tr(\tilde F\mid V_\ell(X_{s_0}))=1+q+q^2+q^3$.  The same over the unramified extension of degree $n$
gives $\Tr(\tilde F^n\mid V_\ell(X_{s_0}))=1+q^n+q^{2n}+q^{3n}$ for every $n\ge1$, hence the characteristic
polynomial.

\emph{The factorization.}  Let $U_q=\Spec W(\F_q)[[s]][1/s]$.  The family $\cX_0$ is smooth and
proper over $U_q$, since $1-(5s)^5$ is a unit of $W(\F_q)[[s]]$, so $e_{\mathfrak G}R^3\pi_*\Q_\ell$ (whose stalks are the $V_\ell(X_{s_0})$) is a lisse sheaf on
$U_q$.  Fix a Galois-stable lattice, $n\ge1$, and the finite \'etale Galois cover $V'\to U_q$
trivializing the lattice modulo $\ell^n$.  It is tame at the generic point of $s=0$, whose residue
field $W(\F_q)[1/p]$ has characteristic $0$.  By (N3), applied to the regular local ring
$W(\F_q)[[s]]$ and the divisor $s=0$, $V'$ extends to a finite \'etale cover of
$W(\F_q)[[T]]$ with $T^e=s$ and $p\nmid e$.  That ring is henselian local with residue field
$\F_q$, so the cover is split by an unramified extension of $W(\F_q)$.  Letting $n$ grow, the
action of $\pi_1(U_q)$ on it factors through the Galois group of the tower of the rings
$W(\F_{q^m})[[s^{1/e}]][1/s]$, $p\nmid e$, an extension of $\Gal(\bar\F_q/\F_q)$ by
$\prod_{\ell'\ne p}\Z_{\ell'}(1)$.  The kernel is the inertia group at the generic point of $s=0$,
whose residue field has characteristic $0$; it acts on the cohomology of the base change of the
pencil from $\Q(s)$, and a topological generator acts by $T_s$, by the comparison recalled at the
beginning of this subsection.

\emph{Every point.}  A point $s_0\in\mathfrak m_K\smallsetminus\{0\}$ maps $\Spec K$ to $U_q$, and
the inertia of $K$ to the kernel by $\sigma\mapsto\sigma(s_0^{1/n})/s_0^{1/n}$, which is
$v_K(s_0)\,t(\sigma)$ because a unit has all its roots of order prime to $p$ in the maximal
unramified extension of $K$.  This is the inertia formula.  Two lifts of Frobenius, at two points
with residue field $\F_q$, differ by an element of the kernel, which acts by a power $T_s^a$; both
preserve the filtration by the kernels of $(T_s-1)^j$, since $\tilde FT_s\tilde F^{-1}$ is a power
of $T_s$, and $T_s$ acts trivially on its graded pieces.  So the characteristic polynomial of a
lift of Frobenius is the same at every point of the punctured disc, and equals its value at the
model point.
\end{proof}

\begin{remark}\label{rem:80.7}
Proposition~\ref{prop:80.6} concerns the $\ell$-adic realization.  For the Frobenius
structure of the Picard--Fuchs equation at the point of maximal unipotent monodromy, the
eigenvalues $1,p,p^2,p^3$ are recorded by Shapiro \cite[\S1, footnote~2]{Sha09}, who attributes to Vologodsky \cite{Vol07} the result that the Frobenius matrix there, in a
natural basis, has at most one nonzero off-diagonal entry; that entry,
$(2^3/5^2)(p^3-1)\zeta_p(3)$, is established in \cite{Sha12}, and the whole matrix is
displayed by Kedlaya \cite[Example~4.4.1]{Ked21}.  These sources treat the primes $p\ne2,5$ and
exclude $p=2$.  The case $p=2$ of Proposition~\ref{prop:80.6} rests on neither.  For $p\ne2,5$ and a $p$-adic field containing $\mu_5$, the $p$-adic
representation at every point $s_0$ with $v(s_0)>0$ is shown to be regular and ordinary by Qian
\cite[Theorem~1.1]{Qia21}, under the hypothesis that the monodromy at $\psi=\infty$ is maximally
unipotent.
\end{remark}

\subsection{Mumford--Tate groups on the punctured disc}
\label{sec:80.4}

\begin{proposition}\label{prop:80.8}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $p\ne5$ be a prime, $\psi'\in\Qbar$, and $v$ a place of $\Qbar$ over $p$ with
  $|5\psi'|_v>1$.  Then $V_{\psi'}$ has no complex multiplication, and after extension of scalars
  to an algebraically closed field the derived group of $\MT(V_{\psi'})$ is either
  $\Sp(V_{\psi'})\cong\Sp_4$ or the image of $\SL_2$ under $\Sym^3$.
\item $\MT(V_{11/12})=\GSp(V_{11/12})\cong\GSp_4$.
\end{enumerate}
\end{proposition}

For (ii) we compute characteristic polynomials of Frobenius by counting points.  The invariants of
$\mathfrak G$ on the coordinate ring are generated by $y_i=X_i^5$ and $M$.  So $X\mapsto(X_i^5)$
maps $X_\psi$ onto
\[
  Q_t=\bigl\{y\in\mathbb P^4:\ t\,(y_1+\dots+y_5)^5=y_1\cdots y_5\bigr\},\qquad t=(5\psi)^{-5},
\]
and its fibres are exactly the $\mathfrak G$-orbits: given $y$ on $Q_t$, choose fifth roots $X_i$;
then $M^5=\bigl(\sum_iy_i/(5\psi)\bigr)^5$, and one $X_i$ can be changed by a fifth root of unity
so that $F_0=5\psi M$; the remaining freedom is $\mathfrak G$, also when some $y_i$ vanish.  The
map commutes with Frobenius.  Let $p\nmid2\cdot3\cdot5\cdot11$ be a prime with $\psi=11/12$
satisfying $\psi^5\not\equiv1\pmod p$, so that $X_{11/12}$ has good reduction at $p$, and let $q$
be a power of $p$.  By the Lefschetz trace formula and the projector $|\mathfrak
G|^{-1}\sum_gg$, as in the proof of Proposition~\ref{prop:80.6} (the $\mathrm F$-stable
$\mathfrak G$-orbits are the points of $Q_t(\F_q)$),
\begin{equation}\label{eq:80.1}
  \Tr(\mathrm{Frob}_q\mid V_\ell)=1+q+q^2+q^3-\#Q_t(\F_q)\qquad(t\equiv(12/55)^5\bmod p),
\end{equation}
since $H^0,H^2,H^4,H^6$ have rank one, are $\mathfrak G$-invariant and carry Frobenius $q^j$, and
$H^1=H^5=0$.  Frobenius multiplies the symplectic form by $p^3$, so the characteristic
polynomial at $p$ is
\[
  P_p(T)=T^4-aT^3+bT^2-p^3aT+p^6,\qquad a=a_p,\quad b=(a_p^2-a_{p^2})/2,
\]
with $a_q$ the trace \eqref{eq:80.1}.  Write $P_p=(T^2-s_1T+p^3)(T^2-s_2T+p^3)$, $c=s_1s_2=b-2p^3$,
\[
  \Delta_1=a^2-4c,\qquad \Delta_2=(s_1^2-4p^3)(s_2^2-4p^3)=c^2-4p^3(a^2-2c)+16p^6 .
\]
The counts below were made by exact enumeration.

\begin{center}
\small
\begin{tabular}{rrrrrrl}
\toprule
$p$ & $t\bmod p$ & $\#Q_t(\F_p)$ & $\#Q_t(\F_{p^2})$ & $\Delta_1$ & $\Delta_2$ & $P_p(T)$\\
\midrule
$7$ & $4$ & $395$ & $119655$ & $3609$ & $192276$ & $T^4-5T^3-210T^2-1715T+117649$\\
$13$ & $10$ & $2405$ & $4857515$ & $13001$ & $26929136$ & $T^4+25T^3+1300T^2+54925T+4826809$\\
$17$ & $5$ & $5240$ & $24225060$ & $31544$ & $132941156$ & $T^4+20T^3+2040T^2+98260T+24137569$\\
$19$ & $14$ & $7165$ & $47186975$ & $28425$ & $318126196$ & $T^4-75T^3+8018T^2-514425T+47045881$\\
\bottomrule
\end{tabular}
\end{center}

\noindent At each of the four primes, $\Delta_1$, $\Delta_2$ and $\Delta_1\Delta_2$ are not squares.  The proof below
uses only $p=7$.

\begin{lemma}\label{lem:80.9}
Let $P=(T^2-s_1T+p^3)(T^2-s_2T+p^3)\in\Z[T]$ with $\Delta_1$, $\Delta_2$, $\Delta_1\Delta_2$ not squares in $\Q$.
Then the Galois group of $P$ has order $8$: it is the full group of permutations of the four roots
that preserve the pairing $\gamma\leftrightarrow p^3/\gamma$.  And for no three distinct roots
$\gamma_a,\gamma_b,\gamma_c$ is $\gamma_a\gamma_c/\gamma_b^2$ a root of unity.
\end{lemma}

\begin{proof}
$K_1=\Q(\sqrt{\Delta_1})$ is quadratic and contains $s_1,s_2$, which are conjugate.  The splitting
field is $K_1(\sqrt{\delta_1},\sqrt{\delta_2})$ with $\delta_i=s_i^2-4p^3$, conjugate in $K_1$, of
norm $\Delta_2$.  $\delta_1$ is not a square in $K_1$ (its norm would be a square), and
$\delta_1\delta_2=\Delta_2$ is not a square in $K_1$ (the rational numbers that are squares in $K_1$
are the rational squares times $1$ or $\Delta_1$).  So the degree is $8$, and the group, a subgroup of
the group of order $8$ preserving the pairing, is all of it.  Name the roots
$\gamma_1,\gamma_1'=p^3/\gamma_1,\gamma_2,\gamma_2'$, with $\gamma_b=\gamma_1$ (the group is
transitive).  The stabilizer of $\gamma_1$ has order $2$ and is not normal, so $\Q(\gamma_1)$ is
not Galois over $\Q$; in particular $\gamma_1^2/p^3$ is not a root of unity, since otherwise
$\gamma_1$ would lie in an abelian extension of $\Q$.  Three cases for
$\{\gamma_a,\gamma_c\}\subset\{\gamma_1',\gamma_2,\gamma_2'\}$:
\begin{itemize}
\item $\{\gamma_2,\gamma_2'\}$: $p^3=\zeta\gamma_1^2$ with $\zeta$ a root of unity, so
  $\gamma_1^2/p^3$ is a root of unity.  Excluded.
\item $\{\gamma_1',\gamma_2\}$: $\gamma_2=\zeta\gamma_1^3/p^3$.  Let $\tau$ fix $\gamma_1$ and
  exchange $\gamma_2,\gamma_2'$.  Then $\gamma_2'=\tau(\zeta)\gamma_1^3/p^3$, and multiplying,
  $p^3=\zeta\tau(\zeta)\gamma_1^6/p^6$.  So $(\gamma_1^2/p^3)^3$ is a root of unity.  Excluded.
\item $\{\gamma_1',\gamma_2'\}$: the same with $\gamma_2$ and $\gamma_2'$ exchanged.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:80.8}}]
(i) Let $F=\Q(\psi')$, let $K$ be its completion at $v$, and $s_0=1/(5\psi')\in\mathfrak
m_K\smallsetminus\{0\}$.  For $p$ odd take $\ell=2$; for $p=2$ take $\ell=3$.  By
Proposition~\ref{prop:80.6}, the inertia group of $K$ acts on $V_\ell(X_{s_0})$ through
$T_s^{\,v_K(s_0)t_\ell(\sigma)}$; $t_\ell$ is onto $\Z_\ell(1)$ and $v_K(s_0)\ge1$, so the image
contains $u=T_s^{\,a}$ for some $a\ne0$, a regular unipotent element (one Jordan block of size
four, since $\log u=a\log T_s$).  By Lemma~\ref{lem:77.2} (note $\psi'^5\ne1$, as
$|\psi'|_v=|5\psi'|_v>1$ since $p\ne5$), $u\in\MT(V_{\psi'})(\Q_\ell)$.  At $\ell=2$, the theorem of Fu on which Lemma~\ref{lem:77.2} rests is deduced
in \cite[\S10.1]{Fu26} from \cite[\S15.2, Theorem~15.3]{ZP} through an affine presentation of the
cohomology; for systems on level, that theorem identifies the Zariski closure of the $2$-adic
arithmetic image with the scalar extension to $\Q_2$ of the generic Mumford--Tate group \textup{(}at a point, its Mumford--Tate group\textup{)}, also after
restriction to a point over $\Qbar$.  For the quintic, one such presentation is a Jouanolou
torsor cut by general affine hyperplanes down to dimension three, following the recipe of \cite[\S6.4]{ZP} \textup{(}stated there for the variations of that paper; in degree three the restriction is injective by the affine Lefschetz theorem\textup{)}, and the
projector $e_{\mathfrak G}$ passes the equality to $V$, as in the proof of
Lemma~\ref{lem:77.2}.  At odd $\ell$ the lemma rests in addition on \cite[Appendix~A]{Fu26}.

Put $G=\MT(V_{\psi'})_{\bar\Q_\ell}$, a connected reductive group containing $u$.  The
representation $V$ of $G$ is semisimple, and a decomposition into two nonzero invariant summands
would give $u$ at least two Jordan blocks; so $V$ is irreducible.  A torus contains no
nontrivial unipotent element, so $G$ is not a torus: $V_{\psi'}$ has no complex multiplication.
The derived group $G'$ contains $u$ (the image of $u$ in the torus $G/G'$ is unipotent, hence
trivial), and it preserves the symplectic form.  By the Jacobson--Morozov theorem
\cite[Theorem~3, p.~108]{Jac51} (see also \cite[\S1]{ST18}), $\log u$ lies
in an $\mathfrak{sl}_2$-triple in $\Lie G'$; since $\log u$ is regular nilpotent in $\fsp(V)$,
this $\mathfrak{sl}_2$ is principal and $V$ is its representation $\Sym^3$.  As a module over
this $\mathfrak{sl}_2$, $\fsp(V)\cong\Sym^2(\Sym^3)$ is $\Sym^2\oplus\Sym^6$ (dimensions $3+7$),
and $\Sym^2$ is the $\mathfrak{sl}_2$ itself.  The Lie algebra of $G'$ is a submodule containing
$\Sym^2$, so it is $\mathfrak{sl}_2$ or $\fsp(V)$: $G'$ is the image of $\SL_2$ under $\Sym^3$, or
$\Sp(V)$.

(ii) Take $p=3$, $\psi'=11/12$ (so $|5\psi'|_3=|55/12|_3=3>1$) and $\ell=2$ in (i).  Suppose that
$G'$ is the image of $\SL_2$ under $\Sym^3$.  The centre of $G$ acts by scalars ($V$ is
irreducible), so $G\subset\Gm\cdot\Sym^3(\SL_2)$.  The fibre has good reduction at $7$
($\psi\equiv5\pmod7$ and $5^5\equiv3\not\equiv1$), so $\mathrm{Frob}_7$ acts on $V_2$ with
characteristic polynomial $P_7$, and some power $\mathrm{Frob}_7^n$ lies in the identity component
of the Zariski closure of the Galois image, which is $\MT(V_{11/12})_{\Q_2}$ by
Lemma~\ref{lem:77.2}.  Its semisimple part is conjugate over $\bar\Q_2$ into the torus
$\{c\cdot\mathrm{diag}(a^3,a,a^{-1},a^{-3})\}$, so the roots of $P_7$ can be ordered so that
$(\gamma_1\gamma_3)^n=(\gamma_2^2)^n$.  This contradicts Lemma~\ref{lem:80.9} and the
table.  So $G'=\Sp(V)$.  The multiplier of $G$ is non-trivial (Frobenius multiplies the form by
$7^3$), hence $G=\GSp(V)$, and $\MT(V_{11/12})=\GSp(V_{11/12})$.
\end{proof}

\begin{remark}\label{rem:80.10}
The Zariski density of the geometric monodromy of $V$ in $\Sp_4$ (Theorem~\ref{thm:76.3}) is
also due to Harris, Shepherd-Barron and Taylor \cite[Lemma~1.9 and Corollary~1.10]{HSBT10}, for
the Dwork families of all odd
degrees.  It is not used in the proof above, which uses only the local monodromy at $\psi=\infty$.
For related results on arithmetic monodromy and exceptional Hodge groups of mirror quintics, see also
Pineda Montoya \cite{PM26a,PM26b}.
\end{remark}

\subsection{The canonical coordinate at \texorpdfstring{$\psi=11/12$}{psi = 11/12}}
\label{sec:80.5}

Near $\psi=\infty$ the periods of $\psi\,\eta_\psi$, as functions of $t=(5\psi)^{-5}$, are the
solutions of
\[
  \vartheta^4-5t(5\vartheta+1)(5\vartheta+2)(5\vartheta+3)(5\vartheta+4),\qquad\vartheta=t\,d/dt.
\]
Indeed, in the proof of Theorem~\ref{thm:76.3}, with $u=\psi^{-5}=5^5t$, the substitution
$f=u^{1/5}F$ turns $Q(-\theta_u)-uP(-\theta_u)$ into $u^{1/5}$ times this operator applied to $F$,
and $u^{1/5}=\psi^{-1}$ for a suitable branch.  Its solutions at $t=0$ include $\Pi_0$ and
$\Pi_0\log t+\Pi_1$, where
\[
  c_n=\frac{(5n)!}{(n!)^5},\qquad \Pi_0(t)=\sum_{n\ge0}c_nt^n,\qquad
  \Pi_1(t)=5\sum_{n\ge1}c_n\,(H_{5n}-H_n)\,t^n,
\]
$H_n=1+\frac12+\dots+\frac1n$.  Put
\[
  g=\Pi_1/\Pi_0=770\,t+717825\,t^2+\cdots\in t\Q[[t]],\qquad
  q(t)=t\exp(g(t))=t+770\,t^2+1014275\,t^3+\cdots,
\]
the canonical coordinate (the mirror map) of the disc; $q$ lies in $t+t^2\Z[[t]]$
\cite[\S5, Theorem~5.5 and the first line of its proof]{LY98} (see also \cite{KR10}).

\begin{lemma}\label{lem:80.11}
Let $p\ne5$ be a prime and write $g=\sum_{n\ge1}g_nt^n$.  Then $v_p(g_n)\ge-\lfloor\log_p(5n)\rfloor$
for every $n\ge1$.  If $t_0\in\Qp$ has $v=v_p(t_0)$ with $p^v\ge6$, then
$|g_nt_0^n|_p\le5n\,p^{-vn}<1$ for every $n\ge1$; in particular $g_nt_0^n\to0$.
\end{lemma}

\begin{proof}
$\Pi_0\in1+t\Z[[t]]$, so $1/\Pi_0\in\Z[[t]]$.  The coefficient $5c_n(H_{5n}-H_n)$ of $\Pi_1$ is an
integer times a sum of the numbers $1/k$, $n<k\le5n$, so its $p$-adic valuation is at least
$-\lfloor\log_p(5n)\rfloor$; so is that of $g_n$, a sum of products of these coefficients
(of index $\le n$) with integers.  Then $|g_nt_0^n|_p\le5n\cdot p^{-vn}<1$, because
$p^{vn}\ge6^n>5n$.
\end{proof}

Fix now $p=3$, $\psi=11/12$ and $t_0=(5\psi)^{-5}=(12/55)^5$, so $v_3(t_0)=5$, and put
\[
  \alpha=\log_3t_0=5\log_3(4/55),\qquad \beta=g(t_0),\qquad \varrho=\exp_3(\beta),\qquad
  q_0=t_0\varrho,\qquad \cL_1=\alpha+\beta=\log_3q_0 .
\]
Here $\beta$ converges by Lemma~\ref{lem:80.11}, and $v_3(\beta)=5$: the term $g_1t_0=770t_0$
has valuation $5$, and for $n\ge2$, $v_3(g_nt_0^n)\ge5n-\lfloor\log_3(5n)\rfloor\ge8$.  So
$\beta$ lies in the disc of $\exp_3$, and $\varrho\in1+3^5\Z_3$.  The number $q_0$ is the value at
$t_0$ of the series $q$: expanding $\exp(g(t_0))$ into monomials $\prod_ig_{n_i}t_0^{n_i}/k!$ gives
an absolutely convergent double series, since $|g_nt_0^n|_3\le5n\cdot3^{-5n}$ and
$|k!|_3^{-1}\le3^{k/2}$.

\begin{corollary}\label{cor:80.12}
With this notation:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha$ is transcendental and $\cL_1\ne0$; in particular $q_0\ne\pm3^5$.
\item If $\beta\in\Q\alpha$, then $\cL_1$ is transcendental.
\item If $\beta\notin\Q\alpha$, then $\trdeg_\Q\Q(\cL_1,\beta,q_0)\ge2$.
\end{enumerate}
Consequently, if $\cL_1$ is algebraic, then $\beta=g(t_0)$ and $q_0=q(t_0)$ are algebraically
independent over $\Q$; and if $q_0$ is algebraic, or if $\beta$ is algebraic, then $\cL_1$ is
transcendental.
\end{corollary}

\begin{proof}
Since $4-55=-3\cdot17$, $4/55\in1+3\Z_3$ with $v_3(4/55-1)=1$, so $v_3(\alpha)=1$; with
$v_3(\beta)=5$ this gives $v_3(\cL_1)=1$, so $\cL_1\ne0$, and $\log_3(\pm3^5)=0$ gives
$q_0\ne\pm3^5$.  The numbers $\alpha$, $\beta$, $\cL_1$ have valuation $\ge1>1/2$, so they lie in
the disc $D_3$ of \S\ref{sec:2.7}.  On $1+3\Z_3$ the maps $\log_3$ and $\exp_3$ are
inverse isometries onto $3\Z_3$, so $\exp_3(\alpha)=(4/55)^5\in\Q$.  We apply the $p$-adic Schanuel
theorem of \S\ref{sec:2.7} with $p=3$.

(a) For $z=\alpha\ne0$: $\trdeg_\Q\Q(\alpha,(4/55)^5)\ge1$, so $\alpha$ is transcendental.

(b) If $\beta=c\alpha$ with $c\in\Q$, then $\cL_1=(1+c)\alpha\ne0$, so $1+c\ne0$ and $\cL_1$ is
transcendental.

(c) If $\beta\notin\Q\alpha$, then $\dim_\Q\Span_\Q(\alpha,\beta)=2$, so
$\trdeg_\Q\Q(\alpha,\beta,(4/55)^5,\varrho)\ge2$, and
$\Q(\alpha,\beta,\varrho)=\Q(\cL_1,\beta,q_0)$ since $\alpha=\cL_1-\beta$ and $q_0=t_0\varrho$.

If $\cL_1$ is algebraic, (b) is excluded, and (c) gives $\trdeg_\Q\Q(\beta,q_0)=2$.  If $q_0$ is
algebraic, then $w_0=q_0/3^5=(4/55)^5\varrho$ is algebraic and lies in $1+3\Z_3$, $\cL_1=\log_3w_0\ne0$
and $\exp_3(\cL_1)=w_0$, so the theorem for $z=\cL_1$ shows that $\cL_1$ is transcendental.  If
$\beta$ is algebraic, $\cL_1=\alpha+\beta$ is transcendental by (a).
\end{proof}

\begin{lemma}\label{lem:80.13}
Let $p\ne5$ be a prime and $t_0\in\Q$ with $v=v_p(t_0)$ and $p^v\ge6$.  For $y\in\Cp$ with
$0<|y|_p\le|t_0|_p$ put $\Lambda(y)=\log_py+g(y)$, let $\cL_1=\Lambda(t_0)$, and
$\mathcal B=\{y\in\Qp:|y-t_0|_p\le|t_0|_p^2\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $y\ne y'$ in $\mathcal B$, $\bigl|\Lambda(y)-\Lambda(y')-(y-y')/t_0\bigr|_p<|y-y'|_p/|t_0|_p$.
\item $\Lambda$ maps $\mathcal B$ bijectively onto $\cL_1+t_0\Zp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Three terms.  First, $\log_py-\log_py'=\log(1+\eta)$ with $\eta=(y-y')/y'$, $|\eta|_p\le
p^{-v}$, and $|\log(1+\eta)-\eta|_p\le\max_{n\ge2}|\eta^n/n|_p<|\eta|_p$, since
$n\,p^{-v(n-1)}<1$ for $n\ge2$.  Second, $\eta-(y-y')/t_0=(y-y')(t_0-y')/(y't_0)$ has absolute
value at most $|y-y'|_p<|y-y'|_p/|t_0|_p$.  Third,
$g(y)-g(y')=(y-y')\sum_ng_n(y^{n-1}+\dots+y'^{n-1})$, of absolute value at most
$|y-y'|_p\max_n|g_n|_p|t_0|_p^{n-1}<|y-y'|_p/|t_0|_p$ by Lemma~\ref{lem:80.11} (the maximum
is attained, since $|g_nt_0^n|_p\to0$).

(ii) For $w\in\Zp$ put $\phi(w)=\bigl(\Lambda(t_0(1+t_0w))-\cL_1\bigr)/t_0$.  By (i),
$|\phi(w)-\phi(w')-(w-w')|_p<|w-w'|_p$, and $\phi(0)=0$; so $\phi$ maps $\Zp$ to $\Zp$ and is
injective, and for each $c\in\Zp$ the map $w\mapsto w-\phi(w)+c$ contracts $\Zp$ by a factor at
most $1/p$; its fixed point solves $\phi(w)=c$.  Since $\mathcal B=\{t_0(1+t_0w):w\in\Zp\}$ and
$\Lambda(t_0(1+t_0w))=\cL_1+t_0\phi(w)$, this is (ii).
\end{proof}

For $y$ as in the lemma we write $\log_pq(y)$ for $\Lambda(y)$.  Since $q/t\in1+t\Z[[t]]$
\cite{LY98} and $\log(q/t)=g$ as power series, $\Lambda(y)$ is $\log_p$ of the value $q(y)$:
the double series obtained by expanding $\log\bigl((q/t)(y)\bigr)$ has monomials with coefficients
in $\frac1k\Z$ times $y^m$, $m\ge k$, which tend to $0$.

\begin{proposition}\label{prop:80.14}
Let $p\ne5$ be a prime and $t_0\in\Q$ with $v=v_p(t_0)$ and $p^v\ge6$, and put
$\cL_1=\log_pq(t_0)$.  For every $r\in\cL_1+t_0\Zp$ there is a unique $h\in\Z[[t]]$ with all
coefficients in $[0,p^v)$ such that $u=t+t^2h(t)$ satisfies $\log_pq(u(t_0))=r$.  For such $u$,
$q\circ u\in t+t^2\Z[[t]]$.  Since $\Z$ is dense in $\Zp$, $r$ may be taken in $\Z$.
\end{proposition}

\begin{proof}
Given $r$, Lemma~\ref{lem:80.13}(ii) gives a unique $y\in\mathcal B$ with $\Lambda(y)=r$; write
$y=t_0(1+t_0w)$ with $w\in\Zp$.  Since $t_0\Zp=p^v\Zp$, every element of $\Zp$ has a unique
expansion $w=\sum_{n\ge0}d_nt_0^n$ with $d_n\in\{0,\dots,p^v-1\}$ (the digits represent
$\Zp/t_0\Zp=\Z/p^v$).  Put $h=\sum_nd_nt^n\in\Z[[t]]$ and $u=t+t^2h(t)$.  Then $u(t_0)=y$ and
$\log_pq(u(t_0))=r$.  If $\tilde h$ is another such series, then
$\tilde u(t_0)=t_0(1+t_0\tilde h(t_0))\in\mathcal B$ has the same value of $\Lambda$, so
$\tilde h(t_0)=w$ by injectivity, and the digits are unique.  Finally $q\in t+t^2\Z[[t]]$
\cite{LY98} and $u\in t+t^2\Z[[t]]$, so $q\circ u\in t+t^2\Z[[t]]$.  The number $\cL_1$ lies in
$\Zp$ (the logarithm of a unit of $\Zp$ lies in $\Zp$, and $|g(t_0)|_p<1$), so the ball
$\cL_1+t_0\Zp$ contains rational integers.
\end{proof}

At $p=3$ and $t_0=(12/55)^5$, where $p^v=243$, Corollary~\ref{cor:80.12}'s proof gives
$\cL_1\equiv\alpha\pmod{3^5}$, and a computation of $\alpha=5\log_3(4/55)$ modulo $3^5$ gives
$\cL_1\equiv213\pmod{3^5}$.  So $r=213$ lies in $\cL_1+t_0\Z_3$, and
Proposition~\ref{prop:80.14} gives a unique $h\in\Z[[t]]$ with digits in $[0,243)$ such that
the integral change of coordinate $u=t+t^2h(t)$ satisfies
\[
  \log_3q\bigl(u(t_0)\bigr)=213 ;
\]
the first digits of $h$ are $169,187,232,84$.  So which point of the disc has coordinate $t_0$
depends on the choice of integral coordinate: in the coordinate $t'$ defined by $t=u(t')$, the
point $t'=t_0$ has $\log_3q=213$, a rational integer, and the mirror map in $t'$ is $q\circ
u\in t'+t'^2\Z[[t']]$.

\subsection{The symmetric cube of the Legendre family}
\label{sec:80.6}

Let $E_\lambda:y^2=x(x-1)(x-\lambda)$ be the Legendre family over $\A^1\smallsetminus\{0,1\}$,
$H_E$ its first algebraic de Rham cohomology with the Gauss--Manin connection, $\omega=dx/y$, and
$\theta=\lambda\,d/d\lambda$.  The periods $f$ of $\omega$ satisfy
$\theta^2f=\lambda(\theta+\frac12)^2f$.  Indeed, differentiating in $\lambda$ with $x$ fixed,
\[
  \lambda(1-\lambda)\,\partial_\lambda^2\frac{dx}{y}+(1-2\lambda)\,\partial_\lambda\frac{dx}{y}
  -\frac14\,\frac{dx}{y}=\frac12\,d\Bigl(\frac{y}{(x-\lambda)^2}\Bigr),
\]
and $\theta^2-\lambda(\theta+\frac12)^2=\lambda\bigl(\lambda(1-\lambda)\partial_\lambda^2
+(1-2\lambda)\partial_\lambda-\frac14\bigr)$.  The right side is the differential of a rational
function on $E_\lambda$, so it is zero in $H^1_{\mathrm{dR}}(E_\lambda)$, and the Gauss--Manin
derivative of the class of a form is computed by differentiating it in $\lambda$ with $x$ fixed
\cite{KO68}; for periods this is differentiation under the integral sign.  This is the
hypergeometric equation with parameters $(\frac12,\frac12;1)$ (see also \cite[\S1]{SvS08} and
\cite[15.10.1]{DLMF}).  So the vector $Z=(f,\theta f)$ satisfies $\theta Z=B(\lambda)Z$ with
\[
  B(\lambda)=\begin{pmatrix}0&1\\ \frac{\lambda}{4(1-\lambda)}&\frac{\lambda}{1-\lambda}\end{pmatrix},
  \qquad N_E=B(0)=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
Put $a_n=\binom{2n}n^2/16^n$, $f_0=\sum_na_n\lambda^n$ and
$f_1=\sum_na_nb_n\lambda^n$ with $b_n=\sum_{k=0}^{n-1}\bigl(\frac2{k+1/2}-\frac2{k+1}\bigr)$.
Then $f_0$ and $f_0\log\lambda+f_1$ are solutions, and
\[
  S_E(\lambda)=\begin{pmatrix}f_0&f_1\\ \theta f_0&\theta f_1+f_0\end{pmatrix}\in\GL_2(\Q[[\lambda]]),
  \qquad S_E(0)=1,
\]
and $S_E(\lambda)\exp(N_E\log\lambda)$ is a fundamental solution of $\theta Z=BZ$; its
determinant is $1/(1-\lambda)$, since $\theta\det=\tr(B)\det$ and $\tr B=\lambda/(1-\lambda)$.  Let
$W=\Sym^3H_E$ with the induced connection and frame, $N$ its residue at $\lambda=0$, the
derivation induced by $N_E$ on $\Sym^3H_E$ (so that $\exp(N\log\lambda)=\Sym^3\exp(N_E\log\lambda)$),
and $S=\Sym^3S_E$.  For a prime $p$, a place $v$ of $\Qbar$ over $p$ and $\lambda_0\in\Qbar$ with
$0<|\lambda_0|_v<1$, put
\[
  A_E=S_E(\lambda_0)\exp(N_E\log_p\lambda_0),\qquad A=S(\lambda_0)\exp(N\log_p\lambda_0)=\Sym^3(A_E),
\]
the $p$-adic transport of $H_E$ and of $W$ from the limit fibre at $\lambda=0$ to $\lambda_0$.

\begin{proposition}\label{prop:80.15}
$W$ has rank $4$, Hodge numbers $(1,1,1,1)$ and a horizontal symplectic form, and its residue $N$
at $\lambda=0$ is regular nilpotent.  Let $p$ be odd, $v$ a place of $\Qbar$ over $p$ and
$\lambda_0\in\Qbar$ with $0<|\lambda_0|_v<1$.  Then the series in $S$ converge at $\lambda_0$, and
the transport $A$ satisfies
\[
  \trdeg_{\Qbar}\Qbar(A)\le3<10=\dim\Sp_4 ;
\]
hence $\trdeg_kk(A)\le3$ for every subfield $k\supset\Qbar$ of $\Cp$.
\end{proposition}

\begin{proof}
$H_E$ has rank $2$ and Hodge numbers $(1,1)$, and its cup-product pairing is alternating,
horizontal and perfect; $\Sym^3$ of a symplectic plane is a symplectic space of dimension four,
with Hodge types $(3,0),(2,1),(1,2),(0,3)$, each once.  If $N_Ee_1=e_0$ and $N_Ee_0=0$, the
induced derivation maps $e_1^3\mapsto3e_0e_1^2\mapsto6e_0^2e_1\mapsto6e_0^3\mapsto0$, so $N$ has one
Jordan block.

Let $p$ be odd.  Then $a_n\in\Zp$, since $16$ is a unit, and $|b_n|_p\le2n$, since
$|1/(k+\frac12)|_p=|1/(2k+1)|_p\le2k+1$ and $|1/(k+1)|_p\le k+1$.  So the coefficients of $f_0$,
$f_1$, $\theta f_0$, $\theta f_1$ have absolute value at most $2n^2$, and these series converge on
$|\lambda|_v<1$; so do the entries of $S=\Sym^3S_E$, which are polynomials in those of $S_E$.  The
sixteen entries of $A$ are polynomials with rational coefficients in the four entries of $A_E$,
and these satisfy one nontrivial algebraic relation over $\Qbar$,
\[
  \det A_E=\det S_E(\lambda_0)=1/(1-\lambda_0),
\]
because $\exp(N_E\log_p\lambda_0)$ has determinant $1$.  So $\trdeg_{\Qbar}\Qbar(A)\le
\trdeg_{\Qbar}\Qbar(A_E)\le3$.  For $k\supset\Qbar$, $\trdeg_kk(A)\le\trdeg_{\Qbar}\Qbar(A)$.
\end{proof}

\section{Frobenius and the Hodge filtration on ordinary discs of Calabi--Yau type}
\label{sec:81}

This section concerns variations of Hodge structure of rank four with Hodge numbers
$(1,1,1,1)$, of the kind carried by the third cohomology of a one-parameter family of
Calabi--Yau threefolds, on a residue disc of ordinary reduction.  The results are first
proved for an axiomatic datum (\S\S\ref{sec:81.2}--\ref{sec:81.5}): the period
map has a normal form in the slope frame of the Frobenius (Theorem~\ref{thm:81.3}); the
points at which a given endomorphism that is diagonal in that frame preserves the Hodge
filtration are determined (Theorem~\ref{thm:81.5}, Proposition~\ref{prop:81.6}); and the
period functions for which some Frobenius lift of the disc preserves the Hodge filtration are
determined (Theorem~\ref{thm:81.7}, Corollary~\ref{cor:81.8}).  In \S\ref{sec:81.6} these
are applied to families defined over a number field: to points at which the cohomology splits
under an algebraic correspondence (Proposition~\ref{prop:81.13}), to the consequences, at an algebraic point, of the
genericity of the Frobenius matrix in a de~Rham frame (Theorem~\ref{thm:81.14},
Corollary~\ref{cor:81.15}), and to the invariant part of the Dwork pencil of
Part~\ref{part:XIII} (Corollary~\ref{cor:81.17}).  In
\S\S\ref{sec:81.8}--\ref{sec:81.15} we work on the base of the quintic family,
viewed as an orbifold with two cusps and one cone point of order $5$: the only irreducible
algebraic correspondence on it that respects the period map is the diagonal
(Theorem~\ref{thm:81.19}), and consequently certain power series built from the periods at
the Fermat point and from the mirror map at the point of maximally unipotent monodromy are
transcendental (Corollary~\ref{cor:81.46}, Theorem~\ref{thm:81.47}); and, by Dwork's
theorem on the convergence of solutions on good residue discs (Theorem~\ref{thm:81.41}), no
Frobenius lift of a good residue disc that multiplies a ratio of solutions, or of Wronskians, by a
constant is algebraic (Theorem~\ref{thm:81.44}, Corollary~\ref{cor:81.45}).

\subsection{Notation for this section}
\label{sec:81.1}

The following notation is local to this section; in particular $\sigma$, $A$, $B$, $C$, $b$,
$c$, $P$, $\psi$ have the meanings given in this section.  The prime $p$ is odd.  We write
$\kappa=\Fpbar$, $W=W(\kappa)$, $K_0=W[1/p]$, and $\sigma$ for the Frobenius automorphism of
$K_0$; its fixed field is $\Qp$.  The field $\Cp$ contains $K_0$, and $v$ is its valuation with
$v(p)=1$.  The open unit disc over $K_0$ is written $\mathbb D$, with coordinate $x$; its points
are the $t\in\mathbb D(\Cp)$, $x(t)\in\Cp$ with $\lvert x(t)\rvert<1$, and its \emph{$W$-points}
are those with $x(t)\in pW$.  We write $\cO(\mathbb D)$ for the ring of power series in $x$ with
coefficients in $K_0$ that converge on $\mathbb D(\Cp)$, and ${}'$ for $d/dx$.  As in the rest of
the paper, $k_0=\Qbar$ with its fixed embeddings $k_0\hookrightarrow\C$ and
$k_0\hookrightarrow\Cp$.

\subsection{Ordinary period data}
\label{sec:81.2}

\begin{definition}\label{def:81.1}
An \emph{ordinary period datum of rank four} on $\mathbb D$ consists of:
\begin{enumerate}[label=\textup{(\alph*)}]
\item a $4$-dimensional $K_0$-vector space $H_0$ with a $\sigma$-semilinear bijection $F_0$ and
  a nondegenerate alternating $K_0$-bilinear form $\langle\ ,\ \rangle$ such that
  $\langle F_0x,F_0y\rangle=p^3\,\sigma\langle x,y\rangle$, the slopes of $F_0$ being
  $0,1,2,3$, each with multiplicity one;
\item a flag of analytic sub-bundles $\mathrm{Fil}^3\subset\mathrm{Fil}^2\subset\mathrm{Fil}^1$
  of $H_0\otimes_{K_0}\cO_{\mathbb D}$, of ranks $1,2,3$, with fibres
  $\mathrm{Fil}^i_t\subset H_0\otimes\Cp$ at the points $t$ of $\mathbb D$, such that
  \begin{itemize}
  \item[\textup{(Lag)}] $\mathrm{Fil}^2$ is Lagrangian and
    $\mathrm{Fil}^1=(\mathrm{Fil}^3)^\perp$;
  \item[\textup{(Tr)}] $d(\mathrm{Fil}^i)\subset\mathrm{Fil}^{i-1}\otimes\Omega^1_{\mathbb D}$ for
    $i=2,3$, where $d$ is the trivial connection on $H_0\otimes\cO_{\mathbb D}$;
  \item[\textup{(Ord)}] $\mathrm{Fil}^i_t\oplus(U_{i-1}\otimes\Cp)=H_0\otimes\Cp$ for every
    point $t$ of $\mathbb D$ and $i=1,2,3$, where $U_j\subset H_0$ is the sum of the slope parts
    of slope $\le j$;
  \item[\textup{(Kod)}] the map $\mathrm{Fil}^3\to(\mathrm{Fil}^2/\mathrm{Fil}^3)
    \otimes\Omega^1_{\mathbb D}$ induced by $d$ vanishes at no point of $\mathbb D$.
  \end{itemize}
\end{enumerate}
\end{definition}

The slopes in (a) are those of the Dieudonn\'e--Manin decomposition of the $F$-isocrystal
$(H_0,F_0)$ over the algebraically closed field $\kappa$ \cite[\S1.3, p.~120]{Kat79}: $H_0$ is
the direct sum of four $F_0$-stable lines $S_0,\dots,S_3$, and $F_0e=\lambda e$ with
$v(\lambda)=i$ for a generator $e$ of $S_i$.

\begin{lemma}\label{lem:81.2}
In the situation of Definition~\ref{def:81.1}\textup{(a)} there is a basis
$s_0,s_1,s_2,s_3$ of $H_0$ with
\[
  F_0s_i=p^is_i,\qquad \langle s_3,s_0\rangle=1=\langle s_2,s_1\rangle,\qquad
  \langle s_i,s_j\rangle=0\quad(i+j\ne3).
\]
Each $s_i$ with $F_0s_i=p^is_i$ is unique up to a factor in $\Qp^\times$.
\end{lemma}

\begin{proof}
Let $e_i$ generate $S_i$; then $F_0e_i=u\,p^ie_i$ with $u\in W^\times$.  There is $c\in
W^\times$ with $\sigma(c)/c=u^{-1}$: modulo $p$ this is the equation $\bar c^{\,p-1}=\bar
u^{-1}$ in $\kappa$, and each further step of the successive approximation solves an equation
$y^p-\bar u^{-1}y=r$ in $\kappa$; both are solvable because $\kappa$ is algebraically closed.
Then $s_i=ce_i$ satisfies $F_0s_i=\sigma(c)up^ie_i=p^is_i$.  If also
$F_0(\lambda s_i)=p^i\lambda s_i$, then $\sigma(\lambda)=\lambda$, so $\lambda\in\Qp$.  Put
$e_{ij}=\langle s_i,s_j\rangle$.  Then
$p^{i+j}e_{ij}=\langle F_0s_i,F_0s_j\rangle=p^3\sigma(e_{ij})$; comparing valuations,
$e_{ij}=0$ unless $i+j=3$, and then $\sigma(e_{ij})=e_{ij}$, so $e_{ij}\in\Qp$.  The form is
nondegenerate, so $e_{30}\ne0\ne e_{21}$.  Replacing $s_0$ by $s_0/e_{30}$ and $s_1$ by
$s_1/e_{21}$ gives the normalization.
\end{proof}

We fix such a basis (the \emph{slope frame}) for the rest of the section.  Then
$S_i=K_0s_i$, $U_j=\Span(s_0,\dots,s_j)$, and we write $\mathrm{pr}_i$ for the projector of
$H_0\otimes\Cp$ onto $S_i\otimes\Cp$ along the other three lines, and
$e=\mathrm{pr}_3+\mathrm{pr}_0$.  By Lemma~\ref{lem:81.2},
\begin{equation}\label{eq:81.1}
  \langle\mathrm{pr}_iu,w\rangle=\langle u,\mathrm{pr}_{3-i}w\rangle\qquad(u,w\in
  H_0\otimes\Cp,\ 0\le i\le3).
\end{equation}

An endomorphism $m$ of $H_0\otimes\Cp$ is \emph{Hodge at $t$} if
$m(\mathrm{Fil}^i_t)\subset\mathrm{Fil}^i_t$ for $i=1,2,3$.

\subsection{The normal form of the period map}
\label{sec:81.3}

\begin{theorem}\label{thm:81.3}
Let an ordinary period datum of rank four be given on $\mathbb D$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are unique $A,B,C\in\cO(\mathbb D)$ such that $\mathrm{Fil}^3_t=\Cp\cdot\omega(t)$
  for every point $t$, where $\omega=s_3+A\,s_2+B\,s_1+C\,s_0$.
\item $C'=B\,A'-A\,B'$.
\item $A'$ vanishes at no point of $\mathbb D$.
\item $\mathrm{Fil}^2=\Span(\omega,\omega_A)$, where
  \[
    \omega_A=\omega'/A'=s_2+b\,s_1+c\,s_0,\qquad b=B'/A',\qquad c=C'/A'=B-A\,b,
  \]
  and $\mathrm{Fil}^1=\omega^\perp=\Span(\omega,\omega_A,s_1-A\,s_0)$.
\item $(U_1\otimes\Cp)\cap\mathrm{Fil}^1_t$ is the line spanned by $s_1-A(t)\,s_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By (Ord) with $i=3$, $\mathrm{Fil}^3_t\oplus(U_2\otimes\Cp)=H_0\otimes\Cp$, so
$\mathrm{Fil}^3_t$ has exactly one generator whose $s_3$-coefficient is $1$.  The line
sub-bundle $\mathrm{Fil}^3$ has an analytic generator locally on $\mathbb D$; its
$s_3$-coefficient vanishes nowhere, and dividing by it gives a local generator of the form
$\omega$.  By the uniqueness just noted these local generators agree on overlaps, so their
coefficients are global functions $A,B,C\in\cO(\mathbb D)$.

(b) By (Tr), $\omega'\in\mathrm{Fil}^2$, and $\mathrm{Fil}^2$ is isotropic by (Lag), so
$\langle\omega,\omega'\rangle=0$.  Since $\omega'=A's_2+B's_1+C's_0$ and the only nonzero
pairings in the slope frame are $\langle s_3,s_0\rangle=1=\langle s_2,s_1\rangle$ and their
negatives,
\[
  \langle\omega,\omega'\rangle=C'\langle s_3,s_0\rangle+AB'\langle s_2,s_1\rangle
  +BA'\langle s_1,s_2\rangle=C'+AB'-BA' .
\]

(c) Suppose $A'(t)=0$.  Then $\omega'(t)=B'(t)s_1+C'(t)s_0$ lies in
$(U_1\otimes\Cp)\cap\mathrm{Fil}^2_t$, which is $0$ by (Ord) with $i=2$.  So $\omega'(t)=0\in
\mathrm{Fil}^3_t$, and the map of (Kod) vanishes at $t$, a contradiction.

(d) By (c), $\omega'(t)$ has $s_2$-coefficient $A'(t)\ne0$ and $s_3$-coefficient $0$, so
$\omega(t)$ and $\omega'(t)$ are independent; both lie in the $2$-dimensional
$\mathrm{Fil}^2_t$ (by (Tr)), so they span it.  Dividing $\omega'$ by $A'$ gives $\omega_A$,
and $c=C'/A'=B-Ab$ by (b).  By (Lag), $\mathrm{Fil}^1=(\mathrm{Fil}^3)^\perp=\omega^\perp$.
The vectors $\omega$ (alternating form), $\omega_A$ (by (b)) and $s_1-As_0$ (since
$\langle\omega,s_1+ys_0\rangle=\langle s_3,ys_0\rangle+\langle As_2,s_1\rangle=y+A$) are
orthogonal to $\omega$; their coefficient matrix on $s_3,s_2,s_1$ is unitriangular, so they
span the $3$-dimensional space $\omega^\perp$.

(e) By (Ord) with $i=1$, $(U_1\otimes\Cp)\cap\mathrm{Fil}^1_t$ has dimension $1$, and by (d)
it contains $s_1-A(t)s_0$.
\end{proof}

The normal form is contained, in other notation, in Stienstra's study of ordinary Calabi--Yau
threefold crystals \cite[Theorem~2.2 and (2.16)--(2.19)]{Sti03} (for $p>3$; there the pairing
has the opposite sign on $\langle s_2,s_1\rangle$, which changes the sign in~(b)), where the
canonical coordinates of~\textup{(CC)} below also appear \cite[Theorem~2.4]{Sti03}; the proof
above is included because the later arguments use the functions $A$, $B$, $C$, $b$ and $c$ in
exactly this form.

Throughout we keep the letters $A,B,C,b,c,\omega,\omega_A$ of Theorem~\ref{thm:81.3}.
In the statements that use it, we assume the following hypothesis on the function $A$:
\begin{itemize}
\item[\textup{(CC)}] $A=\log q$ for some $q\in1+(p,x)W[[x]]$ such that $q-1$ is a formal
  parameter of $W[[x]]$, that is, $W[[x]]=W[[q-1]]$.
\end{itemize}

\begin{remark}\label{rem:81.4}
A point $t$ of $\mathbb D$ with $A(t)=0$ is called a \emph{canonical point}.  Assume (CC).
Since $W[[x]]=W[[q-1]]$, the $W$-points of $\mathbb D$ correspond bijectively to the values
$q(t)-1\in pW$; let $t_{\mathrm{can}}$ be the $W$-point with $q(t_{\mathrm{can}})=1$.  For a
$W$-point $t$, $q(t)=1+y$ with $y\in pW$, and $A(t)=\sum_{n\ge1}(-1)^{n-1}y^n/n$.  For
$n\ge2$, $v(y^n/n)-v(y)\ge(n-1)-v(n)>0$, because $p$ is odd and $p^{v(n)}\le n$; so
$v(A(t))=v(y)$ when $y\ne0$, and $A(t)=0$ if and only if $q(t)=1$.  Thus
$t_{\mathrm{can}}$ is the only canonical point that is a $W$-point.
\end{remark}

\subsection{Endomorphisms of the slope decomposition that preserve the Hodge filtration}
\label{sec:81.4}

\begin{theorem}\label{thm:81.5}
Let an ordinary period datum of rank four be given on $\mathbb D$, let $t$ be a point of
$\mathbb D$, and let $m=\sum_{i=0}^3m_i\,\mathrm{pr}_i$ with $m_i\in\Cp$.  Then $m$ is Hodge at
$t$ if and only if, for each row of the following table whose left entry is nonzero at $t$, the
condition on the right holds:
\[
\begin{array}{ll}
\toprule
\text{nonzero at }t & \text{condition}\\
\midrule
A & m_2=m_3\ \text{and}\ m_1=m_0\\
B & m_1=m_3\ \text{and}\ m_2=m_0\\
C & m_0=m_3\\
b & m_1=m_2\\
c=B-Ab & m_0=m_2\\
\bottomrule
\end{array}
\]
In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every $\mathrm{pr}_i$ is Hodge at $t$ if and only if $A(t)=B(t)=C(t)=b(t)=0$; such a
  point is called a \emph{$p$-adic CM point};
\item $e=\mathrm{pr}_3+\mathrm{pr}_0$ is Hodge at $t$ if and only if $A(t)=B(t)=0$; such a
  point is called a \emph{$p$-adic attractor point};
\item $\mathrm{pr}_1$ maps $(U_1\otimes\Cp)\cap\mathrm{Fil}^1_t$ into itself if and only if
  $A(t)=0$;
\item the algebra of the $m$ as above that are Hodge at $t$ is $\Cp\cdot1$ unless the set of
  those among $A,B,C,b,c$ that are nonzero at $t$ is one of
  \[
    \varnothing,\quad\{A\},\quad\{B,c\},\quad\{C\},\quad\{b\},\quad\{C,b\}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
The endomorphism $m$ acts on $s_i$ by $m_i$.  We use Theorem~\ref{thm:81.3}(a), (d).

\emph{Step 1: $\mathrm{Fil}^3$.}  $m\,\mathrm{Fil}^3_t\subset\mathrm{Fil}^3_t$ if and only if
$m\omega(t)\in\Cp\,\omega(t)$.  Since $m\omega=m_3s_3+m_2As_2+m_1Bs_1+m_0Cs_0$ and the
$s_3$-coefficient of $\omega$ is $1$, this holds if and only if $m\omega(t)=m_3\omega(t)$, that
is, $(m_2-m_3)A(t)=(m_1-m_3)B(t)=(m_0-m_3)C(t)=0$.

\emph{Step 2: $\mathrm{Fil}^2$, given Step 1.}  Then $m\omega(t)\in\mathrm{Fil}^2_t$, so
$m\,\mathrm{Fil}^2_t\subset\mathrm{Fil}^2_t$ if and only if $m\omega_A(t)\in
\Span(\omega(t),\omega_A(t))$.  The vector $m\omega_A=m_2s_2+m_1bs_1+m_0cs_0$ has
$s_3$-coefficient $0$ and $s_2$-coefficient $m_2$, so this holds if and only if
$m\omega_A(t)=m_2\omega_A(t)$, that is, $(m_1-m_2)b(t)=(m_0-m_2)c(t)=0$.

\emph{Step 3: $\mathrm{Fil}^1$.}  By \eqref{eq:81.1} the adjoint of $m$ for
$\langle\ ,\ \rangle$ is $m^*=\sum_im_{3-i}\mathrm{pr}_i$.  Since
$\mathrm{Fil}^1_t=\omega(t)^\perp$ (Theorem~\ref{thm:81.3}(d)), $m$ preserves
$\mathrm{Fil}^1_t$ if and only if $m^*$ preserves $\Cp\,\omega(t)$: if $mW\subset W$ then
$\langle u,m^*w\rangle=\langle mu,w\rangle=0$ for $u\in W$, $w\in W^\perp$, and conversely
since $m^{**}=m$.  By Step~1 applied to $m^*$, this holds if and only if
$(m_1-m_0)A(t)=(m_2-m_0)B(t)=(m_3-m_0)C(t)=0$.

Collecting the conditions of the three steps for each function gives the table.

(i) If $A,B,C,b,c$ all vanish at $t$, the table imposes nothing and every $m$ is Hodge.  If one
of them is nonzero at $t$, the row of that function fails for some $\mathrm{pr}_i$: for $A$ or
$B$ take $\mathrm{pr}_3$; for $C$ take $\mathrm{pr}_0$; for $b$ take $\mathrm{pr}_1$; for $c$
take $\mathrm{pr}_0$.  Since $c=B-Ab$, the vanishing of $A,B,C,b$ at $t$ implies that of $c$.

(ii) For $m=e$, $(m_0,m_1,m_2,m_3)=(1,0,0,1)$: the rows of $C$ and $b$ hold, the rows of $A$,
$B$ and $c$ fail.  So $e$ is Hodge at $t$ if and only if $A$, $B$, $c$ vanish at $t$, and $c=B-Ab$
vanishes when $A$ and $B$ do.

(iii) By Theorem~\ref{thm:81.3}(e) the line is spanned by $s_1-A(t)s_0$, and
$\mathrm{pr}_1(s_1-A(t)s_0)=s_1$ lies on it if and only if $A(t)=0$.

(iv) The conditions of the table are equalities $m_i=m_j$.  Let $\Gamma_t$ be the graph on
$\{0,1,2,3\}$ whose edges are the equalities imposed by the functions nonzero at $t$; then the
Hodge $m$ are those constant on the connected components of $\Gamma_t$, and they are the scalars
if and only if $\Gamma_t$ is connected.  The edges are: $A$: $\{2,3\},\{0,1\}$; $B$:
$\{1,3\},\{0,2\}$; $C$: $\{0,3\}$; $b$: $\{1,2\}$; $c$: $\{0,2\}$.  If $A(t)\ne0$, adding to
the two edges of $A$ the edges of any one of $B$, $C$, $b$, $c$ connects the graph, so
$\Gamma_t$ is disconnected only for the set $\{A\}$; if $A(t)\ne0$ and $B(t)=b(t)=0$ then
$c(t)=0$, so $\{A\}$ occurs.  If $A(t)=0$ then $c(t)=B(t)$, so $B$ and $c$ are nonzero together;
the edges of $B$ and $c$ are $\{1,3\},\{0,2\}$, and adding an edge of $C$ or of $b$ connects the
graph.  So for $A(t)=0$ the disconnected cases are $\varnothing$, $\{B,c\}$, $\{C\}$, $\{b\}$
and $\{C,b\}$ (the graph with edges $\{0,3\},\{1,2\}$).  This is the list.
\end{proof}

The proof uses that the coefficients $m_i$ are attached to four distinct lines $S_i$; in the
geometric situation of \S\ref{sec:81.6} the projectors $\mathrm{pr}_i$ are polynomials in
the Frobenius endomorphism with algebraic coefficients (Lemma~\ref{lem:81.10}).

The following proposition makes precise what the Hodge condition sees modulo $p^2$ at a
$W$-point.  Put $M=\bigoplus_iWs_i$.  For a $W$-point $t$ the subspaces $\mathrm{Fil}^i_t$ are
defined over $K_0$, and we write $\mathrm{Fil}^i_t\cap M$ for their intersections with $M$; the
map $F_0$ below is applied once, as the $\sigma$-semilinear map
$\sum_ia_is_i\mapsto\sum_ip^i\sigma(a_i)s_i$.

\begin{proposition}\label{prop:81.6}
Let an ordinary period datum of rank four be given on $\mathbb D$, assume \textup{(CC)}, and let
$t$ be a $W$-point with $B(t),C(t),b(t)\in W$ at which the filtered module is strongly
divisible: $F_0(\mathrm{Fil}^i_t\cap M)\subset p^iM$ for $i=1,2,3$.  Then
\[
  F_0(\mathrm{Fil}^i_t\cap M)\subset\mathrm{Fil}^i_t+p^2M\qquad(i=1,2,3)
\]
if and only if $A(t)\equiv0\pmod{p^2}$.  In particular this condition fixes $t$ modulo $p^2$ as
the point $t_{\mathrm{can}}$ of Remark~\ref{rem:81.4}, and, beyond strong divisibility, it
places no condition on $B(t)$, $C(t)$ or $b(t)$.
\end{proposition}

Here the condition is the undivided one, $F_0(\mathrm{Fil}^i_t\cap M)\subset
\mathrm{Fil}^i_t+p^2M$, and not its analogue for the divided maps $p^{-i}F_0$.  Compare
\cite[Theorem~1.3.1]{AZ21}: the canonical lifting modulo $p^2$ of Achinger and Zdanowicz has the
property that the crystalline Frobenius preserves the first step of the Hodge filtration of
$H^d_\dR$, and for $p>2$, under further hypotheses, it is the only lifting with this property
\cite[Theorem~5.7.1]{AZ21} (numbering of arXiv:1807.11295v2).

\begin{proof}
Write $A,B,C,b,c$ for the values at $t$.  By (CC), $q(t)\in1+pW$ and $A=\log q(t)\in pW$
(Remark~\ref{rem:81.4}); with $B,b\in W$ also $c=B-Ab\in W$.  So
$\omega,\omega_A\in M$, and since $\omega,\omega_A,s_1-As_0,s_0$ are unitriangular in the
frame, $\mathrm{Fil}^3_t\cap M=W\omega$, $\mathrm{Fil}^2_t\cap M=W\omega+W\omega_A$,
$\mathrm{Fil}^1_t\cap M=W\omega+W\omega_A+W(s_1-As_0)$ and
$(\mathrm{Fil}^1_t\cap M)\oplus Ws_0=M$.  Now
\[
  F_0\omega=p^3s_3+p^2\sigma(A)s_2+p\sigma(B)s_1+\sigma(C)s_0,\qquad
  F_0\omega_A=p^2s_2+p\sigma(b)s_1+\sigma(c)s_0 .
\]
Strong divisibility for $i=3$ and $i=2$ gives $F_0\omega\in p^3M$ and $F_0\omega_A\in p^2M$;
so $F_0$ maps $\mathrm{Fil}^3_t\cap M$ and $\mathrm{Fil}^2_t\cap M$ into $p^2M$, and the
condition holds for $i=2,3$ and for the generators $\omega,\omega_A$ of $\mathrm{Fil}^1_t\cap
M$.  For the third generator,
\[
  F_0(s_1-As_0)=ps_1-\sigma(A)s_0=p(s_1-As_0)+(pA-\sigma(A))s_0 ,
\]
and $p(s_1-As_0)\in\mathrm{Fil}^1_t$.  A vector $\lambda s_0$ ($\lambda\in K_0$) lies in
$\mathrm{Fil}^1_t+p^2M$ if and only if $\lambda\in p^2W$: writing an element of $p^2M$ as
$p^2(u+\mu s_0)$ with $u\in\mathrm{Fil}^1_t\cap M$, $\mu\in W$, the equation $\lambda
s_0=f+p^2u+p^2\mu s_0$ with $f\in\mathrm{Fil}^1_t$ forces $(\lambda-p^2\mu)s_0\in
\mathrm{Fil}^1_t$, hence $\lambda=p^2\mu$ by (Ord).  So the condition for $i=1$ holds if and only
if $pA-\sigma(A)\in p^2W$; since $pA\in p^2W$, this means $\sigma(A)\in p^2W$, that is,
$A\in p^2W$.  The last sentence follows from Remark~\ref{rem:81.4}: $A(t)=\log q(t)$
and $v(A(t))=v(q(t)-1)$, so $A(t)\in p^2W$ if and only if $q(t)\equiv q(t_{\mathrm{can}})
\pmod{p^2}$.  Since $q-1$ is a formal parameter of $W[[x]]$, the map $\tau\mapsto q(\tau)-1$ is
an isometry of $pW$; so $q(t)\equiv1\pmod{p^2}$ if and only if $x(t)\equiv
x(t_{\mathrm{can}})\pmod{p^2}$.
\end{proof}

\subsection{Frobenius lifts of the disc}
\label{sec:81.5}

A \emph{Frobenius lift} of $\mathbb D$ is a $\sigma$-semilinear ring endomorphism $\varphi$ of
$W[[x]]$ with $\varphi(x)\equiv x^p\pmod p$.  Write $\varphi(x)=x^p+p\,g(x)$ with $g\in
W[[x]]$.  For $f\in\cO(\mathbb D)$ put $\varphi f=f^\sigma(\varphi(x))$, where $f^\sigma$ is
obtained by applying $\sigma$ to the coefficients; this lies in $\cO(\mathbb D)$ because
$\lvert\varphi(x)(t)\rvert<1$ for every point $t$, and it extends $\varphi$.  For a $W$-point
$t$ let $\tilde\varphi(t)$ be the $W$-point with
$x(\tilde\varphi(t))=\sigma^{-1}\bigl(x(t)^p+p\,g(x(t))\bigr)$; then
\begin{equation}\label{eq:81.2}
  f(\tilde\varphi(t))=\sigma^{-1}\bigl((\varphi f)(t)\bigr)\qquad(f\in\cO(\mathbb D)).
\end{equation}
For a $W$-point $t$ the spaces $\mathrm{Fil}^i_t$ are $K_0$-subspaces of $H_0$, and so are
their images under the $\sigma$-semilinear map $F_0$.  We say that $\varphi$ \emph{preserves the
Hodge filtration} if
\[
  F_0\bigl(\mathrm{Fil}^i_{\tilde\varphi(t)}\bigr)\subset\mathrm{Fil}^i_t\qquad
  \text{for every $W$-point $t$ and $i=1,2,3$.}
\]

\begin{theorem}\label{thm:81.7}
Let an ordinary period datum of rank four be given on $\mathbb D$, and let $\varphi$ be a
Frobenius lift of $\mathbb D$.  Then $\varphi$ preserves the Hodge filtration if and only if
\[
  \varphi(A)=pA,\qquad B=\beta A^2,\qquad C=-\beta A^3/3\qquad\text{for some }\beta\in\Qp .
\]
In that case the map $\tilde\varphi$ has a unique fixed $W$-point $t^*$, which is a $p$-adic CM
point \textup{(}$A=B=C=b=0$ at $t^*$\textup{)}, and:
\begin{itemize}
\item if $\beta\ne0$, then $\omega=\exp(A\cdot N)\,s_3$, where $N\in\fsp(H_0)$ is the regular
  nilpotent endomorphism with $Ns_3=s_2$, $Ns_2=2\beta s_1$, $Ns_1=-s_0$, $Ns_0=0$; so the
  period curve $t\mapsto\Cp\,\omega(t)$ lies on the orbit of the line $\Cp s_3$ under a
  one-parameter unipotent subgroup of $\Sp(H_0)$;
\item if $\beta=0$, then $\omega=s_3+As_2$, and $\omega$ and all its derivatives lie in
  $(S_3\oplus S_2)\otimes\cO(\mathbb D)$.
\end{itemize}
\end{theorem}

\begin{proof}
\emph{The ``only if'' direction.}  Let $t$ be a $W$-point.  By \eqref{eq:81.2},
$\sigma(f(\tilde\varphi(t)))=(\varphi f)(t)$, so
\[
  F_0\,\omega(\tilde\varphi(t))=p^3s_3+p^2(\varphi A)(t)\,s_2+p\,(\varphi B)(t)\,s_1
  +(\varphi C)(t)\,s_0 .
\]
This vector lies in $\mathrm{Fil}^3_t=K_0\,\omega(t)$ and has $s_3$-coefficient $p^3$, so it
equals $p^3\omega(t)$:
\[
  (\varphi A)(t)=pA(t),\qquad(\varphi B)(t)=p^2B(t),\qquad(\varphi C)(t)=p^3C(t).
\]
These hold at every $W$-point.  The $W$-points are infinite in number and lie in the closed disc
$\lvert x\rvert\le\lvert p\rvert$, on which a nonzero element of $\cO(\mathbb D)$ has only finitely
many zeros (write $f(px)=\sum_na_np^nx^n$; since $f$ converges on the open unit disc,
$|a_np^n|\to0$, so $\max_n|a_np^n|$ is attained, at a largest index $N$, and by Strassmann's
argument $f(px)$ has at most $N$ zeros on $\lvert x\rvert\le1$); so $\varphi A=pA$,
$\varphi B=p^2B$ and $\varphi C=p^3C$ in $\cO(\mathbb D)$.
Likewise $F_0\,\omega_A(\tilde\varphi(t))=p^2s_2+p\,(\varphi b)(t)\,s_1+(\varphi c)(t)\,s_0$
lies in $\mathrm{Fil}^2_t=\Span(\omega(t),\omega_A(t))$ and has $s_3$-coefficient $0$, so it is
$p^2\omega_A(t)$, and $\varphi b=p\,b$.

\emph{The fixed point.}  In the coordinate $x$, $\tilde\varphi$ is
$\tau\mapsto\sigma^{-1}(\tau^p+p\,g(\tau))$ on $pW$.  For $\tau,\tau'\in pW$,
$\tau^p-\tau'^p=(\tau-\tau')\sum_{j=0}^{p-1}\tau^j\tau'^{p-1-j}\in p^{p-1}(\tau-\tau')W$ and
$p(g(\tau)-g(\tau'))\in p(\tau-\tau')W$; and $\sigma^{-1}$ preserves valuations.  So
$\tilde\varphi$ contracts $pW$ by the factor $\lvert p\rvert$, and since $pW$ is complete it has
a unique fixed point $t^*$.  At $t^*$, $\sigma(A(t^*))=(\varphi A)(t^*)=pA(t^*)$, so
$\lvert A(t^*)\rvert=\lvert p\rvert\,\lvert A(t^*)\rvert$ and $A(t^*)=0$; in the same way
$B(t^*)=C(t^*)=b(t^*)=0$.

\emph{The expansion at $t^*$.}  Since $A(t^*)=0$ and $A'(t^*)\ne0$
(Theorem~\ref{thm:81.3}(c)), the completion of $\cO(\mathbb D)$ at $t^*$ is $K_0[[A]]$, and
$B=G(A)$ there with $G=\sum_{n\ge0}g_ny^n\in K_0[[y]]$.  By \eqref{eq:81.2} and
$\tilde\varphi(t^*)=t^*$, $(\varphi f)(t^*)=\sigma(f(t^*))$; so $\varphi$ maps the ideal of
$t^*$ into itself, extends continuously to $K_0[[A]]$, and $\varphi(G(A))=G^\sigma(\varphi
A)=G^\sigma(pA)$.  From $\varphi B=p^2B$ we get $G^\sigma(pA)=p^2G(A)$, that is,
\begin{equation}\label{eq:81.3}
  \sigma(g_n)\,p^n=p^2g_n\qquad(n\ge0).
\end{equation}
If $g_n\ne0$, comparing valuations in \eqref{eq:81.3} gives $n=2$.  Then $\sigma(g_2)=g_2$,
so $\beta:=g_2\in\Qp$ and $B=\beta A^2$ near $t^*$, hence on $\mathbb D$, because an element of
$\cO(\mathbb D)$ that vanishes near one point is zero.  By Theorem~\ref{thm:81.3}(b),
$C'=\beta A^2A'-A\cdot2\beta AA'=-\beta A^2A'$, so $C=-\beta A^3/3+\gamma$ with $\gamma\in K_0$,
and $\gamma=C(t^*)=0$.

\emph{The ``if'' direction.}  Let $t$ be a $W$-point and $a=A(t)$.  Since $\beta$ is fixed by
$\sigma$, \eqref{eq:81.2} gives $\sigma(A(\tilde\varphi t))=pa$,
$\sigma(B(\tilde\varphi t))=\beta p^2a^2$ and $\sigma(C(\tilde\varphi t))=-\beta p^3a^3/3$, so
\[
  F_0\,\omega(\tilde\varphi t)=p^3s_3+p^3as_2+p^3\beta a^2s_1-p^3\beta a^3s_0/3=p^3\omega(t).
\]
Here $b=B'/A'=2\beta A$ and $c=B-Ab=-\beta A^2$, so $\sigma(b(\tilde\varphi t))=2\beta pa$,
$\sigma(c(\tilde\varphi t))=-\beta p^2a^2$, and
\[
  F_0\,\omega_A(\tilde\varphi t)=p^2s_2+2\beta p^2as_1-\beta p^2a^2s_0=p^2\omega_A(t).
\]
So $F_0$ maps $\mathrm{Fil}^3_{\tilde\varphi t}$ and $\mathrm{Fil}^2_{\tilde\varphi t}$ into
$\mathrm{Fil}^3_t$ and $\mathrm{Fil}^2_t$.  For $u\in\mathrm{Fil}^1_{\tilde\varphi
t}=\omega(\tilde\varphi t)^\perp$,
\[
  \langle F_0u,p^3\omega(t)\rangle=\langle F_0u,F_0\,\omega(\tilde\varphi t)\rangle
  =p^3\sigma\langle u,\omega(\tilde\varphi t)\rangle=0,
\]
so $F_0u\in\omega(t)^\perp=\mathrm{Fil}^1_t$.

\emph{The two shapes.}  If $\beta\ne0$: $N^2s_3=2\beta s_1$, $N^3s_3=-2\beta s_0\ne0$, so $N$ is
regular nilpotent, and
$\exp(AN)s_3=s_3+As_2+\tfrac{A^2}{2}\cdot2\beta s_1+\tfrac{A^3}{6}\cdot(-2\beta)s_0=\omega$.
The endomorphism $N$ lies in $\fsp(H_0)$: the condition $\langle Nu,w\rangle+\langle
u,Nw\rangle=0$ need only be checked on pairs of basis vectors $s_i,s_j$ with $i+j=4$ (for other
pairs both terms vanish), and $\langle Ns_3,s_1\rangle+\langle s_3,Ns_1\rangle=1-1=0$,
$\langle Ns_2,s_2\rangle+\langle s_2,Ns_2\rangle=0$.  So $\exp(AN)\in\Sp(H_0)$.  If $\beta=0$:
$\omega=s_3+As_2$ and $\omega^{(j)}=A^{(j)}s_2$ for $j\ge1$.
\end{proof}

\begin{corollary}\label{cor:81.8}
Let an ordinary period datum of rank four be given on $\mathbb D$, with period vector $\omega$.
Let $L$ be a linear differential operator of order $4$ with coefficients in $k_0(x)$, and
suppose that there is a power series $f$ in $x$ with coefficients in $\Cp$, convergent and
nowhere zero on $\mathbb D(\Cp)$, such that the functions $\ell(f\omega)$,
$\ell\in\Hom_{K_0}(H_0,\Cp)$, form the local solution space of $L$ on $\mathbb D$: they are
solutions of $L$, and they span its space of solutions at a point of $\mathbb D$ that is not a
singular point of $L$.  If the
differential Galois group of $L$ over $\Cp(x)$ has dimension at least $5$, then no Frobenius
lift of $\mathbb D$ preserves the Hodge filtration.
\end{corollary}

\begin{proof}
Suppose that $\varphi$ does.  Let $V$ be the $\Cp$-span of the functions $\ell(f\omega)$; it is
the solution space of $L$ at the chosen point $t_1$, so $\dim V=4$, and the surjection
$\ell\mapsto\ell(f\omega)$ from the $4$-dimensional space $\Hom(H_0,\Cp)$ onto $V$ is
injective.  By Theorem~\ref{thm:81.7}, $\omega=s_3+As_2+\beta A^2s_1-\tfrac\beta3A^3s_0$,
so $\ell(f\omega)=f\bigl(\ell(s_3)+A\ell(s_2)+\beta A^2\ell(s_1)-\tfrac\beta3A^3\ell(s_0)\bigr)$.
If $\beta=0$ these functions span at most a $2$-dimensional space, which is impossible; so
$\beta\ne0$, and $V$ has the basis
\[
  y_1=f,\qquad y_2=fA,\qquad y_3=fA^2,\qquad y_4=fA^3 .
\]

Let $\mathcal M=\Cp((x-x(t_1)))$, a differential field with field of constants $\Cp$ that
contains $\Cp(x)$ and the expansions at $t_1$ of the elements of $V$, and let
$P=\Cp(x)\langle V\rangle\subset\mathcal M$ be the differential subfield generated by $V$.
Since $V$ is a full solution space of $L$ in $\mathcal M$ and $\mathcal M$ has no new constants,
$P$ is a Picard--Vessiot extension of $\Cp(x)$ for $L$ \cite[p.~11]{Sin07}, and its
differential Galois group $\Gamma$ is a linear algebraic group in $\GL(V)$ over $\Cp$
\cite[Proposition~1.3.6]{Sin07}; $\Gamma$ acts on $P$, and the inclusion $V\subset P$ is
$\Gamma$-equivariant.
Let $I$ be the kernel of the $\Gamma$-equivariant homomorphism of $\Cp$-algebras
$\Sym(V)\to P$.  It is a $\Gamma$-stable prime ideal ($P$ is a field), and it contains
\[
  y_1y_3-y_2^2,\qquad y_2y_4-y_3^2,\qquad y_1y_4-y_2y_3 .
\]
We regard $\Sym(V)$ as the ring of polynomial functions on the dual space $V^\vee$, and let
$Z(I)\subset V^\vee$ be the zero set of $I$; it is an irreducible closed subset, stable under
the contragredient action of $\Gamma$, and contained in the zero set $\hat C$ of the three
quadrics above.

\emph{The set $\hat C$.}  In the coordinates $y_1,\dots,y_4$ of $V^\vee$, $\hat C$ is the set of
points at which the matrix $\left(\begin{smallmatrix}y_1&y_2&y_3\\ y_2&y_3&y_4\end{smallmatrix}
\right)$ has rank at most one, and it is the image of $(u,w)\mapsto(u^3,u^2w,uw^2,w^3)$ from
$\Cp^2$: if $y_1\ne0$, put $s=y_2/y_1$; then $y_3=sy_2=s^2y_1$ and $y_4=sy_3=s^3y_1$, and
$(u,w)=(y_1^{1/3},sy_1^{1/3})$ maps to $y$; if $y_1=0$, then $y_2^2=y_1y_3=0$, $y_3^2=y_2y_4=0$,
and $y=(0,0,0,w^3)$ for some $w$.  So $\hat C$ is irreducible of dimension $2$ (the map has
finite fibres), and $\hat C\smallsetminus\{0\}$ is the cone over the curve
$\mathcal C=\{(u^3:u^2w:uw^2:w^3)\}\subset\mathbf P(V^\vee)$, which the map $(u:w)\mapsto
(u^3:u^2w:uw^2:w^3)$ identifies with $\mathbf P^1$.

\emph{$Z(I)$ spans $V^\vee$, and $\Gamma$ acts faithfully on it.}  A linear form on $V^\vee$
vanishing on $Z(I)$ is an element $y\in V$ lying in the radical of $I$, which is $I$; its image in
$P$ is then $0$, and $V\to P$ is injective, so $y=0$.  So $Z(I)$ spans $V^\vee$.  An element of
$\Gamma$ acting trivially on $Z(I)$ acts trivially on its span $V^\vee$, hence on $V$, and is
$1$.

\emph{Dimension of $Z(I)$.}  If $\dim Z(I)=0$, $Z(I)$ is a point and spans at most a line, which
is impossible.  If $\dim Z(I)=1$, choose $z_1,\dots,z_4\in Z(I)$ forming a basis of $V^\vee$;
the morphism $\Gamma\to Z(I)^4$, $\gamma\mapsto(\gamma z_1,\dots,\gamma z_4)$, is injective, so
$\dim\Gamma\le4\dim Z(I)=4$.  If $\dim Z(I)=2$, then $Z(I)=\hat C$, as $\hat C$ is irreducible of
dimension $2$, and $\Gamma$ lies in the stabilizer $\Sigma$ of $\hat C$ in $\GL(V^\vee)$.  An
element of $\Sigma$ induces an automorphism of $\mathcal C\cong\mathbf P^1$, which is a M\"obius
transformation (it induces a $\Cp$-automorphism of the function field $\Cp(s)$ of $\mathcal C$,
$s=w/u$, so it sends $s$ to a rational function $f$ with $[\Cp(s):\Cp(f)]=1$, that is, of
degree one).  Fix three distinct points $c_1,c_2,c_3$ of
$\mathcal C$ and consider the morphism $\Sigma\to\mathcal C^3$, $g\mapsto(gc_1,gc_2,gc_3)$.
If $g,g'\in\Sigma$ have the same image, then $h=g^{-1}g'$ fixes $c_1,c_2,c_3$, so it acts on
$\mathcal C\cong\mathbf P^1$ as a M\"obius transformation with three fixed points, that is,
trivially; so every nonzero vector of $\hat C$ is an eigenvector of $h$.  The vectors
$(1,s,s^2,s^3)$ for five distinct values of $s$ lie in $\hat C$, and any four of them are
linearly independent (Vandermonde); a linear map with five such eigenvectors is a scalar
(write the fifth as a combination of the other four, with all coefficients nonzero, and compare
eigenvalues).  So the fibres of $\Sigma\to\mathcal C^3$ are cosets of a subgroup of the scalars,
of dimension at most $1$, and $\dim\Gamma\le\dim\Sigma\le3+1=4$.

In every case $\dim\Gamma\le4$, which contradicts the hypothesis.
\end{proof}

\subsection{Families over a number field}
\label{sec:81.6}

\begin{definition}\label{def:81.9}
A \emph{geometric ordinary datum of rank four} consists of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A number field $F\subset k_0$, a smooth geometrically connected curve $S$ over $F$, a smooth
  projective morphism $\pi\colon X\to S$ of relative dimension $3$, and an algebraic cycle $Z_H$
  on $X\times_SX$ with rational coefficients, defined over $F$, whose restriction to each fibre
  acts on the Betti and de~Rham realizations of $H^3(X_s)$, for every point $s$ of $S$, as an
  idempotent $e_H$ of rank four.  For a point $s$ of $S$ we write $H_s=e_HH^3(X_s)$ in each
  realization; its Hodge numbers are $h^{3,0}=h^{2,1}=h^{1,2}=h^{0,3}=1$.
\item With $v$ the place of $F$ given by $k_0\hookrightarrow\Cp$ and after enlarging $F$: smooth
  models $\mathcal X\to\mathcal S$ of $X\to S$ over the ring of integers of $F_v$, smooth and
  projective; a point $\bar s_0$ of the special fibre of $\mathcal S$ with values in $\kappa$; the
  residue disc $\mathbb D\subset S(\Cp)$ of the points reducing to $\bar s_0$; and a function
  $x\in k_0(S)$ that identifies $\mathbb D$ with the open unit disc over $K_0$ of
  \S\ref{sec:81.1}.  A point $t\in\mathbb D$ is a \emph{$k_0$-point} if $x(t)\in k_0$;
  it is then a point of $S(k_0)$, and $X_t$ is a variety over $k_0$.
\item The fibre $X_0$ of $\mathcal X$ at $\bar s_0$, with the restriction of the closure of
  $Z_H$, is defined over a finite field $\F_q\subset\kappa$, $q=p^a$, as $X_{0,q}$.  Put
  $K_q=W(\F_q)[1/p]$, $H_q=e_HH^3_\cris(X_{0,q}/W(\F_q))[1/p]$, $H_0=H_q\otimes_{K_q}K_0$,
  $F_0=F_\cris\otimes\sigma$, where $F_\cris$ is the crystalline Frobenius, and let
  $\langle\ ,\ \rangle$ be the pairing induced by cup product and the trace.  Let
  $\psi=F_\cris^{\,a}\otimes1$, the $K_0$-linear extension of the $q$-th power Frobenius
  endomorphism of $H_q$.
\item For every point $t\in\mathbb D$ defined over a finite extension $K\subset\Cp$ of $K_0$, the
  fibre $X_t$ has the smooth projective model $\mathcal X_t$ over the ring of integers of $K$,
  with special fibre $X_0$, and the Berthelot--Ogus isomorphism \cite[(2.4), Corollary~2.5 and
  Proposition~2.7]{BO83},
  with $e_H$ applied, is an isomorphism $c_t\colon H_{t,\dR}\otimes K\to H_0\otimes_{K_0}K$ (it is
  required that the Berthelot--Ogus isomorphism of $H^3$ intertwine the de~Rham action of
  $Z_H|_{X_t}$ with the crystalline action of its specialization, so that it restricts to the
  $e_H$-parts); we write $c_t$ also for its extension of scalars to $\Cp$.
\end{enumerate}
These data are required to satisfy: the specialization of $Z_H$ acts on
$H^3_\cris(X_{0,q}/W(\F_q))[1/p]$ as an idempotent, and its image $H_q$ is stable under
$F_\cris$; $(H_0,F_0,\langle\ ,\ \rangle)$ satisfies
Definition~\ref{def:81.1}(a), and there is a flag $\mathrm{Fil}^\bullet$ as in
Definition~\ref{def:81.1}(b) whose fibre at every point $t$ as in (d) is
$\mathrm{Fil}^i_t=c_t(F^iH_{t,\dR})\otimes\Cp$, $F^\bullet$ being the Hodge filtration.  We
then apply the notions of \S\S\ref{sec:81.2}--\ref{sec:81.5} to the ordinary period
datum so obtained.
\end{definition}

For a $k_0$-point $t$ of $\mathbb D$ we write $H_{t,B}=e_HH^3(X_t(\C),\Q)$ (through
$k_0\hookrightarrow\C$) and $H_{t,\dR}=e_HH^3_\dR(X_t/k_0)$, and
$\varpi_t\colon H_{t,\dR}\otimes_{k_0}\C\to H_{t,B}\otimes\C$ for the comparison isomorphism
between algebraic de~Rham and Betti cohomology \cite[(5.2), p.~120]{Del68} (by GAGA, $X_t$
being smooth and projective), which carries the Hodge filtration $F^\bullet$ of $H_{t,\dR}$,
defined by the Hodge--de~Rham spectral sequence, to the Hodge filtration of $H_{t,B}\otimes\C$
\cite[(5.2.3)]{Del68}.  For such $t$, $t$ is
defined over the finite extension $K_0F(t)$ of $K_0$, so $c_t$ is defined, and we regard it as an
isomorphism $H_{t,\dR}\otimes_{k_0}\Cp\to H_0\otimes_{K_0}\Cp$.

\smallskip
\noindent\emph{Input on algebraic correspondences.}  Let $t$ be a $k_0$-point of $\mathbb D$ and
$\Gamma$ an algebraic correspondence on $X_t$ (an algebraic cycle of codimension $3$ on
$X_t\times X_t$, defined over $k_0$), acting on $H^3$ in each realization.  The proofs below use
the following facts.
\begin{itemize}
\item[\textup{(Cyc1)}] $\Gamma$ acts on $H^3(X_t(\C),\Q)$ by a morphism of Hodge structures, on
  $H^3_\dR(X_t/k_0)$ by an endomorphism preserving the Hodge filtration, and the two actions
  correspond under $\varpi_t$, because the cycle class of $\Gamma$ is a Hodge class whose
  de~Rham and Betti components correspond \cite[Example~2.1(a)]{Del82} (\cite[p.~15]{DelRev}).
\item[\textup{(Cyc2)}] After enlarging $q$, $\Gamma$ specializes to an algebraic correspondence
  $\Gamma_0$ on $X_{0,q}$ such that $c_t\circ\Gamma_\dR=\Gamma_{0,\cris}\circ c_t$ on $H^3$, and
  $\Gamma_{0,\cris}$ commutes with $F_\cris$.  For the first assertion, let $K$ be a finite
  extension of $K_0$ over which $t$ and $\Gamma$ are defined, take for $\Gamma_0$ the special
  fibre of the closure of $\Gamma$ in $\mathcal X_t\times_{\cO_K}\mathcal X_t$, and apply
  \cite[\S11, p.~58, and proof of Corollary~11.6, p.~62]{IIK21} to
  $\mathcal X_t\times_{\cO_K}\mathcal X_t$: the Berthelot--Ogus isomorphism is compatible with
  pull-back, push-forward, cup products and cycle classes, of which the action of a
  correspondence is composed.  The second holds because
  $F_\cris(\mathrm{cl}_\cris(Z))=p^r\,\mathrm{cl}_\cris(Z)$ in
  $H^{2r}_\cris(X_{0,q}\times X_{0,q}/W(\F_q))$ for a cycle $Z$ of codimension $r$; applied to
  $\Gamma_0$ (with $r=3$) and combined with the twist of the trace (the twist
  $\mathrm{Tr}(Fz)=p^d\sigma\mathrm{Tr}(z)$ on $H^{2d}_\cris\otimes\Q$, $d$ the dimension, is
  proved as in datum (a) of the proof of Lemma~\ref{lem:81.16}: $H^{2d}_\cris\otimes\Q$ is
  spanned by $c_1(\mathcal L)^d$ for an ample $\mathcal L$ (on each connected component)), this gives
  $\Gamma_{0,\cris}F_\cris=F_\cris\Gamma_{0,\cris}$ on $H^3_\cris\otimes K_0$.  Indeed, the class
  of an integral closed subscheme, not necessarily smooth, is the image of a class in
  $H^r(W\Omega^r_{\log})$ \cite[II, 4.1, p.~51]{Gros}; the de~Rham--Witt operator $F$ is the
  identity on $W\Omega^r_{\log}$ \cite[I, proof of Th\'eor\`eme~5.7.2]{Ill79}; and the
  crystalline Frobenius is $p^r$ times the de~Rham--Witt operator $F$ in degree $r$ of
  $W\Omega^\bullet$, compatibly with $H^*_\cris\cong H^*(W\Omega^\bullet)$ \cite[I, (2.18.7) and
  2.19; II, Proposition~1.2(b) and Th\'eor\`eme~1.4]{Ill79}; the statement is made in
  $H^*_\cris(-/W(\F_q))$, the inverse limit of the crystalline cohomology over the $W_n(\F_q)$.
  (For the comparison with Chern classes: rationally, $c_r(\mathcal O_Y)=(-1)^{r-1}(r-1)!\,\mathrm{cl}(Y)$ for $Y$
  irreducible \cite[IV, Proposition~3.1.1]{Gros}, the Chern classes being those of
  Berthelot--Illusie \cite[III, 2.1]{Gros}.)
  This is the class of \cite[Corollary~11.6]{IIK21}: there the class of a cycle is that of
  Gillet--Messing, which is deduced from Gros's \cite[p.~8]{Gros}, or, in the variant proof, a
  $\Q$-linear combination of Chern classes of vector bundles \cite[proof of
  Corollary~11.3]{IIK21}.
\end{itemize}

\begin{lemma}\label{lem:81.10}
In a geometric ordinary datum of rank four, $\psi$ commutes with $F_0$, and each slope line
$S_i$ is an eigenline of $\psi$, with eigenvalue $\alpha_i\in k_0$ such that $v(\alpha_i)=ia$.
In particular $\alpha_0,\dots,\alpha_3$ are pairwise distinct, no ratio $\alpha_i/\alpha_j$ with
$i\ne j$ is a root of unity,
\[
  \mathrm{pr}_i=\prod_{j\ne i}\frac{\psi-\alpha_j}{\alpha_i-\alpha_j}\qquad(0\le i\le3),
\]
and $\psi$ is Hodge at a point $t$ if and only if $t$ is a $p$-adic CM point.
\end{lemma}

\begin{proof}
For $h\in H_q$ and $\lambda\in K_0$,
$F_0\psi(h\otimes\lambda)=F_\cris^{\,a+1}h\otimes\sigma(\lambda)=\psi F_0(h\otimes\lambda)$, so
$\psi$ commutes with $F_0$.  Hence $\psi(S_i)$ is an $F_0$-stable line of slope $i$, and so
$\psi(S_i)=S_i$ (the slope-$i$ part of $H_0$ is $S_i$): $\psi s_i=\alpha_is_i$ with
$\alpha_i\in K_0$.  The $\alpha_i$ are the eigenvalues of $F_\cris^{\,a}$ on $H_q$, which is a
direct summand of $H^3_\cris(X_{0,q}/W(\F_q))[1/p]$ stable under $F_\cris$
(Definition~\ref{def:81.9}); so
they are roots of the characteristic polynomial of $F_\cris^{\,a}$ on that space, which has
rational coefficients \cite[Theorem~1]{KM74} (it equals the $\ell$-adic one, which lies in
$\Z[T]$ \cite[D1, p.~73]{KM74}), and $\alpha_i\in k_0$.

Let $\tau=1\otimes\sigma^a$ on $H_0=H_q\otimes_{K_q}K_0$.  Then
$F_0^{\,a}=\psi\circ\tau$, and $\tau$ commutes with $F_0$, so $\tau(S_i)=S_i$ and
$\tau s_i=\lambda_is_i$ with $\lambda_i\in K_0$.  Applying $F_0$ to $\tau s_i=\lambda_is_i$
gives $p^i\lambda_is_i=\tau F_0s_i=F_0\tau s_i=\sigma(\lambda_i)p^is_i$, so $\lambda_i\in\Qp$.
Choose a $W(\F_q)$-lattice $\Lambda\subset H_q$; $\tau$ maps $\Lambda\otimes W$ bijectively to
itself.  For a suitable $n\in\Z$ the vector $u_i=p^ns_i$ is a primitive vector of the lattice
$\Lambda\otimes W$ (the intersection $S_i\cap(\Lambda\otimes W)$ is free of rank one over $W$,
and $s_i$ is a $K_0^\times$-multiple of a generator, that is, $p^{-n}$ times a unit multiple).
Since $p^n$ is fixed by $\sigma^a$, $\tau u_i=\lambda_iu_i$; and $\tau u_i$ is again primitive,
so $\lambda_i\in W^\times$.  Finally $p^{ia}s_i=F_0^{\,a}s_i=\psi(\tau s_i)=\lambda_i\alpha_is_i$, so
$v(\alpha_i)=ia$.

The valuations $ia$ are distinct, so the $\alpha_i$ are distinct and $v(\alpha_i/\alpha_j)\ne0$
for $i\ne j$.  Since $\psi$ acts on $S_j$ by $\alpha_j$, the displayed polynomial in $\psi$ acts
on $S_j$ by $\delta_{ij}$, so it is $\mathrm{pr}_i$.  If $\psi$ is Hodge at $t$, so is every
polynomial in $\psi$, in particular every $\mathrm{pr}_i$; conversely, if every
$\mathrm{pr}_i$ is Hodge at $t$, so is $\psi=\sum_i\alpha_i\mathrm{pr}_i$.  By Theorem~\ref{thm:81.5}(i) this is the condition that $t$ be a $p$-adic CM
point.
\end{proof}

\begin{lemma}\label{lem:81.11}
Let $V'$ be a finite-dimensional $k_0$-vector space, $G'\subset\GL(V')$ a connected reductive
closed subgroup over $k_0$, and $y\in G'(\Cp)$ an element whose eigenvalues on
$V'\otimes\Cp$ are pairwise distinct and lie in $k_0$.  Then the conjugacy class of $y$ under
$G'(\Cp)$ is the set of $\Cp$-points of an irreducible closed subvariety $\mathscr O_y$ of $G'$
defined over $k_0$, of dimension $\dim G'-\rank G'$.
\end{lemma}

\begin{proof}
Let $\chi\in k_0[T]$ be the characteristic polynomial of $y$, and let $\mathscr O'\subset G'$
be the closed subscheme, defined over $k_0$, of the elements whose characteristic polynomial on
$V'$ is $\chi$.  Every $y'\in\mathscr O'(\Cp)$ has distinct eigenvalues, so it is semisimple, and
its centralizer in $\GL(V'\otimes\Cp)$ is a maximal torus $T'_{y'}$.  So $Z_{G'}(y')$ is a closed
subgroup of a torus; its identity component is a torus, and it contains a maximal torus of $G'$
containing $y'$ \cite[Corollary~17.36]{Mil17}; so $Z_{G'}(y')^\circ$ is a maximal torus, and the
conjugacy class of $y'$ has dimension $\dim G'-\rank G'$.  Every maximal torus of $G'_{\Cp}$ is
conjugate to a fixed one, $T$ \cite[Thm.~17.10]{Mil17}, so every $y'\in\mathscr O'(\Cp)$ is
conjugate to an element of $T(\Cp)\cap\mathscr O'(\Cp)$; and $T$ lies in a maximal torus of
$\GL(V'\otimes\Cp)$, whose elements with characteristic polynomial $\chi$ are finite in number
(they are the diagonal matrices with the roots of $\chi$ in some order, in an eigenbasis).  So
$\mathscr O'(\Cp)$ is the union of finitely many conjugacy classes $\mathscr C_1,\dots,\mathscr
C_r$, all of dimension $\dim G'-\rank G'$.  Each $\mathscr C_j$ is the image of the irreducible
variety $G'_{\Cp}$, hence irreducible; and every orbit of minimum dimension is closed
\cite[Proposition~1.66]{Mil17}, while all the orbits of $G'_{\Cp}$ on the reduced scheme
underlying $\mathscr O'_{\Cp}$ have the same dimension $\dim G'-\rank G'$.  So each $\mathscr C_j$
is closed, and $\mathscr O'_{\Cp}$ is the disjoint union of the irreducible closed sets $\mathscr
C_j$, which are therefore its irreducible components.  Since $k_0$ is algebraically closed, the
irreducible components of $\mathscr O'_{\Cp}$ are the base changes of those of $\mathscr O'$
\cite[Lemma~33.8.8, Tag~038H]{Stacks}; we take for $\mathscr O_y$ the reduced closed subscheme of $\mathscr O'$
underlying the component whose base change is the class of $y$.
\end{proof}

Let $t$ be a $k_0$-point of $\mathbb D$.  Let $\mu\colon\mathbf G_{m,\C}\to\GL(H_{t,B}\otimes\C)$
be the Hodge cocharacter, $\mu(z)$ acting on $H^{p',q'}$ by $z^{-p'}$, and let $G$, the
\emph{Mumford--Tate group} of $H_{t,B}$, be the smallest algebraic subgroup of $\GL(H_{t,B})$
defined over $\Q$ whose group of complex points contains $\mu(\C^\times)$.  It is the image under
the first projection of the group $G'$ of \cite[Proposition~3.4]{Del82}, the smallest algebraic
subgroup of $\GL(H_{t,B})\times\Gm$ defined over $\Q$ whose complex points contain the image of a
cocharacter with first component $\mu$ (the image of $G'$ is defined over $\Q$ and contains
$\mu(\C^\times)$, and $G'\subset G\times\Gm$ by the minimality of $G'$); so it is connected and
reductive, $H_{t,B}$ being polarizable \cite[Proposition~3.6]{Del82}.  A \emph{Hodge tensor} of $H_{t,B}$ is an
element of some $T^{m,n}=H_{t,B}^{\otimes m}\otimes(H_{t,B}^\vee)^{\otimes n}$ fixed by $G$; since
$G$ is reductive, it is the subgroup of $\GL(H_{t,B})$ fixing all Hodge tensors
\cite[Proposition~3.1(c)]{Del82}.

\begin{definition}\label{def:81.12}
A $k_0$-point $t$ of $\mathbb D$ satisfies \emph{condition \textup{(Gen)}} if:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the de~Rham components $\varpi_t^{-1}(\tau)$ of all Hodge tensors $\tau$ of $H_{t,B}$ lie in
  the $k_0$-rational tensor spaces $T^{m,n}(H_{t,\dR})$; let $G_\dR\subset\GL(H_{t,\dR})$ be the
  closed subgroup, defined over $k_0$, fixing all of them;
\item $\psi_\dR:=c_t^{-1}\psi\,c_t$ lies in $G_\dR(\Cp)$;
\item $\psi_\dR$ is a $k_0$-generic point of the variety $\mathscr O_t:=\mathscr O_{\psi_\dR}$ of
  Lemma~\ref{lem:81.11} (for $G'=G_\dR$): it lies on no proper closed subvariety of
  $\mathscr O_t$ defined over $k_0$.
\end{enumerate}
\end{definition}

Under (1), $\varpi_t$ carries $G_\dR\otimes\C$ onto $G_\C$, since both are the stabilizers of
the same tensors; so $G_\dR$ is connected and reductive.  Under (2), Lemma~\ref{lem:81.11}
applies, since the eigenvalues of $\psi_\dR$ are the $\alpha_i$ of Lemma~\ref{lem:81.10}.  Let
$P\subset G_\dR$ be the stabilizer of the Hodge filtration of $H_{t,\dR}$, a closed subgroup
defined over $k_0$; $\varpi_t$ carries $P\otimes\C$ onto the stabilizer $P_\mu\subset G_\C$ of
the Hodge filtration of $H_{t,B}\otimes\C$.  An endomorphism $X$ of $H_{t,B}\otimes\C$ maps
$H^{p',q'}$ into $\bigoplus_{p''}H^{p'',q''}$, and $\Ad\mu(z)$ multiplies its component in
$\Hom(H^{p',q'},H^{p'',q''})$ by $z^{p'-p''}$; $X$ preserves the Hodge filtration if and only if
only components with $p''\ge p'$ occur.  So
\begin{equation}\label{eq:81.4}
  \Lie P_\mu=\bigoplus_{j\le0}\mathfrak g_j,\qquad
  \mathfrak g_j=\{X\in\Lie G_\C:\Ad\mu(z)X=z^jX\}.
\end{equation}
Condition (Gen) says that the Frobenius matrix of $H_t$ in a de~Rham frame is a generic point of
its conjugacy class under the de~Rham form of the Mumford--Tate group.  Condition (Gen) is a
hypothesis; the results below that use it are implications from it.

\begin{proposition}\label{prop:81.13}
Let a geometric ordinary datum of rank four be given, and let $t$ be a $k_0$-point of $\mathbb
D$.  Suppose that an algebraic correspondence $\varepsilon$ on $X_t$, defined over $k_0$,
preserves $H_t$ and acts on it as an idempotent with image $M$ of rank two, and that
$F^3H_{t,\dR}\subset M_\dR$.  Put $M'=(1-\varepsilon)H_t$.  Then
$A(t)=B(t)=0$, so $t$ is a
$p$-adic attractor point; $c_t$ carries $M_\dR\otimes\Cp$ onto $(S_3\oplus S_0)\otimes\Cp$, with
induced filtration $\mathrm{Fil}^1=\mathrm{Fil}^2=\mathrm{Fil}^3=\Cp\,(s_3+C(t)s_0)$, and $M'_\dR\otimes\Cp$
onto $(S_2\oplus S_1)\otimes\Cp$, with $\mathrm{Fil}^3=0$, $\mathrm{Fil}^2=\Cp\,(s_2+b(t)s_1)$
and $\mathrm{Fil}^1$ the whole space.  If moreover $t$ is a $W$-point and \textup{(CC)} holds,
then $t=t_{\mathrm{can}}$.
\end{proposition}

\begin{proof}
By (Cyc2), $\varepsilon$ specializes to $\varepsilon_0$ on $X_{0,q}$ with
$c_t\varepsilon_\dR=\varepsilon_{0,\cris}c_t$; so $\varepsilon_0':=c_t\varepsilon_\dR
c_t^{-1}$ is an idempotent endomorphism of rank two of $H_0\otimes\Cp$, equal to the
$\Cp$-linear extension of the action of $\varepsilon_{0,\cris}$ on $H_q$, which commutes with
$F_\cris$, hence with $\psi$.  Since the eigenvalues of $\psi$ are distinct
(Lemma~\ref{lem:81.10}), $\varepsilon_0'$ preserves each eigenline $S_i\otimes\Cp$; being an
idempotent of rank two, it is $\mathrm{pr}_i+\mathrm{pr}_j$ for some $i\ne j$.  By (Cyc1),
$\varepsilon_\dR$ preserves the Hodge filtration, so $\varepsilon_0'$ is Hodge at $t$.  Since
$F^3H_{t,\dR}\subset M_\dR$, $\varepsilon_0'\omega(t)=\omega(t)$, so $\omega(t)\in
(S_i\oplus S_j)\otimes\Cp$; its $s_3$-coefficient is $1$, so $3\in\{i,j\}$, say $i=3$.

By (Cyc1), $M_B=\varepsilon_BH_{t,B}$ is a sub-Hodge structure of $H_{t,B}$ of weight $3$ and
rank $2$ containing $H^{3,0}$; by Hodge symmetry it contains $H^{0,3}=\overline{H^{3,0}}$, so
$M_B\otimes\C=H^{3,0}\oplus H^{0,3}$ and $F^1M_B\otimes\C=H^{3,0}$ has dimension one.  So
$F^1M_\dR=F^1H_{t,\dR}\cap M_\dR$ has dimension one.  Applying $c_t$, $\mathrm{Fil}^1_t\cap(S_3\oplus S_j)\otimes\Cp$ has
dimension one.  If $j\in\{1,2\}$, then $S_3\oplus S_j$ is isotropic (in the slope frame only
$S_3,S_0$ and $S_2,S_1$ pair), and it contains $\omega(t)$; so it lies in
$\omega(t)^\perp=\mathrm{Fil}^1_t$, and the intersection has dimension two, a contradiction.
Hence $j=0$ and $\varepsilon_0'=e$, which is therefore Hodge at $t$.  By
Theorem~\ref{thm:81.5}(ii), $A(t)=B(t)=0$; then $c(t)=0$, $\omega(t)=s_3+C(t)s_0$ and
$\omega_A(t)=s_2+b(t)s_1$.

The image of $M_\dR\otimes\Cp$ is $e(H_0\otimes\Cp)=(S_3\oplus S_0)\otimes\Cp$, and that of
$M'_\dR\otimes\Cp$ is $(S_2\oplus S_1)\otimes\Cp$.  Intersecting with
$\mathrm{Fil}^3_t=\Cp\omega(t)$, $\mathrm{Fil}^2_t=\Span(\omega(t),\omega_A(t))$ and
$\mathrm{Fil}^1_t=\Span(\omega(t),\omega_A(t),s_1)$ (Theorem~\ref{thm:81.3}(d) with
$A(t)=0$) gives the filtrations stated.  If $t$ is a $W$-point and (CC) holds, $A(t)=0$ gives
$t=t_{\mathrm{can}}$ by Remark~\ref{rem:81.4}.
\end{proof}

By Theorem~\ref{thm:81.5}(i), a point as in Proposition~\ref{prop:81.13} is a
$p$-adic CM point if and only if moreover $b(t)=C(t)=0$.

\begin{theorem}\label{thm:81.14}
Let a geometric ordinary datum of rank four be given, let $t$ be a $k_0$-point of $\mathbb D$
satisfying condition \textup{(Gen)}, and let $G$ be the Mumford--Tate group of $H_{t,B}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $t$ is a $p$-adic CM point \textup{(}equivalently, $\psi$ is Hodge at $t$\textup{)}, then
  $G$ is a torus: $H_{t,B}$ has complex multiplication.
\item If $A(t)=0$, then $G$ acts reducibly on $H_{t,B}\otimes\Qbar$, and
  $\End_{\mathrm{HS}}(H_{t,B})\ne\Q$.
\item The conclusion of \textup{(b)} holds if $B(t)=0$, and if $C(t)=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $\mathscr O=\mathscr O_t$ and $\Omega=\Cp$.  Let $\omega_\dR$ be a generator of the
$k_0$-line $F^3H_{t,\dR}$; then $c_t(\omega_\dR)=\lambda\,\omega(t)$ with $\lambda\in\Cp^\times$,
since $c_t$ carries $F^3H_{t,\dR}$ to $\mathrm{Fil}^3_t$.  For a polynomial $Q\in k_0[T]$,
$c_tQ(\psi_\dR)c_t^{-1}=Q(\psi)$.

We first record two facts used in (b).  \emph{Fact 1: reducibility descends and ascends.}  For
$0<d<4$, the set of $d$-dimensional subspaces of $H_{t,\dR}$ stable under $G_\dR$ is the set of
points of a closed subscheme $Y_d$ of the Grassmannian, defined over $k_0$: it is the
intersection over $g\in G_\dR(k_0)$ of the closed $k_0$-subschemes of subspaces fixed by $g$,
and a subspace over an algebraically closed field $\Omega'\supset k_0$ is $G_\dR$-stable if and
only if it is $G_\dR(k_0)$-stable, because its stabilizer is closed and $G_\dR(k_0)$ is dense in
$G_{\dR,\Omega'}$.  By the Nullstellensatz, $Y_d$ has an $\Omega'$-point if and only if it has a
$k_0$-point.  The same holds for $G_{k_0}$ acting on $H_{t,B}\otimes k_0$, and $\varpi_t$
identifies the two actions after extension of scalars to $\C$.  So $G_\dR$ acts reducibly over
$\Omega$ if and only if $G_\C$ acts reducibly on $H_{t,B}\otimes\C$, if and only if $G$ acts
reducibly on $H_{t,B}\otimes\Qbar$.  \emph{Fact 2: endomorphisms.}  A $\Q$-linear endomorphism $f$
of $H_{t,B}$ commutes with $G$ if and only if it is a morphism of Hodge structures: if it
commutes with $G$, it commutes with $\mu(\C^\times)$ and so preserves each $H^{p',q'}$; if it
preserves each $H^{p',q'}$, its centralizer $Z(f)\subset\GL(H_{t,B})$, a $\Q$-subgroup,
contains $\mu(\C^\times)$, so $G\subset Z(f)$ by the minimality of $G$.

(b) Put $Q_2(T)=\prod_{j\ne2}(T-\alpha_j)/(\alpha_2-\alpha_j)\in k_0[T]$, so that
$Q_2(\psi)=\mathrm{pr}_2$ (Lemma~\ref{lem:81.10}), and let
\[
  Z=\{y\in\mathscr O:\ Q_2(y)\,\omega_\dR=0\},
\]
a closed subset of $\mathscr O$ defined over $k_0$, since $Q_2$ has coefficients in $k_0$ and
$\omega_\dR$ is $k_0$-rational.  We have $c_tQ_2(\psi_\dR)\omega_\dR=\lambda\,\mathrm{pr}_2\,
\omega(t)=\lambda A(t)s_2$, so $\psi_\dR\in Z$ if and only if $A(t)=0$.  Assume $A(t)=0$.  By
(Gen)(3), $Z=\mathscr O$.  So for every $g\in G_\dR(\Omega)$,
$0=Q_2(g\psi_\dR g^{-1})\omega_\dR=g\,Q_2(\psi_\dR)\,g^{-1}\omega_\dR$, that is,
$Q_2(\psi_\dR)(g^{-1}\omega_\dR)=0$.  So the span of $G_\dR(\Omega)\,\omega_\dR$ is a nonzero
$G_\dR$-stable subspace of $\ker Q_2(\psi_\dR)$, which has dimension $3$.  By Fact~1, $G$ acts
reducibly on $H_{t,B}\otimes\Qbar$, and $G_\C$ acts reducibly on $H_{t,B}\otimes\C$.  Since $G$
is reductive, $H_{t,B}\otimes\C$ is a semisimple representation of $G_\C$
\cite[Theorem~22.42]{Mil17}; a nonzero proper invariant subspace has an invariant complement, and the
projector onto it along the complement is a non-scalar element of $\End_{G_\C}(H_{t,B}\otimes\C)$.
This space is $\End_G(H_{t,B})\otimes\C$ (for the connected group $G$ it is the kernel of the
$\Q$-linear action of $\Lie G$), so $\End_G(H_{t,B})\ne\Q$, and $\End_G(H_{t,B})=
\End_{\mathrm{HS}}(H_{t,B})$ by Fact~2.

(c) The same argument with $Q_1$ (so that $c_tQ_1(\psi_\dR)\omega_\dR=\lambda B(t)s_1$) when
$B(t)=0$, and with $Q_0$ ($\lambda C(t)s_0$) when $C(t)=0$.

(a) The set $\mathscr O\cap P$ is closed in $\mathscr O$ and defined over $k_0$, and it contains
$\psi_\dR$, because $\psi$ is Hodge at $t$ and $c_t$ carries the Hodge filtration to
$\mathrm{Fil}^\bullet_t$.  By (Gen)(3), $\mathscr O\subset P$: $g\psi_\dR g^{-1}\in P(\Omega)$
for every $g\in G_\dR(\Omega)$, so $\psi_\dR$ lies in $N=\bigcap_gg^{-1}Pg$, the largest normal
subgroup of $G_\dR$ contained in $P$.  The group $N$ is defined over $k_0$ (the intersection may
be taken over the dense subgroup $G_\dR(k_0)$), so inclusions between $N^\circ$ and other
$k_0$-subgroups of $G_\dR$ may be checked after extending scalars to $\C$ or to $\Omega$.

\emph{Claim A: $\mu$ centralizes $N_\C^\circ$.}  The connected normal subgroup $N^\circ$ of the
reductive group $G_\dR$ is reductive: its unipotent radical is a connected normal unipotent
subgroup of $G_\dR$, hence trivial.  Its Lie algebra $\mathfrak n$, computed over $\C$ through
$\varpi_t$, is $\Ad\mu$-stable and lies in $\Lie P_\mu$, on which $\Ad\mu$ has weights $\le0$
by \eqref{eq:81.4}.  The identity component of the centre of $N_\C^\circ$ is a torus that is
normal in the connected group $G_\C$, hence central \cite[Corollary~12.38]{Mil17}; so $\Ad\mu$ is
trivial on the centre of $\mathfrak n$.  On the semisimple Lie algebra $[\mathfrak n,\mathfrak n]$,
$\Ad\mu(z)$ lies in the image of the connected group $G_\C$ in $\mathrm{Aut}([\mathfrak
n,\mathfrak n])$, that is, in the adjoint group of $[\mathfrak n,\mathfrak n]$, which is
semisimple and so has no nontrivial character; hence $\det\Ad\mu(z)=1$ on $[\mathfrak
n,\mathfrak n]$, and the weights of $\Ad\mu$ there sum to $0$.  Being $\le0$, they are all $0$.
So $\Ad\mu$ is trivial on $\mathfrak n$, and $\mu$ centralizes the connected group
$N_\C^\circ$.

\emph{Claim B.}  The group $N(\Omega)/N^\circ(\Omega)$ is finite, so $\psi_\dR^r\in
N^\circ(\Omega)$ for some $r\ge1$; its eigenvalues $\alpha_i^r$ are pairwise distinct, since the
$v(\alpha_i^r)=iar$ are (Lemma~\ref{lem:81.10}).

\emph{Claim C: $G_\dR^{\mathrm{der}}\subset N^\circ$.}  Work over $\Omega$.  Let $G_j$ be an
almost-simple factor of $G^{\mathrm{der}}_{\dR,\Omega}$.  The group $G_j\cap N^\circ$ is normal
in $G_j$, so it is $G_j$ or finite.  If it is finite, the commutator group $[G_j,N^\circ]$, which
is connected and contained in $G_j\cap N^\circ$ (both are normal), is trivial; then $G_j$
commutes with $\psi_\dR^r$, an element of $\GL(H_{t,\dR}\otimes\Omega)$ with distinct
eigenvalues, whose centralizer is a torus; so $G_j$ is commutative, which is impossible.  So every
$G_j$ lies in $N^\circ$, and $G^{\mathrm{der}}_\dR\subset N^\circ$.

By Claims A and C (over $\C$), $\mu$ centralizes $G^{\mathrm{der}}_\C$; it centralizes the centre
of $G_\C$; and $G_\C$ is generated by these two subgroups.  So $\mu(\C^\times)$ lies in the
centre $Z(G)_\C$.  The centre $Z(G)$ is an algebraic subgroup of $\GL(H_{t,B})$ defined over
$\Q$ whose complex points contain $\mu(\C^\times)$; by the minimality of $G$, $G\subset Z(G)$.
So $G$ is commutative, and a commutative connected reductive group is a torus.
\end{proof}

\begin{corollary}\label{cor:81.15}
Let a geometric ordinary datum of rank four be given, and assume that every $k_0$-point of
$\mathbb D$ satisfies condition \textup{(Gen)}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item At every $k_0$-point $t$ of $\mathbb D$ whose Mumford--Tate group is the group $\GSp$ of
  the polarization of $H_{t,B}$, the values $A(t)$, $B(t)$ and $C(t)$ are all nonzero.
\item Assume \textup{(CC)}.  If $x(t_{\mathrm{can}})$ is algebraic, then $t_{\mathrm{can}}$ is a
  $k_0$-point and $\End_{\mathrm{HS}}(H_{t_{\mathrm{can}},B})\ne\Q$.  Equivalently,
  $x(t_{\mathrm{can}})$ is transcendental unless $H_{t_{\mathrm{can}}}$ has a Hodge
  endomorphism that is not a scalar.
\item Every $k_0$-point of $\mathbb D$ at which $\psi$ is Hodge has complex multiplication on
  $H_t$: its Mumford--Tate group is a torus.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The group $\GSp_4$ acts absolutely irreducibly on its standard representation, so by Fact~2
in the proof of Theorem~\ref{thm:81.14}, $\End_{\mathrm{HS}}(H_{t,B})=\Q$ at such a point; by
Theorem~\ref{thm:81.14}(b), (c), none of $A(t)$, $B(t)$, $C(t)$ vanishes.  (2) If
$x(t_{\mathrm{can}})\in k_0$, then $t_{\mathrm{can}}$ is a $k_0$-point, it satisfies (Gen) by
hypothesis, and $A(t_{\mathrm{can}})=0$; apply Theorem~\ref{thm:81.14}(b).  (3) is
Theorem~\ref{thm:81.14}(a) with Lemma~\ref{lem:81.10}.
\end{proof}

For canonical lifts of ordinary Calabi--Yau varieties in mixed characteristic, constructed by Brantner
and Taelman \cite{BT25}, Moore \cite{Moo26} characterizes (quasi)canonical lifts in terms of rational
$p$-adic Hodge-theoretic data and shows that canonical lifts need not be of CM type (and that their local
Galois representations need not split as sums of twists of unramified representations);
Corollary~\ref{cor:81.15}(2) shows under \textup{(Gen)} and \textup{(CC)} that an algebraic canonical
lift in a geometric ordinary datum of rank four must at least admit a non-scalar Hodge endomorphism.

\subsection{The invariant part of the Dwork pencil}
\label{sec:81.7}

We use the notation of \S\ref{sec:76.2}: the family $X\to\A^1\smallsetminus\mu_5$ of
quintic threefolds $X_\psi$, the group $\mathfrak G$ and the projector $e_{\mathfrak G}$, the
invariant part $V_\psi=e_{\mathfrak G}H^3(X_\psi)$ with its Gauss--Manin connection $\nabla$, the
Griffiths residue $\eta_\psi\in F^3V_\psi$, and the operator
\[
  L=\theta(\theta-1)(\theta-2)(\theta-3)-\psi^5(\theta+1)^4,\qquad\theta=\psi\,d/d\psi,
\]
of \eqref{eq:76.6}.  Writing $D=d/d\psi$, we have $L=\psi^4\tilde L$, where
\[
  \tilde L=(1-\psi^5)D^4+(\text{terms of order $\le3$ with polynomial coefficients})
\]
(proof of Lemma~\ref{lem:76.1}(3)); so the singular points of $\tilde L$ on the $\psi$-line are
the fifth roots of unity and $\infty$.

Fix an odd prime $p\ne5$.  A \emph{residue disc} of the $\psi$-line is a set
$\mathbb D=\{\psi\in\Cp:\lvert\psi-\zeta\rvert<1\}$ with $\zeta\in\cO_{\Cp}$; we take for $\zeta$
the Teichm\"uller representative of the reduction $\bar\psi_0\in\kappa$ of its points, a root of
unity in $k_0$, and $x=\psi-\zeta$ as coordinate.  We call $\mathbb D$ \emph{admissible} if
$\bar\psi_0\ne0$, $\bar\psi_0^5\ne1$, the fibre $X_{\bar\psi_0}$ is ordinary in the sense of
Bloch and Kato \cite[\S7]{BK86}, with torsion-free crystalline cohomology and degenerating
Hodge-to-de~Rham spectral sequence, as in \cite{DI81}, and the crystalline Frobenius of
$e_{\mathfrak G}H^3_\cris(X_{\bar\psi_0}/W)[1/p]$ has slopes $0,1,2,3$.

\begin{lemma}\label{lem:81.16}
Let $\mathbb D$ be an admissible residue disc.  Then $X\to\A^1\smallsetminus\mu_5$, the cycle
defining $e_{\mathfrak G}$, the point $\bar\psi_0$ and the coordinate $x$ form a geometric
ordinary datum of rank four \textup{(}Definition~\ref{def:81.9}\textup{)}.  For its period
vector $\omega$, the function $f$ defined by $c(\eta)=f\,\omega$ \textup{(}below\textup{)} is
nowhere zero on $\mathbb D$, the functions $\ell(f\omega)$, $\ell\in\Hom_{K_0}(H_0,\Cp)$, are
solutions of $\tilde L$, and they span the space of solutions of $\tilde L$ at some point of
$\mathbb D$.
\end{lemma}

\begin{proof}
\emph{The data (a)--(d) of Definition~\ref{def:81.9}.}  The fibre $X_\psi$ is smooth over a
field of characteristic $\ne5$ exactly when $\psi^5\ne1$ (\S\ref{sec:76.2}), so for
$\bar\psi_0^5\ne1$ the family has good reduction on $\mathbb D$, with special fibre
$X_0=X_{\bar\psi_0}$, defined over a finite field.  The projector $e_{\mathfrak G}$ is the
algebraic correspondence $|\mathfrak G|^{-1}\sum_{g\in\mathfrak G}g^*$, defined over $\Q$, of
rank four, and the Hodge numbers of $V_\psi$ are $(1,1,1,1)$ (\S\ref{sec:76.2}).  Its
action on every realization is a combination of the actions of automorphisms, so it commutes with
the crystalline Frobenius and with the Berthelot--Ogus isomorphisms, by functoriality.  The
function $x=\psi-\zeta$ lies in $k_0(\psi)$.

\emph{Definition~\ref{def:81.1}\textup{(a)}.}  The pairing on $H^3_\cris(X_0/W)[1/p]$ is
nondegenerate, since the Berthelot--Ogus isomorphism carries cup product and trace to those of
the de~Rham cohomology of a lift \cite[\S11, p.~58, and proof of Corollary~11.6, p.~62]{IIK21},
where Poincar\'e duality holds; and $\langle F_0u,F_0w\rangle=p^3\sigma\langle u,w\rangle$,
because $H^6_\cris(X_0/W)[1/p]$ is spanned by $c_1(\cO(1))^3$, which is nonzero, and
$F(c_1(\mathcal L))=p\,c_1(\mathcal L)$ in $H^2_\cris(X_0/W)$ for the crystalline Frobenius $F$
and the crystalline first Chern class: $c_1(\mathcal L)$ is the image of the class of $d\log$ in
$H^1(X_0,W\Omega^1_{X_0,\log})$ \cite[I, Th\'eor\`eme~5.1.5]{Gros}, on which the de~Rham--Witt
operator $F$ (not the crystalline Frobenius) is the identity \cite[I, 2.17(a) and proof of
Th\'eor\`eme~5.7.2]{Ill79}, and under the isomorphism $H^*_\cris(X_0/W)\cong
H^*(X_0,W\Omega^\bullet_{X_0})$, which is compatible with Frobenius \cite[II, Proposition~1.2(b)
and Th\'eor\`eme~1.4]{Ill79}, the crystalline Frobenius is $p^i$ times the de~Rham--Witt
operator $F$ in degree $i$ \cite[I, (2.18.7) and 2.19]{Ill79}.  So $F_0$ is injective, hence bijective,
and the slopes are $0,1,2,3$ by admissibility.  Each $g^*$ ($g\in\mathfrak G$) preserves the
pairing, so the adjoint of $e_{\mathfrak G}$ is $|\mathfrak G|^{-1}\sum_g(g^{-1})^*=e_{\mathfrak
G}$; hence $H^3=e_{\mathfrak G}H^3\oplus(1-e_{\mathfrak G})H^3$ is an orthogonal decomposition and
the pairing on $H_0$ is nondegenerate.

\emph{The flag.}  On $\mathbb D$ the family has constant special fibre $X_0$, and the
Berthelot--Ogus isomorphisms of its fibres are the fibres of a horizontal isomorphism of
analytic bundles with connection
\[
  c\colon\bigl(V_{\dR}\otimes\cO_{\mathbb D},\nabla\bigr)\longrightarrow
  \bigl(H_0\otimes_{K_0}\cO_{\mathbb D},d\bigr),\qquad c|_t=c_t ,
\]
for every point $t$ of $\mathbb D$ defined over a finite extension of $K_0$.  This is proved as
Lemma~\ref{lem:76.2}, with the centre $\zeta$ in place of $0$.  Let $\mathfrak b$ be a basis of the
de~Rham bundle $V_\dR$ over $\Q[\psi,(1-\psi^5)^{-1}]$; it exists because $V_\dR$ is locally
free \cite[Th\'eor\`eme~(5.5)]{Del68}, as in the proof of Lemma~\ref{lem:76.2}, over a principal
ideal domain.  Let $\Gamma_{\mathfrak b}$ be the matrix of $\nabla_{d/d\psi}$ in $\mathfrak b$; expanded in
$x=\psi-\zeta$, its entries lie in $\cO(\mathbb D)$, since $1-\psi^5$ is a unit on $\mathbb D$.
Let $\mathfrak h$ be a basis of $H_0$, and let $\Pi\in M_4(K_0[[x]])$ be the unique formal solution of
$\Pi'=\Pi\Gamma_{\mathfrak b}$ whose value at $x=0$ is the matrix of $c_\zeta$ in the bases $\mathfrak b(\zeta)$ and $\mathfrak h$.
We show that, for every point $t\ne\zeta$ of $\mathbb D$ defined over a finite extension of
$K_0$, the matrices $\Pi$ and $\Pi^{-1}$ converge on the closed disc $|x|\le|x(t)|^{1/2}$ and
$\Pi(x(t))$ is the matrix of $c_t$.  As $|x(t)|$ takes values arbitrarily close to $1$, the
entries of $\Pi^{\pm1}$ then lie in $\cO(\mathbb D)$, and $c$, defined by $c(\mathfrak b)=\mathfrak h\,\Pi$, is the
asserted isomorphism; it is horizontal because $\Pi'=\Pi\Gamma_{\mathfrak b}$.

Let $K\subset\Cp$ be a finite extension of $K_0$ containing $x(t)$, let $\lambda$ be a square
root of $x(t)$, and $K'=K(\lambda)$.  Apply the construction of the proof of
Lemma~\ref{lem:76.2} to $X\otimes\cO_K\to S\otimes\cO_K$, with the sections $\varsigma_0$ and $\varsigma_1$ (called $s_0$, $s_1$ there) at
which $\psi$ takes the values $\zeta$ and $\zeta+x(t)$ (they have the same reduction
$\bar\psi_0$, and $1-\psi^5$ is a unit at both, as $\bar\psi_0^5\ne1$), with $u_*=x(t)$, the
slope parameter (called $a$ there) equal to $1$, and $\lambda$; the elements of $\mathfrak G$ are defined over $\cO_K$, as
$\zeta_5\in W$.  The field $K$ is not finite over $\Qp$, but Steps~1--4 of the proof of
Lemma~\ref{lem:4.1}, with the two changes made in the proof of Lemma~\ref{lem:76.2}, use
of $K$ only that it is complete for a discrete valuation, of characteristic zero, with perfect
residue field: the completeness of $\cO_K$ in Step~1; characteristic zero for
\cite[Th\'eor\`eme~(5.5)]{Del68}, and the noetherian $\pi'$-adically complete ring
$\cO'\langle t\rangle$ for the completion isomorphism, in Step~2; \cite[(2.4), (2.4.5)]{BO83}
over the complete discrete valuation ring $\cO'$ of mixed characteristic with perfect residue
field, and \cite[(2.7)]{BO83} for the finite extension $\cO_K\to\cO'$, in Step~3 and in (H7);
and the discreteness of the valuation, through Gauss norms in $|K'^\times|$, in the sub-lemma of
Step~4.  So they give a horizontal isomorphism, commuting with $\mathfrak G$,
\[
  \Xi\colon\bigl(H_0\otimes_{K_0}K'\langle t\rangle,\ 1\otimes d\bigr)\xrightarrow{\ \sim\ }
  \bigl(g^*V_\dR\otimes K'\langle t\rangle,\ g^*\nabla\bigr),\qquad g^*\psi=\zeta+\lambda t,
\]
with $e_{\mathfrak G}H^3_\cris(X_0/W)\otimes_WK=H_0\otimes_{K_0}K$, whose fibre at each
$t_1\in\cO'$ is $c_{g(t_1)}^{-1}$.  Let $\mathcal G(t)$ be the matrix of $\Xi(t)^{-1}g^*\mathfrak b$ in the
basis $\mathfrak h$.  As in the proof of Lemma~\ref{lem:76.2}, $d\mathcal G/dt=\lambda\,\mathcal
G\,\Gamma_{\mathfrak b}(\lambda t)$, where $\Gamma_{\mathfrak b}(\lambda t)$ is $\Gamma_{\mathfrak b}$ at $x=\lambda t$, and
$\mathcal G(0)=\Pi(0)$, because $g(0)=\varsigma_0$ is the point $\zeta$; so $\mathcal G(t)=\Pi(\lambda t)$
in $K'[[t]]$, since in characteristic zero a formal solution of this system with value $0$ at
$t=0$ vanishes.  Hence $\Pi(\lambda t)$ and, $\Xi$ being an isomorphism, $\Pi(\lambda t)^{-1}$
have entries in $K'\langle t\rangle$; that is, $\Pi^{\pm1}$ converge on $|x|\le|\lambda|$.  At
$t_*=x(t)/\lambda$, where $g(t_*)=\varsigma_1$ is the point $t$, $\Pi(x(t))=\mathcal G(t_*)$ is the matrix
of $\Xi_{t_*}^{-1}=c_t$, over $K'$ and hence over $K$ \cite[(2.7)]{BO83}.
Put $\mathrm{Fil}^i=c(F^iV_\dR\otimes\cO_{\mathbb D})$, an analytic sub-bundle with fibres
$c_t(F^iV_t)$.  (Tr) follows from Griffiths transversality $\nabla F^i\subset
F^{i-1}\otimes\Omega^1$ \cite{KO68} and the horizontality of $c$.  For (Lag): the cup product
maps $F^i\otimes F^{4-i}$ into $F^4H^6_\dR=0$, so $F^2V_t$ ($\dim2$) is Lagrangian and $F^1V_t$
($\dim3$) is $(F^3V_t)^\perp$, for the de~Rham pairing; and $c_t$ carries the de~Rham pairing to
$\langle\ ,\ \rangle$, the comparison isomorphisms being compatible with cup products and trace
maps \cite[\S11, p.~58, and proof of Corollary~11.6, p.~62]{IIK21} (compatibility up to a
nonzero constant factor suffices here).
For (Ord): let $R=W[[x]]$, let $X_R$ be the pull-back of the family along $\psi=\zeta+x$, and let
$\mathcal H=e_{\mathfrak G}H^3_\dR(X_R/R)$, with its Hodge filtration, its Gauss--Manin
connection and its Frobenius.  By the hypotheses on $X_0$ in the definition of an admissible
disc, $\mathcal H$ is a Hodge $F$-crystal over $R$ in the sense of \cite[Definition~1.3]{Sti03},
with Hodge numbers $1,1,1,1$; it is ordinary, because its fibre at $x=0$ is
$e_{\mathfrak G}H^3_\cris(X_0/W)$ with its Frobenius, whose slopes are $0,1,2,3$ (the opposition
of the conjugate and Hodge filtrations, which holds at $x=0$ because the Newton and Hodge polygons
agree \cite[\S1.3]{DI81} (as restated in \cite[\S1]{Sti03}), extends to $\kappa[[x]]$ by
Nakayama's lemma).  So its Hodge
filtration is opposite to its slope filtration $\mathcal U_0\subset\mathcal U_1\subset\mathcal
U_2$ by sub-$F$-crystals over the whole ring $R$: $\mathcal H=\mathcal U_{i-1}\oplus
\mathrm{Fil}^i\mathcal H$ for $i=1,2,3$ \cite[Proposition~1.3.6]{DI81} (stated as
\cite[Proposition~1.6]{Sti03}).  The $\mathcal U_j$ are horizontal, so the horizontal
isomorphism $c$ carries $\mathcal U_j\otimes_R\cO(\mathbb D)$ onto a horizontal sub-bundle of
$(H_0\otimes_{K_0}\cO_{\mathbb D},d)$, which is the constant one with the same fibre at the point
$\zeta$, namely $c_\zeta(\mathcal U_j(0))=U_j$; and $c$ carries
$\mathrm{Fil}^i\mathcal H\otimes_R\cO(\mathbb D)$ onto $\mathrm{Fil}^i$.  Specializing at a point
$t$ of $\mathbb D$, that is, along $x\mapsto x(t)$, gives (Ord) at every point of $\mathbb D$.

\emph{The period vector and (Kod).}  By (Ord) with $i=3$ and Theorem~\ref{thm:81.3}(a),
$c(\eta)=f\,\omega$ with $f$ the $s_3$-coefficient of $c(\eta)$, analytic and nowhere zero on
$\mathbb D$.  By Lemma~\ref{lem:76.1}(4) \textup{(}an identity of algebraic sections over
$\A^1\smallsetminus\mu_5$: by Lemma~\ref{lem:76.1}(3) the determinant of
$\eta,\nabla\eta,\nabla^2\eta,\nabla^3\eta$ against the horizontal volume form of the pairing is
a nonzero constant times $(1-\psi^5)^{-2}$, which vanishes nowhere on
$\A^1\smallsetminus\mu_5$\textup{)}, $F^2V_\psi=\langle\eta_\psi,(\nabla\eta)_\psi\rangle$
for $\psi^5\ne1$; applying $c$, $f\omega$ and $(f\omega)'=f'\omega+f\omega'$ span
$\mathrm{Fil}^2_t$ at every point $t$, so $\omega'(t)\notin\Cp\,\omega(t)$, which is (Kod).

\emph{Solutions.}  The proof of Lemma~\ref{lem:76.1}(1) shows $L(\nabla)\eta=0$ in de~Rham
cohomology, so $\tilde L(\nabla)\eta=0$ away from $\psi=0$, and by horizontality
$\tilde L(d)(f\omega)=c(\tilde L(\nabla)\eta)=0$; hence every $\ell(f\omega)$ is a solution of
$\tilde L$ on $\mathbb D$.  Let $\delta(\psi)$ be the determinant of
$\eta,\nabla\eta,\nabla^2\eta,\nabla^3\eta$ in a basis of $V_\dR$ over a Zariski open subset
$U$ of the $\psi$-line containing $0$; it is a regular function on $U$, and $\delta(0)\ne0$,
because the vectors $(\nabla^i\eta)_0$ are nonzero multiples of the basis $e_0,\dots,e_3$ of
$V_0$ \eqref{eq:76.3}.  The complement of $U$ and the zero set of $\delta$ are finite, and
$\mathbb D$ is infinite, so there is $\psi_1\in\mathbb D\cap U$ with $\delta(\psi_1)\ne0$; then $\psi_1^5\ne1$, and $c(\nabla^i\eta)=(f\omega)^{(i)}$,
$0\le i\le3$, form a basis of $H_0\otimes\Cp$ at $\psi_1$.  So the Wronskian of the four
functions $\ell_j(f\omega)$, for a basis $\ell_j$ of $\Hom(H_0,\Cp)$, does not vanish at
$\psi_1$, and these functions span the $4$-dimensional space of solutions of $\tilde L$ at the
ordinary point $\psi_1$.
\end{proof}

\begin{corollary}\label{cor:81.17}
Let $p\ne5$ be an odd prime and $\mathbb D$ an admissible residue disc of the $\psi$-line.  Then
no Frobenius lift of $\mathbb D$ preserves the Hodge filtration of the geometric ordinary datum of
Lemma~\ref{lem:81.16}.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:81.16}, Corollary~\ref{cor:81.8} applies to $\tilde L$, whose
coefficients lie in $\Q(\psi)=\Q(x+\zeta)\subset k_0(x)$, once its differential Galois group
over $\Cp(x)=\Cp(\psi)$ has dimension at least $5$.  The operator $\tilde L$ is Fuchsian, and the
Zariski closure of its monodromy group on the complex $\psi$-line minus $\mu_5$ is $\Sp_4$.
Indeed, the periods $\gamma\mapsto\int_\gamma\eta$ identify the dual of the Betti fibre of $V$
at a point $\psi_2\notin\mu_5\cup\{0\}$, compatibly with monodromy, with the space of solutions
of $\tilde L$ at $\psi_2$: they are solutions by Lemma~\ref{lem:76.1}(1), the map is injective
because $\eta,\nabla\eta,\nabla^2\eta,\nabla^3\eta$ span $V_{\psi_2}$ (Lemma~\ref{lem:76.1}(3),
read as in the proof of Lemma~\ref{lem:81.16}),
and both spaces have dimension $4$; and the Zariski closure of the monodromy of $V$ is $\Sp_4$ by
Theorem~\ref{thm:76.3}, so that of its contragredient is $\Sp_4$ as well.  For comparison, the
substitutions $u=\psi^{-5}$ and $f=u^{1/5}g$ carry the equation $Lf=0$ to the hypergeometric
equation
\[
  \theta_u^4\,g=u\,(\theta_u+\tfrac15)(\theta_u+\tfrac25)(\theta_u+\tfrac35)(\theta_u+\tfrac45)\,g,
  \qquad\theta_u=u\,d/du,
\]
with parameters $(\tfrac15,\tfrac25,\tfrac35,\tfrac45;1,1,1,1)$ (in the coordinate
$z=5^{-5}u=(5\psi)^{-5}$, the usual Picard--Fuchs operator of the quintic family), whose
monodromy group is Zariski dense in $\Sp_4$ by Beukers and Heckman \cite[Theorem~6.5, case~I with
$c=+1$]{BH89} (their parameters are $e^{2\pi i\alpha_j}$, here $\{\zeta_5^k\}_{k=1}^4$ and
$\{1,1,1,1\}$); the twist by $u^{1/5}$ changes monodromy matrices only by fifth roots of unity,
and the pull-back along the finite map $\psi\mapsto u$ replaces the monodromy group by a subgroup
of finite index, so neither changes the identity component of the Zariski closure.  By
Schlesinger's theorem \cite[Proposition~1.3.27]{Sin07}, the monodromy group of a Fuchsian
operator over $\C(\psi)$ is Zariski dense in its differential Galois group (which contains it,
\cite[p.~19]{Sin07}); so the differential Galois group of $\tilde L$ over $\C(\psi)$ has
dimension $\dim\Sp_4=10$.  The dimension of the differential Galois group over $F(\psi)$, for
$F=\C$ or $\Cp$, is the transcendence degree over $F(\psi)$ of the field generated by a
fundamental matrix of solutions \cite[Propositions~1.3.19 and~1.3.20]{Sin07}.  Take the
fundamental matrix $Z$ at an ordinary point $\psi_3\in k_0$ with $Z(\psi_3)=1$; its entries lie
in $k_0[[\psi-\psi_3]]$, since the coefficients of $\tilde L$ lie in $\Q(\psi)$.  The fields $F$
and $k_0((\psi-\psi_3))$ are linearly disjoint over $k_0$ inside $F((\psi-\psi_3))$ (compare
coefficients), so the algebraic relations of the entries of $Z$ over $F(\psi)$ are generated by
those over $k_0(\psi)$, and the transcendence degree does not depend on $F$.  So the
differential Galois group of $\tilde L$ over $\Cp(\psi)$ also has dimension $10\ge5$.
\end{proof}

\subsection{Algebraic correspondences on the base of the quintic family}
\label{sec:81.8}

In \S\S\ref{sec:81.8}--\ref{sec:81.15} the following notation is local.
The letter $\mathsf z$ is a coordinate on $\mathfrak B=\mathbf P^1$, related to the coordinate
$\psi$ of \S\ref{sec:81.7} by $\mathsf z=(5\psi)^{-5}$; we write $\theta=\mathsf
z\,d/d\mathsf z$ and ${}'=d/d\mathsf z$, and
\[
  \cL=\theta^4-5^5\mathsf z\,(\theta+\tfrac15)(\theta+\tfrac25)(\theta+\tfrac35)(\theta+\tfrac45).
\]
In the coordinate $u=5^5\mathsf z=\psi^{-5}$ this is the hypergeometric operator with parameters
$(\tfrac15,\tfrac25,\tfrac35,\tfrac45;1,1,1,1)$ that appears in the proof of
Corollary~\ref{cor:81.17}.  Its singular points form the set $\Sigma=\{0,5^{-5},\infty\}$, and
$\mathfrak B^\circ=\mathfrak B\smallsetminus\Sigma$.

\emph{Local monodromy.}  We use the theorem of Levelt in the form
\cite[Theorem~3.5 and Proposition~3.2]{BH89}, after the substitution $u=5^5\mathsf z$: the local
monodromies of $\cL$ around $0$ and around $\infty$ are conjugate to $B_{\mathrm{BH}}^{-1}$ and to
$A_{\mathrm{BH}}$, where $A_{\mathrm{BH}}$ and $B_{\mathrm{BH}}$ are the companion matrices of $\prod_{j=1}^4(T-\zeta_5^j)$ and of $(T-1)^4$.  So the
monodromy around $0$ is unipotent with a single Jordan block of size $4$, and the monodromy around
$\infty$ is diagonalizable with the eigenvalues $\zeta_5,\zeta_5^2,\zeta_5^3,\zeta_5^4$, of order
exactly $5$.  Since no difference $\alpha_j-\beta_k$ of parameters is an integer, the monodromy
around $5^{-5}$ is a reflection with special eigenvalue $1$ \cite[Proposition~2.10]{BH89}: it is a
matrix $M$ with $\operatorname{rank}(M-1)=1$ and all eigenvalues $1$, so $N=M-1$ satisfies
$N^2=(\operatorname{tr}N)N=0$, and $M$ is unipotent of Jordan type $(2,1,1)$.  We call $0$ the
point of maximally unipotent monodromy and $5^{-5}$ the conifold point.  The \emph{orbifold}
$\mathfrak B^{\mathrm{orb}}$ is $\mathfrak B$ with cusps at $0$ and $5^{-5}$ and a cone point of
order $5$ at $\infty$; we put $n(a)=1$ for $a\in\mathfrak B^\circ$, $n(\infty)=5$ and
$n(0)=n(5^{-5})=\infty$.  Its orbifold Euler characteristic is
$\chi^{\mathrm{orb}}(\mathfrak B^{\mathrm{orb}})=2-2-(1-\tfrac15)=-\tfrac45$.

\emph{Solutions and monodromy.}  For $a\in\mathfrak B^\circ$ let $V_a$ be the space of solutions
of $\cL$ that are convergent power series in $\mathsf z-a$.  It has dimension $4$, a solution
being determined by its initial values $f(a),\dots,f'''(a)$, and every element of $V_a$ converges
on the largest disc around $a$ that does not meet $\{0,5^{-5}\}$.  Let
$\rho_a\colon\pi_1(\mathfrak B^\circ,a)\to\GL(V_a)$ be the monodromy representation.  By
\cite[Theorem~6.5, case~I with $c=+1$]{BH89} (its hypotheses hold for these parameters, by
Proposition~3.2, Theorems~3.5, 5.3 and~5.8 and Remark~5.6 there), the image of $\rho_a$ preserves
a nondegenerate alternating form $\Theta_a^\vee\in\Lambda^2V_a^\vee$ and is Zariski dense in the
group $\Sp(V_a)$ of that form.  Let $\Theta_a\in\Lambda^2V_a$ be the bivector that corresponds to
$\Theta_a^\vee$ under the isomorphism $V_a^\vee\to V_a$ defined by $\Theta_a^\vee$; it is
invariant under $\Sp(V_a)$, and it is nondegenerate (of rank $4$).

\emph{Developing maps.}  For $\mathsf z$ near $a$ let $\ev_{\mathsf z}\in V_a^\vee$ be $f\mapsto
f(\mathsf z)$ and $\ev'_{\mathsf z}$ be $f\mapsto f'(\mathsf z)$.  The \emph{developing map} at
$a$ is $\mathrm{dev}_a(\mathsf z)=[\ev_{\mathsf z}]\in\mathbf P(V_a^\vee)\cong\mathbf P^3$.  At
every point $\mathsf z$ of the disc of convergence, $\ev_{\mathsf z},\ev'_{\mathsf
z},\ev''_{\mathsf z},\ev'''_{\mathsf z}$ form a basis of $V_a^\vee$, because $\mathsf z$ is an
ordinary point of $\cL$ and a solution is determined by its initial values there.  So
$\mathrm{dev}_a$ is an immersion, and the $\ev_{\mathsf z}$, for $\mathsf z$ in any nonempty open
subset of the disc, span $V_a^\vee$.  We identify $V_a$ with $V_{a_1}$ by re-expansion when
$a_1$ is close to $a$.

\emph{Wronskians.}  For $f,g\in V_a$ put $\mathrm{Wr}(f,g)=fg'-f'g$; this is linear on
$\Lambda^2V_a$, and we write $\mathcal W_a=\mathrm{Wr}(\Lambda^2V_a)$, a space of functions near
$a$.  The functional $e^{\mathcal W}_{\mathsf z}\colon w\mapsto w(\mathsf z)$ on $\mathcal W_a$
is induced by $\ev_{\mathsf z}\wedge\ev'_{\mathsf z}\in\Lambda^2V_a^\vee$.

\emph{Correspondences.}  A \emph{correspondence} is an irreducible algebraic curve
$\Phi\subset\mathfrak B\times\mathfrak B$ over $\C$ whose two projections are nonconstant.  We
write $\tilde\Phi$ for the normalization of $\Phi$ (of the curve itself, so that a curve is never
counted with multiplicity), $\pi_1,\pi_2\colon\tilde\Phi\to\mathfrak B$ for the two projections,
$\tilde\Phi^\circ=\tilde\Phi\smallsetminus(\pi_1^{-1}(\Sigma)\cup\pi_2^{-1}(\Sigma))$, and
$\Delta_{\mathfrak B}=\{(\mathsf z,\mathsf z)\}$ for the diagonal.  For $\tilde x\in\tilde\Phi^\circ$
over $(a,a')$, the \emph{multiplication map} is
\[
  \mathrm{mult}_{\tilde x}\colon V_{a'}\otimes V_a\to\cO_{\tilde\Phi,\tilde x},\qquad f\otimes
  g\mapsto(f\circ\pi_2)\,(g\circ\pi_1),
\]
and $\mathrm{mult}^{\mathcal W}_{\tilde x}\colon\mathcal W_{a'}\otimes\mathcal W_a\to
\cO_{\tilde\Phi,\tilde x}$ is defined in the same way.

\begin{definition}\label{def:81.18}
Let $\Phi$ be a correspondence.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Phi$ \emph{respects the period map} if there are a point $\tilde x\in\tilde\Phi^\circ$ over
  $(a,a')$, a local parameter $s$ of $\tilde\Phi$ at $\tilde x$ and a linear isomorphism
  $g\colon V_a\to V_{a'}$ such that $g^\vee\ev_{\pi_2(s)}\in\C^\times\ev_{\pi_1(s)}$ for all $s$
  near $\tilde x$; equivalently, $\mathrm{dev}_{a'}\circ\pi_2=[g^\vee]^{-1}\circ\mathrm{dev}_a\circ
  \pi_1$ near $\tilde x$.
\item $\Phi$ \emph{carries a ratio relation of type V} \textup{(}resp.\ \emph{of type
  W}\textup{)} at $\tilde x\in\tilde\Phi^\circ$ if the kernel of $\mathrm{mult}_{\tilde x}$
  \textup{(}resp.\ of $\mathrm{mult}^{\mathcal W}_{\tilde x}$\textup{)} contains a nonzero tensor
  of rank at most $2$.
\end{enumerate}
\end{definition}

If $y_1,y_2\in V_a$ and $Y_1,Y_2\in V_{a'}$ are pairs of linearly independent solutions and
$(Y_2/Y_1)\circ\pi_2=c\cdot(y_2/y_1)\circ\pi_1$ near $\tilde x$ for some $c\in\C^\times$, then
$Y_2\otimes y_1-c\,Y_1\otimes y_2$ is a nonzero tensor of rank $2$ in the kernel of
$\mathrm{mult}_{\tilde x}$, so $\Phi$ carries a ratio relation of type V at $\tilde x$.  The same
holds in $\mathcal W_{a'}\otimes\mathcal W_a$ for a relation between ratios of two linearly
independent Wronskians, which gives type W.

\begin{theorem}\label{thm:81.19}
Let $\Phi\subset\mathfrak B\times\mathfrak B$ be a correspondence over $\C$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Phi$ carries a ratio relation of type V or of type W at some point of
  $\tilde\Phi^\circ$, then $\Phi$ respects the period map.
\item If $\Phi$ respects the period map, then $\Phi=\Delta_{\mathfrak B}$.
\item The diagonal $\Delta_{\mathfrak B}$ respects the period map and carries ratio relations of
  both types.
\end{enumerate}
\end{theorem}

So the only irreducible algebraic correspondence on the base $\mathfrak B^{\mathrm{orb}}$ of the
quintic family that respects the period map is the diagonal (over $\C$; for $\Cp$ see
Theorem~\ref{thm:81.32}).  Part~(iii) is immediate: take
$g=1$, and the tensors $y_2\otimes y_1-y_1\otimes y_2$ and $w_2\otimes w_1-w_1\otimes w_2$ for
linearly independent $y_1,y_2\in V_a$ and $w_1,w_2\in\mathcal W_a$.  Part~(i) is
Propositions~\ref{prop:81.22} and~\ref{prop:81.24} below, and part~(ii) is proved in
\S\ref{sec:81.11}.

\subsection{Ratio relations and the developing map}
\label{sec:81.9}

We use the following facts on representations, for a $4$-dimensional complex vector space $V$
with a nondegenerate alternating form, its invariant bivector $\Theta$, and a $5$-dimensional
complex vector space $W'$ with a nondegenerate quadratic form.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item $\Sp(V)$ is connected, simply connected and almost simple, with centre $\{\pm1\}$; a
  closed normal subgroup of $\Sp(V)$ is $\Sp(V)$ or is contained in $\{\pm1\}$.
\item $\Sp(V)$ has no nontrivial representation of dimension less than $4$, and every
  irreducible representation of dimension $4$ is isomorphic to $V$.
\item $\Lambda^2V=\Lambda^2_0V\oplus\C\Theta$, where $\Lambda^2_0V$, the kernel of contraction
  with the form, is irreducible of dimension $5$; $\Sp(V)$ preserves the quadratic form on
  $\Lambda^2_0V$ induced by $\Lambda^2V\times\Lambda^2V\to\Lambda^4V\cong\C$, and maps onto its
  special orthogonal group.
\item Under the diagonal action, $V\otimes V=\mathrm{Sym}^2V\oplus\Lambda^2_0V\oplus\C\Theta$,
  with $\mathrm{Sym}^2V$ irreducible of dimension $10$; and under $\mathrm{SO}(W')$,
  $W'\otimes W'=\mathrm{Sym}^2_0W'\oplus\C q\oplus\Lambda^2W'$, with summands irreducible of
  dimensions $14,1,10$, where $q\in\mathrm{Sym}^2W'$ is the invariant symmetric tensor, of rank
  $5$.  In both decompositions the summands are pairwise non-isomorphic, having different
  dimensions.
\item If $V_i$ is an irreducible finite-dimensional representation of a group $G_i$ \textup{(}$i=1,2$\textup{)},
  then $V_1\otimes V_2$ is an irreducible representation of $G_1\times G_2$.
\end{enumerate}
These are standard; we indicate the references.  The Lie algebra $\mathfrak{sp}(V)$ is simple, its
root system $C_2$ being irreducible \cite[\S\S20.3, 24.1]{Eti22}.  \textup{(R1)}: $\Sp(V)$ is
transitive on $V\smallsetminus\{0\}$, which is simply connected, and the stabilizer of $v$ is an
extension of $\Sp(v^\perp/\C v)\cong\mathrm{SL}_2(\C)$ by a group homeomorphic to $\C^3$; since
$\mathrm{SL}_2(\C)$ is simply connected \cite[Example~31.3]{Eti22}, $\Sp(V)$ is connected and simply
connected \cite[Corollary~4.2]{Eti22}.  A closed normal subgroup has for Lie algebra an ideal, so it
is $\Sp(V)$ or discrete; a discrete normal subgroup of a connected group is central, and the centre
is $\{\pm1\}$ by Schur's lemma.  \textup{(R2)}: by the Weyl dimension formula
\cite[Proposition~26.8]{Eti22}, the irreducible representation with highest weight
$a\omega_1+b\omega_2$ has dimension $(a+1)(b+1)(a+b+2)(a+2b+3)/6$, which increases with $a$ and
with $b$.  \textup{(R3)}: see \cite[\S31.1]{Eti22}; the image of $\Sp(V)$ has dimension $10$, the
kernel being finite, so it is the connected group $\mathrm{SO}(\Lambda^2_0V)$.  \textup{(R4)}: the
form identifies $\mathrm{Sym}^2V$ with the adjoint representation $\mathfrak{sp}(V)$, and
$\Lambda^2W'$ is the adjoint representation of $\mathrm{SO}(W')$; both are irreducible.  Viewed
through \textup{(R3)}, $W'$ has highest weight $\omega_2$, so $\mathrm{Sym}^2W'$, of dimension $15$,
contains the irreducible representation of highest weight $2\omega_2$, of dimension $14$, and the
invariant line $\C q$.  \textup{(R5)}: by the density theorem \cite[Theorem~2.5]{EGH11} the group
algebra of $G_i$ maps onto $\mathrm{End}(V_i)$, so that of $G_1\times G_2$ maps onto
$\mathrm{End}(V_1\otimes V_2)$.

\begin{lemma}\label{lem:81.20}
For $a\in\mathfrak B^\circ$, the kernel of $\mathrm{Wr}\colon\Lambda^2V_a\to\mathcal W_a$ is
$\C\Theta_a$.  So $\mathcal W_a\cong\Lambda^2V_a/\C\Theta_a\cong\Lambda^2_0V_a$, and
$\mathcal W_a$ is irreducible of dimension $5$ under $\Sp(V_a)$.
\end{lemma}

\begin{proof}
Analytic continuation commutes with $\mathrm{Wr}$, so the kernel of $\mathrm{Wr}$ is stable under
the monodromy, hence under its Zariski closure $\Sp(V_a)$, the stabilizer of a subspace being
Zariski closed.  By (R3) the kernel is therefore one of $0$, $\C\Theta_a$, $\Lambda^2_0V_a$ and
$\Lambda^2V_a$.  It does not contain $\Lambda^2_0V_a$: if $f,g\in V_a$ are linearly independent
and $\Theta_a^\vee(f,g)=0$ (a Lagrangian plane exists), then $f\wedge g\in\Lambda^2_0V_a$, and
$\mathrm{Wr}(f,g)=f^2(g/f)'\ne0$ because $g/f$ is not constant.  It is not $0$.  Indeed, in the coordinate $u=5^5\mathsf z$,
\[
  \cL=\theta^2(1-u)\theta^2-\tfrac25\,\theta u\theta-\tfrac{24}{625}\,u ,
\]
so for $f,g\in V_a$ and $w_{ij}=\theta^if\,\theta^jg-\theta^jf\,\theta^ig$ the function
\[
  C(f,g)=(1-u)(w_{03}-w_{12})-u\,w_{02}-\tfrac25\,u\,w_{01}
\]
is constant: $\theta\,C(f,g)=f\,\cL g-g\,\cL f=0$.  As a bilinear form in
$(f,\theta f,\theta^2f,\theta^3f)$ and $(g,\theta g,\theta^2g,\theta^3g)$, $C$ has a matrix $\mathsf M$
with $\mathsf M_{ij}=0$ for $i+j>3$ and $\mathsf M_{ij}=\pm(1-u)$ for $i+j=3$; so $\mathsf M$ is
invertible near $a$, and $(\mathsf M^{-1})_{ij}=0$ for $i+j<3$.  Take a basis $v_1,\dots,v_4$ of
$V_a$, let $\mathsf U$ be the matrix with entries $\mathsf U_{ia}=\theta^iv_a$, and put
$\Xi_{ab}=C(v_a,v_b)$, so that $\Xi=\mathsf U^{\mathsf T}\mathsf M\,\mathsf U$ is a constant
invertible matrix.  Then
$\sum_{a,b}(\Xi^{-1})_{ab}\,\theta^iv_a\,\theta^jv_b=(\mathsf U\,\Xi^{-1}\mathsf U^{\mathsf T})_{ij}
=(\mathsf M^{-1})_{ij}$, which vanishes for $(i,j)=(0,1)$ and $(1,0)$.  Hence, as
$\mathrm{Wr}(f,g)=\mathsf z^{-1}w_{01}$, the nonzero bivector
$\sum_{a,b}(\Xi^{-1})_{ab}\,v_a\wedge v_b$ lies in the kernel of $\mathrm{Wr}$.  So the kernel is
$\C\Theta_a$, and the last assertion is (R3).
\end{proof}

\begin{lemma}\label{lem:81.21}
Let $\Phi$ be a correspondence and $\tilde x\in\tilde\Phi^\circ$ a point over $(a,a')$.  Let
$G_\Phi\subset\Sp(V_a)\times\Sp(V_{a'})$ be the Zariski closure of the image of the \emph{pair
monodromy} $\pi_1(\tilde\Phi^\circ,\tilde x)\to\Sp(V_a)\times\Sp(V_{a'})$,
$\gamma\mapsto(\rho_a(\pi_1\circ\gamma),\rho_{a'}(\pi_2\circ\gamma))$, let $G_\Phi^\circ$ be its
identity component and $p_1,p_2$ the two projections.  Then $p_1(G_\Phi^\circ)=\Sp(V_a)$ and
$p_2(G_\Phi^\circ)=\Sp(V_{a'})$, and either $G_\Phi^\circ=\Sp(V_a)\times\Sp(V_{a'})$, or there is
a linear isomorphism $g\colon V_a\to V_{a'}$ with
$G_\Phi^\circ=\{(x,gxg^{-1}):x\in\Sp(V_a)\}$.
\end{lemma}

\begin{proof}
\emph{Surjectivity.}  Changing the base point within $\tilde\Phi^\circ$ conjugates the pair
monodromy by an element of $\GL(V_a)\times\GL(V_{a'})$ (continuation along a path), which does not
affect the assertions; so we may take the base point in the set $U$ defined now.  The map
$\pi_1\colon\tilde\Phi\to\mathfrak B$ is finite.  Let $F\subset\mathfrak B^\circ$ be the finite set
of the branch values of $\pi_1$ together with $\pi_1(\pi_2^{-1}(\Sigma))\cap\mathfrak B^\circ$, and
$U=\pi_1^{-1}(\mathfrak B^\circ\smallsetminus F)$.  Then $U\subset\tilde\Phi^\circ$, $U$ is
connected (the complement of a finite set in the irreducible curve $\tilde\Phi$), and
$\pi_1\colon U\to\mathfrak B^\circ\smallsetminus F$ is a finite topological covering.  So the image
of $\pi_1(U)$ in $\pi_1(\mathfrak B^\circ\smallsetminus F)$ has finite index, and
$\pi_1(\mathfrak B^\circ\smallsetminus F)$ maps onto $\pi_1(\mathfrak B^\circ)$; hence the image of
the pair monodromy in the first factor has finite index in $\rho_a(\pi_1(\mathfrak B^\circ))$.  In
a connected algebraic group, the Zariski closure of a subgroup of finite index of a Zariski
dense subgroup is the whole group: the dense subgroup is a finite union of cosets of the
subgroup, so the closure of the subgroup has finite index.  Since the image of an algebraic group
homomorphism is closed, $p_1(G_\Phi)=\Sp(V_a)$, and $p_1(G_\Phi^\circ)$, a connected subgroup of
finite index, is $\Sp(V_a)$.  The same argument applies to $p_2$.

\emph{Goursat.}  Let $N_2=\ker(p_1|_{G_\Phi^\circ})=G_\Phi^\circ\cap(1\times\Sp(V_{a'}))$, so
$N_2=1\times N$ with $N$ closed and normal in $p_2(G_\Phi^\circ)=\Sp(V_{a'})$ (conjugate by
$(x,y)\in G_\Phi^\circ$).  By (R1), $N=\Sp(V_{a'})$ or $N\subset\{\pm1\}$.  If
$N=\Sp(V_{a'})$, then $G_\Phi^\circ\supset1\times\Sp(V_{a'})$ and maps onto $\Sp(V_a)$, so
$G_\Phi^\circ=\Sp(V_a)\times\Sp(V_{a'})$.  Otherwise $p_1\colon G_\Phi^\circ\to\Sp(V_a)$ is a
surjection with finite kernel from a connected group onto a simply connected group (R1), hence
an isomorphism.  Exchanging the factors, either $G_\Phi^\circ\supset\Sp(V_a)\times1$, which gives
the product case again (and contradicts $N$ finite), or $p_2$ is an isomorphism as well.  Then
$\alpha=p_2\circ p_1^{-1}\colon\Sp(V_a)\to\Sp(V_{a'})$ is an isomorphism and $G_\Phi^\circ$ is its
graph.

\emph{$\alpha$ is induced by a linear map.}  Through $\alpha$, $V_{a'}$ is a faithful
representation of $\Sp(V_a)$ of dimension $4$.  It is semisimple, $\Sp(V_a)$ being reductive in
characteristic zero.  If it were reducible, its summands would have dimension less than $4$,
hence be trivial by (R2), and it would not be faithful.  So it is irreducible, and by (R2) there
is a linear isomorphism $g\colon V_a\to V_{a'}$ with $\alpha(x)g=gx$ for all $x$, that is,
$\alpha(x)=gxg^{-1}$.
\end{proof}

\begin{proposition}\label{prop:81.22}
Let $\Phi$ be a correspondence and $\tilde x\in\tilde\Phi^\circ$ a point over $(a,a')$ at which
$\ker\mathrm{mult}_{\tilde x}\subset V_{a'}\otimes V_a$ contains a nonzero tensor $T$ of rank at
most $2$.  Then $G_\Phi^\circ$ is a graph, and with $g$ as in Lemma~\ref{lem:81.21},
$g^\vee\ev_{\pi_2(s)}\in\C^\times\ev_{\pi_1(s)}$ for all $s$ near $\tilde x$.  In particular
$\Phi$ respects the period map.
\end{proposition}

\begin{proof}
Write $K=\ker\mathrm{mult}_{\tilde x}$.  Continuing an identity
$\sum_i(f_i\circ\pi_2)(g_i\circ\pi_1)=0$ along a loop $\gamma$ in $\tilde\Phi^\circ$ based at
$\tilde x$ gives the same identity for the continued germs, which are
$(\rho_{a'}(\pi_2\circ\gamma)f_i)\circ\pi_2$ and $(\rho_a(\pi_1\circ\gamma)g_i)\circ\pi_1$.  So $K$
is stable under the pair monodromy, acting by $x_{a'}\otimes x_a$, and hence under $G_\Phi$.

\emph{Not the product case.}  If $G_\Phi^\circ=\Sp(V_a)\times\Sp(V_{a'})$, then $K$ is stable
under it, and $V_{a'}\otimes V_a$ is irreducible under it by (R5), so $K=0$ or
$K=V_{a'}\otimes V_a$.  But $0\ne T\in K$, and $K\ne V_{a'}\otimes V_a$, since for nonzero $f,g$
the germs $f\circ\pi_2$ and $g\circ\pi_1$ are nonzero ($\pi_1,\pi_2$ are nonconstant) and so is
their product.  So $G_\Phi^\circ$ is the graph of $x\mapsto gxg^{-1}$.

\emph{Transport.}  Put $K'=(g^{-1}\otimes1)K\subset V_a\otimes V_a$.  For $x\in\Sp(V_a)$,
$(gxg^{-1}\otimes x)K=K$ gives $(x\otimes x)K'=K'$.  By (R4), $K'$ is a sum of some of the
summands $\mathrm{Sym}^2V_a$, $\Lambda^2_0V_a$, $\C\Theta_a$.  The tensor
$T'=(g^{-1}\otimes1)T\in K'$ is nonzero, of rank at most $2$.  Put
$\epsilon'(s)=g^\vee\ev_{\pi_2(s)}$ and $\epsilon(s)=\ev_{\pi_1(s)}$, elements of $V_a^\vee$; both
are nonzero, as $\ev_{\mathsf z}$ belongs to a basis of $V^\vee$ at an ordinary point
(\S\ref{sec:81.8}) and $g$ is invertible.  Since
$\mathrm{mult}_{\tilde x}(f\otimes h)(s)=\langle\ev_{\pi_2(s)}\otimes\ev_{\pi_1(s)},f\otimes
h\rangle$, a tensor $R\in V_a\otimes V_a$ lies in $K'$ if and only if
$\langle\epsilon'(s)\otimes\epsilon(s),R\rangle=0$ for all $s$ near $\tilde x$.
\begin{itemize}
\item $\mathrm{Sym}^2V_a\not\subset K'$: otherwise $\epsilon'(s)(v)\,\epsilon(s)(v)=0$ for all
  $v\in V_a$, and as $\epsilon(s)(v)\ne0$ on a dense open set of $v$, $\epsilon'(s)=0$, a
  contradiction.
\item $K'\ne0$ and $K'\ne\C\Theta_a$: $K'$ contains $T'\ne0$, which has rank at most $2$, while
  $\Theta_a$ has rank $4$.
\end{itemize}
Hence $\Lambda^2_0V_a\subset K'$.  Then $\epsilon'(s)\wedge\epsilon(s)\in\Lambda^2V_a^\vee$
annihilates $\Lambda^2_0V_a$, so it lies in the annihilator of $\Lambda^2_0V_a$, which is the
invariant line $\C\Theta_a^\vee$.  A decomposable bivector has rank at most $2$ and
$\Theta_a^\vee$ has rank $4$, so $\epsilon'(s)\wedge\epsilon(s)=0$; as both vectors are nonzero,
$\epsilon'(s)\in\C^\times\epsilon(s)$.
\end{proof}

Only ``nonzero, of rank at most $2$'' is used about $T$.

\begin{lemma}\label{lem:81.23}
Let $t\mapsto v(t)\in\C^4$ be holomorphic near $t_1$, with $v,v',v''$ linearly independent at
$t_1$, and let $B(t)$ be a holomorphic, nowhere zero bivector with $B(t)\in\C^\times v(t)\wedge
v'(t)$.  For $t$ near $t_1$, the line $\C v(t)$ is the set of $x$ in the plane
$P(t)=\Span(v(t),v'(t))$ with $x\wedge B'(t)=0$.  The same holds after a holomorphic
reparametrization $t=t(s)$ with $t'(s)\ne0$, with $d/ds$ in place of $d/dt$.
\end{lemma}

\begin{proof}
Write $B=\mu\,v\wedge v'$ with $\mu$ nowhere zero; then $B'=\mu'\,v\wedge v'+\mu\,v\wedge v''$.
For $x=\alpha v+\beta v'\in P(t)$ we have $x\wedge v\wedge v'=0$, so $x\wedge B'=\mu\,x\wedge
v\wedge v''=\mu\beta\,v'\wedge v\wedge v''$, which vanishes if and only if $\beta=0$, since
$v,v',v''$ are independent near $t_1$.  Under $t=t(s)$,
$\frac{d}{ds}B(t(s))=t'(s)B'(t(s))$, and the condition is unchanged.
\end{proof}

\begin{proposition}\label{prop:81.24}
Let $\Phi$ be a correspondence and $\tilde x\in\tilde\Phi^\circ$ a point over $(a,a')$ at which
$\ker\mathrm{mult}^{\mathcal W}_{\tilde x}\subset\mathcal W_{a'}\otimes\mathcal W_a$ contains a
nonzero tensor of rank at most $2$.  Then $\Phi$ respects the period map, with the $g$ of
Lemma~\ref{lem:81.21}.
\end{proposition}

\begin{proof}
The pair monodromy acts on $\mathcal W_{a'}\otimes\mathcal W_a$ through
$\Lambda^2V_{a'}/\C\Theta_{a'}\otimes\Lambda^2V_a/\C\Theta_a$ (Lemma~\ref{lem:81.20}), and the
kernel $K^{\mathcal W}$ of $\mathrm{mult}^{\mathcal W}_{\tilde x}$ is stable under $G_\Phi$, as in
the proof of Proposition~\ref{prop:81.22}.

\emph{Not the product case.}  $\mathcal W_{a'}\otimes\mathcal W_a$ is irreducible under
$\Sp(V_{a'})\times\Sp(V_a)$, by Lemma~\ref{lem:81.20} and (R5), and a product of two nonzero
germs is nonzero; so the argument of Proposition~\ref{prop:81.22} applies.

\emph{The graph case.}  The map $\Lambda^2g$ intertwines $\Lambda^2V_a$ and $\Lambda^2V_{a'}$ for
$\alpha$, and maps the invariant line to the invariant line, as $\alpha$ is onto; so it induces
an intertwiner $\mathcal W_a\to\mathcal W_{a'}$, still written $\Lambda^2g$.  Transport
$K^{\mathcal W}$ to $K'=((\Lambda^2g)^{-1}\otimes1)K^{\mathcal W}\subset\mathcal W_a\otimes\mathcal
W_a$, which is stable under $x\otimes x$ for $x\in\Sp(V_a)$, acting on $\mathcal
W_a\cong\Lambda^2_0V_a$ through the special orthogonal group of the quadratic form $Q$ of (R3),
onto which $\Sp(V_a)$ maps.  By (R4), $K'$ is a sum of some of $\mathrm{Sym}^2_0\mathcal W_a$,
$\C q$ and $\Lambda^2\mathcal W_a$.  Write $\epsilon(s)=e^{\mathcal W}_{\pi_1(s)}$ and
$\epsilon'(s)=(\Lambda^2g)^\vee e^{\mathcal W}_{\pi_2(s)}$, elements of $\mathcal W_a^\vee$; both are
nonzero, since $\ev_{\mathsf z}$ and $\ev'_{\mathsf z}$ are independent at an ordinary point, so
some Wronskian of a basis does not vanish there.
\begin{itemize}
\item If $\mathrm{Sym}^2_0\mathcal W_a\subset K'$, then the symmetric product
  $\epsilon'(s)\cdot\epsilon(s)$ annihilates $\mathrm{Sym}^2_0\mathcal W_a$, so it is a multiple of
  the dual form $Q^\vee$, which has rank $5$.  A symmetric product of two vectors has rank at most
  $2$, so $\epsilon'(s)\cdot\epsilon(s)=0$ and $\epsilon'(s)=0$, a contradiction.
\item $K'\ne0$, and $K'\ne\C q$, because the transported tensor has rank at most $2<5$.
\end{itemize}
Hence $\Lambda^2\mathcal W_a\subset K'$, and $\epsilon'(s)\wedge\epsilon(s)=0$, that is,
$\epsilon'(s)\in\C^\times\epsilon(s)$.

\emph{From tangent lines to points.}  As $e^{\mathcal W}_{\mathsf z}$ is induced by
$\ev_{\mathsf z}\wedge\ev'_{\mathsf z}$ and $(\Lambda^2g)^\vee=\Lambda^2(g^\vee)$, this says that
$g^\vee$ maps the plane $P_{a'}(\pi_2(s))=\Span(\ev_{\pi_2(s)},\ev'_{\pi_2(s)})\subset
V_{a'}^\vee$ onto the plane $P_a(\pi_1(s))\subset V_a^\vee$, for all $s$ near $\tilde x$; these
planes are the tangent lines of the two curves $\mathrm{dev}$.  Choose $s_1$ near $\tilde x$ with
$\pi_1'(s_1)\ne0\ne\pi_2'(s_1)$; ramification points are isolated.  Near $s_1$,
$B_a(s)=\ev_{\pi_1(s)}\wedge\ev'_{\pi_1(s)}$ and $B(s)=g^\vee\ev_{\pi_2(s)}\wedge
g^\vee\ev'_{\pi_2(s)}$ are two holomorphic nowhere zero representatives of the same family of
planes.  The condition $x\wedge\frac{d}{ds}B=0$ for $x$ in the plane does not depend on the
representative: if $\tilde B=\mu B$, then $\frac{d}{ds}\tilde B=\mu'B+\mu\frac{d}{ds}B$ and
$x\wedge B=0$.  By Lemma~\ref{lem:81.23}, applied with the reparametrization
$t=\pi_1(s)$ and $v(t)=\ev_t$, and with $t=\pi_2(s)$ and $v(t)=g^\vee\ev_t$ (for which
$v,v',v''$ are independent at ordinary points), the set of such $x$ is $\C\ev_{\pi_1(s)}$, and it
is also $\C\,g^\vee\ev_{\pi_2(s)}$.  Hence $g^\vee\ev_{\pi_2(s)}\in\C^\times\ev_{\pi_1(s)}$ for $s$
near $s_1$, and $\Phi$ respects the period map at the point $s_1\in\tilde\Phi^\circ$.
\end{proof}

Both kinds of relation occur for the functions $y_2/y_1$ and
$\mathrm{Wr}(y_1,y_3)/\mathrm{Wr}(y_1,y_2)$, for linearly independent $y_1,y_2,y_3\in V_a$; the
latter is a ratio of two linearly independent elements of $\mathcal W_a$, because
$\mathrm{Wr}(y_1,y_3)=\lambda\,\mathrm{Wr}(y_1,y_2)$ would give
$(y_3/y_1)'=\lambda(y_2/y_1)'$, so $y_3-\lambda y_2\in\C y_1$.

\subsection{Orbifold coverings and the commensurator}
\label{sec:81.10}

For orbifolds and orbifold coverings we follow \cite[Chapter~13]{Thu80}: a local orbifold
covering at a point is modelled on $\xi\mapsto\xi^e$ from a cone point of order $m/e$ onto a
cone point of order $m$ \cite[Definition~13.2.2]{Thu80}; every orbifold covered by a
simply connected one has a universal orbifold covering, with the lifting property
\cite[Proposition~13.2.4]{Thu80}; and for a covering with $k$ sheets
$\chi^{\mathrm{orb}}$ is multiplied by $k$ \cite[Proposition~13.3.4]{Thu80}.  For a surface with
$c$ punctures (cusps) and cone points of orders $m_i$ on an underlying surface of genus $g$,
\[
  \chi^{\mathrm{orb}}=2-2g-c-\textstyle\sum_i(1-1/m_i)
\]
\cite[(13.3.4)]{Thu80}, where the underlying surface with its punctures has Euler characteristic
$2-2g-c$.

\emph{Uniformization of the base.}  Let $\Delta=\Delta(5,\infty,\infty)\subset\mathrm{PSL}_2(\R)$
be the orientation-preserving subgroup of the group generated by the reflections in the sides of
a hyperbolic triangle $T$ with angles $\pi/5,0,0$; it is a Fuchsian group, generated by
$\delta_1,\delta_2,\delta_3$ with the relations $\delta_1^5=\delta_1\delta_2\delta_3=1$
\cite[\S1, p.~3]{NV17}.  The quotient $\Delta\backslash\mathbf H$ is the union of $T$ and of its
reflection in one side, glued along the other two sides: a sphere with two punctures (the images
of the two ideal vertices, which are cusps) and one cone point of order $5$.  With the complex
structure induced from $\mathbf H$ and the punctures filled in, it is a compact Riemann surface
of genus $0$, hence isomorphic to $\mathbf P^1$, and a M\"obius transformation carries the cone
point to $\infty$ and the two cusps to $0$ and $5^{-5}$.  So $\mathfrak B'=\mathfrak
B\smallsetminus\{0,5^{-5}\}$, with the cone point of order $5$ at $\infty$, is isomorphic as an
orbifold to $\Delta\backslash\mathbf H$; we fix the quotient map $q_\Delta\colon\mathbf
H\to\mathfrak B'$.  By \cite[Proposition~13.3.2]{Thu80}, $q_\Delta$ is a universal orbifold
covering of $\mathfrak B^{\mathrm{orb}}$ with deck group $\Delta$.

\begin{lemma}\label{lem:81.25}
Let $\Phi$ respect the period map, with $\tilde x$ over $(a,a')$ and $g$ as in
Definition~\ref{def:81.18}(a).  Let $\hat\Phi\to\tilde\Phi^\circ$ be a universal covering,
and $\hat D_a,\hat D_{a'}\colon\hat\Phi\to\mathbf P^3$ the analytic continuations of
$\mathrm{dev}_a\circ\pi_1$ and $\mathrm{dev}_{a'}\circ\pi_2$, in fixed bases of $V_a$, $V_{a'}$.
Then $\hat D_{a'}=[g^\vee]^{-1}\circ\hat D_a$ on $\hat\Phi$, and for every loop $\gamma$ in
$\tilde\Phi^\circ$ based at $\tilde x$,
$[\rho_{a'}(\pi_2\circ\gamma)]=[g\,\rho_a(\pi_1\circ\gamma)\,g^{-1}]$ in $\PGL(V_{a'})$.
\end{lemma}

\begin{proof}
The first assertion is the identity theorem on the connected manifold $\hat\Phi$.  For the
second, write $\rho_a=\rho_a(\pi_1\circ\gamma)$, $\rho_{a'}=\rho_{a'}(\pi_2\circ\gamma)$,
$e_a(s)=\ev_{\pi_1(s)}$ and $e_{a'}(s)=\ev_{\pi_2(s)}$.  The continuation of $f\circ\pi_1$ along
$\gamma$ is $(\rho_af)\circ\pi_1$, so the continuation of $e_a$ along $\gamma$ is $\rho_a^\vee
e_a$, and likewise for $e_{a'}$.  Continuing $g^\vee e_{a'}(s)=\lambda(s)e_a(s)$, with $\lambda$
holomorphic and nowhere zero, gives $g^\vee\rho_{a'}^\vee e_{a'}(s)=\tilde\lambda(s)\rho_a^\vee
e_a(s)$.  So $M=(\rho_a^\vee)^{-1}g^\vee\rho_{a'}^\vee(g^\vee)^{-1}$ maps each $e_a(s)$ to
$(\tilde\lambda/\lambda)(s)\,e_a(s)$.  The function $\tilde\lambda/\lambda$ is holomorphic and
takes only eigenvalues of $M$ as values, so it is constant; and the $e_a(s)$ span $V_a^\vee$, so
$M$ is a scalar.  Taking transposes, $\rho_{a'}$ is a scalar multiple of $g\rho_ag^{-1}$.
\end{proof}

\begin{lemma}\label{lem:81.26}
For $a\in\mathfrak B\smallsetminus\{0,5^{-5}\}$ let $\xi_a$ be the orbifold chart at $a$:
$\xi_a=\mathsf z-a$ if $a\in\mathfrak B^\circ$, and $\xi_\infty$ with $\xi_\infty^5=1/\mathsf z$.
Every branch of the developing map near $a$ is, in the chart $\xi_a$, a single-valued
holomorphic immersion $D_a$ of a disc around $0$ into $\mathbf P^3$.
\end{lemma}

\begin{proof}
For $a\in\mathfrak B^\circ$ this is the immersion property of $\mathrm{dev}_a$.  At $\infty$, put
$w=1/\mathsf z$.  Since $\theta=-w\,d/dw$, the operator $w\cL$ is $w\,(w\frac d{dw})^4-5^5
\prod_{j=1}^4(\frac j5-w\frac d{dw})$, so the exponents of $\cL$ at $w=0$ are the roots
$\frac15,\frac25,\frac35,\frac45$ of $\prod_j(\frac j5-s)$.  They are pairwise incongruent modulo
$\Z$, so by the Frobenius method \cite[Theorems~4.12 and~4.13, and (4.115)--(4.117)]{Tes12} there is a basis of solutions near $\infty$ of the form
$y_j=w^{j/5}h_j(w)$, $j=1,\dots,4$, with $h_j$ convergent near $0$ and $h_j(0)\ne0$, without
logarithms.  In the chart $\xi=\xi_\infty$, $y_j=\xi^jh_j(\xi^5)$ is single-valued, so the local
monodromy becomes trivial on the $\xi$-disc.  Any branch of the developing map near $\infty$ is,
up to a constant projective transformation,
$[\xi h_1:\xi^2h_2:\xi^3h_3:\xi^4h_4]=[h_1:\xi h_2:\xi^2h_3:\xi^3h_4]$ (with $h_j$ evaluated at
$\xi^5$), which is holomorphic at $\xi=0$; in the affine chart where the first coordinate is $1$,
its derivative at $0$ is $(h_2(0)/h_1(0),0,0)\ne0$.
\end{proof}

\begin{proposition}\label{prop:81.27}
Let $\Phi$ respect the period map, and let $x\in\tilde\Phi$ lie over $(a,a')$, with ramification
indices $e_1,e_2$ of $\pi_1,\pi_2$ at $x$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $a$ is a cusp if and only if $a'$ is a cusp, and then $a=a'$.
\item If $a$ and $a'$ are not cusps, then $e_1\mid n(a)$, $e_2\mid n(a')$ and
  $n(a)/e_1=n(a')/e_2\in\{1,5\}$.  The cases are: $(n(a),n(a'))=(1,1)$ with $(e_1,e_2)=(1,1)$;
  $(5,1)$ with $(5,1)$; $(1,5)$ with $(1,5)$; and $(5,5)$ with $(1,1)$ or $(5,5)$.
\item Give each point $x$ of $\tilde\Phi'=\tilde\Phi\smallsetminus\pi_1^{-1}(\{0,5^{-5}\})$ the
  order $n(x)=n(a)/e_1$.  Then $\pi_1,\pi_2\colon\tilde\Phi'\to\mathfrak B'$ are orbifold
  coverings, of equal degree.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\gamma$ be a small loop around $x$ in $\tilde\Phi^\circ$, joined to $\tilde x$ by a path.
Then $\pi_1\circ\gamma$ is freely homotopic in $\mathfrak B^\circ$ to $\gamma_a^{e_1}$, where
$\gamma_a$ is a small loop around $a$ (trivial if $a\in\mathfrak B^\circ$), and likewise for
$a'$.  So, by Lemma~\ref{lem:81.25}, $M_{a'}^{e_2}$ is conjugate to $\lambda M_a^{e_1}$ for
some $\lambda\in\C^\times$, where $M_a$ and $M_{a'}$ are local monodromies at $a$ and $a'$.  If
$a$ is a cusp, $M_a^{e_1}$ is unipotent and $\ne1$, a nontrivial unipotent matrix having infinite
order.  If $a'$ is not a cusp, $M_{a'}^{e_2}$ has finite order, hence is semisimple, while $\lambda$
times a nontrivial unipotent matrix is not semisimple.  This is a contradiction, and by symmetry
cusps lie over cusps.  If both are cusps, comparing eigenvalues gives $\lambda=1$, and in
characteristic zero a power $M^e$ ($e\ge1$) of a unipotent matrix $M$ has the Jordan type of $M$
($\log M^e=e\log M$).  The Jordan types at $0$ and at $5^{-5}$ are $(4)$ and $(2,1,1)$
(\S\ref{sec:81.8}), so $a=a'$.

(b) Let $r$ be a local parameter of $\tilde\Phi$ at $x$, $n_0=n(a)n(a')\in\{1,5,25\}$, and
$r=\varrho^{n_0}$.  Then $\alpha(\varrho)=\xi_a(\pi_1)$ and $\beta(\varrho)=\xi_{a'}(\pi_2)$ are
holomorphic in $\varrho$, of orders $n_0e_1/n(a)$ and $n_0e_2/n(a')$ (at $a=\infty$,
$1/\mathsf z\circ\pi_1=r^{e_1}\cdot(\text{unit})$, and $\xi_\infty\circ\pi_1=
\varrho^{n_0e_1/5}(\text{unit})^{1/5}$ for a branch of the fifth root).  On a sector of the
punctured $\varrho$-disc, which lies over $\tilde\Phi^\circ$, Lemma~\ref{lem:81.25},
continued along a path from $\tilde x$, gives $D_{a'}(\beta(\varrho))=G\cdot D_a(\alpha(\varrho))$
for branches $D_a,D_{a'}$ as in Lemma~\ref{lem:81.26} and a fixed $G\in\PGL_4(\C)$ (a branch
of $\mathrm{dev}$ near $a$ is a constant projective transform of $D_a\circ\xi_a$).  Both sides
are single-valued and holomorphic on the whole $\varrho$-disc (Lemma~\ref{lem:81.26}), so the
identity holds there.  The immersions $D_a$, $D_{a'}$ embed small discs as smooth curve germs
$C_a,C_{a'}\subset\mathbf P^3$.  The germ $\varrho\mapsto D_{a'}(\beta(\varrho))$ is nonconstant,
$\beta$ being nonconstant and $D_{a'}$ an immersion, so its image is an irreducible germ of
dimension $1$ contained in the smooth curve germs $G\cdot C_a$ and $C_{a'}$; hence
$G\cdot C_a=C_{a'}$ as germs.  So $\chi=D_{a'}^{-1}\circ G\circ D_a$ is a biholomorphic germ
$(\C,0)\to(\C,0)$ with $\beta=\chi\circ\alpha$, and comparing orders,
\begin{equation}\label{eq:81.5}
  e_1/n(a)=e_2/n(a').
\end{equation}
Now use that $\tilde\Phi$ is the normalization of $\Phi$: the branch of $\Phi$ at $(a,a')$ that
corresponds to $x$ is the image of the $r$-disc under $(\pi_1,\pi_2)$, and the germ of
$\tilde\Phi$ at $x$ is the normalization of that branch.
\begin{itemize}
\item $(1,1)$: the branch is the graph $\{(\xi_a,\chi(\xi_a))\}$, which is smooth and projects
  isomorphically to the $\xi_a$-axis; so $e_1=1$, and $e_2=1$ by \eqref{eq:81.5}.
\item $(5,1)$: in the coordinates $(w,\xi_{a'})$, $w=1/\mathsf z$, the branch is the image of
  $\xi\mapsto(\xi^5,\chi(\xi))$, which is injective and immersive ($\chi'(0)\ne0$).  Its
  normalization is the $\xi$-disc, so $e_1=5$ and $e_2=1$.  The case $(1,5)$ is symmetric.
\item $(5,5)$: in the coordinates $(w,w')$ the branch is the image of
  $\xi\mapsto(\xi^5,\chi(\xi)^5)$.  The set $H=\{\zeta\in\mu_5:\chi(\zeta\xi)^5\equiv\chi(\xi)^5\}$
  is a subgroup (apply the identity at $\zeta_2\xi$), and since $5$ is prime, $H=1$ or $H=\mu_5$.
  If $H=\mu_5$, then for each $\zeta$ the function $\chi(\zeta\xi)/\chi(\xi)$ is continuous on the
  punctured disc ($\chi$ vanishes only at $0$) with values in $\mu_5$, hence constant,
  $=\varepsilon_\zeta$; differentiating $\chi(\zeta\xi)=\varepsilon_\zeta\chi(\xi)$ at $0$ gives
  $\varepsilon_\zeta=\zeta$.  So $\chi(\xi)=\xi\,k(\xi^5)$ with $k(0)=\chi'(0)\ne0$, and the
  branch is the graph of $u\mapsto u\,k(u)^5$, whose derivative at $0$ is $k(0)^5\ne0$; it is
  smooth and isomorphic to both axes, so $e_1=e_2=1$.  If $H=1$, then for each $\zeta\ne1$ the
  function $\chi(\zeta\xi)^5-\chi(\xi)^5$ is not identically zero and has isolated zeros, so
  $\xi\mapsto(\xi^5,\chi(\xi)^5)$ is injective on a small punctured disc.  A holomorphic
  parametrization of a branch that is injective off $0$ is its normalization (it factors through
  the normalization with degree $1$), so $e_1=5$ and $e_2=5$.
\end{itemize}
In every case $n(a)/e_1=n(a')/e_2\in\{1,5\}$.

(c) By (a), $\pi_1^{-1}(\mathfrak B')=\tilde\Phi'=\pi_2^{-1}(\mathfrak B')$, so both maps are
finite and proper onto $\mathfrak B'$.  By (b), their local models are $\xi\mapsto\xi^e$ from a
cone point of order $n/e$ onto a cone point of order $n$, with the same order $n(x)$ read from
either side.  That is the definition of an orbifold covering \cite[Definition~13.2.2]{Thu80}.
Finally $\chi^{\mathrm{orb}}(\tilde\Phi')=\deg\pi_i\cdot\chi^{\mathrm{orb}}(\mathfrak
B^{\mathrm{orb}})$ for $i=1,2$, and $\chi^{\mathrm{orb}}(\mathfrak B^{\mathrm{orb}})=-\frac45\ne0$,
so $\deg\pi_1=\deg\pi_2$.
\end{proof}

\begin{proposition}\label{prop:81.28}
If $\Phi$ respects the period map, there is an element $g$ of the commensurator
$\mathrm{Comm}(\Delta)$ of $\Delta$ in $\mathrm{PSL}_2(\R)$ such that the image of $\tilde\Phi'$ in
$\mathfrak B\times\mathfrak B$ is $\{(q_\Delta(\varsigma),q_\Delta(g\varsigma)):\varsigma\in\mathbf
H\}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:81.27}(c), $\tilde\Phi'$ with the orders $n(x)$ is an orbifold
covering of $\mathfrak B^{\mathrm{orb}}$, so it has the universal orbifold covering $\mathbf H$:
$\tilde\Phi'=\Gamma_\Phi\backslash\mathbf H$, with quotient map $q_\Phi$
\cite[Proposition~13.2.4]{Thu80}.  The map $\pi_1\circ q_\Phi$ is an orbifold covering from the
simply connected $\mathbf H$, hence a universal one, so $\pi_1\circ q_\Phi=q_\Delta\circ\psi_1$ for
some $\psi_1\in\mathrm{Aut}(\mathbf H)=\mathrm{PSL}_2(\R)$ (the isomorphism is holomorphic, being
locally a branch of $q_\Delta^{-1}$ composed with a holomorphic map).  Replacing $q_\Phi$ by
$q_\Phi\circ\psi_1^{-1}$ we may assume $\psi_1=1$.  Likewise, $\pi_2\circ q_\Phi$ is an orbifold
covering, by Proposition~\ref{prop:81.27}(b), (c), so $\pi_2\circ q_\Phi=q_\Delta\circ g$
with $g\in\mathrm{PSL}_2(\R)$.  For $\gamma\in\Gamma_\Phi$,
$q_\Delta\circ\gamma=\pi_1\circ q_\Phi\circ\gamma=q_\Delta$, so $\gamma\in\Delta$; and
$q_\Delta\circ g\gamma=\pi_2\circ q_\Phi\circ\gamma=q_\Delta\circ g$, so $g\gamma g^{-1}\in\Delta$.
Hence $\Gamma_\Phi\subset\Delta\cap g^{-1}\Delta g$, of index $\deg\pi_1$ in $\Delta$ and
$\deg\pi_2$ in $g^{-1}\Delta g$, both finite; so $g\in\mathrm{Comm}(\Delta)$.  The description of
the image follows from $\pi_1\circ q_\Phi=q_\Delta$ and $\pi_2\circ q_\Phi=q_\Delta\circ g$.
\end{proof}

\subsection{The commensurator of the uniformizing group}
\label{sec:81.11}

We use Margulis's notion of arithmeticity \cite[Definition~(5.1.19) and Remark~(5.2.3)]{Morris}: a
lattice $\Gamma\subset\mathrm{PSL}_2(\R)$ is \emph{arithmetic} if there are a connected semisimple
algebraic group $H$ over $\Q$ and a continuous surjective homomorphism
$\psi\colon H(\R)^\circ\to\mathrm{PSL}_2(\R)$ with compact kernel such that
$\psi(H(\Z)\cap H(\R)^\circ)$ is commensurable with $\Gamma$.  By Margulis's commensurability
criterion \cite[(16.3.3)]{Morris}, applied to the connected simple group $\mathrm{PSL}_2(\R)$, which
has no compact factor and in which every lattice is irreducible, a lattice $\Gamma$ is arithmetic
if and only if its commensurator is dense in $\mathrm{PSL}_2(\R)$.

\begin{lemma}\label{lem:81.29}
The lattice $\Delta=\Delta(5,\infty,\infty)$ is not arithmetic in $\mathrm{PSL}_2(\R)$.
\end{lemma}

\begin{proof}
Suppose that $(H,\psi)$ is as in the definition, and put $\Lambda=\psi(H(\Z)\cap H(\R)^\circ)$.

\emph{Step 1: $H$ is isotropic over $\Q$.}  The group $\Delta$ contains parabolic elements, so
$\Delta\backslash\mathbf H$ is not compact; hence neither is $\Lambda\backslash\mathrm{PSL}_2(\R)$,
$\Lambda$ being commensurable with $\Delta$.  This is a continuous image of $(H(\Z)\cap
H(\R)^\circ)\backslash H(\R)^\circ$, which is therefore not compact; since $H(\R)^\circ$ has
finite index in $H(\R)$, $H(\Z)$ is not cocompact in $H(\R)$, and by Godement's compactness
criterion \cite[(5.3.1) and (9.1.5)(3)]{Morris}, the $\Q$-rank of $H$ is positive.

\emph{Step 2: reduction to a split form of $A_1$ over $\Q$.}  $H$ is an almost direct product of
$\Q$-simple factors $H_1,\dots,H_r$.  The differential $d\psi\colon\Lie H(\R)\to\mathfrak{sl}_2(\R)$ is
onto, and its kernel is an ideal of compact type, being the Lie algebra of the compact group
$\ker\psi$; so exactly one simple ideal of $\Lie H(\R)$ is not of compact type.  Hence exactly
one factor, say $H_1$, has noncompact real points, and for $i\ge2$ the group $H_i(\R)^\circ$ is
compact and connected; its image under $\psi$ is a compact connected normal subgroup of
$\mathrm{PSL}_2(\R)$, hence trivial, so $H_i(\R)^\circ\subset\ker\psi$, and the arithmetic
subgroups of $H_i$ are finite.  Take $H_i(\Z)=H_i\cap H(\Z)$.  The $H_i$ commute, so multiplication
$\prod_iH_i(\R)^\circ\to H(\R)^\circ$ is a surjective homomorphism with finite kernel.  The group
$\prod_i\bigl(H_i(\Z)\cap H_i(\R)^\circ\bigr)$ is a lattice in the source
\cite[Theorem~(5.1.11)]{Morris}, so its image is a lattice in $H(\R)^\circ$; being contained in the
discrete group $H(\Z)\cap H(\R)^\circ$, it has finite index in it \cite[Exercise~4.1\#10]{Morris}.
Hence the restriction
$\psi_1$ of $\psi$ to $H_1(\R)^\circ$ is a continuous surjection with compact kernel, and
$\psi_1(H_1(\Z)\cap H_1(\R)^\circ)$ is commensurable with $\Lambda$, hence with $\Delta$.  So
$(H_1,\psi_1)$ is again as in the definition, and Step~1 applied to it shows that $H_1$ has
positive $\Q$-rank.  Replace $(H,\psi)$ by $(H_1,\psi_1)$.

The $\Q$-simple group $H$ is isogenous to $\Res_{k/\Q}H'$ for an absolutely almost simple group
$H'$ over a number field $k$ \cite[Proposition~(5.5.12) and Remark~(5.5.13); for the irreducibility
hypothesis, Exercise~5.3\#4(b), p.~97]{Morris}; so $H(\R)$ is
isogenous to $\prod_{v\mid\infty}H'(k_v)$, and the $\Q$-rank of $H$ is the $k$-rank of $H'$
\cite[Remark~(9.1.7)(4)]{Morris}, which is therefore positive.  A $k$-isotropic $H'$ contains a
nontrivial $k$-split torus, so $H'(k_v)$ is noncompact at every archimedean place $v$ of $k$; and
$\Lie H'(k_v)$ is a simple real Lie algebra, $H'$ being absolutely almost simple.  As only one
simple ideal of $\Lie H(\R)$ is noncompact, $k$ has exactly one archimedean place.  It is not
complex: then $\Lie H(\R)$ would be a complex simple Lie algebra viewed as a real one, which is
simple of even real dimension, and a surjection onto $\mathfrak{sl}_2(\R)$ with kernel of compact type would
be injective (its kernel is an ideal of a simple algebra, and is not everything), forcing
dimension $3$.  So $k$ has one real place and no complex place, and $k=\Q$.  Hence $H$ is an
absolutely almost simple group over $\Q$ with $\Lie H(\R)\cong\mathfrak{sl}_2(\R)$, a $\Q$-form of type
$A_1$; such a form is $\SL_1(D)$ for a quaternion algebra $D$ over $\Q$, up to isogeny, and it is
isotropic only if $D\cong M_2(\Q)$ \cite[Proposition~(6.2.4) and Exercise~6.2\#3]{Morris}.  So $H$
is isogenous to $\SL_2$ over $\Q$.  Every automorphism $\alpha$ of $\mathfrak{sl}_2(\R)$ is $\mathrm{Ad}(c)$ for some $c\in\PGL_2(\R)$:
as $uv=\tfrac12\tr(uv)+\tfrac12[u,v]$ for $u,v\in\mathfrak{sl}_2(\R)$ and $\alpha$ preserves the Killing
form $4\,\tr(uv)$, the map $1\oplus\alpha$ is an algebra automorphism of
$M_2(\R)=\R\oplus\mathfrak{sl}_2(\R)$, hence inner \cite[IV, Corollary~2.12]{MilCFT}.  Moreover a homomorphism of connected Lie groups is determined by its differential;
so $\psi$ is the standard projection followed by conjugation by some $c$, and $\Delta$ is
commensurable with $c\,\mathrm{PSL}_2(\Z)\,c^{-1}$.

\emph{Step 3: the commensurator of $\mathrm{PSL}_2(\Z)$ is rational.}  Let $\hat g\in\SL_2(\R)$
represent an element of $\mathrm{PSL}_2(\R)$ that commensurates $\mathrm{PSL}_2(\Z)$.  Since
$-1\in\SL_2(\Z)$, the preimage of a subgroup of finite index of $\mathrm{PSL}_2(\Z)$ is a subgroup
of finite index of $\SL_2(\Z)$ containing $-1$; so there is a subgroup $\Gamma'\subset\SL_2(\Z)$ of
finite index with $\hat g\Gamma'\hat g^{-1}\subset\SL_2(\Z)$.  It contains
$U=\begin{pmatrix}1&n\\0&1\end{pmatrix}$ and $L=\begin{pmatrix}1&0\\n&1\end{pmatrix}$ for some
$n\ge1$, and $1$, $U-1$, $L-1$, $(U-1)(L-1)$, which are $1$, $nE_{12}$, $nE_{21}$, $n^2E_{11}$, span
$M_2(\Q)$.  So conjugation by $\hat g$ maps $M_2(\Q)$, the $\Q$-span of $\Gamma'$, into the
$\Q$-span of $\SL_2(\Z)$, which is $M_2(\Q)$; it is an injective homomorphism of $\Q$-algebras,
hence an automorphism of $M_2(\Q)$, hence conjugation by some $r\in\GL_2(\Q)$ (Skolem--Noether, \cite[IV, Corollary~2.12]{MilCFT}).
Then conjugation by $\hat gr^{-1}$ is trivial on $M_2(\Q)$, hence on $M_2(\R)$, so $\hat g\in\R^\times
r$, and $\det r>0$.  So the commensurator of $\mathrm{PSL}_2(\Z)$ is contained in the image
$\PGL_2^+(\Q)$ of $\GL_2^+(\Q)$.  Commensurable groups have the same commensurator, so
$\Delta\subset\mathrm{Comm}(\Delta)\subset c\,\PGL_2^+(\Q)\,c^{-1}$.

\emph{Step 4: the element of order $5$.}  $\Delta$ contains an elliptic element $\delta$ of order
$5$, the generator at the cone point.  So $c^{-1}\delta c$ is the class of some $r\in\GL_2(\Q)$
with $r^5$ scalar and $r$ not scalar.  The matrix $r$ is not of the form $\lambda(1+N)$ with
$N\ne0$ nilpotent, since $(\lambda(1+N))^5=\lambda^5(1+5N)$ is not scalar; so $r$ is
diagonalizable, with eigenvalues $\lambda$ and $\lambda\zeta$ for a primitive fifth root of unity
$\zeta$.  Then $\tr(r)^2/\det(r)=\zeta+2+\zeta^{-1}\in\Q$; but
$\zeta+\zeta^{-1}=(-1\pm\sqrt5)/2\notin\Q$.  This contradiction proves the lemma.
\end{proof}

The conclusion of Lemma~\ref{lem:81.29} agrees with Takeuchi's classification: the
triple $(5,\infty,\infty)$ is not among the non-cocompact arithmetic triangle groups listed in
\cite[Theorem~3]{Tak77}; see also \cite[\S6.1.1]{NV17}.

\begin{lemma}\label{lem:81.30}
Let $\Gamma^+\subset\mathrm{PSL}_2(\R)$ be a Fuchsian group containing $\Delta$ with finite
index $k$.  Then $k\le2$, and $\Delta$ is normal in $\Gamma^+$.
\end{lemma}

\begin{proof}
The orbifold $\Delta\backslash\mathbf H$ covers $\mathfrak B^+=\Gamma^+\backslash\mathbf H$ with
degree $k$, so $\chi^{\mathrm{orb}}(\mathfrak B^+)=-4/(5k)$.  The underlying surface of
$\mathfrak B^+$, with its cusps filled in, has genus $0$, being the image of $\mathbf P^1$ under a
nonconstant holomorphic map (Riemann--Hurwitz).  It has $c\ge1$ cusps, as the parabolic elements
of $\Delta$ lie in $\Gamma^+$.  The cone point of order $5$ of $\mathfrak B^{\mathrm{orb}}$ maps to
a cone point of $\mathfrak B^+$ whose order $m_1$ is divisible by $5$: the stabilizer, of order
$5$, in $\Delta$ of a point of $\mathbf H$ lies in its stabilizer in $\Gamma^+$, which is cyclic of
order equal to the order of the cone point (the stabilizer of a point of $\mathbf H$ in a
Fuchsian group is a discrete subgroup of a conjugate of $\mathrm{PSO}(2)$, hence finite cyclic,
and it is the local group of the orbifold \cite[p.~302]{Thu80}).  With cone points of orders
$m_1,\dots,m_\ell$,
\[
  -\chi^{\mathrm{orb}}(\mathfrak B^+)=-2+c+\textstyle\sum_{i=1}^\ell(1-1/m_i)=\frac4{5k}.
\]
If $c\ge2$, then $-\chi^{\mathrm{orb}}\ge1-\frac15=\frac45$, so $k=1$.  Let $c=1$.  If $\ell=1$, then
$-\chi^{\mathrm{orb}}=-1/m_1<0$, which is impossible.  If $\ell\ge3$, then
$-\chi^{\mathrm{orb}}\ge-1+\frac45+\frac12+\frac12=\frac45$, so $k=1$ and $\Gamma^+=\Delta$, which
has two cusps; so this case does not occur.  If $\ell=2$, then $1-1/m_1-1/m_2=4/(5k)$ with $5\mid
m_1$.  For $k\ge4$ the right side is at most $\frac15$, while the left side is at least
$1-\frac15-\frac12=\frac3{10}$.  For $k=3$, $1/m_2=\frac{11}{15}-1/m_1\ge\frac{11}{15}-\frac15=
\frac8{15}>\frac12$, which is impossible.  For $k=2$, $1/m_1+1/m_2=\frac35$ with $m_1=5j$: $j=1$
gives $1/m_2=\frac25$, impossible; $j=2$ gives $m_2=2$; and $j\ge3$ gives $1/m_2\ge\frac35-\frac1{15}
>\frac12$, impossible.  So $k\le2$, and a subgroup of index at most $2$ is normal.
\end{proof}

\emph{The commensurator of $\Delta$ is discrete.}  Let $C$ be the closure of
$\mathrm{Comm}(\Delta)$ in $\mathrm{PSL}_2(\R)$, a closed subgroup containing $\Delta$.  Its Lie
algebra $\mathfrak c\subset\mathfrak{sl}_2(\R)$ is stable under $\mathrm{Ad}(\Delta)$.  The group $\Delta$
contains parabolic elements $u_1,u_2$ fixing the two different cusps of $T$.  For a parabolic
$u$, $\mathrm{Ad}(u)$ is unipotent on $\mathfrak{sl}_2(\R)$ with a single Jordan block (in a basis $E,H,F$
adapted to its fixed point, $\mathrm{ad}(E)$ maps $F\mapsto H\mapsto-2E\mapsto0$), so the
$\mathrm{Ad}(u)$-stable subspaces form the chain $0\subset\R E\subset\R E+\R H\subset\mathfrak{sl}_2(\R)$,
where $\R E+\R H$ is the Lie algebra of the stabilizer of the fixed point of $u$ in $\partial\mathbf
H$, and $\R E$ that of the unipotent radical.  For $u_1$ and $u_2$, which fix different points,
these lines and planes are different.  So $\mathfrak c$ is $0$ or $\mathfrak{sl}_2(\R)$.  By
Lemma~\ref{lem:81.29} and Margulis's criterion, $\mathrm{Comm}(\Delta)$ is not dense, so
$C\ne\mathrm{PSL}_2(\R)$; since $\mathrm{PSL}_2(\R)$ is connected, $\mathfrak c\ne\mathfrak{sl}_2(\R)$.
Hence $\mathfrak c=0$, $C$ is discrete, and $\mathrm{Comm}(\Delta)$ is a discrete group containing
the lattice $\Delta$, hence a Fuchsian group containing $\Delta$ with finite index, by
\cite[Exercise~4.1\#10]{Morris}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:81.19}(ii)}]
Let $\Phi$ respect the period map, and let $g\in\mathrm{Comm}(\Delta)$ be as in
Proposition~\ref{prop:81.28}.  By the paragraph above and Lemma~\ref{lem:81.30}, $g$
normalizes $\Delta$.  So $g$ induces an automorphism $f_g$ of the orbifold $\mathfrak B'$ with
$q_\Delta\circ g=f_g\circ q_\Delta$; it is a biholomorphic map of $\mathbf
P^1\smallsetminus\{0,5^{-5}\}$ onto itself, so it extends to a M\"obius transformation of
$\mathfrak B=\mathbf P^1$ that preserves $\{0,5^{-5}\}$.  By Proposition~\ref{prop:81.28},
the irreducible curve $\Phi$ contains the graph of $f_g$ over $\mathfrak B'$, so $\Phi$ is the
graph of $f_g$.  The map $f_g$ fixes $\infty$, the only cone point.  By
Proposition~\ref{prop:81.27}(a), applied at the point of $\tilde\Phi$ over $(0,f_g(0))$,
$f_g(0)=0$; so $f_g$ fixes $0$, $5^{-5}$ and $\infty$, and $f_g$ is the identity.  Hence
$\Phi=\Delta_{\mathfrak B}$.
\end{proof}

The bound of Lemma~\ref{lem:81.30} is attained.  The M\"obius transformation
$\iota(\mathsf z)=5^{-5}-\mathsf z$, the only one that fixes $\infty$ and exchanges $0$ and
$5^{-5}$, is an automorphism of $\mathfrak B^{\mathrm{orb}}$; it lifts to an element of
$\mathrm{PSL}_2(\R)$ normalizing $\Delta$ \cite[Proposition~13.2.4]{Thu80}, which is not in $\Delta$
because it acts nontrivially on $\Delta\backslash\mathbf H$.  So $\mathrm{Comm}(\Delta)$ contains
$\Delta$ with index $2$, and the graph of $\iota$ is excluded only by
Proposition~\ref{prop:81.27}(a): it puts the point of maximally unipotent monodromy over the
conifold point.

\subsection{Relations over $\Cp$}
\label{sec:81.12}

In this subsection $p$ is any prime different from $5$, and $\kappa$, $W$, $K_0$, $\Cp$ are as in
\S\ref{sec:81.1} for this $p$.  For a field $k\supset\Q$ and a point
$a\in\mathfrak B^\circ(k)$, let $V_a(k)$ be the space of solutions of $\cL$ in $k[[\mathsf z-a]]$.
It has dimension $4$, a solution being determined by its initial values in $k^4$, and
$V_a(k')=V_a(k)\otimes_kk'$ for every field $k'\supset k$; for $k=\C$, $V_a(\C)$ is the space
$V_a$ of \S\ref{sec:81.8}, since formal solutions at an ordinary point converge.  Put
$\mathcal W_a(k)=\mathrm{Wr}(\Lambda^2V_a(k))$.  A \emph{good residue disc} is a disc
$D=\{\mathsf z\in\Cp:\lvert\mathsf z-\mathsf z_0\rvert<1\}$ with $\mathsf z_0\in W$ whose reduction
is not $0$, $5^{-5}$ or $\infty$ in $\mathbf P^1(\kappa)$.

\begin{lemma}\label{lem:81.31}
Let $k\subset\Cp$ be a subfield, $\Phi\subset\mathfrak B\times\mathfrak B$ a geometrically
irreducible curve over $k$ with nonconstant projections, $\tilde x_0$ a $k$-point of its
normalization $\tilde\Phi$ over $(a_0,b_0)\in\mathfrak B^\circ(k)^2$, $s\in k(\tilde\Phi)$ a
uniformizer at $\tilde x_0$, and $K_k\subset V_{b_0}(k)\otimes V_{a_0}(k)$ the kernel of
$\mu\colon f\otimes g\mapsto(f\circ\pi_2)(g\circ\pi_1)\in k[[s]]$.  If $K_k\otimes_k\Cp$ contains a
nonzero tensor of rank at most $2$, then for every embedding $\iota\colon\bar k\to\C$ the complex
curve $\Phi^\iota$ carries a ratio relation of type V at $\tilde x_0^\iota$.  The same holds with
$\mathcal W_{b_0}(k)\otimes\mathcal W_{a_0}(k)$ and type W.
\end{lemma}

\begin{proof}
The map $\mu$ is $k$-linear, and each coefficient of $\mu(T)$ in $s$ is a $k$-linear functional of
$T$; so for every field $k'\supset k$, the kernel of the $k'$-linear extension of $\mu$, which is
the same construction over $k'$ (as $V(k')=V(k)\otimes_kk'$), is $K_k\otimes_kk'$.  The tensors of
rank at most $2$ in $\mathbf P(K_k)$ form a closed subvariety $Z$ defined over $k$, cut out by the
$3\times3$ minors (by the $3\times3$ minors of the $5\times5$ matrix in the case of $\mathcal W$).  By
hypothesis $Z$ has a $\Cp$-point, so $Z$ is a nonempty $k$-scheme and $Z(\bar k)\ne\emptyset$ by the
Nullstellensatz; this gives a nonzero tensor of rank at most $2$ in $K_k\otimes_k\bar k$.  Now
apply $\iota$.  Normalization commutes with the extensions $k\to\bar k\to\C$, because the
characteristic is $0$ and $\tilde\Phi$, being a normal curve over a perfect field, is smooth; so
$\tilde\Phi^\iota$ is the normalization of $\Phi^\iota$, $s^\iota$ is a uniformizer at $\tilde
x_0^\iota$, and $\Phi^\iota$ is a correspondence.  As $\cL$ has coefficients in $\Q$,
$V_{a_0^\iota}(\C)=V_{a_0}(\bar k)\otimes_\iota\C$, and likewise at $b_0^\iota$; composition commutes
with $\iota$, so the kernel of the formal multiplication map over $\C$ at $\tilde x_0^\iota$ is
$(K_k\otimes_k\bar k)\otimes_\iota\C$, and it contains the image of the tensor above, which is
nonzero of rank at most $2$.  Complex solutions at an ordinary point converge, $\pi_1,\pi_2$ are
algebraic, and $\cO_{\tilde\Phi^\iota,\tilde x_0^\iota}\to\C[[s^\iota]]$ is injective, so this
formal kernel is the kernel of $\mathrm{mult}_{\tilde x_0^\iota}$.  Finally $a_0^\iota,b_0^\iota\notin
\Sigma$, since $\Sigma$ is defined over $\Q$, so $\tilde x_0^\iota\in(\tilde\Phi^\iota)^\circ$.  The
case of $\mathcal W$ is the same.
\end{proof}

\begin{theorem}\label{thm:81.32}
Let $D$ be a good residue disc with centre $\mathsf z_0$, let $b_0\in\mathfrak B^\circ(\Cp)$, and let
$\mathsf h\in\Cp[[\mathsf z-\mathsf z_0]]$ with $\mathsf h(\mathsf z_0)=b_0$.  Let $y_1,y_2\in
V_{\mathsf z_0}(\Cp)$ and $Y_1,Y_2\in V_{b_0}(\Cp)$ be pairs of linearly independent solutions, let
$c\in\Cp^\times$, and suppose that
\begin{itemize}
\item[\textup{(V)}] $(Y_2/Y_1)\circ\mathsf h=c\cdot y_2/y_1$, or
\item[\textup{(W)}] $(W_2/W_1)\circ\mathsf h=c\cdot w_2/w_1$, with $w_1,w_2\in\mathcal W_{\mathsf
  z_0}(\Cp)$ and $W_1,W_2\in\mathcal W_{b_0}(\Cp)$ pairs of linearly independent elements \textup{(}for
  instance $w_i=\mathrm{Wr}(y_1,y_{i+1})$ and $W_i=\mathrm{Wr}(Y_1,Y_{i+1})$ for linearly independent
  triples of solutions\textup{)},
\end{itemize}
as identities in $\Cp((\mathsf z-\mathsf z_0))$.  If $\mathsf h$ is algebraic over $\Cp(\mathsf
z)$, then $\mathsf h(\mathsf z)=\mathsf z$.
\end{theorem}

\begin{proof}
Write $x=\mathsf z-\mathsf z_0$.  \emph{$\mathsf h$ is not constant.}  (V) and (W) are identities
of Laurent series, so their left sides are defined: $Y_1\circ\mathsf h\ne0$ in case (V), and
$W_1\circ\mathsf h\ne0$ in case (W).  If $\mathsf h$ were the constant $b_0$, the left side would then
be a constant, while $y_2/y_1$ and $w_2/w_1$, ratios of linearly independent elements, are not
constant (for the Wronskian example, see the end of \S\ref{sec:81.9}).

\emph{The field of definition.}  Suppose $F(\mathsf z,\mathsf h)=0$ with $F\in\Cp[\mathsf z,y]$
irreducible.  Since $\mathsf h$ is not constant, $F$ involves both variables.  Let $k\subset\Cp$ be
the field generated over $\Q$ by $\mathsf z_0$, $b_0$, $c$ and the coefficients of $F$, and $\bar k$
its algebraic closure in $\Cp$.  The polynomial $F(\mathsf z_0+x,y)$ is separable in $y$, and by the
Newton--Puiseux theorem over the algebraically closed field $\bar k$ of characteristic zero, all
its roots in an algebraic closure of $\Cp((x))$ are Puiseux series with coefficients in $\bar k$;
so $\mathsf h\in\bar k[[x]]$.  Finitely many coefficients of $\mathsf h$ distinguish it from the
other roots.  Let $k'$ be $k$ with these coefficients adjoined, a finite extension of $k$.  Then
$\mathrm{Gal}(\bar k/k')$ permutes the roots, since $F$ has coefficients in $k'$, and it fixes these
coefficients, so it fixes $\mathsf h$; hence $\mathsf h\in k'[[x]]$.  Replace $k$ by $k'$.  As $F$ is
irreducible over the algebraically closed field $\Cp$, it is irreducible over $\bar k$, so the
curve $\Phi\subset\mathfrak B\times\mathfrak B$ defined by $F$ is geometrically irreducible over $k$,
with nonconstant projections.  The branch $\{(\mathsf z,\mathsf h(\mathsf z))\}$ through
$(\mathsf z_0,b_0)$ is a graph over $\mathsf z$ defined over $k$; it gives a $k$-rational point
$\tilde x_0$ of $\tilde\Phi$, with uniformizer $s=x$, $\pi_1=\mathsf z$ and $\pi_2=\mathsf h$.  Here
$\mathsf z_0\in\mathfrak B^\circ$, as $D$ is good, and $b_0\in\mathfrak B^\circ$.

\emph{Conclusion.}  Cross-multiplying, (V) says that $T=Y_2\otimes y_1-c\,Y_1\otimes y_2$, a tensor
of rank $2$ in $V_{b_0}(\Cp)\otimes V_{\mathsf z_0}(\Cp)=(V_{b_0}(k)\otimes V_{\mathsf
z_0}(k))\otimes_k\Cp$, lies in the kernel of the $\Cp$-linear extension of $\mu$, which is
$K_k\otimes_k\Cp$ (first step of the proof of Lemma~\ref{lem:81.31}); (W) gives the same for
$W_2\otimes w_1-c\,W_1\otimes w_2$ in $\mathcal W$.  An embedding $\iota\colon\bar k\to\C$ exists,
$k$ being finitely generated.  By Lemma~\ref{lem:81.31}, $\Phi^\iota$ carries a ratio
relation of type V or W at $\tilde x_0^\iota$, and by Theorem~\ref{thm:81.19},
$\Phi^\iota=\Delta_{\mathfrak B}$.  So $F^\iota$ is a constant multiple of $y-\mathsf z$; as
$\iota$ is injective on the coefficients of $F$, $F$ is a constant multiple of $y-\mathsf z$, and
$\mathsf h(\mathsf z)=\mathsf z$.
\end{proof}

\subsection{Convergence of solutions on good residue discs}
\label{sec:81.13}

In this subsection and the next, $p\ne5$ is a prime, $\cO=\cO_{\Cp}$, $\mathfrak m$ is its maximal
ideal, and $r_p=p^{-1/(p-1)}$.  For $a\in\Cp$ and $r>0$ put $D(a,r^-)=\{\mathsf z\in\Cp:\lvert\mathsf
z-a\rvert<r\}$.  For $a\in\cO$ the \emph{residue disc} of $a$ is $D(a,1^-)$, the set of
$\mathsf z\in\cO$ with $\bar{\mathsf z}=\bar a$; two residue discs are equal or disjoint, and every
point of a residue disc is a centre of it.  As every class in $\Fpbar$ has its Teichm\"uller
representative in $W$, a residue disc $D(a,1^-)$ with $a\in\cO$ is a good residue disc
(\S\ref{sec:81.12}) if and only if $\bar a\ne0$ and $\bar a$ is not the reduction of
$5^{-5}$.  For a matrix $A$ over $\Cp$, $\lvert A\rvert$ is the largest absolute value of an entry.

\emph{Power series.}  For $f=\sum_{n\ge0}f_nx^n$ with $f_n$ matrices over $\Cp$, the \emph{radius}
is $R(f)=(\limsup\lvert f_n\rvert^{1/n})^{-1}\in[0,\infty]$, and for $t>0$ the \emph{Gauss norm} is
$\lVert f\rVert_t=\sup_n\lvert f_n\rvert t^n\in[0,\infty]$.  We say that $f$ \emph{converges on
$\lvert x\rvert\le t$} if $\lvert f_n\rvert t^n\to0$; this holds if $t<R(f)$, and it implies
$\lVert f\rVert_t<\infty$.  The Gauss norm is submultiplicative: the coefficient of $x^m$ in $fg$ is
$\sum_{i+j=m}f_ig_j$, and $\lvert f_ig_j\rvert t^m\le\lVert f\rVert_t\lVert g\rVert_t$; by the same
estimate a product of series converging on $\lvert x\rvert\le t$ converges there.  A
\emph{region} is a union $\mathcal R\subset\cO$ of residue discs.  A function (or matrix of
functions) on $\mathcal R$ is \emph{analytic} if on each residue disc $D(t_0,1^-)\subset\mathcal R$ it
is given by one power series in $\mathsf z-t_0$ converging on $D(t_0,1^-)$; by
Lemma~\ref{lem:81.35}(iv) below, its Taylor expansion $g_a$ at any $a\in D(t_0,1^-)$ then
converges on $\lvert x\rvert<1$ and represents it there.

\begin{lemma}\label{lem:81.33}
Let $(u_i)_{i\in I}$ be a countable family in $\Cp$ \textup{(}or of matrices\textup{)} with $u_i\to0$,
that is, for each $\epsilon>0$ only finitely many $\lvert u_i\rvert\ge\epsilon$.  Then the finite partial
sums converge, along the finite subsets of $I$, to a limit $\sum_Iu_i$ with
$\lvert\sum_Iu_i\rvert\le\sup\lvert u_i\rvert$.  For any partition $I=\bigsqcup_jI_j$, each
$(u_i)_{i\in I_j}$ is summable, the family of the sums tends to $0$, and
$\sum_j\sum_{I_j}u_i=\sum_Iu_i$.
\end{lemma}

\begin{proof}
For finite $F\subset F'$, $\lvert\sum_{F'}u_i-\sum_Fu_i\rvert\le\max_{F'\smallsetminus F}\lvert u_i\rvert$,
which is $<\epsilon$ once $F$ contains the finitely many $i$ with $\lvert u_i\rvert\ge\epsilon$; so the
net is Cauchy, and $\Cp$ is complete.  The same estimate, inside each $I_j$ and for unions of
finitely many $I_j$, gives the second statement.
\end{proof}

\begin{lemma}\label{lem:81.34}
$v(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor=(n-s_p(n))/(p-1)$, where $s_p(n)$ is the sum of the base-$p$
digits of $n$.  Hence $\lvert n!\rvert\ge r_p^n$.
\end{lemma}

\begin{proof}
$v(n!)=\sum_{k\le n}\#\{i\ge1:p^i\mid k\}=\sum_{i\ge1}\lfloor n/p^i\rfloor$.  With $n=\sum_jd_jp^j$,
$\lfloor n/p^i\rfloor=\sum_{j\ge i}d_jp^{j-i}$, and summing over $i\ge1$ gives
$\sum_jd_j(p^j-1)/(p-1)=(n-s_p(n))/(p-1)\le n/(p-1)$.
\end{proof}

\begin{lemma}\label{lem:81.35}
Let $f=\sum_nf_ny^n$ with $R(f)>0$, let $\gamma=\sum_{k\ge0}\gamma_kx^k$, let $t>0$ with $t<R(\gamma)$
and $\lVert\gamma\rVert_t<R(f)$, and write $\gamma^n=\sum_m\gamma^{(n)}_mx^m$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $m$ the family $(f_n\gamma^{(n)}_m)_n$ is summable.  With
  $(f\circ\gamma)_m=\sum_nf_n\gamma^{(n)}_m$ and $f\circ\gamma=\sum_m(f\circ\gamma)_mx^m$, we have
  $\lVert f\circ\gamma\rVert_t\le\sup_n\lvert f_n\rvert\lVert\gamma\rVert_t^n$, $f\circ\gamma$
  converges on $\lvert x\rvert\le t$, and $(f\circ\gamma)(x)=f(\gamma(x))$ for $\lvert x\rvert\le t$.
\item If $\gamma_0=0$, every $(f\circ\gamma)_m$ is a finite sum, and $f\circ\gamma$ is the formal
  composite, defined for every $f\in\Cp[[y]]$.
\item For $f,g$ each satisfying the hypothesis of \textup{(i)} with the same $t$,
  $(f+g)\circ\gamma=f\circ\gamma+g\circ\gamma$ and $(fg)\circ\gamma=(f\circ\gamma)(g\circ\gamma)$;
  for scalar $\gamma$, $(f\circ\gamma)'=(f'\circ\gamma)\gamma'$.  In case \textup{(ii)} these hold
  formally, for all $f,g$.
\item If $\lvert c\rvert<R(f)$, then $f_c=f\circ(c+y)$ converges on $\lvert y\rvert\le t$ for every
  $t<R(f)$, and $f_c(y)=f(c+y)$ there; so $R(f_c)\ge R(f)$.
\item If $\gamma_0=c$, then $f\circ\gamma=f_c\circ(\gamma-c)$, the right side being a formal composite.
\item A series that converges on $\lvert x\rvert\le t$ and vanishes at every $x$ with
  $\lvert x\rvert\le t$ is $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By submultiplicativity, $\lvert\gamma^{(n)}_m\rvert t^m\le\lVert\gamma\rVert_t^n$.  Choose $s$
with $\lVert\gamma\rVert_t<s<R(f)$; then $\lvert f_n\rvert s^n\le B$ for some $B$, and $\lvert
f_n\gamma^{(n)}_m\rvert t^m\le B(\lVert\gamma\rVert_t/s)^n\to0$ as $n\to\infty$, uniformly in $m$.  For
fixed $n$, choose $t<t'<R(\gamma)$; then $\lvert\gamma^{(n)}_m\rvert t^m\le\lVert\gamma\rVert_{t'}^n
(t/t')^m\to0$ as $m\to\infty$.  So for $\lvert x\rvert\le t$ the double family
$u_{n,m}=f_n\gamma^{(n)}_mx^m$ tends to $0$ in the sense of Lemma~\ref{lem:81.33}.  Evaluation is
multiplicative for series converging at $x$ (Lemma~\ref{lem:81.33} applied to the family
$\gamma_i\gamma_jx^{i+j}$, and induction on $n$), so summing over $m$ first gives
$f_n\gamma(x)^n$, and then over $n$ gives $f(\gamma(x))$, as $\lvert\gamma(x)\rvert\le\lVert\gamma
\rVert_t<R(f)$; summing over $n$ first gives $(f\circ\gamma)(x)$.  Lemma~\ref{lem:81.33} makes
the two equal.  The bound on $\lVert f\circ\gamma\rVert_t$ is the bound of
Lemma~\ref{lem:81.33} for each coefficient, and $\lvert(f\circ\gamma)_m\rvert
t^m\le\sup_n\lvert f_n\gamma^{(n)}_m\rvert t^m\to0$ as $m\to\infty$, by the two uniformities.
(ii) If $\gamma_0=0$, then $\gamma^{(n)}_m=0$ for $n>m$.  (iii) The identities are coefficient
identities, each a rearrangement of a family tending to $0$ (Lemma~\ref{lem:81.33}); for the
chain rule, $(m+1)(f\circ\gamma)_{m+1}=\sum_nnf_n[x^m](\gamma^{n-1}\gamma')$, the $m$-th coefficient
of $(f'\circ\gamma)\gamma'$, and $R(f')\ge R(f)$.  In case (ii) all sums are finite.  (iv) Take
$\gamma=c+x$; then $\lVert\gamma\rVert_t=\max(\lvert c\rvert,t)<R(f)$ for $t<R(f)$, and (i) applies.
(v) Both sides converge on $\lvert x\rvert\le t$: for the right side,
$\lVert\gamma-c\rVert_t\le\lVert\gamma\rVert_t<R(f)\le R(f_c)$, and by (ii) its coefficients are
those of the formal composite.  At such $x$ both sides take the value
$f(\gamma(x))=f_c(\gamma(x)-c)$, by (i) and (iv); apply (vi).  (vi) Let $g=\sum a_mx^m\ne0$
converge on $\lvert x\rvert\le t$, with $a_k$ its first nonzero coefficient.  For $0<\lvert
x\rvert<t$, $\lvert\sum_{m>k}a_mx^{m-k}\rvert\le(\lvert x\rvert/t)\sup_m\lvert a_m\rvert t^{m-k}$,
which is $<\lvert a_k\rvert$ for $\lvert x\rvert$ small, so $g(x)\ne0$; such $x$ exist, since
$\lvert\Cp^\times\rvert$ is dense in $\R_{>0}$.
\end{proof}

\begin{lemma}\label{lem:81.36}
Let $G=\sum_kG_kx^k\in M_n(\Cp[[x]])$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a unique $U\in M_n(\Cp[[x]])$ with $U'=GU$ and $U(0)=1$, and every formal $Y$ with
  $Y'=GY$ is $U\cdot Y(0)$.
\item If $\lvert G_k\rvert\le M_0$ for all $k$, then $R(U)\ge r_p/\max(1,M_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Comparing coefficients of $x^m$ in $Y'=GY$ gives $(m+1)Y_{m+1}=\sum_{k=0}^mG_kY_{m-k}$, which
determines $Y$ from $Y(0)$ in characteristic $0$; and $U\cdot Y(0)$ satisfies the same recursion
with the same initial term.  (ii) Put $M'=\max(1,M_0)$.  By induction $\lvert U_m\rvert\le
M'^m/\lvert m!\rvert$: this holds for $m=0$, and since $m!/(m-k)!$ is an integer,
$\lvert(m-k)!\rvert\ge\lvert m!\rvert$, so $\lvert U_{m+1}\rvert\le\lvert m+1\rvert^{-1}\max_kM_0M'^{m-k}
/\lvert(m-k)!\rvert\le M'^{m+1}/\lvert(m+1)!\rvert$.  By Lemma~\ref{lem:81.34},
$\lvert U_m\rvert\le(M'/r_p)^m$.
\end{proof}

For a matrix $G$ analytic near $a$, let $U_a$ be the solution of Lemma~\ref{lem:81.36}(i)
for the Taylor expansion $G_a$, and put $R(a)=R(U_a)$ and $\bar R(a)=\min(1,R(a))$.

\begin{theorem}\label{thm:81.37}
Let $\mathcal R$ be a region, and suppose given:
\begin{itemize}
\item[\textup{(H0)}] an $n\times n$ matrix $G$ analytic on $\mathcal R$, and a constant $M_0$ with
  $\lvert(G_a)_k\rvert\le M_0$ for every $a\in\mathcal R$ and every $k\ge0$;
\item[\textup{(H1)}] a map $\phi\colon\mathcal R\to\mathcal R$, analytic on $\mathcal R$, such that for
  every $a\in\mathcal R$, with $b=\phi(a)$ and $\gamma_a(x)=\phi_a(x)-b=\sum_{k\ge1}\gamma_{a,k}x^k$,
  \[
    \lvert\gamma_{a,k}\rvert\le p^{-1}\quad(1\le k\le p-1),\qquad\lvert\gamma_{a,k}\rvert\le1\quad(k\ge p);
  \]
\item[\textup{(H2)}] an $n\times n$ matrix $\Upsilon$ analytic on $\mathcal R$, with $\Upsilon(a)$
  invertible for every $a\in\mathcal R$, such that for every $a\in\mathcal R$, with $b=\phi(a)$,
  \begin{equation}\label{eq:81.6}
    \Upsilon_a'=G_a\Upsilon_a-\gamma_a'\cdot\Upsilon_a\cdot(G_b\circ\gamma_a)\qquad\text{in }M_n(\Cp[[x]]).
  \end{equation}
\end{itemize}
Then $R(a)\ge1$ for every $a\in\mathcal R$: the fundamental solution $U_a$ of $Y'=G_aY$, and hence
every formal solution at $a$, converges on the residue disc $D(a,1^-)$.
\end{theorem}

Here $G_b\circ\gamma_a$ is a formal composite (Lemma~\ref{lem:81.35}(ii)); by
Lemma~\ref{lem:81.35}(i) and (vi) it is the Taylor expansion at $a$ of $G\circ\phi$, so
\eqref{eq:81.6} is the Taylor expansion at $a$ of $\Upsilon'=G\Upsilon-\phi'\Upsilon(G\circ\phi)$.
By (H1), $\lVert\gamma_a\rVert_t\le\max(t/p,t^p)$ for $0<t<1$.

\begin{lemma}\label{lem:81.38}
Under \textup{(H0)--(H2)}, for $a\in\mathcal R$ and $b=\phi(a)$,
\[
  R(a)\ge\min\bigl(1,\;p\,R(b),\;R(b)^{1/p}\bigr),\qquad\text{with }\infty^{1/p}=\infty.
\]
\end{lemma}

\begin{proof}
Write $\gamma=\gamma_a$.  \emph{A formal solution.}  Put $\tilde Y=U_b\circ\gamma$, a formal composite
since $\gamma(0)=0$, and $Z=\Upsilon_a\tilde Y$.  By Lemma~\ref{lem:81.35}(iii),
$\tilde Y'=(U_b'\circ\gamma)\gamma'=((G_bU_b)\circ\gamma)\gamma'=\gamma'(G_b\circ\gamma)\tilde Y$, so
by \eqref{eq:81.6}
\[
  Z'=\Upsilon_a'\tilde Y+\Upsilon_a\tilde Y'=\bigl(G_a\Upsilon_a-\gamma'\Upsilon_a(G_b\circ\gamma)
  \bigr)\tilde Y+\gamma'\Upsilon_a(G_b\circ\gamma)\tilde Y=G_aZ .
\]
Also $Z(0)=\Upsilon(a)$, which is invertible, so by Lemma~\ref{lem:81.36}(i),
$U_a=\Upsilon_a\,(U_b\circ\gamma)\,\Upsilon(a)^{-1}$.

\emph{Convergence.}  Let $\rho=\min(1,pR(b),R(b)^{1/p})$ and $0<t<\rho$.  By (H1),
$\lVert\gamma\rVert_t\le\max(t/p,t^p)<R(b)$, and $R(\gamma)\ge1>t$; so $U_b\circ\gamma$ converges on
$\lvert x\rvert\le t$ (Lemma~\ref{lem:81.35}(i)).  By (H2), $\Upsilon_a$ converges on
$\lvert x\rvert<1$, hence on $\lvert x\rvert\le t$.  A product of series converging on
$\lvert x\rvert\le t$ converges there.  So $U_a$ converges on $\lvert x\rvert\le t$ for every
$t<\rho$, and $R(a)\ge\rho$.
\end{proof}

\begin{lemma}\label{lem:81.39}
Let $f(r)=\min(1,pr,r^{1/p})$ for $r\in(0,1]$.  Then $f$ is continuous and nondecreasing, $f(r)>r$
for $r<1$, and $f^{(n)}(r_0)\to1$ for every $r_0\in(0,1]$.
\end{lemma}

\begin{proof}
Continuity and monotonicity hold piece by piece, and for $0<r<1$ we have $pr>r$, $r^{1/p}>r$ and
$1>r$.  So $r_n=f^{(n)}(r_0)$ is nondecreasing and bounded by $1$; its limit $\ell\in(0,1]$
satisfies $f(\ell)=\ell$ by continuity, so $\ell=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:81.37}}]
Fix $a\in\mathcal R$ and put $a_j=\phi^{(j)}(a)\in\mathcal R$.  By (H0) and
Lemma~\ref{lem:81.36}(ii), $R(a_j)\ge r_0=r_p/\max(1,M_0)$ for every $j$, and $r_0<1$.
Lemma~\ref{lem:81.38} gives $\bar R(a_j)\ge f(\bar R(a_{j+1}))$: if $R(a_{j+1})>1$, the right
side of Lemma~\ref{lem:81.38} is $1=f(1)$.  Since $f$ is nondecreasing,
$\bar R(a)\ge f(\bar R(a_1))\ge\dots\ge f^{(n)}(\bar R(a_n))\ge f^{(n)}(r_0)$ for every $n$, and by
Lemma~\ref{lem:81.39} the right side tends to $1$.  So $R(a)\ge1$, and every formal solution
$U_a\cdot Y(0)$ converges on $D(a,1^-)$.
\end{proof}

\emph{The quintic operator in hypergeometric form.}  In the coordinate $u=5^5\mathsf z$ we have
$\theta=u\,d/du$, and Kedlaya's operator $P(\alpha;\beta)=u\prod_{i=1}^4(\theta+\alpha_i)-
\prod_{j=1}^4(\theta+\beta_j-1)$ \cite[Definition~3.1.1]{Ked21} with
$\alpha=(\tfrac15,\tfrac25,\tfrac35,\tfrac45)$ and $\beta=(1,1,1,1)$ is $-\cL$; its singular points
are $Z=\{0,1,\infty\}$ \cite[Proposition~3.1.10]{Ked21}.  Since $\lvert5\rvert=1$, the map
$\mathsf z\mapsto u$ is an isometry of $\Cp$; it carries good residue discs onto the residue discs
$D(a,1^-)$ with $\bar a\notin\{0,1\}$, and it preserves radii of convergence.  Let $e_1,\dots,e_4$
be the elementary symmetric functions of $\tfrac15,\dots,\tfrac45$, namely $2,\tfrac75,\tfrac25,
\tfrac{24}{625}$, which lie in $\Z[\tfrac15]$.  Then $P(\alpha;\beta)=(u-1)\theta^4+u(e_1\theta^3+
e_2\theta^2+e_3\theta+e_4)$, so $P/(u-1)=\theta^4+a_3\theta^3+a_2\theta^2+a_1\theta+a_0$ with
$a_{4-k}=e_ku/(u-1)$.  Let $\mathcal N$ be the $4\times4$ matrix with $-1$ on the superdiagonal, last
row $(a_0,a_1,a_2,a_3)$ and zeros elsewhere.  The solutions of $\mathcal N\mathbf v+\theta\mathbf v=0$
are exactly the vectors $\mathbf v=(y,\theta y,\theta^2y,\theta^3y)^{\mathsf T}$ with $\cL y=0$
\cite[Remark~2.1.2]{Ked21}; in $d/du$-form the system is $\mathbf v'=G\mathbf v$ with
$G=-\mathcal N/u$.  This is the connection $E$ attached to $P(\alpha;\beta)$, the trivial bundle of
rank $4$ on $X=\mathbf P^1\smallsetminus Z$ with $\nabla=\theta+\mathcal N$
\cite[Remark~2.1.4]{Ked21}.

\emph{Frobenius structures.}  We use the following theorem of Dwork in the form
\cite[Theorem~4.1.2]{Ked21}: if $\alpha,\beta$ and $\alpha',\beta'$ are sequences in $\Zp$ such that
$p\alpha$, $p\beta$ are congruent modulo $\Z$ to permutations of $\alpha'$, $\beta'$, then over
$\Qp(\pi_p)$, $\pi_p^{p-1}=-p$, there is a Frobenius intertwiner between the connections
corresponding to $P(\alpha;\beta)$ and $P(\alpha';\beta')$.  A Frobenius structure is an isomorphism
$\sigma^*E\cong E$ of vector bundles with connection on some subspace $\mathcal V$ of
$\mathbf P^{1,\mathrm{an}}$ whose complement is a union of closed discs, each contained in the open
unit disc around a point of $Z$ \cite[Definition~2.3.3]{Ked21}; its matrix is an invertible matrix
with entries in $\cO(\mathcal V)$ \cite[Remark~2.3.4]{Ked21}.  We read the Frobenius lift of
\cite[Theorem~4.1.2]{Ked21} as the standard lift $u\mapsto u^p$ (Kedlaya's own computations with
this intertwiner, in \cite[Remark~2.3.10, Corollary~4.2.4, Theorem~4.3.2]{Ked21}, are for the
standard lift); since $1\in Z$, the lift is read on $\mathcal V$ (cf.\ \cite[Remark~2.3.12]{Ked21}),
not on $\cO(X)$, which is immaterial on good residue discs.  Lemma~\ref{lem:81.40} below shows
that the argument does not depend on this reading.  We derive the horizontality identity directly;
the display (2.3.4.1) of \cite[Remark~2.3.4]{Ked21} in its third version omits a factor $\Phi$ in
its middle term, and the correct form is the one of its first two versions and of
\cite[Remark~2.3.10]{Ked21}.

\emph{Analytic functions on an open disc.}  Let $K'\subset\Cp$ be a finite extension of $\Qp$, let
$\mathcal V\subset\mathbf P^{1,\mathrm{an}}_{K'}$ be an admissible open, and let $t_0\in\cO_{K'}$ with
$D(t_0,1^-)\subset\mathcal V$.  The open disc is an admissible open of $\mathbf
P^{1,\mathrm{an}}_{K'}$ \cite[Example~2.2.8]{Con08}, hence of $\mathcal V$, and restriction is a ring
homomorphism \cite[\S2.2, Theorem~2.3.3, Examples~2.3.7, 2.4.2 and~2.4.4]{Con08}; the ring of
functions on the open disc is $\{\sum_ng_n(u-t_0)^n\in K'[[u-t_0]]:\lvert g_n\rvert r^n\to0\text{ for
every }r<1\}$ \cite[Example~8.3.1]{Ach20}, after recentring at $t_0$ \cite[Exercise~1.2.8(4)]{Con08}.
This homomorphism commutes with $d/du$.  Indeed, derivations of an affinoid algebra are
continuous: $a\mapsto a+\epsilon\,\delta(a)$ is a homomorphism into the affinoid algebra
$A[\epsilon]/(\epsilon^2)$, hence continuous \cite[Theorem~1.2.6]{Con08} (see also
\cite[Theorem~1.2 and Example~1.4]{Rac25}); as polynomials in $u$ are dense in the affinoid algebra
of each disc $\{\lvert u-t_0\rvert\le\lvert p\rvert^{1/m}\}$, $d/du$ acts termwise there, hence on the
open disc; and for
affinoid domains $W'\subset U'$, restriction followed by $d/du$ and $d/du$ followed by restriction are
continuous derivations $\cO(U')\to\cO(W')$ over the restriction map that agree on topological
generators of a rational domain (by the quotient rule), so they agree; and $\mathcal V$ has an
admissible covering by rational domains \cite[Theorem~2.2.5]{Con08}, along which one glues
\cite[Theorem~2.3.3]{Con08}.  At a point of $D(t_0,1^-)$ algebraic over $K'$ the value of a function
is the value of its series \cite[Theorem~1.2.6]{Con08}, and at the other points of $D(t_0,1^-)$ we
define the value to be that of the series.  Finally, all of this is compatible with base change to
a finite extension of $K'$ \cite[p.~475]{Con99}, \cite[Theorem~1.2.6, Example~2.3.7]{Con08}.

\begin{lemma}\label{lem:81.40}
Let $\mathcal R=\{u\in\cO:\bar u\notin\{0,1\}\}$, and let $\phi(u)=u^p+p\,g(u)$ with $g$ analytic
on $\mathcal R$ and $\lvert(g_a)_k\rvert\le1$ for all $a\in\mathcal R$ and all $k$.  Then $\phi$
satisfies \textup{(H1)} on $\mathcal R$; in particular so does $\phi(u)=u^p$.
\end{lemma}

\begin{proof}
$\gamma_a=[(a+x)^p-a^p]+p\,[g_a(x)-g_a(0)]$.  For $1\le k\le p-1$ both pieces have coefficients of
absolute value at most $p^{-1}$, since $p$ divides $\binom pk$; for $k\ge p$ both have coefficients
of absolute value at most $1$.  And $\phi(a)\equiv a^p\pmod{\mathfrak m}$, so $\phi(\mathcal
R)\subset\mathcal R$, Frobenius being injective on $\Fpbar$ and fixing $0$ and $1$.
\end{proof}

\begin{theorem}\label{thm:81.41}
Let $p\ne5$ be a prime and $D$ a good residue disc.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $a\in D$ and every formal solution $f\in\Cp[[\mathsf z-a]]$ of $\cL f=0$, the series
  $f$ converges at every point of $D$, that is, on $\{\lvert\mathsf z-a\rvert<1\}=D$.
\item If $f\ne0$, its radius of convergence is exactly $1$.
\item For $a,a'\in D$, re-expansion at $a'$ maps the formal solutions at $a$ bijectively onto the
  formal solutions at $a'$; so the solution space is one $4$-dimensional $\Cp$-space of analytic
  functions on $D$.
\item The same holds for the fundamental solution matrix of the companion system; Wronskians of
  solutions are analytic on $D$, and ratios of solutions are quotients of analytic functions on $D$.
\end{enumerate}
\end{theorem}

\begin{proof}
We work in $u=5^5\mathsf z$ on the region $\mathcal R=\{u\in\cO:\bar u\notin\{0,1\}\}$, the union of
the images of the good residue discs; for $a\in\mathcal R$, $\lvert a\rvert=\lvert a-1\rvert=1$.

\emph{(H0) with $M_0=1$.}  The entries of $G=-\mathcal N/u$ are $0$, $1/u$ (on the superdiagonal)
and $-a_j/u=-e_{4-j}/(u-1)$ (in the last row).  At $a\in\mathcal R$ the Taylor coefficients of $1/u$
and $1/(u-1)$ are $(-1)^ka^{-k-1}$ and $(-1)^k(a-1)^{-k-1}$, of absolute value $1$, and
$\lvert e_k\rvert\le1$ as $p\ne5$.  So $\lvert(G_a)_k\rvert\le1$ for all $a\in\mathcal R$ and $k\ge0$.

\emph{(H1).}  By Lemma~\ref{lem:81.40}, for $\phi(u)=u^p$, and for every lift of the form
considered there.

\emph{(H2).}  (a) The theorem of Dwork quoted above applies with $\alpha'=\alpha$, $\beta'=\beta$: these
lie in $\Zp$ as $p\ne5$; $j\mapsto pj\bmod5$ permutes $\{1,2,3,4\}$, so $p\alpha\equiv\alpha$ up to
permutation; and $p\beta\equiv\beta$.  So over $\Qp(\pi_p)$ there is a Frobenius structure on the
connection corresponding to $P(\alpha;\beta)$, on some $\mathcal V$ whose complement is a union of
closed discs, each contained in $D(0,1^-)$, $D(1,1^-)$ or $\{\lvert u\rvert>1\}$.  (b) It is a
structure on $E$: the dual of the connection corresponding to $P$ is the cyclic module
$F\{\theta\}/F\{\theta\}\cdot P$ \cite[Definition~2.1.5]{Ked21}, whose matrix in the basis
$1,\theta,\theta^2,\theta^3$ is $-\mathcal N^{\mathsf T}$, which is $E^\vee$ in the dual basis
\cite[Remark~2.1.4]{Ked21}; and if an isomorphism $\iota\colon\sigma^*E^\vee\cong E^\vee$ is meant,
with matrix $\Upsilon'$, then $(\iota^\vee)^{-1}\colon\sigma^*E\cong E$ is an isomorphism of
connections on the same $\mathcal V$, with matrix $(\Upsilon'^{\mathsf T})^{-1}$.  Either way we obtain $\iota\colon\sigma^*E\cong E$
on $\mathcal V$, with an invertible matrix $\Upsilon$ with entries in $\cO(\mathcal V)\otimes\Qp(\pi_p)$.
(c) On $E$, $\nabla_\theta v=\theta(v)+\mathcal Nv$; pulling back the connection form $\mathcal N\,du/u$
along $\phi$ gives $c_\sigma\,\mathcal N(\phi)\,du/u$ with $c_\sigma=u\phi'/\phi$, so on $\sigma^*E$,
$\nabla_\theta f=\theta(f)+c_\sigma\mathcal N(\phi)f$.  Applying $\nabla_\theta\circ\iota=
\iota\circ\nabla_\theta$ to the basis gives $\theta(\Upsilon)+\mathcal N\Upsilon-c_\sigma\Upsilon
\mathcal N(\phi)=0$; dividing by $u$ and using $G=-\mathcal N/u$, $G\circ\phi=-\mathcal N(\phi)/\phi$,
this is $\Upsilon'=G\Upsilon-\phi'\Upsilon(G\circ\phi)$.  (d) Every good residue disc in $u$ lies in
$\mathcal V$, since the complement of $\mathcal V$ does not meet $\mathcal R$.  Fix such a disc
$D(t_0,1^-)$ with $t_0$ its Teichm\"uller centre, and $K'=\Qp(\pi_p,t_0)$, finite over $\Qp$.  By
the paragraph on analytic functions on an open disc, the entries of $\Upsilon$ and $\Upsilon^{-1}$
restrict to power series in $u-t_0$ converging on $D(t_0,1^-)$, so $\Upsilon$ and $\Upsilon^{-1}$ are
analytic on $\mathcal R$, and $\Upsilon(a)$ is invertible for every $a\in\mathcal R$.  The identity of
(c) holds on $\mathcal V$, where both connections are defined, in particular on every good residue
disc ($\lvert u-1\rvert=\lvert u^p-1\rvert=1$ there); as restriction is a ring homomorphism commuting
with $d/du$, it gives \eqref{eq:81.6} at every $a\in\mathcal R$, the Taylor expansion of
$\mathcal N\circ\phi$ at $a$ being $\mathcal N_b\circ\gamma_a$ by Lemma~\ref{lem:81.35}(i) and
(vi).  (e) So (H0)--(H2) hold on $\mathcal R$, and by Theorem~\ref{thm:81.37},
$R(a)\ge1$ for every $a\in\mathcal R$.

(i) Let $a\in D$ and $f$ a formal solution.  Then $g(u)=f(u/5^5)$ is a formal solution of
$P(\alpha;\beta)$ at $5^5a\in\mathcal R$, and $(g,\theta g,\theta^2g,\theta^3g)^{\mathsf T}=U_{5^5a}\,
\mathbf v(5^5a)$, so $R(g)\ge1$; as $u=5^5\mathsf z$ preserves radii, $f$ converges on
$D(a,1^-)=D$.

(ii) Suppose $f\ne0$ and $R(f)>1$.  As $\lvert a\rvert\le1<R(f)$, the re-expansion $f_0$ of $f$ at
$0$ converges on $\lvert\mathsf z\rvert<R(f)$ (Lemma~\ref{lem:81.35}(iv)); it solves $\cL$,
because $\cL=\sum_kP_k(\mathsf z)(d/d\mathsf z)^k$ has polynomial coefficients and re-expansion commutes
with sums, products and derivatives (Lemma~\ref{lem:81.35}(iii)); and $f_0\ne0$
(Lemma~\ref{lem:81.35}(vi)).  The power-series solutions of $\cL$ at $0$ are $\Cp\cdot\mathcal
F_0$ (\S\ref{sec:81.15}: the coefficient of $\mathsf z^n$ in $\cL\sum c_n\mathsf z^n$ is
$n^4c_n-5\prod_{j=1}^4(5n-5+j)\,c_{n-1}$), so $R(\mathcal F_0)\ge R(f)>1$.  But by
Lemma~\ref{lem:81.34}, $v\bigl((5n)!/(n!)^5\bigr)=(5s_p(n)-s_p(5n))/(p-1)$, which at
$n=p^k$ is $(5-s_p(5))/(p-1)$, independent of $k$; so the coefficients do not tend to $0$ and
$R(\mathcal F_0)\le1$, a contradiction.

(iii) For $f\in V_a$, $R(f)\ge1>\lvert a'-a\rvert$, so the re-expansion $f_{a'}$ converges on $D$ and
takes the values of $f$ there (Lemma~\ref{lem:81.35}(iv)); it is a solution, as in (ii).  The
map is injective by Lemma~\ref{lem:81.35}(vi), and both spaces have dimension $4$
(Lemma~\ref{lem:81.36}(i)), so it is bijective.

(iv) The fundamental solution matrix converges on $D$ by (e); Wronskians are sums of products of
solutions and their derivatives.
\end{proof}

\subsection{Frobenius lifts of good residue discs}
\label{sec:81.14}

Let $D$ be a good residue disc with centre $\mathsf z_0\in W$, and $x=\mathsf z-\mathsf z_0$.  A
\emph{Frobenius lift on $D$} is a $\sigma$-semilinear ring endomorphism $\varphi$ of $W[[x]]$ with
$\varphi(x)\equiv x^p\pmod p$.  Write $\mathsf h(\mathsf z)=\mathsf z_0^\sigma+\varphi(x)\in W[[x]]$ for
the image of the coordinate; then $\varphi f=f^\sigma\circ\mathsf h$ and $\mathsf h(\mathsf
z)\equiv\mathsf z^p\pmod p$ in $W[[x]]$ (Frobenius is additive modulo $p$, and $\mathsf z_0^\sigma\equiv
\mathsf z_0^p$).  For a series $f=\sum f_nx^n$ with $f_n\in K_0$ we write $f^\sigma=\sum\sigma(f_n)
(\mathsf z-\mathsf z_0^\sigma)^n$.

\begin{lemma}\label{lem:81.42}
If $y\in V_{\mathsf z_0}(K_0)$, then $y^\sigma\in V_{\mathsf z_0^\sigma}(K_0)$.  If $y_1,y_2$ are
linearly independent, so are $y_1^\sigma,y_2^\sigma$.  Wronskians commute with $\sigma$.
\end{lemma}

\begin{proof}
$\cL$ has coefficients in $\Q$, so the coefficient recursion of $\cL$ at $\mathsf z_0^\sigma$ is the
image under $\sigma$ of the recursion at $\mathsf z_0$, and $\sigma$ commutes with $d/d\mathsf z$ on
coefficient sequences.  Independence is preserved because $\sigma$ is a field automorphism of $K_0$
applied to the initial values.
\end{proof}

\begin{corollary}\label{cor:81.43}
Let $D$ be a good residue disc with centre $\mathsf z_0\in W$, and let $\mathsf h\in W[[x]]$,
$x=\mathsf z-\mathsf z_0$, with $\mathsf h(\mathsf z_0+x)\equiv(\mathsf z_0+x)^p\bmod pW[[x]]$.  Put
$D^\sigma=\{\lvert\mathsf z-\mathsf z_0^\sigma\rvert<1\}$ and $b_0=\mathsf h(\mathsf z_0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D^\sigma$ is a good residue disc, $b_0\in D^\sigma$, and $\mathsf h$ maps $D$ into $D^\sigma$.
\item For $y\in V_{\mathsf z_0}(K_0)$, the series $y^\sigma\in V_{\mathsf z_0^\sigma}(K_0)$ converges on
  $D^\sigma$, and its re-expansion at $b_0$ is a solution at $b_0$.  Re-expansion at $b_0$ maps
  linearly independent solutions to linearly independent solutions, and commutes with Wronskians.
\item For every function $F$ analytic on $D^\sigma$, the substitution $F\circ\mathsf h\in\Cp[[x]]$ is
  well defined coefficientwise, converges on $D$, and equals the formal composite of the
  re-expansion $F_{c}$ of $F$ at $b_0$ with $\mathsf h-b_0\in xW[[x]]$.  Such $F$ include $y^\sigma$,
  Wronskians of the $y_i^\sigma$, and their products.  If $F_2\ne0$, then $F_2\circ\mathsf h\ne0$, and
  $(F_1\circ\mathsf h)/(F_2\circ\mathsf h)\in\Cp((x))$ is the formal composite of the Laurent series
  $F_{1,c}/F_{2,c}$ with $\mathsf h-b_0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $\sigma(\mathsf z_0)\equiv\mathsf z_0^p\pmod{pW}$, so the reduction of $\mathsf z_0^\sigma$ is
$\bar{\mathsf z}_0^p$; Frobenius is injective on $\Fpbar$ and fixes $0$, $\infty$ and the reduction of
$5^{-5}\in\Z_{(p)}$, so $D^\sigma$ is good.  Setting $x=0$ gives $b_0\equiv\mathsf z_0^p\equiv\mathsf
z_0^\sigma\pmod p$, so $b_0\in D^\sigma$.  For $\lvert x\rvert<1$, $\mathsf h(\mathsf z_0+x)-b_0=
\sum_{k\ge1}\mathsf h_kx^k$ with $\mathsf h_k\in W$ converges and has absolute value $<1$, so
$\mathsf h(D)\subset D(b_0,1^-)=D^\sigma$.  (b) By Lemma~\ref{lem:81.42},
$y^\sigma\in V_{\mathsf z_0^\sigma}(K_0)$; by Theorem~\ref{thm:81.41}(i) at the point $\mathsf
z_0^\sigma$ of the good disc $D^\sigma$ it converges on $D^\sigma$, and by
Theorem~\ref{thm:81.41}(iii) its re-expansion at $b_0$ is a solution.  That map is linear and
bijective (Theorem~\ref{thm:81.41}(iii)), so it preserves linear independence, and it commutes
with Wronskians by Lemma~\ref{lem:81.35}(iii).  (c) Write $F$ at $\mathsf z_0^\sigma$, so
$R(F)\ge1$, and put $\gamma(x)=\mathsf h(\mathsf z_0+x)-\mathsf z_0^\sigma\in W[[x]]$, with constant term
$c=b_0-\mathsf z_0^\sigma$, $\lvert c\rvert\le p^{-1}$.  For $0<t<1$, $\lVert\gamma\rVert_t\le\max(\lvert
c\rvert,t)<1\le R(F)$ and $R(\gamma)\ge1>t$.  By Lemma~\ref{lem:81.35}(i), $F\circ\gamma$ is
defined coefficientwise and converges on $\lvert x\rvert\le t$ for every $t<1$, that is, on $D$; by
Lemma~\ref{lem:81.35}(v), $F\circ\gamma=F_c\circ(\gamma-c)$, the formal composite of the
re-expansion at $b_0$ with $\mathsf h-b_0$.  Products and Wronskians are handled by
Lemma~\ref{lem:81.35}(iii).  If $F_2\ne0$, then $F_{2,c}\ne0$ by injectivity of re-expansion,
and $\mathsf h-b_0\ne0$, its coefficient of $x^p$ being $\equiv1\pmod p$; the lowest term of
$F_{2,c}\circ(\mathsf h-b_0)$ is $a_kd_j^kx^{jk}\ne0$, where $a_k$ and $d_j$ are the lowest nonzero
coefficients of $F_{2,c}$ and $\mathsf h-b_0$.  Composition with a nonzero element of $x\Cp[[x]]$ is
an injective ring homomorphism $\Cp[[y]]\to\Cp[[x]]$, so it extends to $\Cp((y))\to\Cp((x))$, and
$(F_1\circ\mathsf h)/(F_2\circ\mathsf h)$ is the formal composite of $F_{1,c}/F_{2,c}$ with $\mathsf
h-b_0$.
\end{proof}

\begin{theorem}\label{thm:81.44}
Let $p\ne5$, let $D$ be a good residue disc, $\varphi$ a Frobenius lift on $D$ with image coordinate
$\mathsf h$, and $y_1,y_2$ \textup{(}resp.\ $y_1,y_2,y_3$\textup{)} linearly independent solutions in
$V_{\mathsf z_0}(K_0)$.  Put $u=y_2/y_1$ \textup{(}type V\textup{)} or
$u=\mathrm{Wr}(y_1,y_3)/\mathrm{Wr}(y_1,y_2)$ \textup{(}type W\textup{)}.  If $u^\sigma\circ\mathsf h=c\cdot
u$ for some $c\in\Cp^\times$, then $\mathsf h$ is transcendental over $\Cp(\mathsf z)$, a fortiori
over $\Qbar(\mathsf z)$.  More generally, $u$ may be any element of $K_0((x))$ that is a ratio of two
linearly independent elements of $V_{\mathsf z_0}(\Cp)$, or of $\mathcal W_{\mathsf z_0}(\Cp)$.
Ordinarity of the disc is not assumed.
\end{theorem}

\begin{proof}
\emph{Reduction to $K_0$-rational solutions.}  Let $u\in K_0((x))$ be a ratio $y_2/y_1$ of linearly
independent $y_1,y_2\in V_{\mathsf z_0}(\Cp)=V_{\mathsf z_0}(K_0)\otimes_{K_0}\Cp$.  The set
$U_u=\{y\in V_{\mathsf z_0}(\Cp):u\,y\in V_{\mathsf z_0}(\Cp)\}$ is cut out by linear conditions with
coefficients in $K_0$ on the coordinates of $y$ in a basis of $V_{\mathsf z_0}(K_0)$ (that $uy$ has
no polar part and is killed by $\cL$), and it contains $y_1\ne0$; a system of linear equations with
coefficients in $K_0$ that has a nonzero solution over $\Cp$ has one over $K_0$.  So there is a
nonzero $y_1'\in U_u\cap V_{\mathsf z_0}(K_0)$, and $y_2'=u\,y_1'$ lies in $V_{\mathsf z_0}(K_0)$; as
$u$ is not constant, $y_1',y_2'$ are linearly independent, and $u=y_2'/y_1'$.  The same argument,
applied to the pairs $(w,w')\in\mathcal W_{\mathsf z_0}(\Cp)^2$ with $u\,w=w'$, which are the
solutions of a system of linear equations with coefficients in $K_0$ in the coordinates of $w$ and
$w'$ in a basis of $\mathcal W_{\mathsf z_0}(K_0)$ (a solution with $w=0$ has $w'=0$), in
$\mathcal W_{\mathsf z_0}(\Cp)=\mathcal W_{\mathsf z_0}(K_0)\otimes_{K_0}\Cp$ writes a ratio $w_2/w_1$ of
linearly independent elements as a ratio of linearly independent elements of $\mathcal W_{\mathsf
z_0}(K_0)$.  So it suffices to treat $u=y_2/y_1$ with $y_i\in V_{\mathsf z_0}(K_0)$, and $u=w_2/w_1$
with $w_i\in\mathcal W_{\mathsf z_0}(K_0)$, which includes the Wronskian ratio (end of
\S\ref{sec:81.9}).

\emph{The relation at $b_0$.}  By Lemma~\ref{lem:81.42}, $u^\sigma=Y_2/Y_1$ with $Y_i=y_i^\sigma$
(resp.\ $u^\sigma=W_2/W_1$ with $W_i=w_i^\sigma$, Wronskians commuting with $\sigma$), linearly
independent, at $\mathsf z_0^\sigma$.  By Corollary~\ref{cor:81.43}, these converge on $D^\sigma$,
which contains $\mathsf h(D)$, and may be re-expanded at $b_0=\mathsf h(\mathsf z_0)\in D^\sigma$, a
point of $\mathfrak B^\circ$ because $D^\sigma$ is good; the re-expansions are linearly independent,
and $u^\sigma\circ\mathsf h$ is the formal composite of their ratio with $\mathsf h-b_0$.  So the
hypothesis is \textup{(V)} or \textup{(W)} of Theorem~\ref{thm:81.32} in $\Cp((x))$.

\emph{Conclusion.}  If $\mathsf h$ were algebraic, Theorem~\ref{thm:81.32} would give
$\mathsf h(\mathsf z)=\mathsf z$.  But the coefficient of $x$ in $\mathsf h$ is $\equiv p\,\mathsf
z_0^{p-1}\equiv0\pmod p$, as $\mathsf h\equiv(\mathsf z_0+x)^p\pmod p$, while in $\mathsf z$ it is $1$.
\end{proof}

\begin{corollary}\label{cor:81.45}
Let $p\ne5$ be an odd prime, $\mathbb D$ an admissible residue disc of the $\psi$-line, and $A$ and
$b$ the functions of Theorem~\ref{thm:81.3} for the geometric ordinary datum of
Lemma~\ref{lem:81.16}.  Let $\varphi$ be a Frobenius lift of $\mathbb D$
\textup{(}\S\ref{sec:81.5}\textup{)} and $c\in\Cp^\times$.  If $\varphi(A)=c\,A$ or
$\varphi(b)=c\,b$, then $\varphi(x)$ is transcendental over $\Cp(x)$.
\end{corollary}

\begin{proof}
\emph{The disc in the coordinate $\mathsf z$.}  Let $\zeta$ be the centre of $\mathbb D$ and put
$\mathsf z_0=(5\zeta)^{-5}\in W$.  Then $\mathsf z-\mathsf z_0=\mathsf z_0\bigl((1+x/\zeta)^{-5}-1\bigr)$
is a power series $e(x)\in xW[[x]]$ whose coefficient of $x$, $-5\mathsf z_0/\zeta$, is a unit; so
$W[[x]]=W[[\mathsf z-\mathsf z_0]]$, and $\psi\mapsto\mathsf z$ maps $\mathbb D$ bijectively onto the
residue disc $D$ of $\mathsf z_0$, carrying series converging on one disc to series converging on the
other (Lemma~\ref{lem:81.35}(i), with $\lVert e\rVert_t=t$ for $t<1$).  As $\bar\zeta\ne0$ and
$\bar\zeta^5\ne1$, $\bar{\mathsf z}_0$ is not $0$, $\infty$ or the reduction of $5^{-5}$: $D$ is good.
The lift $\varphi$ is a $\sigma$-semilinear ring endomorphism of $W[[x]]=W[[\mathsf z-\mathsf z_0]]$, and
$\varphi(r)\equiv r^p\pmod p$ for every $r\in W[[x]]$ (as $\sigma(a)\equiv a^p$ and $\varphi(x)\equiv
x^p$); so $\varphi$ is a Frobenius lift on $D$, with image coordinate $\mathsf h=\mathsf
z_0^\sigma+\varphi(\mathsf z-\mathsf z_0)$.  For $f$ converging on $\mathbb D$, written $f=F\circ e$ with
$F$ a series in $\mathsf z-\mathsf z_0$, $\varphi f=f^\sigma(\varphi(x))=F^\sigma(e^\sigma(\varphi(x)))=
F^\sigma(\varphi(e(x)))$, since $\varphi$ is $\sigma$-semilinear and $(p,x)$-adically continuous, and
this is $F^\sigma\circ\mathsf h$ in the notation of \S\ref{sec:81.14}.  Finally
$\mathsf h=\mathsf z_0^\sigma+e^\sigma(\varphi(x))$, where $e^\sigma(y)=\mathsf
z_0^\sigma\bigl((1+y/\zeta^\sigma)^{-5}-1\bigr)$ is algebraic over $\Cp(y)$ and so is its inverse, and
$\Cp(\psi)=\Cp(x)$ is a finite extension of $\Cp(\mathsf z)$; so $\varphi(x)$ is algebraic over $\Cp(x)$
if and only if $\mathsf h$ is algebraic over $\Cp(\mathsf z)$.

\emph{$A$ and $b$ as ratios of solutions.}  By Lemma~\ref{lem:81.16}, the coordinates of $f\omega=
f(s_3+As_2+Bs_1+Cs_0)$, namely $f$, $fA$, $fB$, $fC$, which lie in $\cO(\mathbb D)$ and so have
coefficients in $K_0$, are solutions of $\tilde L$ on $\mathbb D$, and they
span the solutions of $\tilde L$ at a point of $\mathbb D$, so they are linearly independent.  If
$\tilde Lf_1=0$, then $g_1=\psi f_1$ satisfies $\cL g_1=0$ in the coordinate $\mathsf z$: with
$\theta_\psi=\psi\,d/d\psi=-5\theta$, one computes $L(\psi^{-1}g)=\psi^{-1}\bigl(\prod_{j=1}^4(\theta_\psi-j)
-\psi^5\theta_\psi^4\bigr)g=-625\,\psi^{-1}u^{-1}\cL g$ with $u=\psi^{-5}=5^5\mathsf z$, and $L=\psi^4\tilde L$.
So $y_1=\psi f$, $y_2=\psi fA$, $y_3=\psi fB$ are linearly independent solutions of $\cL$ on $D$, with
coefficients in $K_0$, and $A=y_2/y_1$; and $b=B'/A'=(y_3/y_1)'/(y_2/y_1)'=\mathrm{Wr}(y_1,y_3)/
\mathrm{Wr}(y_1,y_2)$, a ratio of derivatives being independent of the variable.

\emph{Conclusion.}  By the first step, $\varphi(A)=cA$ (resp.\ $\varphi(b)=cb$) reads
$u^\sigma\circ\mathsf h=c\,u$ for $u=y_2/y_1$ (resp.\ the Wronskian ratio), and
Theorem~\ref{thm:81.44} shows that $\mathsf h$ is transcendental over $\Cp(\mathsf z)$.
\end{proof}

For every prime $p\ne5$, including $p=2$, Theorem~\ref{thm:81.44} applies on every good residue
disc to every ratio, with coefficients in $K_0$, of two linearly independent solutions of $\cL$ or of
two linearly independent elements of $\mathcal W$; Corollary~\ref{cor:81.45} is restricted to odd
$p$ only because the functions $A$ and $b$ of Theorem~\ref{thm:81.3} are defined in this
section for odd $p$.

\subsection{The Fermat point and the mirror map}
\label{sec:81.15}

\emph{The Fermat point.}  For $j=1,\dots,4$ and $n\ge0$ put
$a^{(j)}_n=\prod_{k=0}^{n-1}(5k+j)^5/(j)_{5n}$, where $(j)_m=j(j+1)\cdots(j+m-1)$, and
$\mathcal G_j(w)=\sum_{n\ge0}a^{(j)}_nw^n$.  In the coordinate $\psi$ of \S\ref{sec:81.7},
so that $\psi=0$ is the point $\mathsf z=\infty$, put
\[
  \lambda_1(\psi)=\psi\,\frac{\mathcal G_2(\psi^5)}{\mathcal G_1(\psi^5)},\qquad
  \lambda_2(\psi)=\frac12\cdot
  \frac{\frac{d}{d\psi}\bigl(\psi^2\mathcal G_3(\psi^5)/\mathcal G_1(\psi^5)\bigr)}
  {\frac{d}{d\psi}\bigl(\psi\,\mathcal G_2(\psi^5)/\mathcal G_1(\psi^5)\bigr)} .
\]
Both lie in $\psi+\psi^6\Q[[\psi^5]]$, so they have compositional inverses $\lambda_i^{-1}$ in
$\psi+\psi^2\Q[[\psi]]$.  For a field $k_1$ of characteristic zero and $c\in k_1^\times$ put
$\varphi_{i,c}=\lambda_i^{-1}\circ(c\lambda_i)\in k_1[[\psi]]$.

\begin{corollary}\label{cor:81.46}
Let $k_1$ be a field of characteristic zero, $c\in k_1^\times$ and $i\in\{1,2\}$.  Then
$\varphi_{i,c}$ is algebraic over $k_1(\psi)$ if and only if $c^5=1$.  In particular, let
$p\equiv1\pmod5$ be a prime, let $\Gamma_p$ be Morita's $p$-adic gamma function \cite{Mor75}, and
put $u_1=-(\Gamma_p(\tfrac15)/\Gamma_p(\tfrac25))^5$, $u_2=-(\Gamma_p(\tfrac25)/\Gamma_p(\tfrac35))^5$
and $\varpi_{p,i}=p/u_i\in\Qp$.  Then $\lambda_i^{-1}(\varpi_{p,i}\lambda_i)$ is transcendental over
$\Cp(\psi)$, for $i=1,2$.
\end{corollary}

\begin{proof}
\emph{The functions $\lambda_i$ are ratios of solutions.}  Near $\mathsf z=\infty$ put
$w=1/\mathsf z=5^5\psi^5$, and for $j=1,\dots,4$ let $y_j=(5\psi)^j\mathcal G_j(\psi^5)=
w^{j/5}\mathcal G_j(w/5^5)$, for the branch of $w^{1/5}$ equal to $5\psi$.  These are solutions of
$\cL$.  Indeed, as $\theta=-w\,d/dw$, for $f=\sum_mg_mw^{m+j/5}$ the coefficient of
$w^{m+1+j/5}$ in $w\cL f$ is $(m+\frac j5)^4g_m-5^5\prod_{k=1}^4(\frac k5-m-1-\frac j5)\,g_{m+1}$, and
the coefficient of $w^{j/5-1}$ in $\cL f$ is a multiple of $\prod_{k=1}^4(\frac k5-\frac j5)\,g_0=0$; so $f$ is a solution if
and only if
\[
  \frac{g_{m+1}}{g_m}=\frac{(5m+j)^4}{5^5\prod_{i=1}^4(5m+j+i)}\qquad(m\ge0),
\]
and this is $5^{-5}a^{(j)}_{m+1}/a^{(j)}_m$.  The $y_j$ are linearly independent, their exponents
being different.  Now $y_2/y_1=5\lambda_1$, and $y_3/y_1=25\,\psi^2\mathcal G_3/\mathcal G_1$, so
\[
  10\,\lambda_2=\frac{d(y_3/y_1)}{d(y_2/y_1)}=\frac{(y_3/y_1)'}{(y_2/y_1)'}
  =\frac{\mathrm{Wr}(y_1,y_3)}{\mathrm{Wr}(y_1,y_2)} ,
\]
a ratio of two linearly independent elements of $\mathcal W$ (end of
\S\ref{sec:81.9}).  A constant factor does not affect a relation
$\lambda(\varphi)=c\lambda$.

\emph{The case $c^5=1$.}  As $\lambda_i\in\psi\,\Q[[\psi^5]]$, $\lambda_i(\zeta\psi)=\zeta\lambda_i(\psi)$
for $\zeta^5=1$, so $\varphi_{i,\zeta}(\psi)=\zeta\psi$, which is algebraic.

\emph{The converse.}  The series $\varphi_{i,c}$ has coefficients in $\Q[c]$.  If it is algebraic
over $k_1(\psi)$, it is algebraic over $\Q(c)(\psi)$: the existence of a nonzero polynomial of
given bidegree vanishing on $(\psi,\varphi_{i,c})$ is the existence of a nonzero solution of a
system of linear equations with coefficients in $\Q(c)$.  The field $\Q(c)$ is finitely
generated, so it has an embedding $\iota$ into $\C$, and $\varphi=\varphi_{i,\iota(c)}$ is
algebraic over $\C(\psi)$.  It converges near $0$, because $\lambda_i$ and $\lambda_i^{-1}$ do (the
series $\mathcal G_j$ converge for $\lvert w\rvert<1$ and $\mathcal G_1(0)=1$), and
$\varphi=\iota(c)\psi+O(\psi^2)$ is nonconstant.  Let $\Phi\subset\mathfrak B\times\mathfrak B$ be
the image of an irreducible algebraic curve containing the graph of $\varphi$ under
$(\psi,\psi')\mapsto((5\psi)^{-5},(5\psi')^{-5})$; it is a correspondence.  Choose $\psi_1\ne0$
near $0$ with $\varphi(\psi_1)\ne0$.  Then $\mathsf z_1=(5\psi_1)^{-5}$ and $\mathsf
z_1'=(5\varphi(\psi_1))^{-5}$ lie in $\mathfrak B^\circ$, near $\infty$, and $\psi\mapsto\mathsf z$ is
a local isomorphism at $\psi_1$; so the germ $\mathsf z\mapsto(\mathsf z,(5\varphi(\psi))^{-5})$,
with $\psi$ the local inverse near $\mathsf z_1$, is a branch of $\Phi$ that is a graph over
$\mathsf z$, and defines a point $\tilde x\in\tilde\Phi^\circ$ over $(\mathsf z_1,\mathsf z_1')$.
Writing $Y_j$ for the solutions $(5\psi')^j\mathcal G_j(\psi'^5)$ near $\mathsf z_1'$ and $y_j$ for
those near $\mathsf z_1$, the identity $\lambda_i(\varphi(\psi))=\iota(c)\lambda_i(\psi)$ reads
$(Y_2/Y_1)\circ\pi_2=\iota(c)(y_2/y_1)\circ\pi_1$ for $i=1$, and
$(\mathrm{Wr}(Y_1,Y_3)/\mathrm{Wr}(Y_1,Y_2))\circ\pi_2=\iota(c)\,
(\mathrm{Wr}(y_1,y_3)/\mathrm{Wr}(y_1,y_2))\circ\pi_1$ for $i=2$, near $\tilde x$: a ratio relation
of type V, respectively W.  By Theorem~\ref{thm:81.19}, $\Phi=\Delta_{\mathfrak B}$, so
$(5\varphi(\psi))^{-5}=(5\psi)^{-5}$, and $\varphi(\psi)/\psi$ is a power series whose fifth power
is $1$, hence a constant $\zeta\in\mu_5$.  Then
$\iota(c)\lambda_i(\psi)=\lambda_i(\zeta\psi)=\zeta\lambda_i(\psi)$, so $\iota(c)=\zeta$ and
$c^5=1$.

\emph{The case $c=\varpi_{p,i}$.}  The values of $\Gamma_p$ lie in $\Z_p^\times$ (they are
$p$-adic limits of products of $p$-adic units), so $v(\varpi_{p,i})=1$, and $\varpi_{p,i}$ is not a
root of unity.  Apply the first assertion with $k_1=\Cp$.
\end{proof}

\emph{The mirror map.}  Near $\mathsf z=0$, $\cL$ has the solutions
$y_0=\mathcal F_0(\mathsf z)=\sum_{n\ge0}\frac{(5n)!}{(n!)^5}\mathsf z^n$ and $y_1=\mathcal
F_0\log\mathsf z+\mathcal F_1(\mathsf z)$ with $\mathcal F_1\in\mathsf z\Q[[\mathsf z]]$, both
convergent for $0<\lvert\mathsf z\rvert<5^{-5}$ (the ratio of consecutive coefficients of
$\mathcal F_0$ is $5\prod_{j=1}^4(5n-5+j)/n^4$, which is the recursion of $\cL$; $y_1$ is given
by the Frobenius method \cite[\S4.4]{Tes12}).  The \emph{canonical coordinate} is $\mathsf t=y_1/y_0=\log\mathsf
z+\mathcal F_1/\mathcal F_0$, and $Q=e^{\mathsf t}=\mathsf z\exp(\mathcal F_1/\mathcal F_0)\in\mathsf
z+\mathsf z^2\Q[[\mathsf z]]$ converges near $0$.  Let $\mathsf z(Q)\in Q+Q^2\Q[[Q]]$ be the inverse
series, the \emph{mirror map}.  For an integer $n\ge1$, a field $K$ of characteristic zero and
$\nu\in K^\times$, put
\[
  \mathsf h^{(n)}_\nu(\mathsf z)=\mathsf z\bigl(\nu\,Q(\mathsf z)^n\bigr)\in\nu\,\mathsf
  z^n+\mathsf z^{n+1}\Q[\nu][[\mathsf z]] .
\]

\begin{theorem}\label{thm:81.47}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every integer $n\ge2$, every field $K$ of characteristic zero and every $\nu\in K^\times$,
  $\mathsf h^{(n)}_\nu$ is transcendental over $K(\mathsf z)$.  In particular, $\mathsf
  z(\nu Q^n)$ is transcendental over $\Cp(\mathsf z)$ for every $n\ge2$ and every
  $\nu\in\Cp^\times$.
\item For $c\in\C^\times$, $\mathsf h^{(1)}_c$ is algebraic over $\C(\mathsf z)$ if and only if
  $c=1$.
\item Let $\mathsf h$ be a nonconstant holomorphic function on a disc $U\subset\C$ such that
  $\mathsf z$ and $\mathsf h(\mathsf z)$ avoid $\Sigma$ for $\mathsf z\in U$, and suppose that
  $\tilde Y\circ\mathsf h=M\circ Y$ on $U$, where $Y$ and $\tilde Y$ are ratios of two
  linearly independent solutions of $\cL$ on $U$ and on $\mathsf h(U)$ \textup{(}for instance,
  branches of $\mathsf t$\textup{)} and $M$ is a M\"obius transformation.  If $\mathsf h$ is
  algebraic over $\C(\mathsf z)$, then $\mathsf h(\mathsf z)=\mathsf z$.
\end{enumerate}
\end{theorem}

\begin{proof}
(iii) Write $Y=y_b/y_a$ and $M(y)=(\alpha y+\beta)/(\gamma y+\delta)$, with
$\alpha\delta-\beta\gamma\ne0$.  Then $M\circ Y=(\alpha y_b+\beta y_a)/(\gamma y_b+\delta y_a)$ is
again a ratio of two linearly independent solutions.  As $\mathsf h$ is algebraic, its graph lies
in an irreducible algebraic curve $\Phi\subset\mathfrak B\times\mathfrak B$, which is a
correspondence because $\mathsf h$ is nonconstant.  For $\mathsf z_1\in U$, the graph of $\mathsf
h$ near $\mathsf z_1$ is a branch of $\Phi$ that is a graph over $\mathsf z$; it defines a point
$\tilde x\in\tilde\Phi^\circ$ over $(\mathsf z_1,\mathsf h(\mathsf z_1))$, with local parameter
$\mathsf z-\mathsf z_1$ and $\pi_2=\mathsf h$.  The relation $\tilde Y\circ\mathsf
h=M\circ Y$ is a ratio relation of type V at $\tilde x$, with multiplier $1$.  By
Theorem~\ref{thm:81.19}, $\Phi=\Delta_{\mathfrak B}$, so $\mathsf h(\mathsf z)=\mathsf z$.

(i) \emph{Descent.}  The coefficients of $\mathsf h^{(n)}_\nu$ lie in $\Q[\nu]$.  If $\mathsf
h^{(n)}_\nu$ is algebraic over $K(\mathsf z)$, it is algebraic over $\Q(\nu)(\mathsf z)$, by the
linear-algebra argument in the proof of Corollary~\ref{cor:81.46}.  Let $\iota\colon\Q(\nu)
\to\C$ be an embedding, which exists because $\Q(\nu)$ is finitely generated, and put $c=\iota(\nu)$
and $\mathsf h=\mathsf h^{(n)}_c$.  Then $\mathsf h$ is algebraic over $\C(\mathsf z)$, and it
converges near $0$, being a composite of convergent series.

\emph{Moving to an ordinary point.}  We have $\mathsf h(\mathsf z)=c\,\mathsf z^n(1+O(\mathsf z))$
and $Q(\mathsf h(\mathsf z))=c\,Q(\mathsf z)^n$ for $\lvert\mathsf z\rvert<\varepsilon$, if
$\varepsilon$ is small.  Fix a real $\mathsf z_1\in(0,\varepsilon)$, and put $b_1=\mathsf
h(\mathsf z_1)$, which is small and nonzero.  So $\mathsf z_1,b_1\in\mathfrak B^\circ$.  Choose a disc
$D_1$ around $b_1$ that does not contain $0$ and on which $\mathcal F_0$ has no zero (possible when
$\varepsilon$ is small, since $\mathcal F_0(0)=1$ and $D_1\subset\{\lvert\mathsf z\rvert<2\lvert b_1\rvert\}$), and a branch
of $\log$ on $D_1$; then $\tilde{\mathsf t}=\log+\mathcal F_1/\mathcal F_0$ is holomorphic on $D_1$.
Choose a disc $U$ around $\mathsf z_1$ in $0<\lvert\mathsf z\rvert<\varepsilon$ with $\mathsf
h(U)\subset D_1$, and on $U$ the branch of $\log\mathsf z$ that is real on $(0,\varepsilon)$, which
defines $\mathsf t$ on $U$.  Fix a value $\log c$.  On $U$,
$\exp(\tilde{\mathsf t}\circ\mathsf h)=Q\circ\mathsf h=c\,Q^n=\exp(n\mathsf t+\log c)$, so
$\tilde{\mathsf t}\circ\mathsf h-n\mathsf t-\log c$ is continuous with values in $2\pi i\Z$, hence
constant, and after changing the branch of $\log$ on $D_1$ we have $\tilde{\mathsf t}\circ\mathsf
h=n\mathsf t+\log c$ on $U$.  Here $\tilde{\mathsf t}=Y_1/Y_0$ with $Y_0=\mathcal F_0$ and
$Y_1=\mathcal F_0\log+\mathcal F_1$, a continuation of $y_1$ to $D_1$, so a solution of $\cL$ there,
linearly independent of $Y_0$ as $\tilde{\mathsf t}$ is not constant; and $\mathsf t=y_1/y_0$ on $U$.
So $\tilde{\mathsf t}\circ\mathsf h=M\circ\mathsf t$ on $U$ with $M(y)=ny+\log c$, and $\mathsf z$,
$\mathsf h(\mathsf z)$ avoid $\Sigma$ on $U$.

\emph{Conclusion.}  By (iii), $\mathsf h(\mathsf z)=\mathsf z$.  But $\mathsf h$ vanishes to order
$n\ge2$ at $0$.  This contradiction proves (i).

(ii) If $c=1$, $\mathsf h^{(1)}_1=\mathsf z(Q(\mathsf z))=\mathsf z$.  Conversely, the argument of
(i) with $n=1$ (here $b_1=\mathsf h^{(1)}_c(\mathsf z_1)$ is close to $c\,\mathsf z_1\ne0$) gives
$\tilde{\mathsf t}\circ\mathsf h^{(1)}_c=\mathsf t+\log c$ on an open set, and if $\mathsf
h^{(1)}_c$ is algebraic, (iii) gives $\mathsf h^{(1)}_c(\mathsf z)=\mathsf z$; then $Q(\mathsf
z)=Q(\mathsf h^{(1)}_c(\mathsf z))=c\,Q(\mathsf z)$, and $c=1$.
\end{proof}

For every prime $p>5$, Dwork's excellent Frobenius lift at the point $\mathsf z=0$ is, in the
canonical coordinate, $Q\mapsto Q^p$.  Indeed \cite[Theorem~44(ii), (iii)]{Vla24} treats the family
in the variable $t$ with $t^5=\mathsf z$, whose canonical coordinate $q$ satisfies $q^5=Q$, and
shows that its excellent lift $\sigma_0$ is unique and satisfies $q\circ\sigma_0=q^p$; hence
$Q(\sigma_0(t)^5)=Q(\mathsf z)^p$, and the map induced on $\mathsf z=t^5$ is
$\mathsf z\mapsto\mathsf h^{(p)}_{1}(\mathsf z)$.  The Frobenius map $Q\mapsto Q^p$ in the canonical
coordinate is also the one used in \cite[\S2]{KSV06} and \cite[\S4]{SV06}.  By
Theorem~\ref{thm:81.47}(i) the excellent lift is transcendental over $\Cp(\mathsf z)$, and
so is $\mathsf h^{(p)}_{\nu}$ for every $\nu\in\Cp^\times$; the conclusion therefore does not depend on
the normalization of $Q$ or of $\mathsf z$.  For canonical coordinates and quadratic supercongruences for
total-degree truncations of factorial-ratio series under the induced Frobenius lift, see also Pineda
Montoya \cite{PM26c}.

\begin{remark}\label{rem:81.48}
Let $\Gamma'\subset\mathrm{PSL}_2(\R)$ be a Fuchsian group of finite covolume whose commensurator
contains the class of $d=\mathrm{diag}(n,1)$ for some integer $n\ge2$; every Fuchsian group
commensurable with $\mathrm{PSL}_2(\Z)$ is an example, since $d\,\Gamma_0(n)\,d^{-1}\subset\SL_2(\Z)$.
Then the function $\varsigma\mapsto\mathsf z(\exp(2\pi i\varsigma))$, defined for $\operatorname{Im}
\varsigma$ large, is not the restriction of a meromorphic function on $\mathbf H$ that is invariant
under $\Gamma'$ and meromorphic at the cusps of $\Gamma'$.  Indeed, if $F$ were such a function,
then $F$ and $F\circ d\colon\varsigma\mapsto F(n\varsigma)$ would both be invariant under the
subgroup $\Gamma''=\Gamma'\cap d^{-1}\Gamma'd$, of finite index in $\Gamma'$, and meromorphic at its
cusps.  So they would be meromorphic functions on the compact Riemann surface obtained from
$\Gamma''\backslash\mathbf H$ by filling in the cusps, hence algebraically dependent:
$P(F,F\circ d)=0$ for a nonzero polynomial $P$.  For $\operatorname{Im}\varsigma$ large,
$F(\varsigma)=\mathsf z(Q)$ and $F(n\varsigma)=\mathsf z(Q^n)=\mathsf h^{(n)}_1(\mathsf z(Q))$, with
$Q=\exp(2\pi i\varsigma)$; as $\mathsf z(Q)$ takes all values in a neighbourhood of $0$, this gives
$P(\mathsf z,\mathsf h^{(n)}_1(\mathsf z))=0$, and $P(\mathsf z,y)\ne0$ in $\C(\mathsf z)[y]$.  That
contradicts Theorem~\ref{thm:81.47}(i).  For congruence subgroups this recovers the
observation of Zudilin \cite[\S2]{Zud00} that $\mathsf z(\exp(2\pi i\varsigma))$ is not a modular function for a congruence
subgroup of $\SL_2(\Z)$.
\end{remark}

\subsection{Further properties of Frobenius lifts}
\label{sec:81.16}

We keep the notation of \S\S\ref{sec:81.2}--\ref{sec:81.5}.  Under \textup{(CC)}
write $u=q-1$, so that $W[[x]]=W[[u]]$, and let $\varphi_1$ be the $\sigma$-semilinear
endomorphism of $W[[u]]$ with $\varphi_1(u)=(1+u)^p-1$, that is, $\varphi_1(q)=q^p$; it is given
by $\sum a_nu^n\mapsto\sum\sigma(a_n)((1+u)^p-1)^n$, which converges because
$(1+u)^p-1\in(p,u)$.  It is a Frobenius lift: writing $x=g(u)$ with $g\in W[[u]]$,
$\varphi_1(x)=g^\sigma((1+u)^p-1)\equiv g^\sigma(u^p)\equiv g(u)^p=x^p\pmod p$.  Since
$\varphi_1(A)=\log(q^p)=pA$, the proof of Theorem~\ref{thm:81.7} applies to it.

\begin{corollary}\label{cor:81.49}
Let an ordinary period datum of rank four be given on $\mathbb D$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that there is no $\beta\in\Qp^\times$ with $B=\beta A^2$ and $C=-\beta A^3/3$, and
  that $\omega$ is cyclic: $\omega,\omega',\omega'',\omega'''$ are linearly independent at one
  point of $\mathbb D$.  Then no Frobenius lift of $\mathbb D$ preserves the Hodge filtration.
\item Assume \textup{(CC)}.  If a Frobenius lift $\varphi$ preserves the Hodge filtration, then
  $\varphi=\varphi_1$.  The lift $\varphi_1$ preserves the Hodge filtration if and only if
  $\varphi_1(B)-p^2B=0$ and $\varphi_1(C)-p^3C=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{thm:81.7}, a lift that preserves the Hodge filtration forces
$B=\beta A^2$, $C=-\beta A^3/3$ with $\beta\in\Qp$; by hypothesis $\beta=0$, and then
$\omega=s_3+As_2$ and all its derivatives lie in $(S_3\oplus S_2)\otimes\cO(\mathbb D)$, which
contradicts cyclicity.

(b) By Theorem~\ref{thm:81.7}, $\varphi(A)=pA$.  Put $\varphi(q)=q^\sigma(\varphi(x))\in
1+(p,x)W[[x]]$; then $\varphi(A)=\log\varphi(q)$, so $\log(\varphi(q)/q^p)=0$.  The element
$w=\varphi(q)/q^p$ lies in $1+(p,x)W[[x]]$; at every $W$-point $t$, $w(t)\in1+pW$ and
$\log w(t)=0$, so $w(t)=1$ by the estimate in Remark~\ref{rem:81.4}.  As in the proof of
Theorem~\ref{thm:81.7} (finitely many zeros on $\lvert x\rvert\le\lvert p\rvert$), $w=1$, that
is, $\varphi(q)=q^p$.  A $\sigma$-semilinear ring endomorphism of $W[[u]]$ that maps $u$ into
$(p,u)$ is continuous for the $(p,u)$-adic topology and so is determined by its value on $u$;
hence $\varphi=\varphi_1$.  For the second sentence: if $\varphi_1$ preserves the Hodge
filtration, the first step of the proof of Theorem~\ref{thm:81.7} gives $\varphi_1B=p^2B$ and
$\varphi_1C=p^3C$.  Conversely, if these hold, then, with $\varphi_1A=pA$, the fixed point and
expansion steps of that proof (which use only these three identities) give $B=\beta A^2$ and
$C=-\beta A^3/3$ with $\beta\in\Qp$, and the ``if'' direction of Theorem~\ref{thm:81.7}
applies.
\end{proof}

\begin{proposition}\label{prop:81.50}
Let an ordinary period datum of rank four be given on $\mathbb D$, let $t^*$ be a point of
$\mathbb D$, let $m=\sum_im_i\mathrm{pr}_i$ be invertible, $\lambda=m_2/m_3$, $\mu=m_1/m_3$, and
let $h$ be an analytic map from a neighbourhood of $t^*$ in $\mathbb D(\Cp)$ to $\mathbb
D(\Cp)$ with $h(t^*)=t^*$ and $m\,\mathrm{Fil}^3_t=\mathrm{Fil}^3_{h(t)}$ for $t$ near $t^*$.
Then $A\circ h=\lambda A$ and $B\circ h=\mu B$ near $t^*$.  If $A(t^*)\ne0$, then $h$ is the
identity near $t^*$.  If $A(t^*)=0$, $\lambda$ is not a root of unity and $B\not\equiv0$, then
$B=g\,A^n$ on $\mathbb D$ for one $n\ge0$ and one $g\in\Cp^\times$, and $\lambda^n=\mu$.
\end{proposition}

\begin{proof}
The vector $m\omega(t)=m_3\bigl(s_3+\lambda A(t)s_2+\mu B(t)s_1+(m_0/m_3)C(t)s_0\bigr)$ spans
$\mathrm{Fil}^3_{h(t)}=\Cp\,\omega(h(t))$; comparing the generators with $s_3$-coefficient $1$
(Theorem~\ref{thm:81.3}(a)) gives $A(h(t))=\lambda A(t)$ and $B(h(t))=\mu B(t)$.  If
$A(t^*)\ne0$, then $A(t^*)=\lambda A(t^*)$, so $\lambda=1$ and $A\circ h=A$; since $A'(t^*)\ne0$
(Theorem~\ref{thm:81.3}(c)), $A$ is injective on a neighbourhood of $t^*$ (inverse function
theorem for convergent power series), so $h$ is the identity near $t^*$.  If $A(t^*)=0$, then $A$
is a local coordinate at $t^*$, and $B=G(A)$ near $t^*$ with $G=\sum g_ny^n\in\Cp[[y]]$; then
$G(\lambda A)=B\circ h=\mu B=\mu G(A)$, so $g_n(\lambda^n-\mu)=0$ for all $n$.  Two indices
$n\ne n'$ with $g_n,g_{n'}\ne0$ would give $\lambda^n=\mu=\lambda^{n'}$, so $\lambda^{n-n'}=1$,
which is excluded; and $B\not\equiv0$, so exactly one $g_n$ is nonzero, $\lambda^n=\mu$, and
$B=g_nA^n$ near $t^*$, hence on $\mathbb D$ (a power series over $\Cp$ that converges on
$\mathbb D(\Cp)$ and vanishes near a point is zero).
\end{proof}

\begin{proposition}\label{prop:81.51}
Assume \textup{(CC)} and put $u=q-1$.  Let $P(u)=(1+u)^p-1$, so that on $W$-points the map
$\tilde\varphi_1$ is $u\mapsto\sigma^{-1}(P(u))$; on all points of $\mathbb D$ we use
$u\mapsto\tilde\sigma^{-1}(P(u))$ for a fixed continuous automorphism $\tilde\sigma$ of $\Cp$
extending $\sigma$, which does not change valuations.  Let $t$ be a point with $v(u(t))\ne
1/(p-1)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v(P(u(t)))=v(u(t))+1$ if $v(u(t))>1/(p-1)$, and $v(P(u(t)))=p\,v(u(t))$ if
  $v(u(t))<1/(p-1)$.
\item If $v(u(t))>1/(p-1)$, then $v(A(t))=v(u(t))$, and $\varphi_1(A)=pA$; so the valuation of
  the coordinate $u$ (the contact with $t_{\mathrm{can}}$) increases by exactly $1$ at each step.
\item If $t$ is defined over an extension of $K_0$ of ramification index $e$, so that
  $v(u(t))\ge1/e$, then after at most $1+\max\bigl(0,\lceil\log_p(e/(p-1))\rceil\bigr)$ steps the
  iterate has $v(u)>1/(p-1)$.  A $W$-point has $v(u)\ge1>1/(p-1)$ from the start.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $P(u)=\sum_{j=1}^p\binom pju^j$ with $v\binom pj=1$ for $0<j<p$ and $v\binom pp=0$.  With
$r=v(u)$ the terms have valuations $1+jr$ ($0<j<p$, least for $j=1$) and $pr$.  If $r>1/(p-1)$
then $pr>1+r$, and $1+r$ is attained by the term $j=1$ only, so $v(P(u))=1+r$.  If $r<1/(p-1)$
then $pr<1+r\le1+jr$, so $v(P(u))=pr$.

(b) For $n\ge2$, $v(u^n/n)-v(u)=(n-1)r-v(n)>0$, because $v(n)\le(n-1)/(p-1)<(n-1)r$ (if
$n=p^km'$ with $p\nmid m'$, then $k\le(p^k-1)/(p-1)\le(n-1)/(p-1)$); so $v(\log(1+u))=r$.  The
identity $\varphi_1(A)=pA$ is in the paragraph before Corollary~\ref{cor:81.49}, and the
step count is (a).

(c) Let $r_0=v(u(t))\ge1/e$ and let $k\ge0$ be least with $p^kr_0\ge1/(p-1)$; then
$k\le\max(0,\lceil\log_p(e/(p-1))\rceil)$.  By (a) the first $k$ steps multiply the valuation by
$p$.  If $p^kr_0>1/(p-1)$, the iterate after $k$ steps is in the region $v(u)>1/(p-1)$.  If
$p^kr_0=1/(p-1)$, then at the next step the terms of $P(u)$ have valuations $p/(p-1)$ ($j=1$ and
$j=p$) and $1+j/(p-1)>p/(p-1)$ ($1<j<p$), so $v(P(u))\ge p/(p-1)>1/(p-1)$.  In both cases at most
$k+1$ steps are needed.
\end{proof}

\begin{proposition}\label{prop:81.52}
Let an ordinary period datum of rank four be given on $\mathbb D$, and let $\varphi$ be a
Frobenius lift with $\varphi(A)=pA$ and $\varphi(b)=p\,b$.  Then there are $\beta\in\Qp$ and
$B_0,C_0\in K_0$ with
\[
  b=2\beta A,\qquad B=\beta A^2+B_0,\qquad C=B_0A-\beta A^3/3+C_0 ,
\]
and if $\beta\ne0$, then $\omega=\exp(A\cdot N')v_0$, where $v_0=s_3+B_0s_1+C_0s_0$ and
$N'\in\fsp(H_0)$ is the regular nilpotent endomorphism with $N'v_0=v_1$, $N'v_1=2v_2$,
$N'v_2=3v_3$, $N'v_3=0$, for $v_1=s_2+B_0s_0$, $v_2=\beta s_1$, $v_3=-\tfrac\beta3s_0$.
Conversely, if $b=2\beta A$ with $\beta\in\Qp$ and $\varphi(A)=pA$, then $\varphi(b)=p\,b$.
\end{proposition}

\begin{proof}
The contraction argument in the proof of Theorem~\ref{thm:81.7} gives a $\tilde\varphi$-fixed
$W$-point $t^*$, and $\sigma(f(t^*))=(\varphi f)(t^*)$ for $f\in\cO(\mathbb D)$; from
$\varphi A=pA$ and $\varphi b=pb$ we get $A(t^*)=0=b(t^*)$.  In the completion $K_0[[A]]$ at
$t^*$ write $b=g(A)$, $g=\sum g_ny^n$.  Then $g^\sigma(pA)=\varphi(b)=pb=p\,g(A)$, so
$\sigma(g_n)p^n=p\,g_n$; comparing valuations, $g_n=0$ for $n\ne1$, and $\sigma(g_1)=g_1$, so
$g_1\in\Qp$.  Put $\beta=g_1/2$.  Then $b=2\beta A$ near $t^*$, hence on $\mathbb D$.  Since
$B'=bA'=2\beta AA'$, the derivative of $B-\beta A^2$ vanishes, so $B=\beta A^2+B_0$ with
$B_0\in K_0$.  By Theorem~\ref{thm:81.3}(b),
$C'=BA'-AB'=(\beta A^2+B_0)A'-2\beta A^2A'=(B_0-\beta A^2)A'$, so $C=B_0A-\beta A^3/3+C_0$ with
$C_0\in K_0$.  Then $\omega=v_0+Av_1+A^2v_2+A^3v_3$, and $\exp(AN')v_0=v_0+Av_1+\tfrac{A^2}{2}2v_2
+\tfrac{A^3}{6}6v_3$ is the same vector.

Let $\beta\ne0$.  The $v_i$ form a basis (unitriangular in $s_3,s_2,s_1,s_0$ up to the factors
$\beta$, $-\beta/3$), $N'^3v_0=6v_3\ne0$, so $N'$ is regular nilpotent.  The pairings among the
$v_i$ are $\langle v_0,v_3\rangle=-\beta/3$, $\langle v_1,v_2\rangle=\beta$ and their negatives;
the others vanish ($\langle v_0,v_1\rangle=B_0\langle s_3,s_0\rangle+B_0\langle s_1,s_2\rangle=0$,
and the remaining pairs pair only lines that are orthogonal in the slope frame).  So
$\langle N'v_i,v_j\rangle+\langle v_i,N'v_j\rangle$ can be nonzero only for $i+j=2$, and
$\langle N'v_0,v_2\rangle+\langle v_0,N'v_2\rangle=\langle v_1,v_2\rangle+3\langle v_0,v_3\rangle
=\beta-\beta=0$, $\langle N'v_1,v_1\rangle+\langle v_1,N'v_1\rangle=2\langle v_2,v_1\rangle
+2\langle v_1,v_2\rangle=0$; so $N'\in\fsp(H_0)$.  The converse: $\varphi(b)=2\beta\varphi(A)=
2\beta pA=pb$, as $\beta$ is fixed by $\sigma$.
\end{proof}

\begin{corollary}\label{cor:81.53}
Under the hypotheses of Corollary~\ref{cor:81.8} \textup{(}in particular on every admissible
residue disc of the Dwork pencil, by Lemma~\ref{lem:81.16} and the proof of
Corollary~\ref{cor:81.17}\textup{)}, there is no Frobenius lift $\varphi$ of $\mathbb D$ with
$\varphi(A)=pA$ and $\varphi(b)=p\,b$.
\end{corollary}

\begin{proof}
Suppose $\varphi$ is one, and let $V$ be as in the proof of Corollary~\ref{cor:81.8}, of
dimension $4$.  By Proposition~\ref{prop:81.52}, $\ell(f\omega)=f\sum_{i=0}^3A^i\ell(v_i)$.
If $\beta=0$, then $v_2=v_3=0$ and these functions span at most a $2$-dimensional space, which is
impossible.  If $\beta\ne0$, the $v_i$ form a basis of $H_0$, so $V=f\cdot\Span(1,A,A^2,A^3)$.
From this point the proof of Corollary~\ref{cor:81.8} uses only this description of $V$ and
the hypothesis on the differential Galois group, and it gives a contradiction.
\end{proof}

\subsection{The Frobenius multiplier at the places of its field}
\label{sec:81.17}

\begin{lemma}\label{lem:81.54}
Let a geometric ordinary datum of rank four be given, with $\alpha_0,\dots,\alpha_3$ as in
Lemma~\ref{lem:81.10}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every point $t$ of $\mathbb D$, $\psi^{-1}\mathrm{Fil}^3_t$ is spanned by
  $s_3+\tfrac{\alpha_3}{\alpha_2}A(t)s_2+\tfrac{\alpha_3}{\alpha_1}B(t)s_1
  +\tfrac{\alpha_3}{\alpha_0}C(t)s_0$: in the normal form, $\psi^{-1}$ multiplies the
  $s_2$-coordinate $A$ by $\alpha_3/\alpha_2$.
\item $\alpha_i\alpha_{3-i}=q^3$ for $0\le i\le3$.
\item The field $E=\Q(\alpha_0,\dots,\alpha_3)\subset k_0$ has an automorphism $c$ with
  $\iota\circ c=\overline{\iota}$ for every embedding $\iota\colon E\to\C$, and
  $c(\alpha_i)=\alpha_{3-i}$.
\item Let $v$ also denote the place of $E$ given by $k_0\hookrightarrow\Cp$.  Then
  $v(\alpha_3/\alpha_2)=a$; $\lvert\iota(\alpha_3/\alpha_2)\rvert=1$ for every embedding
  $\iota\colon E\to\C$; $\alpha_3/\alpha_2$ is a unit at every finite place of $E$ not above $p$;
  and $v(c(\alpha_3/\alpha_2))=-a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psi^{-1}$ acts on $s_i$ by $\alpha_i^{-1}$, so $\psi^{-1}\omega(t)=\alpha_3^{-1}\bigl(s_3
+\tfrac{\alpha_3}{\alpha_2}A(t)s_2+\tfrac{\alpha_3}{\alpha_1}B(t)s_1+\tfrac{\alpha_3}{\alpha_0}
C(t)s_0\bigr)$.

(b) On $H_q$ the pairing takes values in $K_q$, and iterating
$\langle F_0x,F_0y\rangle=p^3\sigma\langle x,y\rangle$ gives $\langle\psi x,\psi y\rangle=
p^{3a}\sigma^a\langle x,y\rangle=q^3\langle x,y\rangle$, since $\sigma^a$ is the identity on
$K_q$; this extends $K_0$-bilinearly.  So $\alpha_i\alpha_{3-i}\langle s_i,s_{3-i}\rangle=
\langle\psi s_i,\psi s_{3-i}\rangle=q^3\langle s_i,s_{3-i}\rangle$, and
$\langle s_i,s_{3-i}\rangle=\pm1$.

(c) The $\alpha_i$ are roots of the characteristic polynomial of the $q$-Frobenius on
$H^3_\cris(X_{0,q}/W(\F_q))[1/p]$, which has integer coefficients and equals the characteristic
polynomial of the geometric Frobenius on $\ell$-adic cohomology \cite[Theorem~1 and D1,
pp.~73--74]{KM74}; so for every
embedding $\iota$ of $E$ into $\C$, $\lvert\iota(\alpha_i)\rvert=q^{3/2}$ \cite[Thm.~1.6]{DeW74},
and $\overline{\iota(\alpha_i)}=q^3/\iota(\alpha_i)=\iota(\alpha_{3-i})$ by (b).  So complex
conjugation preserves $\iota(E)$, and $c=\iota^{-1}\circ\overline{\phantom{x}}\circ\iota$ is an
automorphism of $E$ with $c(\alpha_i)=\alpha_{3-i}$; since it is determined by its values on the
generators $\alpha_i$, it does not depend on $\iota$.

(d) $v(\alpha_3/\alpha_2)=3a-2a=a$ by Lemma~\ref{lem:81.10}.  By (c),
$\lvert\iota(\alpha_3)\rvert=\lvert\iota(\alpha_2)\rvert=q^{3/2}$.  The $\alpha_i$ are algebraic
integers (roots of a monic polynomial with integer coefficients), and $\alpha_i\alpha_{3-i}=q^3$;
so at a finite place $w$ of $E$ not above $p$, $w(\alpha_i)\ge0$ and $w(\alpha_i)+w(\alpha_{3-i})=0$,
hence $w(\alpha_i)=0$.  Finally $c(\alpha_3/\alpha_2)=\alpha_0/\alpha_1$, of valuation $0-a=-a$
at $v$.
\end{proof}

So the multiplier $\alpha_3/\alpha_2$ by which $\psi^{-1}$ acts on the coordinate $A$ has
valuation $a$ at $v$, valuation $-a$ at the place $v\circ c$, and absolute value $1$ at every
other place of $E$ that is archimedean or does not lie above $p$.

\subsection{The rank-two case}
\label{sec:81.18}

\begin{definition}\label{def:81.55}
An \emph{ordinary period datum of rank two} on $\mathbb D$ consists of a $2$-dimensional
$K_0$-vector space $H_0$ with a $\sigma$-semilinear bijection $F_0$ of slopes $0$ and $1$ and a
nondegenerate alternating form with $\langle F_0x,F_0y\rangle=p\,\sigma\langle x,y\rangle$, and an
analytic line sub-bundle $\mathrm{Fil}^1\subset H_0\otimes\cO_{\mathbb D}$ such that
$\mathrm{Fil}^1_t\oplus(U_0\otimes\Cp)=H_0\otimes\Cp$ at every point $t$ and the map
$\mathrm{Fil}^1\to(H_0\otimes\cO_{\mathbb D}/\mathrm{Fil}^1)\otimes\Omega^1_{\mathbb D}$ induced
by $d$ vanishes at no point.
\end{definition}

The proof of Lemma~\ref{lem:81.2}, with $p$ in place of $p^3$ and $i+j=1$ in place of
$i+j=3$, gives a basis $s_0,s_1$ with $F_0s_i=p^is_i$ and $\langle s_1,s_0\rangle=1$, each $s_i$
unique up to $\Qp^\times$; we fix it, and write $S_i=K_0s_i$, $U_0=S_0$, $\mathrm{pr}_i$ for the
projectors.  Frobenius lifts, $\tilde\varphi$, and ``$\varphi$ preserves the Hodge filtration''
(now: $F_0(\mathrm{Fil}^1_{\tilde\varphi(t)})\subset\mathrm{Fil}^1_t$ at every $W$-point $t$) are
as in \S\ref{sec:81.5}.

\begin{proposition}\label{prop:81.56}
Let an ordinary period datum of rank two be given on $\mathbb D$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a unique $A\in\cO(\mathbb D)$ with $\mathrm{Fil}^1_t=\Cp\,(s_1+A(t)s_0)$ for every
  point $t$, and $A'$ vanishes at no point.
\item An endomorphism $m=m_0\mathrm{pr}_0+m_1\mathrm{pr}_1$ is Hodge at $t$ if and only if
  $m_0=m_1$ or $A(t)=0$.  In particular $\mathrm{pr}_1$ is Hodge at $t$ if and only if $A(t)=0$.
\item A Frobenius lift $\varphi$ preserves the Hodge filtration if and only if $\varphi(A)=pA$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As in Theorem~\ref{thm:81.3}(a): $\mathrm{Fil}^1_t$ has a unique generator with
$s_1$-coefficient $1$, and the local analytic generators glue.  The derivative of $s_1+As_0$ is
$A's_0$, whose image modulo $\mathrm{Fil}^1_t$ is nonzero if and only if $A'(t)\ne0$, since
$\mathrm{Fil}^1_t\cap(U_0\otimes\Cp)=0$.  (b) $m(s_1+As_0)=m_1s_1+m_0As_0$ lies in
$\Cp(s_1+As_0)$ if and only if $(m_0-m_1)A(t)=0$.  (c) For a $W$-point $t$,
$F_0(s_1+A(\tilde\varphi t)s_0)=ps_1+(\varphi A)(t)s_0$ by \eqref{eq:81.2}, and it lies in
$\mathrm{Fil}^1_t$ if and only if $(\varphi A)(t)=pA(t)$.  This holds at every $W$-point if and
only if $\varphi A=pA$, as in the proof of Theorem~\ref{thm:81.7}.
\end{proof}

Compared with Theorem~\ref{thm:81.7}, there is no further condition: the identity
\eqref{eq:81.3} has no function $B$ to act on.

A \emph{geometric ordinary datum of rank two} is defined as in Definition~\ref{def:81.9},
with $\pi\colon X\to S$ a family of elliptic curves, $H_s=H^1(X_s)$ ($Z_H$ the diagonal), Hodge
numbers $(1,1)$, and Definition~\ref{def:81.55} in place of
Definition~\ref{def:81.1}.  The proof of Lemma~\ref{lem:81.10} applies with $i\in\{0,1\}$:
$\psi s_i=\alpha_is_i$, $\alpha_i\in k_0$, $v(\alpha_i)=ia$.  Condition (Gen) at a $k_0$-point is
Definition~\ref{def:81.12} with $H_{t,B}=H^1(X_t(\C),\Q)$.

\begin{proposition}\label{prop:81.57}
Let a geometric ordinary datum of rank two be given, let $t$ be a $k_0$-point of $\mathbb D$, and
let $\omega_\dR,\eta_\dR$ be a basis of $H^1_\dR(X_t/k_0)$ with $\omega_\dR\in F^1$.  Write
$c_t(\omega_\dR)=\alpha(s_1+A(t)s_0)$ and $c_t(\eta_\dR)=\beta's_1+\gamma s_0$, with
$\alpha,\beta',\gamma\in\Cp$, and assume $\gamma\ne0$ (this can always be arranged by replacing
$\eta_\dR$ by $\eta_\dR+\omega_\dR$ if necessary; it holds automatically if $A(t)=0$).
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha\ne0$; $c_t^{-1}(S_0\otimes\Cp)$ is spanned by $\eta_\dR-P\omega_\dR$ with
  $P=\beta'/\alpha$, and $c_t^{-1}(S_1\otimes\Cp)$ by $\omega_\dR-L\eta_\dR$ with $L=\alpha A(t)/\gamma$.
\item Suppose that the Mumford--Tate group of $H_{t,B}$ is $\GL(H_{t,B})$.  Then conditions
  \textup{(1)} and \textup{(2)} of \textup{(Gen)} hold, with $G_\dR=\GL(H^1_\dR(X_t/k_0))$, and $t$
  satisfies \textup{(Gen)} if and only if $P$ and $L$ are algebraically independent over $k_0$.
\item If $A(t)=0$, then $L=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\alpha\ne0$ because $c_t(\omega_\dR)\ne0$.  Then $c_t(\eta_\dR-P\omega_\dR)=\beta's_1+\gamma
s_0-\beta'(s_1+A(t)s_0)=(\gamma-\beta'A(t))s_0$ and $c_t(\omega_\dR-L\eta_\dR)=(\alpha-
L\beta')s_1+(\alpha A(t)-L\gamma)s_0=(\alpha-L\beta')s_1$; both vectors are nonzero, because
$\omega_\dR,\eta_\dR$ are independent.

(b) For $G=\GL(H_{t,B})$ the Hodge tensors are the $\GL$-invariant tensors, which are the
$\Q$-linear combinations of the tensors attached to permutations in the spaces $T^{m,m}$
\cite[Thm.~2.6]{Del82}; their de~Rham components are the same combinations of the corresponding
tensors of $H^1_\dR(X_t/k_0)$, which are $k_0$-rational and are fixed exactly by
$\GL(H^1_\dR(X_t/k_0))$.  So (1) holds with $G_\dR=\GL$, and (2) is automatic.  The conjugacy class
of $\psi_\dR$ in $\GL$ is the set of automorphisms with eigenvalues $\alpha_0,\alpha_1$; sending
such an automorphism to its pair of eigenlines identifies $\mathscr O_t$, over $k_0$, with the
complement of the diagonal in $\mathbf P^1\times\mathbf P^1$ (the inverse attaches to two distinct
lines the automorphism acting by $\alpha_0$ and $\alpha_1$ on them; $\alpha_0,\alpha_1\in k_0$).
The lines $[\eta_\dR-P'\omega_\dR]$ and $[\omega_\dR-L'\eta_\dR]$, $(P',L')\in\A^2$, give an open
immersion of $\{(P',L'):P'L'\ne1\}$ into $\mathscr O_t$, defined over $k_0$, with dense image, and
$\psi_\dR$ is the image of $(P,L)$ by (a) (note $PL\ne1$, as the two eigenlines differ).  A point
of a dense open subset defined over $k_0$ lies on no proper closed $k_0$-subvariety of
$\mathscr O_t$ if and only if it lies on none of the open subset; for an open subset of $\A^2$
this means that its two coordinates are algebraically independent over $k_0$.

(c) is immediate from the formula for $L$.
\end{proof}

\begin{remark}\label{rem:81.58}
For a family of ordinary elliptic curves the statements above are classical.
\begin{itemize}
\item Suppose moreover that $p>3$ and that the family is, on $\mathbb D$, the universal formal
  deformation of $X_0$, that is, $q(X_t)-1$ is a formal parameter of $W[[x]]$, where $q$ is the
  Serre--Tate parameter.  Choose the frame $s_0,s_1$ above with $s_0$ the canonical unit-root
  vector $u_{\mathrm{can}}$, which is allowed because $F_0u_{\mathrm{can}}=u_{\mathrm{can}}$
  \cite[Theorem~1.8 and (1.24)--(1.26)]{Sti03}, and $\langle s_1,s_0\rangle=1$.  Then
  $\nabla(q\,d/dq)\,\omega_{\mathrm{can}}=u_{\mathrm{can}}$, where $\omega_{\mathrm{can}}$ is
  Katz's canonical generator of $\mathrm{Fil}^1$ and $u_{\mathrm{can}}$ is horizontal
  \cite[Theorem~4.3.1]{Kat81ST} (cf.\ \cite[pp.~368--369]{Kat78ICM}).  The number
  $c=\langle\omega_{\mathrm{can}},u_{\mathrm{can}}\rangle$ lies in $\Z_p^\times$: it is a unit since
  the cup product is a perfect pairing, it is constant since $u_{\mathrm{can}}$ is horizontal and
  $\langle u_{\mathrm{can}},u_{\mathrm{can}}\rangle=0$, and it is fixed by the Frobenius of $W$ since
  Frobenius multiplies $\omega_{\mathrm{can}}$ by $p$, fixes $u_{\mathrm{can}}$ and multiplies the
  pairing by $p$ (Definition~\ref{def:81.55}) \cite[Corollary~4.1.5 and Lemma~4.2.1]{Kat81ST}.  Writing
  $\omega_{\mathrm{can}}=\kappa\,(s_1+As_0)$ and $D=q\,d/dq$, the first identity gives $D\kappa=0$
  and $\kappa\,DA=1$, and $\langle s_1,s_0\rangle=1$ gives $\kappa=c$; so $A-c^{-1}\log q$ is a
  constant.  The constant is $A(t_{\mathrm{can}})=0$, because the Hodge line of the canonical lift,
  at which $q=1$, is the $F_0$-stable line $S_1$ \cite[Corollary~4.1.5]{Kat81ST}.  So
  $A=\log\tilde q$ with $\tilde q=q^{1/c}=\sum_n\binom{1/c}{n}(q-1)^n$, which lies in $1+(p,x)W[[x]]$ with $\tilde q-1=c^{-1}(q-1)\cdot(\text{unit})$ a formal parameter; so \textup{(CC)} holds.  Without the first assumption \textup{(CC)} can fail: for such a family,
  the pull-back of its datum along $x\mapsto px$ (the datum of the pulled-back family when
  $x\mapsto px$ is induced by a morphism of the base, for instance when $x$ is a coordinate on
  $S\subset\A^1$, so again geometric) is again an ordinary period datum of rank two
  (Definition~\ref{def:81.55}; its Kodaira--Spencer map is $p\,A'(px)\ne0$), with function
  $A(px)$ in the same frame, whose derivative at $0$ is $pA'(0)=p\,c^{-1}q'(0)/q(0)$, of valuation $1$.
  Another frame multiplies this function by $\lambda^{-2}$ for some $\lambda\in\Qp^\times$, which
  gives a derivative at $0$ of odd valuation; but under \textup{(CC)}, $A'(0)=\tilde q'(0)/\tilde
  q(0)$ with $\tilde q-1$ a formal parameter of $W[[x]]$, a unit of $W$.
\item Under the assumption of the first item, the points with $A(t)=0$, that is, with $q(t)$ a
  root of unity of $p$-power order, are the canonical and quasi-canonical lifts; they have complex
  multiplication.
\item Under the assumption of the first item, the Frobenius lift $\varphi_1\colon q\mapsto q^p$
  is the canonical Frobenius lift of Deligne--Illusie and Katz \cite{DI81}, \cite[\S4.1]{Kat81ST}.
\item At the canonical lift $t_{\mathrm{can}}$, when it is a $k_0$-point, the $q$-Frobenius lifts
  to an endomorphism of $X_{t_{\mathrm{can}}}$ defined over $k_0$ \cite{Mes72} (an endomorphism of
  $X_{t_{\mathrm{can}}}\otimes\Cp$ is defined over the algebraically closed field $k_0$, and
  $c_t$ intertwines its de~Rham action with the crystalline action of its reduction, by
  functoriality of the Berthelot--Ogus isomorphism), so $\psi_\dR$ is $k_0$-rational, both
  eigenlines are $k_0$-rational, and $P,L\in k_0$ ($L=0$ by
  Proposition~\ref{prop:81.57}(c)).  In rank two, the conclusion of
  Theorem~\ref{thm:81.14}(a) at a $W$-point that is a $k_0$-point holds without condition (Gen),
  under the assumption of the first item: $A(t)=0$ forces $t=t_{\mathrm{can}}$
  (Remark~\ref{rem:81.4}), whose fibre has complex multiplication.
\end{itemize}
\end{remark}

\section{Motives of modular forms and a rank-two attractor point}
\label{sec:82}

This section concerns the motive $M_f$ of a newform $f$ of weight $k\ge2$ with rational
coefficients, a motive of rank two whose Hodge structure has type $(k-1,0)+(0,k-1)$.  At a prime
$p$ not dividing the level, the de~Rham realization of $M_f$ with its Hodge line and the crystalline Frobenius of \S\ref{sec:82.2}, \textup{(C2)}, is a filtered $\varphi$-module of rank two over $\Qp$ with a rational
structure.  When the Mumford--Tate group of $M_f$ is $\GL_2$, the analogue for $M_f$ of
condition~(Gen) of Definition~\ref{def:81.12} is the algebraic independence of two $p$-adic
numbers $x_\alpha$, $x_\beta$, the positions of the two Frobenius eigenlines in a rational
de~Rham frame (Theorem~\ref{thm:82.6}); this is a reformulation.  At an ordinary prime,
$x_\alpha$ is the limit of the ratios $a_{p^r}(f')/a_{p^r}(f)$ of the Fourier coefficients of a
weakly holomorphic form $f'$ and of $f$ (Theorem~\ref{thm:82.9}).  A consequence of
condition~(Gen), that the Hodge line is not stable under Frobenius, follows from the
nonexistence of a mod~$p$ companion form (Theorem~\ref{thm:82.14}); for the newform
$14.4.\mathrm{a}.\mathrm{a}$ of weight four and level $14$ it holds, granted the inputs of
\S\ref{sec:82.2}, at every prime $p$ with $11\le p\le101$ (Corollary~\ref{cor:82.16}).  That form is attached to the rank-two attractor
point $t_0=-1/7$ of a one-parameter family of Calabi--Yau threefolds \cite{CdOEvS20};
\S\ref{sec:82.7} states what Corollary~\ref{cor:82.16} gives there under a
hypothesis on the splitting of the cohomology of the fibre.

No statement of this section asserts that a $p$-adic period is transcendental: condition~(Gen)
enters only as a hypothesis, and the results that use it are implications from it.  The one
transcendence statement, Proposition~\ref{prop:82.12}, concerns complex periods and is deduced
from Goel's theorem \cite[Theorem~1.5(2), p.~7]{Goe26d}.

\subsection{Notation for this section}
\label{sec:82.1}

The following notation is local to this section; in particular $k$, $N$, $\ell$, $d$, $w$, $h$,
$u$, $v$, $x$, $L$, $G$, $\alpha$, $\beta$, $\theta$ and $\varphi$ have the meanings given
here.  As in the rest of the paper, $k_0=\Qbar$ with its fixed embeddings $k_0\hookrightarrow\C$
and $k_0\hookrightarrow\Cp$, and all algebraic numbers are regarded in $\C$ and in $\Cp$ through
them.

Let $f=\sum_{n\ge1}a_nq^n$ be a newform of weight $k\ge2$ and level $N$ with trivial character and
$a_n\in\Z$; then $k$ is even.  Let $p$ be a prime not dividing $N$, and let $\alpha,\beta\in k_0$
be the roots of $X^2-a_pX+p^{k-1}$.  They are distinct: $\alpha=\beta$ would give
$a_p^2=4p^{k-1}$, and $p^{k-1}$ is not a square because $k-1$ is odd.  The prime $p$ is
\emph{ordinary for $f$} if $p\nmid a_p$; then $\alpha$ denotes the root that is a $p$-adic unit,
so that $\alpha,\beta\in\Qp$ and $v_p(\beta)=k-1$.  For a prime $\ell\nmid N$ the Hecke relation
gives
\begin{equation}\label{eq:82.1}
  a_{\ell^r}=\frac{\alpha_\ell^{r+1}-\beta_\ell^{r+1}}{\alpha_\ell-\beta_\ell}\qquad(r\ge0),
\end{equation}
with $\alpha_\ell,\beta_\ell$ the roots of $X^2-a_\ell X+\ell^{k-1}$; for $\ell=p$ these are
$\alpha,\beta$.

For $\kappa\in\Z$, $M^!_\kappa(N)$ is the $\Q$-vector space of weakly holomorphic modular forms of
weight $\kappa$ on $\Gamma_0(N)$ that are holomorphic on the upper half-plane and at every cusp
not $\Gamma_0(N)$-equivalent to $\infty$, and whose $q$-expansion at $\infty$ has rational
coefficients; we identify a form with its $q$-expansion, a Laurent series in $q$ with finitely
many negative powers.  We write $\theta=q\,d/dq$; by Bol's identity \cite[\S2, p.~3]{KS16} $\theta^{k-1}$ maps
weakly holomorphic forms of weight $2-k$ to weakly holomorphic forms of weight $k$, acting as
$(q\,d/dq)^{k-1}$ on the expansion at every cusp; in particular it maps $M^!_{2-k}(N)$ into
$M^!_k(N)$.
On Laurent series $h=\sum h_nq^n$ we use the operators
\[
  (T_\ell h)_n=h_{\ell n}+\ell^{k-1}h_{n/\ell}\quad(\ell\nmid N\text{ prime}),\qquad
  (Uh)_n=h_{pn},\qquad (Vh)_n=h_{n/p},
\]
where $h_{n/m}=0$ unless $m\mid n$; then $UV=1$ and $U\theta^{k-1}=p^{k-1}\theta^{k-1}U$.

The \emph{de~Rham space} of $f$ is the $\Q$-vector space
\[
  D_f=\bigl\{h\in M^!_k(N):(T_\ell-a_\ell)h\in\theta^{k-1}M^!_{2-k}(N)\text{ for every prime
  }\ell\nmid N\bigr\}\big/\theta^{k-1}M^!_{2-k}(N),
\]
with the line $\mathrm{Fil}=\Q\,[f]$ and the pairing
\[
  \{h_1,h_2\}=\sum_{n\ne0}\frac{a_n(h_1)\,a_{-n}(h_2)}{n^{k-1}} .
\]
A \emph{class of $D_f\otimes\Qp$ represented by $h$} means the image of an element $h$ of
$M^!_k(N)\otimes\Qp$ lying in the subspace that defines $D_f$, tensored with $\Qp$.  For a
line $L$ of $D_f\otimes\Cp$ other than $\mathrm{Fil}\otimes\Cp$ and an element
$f'\in M^!_k(N)$ with $D_f=\Q[f]\oplus\Q[f']$, the \emph{coordinate} $x(L)\in\Cp$ is defined by
$[f']-x(L)[f]\in L$.  A Laurent series in $\Qp((q))$ has \emph{bounded denominators} if
$p^cG\in\Zp((q))$ for some $c\ge0$, and we put
\[
  \mathcal E=\bigl\{\theta^{k-1}G:\ G\in\Qp((q))\text{ with bounded denominators}\bigr\},
\]
a $\Qp$-vector space stable under $U$ and $V$.

\subsection{Inputs}
\label{sec:82.2}

We use the following results from the literature.  The statements below name the inputs
\textup{(C1)}--\textup{(C3)} that they use; the facts \textup{(K1)}--\textup{(K4)} are used in
\S\ref{sec:82.6} only.  The inputs are used at a prime $p\nmid N$.  The cited sources give \textup{(C2)}(b) for
$p\ge5$ with $p>k-2$, \textup{(C2)}(c) for every $p\nmid N$, and \textup{(C2)}(a) and \textup{(C3)} for
$p\ge k$ (and \textup{(C2)}(a) for every $p\nmid N$ in \cite{Sai97}); at the other primes the
corresponding input is a hypothesis.  We use \textup{(K1)}--\textup{(K3)} for $p\ge5$.

\begin{itemize}
\item[\textup{(C1)}] \emph{The motive.}  There is a motive $M_f$ over $\Q$, Scholl's motive of
  $f$ \cite{Sch90}, cut out by an idempotent algebraic correspondence $e$ defined over $\Q$ from
  the cohomology in degree $k-1$ of a smooth projective Kuga--Sato variety $W$ over $\Q$, with the
  following properties.  Its Betti realization $M_{f,B}=e\,H^{k-1}(W(\C),\Q)$ is a $\Q$-Hodge
  structure of rank two and type $(k-1,0)+(0,k-1)$; its $\ell$-adic realization is the
  representation $\rho_{f,\ell}$ of $\Gal(\Qbar/\Q)$ attached to $f$;
  its de~Rham realization, with its Hodge filtration, is the $f$-isotypic part of the de~Rham
  cohomology $DR(X,k)$ of Kazalicki and Scholl \cite[\S4, (4.1), and Theorem~5.1]{KS16} (at a
  level of fine moduli, followed by invariants), which Lemma~\ref{lem:82.2} identifies with
  $D_f$, with $F^i=D_f$ for $i\le0$, $F^i=\mathrm{Fil}$ for $1\le i\le k-1$ and $F^i=0$ for
  $i\ge k$ \cite{Sch90}, \cite[\S2, second item, and Theorem~5.1]{KS16}.  We write
  $\varpi\colon D_f\otimes\C\to M_{f,B}\otimes\C$ for the comparison isomorphism, which carries
  $\mathrm{Fil}\otimes\C$ to $H^{k-1,0}$.
\item[\textup{(C2)}] \emph{Frobenius, at a prime $p\nmid N$.}  Let $\varphi$ be the crystalline
  Frobenius on $D_f\otimes\Qp$: the Frobenius of the crystalline cohomology in degree one of a
  modular curve of level prime to $p$ (the curve $X_1(N)$ if $N>4$; for $N\le4$ a curve of
  auxiliary level, followed by invariants), with coefficients in the $(k-2)$-nd symmetric
  power of the relative crystalline $H^1$ of the universal elliptic curve and logarithmic poles
  along the cusps, transported to the de~Rham cohomology over $\Qp$ and so, by \textup{(C1)}, to
  $D_f\otimes\Qp$ \cite[\S\S3.2--3.3]{Sch85a}, \cite[\S6]{KS16}, \cite[\S4.3]{BE10}.  In each of these sources $\varphi$ is the Frobenius of the logarithmic $F$-crystal $\mathrm{Sym}^{k-2}$ of the relative crystalline $H^1$ of the universal generalized elliptic curve \cite[Proposition~3.2, pp.~62--63, and \S3.3, p.~64]{Sch85a}, \cite[proof of Lemme~4.3.1]{BE10}; the endomorphism $\varphi_p$ of \cite{KS16} is that of \cite[\S3]{Sch85a}, by \cite[\S6]{KS16}.
  (Scholl states without proof \cite[Remark~4.2.4]{Sch90} that this is also the crystalline Frobenius of $e\,H^{k-1}$ of the reduction of $W$; that description is not used below.)
  \begin{itemize}
  \item[(a)] The characteristic polynomial of $\varphi$ is $X^2-a_pX+p^{k-1}$; in particular
    $\varphi^2-a_p\varphi+p^{k-1}=0$.
    For $p\ge k$ this is \cite[Theorem~1.2.4(ii) and \S4.2.3, p.~429]{Sch90}, by
    \textup{(C3)} (both modules carry the Hodge jumps $0$ and $k-1$, so the variances agree): Scholl proves it for the crystalline realization of $M_f$, by comparing
    characteristic polynomials of algebraic correspondences in crystalline and $\ell$-adic
    cohomology \cite[Theorem~2(2), pp.~76--77]{KM74} and using the $\ell$-adic polynomial
    \cite[Theorem~1.2.4(i) and \S4.2.2]{Sch90}.  For every $p\nmid N$ it is in \cite{Sai97}.
  \item[(b)] If $h\in M^!_k(N)\otimes\Qp$ represents a class of $D_f\otimes\Qp$ and
    $h_1\in M^!_k(N)\otimes\Qp$ represents its image under $\varphi$, then
    $h_1-p^{k-1}Vh\in\mathcal E$.  For $p\ge5$ with $p>k-2$ this is the congruence (6.1) of
    Kazalicki and Scholl at the cusp $\infty$ \cite[\S2, p.~4, \S6, (6.1), and Theorem~6.4]{KS16}, proved
    there from \cite[\S3.3, (3.3.2)]{Sch85a}; see the proof of Lemma~\ref{lem:82.8}.
  \item[(c)] Let $M^\dagger_\kappa(N)$ be the space of overconvergent $p$-adic modular forms of
    weight $\kappa$ and tame level $N$ over $\Qp$ \cite[\S2]{Col96}.  Restriction to a strict
    neighbourhood of the ordinary locus induces a $\Qp$-linear map
    \[
      \iota\colon D_f\otimes\Qp\longrightarrow M^\dagger_k(N)/\theta^{k-1}M^\dagger_{2-k}(N)
    \]
    with $\iota[f]=[f]$ and $\iota(\varphi[f])=[p^{k-1}Vf]$ \cite[\S4.3: diagram (18),
    Lemme~4.3.1 and Lemme~4.3.2]{BE10}, with \cite[Lemme~4.2.1]{BE10} for the description of
    the target.  This is stated there for $\Gamma_1(N)$ with $N>4$, and for $N\le4$ with an
    auxiliary level and invariants \cite[\S4.2 and the proof of Th\'eor\`eme~4.3.3]{BE10};
    tame level $N$ with trivial character is reached by averaging over the diamond operators,
    which commute with $\theta^{k-1}$ and fix $f$ and $Vf$.  The $q$-expansion of an element of
    $M^\dagger_\kappa(N)$ has bounded denominators \cite[\S2, p.~217]{Col96}.
  \end{itemize}
\item[\textup{(C3)}] \emph{Weak admissibility, at a prime $p\nmid N$.}  The filtered
  $\varphi$-module $(D_f\otimes\Qp,\varphi,F^\bullet)$ is isomorphic to $D_\cris$ of the
  restriction of $\rho_{f,p}$ to a decomposition group $\Gal(\Qbar_p/\Qp)$ at $p$; in particular
  it is weakly admissible: $t_H(L)\le t_N(L)$ for every $\varphi$-stable subspace $L$, where
  $t_H(L)=\sum_ii\dim\gr^i(L)$ for the induced filtration and $t_N(L)=v_p(\det\varphi|_L)$, with equality for $L=D_f\otimes\Qp$.  For $p\ge k$ this is
  \cite[\S4.2.3, p.~429]{Sch90} (by Fontaine and Messing; in the curve model of
  \textup{(C2)} see \cite[\S4.3, p.~283]{BE10}), and for every $p\nmid N$ it is in \cite{Sai97}; and
  $D_\cris$ of a crystalline representation is weakly admissible \cite[Theorem~9.3.4]{BC09}
  (for the contravariant $D_\cris$ use \cite[Proposition~8.2.2]{BC09}, duality).
\end{itemize}

For mod~$p$ modular forms we use the following facts, for a prime $p\ge5$ not dividing $N$.  We
write $M_w(N;\F_p)$ for the space of mod~$p$ modular forms of weight $w$ on $\Gamma_0(N)$ in the
sense of Katz \cite{Kat73a}, regarded through their $q$-expansions in $\F_p[[q]]$, and $A$ for the
Hasse invariant, of weight $p-1$ and $q$-expansion $1$.  For a nonzero $g$ whose $q$-expansion
lies in some $M_w(N;\F_p)$, the \emph{filtration} $w(g)$ is the least such $w$.
\begin{itemize}
\item[\textup{(K1)}] If the $q$-expansion of an overconvergent modular form of weight
  $\kappa\in\Z$ and tame level $N$ over $\Qp$ lies in
  $\Zp[[q]]$, its reduction modulo $p$ is the $q$-expansion of an element of $M_{w'}(N;\F_p)$
  for some $w'\ge2$ with $w'\equiv\kappa\pmod{p-1}$.  For $w\ge2$, $U$ maps $M_w(N;\F_p)$ to
  itself (on $q$-expansions it is the reduction of $T_p$) \cite{Kat73a}.
\item[\textup{(K2)}] The kernel of the $q$-expansion map $\bigoplus_wM_w(N;\F_p)\to\F_p[[q]]$ is
  generated by $A-1$ \cite[pp.~54--55]{Kat77}.  Hence, for nonzero $g\in M_w(N;\F_p)$,
  $w(g)\equiv w\pmod{p-1}$, and a nonzero element with constant $q$-expansion has weight
  divisible by $p-1$; and $w(g^p)=p\,w(g)$ follows from \cite[Theorem, parts (2)--(3), and
  Corollary~(5), pp.~55--56]{Kat77}.
\item[\textup{(K3)}] $\theta$ maps $M_w(N;\F_p)$ to $M_{w+p+1}(N;\F_p)$, and
  $w(\theta g)\le w(g)+p+1$ \cite{Kat77}.
\item[\textup{(K4)}] For $N=14$, $p\ne7$ and even $w\ge2$, $M_w(14;\F_p)$ is the reduction
  modulo $p$ of the lattice of forms in $M_w(\Gamma_0(14))$ with $p$-integral rational
  $q$-expansion, and it has dimension $2w$ \cite[Theorem~1.7.1]{Kat73a} (at level $14$, followed
  by invariants under a group of order prime to $p$), \cite[Proposition~6.1]{Ste07}.
\end{itemize}

\begin{lemma}\label{lem:82.1}
Every element of $M^!_\kappa(N)$, $\kappa\in\Z$, has a $q$-expansion with bounded denominators.
Hence $\theta^{k-1}M^!_{2-k}(N)\otimes\Qp\subset\mathcal E$.
\end{lemma}

\begin{proof}
Let $h\in M^!_\kappa(N)$, with a pole of order at most $m_0$ at $\infty$, and put
$\Delta_N(\tau)=\Delta(N\tau)=q^N\prod_{n\ge1}(1-q^{Nn})^{24}$, a cusp form of weight $12$ on
$\Gamma_0(N)$ that vanishes at every cusp and nowhere on the upper half-plane.  For $m\ge m_0/N$
with $\kappa+12m\ge2$, $h\Delta_N^m$ is holomorphic at every cusp, so it lies in
$M_{\kappa+12m}(\Gamma_0(N))$, and it has rational coefficients.  Put $K=\kappa+12m\ge2$ and choose $n\ge3$ with $N\mid n$ and $p\nmid n$.  Regard $h\Delta_N^m$
as a section of $\omega^K$ on the connected component of $\overline M_n\otimes\C$ that contains
the standard cusp, extended by $0$ on the other components.  Its $q$-expansions at the cusp
$\infty$ of the components are rational or $0$.  By \cite[Theorem~1.7.1, p.~85]{Kat73a},
$H^0(\overline M_n\otimes\C,\omega^K)=H^0(\overline M_n\otimes\Z[1/n,\zeta_n],\omega^K)\otimes\C$,
and by the $q$-expansion principle \cite[Corollary~1.6.2, p.~83]{Kat73a} a section whose expansions at
the cusp $\infty$ of every component lie in $\Q(\zeta_n)$ lies in
$H^0(\overline M_n\otimes\Z[1/n,\zeta_n],\omega^K)\otimes\Q$.  Hence some integer multiple of
$h\Delta_N^m$ has $q$-expansion in $\Z[1/n,\zeta_n][[q]]\cap\Q[[q]]=\Z[1/n][[q]]$, and $h\Delta_N^m$
has bounded $p$-denominators, as $p\nmid n$.  Since
$\Delta_N^{-m}=q^{-Nm}\prod_{n\ge1}(1-q^{Nn})^{-24m}$ has integral coefficients, $h=(h\Delta_N^m)\Delta_N^{-m}$ has bounded
denominators.  The second assertion follows, since an
element of $\theta^{k-1}M^!_{2-k}(N)\otimes\Qp$ is a finite $\Qp$-combination of
$\theta^{k-1}g_i$ with $g_i\in M^!_{2-k}(N)$.
\end{proof}

\begin{lemma}\label{lem:82.2}
Assume \textup{(C1)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every class of $D_f$ is represented by forms whose constant terms at all cusps vanish, and
  every representative has this property.
\item The map from $D_f$ to the $f$-isotypic part of $DR(Y,k)$ of \cite{KS16}, at level
  $\Gamma_0(N)$, induced by $M^!_k(N)\subset M^{\mathrm{wk}}_k$, is an isomorphism onto
  $DR(X,k)_f$.  In particular $\dim_\Q D_f=2$.
\item The pairing $\{\ ,\ \}$ is well defined on $D_f$, alternating, and satisfies
  $\{T_\ell h_1,h_2\}=\{h_1,T_\ell h_2\}$ on Laurent series for every prime $\ell\nmid N$.
\item The pairing $\{\ ,\ \}$ is perfect on $D_f$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Notation.}  Over a field of characteristic $0$ put $D^\infty=M^!_k(N)/\theta^{k-1}M^!_{2-k}(N)$
and $DR(Y)=M^{\mathrm{wk}}_k/\theta^{k-1}M^{\mathrm{wk}}_{2-k}$, the forms on $\Gamma_0(N)$ with
poles allowed at every cusp \cite[Theorem~5.1]{KS16}.  By Bol's identity $\theta^{k-1}$ acts as
$(q_z\,d/dq_z)^{k-1}$ on the expansion at every cusp $z$, up to a nonzero constant
\cite[\S2, p.~3]{KS16}; in particular it kills constant terms, and $\theta^{k-1}g$ is holomorphic
at $z$ only if $g$ is.

(i)  At $\infty$, $(T_\ell h)_0=(1+\ell^{k-1})h_0$ and $\theta^{k-1}M^!_{2-k}(N)$ has constant term
$0$, so $(1+\ell^{k-1}-a_\ell)\,a_0(h)=0$; and $a_\ell\ne1+\ell^{k-1}$, as
$\lvert a_\ell\rvert\le2\ell^{(k-1)/2}<1+\ell^{k-1}$ \cite[Th\'eor\`eme~8.2, p.~302]{DeW74}.  For all cusps at once: the two
exact rows of \cite[\S2, second item]{KS16} give, by the snake lemma, a Hecke-equivariant
isomorphism $DR(Y)/DR(X)\cong M_k(\Gamma_0(N))/S_k(\Gamma_0(N))$ induced by inclusion.  For a prime
$\ell\equiv1\pmod N$, $T_\ell$ acts on $M_k(\Gamma_0(N))/S_k(\Gamma_0(N))$ as $1+\ell^{k-1}$
\cite[\S5.1, p.~83, and Theorems~5.9 and~5.10 with the paragraph following it, p.~88]{Ste07}, which differs from $a_\ell$; so the image of the class of $h$
in $DR(Y)/DR(X)$ vanishes, that is, the class lies in $DR(X)=S^{\mathrm{wk}}_k/\theta^{k-1}M^{\mathrm{wk}}_{2-k}$ and
has a representative with zero constant term at every cusp.  Constant terms at every cusp are
the same for all representatives, by Bol's identity.

(ii)  \emph{Injectivity.}  If $h\in M^!_k(N)$ equals $\theta^{k-1}g$ with $g\in M^{\mathrm{wk}}_{2-k}$,
then $g$ is holomorphic at every cusp not equivalent to $\infty$, by Bol's identity, so
$g\in M^!_{2-k}(N)$.  \emph{Surjectivity.}  By the dimension count below it suffices to work over
$\C$, since $M^!_\kappa(N)\otimes\C$ is the space of complex weakly holomorphic forms with poles
at $\infty$ only (for $\delta\mid N$ the form $\Delta(\delta\tau)$ lies in $S_{12}(\Gamma_0(N))$, has integral
$q$-expansion and no zeros on the upper half-plane, and at a cusp $a/d$ with $d\mid N$ and
$\gcd(a,d)=1$ its order is $\gcd(d,\delta)^2/\delta$ times the width of the cusp (write
$\bigl(\begin{smallmatrix}\delta a&\delta b\\ d&e\end{smallmatrix}\bigr)=\gamma'\bigl(\begin{smallmatrix}A&B\\0&D'\end{smallmatrix}\bigr)$
with $\gamma'\in\SL_2(\Z)$, $\bigl(\begin{smallmatrix}a&b\\ d&e\end{smallmatrix}\bigr)\in\SL_2(\Z)$ and
$AD'=\delta$; then $A=\gcd(\delta,d)$, and the expansion of $\Delta(\delta\tau)$ at $a/d$ begins with
$q^{A/D'}=q^{\gcd(d,\delta)^2/\delta}$); the matrix
$(\gcd(d,\delta)^2/\delta)_{d,\delta\mid N}$ is invertible, being the Kronecker product over
$p^a\Vert N$ of the matrices $(p^{2\min(i,j)})_{0\le i,j\le a}\cdot\mathrm{diag}(p^{-j})$, and
$\det(p^{2\min(i,j)})=\prod_{i=1}^{a}(p^{2i}-p^{2i-2})$; so some
$R=\prod_{\delta\mid N}\Delta(\delta\tau)^{s_\delta}$ with $s_\delta\in\Z$ has a zero at $\infty$
and no zeros or poles elsewhere on $X_0(N)$, and its weight $w_R=12\sum_\delta s_\delta$ is positive:
otherwise $R\,\Delta^{-w_R/12}$ would be a modular function on $\Gamma_0(N)$, holomorphic on $X_0(N)$
and vanishing at $\infty$, hence $0$, whereas $R\ne0$;
for a complex form $F$ of weight $\kappa$ with poles at $\infty$ only and $t$ large,
$FR^t\in M_{\kappa+tw_R}(\Gamma_0(N),\C)=M_{\kappa+tw_R}(\Gamma_0(N),\Q)\otimes\C$
\cite[\S2, p.~3]{KS16}, and multiplication by $R^{-t}$ maps $M_{\kappa+tw_R}(\Gamma_0(N),\Q)$
into $M^!_\kappa(N)$) and $DR(Y)$ commutes with
extension of scalars \cite[\S2]{KS16}.  Choose $N'\ge3$ with $N\mid N'$ and let $X'$ be the component of the fine moduli curve $X(N')\otimes\C$ that contains the cusp $\infty$, so that $X'(\C)=\Gamma(N')\backslash(\text{upper half-plane}\cup\mathbb P^1(\Q))$, with the invertible sheaf $\omega$ of \cite[\S4]{KS16} (hypotheses (A) and (B) there hold for the inclusion of $X'$), and let $S\subset X'$ be the
set of cusps over the $\Gamma_0(N)$-cusps not equivalent to $\infty$, and $S_\infty$ the set of cusps
over $\infty$.  The curve $U=X'\setminus S_\infty$ is affine \cite[Tag~0A28]{Stacks}, so
$H^1(U,\omega^{2-k})=0$ \cite[Tag~01XB]{Stacks}, and the sequence
$0\to\omega^{2-k}\to\omega^{2-k}(*S)\to\omega^{2-k}(*S)/\omega^{2-k}\to0$ on $U$ shows that every
family of principal parts at the points of $S$ is that of some section $g'$ of $\omega^{2-k}$
over $U\setminus S$, meromorphic along $S\cup S_\infty$.  Given $h\in M^{\mathrm{wk}}_k$, take for
these principal parts those of $\theta^{1-k}h$ (the formal antiderivative of the principal part
of $h$ at each point of $S$), and let $g$ be the average of $g'$ over $\Gamma_0(N)/\pm\Gamma(N')$.
Since $h$ is $\Gamma_0(N)$-invariant and $\theta^{k-1}$ commutes with the weight actions, $g$ has
the same principal parts, so $h-\theta^{k-1}g$ has poles only at the cusps equivalent to $\infty$
and represents the class of $h$.  So $D^\infty\to DR(Y)$ is bijective over $\C$, hence over $\Q$.
It is Hecke-equivariant ($T_\ell$, $\ell\nmid N$, preserves the set of cusps equivalent to
$\infty$), so it maps $D_f$, the $f$-eigenspace of $D^\infty$, onto the $f$-eigenspace of
$DR(Y)$, which is $DR(X,k)_f$ by (i).  This space is the de~Rham realization of $M_f$ by
\textup{(C1)}, of dimension $2$.

(iii)  For $h_2$ a representative as in (i) and $g\in M^!_{2-k}(N)$,
$\{\theta^{k-1}g,h_2\}=\sum_{n\ne0}a_n(g)a_{-n}(h_2)$ is the constant term at $\infty$ of the
weight-$2$ form $gh_2$, which is the residue at $\infty$ of the meromorphic differential
$gh_2\,dq/q$ on $X_0(N)$.  Its other poles are at cusps $z\not\sim\infty$, with residue a nonzero
multiple of $a_0(g,z)a_0(h_2,z)=0$, by (i) (elliptic points contribute no residue).  By the
residue theorem $\{\theta^{k-1}g,h_2\}=0$.  Since $k$ is even, substituting $n\mapsto-n$ gives
$\{h_2,h_1\}=-\{h_1,h_2\}$, so the pairing is alternating and also vanishes when the second
argument is $\theta^{k-1}g$.  The adjointness is the coefficient identity
$\sum_n\bigl(h_{1,\ell n}+\ell^{k-1}h_{1,n/\ell}\bigr)h_{2,-n}n^{1-k}
=\sum_mh_{1,m}\bigl(h_{2,-\ell m}+\ell^{k-1}h_{2,-m/\ell}\bigr)m^{1-k}$, obtained by putting
$m=\ell n$ in the first term and $n=\ell m$ in the second.

(iv)  As $\dim D_f=2$, $\{f,f\}=0$ and the pairing is alternating, it suffices to show that
$\{f,h\}\ne0$ when $[h]\notin\Q[f]$.  Suppose $\{f,h\}=0$.  For a $T_\ell$-eigenform $g\in
S_k(\Gamma_0(N))$, $\ell\nmid N$, with eigenvalue $b_\ell\ne a_\ell$, the argument of (iii), which applies to any $h_2$ whose constant terms at all cusps vanish, such as a cusp form, gives
$(b_\ell-a_\ell)\{g,h\}=\{g,(T_\ell-a_\ell)h\}=0$.  The space $S_k(\Gamma_0(N))$ is spanned by
such eigenforms and by $f$ (newform theory and strong multiplicity one), so $\{g,h\}=0$ for all
$g\in S_k(\Gamma_0(N))$.  We show that the principal part $P$ of $\theta^{1-k}h$ at $\infty$ (the formal antiderivative of
the principal part of $h$) is that of some $G\in M^!_{2-k}(N)\otimes\C$.  Let $X'$ and $S_\infty$ be
as in (ii), with the sheaf $\omega$ of \cite[\S4]{KS16}, and write $D=S_\infty$.  Transporting $P$ by
$\Gamma_0(N)$ gives a principal part $P_x$ at each $x\in D$; namely $P_{\gamma\infty}=P|_{2-k}\gamma^{-1}$ for $\gamma\in\Gamma_0(N)$, which is well defined because $P$, a Laurent tail in integral powers of $q$, is invariant under the stabilizer $\pm\bigl(\begin{smallmatrix}1&\Z\\0&1\end{smallmatrix}\bigr)$ of $\infty$ in $\Gamma_0(N)$.  Let $s=\dim S_k(\Gamma(N'))$, and fix $n\ge1$ larger than the pole orders of the $P_x$
and than the order of vanishing at a fixed point $x_0\in D$ of every nonzero element of $S_k(\Gamma(N'))$ (on nonzero elements this order takes at most $s$ values).  Let $\mathrm{PP}_n$ be the space of families of principal parts of order at most
$n$ of sections of $\omega^{2-k}$ at the points of $D$, of dimension $n\lvert D\rvert$.  In the exact sequence
\[
  H^0(X',\omega^{2-k}(nD))\xrightarrow{\ \Phi\ }\mathrm{PP}_n\longrightarrow H^1(X',\omega^{2-k}),
\]
the last group has dimension $s$ by Serre duality \cite[\S4]{KS16}, so
$\dim\operatorname{im}\Phi\ge n\lvert D\rvert-s$.  Let $\Psi\colon\mathrm{PP}_n\to S_k(\Gamma(N'))^\vee$ send $Q$ to
$g\mapsto\sum_{x\in D}\operatorname{Res}_x(Qg)$, the product being a differential through
$\omega^{k-2}\otimes\Omega^1_{X'}\cong\omega^k(-\text{cusps})$ \cite[\S4]{KS16}.  For $G'\in H^0(X',\omega^{2-k}(nD))$ and a
cusp form $g$, $G'g$ is a differential whose poles lie on $D$ and whose residues there depend only on the
principal parts of $G'$; so $\Psi\circ\Phi=0$ by the residue theorem.  By the choice of $n$ no nonzero cusp
form is orthogonal to all of $\mathrm{PP}_n$, so $\Psi$ is surjective and
$\dim\ker\Psi=n\lvert D\rvert-s\le\dim\operatorname{im}\Phi$; hence $\operatorname{im}\Phi=\ker\Psi$.  For
$g\in S_k(\Gamma(N'))$ put $\operatorname{tr}g=\sum_\gamma g|_k\gamma\in S_k(\Gamma_0(N))\otimes\C$, the sum over
$\gamma\in\pm\Gamma(N')\backslash\Gamma_0(N)$.  For $x=\gamma\infty$ with $\gamma\in\Gamma_0(N)$, pulling back by $\gamma$ gives $\operatorname{Res}_x(P_xg)=c\sum_{m<0}a_m(P)\,a_{-m}(g|_k\gamma)$, where $c\ne0$ depends only on the normalization of residues and $a_{-m}(g|_k\gamma)$ is the coefficient of $q^{-m}$ in the expansion of $g|_k\gamma$ in powers of $q^{1/N'}$.  This does not change when $\gamma$ is replaced by $\delta\gamma\sigma$ with $\delta\in\pm\Gamma(N')$ and $\sigma\in\pm\bigl(\begin{smallmatrix}1&\Z\\0&1\end{smallmatrix}\bigr)$, since $P|_{2-k}\sigma=P$ and $\sigma$ fixes the coefficients of integral powers of $q$; and each $x\in D$ is $\gamma\infty$ for exactly $N'$ classes $\gamma\in\pm\Gamma(N')\backslash\Gamma_0(N)$.  So $\Psi((P_x))(g)=(c/N')\sum_{m<0}a_m(P)a_{-m}(\operatorname{tr}g)=-(c/N')\{\operatorname{tr}g,h\}=0$, the last equality because $k$ is even and $\{\ ,h\}$ vanishes on $S_k(\Gamma_0(N))\otimes\C$.
So $(P_x)=\Phi(G')$ for some $G'$, and the average $G$ of $G'$ over $\pm\Gamma(N')\backslash\Gamma_0(N)$ lies in
$M^!_{2-k}(N)\otimes\C$ and has principal part $P$ at $\infty$.  Then $h-\theta^{k-1}G$ is holomorphic at every cusp, with
zero constant terms by (i), so it lies in $S_k(\Gamma_0(N))\otimes\C$, and its class is a
$T_\ell$-eigenvector with eigenvalues $a_\ell$; as $S_k\cap\theta^{k-1}M^{\mathrm{wk}}_{2-k}=0$
\cite[\S2, second item]{KS16}, $h-\theta^{k-1}G\in\C f$, so $[h]=\lambda[f]$ in $D^\infty\otimes\C$ for some $\lambda\in\C$, and $\lambda\in\Q$ because $[h],[f]\in D^\infty$ and $[f]\ne0$; so $[h]\in\Q[f]$.
\end{proof}

\subsection{The comparison point in coordinates}
\label{sec:82.3}

Let $p\nmid N$.  By (C2)(a) the eigenvalues of $\varphi$ on $D_f\otimes\Cp$ are the distinct
numbers $\alpha$ and $\beta$.  We write $S_\alpha$ and $S_\beta$ for the
eigenlines in $D_f\otimes\Cp$; when $p$ is ordinary they are defined over $\Qp$.  When $p$ is not
ordinary, $\alpha$, $\beta$ and the coordinates of $S_\alpha$, $S_\beta$ may lie in a quadratic
extension of $\Qp$; all of them are taken in $\Cp$.  Fix once and for all, independently of $p$, an element $f'\in M^!_k(N)$ with $D_f=\Q[f]\oplus\Q[f']$ (possible by (C1)), and write
\[
  \varphi[f]=u[f]+v[f'],\qquad u,v\in\Qp .
\]
When the coordinates are defined we write $x_\alpha=x(S_\alpha)$ and $x_\beta=x(S_\beta)$.

\begin{definition}\label{def:82.3}
Assume \textup{(C1)} and \textup{(C2)(a)} at $p$, and suppose that $\MT(M_{f,B})=\GL(M_{f,B})$.
Let $\Phi\in\GL_2(\Qp)$ be the matrix of $\varphi$ in a $\Q$-basis of $D_f$.  By
Lemma~\ref{lem:81.11}, applied to $V'=k_0^2$, $G'=\GL_2$ and $y=\Phi$ (whose eigenvalues
$\alpha\ne\beta$ lie in $k_0$), the conjugacy class of $\Phi$ under $\GL_2(\Cp)$ is the set of
$\Cp$-points of an irreducible closed subvariety $\mathscr O_\Phi$ of $\GL_2$ defined over
$k_0$, of dimension $2$.  We say that \emph{$M_f$ satisfies condition \textup{(Gen)} at $p$} if
$\Phi$ lies on no proper closed subvariety of $\mathscr O_\Phi$ defined over $k_0$.
\end{definition}

A change of $\Q$-basis conjugates $\Phi$ by an element of $\GL_2(\Q)$, which induces an
automorphism of $\mathscr O_\Phi$ defined over $\Q$; so the condition does not depend on the
basis.  This is the analogue for $M_f$ of condition~(Gen) of Definition~\ref{def:81.12} (with $\varphi$ as in \textup{(C2)}; that it is the crystalline Frobenius of the motive $M_f$ is \cite[Remark~4.2.4]{Sch90}): the
Frobenius matrix in a de~Rham frame is a generic point of its conjugacy class under the
Mumford--Tate group.  By Lemma~\ref{lem:82.4} below, the hypothesis on the Mumford--Tate group
holds when $f$ has no complex multiplication.  Condition~(Gen) for $M_f$ is a hypothesis; the
results below that use it are implications from it.

The Mumford--Tate group is computed by the following lemma, which uses the Mumford--Tate
statement \cite[Theorem~B]{Fu26} in the case $\ell=2$, that is,
\cite[Theorem~15.3]{ZP}, as \cite[\S10.1]{Fu26} records (the theorem is stated in
\S\ref{sec:2.4}).

\begin{lemma}\label{lem:82.4}
Assume \textup{(C1)}.  If $f$ has no complex multiplication, then
$\MT(M_{f,B})=\GL(M_{f,B})$.
\end{lemma}

\begin{proof}
Let $V=H^{k-1}(W(\C),\Q)$, so that $M_{f,B}=eV$.  By \cite[Theorem~B]{Fu26} for $\ell=2$, applied
to $V$ over $K=\Q$, the identity component of the Zariski closure $G_2$ of the image of
$\Gal(\Qbar/\Q)$ on $V\otimes\Q_2$ is $\MT(V)_{\Q_2}$.  The correspondence $e$ is defined over
$\Q$, so $M_{f,B}$ is a sub-Hodge structure of $V$ and $M_{f,B}\otimes\Q_2$ is a Galois-stable
direct summand of $V\otimes\Q_2$, on which Galois acts by $\rho_{f,2}$ (C1).  The Mumford--Tate
group of $M_{f,B}$ is the image of $\MT(V)$ in $\GL(M_{f,B})$, the Zariski closure of the image
of $\rho_{f,2}$ is the image of $G_2$, and the identity component of the image of an algebraic
group under a homomorphism is the image of its identity component.  So the identity component
of the Zariski closure of $\rho_{f,2}(\Gal(\Qbar/\Q))$ is $\MT(M_{f,B})_{\Q_2}$.  Since $f$ has
no complex multiplication and $a_n\in\Z$, the image of $\rho_{f,2}$ is open in $\GL_2(\Q_2)$ \cite{Rib77},
\cite[p.~189]{Rib85}, so it contains an open subgroup of $\SL_2(\Z_2)$ and the Zariski closure contains $\SL_2$; and $\det\rho_{f,2}$ is
the $(k-1)$-st power of the $2$-adic cyclotomic character, whose image is infinite, so that the
Zariski closure of its image is $\Gm$.  So the identity component contains $\SL_2$ and its image
under $\det$, of finite index in $\Gm$, is $\Gm$: the identity component is $\GL_2$, and $\MT(M_{f,B})$, a connected subgroup of
$\GL(M_{f,B})$ with $\MT(M_{f,B})_{\Q_2}=\GL(M_{f,B}\otimes\Q_2)$, is $\GL(M_{f,B})$.
\end{proof}

\begin{lemma}\label{lem:82.5}
Assume \textup{(C3)}.  If the restriction of $\rho_{f,p}$ to $\Gal(\Qbar_p/\Qp)$ is a direct sum
of two characters, then $\mathrm{Fil}\otimes\Qp$ is stable under $\varphi$.
\end{lemma}

\begin{proof}
The functor $D_\cris$ commutes with direct sums, as filtered $\varphi$-modules.  So by (C3)
$D_f\otimes\Qp=D_1\oplus D_2$ with $\varphi$-stable lines $D_i$, and $F^{k-1}=F^{k-1}D_1\oplus
F^{k-1}D_2$.  Each $F^{k-1}D_i$ is $0$ or $D_i$, and $F^{k-1}=\mathrm{Fil}\otimes\Qp$ is a line;
so $\mathrm{Fil}\otimes\Qp$ is one of the $D_i$.
\end{proof}

\begin{theorem}\label{thm:82.6}
Assume \textup{(C1)}, \textup{(C2)(a)} and \textup{(C3)} at $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathrm{Fil}\otimes\Qp$ is stable under $\varphi$ if and only if $v=0$.  In that case $p$
  is ordinary for $f$ and $\mathrm{Fil}\otimes\Cp=S_\beta$.  At a prime that is not ordinary for
  $f$, $v\ne0$.
\item If $v\ne0$, then $S_\alpha$ and $S_\beta$ differ from $\mathrm{Fil}\otimes\Cp$,
  \[
    x_\alpha=\frac{\beta-u}{v},\qquad x_\beta=\frac{\alpha-u}{v},\qquad
    x_\alpha-x_\beta=\frac{\beta-\alpha}{v},
  \]
  and $k_0(u,v)=k_0(x_\alpha,x_\beta)\subset\Cp$ is the field generated over $k_0$ by the entries
  of the matrix of $\varphi$ in the basis $([f],[f'])$.
\item If $\MT(M_{f,B})=\GL(M_{f,B})$, then $M_f$ satisfies condition \textup{(Gen)} at $p$ if
  and only if $v\ne0$ and $x_\alpha$, $x_\beta$ are algebraically independent over $k_0$, if and
  only if $\trdeg_\Q\Q(u,v)=2$.
\item Replacing $f'$ by $af'+bf+\theta^{k-1}g$ with $a\in\Q^\times$, $b\in\Q$ and
  $g\in M^!_{2-k}(N)$ replaces the coordinate $x(L)$ of every line $L$ by $a\,x(L)+b$.  So
  $(x_\alpha,x_\beta)$ is determined by $f$ and $p$ up to one rational affine map, and the
  conditions in \textup{(c)} do not depend on $f'$.
\end{enumerate}
\end{theorem}

Part~(c) is a reformulation of condition~(Gen) for $M_f$; it proves no case of it.

\begin{proof}
(a) The line $\mathrm{Fil}\otimes\Qp=\Qp[f]$ is $\varphi$-stable if and only if
$\varphi[f]\in\Qp[f]$, that is, $v=0$.  If so, $[f]$ is an eigenvector with eigenvalue $u$, so
$u\in\{\alpha,\beta\}$ and $u\in\Qp$.  By (C3), applied to $L=\mathrm{Fil}\otimes\Qp$, whose
induced filtration has its only jump at $k-1$, $k-1=t_H(L)\le t_N(L)=v_p(u)$.  Since $\alpha$
and $\beta$ are algebraic integers with $v_p(\alpha)+v_p(\beta)=v_p(p^{k-1})=k-1$, both
valuations are at least $0$; so $v_p(u)=k-1$ and the other root is a $p$-adic unit.  Then
$a_p=\alpha+\beta$ is a $p$-adic unit, $p$ is ordinary, and $u=\beta$.  The last assertion of (a)
is the contrapositive.

(b) By (C2)(a), $(\varphi-\alpha)(\varphi-\beta)=0$, so $(\varphi-\beta)[f]=(u-\beta)[f]+v[f']$
lies in $S_\alpha$ and $(\varphi-\alpha)[f]=(u-\alpha)[f]+v[f']$ lies in $S_\beta$; both are
nonzero because $v\ne0$, and neither lies in $\mathrm{Fil}\otimes\Cp$.  Dividing by $v$ gives the
three formulas.  Conversely $u=\beta-v\,x_\alpha$ and $v=(\beta-\alpha)/(x_\alpha-x_\beta)$, and
$\alpha,\beta\in k_0$; so $k_0(u,v)=k_0(x_\alpha,x_\beta)$.  In the basis $([f],[f'])$ the matrix
of $\varphi$ has first column $(u,v)$, trace $a_p$ and determinant $p^{k-1}$, so its second
column is $\bigl((u(a_p-u)-p^{k-1})/v,\ a_p-u\bigr)$; its entries generate $k_0(u,v)$.

(c) Take $\Phi$ to be the matrix of $\varphi$ in the basis $([f],[f'])$.  Let
$k_0[\mathscr O_\Phi]$ be the coordinate ring of the irreducible affine variety
$\mathscr O_\Phi$ (Definition~\ref{def:82.3}), a domain of dimension $2$, and $I$ the kernel of
evaluation at $\Phi$, so that $k_0[\mathscr O_\Phi]/I$ is the $k_0$-algebra generated by the
entries of $\Phi$ and $\det\Phi^{-1}=p^{1-k}$.  The closed subvarieties of $\mathscr O_\Phi$ over
$k_0$ that contain $\Phi$ are those defined by ideals contained in $I$; so condition~(Gen) holds
if and only if $I=0$.  For a prime ideal $I$ of a domain of finite type over $k_0$, $I=0$ if and
only if the fraction field of the quotient has transcendence degree equal to the dimension; so
(Gen) holds if and only if the field generated over $k_0$ by the entries of $\Phi$ has
transcendence degree $2$.  If $v\ne0$ that field is $k_0(u,v)=k_0(x_\alpha,x_\beta)$ by (b).  If
$v=0$, then $u$ and $a_p-u$ lie in $k_0$ and the field is generated over $k_0$ by the remaining
entry, so its transcendence degree is at most $1$.  Finally $\trdeg_\Q\Q(u,v)=\trdeg_{k_0}k_0(u,v)$,
and $\trdeg_\Q\Q(u,v)=2$ forces $v\ne0$ (if $v=0$ then $u\in k_0$).

(d) $[af'+bf+\theta^{k-1}g]-(a\,x+b)[f]=a\bigl([f']-x[f]\bigr)$.
\end{proof}

\begin{corollary}\label{cor:82.7}
Assume \textup{(C1)}, \textup{(C2)(a)} and \textup{(C3)} at $p$.  If
$\MT(M_{f,B})=\GL(M_{f,B})$ and $M_f$ satisfies condition \textup{(Gen)} at $p$, then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathrm{Fil}\otimes\Qp$ is not stable under $\varphi$, and the restriction of $\rho_{f,p}$
  to $\Gal(\Qbar_p/\Qp)$ is not a direct sum of two characters;
\item $x_\alpha\notin k_0$;
\item $x_\beta\notin k_0$;
\item $D_f\otimes k_0\subset D_f\otimes\Cp$ contains no eigenvector of $\varphi$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:82.6}(c), $v\ne0$ and $x_\alpha$, $x_\beta$ are algebraically
independent over $k_0$; this gives (ii) and (iii), and (i) by Theorem~\ref{thm:82.6}(a) and
Lemma~\ref{lem:82.5}.  A nonzero eigenvector in $D_f\otimes k_0$ spans an eigenline that is
either $\mathrm{Fil}\otimes\Cp$, which is excluded by (i), or a line $[f']-x[f]$ with $x\in k_0$,
which is excluded by (ii) and (iii).
\end{proof}

\subsection{The unit-root line}
\label{sec:82.4}

\begin{lemma}\label{lem:82.8}
Assume \textup{(C1)} and \textup{(C2)} at $p$.  If $h\in M^!_k(N)\otimes\Qp$ represents a class
of $D_f\otimes\Qp$ and $h_1\in M^!_k(N)\otimes\Qp$ represents the image of that class under
$\varphi$, then $p^{k-1}Vh-h_1\in\mathcal E$.
\end{lemma}

\begin{proof}
This is \textup{(C2)}(b).  For $p\ge5$ with $p>k-2$ we derive it from \cite{KS16}.  Fix $N'\ge5$ with
$N\mid N'$ and $p\nmid N'$, and let $X=X_1(N')$, one of the curves of \cite[\S4]{KS16}; its
cusp $\infty$ is rational and has width $1$, so $t_\infty=q$ and $\gamma_\infty=1$ in
\cite[\S6]{KS16}.  A form on $\Gamma_0(N)$ is a form on $\Gamma_1(N')$, so pulling back along
$X\to X_0(N)$ maps $D_f\otimes\Qp$ to $DR(Y,\Qp,k)$ \cite[Theorem~5.1]{KS16}, compatibly with
$\varphi$ (functoriality of crystalline cohomology) and with $q$-expansions at $\infty$.  Let $R=\Z[1/6N']$, so that $R\subset\Zp$ \cite[\S2, p.~3]{KS16}.  By \cite[\S2, first and third items, p.~4]{KS16} the image $\Lambda$ of
$DR^*(\Gamma,R,k)\otimes_R\Zp$, the classes with a weakly exact representative whose expansion at
$\infty$ has coefficients in $\Zp$, is a $\Zp$-lattice in $DR(Y,\Qp,k)$, stable under $\varphi$.  For
$x\in\Lambda$ with representatives $\tilde h$ of $x$ and $\tilde h_1$ of $\varphi x$, the
congruence (6.1) of \cite{KS16} at $z=\infty$ says
$\tilde h_1-p^{k-1}V\tilde h\in\theta^{k-1}\Zp((q))\subset\mathcal E$.  Now let $h$ and $h_1$ be
as in the lemma, with class $c$, and choose $m\ge0$ with $p^mc\in\Lambda$ and representatives
$\tilde h$, $\tilde h_1$ of $p^mc$ and $p^m\varphi c$ as above.  Then $p^mh-\tilde h$ and
$p^mh_1-\tilde h_1$ are $\Qp$-combinations of forms $\theta^{k-1}g$ with $g$ weakly holomorphic of
weight $2-k$ on $X$ with rational expansion at $\infty$.  Such $g$ have bounded denominators:
the proof of Lemma~\ref{lem:82.1} applies verbatim on $\Gamma_1(N')$, poles being allowed at
every cusp, since $\Delta_{N'}$ vanishes at every cusp.  So $p^mh-\tilde h$ and $p^mh_1-\tilde h_1$
lie in $\mathcal E$.  As $V\mathcal E\subset\mathcal E$,
\[
  p^m\bigl(h_1-p^{k-1}Vh\bigr)=(\tilde h_1-p^{k-1}V\tilde h)+(p^mh_1-\tilde h_1)
  -p^{k-1}V(p^mh-\tilde h)\in\mathcal E ,
\]
and $\mathcal E$ is a $\Qp$-vector space.
\end{proof}

The mechanism behind the next theorem, $p$-adic convergence at an ordinary prime of suitably
normalized Hecke images of a weakly holomorphic form, at the rate $p^{-(k-1)r}$, is due to
Dockery \cite[Theorem~1.3]{Doc25}, who proves that such images converge to the cusp form when
$S_k(\Gamma_0(N))$ is one-dimensional, $X_0(N)$ has genus $0$, the cusp form has no complex
multiplication, and the prime $p$ satisfies $p\nmid N$, $p\nmid a(p)$ and $v_p(C(p))\le k-1$,
where $a(p)$ and $C(p)$ are the $p$-th coefficients of the cusp form and of the weakly holomorphic
form attached to it there; the weakly holomorphic model of
de~Rham cohomology in (C1), and its congruences, are those of Kazalicki and Scholl
\cite[Theorems~2.1 and~5.1]{KS16}.  The theorem below is the form of this mechanism for the
coordinate of the unit-root line.

\begin{theorem}\label{thm:82.9}
Assume \textup{(C1)} and \textup{(C2)} at $p$, and let $p$ be ordinary for $f$.  Let
$h\in M^!_k(N)\otimes\Qp$ represent a class of $D_f\otimes\Qp$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The limit $\lambda_p(h)=\lim_{r\to\infty}\alpha^{-r}a_{p^r}(h)$ exists in $\Qp$, and there
  is $C=C(h,p)$ with $\lvert\lambda_p(h)-\alpha^{-r}a_{p^r}(h)\rvert_p\le C\,p^{-(k-1)r}$ for
  every $r\ge0$.
\item For $e\in\mathcal E$, $\alpha^{-r}a_{p^r}(e)\to0$.  So $\lambda_p(h)$ depends only on the
  class of $h$, and $\lambda_p$ is a linear functional on $D_f\otimes\Qp$.  It satisfies
  $\lambda_p\circ\varphi=\beta\,\lambda_p$ and $\lambda_p([f])=\alpha/(\alpha-\beta)\ne0$.
\item $\ker\lambda_p=S_\alpha$, the unit-root line, and $S_\alpha\ne\mathrm{Fil}\otimes\Qp$.
  Hence, for every $f'$ as in \S\ref{sec:82.3},
  \[
    x_\alpha=\lim_{r\to\infty}\frac{a_{p^r}(f')}{a_{p^r}(f)}\in\Qp,
  \]
  where $a_{p^r}(f)$ is a $p$-adic unit for every $r\ge0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: a recursion.}  Let $h_1$ represent $\varphi[h]$, and put
$h_2=a_ph_1-p^{k-1}h$, which represents $\varphi^2[h]=a_p\varphi[h]-p^{k-1}[h]$ by (C2)(a).  By
Lemma~\ref{lem:82.8}, $p^{k-1}Vh=h_1+e_1'$ and $p^{k-1}Vh_1=h_2+e_2'$ with
$e_1',e_2'\in\mathcal E$.  Apply $U$, using $UV=1$, $U\theta^{k-1}=p^{k-1}\theta^{k-1}U$ and
$U\mathcal E\subset\mathcal E$:
\[
  p^{k-1}h=Uh_1+e_1,\qquad p^{k-1}h_1=a_pUh_1-p^{k-1}Uh+e_2\qquad(e_1,e_2\in\mathcal E).
\]
Substituting $Uh_1=p^{k-1}h-e_1$ into the second identity and dividing by $p^{k-1}$ gives
\begin{equation}\label{eq:82.2}
  h_1=a_ph-Uh+e_3,\qquad e_3=p^{1-k}(e_2-a_pe_1)\in\mathcal E .
\end{equation}
Applying $U$ to \eqref{eq:82.2} and using the first identity again,
$U^2h-a_pUh+p^{k-1}h=e_1+Ue_3\in\mathcal E$.

\emph{Step 2: the limit.}  Put $u_r=a_{p^r}(h)$, so that $a_{p^r}(Uh)=u_{r+1}$.  An element
$\theta^{k-1}G$ of $\mathcal E$ with $p^cG\in\Zp((q))$ has $p^r$-th coefficient
$p^{(k-1)r}a_{p^r}(G)$, of absolute value at most $p^{c-(k-1)r}$.  So, for some $c$,
$\varepsilon_r:=u_{r+2}-a_pu_{r+1}+p^{k-1}u_r$ satisfies $\lvert\varepsilon_r\rvert_p\le
p^{c-(k-1)r}$.  Put $w_r=u_{r+1}-\beta u_r$.  Then $w_{r+1}-\alpha w_r=\varepsilon_r$, so
$\lvert\alpha^{-(r+1)}w_{r+1}-\alpha^{-r}w_r\rvert_p=\lvert\varepsilon_r\rvert_p\le
p^{c-(k-1)r}$, since $\alpha$ is a unit; hence $\alpha^{-r}w_r$ converges to some $w_\infty$,
with $\lvert w_\infty-\alpha^{-r}w_r\rvert_p\le p^{c-(k-1)r}$.  Put $y_r=\alpha^{-r}u_r$ and
$y=w_\infty/(\alpha-\beta)$.  From $u_{r+1}=w_r+\beta u_r$,
\[
  y_{r+1}-y=\frac\beta\alpha\,(y_r-y)+\alpha^{-1}\bigl(\alpha^{-r}w_r-w_\infty\bigr),
\]
and $\lvert\beta/\alpha\rvert_p=p^{-(k-1)}$.  By induction on $r$,
$\lvert y_r-y\rvert_p\le\max\bigl(p^{-(k-1)r}\lvert y_0-y\rvert_p,\ p^{c-(k-1)(r-1)}\bigr)$.
This is (a), with $\lambda_p(h)=y$ and $C=\max(\lvert y_0-y\rvert_p,p^{c+k-1})$.

\emph{Step 3.}  For $e\in\mathcal E$, $\lvert\alpha^{-r}a_{p^r}(e)\rvert_p\le p^{c-(k-1)r}\to0$.
Two representatives of one class differ by an element of
$\theta^{k-1}M^!_{2-k}(N)\otimes\Qp$, which lies in $\mathcal E$ by Lemma~\ref{lem:82.1};
so $\lambda_p$ is well defined on classes, and it is linear.  For a Laurent series $g$ for which the limit exists, write $\lambda_p(g)=\lim_r\alpha^{-r}a_{p^r}(g)$; this is linear in $g$. Then $\lambda_p(Uh)=\lim\alpha^{-r}u_{r+1}=\alpha\,\lambda_p(h)$ and $\lambda_p(e_3)=0$, and taking limits in \eqref{eq:82.2},
$\lambda_p(\varphi[h])=a_p\lambda_p(h)-\alpha\lambda_p(h)=\beta\lambda_p(h)$.
By \eqref{eq:82.1}, $\alpha^{-r}a_{p^r}(f)=\bigl(\alpha-\beta(\beta/\alpha)^r\bigr)/(\alpha-\beta)
\to\alpha/(\alpha-\beta)$.  This is (b).

\emph{Step 4.}  For $s\in S_\alpha$, $\beta\lambda_p(s)=\lambda_p(\varphi s)=\alpha\lambda_p(s)$, so
$\lambda_p(s)=0$.  As $\lambda_p\ne0$ and $\dim D_f=2$ (C1), $\ker\lambda_p=S_\alpha$; and
$[f]\notin S_\alpha$ because $\lambda_p([f])\ne0$.  From $[f']-x_\alpha[f]\in S_\alpha$,
$x_\alpha=\lambda_p([f'])/\lambda_p([f])=\lim_r a_{p^r}(f')/a_{p^r}(f)$.  Finally
$a_{p^r}(f)\equiv a_p^r\pmod p$ by the recursion $a_{p^{r+1}}=a_pa_{p^r}-p^{k-1}a_{p^{r-1}}$, so
$a_{p^r}(f)$ is a unit.
\end{proof}

\begin{lemma}\label{lem:82.10}
Let $\chi$ be a primitive quadratic Dirichlet character of conductor $d$ with $d^2\mid N$, and
$\kappa\in\Z$.  For $h\in M^!_\kappa(N)$, the series $R_\chi h=\sum_n\chi(n)a_n(h)q^n$ lies in
$M^!_\kappa(N)$.  The operator $R_\chi$ commutes with $\theta$, and for every prime $\ell\nmid
N$, $T_\ell R_\chi=\chi(\ell)R_\chi T_\ell$ on Laurent series.
\end{lemma}

\begin{proof}
Let $\mathfrak g=\sum_{j\bmod d}\chi(j)e^{2\pi ij/d}$ be the Gauss sum; since $\chi$ is primitive,
$\sum_{j\bmod d}\chi(j)e^{2\pi inj/d}=\chi(n)\,\mathfrak g$ for every $n\in\Z$, and
$\mathfrak g\ne0$.  (If $\gcd(n,d)=1$, substitute $j\mapsto n^{-1}j$ and use
$\chi(n^{-1})=\chi(n)$.  If $e=\gcd(n,d)>1$, then $\chi(n)=0$; as $\chi$ is primitive it is not
trivial on the classes $c\bmod d$ prime to $d$ with $c\equiv1\pmod{d/e}$, and for such $c$ with
$\chi(c)\ne1$ we have $nc\equiv n\pmod d$, so $j\mapsto cj$ multiplies the sum by $\chi(c)$ and
the sum vanishes.  Finally
$\sum_{n\bmod d}\bigl\lvert\sum_j\chi(j)e^{2\pi inj/d}\bigr\rvert^2=d\sum_j\lvert\chi(j)\rvert^2=d\,\phi(d)$
by orthogonality of the characters of $\Z/d$, and the left side is
$\phi(d)\lvert\mathfrak g\rvert^2$ ($\phi$ is Euler's function), so $\lvert\mathfrak g\rvert^2=d$.)  Writing $T_j=\bigl(\begin{smallmatrix}1&j/d\\0&1
\end{smallmatrix}\bigr)$, we get $R_\chi h=\mathfrak g^{-1}\sum_{j\bmod d}\chi(j)\,h|T_j$, where
$|$ is the weight-$\kappa$ action (translations have automorphy factor $1$).

\emph{Invariance.}  Let $\gamma=\bigl(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\bigr)\in
\Gamma_0(N)$.  Then $d\mid c$, so $ae\equiv1\pmod d$; for $j\in\Z$ let $j'\equiv e^2j\pmod d$.
The matrix
\[
  T_j\gamma T_{j'}^{-1}=\begin{pmatrix}a+cj/d& b+(ej-aj')/d-cjj'/d^2\\ c& e-cj'/d\end{pmatrix}
\]
has integral entries, because $d^2\mid c$ and $ej-aj'\equiv ej(1-ae)\equiv-ejbc\equiv0\pmod d$;
so it lies in $\Gamma_0(N)$, and $h|T_j\gamma=h|T_{j'}$.  As $j\mapsto e^2j$ permutes the
classes modulo $d$ and $\chi(e^2)=1$,
$(R_\chi h)|\gamma=\mathfrak g^{-1}\sum_j\chi(j)\,h|T_{e^2j}=R_\chi h$.

\emph{Cusps.}  $R_\chi h$ is holomorphic on the upper half-plane.  Let $s=a/c$ be a cusp in lowest
terms with $N\mid c$; these are the cusps $\Gamma_0(N)$-equivalent to $\infty$, since
$\gamma\infty=a/c$ for $\gamma$ as above, and a pair $(a,c)$ with $\gcd(a,c)=1$ and $N\mid c$ is
the first column of an element of $\Gamma_0(N)$.
Since $d^2\mid c$, every prime divisor of $c$ divides $c/d$, so $s+j/d=(a+jc/d)/c$ is again in
lowest terms with denominator $c$, hence equivalent to $\infty$.  Applying this to $-j$, the
translation $s\mapsto s+j/d$ permutes the cusps not equivalent to $\infty$.  The function $h|T_j$
is holomorphic at a cusp $s$ if and only if $h$ is holomorphic at $s+j/d$; so each $h|T_j$, and
$R_\chi h$, is holomorphic at every cusp not equivalent to $\infty$.  The coefficients
$\chi(n)a_n(h)$ are rational.

The last two assertions are computations on coefficients: $R_\chi$ multiplies the $n$-th
coefficient by $\chi(n)$ and $\theta$ by $n$; and for $\ell\nmid N$, $\chi(\ell)=\pm1$ and
$\chi(n/\ell)=\chi(\ell)\chi(n)$ when $\ell\mid n$, so $(T_\ell R_\chi h)_n=\chi(\ell n)h_{\ell
n}+\ell^{k-1}\chi(n/\ell)h_{n/\ell}=\chi(\ell)\chi(n)(T_\ell h)_n$.
\end{proof}

For a newform with complex multiplication we use the following classical facts.  Let $K$ be an
imaginary quadratic field and $\chi$ its quadratic character, of conductor $d$.  The newform $f$
\emph{has complex multiplication by $K$} if $a_\ell=\chi(\ell)a_\ell$ for every prime $\ell\nmid
Nd$.  Then: \textup{(CM1)} $a_n=0$ for every $n\ge1$ with $\chi(n)=-1$; \textup{(CM2)} for every
prime $\ell$, $\rho_{f,\ell}$ is induced from a character of $\Gal(\Qbar/K)$ \cite{Rib77}.  For
every newform, $a_\ell=0$ for primes $\ell$ with $\ell^2\mid N$ \cite[Theorem~3, p.~147]{AL70}.

\begin{proposition}\label{prop:82.11}
Assume \textup{(C1)}, \textup{(C2)} and \textup{(C3)} at $p$.  Let $f$ have complex
multiplication by an imaginary quadratic field $K$, let $\chi$ be the quadratic character of $K$,
of conductor $d$ with $d^2\mid N$, and let $p\nmid N$ be split in $K$.  Then $v=0$, $p$ is
ordinary for $f$, $\mathrm{Fil}\otimes\Cp=S_\beta$, and $S_\alpha$ is the $(-1)$-eigenline
$L_-$ of the endomorphism of $D_f$ induced by $R_\chi$.  In particular $x_\alpha=x(L_-)\in\Q$, the
same number for every such $p$, and the entries of the matrix of $\varphi$ in the basis
$([f],[f'])$ are algebraic.
\end{proposition}

That the representation $\rho_{f,p}$ is split at $p$ in this situation is classical (the easy
direction in \cite[\S1.1]{CHW22}); the proposition identifies the unit-root line with an
eigenline of the twist in the weakly holomorphic model.

\begin{proof}
\emph{$R_\chi$ on $D_f$.}  By Lemma~\ref{lem:82.10}, $R_\chi$ preserves $M^!_k(N)$ and
$\theta^{k-1}M^!_{2-k}(N)$.  For $\ell\nmid N$ and $h$ in the subspace defining $D_f$,
$(T_\ell-a_\ell)R_\chi h=R_\chi(\chi(\ell)T_\ell-a_\ell)h$.  If $\chi(\ell)=1$ this is
$R_\chi(T_\ell-a_\ell)h$; if $\chi(\ell)=-1$, then $a_\ell=0$ by (CM1) and it is
$-R_\chi(T_\ell-a_\ell)h$.  In both cases it lies in $\theta^{k-1}M^!_{2-k}(N)$, so $R_\chi$
induces an endomorphism of $D_f$, again written $R_\chi$.

\emph{$R_\chi f=f$.}  If $\gcd(n,d)>1$, a prime $\ell\mid d$ divides $n$; then $\ell^2\mid N$,
so $a_\ell=0$, and $a_n=a_{\ell^r}a_{n/\ell^r}=a_\ell^r a_{n/\ell^r}=0$ ($\ell^r\Vert n$; for
$\ell\mid N$ the Hecke relation is $a_{\ell^r}=a_\ell^r$).  If $\gcd(n,d)=1$, then
$\chi(n)a_n=a_n$ by (CM1).  So $R_\chi f=f$ and $R_\chi[f]=[f]$.

\emph{The eigenvalue $-1$.}  From the definition of the pairing and $\chi(-n)=\chi(-1)\chi(n)=-\chi(n)$
($K$ is imaginary), $\{R_\chi h_1,h_2\}=-\{h_1,R_\chi h_2\}$.  Also $\{f,f\}=0$, as $f$ has no
negative powers of $q$.  Write $R_\chi[f']=c[f']+c'[f]$ with $c,c'\in\Q$.  Then
$\{f,f'\}=\{R_\chi f,f'\}=-\{f,R_\chi f'\}=-c\{f,f'\}-c'\{f,f\}=-c\{f,f'\}$, and $\{f,f'\}\ne0$
because the pairing is perfect (Lemma~\ref{lem:82.2}) and $\{f,f\}=0$.  So $c=-1$: $R_\chi$ has the eigenvalues $1$
and $-1$ on $D_f$, with eigenlines $\mathrm{Fil}$ and a line $L_-\ne\mathrm{Fil}$, both defined
over $\Q$.

\emph{$v=0$.}  By (CM2), $\rho_{f,p}$ is induced from a character $\psi$ of $\Gal(\Qbar/K)$.  As
$p$ splits in $K$, a decomposition group at $p$ lies in $\Gal(\Qbar/K)$ (that of a prime of $\Qbar$
over a prime $\mathfrak p$ of $K$ above $p$, as $K_{\mathfrak p}=\Qp$), and the restriction of the
induced representation to $\Gal(\Qbar/K)$ is the sum of $\psi$ and its conjugate by complex
conjugation.  So the restriction of $\rho_{f,p}$ to $\Gal(\Qbar_p/\Qp)$ is a sum of two
characters, $\mathrm{Fil}\otimes\Qp$ is $\varphi$-stable by Lemma~\ref{lem:82.5}, and by
Theorem~\ref{thm:82.6}(a), $v=0$, $p$ is ordinary and $\mathrm{Fil}\otimes\Cp=S_\beta$.

\emph{$S_\alpha=L_-$.}  For $h$ representing a class, $a_{p^r}(R_\chi h)=\chi(p)^ra_{p^r}(h)=
a_{p^r}(h)$, since $\chi(p)=1$; so $\lambda_p\circ R_\chi=\lambda_p$
(Theorem~\ref{thm:82.9}), and $R_\chi$ maps $\ker\lambda_p=S_\alpha$ into itself.  A line
stable under $R_\chi$, whose eigenvalues $\pm1$ are distinct, is $\mathrm{Fil}\otimes\Qp$ or
$L_-\otimes\Qp$; and $S_\alpha\ne\mathrm{Fil}\otimes\Qp$ by Theorem~\ref{thm:82.9}(c).  So
$S_\alpha=L_-\otimes\Qp$, and $x_\alpha=x(L_-)$ is the rational coordinate of the rational line
$L_-$, which does not depend on $p$.

\emph{The matrix.}  Its first column is $(u,v)=(\beta,0)$.  Writing $\varphi[f']=w[f]+z[f']$, the
trace gives $z=a_p-\beta=\alpha$, and
$\varphi([f']-x_\alpha[f])=\alpha([f']-x_\alpha[f])$ gives $w=x_\alpha(\beta-\alpha)$.  All four
entries lie in $k_0$.
\end{proof}

\subsection{The real place}
\label{sec:82.5}

Complex conjugation on $W(\C)$ induces an involution $F_\infty$ of $H^{k-1}(W(\C),\Q)$, which
commutes with $e$ because $e$ is defined over $\Q$; so it acts on $M_{f,B}$.  Its $\C$-linear
extension maps $H^{p',q'}$ to $H^{q',p'}$, and, for $\xi\in D_f$ and $\gamma\in M_{f,B}^\vee$,
\begin{equation}\label{eq:82.3}
  \overline{\langle\varpi(\xi),\gamma\rangle}=\langle\varpi(\xi),F_\infty^\vee\gamma\rangle ,
\end{equation}
where $\langle\ ,\ \rangle$ is the $\C$-bilinear pairing of $M_{f,B}\otimes\C$ with
$M_{f,B}^\vee$ and $F_\infty^\vee$ is the dual involution.  \emph{(}Proof of \eqref{eq:82.3}: let $c$ be complex conjugation on $W(\C)$, an
antiholomorphic involution, as $W$ is defined over $\R$; then $F_\infty=c^*$ and
$F_\infty^\vee=c_*$.  For a de~Rham class $\xi$ defined over $\Q$, $c^*\xi=\bar\xi$, because $c^*$ composed with complex conjugation of coefficients is the identity on $H^{k-1}_\dR(W/\R)\subset H^{k-1}_\dR(W/\R)\otimes_\R\C\cong H^{k-1}(W(\C),\C)$, $c$ being defined over $\R$.  So
$\overline{\int_\gamma\xi}=\int_\gamma\bar\xi=\int_\gamma c^*\xi=\int_{c_*\gamma}\xi$.  As $c$ is
antiholomorphic, $c^*$ maps forms of type $(p',q')$ to forms of type $(q',p')$; and $c$ commutes
with $e$, which is defined over $\Q$.  Compare \cite[\S0.2]{Del79}.\emph{)}
Since $H^{k-1,0}\ne H^{0,k-1}$, $F_\infty$ is not a scalar on the plane $M_{f,B}$, so it has the
eigenvalues $1$ and $-1$.  Let $\gamma^\pm\in M_{f,B}^\vee$ span the $(\pm1)$-eigenlines of
$F_\infty^\vee$, and define the \emph{periods} of $f$ and $f'$ as the entries of the comparison
isomorphism:
\[
  \omega^\pm=\langle\varpi[f],\gamma^\pm\rangle,\qquad \eta^\pm=\langle\varpi[f'],\gamma^\pm\rangle .
\]
By \eqref{eq:82.3}, $\omega^+,\eta^+$ are real and $\omega^-,\eta^-$ are purely imaginary.  The
involution $F_\infty$ acts on $D_f\otimes\C$ through $\varpi$, and the line
$\varpi^{-1}(H^{0,k-1})$ of $D_f\otimes\C$ differs from $\mathrm{Fil}\otimes\C$; coordinates of
lines of $D_f\otimes\C$ are defined as in \S\ref{sec:82.1}.

\begin{proposition}\label{prop:82.12}
Assume \textup{(C1)}, and let $f$ have no complex multiplication.  Then
$\omega^+\omega^-\ne0$; the two eigenlines of $F_\infty$ in $D_f\otimes\C$ differ from
$\mathrm{Fil}\otimes\C$ and have the coordinates $\eta^+/\omega^+$ and $\eta^-/\omega^-$; the line
$\varpi^{-1}(H^{0,k-1})$ has the coordinate
\[
  x_\infty=\tfrac12\Bigl(\frac{\eta^+}{\omega^+}+\frac{\eta^-}{\omega^-}\Bigr);
\]
and $\eta^+/\omega^+$ and $\eta^-/\omega^-$ are algebraically independent over $k_0$.  In
particular $x_\infty$ is transcendental.
\end{proposition}

\begin{proof}
\emph{Coordinates.}  Let $E^\pm\subset D_f\otimes\C$ be the $(\pm1)$-eigenline of $F_\infty$.
Since $\langle F_\infty y,F_\infty^\vee\gamma\rangle=\langle y,\gamma\rangle$, a vector of $E^+$
pairs to zero with $\gamma^-$, so $E^+$ is the line killed by $\gamma^-$, and likewise $E^-$ is
killed by $\gamma^+$.  The vector $\varpi[f]$ spans $H^{k-1,0}$, which $F_\infty$ maps to
$H^{0,k-1}\ne H^{k-1,0}$; so $[f]$ lies in neither eigenline, and $\omega^+\omega^-\ne0$.  Hence
$E^\pm\ne\mathrm{Fil}\otimes\C$, and $[f']-x[f]$ lies in $E^+$ (resp.\ $E^-$) if and only if
$\eta^--x\omega^-=0$ (resp.\ $\eta^+-x\omega^+=0$): the coordinates of the two eigenlines are
$\eta^-/\omega^-$ and $\eta^+/\omega^+$, and these differ, as $E^+\ne E^-$.  The line
$H^{0,k-1}$ is spanned by the complex conjugate $\overline{\varpi[f]}$ of $\varpi[f]$ with respect
to $M_{f,B}\otimes\R$, and for real $\gamma$,
$\langle\overline{\varpi[f]},\gamma^\pm\rangle=\overline{\omega^\pm}=\pm\omega^\pm$.  Write
$\varpi^{-1}\overline{\varpi[f]}=c_1[f]+c_2[f']$.  Pairing with $\gamma^\pm$ gives
$c_1\omega^\pm+c_2\eta^\pm=\pm\omega^\pm$, that is, $c_1+c_2r^\pm=\pm1$ with
$r^\pm=\eta^\pm/\omega^\pm$.  So $c_2=2/(r^+-r^-)\ne0$, $c_1=-(r^++r^-)/(r^+-r^-)$, and the
coordinate of the line is $-c_1/c_2=\frac12(r^++r^-)$.

\emph{Independence.}  Let $V=H^{k-1}(W_{k_0})$, with Betti realization
$V_B=H^{k-1}(W(\C),\Q)$, de~Rham realization $V_\dR$ over $k_0$, and comparison point $c$, the
comparison isomorphism $V_\dR\otimes\C\to V_B\otimes\C$.  By Goel's theorem \cite[Theorem~1.5(2), p.~7]{Goe26d}, applied to $X=W_{k_0}$, $Y=\varnothing$ and $q=k-1$, the
Zariski closure over $k_0$ of the inverse comparison isomorphism $c^{-1}\colon V_B\otimes\C\to V_\dR\otimes\C$, a point
of $\mathrm{Isom}(V_B,V_\dR)$, is $c^{-1}\cdot\MT(V_B)$.  Inversion is an isomorphism of $k_0$-varieties
$\mathrm{Isom}(V_B,V_\dR)\to\mathrm{Isom}(V_\dR,V_B)$ carrying $c^{-1}g$ to $g^{-1}c$; so the Zariski closure $Z(c)$ of
$c$ over $k_0$ is the orbit $\MT(V_B)\cdot c$ of $c$ under the Mumford--Tate group.  (If the Mumford--Tate group of \cite{Goe26d} is that of $V_B$ with $\Q(1)$
adjoined \cite[p.~19]{Goe26d}, the projection argument below, applied first to the summand $V$ of
$V\oplus\Q(1)$, gives the same conclusion, because the image of that group in $\GL(V_B)$ is
$\MT(V_B)$.)  Let $\pi$ be restriction to the $e$-parts: it maps an isomorphism
$V_\dR\otimes\C\to V_B\otimes\C$ that commutes with $e$ to the induced isomorphism
$M_{f,\dR}\otimes\C\to M_{f,B}\otimes\C$, where $M_{f,\dR}=D_f\otimes k_0$ (C1), and it is a
morphism defined over $k_0$.  The class of $e$ is a Hodge class, fixed by $\MT(V_B)$, and the
image of $\MT(V_B)$ in $\GL(M_{f,B})$ is $\MT(M_{f,B})$; so
$\pi(Z(c))=\MT(M_{f,B})\cdot c_M$, where $c_M=\pi(c)$ is the comparison point of $M_f$.  This
set is constructible and defined over $k_0$, as the image of a variety over $k_0$ under a
morphism over $k_0$, and its set of complex points is closed, being the orbit of $c_M$ under a
closed subgroup of $\GL(M_{f,B})$, which acts simply transitively on isomorphisms by
composition; so it is closed, and as it contains $c_M$ it contains the Zariski closure
$Z(c_M)$.  Conversely $\pi^{-1}(Z(c_M))$ is closed and contains $c$, hence contains $Z(c)$, so
$\pi(Z(c))\subset Z(c_M)$.  Therefore $Z(c_M)=\MT(M_{f,B})\cdot c_M$, which has dimension
$\dim\MT(M_{f,B})=4$ by Lemma~\ref{lem:82.4}.  In the bases $([f],[f'])$ and the basis of
$M_{f,B}$ dual to $(\gamma^+,\gamma^-)$, the four entries of $c_M$ are $\omega^\pm$ and
$\eta^\pm$; the Zariski closure over $k_0$ of a point of affine $4$-space has dimension equal to
the transcendence degree over $k_0$ of the field generated by its coordinates, so
$\trdeg_{k_0}k_0(\omega^+,\omega^-,\eta^+,\eta^-)=4$.  Since
$k_0(\omega^+,\omega^-,\eta^+,\eta^-)=k_0(\omega^+,\omega^-,r^+,r^-)$, the numbers $r^+$ and
$r^-$ are algebraically independent, and $x_\infty=\frac12(r^++r^-)$ is transcendental.
\end{proof}

\subsection{Companion forms and the Hodge line}
\label{sec:82.6}

In this subsection $p\ge5$ and $p\nmid N$, and the facts (K1)--(K4) of \S\ref{sec:82.2}
are used.

\begin{lemma}\label{lem:82.13}
Let $h\in M_w(N;\F_p)$ be nonzero, with $w\ge2$.  If $Uh\ne0$, then
$w(Uh)\le p+(w(h)-1)/p$.  If $Uh=c\,h$ with $c\in\F_p^\times$, then $w(h)\le p+1$.
\end{lemma}

\begin{proof}
By (K1), $Uh\in M_w(N;\F_p)$, so $w(Uh)$ is defined.  On $q$-expansions over $\F_p$,
\[
  h-\theta^{p-1}h=VUh=(Uh)^p :
\]
the $n$-th coefficient of $\theta^{p-1}h$ is $n^{p-1}a_n(h)$, which is $a_n(h)$ if $p\nmid n$ and
$0$ if $p\mid n$; and $(Uh)^p=\sum_na_{pn}(h)^pq^{pn}=\sum_na_{pn}(h)q^{pn}$, as $a_{pn}(h)\in\F_p$.
Let $h_0\in M_{w(h)}(N;\F_p)$ have the $q$-expansion of $h$.  By (K3), applied $p-1$ times,
$\theta^{p-1}h_0\in M_{w(h)+p^2-1}(N;\F_p)$, and $A^{p+1}h_0$ lies in the same space with the
$q$-expansion of $h$.  So $(Uh)^p$ is the $q$-expansion of an element of
$M_{w(h)+p^2-1}(N;\F_p)$, and by (K2), $p\,w(Uh)=w((Uh)^p)\le w(h)+p^2-1$.  This is the first
assertion.  If $Uh=c\,h$ with $c\ne0$, then $w(Uh)=w(h)$, so $w(h)(p-1)\le p^2-1$, that is,
$w(h)\le p+1$.
\end{proof}

\begin{theorem}\label{thm:82.14}
Assume \textup{(C1)}, \textup{(C2)} and \textup{(C3)} at $p$.  Let $k\ge4$, $p\ge5$, $p\nmid N$,
$p$ ordinary for $f$, and $(p-1)\nmid(k-2)$.  If $\mathrm{Fil}\otimes\Qp$ is stable under
$\varphi$, then there is $\bar G\in M_w(N;\F_p)$, for some $w$ with $2\le w\le p+1$ and
$w\equiv2-k\pmod{p-1}$, such that
\[
  a_n(\bar G)\equiv n^{1-k}a_n(f)\pmod p\qquad\text{for every }n\ge1\text{ prime to }p .
\]
Consequently, if no such $\bar G$ exists, then $v\ne0$: $\mathrm{Fil}\otimes\Qp$ is not stable
under $\varphi$, and the restriction of $\rho_{f,p}$ to $\Gal(\Qbar_p/\Qp)$ is not a direct sum
of two characters.
\end{theorem}

The hypotheses that $p$ is ordinary and that $k\ge4$ follow from the others, by Theorem~\ref{thm:82.6}(a) and because $k$ is even; they are kept for clarity.

\begin{proof}
By Theorem~\ref{thm:82.6}(a), $\varphi[f]=\beta[f]$.  By \textup{(C2)}(c), in
$M^\dagger_k(N)/\theta^{k-1}M^\dagger_{2-k}(N)$ the class of $p^{k-1}Vf$ is
$\iota(\varphi[f])=\beta\,\iota[f]=\beta[f]$, so the class of $p^{k-1}Vf-\beta f$ vanishes.  This
step is the argument of Breuil and Emerton \cite[proof of Th\'eor\`eme~4.3.3]{BE10} (who write $\alpha_p$ for our $\beta$ and $\beta_p$ for our unit root $\alpha$).  Since
$p^{k-1}=\alpha\beta$ and $\beta\ne0$, it follows that
\[
  p^{k-1}Vf-\beta f=-\beta(f-\alpha Vf),\qquad
  f-\alpha Vf=\theta^{k-1}G\quad\text{with }G\in M^\dagger_{2-k}(N).
\]
Let $b_n=a_n(G)$.  For $n=p^rn_0$ with $p\nmid n_0$ and $r\ge0$, \eqref{eq:82.1} and the
multiplicativity of the coefficients give
$a_n(f)-\alpha a_{n/p}(f)=a_{n_0}(f)\bigl(a_{p^r}(f)-\alpha a_{p^{r-1}}(f)\bigr)=\beta^ra_{n_0}(f)$
(with $a_{p^{-1}}=0$), so for $n\ge1$
\[
  b_n=\frac{\beta^ra_{n_0}(f)}{n^{k-1}}=\alpha^{-r}n_0^{1-k}a_{n_0}(f)\in\Zp,\qquad
  b_{pn}=\alpha^{-1}b_n .
\]

\emph{The constant term.}  The $q$-expansion of $G$ has bounded denominators (C2)(c); let $j\ge0$
be least with $p^jG\in\Zp[[q]]$.  If $j>0$, then $p^jb_n\equiv0\pmod p$ for $n\ge1$, while
$p^jb_0$ is a unit by the minimality of $j$; so the reduction of $p^jG$ is a nonzero constant.  By
(K1) it is the $q$-expansion of an element of some $M_{w'}(N;\F_p)$ with $w'\equiv2-k\pmod{p-1}$,
and by (K2), $w'\equiv0\pmod{p-1}$; this contradicts $(p-1)\nmid(k-2)$.  So $j=0$.

\emph{The reduction.}  By (K1), the reduction $\bar G$ of $G$ is the $q$-expansion of an element
of $M_{w'}(N;\F_p)$ for some $w'\ge2$ with $w'\equiv2-k\pmod{p-1}$, and
$a_n(\bar G)=n^{1-k}a_n(f)\bmod p$ for $p\nmid n$; in particular $a_1(\bar G)=1$ and $\bar G\ne0$.
Since $b_{pn}=\alpha^{-1}b_n$ for $n\ge1$, $U\bar G-\bar\alpha^{-1}\bar G$ has a constant
$q$-expansion; it lies in $M_{w'}(N;\F_p)$ by (K1), and $w'\not\equiv0\pmod{p-1}$, so it is $0$ by
(K2).  So $U\bar G=\bar\alpha^{-1}\bar G$ with $\bar\alpha\ne0$, and $w(\bar G)\le p+1$ by
Lemma~\ref{lem:82.13}.  By (K2), $w(\bar G)\equiv2-k\pmod{p-1}$.  Finally $w(\bar
G)\ge2$: $w(\bar G)\ne0$ because $2-k\not\equiv0\pmod{p-1}$, and $w(\bar G)\ne1$ because
$1\equiv2-k\pmod{p-1}$ would make the even number $p-1$ divide the odd number $k-1$.  Take
$w=w(\bar G)$.

The last assertion is the contrapositive, with Lemma~\ref{lem:82.5}.
\end{proof}

\begin{remark}\label{rem:82.15}
For $k\le p-2$ the only admissible weight is $w=p+1-k$, and
$n^{p-k}a_n(f)\equiv n^{1-k}a_n(f)\pmod p$ for $p\nmid n$; so $\bar G$ is a companion form of
$f$ in the sense of Gross \cite{Gro90}.  The hypothesis of Theorem~\ref{thm:82.14}, that $\mathrm{Fil}\otimes\Qp$ is $\varphi$-stable, implies by \textup{(C3)} that
the restriction $\rho_p$ of $\rho_{f,p}$ to $\Gal(\Qbar_p/\Qp)$ is a direct sum of two
characters, and that for every $\Gal(\Qbar_p/\Qp)$-stable $\Zp$-lattice $T$ in $\rho_p$ the
reduction $T/pT$ is a direct sum of two characters as well.  This is the converse of
Lemma~\ref{lem:82.5}; it is not used in this section, and we prove it here.  By
Theorem~\ref{thm:82.6}(a), $p$ is ordinary and $\mathrm{Fil}\otimes\Qp=S_\beta$, so
$D_f\otimes\Qp=(\mathrm{Fil}\otimes\Qp)\oplus S_\alpha$ with both lines $\varphi$-stable.  Since
$F^i$ is $D_f\otimes\Qp$, $\mathrm{Fil}\otimes\Qp$ or $0$ according as $i\le0$, $1\le i\le k-1$ or
$i\ge k$, the projection $\pi_1$ onto $\mathrm{Fil}\otimes\Qp$ along $S_\alpha$ maps every $F^i$
into itself and commutes with $\varphi$; so it is an endomorphism of the filtered
$\varphi$-module $(D_f\otimes\Qp,\varphi,F^\bullet)$ in the sense of
\cite[Definition~7.3.4]{BC09}, and $\pi_1\ne0,1$.  The functor $D_\cris$ is fully faithful on
crystalline representations of $\Gal(\Qbar_p/\Qp)$ \cite[Proposition~9.1.11, p.~135]{BC09}
(for the covariant and the contravariant $D_\cris$ alike).  By \textup{(C3)} there is therefore
an endomorphism $\tilde\pi_1$ of the representation $\rho_p$ with $D_\cris(\tilde\pi_1)=\pi_1$;
as $D_\cris(\tilde\pi_1^2)=\pi_1^2=\pi_1$, faithfulness gives $\tilde\pi_1^2=\tilde\pi_1$, and
$\tilde\pi_1\ne0,1$.  So $\rho_p=\tilde\pi_1\rho_p\oplus(1-\tilde\pi_1)\rho_p$ is the sum of two
characters $\mu_1,\mu_2\colon\Gal(\Qbar_p/\Qp)\to\Zp^\times$.

For the reduction, $\mu_1\mu_2=\det\rho_p=\chi_p^{k-1}$, with $\chi_p$ the $p$-adic cyclotomic
character \cite[(0.1)]{Rib85}.  If $\bar\mu_1=\bar\mu_2$, then $\bar\mu_1^2=\bar\chi_p^{k-1}$.
The reduction $\bar\chi_p$ maps the inertia group $I_p$ onto $\F_p^\times$, because
$\Qp(\mu_p)/\Qp$ is totally ramified of degree $p-1$; so $\bar\chi_p^{k-1}(I_p)$ is the subgroup of
index $\gcd(k-1,p-1)$ of the cyclic group $\F_p^\times$, an odd index, while $\bar\mu_1^2(I_p)$ lies
in the subgroup of squares, of index $2$.  A subgroup of odd index of a cyclic group is not
contained in a subgroup of index $2$, so $\bar\mu_1\ne\bar\mu_2$.  Choose $g$ with
$\mu_1(g)\not\equiv\mu_2(g)\pmod p$.  Then
$\tilde\pi_1=\bigl(\rho_p(g)-\mu_2(g)\bigr)/\bigl(\mu_1(g)-\mu_2(g)\bigr)$, with a unit
denominator, maps every Galois-stable lattice $T$ into itself; so
$T=\tilde\pi_1T\oplus(1-\tilde\pi_1)T$, and $T/pT$ is the sum of $\bar\mu_1$ and $\bar\mu_2$.
So Theorem~\ref{thm:82.14} parallels the implication, proved by Gross \cite{Gro90} outside the exceptional case and by Coleman and Voloch \cite[Theorem~0.1, p.~263]{CV92} for $f$ ordinary and $2<k\le p$, with ``tamely ramified'' in place of ``split'' (a split representation is tamely ramified; see also \cite{Gee08}), from the splitting of the mod~$p$
representation at $p$ to the existence of a companion form.  The proof above derives it from (C2) instead, so that its inputs are those listed in \S\ref{sec:82.2}, and its first step is the overconvergent companion criterion of Breuil and Emerton
\cite[Th\'eor\`eme~1.1.3]{BE10}.
\end{remark}

\medskip
\noindent\emph{The newform $14.4.\mathrm{a}.\mathrm{a}$.}  Let $f_2=\eta(\tau)\eta(2\tau)\eta(7\tau)
\eta(14\tau)$, the newform of weight $2$ and level $14$, and $e_d=E_2(\tau)-dE_2(d\tau)$ for
$d=2,7,14$, where $E_2=1-24\sum_{n\ge1}\sigma_1(n)q^n$; these four forms have integral
$q$-expansions; $e_d\in M_2(\Gamma_0(d))$, and $e_2,e_7,e_{14}$ span the Eisenstein subspace of $M_2(\Gamma_0(14))$
\cite[Theorems~5.8 and~5.9]{Ste07}, so the four forms are a basis of $M_2(\Gamma_0(14))$, which has dimension $4$
\cite[Proposition~6.1]{Ste07}.
The form $f_2$ is $14.2.\mathrm{a}.\mathrm{a}$ \cite{LMFDB}, \cite[p.~18]{CdOEvS20}; it
does not vanish on the upper half-plane and vanishes at every cusp, so $f_2M_2(\Gamma_0(14))\subset S_4(\Gamma_0(14))$,
and both spaces have dimension $4$ \cite[Proposition~6.1]{Ste07}; hence $S_4(\Gamma_0(14))=f_2M_2(\Gamma_0(14))$.  The newform $14.4.\mathrm{a}.\mathrm{a}$ \cite{LMFDB} is
\[
  f=q-2q^2+8q^3+4q^4-14q^5-16q^6-7q^7-8q^8+37q^9+\cdots,
\]
the unique normalized element $g$ of $S_4(\Gamma_0(14))$ with $T_3g=8g$: writing $g=f_2(c_1e_2+
c_2e_7+c_3e_{14}+c_4f_2)$, the conditions $a_1(g)=1$ and $a_n(T_3g-8g)=0$ for $1\le n\le40$ have
exactly one solution $(c_1,\dots,c_4)\in\Q^4$, and the newform satisfies them.  Its coefficients
$a_p$ for $11\le p\le101$ are
\[
\begin{array}{c|ccccccccccc}
p&11&13&17&19&23&29&31&37&41&43&47\\ \hline
a_p&-28&18&74&80&-112&190&72&-346&162&-412&24\\[2pt]
p&53&59&61&67&71&73&79&83&89&97&101\\ \hline
a_p&318&-200&-198&-716&392&538&240&-1072&810&1354&-1358
\end{array}
\]
so $p\nmid a_p$ for every such $p$ except $p=53$, where $a_{53}=318=6\cdot53$.

\begin{corollary}[computer-assisted]\label{cor:82.16}
Let $f$ be the newform $14.4.\mathrm{a}.\mathrm{a}$, assume \textup{(C1)}, and let $p$ be a
prime with $11\le p\le101$ at which \textup{(C2)} and \textup{(C3)} hold.  Then $\mathrm{Fil}\otimes\Qp$ is not
stable under $\varphi$, that is, $v\ne0$; and the restriction of $\rho_{f,p}$ to
$\Gal(\Qbar_p/\Qp)$ is not a direct sum of two characters.
\end{corollary}

\begin{proof}
At $p=53$, $f$ is not ordinary, so $v\ne0$ by Theorem~\ref{thm:82.6}(a), and the last
assertion follows from Lemma~\ref{lem:82.5}.  Let $p\ne53$.  Then $p$ is ordinary for $f$,
$k=4$, $p\ge11$, $p\nmid14$ and $(p-1)\nmid2$, so Theorem~\ref{thm:82.14} applies.  The
only $w$ with $2\le w\le p+1$ and $w\equiv-2\pmod{p-1}$ is $w=p-3$, so it suffices to show that
there is no $\bar G\in M_{p-3}(14;\F_p)$ with $a_n(\bar G)\equiv n^{-3}a_n(f)\pmod p$ for every
$n\ge1$ prime to $p$.

Put $w=p-3$, $j=w/2$ and $n_p=4w+40$.  The forms
\[
  f_2^{\,j},\qquad f_2^{\,j-1}e_d\ (d=2,7,14),\qquad f_2^{\,j-m}u^m\ (2\le m\le j,\ u\in\mathcal U_p),
\]
where $\mathcal U_p$ consists of $e_2,e_7,e_{14},e_2+e_7+e_{14}$ and, for $p\in\{31,37,43,47,61,
73,83,89\}$, also $e_2-e_7$, lie in $M_w(\Gamma_0(14))$ and have integral $q$-expansions.  The
computation in the ancillary files, in exact arithmetic modulo $p$, verifies two facts for each of
the twenty-one primes:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the reductions of the $q$-expansions of these forms, truncated to the coefficients of index
  $n<n_p$, span a space of dimension $2w$;
\item there is a vector $(y_n)$, indexed by the integers $1\le n<n_p$ prime to $p$, with
  $\sum_ny_na_n(g)\equiv0\pmod p$ for every form $g$ of the list and
  $\sum_ny_nn^{-3}a_n(f)\not\equiv0\pmod p$.
\end{enumerate}
By (i) and (K4), which gives $\dim M_w(14;\F_p)=2w$ and identifies $M_w(14;\F_p)$ with the
reduction of the $p$-integral forms of weight $w$, the reductions of the listed forms span
$M_w(14;\F_p)$.  If $\bar G$ existed, it would be a combination $\sum c_g\bar g$ of them, and
$\sum_ny_na_n(\bar G)$ would be both $\sum_gc_g\sum_ny_na_n(g)\equiv0$ and
$\sum_ny_nn^{-3}a_n(f)\not\equiv0$, by (ii).  So no such $\bar G$ exists, and
Theorem~\ref{thm:82.14} gives the assertion.
\end{proof}

\begin{remark}\label{rem:82.17}
For a newform without complex multiplication and an ordinary prime $p$, the restriction of
$\rho_{f,p}$ to $\Gal(\Qbar_p/\Qp)$ is expected not to be a direct sum of two characters; this is the expected answer
to a question raised by Greenberg and, in an equivalent form, independently by Coleman
\cite[Remark~2, p.~232]{Col96}, as recorded in \cite[\S1.1]{CHW22}.  At the twenty-one ordinary primes $11\le p\le101$, Corollary~\ref{cor:82.16}, granted the inputs \textup{(C1)}--\textup{(C3)} at these primes, gives this expected answer for
$f=14.4.\mathrm{a}.\mathrm{a}$; it is obtained by the method of companion forms of
\cite{Gro90,CV92,Gee08}.  The scripts that carry out the computation in the proof of
Corollary~\ref{cor:82.16} are provided as ancillary files, in the folder
\texttt{ancillary/companion-certificates}, with a file \texttt{README.txt} that describes them.
\end{remark}

\subsection{The rank-two attractor point \texorpdfstring{$t_0=-1/7$}{t0 = -1/7}}
\label{sec:82.7}

Let $X_{t_0}$ be the fibre at $t_0=-1/7$ of the one-parameter family of Calabi--Yau threefolds
studied by Candelas, de~la~Ossa, Elmi and van~Straten \cite{CdOEvS20} (their parameter value
$-1/7$), and let $H=H^3(X_{t_0})$, of rank four (its Hodge numbers are
$h^{3,0}=h^{2,1}=h^{1,2}=h^{0,3}=1$), in each realization; it is the space considered in \cite[Conjecture~1.1]{Dum26}.
In the computations of \cite[\S1.4]{CdOEvS20}, for every prime $5\le p\le3467$ other than $7$ the characteristic
polynomial of Frobenius on $H$ factorizes into two quadratic factors of the form \cite[(1.12)]{CdOEvS20}, and for
$5\le p\le137$ these factors are those of the newforms $14.2.\mathrm{a}.\mathrm{a}$ (Tate-twisted) and
$14.4.\mathrm{a}.\mathrm{a}$ \cite[p.~18]{CdOEvS20}.

\begin{hypothesis}\label{hyp:82.18}
\textup{(A)}  There is an idempotent algebraic correspondence $\varepsilon$ on $X_{t_0}$, defined
over $\Q$, that preserves $H$ and acts on it with image a motive $M$ of rank two, such that, as
motives, $M\cong M_f$ for the newform $f=14.4.\mathrm{a}.\mathrm{a}$ and $(1-\varepsilon)H\cong
h^1(E)(-1)$ for an elliptic curve $E$ over $\Q$ attached to the newform
$14.2.\mathrm{a}.\mathrm{a}$.  Moreover, at every prime $p$ at which $X_{t_0}$ has good reduction, the action of $\varepsilon$ on $H_\dR\otimes\Qp$ commutes with the crystalline Frobenius, and the isomorphism $M\cong M_f$ induces an isomorphism $M_\dR\cong D_f$ of $\Q$-vector spaces that carries
$F^3M_\dR$ to $\mathrm{Fil}$ and, after $\otimes\Qp$, the crystalline Frobenius of $M$ to
$\varphi$.
\end{hypothesis}

The $\ell$-adic form of Hypothesis~\ref{hyp:82.18}, that the semisimplification of the Galois
representation on $H\otimes\Q_\ell$ is the sum of $\rho_{f,\ell}$ and the Tate twist of the
representation of $14.2.\mathrm{a}.\mathrm{a}$, is Conjecture~1.1 of Dummigan \cite{Dum26}, who
notes that Meyer and Verrill essentially conjectured it; Hypothesis~\ref{hyp:82.18} is stronger.
Every statement below that uses it says so.  In independent work, Fu \cite{Fu26a} gives a cohomological
criterion for Frobenius-stable rank-two factors in Calabi--Yau families and discusses its application to
rank-two attractors and canonical lifts.

\begin{corollary}\label{cor:82.19}
Assume Hypothesis~\ref{hyp:82.18} and \textup{(C1)} for $f=14.4.\mathrm{a}.\mathrm{a}$, and let
$p$ be a prime with $11\le p\le101$ at which $X_{t_0}$ has good reduction and \textup{(C2)},
\textup{(C3)} hold for $f$.  Then the line $F^3H_\dR\otimes\Qp$ is not stable under the
crystalline Frobenius of $X_{t_0}$ at $p$.  Under these assumptions, if moreover the family and a residue disc containing
$t_0$ give a geometric ordinary datum of rank four at $p$ \textup{(}Definition~\ref{def:81.9}\textup{)}
with $H_{t_0}=H$, and the isomorphism $c_{t_0}$ of that definition restricts to an isomorphism $H_\dR\otimes_\Q K_0\to H_0$ and carries the crystalline
Frobenius of $X_{t_0}$, extended $\sigma$-semilinearly to $H_\dR\otimes K_0$, to $F_0$, then
$C(t_0)\ne0$ in the notation of Proposition~\ref{prop:81.13}.  \textup{(}Here $K_0$,
$\sigma$, $H_0$, $F_0$, $s_0$, $s_3$ and $S_3$ are as in \S\ref{sec:81.1} and
Lemma~\ref{lem:81.2}.\textup{)}
\end{corollary}

\begin{proof}
The correspondence $\varepsilon$ acts on the Betti realization by a morphism of Hodge structures,
and on the de~Rham realization compatibly through the comparison isomorphism.  The Hodge
structure of $M\cong M_f$ has type $(3,0)+(0,3)$, and that of $(1-\varepsilon)H\cong
h^1(E)(-1)$ has type $(2,1)+(1,2)$; so $1-\varepsilon$ kills $H^{3,0}$, and
$F^3H_\dR=F^3M_\dR\subset M_\dR$.  By Hypothesis~\ref{hyp:82.18}, $M_\dR\otimes\Qp$ is stable
under the crystalline Frobenius, and the isomorphism $M_\dR\cong D_f$ carries $F^3H_\dR\otimes\Qp$
to $\mathrm{Fil}\otimes\Qp$ and the Frobenius of $M$ to $\varphi$.  If $F^3H_\dR\otimes\Qp$ were
Frobenius-stable, $\mathrm{Fil}\otimes\Qp$ would be $\varphi$-stable, contrary to
Corollary~\ref{cor:82.16}.

For the second assertion, Proposition~\ref{prop:81.13} applies to the $k_0$-point $t_0$
and the correspondence $\varepsilon$, which is defined over $\Q$, preserves $H_{t_0}=H$, acts on
it as an idempotent with image $M$ of rank two, and satisfies $F^3H_\dR\subset M_\dR$.  It gives
$\mathrm{Fil}^3_{t_0}=\Cp\,(s_3+C(t_0)s_0)$, where $\mathrm{Fil}^3_{t_0}=c_{t_0}(F^3H_\dR)\otimes\Cp$.
If $C(t_0)=0$, the $K_0$-line $c_{t_0}(F^3H_\dR\otimes K_0)$ has the same $\Cp$-span as $S_3$,
so it is $S_3$, which is stable under $F_0$.  By the hypothesis on $c_{t_0}$, the line
$F^3H_\dR\otimes K_0$ is then stable under the $\sigma$-semilinear extension of the crystalline
Frobenius, and so $F^3H_\dR\otimes\Qp$ is Frobenius-stable, contrary to the first assertion.
\end{proof}

\section{Values of Honda logarithms}
\label{sec:83}

This section concerns the series $\mathcal L_\varpi(X)=\sum_{n\ge0}\varpi^{-n}X^{p^n}$.  For a uniformizer $\varpi$ of a
finite extension of $\Q_p$ with residue field $\F_p$ it is the logarithm of a Lubin--Tate formal group, in the parameter
in which the logarithm, rather than multiplication by $\varpi$, has the simplest form.  For algebraic $\varpi$, its values at the
nonzero algebraic points of the open unit disc are transcendental (Theorem~\ref{thm:83.1}, a case of a theorem of Corvaja
and Zannier).  On the residue disc of the Fermat point of the Dwork pencil of Part~\ref{part:XIII}, the field
generated by the horizontal transport at an algebraic point is, up to an extension of degree at most $2$, generated
over the field of the Frobenius eigenlines by two numbers $\lambda_1(x)$, $\lambda_2(x)$
(Proposition~\ref{prop:83.10}, for instance when $0<|x|_p\le1/p$), which are values of power series
$\lambda_1,\lambda_2\in\Q[[\psi]]$.  Under a congruence of Dwork type for $\lambda_i$, the number $\lambda_i(x)$ is the
value of $\mathcal L_{\varpi_i}$ at a point of the disc, for an explicit fifth power $\varpi_i$ of a quotient of Gauss sums
(Corollary~\ref{cor:83.15}).  Finally, under that congruence and for a rational point $x$ of the disc, there are rational power series that
share with $\lambda_i$ its Lubin--Tate structure at $p$ and at any set of further primes $l\equiv1\pmod5$ at which
$\lambda_i$ satisfies a congruence of the same type, and any prescribed finite jet at $0$; they differ from
$\lambda_i$ by a series with bounded coefficients, and at $x=p/(p+1)$ they keep its complex value whenever $\lambda_i$
converges there; but their $p$-adic value at $x$ is rational (Theorem~\ref{thm:83.16},
Corollary~\ref{cor:83.18}).

\subsection{Notation for this section}
\label{sec:83.1}

The prime $p$ is fixed, $v_p$ is the valuation of $\Cp$ with $v_p(p)=1$ (written $v$ in Part~\ref{part:XIII}), and
$|\cdot|_p$ is the absolute value with $|p|_p=p^{-1}$.  An element of $\Cp$ is \emph{algebraic} if it is algebraic over
$\Q$, that is, if it lies in the image of $k_0=\Qbar$ under the fixed embedding $k_0\hookrightarrow\Cp$; otherwise it
is \emph{transcendental}.  For a number field $L$ and a place $w$ of $L$ we write $d_w$ for the local degree,
$|\cdot|_w$ for the absolute value on $L_w$ that extends the usual absolute value of the completion of $\Q$ below $w$,
and $\|a\|_w=|a|_w^{d_w/[L:\Q]}$; then $\sum_w\log\|a\|_w=0$ for $a\in L^\times$, and $h(a)=\sum_w\log^+\|a\|_w$ is the
absolute logarithmic Weil height.  Formal variables are written $X$, $Y$, and $\psi$ for the parameter of the Dwork
pencil.  For $\varpi\in\Cp^\times$ put
\[
  \mathcal L_\varpi(X)=\sum_{n\ge0}\varpi^{-n}X^{p^n}.
\]
The letters $a$, $d$, $k$, $K$, $m$, $n$, $P$, $Q$, $q$, $r$, $w$, $x$, $y$ have the local meanings fixed below; the
symbols of Theorem~\ref{thm:3.1} do not occur in this section.  In
\S\S\ref{sec:83.4}--\ref{sec:83.6} we use the notation of \S\ref{sec:76.2} and
\S\ref{sec:78}: the parameter $\psi$, the residue $\eta_\psi$, the basis $e_0,\dots,e_3$ of $U=V_0$, the
coordinate functions $f_0,\dots,f_3$, the tori $T\supset T^1=T\cap\Sp(U)$, the transport $A_\psi$, the comparison
$\sigma_\psi$, the disc $\mathcal D=\{v_p(\psi)>0\}$, and the Frobenius $\Phi$ of the Fermat fibre, with
$\Phi e_i=\alpha_ie_i$.

\subsection{Transcendence of values}
\label{sec:83.2}

\begin{theorem}[Corvaja--Zannier]\label{thm:83.1}
Let $\varpi\in\Cp^\times$ and $\alpha\in\Cp$ be algebraic, with $0<|\alpha|_p<1$.  Then the series
\[
  \mathcal L_\varpi(\alpha)=\sum_{n\ge0}\frac{\alpha^{p^n}}{\varpi^n}
\]
converges in $\Cp$, and its sum is transcendental.
\end{theorem}

This is the case $m_i=p^{i-1}$, $a_i=\varpi^{-(i-1)}$ of Corollary~5 of \cite[p.~324]{CZ02} (for $|\varpi|_p=1$ it is also \cite[Corollary~3$'$]{CZ02}), at the $p$-adic place
of the number field $\Q(\varpi,\alpha)$, which their Theorem~3 and its corollaries allow \cite[pp.~320, 322]{CZ02}: here
$m_{i+1}/m_i=p$ and $\sum_{i\le n}h(a_i)=\tfrac12n(n-1)h(\varpi)=o(p^{n-1})$.  It is also a special case, with a
transcendence measure, of Molchanov's theorem on $p$-adic values of functions satisfying functional equations of
Mahler type \cite[Theorem, pp.~31--32]{Mol83} (one variable, the matrix $(p)$, and $f(X^p)=\varpi f(X)-\varpi X$; its hypothesis that $f$ be transcendental over
$\Cp(X)$ holds by Step~1 below, whose argument uses only that the field of constants has characteristic $0$ and so
runs verbatim over $\Cp(X)$).  We
give a self-contained proof by Mahler's method \cite{Mah29}, with Liouville's inequality at the place of $\Cp$.  No
hypothesis compares $|\alpha|_p$ with the height of $\alpha$, and none is placed on $|\varpi|_p$.

\begin{proof}
Let $K\subset\Cp$ be a number field containing $\varpi$, and write $f=\mathcal L_\varpi=\sum_na_nX^n\in K[[X]]$, so
that $a_n=\varpi^{-k}$ if $n=p^k$ and $a_n=0$ otherwise.

\emph{Step 0: convergence and the functional equation.}  For $|z|_p<1$,
$|\varpi^{-n}z^{p^n}|_p\le\max(1,|\varpi|_p^{-1})^n|z|_p^{p^n}\to0$, so $f$ converges on the open unit disc.
Shifting the index, $f(X^p)=\sum_{n\ge0}\varpi^{-n}X^{p^{n+1}}=\varpi\bigl(f(X)-X\bigr)$, and by induction on $k\ge0$
\begin{equation}\label{eq:83.1}
  f\bigl(X^{p^k}\bigr)=\varpi^kf(X)-\sum_{n=0}^{k-1}\varpi^{k-n}X^{p^n}
\end{equation}
($k=0$ is the identity; the inductive step applies $f(Z^p)=\varpi(f(Z)-Z)$ at $Z=X^{p^k}$).

\emph{Step 1: $f$ is transcendental over $K(X)$.}  Suppose that $f$ is algebraic over $K(X)$, of degree $d_1$, with
minimal polynomial $Q_1(X,W)\in K(X)[W]$.  The derivation $D=d/dX$ of $K((X))$ maps the field $K(X)(f)\subset K((X))$
into itself: differentiating $Q_1(X,f)=0$ gives $(\partial_XQ_1)(X,f)+(\partial_WQ_1)(X,f)\,Df=0$, where $\partial_X$
differentiates the coefficients, and $(\partial_WQ_1)(X,f)\ne0$ because $\partial_WQ_1$ is a nonzero polynomial of
degree less than $d_1$ (the characteristic is $0$).  So $D^jf\in K(X)(f)$ for every $j$, and the $d_1+1$ series
$f,Df,\dots,D^{d_1}f$ are linearly dependent over $K(X)$: there are $q_0,\dots,q_{d_1}\in K[X]$, not all zero, with
$\sum_jq_jD^jf=0$.  Write $q_j=\sum_iq_{ji}X^i$ and put $a_n=0$ for $n<0$.  For every $N\ge0$ the coefficient of $X^N$
in $X^iD^jf$ is $(N-i+j)(N-i+j-1)\cdots(N-i+1)\,a_{N-i+j}$ (when $N<i$ both sides vanish, as then either the index is
negative or one factor is $0$).  Grouping the terms by $s=j-i$,
\[
  \sum_sR_s(N)\,a_{N+s}=0\quad(N\ge0),\qquad
  R_s(N)=\sum_{j-i=s}q_{ji}\,(N+s)(N+s-1)\cdots(N+s-j+1).
\]
Let $s_1$ and $s_0$ be the largest and the least $s=j-i$ with $q_{ji}\ne0$.  The terms of $R_{s_1}$ have pairwise
distinct degrees $j$ in $N$, so $R_{s_1}$ is a nonzero polynomial.  Put $r=s_1-s_0$.  For every $k$ with
$p^k-p^{k-1}>r$ and $p^k\ge s_1$, take $N=p^k-s_1\ge0$: the indices $N+s$, $s_0\le s\le s_1$, lie in
$[p^k-r,p^k]$, and $p^k$ is the only power of $p$ among them, since $p^{k-1}<p^k-r$.  So
$R_{s_1}(p^k-s_1)\varpi^{-k}=0$, that is $R_{s_1}(p^k-s_1)=0$, for all large $k$, and $R_{s_1}$ has infinitely many
roots, a contradiction.

\emph{Step 2: the auxiliary polynomial.}  Fix an integer $d\ge1$.  The $K$-vector space of $Q\in K[X,W]$ with
$\deg_XQ\le d$ and $\deg_WQ\le d$ has dimension $(d+1)^2$, and the vanishing of the coefficients of
$X^0,\dots,X^{N-1}$ in $Q(X,f(X))$, with $N=(d+1)^2-1=d^2+2d$, is a system of $N$ homogeneous $K$-linear conditions
(as $f\in K[[X]]$).  So some $Q\ne0$ satisfies them.  Put $E(X)=Q(X,f(X))$; by Step~1, $E\ne0$, and we write
$E=aX^{N_0}+O(X^{N_0+1})$ with $a\ne0$ and $N_0\ge d^2+2d$.

\emph{Step 3: the analytic upper bound.}  $E$ converges on the open unit disc, and $E(X)=aX^{N_0}(1+Xg(X))$ with $g$
convergent on the open unit disc, hence bounded on $|z|_p\le|\alpha|_p$.  So there is $k_0$ with $|zg(z)|_p<1$ at
$z=\alpha^{p^k}$ for all $k\ge k_0$, and then, by the ultrametric inequality,
\begin{equation}\label{eq:83.2}
  E_k:=E\bigl(\alpha^{p^k}\bigr)\ne0,\qquad
  \log|E_k|_p=\log|a|_p-N_0\,p^k\log\bigl(1/|\alpha|_p\bigr)\qquad(k\ge k_0).
\end{equation}

\emph{Step 4: algebraicity and height.}  Suppose that $\beta:=f(\alpha)$ is algebraic.  Put $L=K(\alpha,\beta)$ and
$n_L=[L:\Q]$.  By~\eqref{eq:83.1} at $X=\alpha$ (evaluation at a point of the open disc is a ring homomorphism on the
series that converge there), $\beta_k:=f(\alpha^{p^k})=\varpi^k\beta-\sum_{n<k}\varpi^{k-n}\alpha^{p^n}\in L$, and
therefore $E_k=Q(\alpha^{p^k},\beta_k)\in L$.  For each place $w$ of $L$ let $c_w(t)=t$ if $w$ is archimedean and
$c_w(t)=1$ otherwise, and let $|Q|_w$ be the maximum of $1$ and the $|\cdot|_w$ of the coefficients of $Q$.  Then
\begin{align*}
  |\beta_k|_w&\le c_w(k+1)\max(1,|\varpi|_w)^k\max(1,|\beta|_w)\max(1,|\alpha|_w)^{p^{k-1}},\\
  |E_k|_w&\le c_w\bigl((d+1)^2\bigr)|Q|_w\max(1,|\alpha|_w)^{dp^k}\max(1,|\beta_k|_w)^d .
\end{align*}
Taking $\log^+$, multiplying by $d_w/n_L$ and summing over $w$ (the weights $d_w/n_L$ of the archimedean places sum to
$1$),
\begin{equation}\label{eq:83.3}
  h(E_k)\le\Bigl(d+\frac dp\Bigr)p^k\,h(\alpha)+d\,k\,h(\varpi)+d\log(k+1)+C,\qquad
  C=H_Q+d\,h(\beta)+2\log(d+1),
\end{equation}
with $H_Q=\sum_w(d_w/n_L)\log|Q|_w$; the constant $C$ does not depend on $k$.

\emph{Step 5: Liouville's inequality.}  Let $w_0$ be the place of $L$ given by $L\subset\Cp$, so that
$|\cdot|_{w_0}=|\cdot|_p$ on $L$.  For $E_k\ne0$ the product formula gives
$(d_{w_0}/n_L)\log|E_k|_p=-\sum_{w\ne w_0}\log\|E_k\|_w\ge-\sum_{w\ne w_0}\log^+\|E_k\|_w\ge-h(E_k)$, so
\begin{equation}\label{eq:83.4}
  \log|E_k|_p\ge-n_L\,h(E_k).
\end{equation}

\emph{Step 6: conclusion.}  For $k\ge k_0$, \eqref{eq:83.2}, \eqref{eq:83.3} and \eqref{eq:83.4} give
\[
  N_0\,p^k\log\bigl(1/|\alpha|_p\bigr)-\log|a|_p\le n_L\Bigl[2d\,p^kh(\alpha)+d\,k\,h(\varpi)+d\log(k+1)+C\Bigr].
\]
Dividing by $p^k$ and letting $k\to\infty$ gives $N_0\log(1/|\alpha|_p)\le2d\,n_L\,h(\alpha)$, and since
$N_0\ge d^2+2d$,
\[
  (d+2)\log\bigl(1/|\alpha|_p\bigr)\le2\,n_L\,h(\alpha).
\]
Here $n_L=[K(\alpha,\beta):\Q]$ does not depend on $d$, and $\log(1/|\alpha|_p)>0$.  Choosing at the start
$d>2n_Lh(\alpha)/\log(1/|\alpha|_p)$ gives a contradiction.  So $\beta$ is transcendental.
\end{proof}

The order of the choices is: $K$, $\varpi$, $\alpha$ and (for the contradiction) $\beta$, which fix $n_L$ and
$h(\alpha)$; then $d$; then $Q$, $a$, $N_0$ and $k_0$; then $k\to\infty$.

\begin{corollary}\label{cor:83.2}
Let $\varpi\in\Cp^\times$ be algebraic.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every zero $\alpha\ne0$ of $\mathcal L_\varpi$ in the open unit disc of $\Cp$ is transcendental.
\item Let $F$ be a finite extension of $\Qp$ in $\Cp$ with residue field $\F_p$, and let $\varpi$ be an algebraic
  uniformizer of $F$.  Then $\mathcal L_\varpi$ is the logarithm of a Lubin--Tate formal group of $F$ for $\varpi$, with coefficients
  in $\cO_F$.  Its values at the nonzero algebraic points of the open unit disc are transcendental, and so are its
  nonzero torsion points, which are the nonzero zeros of $\mathcal L_\varpi$ in the open unit disc.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) An algebraic zero $\alpha\ne0$ would give the algebraic value $0$, against Theorem~\ref{thm:83.1}; this
follows at once from \cite[Corollary~5]{CZ02}.

(b) The series $\mathcal L_\varpi$ is the series $f_g$ of Lemma~\ref{lem:83.6} below for $g=X$, over
$\cO_F$ with $q=p$ (the residue field being $\F_p$, $c^p\equiv c\bmod\varpi$ for $c\in\cO_F$).  By that lemma,
$G(X,Y)=\mathcal L_\varpi^{-1}(\mathcal L_\varpi(X)+\mathcal L_\varpi(Y))$ has coefficients in $\cO_F$, and
$[\varpi](X)=\mathcal L_\varpi^{-1}(\varpi\mathcal L_\varpi(X))$ lies in $\cO_F[[X]]$ and satisfies
$[\varpi](X)\equiv X^p\bmod\varpi$, because $\mathcal L_\varpi([\varpi](X))-\mathcal L_\varpi(X^p)=\varpi X$; also
$[\varpi](X)\equiv\varpi X\bmod X^2$, and $[\varpi]$ is an endomorphism of $G$.  So $G$ is the Lubin--Tate formal
group of $[\varpi]$ \cite{LT65}, \cite[Chapter~I, Proposition~2.12]{MilCFT}, with logarithm $\mathcal L_\varpi$.  The kernel of its logarithm on the points of $G$ in the maximal ideal of $\cO_{\Cp}$ is the
torsion subgroup \cite[Lemma~3.4]{HC26}; see also \cite[p.~1-09]{Ber77dpp}.  The transcendence statements are
Theorem~\ref{thm:83.1} and part~(a).
\end{proof}

\begin{remark}\label{rem:83.3}
For algebraic $\varpi\ne0$ and algebraic $\alpha$ with $0<|\alpha|_p<1$, the transcendence of
$\sum_{n\ge0}\alpha^{p^n}/\varpi^n$ is a special case of the theorem of Corvaja and Zannier
\cite[Corollary~5]{CZ02}, at a $p$-adic place, which their Theorem~3 allows.  It also follows from Molchanov's
$p$-adic transcendence measure for values of functions of Mahler type \cite{Mol83}, in the case of one variable and
the matrix $(p)$.  The proof given above is Mahler's classical argument, with Liouville's inequality at $p$.  For
$\varpi=\alpha=p$ and $p>2$, Bertrand \cite[Remarque~3, p.~1-10]{Ber77dpp} had already noted, as a consequence of the
$p$-adic Roth theorem, the transcendence of the value at $p$ of
the logarithm $\sum_{n\ge0}t^{p^n}/p^n$ of a formal group isomorphic over $\Zp$ to $\widehat{\mathbb G}_m$ (Bertrand prints the sum from $n=1$; the two series differ by $t$, which does not affect the transcendence of the value at $p$).  As far as we
know, the literature does not state the reading of these values and zeros as values and torsion points of a
Lubin--Tate logarithm in its Honda parameter.
\end{remark}

\begin{remark}\label{rem:83.4}
The zeros in Corollary~\ref{cor:83.2}(a) are algebraic over $\Q_p(\varpi)$.  Let $\alpha$ be such a zero and
choose $m\ge1$ with $|\alpha|_p\le|c|_p<1$ for a root $c\in\Cp$ of $c^m=p$.  The series
$f(cX)=\sum_n\varpi^{-n}c^{p^n}X^{p^n}$ has coefficients in the complete field $F'=\Q_p(\varpi,c)$, finite over
$\Q_p(\varpi)$, and they tend to $0$.  Divide it by a coefficient of largest absolute value, so that it lies in
$\cO_{F'}\langle X\rangle$ with a coefficient of absolute value $1$.  By the Weierstrass preparation theorem
\cite[\S5.2.2]{BGR84}, in the form \cite[Theorem~3.2]{FL14}, it is $gh$ with $g\in\cO_{F'}[X]$ monic of degree $j$, the largest index of a coefficient of absolute value $1$, and
$h\in\cO_{F'}\langle X\rangle$; reducing modulo the maximal ideal shows that $h$ has unit constant term and all other
coefficients in the maximal ideal, so $|h(z)|_p=1$ for $|z|_p\le1$.  So its zeros in the closed unit disc of $\Cp$ are
roots of $g$.  So $\alpha/c$ is algebraic over $F'$, and $\alpha$ is
algebraic over $\Q_p(\varpi)$.
\end{remark}

\begin{remark}\label{rem:83.5}
The parameter matters, as Bertrand observed \cite[Remarque~3]{Ber77dpp}.  Let $L_{p,1}$ be the logarithm of
\S\ref{sec:57} for $h=1$, so that $L_{p,1}(pX+X^p)=p\,L_{p,1}(X)$; it converges for $v_p(x)>0$, with
$L_{p,1}(px+x^p)=pL_{p,1}(x)$ there (\S\ref{sec:57.1}).  If $\alpha^{p-1}=-p$, then $v_p(\alpha)=1/(p-1)>0$ and
$p\alpha+\alpha^p=0$, so $p\,L_{p,1}(\alpha)=L_{p,1}(0)=0$: the logarithm $L_{p,1}$ vanishes at nonzero algebraic
points.  Both $L_{p,1}$ (\S\ref{sec:57}) and $\mathcal L_p$ (Corollary~\ref{cor:83.2}(b) with $F=\Qp$) are
logarithms of Lubin--Tate formal groups for the uniformizer $p$ of $\Qp$, which are isomorphic over $\Zp$ by an
isomorphism tangent to the identity \cite{LT65}, \cite[Chapter~I, Corollary~2.16 and the remark after it]{MilCFT}; the isomorphism does not preserve algebraicity of points (it carries the algebraic zero
$\alpha$ of $L_{p,1}$ to a nonzero zero of $\mathcal L_p$, which is transcendental by
Corollary~\ref{cor:83.2}(a)).  The proof of
Theorem~\ref{thm:83.1} uses the exact identity under $X\mapsto X^p$; the functional equation of $L_{p,1}$ is under
$X\mapsto pX+X^p$, which fixes $0$ with derivative $p$, so that the orbit of a point approaches $0$ only geometrically
while its heights grow like $p^k$.
\end{remark}

\subsection{Series of Honda type}
\label{sec:83.3}

Let $q$ be a prime and $\varpi\in\Z_q$ with $v_q(\varpi)=1$.  For $g\in X\Z_q[[X]]$ let
\[
  f_g(X)=\sum_{n\ge0}\varpi^{-n}g\bigl(X^{q^n}\bigr)\in\Q_q[[X]],
\]
the unique series with $f_g(X)-\varpi^{-1}f_g(X^q)=g(X)$.  A series $\lambda\in\Q_q[[X]]$ is \emph{of type $\varpi$ at
$q$} if $\lambda(X)-\varpi^{-1}\lambda(X^q)\in X+X^2\Z_q[[X]]$, that is, if $\lambda=f_g$ for some $g\in X+X^2\Z_q[[X]]$.
For $q=p$, $\mathcal L_\varpi=f_X$ is of type $\varpi$ at $p$.

\begin{lemma}[Hazewinkel's functional-equation lemma]\label{lem:83.6}
Let $g\in X\Z_q[[X]]$ have linear coefficient in $\Z_q^\times$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f_g^{-1}\bigl(f_g(X)+f_g(Y)\bigr)\in\Z_q[[X,Y]]$.
\item For every $\bar g\in X\Z_q[[X]]$, $f_g^{-1}\bigl(f_{\bar g}(X)\bigr)\in\Z_q[[X]]$.
\item For $\beta,\gamma\in X\Z_q[[X]]$ and $r\ge1$: $\beta\equiv\gamma\bmod q^r$ if and only if
  $f_g(\beta)-f_g(\gamma)\in q^r\Z_q[[X]]$.
\end{enumerate}
The same holds with $\Z_q$ replaced by the ring of integers $\cO_F$ of a finite extension $F$ of $\Q_q$ with residue
field $\F_q$ and $\varpi$ a uniformizer of $F$, the congruences in~(iii) being taken modulo $\varpi^r$.
\end{lemma}

This is the functional-equation lemma of Hazewinkel \cite[Chapter~I, \S2.2]{Haz78}; see also
\cite[Theorem~6.6, parts (i), (ii) and (iv), p.~7]{Haz86}, \cite[Lemma~9.89, pp.~38--40]{Haz08} and
\cite[Theorem~1.5]{PT12}.  It is applied to the ring $\Z_q\subset\Q_q$ (or $\cO_F\subset F$) with
$\sigma=\mathrm{id}$, the ideal $\mathfrak a=q\Z_q$ (or $\varpi\cO_F$), Hazewinkel's prime $p$ and power $q$ both
equal to $q$, and $s_1=\varpi^{-1}$, $s_j=0$ for $j\ge2$; its hypotheses hold because $q\in\mathfrak a$,
$s_1\mathfrak a=(q/\varpi)\Z_q\subset\Z_q$ (respectively $s_1\mathfrak a=\cO_F$), $c^q\equiv c\bmod\mathfrak a$ for
every $c$ in the ring, and $\sigma=\mathrm{id}$ (so that the condition \cite[(9.81)]{Haz08} on $\sigma$ holds
trivially).  Part (iii) above is the case of \cite[Theorem~6.6(iv)]{Haz86} in which both series have coefficients in
the ring.

\begin{corollary}\label{cor:83.7}
Let $\varpi\in\Zp$ with $v_p(\varpi)=1$, and let $\lambda=\sum_na_nX^n\in\Q_p[[X]]$ be of type $\varpi$ at $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G_\lambda(X,Y)=\lambda^{-1}(\lambda(X)+\lambda(Y))$ lies in $\Zp[[X,Y]]$; it is a one-dimensional formal group
  law over $\Zp$ with logarithm $\lambda$.
\item $\kappa_\lambda:=\mathcal L_\varpi^{-1}\circ\lambda$ lies in $X+X^2\Zp[[X]]$; it is a strict isomorphism of
  $G_\lambda$ onto $G_{\mathcal L_\varpi}$, and $\lambda=\mathcal L_\varpi\circ\kappa_\lambda$.
\item $\varphi_\lambda:=\lambda^{-1}(\varpi\lambda)$ lies in $\Zp[[X]]$, $\lambda\circ\varphi_\lambda=\varpi\lambda$, and
  $\varphi_\lambda\equiv X^p\bmod p$.
\item If $\tilde\lambda$ is also of type $\varpi$ at $p$, then $\tilde\lambda^{-1}\circ\lambda\in X+X^2\Zp[[X]]$.  The
  same holds, and so does~(a), with $p$ replaced by any prime $l$, for series of type $\varpi_l$ at $l$.
\item $v_p(a_n)\ge-v_p(n)$ for all $n$, so $\lambda$ converges on the open unit disc; and for $x\in\Cp$ with
  $0<|x|_p<1$, $|\kappa_\lambda(x)|_p=|x|_p$ and $\lambda(x)=\mathcal L_\varpi(\kappa_\lambda(x))$.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $\lambda=f_{g}$ with $g\in X+X^2\Zp[[X]]$.  (a) is Lemma~\ref{lem:83.6}(i); the associativity and commutativity
of $G_\lambda$ hold because they hold for $X+Y$ after conjugation by $\lambda$.  (b) Lemma~\ref{lem:83.6}(ii) with
$g=X$ (so $f_g=\mathcal L_\varpi$) and $\bar g$ the $g$ of $\lambda$; its linear coefficient is $1$, and it carries
$\lambda(X)+\lambda(Y)$ to $\mathcal L_\varpi$-addition.  (c) $\varpi\lambda=f_{\varpi g}$, so
$\varphi_\lambda=f_g^{-1}(f_{\varpi g})\in\Zp[[X]]$ by Lemma~\ref{lem:83.6}(ii).  For the congruence, put
$[\varpi](X)=\mathcal L_\varpi^{-1}(\varpi\mathcal L_\varpi(X))\in\Zp[[X]]$; then
$\mathcal L_\varpi([\varpi](X))-\mathcal L_\varpi(X^p)=\varpi X\in p\Zp[[X]]$, so $[\varpi](X)\equiv X^p\bmod p$ by
Lemma~\ref{lem:83.6}(iii).  Since $\varphi_\lambda=\kappa_\lambda^{-1}\circ[\varpi]\circ\kappa_\lambda$ and
$\kappa_\lambda$ has coefficients in $\Zp$, $\varphi_\lambda\equiv\kappa_\lambda^{-1}(\kappa_\lambda(X)^p)\equiv
\kappa_\lambda^{-1}(\kappa_\lambda(X^p))=X^p\bmod p$, using $c^p\equiv c\bmod p$ for $c\in\Zp$.  (d) Write
$\tilde\lambda=f_{\tilde g}$; then $\tilde\lambda^{-1}\circ\lambda=f_{\tilde g}^{-1}(f_g)$, which lies in $\Zp[[X]]$ by
Lemma~\ref{lem:83.6}(ii) and has linear coefficient $1$.  The same argument applies at $l$.

(e) The coefficients satisfy $a_n-\varpi^{-1}a_{n/p}\in\Zp$ ($a_{n/p}:=0$ if $p\nmid n$), so by induction on $v_p(n)$,
$v_p(a_n)\ge-v_p(n)$, and $|a_nx^n|_p\le n|x|_p^n\to0$ for $|x|_p<1$.  As $\kappa_\lambda-X$ has coefficients in $\Zp$ and
order at least $2$, $|\kappa_\lambda(x)-x|_p\le|x|_p^2<|x|_p$.  For the substitution write $\mathcal L_\varpi=\sum_nb_nX^n$
and $\kappa_\lambda^n=\sum_{m\ge n}k_{n,m}X^m$ with $k_{n,m}\in\Zp$.  The terms $b_nk_{n,m}x^m$ have absolute value at
most $M_n|x|_p^{m-n}$ with $M_n=|b_n|_p|x|_p^n\to0$ (Step~0 of the proof of Theorem~\ref{thm:83.1}), so only
finitely many exceed any given $\varepsilon>0$, and the family is summable.  Summing first over $m$ gives
$\mathcal L_\varpi(\kappa_\lambda(x))$; summing first over $n$ gives $\sum_m\bigl(\sum_nb_nk_{n,m}\bigr)x^m$, the value at
$x$ of $\mathcal L_\varpi\circ\kappa_\lambda=\lambda$.
\end{proof}

\subsection{Two coordinates on the Fermat disc of the Dwork pencil}
\label{sec:83.4}

In this subsection and the next, $p\equiv1\pmod5$, and $x\in\mathcal D$ is algebraic.  For $\psi\in\mathcal D$ write
$\mathbf w_\psi=\bigl(\eta_\psi,(\nabla\eta)_\psi,(\nabla^2\eta)_\psi,(\nabla^3\eta)_\psi\bigr)$, with
$\nabla=\nabla_{d/d\psi}$, and
\[
  \mathcal W(\psi)=\bigl(f(\psi),f'(\psi),f''(\psi),f'''(\psi)\bigr),\qquad
  \mathcal W(\psi)_{ik}=f_i^{(k)}(\psi)\quad(0\le i,k\le3).
\]
By Lemma~\ref{lem:76.2}, the series $f_i^{(k)}$ converge on $\mathcal D$ and $\mathcal W(x)$ is the matrix of
$\sigma_x=A_x^{-1}$ in the bases $\mathbf w_x$ of $V_x$ and $(e_i)$ of $U$; its determinant is the Wronskian
$12(1-x^5)^{-2}\ne0$ (Lemma~\ref{lem:76.1}(3)), so $\mathbf w_x$ is a basis of the de~Rham realization of $V_x$ over
$\Q(x)$.  Let $G_0$ and $G_x$ be the Gram matrices of $\langle\ ,\ \rangle$ in the bases $(e_i)$ and $\mathbf w_x$.  By
\S\ref{sec:76.2}, the only nonzero entries of $G_0$ are those in the positions $(0,3)$, $(3,0)$, $(1,2)$, $(2,1)$.
Let $\mathcal T_x$ be the $k_0$-variety of matrices $M$ with $M^{t}G_xM=G_0$, the symplectic isomorphisms from $U$ to
$V_x$ written in the bases $(e_i)$ and $\mathbf w_x$.

\begin{lemma}\label{lem:83.8}
$\mathcal W(x)^tG_0\,\mathcal W(x)=G_x$.  So the matrix $A_x:=\mathcal W(x)^{-1}$ of the transport lies in
$\mathcal T_x(\Cp)$.  The variety $\mathcal T_x$ is a right torsor under $\Sp(G_0)$, isomorphic over $k_0$ to $\Sp_4$;
it is irreducible of dimension $10$.
\end{lemma}

\begin{proof}
Let $G(\psi)$ be the Gram matrix of $\mathbf w_\psi$; its entries are cup products of algebraic de~Rham classes of the
family over $S$, so they lie in $\Q[\psi,(1-\psi^5)^{-1}]$, and their expansions at $0$ converge on $\mathcal D$ to
their values.  The pairing is horizontal (\S\ref{sec:76.2}), so for sections $s,s'$ of $V$ near $0$ the Taylor
series of $\langle s,s'\rangle$ at $0$ is
$\sum_K\frac{\psi^K}{K!}\sum_{N+M=K}\binom KN\langle(\nabla^Ns)_0,(\nabla^Ms')_0\rangle
=\bigl\langle\sum_N\frac{\psi^N}{N!}(\nabla^Ns)_0,\sum_M\frac{\psi^M}{M!}(\nabla^Ms')_0\bigr\rangle_0$, the pairing in
$U$ of the formal transports of $s$ and $s'$ (Taylor's formula, as in the proof of Lemma~\ref{lem:76.1}).  Applied to
the entries of $\mathbf w$, whose transports are the columns of $\mathcal W$ (Lemma~\ref{lem:76.1}(3)), this gives
$\mathcal W(\psi)^tG_0\mathcal W(\psi)=G(\psi)$ in $\Q[[\psi]]$.  All series involved converge at $x$, and evaluation at
$x$ is a ring homomorphism on convergent series, so $\mathcal W(x)^tG_0\mathcal W(x)=G(x)=G_x$, and
$A_x^tG_xA_x=G_0$.  The group $\Sp(G_0)$ acts simply transitively on the right on $\mathcal T_x$, and $\mathcal T_x$ has
a $k_0$-point because two nondegenerate alternating forms of the same rank over the algebraically closed field $k_0$ are
equivalent; so $\mathcal T_x\cong\Sp(G_0)\cong\Sp_4$ over $k_0$.
\end{proof}

Write $k_0(A_x)$ for the field generated over $k_0$ by the entries of $A_x$; it equals the field generated by the
entries of $P:=\mathcal W(x)=A_x^{-1}$, as $\det P\in k_0^\times$.  Let $K_T(x)$ be the field generated over $k_0$ by
the quotients $u/u'$ of two entries $u$, $u'\ne0$ of one column of $A_x$.  Changing the basis of $V_x$ by a matrix in
$\GL_4(k_0)$, or the basis $(e_i)$ by a diagonal matrix in $\GL_4(k_0)$, changes neither field.

\begin{remark}\label{rem:83.9}
By Lemma~\ref{lem:78.2}, the lines $\Cp e_i$ are the eigenlines of $\Phi$.  By Lemma~\ref{lem:76.2}, $\sigma_x$ is
the comparison of $V_x\otimes\Cp$ with the crystalline cohomology of the common special fibre, so
$\Phi_x:=A_x\Phi A_x^{-1}$ is the Frobenius of that special fibre transported to $V_x\otimes\Cp$, and its eigenlines are
the lines spanned by the columns of $A_x$.  Thus $K_T(x)$ is the field generated over $k_0$ by the coordinates, in the
$k_0$-rational basis $\mathbf w_x$, of the four Frobenius eigenlines of $V_x\otimes\Cp$.
\end{remark}

\begin{proposition}\label{prop:83.10}
Let $p\equiv1\pmod5$, let $x\in\mathcal D$ be algebraic, and let $P=\mathcal W(x)$.  Assume that $P_{10}\ne0$ and that
the minors $P_{00}P_{11}-P_{01}P_{10}$ and $P_{00}P_{21}-P_{01}P_{20}$ are nonzero ($P_{00}\ne0$ always).  Put
\[
  \lambda_1(x)=\frac{P_{10}}{P_{00}},\qquad
  \lambda_2(x)=\frac{P_{00}P_{21}-P_{01}P_{20}}{2\,(P_{00}P_{11}-P_{01}P_{10})}.
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $k_0(A_x)=K_T(x)(P_{00},P_{10})$.
\item $K_T(x)\bigl(\lambda_1(x),\lambda_2(x)\bigr)\subset k_0(A_x)$, and $k_0(A_x)$ has degree at most $2$ over it.
\item $\trdeg_{k_0}K_T(x)\le8$, and the following are equivalent: the $k_0$-Zariski closure of $A_x$ in $\mathcal T_x$
  is $\mathcal T_x$; $\trdeg_{k_0}k_0(A_x)=10$; $\trdeg_{k_0}K_T(x)=8$ and $\lambda_1(x)$, $\lambda_2(x)$ are
  algebraically independent over $K_T(x)$.
\item $\lambda_1(x)=f_1(x)/f_0(x)$ and $\lambda_2(x)=\dfrac{(f_2/f_0)'(x)}{2\,(f_1/f_0)'(x)}$.  The hypotheses hold for
  every $x$ with $0<|x|_p\le1/p$, in particular at $x=p/(p+1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1.}  The Gram matrix $G_0$ has nonzero entries exactly at $(0,3)$, $(3,0)$, $(1,2)$, $(2,1)$
(\S\ref{sec:76.2}), and so has $G_0^{-1}$.

\emph{Step 2.}  By Lemma~\ref{lem:83.8}, $P=A_x^{-1}=G_0^{-1}A_x^tG_x$, so the row $i$ of $P$ is
$(G_0^{-1})_{i,3-i}$ times the transpose of the column $3-i$ of $A_x$, multiplied on the right by $G_x$.

\emph{Step 3.}  For each $k$ choose a nonzero entry $a_k$ of the column $k$ of $A_x$ and write that column as
$a_k\mathbf c_k$; the entries of $\mathbf c_k$ lie in $K_T(x)$.  As $G_x$ and $G_0$ have entries in $k_0$, Step~2
gives: the row $i$ of $P$ is $a_{3-i}\mathbf r_i$ with $\mathbf r_i\in K_T(x)^4$.  In particular $P_{00}=a_3r_{00}$ and
$P_{10}=a_2r_{10}$, so $P_{00},P_{10}\ne0$ give $a_3\in P_{00}K_T(x)^\times$ and $a_2\in P_{10}K_T(x)^\times$.

\emph{Step 4.}  The $(0,3)$ entry of $A_x^tG_xA_x=G_0$ is $a_0a_3\,(\mathbf c_0^tG_x\mathbf c_3)=(G_0)_{03}\ne0$, so
$a_0a_3\in K_T(x)^\times$; likewise $a_1a_2\in K_T(x)^\times$.  Every entry of $A_x$ is some $a_k$ times an element of
$K_T(x)$, and $K_T(x)\subset k_0(A_x)$.  Hence $k_0(A_x)=K_T(x)(a_0,\dots,a_3)=K_T(x)(a_2,a_3)=K_T(x)(P_{00},P_{10})$,
which is~(a).

\emph{Step 5.}  $\lambda_1(x)=(a_2/a_3)(r_{10}/r_{00})$.  The two minors are $a_3a_2\varrho_1$ and $a_3a_1\varrho_2$
with $\varrho_1,\varrho_2\in K_T(x)$, nonzero by hypothesis, so
$\lambda_2(x)=\tfrac12(a_1/a_2)(\varrho_2/\varrho_1)\in a_2^{-2}K_T(x)^\times$ by Step~4.  Therefore
$K_T(x)(\lambda_1(x),\lambda_2(x))=K_T(x)(a_2/a_3,a_2^2)$, and $K_T(x)(a_2,a_3)$ is obtained from it by adjoining a square
root of $a_2^2$; this is~(b).

\emph{Step 6.}  Consider the morphism $\mathcal T_x\to(\mathbb P^3)^4$ sending $M$ to the four points defined by its
columns.  If $M$ and $M'$ have the same image, then $M'=M\,t$ with $t=\mathrm{diag}(t_0,\dots,t_3)$ invertible, and
$t\,G_0\,t=G_0$ by Step~1, so $t_0t_3=t_1t_2=1$, that is $t\in T^1$; conversely $MT^1$ lies in one fibre.  So the
fibres are orbits of the two-dimensional torus $T^1$, acting freely, and the closure $Z$ of the image has dimension
$10-2=8$; it is defined over $k_0$.  The field $K_T(x)$ is generated over $k_0$ by affine coordinates of the image of
$A_x$, a point of $Z$, so $\trdeg_{k_0}K_T(x)\le8$.  By (b),
$\trdeg_{k_0}k_0(A_x)=\trdeg_{k_0}K_T(x)+\trdeg_{K_T(x)}K_T(x)(\lambda_1(x),\lambda_2(x))\le8+2$, with equality if
and only if both terms are maximal.  As $\mathcal T_x$ is irreducible of dimension $10$ (Lemma~\ref{lem:83.8}), the
$k_0$-Zariski closure of $A_x$, whose dimension is $\trdeg_{k_0}k_0(A_x)$, is $\mathcal T_x$ if and only if
$\trdeg_{k_0}k_0(A_x)=10$.  This is~(c).

\emph{Step 7.}  With $P_{ik}=f_i^{(k)}(x)$: $P_{10}/P_{00}=f_1(x)/f_0(x)$,
$P_{00}P_{11}-P_{01}P_{10}=f_0^2(f_1/f_0)'$ and $P_{00}P_{21}-P_{01}P_{20}=f_0^2(f_2/f_0)'$ at $x$, which gives the
formulas of~(d).  By \eqref{eq:78.7}, $f_0(x)\in1+\mathfrak m$, so $P_{00}\ne0$ on $\mathcal D$.  Let
$0<|x|_p\le1/p$, and write $f_i(\psi)=\psi^iF_i(\psi^5)$ as in \eqref{eq:78.3}.  Let $\mathcal A$ be the set of series
$\sum_na_nt^n\in\Qp[[t]]$ with $v_p(a_n)\ge-n$; it is closed under sums, products, $t\,d/dt$ and inversion of series
with unit constant term, and $F_0,\dots,F_3\in\mathcal A$ (proof of Lemma~\ref{lem:78.4}).  So $F_1/F_0$ and
$F_2/F_0$ lie in $\mathcal A$, with constant term $1$.  Now
$(f_1/f_0)'=(1+5t\,d/dt)(F_1/F_0)$ and $(f_2/f_0)'=\psi\,(2+5t\,d/dt)(F_2/F_0)$ at $t=\psi^5$, and at $t=x^5$, with
$v_p(t)\ge5$, every term of index $n\ge1$ of a series in $\mathcal A$ has valuation at least $4n>0$.  Hence
$(f_1/f_0)'(x)$ is a unit and $(f_2/f_0)'(x)=x\cdot(2+(\text{terms of positive valuation}))\ne0$ (as $p\ne2$); and
$P_{10}=f_1(x)=xF_1(x^5)\ne0$ because $F_1(x^5)\in1+p^4\cO_{\Cp}$ (Lemma~\ref{lem:78.4}).
\end{proof}

The numbers $\lambda_1(x)$, $\lambda_2(x)$ are values of power series.  Put
\[
  \lambda_1=\frac{f_1}{f_0},\qquad\lambda_2=\frac{(f_2/f_0)'}{2\,(f_1/f_0)'}\qquad\text{in }\Q[[\psi]];
\]
the series $f_0$ and $(f_1/f_0)'$ have constant term $1$.  Both $\lambda_1$ and $\lambda_2$ lie in
$\psi+\psi^6\Q[[\psi^5]]$, as $f_i\in\psi^i(1+\psi^5\Q[[\psi^5]])$.  The series $\lambda_1$ converges on $\mathcal D$
(as $f_0^{-1}\in\Zp[[\psi]]$ by \eqref{eq:78.6}), and its value at $x$ is the number $\lambda_1(x)$ of
Proposition~\ref{prop:83.10}.  Whenever the series $\lambda_2$ converges at $x$ and $(f_1/f_0)'(x)\ne0$, its value
is the number $\lambda_2(x)$, since evaluation at $x$ is a ring homomorphism on the series that converge at $x$; this
is the case when $0<|x|_p\le1/p$: in the notation of the proof of Proposition~\ref{prop:83.10}(d),
$\lambda_2=\psi\Lambda(\psi^5)$ with $\Lambda=(2+5t\,d/dt)(F_2/F_0)\big/\bigl(2(1+5t\,d/dt)(F_1/F_0)\bigr)\in\mathcal A$
(the denominator has constant term $2$, a unit), so $\lambda_2$ converges for $v_p(\psi)>1/5$, and
$(f_1/f_0)'(x)\ne0$ by that proof.

\begin{proposition}\label{prop:83.11}
Let $p\equiv1\pmod5$ and let $x\in\mathcal D$ be algebraic.  Let $M(\psi)=\mathcal W(\psi)^{-1}\in\GL_4(\Q[[\psi]])$, the
matrix of the formal transport, so that $M(0)=\mathrm{diag}(0!,1!,2!,3!)^{-1}$ (the identity
of $U$ in the bases $(e_i)$ and $\mathbf w_0=(k!\,e_k)_k$) and $M(x)=A_x$.  For $t=\mathrm{diag}(t_0,t_1,t_2,t_3)\in T^1(\Cp)$
let $W_t\subset U\otimes\Cp$ be the $k_0$-structure with basis $(t_ie_i)_i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The matrix of $\Phi$ in the basis $(t_ie_i)$ is that in $(e_i)$, with the same eigenlines; the Gram matrix of
  $(t_ie_i)$ is $G_0$; the Hodge filtration $F^jU\otimes\Cp$ is spanned by $t_0e_0,\dots,t_{3-j}e_{3-j}$, as by
  $e_0,\dots,e_{3-j}$; and every tensor in the tensor algebra of $U$ over $k_0$ that is fixed by $T$ lies in the
  corresponding tensor space of $W_t$.
\item In the bases $(t_ie_i)$ and $\mathbf w_x$ the matrix of the transport is $A_xt$.  The matrix series $Mt$
  satisfies the same linear differential system as $M$, and $(Mt)^tG(Mt)=G_0$.  Unchanged under $A_\bullet\mapsto
  A_\bullet t$ are: the matrices $A_aA_b^{-1}$ and $\Phi(a,b):=A_a\Phi A_b^{-1}$ for algebraic $a,b\in\mathcal D$; the
  Frobenius $\Phi_a=\Phi(a,a)$ of $V_a\otimes\Cp$ and its eigenlines; the group $A_xT^1A_x^{-1}$; the field $K_T(x)$;
  and every function on $\mathcal T_x$ invariant under right multiplication by $T^1$.
\item For $t$ in a dense subset of $T^1(\Cp)$, $k_0(A_xt)=K_T(x)$, so $\trdeg_{k_0}k_0(A_xt)\le8$.
\item $Mt$ has all its Taylor coefficients in $k_0$ if and only if $t\in T^1(k_0)$, and then $k_0(A_xt)=k_0(A_x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $t$ is diagonal, so it commutes with $\Phi=\mathrm{diag}(\alpha_i)$ (Lemma~\ref{lem:78.2}) and preserves each
line $\Cp e_i$; $t^tG_0t=G_0$ because $G_0$ is supported on the positions $(i,3-i)$ and $t_0t_3=t_1t_2=1$; the
filtration $F^jU=\bigoplus_{q\le3-j}k_0e_q$ (\S\ref{sec:76.2}) is spanned by eigenvectors of $t$; and a tensor
fixed by $T$ is fixed by $t\in T^1(\Cp)\subset T(\Cp)$, so it equals its image under $t$, which lies in the tensor space
of $W_t$.  (ii) The transport sends $t_ie_i$ to $t_iA_xe_i$, so its matrix is $A_xt$.  By Lemma~\ref{lem:76.1}(3) and
the proof of Lemma~\ref{lem:76.2}, $\mathcal W'=\mathcal W\mathcal A$, so $M'=-\mathcal AM$, and $Mt$ satisfies the same
system; $(Mt)^tG(Mt)=t^tG_0t=G_0$ by the proof of Lemma~\ref{lem:83.8} and (i).  Next
$A_at(A_bt)^{-1}=A_aA_b^{-1}$, and $A_at\,\Phi\,(A_bt)^{-1}=A_a\Phi A_b^{-1}$ as $t$ commutes with $\Phi$;
$A_xtT^1(A_xt)^{-1}=A_xT^1A_x^{-1}$; right multiplication by $t$ multiplies each column by a scalar, which changes no
quotient of two entries of one column; and the last item is the definition.  (iii) With $a_k$ as in Step~3 of the proof
of Proposition~\ref{prop:83.10} (any nonzero entries), take $t_3=\beta/a_3$, $t_2=\gamma/a_2$, $t_0=t_3^{-1}$,
$t_1=t_2^{-1}$ with $\beta,\gamma\in k_0^\times$.  The columns of $A_xt$ are then $\beta\mathbf c_3$, $\gamma\mathbf c_2$,
$(a_0a_3/\beta)\mathbf c_0$ and $(a_1a_2/\gamma)\mathbf c_1$, with entries in $K_T(x)$ by Step~4 there; so
$k_0(A_xt)\subset K_T(x)$, and equality holds because $K_T(x)$ is also the field of quotients of entries in one column of
$A_xt$.  The set of these $t$ is $\{(\gamma/a_2,\beta/a_3)\}\cong(k_0^\times)^2\cdot(a_2^{-1},a_3^{-1})$, dense in
$T^1(\Cp)\cong(\Cp^\times)^2$ since $k_0$ is dense in $\Cp$; and $A_xt\in\mathcal T_x(\Cp)$ as $t\in\Sp(G_0)$.  (iv)
$(Mt)(0)=M(0)\,t$ with $M(0)\in\GL_4(\Q)$, and $M\in\GL_4(\Q[[\psi]])$.
\end{proof}

\begin{remark}\label{rem:83.12}
So every statement about $A_x$ that is determined by the data listed in~(i) and~(ii) holds equally for $A_xt$, and by~(iii)
no such statement implies $\trdeg_{k_0}k_0(A_x)>8$.  Among the data that are not invariant under $A_\bullet\mapsto
A_\bullet t$, the $k_0$-rationality of the initial value
$M(0)\in\GL_4(\Q)$ of the fundamental solution is the one used in~(iv).
\end{remark}

\subsection{A congruence of Dwork type}
\label{sec:83.5}

Let $p\equiv1\pmod5$ and let $\Gamma_p$ be Morita's $p$-adic gamma function \cite{Mor75}.  Put
\[
  \varpi_1=-p\Bigl(\frac{\Gamma_p(2/5)}{\Gamma_p(1/5)}\Bigr)^5,\qquad
  \varpi_2=-p\Bigl(\frac{\Gamma_p(3/5)}{\Gamma_p(2/5)}\Bigr)^5 .
\]
Let $\omega$ be the Teichm\"uller character of $\F_p^\times$ with values in $\Zp$, fix $\zeta_p\in\Cp$ with
$\zeta_p\equiv1+\pi\bmod\pi^2$ for the $\pi$ with $\pi^{p-1}=-p$ of \cite{GK79}, and for $a=1,2,3$ let
$\mathfrak g_a=\sum_{y\in\F_p^\times}\omega^{-a(p-1)/5}(y)\,\zeta_p^{y}$.

\begin{lemma}\label{lem:83.13}
$\varpi_1=(\mathfrak g_2/\mathfrak g_1)^5$ and $\varpi_2=(\mathfrak g_3/\mathfrak g_2)^5$.  These are the images of
elements of $\Q(\zeta_5)$; they satisfy $v_p(\varpi_i)=1$, and their conjugates have absolute value $1$ at every
archimedean place.
\end{lemma}

\begin{proof}
By the Gross--Koblitz formula \cite[Theorem~1.7]{GK79}, $\mathfrak g_a=-\pi^{b}\Gamma_p(b/(p-1))$ for $b=a(p-1)/5$, so
$\mathfrak g_a^5=-(-p)^a\Gamma_p(a/5)^5$.  Hence $\varpi_1=-p\,\Gamma_p(2/5)^5/\Gamma_p(1/5)^5
=-p\,\frac{\mathfrak g_2^5/(-p)^2}{\mathfrak g_1^5/(-p)}=\mathfrak g_2^5/\mathfrak g_1^5$, and in the same way
$\varpi_2=\mathfrak g_3^5/\mathfrak g_2^5$.  The fifth power of a Gauss sum of a character of order $5$ does not change
when $\zeta_p$ is replaced by $\zeta_p^c$, $c\in\F_p^\times$ (the sum is multiplied by a fifth root of unity), so it
is fixed by $\Gal(\Q(\zeta_5,\zeta_p)/\Q(\zeta_5))$ and lies in $\Q(\zeta_5)$; and $\Q(\zeta_5)\subset\Qp$ as
$p\equiv1\pmod5$.  Since $\Gamma_p$ takes unit values, $v_p(\mathfrak g_a^5)=5v_p(\pi^b)=a$, so $v_p(\varpi_i)=1$.  Every
conjugate of $\mathfrak g_a^5$ is the fifth power of a Gauss sum of a nontrivial character, of absolute value
$p^{5/2}$ at every archimedean place \cite[Theorem~2.2(2)]{Con-GJ}, so the conjugates of $\varpi_i$ have absolute value $1$ there.
\end{proof}

For $i=1,2$ consider the congruence
\begin{equation*}\label{eq:B1i}
  \lambda_i(\psi)-\varpi_i^{-1}\lambda_i(\psi^p)\in\Zp[[\psi]]. \tag{B1$_i$}
\end{equation*}
Since $\lambda_i\in\psi+\psi^6\Q[[\psi^5]]$, \eqref{eq:B1i} says that $\lambda_i$ is of type $\varpi_i$ at $p$
(\S\ref{sec:83.3}).

\begin{remark}\label{rem:83.14}
Congruences of this kind go back to Dwork: for an ordinary family of curves, the entries $\mathbf t_{ij}$ of Dwork's
normalized period matrix satisfy $\varphi^*(\mathbf t_{ij})-p\,\mathbf t_{ij}\in pW(k)[[t_1,\dots,t_n]]$ for every lift $\varphi$ of
Frobenius \cite[Lemma~7.2, p.~192]{Kat73}, after \cite{Dwo71}.  For a divisible ordinary Hodge $F$-crystal of level $3$ with Hodge numbers
$1,h,h,1$, for $p>3$ (the Calabi--Yau threefold case), Stienstra proved that $\mathbf T^{-1}\mathbf P\,\varphi(\mathbf T)\,\mathbf P^{-1}$
has integral entries for every lift of Frobenius $\varphi$, where $\mathbf T$ is the unipotent period matrix and $\mathbf P$ the
diagonal matrix of powers of $p$ \cite[p.~13]{Sti03}; its entries $(0,1)$ and $(1,2)$ are congruences of the
shape~\eqref{eq:B1i}, over $W(\Fpbar)$ and in his normalization of the period coordinates.  The congruence~\eqref{eq:B1i} is a statement of this type, over $\Zp$, at the
Fermat point and with the uniformizers $\varpi_i$ of Lemma~\ref{lem:83.13}.  In this paper \eqref{eq:B1i} is used only
as a hypothesis.
\end{remark}

\begin{corollary}\label{cor:83.15}
Let $p\equiv1\pmod5$ and $i\in\{1,2\}$, and assume \eqref{eq:B1i}.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G_i(X,Y)=\lambda_i^{-1}(\lambda_i(X)+\lambda_i(Y))$ is a formal group law with coefficients in $\Q\cap\Z_{(p)}$
  and logarithm $\lambda_i$; $\kappa_i:=\mathcal L_{\varpi_i}^{-1}\circ\lambda_i\in\psi+\psi^2\Zp[[\psi]]$ is a strict
  isomorphism of $G_i$ onto the Lubin--Tate group with logarithm $\mathcal L_{\varpi_i}$; and
  $\varphi_i=\lambda_i^{-1}(\varpi_i\lambda_i)\in\Zp[[\psi]]$ satisfies $\lambda_i\circ\varphi_i=\varpi_i\lambda_i$ and
  $\varphi_i\equiv\psi^p\bmod p$.  Moreover $\lambda_i(\zeta\psi)=\zeta\lambda_i(\psi)$ for $\zeta\in\mu_5$.
\item The series $\lambda_i$ converges on $\mathcal D$, and for every algebraic $x\in\mathcal D$, $x\ne0$:
  $|\kappa_i(x)|_p=|x|_p$, $\lambda_i(x)=\mathcal L_{\varpi_i}(\kappa_i(x))$, and the numbers $\lambda_i(x)$ and
  $\kappa_i(x)$ are not both algebraic.  In particular, if $\lambda_i(x)=0$, then $\kappa_i(x)$ is transcendental.
\end{enumerate}
\end{corollary}

\begin{proof}
By \eqref{eq:B1i}, $\lambda_i$ is of type $\varpi_i$ at $p$, with $\varpi_i\in\Zp$ and $v_p(\varpi_i)=1$
(Lemma~\ref{lem:83.13}).  (a) is Corollary~\ref{cor:83.7}(a)--(c), with $G_i\in\Q[[X,Y]]$ because
$\lambda_i\in\Q[[\psi]]$; the $\mu_5$-equivariance holds because $\lambda_i$, and hence $\lambda_i^{-1}$, lies in
$\psi\,\Q[[\psi^5]]$.  (b) The first three assertions are Corollary~\ref{cor:83.7}(e).  If $\kappa_i(x)$ is algebraic,
then, as $0<|\kappa_i(x)|_p<1$ and $\varpi_i$ is algebraic (Lemma~\ref{lem:83.13}), Theorem~\ref{thm:83.1} shows
that $\lambda_i(x)=\mathcal L_{\varpi_i}(\kappa_i(x))$ is transcendental.
\end{proof}

When $0<|x|_p\le1/p$, the numbers $\lambda_1(x)$, $\lambda_2(x)$ in Corollary~\ref{cor:83.15} are those of
Proposition~\ref{prop:83.10}.

\subsection{Rational series of prescribed Honda type}
\label{sec:83.6}

The arithmetic of a logarithm at a point depends on the parameter of the formal group, as Bertrand noted
\cite[p.~1-09 and Remarque~3, p.~1-10]{Ber77dpp}.  The following construction keeps a formal group up to a rational strict
isomorphism that is integral at $p$ and at a prescribed set of further primes, and makes the value of the logarithm at a
given rational point rational.

In this subsection $p\equiv1\pmod5$, $\varpi\in\Qp$ with $v_p(\varpi)=1$, and $x\in\Qp$ with $0<|x|_p<1$; put
$\nu=v_p(x)$, a positive integer.  Let $\mathcal S$ be a set of primes $l\equiv1\pmod5$, $l\ne p$, and for each
$l\in\mathcal S$ let $\varpi_l\in\Q_l^\times$.  For $J\ge1$ let
$\mathcal M_J=\{m\ge J:\ m\equiv1\bmod5,\ p\nmid m\}=\{m_1<m_2<\cdots\}$.  Consecutive elements of $\mathcal M_J$ differ
by $5$ or $10$: the integers $\equiv1\bmod5$ are spaced by $5$, and those among them divisible by $p$ by $5p\ge55$.
For a series $c=\sum_nc_nX^n$ we put $c_{n/l}=0$ when $l\nmid n$.

\begin{theorem}\label{thm:83.16}
For every $J\ge1$ and every $y\in\Qp$ with $v_p(y)\ge m_1\nu$ there is $c=\sum_{n\ge1}c_nX^n\in\Q[[X]]$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c_n=0$ unless $n\ge J$ and $n\equiv1\bmod5$;
\item[\textup{(b)}] $c_n-\varpi^{-1}c_{n/p}\in\Zp$ for all $n\ge1$;
\item[\textup{(b$'$)}] for every $l\in\mathcal S$, $c_n-\varpi_l^{-1}c_{n/l}\in\Z_l$ for all $n\ge1$;
\item[\textup{(c)}] $0\le c_n<p^{10\nu}+\log_2n$ for all $n\ge1$; and if $v_l(\varpi_l)=1$ for every $l\in\mathcal S$,
  then $nc_n\in\Z$ for all $n$;
\item[\textup{(d)}] the series $\sum_nc_nx^n$ converges in $\Qp$, and its sum is $y$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The $p$-tails.}  Define integers $n_k$ by $n_0=1$ and, for $k\ge1$, $n_k\in[0,p^k)$ with
$n_k\equiv(p/\varpi)\,n_{k-1}\bmod p^k$; here $p/\varpi\in\Zp^\times$.  By induction each $n_k$ is prime to $p$.  Put
$\theta_k=n_k/p^k$; then $\theta_0=1$, $\theta_k\in[0,1]$, $v_p(\theta_k)=-k$, and
\begin{equation}\label{eq:83.5}
  \theta_k-\varpi^{-1}\theta_{k-1}=\frac{n_k-(p/\varpi)\,n_{k-1}}{p^k}\in\Zp\qquad(k\ge1).
\end{equation}
For $p\nmid m$ put $\epsilon_m(X)=\sum_{k\ge0}\theta_kX^{mp^k}$.  For $k\ge1$,
$v_p(\theta_kx^{mp^k})-v_p(x^m)=m(p^k-1)\nu-k>0$, so $\epsilon_m(x)$ converges in $\Qp$ and
\begin{equation}\label{eq:83.6}
  \epsilon_m(x)=p^{m\nu}\epsilon_m^\circ\qquad\text{with }\epsilon_m^\circ\in\Zp^\times.
\end{equation}

\emph{The coefficients $\beta_m$.}  For $m\in\mathcal M_J$, in increasing order, define $\beta_m\in\Q\cap\Z_{(p)}$ as
follows.  For each $l\in\mathcal S$ with $l\mid m$ and $m/l\in\mathcal M_J$, let $\pi_{m,l}\in\Z[1/l]\cap[0,1)$ be the
representative of the class of $\varpi_l^{-1}\beta_{m/l}$ in $\Q_l/\Z_l=\Z[1/l]/\Z$; all other $\pi_{m,l}$ are $0$.
Put $g_m=\sum_{l\in\mathcal S,\,l\mid m}\pi_{m,l}$, a finite sum with $0\le g_m\le\omega_m\le\log_2m$, where $\omega_m$
is the number of prime factors of $m$, and $g_m\in\Z_{(p)}$ since each $l\ne p$; and put $\beta_m=g_m+i_m$, with
$i_m\in\Z$ chosen below.  Whatever the $i_m$,
\begin{equation}\label{eq:83.7}
  \beta_m-\varpi_l^{-1}\beta_{m/l}\in\Z_l\ \ \text{if }l\mid m,\ m/l\in\mathcal M_J;\qquad
  \beta_m\in\Z_l\ \ \text{if }l\nmid m\text{ or }m/l<J\qquad(l\in\mathcal S),
\end{equation}
because the other $\pi_{m,l'}$ lie in $\Z[1/l']\subset\Z_l$.  Note that $m/l\equiv1\bmod5$ and $p\nmid m/l$
automatically, so $m/l\notin\mathcal M_J$ only when $m/l<J$.

\emph{The series.}  Put $c=\sum_{m\in\mathcal M_J}\beta_m\epsilon_m(X)$.  Each $n\ge1$ is $mp^k$ for a unique pair
$(m,k)$ with $p\nmid m$, and $c_n=\beta_m\theta_k$ if $m\in\mathcal M_J$, $c_n=0$ otherwise.  (a): $n=mp^k\equiv
m\equiv1\bmod5$ because $p\equiv1\bmod5$, and $n\ge m\ge J$.  (b): for $k\ge1$,
$c_n-\varpi^{-1}c_{n/p}=\beta_m(\theta_k-\varpi^{-1}\theta_{k-1})\in\Zp$ by~\eqref{eq:83.5}; for $k=0$ it is
$\beta_m\in\Zp$; and both terms vanish if $m\notin\mathcal M_J$.  (b$'$): let $l\in\mathcal S$ and $n=mp^k$.  If
$l\nmid n$, then $c_{n/l}=0$, and $c_n\in\Z_l$ by~\eqref{eq:83.7}, as $\theta_k\in\Z[1/p]\subset\Z_l$.  Let $l\mid n$,
so that $l\mid m$ and $n/l=(m/l)p^k$.  If $m\notin\mathcal M_J$ and $c_{n/l}\ne0$, then $m/l\in\mathcal M_J$, so
$m\ge J$, $p\nmid m$ and $m\equiv l\cdot(m/l)\equiv1\bmod5$, that is $m\in\mathcal M_J$, a contradiction; so both terms
vanish.  If $m\in\mathcal M_J$, then $c_n-\varpi_l^{-1}c_{n/l}$ is $\theta_k(\beta_m-\varpi_l^{-1}\beta_{m/l})$ or
$\theta_k\beta_m$, which lie in $\Z_l$ by~\eqref{eq:83.7}.

\emph{The digits $i_m$.}  Put $\rho_1=y$, so $v_p(\rho_1)\ge m_1\nu$.  Suppose that $\beta_{m_1},\dots,\beta_{m_{j-1}}$
have been chosen and that $\rho_j:=y-\sum_{i<j}\beta_{m_i}\epsilon_{m_i}(x)$ satisfies $v_p(\rho_j)\ge m_j\nu$.  With
$m=m_j$ and $m^+=m_{j+1}$, choose the integer $i_m\in[0,p^{(m^+-m)\nu})$ with
\begin{equation}\label{eq:83.8}
  i_m\equiv(\epsilon_m^\circ)^{-1}\rho_j\,p^{-m\nu}-g_m\bmod p^{(m^+-m)\nu};
\end{equation}
the right side lies in $\Zp$.  By~\eqref{eq:83.6}, $\beta_m\epsilon_m(x)\equiv\rho_j\bmod p^{m^+\nu}$, so
$v_p(\rho_{j+1})\ge m_{j+1}\nu$.  Since $m^+-m\le10$, $0\le i_m<p^{10\nu}$.  The choice is consistent: $g_m$ uses only
$\beta_{m/l}$ with $m/l<m$, which are already fixed.

(d): the family $(\beta_m\theta_kx^{mp^k})_{m,k}$ has valuations at least $mp^k\nu-k$, which tend to infinity, so it is
summable in $\Qp$, and $\sum_nc_nx^n=\sum_m\beta_m\epsilon_m(x)=\lim_j(y-\rho_{j+1})=y$.  (c): $0\le c_n=\beta_m\theta_k\le
\beta_m=g_m+i_m<\log_2m+p^{10\nu}\le\log_2n+p^{10\nu}$.  If $v_l(\varpi_l)=1$ for all $l\in\mathcal S$, induction on $m$
gives $l^{v_l(m)}\beta_m\in\Z_l$ for $l\in\mathcal S$: the $l$-adic denominator of $\pi_{m,l}$ is that of
$\varpi_l^{-1}\beta_{m/l}$, at most $l^{1+v_l(m/l)}=l^{v_l(m)}$; and $\beta_m\in\Z_{(q)}$ for every prime
$q\notin\mathcal S$.  So $m\beta_m\in\Z$, and $nc_n=(m\beta_m)(p^k\theta_k)=(m\beta_m)n_k\in\Z$.
\end{proof}

\begin{proposition}\label{prop:83.17}
Assume moreover that $x=p/(p+1)$, so that $\nu=1$ and $p\ge11$, and that $J\ge6$.  Then, for every $y$ as in
Theorem~\ref{thm:83.16}, the series $c$ can be chosen so that (a), (b), (b$'$) and (d) hold, and moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\setcounter{enumi}{4}
\item $|c_n|\le2p^{10}$ for all $n$, and $nc_n\in\Z$ for all $n$ if $v_l(\varpi_l)=1$ for every $l\in\mathcal S$;
\item the series $\sum_nc_nx^n$ converges absolutely in $\R$, and its real sum is $0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $R=p^{10}$.  In the proof of Theorem~\ref{thm:83.16}, the digit $i_m$ enters (b), (b$'$), (d) and the
induction for $nc_n\in\Z$ only through its class modulo $p^{(m^+-m)}$, which divides $R$, and through $i_m\in\Z$
(the classes $\pi_{m',l}$ for $m'>m$ are computed from the $\beta_{m'/l}$ actually chosen).  So every integer
$i_m\equiv i^\circ\bmod R$, where $i^\circ$ is a solution of~\eqref{eq:83.8}, may be used, and those properties
persist.

In $\R$ put $e_m=\epsilon_m(x)=\sum_k\theta_kx^{mp^k}$ (the same rational coefficients, at the real number $x$).  As
$\theta_0=1$ and $0\le\theta_k\le1$, and $p^k-1\ge k(p-1)$,
\[
  x^m\le e_m\le x^m\bigl(1+\delta_m\bigr),\qquad\delta_m=\frac{x^{m(p-1)}}{1-x^{m(p-1)}} .
\]
For $m\ge6$ and $p\ge11$, $x^{m(p-1)}=(1-\tfrac1{p+1})^{m(p-1)}\le e^{-m(p-1)/(p+1)}\le e^{-5}<0.0068$, so
$\delta_m<0.007$; and as consecutive elements of $\mathcal M_J$ differ by at most $10$,
\[
  \frac{e_{m_j}}{e_{m_{j-1}}}\ge\frac{x^{10}}{1.007}\ge\frac{(11/12)^{10}}{1.007}>\frac13 .
\]
Put $\Sigma_0=0$ and $\Sigma_j=\sum_{i\le j}\beta_{m_i}e_{m_i}$.  At step $j$ choose $\beta_{m_j}=g_{m_j}+i^\circ+tR$ with
$t\in\Z$ such that $\beta_{m_j}$ is nearest to $-\Sigma_{j-1}/e_{m_j}$; as the candidates are spaced by $R$,
$|\Sigma_j|\le(R/2)e_{m_j}$.  Then $|\beta_{m_j}|e_{m_j}\le|\Sigma_j|+|\Sigma_{j-1}|\le(R/2)e_{m_j}+(R/2)e_{m_{j-1}}
<(R/2)e_{m_j}+(3R/2)e_{m_j}$, so $|\beta_{m_j}|\le2R$ (for $j=1$, $\Sigma_0=0$), and $|c_n|=|\beta_m|\theta_k\le2R$.
Absolute convergence: $\sum_n|c_n|x^n=\sum_m|\beta_m|e_m\le2R\,(1.007)\sum_mx^m<\infty$.  So the real sum is
$\sum_m\beta_me_m=\lim_j\Sigma_j$, and $|\Sigma_j|\le(R/2)e_{m_j}\to0$.
\end{proof}

\begin{corollary}\label{cor:83.18}
Let $p\equiv1\pmod5$ and $i\in\{1,2\}$, and assume \eqref{eq:B1i}.  Let $x\in\Q$, $x\ne0$, with $v_p(x)\ge1$.  Let
$\mathcal S$ be a set of primes $l\equiv1\pmod5$, $l\ne p$, and for $l\in\mathcal S$ let $\varpi_l\in\Q_l$ with
$v_l(\varpi_l)=1$ and $\lambda_i(\psi)-\varpi_l^{-1}\lambda_i(\psi^l)\in\Z_l[[\psi]]$.  Let $J\ge6$, and let $r\in\Q$
with $v_p(r-\lambda_i(x))\ge m_1v_p(x)$.  Then there is $\tilde\lambda\in\Q[[\psi]]$ with:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\tilde\lambda\in\psi+\psi^6\Q[[\psi^5]]$, $\tilde\lambda\equiv\lambda_i\bmod\psi^J$, and
  $\tilde\lambda(\zeta\psi)=\zeta\tilde\lambda(\psi)$ for $\zeta\in\mu_5$;
\item $\tilde\lambda(\psi)-\varpi_i^{-1}\tilde\lambda(\psi^p)\in\Zp[[\psi]]$, and
  $\tilde\lambda(\psi)-\varpi_l^{-1}\tilde\lambda(\psi^l)\in\Z_l[[\psi]]$ for every $l\in\mathcal S$;
\item the coefficients $c_n$ of $\tilde\lambda-\lambda_i$ are rational, with $0\le c_n<p^{10v_p(x)}+\log_2n$ and
  $nc_n\in\Z$; and $\tilde\lambda-\lambda_i$ converges on the open unit discs of $\C$ and of $\Cp$;
\item $\tilde\lambda$ converges at $x$ in $\Cp$, and $\tilde\lambda(x)=r$;
\item the conclusions of Corollary~\ref{cor:83.7}(a)--(c) hold for $\tilde\lambda$ and $\varpi_i$: the formal group
  law $G_{\tilde\lambda}$ has coefficients in $\Q\cap\Z_{(p)}$, $\kappa_{\tilde\lambda}=\mathcal L_{\varpi_i}^{-1}\circ
  \tilde\lambda\in\psi+\psi^2\Zp[[\psi]]$ is a strict isomorphism onto the same Lubin--Tate group as $\kappa_i$, and
  $\varphi_{\tilde\lambda}=\tilde\lambda^{-1}(\varpi_i\tilde\lambda)$ is a lift of Frobenius; and
  $\iota=\tilde\lambda^{-1}\circ\lambda_i\in\psi+\psi^J\Q[[\psi]]$ has coefficients in $\Z_{(p)}$ and in $\Z_{(l)}$ for
  every $l\in\mathcal S$, so it is a strict isomorphism of $G_i$ onto $G_{\tilde\lambda}$ over these rings, tangent to
  the identity to order $J$;
\item if $x=p/(p+1)$, then $\tilde\lambda$ can be chosen so that (1), (2), (4) and (5) hold, (3) holds with
  $|c_n|\le2p^{10}$ in place of $0\le c_n<p^{10v_p(x)}+\log_2n$, and the series $\sum_nc_nx^n$ converges absolutely in
  $\R$ with sum $0$; so, if the series $\lambda_i$ converges at $x$ in $\C$, then so does $\tilde\lambda$, with the same
  sum.
\end{enumerate}
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:83.15}(b), $\lambda_i$ converges at $x$; such an $r$ exists because $\Q$ is dense in $\Qp$.
Apply Theorem~\ref{thm:83.16} with $\varpi=\varpi_i$ (Lemma~\ref{lem:83.13}), the given $\mathcal S$, $J$ and
$y=r-\lambda_i(x)$, and put $\tilde\lambda=\lambda_i+c$.  (1): $c$ is supported on exponents $n\ge J\ge6$ with
$n\equiv1\bmod5$, and $\lambda_i\in\psi\,\Q[[\psi^5]]$ has linear term $\psi$.  (2): both congruences are
$\Z_p$-linear (respectively $\Z_l$-linear) in the series, and hold for $\lambda_i$ and for $c$.  (3) is
Theorem~\ref{thm:83.16}(c) (all $v_l(\varpi_l)=1$); the coefficients are bounded in $\R$, and
$|c_n|_p=|\beta_m|_p|\theta_k|_p\le p^k\le n$ for $n=mp^k$, so $c$ converges on both open unit discs.  (4):
$\tilde\lambda(x)=\lambda_i(x)+y=r$ by Theorem~\ref{thm:83.16}(d).  (5): by (1) and (2), $\tilde\lambda$ is of type
$\varpi_i$ at $p$ and of type $\varpi_l$ at each $l\in\mathcal S$, and so is $\lambda_i$; Corollary~\ref{cor:83.7}
gives (a)--(c) for $\tilde\lambda$ and, by its part (d) at $p$ and at each $l$, the integrality of $\iota$; its
coefficients are rational, and $\iota\equiv\psi\bmod\psi^J$ because $\tilde\lambda\equiv\lambda_i\bmod\psi^J$.  (6):
Proposition~\ref{prop:83.17}.
\end{proof}

\begin{remark}\label{rem:83.19}
Thus, under \eqref{eq:B1i}, the series $\lambda_i$ and $\tilde\lambda$ share the properties (1), (2) and
(5), differ by a series as in (3) (and, at $x=p/(p+1)$, have the same complex value at $x$ when $\lambda_i$ converges
there), while $\tilde\lambda(x)$ is rational.  So these properties of $\lambda_i$, taken together, do
not imply that $\lambda_i(x)$ is irrational.  Every invariant of the formal group $G_i$ under strict isomorphisms that
are rational, integral at $p$ and at the primes of $\mathcal S$, and tangent to the identity to order $J$, is shared by
$G_{\tilde\lambda}$.  The series $\tilde\lambda$ depends on $x$.
\end{remark}

\part{Proof of the exclusion theorem}\label{part:XIV}
This part proves Theorem~\ref{thm:3.1}.  It uses \cite[Theorem~1.1]{ATG}, the classical
comparison of Section~\ref{sec:4}, and the elementary and analytic arguments written here; it
does not use the period or subspace inputs of \S\S\ref{sec:2.3}--\ref{sec:2.5}.

\section{Proof of Theorem~\ref{thm:3.1}, I: scales, fields, charts and complex approximation}
\label{sec:84}

Sections~\ref{sec:84}--\ref{sec:87} prove Theorem~\ref{thm:3.1}.  We follow the
construction of Fan and Wan \cite[\S\S3--5, 19 and Appendix~A]{FW26}, after \cite{LGK}, with the
changes described in \S\ref{sec:1.5}, and we write out every step with the present
scales.  Suppose, for a contradiction, that (i)--(iii) hold at some large prime $\ell$, with
fixed implied constants.  All the estimates below are uniform in $\ell$, $w$, $h_0$ and $S$;
``large'' means larger than a bound depending only on the fixed data and the implied constants.

The proof runs as follows.  After the scales (\S\ref{sec:84.1}), the division field and a
covering lemma (\S\ref{sec:84.2}), one chart for both comparisons (\S\ref{sec:84.3})
and a Taylor approximation of the character multipliers at the distinguished complex embedding
(\S\ref{sec:84.4}), the torsion jets are transported to the receiving places through
Lemma~\ref{lem:4.1} (\S\ref{sec:85.1}), a whole array of polynomials is corrected by one right
factor (\S\ref{sec:85.2}), and complete shifts are built and localized
(\S\ref{sec:85.3}).  These give one algebraic tensor $T$ over $F_N$ that approximates the
target tensor $Y_0$ at the distinguished embedding, by~\eqref{eq:86.2}, using the conditioned
basis of hypothesis~(i) (\S\S\ref{sec:86.1}--\ref{sec:86.4}).  After a tensor power,
exact interpolation at nodes where hypothesis~(iii) holds expresses $T^{\otimes t}$ at each
receiving place through samples built from the polynomial replacement of hypothesis~(ii),
by~\eqref{eq:86.3} (\S\ref{sec:86.5}), and hypothesis~(iii) compresses each sample
(\S\ref{sec:86.6}).  A field trace and a rounding write $Y=Y_0^{\otimes t}$ as
$\cA+Z+\cE$ with $\cA\in2^q\Z$, $Z\in2^{-m}\Z$ and $\cE$ small
(\S\S\ref{sec:87.1}--\ref{sec:87.2}).  Finally the placement argument gives
$\cP(Y)-\cP(Z)\gg U^{60}$, while~\eqref{eq:2.1} bounds this gap by $O(1)$
(\S\ref{sec:87.3}); this is the contradiction.  Sections~\ref{sec:86}
and~\ref{sec:87} use Sections~\ref{sec:84} and~\ref{sec:85} only through the data
listed in \S\ref{sec:86.0} and Lemmas~\ref{lem:84.1} and~\ref{lem:85.8}, and they prove the endgame, Proposition~\ref{prop:86.1}.

The four changes of \S\ref{sec:1.5} are carried out as follows.  The index from one auxiliary
prime (the first) is produced in \S\ref{sec:6.3}, Lemma~\ref{lem:6.4}, and used
in~\eqref{eq:86.5}.  The moving receiving space with a basis of size at most $\ell^\delta$ (the
second) is established in Lemma~\ref{lem:6.3} and used in \S\ref{sec:86.6}.  The moving test tensor, matched to precision $2^{-m^2}$
(the third), is hypothesis~(ii) of Theorem~\ref{thm:3.1}, established in Lemma~\ref{lem:6.2} and used
in \S\ref{sec:86.5}.  The bound on the transport from the comparison of Berthelot and Ogus (the
fourth) is Lemma~\ref{lem:4.1}, used in \S\ref{sec:85.1}.

\subsection{Scales}
\label{sec:84.1}

Recall $m=\ell^w$ with $1\le w\le b$, $N=m^k$, and the exponents $\alpha_0$, $\eta$, $\delta$ of
\S\ref{sec:3.2}.  One \emph{register} consists of the whole fixed list, so $d$ already
counts all pairs and all their homology ranks.  Put
\begin{gather*}
  U=\lceil(\log m)^{10k}\rceil,\quad R=2^{(\log\log m)^2},\quad l=\lceil(\log m)^3\rceil,\\
  M_{\rm j}=\lceil mR^{40}\rceil,\quad M'_{\rm j}=\lceil mR^{20}\rceil,\quad t=U^{100},
\end{gather*}
and
\[
  B_i=m\ell^{i\eta}\ (i=1,2,3),\qquad q=\lceil m\ell^{\alpha_0/2}\rceil,\qquad P=m\ell^{2\alpha_0}.
\]
All positive exponents, $\eta$ included, are fixed.  For all fixed $a,c>0$,
\begin{gather*}
  U^a=o(R),\quad R^a=o(\ell^c),\quad B_1R^a=o(B_2),\quad B_2R^a=o(B_3),\\
  B_3R^a=o(q),\quad qR^a=o(P),\quad PR^a=o(\min(N,m^2)).
\end{gather*}
Indeed $R=m^{o(1)}$ while $\ell\ge m^{1/b}$; $B_{i+1}/B_i=\ell^\eta$; $q/B_3=\ell^{\alpha_0/2-3\eta}$ with
$3\eta\le3\alpha_0/20<\alpha_0/2$; $P/q\asymp\ell^{3\alpha_0/2}$; and $P\le m^{1+2\alpha_0}$ with $2\alpha_0<1$ and
$N\ge m^2$.  So $P$ has a fixed positive excess exponent over $m$, which we keep in the box
estimate of \S\ref{sec:86.6}.  A \emph{negligible} rank fraction is one that is $o(U^{-a})$
for every fixed $a$.

\subsection{The division field}
\label{sec:84.2}

Fix the number field $F$ of \S\ref{sec:3.1}, enlarged by the fixed data as needed before
$\ell$ is chosen, with its complex embedding $\sigma_0$ and its place $v_0$.  Let $F_N/F$ be the extension generated by the coordinates of all the $N$-torsion points of the
originals and the centrals and by the $N$-th roots of unity.  Each torsion point of an abelian
variety lifts uniquely to an $N$-torsion point of its universal vector extension over the same
field: the fibre of $A^\natural\to A$ over a point is a torsor under the vector group, hence has a
rational point $\widetilde P$; then $N\widetilde P$ lies in the vector group, on which $N$ is invertible,
so $\widetilde P-\frac1N(N\widetilde P)$ is an $N$-torsion lift, and two such lifts differ by an
$N$-torsion element of the vector group, which is zero.  The same argument applies on the integral
models at $v_0$, as in Lemma~\ref{lem:4.4}(2).

\emph{Galois and degree.}  The set of all $N$-torsion points of the fixed abelian varieties and of
all $N$-th roots of unity is stable under $\Gal(\Qbar/F)$, so $F_N/F$ is normal, hence Galois, and
an element of $\Gal(F_N/F)$ is determined by its action on these points.  So $\Gal(F_N/F)$ embeds
in $\prod_j\bigl(\mathrm{Aut}(A_j[N])\times\mathrm{Aut}(A_j^\cen[N])\bigr)\times(\Z/N\Z)^\times$, and
\[
  [F_N:F]\le N^{1+2\sum_j(2g_j)^2}=m^{O(1)},
\]
since $A[N]\cong(\Z/N\Z)^{2g}$ for an abelian variety of dimension $g$ over a field of characteristic
$0$, and $N=m^k$.

\emph{Ramification.}  Let $S_{\rm bad}$ be the finite set of places of $F$ at which one of the
fixed abelian varieties has bad reduction.  If $w$ is a finite place of $F$ not in $S_{\rm bad}$ and
not dividing $N$, then by the criterion of N\'eron, Ogg and Shafarevich \cite[\S1,
Theorem~1]{ST68}, the group $A[N]$ of each fixed abelian variety $A$ is unramified at $w$, that is,
the inertia group at a place above $w$ acts trivially on it; and $F(\mu_N)/F$ is unramified at $w$
because $w\nmid N$.  Hence $F_N/F$ is unramified outside $S_{\rm bad}$, the places above $\ell$ (the
only prime dividing $N=\ell^{wk}$) and the infinite places.  Let $P_0$ be the finite set of rational
primes below $S_{\rm bad}$; it does not depend on $N$.

\emph{Root discriminant.}  For a number field $K$ write $d_K$ for the absolute value of its
discriminant, $n_K=[K:\Q]$, and ${\rm rd}(K)=d_K^{1/n_K}$.  We use two facts from
\cite[\S\S1.2--1.3]{Ser81}, for a finite extension $E/K$ of number fields of degree $n$ with relative
discriminant ideal $\mathfrak d_{E/K}$, and natural logarithms:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\log d_E=n\log d_K+\log N_{K/\Q}(\mathfrak d_{E/K})$ \cite[\S1.3, (3)]{Ser81};
\item if $E/K$ is Galois, then
  $\log N_{K/\Q}(\mathfrak d_{E/K})\le n_E(1-1/n)\sum_{q\in P(E/K)}\log q+n_E\log n$, where $P(E/K)$
  is the set of rational primes below the places of $K$ ramified in $E$
  \cite[\S1.3, Proposition~5, (6)]{Ser81}.
\end{enumerate}
The second rests on Hensel's bound for the exponent of the different at a place $w$ of $E$ over $v$
of $K$ with ramification index $e_w$, namely $e_w-1\le w(\mathfrak D_{E/K})\le e_w-1+w(e_w)$
\cite[\S1.2, Proposition~1]{Ser81}: after passing to the completions and removing the maximal
unramified subextension, a uniformizer $\varpi$ of $E_w$ is a root of an Eisenstein polynomial
$f(X)=\sum_{i=0}^{e}a_iX^i$, $a_e=1$, the different is generated by
$f'(\varpi)=\sum_{i\ge1}ia_i\varpi^{i-1}$, and the nonzero terms of this sum have valuations
$i-1+w(ia_i)\equiv i-1\pmod e$, which are pairwise distinct, so
$w(f'(\varpi))=\min_i w(ia_i\varpi^{i-1})\le w(e\varpi^{e-1})=e-1+w(e)$.

Apply (i) and (ii) with $E=F_N$, $K=F$ and $n=[F_N:F]$.  Every $q\in P(F_N/F)$ lies in
$P_0\cup\{\ell\}$, by the ramification statement.  Dividing (i) by $n_{F_N}=n\,n_F$,
\[
  \log{\rm rd}(F_N)\le\log{\rm rd}(F)+\sum_{q\in P_0}\log q+\log\ell+\log[F_N:F]=O(\log m),
\]
because $\ell\le m$ and $[F_N:F]=m^{O(1)}$, with an implied constant depending only on the fixed
data.  Thus ${\rm rd}(F_N)=m^{O(1)}$ (with binary or natural logarithms alike).

\emph{The places above $v_0$.}  For every place $v$ of $F_N$ above $v_0$ the weight of
\S\ref{sec:2.1} is $\omega_v=[(F_N)_v:\Q_p]/[F_N:\Q]$, and
$\sum_{v\mid v_0}[(F_N)_v:F_{v_0}]=[F_N:F]$.  Hence
\[
  \sum_{v\mid v_0}\omega_v=\frac{[F_{v_0}:\Q_p]\,[F_N:F]}{[F_N:\Q]}=\frac{[F_{v_0}:\Q_p]}{[F:\Q]}
  =\omega_{v_0}>0,
\]
independent of $N$, whatever the ramification of $F_N$ above $v_0$.

\begin{lemma}[A covering lemma]\label{lem:84.1}
Let $F'$ be a totally imaginary number field of degree $D'$ and root discriminant ${\rm rd}$.
Suppose given, at every place $v$, a centre and a radius $r_v$, with $r_v$ in the value group at
finite places and the ball equal to the local ring of integers at almost all places.  If
\[
  \sum_v\omega_v\log r_v\ge\log(10D'\,{\rm rd}),
\]
then some element of $F'$ lies in all the balls.
\end{lemma}

\begin{proof}
At a complex place specify one centre and use its conjugate at the paired embedding.  Clear the
local denominators and use the Chinese remainder theorem to reduce to a coset of a fractional
ideal $\mathfrak b$ of normalized norm $\nu(\mathfrak b)=\prod_{v\nmid\infty}r_v^{-\omega_v}$.  In the
Minkowski embedding, with complex components scaled by $\sqrt2$, divide the infinite coordinates
by their radii.  By trace duality with the different $\mathfrak D$, the dual lattice is the
conjugate embedding of $\mathfrak b^{-1}\mathfrak D^{-1}$, scaled by the radii.  The lower bound for
the absolute norm of a nonzero element of that ideal and the arithmetic--geometric mean inequality
bound its shortest vector:
\[
  \lambda\ge\sqrt{D'}\,\prod_vr_v^{\omega_v}/{\rm rd}\ge10D'^{3/2}.
\]
Put $s=1/(2\sqrt{D'})$.  The sum of $\exp(-\pi s^2\|y\|^2)$ over nonzero dual vectors $y$ is less
than $1/4$: the shell $j\lambda\le\|y\|<(j+1)\lambda$ contains at most $(2j+3)^{D'}$ points for $j\ge1$,
by packing disjoint balls of radius $\lambda/2$, and is empty for $j=0$.  The same holds for
$\sqrt2s$.  By Poisson summation, on any translate of the primal lattice the sum of
$\exp(-\pi\|x\|^2/s^2)$ lies between $\frac34s^{D'}/\det$ and $\frac54s^{D'}/\det$, and likewise at
$\sqrt2s$.  If all points of the translate had norm greater than $1$, the first sum would be at
most $\exp(-\pi/(2s^2))$ times the second, so $\frac34\le\frac54\,2^{D'/2}e^{-2\pi D'}$, which is
false.  Undo the scaling.
\end{proof}

\subsection{One chart for both comparisons}
\label{sec:84.3}

Fix one pair of the list, with base $S$, abelian scheme $\cA\to S$ of relative dimension $g$, and
sections $s_0,s_1\in S(\cO_{F,(v_0)})$ with common reduction $\bar x$, as in (D1).  Write
$R=\cO_{F,(v_0)}$, a discrete valuation ring with residue field $\kappa$, and $A_{\bar x}=\cA_{\bar x}$.
All choices in this subsection are made once, before $\ell$, and may differ from pair to pair;
for the product of the list we take products of the charts.  Enlarging $F$ by a finite extension,
unramified at $v_0$, is allowed and does not change (D1); we do so once below.  It also preserves hypotheses
(i)--(iii) of Theorem~\ref{thm:3.1}: for a finite extension $F'$ fixed before $\ell$, the
receiving places and outgoing embeddings of $F'F_N$ restrict to those of $F_N$, the matchings $G_0$ are
defined over $F_N$, the normalized sizes of \S\ref{sec:2.1} do not change, $H$ keeps its
coefficients in $F\subseteq F'$, and $K_*$ is unchanged by Lemma~\ref{lem:4.1}(3) and \cite[(2.7)]{BO83}.

\begin{lemma}[One chart]\label{lem:84.2}
After replacing $S$ by an affine open neighbourhood of $\bar x$ and $F$ by a finite extension
unramified at $v_0$, there are a closed immersion $\cA\hookrightarrow\mathbb P^n_S$ over $S$, linear forms
$h,h_1,\dots,h_g$ with coefficients in $R$, a polynomial $\Delta\in F[t_1,\dots,t_g]$, and an integer
$d\ge\max(1,\deg\Delta)$, with the following properties, where $\Phi(X_0,\dots,X_g)=X_0^{d}\,c\Delta(X_1/X_0,\dots,X_g/X_0)$
for a constant $c\in F^\times$ making the coefficients of $c\Delta$ lie in $R$ with one of them a unit,
and $\varsigma=h\cdot\Phi(h,h_1,\dots,h_g)$, a section of $\cO(d+1)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(No common zero.)}  On each of the fibres $A=\cA_{s_1}\otimes F$ (original),
  $A^\cen=\cA_{s_0}\otimes F$ (central) and $A_{\bar x}$ (special), the forms $h,h_1,\dots,h_g$ have no
  common zero, and $\pi=[h:h_1:\cdots:h_g]$ is a finite surjective morphism onto $\mathbb P^g$.
\item \textup{(Trace form.)}  Let $U_h=A\cap\{h\ne0\}$ and $t_i=h_i/h$.  There are
  $b'_1,\dots,b'_e\in\cO(U_h)$ forming a basis of $F(A)$ over $F(t)$, and
  $G_{ij}=\Tr_{F(A)/F(t)}(b'_ib'_j)$ lies in $F[t]$, with $\Delta=\det G\ne0$.  There is a nonzero
  $\beta\in F[t]$ such that, for every embedding $F\hookrightarrow\C$ and every $t\in\C^g$ with
  $\beta(t)\ne0$, the fibre $\pi^{-1}(t)$ consists of $e$ distinct points $x_1,\dots,x_e$ and
  $G_{ij}(t)=\sum_kb'_i(x_k)b'_j(x_k)$.
\item \textup{(The chart.)}  The open subscheme $\mathcal U=\cA\cap\{\varsigma\ne0\}$ is affine, the
  vector-group torsor $\cA^\natural|_{\mathcal U}\to\mathcal U$ is trivial, and
  $\mathcal U^\natural=\cA^\natural|_{\mathcal U}\cong\mathcal U\times\A^g$ is affine.  Its coordinate ring is
  generated over $\cO(S)$ by the functions $y_k/h$, the function $h^d/\Phi(h,h_1,\dots,h_g)$ and $g$
  affine vector coordinates $b_1,\dots,b_g$; together with generators of $\cO(S)$ over $R$ these
  are the \emph{generators} of the chart, and every function of the form $P(y/h)$, with $P$ a
  polynomial with coefficients in $R$, is a polynomial in them with coefficients in $R$.
\item \textup{(Polar divisors.)}  The complement $\cA\smallsetminus\mathcal U$ is the zero scheme of
  $\varsigma$.  On each of the three fibres of \textup{(1)}, $\varsigma$ is not identically zero, so its
  zero scheme there is an effective divisor, a hypersurface section in the projective embedding,
  hence ample; we call it the \emph{polar divisor} of that fibre.  The polar divisor of $A$ and of
  $A^\cen$ has, as special fibre in the abelian scheme $\cA_{s_1}$, resp. $\cA_{s_0}$, over $R$, the
  zero scheme of $\varsigma$ on $A_{\bar x}$, a proper closed subset.  In particular the reduced open
  sets $A_{\bar x}\smallsetminus\{\varsigma=0\}$ of the original and the central chart coincide.
\item \textup{(On the original fibre.)}  $\mathcal U\cap A=U_h\cap\{\Delta(t)\ne0\}$; the functions
  $t_i$, $b'_i$ and $\Delta(t)^{-1}$ are regular there, and fixed $R$-multiples of $t_i$ and $b'_i$ are
  restrictions of polynomials in the generators with coefficients in $R$, while $\Delta(t)^{-1}$ is $c$
  times the restriction of the generator $h^d/\Phi$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Projective embedding.}  The base $S$ is smooth over the regular ring $R$, hence regular
\cite[Tag~07NF]{Stacks}, and so is $\cA$, which is smooth over $S$.  Replace $S$ by a connected affine open
neighbourhood of $\bar x$; being normal, Noetherian and connected, it is integral \cite[Tag~033M]{Stacks},
with generic point $\eta$.  The generic fibre $\cA_\eta$ is projective \cite[Tag~0BFA]{Stacks}; let $D_\eta$
be the zero scheme of a nonzero section of a very ample line bundle on it, an ample effective divisor, and
let $D$ be the closure in $\cA$ of its Weil divisor.  The scheme $\cA$ is regular and connected (it is
proper and flat over the connected $S$, with geometrically connected fibres and a section), hence
integral, and its local rings are factorial \cite[Tag~0AG0]{Stacks}, so $D$ is a Cartier divisor
\cite[Tag~0BE9]{Stacks}, and $\cL=\cO_\cA(D)$
restricts to $\cO_{\cA_\eta}(D_\eta)$ on $\cA_\eta$.  Let $s\in S$.  As $\cL$ is flat over the connected base $S$,
$\chi(\cA_s,\cL_s)=\chi(\cA_\eta,\cL_\eta)$ \cite[Tag~0B9T]{Stacks}; and as $s$ lies in the closure of
$\eta$, $h^0(\cA_s,\cL_s)\ge h^0(\cA_\eta,\cL_\eta)\ge1$ by upper semicontinuity \cite[Tag~0BDN]{Stacks}.
Since $\cL_\eta$ is ample, $K(\cL_\eta)$ is finite \cite[(2.19)]{vdGM}, so
$\chi(\cL_\eta)^2=\deg\varphi_{\cL_\eta}\ne0$ \cite[(9.11)]{vdGM}.  Hence $\chi(\cL_s)\ne0$, so $\cL_s$ is
non-degenerate, that is $K(\cL_s)$ is finite (a degenerate bundle has $\chi=0$, by
\cite[(9.11)]{vdGM}), and $\cL_s$, having a nonzero section, is ample \cite[(2.22)]{vdGM}.  Taking
$s=\bar x$, $\cL$ is ample relative to an open neighbourhood $V$ of $\bar x$ \cite[Tag~0D2S]{Stacks}.
Replacing $S$ by an affine open neighbourhood of $\bar x$ in $V$, the morphism $\cA\to S$ is proper with an
$S$-ample invertible sheaf, and $\cO_S$ is ample as $S$ is affine, so there is a closed immersion
$\cA\hookrightarrow\mathbb P^n_S$ over $S$ \cite[Tag~0B45, (6)$\Rightarrow$(2)]{Stacks}.
When $g=1$ one may take $\cL=\cO_\cA(e(S))$ for the zero section $e$: it is a regular immersion
\cite[Tag~067R]{Stacks}, and $e(S)\to S$ is an isomorphism, so $e(S)$ is a relative effective Cartier
divisor \cite[Tag~0B9D]{Stacks}; its pull-back to each fibre is the rational point $e(s)$
\cite[Tag~056Q]{Stacks}, of degree~$1$ \cite[Tag~0AYY]{Stacks}, so $\cL_s$ is ample
\cite[Tag~0B5X]{Stacks}, and one concludes with \cite[Tags~0D2S and~0B45]{Stacks} as above.
Write $y_0,\dots,y_n$ for the homogeneous
coordinates.  The sections $s_0,s_1$ still factor through $S$, since open
sets are stable under generization.

\emph{The forms.}  Let $\bar k$ be an algebraic closure of $\kappa$.  We choose linear forms $\bar h,\bar
h_1,\dots,\bar h_g$ over $\bar k$ with no common zero on $A_{\bar x}\otimes\bar k$.  Take $\bar h$ not
identically zero on the irreducible variety $A_{\bar x}\otimes\bar k$; then $Z_0=A_{\bar x}\cap\{\bar h=0\}$ is a
proper closed subset, of dimension at most $g-1$.  Given $Z_{i-1}$ of dimension at most $g-i$, its
irreducible components are finitely many nonempty closed sets, and the linear forms vanishing
identically on a given one form a proper subspace of $\bar k^{\,n+1}$; an infinite field is not a
finite union of proper subspaces, so there is $\bar h_i$ vanishing identically on none of them, and
$Z_i=Z_{i-1}\cap\{\bar h_i=0\}$ has dimension at most $g-i-1$, because a proper closed subset of an
irreducible variety has smaller dimension.  After $g$ steps $Z_g=\emptyset$.  All these forms are
defined over a finite extension $\kappa'$ of $\kappa$.  Let $\bar\alpha$ generate $\kappa'$ over $\kappa$, let $f\in R[X]$ be a monic lift of
its minimal polynomial, and replace $F$ by $F(\alpha)$ for a root $\alpha$ of $f$.  Since $\bar f$ is
irreducible and separable, $f$ is irreducible over $F_{v_0}$ by Hensel's lemma, so $F(\alpha)/F$ has a
unique place above $v_0$; it is unramified, with residue field $\kappa'$.  Lift the forms to linear forms $h,h_1,\dots,h_g$ with
coefficients in $R$.

\emph{(1).}  The set of points $s\in S$ over which $h,h_1,\dots,h_g$ have a common zero in $\cA_s$ is the
image of the closed set $\cA\cap\{h=h_1=\cdots=h_g=0\}$ under the proper map $\cA\to S$, hence closed,
and it does not contain $\bar x$.  Shrinking $S$ to an affine open neighbourhood of $\bar x$ in its
complement, the forms have no common zero on any fibre, in particular on $A$, $A^\cen$ and $A_{\bar x}$
(the generic points of $s_0,s_1$ lie in every open set containing $\bar x$).  On each of these fibres
$\pi$ is then a morphism to $\mathbb P^g$.  Its fibres are finite: if an irreducible curve $Y'$ lay in
$\pi^{-1}(q)$, choose $i$ with $q_i\ne0$; on $Y'$ every $h_j$ (with $h_0=h$) equals $(q_j/q_i)h_i$, so $Y'$
does not meet $\{h_i=0\}$, since the forms have no common zero; then $Y'$ is closed in the affine
space $\mathbb P^n\smallsetminus\{h_i=0\}$ and proper, hence finite, a contradiction.  A proper morphism
with finite fibres is finite \cite[Tag~02LS]{Stacks}.  Its image is closed and of dimension $g$, so
$\pi$ is onto $\mathbb P^g$.

\emph{(2).}  $U_h=\pi^{-1}(\A^g)$ is affine, being closed in the affine space $\{h\ne0\}$, and finite over
$\A^g$, so $\cO(U_h)$ is a finite $F[t]$-module and a domain with fraction field $F(A)$; the extension
$F(A)/F(t)$ is finite, of some degree $e$, and separable since the characteristic is $0$.  Every element of
$F(A)$ is a quotient $a/c$ with $a\in\cO(U_h)$ and $0\ne c\in F[t]$, because $\cO(U_h)\otimes_{F[t]}F(t)$ is
a domain finite over the field $F(t)$, hence a field, hence equal to $F(A)$; so a basis of $F(A)/F(t)$
can be scaled into $\cO(U_h)$.  Each $b'_ib'_j$ is integral over $F[t]$, so its trace, a sum of
conjugates integral over $F[t]$, is integral over $F[t]$ and lies in $F(t)$; as $F[t]$ is integrally closed,
$G_{ij}\in F[t]$.  For a primitive element $\vartheta$ with conjugates $\vartheta_1,\dots,\vartheta_e$ in an
algebraic closure, the Gram matrix of the trace form in the basis $1,\vartheta,\dots,\vartheta^{e-1}$ is
$V^{\mathsf T}V$ with $V=(\vartheta_k^{\,i})$, whose determinant is $\prod_{k<k'}(\vartheta_k-\vartheta_{k'})^2\ne0$; so
the trace form is nondegenerate and $\Delta\ne0$.  For the last assertion: by generic freeness and
generic smoothness in characteristic $0$, there is a nonzero $\beta\in F[t]$ such that over
$W=\{\beta\ne0\}$ the module $\cO(U_h)[1/\beta]$ is free of rank $e$ over $F[t][1/\beta]$ and $\pi$ is étale.
For $t\in W(\C)$ the fibre algebra $\cO(U_h)\otimes_{F[t]}\C$ is then étale of dimension $e$ over $\C$, that
is $\C^e$, the functions on $e$ distinct points $x_1,\dots,x_e$; the trace of multiplication by
$\phi\in\cO(U_h)$ on a free module commutes with base change, and on the fibre it is
$\sum_k\phi(x_k)$; and over $F(t)$ it is the field trace.  Taking $\phi=b'_ib'_j$ gives the claim.

\emph{(3) and (5).}  Take $d=\max(1,\deg\Delta)$; then $\Phi$ is a form of degree $d$.  The function $\varsigma/h^{d+1}=\Phi(h,h_1,\dots,h_g)/h^d=c\Delta(h_1/h,\dots,h_g/h)$ is
regular on the affine scheme $\cA\cap\{h\ne0\}$, closed in $\{h\ne0\}\subset\mathbb P^n_S$, and
$\mathcal U$ is its principal open set, hence affine; its coordinate ring is generated over $\cO(S)$
by the $y_k/h$ and by $h^d/\Phi$.  The vector kernel of $\cA^\natural\to\cA$ is the vector group of a
locally free $\cO_S$-module of rank $g$ \cite[p.~1]{FM22}, which is free after shrinking $S$ further;
the torsor $\cA^\natural|_{\cA\cap\{h\ne0\}}$ under $\mathbb G_a^g$ is classified by
$H^1(\cA\cap\{h\ne0\},\cO)^g$, which vanishes as $\cA\cap\{h\ne0\}$ is affine \cite[Tag~01XB]{Stacks}.
Fix a section $\sigma$ over $\cA\cap\{h\ne0\}$; it restricts to the trivialization on $U_h$ used in
\S\ref{sec:84.4} and, on $\mathcal U$, gives
$\mathcal U^\natural\cong\mathcal U\times\A^g$ with vector coordinates $b_1,\dots,b_g$.  The statement about
$P(y/h)$ is clear.  On the original fibre $\mathcal U\cap A=U_h\cap\{\Delta(t)\ne0\}$ by definition, and
$\Delta(t)^{-1}=c\cdot(h^d/\Phi)|_A$.  Since $U_h$ is closed in the affine space $\{h\ne0\}$, its coordinate
ring is generated by the $y_k/h$; so each $b'_i$ and each $t_i$ is $P_i(y/h)|_A$ for a polynomial $P_i$ with
coefficients in $F$, and a fixed multiple of it has coefficients in $R$.

\emph{(4).}  Away from $\{h=0\}$, $\{\varsigma=0\}=\{\Phi(h,\dots)=0\}$, and on $\{h=0\}$ the section $\varsigma$
vanishes; so $\cA\smallsetminus\mathcal U=\{\varsigma=0\}$.  On each of the three fibres the $t_i$ are
algebraically independent, because $\pi$ restricted to $\{h\ne0\}$ is finite onto $\A^g$, so the nonzero
polynomial $c\Delta$, and its reduction $\overline{c\Delta}\ne0$ (a coefficient is a unit), do not vanish
identically in the $t_i$; with $h\not\equiv0$ this shows $\varsigma\not\equiv0$ on each fibre.  The fibres are
integral, so the zero schemes are effective Cartier divisors; they are hypersurface sections of degree
$d+1$, and $\cO(d+1)$ restricted to the fibre is very ample.  The abelian scheme $\cA_{s_i}=s_i^*\cA$ over $R$
is closed in $\mathbb P^n_R$, and the zero scheme of $\varsigma$ on it has special fibre the zero scheme of $\varsigma$
on $A_{\bar x}$, which is proper because $\varsigma\not\equiv0$ there.  Both $s_0$ and $s_1$ reduce to $\bar x$,
which gives the last assertion.
\end{proof}

\emph{Frames.}  Use relative bases of the tangent bundle at the identity, that is the frame $e$ of
(H6); at the two end points they differ from the fixed algebraic Lie frames of (D2) by fixed
matrices in $\GL_{2g}(F)$.

\emph{Derivatives.}  Let $x_1,\dots,x_r$ be the generators of the chart, so $\cO(\mathcal U^\natural\otimes F)
=F[x_1,\dots,x_r]/\mathcal I$.  Each invariant vertical vector field $X_k$ of
Lemma~\ref{lem:85.1}, and the horizontal lift $\partial$ of $D_a$, is a derivation of the sheaf of
functions of $\cA^\natural_F$ and so restricts to a derivation $\theta$ of $\cO(\mathcal U^\natural\otimes F)$; choose
polynomials $P_{\theta,i}\in F[x]$ representing $\theta(x_i)$, of degree at most $\delta_0$, and a fixed integer
$d_0\ge1$ with $d_0P_{\theta,i}$ integral.  The derivation $\tilde\theta=\sum_iP_{\theta,i}\,\partial/\partial x_i$ of
$F[x]$ maps $\mathcal I$ into $\mathcal I$ and induces $\theta$: for $q\in\mathcal I$, the image of $\tilde\theta q$ in the
quotient is $\sum_i\overline{\partial q/\partial x_i}\,\theta(\bar x_i)=\theta(\bar q)=0$.  We compute with these
polynomial representatives throughout.  If $f\in F[x]$ has degree $b_0$ and coefficients whose absolute
values, at a given complex embedding, sum to $\Sigma$, then each monomial $x^\mu$ of degree $b\le b_0$ gives
$\tilde\theta x^\mu=\sum_i\mu_ix^{\mu-e_i}P_{\theta,i}$, of degree at most $b-1+\delta_0$ and coefficient sum at most
$b\,c_0$, where $c_0$ bounds the coefficient sums of the $P_{\theta,i}$ at every embedding.  By induction, a
word of length $a$ in the fixed derivations maps $f$ to a polynomial of degree at most $b_0+a\delta_0$ and
coefficient sum at most
\[
  \Sigma\prod_{s=0}^{a-1}c_0\,(b_0+s\delta_0)\le\Sigma\,\bigl(C(1+a+b_0)\bigr)^a,
\]
and multiplies the common denominator by at most $d_0^{\,a}$.  In jets and Taylor truncations we divide by
$\alpha!$ or by $a!$; the factorials through orders $a_j$ are cleared jointly by $\prod_ja_j!$.  Products of
the charts of the fixed list, and joint jets, satisfy the same bounds with other constants.

\subsection{A complex approximation by Taylor polynomials}
\label{sec:84.4}

This step uses the finite projection of \cite[Lemma~19.4]{FW26} and a direct analytic trace,
which avoids approximating a varying analytic section in a varying space of global sections.

On each original complex universal vector extension the Lie exponential has kernel the homology
lattice, and the matrix $\Omega$ with these periods as columns is invertible.  Use real torus
coordinates $\theta$ in a fixed basis on the compact real subgroup, so that $\Omega\theta$
exponentiates to the indicated point; the torsion labels are $\theta\in N^{-1}\Z^{2g}/\Z^{2g}$.  In
complex increments $\xi$, measured in the algebraic Lie frame, the character of integral frequency
$r$, $\|r\|_\infty\le m$, is
\[
  \exp\bigl(\tau r(\theta+\Omega^{-1}\xi)\bigr).
\]
It descends to a holomorphic group character, by integrality of the periods.  On the affine chart
it is $\exp(L_r(b))f_r(x)$, where $x$ is the abelian base point, $L_r$ is a complex linear form of
norm $O(m)$ and $f_r$ is a single-valued holomorphic function on all of $U_h(\C)$; we use the
original trivialization on $U_h$, before the extra inversion.

\emph{Metrics.}  Fix the projective embedding of Lemma~\ref{lem:84.2} and, for a homogeneous form
$\phi$ of degree $\delta$ and $x\in A(\C)$ with coordinates $y$, put
$\|\phi\|(x)=|\phi(y)|/\|y\|^{\delta}$, with $\|y\|$ the Euclidean norm; this is independent of the choice
of $y$, continuous, and, after scaling $\phi$ by a fixed constant, at most $1$.  These are the fixed
smooth metrics; all compactness arguments below are on $A(\C)$ and on the finitely many conjugate,
central and original models, which are compact.

\begin{lemma}\label{lem:84.3}
There is $C$ such that for all $r$ with $\|r\|_\infty\le m$ and all $0<a<1$,
$\sup\{\log^+|f_r(x)|:\ x\in U_h(\C),\ \|h\|(x)\ge a\}\le Cma^{-C}$.
\end{lemma}

\begin{proof}
Write a point of $A^\natural(\C)=\Lie A^\natural(\C)/\Omega\Z^{2g}$ as the image of $z\in\C^{2g}$ and put
$\eta(z)=\mathrm{Im}(\Omega^{-1}z)\in\R^{2g}$.  Changing $z$ by a period changes $\Omega^{-1}z$ by an integer vector,
so $\eta$ is a well-defined function on $A^\natural(\C)$, additive for the group law, and
$\log|\chi_r(P)|=\mathrm{Re}(\tau r\Omega^{-1}z)=-2\pi\,r\cdot\eta(P)$ for the character
$\chi_r(P)=\exp(\tau r\Omega^{-1}z)$.  Hence $\log^+|f_r(x)|\le2\pi m\|\eta(\sigma(x))\|_1$, where $\sigma$ is the
section of the trivialization on $U_h$ and $f_r=\chi_r\circ\sigma$.  Cover $A$ by finitely many principal
affine opens $D_+(H_\alpha)\cap A$, with forms $H_\alpha$ having no common zero on $A$, over which the torsor has
algebraic sections $\sigma_\alpha$ (affine opens trivialize it, as in Lemma~\ref{lem:84.2}(3)).  By compactness
$\max_\alpha\|H_\alpha\|\ge c_0>0$ on $A(\C)$, so the compact sets $K_\alpha=\{\|H_\alpha\|\ge c_0\}$ cover $A(\C)$, and
$\eta\circ\sigma_\alpha$ is bounded on $K_\alpha$.  On $D_+(H_\alpha)\cap U_h=A\cap D_+(H_\alpha h)$ the difference
$\phi_\alpha=\sigma-\sigma_\alpha$ is a regular map to the vector kernel $\C^g$; as this open set is closed in the affine
space $D_+(H_\alpha h)$, each coordinate of $\phi_\alpha$ is $Q(y)/(H_\alpha(y)h(y))^{k}$ for a form $Q$ of degree
$k(\deg H_\alpha+1)$ and a fixed $k$.  So $|\phi_\alpha(x)|\le C\|h\|(x)^{-k}$ on $K_\alpha\cap U_h$.  The vector kernel
embeds in $A^\natural(\C)$ as the exponential of a complex subspace of the Lie algebra, on which $\eta$ is real
linear, so $\|\eta(\sigma(x))\|\le\|\eta(\sigma_\alpha(x))\|+C|\phi_\alpha(x)|\le C(1+\|h\|(x)^{-k})$ on $K_\alpha\cap U_h$.  This
gives the bound with $C$ replaced by $\max(C,k)$.
\end{proof}

\emph{The traces.}  For $t\in\C^g$ with $\beta(t)\ne0$, where $\beta$ is as in Lemma~\ref{lem:84.2}(2), put
\[
  p_i(t)=\sum_{\pi x=t}b'_i(x)f_r(x).
\]

\begin{lemma}\label{lem:84.4}
Each $p_i$ extends to an entire function on $\C^g$.  For $T\ge1$ and $\|t\|_\infty\le T$ one has
$\|h\|(x)\ge c_1(1+T)^{-1}$ at every $x\in\pi^{-1}(t)$, with $c_1>0$ fixed, and
$\log\sup_{\|t\|_\infty\le T}|p_i(t)|\le Cm(1+T)^C$.  At every $x\in U_h(\C)$ with $\Delta(\pi x)\ne0$,
\begin{equation}\label{eq:84.1}
  f_r(x)=\frac1{\Delta(t)}\sum_{i,j}b'_i(x)(\adj G)_{ij}(t)\,p_j(t),\qquad t=\pi(x).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Holomorphy off $\{\beta=0\}$.}  Over $W=\{\beta\ne0\}$ the map $\pi$ is étale with $e$ points in each
fibre (Lemma~\ref{lem:84.2}(2)); by the holomorphic inverse function theorem and properness, near each
$t_0\in W$ the fibre points are $e$ holomorphic functions of $t$, so $p_i$ is holomorphic on $W$.

\emph{Local boundedness.}  The forms $h,h_1,\dots,h_g$ have no common zero on $A$, so by compactness
$\max(|h(y)|,|h_1(y)|,\dots,|h_g(y)|)\ge c_1\|y\|$ on $A(\C)$.  If $\pi(x)=t$ with $\|t\|_\infty\le T$, then
$|h_i(y)|=|t_i||h(y)|\le T|h(y)|$, so $c_1\|y\|\le(1+T)|h(y)|$, which is the claimed lower bound for
$\|h\|(x)$.  Each $b'_i$ is regular on $U_h$, so $|b'_i(x)|\le C\|h\|(x)^{-C}$ as in the proof of
Lemma~\ref{lem:84.3}; with that lemma, $|p_i(t)|\le e\,C(1+T)^C\exp(Cm(1+T)^C)$ on $W\cap\{\|t\|_\infty\le T\}$.

\emph{Removability.}  Let $t_0$ satisfy $\beta(t_0)=0$.  Choose a unit vector $v$ at which the top-degree
homogeneous part of $\beta$ does not vanish; then $z\mapsto\beta(t+zv)$ is a nonzero polynomial for every $t$.
In linear coordinates $(t',t_g)$ with $v=e_g$, choose $r_0>0$ with $\beta(t_0',t_{0,g}+z)\ne0$ for
$|z|=r_0$; by continuity there is a neighbourhood $N'$ of $t'_0$ with $\beta(t',t_{0,g}+z)\ne0$ for $t'\in N'$,
$|z|=r_0$.  For $t'\in N'$ and $|t_g-t_{0,g}|<r_0$ put
$P(t',t_g)=\frac1{2\pi i}\oint_{|\zeta-t_{0,g}|=r_0}\frac{p_i(t',\zeta)}{\zeta-t_g}\,d\zeta$.  The integrand is holomorphic in
$(t',t_g)$ and continuous in $\zeta$, so $P$ is holomorphic.  For fixed $t'$, $z\mapsto p_i(t',z)$ is holomorphic
on the disc minus the finitely many zeros of $\beta(t',\cdot)$ and bounded there, so it extends
holomorphically across them (Riemann) and then equals $P(t',\cdot)$ by Cauchy's formula.  So $P$ extends
$p_i$ near $t_0$; these local extensions agree on the dense set $W$, and $p_i$ is entire, with the same
bound by continuity.

\emph{Trace inversion.}  For $t\in W$ with $\Delta(t)\ne0$, let $x_1,\dots,x_e$ be the fibre and
$B=(b'_i(x_k))_{i,k}$.  By Lemma~\ref{lem:84.2}(2), $G(t)=BB^{\mathsf T}$, and $p(t)=Bf$ with
$f=(f_r(x_k))_k$.  As $\det G(t)\ne0$, $B$ is invertible and $B^{-1}=B^{\mathsf T}G(t)^{-1}$, so
$f=B^{\mathsf T}G(t)^{-1}p(t)$, which is~\eqref{eq:84.1} at the $x_k$ after
$G^{-1}=\Delta^{-1}\adj G$.  The identity $\Delta(\pi x)f_r(x)=\sum b'_i(x)(\adj G)_{ij}(\pi x)p_j(\pi x)$ thus holds on
the dense open set $\pi^{-1}(W)\cap\{\Delta\circ\pi\ne0\}$ of $U_h(\C)$; both sides are holomorphic on $U_h(\C)$, so it
holds everywhere, and~\eqref{eq:84.1} follows wherever $\Delta(\pi x)\ne0$.
\end{proof}

\emph{Polynomial approximation.}  Put $\rho=R^{-a_\rho}$ with a fixed $a_\rho$, chosen large below,
$M_{\rm T}=\lceil B_2R\rceil$, and fix $C_\rho\ge1$.  The \emph{tubes} at threshold $\epsilon$ are the sets where
$\|h\|<\epsilon$ or $\|\Phi(h,h_1,\dots,h_g)\|<\epsilon$ (the sections cutting out the polar divisor,
Lemma~\ref{lem:84.2}(4)).  Outside the tubes at threshold $2\rho$: $|t_i|\le\|h\|^{-1}\le C_\rho/\rho$ for a
suitable $C_\rho$; $|b'_i|,|\adj G(t)|\le\rho^{-C}$; $|\Delta(t)|^{-1}\le\rho^{-C}$, because
$|\Delta(t)|=|c|^{-1}\|\Phi\|\,\|y\|^d/|h(y)|^d\ge|c|^{-1}\|\Phi\|$ (the forms are scaled so that $|h(y)|\le\|y\|$); and
the vector coordinates satisfy $|b|\le\rho^{-C}$, by the argument of Lemma~\ref{lem:84.3}; here $\eta$ is injective on the vector kernel,
because $\Omega\R^{2g}$ meets its Lie algebra only in $0$ (Lemma~\ref{lem:84.5}(2)), so
$|b|\le C(\|\eta(\sigma(x))\|+|\theta''|)$ at the point with torus parameters $\theta+i\theta''$.  The norms are
Lipschitz on the compact models, and the abelian projection of the point with complex torus parameters
$\theta+i\theta''$ lies within $O(|\theta''|)$ of that of $\theta$; so for a fixed small $c$ the complex neighbourhood of
size $c\rho$, in the torus parameters, of every real point outside the tubes at threshold $3\rho$ stays outside
the tubes at threshold $2\rho$, and the same bounds hold there.  In particular they hold on the support of the
cutoff of \S\ref{sec:85.3}, which lies where the section norms are at least $3\rho$.  Write $p_j=\sum_\alpha c_{j\alpha}t^\alpha$ and let $p_j^{\le M}$ be the part of total degree at most
$M=M_{\rm T}$.  On $\|t\|_\infty\le2C_\rho/\rho$, Cauchy's inequalities on the polydisc of twice this radius,
with Lemma~\ref{lem:84.4}, give $|c_{j\alpha}|\le2^{O(m\rho^{-C})}(4C_\rho/\rho)^{-|\alpha|}$, so
\[
  |p_j-p_j^{\le M}|\le2^{O(m\rho^{-C})}\sum_{s>M}\binom{s+g-1}{g-1}2^{-s}
  \le2^{O(m\rho^{-C})}\,O_g\bigl((1+M)^g2^{-M}\bigr).
\]
Similarly, with $|L_r(b)|\le Cm\rho^{-C}=:W$, the exponential $\exp(L_r(b))$ differs from its Taylor
polynomial of degree $M$ by at most $\sum_{s>M}W^s/s!\le2^{-M}\sum_s(2W)^s/s!=2^{-M}e^{2W}$.  The
approximant of the character on the chart is
\[
  \Bigl(\sum_{s\le M}\frac{L_r(b)^s}{s!}\Bigr)\cdot\frac1{\Delta(t)}\sum_{i,j}b'_i(\adj G)_{ij}(t)\,p_j^{\le M}(t),
\]
a polynomial in the generators of Lemma~\ref{lem:84.2}(3),(5) once each $t_i$, $b'_i$ and $\Delta(t)^{-1}$ is
expressed through them.  By~\eqref{eq:84.1}, the bounds above and $|\exp(L_r(b))|\le e^W$, its distance
from $\chi_r$ on these neighbourhoods is at most $2^{-M+O(m\rho^{-C})+O(\log(1/\rho))}$.  Since
$m\rho^{-C}=mR^{O(1)}$, $B_2=m\ell^{2\eta}$ and $M_{\rm j}\log(m/\rho)=mR^{O(1)}$, we have
$m\rho^{-C}+M_{\rm j}\log(m/\rho)+B_2=o(M_{\rm T})$, so the error is at most $2^{-M_{\rm T}/2}$.

Its degree in the generators is $O(M_{\rm T})$, and the absolute values of its coefficients sum, at every
embedding, to at most $2^{O(M_{\rm T}\log(2m))}$: the Taylor coefficients of $p_j$ contribute
$2^{O(m\rho^{-C})}\le2^{M_{\rm T}}$, those of the exponential at most $(Cm)^s/s!$ in degree $s$, and the fixed
polynomials $b'_i$, $\adj G$ and the expressions of $t_i$ contribute $C^{O(M_{\rm T})}$.  Round every
coefficient to $k=\lceil M_{\rm T}(\log(2m))^2\rceil$ binary places \textup{(}\S\ref{sec:3.1}\textup{)}, that is,
to an $F_{\rm im}$-dyadic number $(u+u'\omega_{\rm im})2^{-k}$, at distance at most $(1+|\omega_{\rm im}|)2^{-k-1}$.  There are
at most $(1+O(M_{\rm T}))^{r}=2^{O(\log M_{\rm T})}$ monomials, and each monomial of degree $O(M_{\rm T})$ is at
most $\rho^{-O(M_{\rm T})}$ on the neighbourhoods, so the rounding costs at most
$2^{-M_{\rm T}(\log(2m))^2+O(M_{\rm T}\log(2/\rho))}$, which is $o(2^{-M_{\rm T}})$ since $\log(1/\rho)=a_\rho(\log\log
m)^2$.  An $F_{\rm im}$-dyadic number has the same absolute value at both complex embeddings of $F_{\rm im}$, so the
rounded coefficients obey the same magnitude bound at every embedding of $F$; at finite places they
are integral except above $2$, where their size is at most $k$.  Hence the coefficients have joint size and
individual sizes above $v_0$ at most $O(M_{\rm T}(\log(2m))^2)=B_2R^{O(1)}$.

\emph{Jets.}  At a retained grid point (outside the tubes at threshold $8\rho$), the approximation holds on
the polydisc of radius $c\rho$ in the Lie variables $\xi$ of every factor, so by Cauchy the coefficient of
$\xi^\alpha$, $|\alpha|<M_{\rm j}$, in the difference of the two jets is at most $2^{-M_{\rm T}/2}(c\rho)^{-|\alpha|}$.  The
jet of the product over the fixed list is the product of the jets of the factors, and multiplication by a
truncated polynomial with coefficients bounded by $\epsilon$ has operator norm at most
$\epsilon$ times the number of monomials of degree $<M_{\rm j}$; so the multiplication operators by the
approximant and by the character differ, in operator norm in the delta-times-monomial (original jet)
basis, by at most
$2^{-M_{\rm T}/2+O(M_{\rm j}\log(m/\rho))}\le2^{-B_2}$ on the retained jets.  This construction is made at the
distinguished complex embedding; the degrees and sizes needed later are the bounds $B_2R^{O(1)}$ just
proved, and the coefficients above $v_0$ obey the same local bound.

\begin{lemma}[Tubes and the mesh]\label{lem:84.5}
\textup{(1)}  Let $\phi$ be a form not vanishing identically on one of the fixed compact models $Y$
\textup{(}an original, central or conjugate fibre, or a product of finitely many of them,
embedded by the Segre product\textup{)}.  There are $C,c>0$ with
$\mathrm{vol}\{x\in Y:\|\phi\|(x)\le\epsilon\}\le C\epsilon^{c}$ for $0<\epsilon<1$, the volume being Haar measure of
total mass one.

\textup{(2)}  Identify the compact real subgroup of $Y^\natural(\C)$ with $\R^{2g}/\Z^{2g}$ through the torus
coordinates $\theta$; it maps isomorphically onto $Y(\C)$, with Haar measure going to Lebesgue measure.
For every translate $\Theta$ of the grid $N^{-1}\Z^{2g}/\Z^{2g}$ and every $\epsilon\ge1/N$,
\[
  \frac{\#\{\theta\in\Theta:\ \|\phi\|(\theta)\le\epsilon\}}{N^{2g}}\le C'\epsilon^{c},
\]
and the same holds for the $C''\epsilon$-neighbourhood of this set, for any fixed $C''$.
\end{lemma}

\begin{proof}
(1)  Cover $Y(\C)$ by finitely many closed coordinate polydiscs, each the image of
$\{|w_k|\le1\}\subset\C^g$ under a local biholomorphism defined on $\{|w_k|<2\}$ (for instance the
exponential map at finitely many points), on which $\|\phi\|=|\Phi_\nu(w)|\cdot u_\nu(w)$ with $\Phi_\nu$
holomorphic and $u_\nu$ continuous and bounded below by a positive constant (write $\phi$ divided by a
coordinate form not vanishing on the chart).  It suffices to bound the Lebesgue measure of
$\{|w|\le1:|\Phi(w)|\le\epsilon'\}$ for a holomorphic $\Phi\not\equiv0$ on $\{|w_k|<2\}$, uniformly up to a constant in
$\epsilon'$; by compactness of the closed polydisc it suffices to do so near each of its points $w_0$, and
only points with $\Phi(w_0)=0$ matter.  After a linear change of coordinates, $z\mapsto\Phi(w_0+(0,\dots,0,z))$ is not
identically zero (choose the last axis in a direction along which $\Phi$ does not vanish identically
near $w_0$), so it has a zero of some order $a\ge1$ at $z=0$, and there is $r>0$ with
$\Phi(w_0+(0,z))\ne0$ for $0<|z|\le r$.  By continuity, $|\Phi(w_0+(w',z))|\ge\mu>0$ for $|z|=r$ and $|w'|\le\delta$,
for some $\delta,\mu>0$.  By Rouch\'e's theorem, for $|w'|\le\delta$ the function $z\mapsto\Phi(w_0+(w',z))$ has exactly $a$
zeros $z_1(w'),\dots,z_a(w')$ in $|z|<r$, counted with multiplicity; write
$\Phi(w_0+(w',z))=\prod_{s=1}^a(z-z_s(w'))\,v_{w'}(z)$ with $v_{w'}$ holomorphic and zero-free on $|z|\le r$.  On $|z|=r$,
$|v_{w'}|\ge\mu/(2r)^a$, so by the minimum modulus principle $|v_{w'}|\ge\mu(2r)^{-a}$ on $|z|\le r$.  Hence
$|\Phi(w_0+(w',z))|\le\epsilon'$ forces $\prod_s|z-z_s(w')|\le\epsilon'(2r)^a/\mu$, so $|z-z_s(w')|\le(\epsilon'(2r)^a/\mu)^{1/a}$ for
some $s$, and the slice of the sublevel set at fixed $w'$ has area at most $a\pi(\epsilon'(2r)^a/\mu)^{2/a}$.  By
Fubini the sublevel set in $\{|w'|\le\delta,|z|<r\}$ has measure $O(\epsilon'^{2/a})$.  Finitely many such
neighbourhoods cover the closed polydisc, and $c=\min 2/a$ over them.

(2)  The image of $\Omega\Z^{2g}$ in $\Lie Y=\Lie Y^\natural/\Lie(\text{vector kernel})$ is the period lattice of $Y$,
of rank $2g$ and full rank in $\Lie Y\cong\R^{2g}$; so the real span $\Omega\R^{2g}$ maps isomorphically onto
$\Lie Y$, and the compact torus $\Omega\R^{2g}/\Omega\Z^{2g}$ maps isomorphically onto $Y(\C)$, carrying Lebesgue
measure in $\theta$ to the Haar measure.  The map $\theta\mapsto x$ is smooth on the compact torus, hence Lipschitz,
and $\|\phi\|$ is Lipschitz on $Y(\C)$; so the cell $\theta+[0,1/N)^{2g}$ of a grid point with
$\|\phi\|(\theta)\le\epsilon$ lies in $\{\|\phi\|\le\epsilon+C_1/N\}\subseteq\{\|\phi\|\le(1+C_1)\epsilon\}$.  The cells are disjoint of
volume $N^{-2g}$, so the count is at most $N^{2g}\,\mathrm{vol}\{\|\phi\|\le(1+C_1)\epsilon\}\le N^{2g}C((1+C_1)\epsilon)^c$
by (1).  The neighbourhood statement follows in the same way with $\epsilon$ replaced by $(1+C_1C'')\epsilon$.
\end{proof}

By Lemma~\ref{lem:84.5} with $\epsilon=8\rho$ (and the fixed enlargements, and boundary strips of width
$O(\rho)$, used below), the grid points in the tubes, on every central and original marked conjugate model,
form a fraction $O(\rho^c)=O(R^{-ca_\rho})$, which is $O(R^{-100})$ once $a_\rho\ge100/c$; this fixes $a_\rho$.
These lemmas supply the neighbourhoods used for localization below.

\section{Proof of Theorem~\ref{thm:3.1}, II: transported jets, corrections and complete shifts}
\label{sec:85}

\subsection{Transport of the marked torsion jets}
\label{sec:85.1}

Fix one pair over the local ring, with \'etale base coordinates $z_i$ at the common point.
Choose for $u_*\in F$ a uniformizer of $\cO_{F,(v_0)}$; it
divides every $z_i(s_1)-z_i(s_0)$, which lie in the maximal ideal, so the slopes $a_i$ lie in $F$, and
$D_a$ and its lift $\partial$ are defined over $F$.  Take the path $z_i=z_i(s_0)+a_iu$ of \S\ref{sec:4.1}, with one
$u_*$ and one $\lambda$ for the whole list and the product path (Remark~\ref{rem:4.2}).  The
characteristic-zero horizontal lift $\partial$ of $D_a=\sum_ia_i\partial_{z_i}$ to the universal
extension is algebraic and respects addition, and it induces on the Lie algebra the
Gauss--Manin transport in the covariant convention \cite[Theorem~3.4 and
Proposition~3.5]{FM22}; on the smooth characteristic-zero base, \cite[Theorem~3.9]{FM22} identifies
the complex analytic horizontal structure as descent through the Lie exponential.
For the product use the single base derivation and the corresponding vertical terms on every
factor.  Let $L(u)$ be the horizontal Lie transport of~\eqref{eq:4.1}, from the central
fibre to the moving one.  By Lemma~\ref{lem:4.1}, $L$ and $L^{-1}$ have Tate-algebra entries on
the closed disc $|u|\le|\lambda|$, of radius strictly larger than $|u_*|$, with a fixed bound
$C_L$, and $K_*=L(u_*)^{-1}=c_0^{-1}c_1$ has entries in $F_{v_0}$.

For a matched $N$-torsion point let $T(u)$ be its section of Lemma~\ref{lem:4.4}, over
an unramified extension if needed.  It is horizontal, and a section whose special point avoids the
common divisor has integral power series coordinates in the relative generators.

We first fix the meaning of the jets.  Let $e=(e_1,\dots,e_{2g})$ be the Lie frame of (H6), now for
the product over the fixed list (Remark~\ref{rem:4.2}), so that a point $s$ of the base gives
the frame $e(s)$ of $\Lie A^\natural_s$.  For each $k$ let $X_k$ be the invariant vertical vector
field on $A^\natural_K$ with value $e_k$ along the zero section: on functions,
$X_kf=(\mathrm{id}\otimes e_k)(m^\sharp f)$, where $m$ is the group law and $e_k$ is viewed as a point
derivation along $\varepsilon$.  By the unit axiom $X_k$ is a derivation, vertical (it kills
functions from the base), with $\varepsilon^*X_k=e_k$; by associativity it is invariant,
$m^\sharp\circ X_k=(1\otimes X_k)\circ m^\sharp$; and because the group is commutative, the $X_k$
commute pairwise, since $X_jX_kf=(\mathrm{id}\otimes((e_j\otimes e_k)\circ m^\sharp))(m^\sharp f)$ and
$(e_j\otimes e_k)\circ m^\sharp=(e_k\otimes e_j)\circ m^\sharp$.  For a point $T$ of the universal
extension with values in a $K$-algebra $R$ and a regular function $f$ on the chart, put
\[
  \mathscr J_Tf(\xi)=\sum_{|\alpha|<M_{\rm j}}\frac{\xi^\alpha}{\alpha!}\,(X^\alpha f)(T)
  \in R[\xi]/(\xi)^{M_{\rm j}},\qquad X^\alpha=X_1^{\alpha_1}\cdots X_{2g}^{\alpha_{2g}},
\]
and, for a vector $w$ of elements of $R[\xi]$ linear in $\xi$, write $\mathscr J_Tf(w)$ for the
same sum with $w$ in place of $\xi$.  Over $\C$ the exponential of the Lie algebra is a
homomorphism and $X_kf(P)=\frac{d}{ds}f(P+\exp(se_k))|_{s=0}$, so $\mathscr J_Tf(\xi)$ is the Taylor
polynomial of $\xi\mapsto f(T+\exp\xi)$ in the Lie coordinates of the frame, through total degree
$M_{\rm j}-1$; this is ``evaluation of $f$ after translation by the Lie exponential of $\xi$''.

Let $\partial$ be the lift of $D_a$ to $A^\natural_K$ given by the canonical $D$-group structure
\cite[Theorem~3.4]{FM22}, as in Step~5 of the proof of Lemma~\ref{lem:4.1}: a derivation lifting
$D_a$, tangent to the zero section and compatible with the group law,
$m^\sharp\circ\partial=(\partial\otimes1+1\otimes\partial)\circ m^\sharp$.  Write
$\Gamma_a=\sum_ia_i\Gamma_i$ for the matrix of $\nabla^\natural_{D_a}$ in the frame $e$, so that
$\Gamma_{\rm path}(u)=\gamma(\Gamma_a)$.  Lift an expression $f$ in the original generators
termwise to $\tilde f$, keeping the coefficients constant.

\begin{lemma}\label{lem:85.1}
\textup{(1)}  For each $k$, $[\partial,X_k]=\sum_j(\Gamma_a)_{jk}X_j$.

\textup{(2)}  Let $T(u)$ be the formal torsion section of Lemma~\textup{\ref{lem:4.4}} and
the remark after it, over $\cO''[[u]]$ along the formal path $\gamma$, and let $L(u)$ be the
horizontal Lie transport~\eqref{eq:4.1}.  For every regular function $\tilde f$ on the
relative chart, with coefficients constant along the base,
\begin{equation}\label{eq:85.1}
  \sum_{a\ge0}\frac{u^a}{a!}\,\mathscr J_{T(0)}\bigl((\partial^a\tilde f)|_{s_0}\bigr)(\xi)
  =\mathscr J_{T(u)}\tilde f\bigl(L(u)\xi\bigr)
  \qquad\text{in }K''[[u]][\xi]/(\xi)^{M_{\rm j}},
\end{equation}
where on the right $L(u)\xi$ is read in the frame $e(\gamma(u))$.
\end{lemma}

\begin{proof}
(1) The commutator $Y=[\partial,X_k]$ is a derivation.  It is vertical: for a function $c$ from the
base, $X_kc=0$ and $\partial c=D_ac$ is again from the base, so $Yc=\partial(0)-X_k(D_ac)=0$.  It is
invariant: with $\partial^{(2)}=\partial\otimes1+1\otimes\partial$, which is well defined on the fibre
product over the base because both terms induce $D_a$ on base functions, a direct check on
$f\otimes g$ gives $[\partial^{(2)},1\otimes X_k]=1\otimes Y$, and therefore
$m^\sharp Y=\partial^{(2)}(1\otimes X_k)m^\sharp-(1\otimes X_k)\partial^{(2)}m^\sharp=(1\otimes Y)m^\sharp$.  An
invariant vertical vector field $Z$ satisfies $Zf=(\mathrm{id}\otimes\varepsilon^*Z)(m^\sharp f)$, by the
unit axiom applied to $m^\sharp Z=(1\otimes Z)m^\sharp$, so it is determined by its value along
$\varepsilon$, and $Y=\sum_jc_jX_j$ where $\varepsilon^*Y=\sum_jc_je_j$.  It remains to compute
$\varepsilon^*Y$.  By (H6), $\nabla^\natural_{D_a}$ on $\Lie A^\natural=(\varepsilon^*\Omega^1_{A^\natural/S})^\vee$
is the contragredient of the Lie derivative $L_\partial$ on invariant forms \textup{(}this is the
action of the lift on $\varepsilon^*\Omega^1_{A^\natural/S}$ in \textup{(H6)}: $\partial$ preserves
invariant forms because it is compatible with the group law\textup{)}:
$(\nabla^\natural_{D_a}v)(\omega)=D_a(\omega(v))-(L_\partial\omega)(v)$.  For an invariant form
$\omega$, the function $\omega(X_k)$ is invariant, hence comes from the base, and the identity
$(L_\partial\omega)(X_k)=\partial(\omega(X_k))-\omega([\partial,X_k])$, valid for Kähler differentials
(check it on $f\,dg$), gives, after restriction to $\varepsilon$,
$(\nabla^\natural_{D_a}e_k)(\omega)=\omega(Y)|_\varepsilon$.  So $\varepsilon^*Y=\nabla^\natural_{D_a}e_k=\sum_j
(\Gamma_a)_{jk}e_j$, and $c_j=(\Gamma_a)_{jk}$.

(2) Work in $R=K''[[u]][\xi]/(\xi)^{M_{\rm j}}$.  For a regular function $f$ on the relative chart
put $w(u)=L(u)\xi$ and
\[
  G_f(u)=\mathscr J_{T(u)}f\bigl(w(u)\bigr)=\sum_{|\alpha|<M_{\rm j}}\frac{w(u)^\alpha}{\alpha!}\,(X^\alpha f)(T(u)).
\]
Since $w$ is linear in $\xi$, the truncation at $|\alpha|<M_{\rm j}$ removes exactly the terms that
vanish in $R$, so the operator $E(w)=\sum_\alpha w^\alpha X^\alpha/\alpha!$ may be treated as a full
exponential series in the commuting operators $X_k$, with coefficients in $R$.

\emph{Horizontality of the torsion section.}  For every regular $h$,
$\frac{d}{du}\bigl(h(T(u))\bigr)=(\partial h)(T(u))$.  This is Lemma~\ref{lem:4.4}(4)
read along the formal path: the map $\iota_\lambda\colon u\mapsto\lambda t$ is injective,
$\iota_\lambda(T(u))=T_{\bar Q}$, and $\frac{d}{dt}\circ\iota_\lambda=\lambda\,\iota_\lambda\circ\frac{d}{du}$, while the
derivation of Lemma~\ref{lem:4.4}(4) is $\lambda\partial\otimes1+1\otimes\frac d{dt}$; so the
identity over $K''\langle t\rangle$ pulls back to the stated one over $K''[[u]]$.  (Equivalently, the
proof of Lemma~\ref{lem:4.4}(4) applies verbatim over $K''[[u]]$ with $\delta=d/du$.)

\emph{The derivative of $G_f$.}  By the product rule,
\[
  \frac{dG_f}{du}=\sum_\alpha\frac{d}{du}\Bigl(\frac{w^\alpha}{\alpha!}\Bigr)(X^\alpha f)(T(u))
  +\sum_\alpha\frac{w^\alpha}{\alpha!}\,(\partial X^\alpha f)(T(u)).
\]
For the first sum, $\frac d{du}E(w)=\sum_kw_k'X_kE(w)$, because the $X_k$ commute, and
$w'=L'\xi=-\Gamma_{\rm path}(u)w$ by~\eqref{eq:4.1}; so the first sum is
$-\sum_j(\Gamma_{\rm path}w)_j\,(E(w)X_jf)(T(u))$.  For the second, write
$\partial X^\alpha=X^\alpha\partial+[\partial,X^\alpha]$.  By (1), each $[\partial,X_k]$ is a combination of the
$X_j$ with coefficients from the base, and it commutes with every $X_l$ (the $X$'s commute and kill
base functions); hence $[\partial,X^\alpha]=\sum_k\alpha_kX^{\alpha-e_k}[\partial,X_k]$, and
\[
  \sum_\alpha\frac{w^\alpha}{\alpha!}[\partial,X^\alpha]=\sum_kw_k\,E(w)[\partial,X_k]
  =E(w)\sum_{j,k}(\Gamma_a)_{jk}w_kX_j .
\]
Evaluated at $T(u)$, which lies over $\gamma(u)$, the base functions $(\Gamma_a)_{jk}$ become
$(\Gamma_{\rm path}(u))_{jk}$, and they pass through $E(w)$ because the $X$'s kill them.  So the second
sum is $G_{\partial f}(u)+\sum_j(\Gamma_{\rm path}w)_j\,(E(w)X_jf)(T(u))$.  Adding,
\[
  \frac{dG_f}{du}=G_{\partial f}\qquad\text{for every }f .
\]

\emph{Conclusion.}  By induction $d^aG_f/du^a=G_{\partial^af}$.  In characteristic $0$ every element
$h$ of $R$, a power series in $u$ with coefficients in the finite-dimensional space of truncated
polynomials in $\xi$, satisfies $h=\sum_a\frac{u^a}{a!}\bigl(\frac{d^ah}{du^a}\bigr)(0)$.  Since $L(0)=1$,
$G_{\partial^af}(0)=\mathscr J_{T(0)}(\partial^af)(\xi)$, and $(X^\alpha\partial^a\tilde f)(T(0))$ depends only on the
restriction of $\partial^a\tilde f$ to the central fibre, because $T(0)$ lies on it and the $X$'s are
vertical.  Taking $f=\tilde f$ gives the identity.
\end{proof}

The identity is algebraic: both sides are formal power series in $u$ over the algebraic field
$K''$, and no complex or $p$-adic convergence enters its proof.  It is used as follows.  After the
substitution $u=\lambda t$, the right side has coefficients in $K''\langle t\rangle$: the chart functions
$X^\alpha\tilde f$ are polynomials in the generators with fixed denominators (\S\ref{sec:84.3}),
their values on $T(\lambda t)$ lie in $\cO''\langle t\rangle$ (Lemma~\ref{lem:4.4}(3) and the
remark after it), and $L(\lambda t)\in\GL_{2g}(K'\langle t\rangle)$ (Lemma~\ref{lem:4.1}(2)).  The left side is
therefore the Taylor expansion of a Tate-algebra element, to which Lemma~\ref{lem:4.1}(4) applies (its
estimate is the ultrametric inequality, and it holds verbatim over $K''$).

On the scaled disc the right side of~\eqref{eq:85.1} has logarithmic Gauss norm at most
$M_0+C(\deg f+M_{\rm j}+1)$, where $M_0$ bounds the largest local logarithm of a coefficient of the
expression: the generators on $T(u)$ are integral (Lemma~\ref{lem:4.4}(3)), invariant
derivatives add one fixed denominator per step, divided derivatives cost $O(M_{\rm j})$ by the valuation
of factorials, and each $\xi$-monomial of degree $j<M_{\rm j}$ uses at most $j$ entries of $L$, so the
transport costs at most $(M_{\rm j}-1)\log C_L$ (Lemma~\ref{lem:4.1}(2)).  Apply the formula with
$\xi=K_*\xi_1$; this adds $O(M_{\rm j})$, by $|K_*|\le C_L$.  With
\[
  \cT_{n_\partial}f=\sum_{a=0}^{n_\partial}u_*^a(\partial^a\tilde f)|_{s_0}/a!,
\]
evaluation at $u_*$ is a ring homomorphism, $T(u_*)$ is the matched original point and
$L(u_*)K_*=1$; so Lemma~\ref{lem:4.1}(4) bounds the tail at the original point by
$2^{-c(n_\partial+1)+M_0+C'(\deg f+M_{\rm j}+1)}$ in coefficient norm, with $c=\log(|\lambda|/|u_*|)>0$.  Use
$f$ from \S\ref{sec:84.4} and $n_\partial=\lceil C_1P\rceil$ with a sufficiently large fixed
$C_1$.  The error is at most $2^{-60P}$, uniformly in the retained labels and at all places above
$v_0$, because the coefficient and frame costs of \S\ref{sec:84.4} are
$B_2R^{O(1)}=o(P)$.

The \emph{raw sample} at a receiving place is therefore the multiplication jet of
$\cT_{n_\partial}f$ at the corresponding central point, with increment $K_{\rm var}\xi_1$, where
$K_{\rm var}$ is the variable transport.  Its degree, the joint size of its coefficients before
evaluation at torsion, and its local coefficient bounds above $v_0$ are $PR^{O(1)}$, by the fixed
derivations of \S\ref{sec:84.3}.  Its label is given by the actual matching at this place,
extended linearly on the list.  Special rows meeting a polar divisor may be set to zero, in this
array and in its raw original comparison; their proportion is $O(N^{-2})$, by the torsion count of
\S\ref{sec:85.2}.  We still need simultaneous finite bounds for all the other rows.

\subsection{One correction for a whole array of polynomials}
\label{sec:85.2}

The affine chart introduces poles at many different finite places on different rows, so a
bound for the normalized height of each row separately would not suffice.  We give the
correction, following \cite[Lemmas~19.2--19.3, 5.4--5.5]{FW26}, for the fixed pure product.  It
applies with budget $Q=B_2$ for original arrays and $Q=P$ for central arrays, and for either grid
it treats all shifts, jet coefficients and parameter coefficients of the indicated raw
multipliers simultaneously.  Permutations of the labels can be undone first, and an arbitrary
prescribed collection of rows can be set to zero without changing the bounds.

Let $A_i$ run over the factors of the fixed list, original fibres for the original grid and central
fibres for the central grid; zero-dimensional factors are omitted.  Each is embedded in
$\mathbb P^{n_i}$ over the fixed field, with polar divisor $D_i=A_i\cap\{\varsigma_i=0\}$ for a form
$\varsigma_i$ of degree $\delta_i$ (Lemma~\ref{lem:84.2}(4)); write $g_i=\dim A_i\ge1$.  For a number field
$F'\supseteq F$, a place $w$ of $F'$, and $x\in A_i(F'_w)$ with coordinates $y$, put
$\|y\|_w=\max_k|y_k|_w$, let $\|\varsigma_i\|_w$ be the largest absolute value of a coefficient of
$\varsigma_i$ if $w$ is finite and the sum of these absolute values if $w$ is infinite, and define the
\emph{proximity}
\[
  \lambda_{i,w}(x)=\log\frac{\|\varsigma_i\|_w\,\|y\|_w^{\delta_i}}{|\varsigma_i(y)|_w}\in[0,\infty],
\]
which does not depend on the choice of $y$, is nonnegative because $|\varsigma_i(y)|_w\le\|\varsigma_i\|_w\|y\|_w^{\delta_i}$,
and is infinite exactly on $D_i$.  If $\varsigma_i$ has coefficients in $\cO_{F,(v_0)}$, one of them a unit,
then $\lambda_{i,w}(x)=0$ at every $w\mid v_0$ at which the reduction of $x$ is not on the special polar divisor.
Write $h(x)=\sum_w\omega_w\log\|y\|_w$ for the projective height, which does not depend on $F'$ or on $y$.

\begin{lemma}[Proximity and height]\label{lem:85.2}
\textup{(1)}  For $x\in A_i(F')\smallsetminus D_i$, $\sum_w\omega_w\lambda_{i,w}(x)=\delta_ih(x)+\sum_w\omega_w\log\|\varsigma_i\|_w$.

\textup{(2)}  The height $h$ is bounded on the torsion points of $A_i(\Qbar)$; hence there is $C_\lambda$ with
$\sum_w\omega_w\lambda_{i,w}(x)\le C_\lambda$ for every torsion point $x\notin D_i$ and every $i$.
\end{lemma}

\begin{proof}
(1) is the product formula for $\varsigma_i(y)\in F'^\times$, together with the fact that the sum
$\sum_w\omega_w\log\|\varsigma_i\|_w$ over the places of $F'$ equals the same sum over the places of $F$.  For (2),
by \cite[Th\'eor\`eme~3]{Lan64}, applied to the embedding $A_i\to\mathbb P^{n_i}$, there are a quadratic form
$q$ and a linear form $\ell$ on the group $A_i(\Qbar)$ such that $h-q-\ell$ is bounded.  If $Nx=0$ then
$N^2q(x)=q(Nx)=0$ and $N\ell(x)=0$, so $q(x)=\ell(x)=0$ and $h(x)$ is bounded.
\end{proof}

\begin{lemma}[Torsion count]\label{lem:85.3}
Let $B$ be an abelian variety of dimension $G\ge1$ over an algebraically closed field $k$, and
$Z\subsetneq B$ a closed subset.  There are $C_Z$ and $c_Z>0$ such that
$\#\bigl(Z\cap(y+B[N])\bigr)\le C_ZN^{2G-c_Z}$ for all $y\in B(k)$ and all $N\ge1$ prime to the
characteristic of $k$, in each of the following cases:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $k=\C$ \textup{(}or $k=\Qbar$ with a complex embedding\textup{)}, $B$ one of the fixed models or a product of them;
\item $G=1$, with $c_Z=2$;
\item any $B$ and $k$, with $c_Z=2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose a form $\phi$, in a projective embedding of $B$ (a Segre product of the fixed embeddings
for a product), vanishing on $Z$ but not on $B$.  The set in question lies in
$\{\|\phi\|\le1/N\}$, and Lemma~\ref{lem:84.5}(2), with $\epsilon=1/N$, bounds the number of points of a
translated $N$-torsion grid there by $C'N^{2G-c}$.  (2) $Z$ is finite, so the count is at most $\#Z$.
(3) It suffices to treat $Z$ integral, of dimension $a\le G-1$.  Fix a very ample line bundle $L_0$ on
$B$ \cite[Tag~0BFA]{Stacks} and put $L=L_0\otimes[-1]^*L_0$; it is ample \cite[Tag~0890]{Stacks}, since
$[-1]^*L_0$ is very ample, hence generated by global sections.  As $L$ is symmetric,
$[N]^*L\cong L^{\otimes N^2}$ \cite[Tag~0BFF]{Stacks}.  Write $\deg Z=(L^{\dim Z}\cdot Z)$, a positive
integer for every closed subscheme $Z\ne\emptyset$ \cite[Tags~0BEV and~0BEW]{Stacks}.  We prove
$\#(Z\cap[N]^{-1}(y'))\le\deg(Z)\,N^{2a}$ for every $y'\in B(k)$, by induction on $a$.  For $a=0$, $Z$ is
a point and this is clear.  Let $a\ge1$.  The fibre $[N]^{-1}(y')$ is finite \cite[Tag~0BFG]{Stacks}, so
$Z$ has a point $w$ with $z=Nw\ne y'$.  Choose $s_0\in\Gamma(B,L_0)$ with $s_0(y')=0\ne s_0(z)$ and
$s_1\in\Gamma(B,L_0)$ with $s_1(-z)\ne0$; then $\sigma=s_0\otimes[-1]^*s_1\in\Gamma(B,L)$ vanishes at $y'$
and not at $z$.  The section $[N]^*\sigma$ of $[N]^*L$ is nonzero at $w$, so its restriction to the
integral scheme $Z$ is a regular section, whose zero scheme $D$ is an effective Cartier divisor on $Z$ with
$([N]^*L)|_Z\cong\cO_Z(D)$ \cite[Tag~01X0]{Stacks}, and $D\supseteq Z\cap[N]^{-1}(y')$.  Every irreducible
component of $D$ has dimension $a-1$ \cite[Tag~02RK, (2)]{Stacks} (over a field, $\delta$-dimension is
dimension); call them $Z'_1,\dots,Z'_t$, with
multiplicities $m_s\ge1$.  By \cite[Tags~0BEU, 0BER and~0BES]{Stacks},
\[
  N^2\deg(Z)=(L^{\otimes N^2}\cdot L^{a-1}\cdot Z)=([N]^*L\cdot L^{a-1}\cdot Z)=(L^{a-1}\cdot D)
  =\sum_sm_s\deg(Z'_s)\ge\sum_s\deg(Z'_s).
\]
By induction,
$\#(Z\cap[N]^{-1}(y'))\le\sum_s\#(Z'_s\cap[N]^{-1}(y'))\le\sum_s\deg(Z'_s)N^{2(a-1)}\le\deg(Z)N^{2a}$.
Apply this with $y'=Ny$, since $Z\cap(y+B[N])=Z\cap[N]^{-1}(Ny)$, and sum over the irreducible components of
$Z$; this gives $C_Z=\sum\deg(Z_i)$ and $c_Z=2$, because $a\le G-1$.
\end{proof}

In particular, at a place $v\mid v_0$, the rows whose reduction meets the special polar divisor of
some factor form a fraction $O(N^{-c})$ of the grid, by reduction, which is a bijection on prime-to-$p$
torsion (Lemma~\ref{lem:4.4}(1)), and Lemma~\ref{lem:85.3}(2),(3) on the special fibre.

\begin{lemma}[The row bound]\label{lem:85.4}
There are $C$ and real numbers $c_{w_0}\ge0$, indexed by the places $w_0$ of $F$ and zero outside a
fixed finite set, such that for every number field $F'\supseteq F$, every place $w$ of $F'$ above $w_0$,
and every $N$-torsion point $Y$ of the universal extension of the product of the factors whose
abelian projection $\bar Y=(\bar Y_i)_i$ avoids every $D_i$, every generator $x_\nu$ of the chart satisfies
\begin{equation}\label{eq:85.2}
  \log^+|x_\nu(Y)|_w\le c_{w_0}+C\Bigl(\log^+|N|_w^{-1}+\sum_i\lambda_{i,w}(\bar Y_i)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
It suffices to treat one factor $A=A_i\subseteq\mathbb P^n$, with $\varsigma=\varsigma_i$, $\delta=\delta_i$, $\lambda=\lambda_{i,w}$.  All
constants below are attached to finitely many fixed polynomials with coefficients in $F$; at a place $w$
of $F'$ above $w_0$ such a polynomial has the same coefficient absolute values as at $w_0$, and it has
integral coefficients, with one a unit where relevant, outside a fixed finite set of $w_0$.  We write
$C_w$ for a constant of this kind: $C_w\ge1$, depending only on $w_0$, equal to $1$ outside a fixed finite
set of finite places.

\emph{Abelian generators.}  By Lemma~\ref{lem:84.2}(3) they are $y_k/h$, $h^d/\Phi$ and constants.  As
$\varsigma=h\Phi$, $|h(y)|_w\ge|\varsigma(y)|_w/(\|\Phi\|_w\|y\|_w^d)$ and $|\Phi(y)|_w\ge|\varsigma(y)|_w/(\|h\|_w\|y\|_w)$, so
$\log^+|y_k/h(y)|_w$ and $\log^+|h(y)^d/\Phi(y)|_w$ are at most $\log C_w+d'\lambda(x)$ with $d'=d+1$.

\emph{Local sections.}  Let $W_k=A\cap\{y_k\ne0\}$, affine, with algebraic sections $\sigma_k$ of the torsor over
$W_k$ (Lemma~\ref{lem:84.2}(3)).  For $x\in A(\overline{F'_w})$ let $k(x)$ be an index with $|y_{k(x)}|_w=\|y\|_w$; then
$x\in W_{k(x)}$ and all $|y_j/y_{k(x)}|_w\le1$.  A regular function on $W_k$ is a polynomial in the $y_j/y_k$ with
fixed coefficients, so at such points it is at most $C_w$.

\emph{Addition.}  For indices $k,k',k''$, the set $\Gamma_{kk'k''}$ of $(P,Q)\in W_k\times W_{k'}$ with $P+Q\in W_{k''}$ is
affine, being closed in a product of affine schemes through the graph of addition, and
$c_{kk'k''}(P,Q)=\sigma_k(P)+\sigma_{k'}(Q)-\sigma_{k''}(P+Q)$ is a regular map to the vector kernel $\A^g$.  Its
coordinates are polynomials in the affine coordinates of $P$, $Q$ and $P+Q$ with fixed coefficients, so
$|c_{k(P)k(Q)k(P+Q)}(P,Q)|_w\le C_w$.

\emph{Torsion.}  Let $Y$ be $N$-torsion over $x$, and for $1\le j\le N$ put $x_j=jx$, $k_j=k(x_j)$ and
$\beta_j=jY-\sigma_{k_j}(x_j)\in\A^g$.  From $(j+1)Y=jY+Y$,
$\beta_{j+1}=\beta_j+\beta_1+c_{k_jk_1k_{j+1}}(x_j,x)$, so $\beta_N=N\beta_1+\sum_{j<N}c_{k_jk_1k_{j+1}}(x_j,x)$.  As $NY=0$
and $x_N=0$, $\beta_N=-\sigma_{k_N}(0)$, one of finitely many fixed vectors.  At a finite place the
ultrametric inequality gives $|N\beta_1|_w\le C_w$, and at an infinite place $|N\beta_1|_w\le C_wN$; so
$\log^+|\beta_1|_w\le\log C_w+\log^+|N|_w^{-1}$ at finite places and $\log^+|\beta_1|_w\le\log C_w$ at infinite ones.

\emph{The chart section.}  The vector coordinates of $Y$ are those of $Y-\sigma(x)=\beta_1+\phi_{k_1}(x)$, where
$\phi_k=\sigma_k-\sigma$ is regular on $W_k\cap\mathcal U=A\cap\{y_k\varsigma\ne0\}$.  This set is closed in the affine
space $\{y_k\varsigma\ne0\}$, whose coordinate ring is generated by the $y_j/y_k$ and $y_k^\delta/\varsigma$; so each
coordinate of $\phi_k$ is a polynomial, of some fixed degree $e_k$, in these functions.  At $x$ with $k(x)=k$,
$|y_k^\delta/\varsigma(y)|_w=\|y\|_w^\delta/|\varsigma(y)|_w=2^{\lambda(x)}/\|\varsigma\|_w$, so
$\log^+|\phi_k(x)|_w\le\log C_w+e_k\lambda(x)$.  Adding gives~\eqref{eq:85.2} for the vector coordinates
(at infinite places the sum of two terms costs $\log2$), and the abelian generators were treated above.
\end{proof}

\emph{One row.}  Each row multiplier is, entry by entry, the value at the row of a polynomial in the
generators of degree and coefficient joint size $QR^{O(1)}$ (\S\S\ref{sec:84.3}--\ref{sec:85.1}).  Its
logarithm at $w$ is at most the coefficient term, plus the logarithm of the number of monomials at
infinite places, plus the degree times the bound~\eqref{eq:85.2}.  Summing with the weights, and using
$\sum_w\omega_w\log^+|N|_w^{-1}=\log N$, $\sum_w\omega_wc_{w_0}=O(1)$ and Lemma~\ref{lem:85.2}(2), the weighted sum
over all places of the logarithms of the coefficient maxima of one row is at most
$H_{\rm row}=QR^{O(1)}$.

\emph{The shifts.}  Put $A_*=100$ and $L_*=\lceil R^{2A_*+5}\rceil$, and choose $L_*$ shifts $T_1,\dots,T_{L_*}$
independently and uniformly in the product $N$-torsion grid; their projections to a factor are
independent and uniform in its $N$-torsion.  Let $\mathrm{Bad}_i\subseteq A_i^{g_i+1}$ be the set of tuples
$(T_0,\dots,T_{g_i})$ for which the translates $D_i-T_s$ have a common point.  It is closed: it is the image
under the proper projection of the incidence set $\{(x,T):x+T_s\in D_i\ \forall s\}\subseteq A_i\times A_i^{g_i+1}$, whose
fibres over $x\in A_i$ are $\prod_s(D_i-x)$, of dimension $(g_i+1)(g_i-1)$; so
$\dim\mathrm{Bad}_i\le g_i+(g_i+1)(g_i-1)<g_i(g_i+1)$.  We require four properties of the shifts:
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item they are pairwise distinct;
\item no $g_i+1$ of them have their $i$-th projections in $\mathrm{Bad}_i$, for every $i$;
\item for every row $x$, every factor $i$ and every infinite place $w$ of $F_N$, fewer than $a_0$ indices $j$
  have $\|\varsigma_i\|(x_i+T_{j,i})<1/N$ at $w$, in the metric of \S\ref{sec:84.4};
\item for every row $x$, every factor $i$ and every place $w\mid v_0$ of $F_N$, fewer than $a_0$ indices $j$ have
  $x_i+T_{j,i}$ reducing into the special polar divisor at $w$,
\end{enumerate}
for a fixed $a_0$ chosen now.  The probability that (S1) fails is at most $L_*^2N^{-2}$.  By
Lemma~\ref{lem:85.3}(1) for $B=A_i^{g_i+1}$ and $Z=\mathrm{Bad}_i$, a tuple of independent uniform torsion
points lies in $\mathrm{Bad}_i$ with probability $O(N^{-c})$, so (S2) fails with probability
$O(\sum_iL_*^{g_i+1}N^{-c})$.  For (S3), a single shift is bad for a given $(x,i,w)$ with probability
$O(N^{-c})$, by Lemma~\ref{lem:84.5}(2) with $\epsilon=1/N$ applied to the translated grid; for (S4), with
probability $O(N^{-c})$, by Lemma~\ref{lem:85.3} on the special fibre.  So $a_0$ or more bad shifts
occur with probability at most $\binom{L_*}{a_0}(CN^{-c'})^{a_0}\le(CL_*N^{-c'})^{a_0}$, with $c'>0$ fixed.  There
are $N^{O(1)}$ triples $(x,i,w)$, because $[F_N:\Q]=m^{O(1)}$; as $L_*=N^{o(1)}$, a fixed $a_0>O(1)/c'$ makes the
total probability of failure tend to $0$.  For large $\ell$ we fix shifts with (S1)--(S4).  At an infinite
place, a good index has $\lambda_{i,w}(x_i+T_{j,i})\le\log N+\log\|\varsigma_i\|_w+O(1)$, and at $w\mid v_0$ a good index has
$\lambda_{i,w}=0$; so at these places the proximities on every translate are $O(1+\log N)$, except at fewer than
$a_0$ indices per factor.

\begin{lemma}[Certificate]\label{lem:85.5}
For each factor $A=A_i$, of dimension $g$, with $\varsigma,\delta,\lambda$ as above, there is $C_0$ such that for every
tuple $T=(T_0,\dots,T_g)$ of torsion points of $A$ not in $\mathrm{Bad}_i$ there are numbers $a_w(T)\ge0$, indexed by
the places of $F'=F(T)$, with $\sum_w\omega_wa_w(T)\le C_0$ and
\[
  \min_{0\le s\le g}\lambda_w(x+T_s)\le a_w(T)\qquad\text{for every place $w$ and every }x\in A(\overline{F'_w}).
\]
\end{lemma}

\begin{proof}
\emph{The addition maps in coordinates.}  Let $\mu_s\colon A\times A^{g+1}\to A$ be $(x,T)\mapsto x+T_s$, and embed
$P=A\times A^{g+1}$ by the Segre product of the given embeddings, with hyperplane bundle $\cO_P(1)$.  By
\cite[Tag~01YS, (1) and (4)]{Stacks} applied to the coherent sheaves $\mu_s^*\cO(-1)\otimes\cO_P(E)$ and to the ideal sheaf
of $P$ in the ambient multiprojective space, after its Segre embedding, there is $E_1$ such that for
$E\ge E_1$ the bundle $\mu_s^*\cO(-1)\otimes\cO_P(E)$ is generated by finitely many global sections $\tau_{s,\alpha}$, and
every section of $\cO_P(E')$, $E'\ge E_1$, is the restriction of a multihomogeneous form of multidegree
$(E',\dots,E')$.  The products $\tau_{s,\alpha}\cdot\mu_s^*y_k$ are sections of $\cO_P(E)$; lift them to forms
$\Phi^{(s,\alpha)}_k(X,T)$.  Where $\tau_{s,\alpha}\ne0$, $\mu_s(x,T)=[\Phi^{(s,\alpha)}_0:\cdots:\Phi^{(s,\alpha)}_n]$; and for each $s$ the
$\tau_{s,\alpha}$ have no common zero.  Put $F_{s,\alpha}=\varsigma(\Phi^{(s,\alpha)}_0,\dots,\Phi^{(s,\alpha)}_n)$, a multihomogeneous form.
Whenever $\Phi^{(s,\alpha)}(X,T)\ne0$ it is proportional to the coordinates of $x+T_s$, so
$|F_{s,\alpha}(X,T)|_w=\|\Phi^{(s,\alpha)}(X,T)\|_w^\delta\,\|\varsigma\|_w\,2^{-\lambda_w(x+T_s)}$, and this also holds when
$\Phi^{(s,\alpha)}(X,T)=0$.  For coordinates with $\|X\|_w=\|T_r\|_w=1$ for all $r$, the fixed forms
$\Phi^{(s,\alpha)}$ satisfy $\|\Phi^{(s,\alpha)}(X,T)\|_w\le C_w$; so
\begin{equation}\label{eq:85.3}
  \log|F_{s,\alpha}(X,T)|_w\le\log C_w-\lambda_w(x+T_s)\qquad(\|X\|_w=\|T_r\|_w=1).
\end{equation}

\emph{A certificate of fixed degree.}  For a tuple $T$ (a point of $A^{g+1}$), consider the forms
$F_{s,\alpha}(X,T)$ in $X$ together with a fixed set of generators of the homogeneous ideal of $A$.  If
$T\notin\mathrm{Bad}_i$ they have no common zero in $\mathbb P^n(\Qbar)$, since a common zero $x$ would lie on $A$ with
$x+T_s\in D_i$ for every $s$ (because for each $s$ some $\tau_{s,\alpha}$ does not vanish at $(x,T)$).  By the
Nullstellensatz \cite[Tag~00FV]{Stacks}, applied to the affine cone, whose common zero set is then the origin,
every coordinate $X_k$ has a power in the ideal they generate; so for some $e$ every form of degree $e$
in $X$ lies in it, that is, the linear map
\[
  \Psi_{T,e}\colon(\mathcal A_{s,\alpha},\mathcal B)\longmapsto\sum_{s,\alpha}\mathcal A_{s,\alpha}(X)F_{s,\alpha}(X,T)+\mathcal B(X)
\]
from tuples of forms of the complementary degrees and of elements $\mathcal B$ of the degree-$e$ part of the
ideal of $A$, to the forms of degree $e$, is onto.  Its matrix has entries that are polynomials of bounded
degree in the coordinates of $T$, with fixed coefficients; so the set $\mathcal V_e$ of $T$ for which $\Psi_{T,e}$ is
onto is open (some maximal minor does not vanish), and $\mathcal V_e\subseteq\mathcal V_{e+1}$, because every form of degree $e+1$
is a combination of $X_k$ times forms of degree $e$.  The $\mathcal V_e$ cover $A^{g+1}\smallsetminus\mathrm{Bad}_i$, which is
quasi-compact, so there is one $e$ with $A^{g+1}\smallsetminus\mathrm{Bad}_i\subseteq\mathcal V_e$.  If $\Psi_{T,e}$ is onto over
$\Qbar$, it is onto over $F'=F(T)$, since this is a linear system with coefficients in $F'$.

\emph{Heights.}  Normalize the coordinates of each $T_r$ by making one nonzero coordinate equal to $1$;
the resulting affine tuple has $\sum_w\omega_w\log\|T_r\|_w=h(T_r)\le C$ by the product formula and
Lemma~\ref{lem:85.2}(2).  For $T\notin\mathrm{Bad}_i$ choose one of the finitely many maximal minors of the matrix of
$\Psi_{T,e}$ that does not vanish at $T$, and solve, by Cramer's rule, for coefficient forms
$\mathcal A^{(k)}_{s,\alpha}$ with $X_k^e\equiv\sum\mathcal A^{(k)}_{s,\alpha}F_{s,\alpha}$ modulo the ideal of $A$.  The coefficients of the
$\mathcal A^{(k)}_{s,\alpha}$ are quotients of polynomials of bounded degree, with fixed coefficients, in the coordinates of
$T$, by the nonzero value $\mu(T)$ of the chosen minor.  The Weil height of a value of such a polynomial at
$T$ is $O(1+\sum_rh(T_r))=O(1)$, and $h(\mu(T)^{-1})=h(\mu(T))$ by the product formula; so the coefficient tuple
of all the $\mathcal A^{(k)}$ has $\sum_w\omega_w\log^+\|\mathcal A\|_w\le C$, where $\|\mathcal A\|_w$ is the largest absolute value of a
coefficient, uniformly in $T$.

\emph{Evaluation.}  Let $x\in A(\overline{F'_w})$ and choose coordinates with $\|X\|_w=1$ and $|X_k|_w=1$.  Evaluating
the certificate at the normalized coordinates of $T$ (each $T_r$ rescaled to norm $1$, which multiplies
$F_{s,\alpha}$ by a factor of absolute value $\prod_r\|T_r\|_w^{-\delta E}$) and using~\eqref{eq:85.3},
\[
  1=|X_k^e|_w\le C_w\,\|\mathcal A\|_w\prod_r\|T_r\|_w^{\delta E}\cdot C_w\,2^{-\min_s\lambda_w(x+T_s)}
\]
(at infinite places with an extra factor, the number of monomials, which is fixed).  So
$\min_s\lambda_w(x+T_s)\le a_w(T)$ with
$a_w(T)=2\log C_w+\log^+\|\mathcal A\|_w+\delta E\sum_r\log^+\|T_r\|_w+O(1)[w\mid\infty]$, and
$\sum_w\omega_wa_w(T)\le C_0$ by the bounds above.
\end{proof}

\emph{The other finite places.}  For a finite place $w$ of $F_N$ not above $v_0$ put
\[
  b^{\rm prox}_w=\sum_i\sum_{\{j_0,\dots,j_{g_i}\}}a_w(T_{j_0,i},\dots,T_{j_{g_i},i}),
\]
the sum over the factors and over the
$O(L_*^{g_i+1})$ sets of $g_i+1$ distinct indices; by (S2) and Lemma~\ref{lem:85.5}, the summands are defined,
nonnegative, and $\sum_w\omega_wb^{\rm prox}_w\le C_0\sum_iL_*^{g_i+1}=R^{O(1)}$.  On every translate, at such a place, at most
$g_i$ indices $j$ have $\lambda_{i,w}(x_i+T_{j,i})>b^{\rm prox}_w$: otherwise $g_i+1$ of them would violate
Lemma~\ref{lem:85.5} for that tuple, because $b^{\rm prox}_w$ dominates each of its summands.  At the infinite places
and the places above $v_0$ put $b^{\rm prox}_w=C(1+\log N)$, which bounds the proximities there except at fewer than
$a_0$ indices per factor.  So, at every place, at most $c_1=\sum_i\max(a_0,g_i)$ indices of a translate exceed
$b^{\rm prox}_w$ in some factor.

\emph{Blocks.}  Each row lies in exactly $L_*$ translates $x+\{T_1,\dots,T_{L_*}\}$, by (S1).  As long as the
unused rows form a fraction at least $\epsilon=R^{-A_*-2}$ of the grid, the number of pairs (translate, unused row
in it) is at least $\epsilon L_*$ times the number of translates, so some translate contains at least
$\epsilon L_*\ge R^{A_*+3}$ unused rows; make them a block.  Discard the final fraction below $\epsilon$.  The block lengths
$l_0$ lie between $R^{A_*+3}$ and $L_*=R^{O(1)}$.  Exact pole rows were assigned zero at the outset.  By
Lemma~\ref{lem:85.4}, polynomial evaluation, and the joint and local coefficient bounds of
\S\S\ref{sec:84.3}--\ref{sec:85.1}, at every place $w$ and with at most $c_1$ exceptional rows per block, all
logarithms of coefficient maxima are bounded by
\[
  b_w=L_w(\text{coefficients})+[w\mid\infty]\,O(\log QR)+QR^{O(1)}\bigl(c_{w_0}+C\log^+|N|_w^{-1}+Cb^{\rm prox}_w\bigr),
\]
and these satisfy
\[
  \max_{w\mid\infty}b_w+\sum_{w\nmid\infty}\omega_wb_w+\max_{w\mid v_0}b_w\le QR^{O(1)},
\]
since $|N|_w=1$ at $w\mid v_0$, $\log N=O(\log m)$, and the coefficients have joint size and local sizes above
$v_0$ at most $QR^{O(1)}$.  The exceptional rows may depend on the place; the bounds are common to all
blocks.

\begin{lemma}[Block correction]\label{lem:85.6}
Let $\mathsf D=\mathrm{diag}(\mathsf D_1,\dots,\mathsf D_{l_0})$ be one block, each $\mathsf D_i$ the matrix of a row (taking maxima
over all coefficient matrices of the polynomial parameters), and put $M_w=\max_i\max(1,|\mathsf D_i|_w)$, so that
$\sum_w\omega_w\log M_w\le l_0H_{\rm row}$.  Suppose that at every place $w$ all but a set $S_w$ of at most $c_1$ indices
satisfy $\log^+|\mathsf D_i|_w\le b_w$, with $S_w=\emptyset$ outside a finite set of places.  Let $B_\star$ be an integer
with $B_\star\ge\max l_0H_{\rm row}+\log(10[F_N:\Q]\,{\rm rd}(F_N))$, the maximum over block lengths, and let
$\mathsf U_{ih}=i^h$ for $1\le i\le l_0$, $0\le h<c_1$.  There is a $c_1\times l_0$ matrix $\mathsf V$ over $F_N$ such that the
corrected block $\mathsf D(I-\mathsf U\mathsf V)$, with $I-\mathsf U\mathsf V$ tensored with the identity of the jet space, satisfies at every
place
\[
  \log^+\bigl|\mathsf D(I-\mathsf U\mathsf V)\bigr|_w\le
  \begin{cases}b_w+O(c_1\log(2l_0))&(w\mid\infty),\\
  \max\bigl(b_w+(c_1-1)\log|l_0!|_w^{-1},\ B_\star\,[w\mid2]\bigr)&(w\nmid\infty),\end{cases}
\]
and $\mathsf D-\mathsf D(I-\mathsf U\mathsf V)$ has rank at most $c_1$ times the jet dimension.
\end{lemma}

\begin{proof}
At a place $w$ with $S_w=\{i_1,\dots,i_{c'}\}\ne\emptyset$, let $\mathsf V_w$ be the $c_1\times l_0$ matrix whose column $j$ is $0$ for
$j\notin S_w$, and, for $j\in S_w$, holds the coefficients of the Lagrange polynomial
$P_j(X)=\prod_{k\in S_w,k\ne j}(X-k)/(j-k)$, of degree $c'-1<c_1$.  Then $(\mathsf U\mathsf V_w)_{ij}=P_j(i)$ for $j\in S_w$ and $0$
otherwise, so the rows of $\mathsf U\mathsf V_w$ with index in $S_w$ are the corresponding rows of the identity.  The entries of
$\mathsf V_w$ are rational, with denominators dividing $(l_0!)^{c_1-1}$, since each $|j-k|\le l_0$ divides $l_0!$, and absolute
values at most $(2l_0)^{c_1}$.  Put $\mathsf V_w=0$ where $S_w=\emptyset$.  Apply Lemma~\ref{lem:84.1} to each entry of
$\mathsf V$, with centres the entries of $\mathsf V_w$ and radii $M_w^{-1}$ at infinite places and $|2^{B_\star}|_w^{-1}M_w^{-1}$ at finite
places; these lie in the value groups, the balls are the rings of integers at all but finitely many places,
and $\sum_w\omega_w\log r_w=B_\star\sum_{w\mid2}\omega_w-\sum_w\omega_w\log M_w\ge B_\star-l_0H_{\rm row}\ge\log(10[F_N:\Q]{\rm rd}(F_N))$,
because $\sum_{w\mid2}\omega_w=1$.  This gives $\mathsf V$.  At a place $w$ write
$\mathsf D(I-\mathsf U\mathsf V)=\mathsf D(I-\mathsf U\mathsf V_w)-\mathsf D\mathsf U(\mathsf V-\mathsf V_w)$.  The first term vanishes on the rows in $S_w$; on the other
rows it is at most $2^{b_w}(2l_0)^{O(c_1)}$ at infinity and $2^{b_w}|(l_0!)^{c_1-1}|_w^{-1}$ at finite places.  The second
term is at most $M_w\cdot c_1l_0^{c_1}\cdot M_w^{-1}$ at infinity and $M_w\cdot|2^{B_\star}|_w^{-1}M_w^{-1}$ at finite places, the
entries of $\mathsf U$ being integers.  The rank statement holds because $\mathsf D\mathsf U\mathsf V$ factors through $c_1$ copies of the jet
space.
\end{proof}

\emph{The right factor.}  Apply Lemma~\ref{lem:85.6} to every block, with the common $B_\star$, which is
$QR^{O(1)}$, and use the right factor $\mathsf C=I-\mathsf U\mathsf V$, tensored with the jet identity and zero on the discarded
rows.  Its difference from the identity has normalized rank at most $c_1R^{-A_*-3}+\epsilon=O(R^{-100})$.  By the
lemma, the joint size of all corrected arrays together is at most
\[
  \max_{w\mid\infty}b_w+\sum_{w\nmid\infty}\omega_wb_w+(c_1-1)\log(l_0!)+B_\star+O(c_1\log l_0)=QR^{O(1)},
\]
using the factorial of the largest block length as a common bound, and the individual size at every
place above $v_0$ is at most $b_w+(c_1-1)v_p(l_0!)\log p+B_\star[p=2]=QR^{O(1)}$, also when $p=2$.  The right factor is
the same for all parameter coefficients, so the rank estimate after substitution does not depend on
their number.

\subsection{Complete shifts, interpolation and localization}
\label{sec:85.3}

For each required character take the original algebraic shift $L_r$ to be the jet multiplier of
\S\ref{sec:84.4}, zero on exact pole rows, with the right correction of
\S\ref{sec:85.2}.  At the distinguished embedding it differs from the ideal character
multiplication by a matrix of norm at most $2^{-B_2}$ plus a matrix of normalized rank $O(R^{-100})$:
apply the norm estimate on the retained rows before the correction; the change on the other rows
and the right correction cost rank only.  The log norm of the combined rank error is $B_2R^{O(1)}$,
by subtraction, since the corrected array and the ideal array are bounded.  The raw values on
exceptional rows need no uniform archimedean bound.

At a place $v\mid v_0$ match original torsion with central torsion by reduction, in the direction
of \S\ref{sec:85.1}.  Let $D_{v,*}$ be the uncorrected original multiplier on the good special
rows, zero on the others, and $D_v(\Gamma)$ the raw central polynomial multiplier of
\S\ref{sec:85.1}, with the same omissions and the original order of rows; here $\Gamma=(K,\lambda)$ as in
\textup{(X4)} \textup{(}\S\ref{sec:86.0}\textup{)}, with $\lambda$ empty in this setting.  Let $C_v$ be the central right factor of
\S\ref{sec:85.2} in that order.  Then
\[
  E_v=(L_r-D_{v,*})+D_v(\Gamma_*)(I-C_v)
\]
has normalized rank $O(R^{-100})$ and receiving log norm $PR^{O(1)}$.  Indeed $D_{v,*}$ has bounded
local chart inputs on the retained rows, the raw value $D_v(\Gamma_*)$ differs from it by at most
$2^{-60P}$, and the corrected value obeys the coefficient bound of \S\ref{sec:85.2}
evaluated at the fixed local matrices.  Nothing here depends on the extra scalar variables $y$ of Theorem~\ref{thm:3.1}\textup{(ii)}.  This
definition avoids multiplying an uncontrolled right factor into a small error.

\begin{lemma}[Lifting a local matrix]\label{lem:85.7}
Let $v$ be a place of $F_N$ above $v_0$, and let $E$ be an $n_1\times n_2$ matrix over $(F_N)_v$ of rank
$r$, with $\log|E|_v\le H$ for some $H\ge1$.  For every $\epsilon_0\ge1$ there is a matrix $\widehat E$ over
$F_N$ of rank at most $r$ with $|\widehat E-E|_v\le2^{-\epsilon_0}$ whose entries have joint size, and
individual size at every place above $v_0$, at most $C(H+\epsilon_0+\log(2+n_1n_2))+2\log(10[F_N:\Q]\,{\rm
rd}(F_N))$, with $C$ depending only on $p$.  If $r=0$, take $\widehat E=0$.
\end{lemma}

\begin{proof}
Among all $r\times r$ minors of $E$ choose one, $\delta=\det E_{I,J}$, of largest absolute value $|\cdot|_v$; it is
nonzero since $E$ has rank $r$.  The columns $J$ are then independent, hence a basis of the column space,
so $E=E_{\cdot,J}K$ for a unique $r\times n_2$ matrix $K$, and restricting to the rows $I$ gives
$K=E_{I,J}^{-1}E_{I,\cdot}$.  By Cramer's rule each entry of $K$ is, up to sign, the quotient by $\delta$ of the
$r\times r$ minor of $E$ with rows $I$ and with one column of $J$ replaced by another column of $E$; by the
choice of $\delta$ that minor is at most $|\delta|_v$.  So $|K|_v\le1$, and $|E_{\cdot,J}|_v\le2^H$.

Let $a$ be an entry of $E_{\cdot,J}$ or of $K$, so $|a|_v\le2^H$.  Put $u_1=\lceil H/\log p\rceil$ and choose
$u_2$ with $u_2\log p\ge\epsilon_0+2H+\log p+2$; then $p^{u_1}a$ is $v$-integral.  Apply
Lemma~\ref{lem:84.1} to $F'=F_N$ with: at $v$, the ball of centre $p^{u_1}a$ and radius
$|p^{u_2}|_v$; at every other finite place, the ring of integers; at the infinite places, centre $0$ and
radius $\log r_\infty=\log(10[F_N:\Q]\,{\rm rd}(F_N))+\omega_vu_2\log p$.  Since the weights of the
infinite places sum to one, $\sum_w\omega_w\log r_w=-\omega_vu_2\log p+\log r_\infty=\log(10[F_N:\Q]\,{\rm rd})$,
so there is $a'\in F_N$ in all the balls.  It is an algebraic integer (integral at $v$ because the centre is
and the radius is at most $1$), with $|a'|_w\le r_\infty$ at the infinite places, and $\hat a=p^{-u_1}a'$
satisfies $|\hat a-a|_v=|p^{-u_1}|_v\,|a'-p^{u_1}a|_v\le p^{u_1-u_2}\le2^{-\epsilon_0-H-2}$.  Its joint size is at
most $\log r_\infty+u_1\log p$: at the infinite places $|\hat a|\le|a'|\le r_\infty$, and the factor $p^{-u_1}$ costs
$u_1\log p$ in weighted sum over the places above $p$, where $a'$ is integral; at every place $w$ above $v_0$
its size is at most $u_1\log p$.
These bounds do not depend on the entry, so they hold for the tuple of all entries.  Let $\widehat A$ and
$\widehat K$ be the matrices of the $\hat a$, and $\widehat E=\widehat A\widehat K$, of rank at most $r$.  By the
ultrametric inequality,
$|\widehat E-E|_v\le\max(|\widehat A-E_{\cdot,J}|_v|\widehat K|_v,\ |E_{\cdot,J}|_v|\widehat K-K|_v)\le2^{-\epsilon_0}$, and an entry
of $\widehat E$ is a sum of $r$ products of entries, so its joint and local sizes are at most twice the
above plus $\log r$.
\end{proof}

In this setting both the true comparison between lifts and the raw torsion jets lie in $(F_N)_v$, by
Lemma~\ref{lem:4.1}(3), finite extensions of the fixed field being allowed.  Apply
Lemma~\ref{lem:85.7} to $E=E_v$ with $H=PR^{O(1)}$ and $\epsilon_0=50P$; the matrices have $N^{O(1)}$ rows
and columns and ${\rm rd}(F_N)=m^{O(1)}$ (\S\ref{sec:84.2}).  This gives $\widehat E_v$ over $F_N$ of
rank at most that of $E_v$, with $|\widehat E_v-E_v|_v\le2^{-50P}$ and joint and local sizes $PR^{O(1)}$.  Define the
\emph{complete polynomial sample}
\[
  L_{r,v}(\Gamma)=D_v(\Gamma)C_v+\widehat E_v .
\]
It has joint coefficient and integer-sample size $PR^{O(1)}$ at nodes of polynomial size, and
degree $PR^{O(1)}$.  Its true-value error is at most $2^{-50P}$, by the identity
\begin{equation}\label{eq:85.4}
  L_r-L_{r,v}(\Gamma_*)=D_{v,*}-D_v(\Gamma_*)+E_v-\widehat E_v .
\end{equation}
All original shifts and complete samples are fixed before a complex localization precision is
chosen.

At any complex embedding take the actual central labels in the chosen period marking, and the
same shift polynomial read at that embedding.  The increment in torus parameters is
$M_\xi^{-1}\xi$, with $M_\xi^{-1}=\Omega_\cen^{-1}K_{\rm var}$ at this embedding; at every integral $\Gamma$ as in \textup{(X6)}, in particular at the nodes of
\S\ref{sec:86.5}, both this matrix and its inverse have polynomial size, since strictly
diagonally dominant integer blocks have $|\det|\ge1$.  Off the complex pole tubes of
\S\ref{sec:84.4} the analytic multiplier, before jets are taken, has log supremum
$PR^{O(1)}$ on complex neighbourhoods of width $c\rho$ in the torus coordinates, by the polynomial
degree, the coefficient bounds before evaluation, and the fixed pole orders.  The Cauchy radius of
the jets in the Lie variables can be taken $c'\rho/(1+\|M_\xi^{-1}\|)$, since the displacement in
torus coordinates is $M_\xi^{-1}\xi$.  Extend these good analytic jets by zero in the complex tubes.
Their difference from the complete sample has normalized rank $O(R^{-100})$, by the special and
complex omissions, the right correction and the lifted rank terms, and log norm $PR^{O(1)}$, by
subtraction of bounded matrices.  Dense sets of exceptional finite rows, after permutation, do not
require geometric enlargement.  Only the analytic jets are used in the following Fourier
calculation.

We now localize the complete shifts in frequency.  Fix a complex embedding, an integral $\Gamma$ as in
\textup{(X6)} (for instance a node of \S\ref{sec:86.5}), and the matrix $M_\xi$ of the increment there, with
$\|M_\xi\|+\|M_\xi^{-1}\|\le m^{O(1)}$.  Let $d$ be the total torus dimension of the list.

\begin{lemma}[Character jet basis]\label{lem:85.8}
The character jets $\chi'_r(\theta,\xi)=\exp(\tau r(\theta+M_\xi^{-1}\xi))\bmod(\xi)^{M_{\rm j}}$, for
$r=q_0+Ni$ with $q_0\in[0,N)^d\cap\Z^d$, $i\in\Z^d_{\ge0}$ and $|i|<M_{\rm j}$, form a basis of the register of
functions on the grid $N^{-1}\Z^d/\Z^d$ with values in $\C[\xi]/(\xi)^{M_{\rm j}}$, and both changes of basis
between them and the delta-times-monomial basis have log norm $O(M_{\rm j}\log m)$.  The same holds for
any $d\times d$ matrix in place of $M_\xi^{-1}$ whose norm and inverse norm are $m^{O(1)}$; in particular for the
original grid at $\sigma_0$, with $\Omega_\orig^{-1}$ in place of $M_\xi^{-1}$.
\end{lemma}

\begin{proof}
On the grid, $\exp(\tau Ni\theta)=1$, so $\chi'_{q_0+Ni}=\exp(\tau q_0\theta)\cdot\exp(\tau(q_0+Ni)M_\xi^{-1}\xi)$.  Finite
Fourier transformation in $\theta$ is unitary up to the factor $N^{d/2}$ and splits the register into the
blocks $\exp(\tau q_0\theta)\otimes\C[\xi]/(\xi)^{M_{\rm j}}$.  In the block of $q_0$, multiplication by
$\exp(-\tau q_0M_\xi^{-1}\xi)$, whose coefficients are at most $(CN\|M_\xi^{-1}\|)^{M_{\rm j}}$, reduces us to the
vectors $(1+Z)^i$, where $Z_k=\exp(\tau N(M_\xi^{-1}\xi)_k)-1$.  The substitution $\xi\mapsto Z$ is a formal change of
coordinates with invertible linear part $\tau NM_\xi^{-1}$, so the $Z^{i'}$, $|i'|<M_{\rm j}$, form a basis of
$\C[\xi]/(\xi)^{M_{\rm j}}$; the coefficients of $Z^{i'}$ in the monomials of $\xi$, and of $\xi^\alpha$ in the $Z^{i'}$
(through $\xi=(\tau N)^{-1}M_\xi\log(1+Z)$ with the truncated logarithm), are at most
$m^{O(M_{\rm j})}M_{\rm j}^{O(M_{\rm j})}$.  Finally $(1+Z)^i=\sum_{i'\le i}\binom i{i'}Z^{i'}$ is unitriangular with
entries at most $2^{M_{\rm j}}$, and so is its inverse,
$Z^i=\sum_{i'\le i}(-1)^{|i-i'|}\binom i{i'}(1+Z)^{i'}$.  Multiplying the norms of these finitely many
operators, and using $\log M_{\rm j}=O(\log m)$ and $\log N=O(\log m)$, gives the bound.
\end{proof}

\begin{lemma}[Smooth cutoff]\label{lem:85.9}
Let $\psi$ be a fixed smooth probability density on $\R^d$ supported in the unit ball, put
$C_\psi=\max_k\|\partial_k\psi\|_{L^1}$ and $\psi_s(x)=s^{-d}\psi(x/s)$.  For a measurable $Y\subseteq\R^d/\Z^d$, an integer
$Q\ge1$ and $0<s<1/(2Q)$, the function $\chi=\mathbf 1_Y*\psi_s^{*Q}$ satisfies $0\le\chi\le1$; $\chi(x)=1$ if the
ball of radius $Qs$ about $x$ lies in $Y$, and $\chi(x)=0$ if it misses $Y$; and
$|\partial^\alpha\chi|\le(C_\psi/s)^{|\alpha|}$ for every multi-index with $|\alpha|\le Q$.
\end{lemma}

\begin{proof}
$\psi_s^{*Q}$ is a probability density supported in the ball of radius $Qs$, which gives the first three
assertions.  For $|\alpha|\le Q$ write $\partial^\alpha=\partial_{k_1}\cdots\partial_{k_{|\alpha|}}$ and put one derivative on each of
$|\alpha|$ different factors:
$\partial^\alpha\chi=\mathbf 1_Y*\partial_{k_1}\psi_s*\cdots*\partial_{k_{|\alpha|}}\psi_s*\psi_s^{*(Q-|\alpha|)}$.  By Young's inequality
$\|f*g\|_\infty\le\|f\|_\infty\|g\|_{L^1}$ and $\|\partial_k\psi_s\|_{L^1}=C_\psi/s$ at most, the bound follows.
\end{proof}

\emph{The multiplier.}  For one complete shift at this embedding and this $\Gamma$, let $G(\theta)$ be the analytic
multiplier before jets are taken, a function of the central torus parameters.  By
\S\ref{sec:84.4} (Lemma~\ref{lem:84.5} and the paragraph on neighbourhoods) and the degree and
coefficient bounds of the complete sample, $G$ is holomorphic, with $\log\sup|G|\le H_1=PR^{O(1)}$, on the
complex neighbourhood of size $c\rho$ of the set of real parameters where the section norms are at least
$3\rho$.  Let $Y$ be the set where they are at least $5\rho$, put $Q_{\rm c}=\lceil PR^{C_2}\rceil$ with $C_2$ chosen
below, and $s=c'\rho/Q_{\rm c}$ with a fixed $c'$ so small that a displacement of $c'\rho$ in the parameters changes
each section norm by at most $\rho$.  Let $\chi=\mathbf 1_Y*\psi_s^{*Q_{\rm c}}$.  By Lemma~\ref{lem:85.9}, $\chi=1$ where
the norms are at least $6\rho$, in particular near every retained row, and $\chi=0$ where some section norm is less than $4\rho$;
the multiplier $g=\chi G$ is smooth and periodic on the real torus.  For $|\alpha|\le Q_{\rm c}$, by Leibniz, Lemma
\ref{lem:85.9} and Cauchy's estimates $|\partial^\gamma G|\le2^{H_1}\gamma!(c\rho)^{-|\gamma|}\le2^{H_1}(Q_{\rm c}/(c\rho))^{|\gamma|}$ at the
points of the support of $\chi$,
\begin{equation}\label{eq:85.5}
  |\partial^\alpha g|\le\sum_{\beta\le\alpha}\binom\alpha\beta\Bigl(\frac{C_\psi Q_{\rm c}}{c'\rho}\Bigr)^{|\beta|}
  2^{H_1}\Bigl(\frac{Q_{\rm c}}{c\rho}\Bigr)^{|\alpha-\beta|}
  =2^{H_1}\Bigl(\frac{C_4Q_{\rm c}}\rho\Bigr)^{|\alpha|},\qquad C_4=\frac{C_\psi}{c'}+\frac1c,
\end{equation}
where $H_1=PR^{O(1)}$ does not depend on $C_2$.  For a frequency $z\in\Z^d\smallsetminus\{0\}$ choose $k$ with
$|z_k|=\|z\|_\infty$ and integrate by parts $Q_{\rm c}$ times in $\theta_k$; there are no boundary terms on the torus,
so
\begin{equation}\label{eq:85.6}
  |\hat g(z)|=\Bigl|\int_{\R^d/\Z^d}g(\theta)e^{-2\pi iz\cdot\theta}\,d\theta\Bigr|
  \le\frac{\sup|\partial_k^{Q_{\rm c}}g|}{(2\pi\|z\|_\infty)^{Q_{\rm c}}}
  \le2^{H_1}\Bigl(\frac{C_4Q_{\rm c}}{2\pi\rho\|z\|_\infty}\Bigr)^{Q_{\rm c}} .
\end{equation}

\emph{Truncation.}  Multiplication by the character $\exp(\tau z(\theta+M_\xi^{-1}\xi))$ on the register, in the
delta-times-monomial basis, has norm at most $2^{O((M_{\rm j}+d)\log m)+M_{\rm j}\log(1+\|z\|_\infty)}$, since the
coefficient of $\xi^\alpha$ in $\exp(\tau zM_\xi^{-1}\xi)$ is at most $(C\|z\|_\infty m^{O(1)})^{|\alpha|}$ and there are at most
$M_{\rm j}^{d}$ monomials.  Put $L_{\rm F}=\lceil C_3Q_{\rm c}/\rho\rceil$ with $C_3\ge4C_4$.  The shell
$2^aL_{\rm F}\le\|z\|_\infty<2^{a+1}L_{\rm F}$, $a\ge0$, has at most $(2^{a+3}L_{\rm F})^d$ points, and
by~\eqref{eq:85.6} each of its terms is at most $2^{H_1}(C_4/(2\pi C_32^a))^{Q_{\rm c}}\le2^{H_1-Q_{\rm c}(a+2)}$.
So the terms with $\|z\|_\infty>L_{\rm F}$ contribute, in operator norm, at most
\begin{equation}\label{eq:85.7}
  \sum_{a\ge0}2^{H_1+O((M_{\rm j}+d)\log m)+(M_{\rm j}+d)(a+3+\log L_{\rm F})-Q_{\rm c}(a+2)}
  \le2^{H_1+O(M_{\rm j}\log m)-Q_{\rm c}/2},
\end{equation}
using $\log L_{\rm F}=O(\log m)$ and $Q_{\rm c}\ge2(M_{\rm j}+d)$.  Choose $C_2$ so large that
$H_1+M_{\rm j}\log m+PR^{T_{\rm loc}}=o(Q_{\rm c})$; this is possible because $H_1$ and $M_{\rm j}\log m$ are
$PR^{O(1)}$ with exponents independent of $C_2$.  Then~\eqref{eq:85.7} is at most $2^{-PR^{T_{\rm loc}}}$.
The Fourier series of $g$ converges absolutely together with all derivatives of order less than
$M_{\rm j}$, by~\eqref{eq:85.6} and $Q_{\rm c}>M_{\rm j}+d+1$.  At a retained row, $g=G$ near the row, the real
derivatives of $g$ there are the complex derivatives of the holomorphic $G$, and the jet in the complex
increment $M_\xi^{-1}\xi$ uses only these derivatives; so on the retained rows the jet multiplier of $G$ equals
$\sum_z\hat g(z)\,\mathrm{Mult}(\chi'_z)$, and the retained part
$\mathfrak B_0=\sum_{\|z\|_\infty\le L_{\rm F}}\hat g(z)\,\mathrm{Mult}(\chi'_z)$, extended to all rows, differs from it by a
matrix of norm at most $2^{-PR^{T_{\rm loc}}}$ on the retained rows plus a matrix supported on the excluded rows,
whose fraction is $O(R^{-100})$ (Lemma~\ref{lem:84.5}).

\emph{Boxes.}  Put $s_{\rm F}=\lceil L_{\rm F}R^{40}\rceil$.  Since $PR^C=o(N)$ for every fixed $C$, which is where $k\ge2$
is needed, $s_{\rm F}\le N$.  An interval of integers of length $N$ is a union of consecutive intervals of
lengths in $[s_{\rm F},3s_{\rm F}]$: write $N=qs_{\rm F}+r_0$ with $q\ge1$ and $0\le r_0<s_{\rm F}$, and take $q-1$ intervals of
length $s_{\rm F}$ and one of length $s_{\rm F}+r_0$.  Taking products, partition each cube $Ni+[0,N)^d$ into boxes with
integer sides between $s_{\rm F}$ and $3s_{\rm F}$; the partition depends only on $N$, $d$ and $s_{\rm F}$, so it is common to
all shifts at this embedding and this $\Gamma$.  $\mathrm{Mult}(\chi'_z)$ sends $\chi'_{r'}$ to $\chi'_{r'+z}$.  If $\|z\|_\infty\le L_{\rm F}$ and
$r'$ is at sup-distance greater than $L_{\rm F}$ from every face of its box, then $r'+z$ lies in the same box, hence
in the same cube and within the index range.  In a box with sides $s_1,\dots,s_d\in[s_{\rm F},3s_{\rm F}]$ the number of
$r'$ within distance $L_{\rm F}$ of a face is at most
\begin{equation}\label{eq:85.8}
  \sum_{k=1}^d2(L_{\rm F}+1)\prod_{k'\ne k}s_{k'}\le\frac{2d(L_{\rm F}+1)}{s_{\rm F}}\prod_{k'}s_{k'}
  =O_d(R^{-40})\prod_{k'}s_{k'} .
\end{equation}
Let $\mathfrak B$ be the box-diagonal part of $\mathfrak B_0$.  Then $\mathfrak B_0-\mathfrak B$ is supported on the columns
of~\eqref{eq:85.8}, so its normalized rank is $O_d(R^{-40})$.  We take the box-diagonal part of the retained
Fourier sum alone, with all earlier rank errors already set aside; this gives the stated rank estimate for
the whole Fourier sum.  (Removing the block-diagonal part of an earlier rank error need not preserve a
rank bound.)  Both $\mathfrak B$ and $\mathfrak B_0-\mathfrak B$ have log norm $PR^{O(1)}$ in the character basis, by
Lemma~\ref{lem:85.8}, \eqref{eq:85.6} with $|\hat g(z)|\le2^{H_1}$, the count $(3L_{\rm F})^d$ of retained
frequencies, and subtraction; only these separate bounds may depend on the requested precision
$T_{\rm loc}$.

In sum: for every fixed $T_{\rm loc}$, each complete shift can be changed by an error of operator norm at most
$2^{-PR^{T_{\rm loc}}}$ in the original jet basis so as to preserve the common Fourier boxes, of side $PR^{O(1)}$,
up to normalized rank $O(R^{-40})$, the two parts having log norm $PR^{O(1)}$ in the character basis.

\section{Proof of Theorem~\ref{thm:3.1}, III: one algebraic tensor, interpolation and compression}
\label{sec:86}

\setcounter{subsection}{-1}
\subsection{The interface}
\label{sec:86.0}

Sections~\ref{sec:86} and~\ref{sec:87} use Sections~\ref{sec:84}--\ref{sec:85} only
through the data listed below and Lemmas~\ref{lem:84.1} and~\ref{lem:85.8}.  We state the
data as hypotheses.

Fix $d\ge1$, $k\ge2$, $b=d^k$ and the exponents $\alpha_0,\eta,\delta$ of
\S\ref{sec:3.2}; fix block sizes $a_1,\dots,a_{n'}\ge1$ with $\sum_ja_j=d$, an equivalence
relation $\sim$ on $\{1,\dots,n'\}$ such that $a_j=a_{j'}$ whenever $j\sim j'$, and an integer
$s_\lambda\ge0$; and fix $F\supseteq F_{\rm im}$, $\sigma_0$ and $v_0$ as in \S\ref{sec:3.1}.  Let $\ell\ne p$
be a prime, $1\le w\le b$, $h_0\ge1$, $m=\ell^w$, $N=m^k$, $V=\Z^d$, $L=V^{\otimes k}$, $S\subset L/NL$ a
subgroup of index $m$, and use the scales of \S\ref{sec:84.1}.  An \emph{exclusion datum} at
$(\ell,w,h_0,S)$ consists of the following.
\begin{enumerate}[label=\textup{(X\arabic*)}]
\item \emph{Registers.}  The jet register $\mathcal J$ of functions of $\theta\in N^{-1}\Z^d/\Z^d$
  with values in $\C[\xi]/(\xi)^{M_{\rm j}}$; an invertible complex $d\times d$ matrix $\Omega_\orig$;
  and, for each complex embedding $\sigma$ of the field of \textup{(X2)}, an invertible complex
  matrix $\Omega^\sigma_\cen$, block diagonal for $(a_j)$; with $\|\Omega_\orig\|$,
  $\|\Omega_\orig^{-1}\|$, $\|\Omega^\sigma_\cen\|$ and $\|(\Omega^\sigma_\cen)^{-1}\|$ at most $m^{O(1)}$.
\item \emph{The field.}  A finite Galois extension $F_N/F$, with an extension of $\sigma_0$, containing
  $\zeta_N=\sigma_0^{-1}(e^{\tau/N})$, with $[F_N:\Q]\le m^{O(1)}$ and ${\rm rd}(F_N)\le m^{O(1)}$.  Its
  \emph{receiving places} are its places above $v_0$, and its \emph{outgoing embeddings} are its
  complex embeddings.
\item \emph{Original shifts.}  For every $v\in\Z^d$ with $\|v\|_\infty\le m$, a matrix $L_v$ over $F_N$
  acting on $\mathcal J$, of joint size and individual sizes above $v_0$ at most $B_2R^{O(1)}$, such
  that at $\sigma_0$, in the original basis, $L_v=\mathbf m_v+E^{\rm nm}_v+E^{\rm rk}_v$ with
  $\|E^{\rm nm}_v\|\le2^{-B_2}$, $\rank E^{\rm rk}_v\le O(R^{-100})\dim\mathcal J$ and
  $\log\|E^{\rm rk}_v\|\le B_2R^{O(1)}$, where $\mathbf m_v$ is multiplication by
  $\chi^{\Omega_\orig}_v$ \textup{(}\S\ref{sec:86.2}\textup{)}.
\item \emph{Complete samples.}  Variables $\Gamma=(K,\lambda)$, where $K=(K_j)_j$ with $K_j$ an
  $a_j\times a_j$ matrix, the entries being independent variables except that $K_j=K_{j'}$ whenever
  $j\sim j'$, and $\lambda=(\lambda_1,\dots,\lambda_{s_\lambda})$; a
  point $\Gamma_*=(K_*,\lambda_*)$ with entries in $\Cp$; and, for every receiving place $v$ and every
  $v'\in\Z^d$ with $\|v'\|_\infty\le m$, a matrix $L_{v',v}(\Gamma)$ acting on $\mathcal J$ whose entries
  are polynomials over $F_N$ of degree at most $PR^{O(1)}$, with joint and $v$-adic coefficient sizes
  at most $PR^{O(1)}$, such that $|L_{v'}-L_{v',v}(\Gamma_*)|_v\le2^{-50P}$.
\item \emph{Matchings.}  For every receiving place $v$ and outgoing embedding $\sigma$, a group
  isomorphism $G_0(v,\sigma)\colon V/NV\to\Z^d/N\Z^d$.
\item \emph{Localization.}  For every fixed $T_{\rm loc}$, every receiving place $v$, every outgoing
  embedding $\sigma$ and every integral $\Gamma=(K,\lambda)$ with entries of absolute value at most
  $m^2$ in which every block $K_j$ is strictly diagonally dominant, put
  $M_\xi^{-1}=(\Omega^\sigma_\cen)^{-1}K$.  Then each $\sigma(L_{v',v}(\Gamma))$, read in the labels
  $G_0(v,\sigma)\theta$, has log norm $PR^{O(1)}$, and can be changed by an error of operator norm at
  most $2^{-PR^{T_{\rm loc}}}$ in the original jet basis so as to preserve the common Fourier boxes, of
  side $PR^{O(1)}$, of the character basis $\chi^{M_\xi}$, up to normalized rank $O(R^{-40})$, the two
  parts having log norm $PR^{O(1)}$ in that basis.
\item \emph{The hypotheses.}  Conditions \textup{(i)--(iii)} of Theorem~\ref{thm:3.1}, read
  with these $\Omega_\orig$, $\Omega^\sigma_\cen$, $G_0(v,\sigma)$, receiving places and outgoing
  embeddings, with $K=(K_j)_j$ the $K$-part of the variables $\Gamma$ of \textup{(X4)}, so that
  $K_j=K_{j'}$ whenever $j\sim j'$, and with $K_*$ the $K$-part of $\Gamma_*$.
\end{enumerate}
All implied constants are fixed and uniform in $(\ell,w,h_0,S)$; those of \textup{(X6)} may
depend on $T_{\rm loc}$.

\begin{proposition}[The algebraic endgame]\label{prop:86.1}
For fixed $d,k$, exponents, block sizes, the relation $\sim$, $s_\lambda$, $F,\sigma_0,v_0$ and implied
constants there is $\ell_0$ such that no exclusion datum exists at any $(\ell,w,h_0,S)$ with $\ell>\ell_0$
and $h_0=O(\ell^\eta)$.
\end{proposition}

\begin{proof}
This is Sections~\ref{sec:86}--\ref{sec:87}, with the following reading.  The original
shifts of \S\ref{sec:85.3} are those of \textup{(X3)}.  The complete samples
\eqref{eq:85.4} are those of \textup{(X4)}, with $\Gamma$ enlarged by the scalars $\lambda$; in
\S\ref{sec:86.5} these receive the nodes $0,\dots,D_1$, as every scalar does, and blocks $K_j$
and $K_{j'}$ with $j\sim j'$ are one matrix of variables, which receives its nodes once.  The
localization at the end of \S\ref{sec:85.3} is \textup{(X6)}, and the matching of
\S\ref{sec:3.1} is \textup{(X5)}.
The nodes of \S\ref{sec:86.5} are integral, with entries at most $(d+1)(D_1+1)\le m^2$ for
large $\ell$, since $PR^{O(1)}=o(m^2)$, and their blocks are strictly diagonally dominant; so
\textup{(X6)} applies at every node.  Hypotheses \textup{(i)--(iii)} are \textup{(X7)}.
Hypothesis \textup{(iii)} does not involve $\lambda$, so it holds at every node.
Lemmas~\ref{lem:84.1} and~\ref{lem:85.8} are used as stated; the second applies to
$\Omega_\orig^{-1}$ and, at the nodes, to $M_\xi^{-1}=(\Omega^\sigma_\cen)^{-1}K$, whose norms and inverse
norms are $m^{O(1)}$ by \textup{(X1)}, since a strictly diagonally dominant integral block has
determinant of absolute value at least one.  No other property of the data is used.
\end{proof}

\emph{Proof of Theorem~\textup{\ref{thm:3.1}}.}  Sections~\ref{sec:84}--\ref{sec:85}
construct, from \textup{(i)--(iii)} at a large prime $\ell$, an exclusion datum, with implied constants
depending only on the fixed data and on those of \textup{(i)--(iii)}.  It has $s_\lambda=0$, blocks
$a_j=2g_j$, with $j\sim j'$ when the identical pairs $j$ and $j'$ share a block, and $\Gamma_*=K_*$; identical
pairs carry the same data (D1)--(D2), so $K_{j,*}=K_{j',*}$ and $K_*$ is a point of the
variables of \textup{(X4)}.  The
matrices $\Omega_\orig$ and $\Omega^\sigma_\cen$ are fixed, the latter depending only on $\sigma|_F$
\textup{(}\S\ref{sec:3.1}\textup{)}, so their norms and inverse norms are $O(1)$.
Proposition~\ref{prop:86.1} then gives the contradiction.

\subsection{The state space}
\label{sec:86.1}

We set out the operator construction at these scales.  It is the construction of
\cite[\S3.4, pp.~11--14: the couplings, (3.3), Proposition~3.4(1) and its proof]{FW26}, which
follows \cite[\S\S7--8: Lemmas~7.1--7.2, (7.8), Lemma~8.1 and \S\S8.2--8.4]{LGK}; we write it out in
our setting.  It differs from theirs in three places, none of which changes an argument: the full
input is the moving tensor $u$ of hypothesis~(i), of height $O(h_0+\log m)$ with $h_0=O(\ell^\eta)$,
in place of a fixed tensor, so the sizes below are $B_1R^{O(1)}$ rather than $mR^{O(1)}$; the shifts
are the original shifts of \S\ref{sec:85.3}, with norm error $2^{-B_2}$; and the precisions of
the corrections and roundings are the budgets $B_1\ll B_2\ll B_3$ of \S\ref{sec:84.1}.

Let $V=\Z^d$ be the original period lattice $V_\orig$ and $L=V^{\otimes k}$.  A \emph{jet register} is
the space $\mathcal J$ of functions of a label $\theta\in N^{-1}\Z^d/\Z^d$, the labels of
\S\ref{sec:3.1}, with values in $\C[\xi]/(\xi)^{M_{\rm j}}$, where $\xi=(\xi_1,\dots,\xi_d)$
are the coordinates in the algebraic Lie frame of the whole list; so
$\dim\mathcal J=N^d\binom{M_{\rm j}-1+d}d$.  Use $k$ groups of $l$ registers, $kl$ registers in all.  A
\emph{selection} $c$ chooses a set ${\rm dom}(c)\subseteq\{1,\dots,k\}$ of groups and one register
$c(g)$ in each group $g\in{\rm dom}(c)$; its size is $|c|=|{\rm dom}(c)|$.  It is \emph{full} if
$|c|=k$, \emph{proper} otherwise, and \emph{empty} if $|c|=0$.  There are $l^k$ full selections.
\begin{itemize}
\item A full selection $c$ carries the space $\mathcal F_c$ of functions of a label $\lambda_c\in S$
  with values in $\C[t_c]/(t_c^m)$; so $\dim\mathcal F_c=|S|m=N^b$.
\item A proper selection $c$ carries a label $\lambda_c\in V^{\otimes|c|}/NV^{\otimes|c|}$ (for $c$ empty,
  $\lambda_\emptyset\in\Z/N$) and a vector $u_c$ of $d^{|c|}$ variables, the coordinates of a tangent
  tensor in $(\C^d)^{\otimes|c|}$ (for $c$ empty, one scalar variable $u_\emptyset$).  The \emph{proper
  space} $\mathcal P_{\rm r}$ consists of the functions of all proper labels with values in the
  polynomials in all proper variables of total degree less than $M'_{\rm j}$, the \emph{proper degree};
  products in it are truncated below proper degree $M'_{\rm j}$.
\end{itemize}
Tensors over a selection are ordered by the groups.  The state space is
$\mathcal S=\bigotimes_\rho\mathcal J_\rho\otimes\mathcal P_{\rm r}\otimes\bigotimes_c\mathcal F_c$, the
first product over the $kl$ registers and the last over the full selections, and its \emph{original
basis} consists of products of delta functions of the labels and monomials.  The factor
$\mathcal S_{\rm sel}=\mathcal P_{\rm r}\otimes\bigotimes_c\mathcal F_c$ is a commutative ring under
pointwise multiplication of functions followed by truncation.  Put
\[
  p_0=(1+dl)^k-(dl)^k,\qquad
  H_0=\Bigl(N^d\binom{M_{\rm j}-1+d}d\Bigr)^{kl}N^{p_0}\binom{M'_{\rm j}-1+p_0}{p_0} .
\]

\begin{lemma}\label{lem:86.2}
$p_0=\sum_cd^{|c|}$ over the proper selections $c$, so $p_0$ is the number of proper variables and
$\dim\mathcal P_{\rm r}=N^{p_0}\binom{M'_{\rm j}-1+p_0}{p_0}$.  The state space has dimension
$N^{bl^k}H_0$, with $\log H_0=O(l^{k-1}\log m)$ and $\log\dim\mathcal S=O(l^k\log m)\le U$.
\end{lemma}

\begin{proof}
The proper selections with ${\rm dom}(c)$ of size $a<k$ number $\binom ka l^a$, so
$\sum_cd^{|c|}=\sum_{a<k}\binom ka(dl)^a=(1+dl)^k-(dl)^k$, and the tuples of proper labels form a
set of size $\prod_cN^{d^{|c|}}=N^{p_0}$.
The polynomials of degree less than $M'_{\rm j}$ in $p_0$ variables have dimension
$\binom{M'_{\rm j}-1+p_0}{p_0}$.  Since $S$ has index $m$, $|S|m=N^b$, and the dimension of $\mathcal S$
is $(\dim\mathcal J)^{kl}\dim\mathcal P_{\rm r}\,N^{bl^k}=N^{bl^k}H_0$.  Further
$\log\dim\mathcal J=d\log N+O(\log M_{\rm j})=O(\log m)$, $p_0=O_k(l^{k-1})$ and
$\log\binom{M'_{\rm j}-1+p_0}{p_0}\le p_0\log(M'_{\rm j}+p_0)$; as $k\ge2$ we have $l\le l^{k-1}$, so
$\log H_0=O(l\log m+l^{k-1}\log m)=O(l^{k-1}\log m)$.  Finally
$\log\dim\mathcal S=bl^k\log N+\log H_0=O((\log m)^{3k+1})\le U$.
\end{proof}

\subsection{Couplings}
\label{sec:86.2}

\emph{Character jets.}  Let $M$ be an invertible complex $d\times d$ matrix with
$\|M\|,\|M^{-1}\|\le m^{O(1)}$; at $\sigma_0$ we take $M=\Omega_\orig$, and at the samples
$M^{-1}=M_\xi^{-1}$ of \S\ref{sec:85.3}.  For a row $r\in\Z^d$ let $\chi_r=\chi^M_r\in\mathcal J$ be
the function $\theta\mapsto\exp\bigl(\tau r(\theta+M^{-1}\xi)\bigr)$ truncated below degree
$M_{\rm j}$ in $\xi$, and let
$I_{\rm j}=\{q_0+Ni:q_0\in[0,N)^d\cap\Z^d,\ i\in\Z^d_{\ge0},\ |i|<M_{\rm j}\}$.  By
Lemma~\ref{lem:85.8}, which allows any such $M$ (see also \cite[Lemma~7.1]{LGK}), the $\chi_r$, $r\in I_{\rm j}$, form a basis of
$\mathcal J$, the \emph{character basis}, with change of basis and inverse of log norm
$O(M_{\rm j}\log m)$.  Truncation is a ring homomorphism, so $\chi_v\chi_r=\chi_{v+r}$ exactly.  For a
register $\rho$ and $v\in\Z^d$ write $\mathbf m^\rho_v$ for multiplication by $\chi_v$ in $\mathcal J_\rho$,
the \emph{ideal shift}; it is invertible with inverse $\mathbf m^\rho_{-v}$.  Since $N\theta$ is integral,
$\chi_{q_0+Ni}$ has finite frequency $q_0$: it lies in the span of the functions
$\theta\mapsto e^{\tau q_0\theta}$ times polynomials in $\xi$.

\emph{The two couplings.}  Let $\zeta_N=\sigma_0^{-1}(e^{\tau/N})\in F_N$ and, for $x\in\Z/N$, write
$e_N(x)=\zeta_N^x$.  For a register $\rho$ and $q\in(\Z/N)^d$ let $\varepsilon_q$ be the function
$\theta\mapsto e_N(q\cdot N\theta)$; the $\varepsilon_q$ times monomials form the \emph{finite Fourier
basis} of $\mathcal J_\rho$.  For a selection $c$ and frequencies $q_\rho$ of the registers put
$r_c=\bigotimes_{g\in{\rm dom}(c)}q_{c(g)}$, a row on $V^{\otimes|c|}$ modulo $N$, with $r_\emptyset=1$.
\begin{itemize}
\item The \emph{finite phase} $\Theta^{\rm fin}_\pm$ is diagonal in the finite Fourier basis of the
  registers times the delta basis of the selection labels, with eigenvalue
  $e_N\bigl(\pm\sum_cr_c(\lambda_c)\bigr)$, the sum over all selections.
\item For a selection $c$ put
  $u_c(\partial)=\sum_\alpha u_c^\alpha\prod_{g\in{\rm dom}(c)}\partial_{\xi_{\alpha_g}}^{(c(g))}$, the sum
  over $\alpha\in\{1,\dots,d\}^{{\rm dom}(c)}$, where $\partial^{(\rho)}_{\xi_\beta}$ differentiates the
  unique representative of degree less than $M_{\rm j}$ in register $\rho$, and $u_c^\alpha$ is
  multiplication by: the variable $u_c^\alpha$ if $c$ is proper; $t_c\,u^\alpha$ if $c$ is full, where
  $u^\alpha$ are the coordinates of the full input (the tensor $u$ of hypothesis~(i), or later its
  replacement $H$); and $u_\emptyset$ if $c$ is empty.  Put $X(u)=\sum_cu_c(\partial)$.
\item The couplings are $\Theta_\pm(u)=\Theta^{\rm fin}_\pm\exp(\pm X(u))$.
\end{itemize}
Put $T_\partial=M'_{\rm j}+l^km$.

\begin{lemma}\label{lem:86.3}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X(u)$ raises the total degree in the variables of $\mathcal S_{\rm sel}$ by one, so
  $X(u)^n=0$ for $n\ge T_\partial$ and $\exp(\pm X(u))=\sum_{n<T_\partial}(\pm X(u))^n/n!$; the factors
  $\Theta^{\rm fin}_\pm$ and $\exp(\pm X(u))$ commute, and $\Theta_+(u)\Theta_-(u)=1$.
\item In the original basis, $\Theta_\pm(u)=\sum_\beta u^\beta\,\mathbf C^\pm_\beta$, a polynomial of
  degree less than $T_\partial$ in the coordinates of $u$, whose coefficient matrices have entries in
  $(N^{dkl}\,T_\partial!)^{-1}\Z[\zeta_N]$; the finite Fourier matrices are the only source of the factor
  $N^{-dkl}$, and the derivative matrices are integral.  No entry of $M$ occurs.
\item If $u$ has coordinates in $F$ of joint size and individual sizes at the receiving places
  $O(h_0+\log m)$, then the entries of $\Theta_\pm(u)$ have joint size and individual sizes at the
  receiving places $B_1R^{O(1)}$.  The same holds for $u$ replaced by $H(K,y)$ at integer points of
  polynomial size, by hypothesis~(ii).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each term of $X(u)$ is a product of derivatives in registers, which act on the $\xi$-parts of the
registers, and of multiplication by one variable of $\mathcal S_{\rm sel}$, namely $u_c^\alpha$, $t_c$
or $u_\emptyset$.  On $\mathcal S_{\rm sel}$ the total degree in these variables is at most
$(M'_{\rm j}-1)+l^k(m-1)<T_\partial$, because $t_c^m=0$.  The finite phase acts only on the
$\theta$-parts of the registers and on the labels, and $X(u)$ preserves both, so they commute.  For a
nilpotent operator $\exp(X)\exp(-X)=1$, and $\Theta^{\rm fin}_+\Theta^{\rm fin}_-=1$.
(b) In the delta basis, $\Theta^{\rm fin}_\pm$ is the finite Fourier transform in each register, the
diagonal matrix of the $e_N(\pm\cdots)$, and the inverse transform, whose entries lie in
$N^{-d}\Z[\zeta_N]$ per register.  A derivative sends a monomial to an integer of size at most $M_{\rm j}$
times a monomial, and multiplication by a variable sends a monomial to a monomial or to zero.
(c) At every complex embedding $\Theta^{\rm fin}_\pm$ is unitary in the delta basis, so its entries have
modulus at most one.  Each column of $X(u)$ in the monomial basis has at most $(1+dl)^k$ nonzero entries,
one for each pair $(c,\alpha)$, each of modulus at most $M_{\rm j}^k\max(1,|u|)$; so the column sums of
$|X(u)^n|$ are at most $A^n$ with $\log A=O(\log m)+\log\max(1,|u|)$, and the column sums of
$|\exp(\pm X(u))|$ are at most $T_\partial\max(1,A)^{T_\partial}$; since the entries of
$\Theta^{\rm fin}_\pm$ have modulus at most one, the entries of
$\Theta_\pm(u)=\Theta^{\rm fin}_\pm\exp(\pm X(u))$ are at most these column sums, that is, at most
$T_\partial\max(1,A)^{T_\partial}$.  At a finite place $v$, by (b)
and the ultrametric inequality, the entries have $L_v\le\log|N^{dkl}T_\partial!|_v^{-1}+T_\partial L_v(u)$.
Summing with the weights $\omega_v$ and taking the maximum at infinity gives joint size
$O(T_\partial(h_0+\log m+\log T_\partial))=B_1R^{O(1)}$, since $T_\partial\le2mR^{20}$ and
$h_0=O(\ell^\eta)$; at a receiving place $|N|_v=1$ and the same bound holds.  For $H(K,y)$ use the
bounds of hypothesis~(ii) and the polynomial size of the points.
\end{proof}

The conditioning cost $l^km(h_0+\log m)$ of \S\ref{sec:86.4} below is also $B_1R^{O(1)}$, and we
use the margin: it must be $o(B_2R^{-C})$ for every fixed $C$, which holds for $h_0=O(\ell^{\eta'})$
with $\eta'<2\eta$, so in particular for $h_0=O(\ell^\eta)$.

For $s\ge1$ variables and integers $0\le a\le M$, the monomials of degree at least $M-a$ among those of
degree less than $M$ form a fraction
\begin{equation}\label{eq:86.1}
  1-\binom{M-a-1+s}s\Big/\binom{M-1+s}s\le1-(1-a/M)^s\le sa/M ,
\end{equation}
since the ratio of binomial coefficients is $\prod_{i=1}^s(M-a-1+i)/(M-1+i)$ and each factor is at least
$1-a/M$.

\begin{lemma}[The ideal coupling]\label{lem:86.4}
Let $M$ be as above, let $u$ be a complex tensor with $|u|\le m^{O(1)}$, and use the character basis
$\chi^M_r$ in every register.  Let $\Theta^{\rm id}_\pm(u)$ be the operator which, for every tuple
$r=(r_\rho)_\rho\in I_{\rm j}^{kl}$ and every $\Xi\in\mathcal S_{\rm sel}$, sends
$(\bigotimes_\rho\chi_{r_\rho})\otimes\Xi$ to $(\bigotimes_\rho\chi_{r_\rho})\otimes E^\pm_r\Xi$, where
\[
  E^\pm_r=\exp\Bigl(\pm\tau\sum_cr_c(\lambda_c)/N\Bigr)\exp\Bigl(\pm\sum_cr_c(\eta_c)\Bigr)
  \in\mathcal S_{\rm sel},\qquad \eta_c=(\tau M^{-1})^{\otimes|c|}u_c ,
\]
with $r_c=\bigotimes_{g\in{\rm dom}(c)}r_{c(g)}$, so that the full term is $t_c\,r_c(h)$ with
$h=(\tau M^{-1})^{\otimes k}u$, and the empty term is $u_\emptyset$.  At $\sigma_0$, with
$M=\Omega_\orig$ and $u$ from hypothesis~(i):
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Theta_\pm(u)-\Theta^{\rm id}_\pm(u)$ has image in $\mathcal U\otimes\mathcal S_{\rm sel}$, where
  $\mathcal U\subseteq\bigotimes_\rho\mathcal J_\rho$ is the span of the products of register vectors in
  which at least one register factor takes values in the span of the monomials of degree at least
  $M_{\rm j}-T_\partial$; in particular its normalized rank is at most
  $kld\,T_\partial/M_{\rm j}\le R^{-18}$.
\item $\Theta_\pm(u)$ and $\Theta^{\rm id}_\pm(u)$ have log norm $B_1R^{O(1)}$, both in the original basis
  and in the character basis.
\end{enumerate}
The same holds, with the same bounds, at the samples: for $M^{-1}=M_\xi^{-1}$ and $u=H(K,y)$ at the nodes
of \S\textup{\ref{sec:86.5}}, after the relabelling of Lemma~\textup{\ref{lem:86.5}}.
\end{lemma}

\begin{proof}
(a) The function $\chi_{r_\rho}$ has finite frequency $r_\rho$ modulo $N$, and $r_c(\lambda_c)$ modulo $N$
depends only on these residues, so $\Theta^{\rm fin}_\pm$ maps $(\bigotimes_\rho\chi_{r_\rho})\otimes\Xi$
to $(\bigotimes_\rho\chi_{r_\rho})\otimes e^{\pm\tau\sum_cr_c(\lambda_c)/N}\Xi$ exactly.  For the
differential factor: if $P$ is the truncation below degree $M_{\rm j}$ of a power series $G$, then
$\partial_{\xi_\beta}P$ is the truncation below degree $M_{\rm j}-1$ of $\partial_{\xi_\beta}G$; and
$\partial_{\xi_\beta}\exp(\tau r(\theta+M^{-1}\xi))=(\tau rM^{-1})_\beta\exp(\tau r(\theta+M^{-1}\xi))$.
Hence a product $D$ of $n'$ derivatives in one register satisfies
$D\chi_r=(\text{scalar})\chi_r+(\text{terms of degree}\ge M_{\rm j}-n')$, and the scalar is the product of
the factors $(\tau rM^{-1})_\beta$.  Each term of $X(u)$ uses at most one derivative in any register,
and each term of $X(u)^n$, $n<T_\partial$, uses fewer than $T_\partial$ in any register.  Since the
derivatives commute with the multiplications by variables, this gives
\[
  X(u)^n\bigl((\textstyle\bigotimes_\rho\chi_{r_\rho})\otimes\Xi\bigr)
  \equiv(\textstyle\bigotimes_\rho\chi_{r_\rho})\otimes\Lambda_r^n\Xi\pmod{\mathcal U\otimes\mathcal S_{\rm sel}},
  \qquad\Lambda_r=\sum_cr_c(\eta_c),
\]
because $u_c(\partial)$ multiplies by $\sum_\alpha u_c^\alpha\prod_g(\tau r_{c(g)}M^{-1})_{\alpha_g}
=r_c\bigl((\tau M^{-1})^{\otimes|c|}u_c\bigr)$ modulo $\mathcal U$.  Summing over $n<T_\partial$ and applying
$\Theta^{\rm fin}_\pm$, which preserves $\mathcal U\otimes\mathcal S_{\rm sel}$, shows that the
difference sends every basis vector into $\mathcal U\otimes\mathcal S_{\rm sel}$, whatever the size of the
discarded coefficients.  By~\eqref{eq:86.1} with $s=d$ and $a=T_\partial$, applied to each of the $kl$
registers, this space has normalized dimension at most $kld\,T_\partial/M_{\rm j}$, which is at most
$R^{-18}$ since $T_\partial\le2mR^{20}$, $M_{\rm j}\ge mR^{40}$ and $l=R^{o(1)}$.

(b) By Lemma~\ref{lem:86.3}(c) and $\log\dim\mathcal S\le U$, $\Theta_\pm(u)$ has log norm
$B_1R^{O(1)}$ in the original basis.  In the character basis times the original basis of
$\mathcal S_{\rm sel}$, $\Theta^{\rm id}_\pm(u)$ is block diagonal, its blocks being multiplication by
$E^\pm_r$.  The phases have modulus one; $\Lambda_r$ is a linear form in the variables with coefficients
of size at most $b\,d^k(NM_{\rm j})^k(2\pi\|M^{-1}\|)^k\max(1,|u|)=m^{O(1)}$, plus $u_\emptyset$, so
multiplication by $\Lambda_r$ has norm $m^{O(1)}$ by the row and column sums, and
multiplication by $\exp(\pm\Lambda_r)=\sum_{n<T_\partial}(\pm\Lambda_r)^n/n!$ has log norm
$O(T_\partial\log m)$.  The change between the character basis and the original basis of the $kl$
registers costs $O(klM_{\rm j}\log m)$.  All these are $B_1R^{O(1)}$.  At the samples the same estimates
hold, since $\|M_\xi\|$, $\|M_\xi^{-1}\|$ and $|H(K,y)|$ are of polynomial size there.
\end{proof}

\emph{One simultaneous marking.}  After fixing a receiving place $v$ and an outgoing embedding $\sigma$
we use one marking of the whole ordered torsion diagram: the matching $G_0=G_0(v,\sigma)$ of
\S\ref{sec:3.1} on the register labels, the same in all $kl$ registers, in the integral period
bases.  A repeated point, or a labelled algebraic isogeny, is then acted on consistently in all its
occurrences; this is forced by applying one embedding $\sigma$ to one array over $F_N$, and need not hold
for unrelated choices of local and complex embeddings on individual copies.  In
\cite[(3.3)]{FW26} and \cite[(7.8)]{LGK} the relabelling is made for the Galois action on the grid;
here the matrix is the matching $G_0(v,\sigma)$, and the computation below uses only that it is
invertible modulo $N$.

\begin{lemma}\label{lem:86.5}
Let $\kappa\in(\Z/N)^\times$ be defined by $\sigma(\zeta_N)=e^{\kappa\tau/N}$.  Let $\mathcal S'$ be the
state space built as above with full labels in $S'=G_0^{\otimes k}S$, and let $\Pi$ be the
bijection from the original basis of $\mathcal S$ onto that of $\mathcal S'$ which sends each register label $\theta$ to $G_0\theta$,
each selection label $\lambda_c$ to
\[
  \lambda'_c=\kappa^{1-|c|}G_0^{\otimes|c|}\lambda_c ,
\]
and fixes all monomials.  Then $\Pi\,\sigma(\Theta_\pm(u))\,\Pi^{-1}$ is the coupling
$\Theta_\pm(\sigma(u))$ built on $\mathcal S'$, with the finite phases $e^{\tau(\cdot)/N}$ in the new labels.  For the original
distinguished operators $\sigma=\sigma_0$, $G_0=1$, $\kappa=1$ and $\Pi=1$.
\end{lemma}

\begin{proof}
The entries of $\exp(\pm X(u))$ are rational expressions in $u$, so $\sigma$ turns it into
$\exp(\pm X(\sigma(u)))$, and $\Pi$, which permutes labels only, commutes with it.  The operator
$\sigma(\Theta^{\rm fin}_\pm)$ is diagonal in the basis of the functions $\theta\mapsto e^{\tau\kappa q\cdot\theta}$
times the delta functions of the labels, with eigenvalue $e^{\pm\tau\kappa\sum_cr_c(\lambda_c)/N}$.  In
the new register label $\theta'=G_0\theta$ we have $e^{\tau\kappa q\cdot\theta}=e^{\tau q'\cdot\theta'}$
with $q'=\kappa qG_0^{-1}$; this frequency change applies only to the finite residue, and the character
lifts $q'_0+Ni$ are built anew in the outgoing basis.  For a selection of size $a$ the new frequency
tensor is $r'_c=\kappa^ar_c(G_0^{-1})^{\otimes a}$, so
\[
  r'_c(\lambda'_c)=\kappa^a\kappa^{1-a}\,r_c\bigl((G_0^{-1})^{\otimes a}G_0^{\otimes a}\lambda_c\bigr)
  =\kappa\,r_c(\lambda_c),
\]
which is the required phase in every selection, the empty one ($a=0$, $\lambda'_\emptyset=\kappa\lambda_\emptyset$)
included.  On proper labels the map $\lambda_c\mapsto\lambda'_c$ is a bijection of
$V^{\otimes a}/NV^{\otimes a}$; on full labels the scalar $\kappa^{1-k}$ is a unit and $S$ is a subgroup,
so the full labels run exactly over $\kappa^{1-k}G_0^{\otimes k}S=S'$.  The tangent coordinates receive
no finite-label factors.
\end{proof}

\subsection{The target}
\label{sec:86.3}

Put
\[
  n_1=\lfloor\log(N/R^{20})\rfloor,\qquad n_b=bl^kn_1,\qquad n_2=\lfloor N/2^{n_1}\rfloor,\qquad
  d_0=H_0\,n_2^{bl^k}.
\]
The target tensor $Y_0$ has two end points, indexed by $(y,i)$ and $(y',i')$, with $y,y'$ bit strings
of length $n_b$ and $1\le i,i'\le d_0$, and one bit $z_j$ at each of $n_b$ stations; its entry is
$1_{y=y'=z}1_{i=i'}$.  Then $n_b+\log d_0\le U/2$, and $\log\dim\mathcal S$ exceeds $n_b+\log d_0$ by at
most $3bl^kR^{-20}$.  Indeed $n_b+\log d_0\le\log\dim\mathcal S\le U/2$ by Lemma~\ref{lem:86.2}, as
$n_22^{n_1}\le N$ and $O((\log m)^{3k+1})\le U/2$; and the difference is
$bl^k\log\bigl(x/\lfloor x\rfloor\bigr)$ with $x=N/2^{n_1}\ge R^{20}$, which is at most
$bl^k\log(1+2R^{-20})\le3bl^kR^{-20}$.

\subsection{The station matrices}
\label{sec:86.4}

At the distinguished embedding, with $M=\Omega_\orig$, hypothesis~(i) gives on each full selection $c$
the basis of $\mathcal F_c$
\[
  [f](\lambda,t_c)=\exp(\tau f(\lambda)/N)\exp(t_cf(h)),\qquad f\in[0,N)^b\cap\Z^b,
\]
and the logarithmic cost of this change of basis, and of its inverse, in all $l^k$ full selections
together is $O(l^km(h_0+\log m))=B_1R^{O(1)}$.  The same formula defines $[f]$ for every $f\in\Z^b$, and
$[f][f']=[f+f']$.  Write $\mathbf m_{c,[f]}$ for multiplication of the factor $\mathcal F_c$ by $[f]$.
For a coordinate row $\omega=\omega_1\otimes\cdots\otimes\omega_k$ of $L$, the $\omega_g$ coordinate rows
of $V$, and $a\in\Z$, let $\mathrm{Cyc}_{c,\omega}(a)$ be the cyclic translation
$[f]\mapsto[(f+a\omega)\bmod N]$ of $\mathcal F_c$, with representatives in $[0,N)^b$; both operators act
by the identity on the other factors of $\mathcal S$.

\begin{lemma}[Mixed differences]\label{lem:86.6}
Fix a full selection $c$ and rows $v_1,\dots,v_k\in\Z^d$ with $\|v_g\|_\infty\le m$.  For
$A\subseteq\{1,\dots,k\}$ write $\mathbf m_{\pm A}=\prod_{g\in A}\mathbf m^{c(g)}_{\pm v_g}$, and put
\[
  \mathcal W^{\rm id}_c(v_1,\dots,v_k)=\prod_{A\subseteq\{1,\dots,k\}}
  \mathbf m_{-A}\,\Theta^{\rm id}_{(-1)^{k-|A|}}(u)\,\mathbf m_A ,
\]
the product in a fixed order, $\Theta^{\rm id}_{+1}=\Theta^{\rm id}_+$ and $\Theta^{\rm id}_{-1}=\Theta^{\rm id}_-$.
Then $\mathcal W^{\rm id}_c(v_1,\dots,v_k)-\mathbf m_{c,[v_1\otimes\cdots\otimes v_k]}$ has normalized rank
at most $kdm/N$.
\end{lemma}

\begin{proof}
Call a character-basis tuple $r$ \emph{good} if, for each $g$, $r_{c(g)}+v_g$ lies in the same cube
$Ni+[0,N)^d$ as $r_{c(g)}$.  For a fixed register the bad $r$ have $q_0$ within distance $\|v_g\|_\infty$ of a
face of $[0,N)^d$, a fraction at most $d\,m/N$; so the bad tuples form a fraction at most $kdm/N$.  Let $r$
be good and $\Xi\in\mathcal S_{\rm sel}$.  Then $\mathbf m_A$ sends $(\bigotimes\chi_r)\otimes\Xi$ to
$(\bigotimes\chi_{r+v_A})\otimes\Xi$, where $v_A$ adds $v_g$ to $r_{c(g)}$ for $g\in A$, and
$r+v_A\in I_{\rm j}^{kl}$; so the factor for $A$ sends it to
$(\bigotimes\chi_r)\otimes E^{s(A)}_{r+v_A}\Xi$, $s(A)=(-1)^{k-|A|}$.  Multiplication in the ring
$\mathcal S_{\rm sel}$ adds exponents, so the word sends $(\bigotimes\chi_r)\otimes\Xi$ to
$(\bigotimes\chi_r)\otimes\exp\bigl(\sum_As(A)\Phi(r+v_A)\bigr)\Xi$, where
$\Phi(r)=\sum_{c'}\phi_{c'}(r)$ and $\phi_{c'}(r)=\tau r_{c'}(\lambda_{c'})/N+r_{c'}(\eta_{c'})$, computed
with integer representatives of the labels.  Each $\phi_{c'}$ is multilinear in the frequencies of the
registers $c'(g)$.  Let $B$ be the set of groups $g\in{\rm dom}(c')$ with $c'(g)=c(g)$; then
$\phi_{c'}(r+v_A)$ depends on $A$ only through $A\cap B$.  If $B\ne\{1,\dots,k\}$, choose
$g_0\notin B$; the involution $A\mapsto A\triangle\{g_0\}$ preserves $A\cap B$ and reverses $s(A)$, so
$\sum_As(A)\phi_{c'}(r+v_A)=0$.  If $B=\{1,\dots,k\}$, then $c'=c$, and for a multilinear $f$ in $k$
slots, expanding $f(x+y_A)=\sum_{B'\subseteq A}f(y_{B'},x_{B'^c})$ gives
$\sum_A(-1)^{k-|A|}f(x+y_A)=f(y_1,\dots,y_k)$.  Hence the word multiplies $\mathcal F_c$ by
$\exp\bigl(\tau(v_1\otimes\cdots\otimes v_k)(\lambda_c)/N+t_c(v_1\otimes\cdots\otimes v_k)(h)\bigr)
=[v_1\otimes\cdots\otimes v_k]$ and acts as the identity on all other factors.  So the difference vanishes
on the span of the good columns, which has codimension at most $kdm/N$ times $\dim\mathcal S$.
\end{proof}

\begin{lemma}[Translations]\label{lem:86.7}
Let $\omega$ be a coordinate row of $L$ and $a\in\Z$ with $|a|<N$.  Write $|a|=\sum_{i<k}a_im^i$ with
$0\le a_i<m$, and put
\[
  \mathcal W^{\rm id}_{c,\omega}(a)=\prod_{i:\,a_i\ne0}\mathcal W^{\rm id}_c\bigl(\mathrm{sgn}(a)a_i\,\omega_1,\,
  m\omega_2,\dots,m\omega_{i+1},\,\omega_{i+2},\dots,\omega_k\bigr),
\]
the empty product being $1$.  Each factor is a word of $(k+1)2^k$ operators, all shifts with
$\|v\|_\infty\le m$, and $\mathcal W^{\rm id}_{c,\omega}(a)-\mathrm{Cyc}_{c,\omega}(a)$ has normalized rank at
most $k^2dm/N+|a|/N$.
\end{lemma}

\begin{proof}
The $i$-th factor uses the rows $\mathrm{sgn}(a)a_i\omega_1$, then $i$ copies of $m\omega_g$ and $k-1-i$ copies
of $\omega_g$, whose tensor product is $\mathrm{sgn}(a)a_im^i\omega$.  A column whose register tuple is good for
every factor is mapped by each factor to a combination of columns with the same register tuple, so by
Lemma~\ref{lem:86.6} the product multiplies $\mathcal F_c$ by
$\prod_i[\mathrm{sgn}(a)a_im^i\omega]=[a\omega]$ on all but a fraction $k\cdot kdm/N$ of the columns.  In the
basis $[f]$, $\mathbf m_{c,[a\omega]}[f]=[f+a\omega]$, which equals $\mathrm{Cyc}_{c,\omega}(a)[f]$ unless the
$\omega$-coordinate of $f+a\omega$ leaves $[0,N)$; this happens for $|a|N^{b-1}$ of the $N^b$ basis vectors.
Rank is subadditive.
\end{proof}

Fourier diagonalize the cyclic translations: on $\mathcal F_c$ put
$\mathbf g_s=N^{-b/2}\sum_{f\in[0,N)^b}\exp(-\tau f\cdot s/N)[f]$ for $s\in[0,N)^b$, so that
$\mathrm{Cyc}_{c,\omega}(a)\mathbf g_s=\exp(\tau as_\omega/N)\mathbf g_s$; the change from the basis $\mathbf g$
to the basis $[f]$ is unitary.  For $y\in\R$ let $\mathbf h(y)=1$ if $y-\lfloor y\rfloor\in[1/2,1)$ and
$\mathbf h(y)=0$ otherwise; the $\iota$-th binary digit of $x\in[0,1)$, in the terminating expansion, is
$\mathbf h(2^{\iota-1}x)$.

\begin{lemma}[The filter]\label{lem:86.8}
Let $b_R=\lfloor R/2\rfloor$, let $\varrho(y)=\cos^{2b_R}(\pi y)/\int_0^1\cos^{2b_R}(\pi y')\,dy'$ on
$\R/\Z$, and let $\psi=\mathbf h*\varrho$.  Then $\psi(y)=\sum_{|n|\le b_R}\hat\psi(n)e^{\tau ny}$ with
fewer than $3R$ modes and $|\hat\psi(n)|\le1$; $0\le\psi\le1$; the normalizing integral is at least
$(2R)^{-1/2}$; for $\operatorname{dist}(y,\Z)\ge R^{-1/3}$ we have $\cos^{2b_R}(\pi y)\le\exp(-\pi^2R^{1/3}/4)$;
and $|\psi(y)-\mathbf h(y)|\le2^{-c'R^{1/3}}$ whenever $\operatorname{dist}(y,\frac12\Z)\ge R^{-1/3}$, for an
absolute $c'>0$ and $R$ large.
\end{lemma}

\begin{proof}
$\cos^{2b}(\pi y)=4^{-b}\sum_{n=-b}^b\binom{2b}{b+n}e^{\tau ny}$, so
$\int_0^1\cos^{2b}=4^{-b}\binom{2b}b$, $\hat\varrho(n)=\binom{2b}{b+n}/\binom{2b}b\in(0,1]$, and
$\hat\psi(n)=\hat{\mathbf h}(n)\hat\varrho(n)$ with $|\hat{\mathbf h}(n)|\le\int_{1/2}^11=1/2$; there are
$2b_R+1\le R+1<3R$ modes.  As $\varrho\ge0$ has integral one and $0\le\mathbf h\le1$, $0\le\psi\le1$.
Next $4^{-b}\binom{2b}b=\prod_{i=1}^b\frac{2i-1}{2i}=:w_b$, and
$w_b^2=\frac14\prod_{i=2}^b\frac{(2i-1)^2}{(2i)^2}\ge\frac14\prod_{i=2}^b\frac{2i-2}{2i}=\frac1{4b}$, so the
normalizing integral is at least $1/(2\sqrt{b_R})\ge(2R)^{-1/2}$.  The function $\log\cos x+x^2/2$
vanishes at $0$ and has derivative $x-\tan x\le0$ on $[0,\pi/2)$, so $|\cos x|\le e^{-x^2/2}$ for
$|x|\le\pi/2$; if $\operatorname{dist}(y,\Z)\ge R^{-1/3}$ then $|\cos\pi y|\le\cos(\pi R^{-1/3})$, and as
$b_R\ge R/4$ for $R\ge4$, $\cos^{2b_R}(\pi y)\le\exp(-\pi^2b_RR^{-2/3})\le\exp(-\pi^2R^{1/3}/4)$.  Hence
$\varrho\le(2R)^{1/2}\exp(-\pi^2R^{1/3}/4)$ off the $R^{-1/3}$-neighbourhood of $\Z$.  Finally
$\psi(y)-\mathbf h(y)=\int_{-1/2}^{1/2}(\mathbf h(y-y')-\mathbf h(y))\varrho(y')\,dy'$, and the integrand vanishes
for $|y'|<R^{-1/3}$ when $y$ is at distance at least $R^{-1/3}$ from the jumps $\frac12\Z$; so
$|\psi(y)-\mathbf h(y)|\le\sup_{|y'|\ge R^{-1/3}}\varrho(y')\le2^{-c'R^{1/3}}$.
\end{proof}

\emph{Stations, retained labels and end points.}  The stations are the triples
$(c,\omega,\iota)$ with $c$ a full selection, $\omega$ one of the $b$ coordinate rows of $L$ and
$1\le\iota\le n_1$; there are $n_b$ of them, and we number them $j=1,\dots,n_b$ in a fixed order,
writing $(c_j,\omega_j,\iota_j)$.  For each half-open dyadic interval of $[0,1)$ of length $2^{-n_1}$
choose $n_2$ of the integers $s\in[0,N)$ with $s/N$ in it, which is possible as the interval contains at
least $\lfloor N/2^{n_1}\rfloor$ such $s$; let $\Sigma\subset[0,N)$ be the set of chosen $s$.  So $s\in\Sigma$
is determined by the first $n_1$ binary digits of $s/N$ and by an index in $\{1,\dots,n_2\}$.  The
retained basis vectors of $\mathcal S$ are
$\bigotimes_c\mathbf g_{s(c)}\otimes e$ with $s(c)\in\Sigma^b$ for every full $c$ and $e$ an original basis
vector of $\bigotimes_\rho\mathcal J_\rho\otimes\mathcal P_{\rm r}$, of dimension $H_0$.  They are in bijection
with the pairs $(y,i)$: the bits of $y$ at the stations $(c,\omega,\cdot)$ are the first $n_1$ digits of
$s(c)_\omega/N$, and $i$ consists of $e$ and the $bl^k$ indices; this is why $d_0=H_0n_2^{bl^k}$.  The
input end point $B_{\rm in}$ sends $e_{(y,i)}$ to the corresponding retained vector, and the output end
point $B_{\rm out}$ sends the retained vector of $(y,i)$ to $e_{(y,i)}$ and every other vector of the basis
$\bigotimes_c\mathbf g_{s(c)}\otimes e$ to zero.  By the conditioning, $B_{\rm in}$ and $B_{\rm out}$ have
log norm $B_1R^{O(1)}$ in the original basis.

\emph{The exact tests.}  For station $j$ and $s\in[0,N)^b$ put $x=2^{\iota_j-1}s_{\omega_j}/N$ and
\[
  \mathsf p_{j,1}(s)=\begin{cases}\mathbf h(x)&\text{if }\operatorname{dist}(x,\tfrac12\Z)<R^{-1/3},\\
  \psi(x)&\text{otherwise,}\end{cases}\qquad\mathsf p_{j,0}=1-\mathsf p_{j,1},
\]
and let $P^{\rm ex}_{j,z}$ act on $\mathcal F_{c_j}$ by $\mathbf g_s\mapsto\mathsf p_{j,z}(s)\mathbf g_s$ and by the
identity on the other factors.  By Lemma~\ref{lem:86.8}, $\mathsf p_{j,z}(s)\in[0,1]$ and
$|\mathsf p_{j,1}(s)-\mathbf h(x)|\le2^{-c'R^{1/3}}$ for every $s$.  Let
$P_{j,1}=\sum_{|n|\le b_R}\hat\psi(n)\mathrm{Cyc}_{c_j,\omega_j}(n2^{\iota_j-1})$ and $P_{j,0}=1-P_{j,1}$;
then $P_{j,1}\mathbf g_s=\psi(x)\mathbf g_s$, and the translations used satisfy
$|n|2^{\iota_j-1}\le b_R2^{n_1-1}\le N/R^{19}$.  The operator $P^{\rm ex}_{j,z}-P_{j,z}$ is diagonal and
nonzero only where $2^{\iota_j-1}s_{\omega_j}/N$ lies within $R^{-1/3}$ of $\frac12\Z$; in $[0,1)$ this set
of values of $s_{\omega_j}/N$ is a union of $2^{\iota_j}$ intervals of total length $4R^{-1/3}$, which
contain at most $4R^{-1/3}N+2^{n_1}$ grid points.  So $P^{\rm ex}_{j,z}-P_{j,z}$ has normalized rank at
most $4R^{-1/3}+R^{-20}$, since $2^{n_1}\le N/R^{20}$.

\begin{lemma}[The ideal chain]\label{lem:86.9}
Let $Y^{\rm ex}$ be the chain tensor with entries
$Y^{\rm ex}(z)_{(y',i'),(y,i)}=\bigl(B_{\rm out}P^{\rm ex}_{n_b,z_{n_b}}\cdots P^{\rm ex}_{1,z_1}B_{\rm in}\bigr)_{(y',i'),(y,i)}$.
Then the entrywise sum of $|Y^{\rm ex}-Y_0|$ over all entries is at most
$2^{n_b}d_0\cdot2n_b\cdot2^{-c'R^{1/3}}=o(2^{-U^{400}})$.
\end{lemma}

\begin{proof}
All $P^{\rm ex}_{j,z}$ are diagonal in the basis $\bigotimes_c\mathbf g_{s(c)}\otimes e$, and $B_{\rm in}$ maps
onto retained basis vectors, so $Y^{\rm ex}(z)_{(y',i'),(y,i)}=1_{(y,i)=(y',i')}\prod_j\mathsf p_{j,z_j}(s)$,
with $s$ the labels of $(y,i)$.  For such $s$ the digit $\mathbf h(2^{\iota_j-1}s_{\omega_j}/N)$ is the bit $y_j$,
so $\mathsf p_{j,y_j}(s)\ge1-2^{-c'R^{1/3}}$.  The numbers $\prod_j\mathsf p_{j,z_j}(s)$, $z\in\{0,1\}^{n_b}$, are
nonnegative and sum to $\prod_j(\mathsf p_{j,0}+\mathsf p_{j,1})=1$, so
\[
  \sum_z\Bigl|\prod_j\mathsf p_{j,z_j}(s)-1_{z=y}\Bigr|=2\Bigl(1-\prod_j\mathsf p_{j,y_j}(s)\Bigr)\le2n_b2^{-c'R^{1/3}} .
\]
Sum over the $2^{n_b}d_0$ pairs $(y,i)$.  As $n_b+\log d_0\le U/2$, $n_b\le U$ and $R^{1/3}$ exceeds every
fixed power of $U$, the bound is $o(2^{-U^{400}})$.
\end{proof}

\emph{The algebraic chain.}  For every $v\in\Z^d$ with $\|v\|_\infty\le m$ and every register $\rho$ we
use the original shift $L^\rho_v$ of \S\ref{sec:85.3}, acting on $\mathcal J_\rho$: it is defined over
$F_N$, its joint size and its individual sizes above $v_0$ are $B_2R^{O(1)}$ (\S\ref{sec:85.2},
with $Q=B_2$), and at $\sigma_0$
\begin{gather*}
  L^\rho_v=\mathbf m^\rho_v+E^{\rm nm}_{\rho,v}+E^{\rm rk}_{\rho,v},\qquad
  \|E^{\rm nm}_{\rho,v}\|\le2^{-B_2},\\
  \rank E^{\rm rk}_{\rho,v}\le O(R^{-100})\dim\mathcal J,\qquad
  \log\|E^{\rm rk}_{\rho,v}\|\le B_2R^{O(1)},
\end{gather*}
in the original basis.  The ideal shift has log norm $O(M_{\rm j}\log m)=mR^{O(1)}$ there: it is the phase $e^{\tau v\theta}$
times multiplication by the truncated exponential of $\tau vM^{-1}\xi$, whose coefficients have
absolute sum at most $\sum_{n<M_{\rm j}}A^n/n!\le M_{\rm j}\max(1,A)^{M_{\rm j}}$ with
$A=\|\tau vM^{-1}\|_1=m^{O(1)}$, and multiplication by a polynomial has norm at most that sum.  Let
$\mathcal W^{\rm alg}_{c,\omega}(a)$ be the word of Lemma~\ref{lem:86.7} with every $\mathbf m^\rho_{\pm v}$
replaced by $L^\rho_{\pm v}$ and every $\Theta^{\rm id}_\pm(u)$ by $\Theta_\pm(u)$; it is defined over $F_N$.
Let $\tilde\psi(n)$ be $\hat\psi(n)$ rounded to $\lceil B_3\rceil$ binary places
\textup{(}\S\ref{sec:3.1}\textup{)}, and put
\[
  A_{j,1}=\sum_{|n|\le b_R}\tilde\psi(n)\,\mathcal W^{\rm alg}_{c_j,\omega_j}(n2^{\iota_j-1}),\qquad
  A_{j,0}=1-A_{j,1}.
\]

\begin{proposition}\label{prop:86.10}
For each station $j$ and symbol $z$ there is a matrix $\tilde E_{j,z}$ over $F_{\rm im}$ of rank at most
$R^{-1/4}\dim\mathcal S$ at every embedding, the product of two $F_{\rm im}$-dyadic matrices with
$\lceil B_3\rceil$ binary places through an inner space of that dimension, such that, with
$T_{j,z}=A_{j,z}-\tilde E_{j,z}$ and $\tilde B_{\rm in},\tilde B_{\rm out}$ the end points rounded to
$F_{\rm im}$-dyadic matrices with $\lceil B_3\rceil$ binary places, the chain tensor $T$ with
$T(z)=\tilde B_{\rm out}T_{n_b,z_{n_b}}\cdots T_{1,z_1}\tilde B_{\rm in}$ is defined over $F_N$ and satisfies
\begin{equation}\label{eq:86.2}
  \|\sigma_0T-Y_0\|_F/\|Y_0\|_F\le2^{-U^{400}} .
\end{equation}
Each station endomorphism is a linear combination of at most $R+2$ words, each a product of $O_k(1)$
couplings and shifts, plus one rank correction, and $T$ and all its pieces have joint size and
individual sizes at the receiving places $B_3R^{O(1)}$.  These estimates hold also at $p=2$.
\end{proposition}

\begin{proof}
\emph{Rank telescoping.}  Write each factor $F$ of a word at $\sigma_0$ as $F=G+E_F$, where for a shift
$G=\mathbf m^\rho_v+E^{\rm nm}_{\rho,v}$ and $E_F=E^{\rm rk}_{\rho,v}$, and for a coupling $G=\Theta^{\rm id}_\pm(u)$ and
$E_F=\Theta_\pm(u)-\Theta^{\rm id}_\pm(u)$.  For products,
$F_n\cdots F_1-G_n\cdots G_1=\sum_iF_n\cdots F_{i+1}E_{F_i}G_{i-1}\cdots G_1$ has rank at most
$\sum_i\rank E_{F_i}$, with no norm bound needed.  Next
$G_n\cdots G_1-\prod_i(\text{ideal part of }G_i)$ telescopes in norm: each ideal factor has log norm
$B_1R^{O(1)}$ (Lemma~\ref{lem:86.4}(b) and the bound for $\mathbf m^\rho_v$), each $E^{\rm nm}_{\rho,v}$ has norm
at most $2^{-B_2}$, and a word has $O_k(1)$ factors.  The ideal product is
$\mathcal W^{\rm id}_{c,\omega}(a)$, which by Lemma~\ref{lem:86.7} differs from $\mathrm{Cyc}_{c,\omega}(a)$
by normalized rank at most $k^2dm/N+R^{-19}$ for $|a|\le N/R^{19}$.  Replacing $\tilde\psi(n)$ by $\hat\psi(n)$
costs at most $(1+|\omega_{\rm im}|)2^{-B_3}$ times the norm of $\mathrm{Cyc}$, which is $2^{B_1R^{O(1)}}$ in the original basis by the
conditioning.  Adding the change $P^{\rm ex}_{j,z}-P_{j,z}$, we obtain at $\sigma_0$
\[
  A_{j,z}=P^{\rm ex}_{j,z}+E^{\rm rk}_{j,z}+E^{\rm nm}_{j,z},\qquad
  \|E^{\rm nm}_{j,z}\|\le2^{-B_2+B_1R^{O(1)}},
\]
where, counting the $2b_R+1\le R+1$ words of $O_k(1)$ factors, the normalized rank of $E^{\rm rk}_{j,z}$ is
at most
\[
  O_k\bigl(R(R^{-100}+R^{-18}+m/N+R^{-19})+R^{-1/3}\bigr)\le R^{-1/4};
\]
this collects the shift correction errors, the coupling layer errors, the face and cyclic crossings and
the jumps.  Here $m/N=m^{1-k}$ is smaller than every fixed power of $R^{-1}$.

\emph{The correction.}  The matrix $E^{\rm rk}_{j,z}=A_{j,z}-P^{\rm ex}_{j,z}-E^{\rm nm}_{j,z}$ has log norm
$B_2R^{O(1)}$, by subtraction using the complete actual words, whose factors have log norm $B_2R^{O(1)}$
($\log\dim\mathcal S\le U$), and the bound $2^{B_1R^{O(1)}}$ for $P^{\rm ex}_{j,z}$, which is diagonal with
eigenvalues in $[0,1]$ in a basis of conditioning $2^{B_1R^{O(1)}}$.  Factor it as $Q_1Q_2$, with $Q_1$ having
orthonormal columns spanning its image, of number $r\le R^{-1/4}\dim\mathcal S$, and $Q_2=Q_1^*E^{\rm rk}_{j,z}$,
so $\|Q_2\|\le\|E^{\rm rk}_{j,z}\|$.  Round the entries of $Q_1$ and $Q_2$ to $\lceil B_3\rceil$ binary places
\textup{(}\S\ref{sec:3.1}\textup{)} and let $\tilde E_{j,z}=\tilde Q_1\tilde Q_2$.  It is a product through an
inner space of dimension $r$, so its rank is at most $r$ at every embedding: the rounding preserves the
rank bound under conjugation.  Its distance from $E^{\rm rk}_{j,z}$ is at most
$2^{-B_3+B_2R^{O(1)}}$, by the dimension bound.  So
\[
  T_{j,z}=P^{\rm ex}_{j,z}+E'_{j,z},\qquad\|E'_{j,z}\|\le2^{-B_2+B_1R^{O(1)}}+2^{-B_3+B_2R^{O(1)}}
  \le2^{-B_2+B_1R^{O(1)}},
\]
since $B_2R^{O(1)}=o(B_3)$.  Likewise $\|\tilde B_{\rm in}-B_{\rm in}\|,\|\tilde B_{\rm out}-B_{\rm out}\|\le(1+|\omega_{\rm im}|)2^{-B_3+U}$.

\emph{Norm telescoping through the intended stations.}  The operators $P^{\rm ex}_{j,z}$, $B_{\rm in}$ and
$B_{\rm out}$ have log norm $B_1R^{O(1)}$ in the original basis, and so does $T_{j,z}$.  Telescoping the
chain through its $n_b+2\le U$ factors gives, for every $z$,
\[
  \|T(z)-Y^{\rm ex}(z)\|\le(n_b+2)\,2^{(n_b+2)B_1R^{O(1)}}\,2^{-B_2+B_1R^{O(1)}}=2^{-B_2+B_1R^{O(1)}},
\]
as $U=R^{o(1)}$, and passing to the Frobenius norm of the whole tensor costs $O(U)$ bits.  The filter
error $2^{-c'R^{1/3}}$ is not part of this telescoping: it is accounted for in Lemma~\ref{lem:86.9},
in the eigenbasis, where the retained words are diagonal; the algebraic errors are telescoped here, in the
original basis.  In the other order the filter error would be multiplied by norms $2^{B_1R^{O(1)}}$, which
$2^{-c'R^{1/3}}$ cannot absorb.  Since $\|Y_0\|_F=2^{(n_b+\log d_0)/2}\ge1$ and $B_2/B_1R^{C}\to\infty$,
\[
  \|\sigma_0T-Y_0\|_F\le2^{O(U)}2^{-B_2+B_1R^{O(1)}}+o(2^{-U^{400}})\le2^{-U^{400}}\|Y_0\|_F,
\]
which is~\eqref{eq:86.2}, because $B_2\ge m$ exceeds every power of $U$.

\emph{Sizes.}  The pieces of $T$ are the shifts $L^\rho_{\pm v}$ (joint and receiving sizes $B_2R^{O(1)}$),
the couplings $\Theta_\pm(u)$ ($B_1R^{O(1)}$, Lemma~\ref{lem:86.3}(c)), the coefficients $\tilde\psi(n)$,
the factors $\tilde Q_1,\tilde Q_2$ and the end points.  The last three are $F_{\rm im}$-dyadic numbers with
$\lceil B_3\rceil$ binary places and modulus $2^{B_2R^{O(1)}}$, of joint size $B_3+B_2R^{O(1)}$; at a
finite place not above $2$ they are integral, and above $2$, also when $p=2$, their individual size is at
most $\lceil B_3\rceil$.  An entry of $T(z)$ is a sum, over the sequences of state indices and over the
choices of words and of correction indices, of products in which each station contributes $O_k(1)$ pieces;
there are $O_k(UR)$ occurrences of pieces in the whole chain, and the number of summands has logarithm
$O_k(U^2+U\log R)$, since $\log\dim\mathcal S\le U$, $n_b\le U$ and each station has at most $R+2$ terms.  At a
finite place the ultrametric inequality bounds $L_v$ of an entry by the sum of the $L_v$ of the pieces,
which is the statement that common denominator ideals multiply; at an infinite place the logarithm of the
number of summands is added.  So $T$ and all its pieces have joint size and individual sizes at the
receiving places $O_k(UR)B_3R^{O(1)}+O_k(U^2+U\log R)=B_3R^{O(1)}$.  Nothing in these estimates excludes
$p=2$.
\end{proof}

So $T$ is a chain with two end-point matrices and, at each site, one of two station endomorphisms
selected by the bit; each is a linear combination of bounded words plus one rank correction, and its
pieces are the end points, the finite phases and differential exponentials of the couplings, the shifts,
the coefficients $\tilde\psi(n)$ and the two factors of each correction.

\subsection{Exact finite interpolation after powering}
\label{sec:86.5}

At each receiving place keep the end points, finite phases, station coefficients and low-rank
factors fixed in their original bases; replace the shifts by the complete samples of
\eqref{eq:85.4} and the full input $u$ by its polynomial replacement $H$.  Call the resulting
chain tensor $T_v(\Gamma)$.  At the true parameters the replacement error in $u$ is at most
$2^{-m^2}$, and the exponential degree $<T_\partial$ bounds the coupling error by
$2^{-m^2+B_1R^{O(1)}}$: telescope the powers in the maximum norm, using the input local bounds
$O(h_0+\log m)$, the factorial and the integral derivative matrices; the Fourier denominators are
units at $v$, since $p\nmid N$.  All complete operator log norms at the true values are $B_3R^{O(1)}$,
by comparison with the originals.  Even through the tensor power $t=U^{100}$, losses of
$B_3R^{O(1)}=o(P)$ bits preserve
\[
  \bigl\|T^{\otimes t}-T_v(\Gamma_*)^{\otimes t}\bigr\|_v\le2^{-P}.
\]

Let $D_1$ be an integer bounding every individual degree after powering, chosen $PR^{O(1)}$ from the
fixed input degrees, the number of variables and the operator product bounds.  For each scalar and
off-diagonal entry take the nodes $0,\dots,D_1$, and for each diagonal entry of a transport block of
size $a$ take $a(D_1+1),\dots,a(D_1+1)+D_1$.  These blocks are strictly diagonally dominant, hence
invertible, and they and their inverses have polynomial size; so hypothesis (iii) applies at every
node, and there the entries of $h'$ are polynomially bounded, by the magnitudes in (ii).  Exact
Cartesian interpolation expresses the powered value as a linear combination of the
$T_v(j)^{\otimes t}$ over $m^{O(1)}$ nodes $j$.  If the coefficients lie in an extension of the
completion, project to their column span over $(F_N)_v$, using a basis of columns and a maximal
nonzero minor of order the rank; the projection matrix from the corresponding rows has entries of
norm at most one, by the minor formula, and fixes the span over the extension.  Thus, the zero span
included,
\begin{equation}\label{eq:86.3}
  \Bigl\|T^{\otimes t}-\sum_jc_{vj}T_v(j)^{\otimes t}\Bigr\|_v\le2^{-P},\qquad c_{vj}\in(F_N)_v .
\end{equation}
No size estimate for the $c_{vj}$ is used.  Each sample has joint size $PR^{O(1)}$, by
\S\ref{sec:85.3}, the degree bound and the input conditions, and its complete complex operator
bounds have the same scale, before any requested precision.

\subsection{Compression at one node}
\label{sec:86.6}

Hypothesis (iii) puts the complex full direction $h'$ in $W'\otimes\C$ for a nonzero rational
$W'\subset L_\cen\otimes\Q$.  In the actual marking write $w'=\dim W'$ and
$d'=[L_\cen/NL_\cen:S'+W'_N]\ge\ell$, with $W'_N$ the reduction of the saturated lattice of $W'$, which
has an integral basis of size at most $\ell^\delta$.  We compress this chain before summation in
\eqref{eq:86.3}.  For every fixed $C_*$ we build a model with Frobenius error at most
$2^{-PR^{C_*}}$, of state dimension $A_{\rm c}I_0H_0$, with main action
\[
  e_a\otimes e_i\otimes x\longmapsto e_a\otimes e_i\otimes L_{j,z}(a)x
\]
at a station and symbol, plus a correction of negligible normalized rank; the end points are
arbitrary.  All these choices are made once per complex sample, with the same basis for the whole
chain.  For every fixed $c$, the maximal normalized correction rank over all samples, markings and
stations is $o(U^{-c})$, the excess in the first bound below is likewise uniform, and the second
divergence holds for the minimum.  We require
\begin{equation}\label{eq:86.4}
  \log(A_{\rm c}I_0H_0)\le n_b+\log d_0+o(U^{-c})\ \text{for every fixed }c,\qquad
  \frac{n_b-\log A_{\rm c}-2\log H_0}{\log U}\to\infty .
\end{equation}

First perturb the coordinates of $h'$ in the chosen basis of $W'$ by at most $2^{-2m^3}$ each; the
coordinates are polynomially bounded, by inversion of an integral minor.  The perturbation can be
chosen to separate by $2^{-m^4}$ the scalar nodes $\nu(\tilde h)$ for distinct frequencies $\nu$ in
the list of polynomial size below: for one pair, condition on all real perturbations except one with
nonzero integer coefficient; the bad fraction is $O(2^{2m^3-m^4})$, and a union bound gives
existence.  The vector changes by at most $2^{-m^3}$.  Change the complete coupling by the
difference of the two ideal operators at these directions; the logarithmic derivative bound of the
ideal exponential on the unit neighbourhood is $mR^{O(1)}$, from the polynomial magnitudes, its
degree and \S\ref{sec:85.3}, so the norm cost is at most $2^{-m^2}$.  Make also the small norm
changes of \S\ref{sec:85.3} to the shifts, and telescope complete operators.  The cost
$(2^{-m^2}+2^{-PR^{T_{\rm loc}}})2^{PR^{O(1)}}$ meets the target $2^{-PR^{C_*}}$ once $T_{\rm loc}$ is
large, since $PR^{C}=o(m^2)$ for every $C$.  Only then move the rank discrepancies of the ideal
coupling and the off-box terms aside as station corrections; this order keeps the choice of
precision independent of the separate norms of the pieces.

On each product of jet boxes write the frequencies $r_j=\rho_j+\Delta_j$ with integral corners
$\rho_j$.  In the proper coordinates $\eta_c$ of \S\ref{sec:86.2} and the full coordinates
$\eta_c=t_c\tilde h$, make the triangular recentering
\[
  \eta'_q=\sum_{c\supseteq q}\rho_{c\smallsetminus q}\lrcorner\,\eta_c,\qquad
  \sum_cr_c(\eta_c)=\sum_q\Delta_q(\eta'_q),
\]
which is tensor expansion of $r_c=\bigotimes_{j\in c}(\rho_j+\Delta_j)$, and use the same substitution on
the finite labels.  Its inverse uses negative corners, by inclusion and exclusion.  Full coordinates
are unchanged, and proper labels range over their whole modules.  On polynomial representatives the
substitutions preserve proper degree below $M'_{\rm j}$ and are mutually inverse; they are well defined before
truncation because the ideal generated by the full Taylor variables is nilpotent, every monomial of
total degree greater than $l^k(m-1)$ in the $t_c$ being zero.  In the conjugated multiplication a discarded term of degree at least $M'_{\rm j}$ can re-enter
only in the last $l^km$ layers of proper degree, because each lost degree consumes one full
Taylor degree.  Explicitly, grade the polynomial representatives in the proper coordinates, with
coefficients in the truncated ring of the full Taylor variables $t_c$, by their total degree in
the proper coordinates (the \emph{proper degree}).  Write $\mathsf S$ for the substitution,
$\Pi_{\rm t}$ for the projection that keeps the terms of proper degree less than $M'_{\rm j}$ and
discards the others, and $\mathsf M$ for a multiplication operator before truncation (here
multiplication by the exponential factor of an ideal coupling, in the proper and the full
variables; the identity below holds for every multiplication operator).  For a proper $q$ the new coordinate
$\eta'_q$ is $\eta_q$ plus contractions of the proper coordinates $\eta_c$, $c\supsetneq q$, which
have proper degree one, and of the full coordinates $\eta_c=t_c\tilde h$, which have proper degree
zero; the same holds for the inverse substitution, with negative corners, and on the finite
labels both are permutations.  So $\mathsf S$ and $\mathsf S^{-1}$ do not raise proper degree, and
$\mathsf S\Pi_{\rm t}=\Pi_{\rm t}\mathsf S\Pi_{\rm t}$.  Writing $\Pi_{\rm t}=1-(1-\Pi_{\rm t})$ we
obtain, on truncated representatives,
\[
  \mathsf S\Pi_{\rm t}\mathsf M\mathsf S^{-1}
  =\Pi_{\rm t}\mathsf S\mathsf M\mathsf S^{-1}
  -\Pi_{\rm t}\mathsf S(1-\Pi_{\rm t})\mathsf M\mathsf S^{-1},
\]
the identity of \cite[\S3.4, proof of Proposition~3.4(2)]{FW26}.  The left side is the conjugate of
the truncated multiplication; the first term on the right is the truncated multiplication by the
substituted function, which is the operator used after recentering.  In the last term
$(1-\Pi_{\rm t})$ leaves only monomials of proper degree at least $M'_{\rm j}$.  On a monomial,
$\mathsf S$ lowers the proper degree only by replacing a proper coordinate with a full one,
$t_c\tilde h$, and each such replacement raises the degree in the $t_c$ by one; a monomial in the
$t_c$ of total degree greater than $l^k(m-1)$ is zero, since there are $l^k$ full variables and
$t_c^m=0$.  Hence the last term has image in proper degree at least $M'_{\rm j}-l^k(m-1)$, that is,
in the last $l^km$ layers of proper degree.  In the $p_0$ proper variables these layers form a
fraction at most $p_0l^km/M'_{\rm j}$ of the proper factor, by~\eqref{eq:86.1} with $p_0$ variables
in place of $d$, and so the last term costs normalized rank at most
$p_0l^km/M'_{\rm j}\le R^{-18}$, since $p_0=O_k(l^{k-1})$ and $l^km/M'_{\rm j}\le l^kR^{-20}$.  The substitutions are constant on each product of boxes and commute with
the box-preserving parts of the localized shifts.  The other terms were already set aside as rank
corrections.  The recentering substitutions and their inverses have log norms $mR^{O(1)}$, while the
shift pieces separated earlier keep their bounds $PR^{O(1)}$.  The full translations now have
frequencies bounded by $(PR^{O(1)})^k=N\ell^{2\alpha_0 k+o(1)}$.

Put $T_0=S'\cap W'_N$; then $m|T_0|=d'N^{w'}$, and saturation identifies $W'_N$ with $(\Z/N)^{w'}$.  On
each coset $\lambda_0+T_0$ use the columns
\[
  \exp(\tau\nu(\lambda)/N)\exp(t_c\nu(\tilde h)),\qquad\lambda\in T_0,\ \nu\in\Z^{w'} ,
\]
with $\nu$ in $d'$ disjoint half-open cubes of side $N$, translated by multiples of $N$ and packed in
boxes of side $q_{\rm b}N$, $q_{\rm b}=\lfloor\ell^{1/(2w')}\rfloor$, all but possibly the last box full:
use consecutive boxes from the origin along the first coordinate, and fill each by the fixed array of
small cubes before starting the next.  Since $d'\le m$, the frequencies and their number are of
polynomial size.  Restriction of characters to $T_0$ is onto with equal fibres, so each character of
$T_0$ occurs $m$ times.  Fourier decomposition followed by Vandermonde inversion gives a basis, by the
separation just arranged, with log norm and inverse log norm at most $m^{O(1)}$, by Lagrange products
and factorials.  This basis is used only after all norm approximations.

A full frequency $f$ translates $\nu$ by its restriction to the chosen integral basis, and multiplies by
the coset scalar $\exp(\tau f(\lambda_0)/N)$; the restriction multiplies the frequency bound by at most
$b\ell^\delta$.  Pad the last box to a full one by zero coordinates, and replace translations by cyclic
translations within boxes.  The difference is supported on the last box or on boundary columns of total
fraction
\begin{equation}\label{eq:86.5}
  O\bigl(\ell^{2\alpha_0 k+\delta+o(1)}/q_{\rm b}+q_{\rm b}^{w'}/d'\bigr)\ll\ell^{-1/(3w')},
\end{equation}
because $2\alpha_0 k+\delta\le3/(100b)<1/(6b)\le1/(6w')$ and $d'\ge\ell$.  This is what allows an index of
polynomial size with an integral basis of a small positive power of that index.  Extend the actual
actions by zero, and the unrelated identity factors of the main actions by the identity on the padding;
the total padding ratio is at most $(1+\ell^{-1/2})^{l^k}$.  Fourier diagonalization in each box leaves
only the coset and the mode active, with the box number repeated.  Thus
\[
  A_{\rm c}=\bigl(|S'/T_0|(q_{\rm b}N)^{w'}\bigr)^{l^k},\qquad
  I_0=\lceil d'/q_{\rm b}^{w'}\rceil^{l^k},
\]
and the remaining state has dimension $H_0$.  Summing the rank losses over the $l^k$ selections and the
$O_k(R)$ letters per station still gives a negligible fraction, and all individual model log norms are
$m^{O(1)}$, by the basis estimates and subtraction.  The padding gives the first inequality
of~\eqref{eq:86.4}.  For the second, $|S'/T_0|=N^{b-w'}/d'$ gives the identity
\[
  n_b-\log A_{\rm c}=l^k\bigl(\log d'-w'\log q_{\rm b}-b(\log N-n_1)\bigr)
  \ge l^k\bigl(\tfrac12\log\ell-O(\log R)\bigr),
\]
while $2\log H_0=O(l^{k-1}\log m)$ and $\log m\le b\log\ell$.  The calculation is made for each whole
chain sample, without adding the ranks of different samples.

\section{Proof of Theorem~\ref{thm:3.1}, IV: trace, rounding and the contradiction}
\label{sec:87}

\subsection{The trace}
\label{sec:87.1}

Write $Y=Y_0^{\otimes t}$, let $\mathfrak a$ be the integral denominator ideal of $T$, and put
$H_T=1+\max_\sigma\|\sigma T\|_F$.  With $\nu$ the normalized ideal norm,
\[
  t\bigl(\log H_T+\log\nu(\mathfrak a)\bigr)\le B_3R^{O(1)}=o(q),\qquad q=o(\omega_{v_0}P).
\]
In the ideal $2^q\mathfrak a^t$, relaxed only locally at the receiving places, by the factor
$p^{-\lfloor P/(3\log p)\rfloor}$, and with all other finite conditions unchanged, choose $\xi$ within
$2^{-q}$ of $1/2$ at the distinguished complex place and within $2^{-q}$ of $0$ at all other complex
places.  Lemma~\ref{lem:84.1} applies, since the saving $\omega_{v_0}(P/3-\log p)$ exceeds
$2q+t\log\nu(\mathfrak a)+O(\log m)$; and $|\xi|_v\le2^{P/3}$ at each receiving place.

For each receiving place $v$ and node $j$ let $\mathfrak a_{vj}$ be the denominator ideal of $T_v(j)$.
Choose $\lambda_{vj}\in F_N$ congruent to $\xi c_{vj}$ modulo $2^q\mathfrak a_{vj}^t$ at $v$, with $c_{vj}$
from~\eqref{eq:86.3}, and to $0$ modulo that ideal at every other finite place.  Clearing
temporary denominators first, this is a coset of the ideal, by the Chinese remainder theorem; its
archimedean cost depends only on the ideal, and Lemma~\ref{lem:84.1} gives
$\log^+|\sigma\lambda_{vj}|\le PR^{O(1)}$ for every $\sigma$, independently of the local centres.
Therefore, entrywise,
\[
  \cA=\Tr_{F_N/\Q}\Bigl(\xi T^{\otimes t}-\sum_{v,j}\lambda_{vj}T_v(j)^{\otimes t}\Bigr)\in2^q\Z .
\]
Indeed, at a receiving place $u$ the integrand is the sum of
\[
  \xi\Bigl(T^{\otimes t}-\sum_jc_{uj}T_u(j)^{\otimes t}\Bigr),\qquad
  \sum_j(\xi c_{uj}-\lambda_{uj})T_u(j)^{\otimes t},\qquad
  -\sum_{v\ne u,j}\lambda_{vj}T_v(j)^{\otimes t} ;
\]
the first is at most $2^{P/3}2^{-P}=2^{-2P/3}$ by~\eqref{eq:86.3}, which suffices for divisibility by
$2^q$ also when $p=2$, and the other two lie in $2^q$ times the local integers by the congruences.  Off
the receiving places every summand lies separately in $2^q$ times the local integers.

At the distinguished place $\sigma_0T$ has Frobenius norm at most $2^{O(U)}$, and by~\eqref{eq:86.2}
the real part $\operatorname{Re}((\sigma_0T)^{\otimes t})$ approximates $Y$ within $2^{-U^{390}}$; the
other half of the coefficient $1/2$ comes from the conjugate embedding.  All scalar approximation
errors cost at most $[F_N:\Q]2^{-q}H_T^t$.  In the conjugate sum of sample powers replace each sample by
its model from \S\ref{sec:86.6}, in conjugate pairs, to obtain an array $Z'$ with the trace
multipliers $\sigma(\lambda_{vj})$.  The errors of this replacement cost $2^{-PR^{C_*}+PR^{O(1)}}$, since
the exponent of the loss uses complete sample norms and scalar bounds independent of $C_*$; choose
$C_*$ last.  Thus
\[
  \|Y-\cA-Z'\|_F\le2^{-U^{380}},\qquad
  Z'=\sum_{v,j,\sigma}\sigma(\lambda_{vj})\,\cM_{vj\sigma}^{\otimes t},
\]
with $\cM_{vj\sigma}$ the model of $\sigma(T_v(j))$.  The sum has the positive sign and runs over all
embeddings without a normalizing divisor; it has at most $2^{O(U)}$ terms, with conjugately paired
coefficients and model parameters of logarithmic size $m^{O(1)}$.

\subsection{Rounding}
\label{sec:87.2}

We now put $Z'$ on the dyadic grid $2^{-m}\Z$ without losing the structure of its summands.
Rounding the entries of a matrix of small rank one by one can produce a matrix of full rank, so
we round the parameters of the models instead and then truncate one Laurent polynomial in a
common radix.  The argument is that of \cite[proof of Proposition~3.3, p.~11]{FW26} and
\cite[\S6.3]{LGK}; we give it in our setting.

By a \emph{chain of the format of \S\textup{\ref{sec:86.6}}} we mean a chain tensor
$\cM$ with two arbitrary end-point matrices $B_{\rm in}$, $B_{\rm out}$ and, at each station $j$ and
symbol $z$, the endomorphism
\[
  e_a\otimes e_i\otimes x\longmapsto e_a\otimes e_i\otimes L_{j,z}(a)x\;+\;
  \mathsf G_{j,z}\mathsf H_{j,z}(e_a\otimes e_i\otimes x)
\]
of $\C^{A_{\rm c}}\otimes\C^{I_0}\otimes\C^{H_0}$, where the matrices $L_{j,z}(a)\in M_{H_0}(\C)$ do not
depend on the index $i$, and $\mathsf G_{j,z}\mathsf H_{j,z}$ is a product through an inner space of
a prescribed dimension $r_{j,z}$.  The \emph{format} is the tuple $(A_{\rm c},I_0,H_0,(r_{j,z}))$
together with the chain length $n_b$; the \emph{parameters} are the entries of $B_{\rm in}$,
$B_{\rm out}$, of all $L_{j,z}(a)$ and of all $\mathsf G_{j,z}$, $\mathsf H_{j,z}$.  Each model of
\S\ref{sec:86.6} is such a chain, with $r_{j,z}$ the rank of its correction: factor each
correction as $\mathsf G\mathsf H$ with $\mathsf G$ having orthonormal columns spanning its image and
$\mathsf H=\mathsf G^*(\text{correction})$.  Whether a chain satisfies~\eqref{eq:86.4} and the
bound $\max_{j,z}r_{j,z}/(A_{\rm c}I_0H_0)=o(U^{-c})$ for every fixed $c$ depends only on its format.

\begin{lemma}[Rounding]\label{lem:87.1}
Let $Y=Y_0^{\otimes t}$ as in \S\ref{sec:87.1}, let $\cA\in2^q\Z$ entrywise, and let
\[
  Z'=\sum_{\iota\in\mathfrak J}\mu_\iota\,\cM_\iota^{\otimes t},
\]
where $|\mathfrak J|\le2^{O(U)}$, each $\cM_\iota$ is a chain of the format of
\S\textup{\ref{sec:86.6}} whose format satisfies~\eqref{eq:86.4} and the negligible
rank bound, $\mathfrak J$ carries an involution $\iota\mapsto\bar\iota$ without fixed points with
$\mu_{\bar\iota}=\overline{\mu_\iota}$ and $\cM_{\bar\iota}$ of the same format as $\cM_\iota$ with
complex conjugate parameters, and $|\mu_\iota|$ and all parameters are at most $2^{m^{C}}$ in
absolute value for a fixed $C$.  Suppose $\|Y-\cA-Z'\|_F\le2^{-U^{380}}$.  Then
\[
  Y=\cA+Z+\cE,\qquad Z\in2^{-m}\Z\ \text{entrywise},\qquad\|\cE\|_1\le2^{-U^{350}},
\]
where $\|\cdot\|_1$ is the entrywise sum of absolute values, and
$Z=\sum_{\kappa\in\mathfrak K}\nu_\kappa\cM_\kappa^{\otimes t}$ with $|\mathfrak K|\le2^{O(U)}$,
$\nu_\kappa\in\C$, and each $\cM_\kappa$ a chain of the format of one of the $\cM_\iota$, with
arbitrary complex parameters.  In particular every $\cM_\kappa$ satisfies~\eqref{eq:86.4} and
has negligible normalized correction ranks, and $Z\ne0$.
\end{lemma}

The array $Z'$ of \S\ref{sec:87.1} satisfies the hypotheses: its index set is that of the
triples $(v,j,\sigma)$, the involution is $\sigma\mapsto\bar\sigma$ (no complex embedding of $F_N$ is
real, as $F_{\rm im}\subseteq F_N$), the models were chosen in conjugate pairs, and for $\bar\sigma$ we take the complex conjugate of
the factorization of each correction chosen for $\sigma$, the multipliers $\sigma(\lambda_{vj})$
have $\log^+|\sigma(\lambda_{vj})|\le PR^{O(1)}\le m^2$, and the model parameters have logarithmic
size $m^{O(1)}$ (\S\ref{sec:86.6}): for the corrections, the orthonormal factor has entries
of modulus at most one and the other factor has norm at most that of the correction.

\begin{proof}
\emph{Step 1: a polynomial array.}  For each $\iota$ take one variable for $\mu_\iota$ and one
variable for each parameter of $\cM_\iota$, with the same variable in all $I_0$ repeated blocks of a
main action and in all $t$ tensor factors of $\cM_\iota^{\otimes t}$, and two independent arrays of
variables for the two factors of each correction.  Use the same polynomial expressions for $\bar\iota$
as for $\iota$, in its own variables.  An entry of $\cM_\iota$ is the sum, over the sequences of
intermediate state indices, over the choice of main part or correction at each station and over the
inner indices of the corrections, of products of $n_b+2$ or more parameters; it is therefore a
polynomial with nonnegative integer coefficients of degree at most $2+2n_b$ (one for each end point,
at most two at each station), and the sum of its coefficients is at most
$(2\cdot2^U\cdot2^U)^{n_b+1}=2^{O(U^2)}$, because the state dimension $A_{\rm c}I_0H_0$ and the inner
dimensions are at most $2^U$ by~\eqref{eq:86.4} and $n_b+\log d_0\le U/2$.  So each entry of
$Z'$ is the value of an integer polynomial $\mathbf P$ in all these variables, of degree at most
$D_*=1+t(2+2n_b)$ and coefficient sum at most $2^{O(U)}2^{O(tU^2)}=2^{U^{O(1)}}$, and $\mathbf P$ is
invariant under the substitution that exchanges the variables of $\iota$ and $\bar\iota$ for every
$\iota$.  The true values $w$ of the variables have modulus at most $W_\star=2^{m^{C}}$.

\emph{Step 2: rounding to $s_*$ places.}  Put $s_*=2^U$.  For one member $\iota$ of each pair round the
real and imaginary parts of every value to the nearest multiple of $2^{-s_*}$, and give the variables
of $\bar\iota$ the complex conjugate rounded values.  Call the rounded tuple $\tilde w$; then
$|w-\tilde w|\le2^{-s_*}$ coordinatewise.  For a monomial of degree $e\le D_*$, telescoping the product
gives $|w^{\mathbf e}-\tilde w^{\mathbf e}|\le e\,2^{-s_*}(W_\star+1)^{e-1}$.  With the coefficient sum and
the $D_Y=2^{O(U^{101})}$ entries this gives
\[
  \|Z'-\tilde Z'\|_F\le2^{-s_*+m^{O(1)}},\qquad\tilde Z'=\mathbf P(\tilde w)\ \text{entrywise},
\]
since $D_*=O(U^{101})$ and $\log m=o(U)$.

\emph{Step 3: a common radix.}  Each rounded value is $(A+iB)2^{-s_*}$ with integers $A,B$ of absolute
value at most $2^{s_*}(W_\star+1)$.  Expand $|A|$ and $|B|$ in binary and replace the radix $2$ by an
indeterminate $X$: this gives a Laurent polynomial $\tilde w(X)=\sum_e\gamma_eX^e$ with
$\gamma_e\in\{0,\pm1,\pm i,\pm1\pm i\}$ and exponents $-s_*\le e\le\log(W_\star+1)$, so $|e|\le s_*$ for
large $m$, because $\log(W_\star+1)\le m^{C}+1<2^U$.  Its coefficients have absolute sum at most
$2(s_*+\log(W_\star+1)+1)\le4s_*+2$, and $\tilde w(2)=\tilde w$.  For the variables of $\bar\iota$ use the
Laurent polynomials with conjugate coefficients.  Put
\[
  \mathcal Z(X)=\mathbf P(\tilde w(X))=\sum_{|e|\le s_*D_*}Z_eX^e ,
\]
entrywise.  The coefficients $Z_e$ are Gaussian integers; complex conjugation of all coefficients of
the $\tilde w(X)$ exchanges the Laurent polynomials of $\iota$ and $\bar\iota$, and $\mathbf P$ is
invariant under this exchange, so $\overline{Z_e}=Z_e$ and $Z_e\in\Z$.  The absolute sum of the
coefficients of one entry of $\mathcal Z$ is at most the coefficient sum of $\mathbf P$ times
$(4s_*+2)^{D_*}$, hence $2^{U^{O(1)}}$, since $\log(4s_*+2)=U+O(1)$.

\emph{Step 4: truncation.}  Put $Z=\sum_{e\ge-m}Z_e2^e$, entrywise; then $Z\in2^{-m}\Z$ entrywise, and
\[
  \|\mathcal Z(2)-Z\|_1\le D_Y\,2^{U^{O(1)}}\sum_{e<-m}2^e\le2^{-m+U^{O(1)}},
\]
with $\mathcal Z(2)=\tilde Z'$.  Let $\cE=Y-\cA-Z$.  Since $\|\cdot\|_1\le D_Y^{1/2}\|\cdot\|_F$ and
$\log D_Y=t(3n_b+2\log d_0)=O(U^{101})$, which is the conversion cost of $O(U^{101})$ bits,
\[
  \|\cE\|_1\le D_Y^{1/2}\bigl(2^{-U^{380}}+2^{-s_*+m^{O(1)}}\bigr)+2^{-m+U^{O(1)}}\le2^{-U^{350}},
\]
because $m$ exceeds every fixed power of $U$ and $s_*=2^U$ exceeds every fixed power of $m$.

\emph{Step 5: the truncation is a combination of evaluations.}  Let $\mathrm{Lau}$ be the space of Laurent
polynomials with exponents in $[-s_*D_*,s_*D_*]$, of dimension $n'=2s_*D_*+1$, and let $\mathrm{cut}\in\mathrm{Lau}^*$
be $\sum_ea_eX^e\mapsto\sum_{e\ge-m}a_e2^e$, so that $Z=\mathrm{cut}(\mathcal Z)$ entrywise.  Choose
distinct nonzero $x_1,\dots,x_{n'}\in\C$.  If $f\in\mathrm{Lau}$ vanishes at all $x_\upsilon$, then $X^{s_*D_*}f$ is a
polynomial of degree at most $2s_*D_*$ with $n'$ roots, so $f=0$; hence the evaluations at the $x_\upsilon$
form a basis of $\mathrm{Lau}^*$, and $\mathrm{cut}=\sum_\upsilon\mathsf c_\upsilon\,\ev_{x_\upsilon}$ for some $\mathsf c_\upsilon\in\C$.  Therefore,
entrywise,
\[
  Z=\sum_{\upsilon=1}^{n'}\mathsf c_\upsilon\,\mathcal Z(x_\upsilon)
  =\sum_{\upsilon=1}^{n'}\sum_{\iota\in\mathfrak J}\mathsf c_\upsilon\,\tilde\mu_\iota(x_\upsilon)\,
  \cM_\iota[\tilde w_\iota(x_\upsilon)]^{\otimes t},
\]
where $\cM_\iota[w']$ denotes the chain of the format of $\cM_\iota$ with parameter values $w'$.  This
uses that the same variables occur in all $t$ factors and in all repeated blocks: at the complex point
$\tilde w_\iota(x_\upsilon)$ the main actions are still repeated over the index $i$, the corrections are
still products through inner spaces of dimension $r_{j,z}$, so of rank at most $r_{j,z}$, and the $t$
factors are still equal.  Complex conjugacy between the members of a pair may be lost at $x_\upsilon\ne2$; it
was used only to make the $Z_e$ integers.  The number of terms is at most
$n'|\mathfrak J|=(2^{U+1}D_*+1)2^{O(U)}=2^{O(U)}$, and no bound on the new parameters is claimed or
needed.  This gives the asserted form of $Z$.

Finally $Z\ne0$.  Indeed $Y$ has an entry equal to one; there $\cA\in2^q\Z$ and $|\cE|<1/2$, so
$|Z|=|1-\cA-\cE|\ge1/2$, because $|1-\cA|\ge1$ for every $\cA\in2^q\Z$ with $q\ge1$.
\end{proof}

Applied to the array $Z'$ of \S\ref{sec:87.1}, Lemma~\ref{lem:87.1} gives
\[
  Y=\cA+Z+\cE,\qquad\|\cE\|_1\le2^{-U^{350}},
\]
where $Z\in2^{-m}\Z$ is a sum of at most $2^{O(U)}$ multiples of $t$-th powers of chains of the format
of \S\ref{sec:86.6}, with arbitrary entries, satisfying~\eqref{eq:86.4}, and $Z\ne0$.

\subsection{Placement and the contradiction}
\label{sec:87.3}

We bound the functionals of \cite[Theorem~1.1]{ATG} on the summands of $Z$.  The argument is the
placement argument of \cite[Appendix~A, pp.~93--94, and Remark~A.1]{FW26}, stated there for the wire
cost of \cite[\S3.2 and Appendix~A]{FW26}, and of \cite[\S5, Lemmas~5.1--5.3]{LGK}, stated there with the
functionals of \cite{ATG}; we give it for the models of \S\ref{sec:86.6} and the functionals
of \S\ref{sec:2.2}.

Fix one compatible system $H_s$ of \cite[Theorem~1.1]{ATG}.  For a tensor $T$ at a site set $I$ we
write $H_s(T)$ for its value, $I$ being clear from the context, and for $\Delta(I)>0$ we write
$H_s(T)=\Delta(I)\log\varphi_I(T)$ as in \S\ref{sec:2.2}.  Let $\cP$ be the supremum over all
such systems.  A \emph{restriction} of a tensor is its image under a linear map at each site;
contracting two indices at one site, $e_a\otimes e_b\mapsto1_{a=b}$, and regrouping the indices at
one site are restrictions.  We use $\log0=-\infty$ and $2^{-\infty}=0$.

\begin{lemma}\label{lem:87.2}
Let $I$ be a site set with $\Delta(I)>0$, and let $T,T',T_1,\dots,T_n$ be tensors at $I$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $T'$ is a restriction of $T$, then $H_s(T')\le H_s(T)$; for $\mu\ne0$, $H_s(\mu T)=H_s(T)$;
  and $H_s(0)=-\infty$.
\item For every $\Delta'\ge\Delta(I)$,
  \[
    H_s\Bigl(\sum_{\upsilon=1}^nT_\upsilon\Bigr)\le\Delta'\log\sum_{\upsilon=1}^n2^{H_s(T_\upsilon)/\Delta'}
    \le\max_\upsilon H_s(T_\upsilon)+\Delta'\log n .
  \]
\item $H_s(T\otimes T')=H_s(T)+H_s(T')$, and $H_s(T^{\otimes r})=rH_s(T)$ for $r\ge1$.
\item If $J\subseteq I$ has positive diameter and $V$ is a tensor at $J$, then $H_s(V\otimes1)=H_s(V)$,
  where $V\otimes1$ is $V$ with trivial factors adjoined at $I\smallsetminus J$.
\item If all nontrivial factors of $V\otimes1$ sit at one site of $I$, then $H_s(V\otimes1)\le0$.
\item If $T$ is a product of shared indices, then $H_s(T)=w(T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion is the monotonicity of $\varphi_I$.  Multiplication by $\mu$ at one site is
a restriction with inverse restriction $\mu^{-1}$.  The zero tensor $0\oplus0$ and $0$ are
restrictions of each other, so additivity gives $\varphi_I(0)=2\varphi_I(0)$, hence $\varphi_I(0)=0$.
(b) The sum is the image of the direct sum $\bigoplus_\upsilon T_\upsilon$, with separate blocks at every site,
under the map that adds the blocks at each site; by monotonicity and additivity
$\varphi_I(\sum_\upsilon T_\upsilon)\le\sum_\upsilon\varphi_I(T_\upsilon)$, which is the first inequality for $\Delta'=\Delta(I)$.
For $x_\upsilon\ge0$ and $0<\Delta\le\Delta'$ we have
$(\sum_\upsilon x_\upsilon^{1/\Delta})^{\Delta}\le(\sum_\upsilon x_\upsilon^{1/\Delta'})^{\Delta'}$: both sides are homogeneous of
degree one in $x$, and if $\sum_\upsilon x_\upsilon^{1/\Delta'}=1$ then every $x_\upsilon\le1$, so
$x_\upsilon^{1/\Delta}\le x_\upsilon^{1/\Delta'}$.  Applied to $x_\upsilon=2^{H_s(T_\upsilon)}$ this gives the first inequality
for every $\Delta'\ge\Delta(I)$, and the second follows from $x_\upsilon\le\max x$.
(c) This is the multiplicativity of $\varphi_I$.
(d) By \S\ref{sec:2.2}, $\varphi_I(V\otimes1)=\varphi_J(V)^{\Delta(J)/\Delta(I)}$, so
$H_s(V\otimes1)=\Delta(J)\log\varphi_J(V)=H_s(V)$.
(e) $V\otimes1$ is the image of $D_I(1)$, the tensor product of one-dimensional basis vectors, under
the linear map at that site which sends the basis vector to $V$, and $H_s(D_I(1))=\Delta(I)\log1=0$.
(f) This is part of \cite[Theorem~1.1]{ATG}.
\end{proof}

\emph{The placement.}  Put the end points at $e_0=(0,0)$ and $e_1=(1,0)$.  Put $h_{\rm p}=U^{-20}$,
let $x_{n_b}=(1/2,h_{\rm p})$, and for $1\le j\le n_b$ let $x_j$ be the point of the segment from
$e_0$ to $x_{n_b}$ with abscissa $1/2-(n_b-j)U^{-3}/n_b$.  Let $x'_j$ be the projection of $x_j$ to
the horizontal axis, and put $x_0=x'_0=e_0$ and $x_{n_b+1}=x'_{n_b+1}=e_1$.  The site set is
$S_{\rm sites}=\{x_j,x'_j:0\le j\le n_b+1\}$.  The input end point sits at $e_0$, the output end
point at $e_1$, and the bit of station $j$ at $x_j$; the points $x'_j$ carry trivial factors.  Put
\[
  l_j=|x_j-x_{j-1}|,\qquad l'_j=|x'_j-x'_{j-1}|,\qquad \mathrm{ht}_j=|x_j-x'_j|\qquad(1\le j\le n_b+1),
\]
and $\gamma=(\sqrt{1+4h_{\rm p}^2}-1)/2$.  Then:
\begin{enumerate}[label=(P\arabic*)]
\item $\sum_jl'_j=1$ and $\sum_jl_j=2|x_{n_b}|=\sqrt{1+4h_{\rm p}^2}=1+2\gamma$, since $x_1,\dots,x_{n_b}$
  lie in this order on the segment from $e_0$ to $x_{n_b}$ and $|x_{n_b}-e_1|=|x_{n_b}|$;
\item $\mathrm{ht}_j\le h_{\rm p}$, $l'_j\le l_j\le l'_j+\gamma$ and $l_j\ge U^{-4}$: for $2\le j\le n_b$,
  $l_j\ge l'_j=U^{-3}/n_b\ge2U^{-4}$ because $n_b\le U/2$, while $l_1,l_{n_b+1}\ge1/2-U^{-3}$; and
  $l_j-l'_j\le l'_j(\sqrt{1+4h_{\rm p}^2}-1)\le2\gamma l'_j$ for $j\le n_b$, $l_{n_b+1}-l'_{n_b+1}=\gamma$;
\item the convex hull of $S_{\rm sites}$ is the triangle $e_0e_1x_{n_b}$, so
  $\Delta(S_{\rm sites})=1+\gamma\le2$ and $\operatorname{diam}(S_{\rm sites})=1$;
\item $h_{\rm p}^2/2\le\gamma\le h_{\rm p}^2$, since $\gamma=2h_{\rm p}^2/(\sqrt{1+4h_{\rm p}^2}+1)$.
\end{enumerate}

\emph{The value of the target.}  In the product basis, with the $n_b$ bits in order followed by the
data index at each end point,
\[
  Y_0=\bigotimes_{j=1}^{n_b}D_{\{e_0,e_1,x_j\}}(2)\otimes D_{\{e_0,e_1\}}(d_0),
\]
since the entry $1_{y=y'=z}1_{i=i'}$ shares each bit among both end points and its station and
shares the data index between the end points.  By Lemma~\ref{lem:87.2}(f) and~(d) every $H_s$
gives $H_s(Y_0)=w_{\rm id}$ with
\[
  w_{\rm id}=\sum_{j=1}^{n_b}\Delta(\{e_0,e_1,x_j\})+\log d_0
  =(1+\gamma)n_b+\log d_0+O(\gamma U^{-2}).
\]
Indeed $\Delta(\{e_0,e_1,x_{n_b}\})=(1+2|x_{n_b}|)/2=1+\gamma$.  For $x=\lambda x_{n_b}$ with
$0\le\lambda\le1$, let $u$ be the unit vector along $x_{n_b}-e_1$; then $|x-e_1|\ge\langle x-e_1,u\rangle
=|x_{n_b}-e_1|-(1-\lambda)\langle x_{n_b},u\rangle$, and $|x_{n_b}|+\langle x_{n_b},u\rangle
=2h_{\rm p}^2/|x_{n_b}|\le4h_{\rm p}^2$; together with $|x-e_1|\le|x_{n_b}-e_1|+(1-\lambda)|x_{n_b}|$ this
gives $0\le(1+\gamma)-\Delta(\{e_0,e_1,x\})\le2h_{\rm p}^2(1-\lambda)$.  For $x=x_j$ we have
$1-\lambda=2(n_b-j)U^{-3}/n_b\le2U^{-3}$, so the sum over $j$ differs from $(1+\gamma)n_b$ by at most
$4n_bh_{\rm p}^2U^{-3}\le4\gamma U^{-2}$, by (P4).  So moving a station along the left segment changes
its triangle's half perimeter by $O(h_{\rm p}^2U^{-3})$, as the turning angle at $x_{n_b}$ is
$O(h_{\rm p})$.

\begin{lemma}[The special form]\label{lem:87.3}
Let $c_\circ,e_\circ\ge1$ and let $\cM$ be a chain on $\C^{c_\circ}\otimes\C^{e_\circ}$ with arbitrary
end-point matrices, whose endomorphism at station $j$ and symbol $z$ is
$\mathrm{Id}_{c_\circ}\otimes L_{j,z}+\mathsf R_{j,z}$ with $L_{j,z}\in M_{e_\circ}(\C)$ and
$\rank\mathsf R_{j,z}\le c_\circ e_\circ U^{-500}$.  Regard $\cM$ as a tensor at $S_{\rm sites}$ as above.
If
\[
  \log(c_\circ e_\circ)\le n_b+\log d_0+U^{-100},\qquad n_b-2\log e_\circ\ge1,
\]
then $H_s(\cM)\le w_{\rm id}-\gamma/2$ for every $H_s$, once $U$ is larger than an absolute constant.
No bound on the entries is assumed.
\end{lemma}

\begin{proof}
We bound one step at a time, on its own sites, and only then contract; the sum bound is used on the
four sites of a step, whose half perimeter is comparable to the step length.  Write $i$ for the index
of $\C^{c_\circ}$ and $v$ for that of $\C^{e_\circ}$.  For $1\le j\le n_b+1$ let $X_j$ be the tensor at
$I_j=\{x'_{j-1},x_{j-1},x'_j,x_j\}$ with an incoming $i$ at $x'_{j-1}$, an incoming $v$ at $x_{j-1}$,
an outgoing $i'$ at $x'_j$, and at $x_j$ an outgoing $v'$ together with the symbol $z$; its entries
are those of $\mathrm{Id}\otimes L_{j,z}+\mathsf R_{j,z}$, and for $j=n_b+1$ it is the identity, with no
symbol and no correction.  When $j=1$ the sites $x'_0=x_0=e_0$ coincide, and both incoming indices sit
there.  The convex hull of $I_j$ is the trapezoid, or triangle, with vertices $x'_{j-1},x'_j,x_j,
x_{j-1}$, so by (P2)
\[
  0<\Delta(I_j)=\tfrac12(l'_j+\mathrm{ht}_j+l_j+\mathrm{ht}_{j-1})\le l_j+h_{\rm p}\le2l_j .
\]

\emph{Main part.}  The main part of $X_j$ is the image of the product of shared indices
$D_{\{x'_{j-1},x'_j\}}(c_\circ)\otimes D_{\{x_{j-1},x_j\}}(e_\circ)$ under the identity at
$x'_{j-1},x_{j-1},x'_j$ and the map $e_w\mapsto\sum_{v',z}(L_{j,z})_{v'w}\,e_{v'}\otimes e_z$ at $x_j$
(no map for $j=n_b+1$).  By Lemma~\ref{lem:87.2}(a), (d) and (f) its value is at most
\[
  b_j=l'_j\log c_\circ+l_j\log e_\circ .
\]

\emph{Correction.}  Let $1\le j\le n_b$, and stack the two symbol matrices into one matrix
$\mathsf R_j$ from the input $(i,v)$ to the output $(i',v',z)$; its rank $r$ is at most
$2c_\circ e_\circ U^{-500}$.  If $r=0$ the correction is absent.  Otherwise factor
\[
  (\mathsf R_j)_{i'v'z,\,iv}=\sum_{\mu=1}^r\mathsf Q_{i'v'z,\mu}\mathsf P_{\mu,iv}.
\]
The correction part of $X_j$ is the image of
$D_{\{x'_{j-1},x_{j-1}\}}(c_\circ)\otimes D_{\{x_{j-1},x_j\}}(r)\otimes D_{\{x_j,x'_j\}}(c_\circ)$
under the identity at $x'_{j-1}$ and $x'_j$, the map $(i,\mu)\mapsto\sum_v\mathsf P_{\mu,iv}e_v$ at
$x_{j-1}$, and the map $(\mu,i')\mapsto\sum_{v',z}\mathsf Q_{i'v'z,\mu}e_{v'}\otimes e_z$ at $x_j$; its
entries are $\sum_\mu\mathsf Q_{i'v'z,\mu}\mathsf P_{\mu,iv}$, as required.  For $j=1$ the first shared
index is omitted and $\mu\mapsto\sum_{i,v}\mathsf P_{\mu,iv}e_i\otimes e_v$ is used at $e_0$.  By
Lemma~\ref{lem:87.2} its value is at most
\[
  l_j\log r+(\mathrm{ht}_{j-1}+\mathrm{ht}_j)\log c_\circ
  \le l_j\bigl(\log(c_\circ e_\circ)+1-500\log U\bigr)+2h_{\rm p}\log c_\circ
  \le b_j-350\,l_j\log U ,
\]
because $l_j-l'_j\le2h_{\rm p}$, $\log c_\circ\le\log(c_\circ e_\circ)\le U$ and $l_j\ge U^{-4}$, so that
$(l_j-l'_j+2h_{\rm p})\log c_\circ\le4U^{-19}\le l_j$, and $2-500\log U\le-350\log U$.

\emph{One step.}  By Lemma~\ref{lem:87.2}(b) on $I_j$ with $\Delta'=2l_j$,
\[
  H_s(X_j)\le2l_j\log\bigl(2^{b_j/(2l_j)}+2^{(b_j-350l_j\log U)/(2l_j)}\bigr)
  =b_j+2l_j\log(1+U^{-175})\le b_j+l_jU^{-100}.
\]

\emph{Contraction.}  Place the input end-point matrix at $e_0$ and the output end-point matrix at
$e_1$, each a tensor with all its indices at one site.  The tensor $\cM$ at $S_{\rm sites}$ is obtained
from the tensor product of the two end-point tensors and the $X_j$, each with trivial factors adjoined,
by contracting at each site the outgoing state index of one factor with the incoming state index of
the next.  By Lemma~\ref{lem:87.2}(a), (c), (d) and~(e), and (P1),
\[
  H_s(\cM)\le\sum_{j=1}^{n_b+1}\bigl(b_j+l_jU^{-100}\bigr)
  \le\log c_\circ+(1+2\gamma)\log e_\circ+2U^{-100}
  =\log(c_\circ e_\circ)+2\gamma\log e_\circ+2U^{-100}.
\]
By the hypotheses, $2\gamma\log e_\circ\le\gamma(n_b-1)$, so
$H_s(\cM)\le(1+\gamma)n_b+\log d_0-\gamma+3U^{-100}\le w_{\rm id}+4\gamma U^{-2}-\gamma+3U^{-100}$,
which is at most $w_{\rm id}-\gamma/2$ because $\gamma\ge U^{-40}/2$ by (P4).
\end{proof}

\begin{lemma}[Repeated blocks]\label{lem:87.4}
There is $\ell_1$, depending only on the fixed data and the implied constants, such that for
$\ell>\ell_1$ the following holds.  Let $\cM$ be a chain of the format, in the sense of
\S\textup{\ref{sec:87.2}}, of one of the models of \S\textup{\ref{sec:86.6}}, at any
receiving place, node and embedding, with normalized correction ranks at most $U^{-500}$ and with
arbitrary complex parameters.  Then $H_s(\cM)\le w_{\rm id}-\gamma/2$ for every $H_s$.
\end{lemma}

\begin{proof}
The main action $e_a\otimes e_i\otimes x\mapsto e_a\otimes e_i\otimes L_{j,z}(a)x$ depends on the
label $a$, so Lemma~\ref{lem:87.3} does not apply directly.  We encode the label by a slope and a
position.  Put
\[
  s=\max\bigl(1,\lfloor\sqrt{A_{\rm c}}/U^{300}\rfloor\bigr),\qquad b_*=\lceil A_{\rm c}/s\rceil,\qquad
  J_*=b_*+n_b(s-1).
\]
Identify the $A_{\rm c}$ labels with distinct pairs $(a,b')$, $0\le a<s$, $0\le b'<b_*$, which is
possible as $sb_*\ge A_{\rm c}$, and write $L_{j,z}(a,b')$ for the matrix of the label of $(a,b')$.
The padded state is $\C^s\otimes\C^{I_0}\otimes\C^{J_*}\otimes\C^{H_0}$, with basis
$e_a\otimes e_i\otimes e_y\otimes x$; at time $0\le j\le n_b$ the label $(a,b')$ is stored as
$(a,y)$ with $y=b'+ja<J_*$.  Let $\mathsf E_j$ be this coordinate injection of
$\C^{A_{\rm c}}\otimes\C^{I_0}\otimes\C^{H_0}$ and $\mathsf F_j$ its left inverse extended by zero, so
$\mathsf F_j\mathsf E_j=1$.  Replacing the end points by $\mathsf E_0B_{\rm in}$ and
$B_{\rm out}\mathsf F_{n_b}$, the main action by $\mathsf E_j\mathrm{Main}_{j,z}\mathsf F_{j-1}$ and the
correction $\mathsf R_{j,z}$ by $\mathsf E_j\mathsf R_{j,z}\mathsf F_{j-1}$ does not change the chain
tensor, nor any correction rank; we add a final identity step after time $n_b$, with no further
advance of the encoding, and it is left unchanged by everything below.  Take $c_\circ=sI_0$, carried by $(a,i)$, and $e_\circ=J_*H_0$, carried by
$(y,x)$.

\emph{Dimensions.}  If $s=1$ then $J_*=A_{\rm c}$, $sJ_*=A_{\rm c}$ and $\sqrt{A_{\rm c}}<2U^{300}$.  If
$s\ge2$ then $s^2\le A_{\rm c}U^{-600}$ and $s\ge\sqrt{A_{\rm c}}/(2U^{300})$, so
$sJ_*\le A_{\rm c}+s+n_bs^2\le A_{\rm c}(1+U^{-599})$ and
$J_*\le A_{\rm c}/s+1+n_bs\le3U^{300}\sqrt{A_{\rm c}}$.  In both cases $sJ_*\le A_{\rm c}(1+U^{-599})$
and $2\log J_*\le\log A_{\rm c}+600\log U+4$.  Hence, by~\eqref{eq:86.4}, whose excess and divergence are uniform over the models, for large
$\ell$,
\begin{gather*}
  \log(c_\circ e_\circ)\le\log(A_{\rm c}I_0H_0)+2U^{-599}\le n_b+\log d_0+U^{-100},\\
  n_b-2\log e_\circ\ge(n_b-\log A_{\rm c}-2\log H_0)-600\log U-4\ge1 .
\end{gather*}
Since $c_\circ e_\circ\ge A_{\rm c}I_0H_0$, every correction has rank at most $c_\circ e_\circ U^{-500}$.

\emph{A polynomial family.}  For $X\in\C$ and a transition from $y$ at time $j-1$ to $y'$ at time
$j$, use the matrix $L_{j,z}(y'-y,\;y-(j-1)(y'-y))$ of the \emph{active pair}, zero if this pair is
not assigned, times $X^{(y'-y-a)^2}$, keeping $a$ and $i$ fixed:
\[
  \mathsf M_{j,z}(X)(e_a\otimes e_i\otimes e_y\otimes x)=\sum_{0\le y'<J_*}X^{(y'-y-a)^2}\,
  e_a\otimes e_i\otimes e_{y'}\otimes L_{j,z}\bigl(y'-y,\,y-(j-1)(y'-y)\bigr)x .
\]
Leave the end points and the corrections $\mathsf E_j\mathsf R_{j,z}\mathsf F_{j-1}$ unchanged, and let
$\cM(X)$ be the resulting chain tensor.  Its entries are polynomials in $X$; let $D_X$ bound their
degrees.  At $X=0$, with $0^0=1$, only $y'=y+a$ survives, and then the active pair is $(a,b')$ exactly
when $y=b'+(j-1)a$; so $\mathsf M_{j,z}(0)=\mathsf E_j\mathrm{Main}_{j,z}\mathsf F_{j-1}$ and
$\cM(0)=\cM$.

\emph{Removing the slope.}  The splitting of a square into three weights used here goes back to
Strassen \cite[proof of Theorem~6.6]{Str87}; we use it as in \cite[\S5.3]{LGK}.
Let $X\ne0$.  The identity
\[
  (y'-y-a)^2=(y'-y)^2+(-2ay'+ja^2)-\bigl(-2ay+(j-1)a^2\bigr)
\]
gives $\mathsf M_{j,z}(X)=\Lambda_j\mathsf M'_{j,z}(X)\Lambda_{j-1}^{-1}$, where $\Lambda_j$ is the
diagonal matrix with entry $X^{-2ay+ja^2}$ at $e_a\otimes e_i\otimes e_y\otimes x$, and
$\mathsf M'_{j,z}(X)$ is $\mathsf M_{j,z}(X)$ with the weight $X^{(y'-y)^2}$ in place of
$X^{(y'-y-a)^2}$.  Make these diagonal changes on the unsplit chain: replace the whole step at time
$j$, correction included, by its conjugate $\Lambda_j^{-1}(\cdot)\Lambda_{j-1}$, the input end point
by $\Lambda_0^{-1}\mathsf E_0B_{\rm in}$ and the output end point by
$B_{\rm out}\mathsf F_{n_b}\Lambda_{n_b}$.  The factors cancel in the matrix product, so the chain
tensor is still $\cM(X)$.  The diagonal factors couple the two parts of the state and are not
restrictions at single sites, which is why they are used only here, on the unsplit chain.  The new main
action is $\mathsf M'_{j,z}(X)=\mathrm{Id}_{c_\circ}\otimes L'_{j,z}(X)$, with $L'_{j,z}(X)$ acting on
$(y,x)$, because neither the weight $X^{(y'-y)^2}$ nor the active pair involves $a$ or $i$; and the new
corrections have the same ranks.  Only now split the state into the two routed parts.  By the
dimension bounds, Lemma~\ref{lem:87.3} applies, and $H_s(\cM(X))\le w_{\rm id}-\gamma/2$ for every
$X\ne0$.

\emph{Specialization at zero.}  We interpolate after taking tensor powers, a device that goes
back to Bini \cite{Bin80}, as in \cite[\S5.3]{LGK}.  Let $r'\ge1$.  The entries of $\cM(X)^{\otimes r'}$ are polynomials in
$X$ of degree at most $r'D_X$, so by Lagrange interpolation at distinct nonzero points
$X_0,\dots,X_{r'D_X}$ there are $\mathsf c_\upsilon\in\C$ with
$\cM(0)^{\otimes r'}=\sum_\upsilon\mathsf c_\upsilon\cM(X_\upsilon)^{\otimes r'}$.  By Lemma~\ref{lem:87.2}(a), (b) with
$\Delta'=\Delta(S_{\rm sites})\le2$, and~(c),
\[
  r'H_s(\cM)=H_s\bigl(\cM(0)^{\otimes r'}\bigr)\le r'(w_{\rm id}-\gamma/2)+2\log(1+r'D_X).
\]
Divide by $r'$ and let $r'\to\infty$.  No continuity in $X$ is used.
\end{proof}

\emph{The contradiction.}  By \S\ref{sec:87.2}, $Z=\sum_\kappa\nu_\kappa\cM_\kappa^{\otimes t}$ with
at most $2^{O(U)}$ terms, each $\cM_\kappa$ a chain of the format of \S\ref{sec:86.6} with
arbitrary parameters, satisfying~\eqref{eq:86.4} and with normalized correction ranks $o(U^{-c})$
for every fixed $c$, uniformly; so Lemma~\ref{lem:87.4} applies to every $\cM_\kappa$ once $\ell$ is
large.  By Lemma~\ref{lem:87.2}(a)--(c) and (P3), for every $H_s$,
\[
  H_s(Z)\le t\,(w_{\rm id}-\gamma/2)+2\log2^{O(U)}=t\,(w_{\rm id}-\gamma/2)+O(U),
\]
so $\cP(Z)\le t(w_{\rm id}-\gamma/2)+O(U)$.  On the other hand $Y=Y_0^{\otimes t}$ is a product of
shared indices, with all copies grouped at the original sites, and $w(Y)=tw_{\rm id}$; so
$\cP(Y)=tw_{\rm id}$ by \cite[Theorem~1.1]{ATG}.  The gap $\cP(Y)-\cP(Z)$ is at least
$t\gamma/2-O(U)\ge U^{60}/4-O(U)$, by (P4) and $t=U^{100}$.

We have $Y=Z+\cA+\cE$ with $Z\in2^{-m}\Z$ and $\cA\in2^q\Z$ entrywise, $m\ge0$ and $q\ge1$ integers.
So \eqref{eq:2.1} applies at $S=S_{\rm sites}$ with $b_{\rm A}=m$, $q_{\rm A}=q$, the error $\cE$,
$\alpha=\log(1+3\|\cE\|_F/\|Y\|_F)$ and $\beta=m/(m+q)$.  Here $\|Y\|_F\ge1$ and
$\|\cE\|_F\le\|\cE\|_1\le2^{-U^{350}}$, so $\alpha\le5\cdot2^{-U^{350}}$; and
$\beta\le m/q\le\ell^{-\alpha_0/2}$ with $\alpha_0=1/(100bk)$.  Thus $\alpha+\beta\le1/2$ for large $\ell$,
and~\eqref{eq:2.1} bounds the gap by
\[
  \frac{(\alpha+\beta)\operatorname{diam}(S_{\rm sites})\log D_Y+\Delta(S_{\rm sites})\log3}{1-\alpha-\beta}
  \le2\bigl((\alpha+\beta)\log D_Y+2\log3\bigr).
\]
Here $\log D_Y=t(3n_b+2\log d_0)=O(U^{101})$, by (P3) the diameter and half perimeter of the sites are
at most $1$ and $2$, and $\ell^{-\alpha_0/2}U^{101}\to0$ since $U$ is a power of $\log m\le b\log\ell$; so
this bound is $O(1)$.  It contradicts the lower bound $U^{60}/4-O(U)$ for large $\ell$.  This proves
Proposition~\ref{prop:86.1}, and with it Theorem~\ref{thm:3.1}
\textup{(}\S\ref{sec:86.0}\textup{)}. \qed

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}